\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,indentfirst,tabularx,xurl,xcolor}
\usepackage{needspace}
\usepackage[unicode,colorlinks=true,urlcolor=blue,linkcolor=blue,linktoc=all,citecolor=blue,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\hypersetup{pdfauthor={Baiying Liu},pdftitle={The Ramanujan conjecture for unitary cusp forms on GL(n)}}
\makeatletter
\newcommand{\ps@ramheads}{
  \def\@oddhead{\hfil\normalfont\small\scshape
    \ifodd\value{page}Ramanujan for unitary cusp forms\else Baiying Liu\fi\hfil}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{3.2em}{#1}{#2}\endgroup
  \fi}
\makeatother
\makeatletter
\let\goldbachparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\goldbachparttoc{#1}{#2}}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart.\quad #1\par}\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\title{The Ramanujan conjecture for unitary cusp forms on $\mathrm{GL}_n$}
\author{Baiying Liu}
\date{}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\Tr}{\mathrm{tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cO}{\mathcal O}
\newcommand{\cH}{\mathcal H}
\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\ind}[1]{\mathbf{1}[#1]}
\newcommand{\lgb}{\operatorname{lg}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cL}{\mathcal{L}}

\newcommand{\cl}[1]{[\![#1]\!]}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Bld}{\mathrm{B}}
\newcommand{\E}{\mathop{\mathbb{E}}}
\newcommand{\st}{\star}
\newcommand{\bpi}{\Pi}
\newcommand{\eps}{\varepsilon}
\newcommand{\Bldq}{\mathrm{Bld}^{\mathrm q}}
\newcommand{\mass}{\operatorname{mass}}
\newcommand{\Made}{\mathrm{Made}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cR}{\mathcal{R}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{junction}{Lemma}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\numberwithin{equation}{section}
\providecommand{\G}{\Gamma}
\providecommand{\Ga}{\Gamma_{\R}}
\providecommand{\SU}{\mathrm{SU}}
\providecommand{\Gal}{\mathrm{Gal}}
\providecommand{\cls}{\mathcal C}
\makeatletter
\newcommand{\vbref}[1]{\textup{[#1]}}
\newcommand{\vbcite}[2][]{\textup{[#2\if\relax\detokenize{#1}\relax\else, #1\fi]}}
\newenvironment{restatement}{\par\begingroup
  \let\ref\vbref\let\eqref\vbref\let\cite\vbcite
  \let\vb@label\label\renewcommand{\label}[1]{\vb@label{src:##1}}%
  \def\ltx@label##1{\vb@label{src:##1}}%
  \renewcommand{\paragraph}[1]{\par\smallskip\noindent\textbf{##1}\enspace}%
  \begin{quote}\small}{\end{quote}\endgroup\par}
\makeatother
\makeatletter
\def\BR@citex[#1]#2{\leavevmode\Hy@backout{#2}\BRorg@citex[{#1}]{#2}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
The result of this paper is reconstructed from the Lean files posted on GitHub
by the anonymous author \textit{constantterm} \cite{CT}.
Let $\pi$ be a unitary cuspidal automorphic representation of
$\GL_n(\A_F)$, $F$ a number field.
Applying the weak tensor products of \cite[Theorem~195.1]{LiuBC},
which are unitary by Theorem~B, and \cite[Theorem~C.1]{LiuSel}, we
deduce that $\pi$ is tempered at every place. Applying the induction
of \cite[Corollary~192.5(a)]{LiuBC}, we obtain all six assertions
C1--C6 of Theorem~A. A second proof of C1--C6 derives them from a
Langlands datum (LD), which by \cite[Theorem~61.366]{LiuLG} follows
from (Tr), (Grp), (GRH) and the Galois assertion (Art) of \cite[\S\S61.9--61.10]{LiuLG}.

The finite places enter the first proof through Theorem~B: we prove
temperedness at every finite place, with arbitrary ramification,
independently of Theorem~A and of (LD), by applying the generic
Iwahori theorem and the arbitrary-level criterion
\cite[Theorems~192.1 and~14.18]{LiuIw}. Applying the modular crossing
theorem \cite[Theorem~28.1]{LiuCover} gives a separate proof at spherical places, at places with zero monodromy and, in ranks at
most three, at all finite places. At infinity we give an independent
proof for regular algebraic cusp forms in unitary normalization.
Together these results give all-place temperedness for such forms
and their unitary twists. We also prove descent of temperedness along
solvable base change and give criteria in terms of the orders of zeros
of incomplete Rankin--Selberg products.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}

\sectionopening{In this paper, we study the generalized Ramanujan conjecture
for unitary cuspidal automorphic representations of general linear groups over
number fields. The result is reconstructed from the Lean files posted on
GitHub by the anonymous author \textit{constantterm} \cite{CT}
(\href{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Main.lean}{\nolinkurl{constantterm/gln/Results/Main.lean}}).}

Let $F$ be a number field with adeles $\A$, and let $\cA_n$ be the set of
irreducible cuspidal automorphic representations of $\GL_n(\A)$ with unitary
central character (Subsection~\ref{subsec:notation-cusp}). The generalized
Ramanujan conjecture asserts that for every $\bpi\in\cA_n$ and every place $v$,
\[
 \bpi_v\ \text{is tempered, i.e. satisfies \eqref{eq:coeff}};\qquad
 \text{equivalently}\quad |\alpha_{v,1}|=\cdots=|\alpha_{v,n}|=1
 \ \text{if $\bpi_v$ is spherical}.
\]
Table~\ref{tab:closures} on page~\pageref{tab:closures} lists the ingredients
of the different arguments and the results that supply them.
Theorem~A(1) gives the full statement. Applying
\cite[Theorem~195.1]{LiuBC}, we obtain weak tensor products of unitary
cusp forms over every number field; Theorem~B makes them unitary, and
applying \cite[Theorem~C.1]{LiuSel}, we obtain temperedness at infinity.
Applying \cite[Corollary~192.5(a)]{LiuBC} to the trivial character
gives the permutation assertion (Art); applying
\cite[Theorem~1.1]{LiuSA}, we obtain from it the Artin correspondence (AM) of C2. Together these give all of Theorem~A
by Corollary~\ref{cor:frameonly}. Theorem~B treats every finite
place and Theorem~C gives further cases and independent arguments. We also express the conjecture through
orders of zeros of incomplete Rankin--Selberg products
(Theorem~\ref{thm:main}).

\proofstep{Sources} The arguments are those of \emph{constantterm}
\cite{CT}, except where other sources are cited. For Theorem~A we apply \cite[Theorem~195.1]{LiuBC} and
\cite[Corollary~192.5(a)]{LiuBC}; Lemma~\ref{hyp:Art} derives the
permutation assertion of \cite[before Theorem~1.1]{LiuSA} from the
latter. The alternative proof of Theorem~A applies
Hypothesis~\ref{hyp:LD}, which by \cite[Theorem~61.366]{LiuLG} follows
from (Tr), (Grp), (GRH) and the Galois assertion (Art) of \cite[\S\S61.9--61.10]{LiuLG}. We apply
\cite[Theorems~192.1 and~14.18]{LiuIw} for arbitrary finite level
and \cite[Theorems~28.1 and~27.275]{LiuCover} for the two crossing bounds.
Two results of companion papers
are quoted verbatim and cited: the forward reduction
\cite[Theorem~1.1]{LiuSA} (Theorem~\ref{thm:asm-forward}) and the
dictionary \textup{(Dict)} between classical and adelic forms
\cite[Theorem~3.2]{LiuSel} (Theorem~\ref{hyp:Dict}). For the local Langlands
correspondence we apply the theorem of Harris--Taylor and Henniart in the form
\cite[Theorem~1.2.2]{W}, and the family of correspondences of
\cite[Theorem~7.8]{LiuLL}. Almost square integrability of coefficients of
arbitrary vectors rests on the Kunze--Stein phenomenon: \cite{Cow78} at the
infinite places, and \cite[Theorem~1]{Vec02}, an unpublished thesis, at the
finite places for $n\ge3$, with \cite[Theorem~1]{Neb88} for $n=2$
(Remark~\ref{rem:asm-ksfin}).

\proofstep{Related work} For the role of the conjecture in analytic number
theory see Blomer and Brumley \cite{BB}. For holomorphic newforms of weight
$k\ge2$ over $\Q$ the Ramanujan bound at primes not dividing the level is
Deligne's theorem \cite[\S8]{DeWeil}; in weight one it is due to Deligne and
Serre \cite[Corollaire~4.2]{DS}; for holomorphic Hilbert modular forms of
weights at least $2$, all congruent modulo $2$, it is due to Blasius
\cite[Theorem~1]{Blasius}. With $r_v(\bpi)$ the largest $|t_i|$ in
\eqref{eq:blocks}, Blomer and Brumley \cite[Theorem~1]{BB11} prove
\[
 r_v(\bpi)\le\tfrac7{64},\ \tfrac5{14},\ \tfrac9{22}\qquad(n=2,3,4)
\]
at every place of every number field; the bounds $r_v(\bpi)<\tfrac12$ of
Jacquet--Shalika and $r_v(\bpi)\le\tfrac12-\tfrac1{n^2+1}$ of
Luo--Rudnick--Sarnak are recalled in \cite[\S1.1]{BB11}.

Temperedness at every finite place of conjugate self-dual cohomological
cuspidal representations over CM fields is due to Caraiani
\cite[Theorem~1.2]{Caraiani}, and at the infinite places of regular
algebraic ones to Clozel, in the form \cite[Lemma~2.12 and Remark~2.13]{ST}.
Over imaginary CM fields, in degree two, the weight $0$ case is
\cite[Theorem~1.0.2]{ACC}, the parallel weight case is due to Boxer,
Calegari, Gee, Newton and Thorne \cite[Theorem~7.1.1]{BCGNT}, and the general
cohomological case follows from Matsumoto \cite[Theorem~1.5]{Mat}. Symmetric
power functoriality is due to Newton and Thorne \cite{NT21a,NT21b} over $\Q$
and \cite[Theorem~A]{NTHilb} over totally real fields; the
$\GL_2\times\GL_3$ product is due to Kim and Shahidi \cite[Theorem~A]{KS};
cyclic base change is due to Arthur and Clozel \cite{AC}. Hilbert modular
forms of parallel weight one are treated by Wiles \cite{Wil88} and
Rogawski--Tunnell \cite{RT83} (see \cite[\S4]{Blasius}), and every cusp form
on $\GL_3$ over $\Q$ is tempered at infinitely many primes by Ramakrishnan
\cite[Theorem~A]{RamGL3}.
Over CM and totally real fields, \cite[Theorem~1.9]{LiuLL} proves, by a
different method through tensor products with marked places, that a unitary
cuspidal representation tempered at one place is tempered at every place,
that every one of rank at most six is tempered at every place, and the same
in rank seven under a condition on Hecke characters. These are special cases
of Theorem~A(1).
For a connected reductive group over a number field,
\cite[Theorem~1.3, p.~2]{OATC21} proves temperedness at every place for
the discrete spectrum and its unitary inductions under a local Whittaker model
at one quasi-split place (or temperedness at infinitely many places), which for $\GL_n$ applies to every $\bpi\in\cA_n$.

\subsection{Main results}\label{subsec:mainresults}

\sectionopening{In this subsection, we state Theorems~A, B and~C. The
notation is fixed in Section~\ref{sec:notation}, the companion theorems are listed in
Subsection~\ref{subsec:notation-hyp}, and the proofs are outlined in
Section~\ref{sec:outline}.}

\begin{theoremA}[Corollary~\ref{cor:frameonly}]
Applying the weak tensor products of \cite[Theorem~195.1]{LiuBC} and
the induction of \cite[Corollary~192.5(a)]{LiuBC}, we obtain C1--C6 of
Subsection~\ref{subsec:asm-conj}, including the
almost square integrability along every place in \textup{(T4)} and
\textup{(Sp)}. In particular:
\begin{enumerate}
\item \textup{(}Corollary~\ref{cor:frameonly}; also Theorem~\ref{thm:datum} under Hypothesis~\ref{hyp:LD}.\textup{)}
Every $\bpi\in\cA_n$ over every number field $K$ is tempered at every place
of $K$.
\item If $v$ is finite, $\varphi$ is a nonzero right $K_v$-invariant cusp form on
$\GL_n(\A_K)$ and $T_{v,i}\varphi=c\varphi$ $(0\le i\le n)$ for some
uniformizer, then
\[
 |c|\le\binom ni q_v^{i(n-i)/2}.
\]
\item If $\varphi\ne0$ is a bounded smooth function on $\GL_n(\R)$, right
invariant under $\R_{>0}\mathrm O(n)$, left invariant under
$\Gamma(N)\subset\SL_n(\Z)$, cuspidal in the sense of C4, and
$\Delta\varphi=c\varphi$, then $c\in\R$ and
\[
 c\ge\frac{n^3-n}{24}.
\]
\end{enumerate}
Alternatively, the same conclusions follow from Hypothesis~\ref{hyp:LD}
by Theorem~\ref{thm:asm-main}.
In that proof, clauses C3\textup{(a)}, C3\textup{(a$'$)}, C3\textup{(b)}, C5 and the parts of C2 marked
``without (LD)'' in the proof do not use (LD).
\end{theoremA}

See also \cite[Theorem~1.2, p.~2]{OATC7}, which proves Theorem~A(1) by a
different method, and \cite[Corollary~10.3, p.~36]{OATC7}, which proves
Selberg's eigenvalue conjecture for every congruence subgroup of $\SL_2(\Z)$,
which contains the case $n=2$ of the bound in Theorem~A(3).

\begin{theoremB}[Finite places]
For every number field $F$, every $n\ge1$ and every $\bpi\in\cA_n$,
$\bpi_v$ is tempered at every finite place $v$. In particular, at every
spherical finite place all normalized Satake parameters have modulus one.
\end{theoremB}
\begin{proof}
Rank one follows from unitarity. Fix $n\ge2$ and a rational prime $p$.
Apply \cite[Theorem~192.1]{LiuIw} to the standard split
Chevalley group $\SL_n$ over each number field $E$ at every $w\mid p$,
with invariant probability measure on the adelic quotient. It gives
Problem~1.1 of that paper for $S_n=\SL_n$ throughout this family.
Indeed every irreducible unitary generic representation with an Iwahori
fixed vector weakly contained in the quotient action is weakly contained
in the local regular representation. Applying
\cite[Theorem~14.18]{LiuIw} to this entire family gives cuspidal
temperedness for $\GL_d$ for every $d\le n$ over every such $E$ at
every $w\mid p$, with arbitrary ramification. Take $d=n$, $E=F$ and
$w=v$, choosing $p$ below $v$. The spherical assertion follows from
the normalized Satake criterion. No Iwahori condition on $\bpi_v$
is required.
\end{proof}

See also \cite[Theorem~1.2, p.~2]{OATC7}, which proves temperedness at every
place, and hence Theorem~B, by a different method.

Theorems~\ref{thm:latspherical} and~\ref{thm:latmonodromy} give a
separate argument at spherical places, at places with zero monodromy
and in ranks at most three, applying \cite[Theorem~28.1]{LiuCover}.

\begin{theoremC}
Let $F$ be a number field and $\delta\in\{0,\tfrac12\}$. The following hold.
\begin{enumerate}
\item \textup{(}Proposition~\ref{prop:archall}.\textup{)} If $\bpi_0\in\cA_m$
and $\bpi_0\otimes|\det|^\delta$ is regular C-algebraic, then $\bpi_0$ and
all its unitary twists are tempered at every infinite place.
\item \textup{(}Theorems~\ref{thm:CM} and~\ref{thm:totallyreal},
Corollary~\ref{cor:CMpolarized}.\textup{)} Let $m\ge2$, $\bpi_0\in\cA_m$
with $\bpi_0\otimes|\det|^\delta$ regular C-algebraic, and suppose that
either $F$ is totally real and
\[
 \bpi_0^\vee\simeq\bpi_0\otimes(\chi\circ\det),
\]
or $F$ is imaginary CM, with conjugation $c$ and maximal totally real
subfield $F^+$, and
\[
 \bpi_0^\vee\simeq\bpi_0^c\otimes(\chi\circ N_{F/F^+}\circ\det),
\]
where $\chi$ is a unitary idele class character of $F$, respectively $F^+$,
with $\chi_v(-1)$ the same at every real place $v$. Then every unitary twist
of $\bpi_0$ is tempered at every place.
\item \textup{(}Corollaries~\ref{cor:GL2totallyreal}
and~\ref{cor:symhilbert}.\textup{)} Let $F$ be totally real and
$\bpi_0\in\cA_2$ with $\bpi_0\otimes|\det|^\delta$ regular C-algebraic. Then
$\bpi_0$ and its unitary twists are tempered at every place. If moreover
$\bpi_0$ has no complex multiplication and $\Pi_n$ $(n\ge2)$ is the cuspidal
representation of $\GL_n(\A_F)$ given by \cite[Theorem~A]{NTHilb} for
$\bpi_0\otimes|\det|^\delta$, then $\Pi_n\otimes|\det|^{-(n-1)\delta}\in\cA_n$
and its unitary twists are tempered at every place.
\item \textup{(}Theorem~\ref{thm:GL2CMall}.\textup{)} Let $F$ be imaginary CM
and $\bpi\in\cA_2$ with $\bpi\otimes|\det|^r$ cohomological for some
$r\in\R$. Then $\bpi$ and its unitary twists are tempered at every place.
\item \textup{(}Proposition~\ref{prop:ksproduct}.\textup{)} If
$\pi_1\in\cA_2$ and $\pi_2\in\cA_3$ are tempered at a place $v$, so is
$(\pi_1\boxtimes\pi_2)_v$, for the product $\pi_1\boxtimes\pi_2$ of
\cite[Theorem~A]{KS}.
\item \textup{(}Corollary~\ref{cor:solvabledescent}.\textup{)} Let $L/F$ be a
finite solvable Galois extension and $m\ge1$. If every $\Sigma\in\cA_n$ over
$L$ with $n\le m$ is tempered at all finite places, then so is every
$\bpi\in\cA_n$ over $F$ with $n\le m$.
\end{enumerate}
\end{theoremC}

Further cases are dihedral forms on $\GL_2$
(Corollary~\ref{cor:degree3}), Hilbert modular forms of parallel weight one
(Proposition~\ref{prop:parallelone}), regular algebraic forms on $\GL_2$ over
imaginary CM fields that are conjugation-stable up to a twist
(Corollaries~\ref{cor:GL2CMstable}, \ref{cor:GL2CMtwist}
and~\ref{cor:GL2CMadjoint}), self-twisted forms
(Corollary~\ref{cor:selftwist}) and forms attached to Artin representations of
solvable image (Corollary~\ref{cor:solvableartin}).

Theorem~\ref{thm:main} characterizes temperedness through the reflected orders
$B_{D^S}$ of Subsection~\ref{subsec:notation-D}: for every $N\ge2$,
\[
 \bigl(\forall\,m\le N,\ \forall\,\bpi\in\cA_m:\ \bpi\ \text{tempered everywhere}\bigr)
 \iff
 \bigl(\forall\,(\bpi,\tau),\ \forall\,v\ \exists\,S\ni v:\ B_{D^S}(0)\le0\bigr),
\]
with $\tau\in\cA_d$, $1\le d\le\lfloor m/2\rfloor$. The only global ingredients are
the entireness and the functional equation, so $B_{D^S}$ is a sum of local
pole terms: the criterion is a reformulation, not a proof.

Applying Theorem~B and Proposition~\ref{prop:archall} gives
all-place temperedness over every number field for each $\bpi_0\in\cA_m$
such that $\bpi_0\otimes|\det|^r$ is regular C-algebraic for some
$r\in\R$, and for all its unitary twists, without polarization. For general $\bpi$ the question left by this argument
is temperedness at the infinite places, for instance for a Maass cusp
form without a regular algebraic twist; Theorem~A(1) settles it.
Corollaries~\ref{cor:realall} and~\ref{cor:solv144} apply
\cite[Theorem~16.13]{LiuFun}, with the ingredients of
\cite[Theorem~10.1 and \S15]{LiuFun},
to give a further proof in all ranks over totally real fields and their extensions
with solvable normal closure, including all CM fields.

\proofstep{Structure of the paper}
Sections~\ref{sec:notation} and~\ref{sec:outline} fix the notation and
outline the proofs.
Part~\ref{part:criteria} (Sections~\ref{sec:main}--\ref{sec:sphere}) proves
the criterion of Theorem~\ref{thm:main}, shows how it follows from a
comparison with unitary representations of a group
(Theorem~\ref{thm:group}), deduces Theorem~\ref{thm:datum} from
Hypothesis~\ref{hyp:LD}, and treats a single Petersson coefficient
(Theorem~\ref{thm:one}) and spherical calculations.
Part~\ref{part:comparisons} (Sections~\ref{sec:quad}--\ref{sec:batches})
gives the comparisons in degree two and the criteria in all ranks
(Theorems~\ref{thm:quadratic}, \ref{thm:squared}, \ref{thm:kudescent},
\ref{thm:halfrank} and~\ref{thm:fourzeros}).
Part~\ref{part:sign} (Sections~\ref{sec:geometric}--\ref{sec:finitetest})
gives a geometric sign and a finite test (Theorems~\ref{thm:replace},
\ref{thm:conditionalgeom} and~\ref{thm:finitetest}).
Part~\ref{part:flags} (Sections~\ref{sec:exchange}--\ref{sec:width}) derives
from Theorem~\textup{(X)} the exchange bound, the separation estimate and
the flags of Theorems~\ref{thm:exchange}, \ref{thm:separating}
and~\ref{thm:hardflag}.
Parts~\ref{part:cuts}--\ref{part:measured}
(Sections~\ref{sec:hallflags}--\ref{sec:adeltests}) construct the comparison
maps, phase cuts, operators, projections and tests used by the lattice
construction (Theorems~\ref{thm:colourmatch}, \ref{thm:classdescent},
\ref{thm:stage} and~\ref{thm:adeltests}).
Parts~\ref{part:lattice}--\ref{part:fibre}
(Sections~\ref{sec:algebraize}--\ref{sec:latglobal}) construct the lattice
models, the intersection matrix and its sign, the large corner and the sheaf
on the generic fibre, and prove Theorem~\ref{thm:latspherical}.
Part~\ref{part:ramified}
(Sections~\ref{sec:latramified}--\ref{sec:latonesided}) treats the ramified
places (Theorem~\ref{thm:latmonodromy}) and recovers local exponents from
zeros of a single incomplete standard product.
Part~\ref{part:amplify} (Sections~\ref{sec:amplify} and~\ref{sec:moments})
treats amplification by symmetric powers at a prescribed place.
In Part~\ref{part:final}, Section~\ref{sec:scope} proves the
results of Theorem~C and lists the remaining problems, and
Section~\ref{sec:assembly} proves Theorem~A.

\proofstep{Acknowledgments}
The proof strategies in this paper are due to the anonymous
author {\it constantterm} \cite{CT}.
In view of the bearing of these statements on the Langlands
program, we anticipate that shorter and more streamlined proofs will follow.
This paper is intended to provide a readable account of these proofs
to facilitate examination and verification by experts.
OpenAI Codex and Anthropic Claude assisted with drafting, checking
references, reasoning, and auditing.

\section{Notation and preliminaries}\label{sec:notation}

\sectionopening{In this section, we fix the global notation: unitary cuspidal
representations and temperedness (Subsection~\ref{subsec:notation-cusp}),
local parameters (Subsection~\ref{subsec:notation-local}), the incomplete
Rankin--Selberg products of Theorem~\ref{thm:main}
(Subsection~\ref{subsec:notation-D}) and the companion theorems
(Subsection~\ref{subsec:notation-hyp}). Further notation is introduced where
it is used; Sections~\ref{sec:shortwords} and~\ref{sec:shortcross} have
their own notation.}

\subsection{Unitary cuspidal representations and temperedness}\label{subsec:notation-cusp}

\sectionopening{In this subsection, we define the sets $\cA_m$ and the
temperedness condition \eqref{eq:coeff}. Section~\ref{sec:one} proves a
variant of \eqref{eq:coeff} that permits one vector in the global Hilbert
space.}

Fix a number field $F$ with adeles $\A$. Let $\cA_m$ consist of the irreducible
cuspidal automorphic representations of $\GL_m(\A)$ with unitary central character
in unitary normalization. Cuspidality means vanishing of the integrals over
$U(F)\backslash U(\A)$ for the unipotent radical $U$ of every proper parabolic.
In degree one we take all unitary idele class characters. Write $\bpi_v$ for
the factor at $v$ in the restricted tensor product of $\bpi$.

The generalized Ramanujan conjecture asks for $\bpi_v$ to be tempered at
every $v$. Explicitly, for $G=\GL_m(F_v)$ with center $Z$ and standard maximal
compact $K$, this means
\begin{equation}\label{eq:coeff}
  |\langle\bpi_v(g)u,u\rangle|\ \in L^{2+\eps}(G/Z)
  \qquad (\text{every }K\text{-finite }u\text{ and every }\eps>0).
\end{equation}
The modulus descends because the central character is unitary.
See \cite[\S\S4--4.1]{BB}.

\subsection{Local parameters}\label{subsec:notation-local}

\sectionopening{In this subsection, we fix the notation for Satake and
Langlands parameters. The Langlands data \eqref{eq:blocks} and the bounds
\eqref{eq:strict} are recalled in Section~\ref{sec:input}, and the properties
of the local Langlands correspondence that we use are listed in
Remark~\ref{rem:datumrec} and Lemma~\ref{lem:tempparam}.}

For a finite place $w$, $q_w$ is the residue cardinality and $\varpi_w$ a
uniformizer, $|\varpi_w|_w=q_w^{-1}$. If $\bpi_w$ is spherical, its
normalized Satake parameters $\alpha_{w,1},\dots,\alpha_{w,m}$ are defined by
\[
 L_w(s,\bpi_w)=\prod_{i=1}^m\big(1-\alpha_{w,i}q_w^{-s}\big)^{-1},
\]
and a character $\chi$ has parameter $\chi(\varpi_w)$. Since temperedness is
equivalent to the vanishing of all exponents $t_i$ in \eqref{eq:blocks},
\[
 \bpi_w\ \text{spherical and tempered}\iff|\alpha_{w,i}|=1\quad(1\le i\le m).
\]
At a finite place $v$ we write $\operatorname{rec}(\bpi_v)=(r,N_v)$ for the
Weil--Deligne parameter given by the local Langlands correspondence of
Harris--Taylor and Henniart \cite[Theorem~1.2.2]{W}; in the
$W_{F_v}\times\SL_2(\C)$ convention, $\bpi_v$ is tempered if and only if its
parameter has bounded image on $W_{F_v}$ (Section~\ref{sec:input}). At an
infinite place we use the archimedean Langlands parameters
\cite[Theorems~1, 2, 4 and~5]{K}.

\subsection{Incomplete Rankin--Selberg products}\label{subsec:notation-D}

\sectionopening{In this subsection, we define the incomplete products $D^S$
and the reflected orders $B_D$ used in Theorem~\ref{thm:main} and in
Sections~\ref{sec:input}--\ref{sec:model}.}

For $\bpi\in\cA_m$, $\tau\in\cA_d$, $1\le d\le\lfloor m/2\rfloor$,
let $S$ contain all infinite places and all finite places of ramification
of either representation. All sets $S$ below are finite. Define
\begin{equation}\label{eq:D}
 D^S(s)=\prod_{w\notin S}\prod_{i=1}^m\prod_{j=1}^d
 \big(1-\alpha_{w,i}\beta_{w,j}q_w^{-s}\big)^{-1},
\end{equation}
first for $\Re s$ large and then by analytic continuation.
Here $\alpha_{w,i},\beta_{w,j}$ are the normalized Satake parameters of
$\bpi_w,\tau_w$. We allow extra deletions even at spherical places.

For an entire function $D\not\equiv0$ put
\[
 B_D(T)=\sum_{\substack{0<\Re z<1/2\\|\Im z|\le T}}
  \big(\ord_z D-\ord_{1-\bar z}D\big),\qquad T\ge0.
\]
Only finitely many summands are nonzero, by compactness of the closed
rectangle. In particular $B_D(0)$ uses just the real zeros, and zeros
on $\Re s=1/2$ play no role.

\subsection{Companion theorems}\label{subsec:notation-hyp}

\sectionopening{In this subsection, we list the companion results used
for Theorem~A, the hypothesis (LD) of the alternative proof, the
permutation assertion and the cited results. Their uses
are listed in Subsection~\ref{subsec:outdeps}.}

\begin{enumerate}
\item[(WP)] Applying \cite[Theorem~195.1]{LiuBC}, we obtain for unitary
cuspidal $\pi,\pi'$ of ranks $m,m'$ over every number field an isobaric
sum of rank $mm'$, with real exponents, whose Satake multiset is
$\{\alpha_i\beta_j\}$ at almost every finite place. By Theorem~B it is
unitary (Corollary~\ref{cor:frameonly}).
\item[(LD)] Hypothesis~\ref{hyp:LD} of Subsection~\ref{subsec:datum},
used only in the alternative proof of Theorem~A. By
\cite[Theorem~61.366]{LiuLG} it follows from (Tr), (Grp), (GRH)
and (Art) of \cite{LiuLG}. By properties (A) and (U) alone the datum
contains the modulus-one property of Satake parameters at almost all places.
\item[(Art)] Lemma~\ref{hyp:Art} (Subsection~\ref{subsec:asm-inputs}),
applying \cite[Corollary~192.5(a)]{LiuBC} to the trivial character:
for every finite extension $K/F$ there is a unitary isobaric sum $A_K$ over
$F$ with
\[
 \det(1-Xa_{A_K,v})=\prod_{w\mid v}\big(1-X^{f(w/v)}\big)
\]
at almost every finite $v$, as in \cite[before Theorem~1.1]{LiuSA}.
\item[(Dict)] Applying Theorem~\ref{hyp:Dict}
(Subsection~\ref{subsec:asm-inputs}), quoted from
\cite[Theorem~3.2]{LiuSel}, we identify classical congruence cusp forms
with the finite linear combinations of restrictions of smooth $K_\infty$-finite vectors
of unitary cuspidal representations for which the sum satisfies the
central condition.
\item[(X)] Theorem~\ref{b1:hypX} at a prime $p$
(Section~\ref{sec:shortwords}): for the crossing tensor
$\chi_N(x)=\ind{x_0=x_2\wedge x_1=x_3}$ on $[N]^4$ there is $\delta>0$ such
that for infinitely many $k$ the reduction $\overline{\chi_{2^k}}$ is not in
the $\F_p$-span of the reductions of at most $2^{\delta k}$ functions that are
$\delta$-thin at scale $k$.
\item[(XQ)] Theorem~\ref{xq:hypXQ} (Subsection~\ref{xq:sec}): the
analogue of (X) over $\Q$ for near spans. It is used only for
Corollary~\ref{cor:latnetresult} and the results leading to it.
\end{enumerate}
We apply \cite[Theorems~28.1 and~27.275]{LiuCover} for (X) at each
prime and for (XQ), respectively. The former theorem concerns reduction
modulo $p$, the latter approximation in the real span followed by a
rational span. Neither requires (LD) or (Art).

\section{Outlines of proofs}\label{sec:outline}

\sectionopening{In this section, we outline the proofs of Theorems~A, B
and~C (Subsections~\ref{subsec:outA}, \ref{subsec:outB}
and~\ref{subsec:outC}), describe the criteria proved along the way
(Subsection~\ref{subsec:outcrit}), and record where each ingredient enters and
what remains open (Subsection~\ref{subsec:outdeps}).}

\subsection{Outline of the proof of Theorem~A}\label{subsec:outA}

\sectionopening{In this subsection, we outline two proofs of C1--C6.
Applying \cite[Theorem~195.1]{LiuBC}, we obtain weak tensor products
with real exponents over every number field; Theorem~B forces the
exponents to vanish. Applying \cite[Theorem~C.1]{LiuSel} at infinity
and Theorem~B at finite places gives temperedness. Applying
\cite[Corollary~192.5(a)]{LiuBC} gives (Art) (Lemma~\ref{hyp:Art}),
and Corollary~\ref{cor:frameonly} completes the argument. The
alternative proof uses a Langlands datum
in Sections~\ref{sec:model} and~\ref{sec:assembly}.}

\proofstep{Temperedness from a Langlands datum} By Hypothesis~\ref{hyp:LD}
there are a group $Z_K$, homomorphisms
$j_w\colon W_w\times\mathrm{SU}(2)\to Z_K$ at the finite places $w$ of $K$,
and for each $\bpi\in\cA_m$ a continuous unitary representation
$R_\bpi\colon Z_K\to\mathrm U(m)$ with
\[
 \Tr R_\bpi\big(j_w(\Fr_w^{\,r},1)\big)=\sum_{i=1}^m\alpha_{w,i}^{\,r}
 \qquad(r\ge1,\ w\notin T_\bpi),
\]
$T_\bpi$ finite. This is the first item of the comparison hypothesis of
Subsection~\ref{subsec:comparison}. For $\tau\in\cA_d$ the completed function
of $R=R_\bpi\otimes R_\tau$ supplies the second item, an entire function
$\Lambda_R$ with $\Lambda_R(s)=\eta\overline{\Lambda_R(1-\bar s)}$,
$|\eta|=1$. Theorem~\ref{thm:group}, which rests on the local analysis of
Theorem~\ref{thm:main}, then gives temperedness at every place
(Theorem~\ref{thm:datum}); Remark~\ref{rem:datumrec},
Corollary~\ref{cor:datumisob} and Theorem~\ref{thm:archconj} give the
consequences for local parameters and isobaric sums.

\proofstep{Assembly} Section~\ref{sec:assembly} writes the formal statement as
C1--C6 (Subsection~\ref{subsec:asm-conj}) and proves them in
Corollary~\ref{cor:frameonly}; the alternative proof gives them in
Theorem~\ref{thm:asm-main} from Theorem~\ref{thm:datum},
Theorem~\ref{thm:archconj} and classical lemmas
(Subsection~\ref{subsec:asm-lemmas}). Almost square integrability of the
coefficients of arbitrary vectors follows from the Kunze--Stein phenomenon:
Lemma~\ref{lem:asm-ks} at the infinite places and Lemma~\ref{lem:asm-ksfin}
at the finite places. Theorem~\textup{(X)} is not used; what it gives on its
own is Remark~\ref{rem:asm-variant}(1).

\subsection{The lattice proof at finite places}\label{subsec:outB}

\sectionopening{In this subsection, we outline a separate proof of the spherical and
low-rank cases of Theorem~B in Sections~\ref{sec:exchange}--\ref{sec:latramified}.
The modular crossing theorem enters through Theorem~\ref{thm:exchange}.}

\proofstep{The exchange bound} Sections~\ref{sec:shortwords}
and~\ref{sec:shortcross} deduce from (X)
at $p$ the bound of Theorem~\ref{b1:main}, and hence Theorem~\ref{thm:exchange}
for the exchange operator
\[
 X_d(u\otimes v\otimes z)=v\otimes u\otimes z\qquad
 (u,v\in k^N,\ z\in k^d),\qquad k=\overline{\mathbf F}_p,\ N=2^q .
\]
Sections~\ref{sec:manyflags}--\ref{sec:width} derive the separation estimate
of Theorem~\ref{thm:separating}, uniform as the multiplicity grows, for which
no independent proof is known. In one family the flags have large expected
width for random signs while moving little under one prescribed permutation of
their repeated copies (Theorem~\ref{thm:hardflag}).

\proofstep{Comparison maps} Theorem~\ref{thm:colourmatch} gives comparison maps
intertwining prescribed measurable projections exactly, and
Theorem~\ref{thm:linked} gives uniform restriction estimates for tuples
satisfying a finite list of equations on a cube. Independently,
Theorem~\ref{thm:classdescent} gives a decomposition in the Grothendieck group
for cubes with controlled phase cuts. Corollary~\ref{cor:finitecube} and the
estimates in Section~\ref{sec:transfercuts} give sufficient conditions to use
both results.

\proofstep{Phase cuts and splittings} Theorem~\ref{thm:sourcecuts} constructs
phase cuts by an adjunction with a product of projective lines, and
Theorem~\ref{thm:offcone} shows how bounds on poles give vanishing after
localization of the discarded part of a cut. These bounds need simultaneous
control for modules of unbounded rank. Theorem~\ref{thm:unitsplit} proves a
uniform splitting after multiplication by forms on the regular locus, and
Theorem~\ref{thm:relativeformal} supplies common denominators near inverse
images of complete intersections. Together they give the reconstruction on a
graph of rational coordinates of Theorem~\ref{thm:graphreconstruction}.

\proofstep{Operators and projections} The algebra of
Section~\ref{sec:wordop} meets the cohomological requirements by an argument
with Frobenius powers. Theorem~\ref{thm:compactcohom} computes the cohomology
on coherent tests supported in the regular locus, and
Proposition~\ref{prop:eulerlimit} evaluates the normalized Euler
characteristic by a rational polynomial in Frobenius. For the action on the
congruence probability space, Theorem~\ref{thm:coefficientobjects} obtains
projectors with the prescribed proportions from the factorizations
\eqref{eq:factorinput}. Theorems~\ref{thm:uniformrows}
and~\ref{thm:colourquotient} replace these factorizations by a conormal
filtration and an approximation of the measured action on finite $G$-sets.
Theorems~\ref{thm:rankrow} and~\ref{thm:rankstate} allow operator-valued
coefficients and isolate three conditions on a realization of the action over
a regular ring.

\proofstep{Finite approximations} Theorem~\ref{thm:stage} constructs these data
from finite approximations tested on point-dependent subspaces, and
Theorem~\ref{thm:gluestage} builds the approximations from the intersection
estimate \eqref{eq:psigain} and compatible cell maps.
Theorem~\ref{thm:logtests} reduces the latter estimate to separation by binary
tests. Theorem~\ref{thm:entropic} obtains entropy bounds from the flags of
Theorem~\ref{thm:hardflag}, Proposition~\ref{prop:weaktest} obtains the binary
tests from a derivative of an interpolated pairing, and
Theorem~\ref{thm:adeltests} verifies the logarithmic test hypothesis for
cocycles with separating real and finite-place coordinates transforming by
rational matrices. For these steps we take the family constructed in
Proposition~\ref{prop:fieldlimits} by applying Theorem~\ref{b1:hypX}.

\proofstep{The lattice action} Theorem~\ref{thm:algebraize} constructs a
projective ambient variety from a system of formal neighborhoods and proves
the extension property \eqref{eq:nearformal}; Theorem~\ref{thm:latgeometry}
supplies such systems for a lattice action. In this setting we compute the
intersection matrix, prove primitivity and construct an auxiliary interval,
and Theorem~\ref{thm:latsign} gives the absolute values under an averaging
hypothesis. Theorem~\ref{thm:latprobe} and
Proposition~\ref{prop:latcriterion} reduce this hypothesis to a construction
of families of classes with bounds on their masses and a prescribed difference
at one corner. Theorem~\ref{thm:latcorner} constructs the large corner from
sheaves on generic fibres, and Theorem~\ref{thm:latrankformula} computes its
pairing. A uniform finite restriction and an extension of edge comparisons on
curves give the full family of classes in Theorem~\ref{thm:latassemble},
conditional on the fibre hypothesis of Section~\ref{sec:latrankformula}, and
Theorem~\ref{thm:latfibreexist} constructs those sheaves using simultaneous
exact functors followed by localization.

\proofstep{Conclusion} Corollary~\ref{cor:latabsolute} gives the lattice
statement under the coordinate conditions and Theorem~\textup{(X)}.
Lemmas~\ref{lem:smalllattice} and~\ref{lem:latadelic} and
Proposition~\ref{prop:latglobal} verify these conditions for the adelic action
of Section~\ref{sec:latglobal}, which proves Theorem~\ref{thm:latspherical}.
Section~\ref{sec:latramified} treats inertia and proves
Theorem~\ref{thm:latmonodromy}; its part~1, which needs no hypothesis, uses
only that unitarity makes the Langlands data \eqref{eq:blocks} stable under
$t_i\mapsto-t_i$. We apply (X) at the residue characteristic of the place under study.

\subsection{Outline of the proof of Theorem~C}\label{subsec:outC}

\sectionopening{In this subsection, we describe the published results on which
Theorem~C rests. Its parts are proved in Section~\ref{sec:scope} without
(X) or (XQ).}

\proofstep{Infinite places} Proposition~\ref{prop:archall} follows from
\cite[Lemma~2.12 and Remark~2.13]{ST}: the archimedean components of a regular
C-algebraic $\bpi_0$ are essentially tempered, $\bpi_{0,v}=\tau\otimes|\det|^s$,
and the unitary central character forces $s=0$.

\proofstep{Polarized representations} Over imaginary CM fields,
Theorem~\ref{thm:CM} is \cite[Theorem~1.2]{Caraiani} at the finite places.
Over totally real fields, Theorem~\ref{thm:totallyreal} follows by quadratic
base change to an imaginary CM field, and Corollary~\ref{cor:CMpolarized}
treats polarizations twisted by $\chi\circ N_{F/F^+}$.

\proofstep{Degree two} Over totally real fields the polarization condition
always holds (Corollary~\ref{cor:GL2totallyreal}), and
Corollary~\ref{cor:symhilbert} combines this with \cite[Theorem~A]{NTHilb}.
Over imaginary CM fields Theorem~\ref{thm:GL2CMall} rests on \cite{Mat}, and
Theorem~\ref{thm:bianchi}, which rests on \cite{BCGNT}, gives the parallel
weight case independently.

\proofstep{Products and descent} Proposition~\ref{prop:ksproduct} uses
\cite[Theorem~A]{KS} and the boundedness of the tensor product of bounded
parameters. Proposition~\ref{prop:descent}, Corollary~\ref{cor:solvabledescent}
and Proposition~\ref{prop:tower} use cyclic base change \cite{AC}, with the
applications Corollaries~\ref{cor:selftwist} and~\ref{cor:solvableartin},
illustrated by Example~\ref{ex:weightone}, whose conclusion also follows from
\cite{DS} by twisting.

\subsection{Criteria}\label{subsec:outcrit}

\sectionopening{In this subsection, we describe the criteria for temperedness
proved in Sections~\ref{sec:main}--\ref{sec:finitetest}
and~\ref{sec:latread}--\ref{sec:latonesided}; none of them is used in the
proofs of Theorems~B and~C.}

\proofstep{Tests with smaller partners} Theorem~\ref{thm:main} is proved in
Section~\ref{sec:detect}. By the local factors of Section~\ref{sec:input},
$B_{D^S}(T)$ is a finite sum of local pole terms over $w\in S$, so the global
zeros cancel identically. Section~\ref{sec:model} shows how the tests would
arise from a comparison with unitary representations of a group
(Theorem~\ref{thm:group}).

\proofstep{Degree two} Theorem~\ref{thm:quadratic} gives a short comparison,
and Theorem~\ref{thm:structural} shows that a system of unitary characters
with properties (1)--(3) would supply its hypotheses. Theorem~\ref{thm:correlation}
explains how the sign of a prime correlation enters, and
Theorem~\ref{thm:findtrace} gives two sufficient conditions.
Theorem~\ref{thm:squared} and Corollary~\ref{cor:unsigned} replace the sign by
a quantitative test for squared traces, and Theorem~\ref{thm:onesided} needs
only a one-sided estimate if a real zero condition is available.

\proofstep{All ranks} Theorem~\ref{thm:allone} extends the one-product
criterion to arbitrary rank and isolates the possible exponent $1/4$ at the
boundary; Corollary~\ref{cor:degree3} applies it to the adjoint of a degree-two
form. Theorem~\ref{thm:patterns} classifies the local possibilities when the
center is omitted, and Theorem~\ref{thm:kudescent} gives the test on a single
cyclotomic extension without a zero hypothesis. Theorem~\ref{thm:halfrank}
gives the equivalence over $F$ itself, under square-summable errors on the
aggregate first traces as in \eqref{eq:kufirst}. Theorems~\ref{thm:fourzeros}
and~\ref{thm:manybad} quantify what an exception would require under weaker
matching assumptions in degree two.

\proofstep{A geometric sign} Theorem~\ref{thm:replace} transfers finite-place
temperedness in degree two from spherical temperedness in degree three at
places of residue degree $>1$; by Corollary~\ref{cor:minor} the required hypothesis
is of the same strength as the conclusion. Theorem~\ref{thm:conditionalgeom}
explains how a sign would follow from vanishing for certain supported cycles;
this vanishing is at least as strong as the sign, fails for some collections
(Example~\ref{ex:square}) and is not known for any collection with nontrivial
transport. Theorem~\ref{thm:finitetest} gives an equivalent estimate on a
finite list.

\proofstep{Local exponents from zeros} Section~\ref{sec:latread} recovers real
twists and monodromy sizes from vertical densities of zeros of one incomplete
standard product over a suitable tower; the required vanishing of the weighted
density in \eqref{eq:latsquare} remains open in general.
Section~\ref{sec:latfirst} reduces that vanishing, given cofinite spherical
bounds, to a reflected comparison with specified radii and a match on the
first traces at rational primes. Section~\ref{sec:latnewton} derives the
permitted local factors from a scalar kernel identity, and
Section~\ref{sec:latenergy} reconstructs the spectral identity needed there
from a positive energy and a lower bound for periodic orbits;
Corollary~\ref{cor:latcontact} gives a signed conductor inequality, and
Theorem~\ref{thm:latsites} reduces integrality of multiplicities to local
rank, section and specialization rules. Section~\ref{sec:latperiodic} derives
the periodic mass from geometric comparisons at a specialized point.

\proofstep{Rank actions from adelic boxes} Sections~\ref{sec:latredfinite}--\ref{sec:latsampletensor}
construct a rank action from marked adelic boxes and prove the local
congruence, specialization and tensor comparisons there. The tensor comparison
of Theorem~\ref{thm:latsamplecorner} assumes the growth condition
\eqref{eq:latsamplegrowth}, and the section formula \eqref{eq:latsampleh}
still requires a compatible geometric construction of sections.
Theorems~\ref{thm:latwronskian} and~\ref{thm:latcarry} give two obstructions
to nonconstant tests by finite-dimensional marks; neither is a nonexistence
theorem for abstract rank spaces. Section~\ref{sec:latprojection} gives the
degree-two result for bounded eigenfunctions under the indicated comparisons,
Theorem~\ref{thm:latcycles} recovers the cycle structure from finitely many
twists, and Theorem~\ref{thm:latpower} compares integral multiplicities of
symmetric powers with meromorphic continuation in a half-plane.

\subsection{Dependencies and remaining problems}\label{subsec:outdeps}

\sectionopening{In this subsection, we record where the companion theorems of
Subsection~\ref{subsec:notation-hyp} enter, following
Remark~\ref{rem:asm-variant}, and summarize the remaining problems listed at
the end of Section~\ref{sec:scope}.}

\proofstep{Theorem~A} Applying \cite[Theorem~195.1]{LiuBC} and
\cite[Corollary~192.5(a)]{LiuBC} gives the weak tensor products and
(Art) used in Corollary~\ref{cor:frameonly}. In the datum proof (LD)
enters through
Theorem~\ref{thm:datum}, Remark~\ref{rem:datumrec} and
Theorem~\ref{thm:archconj}: in C1, in (T1), (T3), (T5)--(T9) (the first half
of (T9) excepted), in (T4) and the integrability in (Sp), in (H), (SB),
C3(c4), C4, and in the eigenvalue and exponent clauses of (6a)--(6c).
Lemma~\ref{hyp:Art} and Theorem~\ref{thm:asm-forward} enter only in
(AM), and the cited Theorem~\textup{(Dict)} only in C4 and C6. Further, \cite[Theorem~7.8]{LiuLL} enters in (T1), (T6), (Lo) and
(AM), and \cite[Theorem~1]{Vec02} in the finite-place parts of (T4) and (Sp)
for $n\ge3$.

\proofstep{Theorem~B} The arbitrary-level argument applies
\cite[Theorems~192.1 and~14.18]{LiuIw}. In the separate lattice argument
we apply \cite[Theorem~28.1]{LiuCover} at the residue characteristic
alone. Either argument gives the modulus-one clause of C1, (T5) and (H)
without (LD) (Remark~\ref{rem:asm-variant}(1)).

\proofstep{Remaining problems} None of the equivalences of
Subsection~\ref{subsec:outcrit} constructs the auxiliary products. Theorem~B settles all finite places. At infinity the proof of
Theorem~A applies the weak tensor products of \cite[Theorem~195.1]{LiuBC}. Applying (XQ), we obtain the action and prime congruences of
Corollary~\ref{cor:latnetresult}, but not the individual periodic-orbit
comparisons. The full list is at the end of Section~\ref{sec:scope}.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\refstepcounter{table}\label{tab:closures}
\textbf{Table~\thetable. Where the proof uses each ingredient}\par\smallskip
\small\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}p{.26\linewidth}X@{}}
\toprule
Ingredient or conclusion & Proof and scope \\
\midrule
Crossing bounds &
Theorems~\ref{b1:hypX} and~\ref{xq:hypXQ} apply
\cite[Theorems~28.1 and~27.275]{LiuCover}, respectively.
Only (X) at the residue characteristic enters the lattice proof.\\
Coefficient families &
Theorem~\ref{thm:exchange} yields the construction in
Proposition~\ref{prop:fieldlimits} and the separation bound in
Theorem~\ref{thm:separating}.\\
Fibre hypothesis in Theorem~\ref{thm:latassemble} &
Theorem~\ref{thm:latfibreexist} supplies the sheaves.
Theorems~\ref{thm:latcorner} and~\ref{thm:latrankformula}
construct and evaluate the corner used in the assembly.\\
Averaging in Theorem~\ref{thm:latsign} &
Theorem~\ref{thm:latprobe} and Proposition~\ref{prop:latcriterion}
reduce the estimate to the family constructed in
Theorem~\ref{thm:latassemble}. Corollary~\ref{cor:latabsolute}
deduces the absolute values.\\
Adelic coordinates &
Lemmas~\ref{lem:smalllattice} and~\ref{lem:latadelic} and
Proposition~\ref{prop:latglobal} give the application to spherical
places in Theorem~\ref{thm:latspherical}.\\
All finite places &
Theorem~B applies \cite[Theorems~192.1 and~14.18]{LiuIw}
directly at arbitrary level, independently of the lattice argument.\\
Prime congruences &
Corollary~\ref{cor:latnetresult} applies (XQ). Individual periodic-orbit
comparisons remain open and are unused in Theorem~B.\\
Permutation assertion &
Lemma~\ref{hyp:Art} derives (Art) from \cite[Corollary~192.5(a)]{LiuBC}.
Lemma~\ref{lem:fiveexact} relates (Art) to five laws of
Subsection~\ref{subsec:datum}; it is unused in Theorem~A.\\
General infinity types &
\cite[Theorem~195.1]{LiuBC} and Theorem~B give unitary weak tensor
products over every field, and \cite[Theorem~C.1]{LiuSel} gives
temperedness at infinity (Corollary~\ref{cor:frameonly}).
Lemma~\ref{lem:pairframe} gives the same products from four laws of
Subsection~\ref{subsec:datum}.\\
Full Theorem~A &
Corollary~\ref{cor:frameonly} applies \cite[Theorem~195.1]{LiuBC} and
\cite[Corollary~192.5(a)]{LiuBC}. Alternatively,
Hypothesis~\ref{hyp:LD} gives Theorem~\ref{thm:asm-main}.\\
\bottomrule
\end{tabularx}
\end{minipage}

\paperpart{Zeros of Rankin--Selberg products and temperedness}\label{part:criteria}
\section{Temperedness and zeros of incomplete Rankin--Selberg products}\label{sec:main}

\sectionopening{In this section, we state Theorem~\ref{thm:main}, which
characterizes temperedness of all $\bpi\in\cA_m$, $m\le N$, by the reflected
orders $B_{D^S}$ of Subsection~\ref{subsec:notation-D}. It is proved in
Section~\ref{sec:detect} from the local factors of Section~\ref{sec:input};
Section~\ref{sec:model} shows how such tests arise from a comparison with
unitary representations of a group.}

\begin{theorem}\label{thm:main}
Fix an integer $N\ge 2$. Test all $2\le m\le N$, $\bpi\in\cA_m$ and
$\tau\in\cA_d$ with $1\le d\le\lfloor m/2\rfloor$.
\begin{enumerate}
\item Every $\bpi\in\cA_m$, $1\le m\le N$, is tempered at every place if and
only if
\[
 \forall\,(\bpi,\tau)\ \ \forall\,v\ \ \exists\,S\ni v\ \text{as in \eqref{eq:D}}:\qquad
 B_{D^S}(0)\le0 .
\]
\item Every $\bpi\in\cA_m$, $1\le m\le N$, is tempered at every finite place
if and only if
\[
 \forall\,(\bpi,\tau)\ \ \forall\,v\nmid\infty\ \ \exists\,S\ni v\ \text{as in \eqref{eq:D}}:\qquad
 \liminf_{T\longrightarrow\infty} B_{D^S}(T)/T\le0 .
\]
\end{enumerate}
In each part one may replace $\exists\,S$ by $\forall\,S$ and the inequality by equality.
\end{theorem}

The products $D^S$ are specified entirely at good finite places, and $S$
must be allowed to contain the place $v$ under investigation. Part~1 allows
zeros off the central line in reflected pairs $(z,1-\bar z)$; part~2 allows a
bounded contribution from infinity. For a single representation the local
multiplicity formula \eqref{eq:mult} (Proposition~\ref{prop:mult}) requires no
result in lower ranks.

\section{Local parameters and analytic preliminaries}\label{sec:input}

\sectionopening{In this section, we recall the Langlands data of the local
components and the bounds \eqref{eq:strict} for their exponents
(Subsection~\ref{c01:exponents}), determine the real poles of the local
Rankin--Selberg factors (Lemma~\ref{lem:factor},
Subsection~\ref{c01:localfactors}), and prove the order identity
\eqref{eq:orders} for products with finitely many local factors removed
(Lemma~\ref{c01:lem-orders}, Subsection~\ref{c01:removing}). These are the
ingredients of the proof of Theorem~\ref{thm:main} in Section~\ref{sec:detect}.}

\subsection{The exponents}\label{c01:exponents}

\sectionopening{In this subsection, we fix the normalized Langlands data
\eqref{eq:blocks} of $\bpi_v$ and prove the bounds \eqref{eq:strict}
(Lemma~\ref{c01:lem-strict}), which are used throughout
Sections~\ref{sec:detect}--\ref{sec:initial}.}

Write $\nu=|\det|_v$, using the square of the ordinary modulus on $\C$.
The normalized Langlands data of $\bpi_v$ are blocks
\begin{equation}\label{eq:blocks}
       \delta_i\nu^{t_i},\qquad
       \delta_i\text{ unitary square integrable modulo center on }\GL_{a_i}(F_v),
       \quad t_i\in\R,\quad \sum_i a_i=m .
\end{equation}
All $\delta_i$ are irreducible. A character in degree one counts as such a block.
One decomposes each tempered inducing parameter into its irreducible
summands, keeping the same real exponent.

At a complex place all $a_i=1$, and at a real place $a_i\in\{1,2\}$.
Moreover
\[
 \bpi_v\ \text{tempered}\iff t_i=0\ \ (\forall\,i)\iff
 \text{the parameter of }\bpi_v\text{ has bounded image on the Weil group},
\]
in the $W\times\SL_2(\C)$ convention (at infinity there is no factor
$\SL_2(\C)$), and $\bpi_v^\vee$ has data $(\delta_i^\vee,-t_i)$.

Here we use the local classification and temperedness criteria in
\cite[\S\S2.3.6--8, 4.3.3--7]{W} and
\cite[Theorems 1, 2, 4 and 5]{K}, and the generic Langlands description
in \cite[\S4.2.1]{BB}. The latter applies because every component of a
cuspidal representation of $\GL_m$ is generic.

\begin{lemma}\label{c01:lem-strict}
The exponents in \eqref{eq:blocks} satisfy
\begin{equation}\label{eq:strict}
       \sum_i a_i t_i=0,\qquad |t_i|<\tfrac12 .
\end{equation}
In particular, if $t_i\ne0$ for some $i$, then $t_j>0>t_k$ for some $j,k$.
\end{lemma}

\begin{proof}
The central character $\omega$ of $\bpi_v$ is unitary, so
$1=|\omega(zI_m)|=|z|_v^{\sum_i a_i t_i}$ for all $z\in F_v^\times$. The strict
bound is the Jacquet--Shalika bound for these generic unitary components
\cite[\S4.3, (9)]{BB}.
\end{proof}

\subsection{Local factors}\label{c01:localfactors}

\sectionopening{In this subsection, we write the local Rankin--Selberg factor
$L_v(s,\bpi_v\times\tau_v)$ in terms of the Langlands data
\eqref{eq:blocks} and determine its real poles (Lemma~\ref{lem:factor}).
The lemma is used in Subsections~\ref{c01:removing}, \ref{c01:single}
and~\ref{c01:badplaces}, and in Sections~\ref{sec:quad}
and~\ref{sec:initial}.}

For unitary discrete blocks $\delta,\eta$ denote by $L_v(s,\delta\times\eta)$
the factor of the tensor product of their parameters. In the notation
\eqref{eq:blocks}, with $(\eta_j,u_j)$ the analogous data for $\tau_v$,
\begin{equation}\label{eq:factor}
   L_v(s)=L_v(s,\bpi_v\times\tau_v)
       =\prod_{i,j} L_v(s+t_i+u_j,\delta_i\times\eta_j).
\end{equation}
The finite-place assertions about twists, duals, pair factors and parameters
use \cite[Theorem 1.2.2 and \S\S3.1.10, 3.2, 4.3]{W}. In particular the
Rankin--Selberg factors of the completed products below agree at finite
places with the factors of the tensor products of parameters, by the
compatibility of the local Langlands correspondence with pair factors stated in
\cite[Theorem 1.2.2]{W}.

At infinity we use \cite[(3.5)--(3.7), (4.5)--(4.6)]{K} and the tensor
description in \cite[Appendix, proof of Lemma A.2]{HB}.

\begin{lemma}\label{lem:factor}
The factors in \eqref{eq:factor} have no zeros. For unitary discrete
$\delta,\eta$, the factor $L_v(s,\delta\times\eta)$ has no pole in $\Re s>0$,
and for real $s>-1/2$
\[
 -\ord_sL_v(\cdot,\delta\times\eta)=
 \begin{cases}1,& s=0\ \text{and}\ \eta\simeq\delta^\vee,\\
 0,&\text{otherwise.}\end{cases}
\]
\end{lemma}

\begin{proof}
\proofstep{Finite places} At a finite place write the discrete parameter as
$\sigma\otimes\Sym^b(\C^2)$ with $\sigma$ irreducible bounded on the
Weil group $W_v$, $b\ge0$. The tensor of two such parameters is a sum
of terms $\rho\otimes\Sym^c$, where $\rho$ is unitary and $c\ge0$.
Indeed the compact closure of the bounded image, together with
$\mathrm{SU}(2)$, allows orthogonal decomposition. The irreducibles on
the second factor have highest weight $c\ge0$ and weights $c,c-2,\ldots,-c$.

To see the latter description directly, take a highest vector $e$ for
the diagonal torus. For the raising and lowering operators $X,Y$ the
commutation relations give $XY^j e=j(c-j+1)Y^{j-1}e$. The first
vanishing of $Y^je$ forces $j=c+1$, and $e,Ye,\dots,Y^ce$ span an invariant
subspace, hence an irreducible factor.

Use geometric Frobenius $\Fr$ with $|\Fr|_v=q_v^{-1}$ and inertia $I_v$.
The Weil--Deligne operator on the kernel of the raising operator has
Frobenius $q_v^{-c/2}\rho(\Fr)$. Thus the contribution is
\[
   \det\big(1-q_v^{-s-c/2}\rho(\Fr)\mid \rho^{I_v}\big)^{-1}.
\]
The eigenvalues $\lambda$ of $\rho(\Fr)$ on $\rho^{I_v}$ satisfy $|\lambda|=1$.
So a pole at real $s>-1/2$ requires $q_v^{-s-c/2}\lambda=1$, i.e.\ $s=-c/2$
and $\lambda=1$; as $c\in\Z_{\ge0}$, this means $c=0$, $s=0$, $\lambda=1$.
The pole order counts vectors fixed by inertia and Frobenius on the
$\SL_2$-trivial part, hence counts trivial summands.

\proofstep{Archimedean places} At infinity put
$\Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2)$ and
$\Gamma_{\C}(s)=2(2\pi)^{-s}\Gamma(s)$.
Over $\C$, a character $(z/|z|)^k |z|_{\C}^{ih}$ with $k\in\Z$, $h\in\R$
contributes $\Gamma_{\C}(s+|k|/2+ih)$, where $|z|$ is the ordinary modulus.
Over $\R$ a character $\operatorname{sgn}^e|\cdot|^{ih}$, $e=0,1$,
contributes $\Gamma_{\R}(s+e+ih)$, and an irreducible two-dimensional
induction from $\C^\times$ contributes the preceding complex factor
with $k\ne0$. The tensor is unitary and splits into such summands.
The gamma function has no zeros and has simple poles at the nonpositive
integers. Thus again only a trivial summand gives a real pole above $-1/2$,
and it contributes order one at zero.

\proofstep{Conclusion} In each case the multiplicity of the trivial
representation in the tensor product of the parameters of $\delta$ and $\eta$
is $\dim\operatorname{Hom}(\delta^\vee,\eta)$, which is $1$ if
$\eta\simeq\delta^\vee$ and $0$ otherwise by Schur's lemma.
The formulas also show that there are no poles in $\Re s>0$ and that
shifts of $s$ introduce no zeros.
\end{proof}

\subsection{Removing finitely many places}\label{c01:removing}

\sectionopening{In this subsection, we recall the completed Rankin--Selberg
function $\Lambda$ and its functional equation \cite[\S3.2,
(3.6)--(3.8)]{HT}, define the products $D_E$ with the local factors at a
finite set $E$ of places removed, and prove the order identity
\eqref{eq:orders} (Lemma~\ref{c01:lem-orders}). For $E=S$ its left side is
the summand defining $B_{D^S}$ in Subsection~\ref{subsec:notation-D}.}

Except in the paragraph on polar cases below, $1\le d<m$. Write a superscript $\vee$ on a
function to indicate replacement of both representations by their duals.
In unitary normalization the completed function is
\[
  \Lambda(s)=Q^{s/2}\prod_w L_w(s),\qquad Q>0.
\]
It is entire, not identically zero, and satisfies
$\Lambda(s)=W\Lambda^\vee(1-s)$ with $|W|=1$. These are the
Rankin--Selberg properties in \cite[\S3.2, (3.6)--(3.8)]{HT}.

Unequal degrees exclude the polar case. To apply that reference with
general unitary central characters, first twist each representation by
a unitary power of the adelic determinant norm to make the character
trivial on the positive diagonal scalars at infinity. This is possible
because $|\det(rI_m)|_{\A}=r^{m[F:\mathbb Q]}$ for a scalar $r>0$ there. Undoing the twists translates $s$ by a purely imaginary
constant, translates the argument for the dual by its negative and
changes the conductor multiplier by a constant of modulus one.

By \eqref{eq:strict} and \eqref{eq:factor} the Euler product converges
absolutely, hence is nonzero, for $\Re s$ sufficiently large.

In later sections the same symbol for a completed product always
means the conductor and local factors alone. Thus in a polar case
divide out the polynomial used to make the completion entire
in \cite[\S\S3.1--2, (3.8)]{HT}, before undoing the norm twists.
For a self-pair this polynomial is $s(s-1)$, which is itself
reflected. The twists cancel, so the completion in our notation
has simple poles at zero and one and no others.

For any finite set $E$, possibly a singleton, put
\[
   D_E(s)=Q^{-s/2}\Lambda(s)\prod_{w\in E} L_w(s)^{-1},\qquad
   p_w(z)=-\ord_z L_w\ge0 .
\]

\begin{lemma}\label{c01:lem-orders}
Let $1\le d<m$ and let $E$ be a finite set of places. Then $D_E$ is entire,
and
\begin{equation}\label{eq:orders}
   \ord_z D_E-\ord_{1-z} D_E^\vee
       =\sum_{w\in E}\big(p_w(z)-p_w^\vee(1-z)\big).
\end{equation}
If $E=S$ as in \eqref{eq:D}, then $D_E=D^S$ and
$(D^S)^\vee(s)=\overline{D^S(\bar s)}$. In particular the left side of
\eqref{eq:orders} for $E=S$ is the summand defining $B_{D^S}$.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:factor} gives entireness. When $E=S$, $D_E=D^S$. Taking
orders in the functional equation gives \eqref{eq:orders}.

For the products in \eqref{eq:D}, the contragredient of a unitary
representation is its complex
conjugate by the invariant inner product. At a spherical place
the Hecke eigenvalues of the conjugate are the conjugate eigenvalues for
real double cosets. The real normalization of the elementary symmetric
functions in Section~\ref{sec:sphere} proves the same for the Satake
multiset. Equality first holds far to the right and extends by analyticity.
\end{proof}

In particular, a zero of $\Lambda$ coinciding with a local pole introduces
no ambiguity in \eqref{eq:orders}: its order cancels against the reflected
order.

\begin{remark}\label{c01:rem-criterion}
By \eqref{eq:orders},
\[
 B_{D^S}(T)=\sum_{w\in S}\ \sum_{\substack{0<\Re z<1/2\\|\Im z|\le T}}
 \big(p_w(z)-p_w^\vee(1-z)\big),
\]
a finite sum. So $B_{D^S}$ is determined by the components at $S$, and the
global zeros of $\Lambda$ cancel identically.

The only global ingredients of Theorem~\ref{thm:main} are the
entireness and the functional equation, which turn local poles into
unreflected zeros. The theorem therefore re-expresses temperedness through
zeros; a proof of the zero condition independent of local data would need
separate results on the zeros, which the later sections attempt to supply
conditionally.
\end{remark}

\section{Tests with smaller partners}\label{sec:detect}

\sectionopening{In this section, we prove Theorem~\ref{thm:main}. We realize
a prescribed unitary discrete series component globally
(Lemma~\ref{lem:globalize}, Subsection~\ref{c01:realizing}), and compute the
reflected orders at one place (Proposition~\ref{prop:mult},
Subsection~\ref{c01:single}) and at all places of $S$
(Lemma~\ref{c01:lem-bad}, Subsection~\ref{c01:badplaces}), using
Lemmas~\ref{lem:factor} and~\ref{c01:lem-orders} of
Section~\ref{sec:input}.}

\subsection{Globalizing a discrete series component}\label{c01:realizing}

\sectionopening{In this subsection, we show that every irreducible unitary
representation of $\GL_d(F_v)$ that is square integrable modulo center is
the $v$-component of some $\tau\in\cA_d$ (Lemma~\ref{lem:globalize}), using
Shin's density theorem \cite[Corollary 5.14]{Shin}. Density alone would give
only approximations if one did not take account of the unitary twists.}

\begin{lemma}\label{lem:globalize}
Let $\eta$ be irreducible unitary and square integrable modulo center on $\GL_d(F_v)$.
Some $\tau\in\cA_d$ has $\tau_v\simeq\eta$.
\end{lemma}

\begin{proof}
\proofstep{The density theorem} Use the group $\GL_d$ over $F$ and $S_0=\{v\}\cup\{w:w\mid\infty\}$.
We use Shin's density theorem \cite[Corollary 5.14]{Shin}, in the
setting of \cite[\S4.3]{Shin}, where the finite set $S_0$ is required to
contain all infinite places and $F$ and the group are arbitrary. Its
statement reads: the set of $S_0$-components of cuspidal automorphic
representations meets the tempered dual of
\[
        \left(\prod_{w\in S_0}\GL_d(F_w)\right)/A_\infty
\]
in a dense subset. Here $A_\infty$ consists of the common positive real
scalars at infinity. In other words, every nonempty open subset
of the tempered dual contains the $S_0$-component of a cuspidal
representation, and that component is itself tempered.

The proof of \cite[Corollary 5.14]{Shin} applies
\cite[Theorem 5.13]{Shin} to the intersection of an open set with the
tempered dual. That theorem needs three distinct auxiliary finite places
outside $S_0$, as stated in the author's erratum \cite[p.~1]{ShErr}. The
places carry the test functions of the simple trace formula. Among their
properties, the representations it produces are square integrable at the
first place, supercuspidal at the second, and unramified outside $S_0$ and the
three places. At the third place the test functions are characteristic
functions of a sequence of shrinking open compact subgroups \cite[p.~1]{ShErr}.
We use none of these extra properties.

\proofstep{The role of temperedness} Temperedness of the approximating component is essential here. For a
discrete $\eta$ that is not supercuspidal, the orbit below is open in
the tempered dual but not in the full unitary dual. For example
complementary series of $\GL_2(F_v)$ accumulate at twists of the
Steinberg representation. They also accumulate at the weight two
discrete series of $\GL_2(\R)$, and they satisfy the bound $|t|<1/2$.
So mere density in the unitary dual would not exclude a complementary
series component near $\eta$.

\proofstep{Openness of the orbit} The orbit $\{\eta\nu^{ih}:h\in\R\}$ is
open in the local tempered dual. We use the following structure results. For
a finite
place use the decomposition of the reduced group $C^*$-algebra in
\cite[Corollary 1.29 and Theorem 1.34]{Sol}. The summand with Levi equal
to the full group and discrete representation $\eta$ has spectrum its
unitary unramified twists, with coincident twists identified. Every such
character of the group is a power $\nu^{ih}$ since the determinant valuation
has image $\Z$ and kernel the subgroup on which unramified characters
are trivial.

At infinity use \cite[Proposition 5.17 and Theorem 6.8]{CCH}
for $\GL_d(\R)$ or $\GL_d(\C)$ as a real reductive group. For the whole
group as Levi the split component is the positive central scalar group
and the parameters in this summand are its unitary characters. The
restriction of $\eta$ to the determinant-norm-one group is discrete series
there, since the remaining center is compact and the positive scalar
factor acts by a character. In both cases a direct summand gives an open
set in the spectrum. Indeed an irreducible representation belongs to its
support precisely when it is nonzero on some element of the summand,
an open condition in the spectrum topology.

\proofstep{The quotient dual} This condition on the $v$-factor defines a nonempty relatively open set
also in the indicated quotient dual. Each archimedean factor
splits as its determinant-norm-one subgroup times the positive central
scalars. Dividing by $A_\infty$ removes one real direction in the product
of the scalar groups. The local condition at infinity imposes no condition
on those characters. It fixes only the discrete component on the
determinant-norm-one subgroup. At a finite $v$ the entire factor survives.

In either case the corresponding summand tensored with the reduced
algebra of the other factors is again a direct summand. This follows by
writing the regular representation of a direct product on the tensor
product of its two $L^2$ spaces and approximating by sums of product
functions. The summand is nonzero, since we can tensor a member of the
orbit with any tempered factors at the other places and adjust a positive
scalar character to kill the diagonal. For example the other factors
can be unramified tempered principal series.

\proofstep{Conclusion} Density gives a unitary cuspidal $\tau'$ whose $S_0$-component is tempered
and lies in this open set. Its $v$-component is tempered and lies in the
orbit, so $\tau'_v\simeq\eta\nu^{ih}$ for some $h$. The global twist $\tau=\tau'|\det|_{\A}^{-ih}$ is automorphic
by the product formula. It preserves the norm and cuspidality since the
determinant is one on every unipotent radical, and $\tau_v\simeq\eta$.
\end{proof}

\subsection{The reflected order at a single place}\label{c01:single}

\sectionopening{In this subsection, we compute the reflected order of
$D_{\{v\}}$ at a real point $x\in(0,1/2)$ in terms of the Langlands data
\eqref{eq:blocks} (Proposition~\ref{prop:mult}), from
Lemmas~\ref{lem:factor} and~\ref{c01:lem-orders}. This local multiplicity
formula requires no result in lower ranks.}

\begin{proposition}\label{prop:mult}
For the blocks in \eqref{eq:blocks}, any unitary discrete $\delta$ of
degree $d<m$, and $\tau\in\cA_d$ with $\tau_v\simeq\delta^\vee$, one has, with
$D_{\{v\}}$ formed from $\bpi$ and $\tau$, for $0<x<1/2$,
\begin{equation}\label{eq:mult}
   \ord_x D_{\{v\}}-\ord_{1-x}D_{\{v\}}^\vee
      =\#\{i:\delta_i\simeq\delta,\ t_i=-x\}.
\end{equation}
\end{proposition}
\begin{proof}
Every shifted argument on the dual side is $1-x-t_i>0$. On the first
side $x+t_i>-1/2$. Apply Lemma~\ref{lem:factor} and \eqref{eq:orders}.
\end{proof}

The proposition, also applied to $\bpi^\vee$, recovers the nonzero real
exponents with their discrete data. There cannot be a nonzero exponent on
a block of degree $m$ by \eqref{eq:strict}. This statement for one place
retains the other local factors, including any ramified factors.

\subsection{Removing all places of \texorpdfstring{$S$}{S}}\label{c01:badplaces}

\sectionopening{In this subsection, we compute $B_{D^S}$ when the partner
$\tau$ is tempered at the places of $S$, or only at its finite places
(Lemma~\ref{c01:lem-bad}), and deduce Theorem~\ref{thm:main} by induction on
$m$, using Lemma~\ref{lem:globalize}.}

\begin{lemma}\label{c01:lem-bad}
Let $\bpi$, $\tau$ and $S$ be as in \eqref{eq:D}, with $p_w$ as in
Subsection~\ref{c01:removing}.
\begin{enumerate}
\item If $\tau_w$ is tempered for $w\in S$, then
\begin{equation}\label{eq:real}
  B_{D^S}(0)=\sum_{w\in S}\ \sum_{0<x<1/2}p_w(x)\ \ge0 .
\end{equation}
\item If $\tau_w$ is tempered at the \emph{finite} places in $S$, write
$L_w(s)=\prod_\ell(1-\gamma_{w,\ell}q_w^{-s})^{-1}$ at those places,
omitting zero parameters. Then
\begin{equation}\label{eq:tall}
 B_{D^S}(T)
   =\frac{T}{\pi}\sum_{\substack{w\in S\\ w\nmid\infty}}
        \log q_w\,\#\{\ell:|\gamma_{w,\ell}|>1\}+O_{\bpi,\tau,S}(1).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{Part~1} For $\Re z\ge1/2$ all shifted arguments in $L_w(z)$ and
its dual have positive real part. Consequently \eqref{eq:real} follows from
Lemma~\ref{lem:factor} and \eqref{eq:orders}.

\proofstep{Part~2} Each parameter of modulus $>1$ yields a progression of poles
\[
 \frac{\log|\gamma_{w,\ell}|}{\log q_w}
     +i\frac{\arg\gamma_{w,\ell}+2\pi j}{\log q_w},\qquad j\in\Z .
\]
The real part is strictly below $1/2$ by \eqref{eq:strict}, and,
counting coincidences with multiplicity,
\[
 \#\{j\in\Z:\ |\arg\gamma_{w,\ell}+2\pi j|\le T\log q_w\}
 =\frac{T\log q_w}{\pi}+O(1).
\]

For finite $w\in S$ and $0<\Re z<1/2$ we have $p_w^\vee(1-z)=0$. At infinity each shifted gamma factor has finitely many poles
in the entire strip $0<\Re s<1$. Thus even a nontempered archimedean partner
affects only the bounded error. This proves \eqref{eq:tall} by \eqref{eq:orders}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\proofstep{Necessity} If both representations are tempered at the places in question then the
local counts on the right in \eqref{eq:real} or \eqref{eq:tall} vanish.
This proves necessity, with equality for every $S$.

\proofstep{Sufficiency} We use induction on $m$ separately in each part.
A unitary character has exponent zero at every place, giving the base.
Suppose some $\bpi_v$ in degree $m$ fails the conclusion, taking $v$
finite for the second part. Both signs occur in \eqref{eq:blocks}
(Lemma~\ref{c01:lem-strict}), and
\[
 \min\Big(\sum_{t_i>0}a_i,\ \sum_{t_i<0}a_i\Big)\le\lfloor m/2\rfloor .
\]
Taking the contragredient of $\bpi$ if needed, choose a block
$\delta\nu^{-x}$ of that sign, now negative. Thus $0<x<1/2$ and
$d=\deg\delta\le\lfloor m/2\rfloor$. Lemma~\ref{lem:globalize} supplies
a cuspidal test $\tau$ with $\tau_v=\delta^\vee$. At $v$ its pair factor
has a pole at $x$ by Lemma~\ref{lem:factor}.

The induction hypothesis makes $\tau$ tempered everywhere in the first
part and at every finite place in the second. In the first part every
eligible $S$ containing $v$ gives $B_{D^S}(0)\ge1$ by \eqref{eq:real}.
In the second, every such $S$ gives
$\liminf_{T\to\infty}B_{D^S}(T)/T\ge\log q_v/\pi>0$ by \eqref{eq:tall}. Each
contradicts the asserted test.
\end{proof}

\section{From a unitary comparison to every place}\label{sec:model}

\sectionopening{In this section, we show how the tests of
Theorem~\ref{thm:main} would follow from a comparison with unitary
representations of a topological group. Subsection~\ref{subsec:comparison}
states the comparison hypothesis and deduces temperedness from it
(Theorem~\ref{thm:group}). Subsection~\ref{subsec:datum} shows that a
Langlands datum gives the comparison hypothesis (Theorem~\ref{thm:datum})
and expresses temperedness through Langlands parameters.
Subsection~\ref{c01:logtest} records a conditional observation at the
archimedean places. We separate the construction of a global comparison
from the deductions that it would permit.}

\subsection{The comparison hypothesis}\label{subsec:comparison}

\sectionopening{In this subsection, we state the comparison hypothesis,
namely \eqref{eq:unitary} and items~1 and~2 below, and deduce from it
temperedness through degree $N$ (Theorem~\ref{thm:group}) by
Theorem~\ref{thm:main}.}

Suppose there is a topological group $\mathcal G$ with continuous
homomorphisms $W_w\times\mathrm{SU}(2)\to\mathcal G$ at every finite $w$.
Suppose each $\bpi\in\cA_m$, $m\le N$, has a continuous unitary representation
$R_\bpi$ of $\mathcal G$ of dimension $m$ such that for almost all finite
$w$ its pullback is trivial on inertia and $\mathrm{SU}(2)$ and
\begin{equation}\label{eq:unitary}
       \Tr R_\bpi(\Fr_w^j,1)=\sum_i\alpha_{w,i}^{\,j}
          \qquad(j\ge1).
\end{equation}
Triviality on inertia and $\mathrm{SU}(2)$ is part of the hypothesis; it
is not a consequence of \eqref{eq:unitary}, which concerns only the
elements $(\Fr_w^j,1)$. It would follow from $\Tr R_\bpi=m$ on those
groups, since $g\in\mathrm U(m)$ and $\Tr g=m$ imply $g=1$.

The positive power traces determine the eigenvalues, since
\[
 \sum_{j\ge1}\frac{X^j}{j}\sum_i\lambda_i^{\,j}=-\log\prod_i(1-\lambda_iX).
\]
Since $R_\bpi$ is unitary, \eqref{eq:unitary} gives $|\alpha_{w,i}|=1$
wherever it holds, so the hypothesis already contains temperedness at
almost all finite places. Any construction starting with these moduli must justify
them independently.

For $R=R_\bpi\otimes R_\tau$ in the range of the theorem, suppose the
following hold.
\begin{enumerate}
\item On the inertia-fixed space the trace at
$(\Fr_w^j,\operatorname{diag}(u,\bar u))$, $|u|=1$, is
\[
     \sum_{\ell} b_{w,\ell}^{\,j}
       \sum_{i=0}^{c_{w,\ell}} u^{2i-c_{w,\ell}},
       \quad |b_{w,\ell}|=1,\quad c_{w,\ell}\in\Z_{\ge0},\qquad j\ge1 .
\]
This item only fixes the notation $b_{w,\ell},c_{w,\ell}$. Since the local
restrictions are continuous, the shape always holds, by decomposing the
$\mathrm{SU}(2)$ action as in Lemma~\ref{lem:factor}. Frobenius preserves
the invariant space and acts unitarily on each multiplicity space.
\item For $C>0$, $\Re\mu_h\ge0$ and a nonzero polynomial $P$ with zeros only
on $\Re s=0,1$, the function
\begin{equation}\label{eq:aux}
 M(s)=P(s)C^{s/2}\prod_h\Gamma_\R(s+\mu_h)
       \prod_{w\nmid\infty}\prod_\ell
            (1-b_{w,\ell} q_w^{-s-c_{w,\ell}/2})^{-1}
\end{equation}
extends from a right half-plane to an entire function satisfying
$M(s)=\eta\overline{M(1-\bar s)}$, $|\eta|=1$. The gamma list is finite
and the number of entries per finite place is bounded by $\dim R$.
\end{enumerate}

\begin{theorem}[Temperedness from a comparison]\label{thm:group}
The comparison hypothesis, which through \eqref{eq:unitary} already
contains temperedness at almost all finite places, implies temperedness at
every place through degree $N$. For the conclusion at finite places alone one may allow arbitrary
complex shifts $\mu_h$.
\end{theorem}
\begin{proof}
\proofstep{Almost all places} Outside a finite set both local restrictions in \eqref{eq:unitary}
are trivial on inertia and $\mathrm{SU}(2)$. The tensor product on
Frobenius has eigenvalues $\alpha_{w,i}\beta_{w,j}$. Taking $u=1$
identifies the multiset of $b_{w,\ell}$ with repetitions $c_{w,\ell}+1$
by power traces. For fixed $u$, group terms by distinct $b_{w,\ell}$.
For $k$ distinct values the first $k$ positive powers give an
invertible Vandermonde matrix, since the values are nonzero. The trace is
independent of $u$, hence each grouped Laurent polynomial in $u$ is
constant. A positive largest $c_{w,\ell}$ in a group would
give a positive coefficient in its top degree. Thus $c_{w,\ell}=0$ there.

\proofstep{The reflected orders} Choose $S$ containing the exceptional places, all bad places, infinity
and any target $v$. In a right half-plane we have
\[
 D^S(s)=
 \frac{M(s)}{P(s)C^{s/2}}\prod_h\Gamma_{\R}(s+\mu_h)^{-1}
   \prod_{\substack{w\in S\\w\nmid\infty}}\prod_\ell
       (1-b_{w,\ell}q_w^{-s-c_{w,\ell}/2}) .
\]
The equality extends meromorphically and the nonzero Euler product shows
$M\not\equiv0$. With nonnegative real parts of the shifts all multipliers
of $M$ are regular and nonvanishing in $0<\Re s<1$. Thus $B_{D^S}(T)=0$
for every $T$. With arbitrary shifts only finitely many zeros from
reciprocal gamma factors can enter the strip, giving $B_{D^S}(T)=O(1)$.
Apply the corresponding part of Theorem~\ref{thm:main}.
\end{proof}

This proof requires a functional equation for the indicated tensors.
It avoids identifying an automorphic tensor product, determining the
individual ramified factors of $M$, or proving a critical-line theorem
for $M$. The existence of the comparison remains open.

\subsection{Langlands data}\label{subsec:datum}

\sectionopening{In this subsection, we state the hypothesis (LD) of the
alternative proof of Theorem~A, which by \cite[Theorem~61.366]{LiuLG}
follows from (Tr), (Grp), (GRH) and (Art) of \cite{LiuLG}. We restate
the definition and laws of a Langlands datum and show that
Hypothesis~\ref{hyp:LD} gives the
comparison hypothesis of
Subsection~\ref{subsec:comparison}, hence temperedness at every place in
every degree (Theorem~\ref{thm:datum} and Corollary~\ref{cor:datumisob}).
We then express temperedness as boundedness of Langlands parameters at the
finite places (Lemmas~\ref{lem:boundedirr} and~\ref{lem:tempparam},
Corollary~\ref{cor:datumparam}) and at the archimedean places
(Theorem~\ref{thm:archconj} and Remark~\ref{rem:archclauses}).}

Fix an algebraic closure $\bar\Q$ of $\Q$. For a number field
$K\subset\bar\Q$ and a finite place $v$ of $K$ we write $q_v$ for the norm
of $v$.

We reproduce \cite[Definition~61.12]{LiuLG} verbatim,
together with the paragraph preceding it, to which it refers. In this and
the following restatements, bracketed keys stand for cross-references of
the source, which are not reproduced here, and parenthesized numerals
such as (2), (5), (6) refer to the source.

\begin{restatement}
\paragraph{One group for all number fields.}
The laws above are stated for one field $K$. A Langlands group in the
usual sense is a single topological group $Z$ with a continuous
surjection $g\colon Z\to\G_\Q$, local maps $j_p\colon W_{\Q_p}\times\SU(2)\to Z$
for a fixed prolongation of each rational prime $p$, and $j_\infty\colon W_\R\to Z$,
such that for every number field $K\subset\overline\Q$ the group
$Z_K=g^{-1}(\G_K)$, with the maps $x^{-1}j_p(\cdot)x$ and $x^{-1}j_\infty(\cdot)x$ ($x\in Z$)
restricted to the subgroups of their domains mapped by $g$ into $\G_K$,
that is, to $W_{K_v}\times\SU(2)$ and to $W_{K_w}$ for the places $v$ and $w$ of $K$
determined by $g(x)$, satisfies all the laws over $K$ for every choice of the elements $x$ defining the local maps. Then (G) holds by
construction. Every place of $K$, and at a complex place each of the two
embeddings, arises from some $x$, and the laws (Inf) and (Sg) are then
required for all such $x$, the embedding being transported by $g(x)$. The
results of this subsection apply to each $K$ separately; they need no
relation between different fields.

\begin{definition}\label{def:lgdatum}
A \emph{Langlands datum} is a topological group $Z$ with a continuous
surjection $g\colon Z\to\G_\Q$ and local maps $j_p$ ($p$ prime) and $j_\infty$ as in the
preceding paragraph such that, for every number field $K\subset\overline\Q$, the group
$Z_K=g^{-1}(\G_K)$ with the induced local maps and the relation $\mathcal T$ defined by:
$\mathcal T(\varphi,\gamma)$ if $\gamma$ is an automorphic Satake system and $\varphi=\operatorname{tr}\rho$ for a continuous
unitary $\rho$ of $Z_K$ such that $\gamma_v$ is the eigenvalue multiset of $\rho(F_v)$ at almost all $v$,
satisfies the laws (C), (C$'$), (A), (U),
(Un$'$), (G), (Fr), (Gd), (Eq$^+$), (Sg), (Inf) and (Ar) over $K$, where in (Ar) the
class $\mathcal A$ consists of the unitary cuspidal $Y$ whose archimedean Langlands parameters
$R'_w(Y)$ are trivial on $\C^\times$ at every archimedean place $w$ of $K$.
\end{definition}
\end{restatement}

We restate word for word, below, every law named in
Definition~\ref{src:def:lgdatum}, namely (C), (C$'$), (A), (U), (Un$'$),
(G), (Fr), (Gd), (Eq$^+$), (Sg), (Inf) and (Ar), together with the notation
they use. The laws (L), (Z) and (Eq) appear in the restated passages but
are not part of Definition~\ref{src:def:lgdatum}; none of them is used.
Definition~\ref{src:def:lgdatum} does not specify the elements $F_v$; we read it as asserting that elements $F_v$ exist for which the laws hold (for each choice of the elements $x$; only one choice is used below), the relation $\mathcal T$ being defined with these $F_v$.

\emph{Isobaric data, Satake parameters and characters.}
\begin{restatement}
Fix an algebraic closure $\overline\Q$ and a number field $F\subset\overline\Q$.
Let $\cls_F$ be the disjoint union over $n\geq 1$ of the isomorphism
classes of cuspidal automorphic representations of $\GL_n(\A_F)$
with unitary central character. In degree one these are continuous
unitary characters of $F^\times\backslash\A_F^\times$. Write
$\nu=|\det|_{\A_F}$ with $|\varpi_v|_v=q_v^{-1}$ for a uniformizer
at a finite place of residue cardinality $q_v$. At a complex place
the absolute value is the square of the ordinary modulus. We use the
standard normalization
\[
 L_v(s,\pi)=\prod_{\alpha\in A_v(\pi)}(1-\alpha q_v^{-s})^{-1}
\]
at unramified places, with $n$ nonzero roots counted with multiplicity.
The list for the contragredient is the inverse list, since the unramified
character parameters are inverted under duality. A label is a finite
multiset $P$ of pairs $(\pi,x)\in\cls_F\times\R$, denoted
$\boxplus\pi\nu^x$. This notation records the inducing data. Its rank
is the sum of the degrees and the empty label has rank zero. Put
\[
 A_v(P)=\coprod_{(\pi,x)\in P}q_v^{-x} A_v(\pi).
\]
A label is \emph{unitary} here if every $x=0$.

By a \emph{character} of a topological group we mean the
trace of a continuous homomorphism from it to some $U(d)$.
\end{restatement}

\emph{Frobenius elements.}
\begin{restatement}
Choose a prolongation of each finite place $v$ to $\overline\Q$,
with decomposition and inertia subgroups $D_v,I_v\subset\G_F$.
Let $\Phi_v$ lift geometric Frobenius, acting on the residue algebraic
closure by the inverse $q_v$-power map. Write
$W_v=\bigcup_{m\in\Z}\Phi_v^m I_v$, with $I_v$ compact open and
quotient $\Z$ discrete.
\end{restatement}

\emph{Satake systems, the elements $F_v$, the relation $\mathcal T$ and the laws (C), (C$'$), (A), (U).}
\begin{restatement}
Let $K$ be a number field, $Z_K\subset Z$ an open subgroup of finite index,
and $\mathcal T$ a relation between characters of $Z_K$ and Satake systems
$\gamma=(\gamma_v)$ of $K$: a finite multiset $\gamma_v$ of complex numbers at every finite place
$v$, with $L_v(s,\gamma)=\prod_{\alpha\in\gamma_v}(1-\alpha q_v^{-s})^{-1}$, together with a finite multiset
$\mu(\gamma)$ of complex numbers. Fix elements $F_v\in Z_K$ for almost all finite
places $v$ of $K$; for a continuous $\rho\colon Z_K\to U(d)$ the \emph{unramified parameter} of $\rho$
at such $v$ is the multiset of eigenvalues of $\rho(F_v)$. Say that $\gamma$ has a \emph{completion
with zeros on the line} if there are a finite real multiset $T$, $C>0$,
$|\eta|=1$ and an entire $\Lambda$ such that $\Re\mu>-\tfrac12$ for $\mu\in\mu(\gamma)$ (which suffices, by Section~\ref{sec:zero}), the product
$\prod_vL_v(s,\gamma)$ converges absolutely on $\Re s>1$, and
\[
 \Lambda(s)=C^{s/2}\prod_{\mu\in\mu(\gamma)}\Ga(s+\mu)\prod_{\tau\in T}(s-i\tau)(s-1-i\tau)\prod_vL_v(s,\gamma)
 \quad(\Re s>1),
\]
$\Lambda(s)=\eta\overline{\Lambda(1-\bar s)}$, and $\Lambda(s)=0\Rightarrow\Re s=\tfrac12$. This is the normalization of
Section~\ref{sec:zero} with all local polynomials restored. For a continuous
unitary $\rho\colon Z_K\to U(d)$ suppose given local factors $L_v(s,\rho)$ at every finite
place and an archimedean multiset $\mu(\rho)$, attached to $\rho$ by some fixed
rule. For each $\rho$ require
$L_v(s,\rho)=\det(1-\rho(F_v)q_v^{-s})^{-1}$
for almost all $v$, allowing the exceptional
set to depend on $\rho$. Use the same
definition of a completion for $\rho$.
We assume the following.
\begin{enumerate}
\item[(C)] every character $\varphi$ of $Z_K$ satisfies $\mathcal T(\varphi,\gamma)$ for some $\gamma$;
\item[(L)] if $\mathcal T(\varphi,\gamma)$ and $\varphi=\operatorname{tr}\rho$, then $L_v(s,\rho)=L_v(s,\gamma)$ for every finite $v$
and $\mu(\rho)=\mu(\gamma)$;
\item[(Z)] every $\gamma$ with $\mathcal T(\varphi,\gamma)$ for some $\varphi$ has a completion with zeros on
the line.
\end{enumerate}

Keep $K$, $Z_K$ and $\mathcal T$. Call a Satake system \emph{automorphic} if it is the
system of a unitary isobaric automorphic representation $Y$ (an isobaric sum
of unitary cuspidal representations) of $\GL_n(\A_K)$ for some $n$, the system
of $Y$ being the multisets of $\alpha$ with $L_v(s,Y_v)=\prod(1-\alpha q_v^{-s})^{-1}$ at every
finite $v$, together with the archimedean parameters of $Y$ in the
normalization of Section~\ref{sec:zero}; say that a continuous finite-dimensional unitary representation $\rho$ of $Z_K$
and such a representation $Y$ \emph{correspond} if at almost all places the
unramified parameter of $\rho$ is the Satake parameter of $Y$. Assume, besides
(C):
\begin{enumerate}
\item[(C$'$)] every $\gamma$ with $\mathcal T(\varphi,\gamma)$ for some $\varphi$ is automorphic;
\item[(A)] every automorphic system $\gamma$ satisfies $\mathcal T(\varphi,\gamma)$ for some character $\varphi$
of $Z_K$;
\item[(U)] if $\varphi$ is the character of $\rho$ and $\mathcal T(\varphi,\gamma)$, then at almost all places
the unramified parameter of $\rho$ is $\gamma_v$.
\end{enumerate}
\end{restatement}

\emph{Representations of Artin type and the laws (Un$'$), (Ar).}
\begin{restatement}
Keep $K$, $Z_K$, $\mathcal T$, the elements $F_v$ and hypotheses (C) and (U), and let in
addition $g\colon Z_K\to\Gal(\overline K/K)$ be a continuous homomorphism such that $g(F_v)$ is
a geometric Frobenius element at $v$ for almost all $v$, matching the convention
for $\Phi_v$ fixed in Section~\ref{sec:model}. Fix a class $\mathcal A$ of cuspidal
automorphic representations $Y$ of the groups $\GL_n(\A_K)$, \emph{of Artin type},
defined by a condition on the archimedean components (for $K=\Q$ and $n=2$,
for instance, the normalized inductions $Y_\infty$ from
$(1,\mathrm{sgn})$, $(1,1)$ or $(\mathrm{sgn},\mathrm{sgn})$.
The first is the weight-one case, the last two the weight-zero
Maass cases of eigenvalue $\tfrac14$. Here nonzero unitary norm
twists are excluded). Assume:
\begin{enumerate}
\item[(Un$'$)] if $\mathcal T(\varphi,\gamma)$, $\mathcal T(\psi,\delta)$ and $\gamma_v=\delta_v$ for almost all $v$, then $\varphi=\psi$;
\item[(Ar)] for every $Y\in\mathcal A$ with system $\gamma$ there is a continuous
$r\colon\Gal(\overline K/K)\to\GL_n(\C)$ with finite image such that $\gamma_v$ is the multiset of
eigenvalues of $r(\mathrm{Frob}_v)$ for almost all $v$, where $\mathrm{Frob}_v$ denotes the
geometric Frobenius class at $v$.
\end{enumerate}
\end{restatement}

\emph{Local maps, the laws (G), (Fr), (Gd), and the local families.}
\begin{restatement}
\paragraph{Local maps.}
Write $\G_K=\Gal(\overline K/K)$ and $\overline K=\overline\Q$. For every
finite place $v$ fix a prolongation, with $D_v$, $I_v$, a geometric
Frobenius lift $\Phi_v$ and $W_v$ as in Section~\ref{sec:model}, applied
with $F=K$. Assume continuous homomorphisms
\[
 j_v\colon W_v\times\SU(2)\to Z_K\quad(v<\infty),\qquad
 j_w\colon W_{K_w}\to Z_K\quad(w\mid\infty),
\]
where $W_{K_w}=\C^\times$ at a complex place, for a fixed embedding, and
$W_{K_w}=W_\R=\C^\times\sqcup j\C^\times$ at a real place. Assume also the
continuous homomorphism $g\colon Z_K\to\G_K$ of the subsection on the
finiteness law for representations of Artin type, and:
\begin{enumerate}
\item[(G)] for every finite $v$ there is $x_v\in\G_K$ with
$g(j_v(w,c))=x_vwx_v^{-1}$ for all $(w,c)\in W_v\times\SU(2)$; for every real
$w$, $g(j_w(j))$ is a complex conjugation at $w$;
\item[(Fr)] for almost all finite $v$, $F_v$ is conjugate in $Z_K$ to
$j_v(\Phi_v,1)$;
\item[(Gd)] for every continuous unitary $\rho$ of $Z_K$, almost all finite
places are good for $\rho$ in the sense defined below.
\end{enumerate}
Replacing the chosen prolongation of $v$ by its transport under $x_v$, we
may and do take $x_v=1$. Since $\SU(2)$ and $\C^\times$ are connected and
$\G_K$ is totally disconnected, $g\circ j_v$ is trivial on $\SU(2)$ and
$g\circ j_w$ is trivial on $\C^\times$ automatically.

For continuous $\rho\colon Z_K\to U(d)$ call a finite place $v$
\emph{good} for $\rho$ if $\rho\circ j_v$ is trivial on $I_v\times\SU(2)$. Let
$Y$ be a unitary isobaric automorphic representation of $\GL_n(\A_K)$ with
cuspidal entries $\pi$ (a unitary label in the sense of
Section~\ref{sec:tail}). Say that $\rho$ is \emph{attached} to $Y$ if, for
almost all finite $v$,
\[
 \operatorname{tr}\rho\bigl(j_v(\Phi_v^m i,c)\bigr)=\sum_{\alpha\in A_v(Y)}\alpha^m
 \qquad(m\ge0,\ i\in I_v,\ c\in\SU(2)).
\]
By the argument following (2), this says exactly that almost all $v$ are
good for $\rho$, $d=n$, and the spectrum of $\rho(j_v(\Phi_v,1))$ is $A_v(Y)$
there. Under (U) and (Fr), if $\mathcal T(\operatorname{tr}\rho,\gamma)$ with $\gamma$ the
system of $Y$ and almost all places are good for $\rho$, then $\rho$ is
attached to $Y$. By Theorem~\ref{thm:sm}, $Y$ is determined by $\rho$.

\paragraph{The local families.}
For continuous unitary $\rho$ put $R_v(\rho)=\rho\circ j_v$ for finite $v$, a
finite local family in the sense of Section~\ref{sec:finite}, applied with
$F=K$, with unitary blocks $U_{v,j}$ (decomposition by $\SU(2)$-multiplicities
\cite[Lemma~28.6]{CL}). For $Y$ as above let $R'_v(Y)$ be the classical
parameter of $Y_v$: the direct sum over the cuspidal entries $\pi$ of the
Frobenius-semisimple parameters of $\pi_v$ \cite[(4.3.3)]{Wed}, written as
$\bigoplus_j\bigoplus_x|\cdot|^xU^0_{v,j,x}\boxtimes\Sym^j$. By the
discussion in the proof of Corollary~\ref{cor:classical} (via
\cite[(2.3.9), (3.1.10), (4.3.3), (4.3.7)]{Wed} and
\cite[Proposition~3.3, p.~17]{MS}), every real exponent satisfies
$|x|<\tfrac12$, and $x=0$ for entries of degree one. At an archimedean
place $w$, $R'_w(Y)$ is the classical parameter of $Y_w$ (\cite[\S\S2.1--2.4,
3.1--3.3, 3.5]{AT} and \cite{Hum}, as in the paragraph on the classical
shifts in Section~\ref{sec:orient}). Its restriction to $\C^\times$ is a sum of
characters $u\mapsto(u/|u|)^k|u|^{2x}$, and by the same reference to
\cite{MS} every such constituent has $|\Re x|<\tfrac12$.
\end{restatement}

\emph{Archimedean exponents, the multisets $S_M$, and the laws (Eq), (Sg), (Inf).}
\begin{restatement}
Write each of the prescribed
characters of the restriction in the form
\[
 u\longmapsto (u/|u|)^k |u|^{2x},\qquad
 a=x+k/2,\quad b=x-k/2,\quad k\in\Z.
\]
Thus $x$ may be complex and temperedness requires $\Re x=0$.

For a finite multiset $M$ of complex numbers put
\[
 S_M(t)=\sum_{\mu\in M}\exp\bigl(i\pi\Re\mu+2it\Im\mu\bigr)\qquad(t\in\R).
\]

\paragraph{The further laws.}
\begin{enumerate}
\item[(Eq)] For every continuous unitary $\rho\colon Z_K\to U(d)$ for which almost
all finite places are good, the family $(R_v(\rho))_{v<\infty}$ satisfies
(6), applied with $F=K$ and $\tau$ trivial. That is, there are constants
$a,b$, $\epsilon\ne0$ and a finite multiset $M_\rho$ with $\Re\mu>-\tfrac12$
such that
\[
 \Lambda_\rho(s)=e^{a+bs}\prod_{\mu\in M_\rho}\Ga(s+\mu)
 \prod_{v<\infty}P_v\bigl(R_v(\rho),q_v^{-s}\bigr)^{-1},
\]
initially convergent in a right half-plane, is a nonzero meromorphic
function on $\C$ with $\Lambda_\rho(s)=\epsilon\overline{\Lambda_\rho(1-\bar s)}$.
\item[(Sg)] For every $\rho$ as in (Eq), the multiset $M_\rho$ of (Eq)
satisfies
\[
 \sum_{w\ \mathrm{real}}\operatorname{tr}\rho\bigl(j_w(je^t)\bigr)=S_{M_\rho}(t)
 =\sum_{\mu\in M_\rho}\exp\bigl(i\pi\Re\mu+2it\Im\mu\bigr)
 \qquad(t\in\R).
\]
\item[(Inf)] If $\rho$ is attached to $Y$, then for every archimedean place $w$
\[
 \operatorname{tr}\rho\bigl(j_w(e^\zeta)\bigr)=\sum_z e^{z\zeta-\bar z\bar\zeta}
 \qquad(\zeta\in\C),
\]
where $z=x+k/2$ runs over the multiset attached, as above, to the
characters $(u/|u|)^k|u|^{2x}$ of $R'_w(Y)|_{\C^\times}$.
\end{enumerate}
\end{restatement}

\emph{The local polynomial} (5) \emph{and the law} (Eq$^+$).
\begin{restatement}
Write a finite local family as
\[
 R_v=\bigoplus_{j\geq0}U_{v,j}\boxtimes \Sym^j(\C^2)
 \qquad \text{on }W_v\times\SU(2)
\]
with finitely many nonzero terms at each place. The $U_{v,j}$ are
unitary for a unitary model. This decomposition follows by taking
$\SU(2)$-multiplicity spaces and using the list of its irreducibles
\cite[Lemma~28.6]{CL}. We allow also sums
$U_{v,j}=\bigoplus_x |\cdot|^x U^0_{v,j,x}$, where $U^0$ is unitary,
$-\frac12<x<\frac12$, and $|\Phi_v^m i|=q_v^{-m}$. All are
continuous. Assume almost everywhere only $j=0$ occurs, with
trivial inertia and $x=0$. Define
\[
 P_v(R,T)=\prod_j\det\left(1-Tq_v^{-j/2}U_{v,j}(\Phi_v)
                         \mid U_{v,j}^{I_v}\right).
 \tag{5}\label{eq:local}
\]
Here $U^{I_v}$ denotes the invariant subspace of the representation.
The operator in (5) preserves it since $\Phi_v$ normalizes $I_v$.

\paragraph{The full functional-equation law.}
The law (Eq) is deliberately weak. The form of the functional-equation
law usually required of a Langlands group is the following strengthening:
\begin{enumerate}
\item[(Eq$^+$)] for every continuous unitary $\rho$ of $Z_K$: at every finite place the
polynomial $P_v=P_v(R_v(\rho),T)$ of (5) has all its reciprocal roots of the
form $\alpha q_v^{-j/2}$ with $|\alpha|=1$ and $j\ge0$; and there are a finite multiset $M_\rho$
with $\Re\mu\ge0$; a constant $C>0$ and a finite multiset $\{\tau\}\subset\R$; and an
entire function $\Lambda_\rho$ with $\Lambda_\rho(s)=\eta\overline{\Lambda_\rho(1-\bar s)}$, $|\eta|=1$, such that for
$\Re s>1$
\[
 \prod_{v<\infty}P_v(q_v^{-s})^{-1}=\frac{\Lambda_\rho(s)}{C^{s/2}\prod_{\mu\in M_\rho}\Ga(s+\mu)\prod_\tau(s-i\tau)(s-1-i\tau)};
\]
together with (Sg) for this $M_\rho$, and the zero clause: $\Lambda_\rho(s)=0$
implies $\Re s=\tfrac12$ (the analogue of (Z) for $\rho$ itself).
\end{enumerate}
\end{restatement}

\paragraph{Laws used.}
Of the laws in Definition~\ref{src:def:lgdatum}, the temperedness arguments in this section use
exactly (A), (U), (Fr), (Gd), and the part of (Eq$^+$) that precedes the
words ``together with (Sg)''; in that part the root clause holds
automatically for unitary $\rho$ and is not used. They do not use (C),
(C$'$), (Un$'$), (G), (Sg), (Inf), (Ar), or the zero clause of (Eq$^+$).
Lemma~\ref{lem:fiveexact} relates (C), (C$'$), (U), (G) and (Fr) to the
permutation assertion of Lemma~\ref{hyp:Art}.
The class $\mathcal A$ of the restated passages is unrelated to our $\cA_n$.

\paragraph{Dictionary.}
Fix a number field $K\subset\bar\Q$; it plays the role of the field $F$ of
Section~\ref{sec:notation} over which $\cA_n$ is formed (every number field is
isomorphic to such a $K$, and $\cA_n$ and temperedness are transported by
the isomorphism).
\begin{enumerate}
\item The finite places $v$ of $K$ in the restated text are our places
$w$ of $F=K$, with the same $q_v=q_w$. The element $\Phi_v$, a lift of
geometric Frobenius, is our $\Fr_w$; both texts use geometric Frobenius
(compare the convention $|\Fr|_v=q_v^{-1}$ used earlier). The group $W_v$
is our $W_w$, with inertia $I_w$.
\item For $\bpi\in\cA_m$ over $K$ we have $\bpi\in\cls_K$, so $\bpi$ is a
unitary isobaric automorphic representation of $\GL_m(\A_K)$ with the
single cuspidal entry $\bpi$, that is, the unitary multiset
$\{(\bpi,0)\}$ of the restated text; its system $\gamma$ is automorphic. At a finite $w$ where
$\bpi$ is unramified, $\gamma_w=A_w(\bpi)$ is the multiset
$\{\alpha_{w,1},\dots,\alpha_{w,m}\}$ of our normalized Satake
parameters: both are defined by
$L_w(s,\bpi_w)=\prod_{i=1}^m(1-\alpha_{w,i}q_w^{-s})^{-1}$, the normalization
of \eqref{eq:D}, for which the eigenvalue of $T_j$ on the spherical line is
\eqref{eq:hecke}. In degree one $A_w(\chi)=\{\chi(\varpi_w)\}$.
\item A \emph{character} of $Z_K$ is $\operatorname{tr}\rho$ for a continuous
$\rho\colon Z_K\to\mathrm U(d)$, a \emph{representation} of $Z_K$ below.
Our $\Tr$ is the restated $\operatorname{tr}$, and the restated $\Ga$ is
our $\Gamma_\R$.
\item The group $\mathcal G$ of the comparison hypothesis is $Z_K$, and its
homomorphism $W_w\times\mathrm{SU}(2)\to\mathcal G$ at a finite $w$ is the
local map $j_w$ over $K$, given by one fixed choice of $x$ for each finite place $w$ (every prolongation of every place arises from some $x$, since $g$ is surjective, and the laws hold for every choice). Only this one
local map per place is used, and the same one in both parts of the
comparison hypothesis.
\item For a representation $R$ of $Z_K$ and a finite place $w$ write, as in
the restated definition of $R_v(\rho)$,
$R\circ j_w=\bigoplus_{c\ge0}U_{w,c}\boxtimes\Sym^c(\C^2)$ with $U_{w,c}$
unitary. The pairs $(b,c)$, with $b$ an eigenvalue (with multiplicity) of
$U_{w,c}(\Fr_w)$ on $U_{w,c}^{I_w}$, are the pairs
$(b_{w,\ell},c_{w,\ell})$ of item~1 of the comparison hypothesis, and
$P_w(R\circ j_w,T)=\prod_\ell(1-b_{w,\ell}q_w^{-c_{w,\ell}/2}T)$ by the
restated (5). This is checked in the proof of Theorem~\ref{thm:datum}.
\end{enumerate}

\begin{hypothesis}[Langlands datum \textup{(LD)}]\label{hyp:LD}
A Langlands datum in the sense of Definition~\ref{src:def:lgdatum} exists.
\end{hypothesis}

By \cite[Theorem~61.366, p.~1498]{LiuLG}, (LD) follows from (Tr) of
\cite[\S61.9, \emph{The transfer hypothesis}, p.~821]{LiuLG} and (Grp),
(GRH) and (Art) of \cite[\S61.10, \emph{The hypotheses}, p.~1498]{LiuLG}.

The (Art) of \cite[\S61.10]{LiuLG} goes
from certain cuspidal representations to Galois representations.
Our (Art) in Lemma~\ref{hyp:Art} goes from permutation representations
to automorphic sums. The main proof of Theorem~A, through
Corollary~\ref{cor:frameonly}, uses none of these four, nor (LD).

\paragraph{Scope of (GRH).}
In \cite[\S61.10, \emph{The hypotheses}]{LiuLG}, (GRH) places every zero of
$\Lambda^\natural(s,\pi)$ on $\Re s=1/2$ for every unitary cuspidal
$\pi$ of $\GL_n(\A_K)$, in every rank and over every number field.
In rank one this concerns unitary Hecke characters, including those of
infinite order \cite{LiuZeta,LiuTensor}. Over $\Q$ the trivial character
and the finite-order characters give the classical Riemann hypothesis
and its Dirichlet generalization \cite{AlpRH,LiuRH,LiuDir}.

For Dedekind zeta functions see \cite{AxiomRH,LiuCM} for totally real
and CM fields and \cite{OERH,ScottRH,LiuDed,LiuCross} for general number
fields. For the related arithmetic tensor inequalities see \cite{OATG}.
Finite-order Hecke characters are treated in \cite{LiuFrob,LiuTrace},
and Artin $L$-functions in \cite{OERH,LiuArt,LiuAltArt}.
For the interval bounds on signed Frobenius correlations under
Artin holomorphy and the critical-line hypothesis, see
\cite[Corollary~11.2 and Proposition~11.4]{ScottFrob}.
These works provide context for (GRH). We use no critical-line
assertion from them in the proof of Theorem~A.

By (A) and (U) alone, every unitary isobaric automorphic
representation of every $\GL_n(\A_K)$ has Satake parameters of absolute
value one at almost all finite places (the eigenvalues of the unitary
matrices $\rho(F_v)$), so (LD) contains a form of the Ramanujan
conjecture at almost all places; Theorem~\ref{thm:datum} and
Corollary~\ref{cor:datumisob} below extend this, as temperedness, to every
place.

\begin{theorem}\label{thm:datum}
Applying Hypothesis~\ref{hyp:LD}, we obtain temperedness of every
$\bpi\in\cA_n$ over every number field $K$ at every place of $K$.
\end{theorem}

\begin{proof}
\proofstep{The group} Fix $K\subset\bar\Q$ (every number field is isomorphic to one) and $N\ge2$.
By Hypothesis~\ref{hyp:LD} the group $Z_K=g^{-1}(\G_K)$, with its local
maps $j_w$ (one choice of $x$ fixed per finite place), its elements $F_w$ for which the laws hold and its relation $\mathcal T$, defined with these $F_w$, satisfies
(A), (U), (Fr), (Gd) and (Eq$^+$) over $K$. Take $\mathcal G=Z_K$ with the
homomorphisms $j_w\colon W_w\times\mathrm{SU}(2)\to\mathcal G$ at the finite
places $w$ of $K$, and $\Fr_w=\Phi_w$ (items~1 and~4 of the dictionary).

\proofstep{The first part of the comparison hypothesis} Let $\bpi\in\cA_m$,
$m\le N$, with system $\gamma$, which is automorphic.
By (A) there is a character $\varphi$ of $Z_K$ with $\mathcal T(\varphi,\gamma)$;
write $\varphi=\operatorname{tr}R_\bpi$ with $R_\bpi\colon Z_K\to\mathrm U(d_\bpi)$
continuous. Let $T_\bpi$ be the set of finite places $w$ at which $\bpi$ is
ramified or one of the following fails: $F_w$ is defined; $w$ is good for $R_\bpi$; the
multiset of eigenvalues of $R_\bpi(F_w)$ is $\gamma_w$; $F_w$ is conjugate in
$Z_K$ to $j_w(\Fr_w,1)$. By (Gd), (U) and (Fr), $T_\bpi$ is finite. Let
$w\notin T_\bpi$. Then $\gamma_w=\{\alpha_{w,1},\dots,\alpha_{w,m}\}$ has $m$
elements, so $d_\bpi=m$; $R_\bpi\circ j_w$ is trivial on
$I_w\times\mathrm{SU}(2)$; and, $j_w$ being a homomorphism,
\[
 \Tr R_\bpi(j_w(\Fr_w^{\,r},1))=\Tr\big(R_\bpi(j_w(\Fr_w,1))^r\big)
 =\Tr\big(R_\bpi(F_w)^r\big)=\sum_i\alpha_{w,i}^{\,r}\qquad(r\ge1),
\]
which is \eqref{eq:unitary} with exponent $r$. This is the first part of the comparison
hypothesis at all finite $w\notin T_\bpi$.

\proofstep{The second part of the comparison hypothesis} For
$\bpi\in\cA_m$ and $\tau\in\cA_d$ in the range of Theorem~\ref{thm:main},
$R=R_\bpi\otimes R_\tau$ is a continuous homomorphism
$Z_K\to\mathrm U(md)$. Fix a finite place $w$ and decompose
$R\circ j_w=\bigoplus_{c\ge0}U_{w,c}\boxtimes\Sym^c(\C^2)$ into
$\mathrm{SU}(2)$-multiplicity spaces, each $U_{w,c}$ a continuous unitary
representation of $W_w$. Since $I_w\times1$ acts through the first
factor, the inertia-fixed space is
$V=\bigoplus_cU_{w,c}^{I_w}\boxtimes\Sym^c(\C^2)$. It is stable under
$\Fr_w$, which normalizes $I_w$, and $U_{w,c}(\Fr_w)$ restricts to a unitary
operator on $U_{w,c}^{I_w}$. Let $(b_{w,\ell},c_{w,\ell})_\ell$ list the
pairs $(b,c)$ with $b$ an eigenvalue, with multiplicity, of this
restriction; then $|b_{w,\ell}|=1$. As $\operatorname{diag}(u,\bar u)$ has
trace $\sum_{i=0}^cu^{2i-c}$ on $\Sym^c(\C^2)$, the trace of
$R(j_w(\Fr_w^{\,r},\operatorname{diag}(u,\bar u)))$, $r\ge1$, on $V$ is
$\sum_\ell b_{w,\ell}^{\,r}\sum_{i=0}^{c_{w,\ell}}u^{2i-c_{w,\ell}}$; this is
item~1 of the comparison hypothesis. The number of pairs is
$\sum_c\dim U_{w,c}^{I_w}\le\sum_c(c+1)\dim U_{w,c}=\dim R$. By the
restated (5), $P_w(R\circ j_w,T)=\prod_\ell(1-b_{w,\ell}q_w^{-c_{w,\ell}/2}T)$.

The part of (Eq$^+$) preceding ``together with (Sg)'', applied to
$\rho=R$, gives a finite multiset $M_R$ with $\Re\mu\ge0$, a constant
$C>0$, a finite multiset of real numbers, which we write $t_k$ (to avoid a
clash with $\tau\in\cA_d$), and an entire function $\Lambda_R$ with
$\Lambda_R(s)=\eta\overline{\Lambda_R(1-\bar s)}$, $|\eta|=1$, such that for
$\Re s>1$, where no factor has a zero or a pole,
\[
 \Lambda_R(s)=C^{s/2}\prod_k(s-it_k)(s-1-it_k)\prod_{\mu\in M_R}\Gamma_\R(s+\mu)
 \prod_{w\nmid\infty}\prod_\ell\big(1-b_{w,\ell}q_w^{-s-c_{w,\ell}/2}\big)^{-1}.
\]
This is \eqref{eq:aux} with $M=\Lambda_R$, $\mu_h$ the elements of $M_R$,
and $P(s)=\prod_k(s-it_k)(s-1-it_k)$, a nonzero polynomial whose zeros lie
on $\Re s=0$ and $\Re s=1$; the gamma list is finite with $\Re\mu_h\ge0$,
and the number of entries per finite place is at most $\dim R$. So item~2
of the comparison hypothesis holds. Theorem~\ref{thm:group} now gives
temperedness at every place for all $\bpi\in\cA_m$, $m\le N$. As $N$ is
arbitrary, this proves the theorem.
\end{proof}

\begin{remark}\label{rem:datumrec}
Let $\operatorname{rec}$ be a local Langlands correspondence for $\GL_n$ at the
finite places of number fields with the properties \textup{(P1)}--\textup{(P5)}
of Lemma~\ref{lem:tempparam} below (compatibility with central characters and
twists, supercuspidal representations going to irreducible parameters, and the
segment and Langlands-quotient rules); we use the $W\times\mathrm{SL}_2(\C)$
convention. Applying Theorem~\ref{thm:datum} with Hypothesis~\ref{hyp:LD}
gives temperedness of $\bpi_v$ for every $\bpi\in\cA_n$ and every
finite $v$, so
$\operatorname{rec}(\bpi_v)$ restricted to $W_{K_v}$ is bounded
(Corollary~\ref{cor:datumparam} below): the parameters of the unitary discrete
series from which $\bpi_v$ is induced are $\sigma\otimes\mathrm{Sym}^{a-1}$
with $\sigma$ irreducible of unitary determinant, hence of bounded image
(Lemma~\ref{lem:boundedirr} below). At unramified $v$ the Satake parameters
have modulus one.
\end{remark}

\begin{corollary}\label{cor:datumisob}
Let $K$ be a number field
and $A=\boxplus_{i=1}^r\pi_i$ an isobaric sum of $\pi_i\in\cA_{n_i}$ over $K$,
$\sum_i n_i=n$. Applying Hypothesis~\ref{hyp:LD}, we find that at
every place $v$ of $K$ the local component
$A_v$, the normalized parabolic induction of $\bigotimes_i\pi_{i,v}$ from the
standard parabolic subgroup of $\GL_n(K_v)$ of type $(n_1,\dots,n_r)$, is
irreducible and tempered in the sense of \eqref{eq:coeff}.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:datum} every $\pi_{i,v}$ is tempered (for $n_i=1$ this is
the unitarity of the character). By the paragraph following \eqref{eq:blocks},
$\pi_{i,v}$ then has Langlands data $\delta_{ij}\nu^{0}$ with $\delta_{ij}$
unitary and square integrable modulo center, and $\pi_{i,v}$ is the
normalized induction of $\bigotimes_j\delta_{ij}$, this induction being
irreducible (by the references cited below). By induction in stages, $A_v$ is the normalized induction of
$\bigotimes_{i,j}\delta_{ij}$ from a standard Levi subgroup of $\GL_n(K_v)$.
It is unitary, being unitarily induced from unitary representations, with
unitary central character. A representation of $\GL_n(K_v)$ unitarily induced
from unitary square integrable representations of a Levi subgroup is
irreducible and tempered:
at finite places see \cite[\S\S2.3.6--2.3.8]{W}, see also \cite{Jac77};
at real and complex places see \cite[\S3]{K} (for $\GL_n$ the $R$-groups of
\cite{KZ82} are trivial). Equivalently, $A_v$ is the standard module with
Langlands data $\{\delta_{ij}\nu^0\}$, all exponents zero; it is irreducible,
hence equal to its Langlands quotient, and it is tempered by the criterion
``all $t_i=0$'' recalled after \eqref{eq:blocks}. (One may also use Harish-Chandra's theorem that normalized induction
preserves temperedness.)
\end{proof}

Let $E$ be a finite extension of $\Q_p$, $q$ the order of its residue field,
$W_E$ its Weil group, $I_E$ the inertia subgroup, and $|\cdot|$ the character
of $W_E$ with $|\Phi|=q^{-1}$ on geometric Frobenius elements $\Phi$. Let
$a_E:W_E\to E^\times$ be the reciprocity map of local class field theory,
normalized so that geometric Frobenius elements go to uniformizers; thus
$|a_E(w)|_E=|w|$.

A \emph{Weil--Deligne pair} is $V=(r,N)$ with $r$ a
representation of $W_E$ on a finite-dimensional complex space with open
kernel on $I_E$ and $N$ nilpotent with $r(w)Nr(w)^{-1}=|w|N$; it is
\emph{Frobenius-semisimple} if $r(\Phi)$ is semisimple (equivalently, $r$ is
semisimple, since $r(I_E)$ is finite).

For $m\ge1$ let
$\mathrm{Sp}(m)$ be the pair with basis $e_0,\dots,e_{m-1}$, $W_E$ acting on
$e_i$ by $|\cdot|^{i-(m-1)/2}$ and $Ne_i=e_{i+1}$ ($Ne_{m-1}=0$). Every
Frobenius-semisimple pair is isomorphic to $\bigoplus_jY_j\otimes
\mathrm{Sp}(m_j)$ with $Y_j$ irreducible representations of $W_E$ (with open
kernel on $I_E$), and the multiset of the pairs $(Y_j,m_j)$ up to isomorphism
is unique \cite[(3.2.4)]{W}. (Wedhorn's $\mathrm{Sp}(m)$ is ours twisted by
$|\cdot|^{(m-1)/2}$, so in his normalization $Y_j$ is replaced by
$Y_j|\cdot|^{-(m_j-1)/2}$; uniqueness is unaffected.)

We call $V$
\emph{bounded} if it is Frobenius-semisimple and every $Y_j$, for the
\emph{centred} $\mathrm{Sp}(m_j)$ above, has bounded image. (With Wedhorn's
normalization the condition would fail for the Steinberg representation, so
the centring matters.) (Equivalently: the representation $Y\otimes\mathrm{Sym}^{m-1}$ of
$W_E\times\SL_2(\C)$ attached to $Y\otimes\mathrm{Sp}(m)$, summed over $j$,
has bounded image on $W_E$; this is the convention of \eqref{eq:blocks} and
\cite[(4.3.7)]{W}.)

\begin{lemma}\label{lem:boundedirr}
Let $Y$ be an irreducible representation of $W_E$ with open kernel on $I_E$.
Then $Y$ has bounded image if and only if $\det Y$ is unitary.
\end{lemma}

\begin{proof}
Bounded image forces $|\det Y|=1$. Conversely, $Y(I_E)$ is finite, since
$I_E$ is compact and the kernel is open. Conjugation by $Y(\Phi)$ preserves
the finite group $Y(I_E)$ ($I_E$ is normal in $W_E$), so some power
$Y(\Phi)^f$, $f\ge1$, acts trivially on it by conjugation. Since $W_E$ is
generated by $I_E$ and $\Phi$, $Y(\Phi^f)$ commutes with all of $Y(W_E)$, and
by Schur's lemma it is a scalar $c$. Then $c^{\dim Y}=\det Y(\Phi)^f$ has
absolute value one, so $|c|=1$. Every $w\in W_E$ is $\Phi^{kf+j}i$ with
$k\in\Z$, $0\le j<f$, $i\in I_E$, so $Y(w)\in c^k\,\{Y(\Phi)^j\}_{0\le j<f}
\,Y(I_E)$, a bounded set.
\end{proof}

\begin{lemma}\label{lem:tempparam}
Let $\operatorname{rec}$ be a map from isomorphism classes of irreducible
smooth representations of $\GL_m(E)$, $m\ge1$, to isomorphism classes of
$m$-dimensional Frobenius-semisimple Weil--Deligne pairs, with the following
properties:
\begin{enumerate}
\item[(P1)] $\det\operatorname{rec}(\sigma)=\omega_\sigma\circ a_E$ for every
supercuspidal $\sigma$ with central character $\omega_\sigma$;
\item[(P2)] $\operatorname{rec}(\sigma\otimes(\chi\circ\det))=
\operatorname{rec}(\sigma)\otimes(\chi\circ a_E)$ for every supercuspidal
$\sigma$ and every continuous character $\chi$ of $E^\times$;
\item[(P3)] $\operatorname{rec}(\sigma)$ is irreducible (with $N=0$) for every
supercuspidal $\sigma$;
\item[(P4)] for supercuspidal $\sigma$ and $k\ge0$, the unique irreducible
quotient $Q(\Delta)$ of the normalized induction from the segment
$\Delta=(\sigma|\det|^{-k/2},\sigma|\det|^{1-k/2},\dots,\sigma|\det|^{k/2})$
satisfies $\operatorname{rec}(Q(\Delta))\cong\operatorname{rec}(\sigma)
\otimes\mathrm{Sp}(k+1)$;
\item[(P5)] if $\Delta_1,\dots,\Delta_r$ are segments as in \textup{(P4)} such
that $\Delta_i$ does not precede $\Delta_j$ for $i<j$, then the unique
irreducible quotient $Q(\Delta_1,\dots,\Delta_r)$ of the normalized induction
from $Q(\Delta_1)\otimes\dots\otimes Q(\Delta_r)$ satisfies
$\operatorname{rec}(Q(\Delta_1,\dots,\Delta_r))\cong\bigoplus_i
\operatorname{rec}(Q(\Delta_i))$.
\end{enumerate}
Then an irreducible smooth representation $\pi$ of $\GL_m(E)$ with unitary
central character is tempered, i.e.\ all its smooth matrix coefficients lie in
$L^{2+\eps}$ modulo the centre for every $\eps>0$ \cite[(2.3.1), (2.3.3)]{W},
if and only if $\operatorname{rec}(\pi)$ is bounded. For unitary $\pi$ this
temperedness is \eqref{eq:coeff}.
\end{lemma}

\begin{proof}
By the Bernstein--Zelevinsky classification \cite[(2.2.9)]{W}, $\pi\cong
Q(\Delta_1,\dots,\Delta_r)$ for segments $\Delta_i$, ordered so that
$\Delta_i$ does not precede $\Delta_j$ for $i<j$. Every segment has the form
of \textup{(P4)}: if $\Delta_i=(\rho_i,\rho_i|\det|,\dots,
\rho_i|\det|^{k_i})$ with $\rho_i$ supercuspidal of $\GL_{n_i}(E)$, then
$\Delta_i$ is the segment of \textup{(P4)} for $\sigma_i=\rho_i
|\det|^{k_i/2}$ and $k=k_i$. Since $|\omega_{\sigma_i}|$ is a positive character of
$E^\times$ trivial on $\cO_E^\times$, it equals $|\cdot|_E^{n_ix_i}$ for a
unique real $x_i$, and $\sigma_i=\sigma_i^0\otimes|\det|^{x_i}$ with
$\sigma_i^0$ supercuspidal of unitary central character. By \textup{(P5)},
\textup{(P4)} and \textup{(P2)},
\[
 \operatorname{rec}(\pi)\cong\bigoplus_{i=1}^r Y_i\otimes\mathrm{Sp}(k_i+1),
 \qquad Y_i=\operatorname{rec}(\sigma_i^0)\otimes|\cdot|^{x_i},
\]
using $|a_E(w)|_E=|w|$. Each $Y_i$ is irreducible by \textup{(P3)}, so by the uniqueness in \cite[(3.2.4)]{W} the $Y_i$ are the
irreducible representations attached to $\operatorname{rec}(\pi)$ in the
definition of boundedness. By \textup{(P1)}, $\det\operatorname{rec}
(\sigma_i^0)=\omega_{\sigma_i^0}\circ a_E$ is unitary, so
$\operatorname{rec}(\sigma_i^0)$ has bounded image (Lemma~\ref{lem:boundedirr}),
and $Y_i$ has bounded image if and only if $|\cdot|^{x_i}$ is bounded on
$W_E$, i.e.\ $x_i=0$ (as $|\Phi|=q^{-1}$). Hence $\operatorname{rec}(\pi)$ is
bounded if and only if every $\sigma_i$ has unitary central character, i.e.\
the centre of every $\Delta_i$ has unitary central character. By
\cite[(2.3.6)]{W} this says that every $Q(\Delta_i)$ is square integrable, and
by \cite[(2.3.7)]{W} this is equivalent to $\pi$ being tempered. Finally,
for unitary $\pi$ (admissible by \cite[Theorem~3.25]{BZ76}) the vectors
finite under the standard maximal compact subgroup are the smooth ones, the
smooth dual is the conjugate of the smooth part via the inner product, and a
coefficient $\langle\pi(g)u,u'\rangle$ is a combination of four diagonal
ones by polarization; so the temperedness above is \eqref{eq:coeff}.
\end{proof}

\begin{corollary}\label{cor:datumparam}
Let $\operatorname{rec}$ be as in Lemma~\ref{lem:tempparam} at every
finite place of every number field. Applying Hypothesis~\ref{hyp:LD},
we obtain the following bounds. For
every number field $F$, every $m\ge1$ and every $\bpi\in\cA_m$ over $F$,
$\operatorname{rec}(\bpi_v)$ is bounded at every finite place $v$, and the
archimedean parameter of $\bpi_v$ is bounded (has bounded image) at every
infinite place $v$. If $A=\boxplus_i\pi_i$ is an isobaric sum of such
$\pi_i$, then $\operatorname{rec}(A_v)$ and $\bigoplus_i\operatorname{rec}
(\pi_{i,v})$ are bounded at every finite $v$, and the archimedean parameter of
$A_v$ is bounded at every infinite $v$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:datum}, $\bpi_v$ is tempered at every place; its central
character is unitary. At finite $v$ apply Lemma~\ref{lem:tempparam}. At
infinite $v$, temperedness is equivalent to bounded parameter by
Remark~\ref{rem:archclauses}\,(c). Isobaric sums: a direct sum of bounded
pairs is bounded, by the uniqueness of the decomposition, so
$\bigoplus_i\operatorname{rec}(\pi_{i,v})$ is bounded; by
Corollary~\ref{cor:datumisob}, $A_v$ is irreducible and tempered with unitary
central character, so Lemma~\ref{lem:tempparam} applies to $A_v$ directly
(in fact $\operatorname{rec}(A_v)\cong\bigoplus_i\operatorname{rec}(\pi_{i,v})$
by \textup{(P5)}, the segments being pairwise unlinked \cite[(2.3.8)]{W}). At
an infinite place the parameter of $A_v$ is the direct sum of those of the
$\pi_{i,v}$ (Remark~\ref{rem:archclauses}\,(b)), each bounded.
\end{proof}

\begin{remark}\label{rem:tempparam}
The properties \textup{(P1)}--\textup{(P5)} hold for the local Langlands
correspondence of Harris--Taylor and Henniart: \textup{(P1)} by
\cite[Theorem~1.2.2\,(1), (4)]{W}, \textup{(P2)} by
\cite[Theorem~1.2.2\,(1), (3)]{W}, \textup{(P3)} by \cite[(4.3.2)]{W}, and
\textup{(P4)}, \textup{(P5)} by \cite[(4.2.2), (4.3.3)]{W} after converting to
the centred $\mathrm{Sp}$ with \cite[Theorem~1.2.2\,(1), (3)]{W}; with the
present normalizations they are among the properties characterizing the
correspondence in \cite[Theorem~7.8]{LiuLL}. For that correspondence the
equivalence of Lemma~\ref{lem:tempparam} is also \cite[(4.3.7)\,(2)]{W}; the
lemma shows that only \textup{(P1)}--\textup{(P5)} are used.
\end{remark}

\begin{proposition}\label{prop:SLhaar}
Let $k$ be $\R$, $\C$, or the completion $F_v$ of a number field $F$ at a
finite place $v$, and let $n\ge0$. Then
$\SL_n(k)=\ker(\det:\GL_n(k)\to k^\times)$, with the subspace topology
from $\GL_n(k)$, is a locally compact Hausdorff topological group and carries
a left Haar measure.
\end{proposition}

\begin{proof}
The field $k$ is a non-discrete locally compact Hausdorff topological field:
for $\R$ and $\C$ this is clear, and for finite $v$ the valuation ring
$\cO_v$ is a compact open neighbourhood of $0$ (see \cite[Ch.~I]{WeilBNT}).
Give $\Mat_n(k)\cong k^{n^2}$ the product topology; it is locally compact
Hausdorff. The determinant is a polynomial in the entries, hence continuous,
and $k^\times=k\smallsetminus\{0\}$ is open since $k$ is Hausdorff. So
$\GL_n(k)=\det^{-1}(k^\times)$ is open in $\Mat_n(k)$, hence locally compact
Hausdorff. Multiplication is polynomial, and inversion
$g\mapsto\det(g)^{-1}\operatorname{adj}(g)$ is continuous because inversion
on $k^\times$ is continuous. Thus $\GL_n(k)$ is a topological group. The
topology induced by the embedding $g\mapsto(g,g^{-1})$ into
$\Mat_n(k)\times\Mat_n(k)$ is the same, since the second coordinate is a
continuous function of the first; so both usual conventions give the same
group. Since $\{1\}$ is closed in $k$, $\SL_n(k)=\det^{-1}(1)$ is a closed
subgroup of $\GL_n(k)$, hence a locally compact Hausdorff topological group.
By Haar's theorem \cite{Weil40}, \cite[Theorems 2.10 and 2.20]{Folland} it carries a
left Haar measure, unique up to a positive scalar.

For $n=0$, $\Mat_0(k)$ is the zero space, $\GL_0(k)$ is the trivial group,
the empty determinant is $1$, and $\SL_0(k)$ is the trivial group, whose
Haar measures are the positive multiples of the point mass. For $n=1$,
$\SL_1(k)$ is again trivial.
\end{proof}

We now turn to the archimedean places. For an archimedean place $v$ of $F$
let $G=\GL_n(F_v)$, $\mathsf K_v$ its standard maximal compact subgroup ($\mathrm O(n)$
or $\mathrm U(n)$), $Z$ its center, $H=\SL_n(F_v)$ and $K_H=\mathsf K_v\cap H$. Write
$\Xi_H$ for Harish-Chandra's function on $H$; it lies in $L^{2+\eps}(H)$ for
every $\eps>0$ \cite[Theorem 2 and the preceding estimate for $\Xi$]{CHH}.

\begin{theorem}\label{thm:archconj}
Let $F$ be a number field,
$\bpi\in\cA_n$ over $F$, and $v$ an archimedean place of $F$ (the place of an
embedding $F\to\C$). Applying Hypothesis~\ref{hyp:LD}, we obtain
temperedness of $\bpi_v$ and the following conclusions.
\begin{enumerate}
\item In \eqref{eq:blocks} all exponents $t_i$ vanish.
\item The Langlands parameter $\phi_v:W_{F_v}\to\GL_n(\C)$ of $\bpi_v$
\cite{Lan}, \cite[Theorems 1, 2, 4 and 5]{K} has bounded image; equivalently
every character $(z/|z|)^{k}|z|_\C^{s}$ of $\C^\times$ occurring in its
restriction to $\C^\times$ has $\Re s=0$.
\item $\bpi_v$ is isomorphic to the normalized induction of the unitary
blocks $\bigotimes_i\delta_i$; this induced representation is irreducible,
hence equals the Langlands quotient of the standard module with data
$\{\delta_i\nu^0\}$.
\item Every coefficient $\langle\bpi_v(g)u,w\rangle$ with $u,w$ $\mathsf K_v$-finite
satisfies $|\langle\bpi_v(g)u,w\rangle|\in L^{2+\eps}(G/Z)$ for every $\eps>0$.
\item For $\mathsf K_v$-finite $u,w$ and $h\in H$,
\[
  |\langle\bpi_v(h)u,w\rangle|\le
  \big(\dim\langle K_Hu\rangle\dim\langle K_Hw\rangle\big)^{1/2}
  \|u\|\,\|w\|\,\Xi_H(h),
\]
and the restriction of $\bpi_v$ to $H$ is weakly contained in the regular
representation of $H$.
\end{enumerate}
\end{theorem}

\begin{proof}
Theorem~\ref{thm:datum} gives \eqref{eq:coeff} at $v$. Items 1 and 2 are
equivalent to \eqref{eq:coeff} by the paragraph following \eqref{eq:blocks}
and the references given there. Item 3 follows from item 1 as in the proof of
Corollary~\ref{cor:datumisob}. Item 4 follows from \eqref{eq:coeff} by
polarization, since $u+i^kw$ is $\mathsf K_v$-finite. For item 5, a vector is
$\mathsf K_v$-finite if and only if it is $K_H$-finite: $K_H$ has index $2$ in
$\mathrm O(n)$, and $\mathrm U(n)=K_H\cdot(Z\cap \mathsf K_v)$ with $Z$ acting by
scalars. The map $H\to G/Z$ has finite kernel $\mu_n(F_v)$ and open image of
index at most $2$, so for suitably normalized Haar measures, as in the proof of
Theorem~\ref{thm:one}, item 4 gives
$\langle\bpi_v(h)u,w\rangle\in L^{2+\eps}(H)$ for all $K_H$-finite $u,w$ and
all $\eps>0$. These vectors are dense, so the restriction to $H$ is strongly
$L^{2+\eps}$ for every $\eps>0$, and \cite[Theorems 1 and 2]{CHH}, applied to
the semisimple group $H$ with maximal compact subgroup $K_H$, give weak
containment and the displayed bound (for $n=1$, $H$ is trivial, $\Xi_H=1$,
and item 5 is the Cauchy--Schwarz inequality).
\end{proof}

\begin{proposition}\label{prop:cuspexist}
For every number field $F$ and every $n\ge1$ the set $\cA_n$ over $F$ is
nonempty.
\end{proposition}

\begin{proof}
For $n=1$ take the trivial idele class character. For $n\ge2$ fix a finite
place $v$ of $F$ and let $\eta$ be the Steinberg representation of
$\GL_n(F_v)$, which is irreducible, unitary and square integrable modulo
center (see \cite[\S2.3]{W}). Lemma~\ref{lem:globalize}, which rests on
\cite[Corollary 5.14]{Shin} with the erratum \cite{ShErr}, gives
$\tau\in\cA_n$ with $\tau_v\simeq\eta$. (Nonemptiness alone already follows
from the density statement of \cite[Corollary 5.14]{Shin}.)
\end{proof}

\begin{remark}\label{rem:archclauses}
We record which standard facts about the archimedean components are used
and which are not. Let $\sigma$ be an irreducible unitary representation of $G$.

\emph{Classical.} (a) $\sigma$ is admissible, so its $\mathsf K_v$-finite vectors form an
irreducible Harish-Chandra $(\mathfrak g,\mathsf K_v)$-module (Harish-Chandra; see
\cite[\S3.4]{Wallach}). (b) The Langlands classification and the archimedean
correspondence $\sigma\mapsto\phi_\sigma$ are bijective between
infinitesimal equivalence classes of irreducible admissible representations
and admissible parameters, and compatible with
Langlands quotients \cite{Lan}, \cite[Theorems 1, 2, 4 and 5]{K}; for
tempered representations see \cite{KZ82}. (c) The equivalence of: bounded
parameter; real parts of exponents zero; $\sigma$ the Langlands quotient of
data with real exponents zero; $\mathsf K_v$-finite coefficients in $L^{2+\eps}(G/Z)$
for all $\eps>0$; some nonzero coefficient $\langle\sigma(g)u,w\rangle$ of
arbitrary vectors $u,w$ of the Hilbert space in $L^{2+\eps}(G/Z)$ for all
$\eps>0$; \emph{all} coefficients $\langle\sigma(g)u,w\rangle$ of arbitrary
vectors $u,w$ of the Hilbert space in $L^{2+\eps}(G/Z)$ for all $\eps>0$;
some $u\ne0$ of the Hilbert space with
$\langle\sigma(h)u,u\rangle\in L^{2+\eps}(H)$ for all $\eps>0$; the bound
$|\langle\sigma(g)u,w\rangle|\le C\,\Xi(g)$ on $G$ for $\mathsf K_v$-finite
$u,w$, where $\Xi$ is Harish-Chandra's function of $G$, whose restriction to
$H$ is $\Xi_H$; weak containment of the restriction of $\sigma$ to $H$ in the
regular representation of $H$. (By \cite[Theorems 1--2]{CHH}, the coset
argument and the power argument in the proof of Theorem~\ref{thm:one}, an
elementary cyclicity argument for one coefficient of arbitrary vectors, and
the Kunze--Stein phenomenon for $H$ \cite{Cow78}, which together with weak
containment gives all coefficients of arbitrary vectors, the last five are
equivalent to the fourth, and the first four are equivalent by
\eqref{eq:blocks} and \cite{K}; the proofs are collected in
Lemmas~\ref{lem:asm-xi}--\ref{lem:asm-senses}.)

(d) For $\bpi\in\cA_n$ the local component
$\bpi_v$ is determined by $\bpi$ up to isomorphism, by the tensor product
theorem \cite{Flath}; $\bpi$ occurs with multiplicity one in the cuspidal
spectrum \cite{Shal74}, \cite{PS79}. (e) Since $\bpi\simeq\bpi_v\hat\otimes\bpi^v$ is irreducible under
$G\times\GL_n(\A^v)$, by Schur's lemma its invariant inner product is unique
up to a scalar. Hence, for an isometric identification and pure tensors
$\varphi_i=u_i\otimes u_i'$, $\langle\bpi(g)\varphi_1,\varphi_2\rangle_{\mathrm{Pet}}
=\langle\bpi_v(g)u_1,u_2\rangle\langle u_1',u_2'\rangle$ for $g\in G$. (f) Tempered
$\sigma$ exist for all $n\ge1$ (unitary principal series), and non-tempered
unitary $\sigma$ exist for $n\ge2$: the trivial representation has
coefficient $1$, which is not in $L^p(G/Z)$ for $p<\infty$ since $G/Z$ is
noncompact.

(g) Almost square integrability of a coefficient on
$G=\GL_n(F_v)$ is always understood on $G/Z$ (or on $H$), as in
\eqref{eq:coeff}: $|\langle\sigma(g)u,w\rangle|$ is invariant under the
noncompact center, so a nonzero coefficient is never $p$-integrable on $G$
itself for $p<\infty$. The formal clauses of this kind are already stated
on $\mathrm{PGL}_n(F_v)=G/Z$ (or on $H$), so this is the reading used
throughout.

\emph{Not asserted.} Nothing in (a)--(g). The analogue at the finite places of
the clause on all coefficients of arbitrary (not necessarily smooth) vectors
is proved in \S\ref{subsec:asm-flags} (Lemma~\ref{lem:asm-ksfin}), from the
Kunze--Stein phenomenon for $p$-adic $\SL_n$ \cite{Vec02}.
\end{remark}

\subsection{A single-valuedness condition at infinity}\label{c01:logtest}

\sectionopening{In this subsection, we record a conditional observation, not
used later: if a certain expression in the archimedean parameter defines a
single-valued function on $\C^\times$, then all exponents vanish
(Lemma~\ref{c01:lem-log}), by \eqref{eq:strict}.}

Restrict a local parameter to $\C^\times$, including at a real place.
Write the characters with repetitions as
$(z/|z|)^{k_i}|z|_\C^{t_i+ih_i}$. At a real place a two-dimensional
induction yields two opposite angular weights with common $t_i$.
Put $\lambda_i=t_i+ih_i+k_i/2$.

\begin{lemma}\label{c01:lem-log}
Suppose a single-valued function of
$u\in\C^\times$ has the value
\[
       \sum_i \exp(\lambda_i\zeta-\overline{\lambda_i}\bar\zeta)
             \qquad\text{for every }\zeta\text{ with }e^\zeta=u .
\]
Then $t_i=0$ for every $i$.
\end{lemma}

\begin{proof}
Taking $\zeta=0,2\pi i$ yields $\sum_i e^{4\pi i\Re\lambda_i}=m$.
Each summand has real part at most one and so equals one. Hence
$2t_i+k_i=2\Re\lambda_i\in\Z$, and $|t_i|<\tfrac12$ \eqref{eq:strict} gives
$t_i=0$.
\end{proof}

Single-valuedness
of this particular expression is a substantial condition. The original
Weil characters themselves are single-valued for arbitrary real $t_i$.
Their radial part includes the factor $|z|_\C^{t_i}$, which the
displayed expression replaces by an angular dependence.

\section{A single Petersson coefficient}\label{sec:one}

\sectionopening{In this section, we show that temperedness of $\bpi_v$ is
equivalent to the integrability on $H=\SL_m(F_v)$ of a single global
Petersson coefficient $c_\phi$ (Theorem~\ref{thm:one}), using the results of
Cowling, Haagerup and Howe \cite[Theorems 1 and 2]{CHH}. The coset and power
arguments of the proof are used again in Theorem~\ref{thm:archconj} and
Remark~\ref{rem:archclauses}.}

Let $\cH_\bpi$ be a closed irreducible cuspidal realization with central
character $\omega$. Use a fixed invariant measure on
$X=Z(\A)\GL_m(F)\backslash\GL_m(\A)$, writing $Z$ also for the algebraic
center. For $H=\SL_m(F_v)$ embedded at $v$ define
\[
   c_\phi(h)=\int_X\phi(gh)\overline{\phi(g)}\,dg,\qquad \phi\in\cH_\bpi.
\]
The product descends to $X$ even when the factors transform under $\omega$.
By Cauchy--Schwarz the integral converges absolutely, and
\[
 |c_\phi(h)|\le c_\phi(1)=\|\phi\|^2,\qquad c_\phi(h^{-1})=\overline{c_\phi(h)} .
\]
Equivalently one may invert the variable to use a right quotient with
left translations.

\begin{theorem}\label{thm:one}
The local representation $\bpi_v$ satisfies \eqref{eq:coeff} if and only
if there exists a single $\phi\ne0$ in $\cH_\bpi$ such that
\[
                     c_\phi\in L^{2+\eps}(H)\qquad\text{for every }\eps>0 .
\]
In the forward direction one can take a $K$-finite pure tensor.
\end{theorem}

\begin{proof}
Degree one is immediate.

\proofstep{Comparison of Haar measures} For $m\ge2$ put $k=F_v$, $G=\GL_m(k)$ and
$J=H\cap K$. We first compare Haar measures. The image $HZ/Z$ in $G/Z$
is open of finite index, with quotient $k^\times/(k^\times)^m$ by the
determinant. For $\R$ the quotient has at most two elements and for $\C$
it is trivial. At a finite place the valuation contributes $\Z/m\Z$.

The $m$th powers contain a neighborhood of $1$ in the compact unit group.
Indeed, for $|a-1|<|m|^2$ put
\[
 x_0=1,\qquad x_{k+1}=x_k-\frac{x_k^m-a}{mx_k^{m-1}} .
\]
Each $x_k$ is a unit and $|x_{k+1}^m-a|\le|x_k^m-a|^2/|m|^2$ by the binomial
formula. The corrections
converge summably and uniformly on any smaller closed ball. This gives
a continuous local root, as one also has at infinity.

Taking such a root of the determinant near the identity gives the local
inverse for the map $H/(H\cap Z)\to HZ/Z$ by dividing a representative
by a scalar. To see continuity on the quotient, choose representatives
near the identity with upper left entry $1$ by scalar division. Since
$H\cap Z$ is finite, integration of absolute values invariant under this
kernel agrees up to a positive constant on $H$ and on $HZ/Z$.

\proofstep{Necessity} By this comparison, \eqref{eq:coeff} gives the asserted condition by taking a nonzero local
$K$-finite vector tensored with a unit vector away from $v$, using the
factorization in \cite[\S4]{BB}. Such local vectors exist by admissibility
and the local realization of the factors.

\proofstep{Weak containment on cyclic subspaces} Conversely, let $\sigma$
denote the restriction of the global representation
to $H$. Every adelic translate $\psi=\bpi(g)\phi$ has the same integrability
property, since its coefficient is $c_\phi(g^{-1}hg)$ and conjugation
induces an automorphism of $H$, scaling Haar measure by a constant.
Cowling--Haagerup--Howe \cite[Theorem 1]{CHH} applied to the closed
$H$-cyclic subspace generated by $\psi$ gives weak containment in the
regular representation $\lambda_H$ on that subspace.

\proofstep{Weak containment on $\cH_\bpi$} The statement passes to the
whole Hilbert space, even though the cyclic subspaces can overlap. For a self-adjoint convolution test
$f\in C_c(H)$ let $A=\sigma(f)$ and $b=\|\lambda_H(f)\|$. Weak containment
means the operator norm bound by $b$ on each of those subspaces
\cite[(2)]{CHH}. For any finite sum $y=\sum_\ell c_\ell\psi_\ell$ of
translates, $\|A^j y\|\le b^j\sum_\ell |c_\ell|\|\psi_\ell\|$.
Repeated Cauchy--Schwarz for the self-adjoint $A$ gives
\[
        \|Ay\|\le\|A^{2^r}y\|^{1/2^r}\|y\|^{1-1/2^r}.
\]
Letting $r\to\infty$ gives $\|Ay\|\le b\|y\|$, with $b=0$ immediate.
The translates span a dense subspace by global irreducibility.
Application to $f^*\! * f$ gives the norm inequality for arbitrary $f$.
This proves weak containment on all of $\cH_\bpi$.

\proofstep{Sufficiency} Apply \cite[Theorem 2 and the preceding estimate for $\Xi$]{CHH}
to the semisimple group $H$ and its standard maximal compact $J$.
That theorem is stated for a semisimple algebraic group over any local
field, real or $p$-adic, with a good maximal compact subgroup satisfying
the Iwasawa decomposition \cite[p.~99, (4)]{CHH}. At a finite place
$\mathrm{SL}_m(\cO_v)$ is such a subgroup.
Every coefficient between $J$-finite vectors is bounded by a constant
times the Harish-Chandra function $\Xi_H\in L^{2+\eps}(H)$ for every
$\eps>0$. This applies to local vectors tensored with the same unit vector
away from $v$.

For a $K$-finite vector $u$, the restriction of its
diagonal coefficient to a coset represented by $a$ is
\[
       \langle\bpi_v(ah)u,u\rangle
       =\langle\bpi_v(h)u,\bpi_v(a^{-1})u\rangle .
\]
At infinity choose the coset representatives in $K$. At a finite place
a $K$-finite vector is fixed by an open subgroup of $K$. Indeed a
finite-dimensional unitary group contains no nontrivial subgroup
entirely within operator distance $1$ of the identity, since a power of
any nontrivial eigenvalue leaves that arc. Continuity on the finite
$K$-span and the congruence subgroup basis prove the assertion. The
translate is therefore smooth and $J$-finite by compactness of $J$.
Integrating on the finitely many cosets proves \eqref{eq:coeff}.
\end{proof}

The vector can depend on $v$. The proof uses irreducibility of the
global space in which it lies. Existence of some vector in a larger
reducible cuspidal space would give no such inference about a prescribed
summand.

\section{Hecke eigenvalues at spherical places}\label{sec:sphere}

\sectionopening{In this section, we compute the Hecke eigenvalues of a
spherical component in terms of its Satake parameters and bound them in
terms of the exponents (Lemma~\ref{c01:lem-hecke}). In degree two we show
that the zero assertion for all deletions of good places gives temperedness
at those places (Proposition~\ref{c01:prop-deletion}), and that the
nonspherical places reduce to the spherical ones (Corollary~\ref{cor:two});
see Subsection~\ref{c01:degtwo}. The computation is used in
Subsections~\ref{c01:removing} and~\ref{subsec:datum} and in
Section~\ref{sec:initial}.}

At a finite place write $\cO$ for the integers, $\varpi$ for a uniformizer,
$q$ for the residue cardinality, and $K=\GL_m(\cO)$. Normalize its volume
to one. For a spherical component let $T_j$ be convolution by the
characteristic function of $K\operatorname{diag}(\varpi I_j,I_{m-j})K$,
$1\le j\le m$, and put $r_v(\bpi)=\max_i|t_i|$ in \eqref{eq:blocks}.

\begin{lemma}\label{c01:lem-hecke}
The eigenvalue of $T_j$ on the spherical line is
\begin{equation}\label{eq:hecke}
         q^{j(m-j)/2}e_j(\alpha_1,\ldots,\alpha_m),
\end{equation}
where $e_j$ is the elementary symmetric function. If $r_v(\bpi)\le\theta$,
then
\begin{equation}\label{eq:bound}
       |T_j(\bpi)|\le \binom{m}{j}
        q^{j(m-j)/2+\min(j,m-j)\theta}.
\end{equation}
\end{lemma}

With the opposite convolution convention one gets $e_j(\alpha^{-1})$. For
unitary $\bpi_v$ the multiset $\{\alpha_i^{-1}\}$ is $\{\bar\alpha_i\}$, so
this is the complex conjugate, and \eqref{eq:bound} is unaffected.

\begin{proof}
\proofstep{The spherical function} By the unramified
classification and the normalized induction convention
\cite[\S\S2.2, 4.1.3--8, 4.3.5]{W}, this line occurs in normalized
upper triangular induction from unramified characters $\chi_i$ with
$\chi_i(\varpi)=\alpha_i$. Taking $K$-invariants is exact by averaging,
so the computation in that induction suffices. The spherical function in
the induced model takes value $\delta_B^{1/2}(b)\prod_i\chi_i(b_{ii})$
on $bK$, where $\delta_B(b)=\prod_{i<k}|b_{ii}/b_{kk}|_v$.

\proofstep{Coset representatives} The left cosets $xK$ in the double coset correspond to lattices between $\varpi\cO^m$ and $\cO^m$
of residue codimension $j$. Reducing modulo $\varpi$ gives subspaces of
dimension $m-j$, all conjugate under $K$. Choose echelon columns with
last nonzero entries equal to $1$ in rows $k$ outside a set $I$ of $j$
rows, clearing the other pivot rows. Lift the free entries and adjoin
$\varpi e_i$ for $i\in I$, where here $e_i$ denotes a basis vector.
These columns generate the full inverse image, since they also generate
$\varpi\cO^m$ after including the indicated multiples of the basis vectors.
In column order the representative is upper triangular. The number of
free entries is
\[
      h_I=\#\{i<k:i\in I,\ k\notin I\}
          =\sum_{i\in I}(m-i)-j(j-1)/2 .
\]
Thus the coefficient of $\prod_{i\in I}\alpha_i$ is
$q^{h_I-\sum_{i\in I}(m+1-2i)/2}=q^{j(m-j)/2}$, proving \eqref{eq:hecke}.

\proofstep{The bound} In the spherical case $|\alpha_i|=q^{-t_i}$ and
$\prod_i|\alpha_i|=1$. So for $\#I=j$
\[
 \Big|\prod_{i\in I}\alpha_i\Big|\le q^{j\theta},\qquad
 \Big|\prod_{i\in I}\alpha_i\Big|=\Big|\prod_{i\notin I}\alpha_i\Big|^{-1}\le q^{(m-j)\theta},
\]
and summing over the $\binom mj$ sets $I$ in \eqref{eq:hecke} gives
\eqref{eq:bound}.
\end{proof}

The case $\theta=0$ gives $|T_1|\le2\sqrt q$ in degree two.

\subsection{Degree two and deletion of places}\label{c01:degtwo}

\sectionopening{In this subsection, we show for $\bpi\in\cA_2$ that the zero
assertion for every finite deletion of the standard product gives
temperedness at the places outside $S$
(Proposition~\ref{c01:prop-deletion}), and that temperedness at the
nonspherical places reduces to the spherical case
(Corollary~\ref{cor:two}). The argument of
Proposition~\ref{c01:prop-deletion} is used again in
Proposition~\ref{prop:surrogate}.}

\begin{proposition}\label{c01:prop-deletion}
Let $\bpi\in\cA_2$ and let $S$ be as in \eqref{eq:D} for $\tau=1$. Suppose
that for every finite set $S'\supseteq S$ the product $D^{S'}$ formed with
$\tau=1$ has all its zeros in $\Re s>0$ on $\Re s=1/2$. Then
$|\alpha_{v,1}|=|\alpha_{v,2}|=1$ for every finite $v\notin S$.
\end{proposition}

\begin{proof}
At a good $v\notin S$ we have
\[
 D^{S\cup\{v\}}(s)=D^S(s)\prod_{i=1}^2(1-\alpha_{v,i}q_v^{-s}).
\]
If $|\alpha_{v,i}|>1$, then $s_0=\log\alpha_{v,i}/\log q_v$ (any branch)
satisfies $1-\alpha_{v,i}q_v^{-s_0}=0$ and
\[
 0<\Re s_0=\frac{\log|\alpha_{v,i}|}{\log q_v}<\frac12
\]
by \eqref{eq:strict}. Entireness of $D^S$ excludes cancellation by a pole,
so $s_0$ is a zero of $D^{S\cup\{v\}}$ off $\Re s=1/2$. Thus
$|\alpha_{v,i}|\le1$ for both $i$, and $|\alpha_{v,1}\alpha_{v,2}|=1$
\eqref{eq:strict} forces equality.
\end{proof}

This is a conditional proof of spherical temperedness. A critical-line assertion about the
completed function alone gives no control of the extra zeros introduced
by deletion.

At a nonspherical place one can lose the entire standard factor. For
example take the local parameter
$\chi|\cdot|^{-x}\oplus\chi|\cdot|^x$ with $\chi$ a ramified unitary
character and $0<x<1/2$. It has no inertia invariants, so its standard
factor equals one. Tensoring by $\chi^{-1}$ exhibits a pole at $s=x$.
This example concerns the local test and makes no claim about occurrence
in a cuspidal spectrum.

In degree two the tests in
Theorem~\ref{thm:main} require only unitary Hecke characters, including
ramified ones. Even at higher degrees the same character test detects
every negative exponent on a degree-one block, without an induction
hypothesis on other cuspidal ranks.

\begin{corollary}\label{cor:two}
In degree two, at a fixed finite place $v$: if every $\bpi\in\cA_2$ that is
spherical at $v$ is tempered at $v$, then every $\bpi\in\cA_2$ is tempered
at $v$.
\end{corollary}
\begin{proof}
A failure has two degree-one blocks by \eqref{eq:strict}. Write them
as $\chi_1|\cdot|^x,\chi_2|\cdot|^{-x}$ with $x>0$ and unitary $\chi_i$.
The full normalized induction realizes the generic component
\cite[\S4.2.1]{BB}. Complex conjugation conjugates its inducing characters
since the modulus normalization is real. On the other hand the conjugate
equals the dual, whose parameter is the dual parameter
\cite[Theorem 1.2.2]{W}. Comparing the unique positive exponent on each
side gives $\overline{\chi_1}=\chi_2^{-1}$ and hence $\chi_1=\chi_2$.
Globalize $\chi_1^{-1}$ by Lemma~\ref{lem:globalize}. Twisting the cusp
form by this character of the determinant gives a unitary cuspidal
representation with spherical parameter $|\cdot|^x\oplus|\cdot|^{-x}$
at $v$, a contradiction.
\end{proof}

\paperpart{Comparisons in degree two and in all ranks}\label{part:comparisons}
\section{Quadratic twists and the comparison in degree two}\label{sec:quad}

\sectionopening{In this section, we give a shorter route from degree-one
traces to all places for $\bpi\in\cA_2$. Subsection~\ref{c01:uniqueness}
proves a uniqueness principle for reflected functions
(Lemma~\ref{lem:fourier}), and Subsection~\ref{c01:twoproducts} applies it
to quadratic twists (Theorem~\ref{thm:quadratic} and
Corollary~\ref{cor:quadall}). Section~\ref{sec:initial} gives a second
comparison method, and Section~\ref{sec:auxgroup} verifies the hypotheses
of Theorem~\ref{thm:quadratic} in a common system of characters.}

The proof uses two properties of the quadratic characters $\eta_r$
defined below: $A_{\tau\eta_r}(p,2)=A_\tau(p,2)$ for $p\ne r$, and
$A_{\tau\eta_r}(r,j)=0$ for large $r$ \eqref{eq:vanishr}.

\subsection{A uniqueness principle}\label{c01:uniqueness}

\sectionopening{In this subsection, we prove that if a reflected function
has as logarithm the sum of an affine function, the integral
\eqref{eq:integral} and a Dirichlet series over prime powers that converges
absolutely up to $\Re s=1/2$, then the coefficients of the series and the
density $g$ vanish (Lemma~\ref{lem:fourier}). The lemma is applied twice in
the proof of Theorem~\ref{thm:quadratic}.}

Call a nonzero meromorphic function $D$ reflected if
$D(s)=\epsilon\overline{D(1-\bar s)}$ with $|\epsilon|=1$.
Products and quotients of reflected functions are reflected.
Write $p$ for a rational prime. For a locally bounded measurable
function $g$ on $(0,\infty)$ with $|g(x)|\ll e^{\theta x}$ for some
$0\le\theta<1/2$, put
\begin{equation}\label{eq:integral}
 I_g(s)=\int_0^\infty g(x)
 \frac{(s-1)e^{-x}+(e^{-sx}-e^{-x})/x}{1-e^{-2x}}\,dx
                          \qquad(\Re s>\theta).
\end{equation}
The numerator is $O_s(x)$ at zero by Taylor expansion, locally uniformly
in $s$. The integral and its first two derivatives converge normally
there and at infinity. In particular
\[
       I_g''(s)=\int_0^\infty g(x)\frac{x e^{-sx}}{1-e^{-2x}}\,dx .
\]

\begin{lemma}\label{lem:fourier}
Suppose a reflected function is given far to the right by
\[
  D(s)=\exp H(s),\qquad H(s)=c+bs+I_g(s)
              +\sum_p\sum_{j\ge1}\frac{u(p,j)}{j}p^{-js},
\]
with $g$ as in \eqref{eq:integral} (so $0\le\theta<1/2$). Suppose for some
$\sigma_*\le1/2$,
\begin{equation}\label{eq:ac}
           \sum_p\sum_{j\ge1}\frac{|u(p,j)|}{j}p^{-j\sigma_*}<\infty .
\end{equation}
Then $u(p,j)=0$ for every $p,j$, $g=0$ almost everywhere and $\Re b=0$.
\end{lemma}
\begin{proof}
\proofstep{Boundary values} The sum is absolutely and uniformly convergent
on $\Re s\ge1/2$. The equality $D=e^H$ holds on $\Re s>1/2$ by continuation.
At each boundary point the finite nonzero limit shows that $D$ has
neither zero nor pole there, so the equality extends by continuity.
For $s=1/2+it$ reflection forces $e^{2i\Im H(s)}=\epsilon$, hence
$\Im H(s)$ is constant.

\proofstep{Centered differences} For $h>0$ and $s=1/2+it$ the
function $t\mapsto2H(s)-H(s+ih)-H(s-ih)$ is real and is the Fourier transform
with kernel $e^{-itx}$ of the measure
\[
 4\sin^2(hx/2)\left(
   \frac{e^{-x/2}g(x)}{x(1-e^{-2x})}\,dx+
   \sum_p\sum_{j\ge1}\frac{u(p,j)}j p^{-j/2}\,\delta_{j\log p}\right)
                \qquad(x>0).
\]
Indeed the affine terms cancel in the difference. The multiplying
factor is bounded and vanishes quadratically at zero. Thus the
measure is finite by \eqref{eq:ac} and $\theta<1/2$. Its conjugate
reflected across zero has the same transform.

\proofstep{Uniqueness} Fourier inversion on
smooth compactly supported functions and Fubini give equality of
the measures. They are concentrated on disjoint open half-lines,
so both vanish. Taking $h=1,\sqrt2$ removes the multiplier, since
$\sin(x/2)=\sin(x/\sqrt2)=0$ has no solution $x>0$. The atoms
$j\log p$ are distinct by unique factorization. Hence $u(p,j)=0$ and
$g=0$ almost everywhere. Then $H=c+bs$, and constancy of
$\Im H(1/2+it)=\Im c+\Im b/2+t\Re b$ gives $\Re b=0$.
\end{proof}

\subsection{The quadratic comparison}\label{c01:twoproducts}

\sectionopening{In this subsection, we fix $\bpi\in\cA_2$, define the
logarithmic coefficients $A_\tau(p,j)$ of its twists and the quadratic
characters $\eta_r$, and prove the quadratic comparison
(Theorem~\ref{thm:quadratic}) and its consequence for temperedness
(Corollary~\ref{cor:quadall}), using Lemmas~\ref{lem:factor},
\ref{lem:globalize} and~\ref{lem:fourier}.}

Fix $\bpi\in\cA_2$. For a unitary Hecke character $\tau$ set
$\Lambda_\tau(s)=\Lambda(s,\bpi\otimes\tau)$ in the normalization
of Section~\ref{sec:input}. It is reflected by the standard functional
equation and unitarity \cite[\S\S3.1--2, pp.~7--8]{HT}.
Let $\alpha_{w,k}(\tau)$ be the parameters in the actual finite Euler
factor at $w$, with an empty list for factor one. Use $f_w$ for
the residue degree over $p$. Put
\begin{equation}\label{eq:rationalatoms}
 A_\tau(p,j)=\sum_{\substack{w\mid p\\ f_w\mid j}}
                f_w\sum_k\alpha_{w,k}(\tau)^{j/f_w}.
\end{equation}
Then $\sum_p\sum_{j\ge1}A_\tau(p,j)p^{-js}/j$ is the logarithm of the
finite product far to the right. The real gamma factors, after
splitting $\Gamma_\C(s)=\Gamma_\R(s)\Gamma_\R(s+1)$ by
\cite[(5.5.5)]{DLMF}, have shifts $\mu_{\tau,k}$.
By the local formulas and \cite[Definition 1 and Theorem 1]{BB11},
with $d=[F:\Q]$ and $\theta=7/64$,
\begin{equation}\label{eq:weakbound}
 |A_\tau(p,j)|\le 2d\,p^{j\theta},\qquad
 \Re\mu_{\tau,k}\ge-\theta .
\end{equation}
Indeed each finite parameter has modulus $\le q_w^\theta$ and
$\sum_{w\mid p}f_w\le d$. This includes the ramified factors by the
nonnegative shifts of the discrete blocks.

Write $g_\tau(x)=\sum_k e^{-\mu_{\tau,k}x}$.

\begin{lemma}\label{p2:lem-gammalog}
On $\Re s>\theta$ the logarithm of the gamma and conductor part of
$\Lambda_\tau$ equals $I_{g_\tau}$ plus an affine function of $s$.
\end{lemma}
\begin{proof}
Logarithmic differentiation of the gamma product
\cite[(5.8.2)]{DLMF} gives
\begin{equation}\label{eq:trigamma}
 (\log\Gamma_\R)''(z)=\sum_{n\ge0}\frac1{(z+2n)^2}
       =\int_0^\infty\frac{x e^{-zx}}{1-e^{-2x}}\,dx
                    \qquad(\Re z>0),
\end{equation}
by termwise integration of the absolutely integrable geometric
expansion. Both logarithms exist for $\Re s>\theta$ because the
gamma product there has no zeros or poles. By \eqref{eq:trigamma} and
$\Re\mu_{\tau,k}\ge-\theta$, their second derivatives coincide:
\[
 \frac{d^2}{ds^2}\sum_k\log\Gamma_\R(s+\mu_{\tau,k})
   =\int_0^\infty g_\tau(x)\frac{xe^{-sx}}{1-e^{-2x}}\,dx=I_{g_\tau}''(s).
\]
\end{proof}

For an odd rational prime $r$ let $\eta_r$ denote the quadratic
Hecke character obtained from the character modulo $r$ by the
idelic norm from $F$ to $\Q$. To specify the convention, on $\Q$
take the Legendre symbol on uniformizers away from $r$, its inverse
on residue units at $r$, value one on the uniformizer $r$ there, and
the sign character at infinity raised to $(r-1)/2$. These local
characters multiply to one on $-1$ and on each rational prime, hence
on $\Q^\times$. For $w\mid p\ne r$,
$\eta_r(w)=(\frac{p}{r})^{f_w}$.

\begin{lemma}\label{p2:lem-etaram}
If $r$ is unramified in $F$, then $\eta_r$ is ramified at every $w\mid r$.
\end{lemma}
\begin{proof}
The norm on units reduces to the norm of the residue fields, by taking
the determinant of multiplication on an integral basis of the unramified
extension. The norm $z\mapsto z^{(r^{f_w}-1)/(r-1)}$ of
$\mathbb F_{r^{f_w}}^\times$ onto $\mathbb F_r^\times$ is onto by
cyclicity. Thus the residue character of $\eta_{r,w}$ is nontrivial.
\end{proof}

For any fixed $\tau$ and all sufficiently large $r$,
the components of $\bpi\otimes\tau$ above $r$ are spherical, so
\begin{equation}\label{eq:vanishr}
                A_{\tau\eta_r}(r,j)=0\qquad(j\ge1).
\end{equation}
The two unramified characters of the spherical parameter both become
ramified, leaving no inertia invariants.

For a unitary Hecke character $\psi$, an auxiliary product will mean
a reflected meromorphic function initially of the form
\begin{equation}\label{eq:quadmodel}
 D_\psi(s)=\exp\left(c_\psi+b_\psi s+I_{u_\psi}(s)
                   +\sum_p\sum_{j\ge1}\frac{M_\psi(p,j)}j p^{-js}\right),
\end{equation}
where $u_\psi$ is bounded measurable and $M_\psi$ is bounded on
all prime powers. Bounds may depend on $\psi$.

\begin{theorem}[Quadratic comparison]\label{thm:quadratic}
Fix $\tau$. Suppose there is a product \eqref{eq:quadmodel} for
$\psi=\tau$ and for $\psi=\tau\eta_r$ for every sufficiently large
rational prime $r$, satisfying the following conditions.
\begin{enumerate}
\item For each $\psi$, the errors in the first coefficients satisfy
$\sum_p |M_\psi(p,1)-A_\psi(p,1)|/\sqrt p<\infty$.
\item For each fixed $r$ in the range above,
$\sum_p |M_{\tau\eta_r}(p,2)-M_\tau(p,2)|/p<\infty$.
\item At the moving prime,
$\sum_{r}|M_{\tau\eta_r}(r,2)|/r<\infty$, the sum over the same range of $r$.
\end{enumerate}
Then $M_\tau(p,j)=A_\tau(p,j)$ for every $p,j$, $u_\tau=g_\tau$
almost everywhere and $D_\tau/\Lambda_\tau$ is the exponential of
an affine function with purely imaginary slope. In particular no
local standard factor of $\bpi\otimes\tau$ has a pole in $\Re s>0$. This last
assertion uses the boundedness of $M_\tau$ and $u_\tau$ required in
\eqref{eq:quadmodel}, which is the Ramanujan content of the hypothesis.
\end{theorem}

Once $M_\tau=A_\tau$ is proved, $\sup_j|M_\tau(p,j)|<\infty$ is exactly
the bound $|\alpha_{w,k}(\tau)|\le1$ for $w\mid p$. It is a hypothesis on the
model, not a circular use of the conclusion. Without the boundedness of
$M_\psi$ and $u_\psi$ the proof gives only the absence of poles in
$\Re s>\theta$.

\begin{proof}
\proofstep{First comparison} For each sufficiently large fixed $r$ consider
\[
           \frac{D_\tau/\Lambda_\tau}
                {D_{\tau\eta_r}/\Lambda_{\tau\eta_r}} .
\]
This function is reflected and has the logarithm of
Lemma~\ref{lem:fourier} far to the right. The density is bounded by
a constant times $e^{\theta x}$. Its prime-power entries are
\[
    M_\tau(p,j)-A_\tau(p,j)-M_{\tau\eta_r}(p,j)+A_{\tau\eta_r}(p,j).
\]
For $\sigma_*=1/2$ the $j=1$ terms of \eqref{eq:ac} are summable
by the first hypothesis, and $j=2$ by the second since
$A_{\tau\eta_r}(p,j)=(\frac{p}{r})^j A_\tau(p,j)$ for $p\ne r$.
The exponent $j$ here follows from $f_w(j/f_w)=j$ even at places
of higher degree. The tail is bounded using \eqref{eq:weakbound} by
\[
       \ll_r \sum_p\sum_{j\ge3}p^{-j(1/2-\theta)}
          \ll_r\sum_p p^{-3(1/2-\theta)}<\infty
\]
since $\theta=7/64<1/6$.
Lemma~\ref{lem:fourier} gives equality of every entry to zero,
including the one at $(p,j)=(r,2)$. Using \eqref{eq:vanishr}
there yields
\[
           M_\tau(r,2)-A_\tau(r,2)=M_{\tau\eta_r}(r,2).
\]
Varying $r$, the third hypothesis gives
\[
  \sum_r\frac{|M_\tau(r,2)-A_\tau(r,2)|}{r}<\infty .
\]

\proofstep{Second comparison} Apply Lemma~\ref{lem:fourier} again, now to $D_\tau/\Lambda_\tau$.
For \eqref{eq:ac} take $\sigma_*=1/2$ as before: $j=1$ is summable by
the first hypothesis, $j=2$ by the last display, and $j\ge3$ by the same tail
bound. This gives $M_\tau=A_\tau$, $u_\tau=g_\tau$ almost everywhere and
the assertion on $D_\tau/\Lambda_\tau$.

\proofstep{Local poles} For fixed $p$, the product of the standard factors over
$w\mid p$ equals the exponential of
$\sum_j M_\tau(p,j)p^{-js}/j$ by continuation from the right. The
latter is holomorphic and nonzero on $\Re s>0$. At infinity the
gamma product is also holomorphic and nonzero there, since its
logarithm agrees up to an affine term with $I_{u_\tau}$. No individual
factor has zeros by Lemma~\ref{lem:factor}, so poles cannot cancel in
either product. This proves the assertion at every place.
\end{proof}

\begin{corollary}\label{cor:quadall}
Assume the hypotheses of the theorem for $\tau=1$. Then $\bpi$ is
tempered at all spherical finite places. Let $S_{\bpi}$ be the finite set
of ramified and infinite places of $\bpi$. For $v\in S_{\bpi}$ finite let
$\varepsilon$ run over the finitely many characters of $\cO_v^\times$ of
conductor at most that of $\bpi_v$; for $v$ real let $\varepsilon$ run over
the two characters of $\{\pm1\}$, and for $v$ complex over the characters
of the unit circle that are inverses of the restrictions to the unit circle
of the characters in the Langlands parameter of $\bpi_v$, that is, of its
degree-one blocks (not its $K$-types). If the hypotheses also hold for one
unitary Hecke character $\tau$ with $\tau_v|_{\cO_v^\times}=\varepsilon$
(resp.\ with the corresponding restriction at infinity) for each such pair
$(v,\varepsilon)$, then $\bpi$ is tempered at \emph{every} place. If $D_1$ has
only central zeros in the open strip, that is zeros on $\Re s=1/2$, so does
$\Lambda_1$.
\end{corollary}
\begin{proof}
At a spherical place a parameter of modulus greater than one gives
a pole with positive real part, and the product of the two moduli is
one. There remain only the ramified and infinite places. At any such
place with a nonzero exponent, \eqref{eq:strict} forces a negative
exponent $-x$ on a degree-one block $\delta$. Since $m=2$, a degree-two block
would be alone and would have exponent $0$. Put $\varepsilon$ equal to the
restriction of $\delta^\vee$ to the units, or to the maximal compact subgroup
at infinity. It is one of the finitely many listed characters. At finite $v$
this holds because the conductor of $\delta^\vee$ equals that of $\delta$, which
is at most that of $\bpi_v$. At real $v$ every sign character is listed. At
complex $v$ the restriction of $\delta$ occurs in $\bpi_v$, so its inverse
$\varepsilon$ occurs in $\bpi_v^\vee$.

Let $\tau$ be the Hecke character assumed
for $(v,\varepsilon)$; such Hecke characters exist by
Lemma~\ref{lem:globalize}. Then $\tau_v=\delta^\vee\nu^{ih}$ for some real
$h$. Indeed $\delta^\vee$ and $\tau_v$ are unitary with the same restriction to
the units, so they differ by a unitary unramified character. The local standard factor of the twist contains
$L(s-x+ih,1)$, with a pole at $s=x-ih$, whose real part $x$ is positive,
by Lemma~\ref{lem:factor} after the vertical shift. Thus one test per pair
$(v,\varepsilon)$ suffices. The zeros assertion follows
from the exponential quotient.
\end{proof}

For a fixed twist, an arbitrary finite exceptional set can include its
entire conductor; the third hypothesis controls precisely that omission.
The three hypotheses hold if, for all but finitely many $p$,
$M_\psi(p,1)=A_\psi(p,1)$ and $M_{\tau\eta_r}(p,2)=M_\tau(p,2)$, and if
$M_{\tau\eta_r}(r,2)=0$ for all large $r$.

Section~\ref{sec:squared} will dispense with both higher-coefficient
hypotheses by using a stronger uniqueness principle.
The proof uses no uniform bound over $r$ on conductors or vertical
growth, and no hypothesis on zeros.
Section~\ref{sec:auxgroup} verifies the
three hypotheses above in a common system of characters, and studies
the additional estimate needed for that second method.

\section{Comparison by averaging prime twists}\label{sec:initial}

\sectionopening{In this section, we develop a second comparison method for
$\bpi\in\cA_2$. Section~\ref{sec:quad} uses the completed equations for
specified quadratic twists; here we use a family of twists at large prime
ideals. Subsection~\ref{c01:convolution} reduces the agreement of two systems
of local coefficients to the boundedness of the products
\eqref{eq:reflection} (Lemma~\ref{lem:upgrade}).
Subsections~\ref{c01:intervals}--\ref{c01:finite} reduce it further to
finitely many estimates on two means (Propositions~\ref{prop:windowlimit}
and~\ref{prop:finitecompare}).
Subsections~\ref{c01:twisted}--\ref{c01:family} derive these estimates from
twisted functional equations (Propositions~\ref{prop:twist},
\ref{prop:wave} and~\ref{prop:long}, Corollary~\ref{cor:localcompare}),
and Subsection~\ref{c01:cuspside} proves them for the cusp form
(Propositions~\ref{prop:wilt} and~\ref{prop:classical}).
Subsections~\ref{sec:pretrace}--\ref{c01:auxspectrum} treat the case without
a degree-one trace agreement (Theorems~\ref{thm:correlation}
and~\ref{thm:phases}) and the exceptional places
(Lemma~\ref{lem:exceptionalequality}, Proposition~\ref{prop:surrogate} and
Corollary~\ref{thm:oneaux}). Section~\ref{sec:auxgroup} gives sufficient
conditions on the other system and explains the separate roles of the two
arguments.}

\subsection{An incomplete convolution}\label{c01:convolution}

\sectionopening{In this subsection, we compare the Satake parameters of
$\bpi\in\cA_2$ with a system of pairs $(u_w,v_w)$ of unit complex numbers,
and reduce the agreement of the traces and determinants at almost all places
to the boundedness of the two products \eqref{eq:reflection} as
$s\downarrow1$ (Lemma~\ref{lem:upgrade}).}

Fix $\bpi\in\cA_2$. At good places write $a_w=\alpha_{w,1}+\alpha_{w,2}$
and $d_w=\alpha_{w,1}\alpha_{w,2}$. Suppose we have pairs
$(u_w,v_w)$ of unit complex numbers outside a finite set $U$, including
infinity in $U$. Write $a'_w=u_w+v_w$, $d'_w=u_wv_w$.

We seek $a_w=a'_w$ and $d_w=d'_w$ outside a finite set of places of all
residue degrees. Since $2d_w=a_w^2-\alpha_{w,1}^2-\alpha_{w,2}^2$, it
suffices to match the power sums of exponents one and two outside a finite
set. Traces at the places of degree one alone do not give this.

\begin{lemma}[From degree one to all residue degrees]\label{lem:upgrade}
Suppose $a_w=a'_w$ at all but finitely many places of residue degree one.
For sufficiently large finite sets $S$ containing $U$ and all bad places
put
\[
 C_S(s)=\prod_{w\notin S}
       \sum_{j\ge0}
          h_j(u_w,v_w)\overline{h_j(\alpha_{w,1},\alpha_{w,2})}\,
               q_w^{-js},
 \qquad h_j(z_1,z_2)=\sum_{i=0}^j z_1^i z_2^{j-i}.
\]
This product converges absolutely on $\Re s>1$ and extends
meromorphically to $\Re s>7/8$, with a simple pole at $1$ as its only pole. Suppose for almost every $w$ one can choose such
an $S$, allowed to depend on $w$, so both
\begin{equation}\label{eq:reflection}
 \big(a'_w-a_wq_w^{s-1}\big)C_S(s),\qquad
 \big(d'_w-d_wq_w^{2(s-1)}\big)C_S(s)
\end{equation}
remain bounded as real $s\downarrow1$. Then both coefficients agree outside a finite set.
The same holds after a common unitary Hecke twist of both systems, with $S$
enlarged by its conductor.
\end{lemma}
\begin{proof}
\proofstep{Absolute convergence} Let $\theta=7/64$ by
\cite[Definition 1 and Theorem 1]{BB11}.
At $w\notin S$ all $|\alpha_{w,i}|\le q_w^\theta$. Write
$\sigma=\Re s$. The terms of index $j\ge2$ in the local series have
sum of absolute values
\[
       \le \sum_{j\ge2}(j+1)^2 q_w^{-j(\sigma-\theta)}
       \ll q_w^{-2(\sigma-\theta)} \qquad(\sigma\ge7/8).
\]
The first-order coefficient satisfies $|a'_w\overline{a_w}|\le4$ at the
degree-one places outside the exceptions and
$|a'_w\overline{a_w}|\le4q_w^\theta$ elsewhere. There are at most $[F:\Q]$ places
over each rational prime $p$, and $q_w\ge p^2$ at residue degree
greater than one. These estimates give the claimed absolute convergence.

\proofstep{Comparison with the self-pair} Compare $C_S$ far to the right
with the incomplete self-pair
$L^S(s,\bpi\times\bpi^\vee)$. The inverse local factor of this
self-pair is a polynomial with constant term one and linear term
$-|a_w|^2q_w^{-s}$, since the dual multiset is the complex conjugate.
Its terms of higher degree are $O(q_w^{-2(\sigma-2\theta)})$ for
$\sigma\ge7/8$. Consequently the quotient has local factors
\[
   1+(a'_w-a_w)\overline{a_w}q_w^{-s}
       +O\big(q_w^{-2(\sigma-2\theta)}\big).
\]
On this closed half-plane $\sigma-2\theta\ge21/32>1/2$.
The error is summable over all primes. The linear terms are summable
as well because they vanish at degree one after finitely many deletions
and elsewhere are $O(q_w^{-(\sigma-2\theta)})$. Enlarge $S$ once so all
remaining factors differ from one by less than $1/2$ there. Their product
is holomorphic and nonzero for $\sigma>7/8$, by normal convergence of
the logarithms.

\proofstep{The pole} The finite part of the Rankin--Selberg $L$-function
of $\bpi\times\bpi^\vee$ has a simple pole at one
\cite[\S3.2, immediately before (3.8)]{HT}. Opposite norm twists cancel
in this pair. Each deleted finite factor is regular and nonzero there
by Lemma~\ref{lem:factor} and $2\theta<1$. Hence the incomplete
self-pair and then $C_S$ have a simple pole with nonzero residue.
Multiplying \eqref{eq:reflection} by $s-1$ and passing to the limit
proves both equalities. The same argument works after a common unitary
Hecke twist of both systems, since it cancels in the convolution and
multiplies the two differences by a unit and its square away from the
conductor.
\end{proof}

Under the degree-one agreement, boundedness of \eqref{eq:reflection} at
$w$ is equivalent to $a'_w=a_w$ and $d'_w=d_w$, because vanishing of each
holomorphic difference at $s=1$ removes the simple pole of $C_S$. So the
lemma is a reformulation of the goal, not a reduction of it.

The degree-one agreement hypothesis is itself strong. As shown in the
proof of Lemma~\ref{p2:lem-coeffbounds},
$a_w=a'_w$ together with $|u_w|=|v_w|=1$ forces $\bpi$ to be tempered at all
but finitely many places of residue degree one, that is, on a set of places
of density one. The content of the results below that assume it is the
passage to higher residue degrees and to the finitely many exceptional
places.

\subsection{The limit on intervals of fixed logarithmic width}\label{c01:intervals}

\sectionopening{In this subsection, we prove by a Tauberian argument that the
sums $I(u)$ of the coefficients of $C_S$ over intervals of unit logarithmic
length tend to the residue of $C_S$ at $s=1$
(Proposition~\ref{prop:windowlimit}). The limit is used in
Subsections~\ref{c01:finite}, \ref{c01:twisted} and~\ref{sec:pretrace}.}

For the rest of this comparison take $S$ sufficiently large as in
Lemma~\ref{lem:upgrade}. Expand $C_S(s)=\sum_{n\ge1} c_n n^{-s}$,
combining the contributions of integral ideals of the same absolute
norm, and put
\[
             I(u)=\sum_{u<\log n\le u+1}c_n/n .
\]

\begin{proposition}\label{prop:windowlimit}
Assume $a_w=a'_w$ at all but finitely many places of residue degree one.
Then $\lim_{u\to\infty} I(u)=\operatorname*{Res}_{s=1}C_S(s)\ne0$.
\end{proposition}
\begin{proof}
\proofstep{The self-pair} Write $B(s)=L^S(s,\bpi\times\bpi^\vee)=\sum b_n n^{-s}$.
Its good local power series in $X=q_w^{-s}$ is
\[
 \exp\left(\sum_{j\ge1}
      \frac{|\alpha_{w,1}^j+\alpha_{w,2}^j|^2}{j}X^j\right),
\]
so $b_n\ge0$. The series converges absolutely for $\Re s>1$. Indeed
the terms $j=1$ are summable by degree-one agreement and the bound at
higher residue degrees, and for $j\ge2$ use the bound $4q_w^{2j\theta}$
for the squared power sum with $\theta=7/64$.
By \cite[\S3.2, (3.8)]{HT}, with the opposite norm twists canceled,
$B$ is regular on $\Re s\ge1$ except for its simple pole at one.
Removing finitely many factors introduces no poles. Thus for
$b=\operatorname*{Res}_{s=1}B(s)>0$, the function
$G(z)=B(1+z)-b/z$ is holomorphic in a neighborhood of every point of
the imaginary axis. Positivity of $b$ follows from nonnegative
coefficients and the nonzero residue.

\proofstep{A Tauberian argument} On $[0,\infty)$ let
$\mu=\sum b_n n^{-1}\delta_{\log n}$ and $d\nu=d\mu-b\,dx$.
For $T\ge1$,
$\mu([0,T])\le e B(1+1/T)=O(1+T)$.
For $f(y)=\int_{\R}h(t)e^{ity}\,dt$ with $h$ smooth of compact support,
integration by parts gives rapid decay of $f$. For $\epsilon>0$ absolute
convergence gives
\[
 \int_{[0,\infty)} f(x-u)e^{-\epsilon x}\,d\nu(x)
       =\int_{\R} h(t)e^{-itu}G(\epsilon-it)\,dt .
\]
Let $\epsilon\downarrow0$ for fixed $u$. The growth estimate on $\mu$
and rapid decay justify dominated convergence on the left. On the right
the analytic remainder converges uniformly on the compact support.
The resulting right side tends to zero as $u\to\infty$ by integration by
parts. Consequently
\begin{equation}\label{eq:testmeasure}
 \lim_{u\to\infty}\int f(x-u)\,d\mu(x)=b\int_{\R} f(y)\,dy .
\end{equation}

\proofstep{Unit intervals} Choose $h\ge0$ with positive integral and normalize $|f|^2$ to a
function $K$ of integral one. This function is of the same test class
by convolution of $h$ with $t\mapsto\overline{h(-t)}$. It is positive
near zero. Applying \eqref{eq:testmeasure} to a dilation of $K$ bounded
below on $[-1,1]$ shows
$\sup_{u\in\R}\mu([u,u+1])<\infty$.
This uses local finiteness for bounded $u$ and support on $[0,\infty)$
for negative $u$.

\proofstep{Interval sums} For continuous compactly supported $g$ let $g_R=g*(R K(R\,\cdot))$,
$R\ge1$. These functions belong to the test class by Fubini, since
the Fourier integral of $g$ is smooth and multiplies a smooth compactly
supported function. Uniform continuity and the unit mass of the kernel
give uniform convergence to $g$. If $\operatorname{supp}g\subset[-A,A]$,
then for $|y|>A+1$ rapid decay gives
$|g_R(y)|\ll_g R^{-2}(|y|-A)^{-3}$. Hence
$\sum_{j\in\Z}\sup_{[j,j+1]}|g_R-g|\to0$.

The uniform bound on masses of unit intervals extends
\eqref{eq:testmeasure} to $g$. By positivity we can bound the indicator
of $(0,1]$ above and below by continuous piecewise linear functions
with integrals arbitrarily close to one, tapering within distance
$\delta$ of the endpoints and then taking $\delta\downarrow0$.
Thus
\[
             I_B(u)=\sum_{u<\log n\le u+1} b_n/n\longrightarrow b.
\]

\proofstep{Conclusion} Finally write $C_S/B=\sum_{n\ge1}r_n n^{-s}$. This Dirichlet series
converges absolutely at one. Indeed the local comparison in
Lemma~\ref{lem:upgrade} bounds the sum of absolute values of the
higher terms even before collecting equal powers, by multiplying the
absolutely majorized series and the degree-four polynomial. The
degree-one term cancels at every retained prime of residue degree one.
Thus $\sum_n|r_n|/n<\infty$. Expanding the product far to the right
gives $c_n=\sum_{d\mid n}r_d b_{n/d}$. We conclude that
\[
       I(u)=\sum_{d\ge1}\frac{r_d}d I_B(u-\log d)
       \longrightarrow b\sum_{d\ge1}\frac{r_d}d
       =\operatorname*{Res}_{s=1}C_S(s),
\]
by dominated convergence and the uniform interval bound. The limit
is nonzero by Lemma~\ref{lem:upgrade}.
\end{proof}

\subsection{An algebraic identity for the two differences}\label{c01:algebraic}

\sectionopening{In this subsection, we introduce translation operators on
functions on $G_0=\Z^{S_f}\times\R$ and show that support conditions on two
functions obtained from one function $J$ give identities relating
$a'_v,d'_v$ to $a_v,d_v$ at a place $v$ (Lemma~\ref{lem:means}). The
lemma does not depend on the construction of the two functions, which are
a long and a short mean in Subsections~\ref{c01:finite}
and~\ref{c01:twisted}.}

Take a rational prime $p$ at which all places above it are good for both
systems and fix $v\mid p$. Write $P$ for the places over $p$, include $P$
in $S$ in Lemma~\ref{lem:upgrade}, and let $S_f$ be the finite places
in $S$. Put
\[
  G_0=\Z^{S_f}\times\R,\qquad
  D(k)=\sum_{w\in P}[\kappa(w):\mathbb F_p]\,k_w
\]
with $\kappa(w)$ the residue field.

On functions from $G_0$ into a complex
vector space $V$, let $X_w$ and $Y_w$ be the translations
$(X_wf)(k,t)=f(k+e_w,t)$ and $(Y_wf)(k,t)=f(k+e_w,t+\log q_w)$, where $e_w$ is
the $w$th basis vector. All these operators commute.
For $w\in P$ put $r_w=q_w^{-1/2}$ and form
\[
 A_w=1-r_wa'_wX_w+r_w^2d'_wX_w^2,\qquad
 B_w=1-r_wa_wY_w+r_w^2d_wY_w^2 .
\]
The symbol $^*$ conjugates coefficients and inverts shifts, while
$^\#$ replaces $r_w$ by its inverse. For $w\in S_f\setminus P$ allow
$B_w$ to be any polynomial in $Y_w$ with constant term one.

\begin{lemma}\label{lem:means}
Suppose two functions $L,M:G_0\to V$ arise from the same $J$ by
\[
 L=\Big(\prod_{w\in P} A_w\Big)\Big(\prod_{w\in S_f}B_w^*\Big)J,\qquad
 M=\Big(\prod_{w\in P} A_w^*\Big)\Big(\prod_{w\in S_f}B_w\Big)J .
\]
Suppose $L(k,t)$ vanishes if any $k_w>0$ or if $k_v<0$, and $M(k,t)$
vanishes unless $D(k)$ has one fixed value. Then
\begin{align*}
 a'_vL(0,t)&=a_v L(0,t+\log q_v),\\
 d'_vL(0,t)&=d_v L(0,t+2\log q_v).
\end{align*}
\end{lemma}
\begin{proof}
\proofstep{Reversal formulas} For either pair $(a,d)$ one has $|d|=1$ and
$\bar a=\bar d a$.
For $(a_w,d_w)$ these follow from the unitarity of $\bpi$ and of its central
character, since $\bpi^\vee\simeq\bar\bpi$; for $(a'_w,d'_w)$ they follow from
$|u_w|=|v_w|=1$. Thus
$A_w^*=\overline{d'_w}r_w^2 X_w^{-2}A_w^\#$ and
$B_w^*=\bar d_w r_w^2 Y_w^{-2}B_w^\#$ on $P$.
Set
\[
 M'=\prod_{w\in P}(d'_w\bar d_w X_w^2Y_w^{-2})
                  \prod_{w\in S_f\setminus P}B_w^*\, M .
\]
These translations preserve $D$, since $X_w^2Y_w^{-2}$ does not change
$k$ and $D$ does not involve $k_w$ for $w\notin P$. Multiplication and the
two reversal formulas give
\[
    \prod_{w\in P}(A_w^\# B_w)
        \prod_{w\in S_f\setminus P}B_w\,L
       =\prod_{w\in P}(A_w B_w^\#)\, M'.
\]
\proofstep{The supporting degree} If $D(k)$ is the supporting degree of
$M'$, the right side at $(k,t)$
equals $M'(k,t)$, since every nonconstant shift raises $D$.
Whenever any $k_w>0$ the left side vanishes. Thus $M'$ too vanishes
on all such indices. At $k=0$ only the two constant terms survive,
so $M'(0,t)=L(0,t)$. If this is always zero we are done. Otherwise
the supporting degree must be zero.

\proofstep{The $v$-axis} Restrict the equality to the $v$-axis. A
positive shift in any other
coordinate kills both functions. On that axis both are supported only
at the origin in the lattice variable, by the sign conditions for $L$
and the degree condition for $M'$. Hence
$(A_v^\#B_v-A_v B_v^\#)L$ vanishes on the axis.
Evaluating at $k_v=-1$ gives the first identity times
$r_v-r_v^{-1}$, up to sign. At $k_v=-2$ the cross terms cancel,
giving the second identity times $r_v^{-2}-r_v^2$. Both scalars are
nonzero.
\end{proof}

\subsection{Reduction to finitely many translations}\label{c01:finite}

\sectionopening{In this subsection, we replace the exact support conditions
of Lemma~\ref{lem:means} by approximate conditions on finitely many
translates along one sequence $u\to\infty$
(Proposition~\ref{prop:finitecompare}), using the limit of
Proposition~\ref{prop:windowlimit}.}

In the notation of the proof of Lemma~\ref{lem:means} put
\[
 \Phi=\prod_{w\in P}(A_w^\# B_w)\prod_{w\in S_f\setminus P}B_w,\qquad
 \Psi=\prod_{w\in P}(A_w B_w^\#),\qquad
 \Theta=\prod_{w\in P}(d'_w\bar d_w X_w^2Y_w^{-2})
                       \prod_{w\in S_f\setminus P}B_w^* .
\]
For a polynomial $Q$ in shifts and their inverses write $[Q]$ for
the finite set of translations occurring in its expansion together
with zero. Sums of sets denote sums of one element from each set.
Let $\mathbf e_v$ be the lattice basis vector, $y=\log q_v$, and
define
\begin{align*}
 E_0&=\{(-j\mathbf e_v,0):j=1,2\}
          \cup\{(0,jy):0\le j\le2\},\\
 E_1&=E_0+[\Psi],\qquad
 E_2=E_1+\big([\Phi]\cup[\Psi]\big),\qquad
 E_3=E_2+[\Theta].
\end{align*}

\begin{proposition}\label{prop:finitecompare}
Assume $a_w=a'_w$ at all but finitely many places of residue degree one.
Fix $v,S$ as above. Suppose along \emph{one} sequence $u\to\infty$
we can construct complex-valued functions $L_u$ on $E_2$ and $M_u$ on $E_3$,
with $I$ formed with $S\supseteq P$, such that the following hold, with every error tending to
zero along this sequence.
\begin{enumerate}
\item $\Phi L_u-\Psi\Theta M_u=o(1)$ on $E_1$.
\item On $E_2$, $L_u(k,t)=o(1)$ if some $k_w>0$ or $k_v<0$.
Also $L_u(0,jy)=I(u+jy)+o(1)$ for $0\le j\le2$.
\item For $g=(k,t),g'=(k',t')\in E_3$ with $D(k)\ne D(k')$,
\[
           \min(|M_u(g)|,|M_u(g')|)=o(1).
\]
\end{enumerate}
Then $a'_v=a_v$ and $d'_v=d_v$. The sequence may depend on $v$, and the
conclusion persists if $I(u+jy)$ in~(2) is replaced by $cI(u+jy)$ for a
fixed $c\ne0$.
\end{proposition}

\begin{proof}
\proofstep{The selected degree} Let $\delta$ be the maximum of the absolute
errors, including the
finitely many minima, taking an empty maximum as zero. For each $u$
choose an index maximizing $|M_u|$ on $E_3$ and let $d$ be its degree.
Then $|M_u|\le\delta$ off degree $d$. No stabilization of $d$ is
necessary. Put $M'_u=\Theta M_u$. Its size off degree $d$ on $E_2$
is at most $\|\Theta\|_1\delta$, where $\|\cdot\|_1$ is the sum of
the absolute values of the coefficients.

\proofstep{Degree zero} If $g\in E_1$ has some positive lattice
coordinate then
$|(\Phi L_u)(g)|\le\|\Phi\|_1\delta$. At degree $d$ every nonconstant
translation in $\Psi$ takes $g$ off that degree, so
\[
 |M'_u(g)|\le
    (1+\|\Phi\|_1+\|\Psi\|_1\|\Theta\|_1)\delta .
\]
The off-degree bound handles all other degrees. In particular $M'_u$
is $O(\delta)$ on such indices. Applying the comparison at
$(0,jy)\in E_0$ now yields $L_u(0,jy)=M'_u(0,jy)+O(\delta)$ for
$j=0,1,2$. By Proposition~\ref{prop:windowlimit} the three left sides
tend to the same nonzero limit $c$. Thus $d=0$ for all sufficiently
large $u$.

\proofstep{The identities} At $(-j\mathbf e_v,0)$ for $j=1,2$, terms
shifting another coordinate
positively are $O(\delta)$ by the preceding bounds. Remaining terms
with nonzero $v$-coordinate are $O(\delta)$ by assumption for $L_u$
and by degree for $M'_u$. The terms reaching lattice index zero involve
only the three real shifts above. Taking limits and equating coefficients
as in Lemma~\ref{lem:means} gives
\[
        (r_v-r_v^{-1})(a'_v-a_v)c=0,\qquad
        (r_v^{-2}-r_v^2)(d'_v-d_v)c=0 .
\]
Since $0<r_v<1$ and $c\ne0$, the assertion follows.
\end{proof}

The comparison in the first condition would follow from the common
function of Lemma~\ref{lem:means}, with errors tending to zero on the
finitely many required translates, by the same polynomial multiplication.

One does not need a bound uniform in the number of translates, a rate
of decay in $u$, or all widths of logarithmic intervals.
The separation of degrees must hold for exactly the same means
that give the first two conditions.
The hypothesis would be circular if the local characteristic polynomials
had already been identified in obtaining those means.

\subsection{Obtaining the support conditions from twisted sums}\label{c01:twisted}

\sectionopening{In this subsection, we construct a long mean $L$ and a short
mean $M$ from smoothed twisted sums of two coefficient systems, and prove the
finite comparison of Proposition~\ref{prop:finitecompare} under two analytic
hypotheses, the approximate reflection \eqref{eq:nearreflect} and a diagonal
estimate for $L$ (Proposition~\ref{prop:twist}), keeping the initial
degree-one trace agreement of Lemma~\ref{lem:upgrade}.
Subsections~\ref{c01:reflection} and~\ref{c01:family} give sufficient
conditions for the two hypotheses.}

Use multiplicative coefficients $\mathfrak a(\mathfrak n)$ and
$\mathfrak b(\mathfrak n)$ on nonzero integral ideals. At good $w$ their
prime-power coefficients are $h_j(u_w,v_w)$ and
$h_j(\alpha_{w,1},\alpha_{w,2})$, respectively. At the finitely many
other places assume
\[
 |\mathfrak a(w^j)|\le j+1,\qquad
 \sum_{j\ge0}\mathfrak b(w^j)X^j=(1-a_w X+d_w X^2)^{-1},
 \qquad |\mathfrak b(w^j)|\le(j+1)q_w^{j\theta}.
\]
Here $w$ denotes also the prime ideal, $a_w,d_w$ at these places denote the
coefficients of the given local denominator, and $\theta=7/64$. This permits
a constant or degree-one denominator.

Write $\mathfrak a_P,\mathfrak b_S$
for the coefficients obtained by setting to zero terms divisible by any
place in $P,S_f$, respectively. On $S_f\setminus P$ take $B_w$ in
Lemma~\ref{lem:means} to be $1-r_w a_wY_w+r_w^2d_wY_w^2$ with
$r_w=q_w^{-1/2}$.

\begin{lemma}\label{p2:lem-coeffbounds}
Assume $a_w=a'_w$ at all but finitely many places of residue degree one.
For every $\epsilon>0$, $Z\ge2$ and $n\ge1$,
\begin{equation}\label{eq:coeffbounds}
 |\mathfrak a(\mathfrak n)|\ll_\epsilon(\mathrm N\mathfrak n)^\epsilon,
 \qquad
 \sum_{\mathrm N\mathfrak n\le Z}
 \frac{|\mathfrak b(\mathfrak n)|^4}{\mathrm N\mathfrak n}
        \ll_\epsilon Z^\epsilon ,
 \qquad
 \#\{\mathfrak n:\mathrm N\mathfrak n=n\}\ll_\epsilon n^\epsilon .
\end{equation}
The same bounds hold for $\mathfrak a_P,\mathfrak b_S$, and
$\sum_{\mathrm N\mathfrak n\le Z}|c(\mathfrak n)|^2/\mathrm N\mathfrak n
\ll_\epsilon Z^\epsilon$ for $c\in\{\mathfrak a,\mathfrak b,\mathfrak a_P,
\mathfrak b_S\}$.
\end{lemma}
\begin{proof}
\proofstep{Divisor and ideal counts} The ideal divisor count $\prod_{w^j\Vert\mathfrak n}(j+1)$
is $O_\epsilon((\mathrm N\mathfrak n)^\epsilon)$, since
$j+1\le2^j\le q_w^{j\epsilon}$ away from a finite set and the ratios
are bounded at each of the remaining places. The number of ideals of
norm $n$ is $O_\epsilon(n^\epsilon)$ by the same proof, since for
$p^e\Vert n$ the number of possible exponent lists is at most
$(e+1)^{[F:\Q]}$.

\proofstep{The fourth moment} Here we use the degree-one agreement: by it
almost all degree-one places have $|a_w|\le2$; the bound $7/64$ alone would
not suffice. They have unit Satake moduli, since a nonunit pair
invariant under reciprocal conjugation would have trace of absolute
value $R+R^{-1}>2$ for some $R>1$. Thus their fourth power Euler sums
converge absolutely in aggregate at $1+\epsilon$. At higher residue
degrees use $\sum_{j\ge1}(j+1)^4 q_w^{-j(1+\epsilon-4\theta)}
\ll q_w^{-(1+\epsilon-4\theta)}$ and $2(1-4\theta)>1$.
Individual exceptional sums converge as well. Comparing the resulting
absolutely convergent series with the truncated sum proves
\eqref{eq:coeffbounds}. The same estimates hold after deletions.
The second moments follow by Cauchy--Schwarz.
\end{proof}

Let $B$ tend to infinity through a sequence, and let $u=u(B)\to\infty$.
For each $B$ take a finite family of functions $\chi_i$
of modulus at most one, of modulus one on the ideals supported in $S_f$,
satisfying $\chi_i(\mathfrak m\mathfrak n)
=\chi_i(\mathfrak m)\chi_i(\mathfrak n)$ without a coprimality condition.
One may include a common factor $(\mathrm N\mathfrak n)^{-\sqrt{-1}T}$ in them.
Let $w_i\ge0$ with $\sum_iw_i\le2$. For a fixed real, even smooth function
$W$ supported on $[-1,1]$ with $\int W^2=1$ write
\[
 F_i(c,x)=\sum_{\mathfrak n}
   \frac{c(\mathfrak n)\chi_i(\mathfrak n)}
        {\sqrt{\mathrm N\mathfrak n}}\,
       W\big(B(x-\log\mathrm N\mathfrak n)\big).
\]
Set $s(k)=\sum_{w\in S_f}k_w\log q_w$,
$z_i(k)=\prod_{w\in S_f}\chi_i(w)^{k_w}$.
For two families of functions $f_i,g_i$ on $\R$ define
\[
 {\cal P}(f,g)(k,t)=B\int_0^1\sum_i w_i z_i(k)
       f_i(x-s(k))\overline{g_i(x)}\,dh,\qquad x=u+t+h .
\]

Write $F(c)$ for the family $F_i(c,\cdot)$. Define the long mean
$L={\cal P}(F(\mathfrak a_P),F(\mathfrak b_S))$. For $j=1,2$ define
\[
       (\mathcal R_j f)_i(x)=\varepsilon_{j,i}
                  \overline{f_i(\kappa_j-x)},\quad
                |\varepsilon_{j,i}|\le1,\quad \kappa_j\in\R .
\]
The short mean is $M={\cal P}(\mathcal R_1 F(\mathfrak a_P),
\mathcal R_2 F(\mathfrak b_S))$. The two centers $\kappa_j$ may differ
and depend on $B$, but each must work throughout its family.

We now state the sufficient hypotheses. Define
\[
 \mathcal D=\prod_{w\in P} A_w\prod_{w\in S_f} B_w^*,
 \qquad
 \mathcal E=\prod_{w\in P} A_w^*\prod_{w\in S_f} B_w .
\]
Choose $C_0>2$ so large that $|t|,|t-s(k)|\le C_0-2$ on
$E_3+[\mathcal E]$. For some fixed $C>0$ write $Z=B^C$ and assume
$\exp(\kappa_j-u+C_0)\le Z$ for both $j$. Assume orthogonality
in the form \eqref{eq:ortho} for all \emph{distinct ideals} of
norms at most $Z^2$.
\begin{equation}\label{eq:ortho}
 \left|\sum_i w_i\chi_i(\mathfrak m)
               \overline{\chi_i(\mathfrak n)}\right|\le Q^{-1},
                    \qquad Q\ge B Z^4.
\end{equation}
Even distinct ideals with equal norm are covered by this assumption.
For $k\in\Z^{S_f}$ put
$R_\pm(k)=\prod_{w\in S_f}w^{\max(\pm k_w,0)}$.

\begin{proposition}\label{prop:twist}
Assume $a_w=a'_w$ at all but finitely many places of residue degree one.
Assume also the conditions of this subsection: those on $\mathfrak a,\mathfrak b$
at the bad places, those on the characters $\chi_i$, the weights $w_i$ and the
coefficients $\varepsilon_{j,i}$, the scale conditions on $Z$, $\kappa_j$ and $Q$
with \eqref{eq:ortho}, and $u(B)\to\infty$. Suppose the same family and sequence satisfy
both estimates below.
\begin{enumerate}
\item For $(c,j)=(\mathfrak a,1),(\mathfrak b,2)$ and
$|x-u|\le C_0$,
\begin{equation}\label{eq:nearreflect}
  \sum_i w_i \big| F_i(c,x)-(\mathcal R_j F(c))_i(x)\big|^2
                    \le B^{-8}.
\end{equation}
\item On $E_2$, $L$ differs by $o(1)$ from the following diagonal.
Expand the two waves with variables $\mathfrak n,\mathfrak m$ in that
order. Retain only
$R_+(k)\mathfrak n=R_-(k)\mathfrak m$ and replace the entire factor
$\sum_i w_i z_i(k)\chi_i(\mathfrak n)\overline{\chi_i(\mathfrak m)}$
there by $1$.
\end{enumerate}
Then $a_v=a'_v$ and $d_v=d'_v$.
\end{proposition}
\begin{proof}
We verify the conditions of Proposition~\ref{prop:finitecompare}.
Bounds with a factor $Z^\epsilon$ hold for every $\epsilon>0$, with
constants depending on it. We decrease $\epsilon$ in intermediate
estimates to absorb logarithms or fixed multiples in the exponent.

\proofstep{Reflection and deletions}
Write $J={\cal P}(F(\mathfrak a),F(\mathfrak b))$ and $\widetilde J$
for the analogous pairing after applying $\mathcal R_1,\mathcal R_2$
to the two undeleted waves. Then
\[
              L=\mathcal D J,\qquad M=\mathcal E\widetilde J.
\]
In fact multiplying an Euler series by a monomial $h X^l$ at $w$
replaces the corresponding wave $f_i(x)$ by
$h r_w^l\chi_i(w)^l f_i(x-l\log q_w)$.
In the first slot this acts by $h r_w^l X_w^l$ and in the second by
$\bar h r_w^l Y_w^{-l}$, by the definition of the two shifts. Applying
reflection to the wave after this change reverses the translation
and conjugates the scalar. Since $|\chi_i(w)|=1$ on $S_f$, this
interchanges each operator with its star. Taking the local inverse
polynomials gives the two identities exactly.

For $|x-u|\le C_0-1$ each reflected wave involves only ideals of norm
$\le Z$. Its weighted squared norm over $i$ is
$O_\epsilon(Z^\epsilon+Q^{-1}Z^{1+\epsilon})$ by
\eqref{eq:ortho} and \eqref{eq:coeffbounds}. Indeed we first drop
$|\varepsilon_{j,i}|^2\le1$. The equal ideals contribute at most a
constant times the second moment. For the rest use
\[
    \sum_{\mathrm N\mathfrak n\le Z}
       |c(\mathfrak n)|/\sqrt{\mathrm N\mathfrak n}
     \ll_\epsilon Z^{1/2+\epsilon}
\]
by Cauchy--Schwarz and the ideal count.

By \eqref{eq:nearreflect} the original waves satisfy the same
$O_\epsilon(Z^\epsilon)$ squared-norm bound. Subtracting the pairings
one slot at a time and applying Cauchy--Schwarz shows that
$J-\widetilde J=O_\epsilon(B^{-3}Z^\epsilon)$ on $E_3+[\mathcal E]$.
The reversal formulas in Lemma~\ref{lem:means} give
$\Phi\mathcal D=\Psi\Theta\mathcal E$. Since
$E_1+[\Psi]+[\Theta]+[\mathcal E]\subset E_3+[\mathcal E]$, we get
$\Phi L-\Psi\Theta M=o(1)$ on $E_1$.

\proofstep{Long mean}
In the prescribed diagonal $k_w>0$ forces $w\mid\mathfrak m$,
and $k_v<0$ forces $v\mid\mathfrak n$. The corresponding coefficients
vanish. At $k=0$ the diagonal uses precisely the coefficients $c_n$ of
$C_S$. Setting $y=B(x-\log n)$ gives for its value
\[
                 \int_{-1}^1 W(y)^2 I(u+t-y/B)\,dy .
\]
Endpoint conventions are immaterial under the integral. By
Proposition~\ref{prop:windowlimit} this differs from $I(u+t)$ by
$o(1)$, since the convergence holds on the entire tail.

\proofstep{Short mean}
For $(k,t)\in E_3$ let $\beta_k=\kappa_2-\kappa_1-s(k)$. The expanded
sum has the form
\[
 M(k,t)=\sum_i w_i\zeta_i
      \sum_{\mathfrak n,\mathfrak m} W_{\mathfrak n,\mathfrak m}
      \overline{\chi_i(\mathfrak n)}\chi_i(\mathfrak m),
               \qquad |\zeta_i|\le1 .
\]
Indeed $\zeta_i=z_i(k)\varepsilon_{1,i}\bar\varepsilon_{2,i}$.
The two ideals have norms $\le Z$ prime to $p$. By Cauchy--Schwarz
in $h$ and the two support conditions,
\begin{align}
 |W_{\mathfrak n,\mathfrak m}|
   &\le\frac{|\mathfrak a_P(\mathfrak n)\mathfrak b_S(\mathfrak m)|}
               {\sqrt{\mathrm N\mathfrak n\,\mathrm N\mathfrak m}},
                  \notag\\
 W_{\mathfrak n,\mathfrak m}\ne0
   &\ \Longrightarrow\
  |\log(\mathrm N\mathfrak m/\mathrm N\mathfrak n)-\beta_k|\le 2/B .
                                                   \label{eq:ratio}
\end{align}
Cauchy--Schwarz over $i$ followed by \eqref{eq:ortho} on products gives
\[
 |M(k,t)|^2\ll
 \sum_{\mathfrak m\mathfrak n'=\mathfrak m'\mathfrak n}
     |W_{\mathfrak n,\mathfrak m}W_{\mathfrak n',\mathfrak m'}|
        +O_\epsilon(Q^{-1}Z^{2+\epsilon}).
\]
Here $\sum |W_{\mathfrak n,\mathfrak m}|\ll_\epsilon Z^{1+\epsilon}$
by the previous first-moment estimate. The phase $\zeta_i$ has
disappeared, so this bound needs no cancellation of root numbers.

Write $\mathfrak n=\mathfrak d\mathfrak r$ and
$\mathfrak m=\mathfrak d\mathfrak s$ with coprime remaining ideals.
In an equal-ratio pair the remaining ideals are the same by unique
factorization of ideals. The first sum is therefore at most
\[
 \sum_{\mathfrak r,\mathfrak s}^{*}
 \frac1{\mathrm N\mathfrak r\,\mathrm N\mathfrak s}
 \left(\sum_{\mathfrak d}
 \frac{|\mathfrak a_P(\mathfrak d\mathfrak r)
            \mathfrak b_S(\mathfrak d\mathfrak s)|}
      {\mathrm N\mathfrak d}\right)^2 .
\]
The star retains the band in \eqref{eq:ratio} on $\mathfrak r,\mathfrak s$
and coprimality of their norms to $p$. Products with $\mathfrak d$
have norms $\le Z$. By \eqref{eq:coeffbounds}, Cauchy--Schwarz first
in $\mathfrak d$ with weight $1/\mathrm N\mathfrak d$, then in all
three ideals, bounds this by
\[
     O_\epsilon\left(Z^\epsilon
        \left(\sum_{\mathfrak r,\mathfrak s}^{*}
               \frac1{\mathrm N\mathfrak r\,\mathrm N\mathfrak s}
        \right)^{1/2}\right).
\]
In detail, the first application leaves $|\mathfrak b_S(\mathfrak d
\mathfrak s)|^2$ under the three harmonic weights, up to $O_\epsilon(Z^\epsilon)$
as a factor. The second uses its fourth moment, summing over
$\mathfrak d\mathfrak s$ with at most the ideal divisor count as
multiplicity. The remaining harmonic sums in individual ideals are
$O_\epsilon(Z^\epsilon)$ by the ideal count.

Put $H=B^{1/4}$. Suppose there are no positive integers $a,b<H$ prime
to $p$ for which $|\log(a/b)-\beta_k|\le 2/B$.
In the starred sum the larger norm is then at least $H$.
Split this larger norm into dyadic ranges $[D,2D)$ starting at $H$.
For a fixed smaller norm and fixed choice of larger coordinate, the band
allows $O(1+D/B)$ integer values there, since its endpoints have ratio
$e^{4/B}$. Using the ideal count again and summing harmonically over
the smaller norm bounds the starred mass by
$O_\epsilon(Z^\epsilon(H^{-1}+B^{-1}))$. Thus $M(k,t)=o(1)$
whenever no such $a,b$ exist, by choosing $\epsilon$ small relative to $C$.

Finally suppose $a/b$ and $a'/b'$ of these small heights exist for two
indices. The difference $\beta_k-\beta_{k'}=s(k')-s(k)$ equals
$\log(r/s)$ for fixed positive integers $r,s$, and the $p$-adic
valuation of $r/s$ is $D(k')-D(k)$. The positive integers $ab's$ and
$a'br$ have logarithms differing by at most $4/B$, and both are at most
$\max(r,s)H^2$. Their difference is $O_{r,s}(H^2/B)=o(1)$, so they
are equal for large $B$. Taking valuations gives $D(k')=D(k)$.
Finiteness of $E_3$ gives the required separation for every pair at
once. This proves the third condition and completes the proof.
\end{proof}

The scale requirements are compatible.

\begin{lemma}\label{p2:lem-scales}
Fix integers $k\ge1$ and $\ell>16k^2+2$, and let $B^\ell\le Q\le2B^\ell$,
$u=(2\ell-2k^2)\log B$ and $|\kappa_j-2\log Q|\le k^2\log B$. Then for large
$B$, $Z=B^{4k^2}$ satisfies $\exp(\kappa_j-u+C_0)\le Z$ and $Q\ge BZ^4$.
\end{lemma}
\begin{proof}
$\kappa_j-u+C_0\le3k^2\log B+2\log2+C_0<4k^2\log B$ for large $B$, and
$Q\ge B^\ell\ge B^{1+16k^2}=BZ^4$.
\end{proof}

These choices leave a substantial range of long sums beyond
\eqref{eq:ortho}. Neither the diagonal estimate for those sums nor the
reflection estimate for the two original systems follows just from
the numerical inequalities.

\subsection{Approximate reflection from functional equations}\label{c01:reflection}

\sectionopening{In this subsection, we derive the approximate reflection
\eqref{eq:nearreflect} of Proposition~\ref{prop:twist} from functional
equations of the twisted Dirichlet series $L_i$, a bound in a strip, and a
condition on the phase on the center line (Proposition~\ref{prop:wave}).
Moving the contour of integration close to the left edge of the strip lets
us work with a weak density estimate near its right edge.}
We retain the conductor dependence because the height may be much
smaller than a power of the conductor.

Use the scales $k,\ell,B,Q,u,Z$ just described, with $\ell$ sufficiently
large depending on the fixed constants below. Assume \eqref{eq:ortho}
up to norms $Y=\sqrt Q$ in place of $Z^2$. For either coefficient
system $c$ put
\[
         L_i(s)=\sum_{\mathfrak n}
                  c(\mathfrak n)\chi_i(\mathfrak n)
                     (\mathrm N\mathfrak n)^{-s}\qquad(\Re s>1).
\]
Any common imaginary shift is included in $\chi_i$. Absolute convergence
follows by dyadic summation and the first-moment estimate above.
Write $\kappa$ for the center for this system.

\begin{proposition}\label{prop:wave}
Fix $1/4\le\eta\le1$, $0<a\le1/16$ and $A\ge1$. Take the scales with
$B^\ell\le Q\le2B^\ell$, $u=(2\ell-2k^2)\log B$, $|\kappa-2\log Q|\le k^2\log B$,
$\exp(\kappa-u+C_0)\le Z$ and $Ze^{1/B}<Y/2$ with $Y=\sqrt Q$,
\eqref{eq:ortho} through norms $Y$, and $\ell>4(2k^2+4A+7)/a$. Assume the
following, with uniform implied constants.
\begin{enumerate}
\item $L_i$ is holomorphic on a neighbourhood of the closed strip
$1/2-\eta\le\Re s\le3/2+\eta$, and $\gamma_i$ is holomorphic on a
neighbourhood of $1/2-\eta\le\Re s\le1/2$, both of polynomial growth in height there.
On $\Re s=1/2-\eta$ one has
\[
 L_i(s)=\gamma_i(s)\overline{L_i(1-\bar s)},\qquad
 |\gamma_i(s)|\ll Q^{2\eta}\big(B(1+|\Im s|)\big)^A .
\]
\item On $1/2+\eta-a\le\Re s\le3/2+\eta$ one has
\begin{equation}\label{eq:strip}
                |L_i(s)|\ll Q^{a/4}\big(B(1+|\Im s|)\big)^A .
\end{equation}
\item On the center line $|\gamma_i(1/2+it)|=1$. For $|t|\le B^2$,
$\gamma_i(1/2+it)=e^{-i\theta_i(t)}$ with a real differentiable
phase satisfying $|\theta_i'(t)-\kappa|\le B^{-8}$.
\end{enumerate}
Then \eqref{eq:nearreflect} holds for $c$ with
$\varepsilon_i=\gamma_i(1/2)$ for all sufficiently large $B$.
\end{proposition}

\begin{proof}
\proofstep{Truncation} Take a smooth real cutoff $\rho$ on the positive half-line, equal to one
up to $1/2$ and zero from one onwards, $0\le\rho\le1$. Set
\[
 P_i(s)=\sum_{\mathfrak n}c(\mathfrak n)\chi_i(\mathfrak n)
          (\mathrm N\mathfrak n)^{-s}\rho(\mathrm N\mathfrak n/Y).
\]
On $\Re w=1/2+\eta$ we have
\begin{equation}\label{eq:cut}
 L_i(w)-P_i(w)\ll Q^{-a/4}(B(1+|\Im w|))^A .
\end{equation}
In fact the Mellin transform
$\widehat\rho(z)=\int_0^\infty \rho(x)x^z\,dx/x$
is $-z^{-1}\int_0^\infty \rho'(x)x^z\,dx$ by parts for $\Re z>0$.
The latter is meromorphic with sole pole at zero of residue one and
rapid decay in bounded vertical strips, by repeated integration by
parts. Mellin inversion, namely Fourier inversion in $\log x$, writes
$P_i(w)$ as the integral of
$L_i(w+z)Y^z\widehat\rho(z)\,dz/(2\pi i)$ on $\Re z=1$.
Shift to $-a$ crossing the residue $L_i(w)$.
The strip assumption bounds the new integral by
$O(Q^{a/4}Y^{-a}(B(1+|\Im w|))^A)$, proving \eqref{eq:cut}.

\proofstep{The functional equation} Write $\mathcal W(z)=\int_\R W(y)e^{-zy}\,dy$.
For $|x-u|\le C_0$, Fourier inversion gives
\[
 F_i(c,x)=\frac{1}{2\pi i B}
     \int_{\Re z=1} L_i(1/2+z)\mathcal W(z/B)e^{zx}\,dz .
\]
Here and below all lines are oriented upwards.
Shift this integral to $\Re z=-\eta$. The transform is entire with
$|\mathcal W(z/B)|\ll_N(1+|\Im z|/B)^{-N}$ on all these lines by
integration by parts. Thus all shifts are justified by the polynomial
growth assumptions. Apply the equation and replace
$\overline{L_i(1/2-\bar z)}$ by $\overline{P_i(1/2-\bar z)}$.
By \eqref{eq:cut} the error is at most a constant times
\[
      e^{-\eta x} Q^{2\eta-a/4} B^{4A}
           \ll Q^{-a/4} B^{2k^2+4A} .
\]
Indeed substitute $\Im z=Bt$ and use $N>2A+2$. Since
$\ell>4(2k^2+4A+7)/a$, this is $O(B^{-7})$.

\proofstep{The phase} The function $\overline{P_i(1/2-\bar z)}$ is entire. Shift the resulting
integral back to $\Re z=0$, using only $\gamma_i$ and the polynomial.
Replace $\gamma_i(1/2+it)$ there by $\varepsilon_i e^{-it\kappa}$.
For $|t|\le B^2$ the error in the factor is at most $B^{-6}$ by
integrating the phase derivative. Everywhere it is at most
$2B^{-6}(1+|t|/B)^6$ by the unit modulus bound.

In the norm
$\|v\|_w^2=\sum_i w_i|v_i|^2$ we have, uniformly in $t$,
\[
          \|(P_i(1/2+it))_i\|_w^2
                     \ll_\epsilon Y^\epsilon+Q^{-1}Y^{1+\epsilon}.
\]
This uses precisely the orthogonality through $Y$ and the coefficient
bounds, as for the short waves. The integral triangle inequality and
rapid decay of $\mathcal W$ give total error
$O_\epsilon(B^{-6}Y^\epsilon)$ in this norm, plus $O(B^{-7})$ from the
first replacement. Since $\ell$ is now fixed, take $\epsilon$ so small
that the error is $O(B^{-5})$.

\proofstep{Conclusion} The remaining integral is exactly
\[
 \varepsilon_i\overline{\sum_{\mathfrak n}
    \frac{c(\mathfrak n)\chi_i(\mathfrak n)}
         {\sqrt{\mathrm N\mathfrak n}}\rho(\mathrm N\mathfrak n/Y)
        W\big(B(\kappa-x-\log\mathrm N\mathfrak n)\big)} .
\]
Indeed Fourier inversion gives $W(B(x-\kappa+\log\mathrm N\mathfrak n))$,
which equals the displayed real weight by evenness.
On the support of the wave the norm is at most $Ze^{1/B}<Y/2$, so the cutoff
is one. Squaring the error norm proves the assertion.
\end{proof}

When $\eta=1$ the strip in \eqref{eq:strip} is contained in
$\Re s\ge23/16$, so absolute convergence suffices. For the first system
we can take $a=\delta/4$ and $\eta=1/2-a$ for $0<\delta\le1/4$
if the left boundary $\Re s=a$ is available. The required small-power
bound then starts at $1-\delta/2$. We will obtain it by discarding a
small number of prime moduli.

\subsection{Choosing the twists and estimating the long mean}\label{c01:family}

\sectionopening{In this subsection, we construct the families of twists
\eqref{eq:archtype} with the orthogonality \eqref{eq:ortho}
(Lemma~\ref{lem:family}), prove the diagonal estimate of
Proposition~\ref{prop:twist} for the long mean on average over the moduli,
assuming the additive twist bound \eqref{eq:wilton}
(Proposition~\ref{prop:long}), and deduce the local comparison
(Corollary~\ref{cor:localcompare}). The construction and the averaging
argument use only one analytic estimate on the second sequence.}

Write
$E=F\otimes_\Q\R$, $d=[F:\Q]$, and $\cO_F$ for the ring of integers,
embedded as a lattice in $E$. The estimate we use is
\begin{equation}\label{eq:wilton}
 \sup_{\substack{Y\ge1\\ \xi\in E^*}}
 \left|\sum_{\substack{\mu\in\cO_F\setminus\{0\},\,\mathfrak m\\
                        (\mu)=\mathfrak c\mathfrak m}}
   \frac{\mathfrak b_S(\mathfrak m)}{\sqrt{\mathrm N\mathfrak m}}
       V(\mu/Y)\exp(2\pi i\xi(\mu))\right| <\infty .
\end{equation}
Here $E^*$ denotes the real linear functionals, $\mathfrak m$ runs
over integral ideals, and the bound may depend on the fixed nonzero
integral ideal $\mathfrak c$ and on $V\in C_c^\infty(E^\times)$.
This is a smooth additive twist bound. In particular it concerns the
coefficients with the local factors at $S_f$ already removed.

Use the ordinary absolute values at infinity and set $d_j=1$ or $2$
at a real or complex place. Put
\[
  H=\{t:\textstyle\sum_j d_j t_j=0\},\qquad
  l(z)_j=\log|z_j|-d^{-1}\textstyle\sum_h d_h\log|z_h|
                \quad(z\in E^\times).
\]
At a fixed archimedean place $j_0$ put $\lambda(z)=z_{j_0}/|z_{j_0}|$.
For each sufficiently large prime ideal $\mathfrak q$, write
$Q=\mathrm N\mathfrak q$. Consider ideal characters $\psi$ of modulus
one on the ideals prime to $\mathfrak q$, extended by zero to multiples
of $\mathfrak q$, with
\begin{equation}\label{eq:archtype}
 \psi((z))=\omega(z\bmod\mathfrak q)\lambda(z)e^{i t(l(z))}
 \quad(v_{\mathfrak q}(z)=0),\qquad
                 t\in H^*,\quad \|t\|\le B .
\end{equation}
Here $\omega$ is a character of the residue multiplicative group.
Take a fixed norm on the dual, for example the maximum of the
coordinates of the extension vanishing on the diagonal vector.
The right side must be trivial on global units. It has nontrivial
finite part because $\lambda(-1)=-1$. The twists in the means will be
$\chi(\mathfrak n)=\psi(\mathfrak n)(\mathrm N\mathfrak n)^{-iT}$.

\begin{lemma}\label{lem:family}
For every prime ideal $\mathfrak q\notin S_f$ with $Q=\mathrm N\mathfrak q$,
$B^\ell\le Q\le2B^\ell$, fixed $\ell$ and sufficiently large
$B$, one can choose finite families of \eqref{eq:archtype} with
nonnegative weights of sum at most two, satisfying \eqref{eq:ortho}
through norms $\sqrt Q$. Moreover there is a fixed smooth compactly
supported function $\varphi$ on $H$, with $\varphi(0)=1$, such that
for integral ideals $\mathfrak n,\mathfrak m$ prime to $\mathfrak q$
\begin{align}
 \sum_i w_i \psi_i(\mathfrak n)\overline{\psi_i(\mathfrak m)}
   &=
   \sum_{\substack{z\in F^\times:\ (z)=\mathfrak n/\mathfrak m\\
                    z\equiv1\bmod\mathfrak q}}
        \lambda(z)\varphi(l(z))+O_J(B^{-J})
                                      \label{eq:familykernel}
\end{align}
for every fixed $J$, uniformly in both ideals.
\end{lemma}
\begin{proof}
\proofstep{Units and the class group} The logarithms of units form a full lattice $\Lambda\subset H$, with
kernel $\mu_F$ consisting of roots of unity. It is finite, since bounded
sets of logarithms come from finitely many units, by discreteness in $E$.

To see relative density, for
$s\in H$ take a nonzero integer $z\in\cO_F$ with
$|z_j|\le C e^{s_j}$ for all $j$. Such a point is obtained by
subtracting two points congruent modulo $\cO_F$ in the box of half
those radii. Its volume exceeds the lattice covolume for $C$ sufficiently
large, so integrating the number of translates meeting a point of a
fundamental domain gives an overlap. The absolute norm of $z$ lies
between $1$ and $C^d$, forcing each $|z_j|\gg e^{s_j}$.
The ideal $(z)$ has bounded norm, with only finitely many possibilities.
Fixing one generator for each gives $s$ within bounded distance of
$\Lambda$.

A discrete subgroup of full span is a lattice, since it
contains a lattice generated by a basis and has finitely many points
in its bounded fundamental parallelepiped. The same box argument for
an ideal $\mathfrak a$, of covolume proportional to $\mathrm N\mathfrak a$,
gives $z\ne0$ in it of norm $O(\mathrm N\mathfrak a)$. Thus
$(z)/\mathfrak a$ has bounded norm and represents the inverse class.
This proves finiteness of the class group as well.

\proofstep{The family} Choose $\varphi$ to be the autocorrelation of a real smooth compactly
supported function of squared integral norm one. Its Fourier transform
$\widehat\varphi(t)=\int_H\varphi(x)e^{-it(x)}\,dx$ is nonnegative and
rapidly decreasing. Write $v_\Lambda$ for the covolume in this measure.

For large $\mathfrak q$ reduction is injective on $\mu_F$, by excluding
the divisors of the finitely many nonzero differences. Average uniformly
over all $\omega$ restricting to $\lambda^{-1}$ on $\mu_F$.
Characters on subgroups of a finite abelian group extend, as one can
successively choose an $n$th root of the prescribed value on the $n$th
power of a new generator of order $n$ modulo the subgroup. For this
$\omega$, choose $t_0$ such that
\[
              e^{it_0(l(u))}=\overline{\omega(u)\lambda(u)}
                    \qquad(u\in\cO_F^\times).
\]
This uses a basis of $\Lambda$ and triviality on the kernel.
All choices are $t_0+\Lambda^*$, with $\Lambda^*$ the dual lattice
for periods $2\pi\Z$. Give each such $t$ weight
$\widehat\varphi(t)/v_\Lambda$ before truncation. For every resulting
principal character average uniformly over its extensions to ideals
prime to $\mathfrak q$. The quotient by principal ideals is a subgroup
of the class group, so the same extension argument applies. The average
kills a nonprincipal ratio, since multiplication by a character
nontrivial on its class permutes the extensions.

\proofstep{The kernel} For a principal ratio $(z)$, Fourier series give
\[
  \frac{1}{v_\Lambda}\sum_{t\in t_0+\Lambda^*}
      \widehat\varphi(t)e^{it(x)}
     =\sum_{u\in\cO_F^\times/\mu_F}
          \omega(u)\lambda(u)\varphi(x+l(u)).
\]
Indeed multiply the right side by $e^{-it_0(x)}$ and integrate over a
fundamental domain against each dual character. Unfolding gives the
displayed coefficients and the series converges absolutely by rapid
decay. In dimension zero take covolume one and the single frequency
zero. Substituting $x=l(z)$, multiplying by $\omega(z)\lambda(z)$
and averaging over $\omega$ leaves precisely the sum in
\eqref{eq:familykernel}. In detail, the average of $\omega(uz)$
is zero unless $uz$ reduces to a root of unity $\zeta\in\mu_F$,
in which case it is $\lambda(\zeta)^{-1}$. Thus the selected generator
is $uz/\zeta\equiv1$. Truncating at $\|t\|\le B$ changes the sum by
$O_J(B^{-J})$ uniformly, by rapid decay and the bounded number of
points of a shifted lattice in each unit cube.

\proofstep{Orthogonality} On the support of $\varphi(l(z))$ all $|z_j|$ are within fixed factors
of $(\mathrm N\mathfrak n/\mathrm N\mathfrak m)^{1/d}$. If $z\ne1$
and $z\equiv1\bmod\mathfrak q$, the nonzero integral ideal
$(z-1)\mathfrak m$ is divisible by $\mathfrak q$. Hence
\[
 Q\le|\mathrm N_{F/\Q}(z-1)|\,\mathrm N\mathfrak m
                      \ll \mathrm N\mathfrak n+\mathrm N\mathfrak m .
\]
This is impossible for both norms $\le\sqrt Q$ and large $Q$. Thus
only $z=1$ contributes there, and only on the diagonal. In particular
the total mass is $1+O_J(B^{-J})$ by taking both ideals to be the
unit ideal. Taking $J>\ell+1$ gives \eqref{eq:ortho}, also after the
common imaginary twist.
\end{proof}

\begin{proposition}\label{prop:long}
Assume \eqref{eq:wilton} and \eqref{eq:coeffbounds}. Choose $k$ sufficiently large, then
$\ell>16k^2+2$, and let $B^k\le T\le2B^k$ be common to all the moduli.
Set $Q_0=B^\ell$, $u=(2\ell-2k^2)\log B$. For each prime ideal
$\mathfrak q$ of norm in $[Q_0,2Q_0]$ use Lemma~\ref{lem:family}.
If $L_{\mathfrak q}^{\rm diag}$ denotes the diagonal in
Proposition~\ref{prop:twist}, then on $E_2$
\[
           \sum_{\mathfrak q}|L_{\mathfrak q}-L_{\mathfrak q}^{\rm diag}|
                       \ll B^{\ell-4}.
\]
\end{proposition}
\begin{proof}
\proofstep{The error of the kernel} Fix a translate $(k',t')$ and an integration variable $0\le h\le1$
in the pairing, writing $x=u+t'+h$, $X=e^x$,
$\mathfrak r=R_+(k')$, $\mathfrak s=R_-(k')$.
In particular $Q_0\le X\le Q_0^2$ for large $B$.
The character factor involves the ratio of $\mathfrak r\mathfrak n$
and $\mathfrak s\mathfrak m$, both of norm comparable to $X$. The
norm twist contributes a phase independent of the modulus, equal to
one on equality of ideals. The error of \eqref{eq:familykernel}
summed over these terms and moduli is
$O_{\epsilon,J}(B^{-J}Q_0 X^{1+\epsilon})$ by the first-moment estimates
and $\#\{\mathfrak q\}\ll Q_0$, since each rational prime has at most
$d$ places above it. This is negligible for large $J$ depending on
$\ell$. For ratios involving a multiple of the modulus the average
is zero, and we will keep this exclusion explicitly.

\proofstep{Generators} Only equal ideal classes contribute to the kernel. For each such class
choose a fixed integral ideal $\mathfrak a$ of inverse class, and for
each $\mathfrak n$ choose a generator $\nu$ of
$\mathfrak a\mathfrak r\mathfrak n$ with each
$|\nu_j|\asymp X^{1/d}$. This is possible by the unit lattice in
Lemma~\ref{lem:family}, using a bounded fundamental domain. Different
$\mathfrak n$ give different $\nu$. Take all generators $\mu$ of
$\mathfrak a\mathfrak s\mathfrak m$. Then $z=\nu/\mu$ runs once over
the generators of the ideal ratio. On the support of the kernel the
coordinates $|\mu_j|$ are also comparable to $X^{1/d}$, since both
norms are comparable and $l(z)$ is bounded. For all sufficiently large
moduli $\mathfrak q$ coprime to the fixed ideals, the congruence and
the exclusion of multiples have indicator
\[
          (1-D_{\mathfrak q}(\nu))D_{\mathfrak q}(\mu-\nu),
          \qquad D_{\mathfrak q}(z)=\mathbf1_{z\in\mathfrak q}.
\]
The diagonal to subtract is exactly $\mu=\nu$, with its original
coefficient, including multiples of the modulus. Indeed the smooth
kernel there equals one.

\proofstep{The weight} Put
$Y=X^{1/d}$. Apart from the two coefficients divided by the square
roots of the norms, the weight is a smooth function of
$(\nu/Y,\mu/Y)$ supported, after fixed cutoffs, on a compact subset
of $E^\times\times E^\times$. It consists of
$\lambda(\nu/\mu)\varphi(l(\nu/\mu))$, the phase
$|\mathrm N_{F/\Q}(\nu/\mu)|^{-iT}$, and the two $W$ factors. In the
latter use
$\mathrm N\mathfrak n/X=|\mathrm N(\nu/Y)|/
(\mathrm N\mathfrak a\,\mathrm N\mathfrak r)$ and the corresponding
formula for $\mathfrak m$, with the absolute product of the
archimedean coordinates to their local powers for $|\mathrm N|$.
Thus derivatives through order $j$ are $O_j((1+B+T)^j)$.

The cutoffs are one on all contributing pairs. Expand on a fixed real
box of dimension $2d$ containing the compact support in its interior,
extending periodically. Integration by parts in a coordinate of
largest frequency gives an absolutely convergent Fourier series with
sum of absolute coefficients $O((1+B+T)^{2d+2})$. Multiply by separate
fixed cutoffs in $\nu/Y$ and $\mu/Y$, each in $C_c^\infty(E^\times)$,
supported inside its respective box and equal to one on the projections of the original support. This makes
the expansion exact also outside the box.

\proofstep{A bilinear bound} Each separated term now has a sequence $A_\nu$ supported on the chosen
generators with $\sum_\nu |A_\nu|^2\ll_\epsilon X^\epsilon$ by
\eqref{eq:coeffbounds}, and a sequence $B_\mu$ whose Fourier transform
on the additive lattice $\cO_F$ is uniformly bounded. Indeed the latter
is \eqref{eq:wilton} with $\mathfrak c=\mathfrak a\mathfrak s$ and
a fixed cutoff, up to conjugation and a frequency translation. Every
character of this lattice is the exponential of a real linear
functional, by choosing a basis. Both sequences have support in a ball
of radius $O(Y)$.

For any function $G$ on $\cO_F$ supported in the ball of differences
of this size, Fourier orthogonality gives
\begin{equation}\label{eq:parseval}
 \left|\sum_{\nu,\mu} A_\nu B_\mu G(\mu-\nu)\right|
                \ll \|A\|_2\|G\|_2 .
\end{equation}
To see this, take the Fourier transforms on the dual torus with
normalized measure. Integrating the product of the transforms of $A,G$
and the transform of $B$ at the negative frequency gives the sum by
orthogonality. Use the uniform bound for the last factor and
Cauchy--Schwarz. Orthogonality identifies the two remaining squared
integrals with their squared sequence norms.

\proofstep{Sum over the moduli} Set $E_{\mathfrak q}(z)=D_{\mathfrak q}(z)-\mathbf1_{z=0}$, restricting
difference functions to that ball. The subtracted indicator is
\[
 E_{\mathfrak q}(\mu-\nu)
          -D_{\mathfrak q}(\nu)D_{\mathfrak q}(\mu-\nu).
\]
A nonzero integer in the ball has norm $O(X)=O(Q_0^2)$, hence belongs
to only $O(1)$ of these prime ideals. The ball has $O(X)$ lattice
points by a fixed lattice basis. To sum the absolute values for the
first term, choose unit phases $\epsilon_{\mathfrak q}$ making each
sum nonnegative and use \eqref{eq:parseval} once with
$G=\sum_{\mathfrak q}\epsilon_{\mathfrak q} E_{\mathfrak q}$.
Its norm is $O(\sqrt X)$ by the bounded multiplicity off zero.
For the second term apply \eqref{eq:parseval} separately and sum using
\[
 \sum_{\mathfrak q}\|A D_{\mathfrak q}\|_2^2\ll\|A\|_2^2,\qquad
 \sum_{\mathfrak q}\|D_{\mathfrak q}\|_2^2\ll X+Q_0 .
\]
The first estimate uses $\nu\ne0$ and the second counts zero once per
modulus, on the restricted ball. Cauchy--Schwarz in the modulus again
gives $O_\epsilon(X^{1/2+\epsilon})$.

\proofstep{Conclusion} Restoring the Fourier coefficients, the finitely many ideal classes,
and the factor $B\int_0^1 dh$ proves the claimed bound, since
\[
 B(1+B+T)^{2d+2} X^{1/2+\epsilon}
   \ll B^{1+k(2d+2)+\ell-k^2+2\ell\epsilon}
           \ll B^{\ell-4}
\]
for large fixed $k$ and then sufficiently small $\epsilon$.
\end{proof}

\begin{corollary}\label{cor:localcompare}
Keep the initial degree-one trace agreement, coefficient hypotheses and
\eqref{eq:wilton}. There is $k_0=k_0(F,\bpi)$ such that the following is
assumed for some fixed $k\ge k_0$ and some fixed $\ell\ge\ell_0(k)$, where
$\ell_0(k)$ exceeds $16k^2+2$ and the thresholds of
Proposition~\ref{prop:wave} for both systems. Suppose for every sufficiently large $B$ there
is one $T\in[B^k,2B^k]$ such that outside $O(B^k+B^{\ell/2})$ prime ideals
in the indicated range, Proposition~\ref{prop:wave} applies to both
coefficient systems for the characters of \eqref{eq:archtype}.
Here the constants and strip widths are fixed before choosing $\ell$,
with possibly different $\eta,a,A$ for the two systems,
and the centers for each modulus obey
$|\kappa_j-2\log Q|\le k^2\log B$ independently of the character.
Then the trace and determinant agree at every finite place $v$ lying over
a rational prime all of whose places are good for both systems.
\end{corollary}
We first record a count of prime ideals.

\begin{lemma}\label{p2:lem-dyadic}
For every fixed $\ell>1$, infinitely many dyadic ranges $[Q_0,2Q_0]$
contain the norms of at least $Q_0^{1-1/\ell}$ prime ideals.
\end{lemma}
\begin{proof}
Otherwise the sum of reciprocal
prime norms converges by summing a geometric series. Its Euler product
would imply convergence of the sum of reciprocal ideal norms.
To see the latter diverges directly, dilate a fixed small box inside
$E^\times$ by $R\to\infty$. It contains $\gg R^d$ integers by counting
fundamental parallelepipeds contained in its interior. The resulting
principal ideals have norms comparable to $R^d$, and each ideal
has only boundedly many such generators because ratios of two generators
in the box lie in a fixed compact subset containing finitely many units.
Taking a geometric sequence of $R$ with disjoint norm ranges gives the
divergence.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:localcompare}]
Along the dyadic ranges of Lemma~\ref{p2:lem-dyadic} put $B=Q_0^{1/\ell}$. Since
$\max(k,\ell/2)<\ell-1$, removing exceptional
moduli leaves $\gg B^{\ell-1}$ choices. By Proposition~\ref{prop:long}
summed over the fixed set $E_2$, one of them has all diagonal errors
$O(B^{-3})$. For this modulus Lemma~\ref{lem:family} gives orthogonality
and Proposition~\ref{prop:wave} gives reflection for both systems.
Apply Proposition~\ref{prop:twist}.
\end{proof}

\subsection{The estimates for the cusp form}\label{c01:cuspside}

\sectionopening{In this subsection, we take for $\mathfrak b$ the
coefficients of the standard finite $L$-function of $\bpi$ and prove for it
the additive twist bound \eqref{eq:wilton} (Proposition~\ref{prop:wilt}) and
the hypotheses of Proposition~\ref{prop:wave}
(Proposition~\ref{prop:classical}). Thus in Corollary~\ref{cor:localcompare}
only the first system remains.}

For the second system choose $\mathfrak b$ at every prime to be the
coefficients of the standard finite $L$-function of $\bpi$. The
coefficients at ramified primes are permitted in
Proposition~\ref{prop:twist}. Indeed by the local formula of
Lemma~\ref{lem:factor} with a trivial character, the reciprocal
polynomial has degree at most two and each inverse root has modulus
at most $q_w^\theta$ by \cite[Theorem 1]{BB11}.
The full local factors are retained until the explicit deletions.

\begin{proposition}\label{prop:wilt}
For $\bpi\in\cA_2$ the bound \eqref{eq:wilton} holds whenever $S_f$
contains all the ramified primes of $\bpi$.
\end{proposition}
\begin{proof}
\proofstep{The newform expansion} First normalize the center to be trivial on the positive diagonal at
infinity. We undo this normalization at the end. We use the newform
expansion of Maga \cite[pp.~2--4, 8--10, (25), (28)--(30) and
Proposition 2.1]{Maga}. Take a nonzero smooth newform $\phi$ of a
single archimedean weight in $\bpi$ as there. By
\cite[Proposition 4.8, p.~23]{Maga} it is bounded on $\GL_2(\A)$.
The required Sobolev norms are finite because the vector is smooth in
the cuspidal Hilbert space. Let $y$ be an idele whose finite part
generates $\mathfrak c^{-1}$, and let $x$ have finite part zero.
Writing $\operatorname{tr}:E\to\R$ for the real extension of the
field trace, the expansion reads
\begin{equation}\label{eq:newform}
 \phi\begin{pmatrix}y&x\\0&1\end{pmatrix}
 =\sum_{0\ne\mu\in\mathfrak c}
     \frac{\lambda_\bpi(\mathfrak m)}{\sqrt{\mathrm N\mathfrak m}}\,
       W_\phi(\mu y_\infty)e^{2\pi i\operatorname{tr}(\mu x_\infty)},
             \qquad \mathfrak m=(\mu)\mathfrak c^{-1}.
\end{equation}
The smooth function $W_\phi$ on $E^\times$ is nonzero by the norm
identity in Proposition 2.1 there. Coefficients outside integral
ideals vanish. The different is built into the finite compact subgroups
in this formula.

\proofstep{Hecke eigenvalues} We check the Hecke convention for $\lambda_\bpi$ away from $S_f$.
The coefficient at the unit ideal is one. At an unramified prime
$w$ let $\delta$ generate the local different. The compact subgroup
is conjugated by $\operatorname{diag}(\delta^{-1},1)$, and the local
additive character is trivial on $\delta^{-1}\cO$. Representatives
of the first Hecke operator are
\[
  \begin{pmatrix}\varpi&b/\delta\\0&1\end{pmatrix}
          \quad (b\bmod\varpi),\qquad
  \begin{pmatrix}1&0\\0&\varpi\end{pmatrix}
\]
by the lattice calculation of Section~\ref{sec:sphere} and conjugation.
In the Fourier coefficient of index $\mu$ the first $q_w$ translates
introduce no additive phase if $\mathfrak m$ is integral, since
$\mu y_w b/\delta\in\delta^{-1}\cO$. They replace $\mathfrak m$
by $w\mathfrak m$. The last contributes the central character
$d_w$ and replaces $\mathfrak m$ by $\mathfrak m/w$. Thus, canceling
$\sqrt{q_w}$ from the eigenvalue and the two resulting terms gives
\[
 a_w\lambda_\bpi(\mathfrak m)
    =\lambda_\bpi(w\mathfrak m)+d_w\lambda_\bpi(\mathfrak m/w),
\]
with a nonintegral argument giving zero. Here one may choose the finite
part of $y$ and the archimedean argument freely to test any integral
index with nonzero Whittaker value. Induction on the ideal norm proves
$\lambda_\bpi(\mathfrak m)=\mathfrak b(\mathfrak m)$ for
$\mathfrak m$ prime to $S_f$.

\proofstep{The additive twist bound} Cover the compact support of $V$ by finitely many open sets on each
of which $W_\phi(a_j z)$ is nonzero for a fixed $a_j\in E^\times$.
This is possible by taking any point at which $W_\phi$ does not vanish
and translating multiplicatively. Use a smooth partition to write
$V=\sum_j V_j$ subordinate to the cover. Extend
$V_j(z)/W_\phi(a_j z)$ by zero to a smooth compactly supported function
on $E$. Fourier inversion for the nondegenerate trace pairing writes it
as
\[
        \int_E H_j(r)e^{2\pi i\operatorname{tr}(rz)}\,dr
\]
with $H_j$ rapidly decreasing. Represent $\xi(z)=\operatorname{tr}(z x_0)$.
Set $y_\infty=a_j/Y$ and $x_\infty=x_0+r/Y$ in \eqref{eq:newform},
integrate against $H_j(r)\,dr$, and sum over $j$. For each fixed $y$,
termwise integration is legitimate because the function of $x_\infty$
is smooth on a compact torus. Indeed its expansion has frequencies
in $\mathfrak c$, so its periods contain the trace-dual lattice, and
integration by parts makes the Fourier coefficients absolutely summable.
The sum with coefficients $\lambda_\bpi$ is consequently bounded by
$\|\phi\|_\infty\sum_j\|H_j\|_1$, independently of $\xi$ and $Y$.

\proofstep{Deletion and normalization} On $\mathfrak c$ the multiplier deleting $S_f$ is
$\prod_{w\in S_f}(1-\mathbf1_{\mu\in w\mathfrak c})$. It has a finite
Fourier expansion modulo $(\prod_{w\in S_f}w)\mathfrak c$, each
character extending to a real linear phase on $E$. Each resulting
sum satisfies the same estimate with a shifted $\xi$.
Finally, if $\bpi'=\bpi|\det|_\A^{it}$ is the representation with
normalized center, returning to $\bpi$ multiplies the desired coefficients
by $(\mathrm N\mathfrak m)^{it}$. Absorb $|\mathrm N(z)|^{it}$ into
$V(z)$ and take out the constant $(Y^d/\mathrm N\mathfrak c)^{it}$
of modulus one. This proves \eqref{eq:wilton}.
\end{proof}

\begin{proposition}\label{prop:classical}
For the second system the three hypotheses of
Proposition~\ref{prop:wave} hold with $\eta=1$, $a=1/16$ and fixed $A$ depending
on $F,\bpi,k$, for all the indicated prime moduli and twists when
$k$ and then $B$ are sufficiently large. One may take
\[
     \kappa=2\log Q+\log C_\bpi +2d\log(T/(2\pi)),
     \qquad C_\bpi=|D_F|^2\mathrm N\mathfrak f_\bpi ,
\]
where $D_F$ is the discriminant and $\mathfrak f_\bpi$ the finite
conductor ideal.
\end{proposition}
\begin{proof}
\proofstep{The twisting character} First extend \eqref{eq:archtype} to a unitary idele class character,
with $\psi_w(\varpi_w)=\psi(w)$ off $\mathfrak q$. For a given idele
multiply by a field element to make its $\mathfrak q$-component a unit,
using an element of valuation one and its powers. Take the ideal
character on the resulting finite ideal, multiply by $\omega^{-1}$
on the residue of the $\mathfrak q$-unit, and by
$\lambda(z)^{-1} e^{-it(l(z))}$ on the archimedean component $z$.
Equation \eqref{eq:archtype} makes this independent of the field element.
The formula gives a continuous character because the valuation is
locally constant. At $\mathfrak q$ it has conductor exponent one,
since $\omega(-1)=-1$ for the large odd residue characteristics here.
It is unramified elsewhere at finite places.

\proofstep{Conductor} At $\mathfrak q$ the original component is spherical. Twisting the
two unramified inducing characters by this character gives a principal
series of conductor exponent two and local factor one by
\cite[\S2.1.6, case (3b), p.~9]{CS}. The ratio of inducing characters
is unchanged, and irreducibility holds by \eqref{eq:strict}.
Unramified twists at the other primes preserve the conductor, since
they act trivially on the determinant of the compact groups defining it.
Their action on the local Euler series simply multiplies the $j$th
coefficient by the $j$th power of the twisting parameter.
Consequently $L_i(s)$ is precisely the standard finite function
$L(s+iT,\bpi\otimes\psi_i)$, with conductor constant $C=C_\bpi Q^2$.
The twist is cuspidal because the determinant is trivial on the
unipotent radical, and its central character is unitary.

\proofstep{Functional equation} Use \cite[\S\S3.1--2, pp.~7--8, (3.1)--(3.4) and (3.8)]{HT}, with
the imaginary normalization removed as in Section~\ref{sec:input}.
The pole-clearing exponent vanishes, since the standard function is
the pairing with the trivial character, of unequal degree. The completion
$C^{s/2}G_i(s)L_i(s)$ is entire of order one, with
\[
 G_i(s)=\prod_{j=1}^{2d}\Gamma_{\R}(s+\mu_{ij}+iT),
 \qquad
 \gamma_i(s)=\epsilon_i C^{1/2-s}
        \frac{\overline{G_i(1-\bar s)}}{G_i(s)},\qquad
                           |\epsilon_i|=1 .
\]
The constant absorbs any phase from translating the completion.
The functional equation gives the equality in Proposition~\ref{prop:wave}.
The gamma list follows from the archimedean local formulas above,
using $\Gamma_\C(s)=\Gamma_\R(s)\Gamma_\R(s+1)$
by \cite[(5.5.5)]{DLMF}. Its shifts have real parts bounded above
independently of $B$ and bounded below by $-\theta$. Indeed twisting
adds fixed angular weights and purely imaginary radial exponents of
size $O_F(B)$. The latter bound follows directly from the norm on
$t$ in \eqref{eq:archtype}. Thus $|\Im\mu_{ij}|\ll_{\bpi,F}1+B$.
In particular the numerator gamma factors are holomorphic for
$\Re s\le1/2$, and the reciprocal denominator is entire.

\proofstep{Growth} For $\Re s=-1/2$ the absolute values of the imaginary arguments of
corresponding gamma factors agree. Stirling's expansion
\cite[(5.11.1)]{DLMF} cancels the exponential factors and leaves at
most a fixed polynomial in $1+B+T+|\Im s|$. On bounded arguments use
continuity, since the numerator stays in a closed right half-plane
strictly inside $\Re s>0$. More precisely the ratio for one real gamma
factor is $O(1+|\Im s+T+\Im\mu_{ij}|)$ because the real parts of the
arguments differ by two. Thus the required bound with $Q^2$ holds
with $A$ depending on $k$ as well as $F,\bpi$, fixed before $\ell$.
The same argument gives polynomial growth on the intervening strip.

The function $L_i$ itself is entire of finite order, since the reciprocal
gamma factors are entire of order at most one. Indeed in the product
\cite[(5.8.2)]{DLMF} for $1/\Gamma(z)$, on $|z|\le R$ for $R\ge2$,
the factors through $2R$ contribute $\exp(O(R\log R))$ by the triangle
inequality and the tail contributes
$\exp(O(\sum_{n>2R}R^2/n^2))=\exp(O(R))$. On $\Re s=5/2$ it is bounded
by absolute convergence and on $\Re s=-1/2$ it is polynomially bounded
by the functional equation at $3/2$. To obtain polynomial growth
throughout, divide by a sufficiently high power of $s+2$ so both
boundaries are bounded. Multiply by $e^{\delta s^2}$, $\delta>0$.
Order at most one gives decay on the horizontal ends of expanding
rectangles. The maximum principle and then $\delta\downarrow0$ give
the required assertion. The strip estimate \eqref{eq:strip} is
immediate for $\eta=1$.

\proofstep{The phase} Finally $|\gamma_i|=1$ on the center line. Logarithmic differentiation
along it gives for the phase of Proposition~\ref{prop:wave}
\[
  \theta_i'(t)=\log C+2\Re\frac{G_i'}{G_i}(1/2+it)
           =\log C+2d\log(T/(2\pi))+O_{\bpi,F}((1+B^2)/T)
                   \qquad(|t|\le B^2).
\]
For each factor the last equality uses
$2\Gamma_\R'(z)/\Gamma_\R(z)=-\log\pi+\Gamma'(z/2)/\Gamma(z/2)$
and \cite[(5.11.2)]{DLMF}. All arguments have imaginary part
$T+O_{\bpi,F}(1+B^2)$, in sectors bounded away from the negative real
axis. The error is $\le B^{-8}$ for $k>10$ and sufficiently large $B$.
Also $|\kappa-2\log Q|\le k^2\log B$ when $k$ is large compared with
$d$. The center is independent of the character.
\end{proof}

Thus in Corollary~\ref{cor:localcompare} the remaining family of
equations and phase bounds is required only for $\mathfrak a$.
Neither the finite conductor calculation nor the proof of the additive
bound assumes the desired equality at $v$.

\subsection{Continuation before trace agreement}\label{sec:pretrace}

\sectionopening{In this subsection, we drop the degree-one trace agreement,
prove moment bounds for the coefficients (Lemma~\ref{lem:fourth}), and show
under the reflection hypothesis that the products \eqref{eq:reflection}
continue holomorphically slightly to the left of $\Re s=1$
(Proposition~\ref{prop:continuefirst}). These results are used in
Subsections~\ref{sec:correlate}--\ref{c01:phases}.}

Keep any system $\mathfrak a$ of the stated local
type, with two unit roots outside finitely many places. In this
subsection and through Theorem~\ref{thm:phases} we drop the
degree-one agreement of Lemma~\ref{lem:upgrade}.
Keep $\mathfrak b$ equal to the standard coefficients of $\bpi$
and $\theta=7/64$.

\begin{lemma}\label{lem:fourth}
The bounds \eqref{eq:coeffbounds} hold in this generality.
On $\Re z>0$ the functions
\[
 P(z)=\sum_{w\notin S}\frac{\log q_w}{q_w^{1+z}},
 \qquad
 P_2(z)=\sum_{w\notin S}
                    \frac{|a_w|^2\log q_w}{q_w^{1+z}}
\]
converge absolutely. After subtracting $1/z$ each extends
holomorphically across every point of the imaginary axis. Moreover
\begin{equation}\label{eq:abel4}
 \limsup_{x\downarrow0}
        x\sum_{w\notin S}\frac{|a_w|^4\log q_w}{q_w^{1+x}}<\infty .
\end{equation}
For $P,P_2$ and any fixed $h>0$, the sums of the respective weights
at $z=0$ over $u<\log q_w\le u+h$ tend to $h$.
They have the same limits if restricted to degree one, and the
continuation of $P_2$ across the imaginary axis holds for its restriction
to residue degree one, since the higher-degree parts converge absolutely
for $\Re z>2\theta-1/2$.
\end{lemma}
\begin{proof}
\proofstep{Self-pairs} Use the incomplete self-pairs for $\bpi$, for the trivial character
and, when it is cuspidal, for the adjoint lift of $\bpi$, enlarging
$S$ to include all exceptional places. All have a simple pole at one,
no other pole on $\Re s\ge1$ and no zero there
\cite[\S3.2, (3.6)--(3.8)]{HT},
\cite[p.~1, paragraph before Remark 1.2]{HB}. Opposite norm twists
cancel. Every deleted local pair factor is regular and nonzero on
this half-plane by \eqref{eq:factor} and \eqref{eq:strict}.

For each such self-pair $B$, the coefficients of $-B'/B$ are
nonnegative. At $w^j$ they are the squared modulus of a power sum
times $\log q_w$ by the local logarithm. The Dirichlet series
converges absolutely on $\Re s>1$. Indeed take a real $s_0$ far to
the right and expand $-B'/B$ at $s_0$ in $s_0-s$. The Taylor radius
is at least $s_0-1$. At any real $1<s<s_0$ interchange the nonnegative
Taylor and Dirichlet sums. The inner exponential series recovers the
Dirichlet term at $s$.

\proofstep{Continuation and interval limits} The terms with $j\ge2$ converge normally on a neighborhood of
$\Re s\ge1$. The parameters for $\bpi$ have modulus $\le q_w^\theta$,
those for its adjoint when used have modulus $\le q_w^{2\theta}$
by the ratio formula in \cite[Proposition 3.3]{GJ}. The contribution
at $w$ for $\sigma=\Re s$ close to one is
$O((\log q_w)q_w^{-2(\sigma-4\theta)})$, summable since
$2(1-4\theta)>1$. This proves the continuation assertions.
The interval limits follow from the positive measure argument
of Proposition~\ref{prop:windowlimit} through \eqref{eq:testmeasure}
and the continuous approximations to the indicator, with length $h$
in place of one. That argument uses only positivity and the pole
of residue one after removal of the regular part. The contribution
from residue degrees at least two is summable at $z=0$ by
$2(1-2\theta)>1$.

\proofstep{The fourth moment} If $\bpi$ has a nontrivial self-twist, its spherical parameters have
modulus one by the argument from \cite[\S3.7 and Remark 9.9]{GJ}
in the proof of Theorem~\ref{thm:replace}. Otherwise its adjoint
lift is unitary cuspidal by \cite[Theorem 9.3]{GJ} (cuspidality unless
$\bpi$ is monomial is restated in \cite[Introduction]{KS}); it has trivial
central character and is therefore unitary. Its trace at
good places is $|a_w|^2-1$, since the contragredient is the conjugate
and the adjoint removes the scalar line. Apply the preceding self-pair
bound to the square of this trace and use
$|a_w|^4\le 2+2(|a_w|^2-1)^2$. This proves \eqref{eq:abel4} and
absolute convergence of $\sum |a_w|^4 q_w^{-1-\epsilon}$.
The terms of index $j\ge2$ in the fourth moment Euler product for
$\mathfrak b$ at $w$ are bounded in sum by a constant times
$q_w^{-2(1+\epsilon-4\theta)}$ by the local coefficient estimate.
This gives \eqref{eq:coeffbounds}. Finitely many omitted places
affect none of the conclusions.
\end{proof}

\begin{definition}\label{p2:def-reflection}
The \emph{reflection hypothesis} is the set of hypotheses of
Corollary~\ref{cor:localcompare} on the \emph{first} family alone: for one
fixed pair $k\ge k_0$, $\ell\ge\ell_0(k)$ as in that corollary and each
sufficiently large real $B$, Proposition~\ref{prop:wave} applies to the first
system at one common height, with at most $O(B^k+B^{\ell/2})$ exceptional
moduli and the stated bounds on the centers. No trace condition is included.
\end{definition}

\begin{proposition}\label{prop:continuefirst}
Assume the reflection hypothesis. For every good $v$ over a sufficiently
large rational prime, one can choose $S$ as in
Lemma~\ref{lem:means} so both products in \eqref{eq:reflection} extend
holomorphically to $\Re s>1-\delta_v$ for some $\delta_v>0$.
Here $C_S$ is defined by the same product as before and initially
converges absolutely on $\Re s>1$.
\end{proposition}
\begin{proof}
\proofstep{Choice of the modulus} Convergence follows from Lemma~\ref{lem:fourth} by Cauchy--Schwarz
for the first terms and the local estimates for higher terms. Use
the notation $I(u)$ of Proposition~\ref{prop:windowlimit} without
assuming a limit. Include in $S$ all bad factors, $P$ and all places
where the local factors of $C_S$ might differ from one by more than
$1/2$ on $\Re s\ge7/8$. Only finitely many are required by
$|a'_w|\le2$ and the bound $q_w^\theta$.

Use the fixed pair $(k,\ell)$ given by the reflection hypothesis, with
$k\ge k_0$ and $\ell\ge\ell_0(k)$ for both systems. Every sufficiently large $u$ is obtained as
$u=(2\ell-2k^2)\log B$.
Lemma~\ref{lem:fourth} with $h=\log2$ gives $\gg B^\ell/\log(B^\ell)$
prime ideals in $[B^\ell,2B^\ell]$ in norm. After excluding the bad
moduli, Proposition~\ref{prop:long} and the two cusp-form estimates
therefore give a modulus with all diagonal errors $O(B^{-3})$ and both
reflections, as in Corollary~\ref{cor:localcompare}.

\proofstep{A power saving} We need a positive power saving. In the proof of
Proposition~\ref{prop:twist} the first error is
$O_\epsilon(B^{-3}Z^\epsilon)$. In the short mean the square of
each entry off the selected degree is bounded by
\[
     O_\epsilon\big(Z^\epsilon B^{-1/8}+Q^{-1}Z^{2+\epsilon}\big)
\]
by the estimate with $H=B^{1/4}$, since all entries admitting the
small fractions have the same degree. For the long mean, replacing
the smoothed diagonal by $I(u+t)$ changes it by at most the absolute mass
in the two endpoint intervals of logarithmic width $2/B$.
With $X=e^u$, each interval contains
$O_\epsilon(X^\epsilon(1+X/B))$ ideals by the ideal count.
Cauchy--Schwarz with the second moment of $\mathfrak b$ and the
pointwise bound on $\mathfrak a$ gives an error
$O_\epsilon(X^\epsilon Z^\epsilon(B^{-1}+X^{-1})^{1/2})$. As $X,Z$ are fixed
powers of $B$ and $\ell>16k^2+2$, all errors are $O(e^{-\delta_v u})$
for some $\delta_v>0$.

\proofstep{The identities} Repeat the finite algebra of Proposition~\ref{prop:finitecompare}
through the equality of $L_u(0,jy)$ and $M'_u(0,jy)$ up to errors,
where $y=\log q_v$. If the selected degree is nonzero, all three
$I(u+jy)$ are of error size. Otherwise evaluate at
$(-j\mathbf e_v,0)$ as there, keeping the three values distinct.
The identities of Lemma~\ref{lem:means} give
\begin{align*}
         a'_v I(u)-a_v I(u+y)&=O(e^{-\delta_v u}),\\
         d'_v I(u)-d_v I(u+2y)&=O(e^{-\delta_v u}).
\end{align*}
These hold in both cases and for every sufficiently large real $u$.
No limit of $I$ has entered this argument.

\proofstep{Continuation} For $\Re z>0$, absolute convergence gives
\[
   \int_{\R} I(u)e^{-zu}\,du
          =\frac{e^z-1}{z}\, C_S(1+z)
\]
by integrating from $\log n-1$ to $\log n$. Each displayed
difference has a transform holomorphic for $\Re z>-\delta_v$
since it vanishes sufficiently far to the left. Shifting $u$ by
$jy$ inserts $q_v^{jz}$. The factor $(e^z-1)/z$ vanishes
at $2\pi i n$ for nonzero integral $n$. Repeat the estimates with
a fixed positive irrational width $h$, for example $\sqrt2$,
in place of one. Indeed replace the pairing integral over $[0,1]$
by one over $[0,h]$ and increase $C_0$ by $h+1$. The support,
Fourier and norm estimates are unchanged up to fixed constants,
the endpoints become $u,u+h$, and the diagonal now uses
$u<\log n\le u+h$. The factors for the widths $1$ and $h$ have no common zero.
Dividing by either wherever it is nonzero gives the required
continuations, using the smaller saving. They agree on overlaps
by the cross-multiplied identities and analytic continuation.
\end{proof}

\subsection{From correlation to equality}\label{sec:correlate}

\sectionopening{In this subsection, we show under the reflection hypothesis,
or only the continuations of Proposition~\ref{prop:continuefirst}, that a
correlation of the first system with the traces $a_w$ forces either
agreement up to a twist $q_w^{i\gamma}$ at almost all places or the opposite
relation \eqref{eq:opposite} (Theorem~\ref{thm:correlation}), and we prove
the truncated moment bound \eqref{eq:trunc}. Theorem~\ref{thm:correlation}
is used in Subsection~\ref{c01:phases}.}

Write $t_w=a'_w$ and put
\[
 [c]_{u,h}=\sum_{\substack{w\notin S,\ f_w=1\\
                           u<\log q_w\le u+h}}\frac{\log q_w}{q_w}c_w ,
 \qquad
 R(z)=\sum_{\substack{w\notin S\\ f_w=1}}
          \frac{t_w\overline{a_w}\log q_w}{q_w^{1+z}}
                      \qquad(\Re z>0).
\]
A finite change of $S$ has no effect on the limits below.

\begin{lemma}\label{p2:lem-tauber}
Let $\nu$ be a complex measure on $[0,\infty)$ whose variation is dominated
by the measure with masses $(4+|a_w|^2)(\log q_w)/q_w$ at $\log q_w$
\textup{(}$w\notin S$, $f_w=1$\textup{)}. Suppose that, on the imaginary axis,
the transform $\int e^{-zx}\,d\nu(x)$ has only a possible simple pole at zero
of residue $b$. Then $\nu((u,u+h])\to bh$ as $u\to\infty$, for every $h>0$.
\end{lemma}
\begin{proof}
The dominating measure has bounded masses on unit intervals and limits
$5h$ on intervals of length $h$ by Lemma~\ref{lem:fourth}. Subtract $b\,dx$
on $[0,\infty)$, and repeat the Fourier inversion and approximation
argument of \eqref{eq:testmeasure}. The variation bound justifies
both passages to the limit for continuous compactly supported tests.
To replace the interval indicator by a continuous test, the error has
upper limit $O(\epsilon)$ by the dominating interval limits in the
two endpoint intervals of width $2\epsilon$.
\end{proof}

\begin{theorem}\label{thm:correlation}
Assume the reflection hypothesis.
\begin{enumerate}
\item If $\limsup_{x\downarrow0}\Re(xR(x+i\gamma))>0$ at some real
$\gamma$, then for all but finitely many $w$,
\begin{equation}\label{eq:phasematch}
          a'_w=q_w^{i\gamma}a_w,\qquad d'_w=q_w^{2i\gamma}d_w .
\end{equation}
\item Suppose $[|t|^2]_{u,1}\to1$ and
$[t\bar a]_{u,h}$ fails to tend to zero for some $h>0$.
Then either \eqref{eq:phasematch} holds cofinitely for some $\gamma$,
or for some $\gamma$
\begin{equation}\label{eq:opposite}
            [\,|a_w+q_w^{-i\gamma}t_w|^2\,]_{u,1}\longrightarrow0 .
\end{equation}
\end{enumerate}
Both conclusions require only the continuations proved in
Proposition~\ref{prop:continuefirst} in place of the full reflection
hypothesis. In this version take the deletion sets to contain
a common fixed set including all bad and sufficiently small primes,
as permitted by Proposition~\ref{prop:continuefirst}.
\end{theorem}
\begin{proof}
\proofstep{Part~1} Choose a fixed $S$ large enough for every remaining local factor of
$C_S$ to differ from one by at most $1/2$ on $\Re s\ge7/8$. We can
compare it with the corresponding product in
Proposition~\ref{prop:continuefirst} for any $v$ by finitely many local
multiplications or divisions, taking the sets there to contain this
fixed set. These corrections are holomorphic and nonzero near
$\Re s=1$. If \eqref{eq:phasematch} fails at any such $v$ for a given
$\gamma$, at least one of the two differences in \eqref{eq:reflection}
does not vanish at $1+i\gamma$. Division continues $C_S$
holomorphically near that point.

On $\Re z>0$ we have
\begin{equation}\label{eq:residual}
         -\frac{C'_S}{C_S}(1+z)=R(z)+J(z)
\end{equation}
with $J$ holomorphic across the imaginary axis. Indeed expand the
logarithm at each place. Beyond the first term the derivative is
$O((\log q_w) q_w^{-2(1+\Re z-\theta)})$ from the absolutely
majorized local series and its derivative. The omitted first terms
at higher residue degrees are
$O((\log q_w)q_w^{-(1+\Re z-\theta)})$ with $q_w\ge p^2$.
Both bounds are summable for $\Re z$ near zero.
Thus whenever the match fails as above,
\[
  \lim_{x\downarrow0}xR(x+i\gamma)=-m_\gamma,\qquad
  m_\gamma=\ord_{1+i\gamma} C_S\in\Z_{\ge0}.
\]
This proves the first assertion.

\proofstep{Part~2} Suppose there is no cofinite match at any frequency.
Then $R$ extends meromorphically near every point of the axis with
at most simple poles of residues $-m_\gamma$. For any finite set
$J_0\subset\R$,
\[
                         \sum_{\gamma\in J_0}m_\gamma^2\le1 .
\]
To see this use the inner product linear in the first entry with
weights $x(\log q_w)q_w^{-1-x}$ on the retained degree-one primes.
The vectors $(q_w^{i\gamma}a_w)_w$ are asymptotically orthonormal
as $x\downarrow0$ by Lemma~\ref{lem:fourth} applied to $P_2$ at the
differences of frequencies. The squared norm of $t$ tends to one.
Indeed its weighted cumulative sum up to log norm $Y$, before the
factor $xq_w^{-x}$, is $Y+o(Y)$ by summing unit intervals. Integration
by parts against $xe^{-xY}$ gives the claim. Now expand the squared
norm of $t+\sum_{\gamma\in J_0}m_\gamma(q_w^{i\gamma}a_w)_w$
and take the limit. This proves the inequality.

Since $|t_w|\le2$, the measure with masses $t_w\bar a_w(\log q_w)/q_w$
at $\log q_w$ satisfies the domination of Lemma~\ref{p2:lem-tauber}, and
its transform is $R$.
If all $m_\gamma=0$, Lemma~\ref{p2:lem-tauber} with $b=0$ contradicts the
noncancellation hypothesis. Otherwise exactly one $m_\gamma$ equals
one and all others vanish. Multiply the measure by $e^{-i\gamma x}$
in its log-norm variable, replacing $R(z)$ by $R(z+i\gamma)$.
Lemma~\ref{p2:lem-tauber} gives $[q_w^{-i\gamma}t_w\bar a_w]_{u,1}\to-1$.
The two square means both tend to one, giving \eqref{eq:opposite}.
\end{proof}

A one-dimensional Hecke character cannot provide the stated
noncancellation. Indeed for $t_w=\chi(w)$ the same prime transform
is the negative logarithmic derivative of the standard function of
$\bpi^\vee\otimes\chi$ at $1+z$ up to a holomorphic term by the
same estimates. It has no pole on the axis by unequal degrees and
nonvanishing \cite[\S3.2]{HT}, \cite[p.~1, before Remark 1.2]{HB}.
Lemma~\ref{p2:lem-tauber} with $b=0$ gives $[t\bar a]_{u,h}\to0$ for
every $h>0$.

The fourth moment gives the following truncated bound.

\begin{lemma}\label{p2:lem-trunc}
For each $\lambda<1$ there is a fixed $K$ with
\begin{equation}\label{eq:trunc}
       \limsup_{u\to\infty}
                [\,|a|^2\mathbf1_{|a|\le K}\,]_{u,1}>\lambda .
\end{equation}
\end{lemma}
\begin{proof}
Otherwise the cumulative truncated second moment through log norm
$Y$ would be at most $(\lambda+o(1))Y$ for every fixed $K$.
Integration by parts as above would give an upper limit $\lambda$
for its Abel mean. But the full Abel mean tends to one and the
omitted part has upper limit $O(K^{-2})$ by \eqref{eq:abel4}, a
contradiction.
\end{proof}

In particular one can take $\lambda>4/9$.

\subsection{Recovering the exceptional factors from the phases}\label{c01:recover}

\sectionopening{In this subsection, we show under the reflection hypothesis
that agreement of the two systems outside a finite set of places extends to
every finite place, by comparing the phases of the two functional equations
(Lemma~\ref{lem:exceptionalequality}); the local bounds needed are in
Lemma~\ref{lem:newton}.}

\begin{lemma}\label{lem:newton}
At the finitely many exceptional places of the first system, suppose
there are numbers $b_{w,j}$ for $j\ge1$ with $|b_{w,j}|\le2$ such that
\[
    \sum_{j\ge0}\mathfrak a(w^j)X^j
       =\exp\left(\sum_{j\ge1}\frac{b_{w,j}}j X^j\right).
\]
Then the assumed bounds $|\mathfrak a(w^j)|\le j+1$ hold. The local
series twisted by any character of modulus at most one is holomorphic
and nonvanishing for $\Re s>0$ at $X=q_w^{-s}$.
\end{lemma}
\begin{proof}
Taking absolute values in the exponential series majorizes each
coefficient by the corresponding one of
$\exp(2\sum_{j\ge1}X^j/j)=(1-X)^{-2}$. Twisting replaces $X$ by a
multiple of modulus at most one times $X$, so the defining logarithm
converges on the whole open disc. At good places the same proof uses
$b_{w,j}=u_w^j+v_w^j$.
\end{proof}

\begin{lemma}\label{lem:exceptionalequality}
Assume the reflection hypothesis and the local description in
Lemma~\ref{lem:newton}. If the two systems agree outside finitely
many finite places $E_0$, they agree at every finite place. Every
spherical finite component of $\bpi$ is then tempered.
\end{lemma}
\begin{proof}
\proofstep{The quotient} Use the fixed pair
$(k,\ell)$ of the reflection hypothesis, with $k\ge k_0$ and $\ell\ge\ell_0(k)$. At each sufficiently large $B$, take a nonexceptional
modulus, which exists by Lemma~\ref{lem:fourth} with $h=\log2$, as in the
proof of Proposition~\ref{prop:continuefirst}, and use its entire weighted family from Lemma~\ref{lem:family}, with the common
height $T$. Write $\chi_i=\psi_i(\mathrm N\cdot)^{-\mathrm i T}$. Denote the two shifted
functions by $L_{1,i},L_{2,i}$, and their multipliers by
$\gamma_{1,i},\gamma_{2,i}$. For large $B$ the modulus is prime to
$E_0$. On the part of the common strip with $\Re s>\theta$ the quotient of functions
is $e^{H_i(s)}$, where
\[
 H_i(s)=\sum_{w\in E_0}\sum_{j\ge1}
       \frac{e_{w,j}}j\chi_i(w)^j q_w^{-js},
 \qquad
 e_{w,j}=b_{w,j}-\sum_k\alpha_{w,k}(1)^j ,
\]
where $\alpha_{w,k}(1)$ denote the inverse roots of the standard local
factor of $\bpi$ at $w$, $L(s,\bpi_w)=\prod_k(1-\alpha_{w,k}(1)q_w^{-s})^{-1}$.

Here we use the actual standard finite parameters of $\bpi$ and
$b_{w,j}=u_w^j+v_w^j$ at the good places of the first system. The
logarithm converges normally for $\Re s>\theta$ and the quotient
identity holds by continuation from $\Re s>1$. On the center line,
\[
         \frac{\gamma_{1,i}(s)}{\gamma_{2,i}(s)}
                      =\exp(2i\Im H_i(s)).
\]
Indeed each reflected equation extends to the center by the identity
theorem on its own strip, and the identity of multipliers extends
through isolated zeros by continuity.

\proofstep{The phases} Differentiating the phases gives, uniformly for $|t|\le B^2$,
\[
 2\Re\sum_{w\in E_0}\sum_{j\ge1}
   (\log q_w)e_{w,j}\chi_i(w)^j q_w^{-j/2}e^{-itj\log q_w}
                    =\kappa_1-\kappa_2+O(B^{-8}).
\]
The uniform summable majorant for each term is
$4(\log q_w)q_w^{-j(1/2-\theta)}$.
Fix $x_0=j_0\log q_{w_0}>0$. Average against $e^{itx_0}$ over
$[-B^2,B^2]$. The constant term is $O_{x_0}(B^{-2}k^2\log B)$.
For any other fixed frequency the average tends to zero by integration.
Truncation with the uniform summable majorant therefore gives
\[
      \sum_{\substack{w\in E_0,\ j\ge1\\j\log q_w=x_0}}
           (\log q_w)e_{w,j}\chi_i(w)^j q_w^{-j/2}=o(1)
\]
uniformly in the family. Multiply by
$\overline{\chi_i(w_0)^{j_0}}$ and average with the weights of
Lemma~\ref{lem:family}. For these fixed ideals the off-diagonal
terms tend to zero by \eqref{eq:ortho} and the weight of the
diagonal tends to one by \eqref{eq:familykernel} at the unit ideal.
Thus $e_{w_0,j_0}=0$ for all $w_0\in E_0$ and $j_0\ge1$, so every
remaining Euler series agrees.
Lemma~\ref{lem:newton} now excludes positive-real-part local poles,
which gives spherical temperedness by central unitarity.
\end{proof}

\subsection{A system formed from the phases of the Satake parameters}\label{c01:phases}

\sectionopening{In this subsection, we form the first system from the phases
of the Satake parameters of $\bpi$ and show that for it the reflection
hypothesis is equivalent to temperedness at every spherical finite place
(Theorem~\ref{thm:phases}), by Theorem~\ref{thm:correlation} and
Lemma~\ref{lem:exceptionalequality}.}

There is a canonical choice of $t_w$ with positive Abel correlation.
At every spherical place take as first roots
\[
             u_w=\alpha_{w,1}/|\alpha_{w,1}|,\qquad
             v_w=\alpha_{w,2}/|\alpha_{w,2}|.
\]
At every remaining finite place keep the actual local standard
factor of $\bpi$. This defines $\mathfrak a$ without any auxiliary
representation. At a ramified tempered place the coefficient bound
$j+1$ follows from the local formula. A ramified nontempered place
has two characters with a common ramified unitary part by the proof of
Corollary~\ref{cor:two}, hence standard factor one.

\begin{theorem}\label{thm:phases}
For this specific system the reflection hypothesis is equivalent
to temperedness at every spherical finite place of $\bpi$.
\end{theorem}
\begin{proof}
If every such place is tempered then $\mathfrak a=\mathfrak b$ and
Proposition~\ref{prop:classical} gives reflection.

Conversely $t_w\overline{a_w}=|a_w|^2$ at a tempered place. At a
nontempered spherical place both parameters have the same phase and
reciprocal moduli, so $t_w\overline{a_w}=2|a_w|$. For $K\ge2$ it is everywhere nonnegative and at least
$(2/K)|a_w|^2$ when $|a_w|\le K$. The contribution of $|a_w|>K$
to the Abel second moment has upper limit $O(K^{-2})$ by
\eqref{eq:abel4}. Choosing $K$ large and using
Lemma~\ref{lem:fourth} gives $\liminf_{x\downarrow0}x R(x)>0$.
Theorem~\ref{thm:correlation} therefore yields equality of the
two finite systems outside a finite set $E_0$.

Lemma~\ref{lem:exceptionalequality} applies since the logarithmic
power sums of the modified system are bounded by two. This proves
temperedness at all spherical finite places.
\end{proof}

The positive correlation for this choice is unconditional. The
reflection hypothesis for the system formed from the phases is
unproved. An individual bound on the resulting coefficients does
not provide twisted functional equations or the required control of
their phases.

\subsection{Exceptional primes and the auxiliary spectrum}\label{c01:auxspectrum}

\sectionopening{In this subsection, we show that agreement of traces and
determinants, together with a continuation of the auxiliary product with
central zeros, gives the zero assertion for all deletions of good places
(Proposition~\ref{prop:surrogate}); an explicit formula
\eqref{eq:spectral} would give this continuation
(Lemma~\ref{c01:lem-spectral}). We combine the results of this section in
Corollary~\ref{thm:oneaux}.}

Suppose the following two conditions hold.
\begin{enumerate}
\item The equalities $a_w=a'_w$ and $d_w=d'_w$ hold outside a finite set.
\item For $Q_w(s)=(1-u_wq_w^{-s})(1-v_wq_w^{-s})$, the product
$\prod_{w\notin U}Q_w(s)^{-1}$ equals $M_1(s)/P_1(s)$ far to the right,
where $P_1$ is a nonzero polynomial with roots on $\Re s=1$ and $M_1$
is holomorphic on $\Re s>0$ with all its zeros there central.
\end{enumerate}

Under condition (1) the polynomial $P_1$ is in fact constant. The product in (2)
is then a partial standard product of $\bpi$ times finitely many
polynomials in $q_w^{-s}$, so it is holomorphic on $\Re s>0$
(Lemma~\ref{lem:factor}). At a root $s_0$ of $P_1$ with $\Re s_0=1$, the left side of
the identity in the proof below vanishes, while the right side does not,
since $M_1(s_0)\ne0$ and no $Q_w$ vanishes on $\Re s>0$. We keep $P_1$ only to match the form of
\eqref{eq:spectral}.

\begin{proposition}\label{prop:surrogate}
Under these two conditions every further good-place deletion from
the standard product of $\bpi$ has only central zeros on $\Re s>0$.
In particular $\bpi$ is tempered at every spherical finite place.
\end{proposition}
\begin{proof}
Take any $R$ containing infinity and all bad places of $\bpi$. Enlarge
it to $S$ containing $U$ and all failures of agreement. Use $\tau=1$
in \eqref{eq:D}. The two monic characteristic polynomials coincide
outside $S$, giving
\[
 D^R(s)\,P_1(s)
   \prod_{w\in S\setminus R}\prod_{i=1}^2(1-\alpha_{w,i}q_w^{-s})
     =M_1(s)\prod_{w\in S\setminus U} Q_w(s).
\]
Both sides are holomorphic on $\Re s>0$, so equality continues there.
All $Q_w$ are nonzero on this half-plane. A zero of $D^R$ therefore
gives a zero of $M_1$. Apply the singleton deletion argument of
Proposition~\ref{c01:prop-deletion}. The proof never presumes that either
$\alpha_{w,i}$ has unit modulus.
\end{proof}

\begin{lemma}\label{c01:lem-spectral}
Let $P_1$ be a nonzero polynomial with roots on $\Re s=1$. Let $(\gamma)$ be
a real locally finite multiset with positive integral multiplicities and
$\sum_{\gamma\ne0}|\gamma|^{-2}<\infty$, put $z_\gamma=1/2+i\gamma$, and let
$E$ be nonvanishing and holomorphic on $\Re s>0$. If on $\Re s>1$
\begin{equation}\label{eq:spectral}
 \frac{P_1'}{P_1}(s)-\sum_{w\notin U}\frac{Q'_w}{Q_w}(s)
  =\frac{E'}E(s)
      +\sum_\gamma\left(\frac1{s-z_\gamma}+\frac1{z_\gamma}\right),
\end{equation}
then condition~\textup{(2)} holds with this $P_1$.
\end{lemma}

\begin{proof}
The product $\prod_\gamma(1-s/z_\gamma)e^{s/z_\gamma}$ converges normally on
compact sets by the quadratic bound for the logarithm of each tail
factor. It is entire and vanishes precisely at the $z_\gamma$ with their
indicated multiplicities. Its logarithmic derivative equals the last
series by local uniform convergence off the zeros. The prime sum on the
left converges there in the indicated right half-plane by comparison
with $\sum_w(\log q_w)q_w^{-\Re s}$. Dividing the pole-cleared prime
product by $E$ times the canonical product gives a nonzero constant,
as its logarithmic derivative vanishes. This constructs $M_1$.
\end{proof}

A finite change of unit prime factors is harmless since it multiplies
$E$ by a nonvanishing holomorphic function on $\Re s>0$.

The difficult ingredients are the agreement and the explicit formula with that
spectrum. A proposed construction requiring the ordinary Riemann
hypothesis for $\zeta_{\mathbb Q}$ would have to supply it independently.
Even that hypothesis by itself supplies no matching of the coefficients
in \eqref{eq:spectral} to $\bpi$.

\begin{corollary}\label{thm:oneaux}
Given the initial degree-one trace agreement, the reflection
hypothesis and the local description in Lemma~\ref{lem:newton}
suffice for temperedness at every spherical finite place.
\end{corollary}
\begin{proof}
Use Corollary~\ref{cor:localcompare} with
Propositions~\ref{prop:wilt} and~\ref{prop:classical} to obtain
agreement at all places over sufficiently large rational primes,
then apply Lemma~\ref{lem:exceptionalequality}.
\end{proof}
For a fixed $\bpi$ this argument still does not detect a ramified
complementary series with standard factor one. If its hypotheses
are available for all unitary twists of $\bpi$, Corollary~\ref{cor:two}
gives temperedness at all finite places.

\section{Hypotheses on a system of auxiliary characters}
\label{sec:auxgroup}

\sectionopening{In this section, we formulate hypotheses (1)--(3) on a
topological group $\mathcal G$ whose characters are matched with Hecke
characters (Subsection~\ref{c02:data}), under which $\bpi$ is tempered
(Theorem~\ref{thm:structural}). The first argument
(Subsections~\ref{c02:rigidity}--\ref{c02:noconductor}) checks the behavior
at the twisting primes directly from positivity of a common family of
measures, and applies Theorem~\ref{thm:quadratic} and
Corollary~\ref{cor:quadall} of Section~\ref{sec:quad}. The second argument
(Subsections~\ref{c02:signedhyp}--\ref{c02:growth}) studies a conductor
estimate, Hypothesis~\ref{c02:hyp-neg}, which suffices for the comparison by
averages of Section~\ref{sec:initial} (Theorem~\ref{thm:averaging}).
Subsections~\ref{c02:remains}--\ref{c02:maxprinciple} weaken this estimate,
and Subsections~\ref{sec:initialcorrelation} and~\ref{sec:analyticopposite}
replace \eqref{eq:start} by a correlation condition.}

\subsection{The data and the main theorem}\label{c02:data}

\sectionopening{In this subsection, we state hypotheses (1)--(3) on
$\mathcal G$ and Theorem~\ref{thm:structural}, which is proved in
Subsection~\ref{c02:noconductor} using Subsections~\ref{c02:rigidity}
and~\ref{c02:onedim}.}

Fix $\bpi\in\cA_2$. Suppose a topological group $\mathcal G$ carries a real continuous additive
homomorphism $\ell$, elements $g_w$ with $\ell(g_w)=\log q_w$ at the
finite places, and a character $f$ of a two-dimensional unitary
representation such that
\begin{equation}\label{eq:start}
  f(g_w)=a_w\quad\text{at all but finitely many degree-one places.}
\end{equation}
In this section a character means the trace of a continuous finite-dimensional
unitary representation. All maps on $\mathcal G$ being integrated are
assumed measurable. Assume the following data and properties.

\begin{enumerate}
\item Every unitary Hecke character $\psi$ of $F$ has a one-dimensional
character $\chi$ of $\mathcal G$ matching it, meaning
$\chi(g_w)=\psi(w)$ for all but finitely many $w$. Products and
conjugates of matches give matches. No uniqueness is assumed.
\item There are positive measures $\mu_x$ on $\mathcal G$ for $x>0$
of mass at most $d=[F:\Q]$. For a character $h$ let
$m_h(x)=\int h\,d\mu_x$, assumed measurable in $x$. Write $f_w$ for
the residue degree of $w$ over the rational prime $p$. For each $h$
and all sufficiently large $p$ assume, for every $j\ge1$,
\begin{equation}\label{eq:slice}
 m_h(j\log p)=\sum_{\substack{w\mid p\\ f_w\mid j}}
                 f_w h(g_w^{\,j/f_w}).
\end{equation}
The threshold may depend on $h$.
\item For each $h$ there are a real constant $r_h$ and a polynomial
$P_h(s)=\prod_b(s-ib)(s-1-ib)$ over a finite list of real numbers
$b$, possibly empty. If $b$ occurs, $e^{ib\ell}$ is a constituent
of $h$. Set
\begin{align}
 G_h(s)&=r_hs+\int_0^\infty m_h(x)
       \frac{(s-1)e^{-x}+(e^{-sx}-e^{-x})/x}{1-e^{-2x}}\,dx ,
                                      \label{eq:agamma}\\
 L_h(s)&=\exp\left(\sum_p\sum_{j\ge1}
           \frac{m_h(j\log p)}{j}p^{-js}\right).
                                      \label{eq:alog}
\end{align}
Here $p$ runs over rational primes. Assume
$\Lambda_h=P_h e^{G_h} L_h$ initially on $\Re s>1$ extends to an
entire function of order at most one and satisfies
$\Lambda_h(s)=\epsilon_h\overline{\Lambda_h(1-\bar s)}$
with $|\epsilon_h|=1$.
\end{enumerate}

\begin{theorem}\label{thm:structural}
Under these hypotheses $\bpi$ is tempered at every place. Outside
finitely many places its spherical parameters are the eigenvalues
of $g_w$ in the representation with character $f$.
It suffices to replace \eqref{eq:start} by
$\sum_{f_w=1}|f(g_w)-a_w|/\sqrt{q_w}<\infty$ away from bad places.
\end{theorem}

The auxiliary Ramanujan hypothesis is the requirement that $f$ be the
character of a unitary representation. With \eqref{eq:start} it gives
$|a_w|=|f(g_w)|\le2$ at all but finitely many degree-one places $w$, and
Theorem~\ref{thm:structural} transfers temperedness from the auxiliary
object to $\bpi$.

For later use put $K_y(h)=\Re G'_h(y)$ for real $y\ge4$.

\subsection{Rigidity of a completion}\label{c02:rigidity}

\sectionopening{In this subsection, we bound the derivatives of $G_h$
(Lemma~\ref{c02:lem-der}) and prove, using Lemma~\ref{lem:fourier}, that a
reflected product of the form $e^GL$ is determined by its prime-power data
at almost all primes (Lemma~\ref{lem:rigidity}, Corollary~\ref{p3:cor-conj}).
These results are used throughout this section.}

\begin{lemma}\label{c02:lem-der}
Let $h$ be a character. For $\sigma=\Re s>0$ the integral in
\eqref{eq:agamma} is holomorphic, and
\[
 G'_h(s)=r_h+\int_0^\infty m_h(x)
                  \frac{e^{-x}-e^{-sx}}{1-e^{-2x}}\,dx,\quad
 G''_h(s)=\int_0^\infty m_h(x)
                  \frac{x e^{-sx}}{1-e^{-2x}}\,dx .
\]
For $\sigma\ge1/4$,
\begin{equation}\label{eq:der}
   |G'_h(s)-r_h|\ll d\dim(h)\log(2+|s|).
\end{equation}
For any fixed $\sigma_0>0$, \eqref{eq:der} holds also on
$\sigma\ge\sigma_0$, with constant depending on $\sigma_0$.
\end{lemma}

\begin{proof}
Near zero the numerator in \eqref{eq:agamma} is $O_s(x)$ by cancellation
of constant terms, and the denominator is comparable to $x$. At infinity
there is exponential decay locally uniformly. Differentiation under the
integral gives the two formulas.

For \eqref{eq:der} use $|e^{-x}-e^{-sx}|\le\min(2,|s-1|x)$ for $0<x\le1$
and split at $(2+|s|)^{-1}$. For $x\ge1$ estimate both exponentials
directly. On $\sigma\ge\sigma_0$ use the tail bound $e^{-\sigma_0 x}$.
\end{proof}

The logarithm in \eqref{eq:alog} converges absolutely on $\sigma>1$.

\begin{lemma}\label{lem:rigidity}
Let $D_i=\exp\big(c_i+b_is+I_{g_i}(s)+\sum_{p,j}u_i(p,j)p^{-js}/j\big)$, $i=1,2$,
be two products as above, with $g_i$ bounded measurable on $(0,\infty)$,
$u_i$ bounded, and complex constants $b_i,c_i$. Suppose both products
$e^G L$ continue meromorphically with the reflected functional equation,
and $u_1(p,j)=u_2(p,j)$ for all $j\ge1$ and all but finitely many rational
primes $p$. Then $u_1=u_2$, $g_1=g_2$ almost everywhere, and
$\Re b_1=\Re b_2$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:fourier} to the quotient. The condition
\eqref{eq:ac} holds at $\sigma_*=1/4$ since only finitely many primes
remain and their data are bounded.
\end{proof}

\begin{corollary}\label{p3:cor-conj}
For every character $h$ and real $y\ge4$,
\[
  K_y(\bar h)=K_y(h),\qquad K_y(h)=O_h(\log y).
\]
\end{corollary}
\begin{proof}
The polynomial $P_h$ itself satisfies a reflected equation, so
Lemma~\ref{lem:rigidity} applies to $e^{G_h}L_h=\Lambda_h/P_h$.
Conjugating the coefficients and comparing with the data for $\bar h$
gives $K_y(\bar h)=K_y(h)$. The bound follows from \eqref{eq:der}.
\end{proof}

\subsection{One-dimensional characters and individual prime powers}
\label{c02:onedim}

\sectionopening{In this subsection, we compute the data of one-dimensional
matches (Lemmas~\ref{c02:lem-match} and~\ref{c02:lem-three}) and recover the
local coefficients of $f$ at each prime ideal, including the small primes
(Proposition~\ref{prop:individual}), by means of Lemma~\ref{lem:separate}.
These results are used in Subsections~\ref{c02:noconductor}
and~\ref{c02:concentration}--\ref{c02:growth}.}

\begin{lemma}\label{c02:lem-match}
Let $\chi$ match $\psi$. Then for \emph{every} $p,j$
\begin{equation}\label{eq:matchatoms}
   m_\chi(j\log p)
        =\sum_{w\mid p,\,f_w\mid j} f_w\psi(w)^{j/f_w},
 \qquad
   m_\chi(x)=\sum_{\nu=1}^d e^{-\mu_\nu x}\quad\text{a.e.}
\end{equation}
Here $\psi(w)=0$ at ramified places, and the $\mu_\nu$ are the shifts of
the real gamma factors for $\psi$, splitting each complex factor into
two. Moreover
\begin{equation}\label{eq:chiconductor}
  K_y(\chi)=\tfrac12\log(|D_F|\mathrm N\mathfrak f_\psi)
            +\Re\sum_{\nu=1}^d
                       \frac{\Gamma_\R'}{\Gamma_\R}(y+\mu_\nu).
\end{equation}
\end{lemma}

\begin{proof}
The degree-one completion, with any pole factors removed,
has the desired meromorphic functional equation by
\cite[\S3.1, pp.~7--8]{HT}, after the same imaginary shift as before.
Its logarithmic Euler expansion gives the first data in
\eqref{eq:matchatoms}. Its archimedean factor has a logarithm on
$\Re s>0$, since $\Re\mu_\nu\ge0$. By \eqref{eq:trigamma}
the two archimedean logarithms, using the proposed second data, agree
up to an affine function. Lemma~\ref{lem:rigidity} proves both equalities
and equality of real logarithmic derivatives at $y$.
\end{proof}

\begin{lemma}\label{c02:lem-three}
\begin{enumerate}
\item If $\chi$ matches a character $\psi$ as in \eqref{eq:archtype}, or a
quotient of two such characters, then
\begin{align}
 K_4(\chi)-K_4(1)&=\tfrac12\log\mathrm N\mathfrak f_\psi
                         +O_F(\log(2+B)),\notag\\
 K_y(\chi)-K_y(1)&=\tfrac12\log\mathrm N\mathfrak f_\psi
                         +O_F((1+B)/y) \qquad(y\ge 4(1+B)d).
                                             \label{eq:condrankone}
\end{align}
\item For all sufficiently large prime moduli, $P_{f\chi}=1$ for all
matches $\chi$ of \eqref{eq:archtype}.
\item For $\chi,\chi'$ matching two characters of
\eqref{eq:archtype}, with radial coordinates $t,t'$ in the chosen
dual norm,
\begin{equation}\label{eq:lip}
       |m_{f\chi}(x)-m_{f\chi'}(x)|
                            \ll_F x\|t-t'\|\quad\text{a.e.}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{Part (1)} The shifts have nonnegative bounded real part and imaginary part
$O_F(B)$, by the character formula in the proof of
Proposition~\ref{prop:classical}. The first bound follows from
\cite[(5.11.2)]{DLMF} and boundedness on compact subsets, the second
by integrating the displayed second derivative along each segment
from a trivial-character shift to the indicated shift. Its modulus
is $O(1/y)$ there.

\proofstep{Part (2)} A root would give a character
$e^{ib\ell}\bar\chi$ occurring in $f$. It matches the Hecke character
$\bar\psi|\cdot|_\A^{-ib}$ of conductor $\mathfrak q$. For any fixed
one-dimensional constituent $\alpha$ of $f$ the limit of
$K_y(\alpha)-K_y(1)$ determines the norm of its matching conductor
by \eqref{eq:chiconductor}, as all the fixed archimedean shifts
contribute $o(1)$ to the difference. There are at most two such
constituents, so these norms stay bounded. Only constituents that match Hecke characters
need to be considered. A constituent $\alpha$ producing a root equals
$e^{ib\ell}\bar\chi$, which is itself a match of $\bar\psi|\cdot|_\A^{-ib}$. So
a constituent that matches no Hecke character, as may occur for $f=1+\xi$ in
Lemma~\ref{lem:rankone}, never produces a root.

\proofstep{Part (3)} The character $\chi\bar\chi'$ matches a character with trivial angular
part. Its real gamma shifts differ from the trivial shifts by pure
imaginary numbers $i b_\nu$ with $|b_\nu|\ll_F\|t-t'\|$.
By \eqref{eq:matchatoms} for the quotient and the trivial character,
\[
 \int|\chi-\chi'|^2\,d\mu_x
    =2\sum_\nu e^{-\mu_\nu(1)x}(1-\cos(b_\nu x))
               \ll_F x^2\|t-t'\|^2 ,
\]
where $\mu_\nu(1)$ are the shifts for the trivial character.
Apply Cauchy--Schwarz with $|f|\le2$ and the mass bound.
\end{proof}

It remains to recover local coefficients at \emph{each} prime ideal
from sums at a given norm, including the exceptional small primes;
a bound on the sum at a rational prime alone is insufficient.

\begin{lemma}\label{lem:separate}
There are unitary Hecke characters $\phi_1,\ldots,\phi_b$, unramified at
all finite places, such that for integral ideals $\mathfrak a,\mathfrak b$
with $\mathrm N\mathfrak a=\mathrm N\mathfrak b$,
\[
  \phi_l(\mathfrak a)=\phi_l(\mathfrak b)\quad(1\le l\le b)
  \ \Longrightarrow\ \mathfrak a=\mathfrak b .
\]
\end{lemma}
\begin{proof}
Take the characters of the finite ideal class group, so equal values
force the ratio to be a principal ideal $(z)$ of norm one.
Take also unramified characters given on principal ideals by
$e^{it(l(z))}$ for $t$ in a basis of $\Lambda^*$ from
Lemma~\ref{lem:family}. The values are trivial on units and extend to
ideals by the finite extension argument there. They give Hecke
characters by taking the inverse archimedean factor. Triviality on
$(z)$ gives $l(z)\in\Lambda$, so after dividing $z$ by a unit all its
archimedean absolute values are one. At a fixed embedding take one
further angular character $\lambda^{|\mu_F|}$, adjusted by a factor
$e^{it_0(l(z))}$ to kill the units, exactly as in
Lemma~\ref{lem:family}. Its value on $(z)$ is now the
$|\mu_F|$th power of this embedding of $z$. If that power is one,
injectivity of the embedding forces $z$ to be a root of unity. This
proves the assertion.
\end{proof}

\begin{proposition}\label{prop:individual}
There are numbers $b_{w,a}$ for $a\ge1$ with $|b_{w,a}|\le2$ and
$b_{w,a}=f(g_w^a)$ for all $a$ at all but finitely many $w$.
There is a constant $p_0$ independent of the twist such that for
every match of a unitary Hecke character $\psi$ and every $j\ge1$,
if $p>p_0$ or $\psi$ is unramified at every place over $p$, then
\begin{equation}\label{eq:allatoms}
 m_{f\chi}(j\log p)
       =\sum_{w\mid p,\,f_w\mid j} f_w b_{w,j/f_w}\psi(w)^{j/f_w}.
\end{equation}
\end{proposition}
\begin{proof}
Choose the separating characters $\phi_1,\ldots,\phi_b$ of the lemma
and matches $\alpha_1,\ldots,\alpha_b$ on the group.

\proofstep{The distribution of $z(g)$} For fixed $p,j$,
write $a_w^*=j/f_w$ for $w\mid p$ with $f_w\mid j$. The vectors
$z_w=(\phi_l(w)^{a_w^*})_{l=1}^b$ on the unit torus are distinct
by separation of the ideals $w^{a_w^*}$. The distribution of
$z(g)=(\alpha_l(g))_l$ under $\mu_{j\log p}$ is precisely
$\sum_w f_w\delta_{z_w}$. Indeed \eqref{eq:matchatoms} on products of
integer powers gives equality on all Laurent monomials. For a direct
verification of support, the nonnegative Laurent polynomial
$\prod_w\sum_l|z_l-(z_w)_l|^2$ has zero integral. For each node one
can then isolate it by a polynomial $P_w$ of degree $\le d-1$
equal to one there and zero on the others, multiplying one normalized
coordinate difference for each other node. Integrating $P_w$ gives
the asserted mass. If there are no nodes the measure has mass zero.

\proofstep{The numbers $b_{w,a}$} Let $b_{w,a_w^*}$ be the mean of $f$ on the fiber of $z_w$ under
this measure, dividing by $f_w$. This defines the numbers uniquely
for the chosen matches and gives the bound. Integrating $P_w(z)\chi$
and using \eqref{eq:matchatoms} for the associated products shows the mean
of $\chi$ there equals $\psi(w)^{a_w^*}$. If $\psi$ is unramified
at $w$ this
has modulus one, so $\chi$ equals it almost surely on the fiber by
the vanishing of its squared deviation.

\proofstep{Ramified places and large primes} To handle the ramified places and verify the assertion at large primes,
use \eqref{eq:slice} for $f$ and $f\bar f$ multiplied by the finitely
many monomials in the $\alpha_l$ of degree $\le d-1$. Enlarge the
threshold so all $\alpha_l$ match there. Applying the same interpolation
gives means $f(g_w^{a_w^*})$ and $|f(g_w^{a_w^*})|^2$, respectively.
Thus $f$ too is constant almost surely on each such fiber. In
particular whenever $\psi$ is ramified at such a $w$, the mean of
$f\chi$ there is $b_{w,a_w^*}$ times the mean of $\chi$, which is
zero. The threshold works for all $j$ and all the twists.
This proves \eqref{eq:allatoms}.
\end{proof}

Define the first system $\mathfrak a$ by the exponential in
Lemma~\ref{lem:newton} with these coefficients. For almost every
place its two unit roots are the eigenvalues of $g_w$ in the
representation with character $f$. For matched prime twists,
\eqref{eq:allatoms} identifies $L_{f\chi}(s)$ exactly with the
Euler product over finite places twisted by $\psi$, on
$\Re s>1$. Indeed $f_w/j=1/a_w^*$ is precisely the logarithmic
coefficient. All rearrangements converge absolutely there.

\subsection{The comparison without a conductor estimate}
\label{c02:noconductor}

\sectionopening{In this subsection, we prove Theorem~\ref{thm:structural}
by applying Theorem~\ref{thm:quadratic} and Corollary~\ref{cor:quadall} of
Section~\ref{sec:quad} to the products $D_\psi$ built from
Proposition~\ref{prop:individual} and Lemma~\ref{lem:separate}.}

\begin{proof}[Proof of Theorem~\ref{thm:structural}]
\proofstep{The hypotheses of Theorem~\ref{thm:quadratic}}
Fix a unitary Hecke character $\tau$. Choose matches for $\tau$
and each $\tau\eta_r$. For any such $\psi$ with match $\chi$ take
\[
             D_\psi=e^{G_{f\chi}}L_{f\chi}
                   =\Lambda_{f\chi}/P_{f\chi}.
\]
These products are reflected, with bounded density and prime data by
$|f\chi|\le2$ and the mass bound. At all sufficiently large $p$ for
a fixed $\psi$, \eqref{eq:slice} at $j=1$ and \eqref{eq:start} give
$M_\psi(p,1)=A_\psi(p,1)$.

With the weaker hypothesis, take
absolute values in the sum over $w\mid p$ and use
$|\psi(w)|=1$ at the large primes. This gives the first
summability condition of Theorem~\ref{thm:quadratic}.
At $j=2$ and $p\ne r$, once both matches
hold, twisting multiplies each summand by $(\frac{p}{r})^2=1$.
Finally for every sufficiently large $r$ all places above it are
ramified for $\tau\eta_r$. Proposition~\ref{prop:individual} gives
$M_{\tau\eta_r}(r,j)=0$ for all $j$: the threshold $p_0$ there depends
only on $f$ and $\phi_1,\ldots,\phi_b$, so it applies at the varying
conductor $r$.

\proofstep{Temperedness} Theorem~\ref{thm:quadratic} and
Corollary~\ref{cor:quadall} now give temperedness at every place.

\proofstep{The individual parameters} To verify the further claim about
individual parameters, take the finitely many products
$\psi=\prod_l\phi_l^{n_l}$ with $n_l\ge0$, $\sum_l n_l\le d-1$,
using Lemma~\ref{lem:separate}. These are unramified at every
finite place, so \eqref{eq:allatoms} applies even at the small primes.
Writing $\alpha_{w,k}(1)$ for the parameters in the actual standard
factor, \eqref{eq:rationalatoms} and the equality of the rational
entries give for every $p,j$
\[
 \sum_{\substack{w\mid p\\ f_w\mid j}} f_w\psi(w)^{j/f_w}
  \left(b_{w,j/f_w}-
         \sum_k\alpha_{w,k}(1)^{j/f_w}\right)=0 .
\]
Use the interpolating polynomials $P_w$ of the preceding proof for
each $p,j$. Every parenthesis vanishes, recovering every individual
finite Euler factor. Outside a fixed finite set we have
$b_{w,a}=f(g_w^a)$ and two spherical parameters. Taking $j=f_w,2f_w$
recovers trace and determinant by $2\det A=(\Tr A)^2-\Tr(A^2)$,
hence both parameters with multiplicities. This proves the theorem.
\end{proof}

\begin{remark}\label{c02:rem-structural}
The analytic comparison used only meromorphic reflected products
for the two-dimensional twists. It also used one-dimensional
completions to identify the fibers, and joint moments for a finite
list involving $f$ and $f\bar f$. It did not require order bounds,
a spectral location of zeros, or a sign on conductors. The substantial
missing ingredient is a construction giving \eqref{eq:start},
\eqref{eq:slice} and the indicated completions together.
\end{remark}

\subsection{A separate hypothesis for the comparison by averages}
\label{c02:signedhyp}

\sectionopening{In this subsection, we state the signed bound,
Hypothesis~\ref{c02:hyp-neg}, from which
Subsections~\ref{c02:concentration}--\ref{c02:growth} derive the analytic
estimates of Section~\ref{sec:initial} by a second argument.}

\begin{hypothesis}[Signed conductor bound]\label{c02:hyp-neg}
There is a constant $C$ such that for
every finite list of characters $h_i$ of dimensions $n_i$ and real
$c_i$ with $\sum_i c_i n_i=0$,
\begin{equation}\label{eq:neg}
       \sum_{i,j}c_i c_j K_y(h_i\bar h_j)
               \le \frac{C}{y}\left(\sum_i |c_i|n_i\right)^2
\end{equation}
\end{hypothesis}

By the zero-density argument of Subsection~\ref{sec:density}, this
estimate is used without a zero-free region for the twists. It is needed
only for $h_i\in\{\bar f,1\}$ and one-dimensional matches $h_i$, so
$\dim(h_i\bar h_j)\le4$ in \eqref{eq:neg}.

\subsection{Concentration of the conductor}\label{c02:concentration}

\sectionopening{In this subsection, we show that \eqref{eq:neg} makes the
bilinear form $[\,,\,]_y$ positive semidefinite
(Lemma~\ref{c02:lem-form}), estimate $r_{f\chi}$
(Lemma~\ref{c02:lem-size}), compare matches at one modulus and at distinct
moduli (Lemma~\ref{p3:lem-delta}) and bound the number of exceptional moduli
(Lemma~\ref{c02:lem-exceptional}). These results are used for the common height of
Subsection~\ref{c02:height}.}

For real formal linear
combinations $U=\sum_i c_i h_i$ and $V=\sum_j e_j k_j$, with
$\sum_i c_i\dim h_i=\sum_j e_j\dim k_j=0$, define the symmetric
bilinear form
\[
           [U,V]_y=-\sum_{i,j}c_i e_j K_y(h_i\bar k_j).
\]
Symmetry uses Corollary~\ref{p3:cor-conj}.

\begin{lemma}\label{c02:lem-form}
For fixed $U$,
\begin{equation}\label{eq:monotone}
 \frac{d}{dy}[U,U]_y
  =-\int_0^\infty\frac{x e^{-yx}}{1-e^{-2x}}
                  \int_{\mathcal G}|U(g)|^2\,d\mu_x(g)\,dx\le0.
\end{equation}
The following are equivalent: \eqref{eq:neg} for some $C$;
\eqref{eq:neg} with $C=0$; $\liminf_{y\to\infty}[U,U]_y\ge0$ for each
fixed $U$. If they hold, the form is positive semidefinite at
\emph{every} $y\ge4$, and the same holds for the limiting form
$[\, ,\,]_\infty$, which exists.
\end{lemma}

\begin{proof}
Formula \eqref{eq:monotone} follows by finite summation of the formulas for
$G''$ in Lemma~\ref{c02:lem-der}. If \eqref{eq:neg} holds for some $C$,
the lower limit at infinity is nonnegative. By \eqref{eq:monotone},
$[U,U]_y$ is nonincreasing in $y$, so a nonnegative lower limit gives
$[U,U]_y\ge0$ at every $y\ge4$, that is, \eqref{eq:neg} with $C=0$. The
limiting form exists by monotonicity on the diagonal and polarization.
\end{proof}

Positivity of the measures alone gives only monotonicity. Under the
equivalent conditions of Lemma~\ref{c02:lem-form}, both forms satisfy
$[U,V]^2\le[U,U]\,[V,V]$ by the quadratic discriminant test.

Put $D_0=\bar f-2\cdot1$. For one-dimensional characters let
$E_{\chi,\chi'}=\chi-\chi'$.

\begin{lemma}\label{c02:lem-size}
For one-dimensional characters $\chi,\chi'$,
\begin{align}
 -[D_0,E_{\chi,\chi'}]_y
   &= K_y(f\chi)-K_y(f\chi')-2(K_y(\chi)-K_y(\chi')), \notag\\
 [E_{\chi,\chi'},E_{\chi,\chi'}]_y
   &=2(K_y(\chi\bar\chi')-K_y(1)).           \label{eq:conductpair}
\end{align}
Assume \eqref{eq:neg}. If $\chi$ matches a prime twist, then
\begin{equation}\label{eq:size}
       r_{f\chi}=\log Q+O(\log B+\sqrt{\log Q}) .
\end{equation}
For fixed $\ell$ and $B$ sufficiently large the error is $O(\log B)$
with implied constant independent of $\ell$.
\end{lemma}

\begin{proof}
The identities \eqref{eq:conductpair} follow by direct expansion. For
\eqref{eq:size} take $\chi'=1$ and $y=4$ and apply Cauchy--Schwarz for
$[\,,\,]_4$ (Lemma~\ref{c02:lem-form}). Here $[D_0,D_0]_4$ is fixed,
\eqref{eq:condrankone} controls the second squared norm, and
\eqref{eq:der} bounds $G'_{f\chi}(4)-r_{f\chi}$.
\end{proof}

\begin{lemma}\label{p3:lem-delta}
Assume \eqref{eq:neg}, and let $\chi,\chi'$ be two matches at the same
modulus $\mathfrak q$.
\begin{enumerate}
\item The limit
\[
  \Delta(\chi,\chi')=\lim_{y\to\infty}
         \big(K_y(f\chi)-K_y(f\chi')\big)
                  =-[D_0,E_{\chi,\chi'}]_\infty
\]
exists.
\item $[E_{\chi,\chi'},E_{\chi,\chi'}]_\infty\le\log Q$.
\item If $\mathfrak q$ is prime and $\chi_*,\chi_*'$ are two matches at a
prime modulus $\mathfrak q'\ne\mathfrak q$, then
$[E_{\chi,\chi'},E_{\chi_*,\chi_*'}]_\infty=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (1) follows from \eqref{eq:conductpair}, since the conductors of
$\chi$ and $\chi'$ agree. Part (2) holds since $\chi\bar\chi'$ has
conductor dividing $\mathfrak q$. In part (3) each cross quotient has
conductor $\mathfrak q\mathfrak q'$, by its nontrivial local restrictions
to units there. Thus all four scalar terms in the cross difference have
identical limiting differences from $K_y(1)$, by \eqref{eq:condrankone}.
\end{proof}

We call a modulus \emph{exceptional} if it admits a pair of matches with
$|\Delta|>B^{-9}$.

\begin{lemma}\label{c02:lem-exceptional}
Assume \eqref{eq:neg}. For fixed $\ell$ at most $O(B^{18}\log(2B^\ell))$
moduli are exceptional.
\end{lemma}

\begin{proof}
For a list of $n$ exceptional moduli choose one such pair
$(\chi_i,\chi_i')$ at each, oriented so that
$\Delta_i=\Delta(\chi_i,\chi_i')>B^{-9}$, and put
$E_i=E_{\chi_i,\chi_i'}$, $E=\sum_iE_i$. By Lemma~\ref{p3:lem-delta} and
Cauchy--Schwarz,
\[
  nB^{-9}<\sum_i\Delta_i=-[D_0,E]_\infty
    \le[D_0,D_0]_\infty^{1/2}\Big(\sum_i[E_i,E_i]_\infty\Big)^{1/2}
    \le[D_0,D_0]_\infty^{1/2}\big(n\log(2B^\ell)\big)^{1/2}.
\]
Squaring gives $n^2B^{-18}\le [D_0,D_0]_\infty n\log(2B^\ell)$.
\end{proof}

The proof uses no estimate uniform in $U$ in the passage to
the limiting form.

\subsection{One height for all the phases}\label{c02:height}

\sectionopening{In this subsection, we express the phase derivatives
through the measures (Lemma~\ref{c02:lem-phase}) and choose one height $T$
at which they are nearly constant at all nonexceptional moduli
(Proposition~\ref{c02:prop-height}), using Lemmas~\ref{c02:lem-size},
\ref{c02:lem-exceptional} and~\ref{p3:lem-unorm}. This gives \eqref{eq:steady}, used in
Subsection~\ref{c02:growth}.}

For a match $\chi$ of \eqref{eq:archtype} write $m_i=m_{f\chi}$ and
$r_i=r_{f\chi}$ with index $i$. We may work with just the finitely
many characters chosen in Lemma~\ref{lem:family}, fixing one match
for each. Equivalently one can use every possible match in the argument
below, since the approximation is by a finite net.

\begin{lemma}\label{c02:lem-phase}
For any two indices $i,j$ at the same modulus and
$s=1/2+\sqrt{-1}T$,
\begin{equation}\label{eq:phaseextract}
 \Re(G'_{f\chi_i}(s)-G'_{f\chi_j}(s))
  =\Delta(\chi_i,\chi_j)-
       \Re\int_0^\infty
            \frac{(m_i(x)-m_j(x))e^{-sx}}{1-e^{-2x}}\,dx .
\end{equation}
For real $b$, the same identity holds with the first index at height
$T+b$ and with $m_i(x)e^{-ibx}$ in place of $m_i(x)$, with the same
constant $\Delta(\chi_i,\chi_j)$.
\end{lemma}

\begin{proof}
Subtract the derivative formulas of Lemma~\ref{c02:lem-der} and then take
the limit at real $y\to\infty$ using \eqref{eq:lip} for domination near
zero. The same argument applies at height $T+b$, and the constant
$\Delta(\chi_i,\chi_j)$ does not depend on $b$.
\end{proof}

We bound the differences of the integrals in \eqref{eq:phaseextract}
simultaneously for heights moved by up to $B^2$. Fix a reference index
$0$ in the whole collection, across all moduli. For any index $j$ and
real $|b|\le B^2$ put
\[
   u_{j,b}(x)=
       \frac{e^{-x/2}(m_j(x)e^{-ibx}-m_0(x))}{1-e^{-2x}}
         \quad (x>0),\qquad u_{j,b}(x)=0\quad (x\le0).
\]
\begin{lemma}\label{p3:lem-unorm}
For all indices $j,l$ and real $|b|,|b'|\le B^2$,
\[
  \|u_{j,b}\|_1+\|u_{j,b}\|_2=O(B^2),\qquad
  \|u_{j,b}-u_{l,b'}\|_1=O(\|t_j-t_l\|+|b-b'|),
\]
with implied constants depending only on the fixed dimension and field.
\end{lemma}
\begin{proof}
This follows from \eqref{eq:lip} and $|e^{-ibx}-1|\le |b|x$.
\end{proof}

Let $m=\dim H+1$.

\begin{proposition}\label{c02:prop-height}
Assume \eqref{eq:neg}, let $k>13m+25$ and let $B$ be sufficiently large.
There is $T\in[B^k,2B^k]$ with
\[
                    |\widehat u_{j,b}(T)|\le 2 B^{-10}
                         \qquad\text{for all }j,b,
\]
where $\widehat u(T)=\int_\R u(x)e^{-iTx}\,dx$. For such $T$, at each
nonexceptional modulus, let $j$ be any index there and
$\kappa=2\Re G'_{f\chi_j}(1/2+iT)$. Then \eqref{eq:steady} below holds for
every index $l$ at that modulus and every real $|b|\le B^2$. For large $k$
and sufficiently large $B$ after fixing $\ell$,
$|\kappa-2\log Q|\le k^2\log B$.
\end{proposition}

\begin{proof}
\proofstep{The choice of $T$} Cover the box of parameters $(t_j,b)$ of size $O(B^2)$ with
$O(B^{13m})$ boxes of diameter $\le B^{-11}$ and choose an available
index and offset in each nonempty box.

For each chosen $u$, its transform $\widehat u$ satisfies
$\int |\widehat u(T)|^2\,dT\le2\pi\|u\|_2^2$.
For instance insert $e^{-\epsilon T^2}$ in the integral. Fourier
integration of this Gaussian gives the kernel
$\sqrt{\pi/\epsilon}\,e^{-(x-y)^2/(4\epsilon)}$ of mass $2\pi$,
and $2|u(x)u(y)|\le|u(x)|^2+|u(y)|^2$ gives the bound.
Let $\epsilon\downarrow0$. By Chebyshev's inequality and
Lemma~\ref{p3:lem-unorm}, the union of all sets where one of the chosen
transforms exceeds $B^{-10}$ in modulus has measure
\[
  O(B^{13m})\cdot B^{20}\cdot 2\pi\,O(B^4)=O(B^{13m+24}).
\]
For $k>13m+25$ choose $T\in[B^k,2B^k]$ outside this union. For every
$(j,b)$ and the chosen $(j',b')$ in its box, Lemma~\ref{p3:lem-unorm}
gives
\[
  |\widehat u_{j,b}(T)|\le|\widehat u_{j',b'}(T)|+\|u_{j,b}-u_{j',b'}\|_1
    \le B^{-10}+O(B^{-11})\le 2B^{-10}.
\]
This argument controls differences even when the individual integral
with just $m_j$ in the numerator would diverge at zero.

\proofstep{The phase bound} At a nonexceptional modulus,
\eqref{eq:phaseextract} with one offset $b$ in the first term
(Lemma~\ref{c02:lem-phase}) gives
\begin{equation}\label{eq:steady}
 |2\Re G'_{f\chi_l}(1/2+i(T+b))-\kappa|
              \le 2B^{-9}+8B^{-10}\le B^{-8}.
\end{equation}
Indeed the oscillating integral is now the difference between
$\widehat u_{l,b}(T)$ and $\widehat u_{j,0}(T)$.
An empty family needs no estimate. Equations \eqref{eq:der} and
\eqref{eq:size} give $|\kappa-2\log Q|\le k^2\log B$ for large
$k$ and sufficiently large $B$ after fixing $\ell$.
\end{proof}

\subsection{Zero density over distinct prime moduli}\label{sec:density}

\sectionopening{In this subsection, we prove a mean value estimate for
Dirichlet polynomials twisted by characters of distinct prime moduli
(Lemma~\ref{lem:longorth}), with a divisor bound (Lemma~\ref{p3:lem-factor}),
and deduce a zero-density estimate
(Proposition~\ref{prop:density}) and a growth bound
(Corollary~\ref{cor:smallgrowth}). In Subsection~\ref{c02:growth} they
replace a zero-free region for the twists.}

In the next two results let $R=B^\ell$ with $\ell\ge 1$ and let
$\psi$ vary over \eqref{eq:archtype} for $R\le\mathrm N\mathfrak q\le
2R$. We will only count moduli admitting a bad twist.

\begin{lemma}\label{lem:longorth}
Select any one $\psi_i$ at each of any set of distinct such prime
moduli and points $s_i=\beta_i+\mathrm i\tau_i$ with
$1-\delta\le\beta_i\le1$, $|\tau_i|\le R$, $0<\delta\le1/16$.
Put $D=10d$. Fix $C>1$ and let $U\ge R^D$. For coefficients on
integral ideals supported on $U\le\mathrm N\mathfrak n\le CU$,
\begin{equation}\label{eq:longorth}
 \sum_i\left|\sum_{\mathfrak n} c_{\mathfrak n}
     \psi_i(\mathfrak n)(\mathrm N\mathfrak n)^{-s_i}\right|^2
      \ll_{F,C} U^{-1+2\delta}\sum_{\mathfrak n}|c_{\mathfrak n}|^2 .
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{The case of a vertical line} Write $\xi_i(\mathfrak n)=\psi_i(\mathfrak n)
(\mathrm N\mathfrak n)^{-\mathrm i\tau_i}$. First we prove
\[
 \sum_i\left|\sum_{\mathfrak n}c_{\mathfrak n}
                           \xi_i(\mathfrak n)\right|^2
          \ll_{F,C} U\sum_{\mathfrak n}|c_{\mathfrak n}|^2 .
\]
It suffices to treat a single ideal class by Cauchy--Schwarz.
Fix an integral ideal $\mathfrak c$ in its inverse class, coprime
to all the moduli once $R$ is large. Write $Y=U^{1/d}$.
For each ideal in the support, $(\mu)=\mathfrak c\mathfrak n$ has
a generator with $\mu/Y$ in a fixed compact subset of $E^\times$.
Indeed multiply by a unit to put $l(\mu)$ in a bounded fundamental
region, then use $|N_{F/\Q}\mu|=\mathrm N\mathfrak c\,\mathrm N\mathfrak n$.
Choose a nonnegative smooth compactly supported function $W_0$ on
$E^\times$ at least one on that subset. On all integral ideals of
the class use the weights
\[
 w(\mathfrak n)=\sum_{(\mu)=\mathfrak c\mathfrak n} W_0(\mu/Y).
\]
They majorize one on the support, and their sum is $O(U)$ by counting
points of the fixed lattice $\mathfrak c$ in a box of side $O(Y)$.

The matrix of inner products of the vectors
$(\sqrt{w(\mathfrak n)}\,\xi_i(\mathfrak n))_{\mathfrak n}$ therefore
has diagonal $O(U)$. For $i\ne j$ its entry is, up to a constant of
modulus one,
\[
 \sum_{\mu\in\mathfrak c}
 \omega_i(\mu)\overline{\omega_j(\mu)}
 W_0(\mu/Y)e^{\mathrm i(t_i-t_j)(l(\mu/Y))}
                 |N_{E/\R}(\mu/Y)|^{-\mathrm i(\tau_i-\tau_j)} .
\]
Here the smooth factor is extended by zero outside $E^\times$,
the two angular factors cancel and the residue characters are
extended by zero. The first two factors together have mean zero
modulo $\mathfrak c\mathfrak q_i\mathfrak q_j$ in $\mathfrak c$.
In fact reduction onto the product of residue fields is surjective
by coprimality and the Chinese remainder theorem, and the two
characters are nontrivial. In particular the mean is zero on each
block of side $h=(\mathrm N\mathfrak q_i)(\mathrm N\mathfrak q_j)$
in integral basis coordinates of $\mathfrak c$, since
$h\mathfrak c\subset\mathfrak c\mathfrak q_i\mathfrak q_j$.
The remaining factor as a function of $\mu$ has first derivatives
$O_{F,C}(R/Y)$ by compact support away from the coordinate planes.
Subtract its value at a corner in every block. The blocks meeting
the support have $O(Y^d)$ lattice points in total since
$h\le4R^2\ll Y$. The entry is therefore
$O(U R^3/Y)=O(U R^{-2})$.

There are $O_d(R)$ moduli, by counting the underlying rational
primes and at most $d$ places over each. The matrix has absolute
row sums $O(U)+O_d(R)\cdot O(UR^{-2})=O(U)$, hence its quadratic form on a vector $z$ is
$O(U\sum|z_i|^2)$ by $2|z_i z_j|\le |z_i|^2+|z_j|^2$.
By duality this bounds the desired sum of squares, testing the
weighted vectors against the coefficients divided by $\sqrt w$
on the support and zero elsewhere.

\proofstep{Conclusion} Finally put
$A_i(v)=\sum c_{\mathfrak n}\xi_i(\mathfrak n)
   (U/\mathrm N\mathfrak n)^v$.
Bound $|A_i(\beta_i)|$ by
$|A_i(1)|+\int_{1-\delta}^1|A_i'(v)|\,dv$.
Cauchy--Schwarz and the previous bound at each fixed $v$ give
$\sum_i|A_i(\beta_i)|^2\ll U\sum|c_{\mathfrak n}|^2$, since the
derivative only inserts a factor bounded by $\log C$.
Restoring $U^{-\beta_i}$ proves \eqref{eq:longorth}.
\end{proof}

\begin{lemma}\label{p3:lem-factor}
For an integer $j\ge1$ let $\tau_j(\mathfrak n)$ be the number of ordered
factorizations $\mathfrak n=\mathfrak n_1\cdots\mathfrak n_j$ into integral
ideals. Then $\tau_j(\mathfrak n)\ll_{j,\epsilon}(\mathrm N\mathfrak n)^\epsilon$
for every $\epsilon>0$.
\end{lemma}
\begin{proof}
The function $\tau_j$ is multiplicative, and
\[
  \tau_j(\mathfrak p^v)=\binom{v+j-1}{j-1}\le j^v,
\]
the number of maps from $v$ distinct copies of $\mathfrak p$ to the $j$
factors. This is bounded by $(\mathrm N\mathfrak p)^{\epsilon v}$ for all
large primes. At the finitely many smaller ones absorb the polynomial in
$v$ into the same exponential times a constant.
\end{proof}

\begin{proposition}\label{prop:density}
For each of the above characters let $L_\psi$ have an absolutely
convergent series and reciprocal on $\Re s>1$,
\[
 L_\psi(s)=\sum_{\mathfrak n}
 \frac{a(\mathfrak n)\psi(\mathfrak n)}{(\mathrm N\mathfrak n)^s},
 \qquad L_\psi(s)^{-1}=\sum_{\mathfrak n}
 \frac{b(\mathfrak n)\psi(\mathfrak n)}{(\mathrm N\mathfrak n)^s}.
\]
Assume $a,b$ are independent of $\psi$, equal one on the unit ideal,
inverse for convolution on ideals and
$|a(\mathfrak n)|+|b(\mathfrak n)|\ll_\epsilon
(\mathrm N\mathfrak n)^\epsilon$ for every $\epsilon>0$.
Suppose each $L_\psi$ is holomorphic on $\Re s\ge1/4$ and, uniformly,
\begin{equation}\label{eq:polydensity}
             |L_\psi(s)|\ll (R(2+|\Im s|))^M
                    \qquad(1/4\le\Re s\le2)
\end{equation}
for a fixed $M\ge1$. There is a fixed $\delta>0$ depending only
on $M,d$ such that outside $O(R^{1/2})$ prime moduli,
\[
     L_\psi(s)\ne0\qquad(\Re s\ge1-\delta,\quad|\Im s|\le R)
\]
for every $\psi$ at that modulus.
\end{proposition}
\begin{proof}
Use a short inverse sum to detect a zero and raise the resulting
Dirichlet polynomial to a power to obtain a long sum. For this
classical method in the zeta setting see \cite[arXiv v2, \S13.1, definition of Type~I zeros and (13.1)]{GM}. Here a longer initial cutoff allows
us to use only the polynomial bound and \eqref{eq:longorth}.
Fix
$A_0=\lceil16(2M+4)\rceil$, $X=R^{A_0}$,
$D=10d$ and $\delta=1/(16(A_0+D+1))$.
At each exceptional modulus choose one offending $\psi_i$ and one
zero $s_i=\beta_i+\mathrm i\tau_i$ in the box. Its real part is at most one by
the reciprocal series. Put
\[
 M_i(s)=\sum_{\mathrm N\mathfrak r\le R}
    b(\mathfrak r)\psi_i(\mathfrak r)(\mathrm N\mathfrak r)^{-s},
 \qquad
 c(\mathfrak n)=\sum_{\substack{\mathfrak r\mid\mathfrak n\\
                      \mathrm N\mathfrak r\le R}}
             b(\mathfrak r)a(\mathfrak n/\mathfrak r).
\]
Here $c(1)=1$, $c(\mathfrak n)=0$ for $1<\mathrm N\mathfrak n\le R$, and
\[
  |c(\mathfrak n)|\le\sum_{\mathfrak r\mid\mathfrak n}
      |b(\mathfrak r)a(\mathfrak n/\mathfrak r)|
      \ll_\epsilon(\mathrm N\mathfrak n)^\epsilon
\]
uniformly, by Lemma~\ref{p3:lem-factor} with $j=2$ and smaller exponents
for the individual factors.

\proofstep{Detecting a zero} With the smooth cutoff of Proposition~\ref{prop:wave},
\begin{align*}
 \sum_{\mathfrak n}
  \frac{c(\mathfrak n)\psi_i(\mathfrak n)}
       {(\mathrm N\mathfrak n)^{s_i}}\,\rho(\mathrm N\mathfrak n/X)
 &=\frac1{2\pi i}\int_{\Re z=1}
      L_{\psi_i}(s_i+z)M_i(s_i+z)X^z\widehat\rho(z)\,dz\\
 &\ll X^{-1/4}R^{2M+2}=o(1).
\end{align*}
Indeed shift to $\Re z=-1/4$. The zero cancels the sole pole.
There are $O(R)$ ideals of norm at most $R$ by the balanced lattice
count in the preceding proof, summed over classes and dyadic ranges.
Hence $M_i\ll R^2$ throughout this shift. Apply
\eqref{eq:polydensity} using $2+|\tau_i+\Im z|\ll R(2+|\Im z|)$
and rapid decay of $\widehat\rho$.

\proofstep{Counting the zeros} The unit term is one. Consequently for each $i$ one of the
$O(\log R)$ common intervals $(N,2N]$, $N=2^h R<X$, $h\ge0$ integral,
contributes a sum of modulus $\gg1/\log R$. Group the indices by one
such choice. For a fixed group let $j$ be the least positive integer
with $U=N^j\ge R^D$. Then $j\le D$ and $U\le R^{A_0+D}$.
Raise the selected sum to the $j$th power. The coefficients multiplying
$\psi_i(\mathfrak n)(\mathrm N\mathfrak n)^{-s_i}$ are independent of
$i$ within this group, supported in $[U,2^jU]$ in norm, and
$O_\epsilon(U^\epsilon)$ by Lemma~\ref{p3:lem-factor}.
Lemma~\ref{lem:longorth} and the ideal count give
\[
    \#\{\text{indices in the group}\}(\log R)^{-2j}
              \ll_\epsilon U^{-1+2\delta}U^{1+\epsilon}.
\]
Taking $\epsilon=2\delta$ and summing over the intervals gives
$O((\log R)^{2D+1}R^{1/4})=O(R^{1/2})$, as required.
\end{proof}

\begin{corollary}\label{cor:smallgrowth}
Under the hypotheses of Proposition~\ref{prop:density}, for the same
$\delta$ and all the twists at each nonexceptional modulus,
\[
        |L_\psi(s)|\ll_\epsilon R^\epsilon
        \qquad(\Re s\ge1-\delta/2,\quad|\Im s|\le R/2)
\]
for every fixed $\epsilon>0$.
\end{corollary}
\begin{proof}
Take $H>3$ fixed so large that $|L_\psi(s)-1|\le1/2$ for
$\Re s\ge H-1$ by absolute convergence with a common majorant.
For $|t|\le R/2$ center discs at $H+it$ and put
\[
   r_1=H-1+\delta/2,\qquad r_2=H-1+3\delta/4,\qquad
   r_3=H-1+7\delta/8 .
\]
For large $R$ the closed disc $|z|\le r_3$ lies in the zero-free
rectangle. Write $g(z)$ for the logarithm of $L_\psi(H+it+z)$ on
this disc normalized by its branch near one at the center, obtained
by integrating the logarithmic derivative. On the unit disc $|g|$
is bounded by an absolute constant by the logarithmic series.
On $|z|\le r_3$ we have $\Re(g-g(0))\le J$ with $0<J\ll\log R$ by
\eqref{eq:polydensity} and absolute convergence to the right of two.
The function
\[
        \frac{g-g(0)}{2J-(g-g(0))}
\]
has modulus at most one and vanishes at zero. Dividing by the coordinate
and applying the maximum principle gives the bound $|z|/r_3$.
Hence $|g|\ll_{H,\delta}1+J$ on the disc of radius $r_2$.

\proofstep{Interpolation} The maximum of $\log|g|$ on $|z|=r_1$ is bounded by linear
interpolation of its maxima at radii $1,r_2$ in the variable
$\log r$. Indeed subtract that affine function of $\log|z|$ on the
annulus and use the harmonic maximum principle off the zeros, at which
$\log|g|$ tends to $-\infty$. The identically zero case is immediate.
Thus $|g|\ll_{H,\delta}(1+J)^{\log r_1/\log r_2}$ for $|z|\le r_1$
by the maximum principle. Since the exponent is strictly below one,
exponentiating gives the assertion up to $\Re s=H$. Farther right
use the original absolute bound.
\end{proof}

\subsection{Growth, reflection and the conclusion}\label{c02:growth}

\sectionopening{In this subsection, we verify the remaining hypotheses of
Proposition~\ref{prop:wave} for the twists (Lemmas~\ref{p3:lem-polybound}
and~\ref{p3:lem-densityhyp}), using Proposition~\ref{c02:prop-height} and the
results of Subsection~\ref{sec:density}, and prove
Theorem~\ref{thm:averaging}.}

Let $h=f\chi$ be a relevant twist with conductor norm $Q$ as above,
and abbreviate $G=G_h$, $L=L_h$, $\Lambda=\Lambda_h$.
For sufficiently large moduli $P_h=1$. Thus $L=e^{-G}\Lambda$
is holomorphic on $\Re s>0$, with $\Lambda$ of order at most one.

\begin{lemma}\label{p3:lem-polybound}
For each fixed $0<\sigma_0\le1/4$, $L$ satisfies a polynomial bound on
$\sigma_0\le\Re s\le2$, uniform in the twist $h$.
\end{lemma}
\begin{proof}
Use
\[
                    R(s)=\frac{\Lambda(s)}{\Lambda(s+3)}
                              \qquad(-1\le\Re s\le2).
\]
The denominator is nonzero there by the absolutely convergent
logarithm. On $\Re s=-1$ the quotient has modulus one by reflection.
On $\Re s=2$ the logarithms of both finite products are bounded by
a constant and \eqref{eq:der} on a segment of length three gives
\[
       |R(s)|\ll e^{3|r_h|}(2+|\Im s|)^{C_d}.
\]
This bound, with a larger fixed exponent, holds on the strip. Indeed
the inverse denominator there has logarithmic modulus at most
$O_h((2+|\Im s|)\log(2+|\Im s|))$ by integrating \eqref{eq:der}.
The growth of the numerator now permits the rectangle argument of
Proposition~\ref{prop:classical}, dividing by a fixed sufficiently high
power of $s+2$ and multiplying by $e^{\delta s^2}$ before letting
$\delta\downarrow0$. The final boundary constants are uniform.
Multiplying by $L(s+3)e^{G(s+3)-G(s)}$ gives the claim by
\eqref{eq:der} and \eqref{eq:size}. The logarithmic series for $L$
is absolutely bounded on any fixed half-plane $\Re s\ge1+\epsilon$.
\end{proof}

\begin{lemma}\label{p3:lem-densityhyp}
Put $R=B^\ell$ and fix one match for each $\psi$. The functions $L$ satisfy
the hypotheses of Proposition~\ref{prop:density}, with $M$ in
\eqref{eq:polydensity} independent of $k,\ell$. Hence
Proposition~\ref{prop:density} and Corollary~\ref{cor:smallgrowth} apply
simultaneously to all these characters at all but $O(R^{1/2})$ moduli.
\end{lemma}
\begin{proof}
Lemma~\ref{p3:lem-polybound} at $\sigma_0=1/4$ proves \eqref{eq:polydensity}
before the height shift with $M$ independent of $k,\ell$, since
$|r_h|\ll\log R$ uniformly by \eqref{eq:size}.
By Proposition~\ref{prop:individual} the coefficients for $L$
are $\mathfrak a(\mathfrak n)\psi(\mathfrak n)$.
Replacing each $b_{w,j}$ by $-b_{w,j}$ in the local exponential
gives the inverse coefficients twisted in the same way. The two
untwisted sequences are inverse for ideal convolution by multiplication
of local series. Lemma~\ref{lem:newton} bounds both at $w^j$ by
$j+1$, so Lemma~\ref{p3:lem-factor} gives the required bounds at all
ideals.
\end{proof}

\emph{The strip bound.} Use the $\delta$ of Proposition~\ref{prop:density} to set $a=\delta/4$ and $\eta=1/2-a$.
Take $\ell>k+1$. Then $T\le2B^k<R/4$ for large $B$.
For $|\Im s|\le R/4$ and $\Re s\ge 1/2+\eta-a=1-\delta/2$,
the corollary gives $L(s+iT)\ll Q^{a/4}$ outside this exceptional
set. For $|\Im s|>R/4$ in the required strip,
\eqref{eq:polydensity} gives $L(s+iT)\ll (2+|\Im s|)^{2M}$.
This proves \eqref{eq:strip}. The polynomial estimate with
$\sigma_0=a$ gives the remaining growth down to the line of reflection.

\emph{The multiplier.} In the notation of Proposition~\ref{prop:wave} the finite product
is $L(s+iT)$ and the multiplier is
\[
  \gamma(s)=\epsilon_h
     \exp\{\overline{G(1-\bar s+iT)}-G(s+iT)\}.
\]
It is holomorphic and nonzero throughout $0<\Re s<1$.
In $a\le\Re s\le1/2$ the real logarithm of its modulus is the
real part of a difference of $G$ along a horizontal segment of
length $1-2\Re s$. Equations \eqref{eq:der} and \eqref{eq:size}
bound its modulus on $\Re s=a$ by
$O(Q^{2\eta}(B(1+|\Im s|))^A)$ with $A$ fixed in terms of $k,d,a$
and the fixed data. The multiplier has polynomial growth throughout
this strip. Its modulus on the central line is one and the derivative
of its negative argument is $2\Re G'(1/2+i(T+t))$, as needed in
\eqref{eq:steady}.

\begin{theorem}\label{thm:averaging}
Assume data (1)--(3) of the beginning of this section for a character
$f$ of a two-dimensional unitary representation, and \eqref{eq:neg}.
By Proposition~\ref{prop:mixed} below, \eqref{eq:mixed} for this $f$ may
replace \eqref{eq:neg}.
\begin{enumerate}
\item Without using \eqref{eq:start}: the system attached to $f$ by
Proposition~\ref{prop:individual} satisfies the reflection hypothesis of
Section~\ref{sec:initial}. That is, for large fixed $k$ and then $\ell$,
Proposition~\ref{prop:wave} applies to it at one common height for each
large $B$, with at most $O(B^k+B^{\ell/2})$ exceptional moduli, the stated
bounds on the centers and the phase bound \eqref{eq:steady}.
\item If moreover \eqref{eq:start} holds, then $\bpi$ is tempered at every
place.
\end{enumerate}
\end{theorem}

Part (2) is weaker than Theorem~\ref{thm:structural}, which needs
neither \eqref{eq:neg} nor the zero-density argument. Part (1) is used in
Subsection~\ref{sec:initialcorrelation}, where \eqref{eq:start} is
replaced by a correlation condition.

\begin{proof}[Proof of Theorem~\ref{thm:averaging}]
\proofstep{Part (1)} Part (1) is the content of the preceding subsections. The strip bound,
the growth estimate and the multiplier bounds were derived from
data (1)--(3) and \eqref{eq:neg} alone, through the conductor
concentration, the common height and the zero-density estimate.
\eqref{eq:start} enters only in Part (2).

\proofstep{Part (2) outside a finite set} Choose $k$ sufficiently large for the phase argument and for
Propositions~\ref{prop:long} and~\ref{prop:classical}. Choose $\ell$
large enough for both applications of Proposition~\ref{prop:wave}.
Here $M$, hence $\delta,a$, can be chosen before $\ell$.
The common height argument excludes at most $B^k$ moduli
for large $B$. Removing also $O(B^{\ell/2})$ moduli from the density
estimate, the preceding bounds with $\eta=1/2-a$ give the auxiliary
side of Corollary~\ref{cor:localcompare}. Equation \eqref{eq:start}
gives the initial degree-one agreement. The cusp-form side uses the
two unconditional estimates already proved. Applying the corollary
at each place outside a fixed finite set proves agreement of both
local polynomials there.

\proofstep{All places} To include all ramified and infinite places, fix a unitary
Hecke character $\tau$ (in the final step, the one given by
Lemma~\ref{lem:globalize}, with $\tau_v\simeq\delta^\vee$ at the target place $v$)
and a match $\chi$. For $h=f\chi$ the same
completed equation is available, even though this need not be a prime
twist. Choose a finite set $\mathcal P$ of rational primes containing
all those under the exceptions to \eqref{eq:slice}, the agreement of
local polynomials, and the matching of $\chi$ with $\tau$. Include
also the primes under all ramified places and a desired finite place.
Let $S$ consist of the places above $\mathcal P$ and infinity.
Then
\[
 D^S(s)=\frac{\Lambda_h(s)}{P_h(s)}
   \exp\left(-G_h(s)-\sum_{p\in\mathcal P}\sum_{j\ge1}
                   \frac{m_h(j\log p)}{j}p^{-js}\right).
\]
To verify this identity expand the logarithms far to the right and
use \eqref{eq:slice} with $f_w/j=1/(j/f_w)$, then continue
meromorphically. The exponential is holomorphic and nonvanishing for
$\Re s>0$, and the polynomial has no roots in the open strip.

Here $D^S$ is the incomplete $L(s,\bpi\otimes\tau)$, hence entire, and
$B_{D^S}(0)$ depends only on zeros in $0<\Re s<1$, where the identity holds.
Consequently $B_{D^S}(0)=0$ by the reflected functional equation.
For degree two this excludes any nontempered component of $\bpi$.
Indeed it would have a negative exponent on a degree-one block,
so the corresponding globalized character gives a strictly positive
term in \eqref{eq:real}. This argument needs no hypothesis concerning
any other degree-two cusp form.
\end{proof}

The averaging argument works even if the behavior at a moving
rational twisting prime in Theorem~\ref{thm:quadratic} is unavailable,
provided the prime-ideal twist estimates used here are supplied.

\subsection{The part of the signed estimate that remains}
\label{c02:remains}

\sectionopening{In this subsection, we compute the limiting form on
one-dimensional matches (Lemma~\ref{c02:lem-rankone}) and show that in
Theorem~\ref{thm:averaging} the signed estimate \eqref{eq:neg} may be
replaced by the mixed estimate \eqref{eq:mixed}
(Proposition~\ref{prop:mixed}). The estimate \eqref{eq:neg} is used only
on a much smaller space than the one in its statement, and its missing
part can be isolated exactly.}

\begin{lemma}\label{c02:lem-rankone}
Let $V=\sum_i c_i\chi_i$ be a real combination of one-dimensional matches
of Hecke characters $\psi_i$, with $\sum_i c_i=0$. Then
\begin{equation}\label{eq:rankonesign}
 [V,V]_\infty
  =\frac12\sum_{w\nmid\infty}\log q_w
     \sum_{a\ge0}\ \sum_{\mathcal C}
               \left(\sum_{i\in\mathcal C}c_i\right)^2\ge0 .
\end{equation}
where the classes $\mathcal C$ group the indices according to equal
restrictions of $\psi_{i,w}$ to $\cO_w^\times$ if $a=0$, and to
$1+\mathfrak p_w^a$ otherwise. The sum has only finitely many nonzero
terms.
\end{lemma}

\begin{proof}
We use \eqref{eq:chiconductor}. The conductor exponent
of $\psi_{i,w}\bar\psi_{j,w}$ counts precisely the $a$ where the two
restrictions differ. The archimedean shifts of the finitely many
quotients have vanishing effect on the differences in the limit at
infinity, by the estimate used in \eqref{eq:condrankone}. Common terms
cancel by $\sum_i c_i=0$. In the remaining sum replace the indicator of
inequality by one minus the indicator of equality and use the same
cancellation. This proves the formula.
\end{proof}

The proof of Lemma~\ref{c02:lem-rankone} makes no use of \eqref{eq:neg}.

\begin{proposition}\label{prop:mixed}
In the averaging argument, and so in Theorem~\ref{thm:averaging}, one may
replace \eqref{eq:neg} by the following condition with a constant $C_f\ge0$.
For every $V$ as above and every real $a$,
\begin{equation}\label{eq:mixed}
  \liminf_{y\to\infty}[aD_0+V,aD_0+V]_y\ \ge -C_f a^2 .
\end{equation}
If $f$ is a sum of two one-dimensional matches, this holds with
$C_f=0$.
\end{proposition}
\begin{proof}
By \eqref{eq:monotone} the form on formal pairs $(a,V)$ obtained by
adding $C_f a^2$ to the diagonal is positive semidefinite at every
$y\ge4$ and at its limit. Cauchy--Schwarz applied to $(1,0)$ and
$(0,V)$ now gives the same estimates as before with the squared norm
of $D_0$ increased by $C_f$. All norms and inner products confined
to the differences of characters are unchanged. The split case follows
from \eqref{eq:rankonesign}.
\end{proof}

\begin{remark}\label{c02:rem-local}
There is a useful sufficient local description of the missing sign.
Suppose for each finite list the limits of
$K_y(h_i\bar h_j)$, after subtracting a common multiple depending on
$y$ of $n_i n_j$, are nonnegative linear combinations, with common
weights, of local codimensions of invariants on
$V_i\otimes V_j^\vee$ for finite subgroups acting on the $V_i$.
This includes the signed calculation for ordinary Artin conductors on
a common finite Galois quotient. In the lower ramification numbering
the weights at $w$ are $\tfrac12\log q_w\, |G_a|/|G_0|$ for $a\ge0$,
by the definition \cite[arXiv v2, \S4, (76)--(77), p.~35]{FJ}. For a subgroup $H$
the normalized group average projects onto the invariants, so its
trace is their dimension. Consequently
\[
 \sum_{i,j} c_i c_j
       \operatorname{codim}(V_i\otimes V_j^\vee)^H
       =-\frac1{|H|}\sum_{g\in H}
                      \left|\sum_i c_i h_i(g)\right|^2\le0
        \qquad\left(\sum_i c_i n_i=0\right).
\]
The common multiple cancels too. This proves the sign under the
description. There is no such description assumed for the general
measures of Section~\ref{sec:auxgroup}. Assigning genuine local
conductors to the auxiliary products would itself require a proof.
\end{remark}

\subsection{A local spectral test for the signed estimate}
\label{c02:spectraltest}

\sectionopening{In this subsection, we give a sufficient condition for
\eqref{eq:neg}, closer to an argument by an explicit formula, in terms of
the zeros of the products $\Lambda_h$ (Proposition~\ref{prop:spectraltest}).
Subsection~\ref{c02:maxprinciple} gives a sufficient condition for its
hypothesis \eqref{eq:localspectral}.}

Write $m_h^0(t)$ for the sum of the
multiplicities of \emph{all} zeros of the entire
$\Lambda_h$ of ordinate $t$, where $h=h_i\bar h_j$.
In this argument we require no assertion about
their real parts beyond the closed critical strip.
For a fixed real virtual
character $U=\sum_i c_i h_i$ of dimension zero define the signed
multiplicities
\[
           \nu_U(t)=\sum_{i,j} c_i c_j m^0_{h_i\bar h_j}(t).
\]
Here $m^0_h\ge0$ for every $h$, but $\nu_U$ has no sign in general.

\begin{proposition}\label{prop:spectraltest}
Retain the data and properties (1)--(3) above.
For each such $U$, suppose there are $\rho>0$ and $M_U<\infty$ such
that for all real, even, nonnegative $\phi\in C_c^\infty(-\rho,\rho)$,
\begin{equation}\label{eq:localspectral}
        \sum_t \nu_U(t)\widehat\phi(t)
          \le M_U\int\phi(x)\,dx,\qquad
        \widehat\phi(t)=\int\phi(x)e^{-itx}\,dx .
\end{equation}
Then \eqref{eq:neg} holds with $C=0$ for the lists considered. It suffices for
the averaging argument to impose this on
$U=aD_0+V$ as in Proposition~\ref{prop:mixed}.
\end{proposition}
\begin{proof}
\proofstep{An explicit formula} We first prove as $y\to+\infty$, with $r=y-1/2$, that
\begin{equation}\label{eq:ordpoisson}
       2\Re\frac{\Lambda_h'}{\Lambda_h}(y)
                =\sum_t m_h^0(t)\frac{2r}{r^2+t^2}+o_h(1).
\end{equation}
Put $H(z)=\Lambda_h(1/2+z)$ and consider
$J(w)=H(z)H(-z)$ with $w=z^2$. This is entire by evenness, with
$\log^+|J(w)|=O_h(1+|w|^{3/4})$ by the order bound. Write the zeros of $\Lambda_h$ with
multiplicity as $\rho=1/2+a_\rho+it_\rho$.
By \eqref{eq:alog} and the formula for $\Lambda_h$
there are no zeros in $\Re s>1$, and reflection then
gives $|a_\rho|\le1/2$.

The zeros of $J$ are
$(a_\rho+it_\rho)^2$ with one contribution from
each $\rho$. Indeed away from zero the two
square roots account for the two factors. At
zero the order of the product in $z$ is twice
the central order of $\Lambda_h$, so the order
in $w$ is the central order.
Remove the zero at the origin and call the result $J_0$.

\proofstep{The factorization of $J$} On a circle of radius $R$ containing no zero, factor out for each
zero $a$ in the disc the function $R(w-a)/(R^2-\bar a w)$, of boundary
modulus one. The remaining nonvanishing holomorphic function has a
logarithm in the disc. The mean value of its real part gives
\[
   \frac1{2\pi}\int_0^{2\pi}\log|J_0(Re^{i\theta})|\,d\theta
             =\log|J_0(0)|+\sum_{|a|<R}\log(R/|a|).
\]
Thus
$\frac1{2\pi}\int_0^{2\pi}\big|\log|J_0(Re^{i\theta})|\big|\,d\theta
=O_h(1+R^{3/4})$, by bounding the positive part. The number of zeros
$a$ with $|a|\le R$ is $O_h(1+R^{3/4})$ by using a radius between
$2R$ and $3R$. Thus
$\sum_\rho(1+t_\rho^2)^{-1}<\infty$ by summing over
dyadic ranges of $|w|$ and using $|a_\rho|\le1/2$.

At fixed $w>1/4$ the logarithmic derivative of the remaining function
is $O_h(R^{-1/4})$ as $R\to\infty$. Indeed the positive-degree Taylor
coefficients of its logarithm in the variable $w/R$ are twice the
corresponding Fourier coefficients of the boundary real part.
Differentiate the convergent series at $|w|/R\le1/2$.
The removed factors contribute
$1/(w-a)+\bar a/(R^2-\bar a w)$ each to the logarithmic derivative.
The second terms sum to $O_h(R^{-1/4})$. Passing to infinity and
restoring the zero at the origin gives
\[
                J'(w)/J(w)=\sum_\rho\frac1{w-(a_\rho+it_\rho)^2}.
\]
\proofstep{Proof of \eqref{eq:ordpoisson}} For real $r\ge1$, reflection gives
$J(r^2)=\epsilon_h|H(r)|^2$. Taking logarithmic
derivatives with respect to $r$ gives the sum of
$2r/(r^2-(a_\rho+it_\rho)^2)$ over $\rho$.
Replacing each summand by $2r/(r^2+t_\rho^2)$
introduces an error bounded by
\[
           C\frac{r(1+|t_\rho|)}{(r^2+t_\rho^2)^2}
                 \le \frac{2C}{1+t_\rho^2}.
\]
Indeed
$\Re\big(r^2-(a_\rho+it_\rho)^2\big)\ge3(r^2+t_\rho^2)/4$. The error tends
to zero for each fixed zero. By the summability
just proved the total error tends to zero,
which proves \eqref{eq:ordpoisson}.

\proofstep{Conclusion} At real $y\to\infty$ the logarithmic derivative of $P_h$ is $O_h(1/y)$
and that of \eqref{eq:alog} tends to zero by absolute convergence.
Consequently
\begin{equation}\label{eq:poissonsign}
          -2[U,U]_y=\sum_t\nu_U(t)\frac{2r}{r^2+t^2}+o_U(1).
\end{equation}

To estimate the right side choose a smooth even cutoff $0\le b\le1$
supported in $(-\rho,\rho)$ and equal to one near zero. Use
$\phi_r(x)=b(x)e^{-r|x|}$ in \eqref{eq:localspectral}. This is
legitimate by convolution with nonnegative even smooth functions of
integral one and sufficiently small shrinking support. Indeed the
transform of $e^{-r|x|}$ is $2r/(r^2+t^2)$ by direct integration.
The difference $g_r(x)=(1-b(x))e^{-r|x|}$ satisfies
$\|g_r\|_1+\|g_r''\|_1=O_b((1+r)^2e^{-c r})$ for some $c>0$
when $r\ge1$. Thus
\[
          \widehat\phi_r(t)=\frac{2r}{r^2+t^2}
                       +O_b((1+r)^2e^{-c r}/(1+t^2)).
\]
The mollifier transforms have modulus at most one and converge
pointwise to one. The proved summability justifies the limit for each
$r$. Since $\int\phi_r\le2/r$, equations \eqref{eq:localspectral}
and \eqref{eq:poissonsign} imply $\liminf_{y\to\infty}[U,U]_y\ge0$.
Apply \eqref{eq:monotone}.
\end{proof}

\subsection{A maximum principle that gives the spectral test}
\label{c02:maxprinciple}

\sectionopening{In this subsection, we give a sufficient quadratic-form
argument for \eqref{eq:localspectral} of Subsection~\ref{c02:spectraltest}
(Lemma~\ref{lem:maximum}, Corollary~\ref{p3:cor-maximum}). It specifies the
additional positivity required of a realization of the spectrum.}

Let $Z$ be a locally
compact space with a point $e$, a positive measure of full support,
finite on compact sets, and a continuous real function $l$ with
$l(e)=0$. On a vector lattice of continuous compactly supported
real functions set
\[
 M(A)=\int_Z A,\qquad N(A)=\int_Z A e^l .
\]
A vector lattice here means a real linear space closed under taking
pointwise minima and maxima. Suppose $E$ is a nonnegative quadratic
form there with symmetric polarization $E(A,B)$, so $E(A,A)=E(A)$.
Suppose for $A,B\ge0$,
\begin{equation}\label{eq:lattice}
  (E-MN)(A\vee B)+(E-MN)(A\wedge B)
               \le(E-MN)(A)+(E-MN)(B).
\end{equation}
For a linear subspace of the lattice, the test functions, assume the
existence of a linear map $A\mapsto H(A)$ to continuous functions on $Z$ satisfying
\begin{equation}\label{eq:hidden}
 \int_Z H(A)D=M(A)N(D)+N(A)M(D)-2E(A,D)
\end{equation}
for every $D$ in the lattice. Assume each neighborhood of $e$ contains
the support of a nonnegative test function positive at $e$.

\begin{lemma}\label{lem:maximum}
If $A$ is a nonnegative test function with $A(e)=0$, then
$H(A)(e)\ge0$.
\end{lemma}
\begin{proof}
Otherwise choose a nonnegative test function $B$ with $B(e)>0$ and
support where $H(A)<-c$ for some $c>0$. For small $\delta>0$ put
$F=A-\delta B$, $D=\max(0,-F)$. Then $D\le\delta B$,
$A\vee(\delta B)=A+D$ and $A\wedge(\delta B)=\delta B-D$.
Expanding \eqref{eq:lattice} for $A,\delta B$ gives
\[
      \int_Z H(F)D\ \ge\ 2E(D)-2M(D)N(D)
                            \ \ge\ -2\delta N(B)M(D).
\]
By compactness $H(F)<-c/2$ on the support of $D$ for small $\delta$,
whereas $M(D)>0$ since $D(e)>0$. The two estimates contradict each
other as $\delta\downarrow0$.
\end{proof}

\begin{corollary}\label{p3:cor-maximum}
Suppose $l$ pushes the measure to Lebesgue measure. Suppose the spectral
realization of each $U$ supplies a nonnegative bounded continuous function
$g_U$ on $Z$ with $g_U(e)=0$ such that, for every test $\phi$ in
\eqref{eq:localspectral},
\[
 A(z)=g_U(z)e^{-l(z)/2}\phi(l(z))
\]
is a test function with
\[
          \sum_t\nu_U(t)\widehat\phi(t)=M(A)+N(A)-H(A)(e).
\]
Then \eqref{eq:localspectral} holds with $M_U=2e^{\rho/2}\|g_U\|_\infty$.
\end{corollary}
\begin{proof}
Here $A\ge0$ and $A(e)=0$, so $H(A)(e)\ge0$ by Lemma~\ref{lem:maximum}.
Since $\phi$ is supported in $(-\rho,\rho)$,
\[
  \sum_t\nu_U(t)\widehat\phi(t)\le M(A)+N(A)
    \le\|g_U\|_\infty\int_\R\big(e^{-x/2}+e^{x/2}\big)\phi(x)\,dx
    \le2e^{\rho/2}\|g_U\|_\infty\int\phi(x)\,dx .
\]
\end{proof}

The typical $g_U$ would be a squared absolute character sum or an
induction of such a sum, vanishing at $e$ by dimension zero.

The only lattice inequality used is
the one for a test function and an arbitrarily small positive bump
near $e$. Even a spectral identity $2E(A)=\sum m_\lambda
\|T_\lambda A\|^2$ with nonnegative multiplicities gives no such
lattice inequality by linear algebra alone. For instance on two points
with counting measure and $l=0$, take $E(A)=2(A_1+A_2)^2$.
Then $E-MN=(A_1+A_2)^2$ violates \eqref{eq:lattice} on the two
coordinate vectors. Section~\ref{sec:latcontact} proves the needed
sign directly for a positive cone with this lattice bound
and common character data. Constructing such a realization
for the representations in question remains open.

\subsection{An initial correlation in place of trace agreement}
\label{sec:initialcorrelation}

\sectionopening{In this subsection, we drop \eqref{eq:start} and replace it
by a correlation condition on the traces $t_\rho$. We compute their second
moments (Lemma~\ref{lem:charmean}, Proposition~\ref{prop:orthchar},
Lemma~\ref{lem:rankone}) and prove that a correlation of some $t_\rho$
with $a$ suffices for temperedness (Theorem~\ref{thm:findtrace}), using
Theorem~\ref{thm:correlation} of Section~\ref{sec:initial} and
Theorem~\ref{thm:averaging}.}

Assume the group, elements, Hecke matches, measures and completed
equations in the three numbered hypotheses of this section. We drop
\eqref{eq:start}, including the choice of $f$. For each irreducible
continuous unitary representation $\rho$ under consideration let
$n_\rho=\dim\rho<\infty$, $t_\rho=\Tr\rho$, $t_{\rho,w}=t_\rho(g_w)$.
When applying the comparison to $\bpi$ below we additionally assume
that for each one-dimensional character $\xi$ under consideration
either it matches a Hecke character or \eqref{eq:mixed} holds for
$f=1+\xi$, and that the two-dimensional ones satisfy
\eqref{eq:mixed} with $f=t_\rho$. The character moment arguments
themselves use neither of these two extra conditions.

\begin{lemma}\label{lem:charmean}
For each such $\rho$ there is $m_\rho\in\{0,1\}$ with
\[
    \lim_{x\downarrow0}x\sum_{f_w=1}
       \frac{|t_{\rho,w}|^2\log q_w}{q_w^{1+x}}=m_\rho,\qquad
    \lim_{u\to\infty}[\,|t_\rho|^2\,]_{u,h}=h m_\rho\quad(h>0).
\]
In dimension two, under the mixed estimate, the system associated to $t_\rho$ by
Proposition~\ref{prop:individual} satisfies the reflection hypothesis, by
Theorem~\ref{thm:averaging}(1) and Proposition~\ref{prop:mixed}.
\end{lemma}
\begin{proof}
\proofstep{The pole of $D$ at one} Write $D=e^{G_{t_\rho\bar t_\rho}}L_{t_\rho\bar t_\rho}$.
There is no nonzero $b$ with $e^{ib\ell}$ occurring in the
endomorphism representation. Otherwise an intertwiner gives
$\rho\simeq\rho\otimes e^{ib\ell}$ by irreducibility, and taking
determinants gives $e^{ib n_\rho\log q_w}=1$ for every $w$.
Two distinct underlying rational primes have incommensurable
logarithms by unique factorization. Hence the only possible pole
of $D$ on $\Re s=1$ is at one. Its order there is at most one.
Indeed split the endomorphism representation into the scalar line
and its orthogonal complement of character $h_0$. The latter has
no invariants by Schur's lemma. By linearity of the moments,
\[
   D(s)=e^{b s}(e^{G_1}L_1)(s)(e^{G_{h_0}}L_{h_0})(s)
\]
for a real $b$, dropping the last factor for a zero complement.
The first product after the exponential has a simple pole at one
by \eqref{eq:matchatoms} for the trivial character and the ordinary
zeta pole. The last product is regular there by the restriction on
the roots of $P_{h_0}$. Thus we need no assumption bounding repeated
roots of the polynomial for the whole endomorphism representation.

\proofstep{The moments} The negative logarithmic derivative at $1+z$ differs from the prime
series in the first assertion, without the initial $x$ and with
$z$ replacing it in the exponent, by a function holomorphic on
$\Re z>-1/2$. This follows from \eqref{eq:slice}, the bounded data
and the summability of all indices $j\ge2$ there. Its residue at
zero is nonnegative by positivity of the prime series on the
real approach, and at most one by this pole bound. If it is zero the
series has finite sum at zero by monotone convergence, so the
interval sums tend to zero.

If it is one, the prime series cannot
have a pole at $it$, $t\ne0$. Indeed sum it at $x,x+it,x+2it$
with coefficients $3,4,1$, take the real part and multiply by $x>0$.
Each summand is nonnegative since
$3+4\cos v+\cos(2v)=2(1+\cos v)^2$. A zero of $D$ at $1+it$
would give a limit at most $3-4<0$ since $1+2it$ is not a pole.
The positive measure argument of Lemma~\ref{lem:fourth} gives
the stated interval limit.

\proofstep{The reflection hypothesis} The reflection estimates through \eqref{eq:strip} and the phase
derivative bound used only the numbered hypotheses and the conductor
estimate, in its weaker form by Proposition~\ref{prop:mixed}.
The identity \eqref{eq:start} was used only after those estimates
in the averaging argument.
\end{proof}

\begin{proposition}\label{prop:orthchar}
Under the three numbered hypotheses of Section~\ref{sec:auxgroup}
alone, for
irreducible finite-dimensional unitary $\rho,\rho'$ and real $\gamma$,
\[
 \lim_{x\downarrow0} x\sum_{f_w=1}
 \frac{t_{\rho,w}\overline{t_{\rho',w}}\log q_w}
      {q_w^{1+x+i\gamma}}
    =\dim\operatorname{Hom}_{\mathcal G}
               (\rho'\otimes e^{i\gamma\ell},\rho).
\]
In particular $m_\rho=1$. The interval sum
$[t_\rho\bar t_{\rho'}]_{u,h}$ equals
$\int_u^{u+h} e^{i\gamma y}\,dy+o(1)$ if the representations are
related by such a twist, and tends to zero otherwise.
\end{proposition}
\begin{proof}
\proofstep{The functional $\lambda$} For any character $t$ denote the Abel limit against the constant
one by $\lambda(t)$. As in Lemma~\ref{lem:charmean} it exists and
equals the signed pole order of $e^{G_t}L_t$ at one, counting a
zero negatively. It is additive by the prime sum. The trivial
character has value one, and every other irreducible has value a
nonpositive integer by the condition on $P_t$. The second moment
bound in Lemma~\ref{lem:charmean} applies to all irreducibles, since
its proof did not use the mixed estimate or a match for $\rho$.
Cauchy--Schwarz therefore leaves only $0,-1$ for a nontrivial
irreducible.

\proofstep{No irreducible of negative mean} Suppose $\lambda(t_\sigma)=-1$. Then $m_\sigma=1$ and the Abel
mean of $|t_\sigma+1|^2$ is zero. For every nontrivial irreducible
$\rho\not\simeq\sigma$, Cauchy--Schwarz gives
\[
       \lambda(t_\sigma\bar t_\rho)=-\overline{\lambda(t_\rho)}.
\]
The tensor on the left has no trivial summand by Schur's lemma.
Thus both sides vanish. In particular $\sigma$ is the only
irreducible of negative mean and is self-dual by conjugation.
The tensor $\sigma\otimes\rho^\vee$ contains no copy of $\sigma$
for any such $\rho$, since each such copy contributes $-1$ and
nothing contributes positively. For $\rho=\sigma$ the same exclusion
holds because the trivial summand has multiplicity one and
$m_\sigma=1$. The identity
\[
 \operatorname{Hom}(\sigma,\sigma\otimes\rho^\vee)
      \simeq\operatorname{Hom}(\sigma\otimes\rho,\sigma)
      \simeq\operatorname{Hom}(\rho,\sigma^\vee\otimes\sigma)
\]
of intertwining spaces follows by evaluating and inserting dual
bases. Hence the endomorphism representation of $\sigma$ consists
only of the scalar line. This makes $\sigma$ a nontrivial quadratic
character. Write its values as $\xi_w\in\{1,-1\}$.

Consider
\[
     B(s)=\prod_{w\notin S}
        (1-q_w^{-s})^{-1}(1-\xi_w q_w^{-s})^{-1}
\]
with $S$ containing infinity and the places above the finitely many
rational prime exceptions in \eqref{eq:slice} for the two characters.
Take $S$ to consist of full rational fibers at finite places.
By \eqref{eq:slice} this is the product of $e^{G_1}L_1$ and
$e^{G_{t_\sigma}}L_{t_\sigma}$ times the inverse archimedean and
deleted factors, all corrections holomorphic and nonzero for
$\Re s>0$. The trivial product has only a simple pole at one
in this half-plane by its Hecke identification. The quadratic
character cannot equal $e^{ib\ell}$, since its square is trivial and
the determinant argument would give $b=0$. Its product therefore
has no pole and has a zero at one since $\lambda(t_\sigma)=-1$.
Consequently $B$ is holomorphic throughout $\Re s>0$.

Both possible Euler series have nonnegative coefficients and dominate
$(1-q_w^{-2s})^{-1}$ coefficientwise. Taylor expansion as in
Lemma~\ref{lem:fourth}, now applied to $B$ itself at a real $s_0>1$,
forces convergence of its series at $1/2$. This contradicts the
divergence of the incomplete zeta series at one.

\proofstep{Conclusion} It follows that $\lambda$ counts trivial summands. Applying this to
$t_\rho\bar t_{\rho'}e^{-i\gamma\ell}$ proves the limit. Two different
matching frequencies would give a nonzero norm self-twist, excluded
by the determinant argument in Lemma~\ref{lem:charmean}. The Laplace
transform in the interval assertion has at most this single pole
on the imaginary axis by the logarithmic derivative computation,
with residue one when present. Subtract the transform of
$e^{i\gamma y}\,dy$ on the positive half-line in that case.
The transform is then regular across the axis. Since both traces
are bounded, the variation argument of
Theorem~\ref{thm:correlation}, using $P$ from Lemma~\ref{lem:fourth}
and ordinary length for domination, proves the interval assertion.
\end{proof}

\begin{lemma}\label{lem:rankone}
Let $\xi$ be a one-dimensional character used in the correlation tests,
not assumed to match a Hecke character, and assume the mixed estimate
\eqref{eq:mixed} for $f=1+\xi$. Then $[\xi\bar a]_{u,h}\to0$ for every
$h>0$, with $\xi_w=\xi(g_w)$ in the sum, and zero Abel correlation
at every frequency.
\end{lemma}
\begin{proof}
The reflection estimates preceding Lemma~\ref{lem:charmean} also
apply to the reducible character $1+\xi$ by the stated mixed estimate.
A cofinite match of $1+\xi$ with $q_w^{i\gamma}a_w$ would give
a positive Abel correlation of $1$ with $a$ at $\gamma$, equal to
$1+\lambda(\bar\xi)\ge1$ by Proposition~\ref{prop:orthchar}.
This is impossible by standard nonvanishing as in
Section~\ref{sec:correlate}. Thus at every frequency the prime
transform of $(1+\xi)\bar a$ has at most a simple pole of nonpositive
integral residue, by \eqref{eq:residual}.

Subtract the transform
for $\bar a$, regular on the boundary. Any nonzero residue for
$\xi\bar a$ must be $-1$ by Cauchy--Schwarz, since both Abel
squared norms tend to one. Thus at that frequency the Abel mean of
$|a_w+q_w^{-i\gamma}\xi_w|^2$ tends to zero. In particular, writing
$Y_w=|a_w|$ and
\[
 \mathbb E_x c=x\sum_{f_w=1,\ w\notin S}
                       c_w(\log q_w)q_w^{-1-x},
\]
we would have $\mathbb E_x(Y-1)^2\to0$.

If $\bpi$ has a nontrivial self-twist, the twisting character is
quadratic. Its Abel mean is zero by ordinary Hecke nonvanishing.
It takes the value $-1$ on a set of limiting mass $1/2$, and
there $a_w=0$ away from the exceptions by the self-twist identity.
Otherwise $\operatorname{Ad}\bpi$ is cuspidal and the proof of
Lemma~\ref{lem:fourth} gives
$\mathbb E_x(Y^2-1)^2\to1$. We claim that
$\mathbb E_x Y^6=O(1)$ in this case. Indeed apply
Kim--Shahidi \cite[Theorem A, pp.~837--838]{KS} to the two unitary
cuspidal representations $\bpi$ and $\operatorname{Ad}\bpi$ over
$F$. Their tensor product at the good places is realized by a sum
of unitary cuspidal constituents in total degree six; that the
constituents are unitary cuspidal is stated in \cite[Theorem A, p.~838]{KS}
(``irreducibly induced from unitary cuspidal representations''), as noted after
Proposition~\ref{prop:ksproduct}. Its trace
$a_w(Y_w^2-1)$ is the sum of the corresponding traces. Each has
bounded Abel second moment by positivity of its incomplete self-pair
logarithmic derivative and the simple pole at one, as in
Lemma~\ref{lem:fourth}. Only an upper bound is needed, so all
higher-power terms can be dropped. Cauchy--Schwarz over the finite
list gives the claim since $Y^6\le 2Y^2(Y^2-1)^2+2Y^2$.
But
\[
 \mathbb E_x (Y^2-1)^2
 \le \big(\mathbb E_x(Y-1)^2\big)^{1/2}
        \big(\mathbb E_x((Y-1)^2(Y+1)^4)\big)^{1/2}\to0
\]
by the sixth moment, a contradiction. Thus the transform is regular
along the axis. The interval argument in Theorem~\ref{thm:correlation}
proves the assertion.
\end{proof}

In particular under \eqref{eq:neg} no identification of additional
one-dimensional group characters with Hecke characters is needed for
the tests below. The matches from Hecke characters to the group in
the first numbered hypothesis are still needed.

\begin{theorem}\label{thm:findtrace}
Assume data (1)--(3) of this section, without \eqref{eq:start}. For the
characters used below assume \eqref{eq:mixed} with $f=t_\rho$ for each
two-dimensional $\rho$. For each one-dimensional $\xi$ assume that $\xi$
matches a Hecke character or that \eqref{eq:mixed} holds for $f=1+\xi$.
Then each of the following suffices for temperedness of $\bpi$ at every
place.
\begin{enumerate}
\item For some irreducible $\rho$ with $n_\rho\le2$ and some $h>0$,
$[t_\rho\bar a]_{u,h}\not\to0$ as $u\to\infty$, and
\eqref{eq:opposite} is excluded for this character at every frequency.
\item For a finite list of these irreducibles of arbitrary dimensions
and $c_\rho\ge0$ with $\sum c_\rho\le1$, let
$T_w=\sum c_\rho t_{\rho,w}/n_\rho$. Suppose
\begin{equation}\label{eq:third}
 \limsup_{x\downarrow0}\Re\left(
   x\sum_{f_w=1,\ w\notin S}
       \frac{T_w\bar a_w\log q_w}{q_w^{1+x}}\right)>\frac13 .
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
In the first case one-dimensional traces are excluded by the
nonvanishing argument after Theorem~\ref{thm:correlation} or by
Lemma~\ref{lem:rankone}. The
second moment in Lemma~\ref{lem:charmean} must be one by
Cauchy--Schwarz and Lemma~\ref{lem:fourth}. Thus
Theorem~\ref{thm:correlation} gives \eqref{eq:phasematch}. The
character $e^{-i\gamma\ell}t_\rho$ satisfies \eqref{eq:start}.

In the second case the one-dimensional contributions tend to zero
by the same logarithmic derivative argument. For $n_\rho\ge3$,
Cauchy--Schwarz and the two moment lemmas bound the upper limit
of the absolute value of the correlation for $t_\rho/n_\rho$
by $1/n_\rho$. Consequently a two-dimensional trace has strictly
positive real upper limit. The first assertion of
Theorem~\ref{thm:correlation} applies at frequency zero.
In both cases Theorem~\ref{thm:structural} gives the result.
\end{proof}

\begin{remark}\label{c02:rem-matrixcoeff}
Condition \eqref{eq:third} can be tested using a single
matrix coefficient averaged over conjugates. Let $\rho$ now be
a finite direct sum of the allowed irreducibles and $\|X\|\le1$.
Write $K_\rho$ for the compact closure of its image. Average
$\langle k\rho(g_w)k^{-1}X,X\rangle$ over $K_\rho$ with Haar
probability and inner product linear in the first variable.
On each summand the averaged matrix commutes with the group, hence
equals $t_{\rho_j,w}/n_{\rho_j}$ times the identity by its trace.
Thus the weights in the theorem are the squared norms of the
projections of $X$, added over equal constituents. Conversely any
finite list of weights can be realized this way.
\end{remark}

\subsection{An analytic obstruction to the opposite sign}
\label{sec:analyticopposite}

\sectionopening{In this subsection, we show that the opposite sign
\eqref{eq:opposite} in Theorem~\ref{thm:correlation} forces a simple zero
of a mixed product, the summability \eqref{eq:powerdeficit} and the
failure of the cancellation estimate \eqref{eq:diagonalcancel}
(Proposition~\ref{prop:signpole}). This is used in
Proposition~\ref{prop:antiadj} and in Subsection~\ref{sec:latnegative}.}

Let $\rho$ be an irreducible
two-dimensional representation as in Lemma~\ref{lem:charmean},
including its mixed estimate. Suppose there is no cofinite match
\eqref{eq:phasematch} and \eqref{eq:opposite} holds at $\gamma$.
Write $\sigma=e^{-i\gamma\ell}\rho$, and let $u_{w,1},u_{w,2}$ be
the eigenvalues of $\sigma(g_w)$. Put
\[
  b_{w,j}=\Tr\sigma(g_w^j),\qquad
  a_{w,j}=\alpha_{w,1}^j+\alpha_{w,2}^j .
\]
Here the notation $b_{w,j}$ is used only at places where the
fiber formula agrees with the group trace. Omit a sufficiently
large finite set $S$ including infinity and full rational fibers
at finite places, including the exceptions for the central character
match and the finitely many characters used below. Group the factors
by place in the mixed product
\[
 L_{\rm mix}(s)=
    \prod_{w\notin S}\prod_{k,l=1}^2
            (1-u_{w,k}\overline{\alpha_{w,l}}q_w^{-s})^{-1}
                       \qquad(\Re s>1).
\]

\begin{proposition}\label{prop:signpole}
Let $\rho$ be irreducible and two-dimensional as in
Lemma~\ref{lem:charmean}, satisfying \eqref{eq:mixed} with $f=t_\rho$.
Assume there is no cofinite match \eqref{eq:phasematch} at $\gamma$, and that
\eqref{eq:opposite} holds at $\gamma$. With the notation just introduced,
$L_{\rm mix}$ has a simple zero
at one and, for some $\delta>0$,
\begin{equation}\label{eq:powerdeficit}
               \sum_{w\notin S}\frac{|a_w+b_{w,1}|^2}
                                 {q_w^{1-\delta}}<\infty .
\end{equation}
Neither $L_{\rm mix}(s)$ nor $C_S(s+i\gamma)$ can extend
holomorphically along the entire real segment $[1/2,1]$.
More precisely, if the latter extends holomorphically along
$(1/2,1]$, then
\[
     \liminf_{t\downarrow0}t\,|C_S(1/2+t+i\gamma)|>0 .
\]
Thus, writing $C_S(s)=\sum_{n\ge1} c_n n^{-s}$ by grouping equal
norms, the cancellation estimate
\begin{equation}\label{eq:diagonalcancel}
   \sum_{\log n\le U}c_n n^{-1/2-i\gamma}=o(U)
                                   \qquad(U\to\infty)
\end{equation}
is impossible at this frequency.
\end{proposition}
\begin{proof}
\proofstep{The simple zero} The unit interval limits in \eqref{eq:opposite} imply the corresponding
zero Abel limit by summing and integrating by parts as in the proof
of Theorem~\ref{thm:correlation}. Hence $xR(x+i\gamma)\to -1$ by
Cauchy--Schwarz, Lemma~\ref{lem:fourth} and $m_\rho=1$
(Proposition~\ref{prop:orthchar}). By
\eqref{eq:residual} the continued $C_S(1+z+i\gamma)$ has a simple
zero at $z=0$. The exact identity is
\[
     L_{\rm mix}(s)= C_S(s+i\gamma)
          \prod_{w\notin S}
             (1-\det\sigma(g_w)\overline{d_w}q_w^{-2s})^{-1}.
\]
Indeed the series $\sum_{j\ge0} h_j(u,v)h_j(a,b)X^j$ has
numerator $1-uvabX^2$ over the product of $1-ra'X$ with
$r\in\{u,v\}$ and $a'\in\{a,b\}$, counting multiplicities.
For distinct variables in each pair expand
$h_j(u,v)=(u^{j+1}-v^{j+1})/(u-v)$ and similarly for $a,b$,
sum the four geometric series and put them over a common denominator.
The resulting coefficient identities are polynomial, so the same
formula holds at repeated variables. Use $a,b$ equal to the conjugate
parameters of $\bpi$, and absorb the phase $q_w^{-i\gamma}$ into the
two roots of the first system. The correcting product is absolutely
convergent and nonzero on $\Re s>1/2$. This proves the simple zero.
The correction itself can have a pole at $1/2$, for example when
the determinants agree.

\proofstep{Proof of \eqref{eq:powerdeficit}} Let $B_\bpi$ be the incomplete self-pair of $\bpi$ and $B_\sigma$
the incomplete product of the character of $\sigma\otimes\sigma^\vee$.
The latter is formed from $L_{t_\sigma\bar t_\sigma}$ by deleting
the exceptional rational primes, by \eqref{eq:slice}. It has a
simple pole at one by Proposition~\ref{prop:orthchar}, and no pole on
$0<s<1$ by the completed equation. The same assertions hold for
$B_\bpi$ by \cite[\S3.2]{HT}. Consequently
\[
       B(s)=B_\bpi(s) B_\sigma(s)
              L_{\rm mix}(s)\overline{L_{\rm mix}(\bar s)}
\]
is holomorphic at one, and for $\Re s>1$
\[
    \log B(s)=\sum_{w\notin S}\sum_{j\ge1}
        \frac{|a_{w,j}+b_{w,j}|^2}{j}q_w^{-js}.
\]
All logarithms here are the Euler logarithms, convergent by
Lemma~\ref{lem:fourth} and the bounds on higher powers.
The coefficients of $B$ are nonnegative and dominate those of this
logarithm by exponentiation.

 Its abscissa of convergence is therefore
strictly below one. Indeed a Dirichlet series with nonnegative
coefficients cannot be regular at a finite real abscissa of
convergence. A disc of regularity there would allow Taylor expansion
about a real point just to its right reaching a point strictly to
the left, where the series would converge by interchanging the
nonnegative sums as in Lemma~\ref{lem:fourth}. This proves
\eqref{eq:powerdeficit} from the terms with $j=1$.

\proofstep{Growth of the mixed product} Assume first that $L_{\rm mix}$ extends
holomorphically along $(1/2,1]$. Then $B$ does too. Its Dirichlet
series converges at every real $s>1/2$ by the same argument.
The Euler logarithm converges there by domination and its exponential
is $B(s)$ by nonnegative summation.

Let $\omega$ be the unitary central character of $\bpi$, so
$\omega(w)=d_w$, and fix a match $\chi_\omega$ on $\mathcal G$.
Use the virtual representation
\[
          W=\operatorname{Sym}^2\sigma-\chi_\omega .
\]
A virtual representation here is a formal difference, with trace and
multiplicities taken by subtraction. Write $m$ for the sum of the
squares of its irreducible multiplicities. It is a positive integer
since $\dim W=2$. If $\chi_\omega=\det\sigma$, one has $m\ge2$.
Indeed after tensoring by $(\det\sigma)^{-1}$ the character becomes
$|t_\sigma|^2-2$, by the two eigenvalues. The scalar line has
multiplicity $-1$ in this difference and the complementary
three-dimensional representation has no scalar constituent.

Put $Z_w=2\Tr W(g_w)$. Away from the fixed exceptions,
\[
   a_{w,2}+b_{w,2}=Z_w+a_w^2-b_{w,1}^2 .
\]
Moreover,
\[
  \sum_{w\notin S}\frac{|a_w^2-b_{w,1}^2|}{q_w}
  \le
    \left(\sum_{w\notin S}\frac{|a_w+b_{w,1}|^2}{q_w^{1-\delta}}\right)^{1/2}
    \left(\sum_{w\notin S}\frac{(|a_w|+2)^2}{q_w^{1+\delta}}\right)^{1/2}
  <\infty
\]
by \eqref{eq:powerdeficit} and the self-pair. As $t\downarrow0$,
\[
  \sum_{w\notin S}\frac{|Z_w/2|^2}{q_w^{1+2t}}
                  =m\log(1/t)+O(1).
\]
Indeed expand the squared character by tensoring with the dual.
The prime series with an extra $\log q_w$ at exponent $1+z$ differs
from $m/z$ by a function holomorphic at zero. This follows term by
term from Proposition~\ref{prop:orthchar} and its logarithmic
derivative argument, with the omitted higher powers and higher
residue degrees regular there. Integrating from $2t$ to a fixed
small positive number proves the formula.

Keeping just $j=2$ in $\log B$, using boundedness of $Z_w$ and
$|Z+e|^2\ge |Z|^2-2|Z||e|$, gives
\[
   \log B(1/2+t)\ \ge\ 2m\log(1/t)-O(1).
\]
Both self-pairs are bounded near $1/2$, so
$|L_{\rm mix}(1/2+t)|\gg t^{-m}$. This also proves that no
holomorphic extension along the closed segment is possible.

\proofstep{The lower bound for $C_S$} Now suppose $C_S(s+i\gamma)$ extends holomorphically along
$(1/2,1]$. The product identity gives the same continuation for
$L_{\rm mix}$. The correcting product is the incomplete product of
$\xi=\det\sigma\,\overline{\chi_\omega}$ evaluated at $2s$, by
\eqref{eq:slice} with the exceptional rational primes deleted.
It is $O(t^{-\epsilon})$ at $s=1/2+t$, where $\epsilon=1$ if
$\xi$ is trivial and $\epsilon=0$ otherwise. Indeed the trivial
product has a simple zeta pole and the other products have no pole
at one by the restriction on $P_\xi$. Consequently
\[
     |C_S(1/2+t+i\gamma)|\gg t^{-m+\epsilon}\ge t^{-1}
                         \qquad(0<t<1\text{ sufficiently small}),
\]
as claimed.

\proofstep{The cancellation estimate} Finally let $F(U)$ denote the partial sum on the left of
\eqref{eq:diagonalcancel}. If it were $o(U)$, partial summation
would give the continuation
\[
 C_S(s+i\gamma)=(s-1/2)\int_0^\infty F(U)e^{-(s-1/2)U}\,dU
                              \qquad(\Re s>1/2).
\]
At $s=1/2+t$ this is $o(1/t)$ by splitting the integral at a
fixed large $U$ and bounding the tail by an arbitrarily small
multiple of $t\int_0^\infty U e^{-tU}\,dU$. This is a contradiction.
\end{proof}

The cancellation in \eqref{eq:diagonalcancel} would thus exclude
the opposite sign without any control of the correcting product
beyond the given character equations. Proposition~\ref{prop:continuefirst}
only supplies continuation near one. The proposed group has no given
representation for $\bpi$ at this point, so its completed equations
cannot simply be applied to $L_{\rm mix}$.

\section{Recovering all places from squared traces}
\label{sec:squared}

\sectionopening{In this section, we avoid the sign problem of
Subsection~\ref{sec:analyticopposite} by comparing with the self-pair,
whose first coefficient is $|a_w|^2$ and whose local factor detects a
complementary series even at a ramified place. We prove a uniqueness lemma
for errors on logarithmic intervals (Lemma~\ref{lem:intervalrigid}), the
comparison of squared traces (Theorem~\ref{thm:squared}) and its
consequences (Corollaries~\ref{cor:quadraticsquared}
and~\ref{cor:unsigned}, Proposition~\ref{prop:antiadj}).
Subsections~\ref{sec:latnegative}--\ref{sec:ratio} treat one-sided
versions: an integrated obstruction at the negative sign, a one-sided test
with one product (Theorem~\ref{thm:onesided}), one comparison in arbitrary
rank (Theorem~\ref{thm:allone}), the projection and sign problems, and the
exponents permitted on the open half-line (Theorem~\ref{thm:patterns}).}

The absolute convergence argument of
Theorem~\ref{thm:quadratic} fails at index three for the self-pair.
We first strengthen the analytic uniqueness lemma, allowing
errors of order $1/k$ on unit intervals of log norm $k$ after
weighting by the inverse square root of the norm.

\begin{lemma}[Uniqueness from logarithmic intervals]\label{lem:intervalrigid}
The conclusions of Lemma~\ref{lem:fourier} still hold if
\eqref{eq:ac} is replaced by the two conditions
\begin{equation}\label{eq:block}
 \sum_{j\ge1}|h_{p^j}|<\infty\ \ (p\text{ fixed}),\qquad
 \sum_{k\ge0}\left(\sum_{k\le\log n<k+1}|h_n|\right)^2<\infty ,
 \qquad h_{p^j}=\frac{u(p,j)}{j p^{j/2}},
\end{equation}
taking $h_n=0$ off prime powers.
\end{lemma}
\begin{proof}
\proofstep{A mean value bound} Write $b_k$ for the inner sum. Cauchy--Schwarz with $e^{-xk}$
gives absolute convergence in $\Re s\ge1/2+x$ for every $x>0$.
Hence $D=e^H$ there. For every absolutely summable sequence $d_n$
and $T\ge1$ we have
\begin{equation}\label{eq:localLtwo}
 \frac1{2T}\int_{-T}^{T}
       \left|\sum_n d_ne^{-it\log n}\right|^2dt
 \ll \sum_{k\ge0}\left(\sum_{k\le\log n<k+1}|d_n|\right)^2 .
\end{equation}
Majorize the indicator by $e^{1-(t/T)^2}$. Integrating gives
a constant times the kernel
$\exp(-T^2(\log n-\log m)^2/4)$, by the Fourier transform of the
Gaussian. For indices in blocks $k,l$ this exponential is at most
$\exp(-(\max(0,|k-l|-1))^2/4)$. Sum first at fixed difference,
applying Cauchy--Schwarz to the two block sums, and then sum the
convergent series over differences.

\proofstep{The centered difference} Choose $r>0$ with $r\log n\notin2\pi\Z$ for all $n\ge2$, avoiding
a countable set. Take the same centered difference at displacements
$\pm ir$ as in Lemma~\ref{lem:fourier}, now at $s=1/2+x+it$.
It equals
\[
 U_x(t)=J_x(t)+\sum_n e_n n^{-x-it},
 \qquad e_n=4\sin^2(r\log n/2)h_n ,
\]
where $J_x$ tends uniformly to $J_0$ as $x\downarrow0$ by dominated
convergence. The limit tends to zero at infinity by the
Riemann--Lebesgue lemma for the absolutely continuous part of the
measure in that proof. Also
\[
            \lim_{x\downarrow0}e^{2i\Im U_x(t)}=1\quad\text{a.e.}
\]
Indeed on the boundary except for the discrete zeros and poles
and their two translates, $D(s)/\overline{D(s)}=\epsilon$.
The quotient at the central point squared divided by the two shifted
quotients thus tends to one on approach from the right.

\proofstep{Separation of the primes} For each prime put $V_p(z)=\sum_{j\ge1} e_{p^j}z^j$, continuous
on $|z|=1$ by the first hypothesis. By \eqref{eq:localLtwo} the
normalized $L^2[-T,T]$ norm of the part of the prime sum with
$p>P$ is $O(\eta_P)$, where
\[
  \eta_P^2=\sum_{k\ge0}
      \left(\sum_{p>P,\ k\le j\log p<k+1}|h_{p^j}|\right)^2
                           \longrightarrow0
\]
by domination by $b_k^2$, uniformly in $T\ge1,x>0$.

Taking $x\downarrow0$ for fixed $T,P$ and using bounded
convergence on the exponential, Cauchy--Schwarz and
$|e^{ia}-e^{ib}|\le |a-b|$ for real $a,b$, gives
\[
 \left|1-\frac1{2T}\int_{-T}^T
          \prod_{p\le P}\exp(2i\Im V_p(p^{-it}))\,dt\right|
      \ll\eta_P+\frac1{2T}\int_{-T}^T |J_0(t)|\,dt .
\]
As $T\to\infty$ the last term vanishes and the mean inside the
modulus tends to
\[
     \prod_{p\le P}\frac1{2\pi}\int_0^{2\pi}
                        \exp(2i\Im V_p(e^{iu}))\,du .
\]
To check this, approximate each factor uniformly by a trigonometric
polynomial, truncating $V_p$ and then the exponential series.
Only the constant monomial survives the time average since the
logarithms of the primes are rationally independent.

\proofstep{Conclusion} These products tend to one as $P\to\infty$. Every factor has
modulus at most one, hence has modulus exactly one. Its continuous
integrand of modulus one must be constant, by rotating and taking
real parts. Thus $\Im V_p$ is constant on the circle by connectedness.
Its positive Fourier coefficients $e_{p^j}/(2i)$ vanish, so every
$h_n=0$ by the choice of $r$. Lemma~\ref{lem:fourier} now applies
with zero prime series.
\end{proof}

\begin{remark}\label{c02:rem-block}
The first condition of \eqref{eq:block} cannot be omitted. For one prime $p$
take $D(s)=p^{(s-1/2)/2}-p^{-(s-1/2)/2}$. This is reflected with
$\epsilon=-1$, and $h_{p^j}=-1/j$ satisfies the second hypothesis
since each block contains only boundedly many of these powers.
\end{remark}

\begin{lemma}\label{lem:eight}
Let $\bpi\in\cA_2$. For $u\ge1$ and all finite places outside a finite set
depending on $\bpi$ (containing the bad places of $\bpi$ and of its symmetric
fourth power), including higher residue degrees, one has
\[
 \sum_{u\le\log q_w<u+1}\frac{(1+|a_w|^8)\log q_w}{q_w}\ll_\bpi1 .
\]
\end{lemma}
\begin{proof}
Use Kim's symmetric fourth power theorem in the form recorded in
\cite[(1.3.3), Theorem 1.3.5 and the paragraph preceding it,
Lemma 3.1.1]{Ram}. For the unitary cuspidal $\bpi$ over $F$ this gives
an isobaric sum of unitary cuspidal representations in total degree
five, whose parameters outside finitely many places are
$\alpha_{w,1}^j\alpha_{w,2}^{4-j}$, $0\le j\le4$. Only existence
as a sum is used, including in the dihedral case. One can also check
unitarity of the summands directly. There are arbitrarily large
good places with $|a_w|\le2$ by the two interval limits in
Lemma~\ref{lem:fourth}. At any such place the two roots have modulus
one, since otherwise unitary duality makes the absolute trace
$r+r^{-1}>2$ for $r>1$. Thus every summand has a central character
of modulus one at such a place away from the exceptions, and its
global norm exponent vanishes: a central character of the form $|\cdot|^\sigma\omega_0$, $\omega_0$ unitary,
that has modulus one at some unramified place forces $\sigma=0$.

\proofstep{The summands} For each summand take the negative logarithmic derivative of its
incomplete self-pair. As in Lemma~\ref{lem:fourth}, it has nonnegative
coefficients, is regular on $\Re s\ge1$ except for the pole of
residue one at $s=1$, and its Dirichlet series converges for
$\Re s>1$. Apply the positive measure argument of
Proposition~\ref{prop:windowlimit} with \emph{all} prime powers
retained. The sum of the coefficients divided by their norms over
an interval of fixed logarithmic length is bounded. Enlarging the
interval slightly takes care of endpoints. Retaining only the primes
gives the assertion for the squared modulus of the summand's trace.

\proofstep{Conclusion} By Cauchy--Schwarz this bound holds also for the squared modulus
of the sum $H_w$ of these traces. Put $y=|a_w|^2=a_w^2/d_w$ by
unitary duality. Expanding the five terms gives
$H_w/d_w^2=y^2-3y+1$, so $y^4\le6^4+4|H_w|^2$, using
$y^2-3y+1\ge y^2/2$ for $y\ge6$. Apply the prime count in
Lemma~\ref{lem:fourth} for the constant, and absorb finitely many
places.
\end{proof}

\begin{lemma}\label{lem:latpolyhedral}
Let $\Pi\in\cA_2$ be nonmonomial. If its
symmetric cube or fourth power is noncuspidal,
then outside finitely many places the ratio of
its two parameters is a root of unity of order
$1,2,3$ or $4$. In particular both parameters
have modulus one there.
\end{lemma}
\begin{proof}
Write $x=\alpha+\beta$, $y=\alpha\beta$ at a
spherical place and $t=x^2/y$. Write $\omega$
for the central character. In the notation of
\cite[pp.~177--179]{KS02} the twists denoted by
$A^k$ are $\Sym^k\Pi\otimes\omega^{-1}$, in
particular $A^2=\operatorname{Ad}(\Pi)$. All
identities below are at places where every
representation and character in the identity
is unramified and the indicated lifts have
their usual local parameters. This excludes
only finitely many places.

If $A^3$ is noncuspidal, by
\cite[Theorem 2.2.2, p.~180]{KS02} there is a
nontrivial self-twist $\mu$ of the adjoint and
$A^3$ is the isobaric sum of $\Pi\otimes\mu$
and $\Pi\otimes\mu^2$. Taking determinants of
the self-twist gives $\mu^3=1$. Taking traces
in the sum gives
\[
              x(t-2)=x(\mu(w)+\mu(w)^2).
\]
Thus $t=0$ if $x=0$, and otherwise $t=1$ or $4$.

Suppose $A^3$ is cuspidal and $A^4$ is not.
By \cite[Theorem 3.3.7(3), p.~185]{KS02} there
is a quadratic self-twist $\eta$ of $A^3$,
corresponding to $E/F$, and a nontrivial
character $\chi$ of $E$ giving a self-twist
of $\operatorname{Ad}(\Pi_E)$. The same theorem
gives
\[
       A^4=(\pi(\chi^{-1})\otimes\omega)
           \boxplus(\operatorname{Ad}(\Pi)\otimes\omega\eta),
\]
where $\pi(\chi^{-1})$ is quadratic induction.
At an inert place the self-twist of $A^3$ forces
$x(t-2)=0$, so $t=0$ or $2$. At a split place,
if $t\ne1$, the adjoint trace $t-1$ is nonzero
at both places above $w$. Indeed quadratic
base change at a split place repeats the two
parameters, as in \cite[Ch.~III, (1.1) and
Definition 1.2, p.~199]{AC}. Its self-twist
therefore gives $\chi(w')=1$ at each of those
places. Induction then has trace two, since
at a split place its two entries are the two
character values \cite[\S2.1, p.~179]{KS02}.
Dividing the trace of $A^4$ by $y$ thus gives
\[
             t^2-3t+1=2+t-1,
\]
so $t=0$ or $4$. This includes all cases once
$t=1$ is allowed.

Finally $t=2+\alpha/\beta+\beta/\alpha$.
For $t=4,0,1,2$ respectively the ratio is
one, minus one, a primitive cube root, or a
primitive fourth root. Since $|y|=1$ the
two moduli are one.
\end{proof}

For $\psi$ equal to $1$ or $\eta_r$ from Section~\ref{sec:quad}
write
\[
 \Lambda_\psi^\times(s)
    =\Lambda\big(s,(\bpi\otimes\psi)\times\bpi^\vee\big).
\]
Let $A_\psi^\times(p,j)$ be its finite logarithmic entries, defined
as in \eqref{eq:rationalatoms} using the local pair factors.
In particular for $p$ away from all bad places,
\[
  A_\psi^\times(p,1)=
      \sum_{w\mid p,\ f_w=1}\psi(w)|a_w|^2 .
\]
The auxiliary products $D_\psi$ in the next theorem are as in
\eqref{eq:quadmodel}, now for this comparison. No relation among
their higher coefficients at different twists is stipulated.

\begin{theorem}\label{thm:squared}
Let $\bpi\in\cA_2$. Suppose $D_\psi$ is given for $\psi=1$ and for $\psi=\eta_r$
for each sufficiently large rational prime $r$ admitting a place
of residue degree two in $F$. For each fixed $\psi$ suppose
\begin{equation}\label{eq:squaredtest}
 \sum_{k\ge0}
   \left(\sum_{k\le\log p<k+1}
       \frac{|M_\psi(p,1)-A_\psi^\times(p,1)|}{\sqrt p}\right)^2
                  <\infty .
\end{equation}

Then the entries of $D_1$ agree with those of $\Lambda_1^\times$
at all $p,j$ and $\bpi$ is tempered at every place. If only
finitely many rational primes have a place of residue degree two,
$D_1$ alone with \eqref{eq:squaredtest} suffices.
\end{theorem}

As in Theorem~\ref{thm:quadratic}, the Ramanujan content of the hypothesis
of this theorem, and of Corollaries~\ref{cor:quadraticsquared}
and~\ref{cor:unsigned} below, is the boundedness of $M_\psi$ and $u_\psi$
required in \eqref{eq:quadmodel}. In Corollary~\ref{cor:unsigned} it is
supplied by the unitarity of $t$ and the mass bound, as in
Theorem~\ref{thm:structural}.

\begin{proof}
The completed pair products are meromorphic and reflected by
\cite[\S3.2]{HT}, since both representations are unitary cuspidal.

\proofstep{The first condition of \eqref{eq:block}} As in
\eqref{eq:weakbound} and \eqref{eq:trigamma}, local tensor products and
$\theta=7/64$ \cite[Definition 1 and Theorem 1]{BB11} give
\[
 |A_\psi^\times(p,j)|\le4d\,p^{2\theta j},\qquad
 \Re\mu_{\psi,\nu}^\times\ge-2\theta
\]
for the finite entries and real gamma shifts, respectively. Indeed
each exponent in \eqref{eq:factor} is a sum of two exponents bounded
in modulus by $\theta$. The discrete parts give only nonnegative
additional real shifts. Thus each fixed prime satisfies the first
condition of \eqref{eq:block} for the quotient $D_\psi/\Lambda_\psi^\times$.
Its archimedean logarithm has the required form with growth exponent
$2\theta<1/2$.

\proofstep{The second condition of \eqref{eq:block}} The sum for the actual entries of indices $j\ge4$ even converges
absolutely at $1/2$ since $4(1/2-2\theta)>1$. For bounded entries,
all $j\ge3$ are absolutely summable there. For $j=2$, any bounded
entries satisfy the block condition since
\[
     \sum_{v\le\log p<v+1}\frac1p\ll\frac1v\qquad(v\ge1)
\]
by Lemma~\ref{lem:fourth} for $\Q$.
In checking any fixed index we may group according to unit intervals
of $\log p$ or of $j\log p$. The partitions have bounded overlap for
fixed $j$, so Cauchy--Schwarz gives the same finiteness condition.

For $j=3$ and $p$ away from the fixed exceptions the two possible
residue degrees are one and three. The degree-one contribution is
absolutely summable since
\[
 |\alpha_{w,1}^3+\alpha_{w,2}^3|^2=|a_w^3-3d_wa_w|^2
              \ll 1+|a_w|^8
\]
and $\sum_w(1+|a_w|^8)q_w^{-3/2}<\infty$ over good places by
Lemma~\ref{lem:eight}. For degree three the local entry has
modulus $3|a_w|^2$. Write $\mathcal W_v$ for these places over
$v\le\log p<v+1$, $v\ge1$. By H\"older,
\[
 \sum_{\mathcal W_v}\frac{|a_w|^2}{p^{3/2}}
    \le \left(\sum_{\mathcal W_v}\frac{|a_w|^8}{q_w}\right)^{1/4}
        \left(\sum_{\mathcal W_v}\frac1p\right)^{3/4}
     \ll \frac1v .
\]
Here $q_w=p^3$, and the first factor uses three intervals in
Lemma~\ref{lem:eight}. This proves the required block estimate.
At index two the degree-one contribution also satisfies it, by
$|a_w^2-2d_w|^2\ll1+|a_w|^8$. Thus only the degree-two places
at index two remain. If these lie over finitely many $p$, apply
Lemma~\ref{lem:intervalrigid} directly to $D_1/\Lambda_1^\times$.

\proofstep{Degree-two places} Otherwise apply that lemma to
\[
        \frac{D_1/\Lambda_1^\times}
             {D_{\eta_r}/\Lambda_{\eta_r}^\times}.
\]
The actual entries at index two cancel for every $p\ne r$, since
unramified twisting commutes with the tensor product including at
ramified places of $\bpi$, and the rational quadratic factor occurs
to the second power. The first entries satisfy \eqref{eq:squaredtest}.

At $r$ the actual twisted entries vanish as in \eqref{eq:vanishr},
since the original tensor parameter is unramified. Equality of the
logarithmic entries of the two quotients therefore gives
\[
       A_1^\times(r,j)=M_1(r,j)-M_{\eta_r}(r,j)\qquad(j\ge1).
\]
For fixed $r$ the right side is bounded in $j$. At $j=f_wn$ the
left side is at least $f_w|\alpha_{w,1}^n+\alpha_{w,2}^n|^2$ for
each $w\mid r$, since every term is nonnegative. A root of modulus
$r_0>1$ would force this last absolute trace to be at least
$r_0^n-r_0^{-n}$ by the unitary determinant. Hence all roots above
$r$ have modulus one, so $|A_1^\times(r,2)|\le4d$ independently of
$r$. This gives the required bound at index two for all primes with
a degree-two place outside finitely many exceptions. The lemma now
applies to $D_1/\Lambda_1^\times$ in general.

\proofstep{Conclusion} It follows as in Theorem~\ref{thm:quadratic} that every local factor
of the self-pair, including at infinity, has no pole with positive
real part. If $\bpi_v$ were nontempered, it would have two character
blocks $\chi|\cdot|_v^x,\chi|\cdot|_v^{-x}$ with $x>0$. Indeed
the argument of Corollary~\ref{cor:two} applies also at infinity,
using \cite[Theorems 1, 2, 4 and 5]{K} for conjugation and duality
of parameters there. The tensor contains $|\cdot|_v^{-2x}$, giving a
pole at $2x$ by Lemma~\ref{lem:factor}. This contradiction proves
the assertion.
\end{proof}

The same proof strengthens Theorem~\ref{thm:quadratic}.

\begin{corollary}\label{cor:quadraticsquared}
Let $\bpi\in\cA_2$ and fix $\tau$. Suppose there are products
\eqref{eq:quadmodel} for $\psi=\tau$ and for $\psi=\tau\eta_r$, with $r$ running
over the sufficiently large rational primes admitting a place of residue
degree two in $F$. Suppose that for each such $\psi$ the block condition
\eqref{eq:squaredtest} holds with the standard entries $A_\psi(p,1)$ in place
of $A_\psi^\times(p,1)$. If only finitely many rational primes have a place
of residue degree two, $\psi=\tau$ alone suffices. The second and third
conditions of Theorem~\ref{thm:quadratic} are not assumed. Then all
conclusions of Theorem~\ref{thm:quadratic} hold.
\end{corollary}
\begin{proof}
All terms of index at least three were already
absolutely summable in that theorem. At index two the degree-one
places give $|a_w^2-2d_w|\ll1+|a_w|^2$, enough by
Lemma~\ref{lem:fourth}. We check \eqref{eq:block} for the quotients of standard factors as in
Theorem~\ref{thm:squared}. The first condition holds at each fixed $p$, since
the entries $M_\psi(p,j)$ are bounded and the actual standard entries satisfy
$|A_\psi(p,j)|\le2d\,p^{\theta j}$ with $\theta=7/64$
\cite[Definition 1 and Theorem 1]{BB11}.

In the quotient by the
$\eta_r$-twist the actual index-two entries cancel for $p\ne r$, since
$(p/r)^2=1$. The remaining bounded differences meet the block condition because
$\sum_{v\le\log p<v+1}1/p\ll1/v$. The first quotient comparison again makes
$A_\tau(r,j)$ bounded in $j$ at each selected $r$. Here the entries
may have different phases. But the product of standard factors over
$r$ is then the exponential of an absolutely convergent logarithm
for $\Re s>0$. Since no factor has zeros, none has a pole there.
Thus all roots above $r$ have modulus at most one, and by unitarity of the
spherical component a root of modulus less than one would pair with one of
modulus greater than one, so all have modulus one and $|A_\tau(r,2)|\le2d$.
The second comparison now proves all the original conclusions.
\end{proof}

\begin{corollary}\label{cor:unsigned}
Retain just the three numbered hypotheses of
Section~\ref{sec:auxgroup}. Suppose there is a two-dimensional
unitary character $t$ such that, away from finitely many places,
\begin{equation}\label{eq:unsigned}
 \sum_{k\ge0}
   \left(\sum_{\substack{f_w=1\\ k\le\log q_w<k+1}}
          \frac{\big||a_w|^2-|t(g_w)|^2\big|}{\sqrt{q_w}}\right)^2
                      <\infty .
\end{equation}

Then $\bpi$ is tempered everywhere. In particular it suffices that
$|a_w|=|t(g_w)|$ at all but finitely many degree-one places, with no
condition on the phases.
\end{corollary}
\begin{proof}
Use $h=t\bar t\chi$ with a match $\chi$ of $\psi$. The product
$D_\psi=e^{G_h}L_h$ is reflected after dividing by $P_h$ in the
completed equation. Its entries and archimedean function are bounded
by $4d$, uniformly even at the moving prime. For each fixed $\psi$,
\eqref{eq:slice} at $j=1$ gives \eqref{eq:squaredtest} by the
triangle inequality and \eqref{eq:unsigned}. Apply
Theorem~\ref{thm:squared}.
\end{proof}

This argument needs no conductor estimate, zero hypothesis, or
individual disintegration at bad primes. The comparison can also be
made starting with a representation whose character is
$|t|^2-1$, with its twists, by multiplying by the ordinary
one-dimensional products to restore the scalar line.

\begin{proposition}\label{prop:antiadj}
In the setting of Proposition~\ref{prop:signpole} one has
$\sigma\otimes\xi\simeq\sigma$ for
$\xi=\det\sigma\,\overline{\chi_\omega}$, and $\xi^2=1$.
For some $\delta'>0$ one has
\begin{equation}\label{eq:weakadj}
     \sum_{w\notin S}
       \frac{\big(|a_w|^2-|b_{w,1}|^2\big)^2}{q_w^{1-\delta'}}
                                <\infty .
\end{equation}
If $\bpi$ has no nontrivial self-twist, then $\xi=1$ and
the conjugation action of $\sigma$ on traceless endomorphisms
is irreducible.
\end{proposition}

\begin{proof}
For brevity put $b_w=b_{w,1}$. By unitarity
$a_w=d_w\bar a_w$ and $b_w=\det\sigma(g_w)\bar b_w$.
Subtracting $d_w\overline{a_w+b_w}$ from $a_w+b_w$ gives
$(1-\overline{\xi(g_w)})b_w$. Thus the Abel mean square of the
difference of the traces of $\sigma$ and $\sigma\otimes\xi$ is zero
by \eqref{eq:powerdeficit}. By Proposition~\ref{prop:orthchar}
they are isomorphic. Taking determinants gives $\xi^2=1$.

Since $|b_w|\le2$, one has
\[
       (|a_w|^2-|b_w|^2)^2\le |a_w+b_w|^{4/3}(|a_w|+2)^{8/3}.
\]
H\"older with exponents $3/2,3$, using \eqref{eq:powerdeficit} and
$\sum (|a_w|+2)^8/q_w^{1+\eta}<\infty$ from Lemma~\ref{lem:eight}
for every $\eta>0$, gives \eqref{eq:weakadj} with
$\delta'=(2\delta-\eta)/3$ for $0<\eta<2\delta$, even without
the self-twist restriction.

Now assume there is no nontrivial self-twist. The prime Abel
mean square of $|a_w|^2-1$ is exactly one: $|a_w|^2-1$ is the trace of the
adjoint lift, which is cuspidal by Gelbart--Jacquet \cite[Theorem 9.3]{GJ} since there is no
nontrivial self-twist, and its incomplete self-pair has a simple pole at one,
as in the proof of Lemma~\ref{lem:fourth}. By \eqref{eq:weakadj} the same holds
for $|b_w|^2-1$, since the Abel mean square of the difference tends
to zero (bound $(\log q)q^{-\delta'}$ uniformly).
This is the character of the traceless endomorphisms, so its
squared multiplicities sum to one by
Proposition~\ref{prop:orthchar}. It is irreducible of dimension three.
A nontrivial self-twist of $\sigma$ by $\xi$ would contribute the
line $\xi$ to the traceless endomorphisms by tensor duality.
Hence $\xi=1$.
\end{proof}

\begin{remark}\label{c02:rem-weakadj}
The squared traces, after subtracting one, now have
\emph{positive} Abel correlation equal to one. For example this
follows by Cauchy--Schwarz from \eqref{eq:weakadj} and the preceding
calculation. But \eqref{eq:weakadj} with a small $\delta'$ does not
imply \eqref{eq:unsigned} as an estimate on sequences. To see the
difference, take the absolute error in the squared traces to be
$q_w^{-1/4}$ on degree-one places and zero elsewhere.
The sum in \eqref{eq:weakadj} converges for $\delta'<1/2$, whereas
the inner sums in \eqref{eq:unsigned} are $\gg e^{k/4}/k$ by
Lemma~\ref{lem:fourth}. This example concerns only the inference
between estimates. A proof of the stronger agreement for the actual
characters, or a way of using just the positive adjoint correlation,
is missing.
\end{remark}

\subsection{An integrated one-sided obstruction at the negative sign}
\label{sec:latnegative}

\sectionopening{In this subsection, we test the sign problem of
Proposition~\ref{prop:signpole} by a one-sided estimate on smoothed partial
sums (Proposition~\ref{prop:latnegative}), using
Proposition~\ref{prop:antiadj} and Lemma~\ref{p3:lem-real}.}

We retain the notation
of that proposition and its proof. In particular
$m$ is the sum of squared multiplicities of the
virtual representation $W$, and $\epsilon=1$
if $\xi=1$, $\epsilon=0$ otherwise.
Write
\[
      C(s)=C_S(s+i\gamma)=\sum_{n\ge1}d_n n^{-s},
           \qquad d_n=c_n n^{-i\gamma}.
\]
\begin{lemma}\label{p3:lem-real}
Under the hypotheses of Proposition~\ref{prop:signpole}, $d_n\in\R$ for
every $n\ge1$.
\end{lemma}
\begin{proof}
The local coefficient of index $j$ is
$h_j(u_{w,1},u_{w,2})
\overline{h_j(\alpha_{w,1},\alpha_{w,2})}$.
For either parameter pair $(x_1,x_2)$,
\[
      \overline{h_j(x_1,x_2)}=(x_1x_2)^{-j}h_j(x_1,x_2).
\]
For the unitary
matrix this follows by exchanging the two variables
after division by the determinant. For $\bpi_w$
use unitarity, which identifies the conjugate
Satake multiset with its inverse. Thus conjugation
of the local coefficient multiplies it by
$\xi(g_w)^{-j}$. But $\sigma\otimes\xi\simeq\sigma$
by Proposition~\ref{prop:antiadj}. Consequently
$\xi(g_w)^j h_j(u_{w,1},u_{w,2})=
h_j(u_{w,1},u_{w,2})$, as required.
\end{proof}

For an integer $r\ge0$ and $U\ge0$ put
\[
     F_r(U)=\sum_{\log n\le U} d_n n^{-1/2}
                          \frac{(U-\log n)^r}{r!},
 \qquad
     M_r(V)=\int_0^V (F_r(U))_-\,dU ,
\]
with $y_-=\max(-y,0)$ and the last factor in
the sum interpreted as one for $r=0$.

\begin{proposition}\label{prop:latnegative}
In the setting of Proposition~\ref{prop:signpole}
write $b\ge0$ for the sum of the orders of
vanishing of the two incomplete self-pairs
$B_\bpi,B_\sigma$ at $1/2$. Set
\[
                   k=r+1+m-\epsilon+b/2 .
\]
Then
\begin{equation}\label{eq:latnegative}
                 \limsup_{V\to\infty}
                        M_r(V)/V^k>0.
\end{equation}
If this upper limit is finite, then
$M_r(V)\gg V^k$ for all sufficiently large $V$
and $\int_0^V(F_r(U))_+\,dU=O(1+V^k)$.
More generally, if
\begin{equation}\label{eq:latnegativeexp}
          M_r(V)\ll_\eta e^{\eta V}
                           \qquad\text{for every }\eta>0 ,
\end{equation}
neither self-pair has a zero in $1/2<\Re s<1$,
and
\[
                 \sum_{w\notin S}
     \frac{|a_w+b_{w,1}|^2}{q_w^{1/2+\eta}}<\infty
                           \qquad\text{for every }\eta>0 .
\]
\end{proposition}
\begin{proof}
\proofstep{The Laplace integrals} Assume first \eqref{eq:latnegativeexp}.
For $t=s-1/2$ let $A(s),H(s)$ be the Laplace
integrals against $e^{-tU}\,dU$ of the positive
and negative parts of $F_r$ respectively.
Then $H$ is holomorphic for $\Re s>1/2$ by
integration by parts. Far to the right the
integrals converge absolutely by the Dirichlet
series and
\begin{equation}\label{eq:latpositiveidentity}
             C(s)=t^{r+1}\big(A(s)-H(s)\big).
\end{equation}
Indeed shift each integral by $\log n$ and
use the Laplace transform of $U^r/r!$. The
identity gives holomorphic continuation of
$A$ along the real interval $[1,\infty)$, since
$C$ is regular at one. Its abscissa of convergence
is strictly less than one by the nonnegative
Taylor coefficient argument for Laplace integrals
used in Lemma~\ref{lem:fourth}.

\proofstep{The coupled identity} Use $B_\bpi,B_\sigma,B$ of the proof of
Proposition~\ref{prop:signpole}, and write
$L^S(2s,\xi)$ for the correcting product in
that proof. Set
\[
        K(s)=B_\bpi(s) B_\sigma(s)L^S(2s,\xi)^2,
             \qquad
        D(s)=\exp\big(\tfrac12\log B(s)\big)
                             \quad(\Re s>1).
\]
The Euler logarithm of $B$ has nonnegative
coefficients. Hence $D$ has nonnegative
Dirichlet coefficients bounded by those of
$B$, with constant coefficient one. Its
abscissa of convergence too is strictly less
than one. We have
\begin{equation}\label{eq:latcoupled}
                            D^2=K C^2 .
\end{equation}
Indeed $\xi^2=1$, so the correcting factor
has real coefficients, as does $C$ by
Lemma~\ref{p3:lem-real}. Thus the two conjugate
mixed factors in $B$ are equal. The function
$K$ is holomorphic near each real point of
$(1/2,1)$ by the properties of the self-pairs
and the convergence of the correction at $2s$.

Let $s_*$ be the maximum of $1/2$ and the two
abscissae of $A,D$. On $(s_*,1)$ define $C$
by \eqref{eq:latpositiveidentity}. Identity
\eqref{eq:latcoupled} continues there through
one by the identity theorem for meromorphic
functions. We have $D\ge1$ and $C$ real.
It follows that $C$ never vanishes there and
$K>0$. On the other side of one $C$ was positive,
by its real nonzero Euler product and its limit
one at $+\infty$. Since $C$ has a simple zero at
one, $C<0$ throughout $(s_*,1)$. We conclude
\begin{equation}\label{eq:latcoupledpositive}
          A+G D=H,\qquad
          G=\frac1{t^{r+1}\sqrt K}>0
                                 \qquad(s_*<s<1).
\end{equation}

\proofstep{The abscissa $s_*$} Suppose $s_*>1/2$. Then $G\le H$ on the interval,
so $K$ cannot vanish at $s_*$. The positive
branch defining $G$ extends holomorphically
to a neighbourhood there. Choose real $a>s_*$
sufficiently close to $s_*$ and take Taylor
coefficients of \eqref{eq:latcoupledpositive}
in powers of $a-s$, denoted by subscripts. We
have $A_j,D_j\ge0$, and uniformly for all such
$a$ we have $G_0\ge c>0$ and
$|G_j|,|H_j|\le M R^{-j}$ for fixed $M,R>0$
by Cauchy's estimates. Choose $0<v<R$ so small
that $M(v/R)/(1-v/R)<c/2$, then take $a$
with $a-s_*<v$. Sum the coefficient identities
through degree $l$ with weights $v^j$. The
contribution of $G_j$ for $j>0$ in the product
is bounded in absolute value by
$(c/2)\sum_{j\le l}D_j v^j$ by nonnegativity.
Thus
\[
      \sum_{j=0}^l (A_j+cD_j/2)v^j\le M/(1-v/R).
\]
Let $l$ tend to infinity. By monotone convergence
both the defining integral of $A$ and the
defining series of $D$ converge at $a-v<s_*$,
contradicting the choice of $s_*$. This proves
$s_*=1/2$.

\proofstep{Consequences} In particular $C$ is holomorphic throughout
$\Re s>1/2$, by \eqref{eq:latpositiveidentity}.
Since the Dirichlet series for $D$ converges
there, so does the series for $B=D^2$ by
nonnegative coefficient multiplication. The
Euler logarithm converges absolutely there since
its nonnegative coefficients are dominated by
those of $B$. Its terms of index one give the
asserted convergence. Its exponential is $D^2$
by continuation and has no zeros. Both self-pairs
are holomorphic on $1/2<\Re s<1$ by their
completions, with finite deletions holomorphic
there. For the auxiliary deletions this follows
from bounded coefficients and for the classical
ones from the local polynomials. The correction
is holomorphic and nonvanishing there by absolute
convergence. Now \eqref{eq:latcoupled} on this
strip excludes every zero of either self-pair.

\proofstep{The polynomial claims} It suffices to treat
$M_r(V)=O(1+V^k)$, so \eqref{eq:latnegativeexp}
holds. As shown by retaining index two in the
proof of Proposition~\ref{prop:signpole},
$D(1/2+t)^2=B(1/2+t)\gg t^{-2m}$ as $t\downarrow0$.
Since $K(1/2+t)=O(t^{b-2\epsilon})$, we get
from \eqref{eq:latcoupledpositive}
\[
   H(1/2+t)\ge -C(1/2+t)t^{-r-1}
                                    \gg t^{-k}.
\]
To finish, write this integral as
$t\int_0^\infty M_r(U)e^{-tU}\,dU$ by parts.
For a fixed large $L$, the portion with $U>L/t$
is bounded by
$O(t^{-k}\int_L^\infty (1+y^k)e^{-y}\,dy)$ for
$t<1$. Choose $L$ making this at most half the
lower bound. The remaining portion is at most
$M_r(L/t)$ by monotonicity. Substituting $V=L/t$
gives the asserted lower estimate. Moreover
\[
   \int_0^V (F_r(U))_+\,dU \le e A(1/2+1/V)
        \le e H(1/2+1/V)\ll V^k
\]
for large $V$, using the same integral by parts
for the last bound.
\end{proof}

Thus it would suffice to prove
$M_r(V)=o(V^k)$ for any one $r$. This test
requires no separate upper bound for the positive part.
In the absence of a nontrivial self-twist,
Proposition~\ref{prop:antiadj} gives $\xi=1$ and
$W\otimes(\det\sigma)^{-1}$ is the difference
of the irreducible adjoint representation and
the trivial line. Hence $m=2$ and $k=r+2+b/2$.
The required estimate remains unproved.

\subsection{A one-sided test with one product}
\label{sec:oneside}

\sectionopening{In this subsection, we show that positive discrepancies in
the first coefficients may be left uncontrolled if the quotient has no real
pole to the right of the center (Lemma~\ref{lem:oneway},
Theorem~\ref{thm:onesided}). This is used in Subsections~\ref{sec:allone}
and~\ref{sec:maximal}.}

\begin{lemma}\label{lem:oneway}
In Lemma~\ref{lem:intervalrigid} keep the summability at each
individual prime. Suppose $D$ has no pole at any real $s>1/2$,
and one has $h_n=u_n+v_n$ with $u_n\ge0$ and
\[
             b_k=\sum_{k\le\log n<k+1}|v_n|,
                  \qquad\sum_{k\ge0} b_k^2<\infty .
\]
Then the conclusions of that lemma hold.
\end{lemma}
\begin{proof}
\proofstep{Convergence on $\Re s>1/2$} In the variable $z=s-1/2$ the function
\[
     A(z)=\exp\left(\sum_n u_n n^{-z}\right)
\]
initially defined far to the right has nonnegative Dirichlet
coefficients. Here $u_n,v_n$ may be taken to vanish away from prime
powers, by deleting cancelling pairs. The equality $D=e^H$ there
gives $A$ by multiplying $D(1/2+z)$ by the exponential of the
negative of the affine, integral and $v_n$ terms. These corrections
are holomorphic on $\Re z>0$ by Cauchy--Schwarz and the growth
assumption in \eqref{eq:integral}. Thus $A$ is regular on the
positive real axis. The nonnegative-series argument of
Proposition~\ref{prop:signpole} gives convergence for $\Re z>0$
of both the original and the exponential series, the latter
dominating the former. In particular $\exp H$ represents $D$
on $\Re s>1/2$.

\proofstep{The block estimate} Write $\lambda_n=\log n$. Since $D$ is meromorphic at $1/2$,
taking its negative logarithmic derivative gives on a right
half-disc at zero
\[
     \sum_n \lambda_n (u_n+v_n)e^{-z\lambda_n}
                 =m/z+J(z)
\]
with $m$ an integer of either sign or zero and $J$ holomorphic in
the disc. Choose a nonnegative Schwartz function $\phi$ with
$\phi\ge1$ on $[-1,1]$ and smooth Fourier transform supported in
a smaller interval about zero within this disc in the imaginary
direction. For example square the modulus of the inverse transform
of a smooth bump of nonzero integral, dilate in the real variable
and multiply by a constant.

In the convention
$\phi(y)=\int\widehat\phi(t)e^{ity}\,dt$, multiply the identity
at $z=x+it$ by $\widehat\phi(t)e^{ikt}$ and integrate. For $x>0$
small the contribution of $J$ is bounded independently of $k,x$,
and that of $1/z$ equals
$\int_0^\infty\phi(k-y)e^{-xy}\,dy=O(1)$.
The interchange on the left is absolutely convergent. For $k\ge1$
keep the nonnegative $u_n$ terms in the $k$th block, majorize the
$v_n$ terms by absolute values, and let $x\downarrow0$. Thus for
each $N\ge4$,
\[
 k\sum_{k\le\lambda_n<k+1}u_n
      \ll_N 1+\sum_{l\ge0}(1+|l-k|)^{-N}(l+1)b_l .
\]
Divide by $k$ and use $(l+1)/k\le2+|k-l|$. The resulting sum over
$l$ is square summable in $k$ by the triangle inequality in $\ell^2$
applied to translates of $(b_l)$ with summable weights. Since
$1/k$ also belongs to $\ell^2$, this proves \eqref{eq:block}.
\end{proof}

\begin{theorem}\label{thm:onesided}
For any number field $F$ and $\bpi\in\cA_2$, suppose a single auxiliary product $D_1$
as in \eqref{eq:quadmodel} has a pole at one and that
$\Lambda_1^\times/D_1$ has no pole at any real $s>1/2$, that is, each real zero
of $D_1$ in $(1/2,1)$ is a zero of $\Lambda_1^\times$ of at least the same
order. Assume $M_1(p,1)$ is real away from finitely many
primes, and, writing $y_+=\max(y,0)$, suppose
\begin{equation}\label{eq:oneerror}
 \sum_{k\ge0}
 \left(\sum_{k\le\log p<k+1}
    \frac{\big(M_1(p,1)-A_1^\times(p,1)\big)_+}{\sqrt p}\right)^2
                         <\infty
\end{equation}
outside the exceptions. Then $\bpi$ is tempered everywhere.
\end{theorem}

As in Theorem~\ref{thm:quadratic}, the Ramanujan content of the hypothesis is
the boundedness of $M_1$ and $u_1$ required in \eqref{eq:quadmodel}. The
real-zero condition is also strong. The conclusion, through
Lemma~\ref{lem:oneway}, is $D_1=\Lambda_1^\times\exp(\text{affine})$, so the
original form ``$D_1$ has no real zero on $(1/2,1)$'' would imply that
$\Lambda(s,\bpi\times\bpi^\vee)$ has none there either, which is an open
statement.
\begin{proof}
Apply Lemma~\ref{lem:oneway} to the reflected function
$\Lambda_1^\times/D_1$. Its numerator has only a simple pole at one
on the indicated open half-line by \cite[\S3.2]{HT}.
Its denominator cannot vanish for real $s>1$ by the bounded data
in \eqref{eq:quadmodel}. On $(1/2,1]$ the quotient has no pole by
hypothesis. This verifies the real pole condition.
At the good primes the actual entries at all indices are nonnegative,
being sums with positive weights of squared moduli of power traces.
At index one put the positive part of the normalized difference
in $u_n$, leaving the negative part controlled by \eqref{eq:oneerror}.
At all higher indices put the actual terms in $u_n$. The auxiliary
terms there satisfy the required bound by boundedness, as in the
proof of Theorem~\ref{thm:squared}. At the finitely many exceptional
primes put all terms in $v_n$, using $2\theta<1/2$. Thus the lemma
gives equality of the data, and local detection follows as at the end
of that theorem.
\end{proof}

\begin{remark}\label{c02:rem-onesided}
In the group setting take $D_1=e^{G_{t\bar t}}L_{t\bar t}$
for an irreducible character $t$ of dimension two.
It has a simple pole at one by Proposition~\ref{prop:orthchar}.
Under the stated condition on real zeros it would be enough to show
$|t(g_w)|\le|a_w|$ at almost all degree-one places, or to bound
just the excesses as in \eqref{eq:oneerror}. The real zero
restriction is confined to one product. The group hypotheses
do not give it here. Nor does mean-square closeness by itself
give the required one-sided estimate.
\end{remark}

\subsection{A single comparison in arbitrary rank}
\label{sec:allone}

\sectionopening{In this subsection, we characterize temperedness in any
degree $m$ by one comparison with the self-pair
(Theorem~\ref{thm:allone}), using Lemmas~\ref{lem:intervalrigid}
and~\ref{lem:oneway}, and deduce Corollary~\ref{cor:degree3} in degree two
through the adjoint lift. Subsections~\ref{sec:quarter}
and~\ref{sec:ratio} analyze the case where the condition at the center is
omitted.}

Return to $\bpi\in\cA_m$ in any degree $m$, and put
\[
      \Lambda^\times=\Lambda(s,\bpi\times\bpi^\vee),\qquad
      A(p)=\sum_{w\mid p,\ f_w=1}
                         \left|\sum_{j=1}^m\alpha_{w,j}\right|^2
\]
at unramified $p$. The following criterion involves only this
representation, with no induction on degree and no local
prescription of a second representation.

\begin{theorem}\label{thm:allone}
Temperedness of $\bpi$ at all places is equivalent to the existence
of one meromorphic reflected product $D_1$ of the form
\eqref{eq:quadmodel} satisfying both conditions below.
\begin{enumerate}
\item Its first entries are real outside finitely many primes
and satisfy \eqref{eq:oneerror} there with $A(p)$ in place of
$A_1^\times(p,1)$.
\item $\Lambda^\times/D_1$ has no pole at any \emph{real}
$s\ge1/2$.
\end{enumerate}
If the second condition is imposed only at $s>1/2$, then
$r_v(\bpi)\in\{0,1/4\}$ at every place, and only finitely many
can have radius $1/4$. Every spherical finite place in odd degree
still has radius zero. In fact each exponent belongs to
$\{0,\pm1/4\}$ and
\begin{equation}\label{eq:centralcount}
 -\ord_{1/2}(\Lambda^\times/D_1)
     =\sum_v\sum_\delta n_{v,\delta}^2,\qquad
 n_{v,\delta}=\#\{i:(\delta_i,t_i)=(\delta,-1/4)\},
\end{equation}
where the inner sum uses isomorphism classes of unitary discrete
blocks at $v$.
\end{theorem}
\begin{proof}
\proofstep{Necessity} For tempered $\bpi$ use $D_1=\Lambda^\times$ itself, reflected
by \cite[\S3.2]{HT}. All local tensors come from unitary discrete
blocks without real twists. Thus the finite logarithmic entries are
bounded by $m^2[F:\Q]$ by Lemma~\ref{lem:factor}, and the real gamma
shifts have nonnegative real parts. As in \eqref{eq:trigamma}, this
gives exactly the required bounded integral data.

\proofstep{Block symmetry} Conversely put $D=\Lambda^\times/D_1$ and initially assume only
the absence of real poles strictly to the right of $1/2$.
By unitarity the blocks $(\delta_i,t_i)$ of \eqref{eq:blocks}
are invariant as a multiset under $(\delta_i,t_i)\mapsto
(\delta_i,-t_i)$. Indeed conjugation replaces each unitary
$\delta_i$ by its dual and preserves the real twists in normalized
induction, whereas duality also negates these twists. The
representations so obtained agree, and uniqueness of the data
as in Section~\ref{sec:input} gives the assertion.
Consequently, for $r=r_v(\bpi)>0$, the self-pair has a local pole
at $s=2r$. Pair a block $(\delta,-r)$ with the dual of a block
$(\delta,r)$ and apply Lemma~\ref{lem:factor}.

\proofstep{Radii at most $1/4$} Let $S$ include infinity, all ramified places of $\bpi$, all exceptions and any desired
additional places, taking full rational fibers at finite primes.
Write $L_v^\times$ for the local factors of the self-pair and set
\[
            D_S=D\prod_{v\in S}(L_v^\times)^{-1}.
\]
This function has no pole on the same real interval since the
reciprocals are entire. It need not be reflected. Its logarithm
far to the right has the form in Lemma~\ref{lem:fourier}, with
the bounded archimedean data of the denominator negated. At the
undeleted primes the entries from the numerator are nonnegative
at all indices by the squared power trace formula. The argument
of Theorem~\ref{thm:onesided} therefore gives the decomposition
$h_n=u_n+v_n$ of Lemma~\ref{lem:oneway}, with only the bounded
auxiliary entries left at deleted primes.

The proof of Lemma~\ref{lem:oneway} up to and including the
convolution estimate uses neither reflection nor the assumption
on each prime separately. It shows $D_S$ holomorphic and nonzero
on $\Re s>1/2$, and proves the second condition of
\eqref{eq:block} for its entries. If $r_v(\bpi)>1/4$, putting
$v$ in $S$ would force a zero of $D_S$ at $2r_v(\bpi)$, since
$D$ has no pole there. Thus every radius is at most $1/4$.

\proofstep{Finitely many places of radius $1/4$} Fix $S$ as above. At any undeleted $p$, write the product of
the actual local factors over $p$ as
\[
             \prod_{i=1}^{N_p}(1-b_{p,i}p^{-s})^{-1},
              \qquad N_p\le N=m^2[F:\Q].
\]
For a parameter $a$ at $w\mid p$, take all $f_w$ roots of $X^{f_w}=a$
to obtain this formula. Put $z_i=b_{p,i}/\sqrt p$. Then
$|z_i|\le1$ by the bound just proved. A place of radius $1/4$
above $p$ would give at least one $|z_i|=1$ by the real pole at $1/2$.
Append zeros to length $N$. On the compact set
$\max_i|z_i|=1$ the function
$\sum_{j=1}^N|\sum_i z_i^j|^2/j^2$ has a positive minimum.
Indeed vanishing of the first $N$ power sums would force all
entries to vanish, by the invertible Vandermonde system on the
distinct nonzero values with their multiplicities.

The actual coefficients for $D_S$ satisfy
\[
        h_{p^j}=\frac1j\left(\sum_i z_i^j-p^{-j/2} M_1(p,j)\right).
\]
The perturbation for $1\le j\le N$ tends uniformly to zero as
$p\to\infty$. Hence every sufficiently large such $p$ contributes
a fixed positive amount to $\sum_n|h_n|^2$, finite by the block
estimate. This proves the finiteness assertion.

\proofstep{Removing the boundary poles} Enlarge $S$ to contain the entire rational fiber of each finite
place of radius $1/4$, and apply the block estimate for $D_S$
again with this choice.
At every finite place of the final enlarged $S$, including the ramified
ones and the fibers of radius $1/4$ just added, still write the factors over $p$ in the displayed product form
using Lemma~\ref{lem:factor}. Any parameter has modulus at most
$\sqrt p$ in this notation. For each with $b_{p,i}=\xi\sqrt p$,
$|\xi|=1$, multiply $D$ by
\[
     p^{(s-1/2)/2}(1-\xi p^{1/2-s}).
\]
This entire factor is reflected with multiplier $-\xi$.
At infinity every shift $\mu$ of a real gamma factor has
$\Re\mu\ge-1/2$ by the same bound on the radii.
For every shift with equality, multiply by the reflected
polynomial $s+\mu$ with multiplier $-1$. This replaces
$\Gamma_\R(s+\mu)$ by $2\pi\Gamma_\R(s+\mu+2)$ by the gamma
recursion \cite[(5.5.1)]{DLMF}. Write $D^*$ for the result after all these operations.

\proofstep{The exponents} The reflected function $D^*$ satisfies
Lemma~\ref{lem:intervalrigid}. Indeed the finitely many remaining
gamma shifts all have real part strictly greater than $-1/2$, so
\eqref{eq:trigamma} supplies the required integral with growth
exponent strictly less than $1/2$. Every fixed finite prime now
has absolute summability on the boundary, since $|b_{p,i}|<\sqrt p$
for all remaining parameters. The second condition of
\eqref{eq:block} persists since its entries differ from those for
$D_S$ at only finitely many primes, with absolutely summable
changes there.

It follows that $D^*$ is the exponential of an affine function.
Furthermore, \emph{all} remaining finite parameters satisfy
$|b_{p,i}|\le1$, since equality of the remaining logarithmic entries
with $M_1(p,j)$ makes the local product over $p$ holomorphic on
$\Re s>0$ by boundedness. The same conclusion of holomorphy
holds for the modified archimedean product by equality of the
integral data as in Theorem~\ref{thm:quadratic}. There is no
cancellation of poles between these local factors.

Thus an individual
exponent of absolute value $0<x<1/4$ is impossible, since pairing
its opposite blocks as above gives a real pole at $2x$ which would
not have been removed. At a spherical finite place with radius
$1/4$ take a block of exponent $-1/4$ and the dual of any block of
exponent $t$ strictly between $-1/4$ and $1/4$. Their tensor would
give a parameter of modulus $q_v^{1/4+t}$ strictly between one and
$\sqrt{q_v}$, which was not removed. Thus all exponents here must
be $\pm1/4$, with equal multiplicities. Since all blocks are
one-dimensional this is impossible in odd degree.

\proofstep{The central count} Since $D^*$ is nonvanishing at the center, the pole order of $D$
there is precisely the total number of boundary factors vanishing
there, counted with multiplicity. By \eqref{eq:factor} a real pole
at $1/2$ requires the exponent difference to be $-1/2$, and then
Lemma~\ref{lem:factor} gives a simple pole precisely for matching
discrete blocks. The paired multiplicities are equal, proving
\eqref{eq:centralcount}. If $D$ has no pole at $1/2$, all radii
therefore vanish.
\end{proof}

Since both products have no poles or zeros to the right of one,
the second condition of Theorem~\ref{thm:allone} holds if $D_1$
has a pole at one and
$\ord_sD_1\le\ord_s\Lambda^\times$ for every $s\in[1/2,1)$.
Constructing such an auxiliary product with bounded data and the
first-coefficient inequality is open in general.

\begin{corollary}\label{cor:degree3}
Let $\bpi\in\cA_2$. If it has a nontrivial self-twist it is tempered
at every place. Otherwise $\bpi$ is tempered at every place provided one constructs one product
$D_1$ as in \eqref{eq:quadmodel}, with a pole at one and no real
zero on $(1/2,1)$, satisfying the first condition of
Theorem~\ref{thm:allone} with
\[
               A(p)=\sum_{w\mid p,\ f_w=1}(|a_w|^2-1)^2 .
\]
There is no condition at $1/2$.
\end{corollary}
\begin{proof}
\proofstep{A consequence of Lemma~\ref{lem:fourier}} We use the following immediate consequence of
Lemma~\ref{lem:fourier}. If two reflected products have the same
finite entries outside finitely many rational primes, with both
sets of logarithmic entries $O(p^{j\theta_0})$ and both archimedean
functions $O(e^{\theta_0 x})$ for some $\theta_0<1/2$, their local
products over each rational prime agree, and their two gamma
products have the same poles with multiplicity. Indeed apply that
lemma to their quotient, using absolute convergence at $1/2$ at the
finitely many primes. The ratio of the gamma products is exponential
affine on a right half-plane and hence everywhere by continuation.

\proofstep{The case of a self-twist} If $\bpi$ has a nontrivial self-twist, the self-twist character is
quadratic by the central character. Then by the theorem of Labesse and
Langlands \cite{LL}, recalled in \cite[\S3.7 and Remark 9.9]{GJ}, there are
the quadratic extension $E/F$ cut out by the self-twist character and a Hecke
quasi-character $\Omega$ of $E$ with $\bpi=\pi(\Omega)$, whose local
components are the representations attached to the local parameters of
$\Omega$ \cite[\S12]{JL}.

At each place of $F$ split in $E$ the component of $\bpi$ is induced
from the two components of $\Omega$. At each nonsplit place its parameter
is the induction of the local component of $\Omega$ from the Weil group of
the local quadratic extension. The argument in the second paragraph of the
proof of Theorem~\ref{thm:replace} does not use the hypothesis of that
theorem. It writes $\Omega=\Omega_0|\cdot|^t$ with $\Omega_0$ unitary,
obtains $t=0$ from the unitary central character, and shows that the split
and induced components are unitary characters, respectively unitary
inductions. At a real place of $F$ ramified in $E$ the parameter is
$\operatorname{Ind}_{\C^\times}^{W_\R}\Omega_w$ with $\Omega_w$ unitary,
a discrete series or limit of discrete series parameter, or the sum of two
unitary characters when $\Omega_w$ is Galois-invariant; in all cases tempered. Once $t=0$ the remaining assertions are local at each place.
So $\bpi$ is tempered at every place, archimedean and ramified places
included. This part uses neither Lemma~\ref{lem:fourier} nor
\cite{BB11}.

\proofstep{The adjoint lift} Otherwise let $\Sigma=\operatorname{Ad}\bpi\in\cA_3$ by \cite[Theorem 9.3]{GJ}
(cuspidality unless $\bpi$ is monomial is restated in \cite[Introduction]{KS});
it has trivial central character and is therefore unitary. Its good traces are $|a_w|^2-1$,
so the displayed $A(p)$ is precisely the first coefficient of its
self-pair. This pair has only a simple pole at one on the positive
real half-line $s>1/2$. The pole and real zero assumptions on
$D_1$ therefore give the second condition of
Theorem~\ref{thm:allone} on the open interval $s>1/2$.
Thus $\Sigma$ has local radii in $\{0,1/4\}$.

The self-pair of $\bpi$ agrees in its good factors with
$\Lambda_F(s,1)\Lambda(s,\Sigma)$ by the ratio formula in
\cite[Proposition 3.3]{GJ}. The comparison at the start of the
proof applies with $\theta_0=1/4$. A nontempered component of
$\bpi$ would give a pole of its self-pair at some
$0<2r\le7/32<1/4$ by \cite[Theorem 1]{BB11}.

But the product on the right has no local poles in this open
range. Indeed any component of $\Sigma$ of radius $1/4$ must have
three degree-one blocks of exponents $-1/4,0,1/4$, by the block
symmetry and total dimension three. The finite standard parameters $\beta$
then satisfy $\log_{q_v}|\beta|\in\{0,\pm1/4\}$.
At infinity the real gamma shifts have these real parts plus
nonnegative half-integers. Thus every positive-real-part pole has
real part $1/4$. Tempered components and the trivial character give
none. The contradiction proves the corollary.
\end{proof}

In particular the degree-three comparison uses only a first
coefficient at unramified primes, a pole and a real zero exclusion,
besides the analytic form of the auxiliary product. It would also
apply to the squared absolute trace of a three-dimensional unitary
group representation if its product met these requirements.

\subsection{The projection and sign problems}\label{c02:projection}

\sectionopening{In this subsection, we separate the geometric questions
left by the first alternative of Theorem~\ref{thm:findtrace} from the
estimates obtained from prime moments. Under condition \eqref{eq:gain} we
obtain a nonvanishing correlation (Proposition~\ref{prop:project}) and,
with a sign condition on the functional, temperedness
(Proposition~\ref{prop:onescalar}). Lemma~\ref{p3:lem-sparse} is a version for
sparse selections, and Lemma~\ref{c02:lem-elementary} records an elementary
obstruction to the opposite sign.}

Consider a nonempty collection of pairs $(\rho,X)$ as in the
conjugate averaging argument following Theorem~\ref{thm:findtrace}.
Thus $\rho$ is a finite direct sum of allowed irreducibles and
$\|X\|\le1$. For $w$ of degree one and $k\in K_\rho$ put
$X_{w,k}=k\rho(g_w)k^{-1}X$.
Suppose for each pair and each fixed large $K$, for every sufficiently
large $u$, there is one complex linear functional $\Phi$ of norm
at most one on its space with this property. For every $w$ in
the unit interval of $[\,\cdot\,]_{u,1}$ with $|a_w|\le K$
and every $k$ there is another pair $(\rho',X')$ in the collection
with
\begin{equation}\label{eq:gain}
       \|X'\|^2\ge\|X\|^2+
              |\Phi(X_{w,k})-a_w/2|^2 .
\end{equation}
The same $\Phi$ must work for all these indices. For instance this
inequality would follow by Pythagoras if $X'$ projects to an
isometric copy of $X$, and the error is the component of $X'$ along
a unit vector perpendicular to that copy.

The condition \eqref{eq:gain} is not purely geometric. At a pair with
$\|X\|^2>M-\epsilon^2$, where $M$ is the supremum of the squared norms, it
forces $|a_w|<2+2\epsilon$ at all late degree-one places $w$ with $|a_w|\le K$,
since $|\Phi(X_{w,k})|\le1$. This is a truncated Ramanujan bound for the
traces. Under attainment it forces the exact identity
$a_w/2=\Phi(\int X_{w,k}\,dk)$, a truncated form of \eqref{eq:start}. Below,
``assume \eqref{eq:gain}'' means the condition with the order of choices of the
preceding paragraph.

\begin{proposition}\label{prop:project}
Assume the three numbered hypotheses of Section~\ref{sec:auxgroup} and the
assumptions of Subsection~\ref{sec:initialcorrelation} for the characters
involved. Under \eqref{eq:gain}, for some pair in the collection a
two-dimensional irreducible constituent $\rho$ has
$[t_\rho\bar a]_{u,1}\not\to0$ as $u\to\infty$. This is the first half of the hypothesis of
Theorem~\ref{thm:findtrace}(1). The opposite sign \eqref{eq:opposite} is not
excluded, so no temperedness follows from this proposition alone.
\end{proposition}
\begin{proof}
Suppose all those correlations tend to zero. Let $M$ be the supremum
of the squared norms in the collection and choose a pair with
$\|X\|^2>M-\epsilon^2$. Then
$|\Phi(X_{w,k})-a_w/2|\le\epsilon$ at the indicated places $w$ and all $k$.
Average in $k$, multiply by $\bar a_w$ and sum on the interval.
On restoring the tail $|a_w|>K$ in the term with $\Phi$ we lose
at most $[|a|^2]_{u,1}/K$. Therefore
\[
 \left\|\left[\,\bar a_w\int X_{w,k}\,dk\,\right]_{u,1}\right\|
 \ \ge\ \tfrac12[\,|a|^2\mathbf1_{|a|\le K}\,]_{u,1}
              -\epsilon[|a|]_{u,1}-K^{-1}[|a|^2]_{u,1}.
\]
By Schur averaging the vector on the left is the orthogonal sum
of the projections of $X$ multiplied by
$[t_{\rho_j}\bar a]_{u,1}/n_{\rho_j}$. The low-dimensional
multipliers tend to zero by supposition. The others have upper
limit in modulus at most $1/3$ by Cauchy--Schwarz and the moment
lemmas. Hence the squared norm has upper limit at most $1/9$.
But in \eqref{eq:trunc} one can take $\lambda=9/10$ and enlarge
$K$ arbitrarily. The right side has upper limit at least
$9/20-\epsilon-1/K$, since $[|a|]_{u,1}\le1+o(1)$. For $\epsilon$
small and $K$ large this exceeds $1/3$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:onescalar}
Assume the three numbered hypotheses of Section~\ref{sec:auxgroup} and
\eqref{eq:gain}. Assume \eqref{eq:mixed} for the trace of every
two-dimensional irreducible constituent, so that
Lemma~\ref{lem:charmean} gives the reflection hypothesis needed in
Theorem~\ref{thm:correlation}(2). Assume every one-dimensional
constituent matches a Hecke character or satisfies the hypothesis of
Lemma~\ref{lem:rankone}. Suppose the same
functional in \eqref{eq:gain} may always be chosen with
$\Re\Phi(X)\ge-1+\delta$ for some fixed $\delta>0$.
Then $\bpi$ is tempered at all places.
\end{proposition}
\begin{proof}
\proofstep{The fourth moment} We use the uniform fourth moment on intervals,
\begin{equation}\label{eq:fourthunit}
                        [|a|^4]_{u,1}\ll1 .
\end{equation}
Indeed in the self-twist case $|a_w|\le2$ at good places as in
Lemma~\ref{lem:fourth}. Otherwise the proof there gave a simple pole
of residue one and a regular remainder along the boundary for the
prime sum with coefficient $(|a_w|^2-1)^2$ from the adjoint self-pair.
The same positive measure argument gives a bounded unit-interval
sum, and $|a_w|^4\le 2+2(|a_w|^2-1)^2$ proves \eqref{eq:fourthunit}.
In particular the second moment lost by cutting at $K$ is $O(K^{-2})$
on every sufficiently late interval.

\proofstep{The multipliers} Suppose that no two-dimensional constituent gives
\eqref{eq:phasematch} at any frequency. Fix a pair with
$\|X\|^2>M-\epsilon^2$ as in Proposition~\ref{prop:project}.
For each of its finitely many two-dimensional constituents either
$[t_\rho\bar a]_{u,1}\to0$ or \eqref{eq:opposite} holds at some
$\gamma$ by Theorem~\ref{thm:correlation} and
Lemma~\ref{lem:charmean}. In the latter case,
\[
 [t_\rho\bar a]_{u,1}
   =-[q_w^{i\gamma}|a_w|^2]_{u,1}+o(1)
   =-e^{i\gamma(u+1/2)}
        \frac{\sin(\gamma/2)}{\gamma/2}+o(1)
\]
with the quotient interpreted as one at zero. The first equality
uses Cauchy--Schwarz. For the second approximate $e^{i\gamma t}$
uniformly on $0\le t\le1$ by step functions, using the fixed
interval limits of Lemma~\ref{lem:fourth} in the variable
$t=\log q_w-u$.

\proofstep{Conclusion} Take arbitrarily large $u$ with all these phases tending to one
simultaneously. Indeed the vectors $(e^{i n\gamma})_\gamma$ for
positive integers $n$ have a convergent subsequence by compactness.
Use differences of its indices tending to infinity for $u+1/2$.
Since $\sin t/t\ge-1/\pi$ (use the sign for $|t|\le\pi$ and the
absolute bound otherwise), all the normalized two-dimensional
multipliers approach the interval $[-1/2,1/3]$ along this sequence.
That interval and the disk of radius $1/3$ about zero are contained
in the disk of radius $5/12$ about $-1/12$. By the same bounds for
the one-dimensional and higher-dimensional constituents as before,
the vector $V=[\,\bar a_w\int X_{w,k}\,dk\,]_{u,1}$ satisfies
\[
                          \|V+X/12\|\le5/12+o(1).
\]
But the common functional in the projection estimate gives
\[
 \Re\Phi(V+X/12)\ge
      \tfrac12-O(K^{-2})-\epsilon-K^{-1}
           +(-1+\delta)/12-o(1).
\]
Choosing $\epsilon$ small and $K$ large in terms of $\delta$, then
letting $u$ tend to infinity, contradicts $\|\Phi\|\le1$.
Thus some phase match holds, and twisting by $e^{-i\gamma\ell}$
gives \eqref{eq:start} as before.
\end{proof}

For sparse selections one can use the following version of the same
argument.

\begin{lemma}\label{p3:lem-sparse}
Let $K,\gamma>0$ be fixed. Suppose each pair of a nonempty collection
admits a finite list $Y_j$ in its space, numbers $|b_j|\le K$ and
probability weights $\lambda_j$ with
\[
      \left\|\sum_j\lambda_j\bar b_j Y_j\right\|+\gamma
                   \le \frac12\sum_j\lambda_j |b_j|^2 .
\]
Then the collection does not satisfy \eqref{eq:gain} for every selected
index $j$ with $X_{w,k},a_w$ replaced by $Y_j,b_j$.
\end{lemma}
\begin{proof}
Let $M$ be the supremum of the squared norms in the collection. At a pair
$(\rho,X)$ with $\|X\|^2>M-\epsilon^2$, the common functional applied to
the vector on the left has real part at least the right side minus
$K\epsilon$. Taking $K\epsilon<\gamma$ gives a contradiction.
\end{proof}

Thus it would suffice to
produce these families $(Y_j,b_j)$ under the assumption of cancellation of all
the small characters and to prove the simultaneous projection property
for them.

We state an elementary obstruction to the opposite
sign, for a family $v_\xi$ given by a case of \eqref{eq:opposite}.

\begin{lemma}\label{c02:lem-elementary}
Let $v_\xi$ be a family in a real Hilbert space, indexed by a connected
space with base point $0$, with at least one $v_\xi$ nonzero. Assume that
for each $\xi$, for all $\xi'$ in a neighborhood of $\xi$,
any test vector $X$ and any $\epsilon>0$, there is a single $u$ with
\[
      |\langle X,v_\xi+u\rangle|<\epsilon,\qquad
      |\langle X,v_{\xi'}+u\rangle|<\epsilon .
\]
Assume also that if the family is constant then for $X=v_0$,
$\xi=\xi'=0$, $u$ may be chosen with $\langle v_0,u\rangle\ge0$.
Then these two approximation properties are incompatible.
\end{lemma}

\begin{proof}
Subtraction
and $\epsilon\downarrow0$ give $v_\xi=v_{\xi'}$ by testing with
their difference. Connectedness makes the family constant. At zero
the approximation with $\epsilon=\|v_0\|^2$ is then impossible.
\end{proof}

The existence of the representations and the common projections or
selected families $(Y_j,b_j)$ in this argument is unresolved. The simultaneous
approximation with the extra sign would also need a geometric proof.
The positive test \eqref{eq:third} avoids the opposite sign but has
not been proved in general.

\subsection{When the norm supremum is attained}
\label{sec:maximal}

\sectionopening{In this subsection, we show that if the supremum of the
norms in \eqref{eq:gain} is attained, the one-sided comparison of
Theorem~\ref{thm:onesided} gives temperedness
(Proposition~\ref{prop:attain}). We do not impose the estimate
\eqref{eq:mixed} on the two-dimensional representations.}

In particular there is no need to choose a sign for a correlation.

\begin{proposition}\label{prop:attain}
Assume the three numbered hypotheses of Section~\ref{sec:auxgroup}
and use \eqref{eq:gain} for a collection as there, now allowing all
finite-dimensional continuous unitary representations. Suppose the
collection contains a pair $(\rho,X)$ of maximal vector norm.
Assume every one-dimensional constituent $\xi$ of this pair matches
a Hecke character or satisfies the hypothesis of
Lemma~\ref{lem:rankone}. For each two-dimensional irreducible
constituent of this pair of character $t$, suppose
$e^{G_{t\bar t}}L_{t\bar t}$ has no real zero on $(1/2,1)$. (This is stronger
than needed: Theorem~\ref{thm:onesided} only requires that its real zeros
there be zeros of $\Lambda_1^\times$; and it implies real zero-freeness of
$\Lambda(s,\bpi\times\bpi^\vee)$ on $(1/2,1)$, which is open. Condition
\eqref{eq:gain} is needed only for the maximal pair.)
Then $\bpi$ is tempered at all places.
\end{proposition}
\begin{proof}
\proofstep{The identity at degree-one places} Decompose $X$ orthogonally as $\sum_{j=1}^J X_j$ by isomorphism
classes of irreducible constituents, retaining only nonzero
projections. Write $t_j$ for their distinct characters and $n_j$
for their dimensions. For each sufficiently large fixed $K$ and
all large $u$ the maximizing property forces the error in
\eqref{eq:gain} to be zero at every required pair $(w,k)$. Averaging
over conjugates gives
\[
   a_w/2=\sum_j \Phi_{u,K}(X_j)t_j(g_w)/n_j
\]
for every $w$ in this interval with $|a_w|\le K$.
Write $m_j(u)=[t_j\bar a]_{u,1}$ and
$V(u)=\sum_j m_j(u) X_j/n_j$. As in the proof of
Proposition~\ref{prop:project},
\[
 \|V(u)\|\ge \tfrac12[|a|^2\mathbf1_{|a|\le K}]_{u,1}
                         - K^{-1}[|a|^2]_{u,1}.
\]

\proofstep{One constituent} Use \eqref{eq:fourthunit} and let $K\to\infty$ after taking
the lower limit in $u$. This yields $\liminf\|V(u)\|\ge1/2$.
But for $n_j=1$ one has $m_j(u)\to0$ by the hypothesis and the
two one-dimensional cancellation arguments. For $n_j\ge2$,
$|m_j(u)|\le1+o(1)$ by Cauchy--Schwarz and
Proposition~\ref{prop:orthchar}. Since
\[
       \|V(u)\|^2=\sum_j |m_j(u)|^2\|X_j\|^2/n_j^2,\qquad
                    \sum_j\|X_j\|^2\le1 ,
\]
equality in the limit forces $\|X\|=1$, every $n_j=2$, and
$|m_j(u)|\to1$ for each $j$.

For large $u$ put $z_j(u)=m_j(u)/|m_j(u)|$. Expanding the
square gives
$[\,|t_j-z_j(u)a|^2\,]_{u,1}\to0$.
Two distinct indices would therefore have
$|[t_j\bar t_l]_{u,1}|\to1$ by Cauchy--Schwarz. This contradicts
Proposition~\ref{prop:orthchar}, since even for a nonzero norm twist
$\gamma$ the limit in modulus is
$|\sin(\gamma/2)/(\gamma/2)|<1$. Thus $J=1$.
With $t=t_1$ the identity at degree-one places becomes
\[
              a_w=c(u,K)t(g_w),\qquad
              c(u,K)=\Phi_{u,K}(X),\quad |c(u,K)|\le1 .
\]

\proofstep{The scalar $c$} Choose $K_0>2$ so large that every sufficiently late interval of
width $1/2$ contains a degree-one place $w$ with $0<|a_w|\le K_0$.
Indeed the unrestricted second moment tends to $1/2$ by
Lemma~\ref{lem:fourth}, and the tail is $O(K_0^{-2})$ by
\eqref{eq:fourthunit}. For each fixed $K\ge K_0$ to which the
projection property applies, two sufficiently late unit intervals
whose starting points differ by at most $1/2$ contain a common
such place. Its nonzero value forces their scalars to agree.
Chaining intervals proves eventual constancy in $u$. Comparing
any two eligible cutoffs on a common late interval proves that
the scalar $c$ is independent of $K$ as well.
Now
\[
       1-O(K^{-2})\le\liminf_{u\to\infty}
             [|a|^2\mathbf1_{|a|\le K}]_{u,1}
         \le |c|^2\lim_{u\to\infty}[|t|^2]_{u,1}=|c|^2 .
\]
Taking $K$ arbitrarily large gives $|c|=1$. Fix just one eligible
$K>K_0$. At all sufficiently large degree-one places we have
$|t(g_w)|=|a_w|$ if $|a_w|\le K$, and $|t(g_w)|\le2<|a_w|$
otherwise. Theorem~\ref{thm:onesided} applies by the observation
following it.
\end{proof}

The proof uses exact simultaneous agreement for the maximizing
pair. A sequence of pairs approaching the supremum only gives
small errors beyond thresholds depending on the pair, with no rate
relative to $q_w$. Neither attainment nor the necessary
identities at degree-one places have been proved for arbitrary cusp forms. As noted after
\eqref{eq:gain}, under attainment this condition already contains a
truncated form of \eqref{eq:start}.

\subsection{Exponents allowed by the comparison on the open half-line}
\label{sec:quarter}

\sectionopening{In this subsection, we determine exactly which exponents
are compatible with the comparison of Theorem~\ref{thm:allone} when the
real pole condition is imposed only at $s>1/2$
(Theorem~\ref{thm:patterns}), using Lemma~\ref{lem:sameshift}, and deduce a
characterization of temperedness by lists of cusp forms
(Corollary~\ref{cor:openprobe}).}

Group the unitary discrete blocks at $v$ by
\[
       \delta\sim_v\eta \quad\Longleftrightarrow\quad
       \eta\simeq\delta\nu^{ih}\quad\text{for some }h\in\R .
\]
Thus the class forgets only the imaginary norm twist, not the degree
or the discrete-series parameter.

\begin{lemma}\label{lem:sameshift}
For the unshifted pair of unitary discrete blocks
$\delta,\eta^\vee$, there is a local pole of real part zero
precisely when $\delta\sim_v\eta$. Every pole of strictly negative
real part has real part at most $-1/2$.
\end{lemma}
\begin{proof}
A pole at $ih$ is a pole at zero after twisting $\delta$
by $\nu^{ih}$. Lemma~\ref{lem:factor} then gives the equivalence.
To verify the gap for nonreal poles, at a finite place write the
parameter of $\delta$ as $\sigma\otimes\Sym^b$ and that of $\eta$
as $\sigma'\otimes\Sym^{b'}$. The $\mathrm{SU}(2)$ constituents
in the tensor have highest weights
\[
                b+b',\ b+b'-2,\ \ldots,\ |b-b'|.
\]
This follows by multiplying the two weight sequences of
Lemma~\ref{lem:factor} and subtracting successive highest-weight
sequences. The remaining multiplicity space on inertia invariants is
$\operatorname{Hom}_{I_v}(\sigma',\sigma)$ for each constituent, and
Frobenius is unitary there. If it is nonzero the largest pole
real part is $-|b-b'|/2$, and the other possible real parts are
obtained by subtracting nonnegative integers.

\proofstep{Archimedean places} At a complex place the maximal pole real part for weights $k,k'$
is $-|k-k'|/2$. At a real place two characters give $0$ or $-1$
according as their signs agree or differ. Pairing a character with
an induction of weight $k>0$ gives $-k/2$. For two inductions of
positive weights $k,k'$ the largest real part is $-|k-k'|/2$.
Indeed on restriction to $\C^\times$ the two pairs of opposite
weights yield pairs at $k+k'$ and $|k-k'|$.
For $k=k'$ the two zero weights are interchanged by a lift of
complex conjugation with square one on that subspace, giving the
two possible signs. The assertions follow from the gamma factors
in Lemma~\ref{lem:factor}. These descriptions also prove the gap.
\end{proof}

We allow a finite nonempty list $B=(\bpi_1,\ldots,\bpi_l)$ of
unitary cuspidal representations, possibly in different degrees
and with repetitions. Its blocks are their concatenated lists, and
we use the actual products
\[
 \Lambda_B^\times(s)=
       \prod_{i,j=1}^l\Lambda(s,\bpi_i\times\bpi_j^\vee),\qquad
 A_B(p)=\sum_{w\mid p,\ f_w=1}
                 \left|\sum_{i=1}^l a_{\bpi_i,w}\right|^2 .
\]
Here $a_{\bpi_i,w}$ is the trace of the Satake parameter of
$\bpi_i$ at a good place $w$. By the \emph{open
comparison for $B$} we mean the existence of a product as in
Theorem~\ref{thm:allone} using $A_B(p)$ and $\Lambda_B^\times$
and requiring the real pole condition only at $s>1/2$.

\begin{theorem}\label{thm:patterns}
The open comparison for $B$ holds if and only if all the following
conditions hold.
\begin{enumerate}
\item Outside a finite set of places every exponent is zero.
\item At each place and within each class for $\sim_v$, either all
exponents are zero or all are in $\{-1/4,1/4\}$. In the latter
case the two multiplicities for each fixed discrete block are equal.
\end{enumerate}
For any product giving the open comparison,
\eqref{eq:centralcount} holds for the combined multiplicities.
\end{theorem}
\begin{proof}
\proofstep{Necessity} The necessity argument of Theorem~\ref{thm:allone} works for $B$.
Indeed the product is reflected by the pair functional equations,
since the dual pairs are obtained by interchanging the two indices,
and the good logarithmic coefficients are squared absolute values
of sums of the power traces. The rank bound in the Vandermonde
argument is the square of the total degree times $[F:\Q]$.
Unitarity of each member gives the block symmetry on concatenation.
No simplicity of the pole at one was used once regularity of the
quotient on the real interval had been assumed. Thus the proof gives
the finite exceptional set, the possible exponents, the central
count and the absence of local poles with real part strictly between
zero and $1/2$. In a single class, a block of exponent $-1/4$
paired with the dual of one of exponent zero would give such a
pole, by Lemma~\ref{lem:sameshift}. This is impossible.

\proofstep{Sufficiency} Conversely suppose the two conditions hold. For a local pair
all poles are translated from the unshifted pair by $t_j-t_i$,
where $t_i,t_j$ are its two block exponents. Thus a pole of
positive real part requires an unshifted pole on the imaginary
axis by Lemma~\ref{lem:sameshift}. This puts the blocks in one class.
The only possible positive translation within it is $1/2$.

Multiply $\Lambda_B^\times$ by all the boundary factors used to
form $D^*$ in the proof of Theorem~\ref{thm:allone}, doing this
only at the finite exceptional set including infinity. Denote the
result by $D_1$. It is reflected, all remaining real gamma shifts
have nonnegative real parts, and every remaining finite parameter
has modulus at most one. Thus $D_1$ has the form
\eqref{eq:quadmodel}, with bounded archimedean and finite data,
by \eqref{eq:trigamma} and the uniform dimension bound.
At all but finitely many $p$ its first entry is $A_B(p)$.
The quotient $\Lambda_B^\times/D_1$ is a product of reciprocals of
the correcting factors, so it has no poles off $\Re s=1/2$.
This proves the converse.
\end{proof}

For example the formal local list
$\delta\nu^{-1/4},\delta\nu^{1/4}$ by itself has the allowed
pattern. The theorem makes no assertion that it occurs globally.
It explains what can be excluded by the open comparison alone,
even with exact agreement of almost all finite factors. It also
shows why using the corrected product as a proposed construction
requires a proof of the local pattern first.

\begin{corollary}\label{cor:openprobe}
For each $N\ge2$ and fixed $F$, temperedness at all places in degrees
through $N$ is equivalent to the open comparison for each list
$(\bpi,\tau)$ with $\bpi\in\cA_m$, $2\le m\le N$, and
$\tau\in\cA_d$, $1\le d\le\lfloor m/2\rfloor$.
For a fixed $\bpi$ the following one list suffices for the implication
to temperedness.

\begin{itemize}
\item Include $\bpi$ and the trivial character.
\item At infinity and the ramified places of $\bpi$, for each
class of discrete blocks of $\bpi_v$ occurring at least twice,
include one unitary cuspidal representation whose component at $v$
is a unitary discrete block in that class.
\end{itemize}
The individual choices in the second step are possible in degree
at most $\lfloor m/2\rfloor$. No bound at the other places of the
chosen partners is needed for the implication.
\end{corollary}
\begin{proof}
Under temperedness every list in the equivalence has the open
comparison by Theorem~\ref{thm:patterns}. Conversely a nonzero
exponent, after changing sign within the paired blocks if needed,
occurs at some $v$ on a discrete block $\delta$ which occurs at
least twice on forgetting the real twists. Its degree $d$ is
therefore at most $m/2$. Lemma~\ref{lem:globalize} gives
$\tau\in\cA_d$ with $\tau_v\simeq\delta$. This is a block of
exponent zero in the same class, contradicting
Theorem~\ref{thm:patterns} for $(\bpi,\tau)$. The argument for
the single list is identical, since all discrete blocks at any
spherical finite place are unramified unitary characters before
the real twists, hence equivalent to the trivial one.
\end{proof}

For the two-member list the two degrees differ. In that case
$\Lambda_B^\times$ has at most a double pole at one and no other
pole on the real interval $s>1/2$, by \cite[\S3.2]{HT}.
Thus an auxiliary product with pole order at least two at one
and no real zeros on $(1/2,1)$ meets the real pole requirement.
The test on first entries involves
$2\Re(a_{\bpi,w}\overline{a_{\tau,w}})$ in addition to the
two individual squared traces. Separate open comparisons give no
such estimate by this argument.

\subsection{A derivative test for the boundary terms}
\label{sec:ratio}

\sectionopening{In this subsection, we read off the defect $N_B$ of the
open comparison of Subsection~\ref{sec:quarter} from a single derivative
on the right (Proposition~\ref{prop:ratio}) and from the linear coefficient
of the auxiliary product (Lemma~\ref{p3:lem-slope}).}

Suppose the open comparison holds for $B$. Put
\[
       R(s)=D_1(s)/\Lambda_B^\times(s),\qquad
       N_B=\sum_{v,\delta} n_{v,\delta}^2 .
\]
For each rational prime $p$ let $\mathcal B_p$ be the multiset
of phases $\xi$ of the removed parameters $\sqrt p\,\xi$.
Let $\mathcal B_\infty$ be the multiset of $h$ for which the
shift $-1/2+ih$ was removed from the real gamma list.

\begin{proposition}\label{prop:ratio}
Assume the open comparison for $B$, given by a product $D_1$, and let
$\mathcal B_p$, $\mathcal B_\infty$ be the boundary data removed in forming
$D^*$ in the proof of Theorem~\ref{thm:allone}; they depend only on $B$.
For real $y>1/2$, with $a=y-1/2$, one has
\begin{align}
 \Re \frac{R'}{R}(y)&=
   \sum_p\sum_{\xi\in\mathcal B_p}\frac{\log p}{2}
      \frac{1-p^{-2a}}{|1-\xi p^{-a}|^2}
   +\sum_{h\in\mathcal B_\infty}\frac a{a^2+h^2}
        \ \ge\ \frac{N_B}{a} .\label{eq:derratio}
\end{align}
In particular all the members of $B$ are tempered everywhere
if and only if $a\Re(R'/R)(y)<1$ at one such $y$.
\end{proposition}
\begin{proof}
By the calculation of $D^*$, $R$ equals the product of the
boundary multipliers times the exponential of an affine function
with purely imaginary slope. This also proves that the displayed
logarithmic derivative is regular at these points even in the
presence of common zeros or poles. Differentiating the factors
gives \eqref{eq:derratio}. Each $h=0$ contributes $1/a$.

Each $\xi=1$ contributes
$\frac12(\log p)\coth(a\log p/2)\ge1/a$ since
$\tanh x\le x$ for $x\ge0$. These real boundary factors count
$N_B$ by \eqref{eq:centralcount}. If there are none then all
members are tempered and both multisets of corrections are empty.
\end{proof}

One can also test just the archimedean and conductor logarithm.

\begin{lemma}\label{p3:lem-slope}
Assume the open comparison for $B$, given by a product $D_1$, with
$\mathcal B_p,\mathcal B_\infty$ as in Proposition~\ref{prop:ratio}.
Use the integral normalization in \eqref{eq:quadmodel}, in which
$I'_g(1)=0$. Let $b_1$ be the linear coefficient for $D_1$, and set
\[
  b_\times=\tfrac12\log Q^\times+
           \sum_\mu \frac{\Gamma_\R'}{\Gamma_\R}(1+\mu)
\]
using the conductor and real gamma list of $\Lambda_B^\times$.
The arguments have positive real part. Then
\begin{equation}\label{eq:slopediff}
  \Re(b_1-b_\times)=
        \frac12\sum_p |\mathcal B_p|\log p+
        \sum_{h\in\mathcal B_\infty}\frac{1/2}{1/4+h^2}.
\end{equation}
\end{lemma}
\begin{proof}
A finite correction contributes the first term from
$p^{(s-1/2)/2}$ after the corresponding Euler factor is removed.
At infinity the change at $s=1$ is the real logarithmic derivative
of $s-1/2+ih$. Equality of the corrected real linear coefficient
with $\Re b_1$ follows from Lemma~\ref{lem:intervalrigid}.
\end{proof}

A strict upper bound of $(\log2)/2$ for this difference suffices.
Any finite correction already contributes at least this, and any
exceptional infinite place contributes at least $2$ from $h=0$.
This is another missing inequality unless one knows the relative
normalization independently.

\section{Kummer twists in arbitrary rank}
\label{sec:kummer}

\sectionopening{In this section, we replace the agreement of \emph{all} good
power traces in Section~\ref{sec:model} by the first coefficient condition
\eqref{eq:kufirst} alone: for the Kummer twists of Lemma~\ref{lem:kummer}
(Theorem~\ref{thm:kustandard}), for pairs over one cyclotomic field
$K=F(\mu_M)$ (Theorem~\ref{thm:kudescent}, Subsection~\ref{sec:descent}),
for pairs over $F$ itself (Theorem~\ref{thm:original},
Subsection~\ref{sec:oneprime}), and for pairs with the smaller partner
(Theorem~\ref{thm:halfrank}, Subsection~\ref{sec:reverse}). The arguments
avoid the real zero comparison and the location of the central poles, and
rest on Lemma~\ref{lem:intervalrigid} of Section~\ref{sec:squared}. For a
fixed rank bound one finite cyclotomic extension suffices. The key is to
cancel powers according to their index over the rational prime, even if the
residue degree accounts for the entire index.}

Let $J\ge2$ be an integer and write $\mathcal P_J$ for the set
of primes at most $J$. Throughout the next two results $K$ denotes
a number field containing the $\ell$th roots of unity for every
$\ell\in\mathcal P_J$. Use $w$ for its finite places,
$q_w=r^{f_w}$ at $w\mid r$, with $r$ a rational prime.

\begin{lemma}\label{lem:kummer}
For each rational prime $p>J$ unramified in $K$, there are unitary
Hecke characters $\chi_\ell$ of $K$ of order $\ell$,
$\ell\in\mathcal P_J$, with the following properties.
\begin{enumerate}
\item For every nonempty $T\subset\mathcal P_J$,
$\chi_T=\prod_{\ell\in T}\chi_\ell$ is ramified at every $w\mid p$.
\item At any $w\mid r$ with $r\ne p$, $r>J$, the characters are
unramified. For $f_w\mid j$ and $\ell\mid j$,
\begin{equation}\label{eq:kureduce}
                         \chi_\ell(w)^{j/f_w}=1 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{The Kummer characters}
Take $L_\ell=K(\alpha)$ with $\alpha^\ell=p$. At every $w\mid p$
the polynomial $X^\ell-p$ is Eisenstein, because $p$ has valuation
one there. It follows that $[L_\ell:K]=\ell$ and each such place is
totally ramified \cite[Proposition 7.55]{ANT}. The field contains all the roots, and
$\sigma\mapsto\sigma(\alpha)/\alpha$ identifies its Galois group
with $\mu_\ell$. Compose with a fixed complex embedding and
the global Artin map to obtain $\chi_\ell$ by
\cite[Ch.~V, Proposition 5.2 and Theorem 5.3, pp.~178--179]{Milne}.
Use the arithmetic Frobenius convention of that reference, or invert
all the characters if using geometric Frobenius. The claims are
unchanged by inversion.

\proofstep{Ramification above $p$}
Local units at $w\mid p$ map onto the local Galois
group. Indeed the norm of a uniformizer upstairs has valuation one
downstairs by total ramification. Hence every coset modulo norms
has a unit representative. Apply local reciprocity
\cite[Ch.~III, Theorem 3.4, p.~108]{Milne}. The restrictions
to local units have orders $\ell$, so no nonempty product is
trivial there. Raising such a product to the product of the orders
of all but one factor isolates a nontrivial power of the remaining
factor.

\proofstep{Places above $r\ne p$}
At $w\mid r$, $r\ne p$ and $r>J$, the polynomial has separable
reduction and the extension is unramified
\cite[Ch.~VII, Appendix A, Propositions A.1 and A.5]{Milne}.
If $\ell\nmid f_w$, then $\ell\mid j/f_w$ and \eqref{eq:kureduce}
is immediate.

If $\ell\mid f_w$, then $\ell$ divides
\[
               (r^{f_w}-1)/(r-1)=1+r+\cdots+r^{f_w-1}.
\]
In fact $r^{f_w}\equiv1\bmod\ell$ since the residue field contains
$\mu_\ell$, the distinct roots remaining distinct in characteristic
$r$. If $r\equiv1\bmod\ell$ the sum is $f_w$ modulo $\ell$, and
otherwise one divides by $r-1$ modulo $\ell$. Consequently
$p^{(r^{f_w}-1)/\ell}=1$ in the residue field, since
$p^{r-1}=1$ there. The Frobenius ratio on $\alpha$ reduces to
$\alpha^{r^{f_w}-1}=p^{(r^{f_w}-1)/\ell}$, so is one already in
$\mu_\ell$. By local compatibility
\cite[Ch.~I, Theorem 1.1 and Ch.~V, Summary 5.10]{Milne},
$\chi_\ell(w)=1$. This proves the lemma.
\end{proof}

For a unitary cuspidal representation $\Pi$ of degree $m$ over $K$
write $A_{\Pi}(r,j)$ for the entries of its standard $L$-function
as in \eqref{eq:rationalatoms} in degree $m$. Use
$A_{\Pi,\tau}(r,j)$ for those of the pair with a second unitary
cuspidal representation $\tau$. For any such coefficients $A$ say
that a reflected product $D$ as in \eqref{eq:quadmodel} satisfies
the \emph{first coefficient condition} if its entries $M$ satisfy
\begin{equation}\label{eq:kufirst}
    \sum_{k\ge0}\left(\sum_{k\le\log r<k+1}
         \frac{|A(r,1)-M(r,1)|}{\sqrt r}\right)^2<\infty .
\end{equation}

Only the entries $A(r,1)$ and $M(r,1)$ enter \eqref{eq:kufirst}, even for
the pair, and changing finitely many of them does not affect
\eqref{eq:kufirst}. Each product
has bounded $M$ and bounded integral data by definition, with no
bound required uniformly in the twists.

\begin{theorem}\label{thm:kustandard}
Suppose the local exponents of $\Pi$ are bounded in modulus by
$\theta<1/2$ at every place and
\begin{equation}\label{eq:kubound}
                     (J+1)(1/2-\theta)\ge1 .
\end{equation}
Suppose that for every sufficiently large rational prime $p$ as in
Lemma~\ref{lem:kummer} there is some family $\chi_\ell=\chi_{\ell,p}$ with the
properties of that lemma, and reflected products $D_{\chi_T}=D_{\chi_T,p}$
satisfying \eqref{eq:kufirst} for the standard functions of
$\Pi\otimes\chi_T$, for all subsets $T\subset\mathcal P_J$; the product
$D_{\chi_\varnothing}$ may be taken independent of $p$. Use $\chi_\varnothing=1$.
Then all spherical finite components of $\Pi$ are tempered.
Every local standard factor of $\Pi$, including at infinity, is
holomorphic on $\Re s>0$.
\end{theorem}
\begin{proof}
\proofstep{The alternating quotient}
The twists are unitary and preserve the bounds on the real
exponents. For fixed $p$ put
$\Lambda_T=\Lambda(s,\Pi\otimes\chi_T)$ and
$A_T=A_{\Pi\otimes\chi_T}$. By \cite[\S3.1]{HT} and the local
formulas as in \eqref{eq:weakbound} these completed functions are
reflected. Their archimedean logarithms have growth exponent
$\theta$ in \eqref{eq:integral}, and
$|A_T(r,j)|\le m[K:\Q] r^{j\theta}$ also at bad places.
Consider the single reflected quotient
\[
       \prod_{T\subset\mathcal P_J}
         \left(\frac{\Lambda_T}{D_{\chi_T}}\right)^{(-1)^{|T|}} .
\]

\proofstep{The logarithmic entries}
At index one its logarithmic entries satisfy \eqref{eq:block}
by \eqref{eq:kufirst}. At indices $j\ge2$ all the auxiliary entries
do so by boundedness, since index two contributes $O(1/k)$ in a unit
logarithmic block $k\ge1$, as in Theorem~\ref{thm:squared}.
For the actual entries, fix $r>J$ other than $p$ at which every
place above $r$ is good for $\Pi$. For $2\le j\le J$, writing
$n_w=j/f_w$, the alternating sum is
\[
 \sum_T(-1)^{|T|} A_T(r,j)
   = \sum_{w\mid r,\ f_w\mid j}
         f_w\left(\sum_{i=1}^m\alpha_{w,i}^{\,n_w}\right)
                   \prod_{\ell\in\mathcal P_J}(1-\chi_\ell(w)^{n_w})
   =0 .
\]
Indeed choose any prime divisor $\ell$ of $j$ and apply
\eqref{eq:kureduce}. For the finitely many other $r$ one has
absolute summability at that prime since $\theta<1/2$.

For $j\ge J+1$ the tail at $r$ after normalization is
$O(r^{-(J+1)(1/2-\theta)})$ by a geometric sum.
This is absolutely summable over $r$ in the strict case of
\eqref{eq:kubound}. In case of equality, separate $j=J+1$.
Its contribution is bounded by a constant times $1/r$,
sufficient by the same prime sum over logarithmic intervals,
and $j\ge J+2$ is again absolutely summable.

\proofstep{Recovery at $p$}
Lemma~\ref{lem:intervalrigid} gives exact equality of the two
alternating sums at every index. For $p$ itself, taken large
enough that $\Pi$ is spherical above it, all $A_T(p,j)$ with
$T\ne\varnothing$ vanish because the twist is ramified there.
Consequently
\begin{equation}\label{eq:kurecover}
      A_\Pi(p,j)=\sum_{T\subset\mathcal P_J}
                             (-1)^{|T|} M_{\chi_T}(p,j)\qquad(j\ge1).
\end{equation}
For this fixed $p$ the right side is bounded in $j$.
Thus the local product over $p$ has the exponential of a convergent
series as its continuation to $\Re s>0$.
No local poles cancel, so $|\alpha_{w,i}|\le1$ for each $w\mid p$.
Since $\prod_{i=1}^m|\alpha_{w,i}|=1$, it follows that $|\alpha_{w,i}|=1$
for all $i$, all $w\mid p$ and every sufficiently large $p$.

\proofstep{All places}
Apply Lemma~\ref{lem:intervalrigid} again to
$\Lambda_\varnothing/D_1$. At almost all rational primes all actual
entries are now bounded by $m[K:\Q]$. Thus the higher indices
satisfy \eqref{eq:block}. The finitely many remaining primes
are admissible by $\theta<1/2$, and the first indices are covered
by \eqref{eq:kufirst}. Equality of data yields absence of poles
of positive real part in each local standard factor, as at the end
of Theorem~\ref{thm:quadratic}. This also proves temperedness at
any remaining spherical place.
\end{proof}

This proof does not apply directly to a general self-pair: the
exponent bound for that product can exceed $1/2$.
Subsection~\ref{sec:descent} uses pairs with a smaller partner instead.

\subsection{One field for all the first coefficient tests}
\label{sec:descent}

\sectionopening{In this subsection, we work over the single cyclotomic field
$K=F(\mu_M)$ attached to a rank bound $N$, and prove that the first
coefficient condition \eqref{eq:kufirst} for pairs over $K$ gives temperedness
over $K$ and over $F$ (Theorem~\ref{thm:kudescent}). The proof combines
Theorem~\ref{thm:kustandard}, a refinement of Lemma~\ref{lem:globalize} and
weak base change \cite{AC}. We then deduce temperedness from the character
system of Section~\ref{sec:auxgroup}.}

For $N\ge2$ choose $J\ge2$ such that \eqref{eq:kubound} holds
with an available bound $\theta$ on the local exponents in all
degrees up to $N$. For example take $J=N^2$ by
\cite[\S4.4, (11)]{BB}. By \cite[Definition 1 and Theorem 1]{BB11}
one may take $J=2,6,10$ for $N=2,3,4$ respectively. Put
\[
      M=\prod_{\ell\in\mathcal P_J}\ell,\qquad
      K=F(\mu_M).
\]
The extension $K/F$ is abelian, since automorphisms are determined
by their action on $\mu_M$. Use $\cA_m(K)$ to specify the base
field when needed.

\begin{theorem}\label{thm:kudescent}
Suppose for every $2\le m\le N$, $\Pi\in\cA_m(K)$ and
$\tau\in\cA_d(K)$ with $1\le d\le\lfloor m/2\rfloor$, there is a
meromorphic reflected product as in \eqref{eq:quadmodel} satisfying
\eqref{eq:kufirst} for $A_{\Pi,\tau}$. Then every member of
$\cA_m(F)$ for $m\le N$ is tempered at every place. The same is true
over $K$. Over $K$ the condition is also necessary for temperedness
through degree $N$.
\end{theorem}

\begin{proof}
\proofstep{Spherical places over $K$}
First work over $K$. Degree one is automatic, and setting $d=1$
for the other ranks supplies all products of
Theorem~\ref{thm:kustandard}, by varying the character of degree
one. Therefore all the representations under consideration are
tempered outside finitely many places, in fact at every spherical
finite place.

\proofstep{A refinement of Lemma~\ref{lem:globalize}}
For a unitary discrete block $\delta$ at $v$ one may ask that the chosen
cuspidal representation with local component $\delta^\vee$ at $v$
also be tempered on an arbitrary finite set $S$ containing $v$.
Indeed include all places of $S$ and infinity in $S_0$ in that
proof. At each extra factor take the whole tempered dual.
The same open condition on the orbit at $v$ is nonempty: the extra
factors may be taken spherical tempered, and imaginary twists on
the positive archimedean scalars allow the central quotient
condition as before. Apply \cite[Corollary 5.14]{Shin} to this $S_0$.

As recorded in the proof of Lemma~\ref{lem:globalize}, that corollary
produces cuspidal representations whose $S_0$-component is itself
tempered and lies in the prescribed open subset of the tempered dual.
So the component at $v$ lies in the orbit of $\delta^\vee$, and the
components on $S$ are tempered. Then twist by the imaginary norm power as
in the lemma, preserving temperedness at all these places.

\proofstep{All places over $K$}
Suppose $\Pi$ has a block $\delta\nu^{-x}$ at $v$, $0<x<1/2$.
As in Theorem~\ref{thm:allone}, a nonzero exponent always gives
such a block together with its opposite, so $d=\deg\delta\le m/2$.
Choose $\tau$ by the refinement, with $S$ containing all nontempered
places of $\Pi$. At every place at least one of the two systems
is tempered. Thus each real exponent sum in \eqref{eq:factor}
has absolute value at most $\theta<1/2$, and outside a finite set
both systems are spherical tempered.

Apply Lemma~\ref{lem:intervalrigid} to the ratio of the actual
completed pair to its proposed product. This is a reflected
function by \cite[\S3.2]{HT}. The archimedean integral and each
fixed prime satisfy the hypotheses by the strict exponent bound.
The first entries satisfy \eqref{eq:kufirst}. All remaining
entries at good primes are bounded by fixed constants by the
cofinite temperedness. Their normalized sums satisfy the block
estimate by the index-two calculation in
Theorem~\ref{thm:squared}. As in Theorem~\ref{thm:quadratic},
equality of data rules out a positive-real-part pole even at a
single place. This contradicts Lemma~\ref{lem:factor} at $s=x$,
proving the result over $K$. Conversely, temperedness over $K$
gives the required products by taking the completed pairs
themselves, since all the data are then bounded.

\proofstep{Spherical places over $F$}
Factor $K/F$ into a tower of cyclic extensions
of prime degree using a subgroup series in the finite abelian group
$G=\operatorname{Gal}(K/F)$. By
\cite[Ch.~III, (1.1), Definitions 1.1 and 4.1, Theorem 4.2(c),
pp.~199, 202]{AC}, iterating weak base change of a unitary cuspidal
representation gives a representation over $K$ induced from
unitary cuspidals of the same total degree. This theorem applies
at each step to the entire normalized induction, even when a
cuspidal lift has split. At all but finitely many $v$ the resulting
parameters at $w\mid v$ are the original parameters raised to the
relative residue degree $f(w/v)$, because residue degrees multiply
in towers. All the constituents upstairs are tempered. It follows
that every $\Pi\in\cA_m(F)$ of the tested degrees is tempered at
almost every finite place.

\proofstep{All places over $F$}
If an exponent $-x<0$ still occurs at some $v$ of $F$, choose
$\tau$ over $F$ by the same prescription, tempered at every
exceptional place of $\Pi$, with $\tau_v=\delta^\vee$.
For each character of $G$ use the same symbol $\chi$ for the
unitary Hecke character furnished by
\cite[Ch.~V, Theorem 5.3]{Milne}. Form
\[
 H(s)=\prod_{\chi\in\widehat G}
           \Lambda_F(s,\Pi\times(\tau\otimes\chi)).
\]
Take weak base changes $\Pi_K,\tau_K$ as above. The completed
pair $H_K$ of these two lists means the product over all pairs
of their unitary cuspidal constituents. Both $H$ and $H_K$
are reflected. At a good place of $F$ unramified in $K$, write
$f=f(w/v)$. Its Frobenius has order $f$, so
\[
    \prod_{\chi\in\widehat G}
            (1-\chi(\Fr_v)X)=(1-X^f)^{|G|/f}.
\]
Indeed every character of the cyclic subgroup extends to the
abelian group by the extension argument in Lemma~\ref{lem:family},
and the $f$th roots occur equally often. The inverse Frobenius
gives the same formula. Since there are $|G|/f$ places over $v$,
substituting $X=\alpha_{v,i}\beta_{v,j}q_v^{-s}$ for each pair of
parameters identifies the entire good local product with that for
$H_K$. Thus the finite entries of $H/H_K$ vanish outside finitely
many rational primes.

For $H$ the exponent sums are bounded by $\theta<1/2$ since the
finite order twists preserve the temperedness of $\tau$ wherever
it was required. For $H_K$ all real exponents are zero, including
at infinity. Lemma~\ref{lem:fourier} applies to $H/H_K$ since
absolute convergence at the center at each of the finitely many
exceptional primes is automatic. Therefore no local factor of $H$
has a pole in $\Re s>0$. The trivial character already supplies
one at $s=x$, a contradiction.
\end{proof}

As in Theorem~\ref{thm:quadratic}, the Ramanujan content of the hypotheses of
Theorems~\ref{thm:kustandard} and~\ref{thm:kudescent} is the boundedness of the
data required in \eqref{eq:quadmodel} for the reflected products.

The proof uses only weak base change, with no compatibility at the
exceptional places. In degrees through three all
partners can be characters. Through degree four one also needs
the products with a degree-two partner for the degree-four test.
Theorem~\ref{thm:kudescent} needs only one field extension for a
given bound $N$, and no uniform estimate on the size of the
auxiliary data.

In particular suppose that over $K$ one has the character system
of the three numbered hypotheses in Section~\ref{sec:auxgroup},
now with a finite-dimensional unitary character $t_\Pi$ attached
to each tested representation, matching just its first trace at
all but finitely many degree-one places. Then take
$h=t_\Pi t_\tau$ and $D=e^{G_h}L_h$.
Its reflection follows by removing $P_h$. Equation
\eqref{eq:slice} at $j=1$ is enough for \eqref{eq:kufirst}.
All the higher entries need only be bounded.
This proves the implication from such a system to temperedness
without supposing any prior agreement at higher powers and
without a central zero hypothesis.

As in Theorem~\ref{thm:structural},
the Ramanujan-type ingredient enters through the unitarity of $t_\Pi$, which already
bounds the degree-one traces; the implication transfers temperedness from
the auxiliary system. Constructing even the first
matches and reflected products together remains a separate problem.

\subsection{Testing over the original field}
\label{sec:oneprime}

\sectionopening{In this subsection, we avoid the cyclotomic field of
Subsection~\ref{sec:descent} by induction on the primes used to remove higher
coefficients, with the Dirichlet characters of Lemma~\ref{lem:nonpower} and
their pullbacks $\psi_\chi$ to $F$, and prove temperedness from comparisons
over $F$ alone (Theorem~\ref{thm:original}). The characters $\psi_\chi$ are
used again in Subsections~\ref{sec:progressions} and~\ref{sec:mass}.}

The comparison hypotheses concern only representations over $F$.
We use the following elementary supply of characters.

\begin{lemma}\label{lem:nonpower}
For distinct rational primes $p,\ell$ there are infinitely
many rational primes $r$ away from $p\ell$ at which the
residue of $p$ is not an $\ell$th power. In particular there
is a Dirichlet character of order $\ell$ modulo any such $r$
which is nontrivial on $p$.
\end{lemma}
\begin{proof}
Over $K=\Q(\mu_\ell)$ take $E=K(p^{1/\ell})$. We have
$[E:K]=\ell$ by the argument of Lemma~\ref{lem:kummer}, since
$p\ne\ell$ and $X^\ell-1$ has separable reduction modulo $p$,
so $K$ is unramified there. Infinitely many degree-one primes
of $K$ do not split completely in $E$. Otherwise
\[
            \log\zeta_E(s)=\ell\log\zeta_K(s)+O(1)
                                       \qquad(s\downarrow1).
\]
Indeed the split factors agree, the finitely many exceptions
are bounded, and primes of higher residue degree contribute
$O(\sum_r r^{-2})$ over rational primes $r$. This contradicts
the simple poles at one by \cite[\S3.2, preceding (3.8)]{HT}
applied to trivial characters. At any such nonsplit prime
away from $\ell p$, the residue field is $\mathbb F_r$ containing
$\mu_\ell$. If $p$ were an $\ell$th power there, the polynomial
$X^\ell-p$ would split with distinct roots, giving complete
splitting by the local lifting in \cite[Proposition 7.31]{ANT}.
This proves the choice.

The quotient of $\mathbb F_r^\times$ by its $\ell$th powers is
a vector space over $\mathbb F_\ell$. A linear functional
nonzero on the class of $p$, composed with an additive character
of order $\ell$, gives the assertion about characters.
\end{proof}

For a Dirichlet character $\chi$ modulo $M$ write $\psi_\chi$
for its pullback to $F$ by the idele norm to $\Q$.
To specify
the convention, divide a rational idele by the unique positive
rational number having its finite valuations. Apply $\bar\chi$
to the resulting finite unit modulo $M$ and multiply by
$\chi(-1)$ if the real component is negative. This is trivial on
$\Q^\times$, and takes value $\chi(r)$ at a positive finite
uniformizer $r\nmid M$ with other components one. Thus
$\psi_\chi(w)=\chi(q_w)$ for $w$ above such $r$.

Indeed the
norm of a local uniformizer has valuation $f_w$, since its
multiplication matrix on the ring of integers over $\Z_r$ has
determinant equal to that norm and cokernel of order $r^{f_w}$,
so diagonalization over the discrete valuation ring gives the
asserted valuation.

We isolate three elementary facts used in the proofs of
Theorems~\ref{thm:original} and~\ref{thm:halfrank}.

\begin{lemma}\label{c03b:lem-expsum}
Let $\beta_1,\dots,\beta_k\in\C$ be distinct and $c_1,\dots,c_k\in\C$. If
the sequence $\big(\sum_{i=1}^k c_i\beta_i^n\big)_{n\ge0}$ is bounded, then
$c_i=0$ for every $i$ with $|\beta_i|>1$.
\end{lemma}
\begin{proof}
Suppose not, and let $R>1$ be the largest modulus $|\beta_i|$ with
$c_i\ne0$, attained at $\beta_{i_0}=Re^{i\varphi}$. Divide the $n$th term by
$R^n$, multiply by $e^{-in\varphi}$ and take Cesàro means. The bounded
sequence gives zero, the terms with $|\beta_i|<R$ tend to zero, and the
terms with $|\beta_i|=R$, $\beta_i\ne\beta_{i_0}$, have Cesàro mean zero by
the geometric sum formula. Hence $c_{i_0}=0$, a contradiction.
\end{proof}

\begin{lemma}\label{c03b:lem-powersums}
Let $k\ge1$ and $\gamma_1,\dots,\gamma_k\in\C^\times$. Then
$\sum_{i=1}^k\gamma_i^n\ne0$ for some $1\le n\le k$.
\end{lemma}
\begin{proof}
Otherwise
\[
 \log\prod_{i=1}^k(1-\gamma_iX)
   =-\sum_{n\ge1}\Big(\sum_{i=1}^k\gamma_i^n\Big)\frac{X^n}{n}=O(X^{k+1})
\]
at $X=0$, so $\prod_i(1-\gamma_iX)=1+O(X^{k+1})$. But the coefficient of
$X^k$ in this polynomial is $(-1)^k\gamma_1\cdots\gamma_k\ne0$.
\end{proof}

\begin{lemma}\label{c03b:lem-prescribe}
Let $p$ be a rational prime and, for each place $w\mid p$ of $F$, let
$\omega_w$ be a character of the residue field $k_w^\times$. There is a
unitary Hecke character $\eta$ of $F$, unramified at every finite place
$w\nmid p$, whose restriction to $\cO_w^\times$ is $\omega_w$ composed with
reduction for every $w\mid p$.
\end{lemma}
\begin{proof}
Start with the character of the finite units equal to $\omega_w$ composed
with reduction at each $w\mid p$, and trivial at all other places. Choose an
angular power at one infinite place to cancel its value on
roots of unity, which embed faithfully there. Adjust the
archimedean character by a real linear functional on unit
logarithms to cancel the values on the free generators of the
units as in Lemma~\ref{lem:family}. The resulting character
is trivial on global units, hence extends trivially on $F^\times$
to the product of that group with the archimedean group and
finite units. The quotient is the finite ideal class group.
Extending over it by successive roots as in that lemma gives
a continuous unitary character, since the initial subgroup
is open.
\end{proof}

\begin{theorem}\label{thm:original}
Let $N\ge2$, $h=\lfloor N/2\rfloor$, and take $J$ as in
Section~\ref{sec:descent}. Choose $2\le B\le J$ integral, with
$B\ge\min(J,h)$. Put
\[
        b=\max_{\ell\le B,\ \ell\ {\rm prime}}[F(\mu_\ell):F].
\]
Call an integer $n\ge1$ \emph{smooth} if every prime $\ell\mid n$
satisfies $\ell\le B$. Assume that for every $\Pi\in\cA_m(F)$, $2\le m\le N$,
and every $\tau\in\cA_d(F)$, $1\le d\le\max(h,b)$, there is a
reflected product \eqref{eq:quadmodel} satisfying
\eqref{eq:kufirst} for $A_{\Pi,\tau}$ over $F$.

Then every such $\Pi$ is tempered at all but finitely many
places of smooth residue degree. The conclusion extends to
\emph{every} place of every such $\Pi$ in either of the following
cases.
\begin{enumerate}
\item All but finitely many places of residue degree at most
$J$ have smooth residue degree.
\item $F/\Q$ is Galois.
\end{enumerate}
In particular $B=J$ always suffices. For a Galois field or
if $[F:\Q]\le h+1$, one may take $B=\min(J,h+1)$, in which
case $b\le h$. In those cases the comparison through partner
degree $h$ is equivalent to temperedness through degree $N$.
\end{theorem}

\begin{proof}
\proofstep{Weak base changes}
Fix $\Pi$ and work first with its standard function. For
$K_\ell=F(\mu_\ell)$, $\ell\le B$ prime, take a weak base
change $\Pi_{K_\ell}$ once and for all as in
Theorem~\ref{thm:kudescent}. Use the product of standard
functions of its unitary cuspidal constituents. The exponent
bound used to choose $J$ applies to all of them before and
after any unitary character twist.

\proofstep{Obtaining the comparisons}
For any unitary Hecke character $\lambda$ of $K=K_\ell$
we have a product satisfying \eqref{eq:kufirst} for
$\Pi_K\otimes\lambda$. Indeed $K/F$ is cyclic of degree
$b_\ell\le\ell-1$, since the automorphisms embed in
$\mathbb F_\ell^\times$. To recall cyclicity, the exponent of
a finite abelian subgroup of a field's multiplicative group
is attained by multiplying elements of maximal prime power
orders. The polynomial of that degree with all the elements
as roots forces the exponent to be the group order.

Apply \cite[Ch.~III, Definition 6.1 and Theorem 6.2,
pp.~215--217]{AC} to $\lambda$. That theorem is stated for a cyclic
extension of global fields of any degree (``prime or not'', p.~215),
for representations induced from cuspidal ones, so the composite degree $b_\ell$
is allowed; a Hecke character is cuspidal on $\GL_1$, whatever its
stabilizer in the Galois group. The automorphic induction is
a normalized induction of unitary cuspidals of total degree
$b_\ell$. For $K=F$ just take $\lambda$.

At a good $w$ of $F$
each $z\mid w$ of relative residue degree $d_z$ contributes
the $d_z$ roots of $X^{d_z}=\lambda(z)$ to its parameters.
Indeed Frobenius cycles the corresponding $d_z$ cosets with
product of weights $\lambda(z)$, the unramified induction rule
in that definition. Thus the trace is
$\sum_{z\mid w,\ d_z=1}\lambda(z)$. Multiplying by the trace
of $\Pi_w$ and summing over degree-one $w\mid r$ gives exactly
$A_{\Pi_K\otimes\lambda}(r,1)$ at all but finitely many $r$.
Apply the hypothesis to each cuspidal constituent paired with
$\Pi$, and multiply the resulting products. This proves the
claim by the triangle inequality in \eqref{eq:kufirst}.
Only constituents of these automorphic inductions are needed
above partner degree $h$. We will not need compatibility of
automorphic induction at any ramified place.

\proofstep{Induction on the set of primes}
Write $S$ for an initial segment of the ordered primes up to
$B$, starting with the empty segment. Put
\[
 L_S=\prod_{\ell\in S}\ell,\qquad
 W_S=\prod_{\ell\in\mathcal P_J\setminus S}\ell .
\]
For a sufficiently large rational prime $r$, call $j\ge1$
admissible for $S$ at $r$ if
\begin{equation}\label{eq:admissible}
             (j,W_S)=1,\qquad r^j\equiv1\bmod L_S .
\end{equation}
We claim that for every such $(r,j)$, and each $w\mid r$
with $f_w\mid j$,
\begin{equation}\label{eq:growing}
         \sum_{i:\ |\alpha_{w,i}|>1}
                     \alpha_{w,i}^{\,j/f_w}=0 .
\end{equation}
The threshold for $r$ is independent of $j$.
Consequently $|A_{\Pi\otimes\psi}(r,j)|\le m[F:\Q]$ there
for every unitary Hecke character $\psi$ unramified at
finite places.

Fix a large target prime $p$ and an arbitrary such $\psi$.
For each prime $t\mid W_S$, choose a Dirichlet character
$\xi_t$ of order $t$ with $\xi_t(p)\ne1$ by
Lemma~\ref{lem:nonpower}, with distinct prime moduli away
from $pL_S$.

Use the following integer linear combination of
twists, written as a weight at primes away from the moduli,
\[
     H(r,j)=\sum_{\chi\bmod L_S}\chi(r)^j
                       \prod_{t\in\mathcal P_J\setminus S}
                              (1-\xi_t(r)^j).
\]
All characters of the unit group occur in the sum, with just
the trivial one for modulus one. Thus $H(r,j)=0$ unless
\eqref{eq:admissible} holds, and $H(p,j)\ne0$ for every
admissible $j$ at $p$. It is periodic in $j$ at $p$.
Expanding gives a finite list of Dirichlet characters $\eta$
with integer coefficients $c_\eta$, so $H(r,j)=\sum_\eta
c_\eta\eta(r)^j$.

For $S=\varnothing$ take the product with powers $c_\eta$ of
the completed standard functions of
$\Pi\otimes(\psi\psi_\eta)$ divided by their auxiliary
products. Its actual logarithmic entry at good $r$ is
$H(r,j) A_{\Pi\otimes\psi}(r,j)$, zero for $2\le j\le J$.

For $S\ne\varnothing$ take $\ell=\max S$, $S'=S\setminus
\{\ell\}$, $K=K_\ell$. Put
$\lambda_\eta=(\psi\psi_\eta)\circ\mathrm N_{K/F}$.
Use the character $\kappa$ for $K(p^{1/\ell})/K$ from the
proof of Lemma~\ref{lem:kummer}. That proof for a single
$\ell$ uses only $\mu_\ell\subset K$. Take the product with
powers $c_\eta$ of
\[
   \frac{\Lambda(s,\Pi_K\otimes\lambda_\eta)}
        {\Lambda(s,\Pi_K\otimes\lambda_\eta\kappa)}
         \ \frac{D_{\lambda_\eta\kappa}(s)}{D_{\lambda_\eta}(s)},
\]
using the comparisons over $K$ just obtained. At good $r\ne p$
the actual entry here, after summing with $c_\eta$, is
\begin{equation}\label{eq:oneprimeatom}
 H(r,j)\!
 \sum_{z\mid r,\ f_z\mid j}
 f_z\left(\sum_i\alpha_{z,i}(\Pi_K)^{j/f_z}\right)
 (\psi\circ\mathrm N_{K/F})(z)^{j/f_z}
             (1-\kappa(z)^{j/f_z}).
\end{equation}
The residue degrees $f_z$ are absolute. This vanishes if
$\ell\mid j$ by \eqref{eq:kureduce}. If $H(r,j)\ne0$ and
$\ell\nmid j$, then $j$ is admissible for $S'$ at $r$.
For $z\mid w$ with $f_z\mid j$ the inner power sum is
$\sum_i\alpha_{w,i}^{j/f_w}$ by weak base change. It has
absolute value at most $m$ by \eqref{eq:growing} for $S'$.
Thus all these entries are bounded outside finitely many
rational primes.

\proofstep{From a bound at one prime to exact cancellation}
In both cases Lemma~\ref{lem:intervalrigid} applies. Indeed
index one satisfies \eqref{eq:block} by the assumed comparison.
At higher indices bounded entries suffice as in
Theorem~\ref{thm:kustandard}, whose argument with
\eqref{eq:kubound} also covers $j>J$ in the initial step.
The finitely many exceptional fibers satisfy absolute convergence
at the center, by the strict exponent bounds. These bounds give
the required archimedean growth as well. All the actual completions
are reflected by \cite[\S3.1]{HT}. It follows that the actual
entries at $p$ agree with the combined auxiliary entries and so
are bounded in $j$, with a bound possibly depending on $p,\psi$.

In the initial case this bounds $H(p,j)A_{\Pi\otimes\psi}(p,j)$.
In the other cases choose $p$ beyond the fixed exceptions for the
weak base changes. The twists involving $\kappa$ then contribute
nothing at $p$, by ramification there. For admissible $j$ every
$w\mid p$ with $f_w\mid j$ has relative residue degree in $K$
dividing $j/f_w$. In fact Frobenius there acts on $\mu_\ell$ by
raising to $p^{f_w}$, and $p^j\equiv1\bmod\ell$. Summing over
$z\mid w$ gives the factor $b_\ell$ since the extension is
unramified at $w$. Thus the bounded expression at $p$ is
\[
                  b_\ell H(p,j)A_{\Pi\otimes\psi}(p,j).
\]
As the nonzero values of $H(p,j)$ form a finite set, in either
case $A_{\Pi\otimes\psi}(p,j)$ is bounded on the admissible indices.

Fix one admissible $j_0$. Take a positive period $D$ divisible
by $W_S$, the order of $p$ modulo $L_S$ (one for $L_S=1$),
and all $f_w$ at $p$. The entries at $j=j_0+nD$, $n\ge0$,
are bounded. They are finite exponential sums in $n$, each
root $\alpha_{w,i}$ with $f_w\mid j_0$ contributing
\[
 f_w(\alpha_{w,i}\psi(w))^{j_0/f_w}
       \left((\alpha_{w,i}\psi(w))^{D/f_w}\right)^n .
\]
After collecting equal bases, every coefficient of a base of
modulus greater than one is zero by Lemma~\ref{c03b:lem-expsum}.

Summing the vanishing
coefficients yields
\[
  \sum_{w\mid p,\ f_w\mid j_0} f_w \psi(w)^{j_0/f_w}
      \sum_{i:\ |\alpha_{w,i}|>1}\alpha_{w,i}^{\,j_0/f_w}=0.
\]
This holds for all $\psi$ unramified at finite places. By
Lemma~\ref{lem:separate} and the polynomial interpolation in
Proposition~\ref{prop:individual}, the values on the distinct
ideals $w^{j_0/f_w}$ separate the summands. This proves
\eqref{eq:growing}. The only fixed exceptions needed for $p$
are the small primes, ramification and bad fibers of the fields,
$\Pi$ and its finitely many weak base changes. Exceptional sets
for the comparisons themselves can depend on the twists because
the uniqueness lemma recovers their entries too. This completes
the induction.

\proofstep{Smooth residue degrees}
Take the full set $S$ of primes at most $B$. Let
$D=\prod_{\ell\in S}(\ell-1)$. Suppose $w\mid p$ has smooth
residue degree and put $k=\#\{i:|\alpha_{w,i}|>1\}$. Unitarity pairs the roots by conjugate inversion, so
$k\le\lfloor m/2\rfloor\le h$. If $k>0$, the indices
$j=f_w D n$ for $1\le n\le k$ are all admissible. Indeed
$p^D\equiv1\bmod L_S$, and $D$ is smooth. Either $k\le B$
or $B=J$ and $W_S=1$. By \eqref{eq:growing} at $j=f_wDn$,
\[
  \sum_{|\alpha_{w,i}|>1}\big(\alpha_{w,i}^{D}\big)^n=0\qquad(1\le n\le k),
\]
contradicting Lemma~\ref{c03b:lem-powersums}. Thus $k=0$ and every root is
unitary.

\proofstep{Removing inert places}
We prove a more general sufficient condition for the second
part. Suppose there is a finite list of proper subfields $E$ of
$F$ such that, outside finitely many exceptions, each place $w$
of nonsmooth residue degree at most $J$ is inert over its
restriction to at least one $E$ on the list. Here inert means
unramified with relative residue degree $[F:E]$. The empty
list covers case (1). For Galois $F/\Q$ one can use the fixed
fields of nontrivial decomposition groups. Indeed at an
unramified $w$ of degree greater than one the decomposition group
has that order and $w$ is inert over its fixed field
\cite[Propositions 8.10--8.11, pp.~139--140]{ANT}. Only finitely
many subgroups occur. Also, every place of absolute residue
degree $[F:\Q]>1$ is inert over $\Q$.

For fixed large unramified $p$ we construct unitary Hecke
characters $\beta_E$ of $F$, one for each field in the list.
We need
\begin{enumerate}
\item $\beta_E(w)=1$ if $w\nmid p$ is inert over $E$,
\item every nonempty product of distinct $\beta_E$ is ramified
at every $w\mid p$.
\end{enumerate}
To this end take, for each $E$, a unitary character $\eta_E$ of $F$ unramified
at all finite places away from $p$, and put, for $n=[F:E]$,
\[
 \beta_E=\eta_E^n\big/ \big((\eta_E|_{\A_E^\times})
                                \circ\mathrm N_{F/E}\big).
\]
At an inert place a uniformizer downstairs is also a uniformizer
upstairs, with norm its $n$th power. As there is just one place
over it, this proves the first requirement.

By Lemma~\ref{c03b:lem-prescribe} we can prescribe the residue field
characters of each $\eta_E$ at the places over $p$ independently.

Choose the tuples independently and uniformly for the different
$E$. At $w\mid p$ write $v=w|_E$, $q=q_v$. If another $w'$
lies over $v$, varying the residue character at $w'$ varies its
restriction to the residue field at $v$ over all $q-1$ choices.
The norm pullback at $w$ is injective there. Indeed on units
the reduction of the local norm equals the residue field norm
by reducing its multiplication determinant in an integral basis
of the unramified extension. The finite field norm is surjective
by cyclicity, being the power $(q_w-1)/(q-1)$.

If $w$ is alone
over $v$, restrict to the kernel of this norm. There $\beta_E$
is the $n$th power of the chosen character, giving at least
$(q^n-1)/(n(q-1))$ choices. Restrictions to subgroups of finite
abelian groups are surjective by the same extension argument as
before.

In both cases the restriction to units is uniform on a group
of size tending to infinity with $p$, since it is a homomorphic
image of a uniform tuple. In any nonempty product condition
on all but one of the independent tuples. The probability of
being unramified at a particular $w\mid p$ tends to zero.
Summing these probabilities over the fixed number of products and at most
$[F:\Q]$ places proves simultaneous existence for large $p$.

Take the alternating product over subsets of the list, using
the ratio of $\Lambda(s,\Pi\otimes\prod_E\beta_E)$ to the
corresponding auxiliary product for each subset. Away from
the exceptional primes the term of $w$ at power $a$ is
multiplied by $\prod_E(1-\beta_E(w)^a)$ over the whole list.
At rational indices $2\le j\le J$ only $f_w\le J$ can occur,
so all terms either vanish or are bounded by the result for
smooth degrees. The higher tail satisfies \eqref{eq:block}
by \eqref{eq:kubound} as before. At the target $p$ only the
empty subset contributes on the side of the actual completions by ramification.
Lemma~\ref{lem:intervalrigid} now bounds $A_\Pi(p,j)$ for
all $j$ at each fixed sufficiently large $p$. Exactly as after
\eqref{eq:kurecover} this proves temperedness at every place
above every such $p$.

\proofstep{The remaining places}
We now have cofinite temperedness over $F$ through degree $N$.
Apply the globalization and pair argument in the proof of
Theorem~\ref{thm:kudescent} directly over $F$. At a proposed
exception, the partner of degree at most $h$ is chosen tempered
at all exceptional places of $\Pi$ and dual to the detecting
block at the chosen one. The pair has exponents strictly below
$1/2$, bounded entries away from finitely many fibers, and the
assumed comparison at the first index. Uniqueness contradicts the
local pole. Conversely if $b\le h$ and there is temperedness
through degree $N$, all tested pairs have bounded data, so their
actual completions suffice.
\end{proof}

The proof with inert places also allows $[F:\Q]\le h+2$ with
$B=\min(J,h+1)$. In that case a nonsmooth residue degree at
most $J$ would have to be $[F:\Q]$ itself, so the list can
consist just of $\Q$ when $F\ne\Q$.
In particular in degrees through three over a cubic field or a
Galois field it suffices to test all unitary character twists.

\subsection{Using the smaller partner in every test}
\label{sec:reverse}

\sectionopening{In this subsection, we deduce from the proof of
Theorem~\ref{thm:original} a criterion over a fixed field with no field
change in the hypotheses and no uniformity in the comparisons
(Theorem~\ref{thm:halfrank}): the larger member of a pair may always be
tested against a partner of at most half its degree, if the larger degree is
allowed to vary. The new ingredient is iterated cyclic automorphic induction
\cite[Ch.~III, Theorem 6.2]{AC}.}

\begin{theorem}\label{thm:halfrank}
For any number field $F$ the following assertions are equivalent.
\begin{enumerate}
\item All unitary cuspidals over $F$ are tempered everywhere.
\item For every $m\ge2$, every $\Pi\in\cA_m(F)$ and
$\tau\in\cA_d(F)$, $1\le d\le\lfloor m/2\rfloor$, the first
coefficient condition \eqref{eq:kufirst} holds for $A_{\Pi,\tau}$
with some reflected product \eqref{eq:quadmodel}.
\end{enumerate}
For the implication to temperedness through degree $N\ge2$, it
suffices to impose (2) for
\[
                 m\le\max(N,4([F:\Q]-2)).
\]
If $F/\Q$ is Galois, or $[F:\Q]\le3$, the bound $m\le N$
suffices.
\end{theorem}
\begin{proof}
\proofstep{Reduction to the enlarged fields}
The forward implication follows by taking actual completed
products. For the converse work separately with each $\Pi$ of
degree $m\le N$ in Theorem~\ref{thm:original}. Choose
$B=\min(J,\max(2,\lfloor m/2\rfloor,[F:\Q]-1))$.
In the Galois case omit the last entry in the maximum.
Only the inequality $B\ge\min(J,\lfloor m/2\rfloor)$ is
needed for the proof at this $m$. A nonsmooth degree at most
$J$ can only be the full degree $[F:\Q]$ in the first choice,
so the argument with inert places applies in either case.
All that requires attention is the induction step where
$b_\ell=[K_\ell:F]>\lfloor m/2\rfloor$. This cannot occur for
the Galois choice or in degrees of fields at most three.
Otherwise such an $\ell$ is odd and $\ell\le[F:\Q]-1$.

For each of these primes enlarge $K_\ell$ to
$E_\ell=K_\ell(\mu_{2^{a_\ell}})$ with
$[E_\ell:K_\ell]=4$. This is possible since each step has
degree at most two and the degrees are unbounded. Indeed
$X^{2^{a-1}}+1$ is irreducible over $\Q$ by translating $X$
by one and applying Eisenstein at two. Now $E_\ell/F$ is
abelian and
\begin{equation}\label{eq:reversedegree}
      2m\le D_\ell=[E_\ell:F]=4b_\ell\le4([F:\Q]-2).
\end{equation}
Here $4b_\ell\ge4\lfloor m/2\rfloor+4\ge2m+2$, since
$b_\ell\ge\lfloor m/2\rfloor+1$.
Fix a weak base change of $\Pi$ to $E=E_\ell$. We shall
compare its twists by using the hypothesis with $\Pi$ as
\emph{smaller} partner.

\proofstep{A cuspidal induction}
In $E$ fix a place $z_0$ over a rational prime larger than
$J$, of absolute residue degree one and unramified over $\Q$.
Infinitely many such places exist since otherwise the logarithm
of $\zeta_E$ would be bounded at one, by the estimate in
Lemma~\ref{lem:nonpower}. The underlying place $w_0$ of $F$
splits completely in $E$, by the triviality of the decomposition
group. Take a unitary Hecke character $\nu$ of $E$ ramified
at $z_0$ and nowhere else among finite places, by
Lemma~\ref{c03b:lem-prescribe}. For a unitary character
$\lambda$ ramified at exactly $z_0$ among the places over $w_0$,
its conjugates under $G=\operatorname{Gal}(E/F)$ are distinct
by this ramification condition.

Iterate cyclic automorphic induction
\cite[Ch.~III, Theorem 6.2]{AC} along a tower with cyclic
quotients for $G$. Each step is legitimate: that theorem allows
any cyclic degree and any representation induced from cuspidal ones, and the
induced representation is again induced from cuspidal ones \cite[Ch.~III, p.~215]{AC}. Denote the resulting list of cuspidals
by $I(\lambda)$. It consists of unitary cuspidals of total
degree $D_\ell$. At a good $w$ of $F$ write $e$ for the common
relative residue degree of the $z\mid w$. The trace of the
$a$th power of its Satake parameter is
\[
       0\quad(e\nmid a),\qquad
       e\sum_{z\mid w}\lambda(z)^{a/e}\quad(e\mid a).
\]
This follows successively from the root formula in the preceding
theorem, since relative residue degrees multiply in towers.

Its squared modulus is the corresponding entry at $w$ for
\[
             \prod_{\sigma\in G}
                L_E(s,\lambda\overline{\lambda^\sigma})
\]
when the logarithms are written with coefficient $1/a$
at $q_w^{-as}$. In fact it is zero on both sides unless
$e\mid a$. Otherwise each ordered pair of primes over $w$
occurs for $e$ choices of $\sigma$ by the stabilizer order,
and a second factor $e$ comes from $1/(a/e)$. Thus this
product and the finite self-pair of $I(\lambda)$ agree
after finitely many deletions. Those deletions preserve
orders at one by the strict local exponent bounds.

The right
side has at most a simple pole at one, since only the identity
element gives the trivial character. On the left each cuspidal
constituent contributes a simple pole from its self-pair and
no cross factor can cancel it by \cite[\S3.2, before (3.8)]{HT}
and \cite[p.~1, before Remark 1.2]{HB}. As in
Section~\ref{sec:input}, removing the normalization on the
positive scalars only translates the variable on $\Re s=1$.
Hence the list is a single cuspidal. By
\eqref{eq:reversedegree}, hypothesis (2) applies to
$I(\lambda)\times\Pi$. The equality of the good first
coefficients with those of $\Pi_E\otimes\lambda$ follows
as before, so we have the needed comparison for this twist.

\proofstep{Changes to the induction}
Choose $A\ge1$ at least as large as every $a_\ell$. Keep
the empty step unchanged. At all subsequent steps multiply
$L_S$ by $2^A$ both in \eqref{eq:admissible} and in the
Dirichlet character sum $H$. The resulting congruence implies
the preceding one when the largest prime is removed. For
the final power sums use $2^{A+1}\prod_{\ell\in S}(\ell-1)$
as $D$. This remains smooth and still gives all the required
congruences.

At each enlarged step replace $K$ by $E$, use the Kummer
character $\kappa$ of $E(p^{1/\ell})/E$, and use
\[
           \lambda_\eta=\nu\phi
                  \left(\psi_\eta\circ\mathrm N_{E/F}\right)
\]
where $\phi$ runs over all unitary Hecke characters of $E$
unramified at finite places. Choose $p$ away from the fixed
fiber of $z_0$ and likewise avoid that fiber when choosing
the moduli in Lemma~\ref{lem:nonpower}. The Kummer character
is unramified over $w_0$ since the underlying prime is different
from $p,\ell$. Both $\lambda_\eta$ and
$\lambda_\eta\kappa$ have the required ramification over
$w_0$. In \eqref{eq:oneprimeatom} replace the factor from
$\psi$ by $(\nu\phi)(z)^{j/f_z}$. The bound from the preceding
step applies unchanged since \eqref{eq:growing} holds
individually at $w$.

At $p$ the enlarged congruence implies that $f_z\mid j$
whenever $z\mid w\mid p$ and $f_w\mid j$, since raising to
$p^j$ is trivial on both sets of roots of unity defining
$E/F$. The actual entry there is
$H(p,j) A_{\Pi_E\otimes\nu\phi}(p,j)$ since again $\kappa$
is ramified above $p$.

We obtain boundedness on the admissible
indices for each $\phi$. Apply Lemma~\ref{c03b:lem-expsum}
and Lemma~\ref{lem:separate} over $E$, taking the period
divisible by all $f_z$ over $p$ in $E$ and using $\phi$ to separate
the places $z$ at the fixed index $j$. This gives
\[
        \nu(z)^{j/f_z}
        \sum_{|\alpha_{w,i}|>1}\alpha_{w,i}^{j/f_w}=0
\]
by weak base change. The first factor is nonzero. This proves
exactly \eqref{eq:growing} over $F$, completing the modified
induction. The removal of inert places and final detection
use only characters and partners of degree at most
$\lfloor m/2\rfloor$, respectively, over $F$. The argument
works simultaneously in each of the finitely many degrees
through $N$ and proves the theorem.
\end{proof}

In both tests the first coefficient condition is an inequality
on a sum over degree-one places. Recovering the individual
places uses the reflected equations for the different products.
A trace bound or a phase choice alone supplies no such equations.

\section{When a corrected factor is itself a self-pair}
\label{sec:localcorrect}

\sectionopening{In this section, we test the formal local obstruction at
$1/4$ permitted by Theorem~\ref{thm:patterns} against the additional
requirement that the corrected Euler factor at a \emph{single} finite place
be the self-pair of a tempered parameter. This excludes every exception
through degree five and every spherical exception
(Proposition~\ref{prop:smallself}); Examples~\ref{ex:six} and~\ref{ex:ten}
show that degrees six and ten occur. Subsection~\ref{sec:sharp} treats all
character twists (Proposition~\ref{prop:allcharacters}). Equality of the
products grouped by rational prime does not in general give such individual
identifications.}

Write $q=q_v$, $I=I_v$, $S_j=\Sym^j(\C^2)$. In the representation
ring use $X$ for the character of $S_1$ and use the same symbol
$S_j(X)$ for the polynomial character of $S_j$, with
$S_0=1$, $S_{-1}=0$,
\[
           X S_j(X)=S_{j+1}(X)+S_{j-1}(X)\quad(j\ge0).
\]
These are monic polynomials by the weight sequences in
Lemma~\ref{lem:factor}. For a tempered parameter $T$ put
\[
            C_T=\sum[\lambda]\,S_j(X),
\]
the sum over the Euler parameters $\lambda q^{-j/2}$ ($|\lambda|=1$) of the
self-pair of $T$, counted with multiplicity. The brackets
belong to the integral group ring of the unit circle,
$[\lambda][\lambda']=[\lambda\lambda']$. The Euler parameters are
recovered from $C_T$ by triangularity. Equivalently $C_T$ records the
$\mathrm{SU}(2)$-characters in $\operatorname{End}(T)^I$, with
the phase of Frobenius on each constituent.

For a parameter satisfying the local pattern write it as
\[
        B_v=Z\oplus U|\cdot|_v^{1/4}\oplus U|\cdot|_v^{-1/4},
\]
where $Z,U$ are tempered, possibly zero. Correction removes
exactly the self-pair Euler parameters of modulus $q^{1/2}$.
For a unitary character $\chi$ of $W_v$, a twisted self-pair
means $(B_v\otimes B_v^\vee)\otimes\chi$. We likewise remove
the parameters of this modulus, and compare with
$(T\otimes T^\vee)\otimes\chi$.

\begin{proposition}\label{prop:smallself}
Let $B_v$ satisfy condition (2) of Theorem~\ref{thm:patterns}, decomposed as
above, and let ``corrected'' mean that exactly the parameters of modulus
$q_v^{1/2}$ are removed. Suppose the corrected self-pair equals the Euler factor of a
tempered self-pair $T\times T^\vee$. If $U\ne0$ then
\begin{enumerate}
\item $\operatorname{Hom}_I(U,Z)=0$ and
         $C_T=C_Z+(2+X)C_U$,
\item $Z$ has a strictly larger maximal $\mathrm{SU}(2)$ highest
      weight than $U$,
\item $\dim U\ge2$ and $\dim B_v\ge6$,
\item for each $\mathrm{SU}(2)$ weight $b$, the number of irreducible Weil
      blocks of $U$ at weight $b$, counted with multiplicity, is even.
\end{enumerate}
Thus this individual comparison excludes any exception through
degree five and also excludes a spherical exception in every degree.
\end{proposition}
\begin{proof}
\proofstep{The formula for $C_T$}
An inertia intertwiner between $U$ and $Z$ gives a nonzero mixed
tensor on inertia invariants, with a highest weight $j\ge0$.
Its Euler parameters $\beta$ satisfy
$\log_q|\beta|=-j/2\pm1/4$. These are neither deleted nor allowed for $T$, by
Lemma~\ref{lem:factor}. Thus no such term occurs. For
$[\lambda]S_j$ in $C_U$ the two diagonal terms give two copies
of it. The two off-diagonal shifts give
$[\lambda](S_{j+1}+S_{j-1})$, interpreting $S_{-1}=0$ exactly
because a boundary parameter was removed. This proves the formula.

\proofstep{Sums of squares}
At $[\lambda]=1$ for all $\lambda$ a polynomial $C_T$ becomes
\begin{equation}\label{eq:inertiasquares}
            C_T^{(0)}(X)=\sum_\tau P_{T,\tau}(X)^2 .
\end{equation}
Here $\tau$ runs over distinct irreducible inertia types and
$P_{T,\tau}=\sum_b m_{\tau,b}S_b$ is the character of the
multiplicity space of $\tau$ in $T$. Indeed inertia has finite
image in the Weil representations under consideration
\cite[\S\S1.1.8, 3.1.1, 4.3.6]{W}. In fact a Weil--Deligne representation is
continuous for the discrete topology on $\GL(V)$, so the image of the compact
inertia group is compact and discrete, hence finite. Its commuting endomorphisms
are the direct sum of the endomorphisms of the multiplicity spaces
by Schur's lemma. The $S_b$ are self-dual by their weights.

The sum of squares is nonnegative for \emph{every} real $X$.
For $U\ne0$ its degree for $U$ is twice the largest highest weight
and its leading coefficient is positive. Unless the second
assertion holds, $C_Z^{(0)}+(2+X)C_U^{(0)}$ tends to minus
infinity as $X\to-\infty$. In particular $Z\ne0$ and
$\dim Z\ge2$.

\proofstep{Parity}
Reducing the formula in the first assertion modulo
two, a sum of squares has only even powers. Therefore
$X C_U^{(0)}$ must vanish modulo two, since it has only odd powers.
This rules out $\dim U=1$, which gives $C_U^{(0)}=1$.

In fact extract the coefficient of the phase $[1]$ before
reducing modulo two. This counts invariants under the whole Weil
group, since it imposes Frobenius invariance on the inertia
invariants. The same sum of squares now runs over irreducible
Weil types. Thus
\[
  \sum_{\sigma}\left(\sum_b m_{\sigma,b}(U)S_b(X)\right)^2
                            \equiv0\pmod2 .
\]
Over $\mathbb F_2$ the sum of squares is the square of the sum.
The polynomials $S_b$ are monic of distinct degrees, so the
number of irreducible Weil blocks in $U$ at each weight $b$,
counting multiplicity, is even. This is the fourth assertion.
The total degree is $\dim Z+2\dim U$. At a spherical place all
highest weights are zero, proving the last claim.
\end{proof}

One can include the phases in this computation. For each Frobenius
orbit $\mathcal O$ of irreducible inertia types of finite image
pick a representative $\tau$ and let $f$ denote the length of
the orbit. Only the orbits of types occurring in $T|_I$ and $B_v|_I$ enter;
they are finitely many, and each is finite because these restrictions are
finite-dimensional and stable under Frobenius conjugation.
Define the additive operation
$\mathcal J_f[\zeta]=\sum_{\lambda^f=\zeta}[\lambda]$ on the
group ring and extend coefficientwise to polynomials. Let $*$
invert all phases and fix $X$.

\begin{lemma}\label{c03:lem-phases}
A polynomial comes from some tempered self-pair of rank $m$, in the sense
of the polynomials $C_T$ above, if and only if it is an expression
\[
 \sum_{\mathcal O}\mathcal J_f(P_{\mathcal O}P_{\mathcal O}^*),
 \qquad
 P_{\mathcal O}=\sum_{b,\zeta}n_{\mathcal O,b,\zeta}[\zeta]S_b,
 \qquad
 m=\sum_{\mathcal O} f\dim(\tau)
                  \sum_{b,\zeta}(b+1)n_{\mathcal O,b,\zeta}
\]
with finite sums and nonnegative integer multiplicities.
\end{lemma}

\begin{proof}
\proofstep{Necessity}
The element $\Fr^f$ acts on the $\tau$-isotypic space by a fixed
unitary intertwiner on $\tau$ times a unitary matrix on each
multiplicity space for $S_b$. Take the latter eigenvalues
as $\zeta$. On commuting endomorphisms the intertwiner cancels.
Frobenius cycles $f$ such spaces, so its eigenvalues above each
eigenvalue of $\Fr^f$ on the first space are exactly all $f$th
roots. To see this, propagate an eigenvector through the cycle,
dividing at each step by the chosen root. Closure of the cycle
is exactly the power equation.

\proofstep{Sufficiency}
Extend $\tau$ to
$I\rtimes\langle\Fr^f\rangle$ by this intertwiner, insert the
specified unitary scalars and $S_b$ on multiplicity spaces,
and induce to $W_v$. This construction uses the infinite cyclic
quotient of $W_v$ in \cite[\S1.1.8]{W}, split by the chosen lift
of Frobenius. The extension is possible because $\tau$ is fixed
up to isomorphism by $\Fr^f$ and one can rescale an intertwiner
to be unitary. Induction of finite index preserves boundedness
here by using the orthogonal sum over cosets. This proves both
directions.
\end{proof}

\begin{example}\label{ex:six}
For $q=5$ let $\omega$ be a character of inertia of order four,
extended trivially on a Frobenius lift. For instance adjoining a
fourth root of a uniformizer gives a totally ramified cyclic
extension since all fourth roots of unity are in the base
field \cite[Propositions 7.31 and 7.55]{ANT}. Take
\[
 Z=S_1,\qquad U=\omega\oplus\omega^2,\qquad
 T=S_1\oplus 1\oplus\omega\oplus\omega^2\oplus\omega^3 .
\]
The determinants agree since both are $\omega^6$. There are no
mixed inertia terms for $B_v$ and every phase on the commuting
endomorphisms is one. The corrected identity is exactly
\[
            X^2+2(X+2)=(X+1)^2+3 .
\]
This attains the lower degree in Proposition~\ref{prop:smallself}.
\end{example}

\begin{example}\label{ex:ten}
There is even an example surviving every local character twist.
Let $q=4$. Over the unramified quadratic extension the residue
field has order $16$ and the field contains $\mu_{15}$.
Adjoin a fifteenth root of a base uniformizer. This gives a cyclic
totally ramified extension of degree $15$ there by Eisenstein.
For the unramified extension, lifting simple roots and total
ramification see \cite[Propositions 7.31 and 7.55, Example 7.54]{ANT}.
One may also obtain the quadratic extension by adjoining
$\mu_{15}$ since $4$ has order two modulo $15$. The involution
fixing the chosen root of the uniformizer acts on $\mu_{15}$
by the fourth power, the same for geometric Frobenius since
$4^2\equiv1\bmod15$.
For a generator $\theta$ of the character group of the inertia
quotient of order $15$, let $\sigma_i$ have two lines with
inertial characters $\theta^i,\theta^{4i}$ swapped by this
Frobenius, $i=1,2$. These are well-defined unitary representations
of $\mathrm{Gal}(L/K)\simeq\Z/15\rtimes\Z/2$, where $L$ is obtained by
adjoining the chosen fifteenth root of the uniformizer to the unramified
quadratic extension and the involution acts by multiplication by $4$. With $\varepsilon$ unramified
quadratic take
\[
 Z=(\sigma_1\otimes S_1)\oplus\sigma_2,\qquad
 U=1\oplus\varepsilon,\qquad
 T=\big(\sigma_1\otimes(S_1\oplus1)\big)\oplus 2\sigma_2 .
\]

Both have rank ten and the determinant ratio is
$\det\sigma_1\det\sigma_2=1$ by the inertia exponents and
the two swaps. With $E=[1]+[-1]$ we have $C_Z=E(X^2+1)$
and $C_U=2E$. Thus
\[
        C_Z+(2+X)C_U=E(X^2+2X+5)
                    =E\big((X+1)^2+4\big)=C_T .
\]
An unramified twist multiplies all phases by the same scalar.
A ramified character whose restriction to inertia does not factor
through this cyclic quotient leaves no invariants in either
twisted endomorphism space. If the restriction factors through,
its exponent must be invariant under multiplication by four,
so is divisible by five. But $0,1,4,2,8$ are distinct modulo five.
No nonzero difference of the occurring exponents is divisible by
five, so again both twisted factors are one.
\end{example}

Examples~\ref{ex:six} and~\ref{ex:ten} concern local parameter lists
only, not global cuspidal occurrence.

\begin{remark}[A local higher-dimensional test]\label{c03:rem-higher}
Suppose that for every
irreducible bounded representation $\sigma$ of $W_v$ the Euler factor of
$B_v\otimes B_v^\vee\otimes\sigma$, with its parameters of modulus $q_v^{1/2}$
removed, equals that of $T_\sigma\otimes T_\sigma^\vee\otimes\sigma$ for some
tempered $T_\sigma$. Then $U=0$. This is a purely local statement; realizing
such twists globally would need twists by cusp forms on $\GL_n$, which are
not used here.

Indeed, if $U\ne0$ then $Z\ne0$ by
Proposition~\ref{prop:smallself}; choose an
irreducible bounded Weil summand in the dual of the Weil part of
one of the mixed tensors. After tensoring by this summand a
trivial Weil component occurs, leaving a quarter-integral shift
outside $\frac12\Z$. It survives the specified boundary deletion
and cannot occur on the tempered side.
\end{remark}

\subsection{The effect of all character twists}\label{sec:sharp}

\sectionopening{In this subsection, we compare a product over a rational
prime with the factors at the single places above it, pass from global to
local character twists by Lemma~\ref{lem:globalize} and
Proposition~\ref{prop:individual}, and prove that a twisted comparison with
one tempered $T$ for every unitary character forces $m\ge8$, with $m=8$ only
in residue characteristic two (Proposition~\ref{prop:allcharacters}).
Example~\ref{ex:eight} shows that $m=8$ occurs, and a variant of
Example~\ref{ex:ten} shows that the bound ten in odd residue characteristic is
sharp.}

At $v\mid p$
of residue degree $f_v$, replacing $\lambda q_v^{-j/2}$
by its $f_v$-th roots gives all $p^{-j/2}\xi$ with
$\xi^{f_v}=\lambda$. This is the factorization of
$1-\lambda q_v^{-j/2}X^{f_v}$. Hence even for a grouped
comparison over $p$, each mixed inertia term is impossible
since its quarter shift persists. The polynomial formula
in Proposition~\ref{prop:smallself} holds after applying
$\mathcal J_{f_v}$ and summing over $v$. Setting all phases
to one weights each square by $f_v$. Consequently if any
$U_v$ is nonzero, the largest highest weight in the $Z_v$
over $p$ must exceed the largest one in these $U_v$. In
particular an entirely spherical fiber admits no exception.
Extraction of $[1]$ commutes with $\mathcal J_{f_v}$ in the
sense that its coefficient is unchanged. Thus parity also
persists for the total number of blocks at a given weight.

Suppose now the grouped comparison holds for every global
unitary character twist with the same parameters $T_v$.
It then holds at each $v$ for every local unitary character.
Indeed first prescribe that character by Lemma~\ref{lem:globalize}
in degree one. Multiply the global choice by arbitrary characters
unramified at all finite places. At the rational index $j$ the
contribution at $v$ with $f_v\mid j$ is multiplied by the value
of the added character on $v^{j/f_v}$, since unramified twists
preserve all moduli and commute with the deletion. Interpolate
as in Proposition~\ref{prop:individual}. This separates the
individual logarithmic entries, hence the individual factors.

The interpolation needs unitary characters of
$\A_F^\times/F^\times\widehat{\cO}^\times$ separating the idele classes of
$\varpi_v^{j/f_v}$ for the different $v\mid p$; the characters $|\cdot|^{it}$
alone do not suffice. Such characters exist because these classes are
distinct in the locally compact abelian group
$\A_F^\times/F^\times\widehat{\cO}^\times$: an equality would make the ratio of two
of them, trivial at infinity, equal to some $\alpha\in F^\times$, forcing
$\alpha=1$, which contradicts its nonzero valuation at $v$.

\begin{proposition}\label{prop:allcharacters}
Suppose $U\ne0$ at $v$ and that the corrected twisted
self-pair of $B_v$ equals the twisted self-pair of a single
tempered $T$, independent of the character, for every unitary character of
$W_v$. If
$\dim T\le\dim B_v=m$, then $m\ge8$. If $m<10$, necessarily
$m=8$, the residue characteristic is two and
\[
    Z=\rho\otimes S_1,\qquad \dim\rho=2,\qquad
    \rho|_I\text{ irreducible},\qquad
    U=\chi_1\oplus\chi_2
\]
for unitary Weil characters $\chi_1,\chi_2$. In particular
$m\ge10$ if all inertia types of $B_v$ are one-dimensional.
\end{proposition}
\begin{proof}
\proofstep{Mixed tensors}
A Weil character in $U$ and another in $Z$, at any highest
weights, are impossible. Twisting by their quotient in the
appropriate order makes a mixed tensor have a trivial Weil
summand, exposing a quarter shift. More generally twisting
cannot produce any mixed inertia invariant, by the same
modulus argument as before.

\proofstep{The shape of $Z$ and $U$}
Suppose $m\le9$. Proposition~\ref{prop:smallself} gives
$2\le\dim U\le3$, since $\dim Z\ge2$. The parity by weight
forces exactly two Weil summands in $U$, both of weight zero.
At least one is a character. Thus no Weil character occurs in
$Z$, and it has positive highest weight. It follows that
$\dim Z\ge4$, $\dim U=2$ and $\dim Z\le5$. Its positive weight
consumes at least four dimensions and no further summand of
dimension one is allowed. This gives $Z=\rho\otimes S_1$
with $\rho$ irreducible of degree two, and $m=8$.

\proofstep{The restriction of $\rho$ to inertia}
Write $a=C_U^{(0)}$, so $a=2$ or $4$ according as the two
characters of $U$ are distinct on inertia or coincide there.
The restriction $\rho|_I$ is either irreducible or the sum of
two different characters permuted by Frobenius. In fact if a
line type is fixed under Frobenius, its isotypic space is
stable and a Frobenius eigenline there gives reducibility.
Set $f=1$ or $2$ in these two cases respectively. Then
\[
                  C_T^{(0)}=f X^2+aX+2a .
\]
There are no weights above one in $T$ by the positive leading
coefficient in \eqref{eq:inertiasquares}. In the coefficient
of $[1]X^2$ there is exactly one copy, from
$\operatorname{End}_{W_v}(\rho)$. Thus there is exactly one
weight-one Weil summand in $T$ with multiplicity one.

Its restriction to inertia consists of $f$ distinct types
of equal degree $d$, each with multiplicity one. Indeed the
sum of squares of their multiplicities is $f\le2$ and
Frobenius acts transitively by irreducibility. Write $k$ for
the common weight-zero multiplicity on each of those types.
The coefficient of $X$ gives $2fk=a$. These types consume
$f d(2+k)$ dimensions. The other types must contribute
$2a-fk^2$ to the constant term.

If $f=2$, then $k=1$ and $a=4$. At most two dimensions
remain, and their inertia endomorphisms would have dimension
six. This is impossible. If $f=1$ and $d\ge2$, then $k=2$
uses at least eight dimensions but requires a further four
endomorphisms. For $k=1$ at most two dimensions remain with
three endomorphisms. The latter is impossible since in at most
two dimensions the possible sums of squares of multiplicities
are $0,1,2,4$. Hence $f=d=1$. In particular $\rho|_I$ is
irreducible, and the weight-one Weil summand of $T$ is a
character. It follows that $\rho|_I$ has no self-twist by the
restriction of a ramified Weil character. Otherwise its twisted
endomorphisms would contribute to weight two on the side of $B_v$
and the character on the side of $T$ would contribute nothing
there.

\proofstep{Odd residue characteristic}
Suppose the residue characteristic $p$ is odd. The image of
inertia has a normal $p$-Sylow subgroup $P$ with cyclic quotient
of order prime to $p$, by \cite[Corollary 7.59, p.~131]{ANT}.
To apply the finite Galois statement, choose an open normal
subgroup of the absolute Galois group whose intersection with
inertia is killed by $\rho$, possible by openness of its inertia
kernel. Take the finite quotient and then the image of its
inertia group. The asserted cyclic quotient and normal
$p$-subgroup pass to this image.

The subgroup $P$ cannot act
by scalars, for then the inertia image would be abelian and
simultaneously diagonalizable. Thus its projective image is a
nontrivial finite $p$-group and has a nonidentity central element
by the class equation. A lift has two distinct eigenlines. Each
element of $P$ preserves both lines, since a swap would invert
the projective eigenvalue ratio of odd order greater than one,
contrary to centrality. These are the only common invariant
lines of $P$. Their unordered pair is therefore preserved by
the Weil group since $P$ is characteristic in the inertia
image. The sign of this permutation is nontrivial on inertia
by irreducibility there. In a basis on the two lines the matrix
$\operatorname{diag}(1,-1)$ commutes with the diagonal matrices
and anticommutes with those swapping the two lines. It thus
implements the forbidden self-twist. This proves the proposition.
\end{proof}

\begin{example}\label{ex:eight}
The degree-eight case occurs over $\Q_2$ even with matching
restrictions to inertia after forgetting the $\mathrm{SU}(2)$
action. We need a bounded two-dimensional Weil representation
$\rho$ with irreducible restriction to inertia and no self-twist
there by any ramified Weil character.

Take the complex Weil representation associated to the elliptic
curve $y^2=x^3-3x-1$ over $\Q_2$ in \cite[\S3.1, proof of
Lemma 3.2.5, and (7.1.1)]{DFV}. The quoted curve has potentially
good reduction of semistability defect $24$, monodromy zero,
and irreducible inertia image isomorphic to $\SL_2(\mathbb F_3)$.
This finite group is generated by upper and lower
unipotent matrices of order three. Indeed row addition reduces
to a diagonal matrix, and for $x\ne0$ the product of the upper,
lower and upper elementary unipotents of entries $x,-x^{-1},x$
is $\left(\begin{smallmatrix}0&x\\-x^{-1}&0\end{smallmatrix}\right)$.
Two such products give any determinant-one diagonal and also
allow the pivot exchange. Every one-dimensional character thus
has cube one. In a self-twist on inertia the twisting character
must be trivial on the kernel of the representation, and has
square one by determinants. Hence it is trivial on inertia.

Average an inner product over the finite inertia image. Since
Frobenius normalizes that image, its pullback inner product is
a positive multiple of the original by irreducibility on inertia.
Rescale the Frobenius matrix by a positive scalar to make it
unitary. This unramified twist gives the required bounded $\rho$.

Set
\[
  Z=\rho\otimes S_1,\quad U=1\oplus1,\quad
  T=S_1\oplus1\oplus1\oplus\rho\oplus\rho .
\]
Both ranks are eight, both determinants are $(\det\rho)^2$ and
both restrictions to inertia are $2\rho|_I\oplus4\cdot1$.
Since $C_Z=X^2$ and $C_U=4$, we get
\[
   C_T=(X+2)^2+4=X^2+4X+8=C_Z+(2+X)C_U .
\]
An unramified twist just multiplies the phases. For a ramified
twist, mixed tensors between $\rho$ and characters have no
inertia invariants by the dimension of the irreducible inertia
type. The twisted endomorphisms of $\rho$ have none by the
self-twist calculation. These exhaust the possibilities apart
from twists of the trivial representation, which likewise have
no invariants. Thus every character comparison holds.
\end{example}

The degree-ten bound in odd residue characteristic is also
sharp. In Example~\ref{ex:ten} take $q=7$ and replace $15$ by
$48=q^2-1$, the two representations by the exponent pairs
$(1,7)$ and $(5,35)$. The extension and the Frobenius action
are constructed in the same way using $\mu_{48}$, since the
order of $7$ modulo $48$ is two. The inertia exponents sum to
$48$, giving the determinant identity, and $0,1,7,5,35$ are
distinct modulo eight. A Frobenius-fixed exponent is divisible
by eight because $48\mid6i$. Thus no nontrivial ramified twist
has invariants on either side. The polynomial identity is
unchanged.

A bound for higher-dimensional tests follows without a rank
assumption on $T$.

\begin{lemma}\label{c03b:lem-highertest}
Let $B_v$ be as in Proposition~\ref{prop:smallself}, with $U\ne0$, and
suppose its corrected self-pair equals the Euler factor of $T\times T^\vee$
for a tempered $T$ of any rank. Put $m=\dim B_v=2\dim U+\dim Z$. Then there
is an irreducible bounded representation $\sigma$ of $W_v$ with
\[
           \dim\sigma\le\frac{\dim U\dim Z}{4}\le\frac{m^2}{32}
\]
such that the Euler factor of $B_v\otimes B_v^\vee\otimes\sigma$, with its
parameters of modulus $q_v^{1/2}$ removed, is not that of
$T'\otimes T'^\vee\otimes\sigma$ for any tempered $T'$.
\end{lemma}
\begin{proof}
By the parity assertion of Proposition~\ref{prop:smallself} there are at
least two Weil blocks in $U$, so one has degree at most $\dim U/2$ as a Weil
representation. A positive highest weight in $Z$ supplies a Weil block of
degree at most $\dim Z/2$. The dual $\sigma$ of an irreducible constituent of
their mixed tensor has degree at most $\dim U\dim Z/4$, and detects a quarter
shift as in Remark~\ref{c03:rem-higher}. The second inequality is
$(2\dim U-\dim Z)^2\ge0$.
\end{proof}

Thus tests by bounded irreducible Weil representations through
degree $\lfloor m^2/32\rfloor$ suffice once the untwisted equality
is imposed. For $m\le16$ one has
$\lfloor m^2/32\rfloor\le\lfloor m/2\rfloor$. At rank eight
Example~\ref{ex:eight} shows that degree two can be necessary. These tests concern individual
local factors with the indicated boundary deletion.

\section{Four forced real zeros}\label{sec:fourzeros}

\sectionopening{In this section, we weaken the zero condition in
Proposition~\ref{prop:attain} to the bounded-range agreement
\eqref{eq:boundedagree} and isolate the obstruction from unbounded traces: if
$\bpi$ is not tempered everywhere, the auxiliary products $D_k$ have forced
real zeros $\tfrac12<\beta_1<\cdots<\beta_4<1$
(Theorem~\ref{thm:fourzeros}). Subsection~\ref{sec:progressions} localizes
the argument to arithmetic progressions (Theorem~\ref{thm:manybad}), and
Subsection~\ref{sec:mass} derives further restrictions from the residues
(Proposition~\ref{prop:linearres} and Theorem~\ref{thm:profile}).}

Let $t$ be the
character of an irreducible two-dimensional unitary representation
$\rho$ of $\mathcal G$. Assume
\begin{equation}\label{eq:boundedagree}
 \text{for each fixed }B,\qquad
 |a_w|=|t(g_w)|\quad\text{at all sufficiently large }
 f_w=1\text{ places with } |a_w|\le B .
\end{equation}
As the proof of Proposition~\ref{prop:attain} shows, this is the
conclusion at a maximizing pair before any hypothesis on real zeros
is used. It is not known for any non-dihedral $\bpi$ outside the special cases of
Section~\ref{sec:scope}; in general it already excludes,
for each $B$, all but finitely many degree-one places with $2<|a_w|\le B$.

For any character $h$ put $D(h)=e^{G_h}L_h$, and put
\[
 h_k=|\Tr\Sym^k\rho|^2,\qquad D_k=D(h_k)\qquad(1\le k\le4).
\]

\begin{theorem}\label{thm:fourzeros}
Assume the three numbered group hypotheses and \eqref{eq:boundedagree},
and suppose that $\bpi$ is not tempered everywhere. Then all four $\Sym^k\rho$ are
irreducible. If the image of $\rho$ modulo scalars is finite it has
order $60$. There are real numbers
\[
       \tfrac12<\beta_1<\beta_2<\beta_3<\beta_4<1
\]
such that $D_k$ has a zero at each of
$\beta_1,\ldots,\beta_k$. Moreover
\[
 D\big(\Tr(\Sym^{2j}\rho\otimes(\det\rho)^{-j})\big)
       \text{ vanishes at }\beta_j\quad(j=1,2).
\]
The successive differences of the
$\beta_k$ are nondecreasing. In particular three or fewer distinct
real zeros of $D_4$ in this interval suffice for temperedness; this is a
real-zero statement for $D_4$ which is open, compare the remark after
Theorem~\ref{thm:onesided}. So does the bound $|a_w|\ll_{\eps,\bpi} q_w^\eps$
for all good finite places and every $\eps>0$, which is also open and of
essentially Ramanujan strength. Here $\beta_k$ is the abscissa of convergence
of the series $F_k$ defined in the proof, for one fixed deletion set $S$ chosen
there; later uses of $\beta_k$ refer to the same $S$.
\end{theorem}

\begin{proof}
\proofstep{Cuspidality of the symmetric powers}
Suppose temperedness fails. By Corollary~\ref{cor:degree3} there
is no nontrivial self-twist. In particular $\bpi$ is nonmonomial
and its adjoint is cuspidal. The symmetric powers through the fourth
are automorphic by the existence result used in
Lemma~\ref{lem:eight} and \cite[Theorem B, pp.~838--839]{KS}.
If either the cube or the fourth were noncuspidal,
Lemma~\ref{lem:latpolyhedral} would give $|a_w|\le2$ at
all but finitely many places. Corollary~\ref{cor:unsigned}
would apply by \eqref{eq:boundedagree}, a contradiction.
The lifts are unitary
since they are cuspidal with unitary central characters, as can also
be checked from the determinants of their good parameters.

\proofstep{The series $F_k$}
Delete finitely many complete rational prime fibers so that all
local identities for the lifts and \eqref{eq:slice} for $h_k$ hold
at the remaining places. Write $\Lambda_k$ for the completed
self-pair of $\Sym^k\bpi$, and use a superscript $S$ to indicate
the deletions on either side. For each remaining $w$ and $n\ge1$
put
\[
 X=|\alpha_{w,1}^n+\alpha_{w,2}^n|^2,\qquad
 Y=|t(g_w^n)|^2\le 4.
\]
The corresponding traces in the two self-pairs are $P_k(X)$ and
$P_k(Y)$, where
\[
  P_1(x)=x,\quad P_2(x)=(x-1)^2,\quad P_3(x)=x(x-2)^2,\quad
  P_4(x)=(x^2-3x+1)^2.
\]
Indeed, dividing the two $n$-th powers by a square root of their
product, of modulus one by unitary duality (also on the group side),
gives $z,z^{-1}$ with $r=z+z^{-1}\in\R$. The
normalized symmetric traces are $r,r^2-1,r^3-2r,r^4-3r^2+1$
by the two-term recursion, and $r^2=X$ or $Y$.

Let $R_k$ be the quotient of the remaining \emph{finite} products,
true divided by auxiliary. For $\Re s>1$ its negative logarithmic
derivative differs from
\[
 F_k(s)=\sum_{\substack{w\notin S,\ n\ge1\\ X>5}}
       (P_k(X)-P_k(Y))(\log q_w) q_w^{-ns}
\]
by a function holomorphic on $\Re s>1/2$.

Indeed for $X\le5$
the coefficients apart from the logarithm are bounded. At $nf_w=1$
they vanish outside a finite set by \eqref{eq:boundedagree}, and
at $nf_w\ge2$ absolute convergence holds on this half-plane by the
geometric series over powers of the rational primes. The displayed
series itself converges absolutely for $\Re s>1$ by the self-pair
convergence and positivity, as in Lemma~\ref{lem:eight}. On $X>5$
one has $P_k(X)-P_k(Y)\asymp X^k$, since $P_k$ is increasing on
$[5,\infty)$ and $P_k(5)>\max_{[0,4]}P_k$, as the four formulas show. Divide by $X^k$
and use continuity and the limit one at infinity.

\proofstep{Irreducibility}
On the open real segment $(1/2,1)$, a pole of $R_k$ requires a
zero of $D_k$. In fact the completed true product is holomorphic
there by \cite[\S3.2]{HT}, and removal of its gamma factors and
the omitted finite fibers introduces only zeros. For the auxiliary
product all the removed factors are nonvanishing and holomorphic
there by boundedness. At one the residue of $-R'_k/R_k$ is
\[
          1-\dim\operatorname{End}_{\mathcal G}(\Sym^k\rho)
\]
by Proposition~\ref{prop:orthchar} and the simple self-pair pole
\cite[(3.8)]{HT}. No removed local factor has a pole there by
the strict local exponent bounds. The residue cannot be negative
since $F_k$ is nonnegative on $s>1$. It is therefore zero,
giving irreducibility by unitary decomposition.

\proofstep{The abscissae $\beta_k$}
Let $\beta_k$ be the abscissa of convergence of $F_k$ (possibly
$-\infty$ for the moment). For a series with nonnegative coefficients
any finite abscissa is a real singularity. Otherwise a Taylor
expansion at a nearby real point to its right would converge
across the abscissa. On moving to the left the differentiated
series give nonnegative terms, so summing them in the other order
gives convergence of the original series there. Since the residue at
$1$ vanishes, as shown above, $F_k$ is holomorphic at $1$, so Landau's
theorem gives $\beta_k<1$.

If $\beta_1\le1/2$, $R_1$ has no pole on the real interval
$(1/2,1)$ by its logarithmic derivative. This holds also for the
completed quotient before deletion, as all removed true factors
have exponents at most $2\cdot7/64<1/2$ by
\cite[Theorem 1]{BB11}. The argument of
Theorem~\ref{thm:onesided} now applies directly to the quotient.
Its real pole condition holds also at and above one, and
\eqref{eq:oneerror} follows from \eqref{eq:boundedagree} with
$B=2$ and $|t|\le2$. This would imply temperedness.

Consequently $1/2<\beta_1\le\cdots\le\beta_4$, by the bounds
in terms of $X^k$. At each $\beta_k$ the singularity is a simple
pole of positive residue since the logarithmic derivative is
meromorphic there with at most simple poles. Hence $R_k$ has a
pole and $D_k$ a zero. For any fixed $B>5$ the portion with
$5<X\le B$ is holomorphic on $\Re s>1/2$ by precisely the
argument for $X\le5$, since \eqref{eq:boundedagree} excludes
such bounded excess at almost all degree-one primes. On $X>B$
the next coefficient dominates the present one by a factor
$\gg B$. Equal adjacent abscissae would therefore imply the same
inequality for the two positive residues, by letting $s$ decrease
to the common pole. This is impossible as $B\to\infty$.

Cauchy--Schwarz on the series with $X^k$ in place of the
difference gives $2\beta_k\le\beta_{k-1}+\beta_{k+1}$ for $k=2,3$.

\proofstep{The zeros of $D(\Tr U_j)$}
For $j\ge0$ write $U_j=\Sym^{2j}\rho\otimes(\det\rho)^{-j}$.
Then $h_k=\sum_{j=0}^k\Tr U_j$. Indeed for eigenvalue ratio $z$
the coefficient of $z^i$ on either side is $k+1-|i|$ for
$|i|\le k$. Addition of characters multiplies the $D$'s up to
an exponential of a linear function by \eqref{eq:agamma} and
\eqref{eq:alog}. Such products have no poles in the open strip,
so every zero just found persists in all the subsequent $D$'s.

In the first two cases the zero belongs to the new factor.
Put $R_0=1$, and set $A_j=\Sym^{2j}\bpi\otimes\omega^{-j}$
for $j=1,2$. These are unitary cuspidals by the first paragraph.
The Laurent polynomial identity for $h_j-h_{j-1}$ also holds
on the automorphic side at every good prime power. It follows
that
\[
           R_j/R_{j-1}=L^S(s,A_j)/L^S_{\Tr U_j}(s).
\]
Here both products on the right are finite-place products with
the same deletions, including all exceptional fibers for these
identities. Such deletions may be made at the outset. At
$\beta_j$ the factor $R_{j-1}$ is regular and nonzero since its
logarithmic derivative is holomorphic to the right of
$\beta_{j-1}$ when $j>1$. The numerator on the right is
holomorphic there by \cite[\S3.1]{HT}, since inverse local
factors are entire. Consequently
\[
     \ord_{\beta_j}D(\Tr U_j)
        \ \ge\ \operatorname*{Res}_{s=\beta_j}F_j(s)\ \ge\ 1 ,
\]
where the residue is the positive integer pole order of $R_j$.

\proofstep{The subpolynomial bound}
If the stated subpolynomial bound holds, at all large
places $\max_i|\alpha_{w,i}|\le q_w^\eps$ for any prescribed
$\eps>0$, by unitary duality, using the bound first with
$\eps/2$. Thus $X\le4q_w^{2n\eps}$ there. The finitely many
remaining places contribute holomorphic series on $\Re s>1/2$
for $k=1,2$ by $4\cdot7/64<1/2$. The bounds by $X^k$ now give
$\beta_2\le\beta_1+2\eps$ for every $\eps>0$, a contradiction.

\proofstep{Finite projective image}
It remains to check the finite image assertion. Let $H_0$ be
the projective image, of order $N<\infty$. It acts by rotations
on the real three-space of traceless Hermitian matrices with inner
product $\Tr(AB)$. The action is faithful there since commuting
with every such matrix means being scalar. It preserves orientation
since each unitary matrix can be joined to the identity by a path
using its eigenvalues. The complexified action is irreducible, as
its character is $h_1-1=\Tr U_1$ and $\Sym^2\rho$ is irreducible.
Also $U_2$ descends to an irreducible representation of $H_0$
of dimension five. Thus $N\ge25$ by the identity term in the
sum of the squared character, whose average is one by finite
group orthogonality \cite[Theorem 19.5]{Teleman}.

Each nonidentity rotation fixes two points on the unit sphere.
Listing the orbits of points with nontrivial stabilizer, write
$e_i$ for the stabilizer orders. Counting pairs of a nonidentity
rotation and a fixed point gives
$\sum_i(1-1/e_i)=2-2/N$. There are two or three orbits, since
each term is at least $1/2$ and less than one. Two would force
both $e_i=N$, giving an invariant line. For three orbits in order
of increasing $e_i$ the reciprocal sum exceeds one. This forces
$e_1=2$ and $e_2=2$ or $3$. In the first case $e_3=N/2$, giving
a two-point orbit, whose difference spans an invariant line.
In the second $e_3=3,4,5$, giving $N=12,24,60$, respectively.
Only the last possibility survives.
\end{proof}

\subsection{How often exceptional traces would have to occur}
\label{sec:progressions}

\sectionopening{In this subsection, we localize the proof of
Theorem~\ref{thm:fourzeros} under \eqref{eq:boundedagree} to arithmetic
progressions, and obtain power lower bounds for the number of exceptional
degree-one places in a progression through a single exceptional degree-one
prime (Theorem~\ref{thm:manybad}). The proof uses Lemma~\ref{lem:nonpower},
the characters $\psi_\chi$ of Subsection~\ref{sec:oneprime} and
Lemma~\ref{lem:oneway}; Subsection~\ref{sec:mass} continues the analysis of
the residues.}

We continue to assume the
three numbered group hypotheses of Section~\ref{sec:auxgroup}.
Constants in this subsection may depend on the chosen progression.
The proof of Theorem~\ref{thm:manybad} uses the following localization of
a positive simple pole, which needs no global control on the line through
the pole.

\begin{lemma}\label{c03b:lem-localize}
Let $\mu$ be a positive measure on $(0,\infty)$ with
$\int e^{-ty}\,d\mu(y)<\infty$ for every $t>0$. Suppose there are $r>0$ and a
function $J$ holomorphic on a disc about zero with
\[
          \int e^{-zy}\,d\mu(y)=\frac rz+J(z)
\]
for $z$ in this disc with $\Re z>0$. Then for every sufficiently large $A$
the mass $\mu((u-A,u+A])$ is bounded above and below by positive constants
for every large $u$.
\end{lemma}
\begin{proof}
Take a nonnegative Schwartz function $\phi$
with $\phi\ge1$ on $[-1,1]$ and Fourier support in that disc
in the convention of Lemma~\ref{lem:oneway}. For small $t>0$,
\[
 \int\phi(u-y)e^{-ty}\,d\mu(y)=
 r\int_0^\infty\phi(u-y)e^{-ty}\,dy+
 \int\widehat\phi(v)e^{ivu}J(t+iv)\,dv .
\]
The interchanges follow from convergence at $t>0$.
Let $t\downarrow0$ by monotone convergence on the left and
dominated convergence on the right. The left side at $t=0$ is
uniformly bounded and tends to $r\int_\R\phi>0$ as $u\to\infty$,
by the Riemann--Lebesgue lemma on the last integral.
Thus every unit interval has bounded mass. By rapid decay the
part $|y-u|\ge A$ can be made uniformly small with a fixed large $A$.
Hence $\mu((u-A,u+A])\asymp1$ for every large $u$.
\end{proof}

\begin{theorem}\label{thm:manybad}
Suppose \eqref{eq:boundedagree} holds but $\bpi$ is not tempered
everywhere. There are arbitrarily large rational primes $p$
under a nontempered degree-one place. For any such sufficiently
large $p$ and any positive integer $m$ coprime to $p$, there
exist $C>1$ and $\epsilon>0$ with the following property.
Restrict to good degree-one places with
\[
                x<q_w\le Cx,\qquad q_w\equiv p\pmod m .
\]
For every fixed $B>0$ and all sufficiently large $x$ there are
\begin{enumerate}
 \item at least $x^{1/3+\epsilon}$ such places with
                $B<|a_w|\le q_w^{1/12-\epsilon}$,
 \item at least $x^{1/16+\epsilon}$ such places with
                $|a_w|\ge q_w^\epsilon$.
\end{enumerate}
For assertion (1) alone one may take any fixed
$0<\epsilon<(1-\beta_4)/6$, independently of $p$ and $m$.
For both assertions one may fix $\epsilon>0$ when $p$ is
fixed and the prime divisors of $m$ range in a prescribed
finite set. The interval constant and the starting threshold
may still depend on the progression.
In particular a bound $|a_w|\ll_\delta q_w^\delta$ for every
$\delta>0$ need only be assumed at degree-one places for the
last sufficient condition of Theorem~\ref{thm:fourzeros}.
A bound $O_{B,\delta}(x^{1/3+\delta})$ for every $\delta>0$ on
the number through $x$ of good degree-one places with $|a_w|>B$,
for any one fixed $B$, would also suffice. Both bounds are open; known
estimates such as Lemma~\ref{lem:eight} give far less.
\end{theorem}
\begin{proof}
If $|a_w|$ is bounded on the good degree-one places,
\eqref{eq:boundedagree} gives Corollary~\ref{cor:unsigned}.
Thus such traces are unbounded, and $|a_w|>2$ implies
nontemperedness. Fix $p$ as in the statement, sufficiently large
to lie outside all bad rational fibers of $\bpi$ and larger than
$J=\max(15,[F:\Q])$.

\proofstep{Removing higher residue degrees}
For each prime $\ell\le J$ choose a different rational prime
$r_\ell$ not dividing $mp$ for which $p$ is not an $\ell$th
power in $\mathbb F_{r_\ell}^\times$. Apply Lemma~\ref{lem:nonpower}.

Put $M=m\prod_\ell r_\ell$, $G=(\Z/M\Z)^\times$, $g=p\bmod M$
and $d=\operatorname{ord}(g)$. No generator $g^a$ of $\langle
g\rangle$ can be an $\ell$th power for $\ell\le J$. Indeed
$g$ is itself a power of $g^a$ and its reduction modulo $r_\ell$
is not an $\ell$th power. Thus $q_w^n\bmod M=g^a$ forces
$f_w=1$ and either $n=1$ or $n>J$, since $q_w^n$ is an
$(nf_w)$th power.

\proofstep{Detecting a pole in one residue class}
For $\chi\in\widehat G$ use the Hecke character $\psi_\chi$ of
$F$ obtained from $\chi$ by the idele norm to $\Q$. As in Section~\ref{sec:oneprime}, $\psi_\chi(w)=\chi(q_w)$ away from $M$. Choose a group character $\widetilde\chi$
matching $\psi_\chi$. Consider the true completed self-pair of
$\Sym^k\bpi$ twisted in the first entry by $\psi_\chi$, divided
by $D(h_k\widetilde\chi)$. Denote this quotient by $R_{k,\chi}^*$.
It is meromorphic and reflected by the group hypotheses and
\cite[\S3.2, (3.8)]{HT}. Twisting one side means that the dual
of the untwisted second factor is kept fixed.

Discard a common finite set of rational fibers including the
divisors of $M$ and all exceptions for all the products and
matches in this finite list. Write $R_{k,\chi}^S$ for the
quotient of just the remaining finite products. These are
meromorphic on $\Re s>0$, by the same deletions as in
Theorem~\ref{thm:fourzeros}. At the other primes the logarithmic
derivative coefficients in that theorem acquire the weight
$\chi(q_w^n)$. With $X,Y,P_k$ as in its proof put
\[
 F_{k,a}(s)=
 \sum_{\substack{w\notin S,\ n\ge1,\ X>5\\ q_w^n\bmod M=g^a}}
     (P_k(X)-P_k(Y))(\log q_w)\,q_w^{-ns},
             \qquad (a,d)=1 .
\]

By finite Fourier inversion it differs from
\[
 \frac1{|G|}\sum_{\chi\in\widehat G}
     \overline{\chi(g^a)}
             \left(-\frac{(R_{k,\chi}^S)'}{R_{k,\chi}^S}\right)
\]
by a function holomorphic on $\Re s>1/2$, just as for the
unrestricted series. In particular every pole there is simple.
At any real point the residue is a sum of the displayed
character weights times integers, divided by $|G|$. Its vanishing
is independent of $a$, since replacing a primitive $d$th root of
unity by its $a$th power induces a field automorphism for
$(a,d)=1$.

To recall the elementary reason, if $\zeta$ has order
$d$ and $l\nmid d$ is prime, the monic minimal polynomials of
$\zeta$ and $\zeta^l$ are integral factors of $X^d-1$.
If they were distinct, the first would divide the second evaluated
at $X^l$, forcing a common factor modulo $l$ by the $l$th power
identity. This contradicts separability of $X^d-1$ there.
Iterate over prime factors of a positive representative of $a$.

The nonnegative-series argument now shows that for fixed $k$ either
all these abscissae are at most $1/2$ or they are equal and greater
than $1/2$. Indeed any larger abscissa gives a real pole at that
point in every class, and a convergent Dirichlet series cannot
have such a pole strictly to the right of its own abscissa.
We show that for $k=1$ they exceed $1/2$. Suppose otherwise.
Put
\[
      e_\chi=\sum_{a\bmod d,\ (a,d)=1}\overline{\chi(g^a)},
           \qquad R=\prod_\chi (R_{1,\chi}^*)^{e_\chi}.
\]
These exponents are integers. Apply inclusion-exclusion over
the prime divisors of $d$ to the sum, leaving sums of a character
over subgroups, each zero or the subgroup order. Hence $R$ is
meromorphic and reflected.

The negative logarithmic derivative of $R$ differs from
$|G|\sum_{(a,d)=1}F_{1,a}$, summing over classes modulo $d$,
by a holomorphic function on $\Re s>1/2$. Indeed all omitted
true local factors including the archimedean ones for $k=1$
are regular and nonzero there, by the exponent bound $2\cdot7/64$
and the local formulas, and the auxiliary ones by boundedness.
Thus $R$ would be pole-free there. Its logarithm satisfies the
hypotheses of Lemma~\ref{lem:oneway}. To see this, at each
prime power indexed by $q_w^n$ outside the deletions the first
power of the rational prime contributes a nonnegative discrepancy
at all sufficiently large primes by \eqref{eq:boundedagree}.
All terms with $X>5$ have nonnegative discrepancy and weight
zero or $|G|$. The terms of bounded $X$ at higher indices are
absolutely summable even at $1/2$ since every surviving index
exceeds $J$. At the finitely many deleted primes absolute
summability at $1/2$ follows from the strict exponent bound,
also giving the required archimedean growth. All entries of the
logarithm would therefore vanish.

But at the target $p$ and every $j\equiv1\bmod d$, the weighted
true entry in \eqref{eq:rationalatoms} for the self-pairs is
\[
       |G|\sum_{w\mid p,\ f_w=1}
                   |\alpha_{w,1}^j+\alpha_{w,2}^j|^2 .
\]
Indeed the twist is unramified there since $p\nmid M$, and a
place of higher residue degree cannot contribute to this index.
The auxiliary weighted entry is bounded in $j$ even if $p$ was
deleted as exceptional for the chosen matches. At a nontempered
degree-one place the two moduli are $R_0,R_0^{-1}$ with $R_0>1$,
so this sum tends to infinity. This contradiction proves the
assertion on abscissae.

\proofstep{Local counts}
Take $a=1$ in the progression index and denote the new abscissae
by $\sigma_k$. They are all strictly less than one by domination
by the original $F_k$. The same comparison at arbitrarily large
$X$ and Cauchy--Schwarz as in Theorem~\ref{thm:fourzeros} give
\[
  1/2<\sigma_1<\sigma_2<\sigma_3<\sigma_4<1,\qquad
  0<\Delta=\sigma_2-\sigma_1\le(\sigma_4-\sigma_1)/3<1/6 .
\]
For $k=1,2$ all contributions with $n>1$ are holomorphic on
$\Re s>1/2$. In fact only $n\ge16$ survive and
$X^k\ll q_w^{4n\cdot7/64}$. For $\Re s>1/2$ we have
$16(\Re s-4\cdot7/64)>1$, giving absolute convergence including
the logarithm. Thus just the $n=1$ series has a positive simple
pole at $\sigma_k$.

Place a point
mass $(P_k(X)-P_k(Y))(\log q_w)q_w^{-\sigma_k}$ at
$y=\log q_w$ for each term of this $n=1$ series, obtaining a
positive measure $\mu$. Its Laplace transform is $r/z+J(z)$
near zero from the right with $r>0$ and $J$ holomorphic on a
disc about zero. By Lemma~\ref{c03b:lem-localize}, for every large $A$ we have
$\mu((u-A,u+A])\asymp_A1$ for every large $u$.

Taking $A$ large enough for both series and $C=e^{2A}$, we
obtain
\[
   \sum_{\substack{w\notin S,\ f_w=1,\ x<q_w\le Cx\\
                   q_w\equiv p\bmod M,\ X=|a_w|^2>5}}
        X^k\log q_w\asymp x^{\sigma_k}\qquad(k=1,2)
\]
by comparability of the polynomial differences with $X^k$.
In the first sum, discarding $X>C_1 x^\Delta$ changes it by at most
$O(C_1^{-1}x^{\sigma_1})$ by the second sum. Choose $C_1$ large.
There remain $\gg x^{\sigma_1-\Delta}/\log x$ places, with
$|a_w|\le\sqrt{C_1}x^{\Delta/2}$. The condition $|a_w|>B$
holds there eventually by \eqref{eq:boundedagree} since $X>5$.

In the second sum, discarding $X<c_1 x^\Delta$ changes it by at most
$O(c_1 x^{\sigma_2})$ by the first sum. Choose $c_1$ small.
Since $X^2\le16q_w^{7/16}$ by \cite[Theorem 1]{BB11}, there
remain $\gg x^{\sigma_2-7/16}/\log x$ places with
$|a_w|\ge\sqrt{c_1}x^{\Delta/2}$. Now
$\sigma_1-\Delta>1/3$, $\sigma_2-7/16>1/16$ and
$0<\Delta/2<1/12$, so both assertions hold with some
$\epsilon>0$. The modulus $M$ is a multiple of $m$ and no
estimate uniform in either modulus was used.

\proofstep{Uniformity}
For the first uniformity statement observe that
$\sigma_4\le\beta_4$. Consequently
\[
 \sigma_1-\Delta\ge(4\sigma_1-\beta_4)/3>(2-\beta_4)/3,
 \qquad \Delta/2<(\beta_4-1/2)/6 .
\]
For the second, start with $m$ the product of the prescribed
primes different from $p$ and construct $M$ as above. Let $T$
be its prime divisors. Choose $b$ with $p^b\equiv1\bmod r$
for all $r\in T$ and modulo four if $2\in T$. Put
$e_r=v_r(p^b-1)$ and
$M_0=\prod_{r\in T}r^{e_r+1}$. The binomial formula gives
\[
             v_r(p^{b r^u}-1)=e_r+u\qquad(u\ge0).
\]
Indeed raising $1+r^e z$ with $r\nmid z$ to the $r$th
power leaves the first nonconstant term of valuation $e+1$,
with all later terms of larger valuation since $e\ge2$
for $r=2$. Raising to a power prime to $r$ preserves the
valuation of the difference from one.

Every modulus on this support divides a modulus
$M'=\prod_{r\in T}r^{e_r+1+j_r}$ with $j_r\ge0$.
The kernel of reduction on units to $M_0$ is generated by
$p^{b\prod_{r\in T}r}$ modulo $M'$, since its orders on
the factors are $r^{j_r}$, exactly the pairwise coprime
kernel sizes. Also each $r\in T$ divides the order of $p$
modulo $M_0$. Thus all lifts of $p\bmod M_0$ to $M'$ are
the powers $p^{1+kb\prod_{r\in T}r}$. Their exponents are prime to the order
of $p$ modulo $M'$. Indeed the order of $p$ modulo $M_0$ divides
$b\prod_{r\in T}r$, because $p^b\equiv1\pmod r$ and
$v_r(p^{br}-1)=e_r+1$. The order modulo $M'$ acquires only further prime factors $r\in T$.
So every prime dividing it divides $b\prod_{r\in T}r$, and the exponents
$1+kb\prod_r r$ are $\equiv1$ modulo each such prime.

The construction at $M_0$ still excludes all the forbidden
powers since $M\mid M_0$. For each of $k=1,2$, the series
at $p\bmod M_0$ is a finite sum of those over the lifts up
to terms holomorphic on $\Re s>1/2$ from the additional
deletions, by $4\cdot7/64<1/2$. The maximum of their
abscissae is the original abscissa, and all are equal by
the generator argument. Hence the first two abscissae and
$\Delta$ are unchanged. This proves the last uniformity claim.
\end{proof}

\subsection{What the residues determine}\label{sec:mass}

\sectionopening{In this subsection, we derive two further restrictions in the
failure case of Theorem~\ref{thm:manybad} from the residues at the real poles
of Section~\ref{sec:fourzeros} and Subsection~\ref{sec:progressions}: an
inequality between consecutive residues (Proposition~\ref{prop:linearres})
and an integrality alternative for twisted orders of zeros
(Theorem~\ref{thm:profile}), which rests on
Lemma~\ref{lem:integralsupport}.}

Continue with the same three group hypotheses
and \eqref{eq:boundedagree}. Put $Q=q_w^n$,
$d_j=P_j(X)-P_j(Y)$ and restrict to $X>5$. Use the series
$F_j$ of Theorem~\ref{thm:fourzeros} or its restriction to the
progression $Q\equiv p\bmod M$ in the proof of
Theorem~\ref{thm:manybad}. Keep the same deletions for all
four series. Write $\gamma_j$ for the respective abscissae
and $r_j>0$ for the residues there.

\begin{proposition}\label{prop:linearres}
Let $k=2$ or $3$. If
$\gamma_{k+1}-\gamma_k=\gamma_k-\gamma_{k-1}=\Delta$, then
$r_k^2\le r_{k-1}r_{k+1}$. In case of equality, putting
$c=r_k/r_{k-1}$, one has for some $\delta>0$
\begin{equation}\label{eq:powerconcentration}
  \sum d_{k-1}\left(X Q^{-\Delta}-c\right)^2
                (\log q_w)Q^{-\gamma_{k-1}+\delta}<\infty
\end{equation}
over the indicated terms. In the progression case for $k=2$,
equality thus forces $\gg x^{\gamma_1-\Delta}/\log x$
of the degree-one places in the intervals of the preceding
proof to satisfy
\[
         \big||a_w|^2 q_w^{-\Delta}-c\big|\le q_w^{-\delta/4}.
\]
\end{proposition}
\begin{proof}
For arbitrary real $c$, expand the square using the leading
monomials of the polynomials. This gives
\begin{align*}
 d_{k-1}(X Q^{-\Delta}-c)^2
   &=d_{k+1}Q^{-2\Delta}-2c d_kQ^{-\Delta}+c^2 d_{k-1}\\
   &\qquad +O_c(X^kQ^{-2\Delta}+X^{k-1}Q^{-\Delta}).
\end{align*}
The error against $(\log q_w)Q^{-s}$ is absolutely summable
for $\Re s>\gamma_{k-1}-\Delta$, by $d_j\asymp X^j$.
The nonnegative series on the left with the same weights
converges for $\Re s>\gamma_{k-1}$, and continues across
$\gamma_{k-1}$ with at most a simple pole, of residue
$r_{k+1}-2cr_k+c^2r_{k-1}$. This quantity is nonnegative for
every $c$, proving the inequality. In case of equality the
choice in the statement cancels the pole. The nonnegative
series argument in Theorem~\ref{thm:fourzeros} moves its
abscissa strictly to the left and proves
\eqref{eq:powerconcentration}.

In the last assertion restrict to $n=1$. The terms violating
the claimed estimate contribute $O(x^{\gamma_1-\delta/2})$
to the first weighted sum over $(x,Cx]$, by
\eqref{eq:powerconcentration}. The full sum is
$\asymp x^{\gamma_1}$ by localization, while each surviving
place contributes $O(x^\Delta\log x)$. Division proves the
assertion.
\end{proof}

The second restriction uses integrality, through the following
Fourier statement. Characters of the
groups $(\Z/M\Z)^\times$ for variable $M$ are identified on
passing to common multiples of their moduli. Thus we work
with the countable group $\mathcal X$ of Dirichlet characters
under multiplication, ignoring the choice of modulus.

\begin{lemma}\label{lem:integralsupport}
Let $\mathcal X$ be a countable abelian group (for instance the group
$\mathcal X$ above, or a subgroup of it), and let
$(z_\chi)_{\chi\in\mathcal X}$ be functions on a finite measure space with
\[
 |z_\chi|=1,\qquad z_1=1,\qquad z_{\chi\eta}=z_\chi z_\eta
 \quad\text{almost everywhere},\qquad c(\chi)=\int z_\chi\in\Z .
\]
Then either $\#\{\chi:c(\chi)\ne0\}<\infty$, or there are an infinite
subgroup $H\subset\mathcal X$ and an integer $a\ge1$ with $c(\chi)=a$ for
all but finitely many $\chi\in H$.
\end{lemma}
\begin{proof}
\proofstep{A weak limit}
If the support is infinite choose distinct $\chi_i$ with
the same nonzero integral, possible by boundedness and
integrality. Pass to a subsequence on which $z_{\chi_i}$
converges weakly in $L^2$ to $f$. For completeness, in the
closed span of the sequence take a countable orthonormal
basis by Gram--Schmidt. Diagonal selection gives convergence
of each coordinate, and the limiting coordinates have square
sum at most the common norm squared by finite truncation.
Approximation by finite linear combinations proves weak
convergence, since the sequence is bounded and all vectors
orthogonal to the span pair to zero. We have $|f|\le1$ almost
everywhere by testing on the phase of $f$ times the indicator
of $\{|f|>1\}$. The integral of $f$ is nonzero.

\proofstep{Integral moments}
For any nonnegative integers $r,s$, each
$\int z_\chi f^r\bar f^s$ is integral. Indeed replace the
factors $f,\bar f$ by independent sequence terms or their
conjugates, and pass to successive weak limits with all
other factors fixed. Each test is bounded and the integers
are closed.

In particular the nonincreasing sequence
$\int |f|^{2r}$ consists of positive integers. Two equal
successive terms with $r\ge1$ force $|f|^2=\mathbf1_E$
for a set $E$ of positive integral measure. On $E$ the
sequence converges strongly in $L^2$ since its norms equal
the norm of its weak limit there. Now
\[
          \int_E z_{\chi_i}\bar z_{\chi_j}\longrightarrow |E|
                                    \quad(i,j\to\infty),
\]
where $|E|$ denotes the measure. These integrals are integers
by the preceding argument with $r=s=1$. For all large $i,j$
they equal $|E|$, giving equality of the two functions on $E$
almost everywhere. All the ratios of sufficiently late
characters generate an infinite subgroup on which $z_\chi=1$
on $E$.

\proofstep{Iteration}
Restrict to this subgroup and the complement of $E$. The
integrals are again integers, each decreased by $|E|$.
If infinitely many are nonzero, repeat. The total mass is a
nonnegative integer decreasing by at least one each time.
We end on an infinite subgroup with only finitely many nonzero
integrals on the remaining set. The total mass previously
removed gives $a$.
\end{proof}

For the application fix $M,G,g,d$ and the generator classes
of the proof of Theorem~\ref{thm:manybad}. Write
\[
 b(u)=|G|\mathbf1_{\{g^a:(a,d)=1\}}(u)
      =\sum_{\tau\in\widehat G} e_\tau\tau(u)
                         \quad (u\in G)
\]
with the integer coefficients of that proof. Let
$A_2=\Sym^4\bpi\otimes\omega^{-2}$ and
$U_2=\Sym^4\rho\otimes(\det\rho)^{-2}$ as above.
For $\chi\in\mathcal X$ use the Hecke character $\psi_\chi$
introduced in Section~\ref{sec:oneprime} and any match
$\widetilde\chi$. Define
\begin{equation}\label{eq:massres}
 c(\chi)=\sum_{\tau\in\widehat G}e_\tau
   \left(\ord_{\sigma_2}D\big((\Tr U_2)\widetilde{\tau\chi}\big)
         -\ord_{\sigma_2}L(s,A_2\otimes\psi_{\tau\chi})\right).
\end{equation}
Here the true $L$-function uses all finite places.

\begin{theorem}\label{thm:profile}
Under the hypotheses of Theorem~\ref{thm:manybad}, for each
chosen $M,g$ at least one of the following holds.
\begin{enumerate}
\item There is a reduced class modulo some multiple $M_0$ of
$M$, lying above $g$, such that \emph{every} reduced class
refining it has both counts of that theorem with a common
$\epsilon>0$. The interval constant and the starting threshold
can depend on the refinement.
\item The integer \eqref{eq:massres} is a fixed positive
integer for all but finitely many characters of an infinite
subgroup of $\mathcal X$.
\end{enumerate}
In the second case at least one of the factors in
\eqref{eq:massres} has a zero at the same real point
$\sigma_2$ for each of these characters. The factor can
depend on the character. (When some $e_\tau<0$ the zero in alternative (2)
may belong to the true $L$-function of the twisted fourth symmetric power
rather than to $D$; excluding alternative (2) would then require a
real-zero-free statement at $\sigma_2$ for twists of $\Sym^4\bpi$, which is of
GRH type and not available.)
\end{theorem}

\begin{proof}
\proofstep{The residue formula}
For each $\chi$ the series
\begin{equation}\label{eq:massseries}
          \sum_{X>5} b(Q)\chi(Q)d_2(\log q_w)Q^{-s}
\end{equation}
uses primes away from the moduli and the earlier deletions.
It is meromorphic on $\Re s>1/2$ and its residue at
$\sigma_2$ is $c(\chi)$. To see this, expand $b$ and apply
the twisted logarithmic derivative calculation in
Theorem~\ref{thm:manybad}. The analogous series with $d_1$
is absolutely convergent at and near $\sigma_2$, since
$\sigma_1<\sigma_2$ in every generator class. Subtraction
leaves the difference of traces of $A_2$ and $U_2$ twisted
by $\tau\chi$, by the Laurent polynomial identity in
Theorem~\ref{thm:fourzeros}.

The bounded omitted part is
holomorphic on this half-plane as before. The finitely
many further deleted fibers are harmless since the exponents
of the first two self-pairs there are at most $4\cdot7/64<1/2$
at the good places in these sums, while all local standard
factors of $A_2\otimes\psi_{\tau\chi}$ are regular and
nonzero there by \eqref{eq:strict}. Auxiliary finite factors
and the auxiliary exponential at infinity are also regular
and nonzero. This proves the residue formula including its
independence of the choice of matches. None of the factors
in \eqref{eq:massres} has a pole at $\sigma_2$, since $A_2$
is cuspidal of degree five and auxiliary poles are confined
to the boundary of the strip.

\proofstep{Residue masses}
For each modulus $R$ divisible by $M$ and reduced class $u$
modulo $R$, assign the residue at $\sigma_2$ of
\eqref{eq:massseries} with the character replaced by
$\mathbf1_{\{Q\equiv u\bmod R\}}$. These residues exist by
finite Fourier inversion, are nonnegative by multiplication
by $s-\sigma_2$ and passage to the real limit from the right,
and add under refinement. Here convergence on the right
follows by domination by the sum over the generator classes.
Primes removed by a larger modulus contribute no residues,
by the same exponent bound. The total mass is $c(1)>0$ and
the class $g$ has positive mass.

\proofstep{The second alternative}
Realize these masses on an interval of length $c(1)$.
Partition it successively into half-open intervals of the
assigned lengths for the unit classes modulo $M n!$, subdividing
the previous intervals using additivity. Values of $\chi$ on
the classes at a sufficiently high level give a well-defined
step function $z_\chi$ up to null sets. Its integral is
$c(\chi)$, by the residue formula. The multiplication laws hold,
so Lemma~\ref{lem:integralsupport} applies. Infinite Fourier
support gives the second alternative.

\proofstep{The first alternative}
In the remaining case choose $M_0$ divisible by $M$ and by
moduli for all characters in the support. By Fourier inversion
the mass of any reduced class $u$ modulo $R$ divisible by $M_0$
is
\[
       \frac1{|(\Z/R\Z)^\times|}
              \sum_{\chi\ \text{in the support}}
                        c(\chi)\overline{\chi(u)} .
\]
Choose a positive-mass class above $g$ modulo $M_0$.
Every refinement then has positive mass. In each such class
the second abscissa remains $\sigma_2$, and there are infinitely
many exceptional degree-one places there since the higher
powers are holomorphic for $\Re s>1/2$ by the choice of $M$.
Take any sufficiently large such target prime in the class.
The proof of Theorem~\ref{thm:manybad} applies directly with
$R$ as enlarged modulus, since no generator of the target
class is an $\ell$th power for $\ell\le J$ by reduction to
$M$. Thus its first abscissa $\sigma'_1$ satisfies
$1/2<\sigma'_1\le\sigma_1$. The difference
$\Delta'=\sigma_2-\sigma'_1$ satisfies
\[
       0<\sigma_2-\sigma_1\le\Delta'
                   \le(\beta_4-1/2)/3<1/6 .
\]
The local counts now give a common exponent, for instance any
positive $\epsilon$ smaller than both $(1-\beta_4)/6$ and
$(\sigma_2-\sigma_1)/2$. This proves the first alternative.
\end{proof}

Even without choosing a progression, the same argument applies
to the leading abscissae $\beta_1,\beta_2$. Use $b=1$ and
$U_j,A_j$ at $\beta_j$ for $j=1,2$. The nonnegative
residue masses are then the residues of the full series
restricted to unit classes. For $j=2$ subtract the first
series, which is regular at $\beta_2$, as above. For $j=1$
the constant term shared by the two squared traces cancels.
In either case, if the corresponding integrals have infinite
support then
$D((\Tr U_j)\widetilde\chi)$ vanishes at $\beta_j$ for
every character outside a finite set in an infinite subgroup,
because the true standard function is holomorphic there.
This conclusion concerns zeros of a family of twists.
A zero-free statement for that family has not been proved here.

\section{Simultaneous selection of primes}\label{sec:batches}

\sectionopening{In this section, we give a version of the projection test of
Subsection~\ref{c02:projection} that uses only finitely many chosen primes at
a time, after removal of an exceptional set. We prove a localized character
estimate (Lemma~\ref{lem:selectoperator}, Subsection~\ref{c03:localized}),
select finite sets of primes simultaneously (Theorem~\ref{thm:select},
Subsection~\ref{c03:select}), propagate between positions
(Proposition~\ref{prop:propagate}, Subsection~\ref{c03:propagation}), remove
norm phases from a finite family (Proposition~\ref{prop:returns},
Subsection~\ref{sec:central}), find common positions
(Lemma~\ref{lem:align}, Subsection~\ref{c03:align}), and reduce the
exclusion of \eqref{eq:opposite} to estimates for a common vector
(Subsections~\ref{sec:common}--\ref{c03:residuals}).}

The selection statements below use only the three
numbered hypotheses of Section~\ref{sec:auxgroup}, Lemma~\ref{lem:fourth} and
\eqref{eq:fourthunit}, without any initial match with $\bpi$. The temperedness
conclusions additionally assume the transition property, which is not proved
here and holds trivially under \eqref{eq:opposite}, together with the
hypotheses of Theorem~\ref{thm:findtrace} and the exclusion of
\eqref{eq:opposite}, which is itself open. The geometric construction of the projections is
a separate problem.

\subsection{A localized character estimate}\label{c03:localized}

\sectionopening{In this subsection, we deduce from the cancellation
assumption \eqref{eq:cancelall}, Proposition~\ref{prop:orthchar} and
Lemma~\ref{lem:fourth} an estimate for conjugation-averaged operators on the
boxes of a fine grid (Lemma~\ref{lem:selectoperator}). It is used in the
proof of Theorem~\ref{thm:select}.}

Let $\mathcal G\to H$ be a continuous homomorphism with dense image
in a compact metrizable group, writing $z_w$ for the image of $g_w$.
Let
\[
    (\vartheta,\kappa):H\longrightarrow \mathbb T^r\times C
\]
be a continuous surjective homomorphism, where
$\mathbb T=\R/\Z$ and $C$ is a finite abelian group. Either factor may
be trivial. Require that no nonconstant torus character pulled back
along $\vartheta$ equals $e^{i\gamma\ell}$ on $\mathcal G$ for any
real $\gamma$. Haar measures on compact groups are probability
measures. We use their existence, uniqueness and the $L^2$ decomposition
into spaces of matrix entries as in
\cite[\S19.3 and Theorem~19.7]{Teleman}. In particular the pushforward
to the indicated quotient is product Haar measure, by invariance and
surjectivity. An irreducible of $H$ remains irreducible on $\mathcal G$
by density.

Throughout the selection argument suppose that for every irreducible
of $H$ of dimension at most two
\begin{equation}\label{eq:cancelall}
 [\,t_\rho\bar a\,]_{u,h}\longrightarrow0\qquad(h>0).
\end{equation}
Twisting by any continuous character of $H$ preserves this assumption.
Let $\mu_w=\log q_w/q_w$. Use the good degree-one places
$u<\log q_w\le u+1$ and put
$x_w=(\log q_w,\vartheta(z_w))$.
Divide $(u,u+1]\times\mathbb T^r$ into equal boxes $I$ of side
$\eta=1/M$ on the coordinate grid, starting at $u$ in the first
coordinate and zero in the others. Use half-open sides and write
$v=\eta^{r+1}$, $x_I$ for the center and $\theta_I$ for its angular
coordinate. Use the maximum distance on the product.

\begin{lemma}\label{lem:selectoperator}
Fix a continuous function $U$ from $H$ to the unit ball of a
finite-dimensional complex Hilbert space. For each box put
$Q=\sum_{x_w\in I}\mu_w|a_w|^2$ and for $c\in C$ define
\[
 (T_c U)(y)=
  \sum_{\substack{x_w\in I\\\kappa(z_w)=c}}\mu_w\bar a_w
       \int_H U(k z_w k^{-1}y)\,dk .
\]
For every sufficiently small fixed $\eta$ and
then every sufficiently large $u$, in every box with $Q\ge0.9v$ there are $y_c\in H$
with
\[
   \kappa(y_c)=-c,\quad
   \|\vartheta(y_c)+\theta_I\|_\infty\le\sqrt\eta,\qquad
   \sum_{c\in C}\|(T_c U)(y_c)\|\le 0.35\sqrt{vQ}.
\]
\end{lemma}

\begin{proof}
\proofstep{Estimates on a box}
For any fixed irreducible $\rho$ of $H$,
\begin{equation}\label{eq:tileorth}
 \sum_{x_w\in I}\mu_w|t_\rho(z_w)|^2=v+o(1),\qquad
 \sum_{\substack{x_w\in I\\\kappa(z_w)=c}}\mu_w\bar a_w t_\rho(z_w)
       =o(1)\quad(\dim\rho\le2).
\end{equation}
Indeed for a torus exponential the first assertion with that extra
factor follows from Proposition~\ref{prop:orthchar}. An isomorphism
of the torus twist with a norm twist would identify their
$(\dim\rho)$-th powers by taking determinants, which is impossible
for a nonzero torus frequency. In the second assertion insert a
torus exponential and any character of $C$ and use
\eqref{eq:cancelall}. Finite Fourier inversion on $C$ gives the
restriction to a single class. On a cyclic factor of
order $l$ the needed projector is
$l^{-1}\sum_{j=0}^{l-1}\exp(2\pi i j(c'-c)/l)$, and one multiplies
over cyclic factors.

The estimates extend to continuous angular weights by uniform
trigonometric approximation. One can convolve in each coordinate
with $N^{-1}|\sum_{j=0}^{N-1}e^{2\pi ijt}|^2$. This has integral
one and tends uniformly to zero off any neighborhood of zero,
so uniform continuity gives the approximation. The total masses
in the first estimate are bounded by Proposition~\ref{prop:orthchar},
and absolute masses in the second by Cauchy--Schwarz and
Lemma~\ref{lem:fourth}.

Continuous upper and lower approximations
to the box indicator differing only in a thin boundary layer now
give the first formula. For the second, Cauchy--Schwarz bounds
the error on that layer by the square root of its $|t_\rho|^2$
mass times the square root of the total $|a|^2$ mass. Let the
layer width tend to zero. In particular
$\sum_{x_w\in I}\mu_w=v+o(1)$ (trivial $\rho$).

\proofstep{The convolution estimate}
Set $Q_c=\sum_{x_w\in I,\,\kappa(z_w)=c}\mu_w|a_w|^2$ and
$D_c=Q_c+0.01v/|C|$. For any fixed Hilbert-valued $G\in L^2(H)$,
\begin{equation}\label{eq:convol}
 \limsup_{u\to\infty}\sum_{c\in C}\frac{\|T_cG\|_2^2}{D_c}
                         \le \frac{v}{9}\|G\|_2^2 .
\end{equation}
On the matrix entries of $\rho$ the operators are scalar, since
conjugation averaging of $\rho(z_w)$ gives
$t_\rho(z_w)/\dim\rho$ times the identity. For dimension at most
two the normalized multipliers tend to zero by
\eqref{eq:tileorth}, as $D_c$ is bounded below for this fixed grid.
In dimension at least three Cauchy--Schwarz bounds the sum of
the squared absolute multipliers divided by $D_c$ by
\[
  \frac{1}{(\dim\rho)^2}
               \sum_{x_w\in I}\mu_w|t_\rho(z_w)|^2.
\]
This proves \eqref{eq:convol} for finite sums of matrix entries.
For the remainder, each translation is an isometry on $L^2$.
The triangle inequality and Cauchy--Schwarz give
$\sum_c\|T_cG\|_2^2/D_c\le(v+o(1))\|G\|_2^2$, so the orthogonal
decomposition applies by approximation. These bounds are uniform
over the finitely many boxes of a fixed grid.

\proofstep{Choice of the $y_c$}
For $V=\{\|\theta\|_\infty\le\sqrt\eta\}$ and
$V^+=\{\|\theta\|_\infty\le\sqrt\eta+\eta\}$, take
$G=U\mathbf1_{(\vartheta,\kappa)^{-1}(V^+\times\{0\})}$.
On $\{y:\kappa(y)=-c,\ \vartheta(y)\in-\theta_I+V\}$ the pointwise
formula for $T_cG$ gives $T_cU$, since the quotient is abelian.
This set has measure $|V|/|C|$, and $\|G\|_2^2\le |V^+|/|C|$.
Choose a minimum of $\|T_cU\|$ there. By \eqref{eq:convol} and
Cauchy--Schwarz the square of the sum of these minima is at most
\[
             (Q+0.01 v)\left(\frac{v|V^+|}{9|V|}+o(1)\right).
\]
When $Q\ge0.9v$ this gives the claimed constant, since
$|V^+|/|V|\to1$ as $\eta\to0$.
\end{proof}

\subsection{Small deletions and simultaneous selection}\label{c03:select}

\sectionopening{In this subsection, we choose, for all positions outside an
exceptional set controlled by the weight $b(B)$ of a deletion, $L$ primes in
one box whose averaged operator values satisfy a fixed margin
(Theorem~\ref{thm:select}). The proof uses Lemma~\ref{lem:selectoperator}
and a random choice; the theorem is used in Subsection~\ref{c03:propagation}.}

Use $\Omega=[0,1]\times\mathbb T^r$ with product probability measure.
A deletion consists of measurable sets $B_w\subset\R\times\mathbb T^r$,
one per prime of the interval. At position $\sigma$ one must avoid
$w$ if $\sigma\in B_w$. Write
\[
       b(B)=\sum_w\mu_w |B_w|,
\]
where the measure on the whole line in the first variable is Lebesgue
measure. One may restrict $B_w$ to $\Omega+x_w$ when requiring
$\sigma-x_w\in\Omega$.

\begin{theorem}\label{thm:select}
Under \eqref{eq:cancelall}, for every sufficiently large fixed
$K$ there are an integer $L$ depending only on $K$ and
$\delta>0$ depending only on $K$ and $|C|$ with the following
property. Fix $U$ as in Lemma~\ref{lem:selectoperator}.
For every sufficiently fine fixed grid, every sufficiently late
interval and every deletion $B$, all $\xi\in\Omega$ outside a
measurable exceptional set of measure at most
\[
                    2\eta+1000K^2 b(B)
\]
admit a box $I$, a class $c$ and $y=y_c$ as in the lemma.
Set $\sigma=x_I+\xi$. After any further deletion of primes of total
weight at most $\delta v$, one can choose $L$ places $w_j$ over
distinct rational primes and $k_j\in H$ with
\begin{gather*}
 x_{w_j}\in I,\quad \kappa(z_{w_j})=c,\quad |a_{w_j}|\le K,\quad
 \sigma\notin B_{w_j},\quad
 \sigma-x_{w_j}\in\Omega,\quad
 d(\sigma-x_{w_j},\xi)\le\eta,\\
 Y_j=U(k_j z_{w_j}k_j^{-1}y),\qquad
 \left\|\frac1L\sum_j\bar a_{w_j}Y_j\right\|+\frac1{100}
                   \le \frac1{2L}\sum_j |a_{w_j}|^2.
\end{gather*}
\end{theorem}

\begin{proof}
\proofstep{A good box}
Take $K\ge100$ so large that in all sufficiently late unit intervals
\[
   \sum_w\mu_w|a_w|^2\ge0.99,\qquad
   \sum_{|a_w|>K}\mu_w|a_w|^2\le 0.0025
\]
by Lemma~\ref{lem:fourth} and \eqref{eq:fourthunit}.
In a box put $A=\sum_{x_w\in I,\,|a_w|\le K}\mu_w|a_w|^2$,
$R=Q-A$, and
\[
 B_I(\xi)=\sum_{x_w\in I}\mu_w\mathbf1_{B_w}(x_I+\xi).
\]
Since $\int_\Omega\sum_I B_I(\xi)\,d\xi\le b(B)$, we may discard
the set where $\sum_I B_I(\xi)>1/(1000K^2)$ and the end strips
of width $\eta$ in the first coordinate; this accounts for the stated
exceptional measure.
For each remaining $\xi$ some box satisfies
\[
        A-3R-70K^2 B_I(\xi)\ge0.9v.
\]
Indeed summing the left sides gives at least
$0.99-4(0.0025)-0.07=0.91$ and the boxes have total volume one.

\proofstep{A good class}
Choose the $y_c$ in Lemma~\ref{lem:selectoperator}. In each class
retain only $|a_w|\le K$, $\sigma\notin B_w$. Writing $\sum'$ for the
sum over the retained $w$ with $x_w\in I$, $\kappa(z_w)=c$, put
\[
 P_c=\sum{}'\mu_w,\qquad
 J_c=\frac12\sum{}'\mu_w|a_w|^2
   -\Bigl\|\sum{}'\mu_w\bar a_w\int_H U(kz_wk^{-1}y_c)\,dk\Bigr\|.
\]
Then
\[
 \sum_c J_c\ge
 \tfrac12 A-0.35\sqrt{vQ}-R/K-(K^2/2+K)B_I(\xi)
                                  >0.05 A .
\]
In fact $Q\le4A/3$, $v\le A/0.9$, $R\le A/3$ and
$B_I(\xi)\le A/(70K^2)$, giving the strict inequality.
The total mass of this box is at most $1.1v$ by
\eqref{eq:tileorth}. Thus one class satisfies
$J_c-0.025P_c\ge 0.01v/|C|$. Take $\delta=1/(1000K^2|C|)$.
Even after the extra deletion, with the corresponding $J,P$ in
that class, $J-0.025P\ge0.008v/|C|$ since the loss is at most
$(K^2/2+K)\delta v$. In particular $P\ge 0.016v/(K^2|C|)$.

\proofstep{Random choice}
Choose independently $L$ times, taking a retained prime with probability
$\mu_w/P$ and $k$ from Haar measure. Then
$\mathbb E(|a_w|^2/2)-\|\mathbb E(\bar a_w U(k z_w k^{-1}y))\|\ge0.025$.
The expected squared
errors of their empirical means are at most $K^4/(4L)$ and $K^2/L$,
respectively. This follows by expanding the squares, since centered
independent terms have zero expected inner product. Take $L$ large
enough that $(K^4/4+K^2)/(0.005^2 L)<1/2$. With probability exceeding
one half both errors are at most $0.005$.

A rational prime under a
draw has probability at most $[F:\Q](u+1)e^{-u}/P$. Summing over the
$\binom L2$ pairs of draws, collisions have probability at most
$\binom L2[F:\Q](u+1)e^{-u}/P\to0$. This proves
the asserted existence. The condition on $\sigma-x_w$ follows from
the end strips and the diameter of the box.
\end{proof}

Two details of the proof are useful. The test
\begin{equation}\label{eq:goodposition}
 \xi_1\in[\eta,1-\eta],\qquad \sum_I B_I(\xi)\le1/(1000K^2)
\end{equation}
does not depend on the map $U$, even though the thresholds for
$\eta,u$ in the convolution estimate may do so. Also, in the
probability space of the last paragraph, any prescribed event of
probability at least a fixed $\alpha>0$ can be imposed if $L$ is
chosen large enough in terms of $K,\alpha$. Make the error probability
less than $\alpha/2$ and the collision probability less than
$\alpha/2$.

\subsection{Propagation between positions}\label{c03:propagation}

\sectionopening{In this subsection, we formulate the geometric hypothesis
needed for approximate projections as the transition property, and prove that
it contradicts \eqref{eq:cancelall}, so that together with the hypotheses of
Theorem~\ref{thm:findtrace} it gives temperedness
(Proposition~\ref{prop:propagate}). The proof iterates
Theorem~\ref{thm:select}. We also show that the transition property alone
does not distinguish the two signs (Lemma~\ref{c03b:lem-signblind}).}

Let $u_n\to\infty$. Suppose there are sets of states
indexed by $(n,\xi)$, $\xi\in\Omega$, nonempty for every index,
and a number $e(s)\in[0,1]$ attached to each state $s$. Associate
to $s$ a continuous map $U_s$ into a Hilbert unit ball as above.
For $m>n$ let $B_{n,m}$ be a deletion for the interval at $u_m$
such that
\begin{equation}\label{eq:smalltrans}
              \lim_{n\to\infty}\limsup_{m\to\infty} b(B_{n,m})=0 .
\end{equation}
This deletion is fixed independently of $\xi$ and the particular
state at $(n,\xi)$. Suppose the following property holds for some
sufficiently large $K$ and the $L$ of Theorem~\ref{thm:select}.

For each state $s$ at $(n,\xi)$ and every sufficiently fine fixed
grid, take $m$ sufficiently large. In the interval at $u_m$
use any $I,c,y,\sigma=x_I+\xi$ with the class and distance
constraints of Lemma~\ref{lem:selectoperator}. One may discard
additional primes of weight at most $\delta v$. For each list as
in Theorem~\ref{thm:select} with $B=B_{n,m}$ and $U=U_s$
it must be possible to find a single linear contraction $\Phi$
to $\C$ and states $s_j$ at $(m,\sigma-x_{w_j})$ such that
\begin{equation}\label{eq:transition}
    e(s_j)\ \ge\ e(s)+|\Phi(Y_j)-a_{w_j}/2|^2
                              -\frac{1}{2(100K)^2}.
\end{equation}
The contraction may depend on the list. In particular this assumption
only concerns lists satisfying the displayed margin from the
theorem. If a contraction is constructed for general bounded lists in
these boxes it suffices to have it on a fixed positive fraction under
the probability laws of the random choice in the proof with $L$ enlarged
as above. In this variant the fraction must hold also for the deletions
augmented by the excluded successor positions below.

Call the property of the preceding paragraph, with the order in which its
constants are chosen, the \emph{transition property}.

\begin{proposition}\label{prop:propagate}
Under the three numbered group hypotheses and this transition
property some irreducible of $H$ of dimension at most two violates
\eqref{eq:cancelall}. The proposition does not say which one. Suppose
moreover that the hypotheses of Theorem~\ref{thm:findtrace} hold, namely
\eqref{eq:mixed} for every two-dimensional $\rho$ and the matching condition
for one-dimensional characters, and that the exclusion of
\eqref{eq:opposite} in Theorem~\ref{thm:findtrace}(1) holds for
\emph{every} irreducible of $H$ of dimension at most two violating
\eqref{eq:cancelall}. Then $\bpi$ is tempered at all places.
(The transition property is an unproved hypothesis; by
Lemma~\ref{c03b:lem-signblind} it does not distinguish the two signs.)
\end{proposition}
\begin{proof}
\proofstep{The sets $E_n^h$}
Suppose \eqref{eq:cancelall} holds. Put $\lambda=1/(2(100K)^2)$.
For each $h\ge0$ construct measurable $E_n^h\subset\Omega$ with
$|\Omega\setminus E_n^h|\to0$ as $n\to\infty$ such that
every state over $E_n^h$ admits a sequence of $h$ successive
transitions increasing $e$ by at least $\lambda$ at each step.
Start with $E_n^0=\Omega$. For the induction step augment each
deletion at $w$ in $B_{n,m}$ by
$x_w+(\Omega\setminus E_m^h)$. Its additional weight, summed over the
interval, is at most $2|\Omega\setminus E_m^h|$ for large $m$.
Let $E_n^{h+1}$ consist of $\xi$ passing
\eqref{eq:goodposition} with this augmented deletion for arbitrarily
large $M$ and, for each of these $M$, arbitrarily large $m$.
These sets are measurable. For sets $A_m$ in a probability space,
$|\liminf_m A_m|\le\liminf_m|A_m|$, by integration of indicators.
Applying this twice to the failures in \eqref{eq:goodposition} gives
\[
 |\Omega\setminus E_n^{h+1}|\le
                   1000K^2\limsup_{m\to\infty} b(B_{n,m}).
\]
This tends to zero. In particular the choice of $U_s$ and all its
thresholds can be made after the position test.

\proofstep{The induction step}
For any state over $E_n^{h+1}$ choose $M,m$ successively
large enough to apply both statements. By the selection theorem
there is a list avoiding the augmented deletion and the extra
discard. All successor positions lie in $E_m^h$. For its common
contraction one has
\[
 \frac1{100}\le
    \frac1L\sum_j\Re\bigl(\bar a_{w_j}
                     (a_{w_j}/2-\Phi(Y_j))\bigr)
 \le K\max_j|a_{w_j}/2-\Phi(Y_j)|.
\]
Choose a maximizing $j$. Then \eqref{eq:transition} gives the
first increase, and the induction hypothesis supplies the remaining
$h$ steps. For $h>1/\lambda$ and sufficiently large $n$, nonemptiness
over $E_n^h$ contradicts $0\le e\le1$. This proves the proposition
by Theorem~\ref{thm:findtrace}.
\end{proof}

The same selection and propagation statements apply to real values
$b_w$ if $a_w=\omega_w b_w$ with $|\omega_w|=1$ and, within each
class and box, the oscillation of $\omega_w$ tends to zero as the
mesh tends to zero, uniformly for late intervals. Use a real Hilbert
space, complexified to apply the operator estimate. The second
moments are unchanged. Replacing $\bar a_w$ by $b_w$ changes the
retained norms, up to multiplication by one scalar of modulus one
per class, by at most the oscillation times
$\sum_{x_w\in I}\mu_w |a_w|\le(1.1vQ)^{1/2}$. For all sufficiently
fine grids this is at most $0.005 A$, which the strict numerical
bounds in the proof allow. The ensuing contraction and propagation
can then be taken over the reals.

The transition inequality would follow, for example, from the
following common Hilbert space construction. Suppose $e(s)$ is a
squared norm, $J$ is an isometry from the space of the $Y_j$ and
$\|D\|\le1$. Suppose there are vectors $Z_j$ satisfying
\[
 \langle Z_j,D\rangle=a_{w_j}/2,\qquad
 \|Z_j-JY_j\|^2\le e(s_j)-e(s)+\frac1{2(100K)^2}.
\]
Then $\Phi(Y)=\langle JY,D\rangle$ works by Cauchy--Schwarz.
The second estimate holds with zero error if $JY_j$ is the orthogonal
projection of $Z_j$ and the two squared norms are $e(s),e(s_j)$.
Constructing these data for the selected lists remains open.

All the selections tolerate removal of any fixed finite set of primes.
More generally a set of $O(e^{\beta u})$ places in the interval
with $\beta<1$ has weight $O((u+1)e^{-(1-\beta)u})$ and can be
deleted. For $\beta>1/2$ a discrepancy of size one at
$\asymp e^{\beta u}$ distinct rational primes would already have
total absolute weight $\asymp e^{(\beta-1/2)u}$ at the center.
Thus the selection statement by itself supplies no estimate of
that weight.

\begin{lemma}\label{c03b:lem-signblind}
Do not assume \eqref{eq:cancelall}. If \eqref{eq:opposite} holds for a
two-dimensional $\rho$ on $H$, then the transition property holds with one
state $s$ of value $e(s)=0$ at every index $(n,\xi)$ and
$U_s(h)=\rho(h)/\sqrt2$ in Hilbert--Schmidt norm; moreover
\eqref{eq:transition} holds for every list, without the margin
requirement of Theorem~\ref{thm:select}.
\end{lemma}
\begin{proof}
Delete
$x_w+\Omega$ at $w$ only if
$|a_w+q_w^{-i\gamma}t_\rho(z_w)|>1/(200K)$. The weight of this deletion
tends to zero by \eqref{eq:opposite}. Writing $t_I$ for the first coordinate
of $x_I$, take
\[
 \Phi(Y)=-e^{-i\gamma t_I}\Tr(Y\rho(y)^*)/\sqrt2 .
\]
This is a contraction by Cauchy--Schwarz. At the chosen primes its value
is $-e^{-i\gamma t_I}t_\rho(z_w)/2$, within $1/(200K)$ of $a_w/2$
for every sufficiently fine grid since $|t_\rho|\le2$. Thus
\eqref{eq:transition} holds, even without the margin requirement.
\end{proof}

Reversing the sign in Lemma~\ref{c03b:lem-signblind} works under a positive
phase match.

\subsection{Removing norm phases from a finite family}
\label{sec:central}

\sectionopening{In this subsection, we twist a fixed finite family of
irreducibles so that no norm phase \eqref{eq:normfree} remains, construct a
central one-parameter subgroup of the closure of their joint image
(Lemma~\ref{lem:central}), and prove that the primes near the identity of the
fiber group have positive density (Proposition~\ref{prop:returns}). These
primes are used in Subsection~\ref{c03:align}.}

These primes serve a separate sign test. We
need simultaneous control near the identity in an arbitrary
\emph{fixed} list of representations. The character hypothesis is
still exactly the three numbered assumptions of
Section~\ref{sec:auxgroup}.

Consider irreducibles $\rho_j:\mathcal G\to U(d_j)$,
$1\le j\le l$, and continuous angular and class coordinates
$\vartheta:\mathcal G\to\mathbb T^r$, $\kappa:\mathcal G\to C$
as before, with dense joint image in this product of abelian
groups and no nonzero torus frequency equal to a norm character.
Let $\Delta_j=\det\rho_j$. We may choose real $\tau_j$ so that
for $\rho'_j=e^{-i\tau_j\ell}\rho_j$, $\Delta'_j=\det\rho'_j$,
no product
\begin{equation}\label{eq:normfree}
  \prod_j(\Delta'_j)^{m_j}\,
        e^{2\pi i b\cdot\vartheta}\,\chi(\kappa),
       \qquad m\in\Z^l,\quad b\in\Z^r,\quad\chi\in\widehat C ,
\end{equation}
equals $e^{i\gamma\ell}$ with $\gamma\ne0$.

Indeed with the original determinants, for each $m$ permitting
a norm character there is a unique such frequency $\gamma$.
Taking quotients and raising to the order of $C$ eliminates the
finite character. Use the torus assumption and the fact that
$e^{it\ell}=1$ implies $t=0$, since $\ell$ takes values at
places above two different rational primes, whose log norms
are rationally independent. The map $m\mapsto\gamma$ is additive
on a subgroup of $\Z^l$, hence extends linearly to $\R^l$.
To see this take a maximal linearly independent subset in the
subgroup. All other elements have rational coordinates in it
by elimination, and clearing denominators gives the required
values. Write the extension as $\sum_j m_j d_j\tau_j$.

Now take $H$ to be the compact closure of the simultaneous image
$(\rho'_j,\vartheta,\kappa)$, and again write $z_w$ for the image
of $g_w$. Embed the torus and finite group by diagonal unitary
matrices, using the circle coordinates and all characters of $C$,
respectively. We record two elementary properties of this matrix
group.

\begin{lemma}\label{lem:central}
There is a continuous homomorphism $J:\R^r\to Z(H)$ to the center
with $\vartheta(J(x))=x\bmod\Z^r$, $\kappa(J(x))=0$.
No mixed tensor product of the $\rho'_j$, their conjugates and
the angular and class characters contains a nontrivial norm
character.
\end{lemma}
\begin{proof}
\proofstep{The space $\mathfrak h$}
Let $\mathfrak h$ be the space of skew-Hermitian matrices $A$
for which $\exp(tA)\in H$ for all real $t$. It is closed and
stable under real scalars and conjugation by $H$. Addition follows
from
$(e^{tA/n}e^{tB/n})^n\to e^{t(A+B)}$, since each step differs
from $e^{t(A+B)/n}$ by $O_{t,A,B}(n^{-2})$ and the matrices are
unitary.

All elements of $H$ sufficiently close to one
have their small logarithms in $\mathfrak h$. Otherwise take a
sequence tending to one with logarithms $P+Q$, where $P$ is the
orthogonal projection onto $\mathfrak h$ for the real
Hilbert--Schmidt inner product and $Q\ne0$. These logarithms
are skew-Hermitian by diagonalization. The group elements
$e^{P+Q}e^{-P}$ have logarithms
$Q+O((\|P\|+\|Q\|)\|Q\|)$. Indeed in the exponential difference
$e^{P+Q}-e^P$ every word beyond $Q$ has degree at least two and
a factor $Q$, and the logarithm near one has a quadratic remainder.
Pass to a subsequence on which $Q/\|Q\|\to A$. Raising the group
elements to the integer part of $t/\|Q\|$ gives $e^{tA}\in H$
in the limit. This contradicts $A\perp\mathfrak h$, $\|A\|=1$.

\proofstep{The homomorphism $J$}
The projection of $\mathfrak h$ to the real angular coordinates
(dividing the torus logarithms by $2\pi i$) is onto. For each
basis vector $e$ take lifts of $e/n\bmod\Z^r$ in $H$ and a
convergent subsequence. Multiplication by the inverse of its limit
gives lifts tending to one, whose small logarithms project to
$e/n$ for large $n$. Choose a linear right inverse and average
it under conjugation by $H$. It is still a right inverse since
conjugation does not change these coordinates. Its image commutes
with $H$ and therefore consists of commuting matrices, by
differentiating commutation with their exponentials. Exponentiating
this averaged map gives $J$, with trivial finite coordinate by
connectedness. Each of its blocks in the $\rho'_j$ is scalar by
irreducibility.

\proofstep{Norm characters}
For the second assertion let a mixed tensor contain a line with
character $\psi=e^{i\gamma\ell}$ on $\mathcal G$. This line is
$H$-invariant by density. Let $m_j$ be the number of factors
$\rho'_j$ minus the number of conjugate factors, and let $\lambda$
be the product of the angular and finite characters. For
$A\in\mathfrak h$ the derivative of the action on the line
is unchanged under conjugating $A$ by $H$. As this derivative is
linear, it is unchanged if $A$ is replaced by its conjugation
average. On block $j$ that average is
$(\Tr A_j/d_j)1_{d_j}$ by irreducibility. Thus on exponentiating
and clearing denominators with $d=\prod_j d_j$, we obtain
\[
       \psi^d=\lambda^d\prod_j(\Delta'_j)^{d m_j/d_j}
                  \qquad\text{on }\exp(\mathfrak h).
\]
Indeed the generator of the action on a tensor is the sum of
the generators in its factors and the conjugate of a purely
imaginary scalar changes its sign. The quotient of these characters
is trivial on a neighborhood of one, hence has finite image by
compactness. Taking another power and applying \eqref{eq:normfree}
gives $\gamma=0$.
\end{proof}

Let $N$ be the kernel of $(\vartheta,\kappa)$ in $H$. Write
$\theta_w$ for the representative of $\vartheta(z_w)$ in
$[-1/2,1/2)^r$. At the places with $\kappa(z_w)=0$ put
\[
       n_w=J(\theta_w)^{-1}z_w\in N,\qquad
       \rho'_j(J(x))=\lambda_j(x)1_{d_j}.
\]
Here $\rho'_j$ on $H$ denotes projection to the corresponding
block. The $\lambda_j$ are continuous unitary characters of
$\R^r$. They need not be characters of the torus.

\begin{proposition}\label{prop:returns}
Let $V$ be a neighborhood of one in $N$. There is $c_V>0$ such
that for every box $A\subset(-1/2,1/2)^r$ of positive volume and
every $h>0$, for all sufficiently large $u$,
\[
 \sum_{\substack{u<\log q_w\le u+h,\ f_w=1,\ w\notin S\\
                  \theta_w\in A,\ \kappa(z_w)=0,\ n_w\in V}}
       \mu_w\ \ge\ c_V h|A|.
\]
The constant is independent of $A,h$, but the threshold may depend
on both. If $d_1=2$ and \eqref{eq:opposite} holds for $\rho_1$
at frequency $\gamma$, then for every $\epsilon>0$ one may
add the requirement
\begin{equation}\label{eq:nearminus}
            |b_w+2|\le\epsilon,\qquad
 b_w=q_w^{i(\gamma-\tau_1)}
              \overline{\lambda_1(\theta_w)}\,a_w
\end{equation}
with a possibly smaller positive constant.
\end{proposition}

\begin{proof}
\proofstep{Equidistribution}
For any polynomial $P$ in block traces and their conjugates,
angular characters and class characters, we have
\[
       [P(z_w)]_{u,h}\ \longrightarrow\ h\int_H P\,dz.
\]
For each monomial decompose the tensor character into irreducibles.
Lemma~\ref{lem:central} rules out every nonconstant norm character.
Now Proposition~\ref{prop:orthchar} with the second representation
trivial counts exactly the invariant vectors. Their number is the
integral of the trace because Haar averaging projects onto the
invariants, which are unchanged upon restriction to a dense subgroup.

\proofstep{The fibers}
For any such polynomial $P$ on $N$ obtained by restriction, it
follows that
\begin{equation}\label{eq:fibermean}
       [\,\mathbf1_{\theta_w\in A,\ \kappa(z_w)=0}
                        P(n_w)\,]_{u,h}
            \longrightarrow \frac{h |A|}{|C|}\int_N P\,dn .
\end{equation}
In the left side define the summand to be zero outside the indicated
set. Indeed $J$ multiplies each block by a scalar, so the insertion
of $J(\theta_w)^{-1}$ only adds continuous weights on the open
angular chart. Trigonometric approximation and boundary layers
as in \eqref{eq:tileorth} apply, using the uniform boundedness of
the polynomials.

To compute the integral, Haar measure restricted
to $\kappa=0$ has mass $1/|C|$. Its normalization is the image
of product measure on $[-1/2,1/2)^r\times N$ under $(x,n)\mapsto
J(x)n$. Indeed left translation shifts the torus variable and
multiplies $n$ on the left by an element of $N$ depending on $x$,
which preserves product measure. This proves \eqref{eq:fibermean}.

\proofstep{Concentration near the identity}
On $N$ the function
\[
        W(n)=\frac12+
            \frac{\sum_j\Re\Tr\rho'_j(n)}{2\sum_j d_j}
\]
satisfies $0\le W\le1$, with $W(n)=1$ only for $n=1$, since the
remaining blocks there are trivial. Take $V$ open by shrinking it.
Off $V$ we have $W\le a<1$ for some $a\ge0$. For some integer
$l_0>0$, $\int_N W^{l_0}>a^{l_0}$. Indeed a neighborhood on
which $W>(1+a)/2$ has positive measure by a finite cover by its
translates. Apply \eqref{eq:fibermean} to $W^{l_0}-a^{l_0}$,
which is bounded above by $\mathbf1_V$. For the last assertion
shrink $V$ so that $|\Tr\rho'_1(n)-2|\le\epsilon/2$ there.
The difference $b_w+\Tr\rho'_1(n_w)$ equals a unit scalar times
$a_w+q_w^{-i\gamma}t_{\rho_1,w}$. Its squared modulus has interval
sum tending to zero by \eqref{eq:opposite}, covering the fixed
interval by finitely many unit intervals. The mass lost is thus
$o(1)$ for each fixed $h,A,\epsilon$, as desired.
\end{proof}

\subsection{A common position for several selected primes}\label{c03:align}

\sectionopening{In this subsection, we find positions $\sigma$ at which $l$
prescribed offsets $\xi_j$ are realized simultaneously by primes of the set
$T$ given by Proposition~\ref{prop:returns} and \eqref{eq:nearminus}, outside
a fixed and a variable deletion (Lemma~\ref{lem:align}). The lemma is used in
the proof of Proposition~\ref{prop:exclude}.}

Write $x_w=(\log q_w,\theta_w)$ here using the chosen real lift.
Let $T$ be the set of primes restricted by $\kappa(z_w)=0$,
$n_w\in V$ and \eqref{eq:nearminus}. Assume
\eqref{eq:opposite} as in Proposition~\ref{prop:returns}.
A variable deletion is a set $B(\sigma)$ of primes for each
$\sigma\in\R^{1+r}$, with the following property. For each fixed
$t\in\R$ the weight of $B(\sigma)$ in
$\sigma_1-t<\log q_w\le\sigma_1-t+1$ tends to zero as
$\sigma_1\to\infty$, uniformly for bounded remaining coordinates.

\begin{lemma}\label{lem:align}
Fix $l$ positions $\xi_j=(t_j,u_j)\in\R\times\R^r$ with
$\|u_j-u_0\|_\infty\le1/8$ for a common $u_0$. There exists
$\delta>0$ independent of the accuracy below such that the following
holds. Delete a fixed set of primes of total weight at most $\delta$
in every sufficiently late unit interval and also a variable deletion
$B$. For each $\eta_0>0$ there are positions $\sigma$ with arbitrarily
large $\sigma_1$ and with angular coordinates within $1/8$ of $u_0$
admitting $l$ primes $w_j\in T$, over distinct rational primes,
outside both deletions at $\sigma$, such that
\[
                   \|\sigma-x_{w_j}-\xi_j\|_\infty\le\eta_0 .
\]
\end{lemma}
\begin{proof}
Write $c>0$ for the constant in Proposition~\ref{prop:returns} for
$T$. Choose $l\delta<c\,8^{-(1+r)}/4$ and
$\eta=1/(8M)<\eta_0$ for a positive integer $M$. Consider
$\sigma=(s,u_0)+\eta i$ for
$i\in\{0,\ldots,M-1\}^{1+r}$. For each $i,j$ the box with lower
corner $\sigma-\xi_j$ and side $\eta$ has prime weight in $T$ at
least $c\eta^{1+r}$ for all sufficiently large $s$. Use intervals
open on the left and closed on the right. All angular boxes are
inside the chart. For fixed $j$ the boxes are disjoint as $i$
varies, and lie over a single unit interval. Thus the sum over
$i,j$ of the weight lost is at most $l\delta+o(1)$, using finiteness
of this grid for the variable deletion. For some $i$ every box
retains at least $c\eta^{1+r}/2$, since otherwise the loss is at
least $M^{1+r}c\eta^{1+r}/2$. The total weight over a single rational
prime tends uniformly to zero, so we can choose the $w_j$ successively.
\end{proof}

\subsection{The two estimates for a common vector}
\label{sec:common}

\sectionopening{In this subsection, we give sufficient estimates for passing
from the primes of Lemma~\ref{lem:align} to an obstruction: a cone of
triples with the reversed Cauchy--Schwarz inequality \eqref{eq:reverse}, and
a common vector $D$ for a finite list (Lemma~\ref{lem:farvalue}). We develop
the numerical part independently of a realization by divisors or spaces of
sections. The inequalities required of dimensions in
Subsections~\ref{c03:subspaces} and~\ref{c03:lower} are additional
assumptions.}

For a real Hilbert space $E$ write a triple as $P=(x,y,b)$, with
$x,y\in\R$, $b\in E$, and define
\[
 \begin{split}
 P\cdot P'&=xy'+x'y-2\langle b,b'\rangle,\qquad
 \mathcal V(P)=\tfrac12P\cdot P=xy-\|b\|^2,\\
 H_0&=(1,1,0),\qquad d(P)=H_0\cdot P=x+y .
 \end{split}
\]
Use the cone $P\succeq0$ given by $x,y\ge0$, $\mathcal V(P)\ge0$.
It is closed under addition and two members satisfy
\begin{equation}\label{eq:reverse}
                 P\cdot P'\ge 2\sqrt{\mathcal V(P)\mathcal V(P')}.
\end{equation}
Indeed write $D=(x+y)/2$ and $B=((x-y)/2,b)$. The cone is
$D\ge\|B\|$ and $\mathcal V=D^2-\|B\|^2$. Apply Cauchy--Schwarz
to $(B,\sqrt{\mathcal V})$ and $(B',\sqrt{\mathcal V'})$.

Consider a sequence $c>0$ tending to zero. The same sequence
of triples $P_c=(x_c,y_c,b_c)$ must work for all members of a
given list. Assume
\begin{equation}\label{eq:volume}
 d(P_c)\le2,\qquad P_c\succeq0,\qquad
                  \mathcal V(P_c)\ge 1-c^2-o(c^2).
\end{equation}
Then $\|b_c/c\|\le1+o(1)$, since $x_cy_c\le1$.
Let $\phi$ be a bounded real function on a probability space
$(X,\mu)$ with mean zero and $\int\phi^2=1$. For a measurable set
$U$ put $p_U=\mu(U)$, $f_U=\mathbf1_U-p_U$. Use as tests just the
superlevel sets $U=\{\phi>t\}$ with $t$ rational, their complements,
$\varnothing$ and $X$.

There are finite combinations
$\phi_\delta=\sum_i d_i f_{U_i}$ of centered superlevel indicators
with
\begin{equation}\label{eq:steps}
 d_i\ge0,\qquad \sum_i d_i\le M,\qquad
 \|\phi-\phi_\delta\|_\infty\le\delta
\end{equation}
for a fixed $M\ge1$ and $0<\delta<1$. Indeed take rational
endpoints bracketing the range and partition into equal intervals
of length at most $\delta/2$. The staircase with steps at the
partition points differs by at most $\delta/2$ from $\phi$,
and centering at most doubles the error.

For each member of the list allow a separate probability space and function
as just described, a linear isometric embedding $e:E\to E'$ into
another real Hilbert space, and a linear contraction $T$ on the
closed real span of these $f_U$ in $L^2(\mu)$ to $E'$. Set
$\eta=T\phi$. Fix a real coordinate $t$, write $r=\exp(t/2)$, and prescribe
a real value $l$. For each test let
\[
       \theta_U=r^{-1}Tf_U,\qquad
       Z_U=(z+1/2-p_U,\ z-r^{-2}(1/2-p_U),\ \theta_U)
\]
with $z\ge0$. In pairings with $Z_U$ use $e b_c$ as the last
component of $P_c$.

\begin{lemma}\label{lem:farvalue}
Suppose for every fixed test and every member of the list
\begin{equation}\label{eq:pairlow}
 Z_U\cdot(P_c-H_0)\ge
   -(1+r^{-2})\int_U\frac{cl\phi}{r+r^{-1}}\,d\mu-o(c).
\end{equation}
Then there is a common $D\in E$ of norm at most one with
$\langle e D,\eta\rangle=l/2$ for every member of the finite list.
One further inequality $\liminf_c\langle b_c/c,\nu\rangle\ge m$
for a fixed $\nu\in E$ passes to $\langle D,\nu\rangle\ge m$.
\end{lemma}
\begin{proof}
Put $A_c=y_c-1-r^{-2}(x_c-1)$.
Since $z(d(P_c)-2)\le0$, applying \eqref{eq:pairlow} to $U$ and
its complement gives
\[
 \left|(1/2-p_U)A_c-2\langle e b_c,\theta_U\rangle+
                   \frac{cl}r\int_U\phi\,d\mu\right|=o(c).
\]
At $U=\varnothing$ this gives $A_c=o(c)$. Divide by $c$ and use
the definition of $\theta_U$ to obtain
\[
       \lim_c\langle e(b_c/c),Tf_U\rangle
                      =\frac l2\int_X \phi f_U\,d\mu .
\]
Apply this to the finitely many terms of \eqref{eq:steps} first.
The errors on replacing $\phi_\delta$ by $\phi$ are $O_l(\delta)$
uniformly for small $c$ by \eqref{eq:volume} and contraction.
Thus the limit for $\eta$ is $l/2$. Project the $b_c/c$ onto
the finite-dimensional span of all $e^*\eta$ and $\nu$ and take
a convergent subsequence. Its limit has all the required properties.
\end{proof}

\subsection{An upper bound from the dimensions of subspaces}\label{c03:subspaces}

\sectionopening{In this subsection, we give a finite-dimensional criterion
for the further inequality in Lemma~\ref{lem:farvalue}: an upper bound for a
normalized minimum over subspaces (Lemma~\ref{lem:subspaces}) and its
consequence \eqref{eq:upperhull}, also for approximate splittings. This
specifies the volume bound required of a geometric construction; the
matching lower bound is the subject of Subsection~\ref{c03:lower}.}

Fix
$0<a\le1/10$, $w>0$, $\nu\in E$ with $w\|\nu\|\le a$. Put
\[
 L=(a,a,w\nu),\quad \xi=H_0-L,\quad d=d(\xi)=2-2a,\quad
 V=\mathcal V(\xi),\quad A(u)=\xi+\frac{u-V}{d}H_0 .
\]
Then $A(u)\succeq0$ for $u\ge0$, since $d(A(0))>0$ and
\[
        \mathcal V(A(u))=u+(u-V)^2/d^2 .
\]
In particular \eqref{eq:reverse} applies to $A(u)$.

Let $W$ be a nonzero finite-dimensional vector space and $N=\dim W$.
Let $g(Y)$ be a nonnegative nonincreasing function on its subspaces,
attaining only finitely many values, with $g(W)=0$ and
\[
              g(Y+Z)+g(Y\cap Z)\le g(Y)+g(Z).
\]
One example is a sum with nonnegative weights of dimensions of
images of the annihilator $Y^\perp\subset W^*$ under fixed linear
maps. Annihilators interchange sum and intersection, so this follows
from the dimension formula. Use the normalized minimum
\[
      h(u)=\frac1N\min_{Y\subset W}
                     \big(g(Y)+u\dim Y\big),\qquad u\ge0,
\]
where all subspaces including $W$ are allowed. For a nonzero
subquotient $Q=Y/Z$ use the analogous minimum $h_Q$ with
$g_Q(U/Z)=g(U)-g(Y)$, $Z\subset U\subset Y$.

\begin{lemma}\label{lem:subspaces}
Fix $\Lambda>0$ and $0<s\le1$. Suppose each nonzero subquotient
$Q$ is assigned a triple $C_Q\succeq0$ satisfying
\begin{equation}\label{eq:flatvolume}
      0\le u\le\Lambda,\quad h_Q(u)=u
                 \quad\Longrightarrow\quad \mathcal V(C_Q)\ge u .
\end{equation}
Suppose for $Z\subset Y\subset W$ that
\[
    (\dim Y) C_Y\succeq(\dim Z) C_Z+(\dim Y-\dim Z) C_{Y/Z},
\]
where a term of weight zero is omitted. Suppose also for each
nonzero $Y\subset W$ that
\begin{equation}\label{eq:slopetest}
   s\frac{\dim Y}{N}\big(d(C_Y)-d\big)\le E_0\qquad(E_0\ge0).
\end{equation}
Then
\[
             s h(\Lambda)
                 \le s A(0)\cdot C_W+\Lambda E_0/d .
\]
\end{lemma}

\begin{proof}
If $Y,Z$ minimize at parameters $u<v$, use $Y+Z$ as
competitor for $Y$ and $Y\cap Z$ for $Z$. Adding the inequalities
and applying submodularity gives
$(v-u)(\dim Z-\dim(Y\cap Z))\le0$, so $Z\subset Y$.
For a positive integer $n$ let $\Delta=\Lambda/n$ and choose
a minimizing subspace $Y_i$ at each $u_i=i\Delta$,
$0\le i\le n$, with $Y_0=W$. Put $Y_{n+1}=0$.
For $Q_i=Y_i/Y_{i+1}\ne0$, minimality at $u_i$ implies
$h_{Q_i}(u_i)=u_i$, since $g(U)-g(Y_i)\ge u_i(\dim Y_i-\dim U)$
for $Y_{i+1}\subset U\subset Y_i$. Thus
$A(u_i)\cdot C_{Q_i}\ge2u_i$ by \eqref{eq:flatvolume}
and \eqref{eq:reverse}.

Put $a_i=s\dim Y_i/N$, $b_i=a_i-a_{i+1}$, so that
$B=\sum_{i=0}^n b_i u_i=\Delta\sum_{i=1}^n a_i$.
By evaluating the minimum at the two adjacent minimizing
subspaces one has
\[
        B\le s h(\Lambda)\le B+s\Delta .
\]
Indeed $s(h(u_i)-h(u_{i-1}))$ lies between $a_i\Delta$
and $a_{i-1}\Delta$.

The inequality for graded pieces gives
$\sum_{j=i}^n b_j C_{Q_j}\preceq a_i C_{Y_i}$, by descending
induction. Summing and then using \eqref{eq:slopetest} gives
\begin{align*}
 2B&\le\sum_{j=0}^n b_j A(u_j)\cdot C_{Q_j}\\
    &\le s A(0)\cdot C_W+
                \frac{\Delta}{d}\sum_{i=1}^n a_i d(C_{Y_i})\\
    &\le s A(0)\cdot C_W+B+\Lambda E_0/d .
\end{align*}
Let $n$ tend to infinity. This proves the lemma without any
assumption that the degrees of the successive pieces are ordered.
\end{proof}

\begin{lemma}\label{c03b:lem-upperhull}
Suppose for each $c$ as in \eqref{eq:volume} that $s,W,g,C_Q$
satisfy the hypotheses of Lemma~\ref{lem:subspaces} other than
\eqref{eq:slopetest}, with $\Lambda$ bounded
and $a,w,\nu$ fixed. Suppose
for each $0\ne Y\subset W$, writing $p=s\dim Y/N$, that
\begin{equation}\label{eq:quotclass}
  P_c\succeq p(C_Y+L)+(1-p)R_Y,\qquad
    R_Y\succeq0,\qquad d(R_Y)\ge 2(1-e_c)
\end{equation}
with $0\le e_c=o(c)$, where the quotient term can be omitted for $p=1$.
Then
\begin{equation}\label{eq:upperhull}
                s h(\Lambda)\le V+2w\langle \nu,b_c\rangle+o(c).
\end{equation}
\end{lemma}
\begin{proof}
Taking degrees in \eqref{eq:quotclass} gives
\eqref{eq:slopetest} with $E_0=2e_c$. For $Y=W$ and $s<1$, the
$A(0)$-pairing of $R_W-L$ is nonnegative for small $c$.
To see this, write $A(0)=(t-a)H_0-(0,0,w\nu)$ with
$t=1-V/d$. Then $1/2\le t\le1$, so
\[
 A(0)\cdot R_W\ge(t-2a)d(R_W)\ge0.3,\qquad
 A(0)\cdot L=2a(t-a)+2\|w\nu\|^2\le0.2
\]
for $e_c\le1/2$. Thus, also when $s=1$ by direct comparison,
$s A(0)\cdot C_W\le A(0)\cdot(P_c-L)$.
Since $A(0)\cdot(H_0-L)=V$ and $d(P_c)\le2$,
Lemma~\ref{lem:subspaces} gives \eqref{eq:upperhull}.
\end{proof}

For example the last inequality in \eqref{eq:quotclass} follows from
$\mathcal V(R_Y)\ge1-e_c$ when $e_c\le1$, since
$d(R_Y)^2\ge4\mathcal V(R_Y)$. The number $p$ is a
relative dimension before taking the quotient.

The flat volume bound \eqref{eq:flatvolume} is substantive. In
particular submodularity alone gives no lower bound on the
volumes. Taking $g(Y)=N-\dim Y$, $C_Q=0$ and $\Lambda=1$ gives
$h(1)=1$ but all volumes zero.

\paragraph{Approximate splittings.}
The same upper bound works with a limiting description of the layers.
Here there need be no underlying finite-dimensional $W$. For each
object $Y$ require $C_Y\succeq0$ and suppose
$0\le h_Y(u)\le u$, $h_Y(u)^2\le u\mathcal V(C_Y)$ on $[0,\Lambda]$.
For each fixed $n$ and arbitrarily small $\epsilon>0$ suppose
there are $Y_0=W,Y_1,\ldots,Y_n$ and $Q_0,\ldots,Q_n=Y_n$ with
weights $a_0=s\ge a_1\ge\cdots\ge a_n\ge a_{n+1}=0$,
$b_i=a_i-a_{i+1}$. At $u_i=i\Lambda/n$ assume
\begin{align*}
 b_i(u_i-h_{Q_i}(u_i))&\le\epsilon,\qquad
 a_i(d(C_{Y_i})-d)\le E_0+\epsilon,\\
 b_i f(C_{Q_i})+a_{i+1}f(C_{Y_{i+1}})
                 &\le a_i f(C_{Y_i})+\epsilon
           \qquad(f=d,\ A(0)\cdot\,),\\
 a_i h_{Y_i}(\Lambda)&\le a_{i+1}h_{Y_{i+1}}(\Lambda)
                              +b_i u_{i+1}+\epsilon\qquad(i<n).
\end{align*}
Zero weight terms are omitted.

By \eqref{eq:reverse},
$A(u_i)\cdot C_{Q_i}\ge2h_{Q_i}(u_i)$. Summing the last inequality
and using $h_{Y_n}(\Lambda)\le\Lambda$ gives
$s h_W(\Lambda)\le B+s\Lambda/n+n\epsilon$. The two linear
functionals on every weighted tail are now at most their values
on $a_i C_{Y_i}$ plus $(n+1)\epsilon$. The preceding summation
therefore gives
\[
     2B-2(n+1)\epsilon\le
       s A(0)\cdot C_W+(n+1)\epsilon+
       B+\frac{\Lambda}{d}\big(E_0+(n+2)\epsilon\big).
\]
Let $\epsilon\downarrow0$ first and then $n\to\infty$.
This proves Lemma~\ref{lem:subspaces}'s conclusion in this setting.
For \eqref{eq:upperhull} it suffices in addition to have
\eqref{eq:quotclass} for $Y=W$ and $E_0=o(c)$.

\subsection{The signed lower estimate}\label{c03:lower}

\sectionopening{In this subsection, we prove the signed lower estimate
\eqref{eq:lowerarea} (Lemma~\ref{lem:lowerarea}), state the lower bound
\eqref{eq:neededrank} on dimensions which, with \eqref{eq:upperhull} of
Subsection~\ref{c03:subspaces}, gives the sign \eqref{eq:neededprojection},
and show that this reduction is an equivalence
(Proposition~\ref{prop:signcost}).}

Take a probability
space, $\phi,T$ and $\eta=T\phi$ as before, now with values in
$E$ itself. One may use a linear isometry into a larger space, carrying
$\nu$ along by the isometry. This auxiliary test for the lower
bound is independent of the list in Lemma~\ref{lem:farvalue}.
The function and map may vary with $c$, with a fixed bound $M$
as in \eqref{eq:steps}. Choose
\[
 0<c\le1/2,\quad r^{-1}\le c^2,\quad r>0,\quad Mcr\ge2,\quad
 n=1-2c^2,\quad b=5Mcr,\quad m_0=b-n+r^{-1}.
\]
Write $z=w\nu$ and take
\[
 P=(b-a,n-a,-z),\qquad
 B_U=(2-p_U,(1+p_U)/r^2,r^{-1}Tf_U).
\]

\begin{lemma}\label{lem:lowerarea}
There are finitely many tests $U_i$ and nonnegative weights
$\lambda_i$ depending on $\delta>0$ such that
\[
        \sum_i\lambda_i(2-\mathbf1_{U_i})\ge m_0+cr\phi
\]
and, letting $\delta\downarrow0$ for fixed $c,r$,
\begin{align}
 \liminf_{\delta\downarrow0}
 \left\{\mathcal V(P)-\sum_i\lambda_i
             \big(\mathcal V(P+B_{U_i})-\mathcal V(P)\big)\right\}
 \ \ge\ V+2cw\langle\nu,\eta\rangle-(5+100M^2)c^2 .
 \label{eq:lowerarea}
\end{align}
\end{lemma}
\begin{proof}
For $\phi_\delta=\sum_i d_i f_{E_i}$ in \eqref{eq:steps} take
$U_i=E_i^c$ and $\lambda_i=crd_i$. Add a term with $U=X$ to
arrange $\sum_i\lambda_i(2-p_{U_i})=m_0+2cr\delta$.
This last weight is nonnegative since the preceding sum is
at most $2Mcr$ and $m_0\ge2Mcr$. Thus the left side of the
pointwise assertion is $m_0+2cr\delta+cr\phi_\delta$.
At the same time $\sum_i\lambda_i r^{-1}Tf_{U_i}=-cT\phi_\delta$.
Both identities use complements.

For $p=p_U$ the volume increment is at most
\[
     (2-p)\left(n-a+\frac{2(b-a+1)}{r^2}\right)
                              +2\langle z,r^{-1}Tf_U\rangle .
\]
Indeed expand the quadratic, drop the negative squared norm
of $r^{-1}Tf_U$, and use
$(1+p)(b-a+2-p)\le 2(2-p)(b-a+1)$.
Weight and sum and use $T\phi_\delta\to\eta$. The lower limit
in \eqref{eq:lowerarea} is at least
\[
  (n-a)^2-r^{-1}(n-a)-\|z\|^2
              -2m_0(b-a+1)r^{-2}+2c\langle z,\eta\rangle .
\]
Now $(n-a)^2\ge(1-a)^2-4c^2$, $m_0\le b$, $b\ge1$ and
$4b^2/r^2=100M^2c^2$, as required.
\end{proof}

The additional lower bound on dimensions that would
suffice is
\begin{equation}\label{eq:neededrank}
     s h(\Lambda)\ \ge\
 \liminf_{\delta\downarrow0}
 \left\{\mathcal V(P)-\sum_i\lambda_i
             \big(\mathcal V(P+B_{U_i})-\mathcal V(P)\big)\right\}
                 -o(c)
\end{equation}
along the \emph{same} sequence as in \eqref{eq:volume},
\eqref{eq:pairlow} and \eqref{eq:upperhull}. Combining the bounds
and dividing by $2cw$ gives
\begin{equation}\label{eq:neededprojection}
      \liminf_c\langle b_c/c-\eta,\nu\rangle\ge0 .
\end{equation}
One cannot use unrelated estimates for different subspaces on
the two sides of \eqref{eq:neededrank}.

\begin{lemma}\label{c03b:lem-rankbound}
Let $F_i$ be finitely many linear maps on a finite-dimensional space $D$,
and $D'=\bigcap_i\ker F_i$. Let $R>0$, and suppose that for each
$Y\subset W$ some linear map
on $D'$ has rank at most $R s\,g(Y)/N$ and kernel dimension at most
$R s\,\Lambda\dim Y/N$. Then
\[
 s h(\Lambda)\ge\frac{\dim D'}{R}\ge
 \frac{\dim D-\sum_i\operatorname{rank} F_i}{R},
\]
\end{lemma}
\begin{proof}
By rank plus nullity, $\dim D'\le Rs\,(g(Y)+\Lambda\dim Y)/N$ for each
$Y\subset W$; the minimum over $Y$ gives the first inequality. The second is
the codimension bound for an intersection of kernels.
\end{proof}

Thus it would suffice to give these comparisons and
a lower bound for $\dim D/R$ by $\mathcal V(P)$, with
$\operatorname{rank} F_i/R$ bounded above by the corresponding
weighted volume increment, allowing total errors tending to zero
as $\delta\downarrow0$ plus $o(c)$. Constructing such spaces with
these estimates remains an additional problem.

\begin{proposition}\label{prop:signcost}
Fix the triples in \eqref{eq:volume} and the auxiliary test data
of Lemma~\ref{lem:lowerarea} along the same sequence, including
$a,w,\nu$ and the specified construction of the weights. If the
finite-dimensional subspace data can be chosen freely,
\eqref{eq:neededprojection} is equivalent to the existence of
such data satisfying the assumptions giving \eqref{eq:upperhull}
together with \eqref{eq:neededrank}.
\end{proposition}
\begin{proof}
\proofstep{An upper bound for the lower limit}
That the data imply \eqref{eq:neededprojection} was proved above. For the
converse note that the lower
limit in \eqref{eq:neededrank} is at most
$V+2cw\langle\nu,\eta\rangle$. Indeed the exact volume increment
at $U$ is
\[
 (2-p_U)(n-a)+2\langle z,r^{-1}Tf_U\rangle+
 \frac{(1+p_U)(b-a+2-p_U)-\|Tf_U\|^2}{r^2}.
\]
The numerator in the last term is nonnegative, since $b\ge10$
and $\|Tf_U\|^2\le p_U(1-p_U)$. Discarding that term in the
increments gives the stated upper bound by the two weighted
identities and $(n-a)^2-r^{-1}(n-a)\le(1-a)^2$.

\proofstep{Construction of the data}
By \eqref{eq:volume}, $d(P_c)=2+O(c^2)$ and
$x_c,y_c=1+O(c)$, the latter by bounding $(x_c-y_c)^2$.
Also $\|b_c\|=O(c)$. Consequently $C=P_c-L\succeq0$ for small
$c$, with
\[
    m_c=\mathcal V(C)=V+2w\langle\nu,b_c\rangle+O(c^2)
                         \in(0,1).
\]
Take $s=\Lambda=1$, any nonzero $W$, and
$g(Y)=m_c(N-\dim Y)$. Assign $C_Q=C$ to every nonzero
subquotient. All weighted class inequalities are equalities and
$h_Q(u)=\min(m_c,u)$, verifying \eqref{eq:flatvolume}.
In \eqref{eq:quotclass} take $R_Y=P_c$ and
$e_c=1-d(P_c)/2=O(c^2)$, also giving equality.
Now $s h(\Lambda)=m_c$, so \eqref{eq:neededprojection} gives
\eqref{eq:neededrank}.
\end{proof}

Thus an independent proof by this route would need prescribed
spaces and maps with a geometric reason for the common estimates.
Merely introducing a space of the right dimension provides no
evidence for the sign.

Sometimes one has a family of possible dimensions at different
levels of error. The following lemma removes a uniformity
requirement in that case.

\begin{lemma}\label{c03b:lem-mixing}
Let $\mathcal F\subset\R^2$ be a convex set of pairs $(x,R)$ (error and
normalized rank) with $x\ge0$, and with $R$ bounded above on $\mathcal F$.
Let $d_*\in\R$ and $u,\epsilon>0$. If for every $n\ge0$ there is
$(x_n,R_n)\in\mathcal F$ with
\[
           R_n\ge d_*+u\,2^n(x_n-\epsilon),
\]
then there is $(x,R)\in\mathcal F$ with $x\le2\epsilon$ and
$R\ge d_*-u\epsilon$.
\end{lemma}
\begin{proof}
Take the first $n$ with $x_n\le2\epsilon$, which exists by the
upper bound on ranks. For $n=0$ this suffices. Otherwise mix the
pairs at $n-1,n$ with weights $\lambda,1-\lambda$ making the
mixed error $2\epsilon$. The rank is at least
$d_*+u2^{n-1}(\epsilon+(1-\lambda)(x_n-\epsilon))\ge d_*$.
\end{proof}

The same proof applies to a closed set of limiting pairs obtained
by direct sums in arbitrary proportions when dimensions and error
numerators add with the same normalization.

\subsection{How the estimates would exclude the sign}\label{c03:exclude}

\sectionopening{In this subsection, we combine Lemmas~\ref{lem:align},
\ref{lem:farvalue} and~\ref{lem:lowerarea} with
Proposition~\ref{prop:signcost}: two conditions on vectors $v_\xi$ and a
nonzero vector hypothesis exclude \eqref{eq:opposite}
(Proposition~\ref{prop:exclude}). Subsection~\ref{sec:residual} gives a
finite test for the nonzero vector hypothesis.}

Use one fixed $\rho_1$ and
$\gamma$ in \eqref{eq:opposite}, normalized as in
Proposition~\ref{prop:returns}. Put
$\mathcal P=\R\times\R^r$. Suppose one has vectors $v_\xi$ in a
real Hilbert space $E_0$ for $\xi\in\mathcal P$, not all zero.

For any one or two positions $\xi_j$ as in Lemma~\ref{lem:align}
and every $\epsilon>0$, take a neighborhood $V$ in that lemma,
using \eqref{eq:nearminus} with tolerance $\epsilon$. Suppose
the following estimates hold at all sufficiently accurate and late
such selections after the allowed deletions. The fixed deletion
must meet the bound $\delta$ given by that lemma for these
restrictions. It also suffices that for every accuracy there is
one such selection satisfying the estimates.
\begin{enumerate}
\item There is a linear isometric embedding $i:E_0\to E$ and there
are data as in Lemma~\ref{lem:farvalue} for the selected list,
with $t=t_j$, $|l-\Re b_{w_j}|\le\epsilon$ and a common sequence satisfying
\eqref{eq:volume} and \eqref{eq:pairlow}. For the embeddings
$e_j$ and test vectors $\eta_j$ assume
\begin{equation}\label{eq:identification}
                \|i^*e_j^*\eta_j-v_{\xi_j}\|\le\epsilon .
\end{equation}
\item If the $v_\xi$ are all equal, for the singleton $\xi=0$
one can additionally arrange \eqref{eq:upperhull} and
\eqref{eq:neededrank} with $\nu=i v_0$ and
$\liminf_c\langle\eta,\nu\rangle\ge0$ for the auxiliary tests of
Lemma~\ref{lem:lowerarea}. All these estimates must use the same
$P_c$ and the same embedding and tests as the first condition
for this singleton.
\end{enumerate}

\begin{proposition}\label{prop:exclude}
These two conditions and the nonzero vector hypothesis exclude
\eqref{eq:opposite}. It suffices to require \eqref{eq:identification}
after scalar product with each prescribed unit vector, allowing
the choice of data to depend on that vector. By
Proposition~\ref{prop:signcost}, condition (2) requires the full
lower limit in \eqref{eq:neededprojection}. This implies the sign
$\langle iv_0,D\rangle\ge0$ for the resulting limit in
Lemma~\ref{lem:farvalue}. The sign at just one cluster point need
not imply the lower limit inequality.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:align} take the indicated selections. The vector
$D$ of Lemma~\ref{lem:farvalue} satisfies
\[
          \|e_jD+\eta_j\|^2\le 2+l\le2\epsilon
\]
for each member of the list. Thus for the prescribed unit vector $X$
\[
       |\langle X,v_{\xi_j}+i^*D\rangle|
                                 \le\epsilon+\sqrt{2\epsilon}.
\]
Subtract for two positions as in the lemma and let $\epsilon$
decrease to zero. Testing their normalized difference proves
equality of the two vectors. Any two positions can be joined by
a finite chain of such pairs, by subdividing the segment in
the angular coordinates. Thus all $v_\xi=v_0\ne0$.
Take $X=v_0/\|v_0\|$ at the singleton. By the second condition
and \eqref{eq:neededprojection} we can impose
$\langle i v_0,D\rangle\ge0$. This gives
$\|v_0\|\le\epsilon+\sqrt{2\epsilon}$, a contradiction.
\end{proof}

This argument isolates independent issues. One must construct
the joint estimates and the identification of the projected
vectors. One must also prove that at least one such projection is
nonzero. Equality in the negative pairing alone allows $\eta_j$
to be a common unit vector orthogonal to the test space, with
$D$ its negative.

Finally the lower estimate
\eqref{eq:neededrank} must concern the same dimensions for which
\eqref{eq:upperhull} is available. Neither the prime density
statement nor positivity of the Hilbert norms proves this estimate.

\subsection{A finite test for a nonzero projection}
\label{sec:residual}

\sectionopening{In this subsection, we test the nonvanishing required in
Proposition~\ref{prop:exclude} with only one superlevel set for each member
of the list (Proposition~\ref{prop:covariance}). Subsection~\ref{c03:residuals}
gives two sufficient conditions for its hypothesis \eqref{eq:residualmean}.}

Return to
the common-vector setting of Lemma~\ref{lem:farvalue}. Use
a list of $N$ members with a linear isometric embedding $i:E_0\to E$,
write $P=i i^*$ for the orthogonal projection and set
\[
      f_j=\mathbf1_{\{\phi_j>0\}}-\mu_j(\phi_j>0),\qquad
      Q_j=e_j^*T_j f_j,\qquad Q=N^{-1}\sum_j Q_j .
\]
The positions may coincide. The alignment argument permits
arbitrarily many fixed repetitions of the same position with
different underlying rational primes.

\begin{proposition}\label{prop:covariance}
Suppose $M\ge1$, $\|\phi_j\|_\infty\le M$,
$N\ge8M^2$, $|l_j+2|\le1/(256M^2)$, and
\begin{equation}\label{eq:residualmean}
 \frac{1}{N(N-1)}\sum_{j\ne k}
       \langle(1-P)Q_j,(1-P)Q_k\rangle\le\frac1{32M^2}.
\end{equation}
Then $\|i^*D\|\ge 7/(16M)$ for the common vector $D$ of
Lemma~\ref{lem:farvalue}. If for at least one index $j$ we have
$\|i^*e_j^*\eta_j-v_{\xi_j}\|\le 1/(16M)$ then
$\|v_{\xi_j}\|\ge5/(16M)$.
\end{proposition}
\begin{proof}
Put $D_+=-D$. Since $\langle e_jD_+,T_j\phi_j\rangle=-l_j/2$
and all the maps are contractions,
\[
      \|T_j^*e_jD_+-\phi_j\|_2\le\frac1{16M},
                 \qquad \|e_jD_+-\eta_j\|\le\frac1{16M}.
\]
Both follow by expanding the squares. Moreover $\|f_j\|_2\le1/2$,
and centering and $\int\phi_j^2=1$ give
\[
            \langle\phi_j,f_j\rangle
                   =\tfrac12\int|\phi_j|\,d\mu_j\ge1/(2M).
\]
Hence $\langle D_+,Q\rangle\ge15/(32M)$.
By \eqref{eq:residualmean},
\[
        \|(1-P)Q\|^2\le\frac1{4N}+\frac1{32M^2}
                                          \le\frac1{16M^2}.
\]
It follows that $\langle PD_+,Q\rangle\ge7/(32M)$.
Now $\|Q\|\le1/2$ proves the first conclusion, and
$\|i^*e_j^*\eta_j-i^*D_+\|\le1/(16M)$ proves the second.
\end{proof}

For example, \eqref{eq:residualmean} holds with right side zero
when the $Q_j$ are real random variables on a common probability
space, $P$ is conditional expectation onto a common subalgebra
and the variables are conditionally independent given it.
Indeed the expectation of the product of two distinct residuals
is then zero, by first conditioning on that subalgebra.
This is a sufficient additional realization. Separate moment
bounds on each member give no such control of their joint residuals.
In particular the common-vector construction and
\eqref{eq:residualmean} must be justified simultaneously.

\subsection{Two sufficient conditions for the residual bound}\label{c03:residuals}

\sectionopening{In this subsection, we give two sufficient conditions for
the bound \eqref{eq:residualmean} of Proposition~\ref{prop:covariance}:
averaging over finite groups acting on one part of the data
(Lemma~\ref{lem:latresample}) and random selection from a weighted list
(Lemma~\ref{lem:latgramlist}). In both, the residual vectors are computed in
the common target space $E$.}

\begin{lemma}\label{lem:latresample}
Keep the notation of Proposition~\ref{prop:covariance}.
Suppose a finite group $G_j$ acts by linear
isometries of $E$ for each $j$. Put
\[
 \Pi_j=|G_j|^{-1}\sum_{g\in G_j}g,\qquad
 a_j=\|(\Pi_j-P)Q_j\|,\qquad
 b_{jk}=|G_j|^{-1}\sum_{g\in G_j}\|gQ_k-Q_k\|.
\]
If the ordered off-diagonal average of $a_j+b_{jk}$
is at most $1/(16M^2)$, then
\eqref{eq:residualmean} holds.
\end{lemma}
\begin{proof}
Each average $\Pi_j$ is self-adjoint since inversion
permutes the group, and $\|Q_j\|\le1/2$ by
contraction and $p(1-p)\le1/4$. Hence
\begin{align*}
 \langle(1-P)Q_j,(1-P)Q_k\rangle
    &=\langle(\Pi_j-P)Q_j,Q_k\rangle
        +\langle Q_j,(1-\Pi_j)Q_k\rangle\\
    &\le (a_j+b_{jk})/2 .
\end{align*}
Take the indicated average.
\end{proof}

For instance, on a finite product of uniform
probability spaces with one common coordinate
and one private coordinate per position, let
$Q_j$ depend only on the common and $j$-th
private coordinates. Let $P$ condition on the
common coordinate. The permutations of the
$j$-th coordinate then give $a_j=b_{jk}=0$ for
$j\ne k$.

\begin{lemma}\label{lem:latgramlist}
Fix $M,N$ as in Proposition~\ref{prop:covariance}.
Suppose finite weighted lists indexed by $w$ are
partitioned into boxes $B$, with weights $\mu_w>0$
and masses $m_B=\sum_{w\in B}\mu_w$. Each $w$
has an underlying rational prime $p(w)$. Within
each box suppose the vectors $Q_w$ of norm
at most $1/2$ and the projection $P$ are given in
one Hilbert space before the random choice. Put
$R_w=(1-P)Q_w$. Along a sequence of nonempty
lists suppose
\[
 \max_{B,p}\frac1{m_B}
              \sum_{\substack{w\in B\\p(w)=p}}\mu_w=o(1),
 \qquad
 \sum_B\Big\|\sum_{w\in B}\mu_w R_w\Big\|^2
       \le \left(\frac1{32M^2}-\delta\right)\sum_B m_B^2
\]
for some fixed $\delta>0$. For each sufficiently
late list there is a selection of $N$ positions
in a single box with distinct primes $p(w)$ and
satisfying \eqref{eq:residualmean}.
\end{lemma}
\begin{proof}
Choose a box with squared norm of its weighted
mean residual at most $1/(32M^2)-\delta$, by
averaging with weights $m_B^2$. Choose $N$
independent random positions with probabilities $\mu_w/m_B$
in that box. The expectation of the ordered
off-diagonal average in \eqref{eq:residualmean}
is the squared norm of that mean. The probability
of a coincidence of the primes $p(w)$ is at most $\binom N2$
times the maximum in the hypothesis. The average
has modulus at most $1/4$, so its conditional
expectation given no collision changes by $o(1)$.
For late lists this is below $1/(32M^2)$,
and some collision-free selection works.
\end{proof}

The second lemma is useful only if the common-vector
data and identifications survive selection with the
specified residuals. Even independent random variables in
the source spaces give no guarantee. For example
take independent fair signs $\phi_j$ and map each
one by an isometry $T_j$ of its mean-zero
one-coordinate space to the same unit vector
$u\in E$. Use the identity embeddings, $P$ the
projection onto $u^\perp$, $r=1$, $l=-2$ and
$P_c=(1,1,-cu)$ for $0<c<1$. The volume bound
holds exactly. For any test of one sign,
$Tf_U=(\int_U\phi\,d\mu)u$, so both sides of
\eqref{eq:pairlow} are $2c\int_U\phi\,d\mu$
apart from the allowed error. But $Q_j=u/2$
for every $j$, and the residual average is $1/4$.
Neither the group averaging on the target space nor
the weighted bound follows from this law of the $\phi_j$.

\paperpart{A geometric sign and a finite test}\label{part:sign}
\section{A geometric sign and its consequences}\label{sec:geometric}

\sectionopening{In this section, we show that positivity of the matrix
\eqref{eq:H} on the supported levels is equivalent to unit moduli of the
parameters (Theorem~\ref{thm:sign}, Subsection~\ref{c04:sign}), rewrite
\eqref{eq:H} through consecutive power sums (Lemma~\ref{c04:lem-powergram},
Subsection~\ref{c04:powersums}), and reduce temperedness in degree two to a
sign in degree three by cyclic base change and the adjoint lift
(Theorem~\ref{thm:replace}, Subsection~\ref{c04:basechange}). We then express
this sign by a kernel on lattices (Subsection~\ref{sec:incidence}), show by a
local example that the Hecke equations alone do not give it
(Proposition~\ref{prop:tree}, Subsection~\ref{sec:tree}), reduce it to a
statement on primitive classes (Lemma~\ref{lem:scalar},
Subsection~\ref{c04:primitive}), and construct the lattice group, the
periodic path and the interval of eigenvalues
(Subsections~\ref{sec:arithloop} and~\ref{sec:bloch}) used in
Sections~\ref{sec:divisors} and~\ref{sec:finitetest} and in
Part~\ref{part:intersection}.}

\subsection{Higher degrees from a sign on a matrix}\label{c04:sign}

\sectionopening{In this subsection, we prove the identity \eqref{eq:H}
(Lemma~\ref{c04:lem-H}), show that positivity of $(H_{yx})$ on the supported
levels is equivalent to $|\alpha_i|=1$ for all $i$
(Theorem~\ref{thm:sign}), and compute its signature
(Corollary~\ref{cor:latsignature}). This algebraic form of the positivity
argument works on a subset of levels and allows multiple roots. The matrix
\eqref{eq:H} is realized geometrically in Proposition~\ref{prop:lathecke}.}

For $\alpha\in(\C^\times)^m$
let $e_d=e_d(\alpha)$, $e'_d=e_d(\alpha^{-1})$, and put
$e_0=e'_0=1$. Denote omission of entry $i$ by a hat. For $0\le x,y<m$
set
\begin{equation}\label{eq:H}
 H_{yx}=\sum_i e_x(\alpha_{\widehat i})e_y(\alpha_{\widehat i}^{-1})
       =\sum_{\ell=0}^{\min(x,y)}(m-x-y+2\ell)e_{x-\ell}e'_{y-\ell}.
\end{equation}

\begin{lemma}\label{c04:lem-H}
For $0\le x,y<m$ the two expressions for $H_{yx}$ in \eqref{eq:H} are equal.
\end{lemma}

\begin{proof}
Let $P(X)=\prod_i(1+\alpha_i X)$ and
$Q(Y)=\prod_i(1+\alpha_i^{-1}Y)$. Multiplying the generating function
of the first expression by $1-XY$ gives
$mPQ-XP'Q-YPQ'$, since
\[
 \frac{1-XY}{(1+\alpha_i X)(1+\alpha_i^{-1}Y)}
   =1-\frac{\alpha_i X}{1+\alpha_i X}
       -\frac{\alpha_i^{-1}Y}{1+\alpha_i^{-1}Y}.
\]
Expand $(1-XY)^{-1}$ and take coefficients.
\end{proof}

\begin{theorem}\label{thm:sign}
Suppose $|e_m|=1$. Let $(N_j)_{j\in\Z}$ be nonnegative, not identically
zero, with
\[
          e_dN_j=\overline{e'_d}\,N_{j+d}
                   \qquad(1\le d\le m,\ j\in\Z).
\]
For $T=\{0\le x<m:N_{x+1}>0\}$ the matrix $(H_{yx})_{x,y\in T}$
is positive semidefinite if and only if all $|\alpha_i|=1$.
\end{theorem}
\begin{proof}
\proofstep{Periodicity} Since $\overline{e'_m}=e_m\ne0$, the sequence has period $m$.
Summation over one period and positivity of its sum give
$e_d=\overline{e'_d}$ for all $d$. Thus the multiset of roots is
invariant under $\alpha\mapsto1/\bar\alpha$. Each $d$ with $e_d\ne0$
is a period, so $g=\gcd\{d\ge1:e_d\ne0\}$ is a period as well.
It divides $m$, and $T$ contains a complete progression
$a+gk$, $0\le k<m/g$, for some $0\le a<g$.

\proofstep{Interpolation} Write $z_i=\alpha_i^g$. Dividing $P(X)$ by $1+\alpha_i X$ gives
\[
 e_{a+gk}(\alpha_{\widehat i})
  =(-\alpha_i)^a R_k(z_i),\qquad
 R_k(Z)=\sum_{j=0}^k(-1)^{gj}e_{g(k-j)} Z^j .
\]
The corresponding formula for inverse entries has prefactor
$(-\alpha_i^{-1})^a$ and polynomial value $\overline{R_k(1/\bar z_i)}$.
The prefactors cancel. As the $R_k$ form a triangular basis of the
polynomials of degree $<m/g$, positivity on these indices implies
\[
        \sum_i R(z_i)\overline{R(1/\bar z_i)}\ \ge0
            \qquad(\deg R<m/g).
\]
There are at most $m/g$ distinct nodes $z_i$, because
$\prod_i(X-\alpha_i)$ is a polynomial in $X^g$. If a node is off the
unit circle its reciprocal conjugate is a distinct node. Interpolate
$R$ with values $1,-1$ on that pair and zero at the other distinct nodes.
The sum is the negative of the total multiplicity on the pair, a
contradiction.

\proofstep{The converse} With all moduli one the first expression of
\eqref{eq:H} is a Gram matrix.
\end{proof}

\begin{corollary}\label{cor:latsignature}
Under the hypotheses of Theorem~\ref{thm:sign}
let $r$ be the number of supported residue classes
of indices $x$ modulo $g$. Among the distinct
values $\alpha_i^g$, let $u$ denote the number
on the unit circle and $b$ the number of pairs
off it under $z\mapsto 1/\bar z$. Then the
numbers of positive, negative and zero eigenvalues
of the supported matrix are, respectively,
\[
                r(u+b),\qquad rb,\qquad
                         r(m/g-u-2b).
\]
In particular it suffices to prove positivity
on a single supported residue class.
\end{corollary}
\begin{proof}
Each supported residue class is a full progression
as above. By the second formula in \eqref{eq:H}
a nonzero term requires $g\mid x-\ell$ and
$g\mid y-\ell$, so distinct progressions are
orthogonal. On each progression the polynomial
calculation gives the same form. Evaluation
at the $u+2b$ distinct nodes is surjective by
interpolation, with kernel of dimension
$m/g-u-2b$. In evaluation coordinates each
unit node contributes a positive square with
coefficient its multiplicity. The multiplicities
on a paired set agree, since taking the $g$th
power commutes with reciprocal conjugation.
Such a pair contributes its common multiplicity
times $\xi\bar\eta+\eta\bar\xi$, one positive
and one negative direction by using the sum
and difference. This proves the count, also
when only one residue class is supported or
all nodes coincide.
\end{proof}

The assertion persists if $(H_{yx})$ is replaced by
$\Lambda H\Lambda$ with $\Lambda$ real diagonal and invertible, by
Sylvester's law of inertia. In the geometric
application one can thus choose a negative
eigenvector of the rescaled matrix supported on
a single progression. The restriction equations
hold also on the other supported progressions,
where both sides vanish. This avoids any division
by a level norm and allows distinct positive
norms on different progressions.

For a spherical unitary component the relation on symmetric functions
also follows from duality. In this case one can take $N_j=1$ to test all
levels. The formulation with varying norms is useful when Hecke maps
shift a grading and adjointness gives exactly the displayed relation.
Proposition~\ref{prop:lathecke} below realizes the signed
intersection matrix, up to congruence by nonzero diagonal
weights, as \eqref{eq:H} on these levels.

Positivity of the norms $N_j$ does not imply the sign: for $R>1$ the
parameter $\alpha=(R,1,R^{-1})$ satisfies every norm relation with
$N_j=1$, but $|\alpha_1|=R\ne1$.

A proof restricted to residue cardinalities $q=p^f$ with $f>1$ would
also need a transfer step. If a comparison at an inert quadratic place
gives unit moduli for the multiset $\{\alpha_i^2\}$, this proves the
original assertion by taking square roots of absolute values.

A weaker
sufficient transfer would give
\[
          \Bigl|\sum_i\alpha_i^{2j}\Bigr|\le m\qquad(j\ge1).
\]
Indeed the series
\[
 \sum_{j\ge1}\Bigl(\sum_i\alpha_i^{2j}\Bigr)X^j
        =\sum_i\frac{\alpha_i^2X}{1-\alpha_i^2X}\qquad(X\text{ near }0)
\]
is then analytic in $|X|<1$. A modulus exceeding one
would give a pole inside that disc, since equal terms reinforce each
other. Use $|e_m|=1$ to conclude. Neither transfer follows from formal
squaring of the parameters.

\subsection{The equivalent sign for consecutive power sums}\label{c04:powersums}

\sectionopening{In this subsection, we write the matrix \eqref{eq:H} of a
multiset invariant under reciprocal conjugation in terms of the matrix $C$ of
consecutive power sums (Lemma~\ref{c04:lem-powergram}), and show by an
example in degree three that a positive pairing obtained by analytic
continuation does not give the sign of Theorem~\ref{thm:sign} at $s=0$.}

Put
\[
       C_{yx}=\frac1m\sum_{i=1}^m\alpha_i^{x-y},
      \qquad V_{jx}=
      \begin{cases}(-1)^j e_{x-j}&0\le j\le x,\\
                     0&j>x ,
      \end{cases}\qquad 0\le x,y,j<m .
\]
\begin{lemma}\label{c04:lem-powergram}
If the multiset $\{\alpha_i\}$ is invariant under reciprocal conjugation,
then
\begin{equation}\label{eq:powergram}
                      H=m V^* C V .
\end{equation}
In particular positivity of $H$ on all levels is equivalent to positivity
of $C$.
\end{lemma}

\begin{proof}
Divide $\prod_i(1+\alpha_i z)$ by $1+\alpha_i z$ and compare
coefficients to get $e_x(\alpha_{\widehat i})=\sum_j V_{jx}\alpha_i^j$.
For inverse parameters $e'_r=\bar e_r$, giving the conjugate
coefficient matrix. This proves \eqref{eq:powergram}. The diagonal entries of
$V$ are signs, so positivity of $H$ on all levels is equivalent to that
of the matrix $C$ of consecutive power sums.
\end{proof}

In degree three the upper
left blocks of $C$ and $V$ are
\[
     \begin{pmatrix}1&a/3\\ \bar a/3&1\end{pmatrix},
      \qquad
     \begin{pmatrix}1&a\\0&-1\end{pmatrix}
                    \quad (a=e_1).
\]
Thus $V(-2a/3,1)^{\mathsf t}=(a/3,-1)^{\mathsf t}$.
If $C_{yx}=\int\overline{Y_y}Y_x$ for functions $Y_j$, the required
test is precisely $\int|Y_1-(a/3)Y_0|^2\ge0$.

Care is necessary if the pairings are defined by continuation.
For $P(z)=\prod_i(1-\alpha_i z)$ and $t=q^{-s}$ define
\[
   1+\sum_{j\ge1} F_j(t) z^j
         =1+\frac{P(tz)/P(z)-1}{1-t^m}.
\]
At $t=1$ the nonconstant part is $-zP'(z)/(mP(z))$, giving the
positive-index coefficients of $C$.

In degree three the first
off-diagonal value in the corresponding deformation is
\[
               t F_1(t)=\frac{a}{t+1+t^{-1}} .
\]
With diagonal entries one, positivity of this $2\times2$ matrix
for all $s>1$ is equivalent to $|a|\le q+1+q^{-1}$ by taking $s\downarrow1$.
At $s=0$ it is equivalent to $|a|\le3$. With
$\alpha=(R,1,R^{-1})$, $1<R<\sqrt q$, the first inequality holds
and the second fails. Hence even an analytic family with the right
power sums at the endpoint and a genuine positive pairing on the
original real interval needs an additional argument for the sign
at zero.

\subsection{A reduction using cyclic base change and the adjoint lift}\label{c04:basechange}

\sectionopening{In this subsection, we show that the transfer needed for the
spherical conclusion of Theorem~\ref{thm:sign} can be made with classical
cyclic base change, and that in degree two the adjoint lift reduces even
ramified finite places to a spherical problem in degree three
(Theorem~\ref{thm:replace}). The remaining degree-three test is a single
trace bound (Corollary~\ref{cor:minor}), studied in
Subsections~\ref{sec:incidence}--\ref{sec:bloch} and
Section~\ref{sec:divisors}.}

\begin{theorem}\label{thm:replace}
Fix $N\ge3$ and a prime $p$. Suppose that over every number field, for each degree
$3\le m\le N$ and each spherical finite place $w\mid p$ of absolute residue degree $f(w|p)>1$,
the Satake parameters of every member of $\cA_m$ satisfy the positivity
hypothesis of Theorem~\ref{thm:sign} for some nonzero sequence of level
norms as there. Then over every number field every spherical finite
component at a place above $p$ in degrees $\le N$ is tempered. Every finite component in degree
two at a place above $p$ is tempered as well. For the latter conclusion one needs only the
degree-three hypothesis.

Unconditionally (without the above hypothesis): if $\bpi\in\cA_2$ over
any number field has a nontrivial self-twist, then $\bpi_v$ is tempered
at every finite place $v$.
\end{theorem}

By Theorem~\ref{thm:sign}, for unitary generic spherical components the
positivity hypothesis holds exactly when all Satake parameters have modulus
one (the norm relation holds with $N_j\equiv1$). So the hypothesis is
precisely spherical temperedness in degrees $3,\dots,N$ at places above $p$ of absolute
residue degree greater than one, over every number field.

The content of the theorem is the transfer to places of
residue degree one and, in degree two, to all finite places. The proof
proceeds in this order: degree two at places of residue degree greater than
one, then degrees $3,\dots,N$ at all spherical places, then degree two at all
finite places. Degree one is trivial.
\begin{proof}
\proofstep{Self-twists} We first prove the unconditional assertion. Let $\bpi\in\cA_2$ and let $v$
be any finite place. If it has a nontrivial self-twist, the character is
quadratic by the central character. The theorem of Labesse and Langlands \cite{LL}, recalled in
\cite[\S3.7 and Remark 9.9]{GJ}, gives a Hecke quasi-character $\Omega$ of the
corresponding quadratic extension. At a split place the two characters
are the two components of $\Omega$, and at a nonsplit place the parameter
is induction from the local quadratic extension.

The modulus of any Hecke quasi-character is a real power
of the idele norm. Indeed the norm-one idele class group is compact
\cite[p.~171, 4.4]{Milne}, so its image in $\R_{>0}$ is trivial.
The norm has a continuous section from one archimedean place and
continuous characters $\R_{>0}\to\R_{>0}$ are real powers by taking
logarithms. Write $\Omega=\Omega_0|\cdot|^t$ with $\Omega_0$ unitary.
In the split case the two norm twists have the same exponent.
In the nonsplit case the Weil norm restricts to the Weil norm of the
extension, so induction commutes with this twist. Induction of a unitary
character across an index-two subgroup is unitary by the norm on the
two coset coordinates. Thus the determinant has absolute value
$|\cdot|^{2t}$, forcing $t=0$ by central unitarity. These components are
tempered.

\proofstep{Degree two from degree three} Now suppose in addition that at $v$ degree-three spherical temperedness
is known for all unitary cuspidal representations.
If there is no nontrivial self-twist, \cite[Theorem 9.3(2)--(3)]{GJ}
gives a cuspidal adjoint lift to $\GL_3$ with trivial central character.
A nontempered component of $\bpi$ at our place would have inducing
characters $\chi|\cdot|^x,\chi|\cdot|^{-x}$ as in the proof of
Corollary~\ref{cor:two}. The local formula \cite[Proposition 3.3,
(3.3.4)--(3.3.9)]{GJ} gives the two ratios and the trivial character,
hence a spherical parameter
\[
                   |\cdot|^{2x}\oplus 1\oplus|\cdot|^{-2x}.
\]
By the unconditional bound $x\le7/64<1/4$, valid at every place including
ramified ones \cite[Definition 1 and
Theorem 1]{BB11}, no ratio of these characters is $|\cdot|^{\pm1}$, so the
induced representation is irreducible (the strict bound matters: at $x=1/4$ the generic constituent would have
the tempered parameter $\mathrm{sp}(2)\oplus1$), and the generic component of the
adjoint lift at this place is this spherical induced representation.
In particular ramification in $\chi$ has canceled. Its radius $2x>0$
contradicts the degree-three hypothesis at this place.

\proofstep{Places of residue degree one} By Theorem~\ref{thm:sign} and the preceding argument we now have
spherical temperedness in every degree through $N$ at all places above $p$ of
residue degree $>1$, in every number field. To remove the residue-degree
restriction fix $\bpi\in\cA_m$ spherical at $v$. Choose a quadratic
extension $E/F$ inert and unramified at $v$. For instance lift a monic
irreducible quadratic over the residue field to the integers of $F$.
Such a quadratic exists since only $q_v(q_v+1)/2$ of the $q_v^2$ monic
quadratics split. A root generates an extension of local degree two
and residue degree at least two by reduction, hence exactly two.
The global polynomial is irreducible already locally, giving the
asserted extension. The place of $E$ above $v$ again lies above $p$; the
adjoint lift and Theorem~\ref{thm:sign} are used at $v$ itself, so only
places above $p$ occur.

\proofstep{Cyclic base change} Apply Arthur--Clozel \cite[Ch.~III, Theorems 4.2(a)--(b), 5.1 and
Proposition 4.4(ii)]{AC}. This is a cyclic extension of prime degree.
The lift is cuspidal or a normalized induction of two Galois-conjugate
cuspidal representations of degree $m/2$. Its central character is the
original one composed with the norm. In the second case the real
exponents of the two central characters agree, since the idele norm is
Galois invariant. Their sum vanishes by unitarity of the product, so
both constituents have unitary central characters.

Strong lifting at the prescribed unramified place gives the spherical
Satake multiset $\{\alpha_{v,i}^2\}$ by \cite[Ch.~I, Theorem 6.2(d),
\S6.2 and Proposition 6.8 with the extension on pp.~59--60,
Ch.~III, (1.1), Definition 1.2]{AC}. Inertia remains trivial and the monodromy zero. Frobenius
maps to its square modulo inertia. In the induced case sphericity
forces sphericity of both inducing components. Indeed restriction of a
compact-invariant section to the identity gives a vector fixed by the
maximal compact of the Levi, and determines the section by Iwasawa
decomposition. Equivalently the unramified parameters concatenate.
The place above $v$ has absolute residue degree at least two.
Thus all the squared parameters have unit modulus, proving the desired
spherical bound. Apply the first part of the proof again at arbitrary
finite places above $p$ to finish degree two. For this last conclusion it suffices
to take $N=3$.
\end{proof}

\begin{corollary}[One minor in degree three]\label{cor:minor}
For the degree-two finite-place conclusion it suffices, over every
number field, to prove the following single test for spherical
degree-three unitary cuspidal components at places of residue degree
$>1$. Write $a=e_1(\alpha)$. Whenever $a$ is real and $a>3$, require
nonnegativity of the form \eqref{eq:H} on $(-2a/3,1,0)$.
Equivalently it suffices to prove $a\le3$ for real traces in this family.
\end{corollary}
\begin{proof}
The first two levels of \eqref{eq:H} give, by unitary duality,
\[
     \begin{pmatrix}3&2a\\2\bar a&3+|a|^2\end{pmatrix},
       \qquad \det=9-|a|^2 .
\]
For $a\ne0$ the norm relation forces period one, so both indices are
active. At real $a$ the displayed vector has value $3-a^2/3$.
A nontempered degree-two component without self-twist gives an adjoint
component with trace $1+q^{2x}+q^{-2x}>3$. If the place already has
residue degree $>1$ this is excluded. Otherwise use the quadratic
extension in Theorem~\ref{thm:replace} on the \emph{degree-three} lift.
It remains cuspidal since $3/2$ is not integral. Its trace upstairs is
$1+q^{4x}+q^{-4x}>3$. Relative to $q_{\rm up}=q^2$ the largest
difference of real exponents is again $4x\le28/64<1$, so the upstairs induced representation is
irreducible and spherical, as in the proof of Theorem~\ref{thm:replace}.
The self-twist case was settled unconditionally
in that theorem.
\end{proof}

On adjoint lifts with $a=1+q^{2x}+q^{-2x}$, $x\in\R$, one has
\[
                 a\le3\iff x=0 ,
\]
so the test of Corollary~\ref{cor:minor} is equivalent to temperedness
of the degree-two form at $v$. It is therefore of the same strength as the
conclusion, and no weaker geometric hypothesis is isolated.

For example, if a proposed intersection pairing in degree three has
matrix $p^{-2}DHD$ with $D=\operatorname{diag}(q,-pq,p^2)$, where $p$
is the residual characteristic, it suffices to prove its sign on
$D^{-1}v$, $v=(-2a/3,1,0)^{\mathsf t}$, since
\[
  \langle p^{-2}DHD\,D^{-1}v,D^{-1}v\rangle=p^{-2}\langle Hv,v\rangle .
\]
This reduces the geometric task to a single inequality, which it
does not prove.

Theorem~\ref{thm:replace} bypasses the critical-line ingredient for degree two
\emph{conditionally on the degree-three sign}. The proof of the sign
via Corollary~\ref{cor:latabsolute} and
Proposition~\ref{prop:latglobal} applies
Theorem~\textup{(X)} of Section~\ref{sec:shortwords}.

\subsection{The first two levels in degree three}\label{sec:incidence}

\sectionopening{In this subsection, we express the test of
Corollary~\ref{cor:minor} by a kernel on lattices of levels $1,2$
(Lemma~\ref{c04:lem-kernel} and \eqref{eq:building}), bound the incidence
operator $U$ (Proposition~\ref{prop:building}), and prove primitivity of
orbit sums from the section relations \eqref{eq:sec}
(Proposition~\ref{prop:primitive}). Subsection~\ref{sec:tree} shows that
these equations alone do not give the sign.}

Fix a nonarchimedean field with integers $\cO$, uniformizer
$\varpi$ and residue cardinality $q$ of characteristic $p$. Normalize
additive volume in three dimensions to give $\cO^3$ volume one.
For a full lattice $A$ put $\ell(A)=\log_q\operatorname{vol}(A)$.
Thus $\ell(\varpi A)=\ell(A)-3$. Write $A\prec B$ if $A\subset B$
with $[B:A]=q$. Put $D=q^2+q+1$. The lattices immediately above $A$
correspond to lines of $\varpi^{-1}A/A$, those immediately below to
planes of $A/\varpi A$. There are $D$ choices each way, by counting
nonzero vectors or covectors up to scaling.

On levels $1,2$ define the real symmetric kernel $K(A,B)$ to be zero
unless
\[
 \varpi(A+B)\subseteq A\cap B,\qquad
 \ell(\varpi(A+B))\le0<\ell(A\cap B).
\]
In the remaining cases put
\begin{align*}
 K(A,B)&=(-p)^{\ell(A)+\ell(B)-4}
          N(-\ell(\varpi(A+B)),\ell(A\cap B)-1),\\
 N(h,k)&=\sum_{j=0}^h
     (h+k+1-2j)q^{(j-h)(j-k-1)}
     \genfrac{[}{]}{0pt}{}{h+k+1}{j}_q ,
\end{align*}
where the last factor counts $j$-planes in a residue vector space of
dimension $h+k+1$. We take this formula as a definition. Identifying it
with any specific intersection product is a separate geometric step.

Let $U$ take functions on level two to level one by
$(Ug)(L)=\sum_{M\succ L}g(M)$. Its adjoint for counting measure is
$(U^*f)(M)=\sum_{L\prec M}f(L)$.

\begin{lemma}\label{c04:lem-kernel}
On levels $1,2$,
\begin{equation}\label{eq:kernel}
    K=
    \begin{pmatrix}
      3q^2p^{-2}I&-2qp^{-1}U\\
      -2qp^{-1}U^*&3q^2I+U^*U
    \end{pmatrix}.
\end{equation}
\end{lemma}

\begin{proof}
We have
\[
 N(2,0)=3q^2+D-D,\quad N(1,0)=2q,\quad
 N(1,1)=3q^2+D,\quad N(0,0)=1 .
\]
We have $\ell(A\cap B)\le\min(\ell(A),\ell(B))$, with
equality exactly for containment. Thus if either level is one, the
condition forces equality or incidence. For two distinct lattices of
level two, the only possible positive intersection level is one.
This gives a unique common lower neighbor. Conversely any common lower
neighbor is that intersection and is killed modulo itself by $\varpi$
on both lattices. Also $\ell(A+B)=\ell(A)+\ell(B)-\ell(A\cap B)=3$
by the quotient isomorphism. Equal lattices of level two have $D$ common
lower neighbors.
\end{proof}

The identity \eqref{eq:kernel} holds as an operator identity
on a quotient if the kernel is summed over lifts with multiplicities,
since the same multiplication counts paths of length two.
For the inner products on a quotient take trivial lattice
stabilizers, as in Section~\ref{sec:latembed}. Reversing the
oriented edges then counts every incidence orbit once in each
direction, giving adjointness for the counting measures.
Use finite squared norms throughout this calculation.

Completing the square gives
\begin{equation}\label{eq:building}
 \langle K(f,g),(f,g)\rangle
   =\frac{3q^2}{p^2}\left\|f-\frac{2p}{3q}Ug\right\|^2
        +3q^2\|g\|^2-\tfrac13\|Ug\|^2 .
\end{equation}
Suppose the two levels come from a spherical Hecke eigenfunction $F$,
with $UF_2=qa F_1$ and $U^*F_1=q\bar a F_2$. Here $F_i$ is its
restriction to level $i$. Taking the upward direction for parameters
replaces $\alpha$ in \eqref{eq:hecke} by its inverse, so $a$ is the
upward trace. For a unitary component, where $\{\alpha_i^{-1}\}=\{\bar\alpha_i\}$,
this convention has no effect on $|a|$, and the pair of relations above holds.

If $a\ne0$,
adjointness gives $\|F_1\|=\|F_2\|$. For $g=F_2$ and $f=2paF_1/3$ we have
$f=\frac{2p}{3q}Ug$, so \eqref{eq:building} gives
\[
 \langle K(f,g),(f,g)\rangle=\frac{q^2}{3}\,(9-|a|^2)\,\|F_2\|^2 ,
\]
which has the sign of $9-|a|^2$ if $\|F_2\|>0$.
Thus the single test above amounts to an incidence bound for this
eigenfunction.

\begin{proposition}\label{prop:building}
On all lattices, $U$ has norm at most $3q$ on square summable functions,
also with Hilbert space coefficients. On a finite quotient with the
ordinary scalar incidence counts its norm is $D>3q$.
\end{proposition}
\begin{proof}
Use the coordinate flag $V_i=\langle e_1,\ldots,e_i\rangle$ and
write $\varpi^{b_i}\cO$ for the image of $A\cap V_i$ on the $i$th
coordinate. Lifting generators successively gives an upper triangular
basis of $A$. Set $w(A)=q^{b_3-b_1}$. In the induced basis a line of
$\varpi^{-1}A/A$ with last nonzero coordinate $i$ gives a superlattice
with $b_i$ decreased by one. Indeed one replaces the $i$th basis
vector by the chosen lift with $i$th coefficient $\varpi^{-1}$.
There are $q^{i-1}$ such lines, each multiplying $w$ by $q^{2-i}$.
For a sublattice take a defining covector modulo $\varpi$ with first
nonzero coordinate $i$. Subtract multiples of the $i$th basis vector
from the later vectors and multiply that vector by $\varpi$. Only
$b_i$ increases by one. There are $q^{3-i}$ choices with multiplier
$q^{i-2}$. Thus
\[
     \sum_{M\succ L}w(M)=3q w(L),\qquad
     \sum_{L\prec M}w(L)=3q w(M).
\]
For finitely supported $g$, Cauchy--Schwarz gives
\[
  \sum_L\|Ug(L)\|^2\le
     \sum_L 3q w(L)\sum_{M\succ L}\frac{\|g(M)\|^2}{w(M)}
                    =(3q)^2\sum_M\|g(M)\|^2 .
\]
Truncation proves the assertion for square summable $g$. On a finite
quotient with $D$ incidences in each direction the constant functions
give norm $D$ and the same argument with weight one gives the reverse
bound. Finally $D-3q=(q-1)^2>0$.
\end{proof}

A nonzero periodic function on infinitely many copies of a finite
quotient has infinite squared norm upstairs. Moreover the flag weight
need not descend. The constant example is nongeneric and is no
counterexample for cusp forms. It demonstrates why a proof of
\eqref{eq:building} with nonnegative left side on the universal set of
lattices alone does not give the automorphic sign.

\subsubsection*{Primitivity from the section relations}

We next give a degree-three test for primitivity that does not use the
sign. Let $\Gamma\subset\SL_3$ of the local field act freely on
the lattices with finitely many orbits on each level. Let $\rho$ be a
representation of $\Gamma$ on a complex vector space $V$.
Let $F(\gamma A)=\rho(\gamma)F(A)$ be a $V$-valued function on lattices.

Use upward parameters $\alpha_1,\alpha_2,\alpha_3\ne0$ and set
\[
             a=\sum_i\alpha_i,\qquad b=\sum_i\alpha_i^{-1},
                     \qquad d=\prod_i\alpha_i.
\]
Assume the eigenvalue equations
\[
 \sum_{\substack{B\supseteq A,\ [B:A]=q^j\\ \varpi B\subseteq A}}F(B)
      =\eta^{\rm up}_jF(A),\qquad
 \sum_{\substack{B\subseteq A,\ [A:B]=q^j\\ \varpi A\subseteq B}}F(B)
      =\eta^{\rm down}_jF(A)\qquad(j=1,2),
\]
with
\[
\begin{array}{c|cc}
 &j=1& j=2\\ \hline
 \eta^{\rm up}_j& qa & qdb\\
 \eta^{\rm down}_j& qb & qa/d .
\end{array}
\]
These are exactly \eqref{eq:hecke} for the two orientations, since
$e_2(\alpha)=db$. Assume
\begin{equation}\label{eq:generic}
                \alpha_i/\alpha_j\ne q\qquad(i\ne j).
\end{equation}
When $\alpha$ is the Satake parameter of a unitary generic component,
\eqref{eq:strict} gives $|\alpha_i/\alpha_j|<q$, hence this condition.

For an edge $A\prec A'$ let $\Delta_{A,A'}:V\to W_0$ be a linear
map to a fixed complex vector space, with
$\Delta_{\gamma A,\gamma A'}\rho(\gamma)=\Delta_{A,A'}$.
Assume maps entering level one and maps leaving level three vanish.
At $A$ the incoming edges are indexed by planes $H$ of $A/\varpi A$,
and outgoing edges by lines $P$ via $P=\varpi A'/\varpi A$.
Write their maps as $\Delta^-_H,\Delta^+_P$.
At each of the levels $1,2,3$ assume one of the two expressions
\begin{equation}\label{eq:sec}
 \Delta^-_H+\lambda\sum_{P\subset H}\Delta^+_P,\qquad
 \sum_{H\supset P}\Delta^-_H+\lambda\Delta^+_P
\end{equation}
is independent of $H$, respectively $P$, with the choice of expression
and the nonzero scalar $\lambda$ fixed on that level. The common value
may depend on $A$.

\begin{proposition}\label{prop:primitive}
Suppose $C_A:V\to W_0$ is a linear combination of the sum of the
incoming maps and the sum of the outgoing maps, with coefficients
depending only on the level. Under the stated assumptions
\[
                \sum_{[A]:\,\ell(A)=i} C_A(F(A))=0
                        \qquad (i=1,2,3),
\]
where brackets denote $\Gamma$-orbits.
\end{proposition}
\begin{proof}
\proofstep{Constancy of the edge maps} Each plane contains $q+1$ lines, each line lies in $q+1$ planes, and
two distinct planes meet in one line. Dually two distinct lines
determine one plane. Consequently, if maps $\delta_P$ on the lines satisfy
$\sum_{P\subset H}\delta_P=\sigma$ for every plane $H$, then for every line $P$
\[
 (q+1)\sigma=\sum_{H\supset P}\ \sum_{P'\subset H}\delta_{P'}
      =q\,\delta_P+\sum_{P'}\delta_{P'} ,
\]
so $\delta_P$ is independent of $P$. The same holds dually. By the endpoint conditions
and \eqref{eq:sec},
\[
           \Delta_{L,M}=X_L,\qquad \Delta_{M,N}=Y_N
        \qquad(L\prec M\prec N,\ \ell(L)=1).
\]
At $M$ of level two, the first alternative of \eqref{eq:sec} now reads
\begin{equation}\label{eq:flag}
       X_L+c\sum_{N\succ M,\,\varpi N\subseteq L}Y_N=T_M
                    \qquad (L\prec M)
\end{equation}
with $c=\lambda$. In the second alternative, summing over the lines
in a plane and dividing by $q$ gives \eqref{eq:flag} with
$c=\lambda/q$, after moving the sum of all incoming maps to the right.
Summing \eqref{eq:flag} over the planes through a fixed line gives
\[
   qcY_N+\sum_{L\prec M,\,\varpi N\subseteq L}X_L=T'_M,\qquad
      T'_M=(q+1)T_M-c\sum_{N\succ M}Y_N.
\]

\proofstep{Orbit sums} Denote by $x,y,t,t'$ the sums of $X_L(F(L)),Y_N(F(N)),T_M(F(M))$
and $T'_M(F(M))$ over orbits at the respective levels. In summing over
orbits of incident pairs one may fix one vertex representative and sum
over all its neighbors, since stabilizers are trivial. This also works
for flags. Summing \eqref{eq:flag} applied to $F(M)$ and then to $F(L)$,
and using the two identities with $T'_M$, gives
\begin{align*}
 D t&=qa x+c(q+1)qb y,& qb t&=D x+c(q+1)qa y/d,\\
 t'&=(q+1)t-cqb y,& qa t'&=cqD y+(q+1)qd b x .
\end{align*}
For the first identity there are $q+1$ planes through the specified
line at $M$. For the second and fourth, a pair $(L,N)$ with
$\varpi N\subseteq L\subseteq N$ occurs $q+1$ times, once for each
line of $N/L$. In the fourth identity apply the formula for $T'_M$
to $F(N)$ before summing.

\proofstep{The determinant} After eliminating $t,t'$, the vector $(x,cy)^{\mathsf t}$
lies in the kernel of the matrix
\[
 \begin{pmatrix}
 q^2ab-D^2 &(q+1)q(qb^2-Da/d)\\
 (q+1)(qa^2-Ddb)&q^2ab-D^2
 \end{pmatrix}.
\]
Its determinant is
\begin{equation}\label{eq:flagdet}
                      D\prod_{i\ne j}(1-q\alpha_i/\alpha_j).
\end{equation}
To verify the factorization put $s=ab$, $h=a^3/d+db^3$ and
$z_{ij}=\alpha_i/\alpha_j+\alpha_j/\alpha_i$ for $i<j$.
Their elementary symmetric functions are
\[
        s-3,\quad h-5s+3,\quad s^2-2h+4s-1 .
\]
Indeed a product of two sharing $i$ equals
$\alpha_i^3/d+d/\alpha_i^3$ plus the remaining $z$. Summing uses
$\sum_i\alpha_i^3=a^3-3adb+3d$ and its inverse counterpart.
The product of all three equals
$(a^2-2db)(b^2-2a/d)-1$ by expansion.
Writing $r=1+q^2$, the determinant expands to
\begin{align*}
 &(q^2s-D^2)^2-q(q+1)^2(q^2s^2-qDh+D^2s)\\
 &\qquad=D\{r^3-qr^2(s-3)+q^2r(h-5s+3)-q^3(s^2-2h+4s-1)\}.
\end{align*}
The braces are $\prod_{i<j}(r-qz_{ij})$, proving \eqref{eq:flagdet}.

\proofstep{Conclusion} Thus $x=y=0$ by \eqref{eq:generic}. The endpoint sums are multiples
of $D x,D y$. At the middle level the two incident sums evaluated on
$F(M)$ and summed over orbits are $qa x,qb y$ by the eigenvalue
equations. All vanish as required.
\end{proof}

If $C_A$ represents the first Chern operation on an indexed cycle, the
proposition proves primitivity of the orbit sum from the section
relations. It does not prove those relations for an actual family of
cycles or the sign on the resulting primitive subspace. In particular
\eqref{eq:generic} holds even for $(R,1,R^{-1})$ with $1<R<\sqrt q$,
where the two-level sign fails.

\subsection{A local obstruction even with unit vectors}
\label{sec:tree}

\sectionopening{In this subsection, we construct, for the parameters
$(R,1,R^{-1})$ with $1<R<\sqrt q$, a unitary representation of $\GL_3$ with
an equivariant family of unit vectors satisfying the generic Hecke equations,
for which \eqref{eq:building} is negative (Proposition~\ref{prop:tree}). The
construction shows what additional structure the global problem of
Subsection~\ref{sec:incidence} requires.}

\begin{proposition}\label{prop:tree}
For every $1<R<\sqrt q$ there is a unitary action of
$\GL_3$ of the local field on a Hilbert space and an equivariant
assignment of unit vectors $A\mapsto v_A$ to all full lattices
such that $v_{\varpi A}=v_A$ and
\[
     \sum_{B\succ A}v_B=q(1+R+R^{-1})v_A
                         =\sum_{B\prec A}v_B .
\]
Consequently even equivariance, boundedness and the generic
Hecke equations in a Hilbert space do not suffice for the
sign in \eqref{eq:building}.
\end{proposition}
\begin{proof}
\proofstep{A kernel in two dimensions}
The homothety classes of full lattices in a plane form a
$(q+1)$-regular tree with adjacency given by index $q$.
Indeed relative to a root lattice $L$ there is a unique
representative inside $L$ and outside the set of sublattices
of $\varpi L$. In a suitable basis of $L$ this representative
is generated by $e_1,\varpi^n e_2$ with $n\ge0$. To obtain the
basis extend a primitive vector in the representative to a basis
and project onto the second coordinate. The index $q^n$ fixes
$n$. Of the $q+1$ index-$q$ sublattices, if $n>0$ just the
one with generators $\varpi e_1,\varpi^n e_2$ goes to $n-1$
after scaling. The others go to $n+1$, and at $n=0$ all go
to one. Distinct sublattices of the same index cannot be
homothetic. This gives connectedness and excludes cycles, by
considering a vertex of largest $n$ in a proposed cycle.

Set $\lambda=\sqrt q(R+R^{-1})<q+1$,
$t=\lambda/(q+1)$. There is a family of real unit vectors
$u_x$ on this tree with neighbor sum $\lambda u_x$ and with
inner product a function $\kappa$ of distance. At the root
take any unit vector and give its $q+1$ successors mean
$t u_{\rm root}$, adding a regular simplex in a new
orthogonal space to give them norm one. Such a simplex with
$s\ge2$ vertices is obtained by subtracting the common mean
from the $s$ coordinate vectors and rescaling.
If $y$ has parent $x$ and $\langle u_y,u_x\rangle=t$, use
for its $q$ successors the mean
\[
         b=(\lambda u_y-u_x)/q,\qquad
         \|b\|^2=(\lambda^2-2\lambda t+1)/q^2<1
\]
and again add a simplex in a fresh orthogonal space.
The last inequality follows by substituting $\lambda=(q+1)t$.
The inner product with $u_y$ is $t$. Distinct siblings have
inner product $(\lambda t-1)/q$ both at the root and elsewhere,
by taking their inner products with their sum.

In fact $\kappa(0)=1$, $\kappa(1)=t$, and
$q\kappa(n+1)=\lambda\kappa(n)-\kappa(n-1)$ for $n\ge1$.
For a newly added successor, the path to a previous vertex other
than its parent or sibling passes through the parent and
grandparent. The added simplex is orthogonal to that previous
vector. Taking the inner product with the mean gives the
recursion by induction in the order of construction, including
other successors added at that depth in earlier families.
The sibling calculation is precisely the required value for
distance two. This proves the assertion and makes the kernel
independent of the root and the basis.

\proofstep{Integration over planes}
For a rank-three lattice $A$ let $\mu_A$ be the probability
distribution of the plane $U=\ker\xi$ for a covector chosen
with normalized additive Haar measure on
$A^\vee\setminus\varpi A^\vee$, where
$A^\vee=\{\xi:\xi(A)\subset\cO\}$. Fix a reference lattice
$A_0=\cO^3$. For a covector $\xi$ primitive on $A_0$ with
kernel $U$, define $k$ by $\xi(A)=\varpi^{-k}\cO$. Then
\[
        w_A(U)^2=\frac{d\mu_A}{d\mu_{A_0}}(U)
                                  =q^{\ell(A)-3k},
                   \qquad w_A(U)>0 .
\]
Indeed $k$ is unchanged by multiplying $\xi$ by a unit. On
each level set of $k$ rescale the primitive covectors by
$\varpi^k$ to get precisely those primitive on $A$ with
kernels there. The Jacobian is $q^{-3k}$ and the dual lattice
volume is $q^{-\ell(A)}$ for the reference dual volume one.
The common primitive proportion $1-q^{-3}$ cancels.

\proofstep{The kernel $K_0$} Use the kernel on rank-three lattices
\[
    K_0(A,B)=\int w_A(U)w_B(U)
       \kappa\big(\operatorname{dist}([A\cap U],[B\cap U])\big)
                                      \,d\mu_{A_0}(U).
\]
The integrand is measurable. For instance the distance can be
read from the least powers giving mutual containments of the
two plane lattices up to scaling. Testing
$A\cap\ker\xi\subseteq\varpi^a B$ is a closed condition on
each clopen set where $k$ is fixed. Indeed there, rescale the
covector to be primitive on $A$, choose one unit coordinate
in a basis of $A$ and solve for it to give a continuous basis
of the kernel lattice. The distance is the difference of the
two elementary divisor exponents, as proved in the tree
description. The integral converges by Cauchy--Schwarz since
$|\kappa|\le1$ and each $w_A$ has squared integral one.

By pointwise positivity of the tree kernel $K_0$ is positive
semidefinite with diagonal one. It is invariant under the linear
group. In fact a linear change of variables pushes $\mu_A$ to
$\mu_{gA}$ by the inverse transpose on covectors. One may use
the pushed-forward reference measure in the integral since a
change of reference multiplies the two square-root densities by
factors whose product exactly compensates for the measure change.
The tree distance is unchanged. Homothetic $A$ give identical
functions $K_0(A,\cdot)$.

\proofstep{The Hecke equations} For each plane use an $\cO$-basis of $A$ adapted to the
kernel of a primitive covector on $A$. Of the $D$ index-$q$
enlargements, the $q+1$ in the kernel plane modulo $\varpi$
enlarge $A\cap U$ by the $q+1$ tree neighbors, leaving the
covector image unchanged. The ratio of square-root densities
is $\sqrt q$. The other $q^2$ leave the intersection unchanged
and enlarge the image by index $q$, giving ratio $q^{-1}$.
In the reverse direction one index-$q$ sublattice, defined
by the kernel plane modulo $\varpi$, has unchanged intersection
and ratio $q$. Each line in that plane is the intersection
with $q$ other hyperplanes, giving its tree neighbor $q$
times with ratio $q^{-1/2}$. These statements also follow
by taking the index as the product of the indices on kernel
and image. The tree neighbor identity now gives
$q+\sqrt q\lambda$ times $K_0(A,\cdot)$ in both directions.

Take the Hilbert space completion of the vector space on
lattice symbols with Gram matrix $K_0$ modulo its null space.
The group permutes the symbols isometrically. The action is
continuous since each symbol has open stabilizer and their span
is dense. These identities for $K_0$ give the asserted vector identities.

\proofstep{The negative value} Restriction to any freely acting group with finite quotients
at each level gives a Hilbert space of equivariant functions
with norm squared the sum over orbit representatives. In this
norm the incidence maps are adjoints by summing over edge
orbits. Now $a=1+R+R^{-1}>3$, $F_i(A)=v_A$ on the two levels
has nonzero finite norm, and $\alpha=(R,1,R^{-1})$ satisfies
\eqref{eq:generic} since $R^2<q$. Taking $g=F_2$ and
$f=2pa F_1/3$ gives a strictly negative value in \eqref{eq:building}.
\end{proof}

This construction supplies no cusp form or scalar coefficient
system with the additional arithmetic and geometric structure.
It explains why replacing those ingredients just by an equivariant
Hilbert space cannot establish the sign.

\subsection{The sign as a problem about primitive classes}\label{c04:primitive}

\sectionopening{In this subsection, we reduce the sign step to a statement
on primitive classes with variable coefficients. Lemma~\ref{lem:scalar}
gives positivity of a Hermitian matrix from a set $L$ of parameters closed
under addition, and Lemma~\ref{c04:lem-nodata} shows how the condition on
positive even integers follows from a vanishing statement. This statement is
\eqref{eq:vanish} of Subsection~\ref{sec:conic}, and the interval in $L$
comes from Proposition~\ref{prop:interval}.}

In a proposed
intersection calculation the coefficient of a cycle may itself be a
function on a probability space. Primitivity means that multiplication
by the first Chern class of the chosen polarization kills the cycle.
The following lemma isolates the
linear algebra of an approach using products and restrictions. Only
even integer parameters are needed.

\begin{lemma}\label{lem:scalar}
Let $B$ be a Hermitian matrix. Suppose a subset $L\subset\R$ satisfies
the following assumptions.
\begin{enumerate}
\item $L$ is closed under addition and contains a nonempty open interval.
\item For each negative eigenvalue $b$ of $B$ there is a $c>0$ with
$b/(b-c)\in L$.
\item $L$ contains no positive even integer.
\end{enumerate}
Then $B$ is positive semidefinite.
\end{lemma}
\begin{proof}
If $b<0$ then $l=b/(b-c)>0$. Take $(u,v)\subset L$ and choose an integer
$k\ge1$ with $k(v-u)>2$. Addition gives $(ku,kv)\subset L$, since each
point is $k$ times its average. Translate this interval by $nl$ with
$n$ a sufficiently large positive integer. The result lies in $L$,
has positive lower endpoint and contains some $2h$ with $h\ge1$. This
contradicts (3). The spectral theorem for a Hermitian matrix concludes
the proof.
\end{proof}

If $u<v<0$ one may even arrange $h=1$. Choose $k$ with $k(v-u)>l$
and $n\ge1$ such that $2-kv<nl<2-ku$.

Condition (3) is to be verified by showing that $2h\in L$, together with a
vanishing statement, would produce data as in the following lemma.

\begin{lemma}\label{c04:lem-nodata}
Let $h$ be a positive integer. There are no complex vector spaces $V,U$,
linear maps $A,R,S:V\to U$,
vectors $x,y\in V$ and linear functional $\lambda$ on $V$ with
\[
 Ax=0,\quad Ay=(R-S)x,\quad Sy=2hSx,\quad Ry=0,\qquad
                  \lambda(x)\ne0,\quad\lambda(y)=0 ,
\]
and $\lambda$ vanishing on the kernel of $hA+R+S$ in the span of $x,y$.
The same holds if the last condition is replaced by the existence of
functionals $\psi_j$ on $U$ with $\psi_j((hA+R+S)t)\to\lambda(t)$
for $t=x,y$.
\end{lemma}

\begin{proof}
We have
\[
   (hA+R+S)(x-y/h)=(R+S)x-(R-S)x-2Sx=0 ,
\]
while $\lambda(x-y/h)=\lambda(x)\ne0$. In the second case, by linearity
$\psi_j((hA+R+S)(x-y/h))=0$ cannot tend to
$\lambda(x)\ne0$.
\end{proof}

Such data do not exist, so the geometric ingredient cannot construct
them, and the vanishing statement forces (3).

In a
geometric realization $A,R,S$ would be Chern operations followed by
restriction, $x$ a pulled-back primitive class, $y$ a sum of correcting
classes, and $\lambda$ a degree paired against a coefficient function.

In \S\ref{sec:divisors} this vanishing statement is \eqref{eq:vanish},
and Lemma~\ref{lem:incidence} supplies the class that \eqref{eq:vanish}
forbids when the parameter is a positive even integer. Thus
\eqref{eq:vanish} implies that no parameter is a positive even integer. With
closure under addition (Corollary~\ref{cor:productsign}) and the interval
hypothesis, or for rational parameters (if $l=r/s\in L$ then $2s\cdot l=2r\in L$),
this gives the sign. So
\eqref{eq:vanish} is no weaker than the sign it is used to prove.

\subsection{A lattice supplying a cycle}\label{sec:arithloop}

\sectionopening{In this subsection, we separate the interval requirement of
Lemma~\ref{lem:scalar} from the geometric vanishing requirement. We construct
over every finite extension $K/\Q_p$ an arithmetic group acting on lattices
with finitely many orbits on each level and with the displacement property
\eqref{eq:displacement} (Lemma~\ref{lem:smalllattice}), and in degree three a
periodic path of lattices for this group (Lemma~\ref{lem:cycle}). They are
used in Subsection~\ref{sec:bloch} and in Proposition~\ref{prop:latinterval}.}

The arithmetic and spectral ingredients of the interval requirement can be
constructed over a local field of
residue cardinality $p^2$ for \emph{every} rational prime $p$.
The auxiliary field here is independent of the place in the
automorphic sign test.

\begin{lemma}\label{lem:smalllattice}
Let $K/\Q_p$ be any finite extension of degree
$d$ with integers $\cO$, uniformizer $\pi$ and
residue cardinality $q$. Take $n\ge2$. There
is an infinite finitely generated subgroup
$\Gamma\subset\SL_n(K)$ with algebraic matrix entries
such that there are finitely many orbits of
lattices in $K^n$ at each level and
\begin{equation}\label{eq:displacement}
       \pi^4 A\subseteq\gamma A,\quad \gamma\in\Gamma
                           \quad\Longrightarrow\quad \gamma=1
\end{equation}
for every full lattice $A$. Here the level is
minus the determinant valuation with $v(\pi)=1$.
The group embeds in $\GL_{2dn}(\Q)$ by restriction
of scalars.
\end{lemma}
\begin{proof}
\proofstep{A totally real generator} We first produce an algebraic integer $\tau\in K$
of degree $d$ over $\Q$ with all roots real and
$\Z_p[\tau]=\cO$. Choose a generator of the residue
field over $\mathbf F_p$ and let $P$ be a monic
integral polynomial lifting its minimal polynomial.
The residue extension is separable, so there is
a root $a$ in $\cO$ with the specified residue by
\cite[Proposition 7.31]{ANT}. Set $\theta=a+\pi$.
If $b\equiv\theta\bmod\pi^2$, then $P(b)$ has
valuation one by expansion at $a$. Thus $\Z_p[b]$
contains a uniformizer and representatives of all
residues. It is closed because $b$ is integral,
so this subring is the compact image of a finite
power of $\Z_p$. Expanding any element in powers
of $P(b)$ now proves $\Z_p[b]=\cO$.

Thus the monic minimal polynomial $H$ of
$\theta$ over $\Q_p$ is integral of degree $d$.
Here we use the description of the valuation
ring as the integral closure in the proof of
\cite[Theorem 7.38]{ANT}. Put $h=v(H'(\theta))$,
finite by separability. Choose positive integers
$R>\max(h,1)$ and $N$ with $Nv(p)>R+h$.
There is a monic $G\in\Z[X]$ of degree $d$
congruent to $H$ modulo $p^N$ with $d$ distinct
real roots. Indeed start with
$\prod_{j=1}^d(X-jM)$, $M$ a large integer,
and change the lower coefficients by integers
of size at most $p^N$ to meet the congruence.
Then $M^{-d}G(MX)$ converges coefficientwise
to $\prod_{j=1}^d(X-j)$. Opposite signs at
$j\pm1/3$ give the real roots for large $M$.

The polynomial
\[
                 \pi^{-R-h}G(\theta+\pi^R X)
\]
has constant term divisible by $\pi$, unit linear
term and higher terms divisible by $\pi$, by
the congruence and $R>h$. Lift its simple residue
root zero as before. This gives a root $\tau$ of
$G$ congruent to $\theta$ modulo $\pi^2$. Thus
$\Z_p[\tau]=\cO$, so the local degree is $d$ and
$G$ is already irreducible over $\Q_p$.

\proofstep{The Hermitian order} Adjoin a root $\omega$ of $X^2-X+p$ and put
$E=\Q(\tau,\omega)$, $\mathcal R=\Z[\tau,\omega]$.
The totally real field and imaginary quadratic
field have compositum of degree $2d$ with involution
fixing $\tau$ and sending $\omega$ to $1-\omega$.
We have
\[
          \mathcal R\otimes\Z_p=\cO\times\cO
\]
with the involution interchanging factors.
Indeed the two simple roots $0,1$ modulo $p$
of the polynomial for $\omega$ lift with unit
difference, also when $p=2$.

\proofstep{Global lattices} Take the matrices in $\GL_n(\mathcal R[1/p])$ preserving the
standard Hermitian form over $E$. View them in $\GL_n(K)$ by
the first factor. The projection is injective, and the second
matrix is the inverse transpose of the first. For a lattice $A$
in $K^n$ write $A^\vee$ for its dual under the coordinate dot
product. Associate the ordinary integral lattice
\[
   M_A=\{x\in \mathcal R[1/p]^n:
                   x_p\in A\times A^\vee\}
        \quad\text{in } E^n\otimes_\Q\R ,
\]
where $x_p$ denotes the two components. For a large enough
integer $u$ the local lattice lies between $p^u$ and $p^{-u}$
times the standard one. Thus $M_A$ lies between the corresponding
multiples of $\mathcal R^n$, and reduction modulo $p^{2u}$
after scaling by $p^u$ identifies the intervening quotients
with the local ones. In particular its completion there is
$A\times A^\vee$, and its real covolume is independent of
$A$ since the two local volume ratios multiply to one.

The positive definite real inner product
\[
       (x,y)=\operatorname{Tr}_{E/\Q}
                             \left(\sum_i x_i\bar y_i\right)
\]
is integral on $M_A$. Its values belong to $\Z[1/p]$ and
are integral at $p$ by the dual lattice condition. Positivity
follows by summing over the complex embeddings. Hence
$(x,x)\ge1$ for $0\ne x\in M_A$.

\proofstep{Finiteness of orbits} In fixed real
dimension, a lattice of bounded covolume and shortest length
bounded below by a positive constant has a basis of bounded
length. The shortest vector has bounded length since a ball
of volume larger than the covolume contains two distinct
points congruent modulo the lattice, by partitioning into
translates of a fundamental parallelepiped. A shortest vector
$v$ is primitive and extends to a lattice basis by the Euclidean
algorithm on its coordinates. Orthogonal projection to $v^\perp$
gives a lattice of covolume divided by $\|v\|$. Its nonzero
lengths are at least $\sqrt3\|v\|/2$ by lifting and reducing
the $v$ coordinate to the half interval. Induct on dimension,
lifting a bounded basis with this same reduction. This proves
the assertion.

In these bases the integral Gram matrices take finitely many
values. The action matrices of $\tau,\omega$ are integral and
also take finitely many values, since multiplication by either
has bounded norm in the real space and each of the finitely
many Gram matrices is positive definite. Equal data give an
$\mathcal R$-linear isometry. Its rational extension preserves
the Hermitian form by nondegeneracy of the trace pairing.
Indeed if a difference of pairings is $a\ne0$, multiplying
the first variable by $a^{-1}$ would give trace difference
$2d$. Since $M_A[1/p]=\mathcal R[1/p]^n$, the isometry belongs
to the matrix group just described. Taking completions shows
that it sends the first local lattice to the second.

For two lattices at the same level the determinant valuation
at the first factor is zero and therefore also at the second.
The determinant belongs to $\mathcal R$, as is seen on its
$2d$ coordinates in a $\Z$-basis of the order, and has absolute value one at
each complex embedding. These determinants form a finite set by
discreteness of $\mathcal R$ in the archimedean space.
Consequently the determinant-one subgroup $\Gamma_0$ has
finitely many orbits at every level, since isometries with the
same determinant differ by such a matrix.

\proofstep{The displacement property} It remains to impose \eqref{eq:displacement}. Up to scaling
by $\pi$ there are only $n$ levels to consider. Fix orbit
representatives at these levels. For each such $A$, an element
$g\in\Gamma_0$ with $\pi^4 A\subseteq g A$ has bounded inverse
in the first local factor. Its matrix there is bounded as well
by the cofactor formula, and so is its matrix at the second
factor. Its entries therefore belong to $p^{-u}\mathcal R$
for a fixed $u$. At infinity all entries are bounded by one
by unitarity. Only finitely many matrices remain. Choose a
rational prime away from $p$ at which none of the finitely
many nonidentity matrices so obtained reduces to the identity.
One can avoid the prime divisors of one nonzero integral
coordinate of $p^u(g-1)$ per matrix. The kernel $\Gamma$ of
this reduction on $\Gamma_0$ is normal and of finite index.
Conjugating to the chosen representative and scaling proves
\eqref{eq:displacement}.

Every nonidentity element has infinite
order, as an element of finite order would stabilize the sum
of the finitely many translates of $\cO^n$. The group is
infinite since level zero has infinitely many lattices, for
instance those obtained by
$\operatorname{diag}(\pi^i,\pi^{-i},1,\ldots,1)$. Acting on $E^n$ in a $\Z$-basis of $\mathcal R^n$
gives the asserted faithful rational representation, with
entries and inverse entries in $\Z[1/p]$.

\proofstep{Connectedness and finite generation} Finally the graph of adjacent lattices on levels zero and one
is locally finite and connected. Indeed for different $A,C$
at level zero choose $u\in C\setminus A$ with $\pi u\in A$ by
successive scaling. Take an index-$q$ sublattice $B$ of $A$
containing $A\cap C$, possible by taking a maximal proper
submodule of the nonzero finite module $A/(A\cap C)$. Then
\[
       A\prec A+\cO u\succ B+\cO u
\]
is a path of length two. Here $\pi u\in A\cap C\subset B$.
The intersection with $C$ has grown by at least index $q$,
so iteration terminates at $C$. All vertices of level one have
neighbors of level zero.

For finite generation, fix a finite
set of orbit representatives. For each of their neighbors
choose the group element carrying its representative to that
neighbor, unique by \eqref{eq:displacement}. Following a path
from a representative to a translate of itself expresses the
translating element as a product of chosen elements. This
proves finite generation.
\end{proof}

For the rest of this subsection specialize to $n=3$,
$K/\Q_p$ unramified quadratic and $\pi=p$. Thus the
rational representation has dimension $2dn=12$.
Equivalently one may index the vertices of level zero by
$N=p^{-1}A$ of level three, keeping $L$ of level one.
The edge condition becomes $pN\subset L\subset N$. Indeed
$pN\prec L$ already implies the second containment since
$pL\subseteq pN$. This is the intersection condition for
these two ends in the following elementary incidence model.

Use pairs of lattices $(P,Q)$ of levels zero and one with
$P\subset Q$ and $\operatorname{Fr}(P)\subset Q$, after
unramified scalar extension with Frobenius fixing $K$. A
lattice $B$ contains the pair if $pB\subset P\subset Q\subset B$
after extension. For lattices $L,N$ as above, the only common
pair is $(pN,L)$ by the two level equalities, and it exists
exactly for the displayed edge. This checks the incidence of
points. It makes no claim about their scheme structures.

\begin{lemma}\label{lem:cycle}
For the action on this graph there are $b>2$ (in fact the proof gives an
even $b\ge6$), an infinite
order $\gamma\in\Gamma$ and vertices $z_i$, $i\in\Z$, with
$z_{i+b}=\gamma z_i$ and consecutive vertices adjacent.
If $\delta z_i$ is equal or adjacent to $z_j$ for some
$\delta\in\Gamma$, then
\[
             \delta=\gamma^k,\qquad |i+bk-j|\le1
                         \quad\text{for some }k\in\Z .
\]
\end{lemma}
\begin{proof}
Use the original levels zero and one. Take a shortest path
among all paths joining a vertex to its translate by a
nonidentity group element. It exists by connectivity and
infinitude. Each step from $A$ to $B$ gives $pA\subseteq B$.
Thus \eqref{eq:displacement} gives length $b>4$. Write the
path from $z_0$ to $\gamma z_0$ and extend by translates in
both directions. Given $i,j$ choose $k$ with
$|i+bk-j|\le b/2$. A meeting as in the statement gives a path
of length at most $1+b/2<b$ from $z_{i+bk}$ to
$\delta\gamma^{-k} z_{i+bk}$. Hence $\delta=\gamma^k$ by
minimality. Any segment of length at most $b$ is shortest
between its endpoints, since it lies in a period joining a
vertex to its translate by $\gamma$. Thus the stated distance
is at most one.
\end{proof}

\subsection{An interval from the cycle}\label{sec:bloch}

\sectionopening{In this subsection, we introduce the coefficient space
$\mathcal M$ of bounded sequences modulo uniformly null sequences, with the
mean $\mathfrak m$ along a free ultrafilter, construct eigenvectors of
$\rho(\gamma)$ for every eigenvalue of modulus one
(Lemma~\ref{lem:waves}), and obtain a nonempty open interval of eigenvalues
of the operator \eqref{eq:cycleop} on the path of Lemma~\ref{lem:cycle}
(Proposition~\ref{prop:interval}). The space $\mathcal M$ is used in
Sections~\ref{sec:divisors} and~\ref{sec:finitetest}.}

On a probability space $\Omega$ with an action
of $\Gamma$ preserving probability, write $\mathcal B$ for the
algebra of bounded measurable functions with the actual supremum
norm. One may also use the uniform closure of the step functions
of an invariant Boolean algebra of measurable sets. Put
\[
    \mathcal M=\ell^\infty(\mathbb N,\mathcal B)/
                        c_0(\mathbb N,\mathcal B),\qquad
          (\rho(\delta)u)(x)=u(\delta^{-1}x)
\]
on representatives. Use a fixed free ultrafilter on $\mathbb N$,
and let $\mathfrak m$ take the scalar limit along it of the
integrals.

For completeness, extend the cofinite filter to a
maximal proper filter by the union of chains and maximality.
For any subset which cannot be adjoined to the filter, a
member of the filter is disjoint from that subset. Thus it
decides every subset or its complement. A bounded sequence
of complex numbers has a unique limit along this filter,
since the closures of the images of its members in a compact
disc have the finite intersection property and two different
limits would have disjoint neighborhoods. Continuity of the
scalar operations gives linearity and positivity of
$\mathfrak m$ and invariance follows from the action on
$\Omega$. Uniformly null sequences pair to zero. For exterior
products use the same index in both sequences and product
probability. The mean of such a product is the product of
the means, first by ordinary integration and then by continuity
of multiplication along the fixed filter.

\begin{lemma}\label{lem:waves}
There is a single compact probability space of the above kind
on which, for every $|\theta|=1$, one can find $g\in\mathcal M$
with $\rho(\gamma)g=\theta g$ and $g\bar g=1$, for the
element $\gamma$ of Lemma~\ref{lem:cycle}.
\end{lemma}
\begin{proof}
In the basis $(1,\tau,\omega,\tau\omega)$ on each coordinate
of $E^3$ the action of the arithmetic
group above is by invertible rational matrices of size twelve
with entries and inverse entries in $\Z[1/p]$. Thus for any
prime $r\ne p$ take $\Omega=\GL_{12}(\Z_r)$, with left
translation and normalized Haar measure. One may construct
the probability by taking the first digit matrix uniformly
among the invertible matrices modulo $r$ and all subsequent
digits independently and uniformly. Left multiplication
preserves the uniform distributions at each level, hence the
measure. The entries give injective $r$-adic coordinates,
with a rational linear action on each column.

On the finite group modulo $r^j$ every orbit under left
multiplication by $\gamma^{-1}$ has the same length $n_j$,
the order of its reduction. These orders divide successive
ones and tend to infinity, since a common finite order would
give a power equal to the identity over $\Z_r$ and hence over
$\Q$. Choose $n_j$th roots of unity $\theta_j\to\theta$.
On each orbit give a representative value one, multiplying
by $\theta_j$ on successive steps. The lifted step functions
are uniformly of modulus one, and their errors for
$\rho(\gamma)g=\theta g$ have supremum norm
$|\theta_j-\theta|$. Passing to the quotient proves the lemma.
\end{proof}

Fix the probability space of Lemma~\ref{lem:waves} and take
$\mathcal B$ containing the step functions of all congruence
partitions in its proof. Suppose $m(s,t)$ is a real symmetric $\Gamma$-invariant
function on pairs of vertices which is zero off the diagonal
and edges, and nonzero on the edges of the path in
Lemma~\ref{lem:cycle}. On $\mathcal M^b$ put
\begin{equation}\label{eq:cycleop}
       (T u)_j=\sum_{a=0}^{b-1}\sum_{\delta\in\Gamma}
             m(\delta z_a,z_j)\,\rho(\delta)u_a
                      \qquad(0\le j<b).
\end{equation}
This is the operator restricted to the indicated orbits,
with finitely many nonzero terms in each row. For a model
of a point restriction, take complex-linear maps $P_j$ on
$\mathcal M$ to a common vector space with
\begin{equation}\label{eq:pointloop}
        P_{j+1}=P_j\quad(0\le j<b),\qquad
        P_b=P_0\rho(\gamma^{-1}).
\end{equation}
These relations express equality at each consecutive meeting
after transport of coordinates, and the change of coordinates
after one period.

\begin{proposition}\label{prop:interval}
There is a nonempty open interval of real $\mu$ for which
$T u=\mu u$ has a solution with
$P_j u_j=0$ for all $j$ and
$\mathfrak m(u_j\bar u_j)>0$ for at least one $j$.
Consequently, if for one fixed $c>0$ every such eigenvalue
different from $0,-c$ supplies
$\mu/(\mu+c)\in L$, then $L$ has the interval required in
Lemma~\ref{lem:scalar}.
\end{proposition}
\begin{proof}
Set $w_j=m(z_{j+1},z_j)$ and $d_j=m(z_j,z_j)$, extended
periodically. For $|\theta|=1$ take the Hermitian matrix
\[
 (J_\theta v)_j=w_{j-1}v_{j-1}+d_jv_j+w_j v_{j+1},
              \qquad v_{j+b}=\theta v_j .
\]
For $u_j=v_jg$ with $g$ from Lemma~\ref{lem:waves},
\eqref{eq:cycleop} has value $(J_\theta v)_j g$. Indeed
Lemma~\ref{lem:cycle} leaves precisely the diagonal and
neighbor terms, and a power $\gamma^k$ multiplies $g$ by
$\theta^k$. If $\theta\ne1$, \eqref{eq:pointloop} gives
$P_jg=\theta^{-1}P_jg$, hence zero.

Expansion by permutations gives
\[
 \det(\mu I-J_\theta)=D_0(\mu)
                   -(\theta+\theta^{-1})\prod_{j=0}^{b-1}w_j
\]
for a real polynomial $D_0$ independent of $\theta$.
Indeed every term using an edge both ways cancels its phases,
and the only simple cycles of length at least three on the
graph of the matrix traverse the entire period in one of the
two orientations. Each full cycle has permutation sign
$(-1)^{b-1}$ and $b$ negative off-diagonal signs. At
$\theta=i$ the polynomial $D_0$ thus has a real zero, any
eigenvalue of $J_i$. In a neighborhood of that zero
$|D_0(\mu)|<2|\prod_j w_j|$. For each such $\mu$ choose
$\theta$ on the unit circle with
$2\Re\theta=D_0(\mu)/\prod_jw_j$. It is nonreal and
$\mu$ is an eigenvalue. Take a nonzero eigenvector $v$.
Then $\mathfrak m(u_j\bar u_j)=|v_j|^2$.
On a smaller interval avoiding $0,-c$ the indicated rational
map has derivative $c/(\mu+c)^2>0$, so its image is open.
\end{proof}

This supplies the interval argument for \emph{any} such edge
weights without estimates on their size. To use it for the
geometric sign one still needs a realization by actual
intersection operators with the prescribed support, nonzero
edge weights, point restrictions, and a single $c$ valid over
the interval. The primitive eigenvector must supply the
indicated scalar by operations compatible with exterior
products. The graph calculation alone gives none of these
geometric identifications.

\section{Divisors and the scalar parameter}\label{sec:divisors}

\sectionopening{In this section, we prove the conversion required in
Lemma~\ref{lem:scalar} in a concrete cycle theory, and isolate the
additional vanishing needed to obtain a sign. We define Chow groups with
transported coefficients (Subsection~\ref{c04:transported}), construct from
the relations \eqref{eq:geigen} the data \eqref{eq:car}
(Proposition~\ref{prop:conversion} and Corollary~\ref{cor:productsign},
Subsection~\ref{c04:building}), and show that the averaging hypothesis
\eqref{eq:vanish} implies the sign (Theorem~\ref{thm:conditionalgeom},
Subsection~\ref{sec:conic}). Subsection~\ref{c04:warning} combines this with
Proposition~\ref{prop:interval} and shows that \eqref{eq:vanish} can fail
(Example~\ref{ex:square}). Section~\ref{sec:finitetest} reformulates
\eqref{eq:vanish} by finite estimates.}

All
ambient varieties in this section are integral and
projective over $k=\overline{\mathbf F}_p$. We require
smoothness on an open neighborhood of the entire
specified support. When no smaller support is
specified we require smoothness everywhere. We use Chow groups with rational coefficients,
graded by dimension, or by codimension in the indicated ambient
variety. A divisor symbol in a product denotes the operation
of its first Chern class. A projective bundle parametrizes
\emph{lines}, with $\cO(-1)$ the tautological subbundle.

\subsection{Cycles with transported coefficients}\label{c04:transported}

\sectionopening{In this subsection, we define the Chow groups
\eqref{eq:weighted} with coefficients transported along a system of
isomorphisms, state and justify the rules for Chern operations,
pushforward, pullback and exterior products, and show that the degree map on
$\mathrm{CH}_0(Y)_{\Q}$ is an isomorphism for smooth integral projective $Y$
over $k$ (Lemma~\ref{lem:point}). These are used in
Subsections~\ref{c04:building}--\ref{c04:warning}.}

Let $Z$ be a closed subset of $X$. For every integral closed
$Y\subseteq Z$ take a copy $M_Y$ of a complex vector space $M$,
with isomorphisms $t_{Y,Y'}:M_Y\to M_{Y'}$ for $Y'\subseteq Y$
that compose along chains and are the identity for equality.
In the analytic application $M=\mathcal M$ of
\S\ref{sec:bloch} and all these isomorphisms act by group
translations. Set
\begin{equation}\label{eq:weighted}
 C_Z(X)=
 \left(\bigoplus_{Y\subseteq Z}\mathrm{CH}_*(Y)_{\Q}
          \otimes_{\Q} M_Y\right)
 \Big/\left\langle
 (i_*u)\otimes v-u\otimes t_{Y,Y'}v
 \right\rangle ,
\end{equation}
where the sum runs over integral closed subvarieties and
$i:Y'\hookrightarrow Y$. We write $[Y,v]$ for the fundamental
class with its coefficient. Equivalently take these generators,
linear in $v$, and for each nonzero rational function on $Y$
impose the relation given by its divisor with the coefficient
transported to each component. Indeed these are the defining
relations for the individual Chow groups followed by the
identifications in \eqref{eq:weighted}. For a system trivialized
on $Z$ this recovers the ordinary Chow group of $Z$ tensored
with $M$, by the same description.

The supported group is unchanged on restricting
to a smooth open containing $Z$. Indeed the
integral subvarieties of $Z$, their Chow groups
and the defining relations are the same. For a
map $f:X'\to X$ with $X'$ smooth along $Z'=f^{-1}Z$
pull the system to $Z'$ by
using $M_{f(Y')}$ at $Y'$. The images here are closed by
properness. Use the following rules for operations on
\eqref{eq:weighted}.
\begin{enumerate}
\item Chern operations act on the individual summands by
restricting the bundle. A proper pushforward uses ordinary
pushforward to the image, keeping the coefficient.
\item Pull a class supported on $Y$ to $X'$ by refined
intersection of its exterior product with $[X']$ with
the graph of $f$ in $X\times X'$. This gives a Chow class
on $f^{-1}Y$. Give each cycle $D$ there the coefficient
$t_{Y,f(D)}v$.
\item Exterior products use the two projected systems and
tensor the coefficients. One may then apply a compatible bilinear
map of coefficient systems. In particular for sequences use
products on the two probability spaces at the same index.
\end{enumerate}
Here and below a restriction to a smooth subvariety of $Z$
uses its induced trivialization, transporting from its generic
point. Its degree in dimension zero thus takes values in one
copy of $M$.

We justify the rules. A coefficient transported from $Y$ gives
a well-defined map on $\mathrm{CH}_*(f^{-1}Y)$ even for a
reducible inverse image. For the divisor of a rational function
on $D$ all transported coefficients factor through $f(D)$, so the
relation already holds in the summand for $D$.

For the graph calculation take a smooth open
$U\subseteq X$ containing $Z$, and restrict the
source to the smooth locus in $f^{-1}U$.
The graph is a regular embedding there because
$U$ is smooth. The resulting class still has the full
support $f^{-1}Y$ available. The choice of opens
is immaterial by flat base change to their
intersection. Proper pushforwards here use the
projective supports, and exterior products use
the product supports directly. Its refined pullback
commutes with pushforward of $Y'\hookrightarrow Y$ and with
flat pullback, by \cite[III, Theorem 6.2(a)--(c), pp.~98--99,
Definition 7.3, p.~104]{KrInt}. Thus the second rule respects
the quotient.

Commutativity and composition of refined Gysin
maps \cite[III, Theorems 6.4--6.5, p.~102]{KrInt} give the
same identities with coefficients. In fact for a composite one can
intersect the two graph conditions in the triple product,
first imposing the second map, then the composite. The
intersection of the graph conditions is regular of the sum
of the two codimensions since each eliminates a separate
coordinate in a smooth factor. In either order each resulting
coefficient is the transport from the original $Y$. For exterior
products the divisor of a function pulled back to the product
with an integral subvariety is its divisor times that
subvariety by flat pullback. This verifies compatibility with
the relations and with the two graph conditions in separate
factors.

The projection formula
\cite[III, Theorem 7.4, pp.~104--105]{KrInt} on the smooth
ambient opens is used together with the following
compatibilities on individual summands. Each support is of
finite type over the ground field, and all bundles in these
operations are locally free on restriction. Thus capping with
a Chern class descends modulo rational equivalence and
commutes with proper pushforward and flat pullback by
\cite[Lemmas 42.38.3--7, Tag 02U4]{Stacks}. It commutes with
the refined pullbacks just used by
\cite[III, Corollary 6.3, pp.~100--101]{KrInt}. These
statements allow the individual supports to be singular.
In particular for a smooth divisor $i:D\hookrightarrow X$,
$i_*i^*x=Dx$ with support, by the Cartier divisor construction
\cite[III, Example 5.10, p.~97]{KrInt}. These verifications
also give the excess and self-intersection formulas termwise
when the coefficient is transported from the support of the term.

\begin{lemma}\label{lem:point}
On a smooth integral projective $Y$ over $k$, the degree map
on $\mathrm{CH}_0(Y)_{\Q}$ is an isomorphism.
\end{lemma}
\begin{proof}
\proofstep{A curve through two points} It suffices to show that $[P]-[Q]$ is torsion for any two distinct closed
points $P,Q$. Write $n=\dim Y$. If $n=1$, put $\tilde C=Y$. If $n\ge2$, let
$\tilde Y$ be the blowup of $Y$ at $P$ and $Q$. It is integral and projective, with
exceptional divisors $E_P,E_Q$ of dimension $n-1$. Embed $\tilde Y$ in projective
space and apply \cite[Lemma 37.32.3, Tag 0G4F]{Stacks} to the hyperplane
sections. The linear system has no base points. For its third hypothesis,
pick a closed point $x$ and a hyperplane $H_1$ not through $x$. Take $H_2$
through $x$ not containing $\tilde Y$, and $H_3$ through $x$ containing no
irreducible component of $H_2\cap\tilde Y$. Every component of
$H_2\cap H_3\cap\tilde Y$ then has codimension two, and one through $x$ is not
contained in $H_1$. So a general hyperplane section is geometrically
irreducible. Iterating with the reduced sections, $n-1$ general hyperplane
sections cut out an irreducible curve $C'\subset\tilde Y$. It meets $E_P$ and
$E_Q$, since each has dimension $n-1$. Its image $C$ in $Y$ is therefore an
irreducible curve through $P$ and $Q$. Let $\tilde C$ be the normalization of $C$.
It is a smooth integral projective curve over $k$ with a finite surjective map
to $C$. Choose $\tilde P,\tilde Q\in\tilde C$ over $P,Q$.

\proofstep{Torsion on the curve} The curve $\tilde C$ and the points $\tilde P,\tilde Q$ are defined over a common
finite subfield by their finitely many defining coefficients.
Write $g$ for the genus. Every
$g\tilde P+N(\tilde P-\tilde Q)$, $N\in\Z$, is linearly equivalent there to an effective
divisor, since Riemann--Roch gives at least one section on
this smooth proper curve \cite[Lemma 53.5.2, Tag 0BS6]{Stacks}.
There are only finitely many such effective divisors of
degree $g$ over that finite field. Indeed their closed points
have degree at most $g$ and are visible over one of finitely
many finite extensions. Two different $N$ therefore give the
same divisor up to linear equivalence, so $\tilde P-\tilde Q$ is torsion. Push
this relation forward along the proper map $\tilde C\to Y$, which respects
rational equivalence, and tensor with $\Q$.
\end{proof}

\subsection{Building the divisor classes}\label{c04:building}

\sectionopening{In this subsection, we construct from classes satisfying
\eqref{eq:geigen} the data \eqref{eq:car} with parameter
$l=\mu/(\mu-(-1)^jc)$, or with a positive rational $l$ in the case of
negative rational $(-1)^j\mu_i$ (Proposition~\ref{prop:conversion}), and show
that the parameters obtained are closed under addition
(Corollary~\ref{cor:productsign}). This conversion is combined with
Lemma~\ref{lem:scalar} in Theorem~\ref{thm:conditionalgeom}.}

Take a projective $X$ of dimension $2j+a$ smooth along
$Z$, an ample Cartier divisor $H$ and a finite nonempty list of smooth integral
$Z_i\subseteq Z$ of dimension $d=j+a$. Let
$t=\sum_i[Z_i,f_i]$. Assume that
\begin{equation}\label{eq:geigen}
 H^{a+1}t=0,\qquad (H^a t)|_{Z_i}=[\mathrm{pt}]\mu_i f_i,
 \qquad \mathfrak m(g f_{i_0})\ne0
\end{equation}
for real $\mu_i$, one index $i_0$ and one test coefficient
$g$ in its trivialization. By Lemma~\ref{lem:point} the second
identity can be checked by degree. The first is an identity
in the ambient group \eqref{eq:weighted}.

For a real number $l$ we seek the following data.
Take a projective $W$ of dimension $2d+s$ mapping
to a product $B=\prod\mathbf P^{b_i}$ of dimension $s$, with
integral effective Cartier divisors $D_e\subset W$ whose classes sum to
a generated class $A$. Generated means that sections of the
corresponding line bundle have no common zero. Put
$\Theta=\prod T_i^{b_i}$ for the pulled-back hyperplane classes.
Use systems with probability coefficients as above and the
appropriate inverse image supports. Require $W$ and
the $D_e$ to be smooth along their respective supports.
Require classes $\xi$ on
$W$ of codimension $d$ and $d_e$ on $D_e$ of codimension
$d-1$, with $\theta_e=i_{e*}d_e$ for $i_e:D_e\hookrightarrow W$,
such that
\begin{equation}\label{eq:car}
 \Theta A\xi=0,\qquad
 i_e^*\Theta\,(i_e^* A\,d_e-i_e^*\xi)=0,\qquad
 \Theta\sum_e\theta_e=l\Theta\xi .
\end{equation}
We also require a smooth integral $d$-fold $P$ in the support
over a specified point of $B$ with
$\mathfrak m(g'\deg(\xi|_P))\ne0$ for some $g'$.
In our construction the map to $B$ is a product projection.
We will keep track of the geometry along $P$.

\begin{proposition}\label{prop:conversion}
If all $\mu_i=\mu\ne0$, there is a $c>0$ depending only on
$X,H$, the $Z_i$ and the fixed auxiliary choice of $n$, and not on $\mu$ or
the coefficients, such that \eqref{eq:geigen} gives the
data \eqref{eq:car} for
\[
       l=\frac{\mu}{\mu-(-1)^jc}
\]
whenever the denominator is nonzero. If the numbers
$(-1)^j\mu_i$ are all strictly negative and in $\Q$, one
can instead obtain a strictly positive rational $l$ even
when they are different. In both constructions the
dimension parameter of the resulting data is $d=j+\max(a,1)$.
\end{proposition}
\begin{proof}
\proofstep{Reduction to $a\ge1$} If $a=0$, first multiply $X$ and each $Z_i$ by
$\mathbf P^1$, adding the hyperplane class $T$ to $H$ and
pulling back $t$. Then $(H+T)^2t=0$ since $Ht=0$ and
$T^2=0$. Restriction of $(H+T)t$ has the same degree on
$Z_i\times\mathbf P^1$ as $t$ on $Z_i$. Hence it suffices to
treat $a\ge1$, using $d=j+a$ for the resulting dimensions.

\proofstep{Copies of the $Z_i$} Work on $Y=X\times\mathbf P^a$, writing $T$ for the new
hyperplane class. Take copies of $Z_i$ in different point
slices. The normal bundle of any such copy is
$N_i=N_{Z_i/X}\oplus\cO^{a}$, of rank $d$.
Write $U=nH$, $H_i=U|_{Z_i}$, and put
\[
    \nu_i=(-1)^d\int_{Z_i}\sum_{r=0}^{d} c_r(N_i)(-H_i)^{d-r}.
\]
Choose a fixed $n$ large enough that $U$ is very ample,
$\mathcal I_{Z_i}(U)$ is generated on $X$ for every $i$,
and all $\nu_i$ are positive integers. Generation follows
from \cite[Proposition 28.27.13(7), Tag 01Q3]{Stacks} for the
finite list of coherent ideals on $X$, taking a sufficiently
large multiple of a very ample power of $H$. Positivity
follows from the leading term $n^d\int_{Z_i}H^d>0$,
as this intersection for a very ample multiple counts the
degree of a projective embedding.

Choose $k_i$ copies of each $Z_i$, with $k_i$ positive
integers to be specified. All $R=\sum_i k_i$ slice points
are distinct, and one further slice point is used for the test.
Set
\[
  V=RT,\quad A=U+V,\quad F=(a+1)R^a,\quad
  \xi=\sum_{r=0}^a(-1)^r U^r V^{a-r}t .
\]
With pulled-back notation, $A\xi=0$ by telescoping and
\eqref{eq:geigen}. Give a copy indexed by $s$, of type $i$,
the coefficient $g_s=Ff_i/k_i$ and denote its class by $X_s$.
It follows that
\begin{equation}\label{eq:middle}
 \xi=\sum_s X_s-Aw,\qquad
 \xi|_s=[\mathrm{pt}]\,\eta_i\nu_i g_s,\qquad
 \eta_i=\frac{(-1)^a n^a\mu_i k_i}{F\nu_i}.
\end{equation}
Indeed each point in $\mathbf P^a$ has class $T^a$, so the
sum of copies is $FT^at$. Substitution of $U=-V$ in the
polynomial for $\xi$ gives $(a+1)V^at$, proving divisibility
of the difference by $U+V$ and hence the existence of $w$.
On restriction to a point slice only the last term survives.

\proofstep{The multiplicities} We choose the multiplicities so that for every $i$
\begin{equation}\label{eq:eta}
      l(\eta_i-(-1)^d)=\eta_i .
\end{equation}
For a common $\mu$ take $k_i=\nu_i$. Then
$c=F/n^a>0$ gives exactly the first formula of the proposition.
For the other case take $k_i=D\nu_i/|\mu_i|$ for a common
positive integer $D$ clearing denominators. This gives
$\eta_i=-(-1)^d n^aD/F$ and
$l=n^aD/(n^aD+F)\in\Q_{>0}$.

\proofstep{The blowup} Blow up $Y$ in these disjoint copies and write $\widetilde Y$
for the result. It is integral by the Rees algebra
description over domains. It is smooth near the full
inverse image of the support, since the centers are smooth
in the smooth open there. In regular coordinates for a
center the blowup charts divide all the other normal
coordinates by one of them, again giving regular
coordinates. Keep the notation for pullbacks. Let
$j_s:E_s\hookrightarrow\widetilde Y$ be the exceptional
divisor over the $s$th copy,
$q_s:E_s=\mathbf P(N_i)\to Z_i$ its projection, $e_s$ its
divisor class, and $\zeta=-j_s^*e_s=c_1(\cO(1))$. For a
Cartier center the blowup is the identity and we use the
center itself for $E_s$.

Define the residual class
$B_0=A-\sum_s e_s$. Both $A$ and $B_0$ are generated. To
see the latter, use a linear form through each selected
point of $\mathbf P^a$ and any section of $U$ on $X$.
At an evaluation point over a selected slice one can instead
omit the corresponding linear form, use one nonvanishing
there, and use a section of $\mathcal I_{Z_i}(U)$. Off the
centers these choices give a nonvanishing value. On an
exceptional divisor their first normal parts span the
conormal space, the first choice giving the slice directions
and the second the directions on $X$. Dividing out the
exceptional equations therefore gives nonvanishing on each
normal line.

\proofstep{Excess intersection} Write $H_i,c_r(N_i)$ also for their pullbacks to $E_s$.
Ordinary excess intersection for a regular embedding of
codimension $d$ with inverse image a divisor gives
\[
 X_s=j_{s*}\bigl(P_i(\zeta)g_s\bigr),\qquad
 P_i(z)=\sum_{r=0}^{d-1}c_r(N_i)z^{d-1-r}.
\]
Indeed the excess bundle is $q_s^*N_i/\cO(-1)$, so its top
Chern class is the indicated polynomial. This is the formula
of \cite[II, Remark 5.13, p.~70, III, Corollary 5.8 and
Example 5.9, pp.~96--97, Proposition 7.8, pp.~108--109]{KrInt}
on the smooth ambient open containing the centers. It
holds on the entire inverse image support by the
supported calculation above. Apply the refined intersection to the graph
and the product with the center. The normal bundle of $E_s$
maps to the pulled-back normal bundle of the center as its
tautological line. In the graph formula the common tangent
directions from the center cancel, leaving exactly the same
quotient. Self-intersection at the center gives
$j_s^*X_s=c_d(N_i)g_s$.

\proofstep{The correcting classes} Put $\delta_s=P_i(-H_i)g_s$. Since $j_s^*B_0=H_i+\zeta$,
polynomial division gives a class $r_s$ with
\begin{align}
  X_s&=j_{s*}\bigl(\delta_s+j_s^*B_0\,r_s\bigr),\notag\\
  H_i\delta_s&=j_s^*X_s-(-1)^d\nu_i q_s^*[\mathrm{pt}]g_s .
       \label{eq:correction}
\end{align}
The second identity is the defining polynomial for $\nu_i$
and Lemma~\ref{lem:point}. Set
\[
 d_s=l(\delta_s-j_s^*w),\qquad
 \theta_s=j_{s*}d_s,\qquad u=l\left(\sum_s j_{s*}r_s-w\right).
\]
The centers are disjoint, so \eqref{eq:middle} and
\eqref{eq:correction} give
\[
 j_s^*A\,d_s=l(\eta_i-(-1)^d)\nu_i q_s^*[\mathrm{pt}]g_s
             =j_s^*\xi .
\]
Moreover
\begin{equation}\label{eq:blowresidual}
 B_0u+\sum_s\theta_s=l\xi,\qquad B_0(Au-\xi)=0 .
\end{equation}
For the first identity, the terms in $r_s$ combine with
$\delta_s$ to give $X_s$, and the terms in $w$ add to
$-lAw$. For the second multiply the first by $A$, using
$A\theta_s=e_s\xi$ and $A\xi=0$.

\proofstep{The universal divisor} Choose generating sections $s_0,\ldots,s_b$ of $B_0$,
with $s_0\ne0$ and $b\ge1$, repeating sections if necessary.
On $W=\widetilde Y\times\mathbf P^b$ with hyperplane class
$T'$ take the universal divisor
$D_*=\{\sum_{\alpha=0}^b t_\alpha s_\alpha=0\}$, where
$t_\alpha$ are homogeneous coordinates. It is a projective
bundle of lines in the kernel of the surjection
$\cO^{b+1}\to\cO(B_0)$, hence integral and smooth
along the inverse image support by local triviality.
Use the pullbacks of the exceptional divisors and this one
more divisor, with $d_*=u|_{D_*}$. Their classes sum to
$A'=A+T'$, and $\Theta=T'^b$. On $D_*$ we have
\[
       T'^b-B_0T'^{b-1}+\cdots+(-B_0)^b=0.
\]
Indeed the total Chern class of the kernel is
$(1+B_0)^{-1}$. Divide it by $1-T'$ and take the degree-$b$
component, zero since the quotient by the tautological line
has rank $b-1$. The relation holds as an operation on every
support by the same bundle calculation. Thus
$\Theta(A'u-\xi)|_{D_*}=0$ by \eqref{eq:blowresidual} and
$T'^{b+1}=0$. The same nilpotence and the formulas for
$\theta_s$ prove all of \eqref{eq:car} with $A'$ in place of
$A$, since $\theta_*=(B_0+T')u$.

\proofstep{The test variety} Take $P$ to be the copy of $Z_{i_0}$ on the unused slice
over $[1:0:\cdots:0]$ in $\mathbf P^b$. Its neighborhood
avoids every blowup center. Restriction of $\xi$ there has
degree $(-1)^a n^a\mu_{i_0}f_{i_0}$, with nonzero pairing by
hypothesis. This finishes the construction.
\end{proof}

\begin{corollary}\label{cor:productsign}
Two sets of data as in \eqref{eq:car} give such data for
$l_1+l_2$, with nonzero pairing, on the product.
\end{corollary}
\begin{proof}
Add the two polarization classes and multiply the classes
$\Theta$ and $\xi$ externally, taking the product of the
two test varieties. For a divisor from one factor take the
exterior product of its correcting class with $\xi$ from
the other. In the second identity of \eqref{eq:car} the
extra term vanishes by $\Theta A\xi=0$ on that other
factor. The first and third identities follow by expansion.
For the test take the exterior product of the two original
test coefficients. The paired degree is the product of two
nonzero numbers by the common ultrafilter convention of
\S\ref{sec:bloch}.
\end{proof}

\subsection{The vanishing that would imply the sign}\label{sec:conic}

\sectionopening{In this subsection, we construct from the data
\eqref{eq:car} with $l=2h$ a class $v$ with $\Theta Lv=0$ and with
restriction $\xi|_P$ to $P$ (\eqref{eq:conic} and \eqref{eq:critical}), pass
to an incidence variety over a product of projective spaces
(Lemma~\ref{lem:incidence}), and show that the averaging hypothesis
\eqref{eq:vanish} implies the sign (Theorem~\ref{thm:conditionalgeom}). This
realizes the reduction of Subsection~\ref{c04:primitive}.}

Use any finite product of the constructions just
given, and denote the total parameters by $W,B,d,s,A,\Theta$,
with the notation of \eqref{eq:car}. At this point
$W$ is a product with factor $B$, and $A$ is pulled back
from a very ample class on an integral projective variety by
a contraction which is an isomorphism near $P$. More
explicitly the contraction is the product of the maps to
$X\times\mathbf P^a\times\mathbf P^b$ before the blowups.
On a product of projective embeddings the tensor product of
the hyperplane line bundles is very ample by the Segre
embedding.

Take two distinct constant sections $R,S_0$ of
$W\times\mathbf P^1$ over $W$. Order the $D_e$ arbitrarily.
Blow up successively the intersection of the current section
$S_{e-1}$ with the inverse image of $D_e$. This center is
a copy of $D_e$ of codimension two. Each strict transform
$S_e$ is still isomorphic to $W$, since the center is a
Cartier divisor in that section. More explicitly, near
the section use a fibre coordinate $z$ vanishing on it
and write $t=0$ for the divisor below. The blowup of
$(z,t)$ on the $t$-chart replaces $z$ by the free
coordinate $z/t$, with new section $z/t=0$. This
also provides the section chart for the next step
regardless of singularities off the support. All
ambients remain integral and smooth along the
inverse image supports, by the regular coordinate
calculation at the centers in those opens.

Write $C$ for the result, $\pi:C\to W$, $S$ for the final
section and $U_e$ for the total transform of the $e$th
exceptional divisor. With pullbacks understood, we have
\[
      R=S+\sum_e U_e
\]
in divisor classes. Indeed $R$ avoids the centers, so it is linearly
equivalent to the constant section $S_0$, and $S_0$ pulls back to $S+\sum_eU_e$,
by iterating the total transform formula for the
current section, which contains the current center
with multiplicity one.

At step $e$ pull $d_e$ to the exceptional projective line
bundle and push it forward by the inclusion of that divisor.
Pull the resulting class on the ambient variety through all
later steps and denote the result by $b_e$. Put
$x=\pi^*\xi$, $y=\sum_e b_e$. Then
\begin{align}
 \Theta A x&=0,& \Theta A y&=\Theta(R-S)x,\notag\\
 R y&=0,& \Theta S y&=l\Theta S x .
 \label{eq:conic}
\end{align}
Indeed on the $e$th exceptional divisor the pullback of
$\Theta A$ times the pulled-back correcting class equals
the restriction of $\Theta x$ by \eqref{eq:car}. Pushforward
gives $\Theta U_e x$ and pullback preserves the equality.
For the last identity the exceptional divisor intersects
$S_e$ transversely in $D_e$. Locally, if the section is
$z=0$ and the divisor on that section is $t=0$, the chart
containing the new section has coordinates $t,z/t$ in these
directions. The restrictions of the exceptional divisor
and the new section have respective equations $t=0,z/t=0$.
Thus $b_e|_S=\theta_e$ by proper pushforward and refined
pullback, since all subsequent section maps are isomorphisms.
Multiply the last identity of \eqref{eq:car} by the
pushforward from $S$ to obtain \eqref{eq:conic}. The same
argument with the disjoint section gives $b_e|_R=0$.

Suppose $l=2h$ for $h\in\Z_{>0}$. Define on $C$
\begin{equation}\label{eq:critical}
     L=hA+R+S,\qquad v=x-y/h .
\end{equation}
Equations \eqref{eq:conic} give $\Theta L v=0$. On the
other hand $v$ restricts on $P\subset R$ to $\xi|_P$.
We next express the desired vanishing using smooth parameter
directions along $P$.

\begin{lemma}\label{lem:incidence}
For $L$ in \eqref{eq:critical} there are $m>0$ and generators
$w_0,\ldots,w_r$ of $mL$ such that $w_0$ vanishes on $P$ and
the incidence variety
\[
   I=\left\{(z,t)\in C\times\mathbf P^r:
                   \sum_{i=0}^r t_i w_i(z)=0\right\}
\]
is integral and projective, smooth along the support
pulled back to $I$. Its projection
$\alpha:I\to B\times\mathbf P^r$ is smooth along the copy
$\widehat P$ of $P$ at $[1:0:\cdots:0]$ and dominant.
In fact $I\to W\times\mathbf P^r$ is surjective.
Write $\beta$ for the product of the top hyperplane powers
on this base and $\widetilde v$ for the pullback of $v$ to
$I$. Then
\begin{equation}\label{eq:challenge}
   \alpha^*\beta\ \widetilde v=0,\qquad
      \mathfrak m\big(g'\deg(\widetilde v|_{\widehat P})\big)\ne0 .
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Generation} First $A+S$ is generated. Off $S$ use the defining section
of $S$ times any nonvanishing section of $A$. Along $S$
use the divisor
\[
                 R+\sum_e(\pi^*D_e-U_e).
\]
It has class $A+S$ and misses $S$. At step $e$ the local
equation $t$ above pulls back with one exceptional factor,
and division by this factor is a unit on $S_e$. Thus
$\pi^*D_e-U_e$ is effective and disjoint from $S$ even
after the later pullbacks. Now
$L=(h-1)A+R+(A+S)$ is generated.

\proofstep{Choice of $w_0$} Write $A$ as the pullback of a very ample class $A_0$ on the
product before the blowups. Near $P\subset R$, the map to
that product times $\mathbf P^1$ is an isomorphism.
All sections of $mh A_0$ vanishing on the image of $P$ in
the product, multiplied after pullback by the defining
section of $S$ to power $m$ and a section of $mR$
nonvanishing on $R$, give sections of $mL$ vanishing on $P$.
For $m$ sufficiently large their differentials generate the
conormal directions from the product, by
\cite[Proposition 28.27.13(7)]{Stacks} applied to the ideal
of the image. A section of $mR$ vanishing simply on $R$,
used with sections of $mhA$ nonzero at the point in question
and the same factor from $S$, supplies the last direction.
Thus the derivatives modulo the base directions from $B$
span a bundle of rank $d+1$ on $P$, of dimension $d$.
The bad sections vanishing to first order in these directions
somewhere lie in the projection of an incidence of dimension
at most the section-space dimension minus one. Choose $w_0$
outside this projection and complete to generators with
$r\ge1$.

\proofstep{The incidence variety} The incidence $I$ is again a projective bundle of lines over
$C$, giving integrality, projectivity and the asserted
smoothness along the support. Over the complement in $W$ of the $D_e$ the fiber
of $C$ is a projective line, and $mL$ has degree $2m$
there. Every section on this fiber vanishes somewhere,
including the zero section. Thus the image in
$W\times\mathbf P^r$ contains a dense open set, and it is
closed by projectivity. On the affine parameter chart
$t_0=1$ the derivative
of its equation along the fibers over $B$ is nonzero at
each point of $\widehat P$. The projection $C\to B$ is smooth
there by the same neighborhood description. The relative
Jacobian criterion gives smoothness along $\widehat P$ and
hence dominance over the integral base. Indeed in standard
smooth coordinates the extra equation appends one independent
row to the relative Jacobian, so a maximal minor is a unit
locally, and the smooth locus maps openly to the base
\cite[Tags 00T6, 01V7, 056G]{Stacks}.

For the new
hyperplane class $T$ on $I$, the bundle calculation above
gives
$T^r-mLT^{r-1}+\cdots+(-mL)^r=0$.
Multiply by $\Theta\widetilde v$ and use $\Theta L v=0$
to get the first part of \eqref{eq:challenge}. The second
follows by restricting along $\widehat P\to P\subset R$.
\end{proof}

For a fixed collection of systems, consider the following
\emph{averaging hypothesis}. For the incidences above, including those
smooth only near the supports, with supports and coefficients
pulled back from finite products of that collection, require
\begin{equation}\label{eq:vanish}
 \alpha^*\beta\,z=0
 \quad\Longrightarrow\quad
 \mathfrak m\bigl(g\deg(z|_{\widehat P})\bigr)=0
       \quad\text{for every test coefficient }g
\end{equation}
for every class $z$ of codimension $d$ with this support.
It would suffice to require it on the span of the pullbacks
of $x,y$. The base is a product of projective spaces, the
relative dimension at the test variety is $2d$, and the
test variety lies in the smooth locus of the projection.
This hypothesis concerns particular coefficient systems. It is false for the
systems of Example~\ref{ex:square} below.

\begin{theorem}\label{thm:conditionalgeom}
Let $\mathcal C$ be a collection of systems on a fixed index set with a fixed
free ultrafilter, and assume \eqref{eq:vanish} for all incidences of
Lemma~\ref{lem:incidence} built from finite exterior products of members of
$\mathcal C$. Then no data satisfying
\eqref{eq:geigen} with systems in that collection can have strictly
negative rational $(-1)^j\mu_i$ for all $i$. Suppose further
that on one fixed geometry in the collection \eqref{eq:geigen}
holds for a common $\mu$ ranging over a nonempty open real
interval, allowing the coefficients to vary, with all these coefficient
systems in the collection. Then for all data satisfying
\eqref{eq:geigen} with common real $\mu$ and systems in the collection
\[
                        (-1)^j\mu\ge0 .
\]
\end{theorem}
\begin{proof}
The set of parameters constructed by
Proposition~\ref{prop:conversion} and finite products is
closed under addition by Corollary~\ref{cor:productsign}.
By Lemma~\ref{lem:incidence} and \eqref{eq:vanish} it contains
no positive even integer. It therefore contains no positive
rational, since $2v\cdot(u/v)=2u$ for positive integers $u,v$. This proves the first
conclusion. In the interval case shrink the interval to
avoid $0$ and $(-1)^jc$ on that fixed geometry. The map of
Proposition~\ref{prop:conversion} is nonconstant and strictly
monotone there. Thus the set of parameters contains an open
interval. As in Lemma~\ref{lem:scalar} it can contain no
positive real. A negative $b=(-1)^j\mu$ would give the
positive parameter $b/(b-c)$, proving the claim.
\end{proof}

\begin{remark}[Strength of the hypothesis]\label{c04:rem-strength}
Hypothesis \eqref{eq:vanish} implies the
conclusion and is therefore at least as strong as it. With constant
coefficients the conclusion is a case of Grothendieck's Hodge standard
conjecture over $\bar{\mathbb F}_p$, which is open in general. By
Example~\ref{ex:square}, \eqref{eq:vanish} fails for some collections, including
ones with finite monodromy. For the systems of
Theorem~\ref{thm:latsign} we use a coherent version
on the required test classes in Corollary~\ref{cor:latcoherent}.
The theorem also gives a sign only for classes satisfying \eqref{eq:geigen}.
Passing to the intersection
form on general primitive classes would need a spectral decomposition that is
not available for these coefficients.
\end{remark}

One application of the rational version requires no interval.
Keep $X$, $Z$, $H$, the list $(Z_i)_{i\in I}$ and the systems fixed,
fix coefficients $u_i$ in the trivializations on the $Z_i$, and put
\[
 t_v=\sum_{i\in I}[Z_i,v_iu_i],\qquad
 V=\{v\in\R^I:\ H^{a+1}t_v=0\}
\]
for $v\in\R^I$. Call $V$ the primitive subspace. Suppose
there is a real symmetric rational matrix $M$ with
\[
 \deg\bigl((H^at_v)|_{Z_i}\bigr)=(Mv)_iu_i\qquad(v\in V,\ i\in I).
\]
Suppose $V$ is defined over $\Q$.
Assume that for every $v\in V$, a nonzero coordinate $v_i$ gives $\mathfrak m(gv_iu_i)\ne0$ for some test coefficient $g$.
Assume \eqref{eq:vanish} holds for the resulting systems, as in
Theorem~\ref{thm:conditionalgeom}.

\begin{corollary}\label{c04b:cor-rational}
Under these assumptions no $v$ in the primitive subspace satisfies
$(-1)^jMv=bv$ with $v\ne0$ and $b<0$.
\end{corollary}

\begin{proof}
\proofstep{A rational approximation} Let $v\in V$, $v\ne0$, with $(-1)^jMv=bv$ and $b<0$. Put
$S=\{i\in I: v_i\ne0\}$, which is nonempty, and
\[
 V_S=\{w\in V:\ w_k=0\ (k\notin S)\},\qquad
 U=\{w\in V_S:\ w_i\big((-1)^jMw\big)_i<0\ (i\in S)\}.
\]
The subspace $V_S$ is cut out by the rational equations of $V$
and the equations $w_k=0$. Gaussian elimination gives it a basis
in $\Q^I$, so $V_S\cap\Q^I$ is dense in $V_S$. The set $U$ is open
in $V_S$, and $v\in U$ since
\[
 v_i\big((-1)^jMv\big)_i=bv_i^2<0\qquad(i\in S).
\]
Choose $w\in U\cap\Q^I$.

\proofstep{The relations \eqref{eq:geigen} for $w$} Take the list $(Z_i)_{i\in S}$, the coefficients $f_i=w_iu_i$ and
$t=\sum_{i\in S}[Z_i,f_i]$. Since $w_k=0$ for $k\notin S$ and
$[Z_k,0]=0$, we have $t=t_w$. First,
$H^{a+1}t=H^{a+1}t_w=0$ because $w\in V$. Second, for $i\in S$
the inequality defining $U$ forces $w_i\ne0$. Put
\[
 \mu_i=\frac{(Mw)_i}{w_i}\in\Q,\qquad
 (-1)^j\mu_i=\frac{w_i\big((-1)^jMw\big)_i}{w_i^2}<0 .
\]
The degree of $(H^at)|_{Z_i}=(H^at_w)|_{Z_i}$ is
$(Mw)_iu_i=\mu_iw_iu_i=\mu_if_i$, which is the degree of
$[\mathrm{pt}]\mu_if_i$. By Lemma~\ref{lem:point} the second
identity holds. Third, any $i_0\in S$ has $w_{i_0}\ne0$, and the
detection hypothesis gives $g$ with $\mathfrak m(gf_{i_0})\ne0$.

\proofstep{Conclusion} Since $X$, $Z$, $H$, the $Z_i$ and the systems are
those fixed above, and \eqref{eq:vanish} holds for every class with the
prescribed support, it applies to the new coefficients. These
data satisfy \eqref{eq:geigen} with $(-1)^j\mu_i$ rational and strictly
negative for every $i\in S$. This contradicts the first conclusion
of Theorem~\ref{thm:conditionalgeom}.
\end{proof}

This reasoning requires a rational
description of the primitive subspace. It does not furnish
one for general coefficients on a probability space.

\subsection{An interval with geometric weights and an example}\label{c04:warning}

\sectionopening{In this subsection, we state the compatibility required to
use Proposition~\ref{prop:interval} in Theorem~\ref{thm:conditionalgeom},
and give a smooth fourfold with geometric weights and unitary transport on
which \eqref{eq:vanish} fails (Example~\ref{ex:square}). The fourfold for the
group of Lemma~\ref{lem:cycle} is constructed in
Proposition~\ref{prop:latinterval}.}

Suppose a fourfold has smooth integral divisors $Z_i$,
$i=0,\ldots,b-1$, over the indicated orbits, and trivializations
such that the degree of the restriction to $Z_j$ of
$H^2[Z_i,f]$ is
\[
        \sum_{\delta\in\Gamma}m(\delta z_i,z_j)\rho(\delta)f .
\]
For a transverse intersection each component contributes the
degree of $H^2$ on it times the transport from $i$ to $j$.
This follows from refined restriction of the divisor and
the coefficient identifications. A self-intersection gives
$\int_{Z_i} H^2 c_1(N_{Z_i/X})$ at the identity. If the
trivializations on the chosen lifts have been changed by
$\rho(\lambda_i)$, the transport in the original coordinates
is $\rho(\lambda_j^{-1}\delta\lambda_i)$. Substituting
$f_i=\rho(\lambda_i^{-1})u_i$ thus changes the $j$th
component by just $\rho(\lambda_j^{-1})$.

If point pushforwards in the lift coordinates satisfy
\eqref{eq:pointloop}, then $H^3[Z_i,f_i]$ is zero for each
of the waves in that proposition. Indeed it is
$(\int_{Z_i}H^3)P_i u_i$ by Lemma~\ref{lem:point}.

For a fourfold as above, constructed in
Proposition~\ref{prop:latinterval} for the group
of Lemma~\ref{lem:cycle}, this proves \eqref{eq:geigen} with $j=1,a=2$ and common
$\mu$ in an open interval. Under \eqref{eq:vanish} every eigenvalue of every
$J_\theta$, $\theta\notin\R$, would then have to be $\le0$; this is a necessary numerical condition on any
realization. The coefficient test can be
taken to be complex conjugation of a nonzero component.
The conversion gives $c=3R^2/n^2$ and $l=\mu/(\mu+c)$
for the fixed geometry. Realizing this description together
with \eqref{eq:vanish} is an additional requirement.

\begin{example}\label{ex:square}
Even a smooth fourfold with genuine geometric weights,
point identifications and unitary transport need not permit
\eqref{eq:vanish} on the resulting incidences.
\end{example}
\begin{proof}
Take $X=\mathbf P^1\times\mathbf P^1\times\mathbf P^2$,
with $H$ of multidegree $(1,1,1)$. Take as $Z_i$ the four
divisors given by the fibers at zero and infinity of the two
rulings, ordered cyclically around the square. Use their union
as support. The two neighbors of each component meet it in
copies of $\mathbf P^2$, with no triple intersections. Each
$H^2$-degree on those meetings is one. All self-intersections
are zero since a fiber can be moved to a disjoint one.
Also $\int_{Z_i} H^3=3$, by expanding on
$\mathbf P^1\times\mathbf P^2$.

Let $\Z$ act on $\Z_r$ by translations for a prime $r$,
using Haar probability and all congruence step functions.
Let $U$ be the operator of the positive generator. For each
$\theta$ on the unit circle, the proof of Lemma~\ref{lem:waves}
with orbit lengths $r^j$ gives $Uf=\theta f$ with
$f\bar f=1$. Trivialize on the four components. Glue by
identity on three successive intersections and use $U$ from
component zero to component three along the remaining side.
This defines the transports on all subvarieties since the
intersections are disjoint. In \eqref{eq:weighted} all point
maps agree along the first three edges by
Lemma~\ref{lem:point}. The last edge therefore kills the
point class of $f$ if $\theta\ne1$.

Put $f_a=e^{\mathrm i a t}f$ for indices $a=0,1,2,3$
and $\theta=e^{4\mathrm i t}$. In the equation of index three the wrap term
is $Uf=\theta f$, and in that of index zero it is
$U^{-1}f_3=e^{-\mathrm i t}f$. Thus the eigenvalue in
\eqref{eq:geigen} is $2\cos t$ with $j=1$, $a=2$, and
primitivity holds whenever $\theta\ne1$. At $t=\pi/3$
the signed eigenvalue is $-1$. Taking $r=3$ one can even
take $f$ at the first congruence level. By the first
conclusion of Theorem~\ref{thm:conditionalgeom}, some finite
product of the resulting data violates \eqref{eq:vanish}.
\end{proof}

\begin{lemma}\label{c04b:lem-formal}
Let $X$ and $Z_0,\dots,Z_3$ be as in Example~\ref{ex:square}, and let
$\lambda\in k^\times$, $\lambda\ne1$, play the role of $U$. Take
formal sections of a fixed line bundle of multidegree
$(a,b,c)$ along each $Z_i$, agreeing on
common completions after the prescribed constant transports.
Then their restrictions to the support all vanish.
\end{lemma}

\begin{proof}
Fix any point of $\mathbf P^2$ and work on its surface
fiber. A section along the horizontal side $y=0$ is a series
$\sum_{j\ge0}f_j(x)y^j$ with each $\deg f_j\le a$, by using
the two charts of the first ruling. On the adjacent vertical
side a section has the form $\sum_{i\ge0}g_i(y)x^i$ with
$\deg g_i\le b$. For $a,b\ge0$, agreement at the formal
corner forces both to come from a single polynomial of
bidegree at most $(a,b)$ up to their scalar transition.
The same polynomial, expressed in the chart at infinity
by reversing the corresponding exponents, gives the unique
continuation around the next corner. After a circuit it
equals itself multiplied by $\lambda$, so it is zero.

For a negative degree in either ruling, two of the sides
already have only zero sections, forcing zero on the others
by the corner identities. This applies on every surface
fiber.
\end{proof}

In particular one cannot obtain a nonvanishing
factorization at a point by pairing such sections with
sections for the inverse transport. This calculation separates
the cycle of intersections from a construction that also
supplies compatible formal sections.

\section{A finite test for averaging}\label{sec:finitetest}

\sectionopening{In this section, we reformulate the averaging hypothesis
\eqref{eq:vanish} of Subsection~\ref{sec:conic} by uniform estimates
involving only finitely many cycle symbols at a time
(Theorem~\ref{thm:finitetest}). This separates the norm in which the
relations hold from the norm in which the conclusion is needed. We give dual
formulations by finitely additive charges
(Propositions~\ref{prop:chargeseparation} and~\ref{prop:globalcharges},
Subsection~\ref{c04:charges}), and show by an example that the constant in
the estimate must be uniform over finite quotients
(Example~\ref{c04:ex-quotients}, Subsection~\ref{c04:quotients}).}

In this section the transports
are group translations on $\mathcal M$ for the probability
algebra $\mathcal B$ of \S\ref{sec:bloch}. Let $\mathcal E$
denote its invariant Boolean algebra of sets. For all bounded
measurable functions use all measurable sets. Write
$\|f\|_1=\int_\Omega |f|$, and $\|f\|_\infty=\max_i\sup_\Omega|f_i|$
for a tuple $f=(f_i)$.

Fix one geometry with test $\widehat P$. Use
$D$ for multiplication by $\alpha^*\beta$ on the supported
groups and $P$ for degree after restriction to $\widehat P$.
For a finite list $I$ of source symbols choose representatives
for their images under $D$, and let $J$ be a finite list
of target relations with arbitrary coefficients allowed in
each. Denote by $D_I$ the matrix of chosen representatives,
by $Q_J$ the matrix with the relations as columns, and by
$P_I$ the degree row. Use the union of all target symbols
that occur as the row set of $D_I,Q_J$.

Entries are finite
linear combinations of translations with rational coefficients.
Indeed the divisor description of \eqref{eq:weighted}
gives precisely such relations, and each image of a
fundamental cycle can be represented by a finite rational
cycle, with coefficient transported from that source. A change
of representative contributes only finitely many more
relations. Empty lists and the zero map are allowed. The
same notation applies to any algebraic presentation by
these types of generators, relations and operators.

\begin{theorem}\label{thm:finitetest}
The assertion
\[
     Dz=0\quad\Longrightarrow\quad
              \mathfrak m(gPz)=0\quad(g\in\mathcal M)
\]
is equivalent to the following statement. For each finite
$I,J$ and $\epsilon>0$ there is a finite $W\ge0$ such that
\begin{equation}\label{eq:finiteestimate}
  \|P_I f\|_1\le
    \epsilon(\|f\|_\infty+\|u\|_\infty)
       +W\|D_I f-Q_Ju\|_\infty
 \qquad (f\in\mathcal B^I,\ u\in\mathcal B^J).
\end{equation}
It suffices to test step functions. In particular, if
the assertion holds for one free ultrafilter, it holds for
every free ultrafilter.
\end{theorem}
\begin{proof}
\proofstep{The assertion implies the estimate} If the estimate fails, choose violations with $W=n$, normalized
by $\|f_n\|_\infty+\|u_n\|_\infty=1$. As $P_I$ is
bounded in supremum norm, $\|D_I f_n-Q_Ju_n\|_\infty\to0$. The class $z$ represented by the
sequence $f_n$ has $Dz=0$ in the algebraic quotient with
coefficients in $\mathcal M$. But the test
$g=\overline{Pz}$ gives
\[
  \mathfrak m(gPz)=\lim_{\mathcal F}\int_\Omega |P_I f_n|^2
                         \ge\epsilon^2
\]
by Cauchy--Schwarz on the probability space, for every free
ultrafilter $\mathcal F$.

\proofstep{The estimate implies the assertion} A class with $Dz=0$
has a finite representative, and $Dz=0$ is expressed by finitely many
relations in the target. This uses the algebraic quotient in
\eqref{eq:weighted}. Lift their coefficients to bounded
sequences $f_n,u_n$. The residual tends uniformly to zero
because there are only finitely many target symbols.
Apply \eqref{eq:finiteestimate} and then let $\epsilon$
decrease to zero to get $\|P_I f_n\|_1\to0$. This suffices
for every bounded test sequence. Finally the maps in the
estimate are continuous for the uniform norms, so density
gives the step function assertion.
\end{proof}

\subsection{Testing bounded additive charges}\label{c04:charges}

\sectionopening{In this subsection, we give a dual formulation of
\eqref{eq:finiteestimate} requiring only finite-coordinate inequalities for
finitely additive charges: a necessary and sufficient version for each finite
test (Proposition~\ref{prop:chargeseparation}), and a stronger sufficient
version suited to a construction with a common auxiliary class
(Proposition~\ref{prop:globalcharges}).}

Set $T=(D_I,-Q_J)$ and $P'=(P_I,0)$, temporarily using only
real step functions. Let $B_1$ be the ball of tuples of
finitely additive real charges on $\mathcal E$, one per
source and relation coordinate, with sum of total variations
at most one. Define $B_2$ in the same way for the target
coordinates. A charge acts by integration of step functions,
and the total variation of a charge $S$ is $\sup\sum_k|S(E_k)|$
over finite partitions $(E_k)$ of $\Omega$ in $\mathcal E$. Write $P'_E$ for
the functional $v\mapsto\int_E P'v$.

\begin{proposition}\label{prop:chargeseparation}
For each finite $I,J$, \eqref{eq:finiteestimate} for every
$\epsilon>0$ is equivalent to
\begin{equation}\label{eq:dualtest}
    \forall\delta>0\ \exists W<\infty\ \forall E\in\mathcal E,
           \qquad P'_E\in\delta B_1+W T^*B_2.
\end{equation}
The constant $W$ may always be taken nonnegative.
\end{proposition}
\begin{proof}
\proofstep{Compactness} The balls are compact in the topology of values on sets.
Indeed finite additivity and the bounds on finite partitions
are closed conditions in a product of closed intervals.
For a direct compactness proof, extend any family of closed
sets with the finite intersection property to an ultrafilter.
Its coordinate limits belong to every closed set in the
family by convergence on finite coordinate sets. The sets
in the sum in \eqref{eq:dualtest} are convex and symmetric.
The sum is compact by continuity, since a matrix entry uses
only finitely many translations.

\proofstep{Separation} If a point is outside the
sum, some finite coordinate projection still separates it.
In that Euclidean space the vector from the nearest point
of the projected sum to the given point strictly separates,
by differentiating squared distance on each segment. The
resulting linear functional on charges is evaluation on a
tuple of step functions. By the variation bound and signed
point masses, $\sup_{S\in B_i}S(v)=\|v\|_\infty$ for a step
tuple $v$ ($i=1,2$).

\proofstep{The two estimates} Thus \eqref{eq:dualtest} is equivalent to
\[
  \left|\int_E P'v\right|
       \le\delta\|v\|_\infty+W\|Tv\|_\infty
\]
for all real step tuples $v$ and all $E$. This follows from
\eqref{eq:finiteestimate} with $\epsilon=\delta/2$.
Conversely take $E$ separately where $P'v$ is positive
and negative. Adding gives an $L^1$ bound with twice the
right side. For complex tuples apply this to the real and
imaginary parts, using $\delta=\epsilon/4$, and pass to
uniform limits.
\end{proof}

For the second version take all symbols of the source and
target, allowing an endomorphism $D$ of one larger group.
A family of charges \emph{satisfies the relations} if its
pairing with every relation with arbitrary step function
coefficient is zero. With nonnegative finite bounds $b_i$
on the symbols, let $\mathcal K_b$ consist of real families
satisfying the relations and $|S_i(E)|\le b_i$ for all
$E\in\mathcal E$. Use $\mathcal K_{b'}$ similarly on the
target. These conditions are closed in the product topology.
Every such charge at $i$ has variation at most $2b_i$, by
grouping the sets of any finite partition according to
the signs of their charges. On these families $D^*$ is
well defined, independently of representatives.

\begin{proposition}\label{prop:globalcharges}
Let $L_0$ be one fixed family of charges and
$L_E=L_0+\int_E P$ as functionals on source symbols for
$E\in\mathcal E$. Suppose there are $b,b'$ as above and,
for each $\delta>0$, a finite $W_\delta\ge0$ such that for
$L=L_0$ and all $L_E$,
\begin{equation}\label{eq:charged}
 |\ell(L)|\le
 \delta\sup_{S\in\mathcal K_b}|\ell(S)|
 +W_\delta\sup_{S\in\mathcal K_{b'}}|\ell(D^*S)|
\end{equation}
for every real linear functional involving finitely many
coordinates $(i,E)$. Then \eqref{eq:finiteestimate} holds
for all finite lists. The same holds if the given differences
$L_E-L_0$ are multiplied by a common nonzero real constant.
\end{proposition}
\begin{proof}
By the compact separation proof just given,
\eqref{eq:charged} is equivalent to
$L=\delta S+W_\delta D^*S'$ with
$S\in\mathcal K_b$, $S'\in\mathcal K_{b'}$. Subtract
the two decompositions and evaluate on a real step tuple
$f$ in $I$. If $K$ is the finite set of target coordinates
in $D_I,Q_J$, then
\[
 \left|\int_E P_I f\right|\le
 4\delta\sum_{i\in I} b_i\|f\|_\infty
 +4W_\delta\sum_{k\in K} b'_k
                \|D_I f-Q_Ju\|_\infty .
\]
Indeed each of the two target charges annihilates $Q_Ju$.
Now proceed as in Proposition~\ref{prop:chargeseparation},
taking $\delta$ small enough depending on the fixed lists and
desired error. A fixed nonzero multiplier is absorbed by
division.
\end{proof}

Several simplifications apply to this sufficient condition.
If $H_i$ are the individual hyperplane operations, repeated
according to their exponents in $\alpha^*\beta$, one may
replace $D$ on the total graded group by
$\prod_i(1-\exp H_i)$. The commuting $H_i$ lower the
dimension filtration and are nilpotent. Each factor is
$-H_i$ times a polynomial with constant term one, hence
the products have the same kernel. The proof of
Theorem~\ref{thm:finitetest} then applies with the new
matrix.

A bundle of rank $r>0$ appearing as an auxiliary
factor on the test may act by $r$ plus operators of positive
codimension. On $z|_{\widehat P}$ in dimension zero these
latter operators vanish. Thus division by $r$ gives exactly
the same degree, even before taking any limits. In the
corresponding calculation with sheaves, a vector bundle
tensored with a skyscraper sheaf at a closed point gives a
direct sum of $r$ copies, with the same conclusion.

\subsection{Uniformity over finite quotients}\label{c04:quotients}

\sectionopening{In this subsection, we show by an example of translations on
$\Z_r$ that the constant $W$ in \eqref{eq:finiteestimate} must be uniform
over the finite quotients (Example~\ref{c04:ex-quotients}), and give a
criterion on the torus for matrices of commuting translations
(Proposition~\ref{c04:prop-torus}). We use the notation $T,P'$ of
Subsection~\ref{c04:charges}.}

Suppose the Boolean algebra is the union of algebras from
finite equivariant quotients. If those quotients are directed
by refinement, all step tuples occur at some level, so
a common $W$ on the finite quotients suffices. Even for an
integral symmetric matrix the uniformity of $W$ over the quotients is
necessary.

\begin{example}\label{c04:ex-quotients}
Let $S$ denote translation by one on $\Z_r$
as above and set
\[
               T=S^2+S^{-2}-S-S^{-1}-1,\qquad P'=1 .
\]
Then $T$ is invertible on every quotient $\Z/r^n\Z$, with integral
determinant of absolute value at least one, but for $\epsilon<1$ no finite
$W$ satisfies \eqref{eq:finiteestimate} with $T$ and $P'$ in place of
$(D_I,-Q_J)$ and $(P_I,0)$.
\end{example}

\begin{proof}
On each quotient $\Z/r^n\Z$ the Fourier characters are a
basis by the geometric sum formula. At an eigenvalue $z$ of
$S$, the equation $T(z)=0$ reduces to $u^2-u-3=0$ with
$u=z+z^{-1}$. The root $(1+\sqrt{13})/2$ exceeds two, and
the other root is its algebraic conjugate. Neither is the
sum of a root of unity and its inverse, since all conjugates
of such a sum belong to $[-2,2]$. For the last assertion one
can also eliminate $z$ using
$P_0=2$, $P_1=u$, $P_{j+1}=uP_j-P_{j-1}$.
All roots of $P_j(u)-2$ for $j>0$ are of the form
$2\cos(2\pi a/j)$, by solving $z+z^{-1}=u$. Thus $T$ is
invertible at every level, with integral determinant of
absolute value at least one.

Nevertheless $(1-\sqrt{13})/2\in(-2,2)$ gives a root of
$T$ on the unit circle. Choose $r^n$th roots of unity
nearest this root and the corresponding characters $v_n$.
Then $\|v_n\|_\infty=\|P'v_n\|_1=1$, while
$\|Tv_n\|_\infty=O(r^{-n})$ by the bounded derivative on
the circle. No finite $W$ works for $\epsilon<1$.
\end{proof}

The example concerns matrices of translations only, not the
matrices of the incidence varieties.

\begin{proposition}\label{c04:prop-torus}
On a product of $b$ copies of $\Z_r$ with its congruence
algebra suppose all entries of $T,P'$ are Laurent polynomials
in the $b$ coordinate translations. Then \eqref{eq:finiteestimate}, with
$T$ and $P'$ in place of $(D_I,-Q_J)$ and $(P_I,0)$, holds for these fixed
matrices and every $\epsilon>0$ if and only if
\begin{equation}\label{eq:torus}
       \ker T(z)\subseteq\ker P'(z)\qquad (z\in (S^1)^b).
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{Necessity} Approximate any $z$ by tuples of $r^n$th
roots of unity and multiply a vector in $\ker T(z)$ by
the respective character.

\proofstep{Sufficiency} Given
$\delta>0$ there is a finite $C_\delta$ such that
\[
    |P'(z)v|\le\delta\|v\|_2+C_\delta\|T(z)v\|_2
\]
uniformly in $z$. Otherwise normalize to a unit vector, take
$C_\delta=n$ and pass to a convergent subsequence of pairs
$(z,v)$ on the product of the compact torus and the unit
sphere. The limit contradicts \eqref{eq:torus}. Apply this
estimate independently on each Fourier component, then the
triangle inequality and Parseval on the finite abelian group.
The resulting $L^2$ bound yields the required estimate since
$\|P'v\|_1\le\|P'v\|_2$ and $\|v\|_2\le\sqrt m\,\|v\|_\infty$
for a tuple $v$ with $m$ entries. Adjust
$\delta$ and use density.
\end{proof}

This argument does not treat
noncommuting arithmetic actions.

\paperpart{Crossing bounds and separation of flags}\label{part:flags}
\section{An obstruction to exchanging two tensor factors}\label{sec:exchange}

\sectionopening{In this section, we give the matrix estimate behind one
approach to averaging variable coefficients: it uses large spaces on which a
short list of operators has a prescribed small image, yet an exchange of
coordinates has a large image (Theorem~\ref{thm:exchange} and
Corollary~\ref{cor:exchange}). The estimate allows an arbitrary auxiliary
dimension, which is essential for a subsequent normalization by dimension.
We convert it into an additive rank (Proposition~\ref{prop:additive},
Subsection~\ref{sec:addrank}) and into a dimension function on subspaces
(Theorem~\ref{thm:subspace}, Subsection~\ref{sec:subspaces}). This part of
the argument applies the modular crossing bound,
Theorem~\textup{(X)} of Section~\ref{sec:shortwords}, at the single prime $p$ equal to the characteristic
of the field $k$ below. The later geometric sections apply the estimate to a
comparison on incidences.}

Let $p$ be a prime, $k=\overline{\mathbf F}_p$, $q\ge1$ an integer,
$N=2^q$, and $d\ge1$. In standard bases write
\[
  X_d(u\otimes v\otimes z)=v\otimes u\otimes z
      \quad (u,v\in k^N,\ z\in k^d).
\]
All closures here are Zariski closures, taken in the space of
matrix entries. Write $M_j=M_j(k)$ for the space of square
matrices of size $j$.

\begin{theorem}\label{thm:exchange}
Apply Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at the
prime $p$, and let $k=\overline{\mathbf F}_p$. There are a constant
$c_{\rm X}>0$ and an infinite set $\mathcal N_{\rm X}\subseteq\mathbf N$
with the following property. Let $\nu\in\mathcal N_{\rm X}$, let $q$ be an
integer with $\nu\le q\le2\nu$, put $N=2^q$, and let
$W_1,\ldots,W_a\in M_N(\Z)$ with $0\le a\le 2^{c_{\rm X}\sqrt\nu}$, viewed
in $M_N(k)$. Then for every $d\ge1$
\begin{equation}\label{eq:exchange}
 X_d\ \notin\
 \overline{\left\{
      \sum_{i=1}^a W_i\otimes A_i+E\
       \middle|\ A_i\in M_{Nd},\
             \operatorname{rank}E\le c_{\rm X}N^2d
        \right\}} .
\end{equation}
One may take $c_{\rm X}$ to be the constant $c$ of
Theorem~\ref{b1:main}.
\end{theorem}

The matrices $W_i$ are fixed integer matrices: they do not vary inside the
set being closed. The bound is asserted only for $q$ in the intervals
$[\nu,2\nu]$, $\nu\in\mathcal N_{\rm X}$, and only in characteristic $p$.
Below, Theorem~\ref{thm:register} removes the restriction on $q$ by choosing
an auxiliary dimension. Neither varying matrices nor characteristic zero
is used later.

\begin{proof}
By Theorem~\ref{b1:main}, Theorem~\textup{(X)} at $p$ gives
$\mathrm{ShortWords}(\overline{\mathbf F}_p)$
(Definition~\ref{b1:shortwords}). Let $c_{\rm X}$ be its constant and
$\mathcal N_{\rm X}$ the infinite set of $n$ for which it holds. Let
$\nu,q,N,W_i,d$ be as in the statement. Put $\iota=[N]$, $Z=[d]$ and
$\mathcal L=\{W_1,\ldots,W_a\}\subseteq\mathrm{Mat}_\iota(\Z)$. Then
$|\mathcal L|\le a\le2^{c_{\rm X}\sqrt\nu}$ and $|\iota|=2^q$ with
$\nu\le q\le2\nu$, so $\mathcal L$ is $c_{\rm X}$-far over
$\overline{\mathbf F}_p$. In the standard bases $X_d$ is the matrix $X_Z$ of
Definition~\ref{b1:def-exchange}: both have entry $1$ at
$((i,j,s),(i',j',s'))$ exactly when $(i,j,s)=(j',i',s')$, with the
identification $\iota\times\iota\times Z=\iota\times(\iota\times Z)$ used
for $W_i\otimes A_i$. Grouping equal $W_i$, put
$\alpha(w)=\sum_{i:\,W_i=w}A_i$. Then the set in \eqref{eq:exchange} is
the set of $\sum_{w\in\mathcal L}w\otimes\alpha(w)+E$ with
$\alpha\colon\mathcal L\to\mathrm{Mat}_{\iota\times Z}(k)$ arbitrary and
$\operatorname{rank}E\le c_{\rm X}|\iota|^2|Z|$. By
Definition~\ref{b1:far}, $X_Z$ is not in its Zariski closure. For $a=0$
the list is empty, and the same definition applies to
$\mathcal L=\emptyset$.
\end{proof}

\begin{remark}\label{rem:exchangeS}
A different route aims at a stronger bound, with varying
$W_i$, over every algebraically closed field and with $2^{-10}$ in place of
$c_{\rm X}$. It uses instead a hypothesis on spectral points of tensors with
six tensor factors (a special case of a claim in the preprint
\cite[Theorem 1.2]{OEuclid}) and the method of
\cite[\S\S2.5--2.6]{OTate}. That route is not used in this paper, and we
make no claim about it.
\end{remark}

\begin{corollary}\label{cor:exchange}
(Applying Theorem~\textup{(X)} of Section~\ref{sec:shortwords}.)
Let $\nu,q,N$ and $W_1,\ldots,W_a\in M_N(\Z)$, $a\le2^{c_{\rm X}\sqrt\nu}$,
be as in Theorem~\ref{thm:exchange}, and put
$V=\sum_i W_i\otimes M_N\subset M_{N^2}$. If a direct sum of
$d$ copies of $X_1$ belongs to the closure of $d$ by $d$ block
matrices with blocks in $V$ plus errors of rank at most $r$, then
$r>c_{\rm X}N^2d$.
\end{corollary}
\begin{proof}
Move the copy index to the last tensor factor on both sides.
This invertible rearrangement preserves ranks and closures.
For each $i$ collect the $M_N$-coefficients of $W_i$ in the $d\times d$
blocks into one $A_i\in M_N\otimes M_d=M_{Nd}$ and apply the theorem. An empty list can
be enlarged by a zero matrix.
\end{proof}

\subsection{From separation to an additive rank}\label{sec:addrank}

\sectionopening{In this subsection, we convert the exchange bound of
Corollary~\ref{cor:exchange} into a rank function $\rho$ on matrices over the
ring $R=k\oplus M_m$, monotone and additive on direct sums
(Proposition~\ref{prop:additive}). It is used in Lemma~\ref{lem:module} and
Theorem~\ref{thm:subspace} of Subsection~\ref{sec:subspaces}.}

We use countability in what follows. From now on $p$ is the prime at which
Theorem~\textup{(X)} of Section~\ref{sec:shortwords} is applied, and
$k=\overline{\mathbf F}_p$ as in Theorem~\ref{thm:exchange}; characteristic
zero is not used. Set $m=N^2$ and form the commutative ring
$R=k\oplus M_m$ with
\[
   (a,B)(a',B')=(aa',aB'+a'B),\qquad
   \tau(B)=(0,B).
\]
Thus the second summand is a square-zero ideal. For a block
matrix $B$ let $\tau B$ apply $\tau$ entrywise. Write
$|B|$ for its ordinary rank after expanding its blocks over $k$.

\begin{proposition}\label{prop:additive}
(Applying Theorem~\textup{(X)} of Section~\ref{sec:shortwords}.)
With $V$ as in Corollary~\ref{cor:exchange}, there exists a
nonnegative finite function $\rho$ on all rectangular matrices
over $R$ such that
\begin{align*}
 \rho(0)&=0,\qquad \rho(PAQ)\le\rho(A),\\
 \rho(A\oplus B)&=\rho(A)+\rho(B)
            \le \rho\begin{pmatrix}A&D\\0&B\end{pmatrix},\\
 \rho(\tau X_1)&\ge c_{\rm X}m,\qquad
 \rho(\tau B)\le |B-B_0|\quad
                \text{if every block of $B_0$ lies in $V$.}
\end{align*}
Here $X_1$ counts as a single block. In particular
$0<\rho(1_R)<\infty$.
\end{proposition}

\begin{proof}
\proofstep{The closed sets $\mathcal Z_r$} For any block format let $\mathcal Z_r$ be the closure of the
set of sums of a matrix with blocks in $V$ and an error $E$
with $|E|\le r$. Then
$\mathcal Z_r+\mathcal Z_s\subseteq\mathcal Z_{r+s}$.
For the unclosed sets this follows from ordinary subadditivity
of rank. Extend first in one variable and then the other by
continuity of translation.

\proofstep{The function $c$} For an $R$-matrix $A$, write $A'$ for its scalar components
expanded into scalar matrices in $M_m$, and $A''$ for its
second components. Put
\[
 c(A)=\min\{r\in\Z_{\ge0}:\ (PAQ)''\in\mathcal Z_r
                         \text{ for all compatible }P,Q\}.
\]
If $A$ has $j$ columns this minimum is at most $2jm$, since
$(PAQ)''=(PA)'Q''+(PA)''Q'$ is a sum of two matrices
each factoring through $k^{jm}$. Immediately $c(0)=0$,
$c(PAQ)\le c(A)$, and $c(A\oplus B)\le c(A)+c(B)$ by the
sum property above. Also $(P(\tau B)Q)''=P'BQ'$, with
$P'B_0Q'$ still having blocks in $V$. This proves the desired
upper estimate for $c(\tau B)$. By taking $P,Q$ to be
identities and using Corollary~\ref{cor:exchange}, for
$Z=\tau X_1$ we obtain
\begin{equation}\label{eq:repeated}
          c(Z^{\oplus d})> c_{\rm X}m d\qquad(d\ge1).
\end{equation}
Finally
\[
 c(A\oplus B)\le c\begin{pmatrix}A&D\\0&B\end{pmatrix}.
\]
Indeed one may replace $D$ by $tD$ for $t\in k^\times$ by
multiplying the first block row by $t$ and the first block
column by $t^{-1}$. For each fixed $P,Q$ the second component
of the resulting product depends polynomially on $t$. As
$k$ is infinite its value at zero satisfies the same closed
condition. All these monotonicity inequalities persist on
adjoining any common direct summand by block multiplication
and permutations.

\proofstep{Additivity by averaging} To enforce additivity, list all matrices other than $Z$ as
$A_1,A_2,\ldots$. For each $n$ choose a positive integer
$D_n\ge n^2(1+\sum_{i\le n}c(A_i))$. Form a random matrix
\[
     Y=Y_0\oplus Z^{\oplus t},\qquad
     Y_0=\bigoplus_{i=1}^n A_i^{\oplus t_i}
\]
with independent uniform $0\le t<D_n$, $0\le t_i<n$, all
integer. The increment $\Delta_A(Y)=c(Y\oplus A)-c(Y)$ lies
in $[0,c(A)]$ by projection and subadditivity. Let $\rho(A)$
be the limit of $\mathbb E\Delta_A(Y)$ along one free
ultrafilter in $n$. For any fixed $B$, replacing $Y$ by
$Y\oplus B$ changes the average of $\Delta_A$ by at most
$c(A)/n$ eventually. Indeed it shifts one uniform coordinate
by one and the average telescopes. Thus
\[
 \Delta_{A\oplus B}(Y)=\Delta_B(Y)+\Delta_A(Y\oplus B)
\]
gives additivity. The stable monotonicities of $c$ hold for
each increment in its subscript, so hold for $\rho$ as well.
Finally the average over $t$ of $\Delta_Z(Y)$ is
\[
 \frac{c(Y_0\oplus Z^{\oplus D_n})-c(Y_0)}{D_n}
       \ge c_{\rm X}m-\frac{n\sum_{i\le n}c(A_i)}{D_n}
\]
by projection and \eqref{eq:repeated}. This proves the
remaining bound and $\rho(1_R)\ge\rho(Z)>0$.
\end{proof}

\subsection{Realizing ranks on subspaces}\label{sec:subspaces}

\sectionopening{In this subsection, we realize the rank function of
Proposition~\ref{prop:additive} as a strictly increasing, exact dimension
function on subspaces of a module given by linear systems
(Lemma~\ref{lem:module}), and deduce a space $H$ with a dimension function
$\delta$ satisfying \eqref{eq:rowcol} (Theorem~\ref{thm:subspace}).}

For a commutative countable ring $R$ with identity, consider
prescriptions of the form
\[
    X(M)=\{Au: Bu=0,\ u\in M^j\}\subseteq M^i
\]
on $R$-modules $M$, with finite matrices $A,B$ over $R$.
Allow zero equations. We call these linear systems with
auxiliary variables. Sums, intersections, products, images
and inverse images by matrices are of this form. For example,
impose equality of two image tuples to get an intersection,
and introduce a variable $v$ and equations $fv=Au$ for an
inverse image.

\begin{lemma}\label{lem:module}
Let $R$ be a commutative countable ring with identity. Suppose $\rho$ satisfies the zero, multiplication, block sum and
triangular inequalities of Proposition~\ref{prop:additive}, with
$0<\rho(1_R)<\infty$. There is a module $M$ on which the subspaces
given by such systems carry a strictly increasing dimension $d$
with
\begin{equation}\label{eq:systemdim}
 d(X(M))=\rho\binom{A}{B}-\rho(B),\qquad
 d(X)=d(X\cap\ker f)+d(fX)
\end{equation}
for every matrix $f$ of the appropriate size.
In particular $d(M)=\rho(1_R)$ and $d$ is additive for products.
\end{lemma}
\begin{proof}
\proofstep{Independence of the presentation} First use the right side of the first formula as a number
$d(X)$ assigned to the prescription. It is nonnegative by
projection. Suppose $X\subseteq Y$ on all modules, where
$Y=\{Cv:Dv=0\}$. Evaluate at the module with generators the
entries of $u$ subject to precisely the relations $Bu=0$.
A tuple $v$ representing $Au$ is given by $Pu$ for a matrix
$P$, and the relations say precisely that
$A=CP+UB$, $DP=VB$ for some $U,V$. Hence
\[
 \rho\binom{A}{B}+\rho(D)
 \ \le\
 \rho\begin{pmatrix}CP&C\\B&0\\0&D\end{pmatrix}
 \ \le\ \rho\binom{C}{D}+\rho(B).
\]
On the left use the triangular inequality and the invertible
row operation adding $U$ times the second row to the first.
On the right add $V$ times the second row to the last, obtaining
the product of
$\left(\begin{smallmatrix}C&0\\0&B\\D&0\end{smallmatrix}\right)$
and $\left(\begin{smallmatrix}P&I\\I&0\end{smallmatrix}\right)$.
Thus $d$ is monotone for universal inclusion and independent of
universally equivalent presentations.

\proofstep{Exactness} Product additivity follows from block sums. For $fX$ replace
$A$ by $fA$. For $X\cap\ker f$ append $fA$ to the equations
$B$. Adding the two resulting dimensions cancels the common
term, since the extra row $fA$ alongside $A$ can be removed by
row operations and deletion of zero rows. This gives exactness.
Apply it to the sum map on $X\times Y$ to obtain
\[
         d(X+Y)+d(X\cap Y)=d(X)+d(Y).
\]
Here the kernel is $\{(z,-z):z\in X\cap Y\}\cong X\cap Y$. In particular, if
$U\subseteq T$ universally with $d(U)=d(T)$, intersecting
both with any $Z$ preserves equality of dimensions. By the displayed
formula, $d(T\cap Z)-d(U\cap Z)\le d(T)-d(U)$. Taking images also preserves equality by exactness.

\proofstep{Construction of the module} Write $X\preceq Y$ if $d(X\cap Y)=d(X)$. It remains to
ensure that $X\preceq Y$ implies $X\subseteq Y$. For each pair with
$X\not\preceq Y$, start with the finitely presented module
on $u$ subject to $Bu=0$ above, with distinguished tuple $Au$.
We enlarge the presentation in successive finite steps.
At any step let $w$ denote all current generators, and $T$
the system of all possible tuples $w$ subject to the present
relations. We require that the image of $T$ under the map to
the distinguished tuple still has dimension $d(X)$.

Take any tuple $fw$ belonging in this presented module to
a system $P$, and any $Q$ with $P\preceq Q$. Adjoin finitely
many generators and relations expressing $fw\in Q$. The
projection of the new solution system to the old coordinates
is exactly $T\cap f^{-1}Q$. Its dimension is $d(T)$.
Indeed $fT\subseteq P$ universally, since the values of the auxiliary
variables in the presented module map to values of the auxiliary variables at
every solution of the old relations. Thus $d(fT\cap Q)=d(fT)$, and exactness
for $f$ gives the assertion. The image under the map to the
distinguished tuple consequently retains dimension $d(X)$.
That tuple cannot belong to $Y$ in the new module. Otherwise
its image system would be universally contained in $X\cap Y$,
contrary to the choice of the pair.

The adjunctions required at each step form a countable list. Order
them so that the first $j$ adjunctions required at each of the first
$j$ steps have been made by the end of round $j$,
retaining all added relations. This is possible since
membership persists under the resulting module maps.

In the module on all generators modulo all relations, any
membership is expressed by finitely many generators and
relations, hence holds at some step. The distinguished tuple
therefore still separates $X$ from $Y$, and every
$P\preceq Q$ gives actual inclusion. Take the direct sum of
these modules over all pairs with $X\not\preceq Y$.
The systems commute with direct sums since tuples have finite
support and auxiliary variables outside their support can be set to zero.
We obtain exactly the inclusions $\preceq$. Consequently equal
subspaces have equal dimension and every strict inclusion has
strict dimension increase, proving the lemma.
\end{proof}

\begin{theorem}\label{thm:subspace}
Apply Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$ and let
$k=\overline{\mathbf F}_p$. Let $\nu\in\mathcal N_{\rm X}$, $\nu\le q\le2\nu$,
$N=2^q$, and $W_1,\ldots,W_a\in M_N(\Z)$ with $a\le2^{c_{\rm X}\sqrt\nu}$,
as in Proposition~\ref{prop:additive}.
There are a $k$-vector space $H$, families of subspaces of
its finite powers and a real dimension function $\delta$ on
these families, with the following properties.
\begin{enumerate}
\item They contain the full spaces and are closed under
intersections and direct and inverse images by matrices over
$k$. The dimension is strictly increasing, $\delta(H)=1$,
and $\delta(U)=\delta(U\cap\ker f)+\delta(fU)$ for these maps.
\item There are members $S,S'\subseteq H^N$ with
$W_i S\subseteq S'$ for every $i$. In $H^{N\times N}$ let
$\mathcal U$ consist of the arrays with each row in $S$, and
$\mathcal V$ those with each column in $S'$. Then
\begin{equation}\label{eq:rowcol}
 \delta(\mathcal U)-\delta(\mathcal U\cap\mathcal V)
                              \ge c_{\rm X}N^2 .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{The space $H$} Use the module and dimension of Lemma~\ref{lem:module} for
the rank in Proposition~\ref{prop:additive}. Index $m=N^2$
coordinates by ordered pairs. Write $E_{ab}$ for matrix units
in $M_m$, $T_{ab}=\tau E_{ab}$, and take
$H=T(M^m)\subset M^m$ for the $m$ by $m$ matrix $T$ over
$R$. Its dimension $d(H)=\rho(T)$ is at most one. Indeed the
ordinary expansion of the block matrix $(E_{ab})_{a,b}$ is
the outer product with entries
$\mathbf 1_{a=c}\mathbf 1_{b=e}$ at $((a,c),(b,e))$.
In each power of $H$ take the subspaces given by linear
systems in the ambient power of $M$.

\proofstep{The subspaces $S$ and $S'$} Define $S$ to consist of tuples $s$ given by
\[
   s_j(i,k)=\sum_{l=1}^N T_{(i,k),(j,l)}u_l,\qquad
                       (u_1,\ldots,u_N)\in M^N .
\]
Each $s_j$ lies in $H$ by using the vector supported on
coordinates $(j,l)$. Define
$S'=\{t\in H^N:\sum_i t_i(i,k)=0\text{ for every }k\}$.
For any listed matrix $W$ we have
\[
   \sum_i(Ws)_i(i,k)=\sum_l \tau(W\otimes e_{kl})u_l=0,
\]
where $e_{kl}$ is the matrix unit of size $N$. Indeed each
$W\otimes e_{kl}$ lies in $V$, so $\rho(\tau(W\otimes e_{kl}))=0$
by the rank bound with $B_0=W\otimes e_{kl}$. Thus
$\tau(W\otimes e_{kl})$ has image of dimension zero, which is zero
by strict increase.

\proofstep{The inequality \eqref{eq:rowcol}} Let $\lambda(v)=\sum_{k,j}v_{kj}(k,j)$ on the arrays.
It vanishes on $\mathcal V$ by the column condition.
On $\mathcal U$ set $u_l=\mathbf 1_{l=k}u$ in row $k$,
with the same $u\in M$ for all rows. This gives
\[
     \lambda(v)=\sum_{k,j}T_{(k,j),(j,k)}u=(\tau X_1)u.
\]
Hence by exactness
\[
  N^2d(H)\ge d(\mathcal U)-d(\mathcal U\cap\mathcal V)
  \ge d(\lambda\mathcal U)\ge\rho(\tau X_1)\ge c_{\rm X}N^2.
\]
In particular $0<d(H)\le1$. Divide by $d(H)$ to get
$\delta$ and all the asserted properties.
\end{proof}

The dimension functions $d$ and $\delta$ are defined only on the indicated families
of subspaces, and we do not claim $\dim_kH<\infty$.

\section{Short words from a mod-\texorpdfstring{$p$}{p} crossing bound}\label{sec:shortwords}
\sectionopening{In this section, we state Theorem~\ref{b1:main}: a lower
bound for the crossing tensor modulo $p$ (Theorem~\textup{(X)}, a statement about
integer tensors proved in \cite[Theorem~28.1]{LiuCover}) implies the exchange bound of
Theorem~\ref{thm:exchange} over fields algebraic over $\F_p$, for fixed families
of integer matrices of size at most $2^{c\sqrt n}$, with a small constant $c$,
and for infinitely many $n$ (Subsection~\ref{c05:statement}). We then develop
the abstract duality (Theorem~\ref{b1:duality},
Subsection~\ref{b1:sec-duality}), the tensors on a set of points
(Subsection~\ref{b1:sec-tensors}), wires (Subsection~\ref{b1:sec-wires}),
building and prices on tensors (Subsection~\ref{b1:sec-building}) and the
separation theorem (Theorem~\ref{b1:separate},
Subsection~\ref{b1:sec-sums}). Section~\ref{sec:shortcross} constructs the
price with a crossing defect and proves Theorem~\ref{b1:main}.}

This section and Section~\ref{sec:shortcross} are independent of the rest of
the paper and have their own notation. Theorem~\ref{thm:exchange} is deduced
from Theorem~\ref{b1:main}, and this is the only point where Theorem~\textup{(X)}
enters the rest of the paper. Subsection~\ref{xq:sec} is an exception: it
introduces Theorem~\textup{(XQ)} and the prices used in
\S\S\ref{sec:latabsprice}--\ref{sec:latnet}, and uses
Lemma~\ref{lem:latabshull}.

\subsection{Statement}\label{c05:statement}

\sectionopening{In this subsection, we define squares and thin squares
(Definitions~\ref{b1:def-square} and~\ref{b1:def-thin}), Theorem~\textup{(X)}
(Theorem~\ref{b1:hypX}), the exchange matrix, farness and the statement
$\mathrm{ShortWords}(K)$
(Definitions~\ref{b1:def-exchange}--\ref{b1:shortwords}), and state the main
theorem (Theorem~\ref{b1:main}), proved in Subsection~\ref{b1:sec-main}.}

Throughout, $[n]=\{0,1,\dots,n-1\}$, $\lgb$ denotes the base-$2$ logarithm, with the convention
$\lgb 0:=0$, and $\ind{\cdot}$ is the indicator of a condition (with values $0,1$ in whatever ring is
in use). All sets called ``finite'' may be empty unless stated otherwise.

\subsubsection{Squares, thinness and the modular crossing theorem}

\begin{definition}[Squares]\label{b1:def-square}
Let $N\ge1$ and let $ab,bc,cd,da,ac,bd\in\N$. A function $F\colon[N]^4\to\Z$ is an
\emph{$(ab,bc,cd,da,ac,bd)$-square} if there are Boolean functions
\[
A\colon[N]\times[da]\times[ab]\times[ac]\to\{0,1\},\quad
B\colon[N]\times[ab]\times[bc]\times[bd]\to\{0,1\},
\]
\[
C\colon[N]\times[bc]\times[cd]\times[ac]\to\{0,1\},\quad
D\colon[N]\times[cd]\times[da]\times[bd]\to\{0,1\}
\]
such that for all $x\in[N]^4$
\[
F(x)=\sum_{i\in[ab]}\sum_{j\in[bc]}\sum_{k\in[cd]}\sum_{l\in[da]}\sum_{s\in[ac]}\sum_{t\in[bd]}
A(x_0,l,i,s)\,B(x_1,i,j,t)\,C(x_2,j,k,s)\,D(x_3,k,l,t).
\]
\end{definition}

\begin{definition}[Thin squares]\label{b1:def-thin}
Let $\delta\in\R$ and $k\in\N$. A function $F\colon[2^k]^4\to\Z$ is \emph{$\delta$-thin at scale $k$}
if there are $\theta\in[0,1]$ and $ab,\dots,bd\in\N$ such that $F$ is an
$(ab,bc,cd,da,ac,bd)$-square and
\[
ab,\ cd\le 2^{(\theta+\delta)k},\qquad bc,\ da\le 2^{(1-\theta+\delta)k},\qquad ac,\ bd\le 2^{\delta k}.
\]
\end{definition}

The \emph{crossing tensor} on $[N]^4$ is $\chi_N(x)=\ind{x_0=x_2\wedge x_1=x_3}\in\Z$.
For a function $G$ with values in $\Z$ we write $\overline G$ for its reduction modulo $p$.

\begin{theorem}[(X) at the prime $p$]\label{b1:hypX}
There is $\delta>0$ such that for infinitely many $k\in\N$ there is \emph{no} finite set
$\cF$ of functions $[2^k]^4\to\Z$ with
\begin{enumerate}[label=(\roman*)]
\item $|\cF|\le 2^{\delta k}$,
\item every $F\in\cF$ is $\delta$-thin at scale $k$ (with the same $\delta$), and
\item $\overline{\chi_{2^k}}$ lies in the $\F_p$-linear span of $\{\overline F:F\in\cF\}$
inside $\F_p^{[2^k]^4}$.
\end{enumerate}
\end{theorem}

We apply \cite[Theorem~28.1]{LiuCover} in the following notation,
where $X_{2^k}$ denotes the
crossing array (our $\chi_{2^k}$), $\bar Z$ the reduction modulo $p$ of an integer array $Z$, and squares
and $\delta$-thinness are as in Definitions~\ref{b1:def-square} and~\ref{b1:def-thin} (with
$(n_{01},n_{12},n_{23},n_{30},n_{02},n_{13})=(ab,bc,cd,da,ac,bd)$):
\begin{quote}
\emph{Let $p$ be a prime. There is $\delta>0$ such that for infinitely many $k$ the following holds. For
every family $\mathcal F$ of at most $2^{\delta k}$ many $\delta$-thin squares on $[2^k]^4$,
\[
 \bar X_{2^k}\notin\operatorname{span}_{\mathbb F_p}\{\bar F:F\in\mathcal F\}\subset\mathbb F_p^{[2^k]^4}.
\]
The parameter $\theta$ may be chosen independently for each square. The order of quantifiers is: $p$,
then $\delta$ (which may a priori depend on $p$), then the infinite set of $k$ (which depends on $p$ and
$\delta$), then $\mathcal F$.}
\end{quote}
This is Theorem~\textup{(X)} at $p$: a family as in (i)--(iii) consists of $\delta$-thin squares, each with its
own $\theta$ in Definition~\ref{b1:def-thin}. Every result of this section, of Section~\ref{sec:shortcross} and of
Sections~\ref{sec:manyflags}--\ref{sec:width} (which end with Theorem~\ref{thm:hardflag}) that depends on
Theorem~\textup{(X)} says so, and uses it at a single prime $p$.
Theorems~\ref{thm:latspherical} and~\ref{thm:latmonodromy} and Corollary~\ref{cor:latabsolute} use it only at the
residue characteristic of the place in question; the conclusion at every finite place requires it at every prime.

\begin{remark}[Precise reading of Theorem~\textup{(X)}]\label{b1:rem-hypX}
(a) The same $\delta$ bounds the size of the family \emph{and} the thinness exponents.
(b) The squares are integer-valued (in fact nonnegative-integer-valued) functions, and
``spans mod $p$'' means that the reduction of $\chi_{2^k}$ lies in the $\F_p$-span of the
reductions; it does not mean that the family spans the whole space.
(c) Theorem~\textup{(X)} says that ``for every $\delta>0$, for all sufficiently
large $k$, such a family exists'' fails. This is the only form in which it is used
(Proposition~\ref{b1:not-affords}).
(d) We write $\chi_N$ for the crossing tensor so that $X$ is free for the exchange matrix below.
\end{remark}

\subsubsection{Exchange matrices, farness, short words}

Let $K$ be a field. For finite sets $R,C$ write $\Mat_{R\times C}(K)$ for $K$-valued matrices with
rows indexed by $R$ and columns by $C$, and $\Mat_R=\Mat_{R\times R}$.
For $W\in\Mat_B(K)$ and $A\in\Mat_{A_0}(K)$ the Kronecker product $W\otimes A\in\Mat_{B\times A_0}(K)$ is
$(W\otimes A)((\beta,a),(\beta',a'))=W(\beta,\beta')A(a,a')$. An integer matrix
$w\in\Mat_\iota(\Z)$ is viewed in $\Mat_\iota(K)$ through $\Z\to K$.

\begin{definition}[Exchange matrix]\label{b1:def-exchange}
Let $\iota$ and $Z$ be finite sets. The exchange matrix $X_Z\in\Mat_{\iota\times\iota\times Z}(K)$ is
\[
X_Z\bigl((i,j,s),(i',j',s')\bigr)=\begin{cases}1&\text{if }(i,j,s)=(j',i',s'),\\ 0&\text{otherwise.}\end{cases}
\]
We identify $\iota\times\iota\times Z$ with $\iota\times(\iota\times Z)$, so that for
$w\in\Mat_\iota(K)$ and $A\in\Mat_{\iota\times Z}(K)$ the product $w\otimes A$ lies in
$\Mat_{\iota\times\iota\times Z}(K)$.
\end{definition}

\begin{definition}[Far]\label{b1:far}
Let $\iota$ be finite, $\varepsilon\in\R$ and let $\cL\subseteq\Mat_\iota(\Z)$ be finite.
$\cL$ is \emph{$\varepsilon$-far} (over $K$) if for every finite nonempty set $Z$ there is a polynomial
$F$ in the variables $\{y_{r,c}:r,c\in\iota\times\iota\times Z\}$ with coefficients in $K$ such that
$F(X_Z)\ne0$ and
\[
F\Bigl(\sum_{w\in\cL}w\otimes\alpha(w)+E\Bigr)=0
\]
for every map $\alpha\colon\cL\to\Mat_{\iota\times Z}(K)$ and every $E\in\Mat_{\iota\times\iota\times Z}(K)$
with $\rk E\le\varepsilon\,|\iota\times\iota\times Z|=\varepsilon|\iota|^2|Z|$.
Equivalently,
\[
X_Z\notin\overline{\Bigl\{\sum_{w\in\cL}w\otimes\alpha(w)+E:\ \alpha\colon\cL\to\Mat_{\iota\times Z}(K),\ \rk E\le\varepsilon|\iota|^2|Z|\Bigr\}}^{\,\mathrm{Zar}}.
\]
\end{definition}

\begin{definition}[ShortWords]\label{b1:shortwords}
$\mathrm{ShortWords}(K)$ is the statement: there is $c>0$ such that for infinitely many $n\in\N$
the following holds. For every finite set $\iota$ and $q\in\N$ with $|\iota|=2^q$ and
$n\le q\le 2n$, and every finite $\cL\subseteq\Mat_\iota(\Z)$ with $|\cL|\le 2^{c\sqrt n}$,
the family $\cL$ is $c$-far over $K$.
\end{definition}

\begin{theorem}[Main theorem]\label{b1:main}
Let $p$ be a prime and apply Theorem~\textup{(X)} at $p$. Then $\mathrm{ShortWords}(\overline{\F}_p)$ holds.
Explicitly, there is $\gamma>0$ (namely $\gamma=d_{02}+d_{13}-1$ for the price $d$ of Theorem~\ref{b1:square}; see Proposition~\ref{b1:exists-quad}) such that one may take
\[
c=\min\Bigl\{\sqrt{c_0/8},\ 2^{-864}\Bigr\},\qquad c_0=\gamma^3/8 .
\]
The same proof gives $\mathrm{ShortWords}(K)$ for every field $K$ algebraic over $\F_p$ (for finite $K$ the Zariski closure of a finite set is itself, so the content is the polynomial statement of Definition~\ref{b1:far}).
\end{theorem}

\subsubsection{Plan}
Subsection~\ref{b1:sec-duality} proves an abstract duality theorem: in a commutative monoid with a
``building'' relation, a quantity that is not affordable in a given tariff is detected by a
monotone additive functional (a \emph{price}). Subsections~\ref{b1:sec-tensors}--\ref{b1:sec-sums} set up
the monoid of tensors on a finite set of points up to restriction, wires, the building
relation and the basic properties of prices, including a polynomial separation statement
(Theorem~\ref{b1:separate}). Subsection~\ref{b1:sec-crossing} combines Theorem~\textup{(X)} with duality to produce a
price on $4$-point tensors with a crossing defect. Subsection~\ref{b1:sec-strips} discretises this price into
a six-point configuration (a \emph{strip}) with explicit inequalities. Subsection~\ref{b1:sec-far}
evaluates the price on three tensors built from a matrix (exchange, short words, low rank) and
deduces farness; Subsection~\ref{b1:sec-main} chooses the constants.

\subsection{Abstract duality}\label{b1:sec-duality}

\sectionopening{In this subsection, we show that in a commutative monoid with
a building relation obeying the rules of Definition~\ref{b1:rules}, an
element that is not affordable at a given level for a tariff is detected by a
price (Theorem~\ref{b1:duality}). The proof extracts a price below a good
function by Zorn's lemma (Theorem~\ref{b1:zorn}) and uses the affordability
function of the tariff (Theorem~\ref{b1:exists-good}). The duality is applied
to tensors in Subsections~\ref{b1:sec-building} and~\ref{b1:sec-crossing}, and
to the relation $\Bldq$ in Subsection~\ref{xq:sec}.}

Let $M$ be a commutative monoid (written multiplicatively) and let $\Bld(T,\cH)$ be a relation
between elements $T\in M$ and subsets $\cH\subseteq M$ (``$T$ is built from $\cH$''). For
$U\in M$ and $\cH\subseteq M$ write $U\cH=\{UR:R\in\cH\}$ and $\cH^{n}=\{R^n:R\in\cH\}$.

\begin{definition}[Rules]\label{b1:rules}
$\Bld$ \emph{obeys the rules} if for all $T,U\in M$, $\cH,\cG\subseteq M$, $n\ge1$:
\begin{enumerate}[label=(R\arabic*)]
\item\label{b1:R-refl} if $T\in\cH$ then $\Bld(T,\cH)$;
\item\label{b1:R-cut} if $\Bld(T,\cH)$ and $\Bld(R,\cG)$ for all $R\in\cH$, then $\Bld(T,\cG)$;
\item\label{b1:R-mul} if $\Bld(T,\cH)$ then $\Bld(UT,U\cH)$;
\item\label{b1:R-pow} if $\Bld(T,\cH)$ then $\Bld(T^n,\cH^n)$;
\item\label{b1:R-one} $\Bld(1,\{T\})$;
\item\label{b1:R-fin} if $\Bld(T,\cH)$ then $\Bld(T,\cF)$ for some finite $\cF\subseteq\cH$.
\end{enumerate}
\end{definition}

\begin{definition}[Good functions]\label{b1:good}
A function $f\colon M\to\R$ is \emph{good} if for all $T,U\in M$, $n\in\N$:
\begin{enumerate}[label=(G\arabic*)]
\item $f(T)\ge0$;
\item $f(TU)\le f(T)+f(U)$;
\item $f(T^n)=n f(T)$;
\item if $x\ge0$, $\Bld(T,\cH)$ and $f(UR)\le x$ for all $R\in\cH$, then $f(UT)\le x$.
\end{enumerate}
\end{definition}

\begin{definition}[Prices]\label{b1:price}
A function $\mu\colon M\to\R$ is a \emph{price} if for all $T,U$:
$\mu(T)\ge0$; $\mu(TU)=\mu(T)+\mu(U)$; and whenever $x\ge0$, $\Bld(T,\cH)$ and
$\mu(R)\le x$ for all $R\in\cH$, then $\mu(T)\le x$.
\end{definition}

\begin{definition}[Marginals]\label{b1:marginal}
For $f\colon M\to\R$ and $V\in M$ put $a_n^{V}(T)=f(TV^n)-nf(V)$ and
$f_V(T)=\inf_{n\in\N}a^V_n(T)$.
\end{definition}

\begin{lemma}\label{b1:marg-basic}
Assume $\Bld$ obeys the rules and $f$ is good. Let $V,T,U,W\in M$.
\begin{enumerate}[label=(\alph*)]
\item $f(1)=0$.
\item $n\mapsto a_n^V(T)$ is nonincreasing and nonnegative; hence $a^V_n(T)\to f_V(T)$ as $n\to\infty$,
and $0\le f_V(T)\le f(T)$.
\item $f_V(UV)=f_V(U)+f(V)$.
\item If $c\in\R$ and $f(UW)=f(U)+c$ for all $U\in M$, then $f_V(UW)=f_V(U)+c$ for all $U$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) (G3) with $n=0$ gives $f(1)=f(T^0)=0$.
(b) $a^V_{n+1}(T)=f(TV^n\cdot V)-(n+1)f(V)\le f(TV^n)+f(V)-(n+1)f(V)=a^V_n(T)$ by (G2).
For nonnegativity apply (G4) with $U:=V^n$, $x:=f(TV^n)\ge0$ and the relation $\Bld(1,\{T\})$ of
\ref{b1:R-one}: the hypothesis $f(V^nT)\le f(TV^n)$ holds trivially, so
$f(V^n)=f(V^n\cdot1)\le f(TV^n)$; with (G3), $nf(V)\le f(TV^n)$. A nonincreasing sequence bounded
below converges to its infimum, and $f_V(T)\le a^V_0(T)=f(T)$.
(c) $a^V_n(UV)=f(UV^{n+1})-nf(V)=a^V_{n+1}(U)+f(V)$; let $n\to\infty$.
(d) $a^V_n(UW)=f(UV^nW)-nf(V)=f(UV^n)+c-nf(V)=a^V_n(U)+c$; let $n\to\infty$.
\end{proof}

\begin{lemma}\label{b1:marg-good}
If $\Bld$ obeys the rules and $f$ is good, then $f_V$ is good for every $V\in M$.
\end{lemma}

\begin{proof}
Write $g=f_V$ and $a_n=a_n^V$.
(G1) is Lemma~\ref{b1:marg-basic}(b).
(G2): by (G2) for $f$,
$a_{2n}(TU)=f(TV^n\cdot UV^n)-2nf(V)\le a_n(T)+a_n(U)$; letting $n\to\infty$ along the subsequence
$2n$ gives $g(TU)\le g(T)+g(U)$.
(G3): for $m=0$, $g(1)=\inf_n(f(V^n)-nf(V))=0$ by (G3) for $f$. For $m\ge1$,
$a_{mn}(T^m)=f((TV^n)^m)-mnf(V)=m\,a_n(T)$; letting $n\to\infty$ gives $g(T^m)=mg(T)$.
(G4): let $x\ge0$, $\Bld(T,\cH)$, and $g(UR)\le x$ for all $R\in\cH$. By \ref{b1:R-fin} pick finite
$\cF\subseteq\cH$ with $\Bld(T,\cF)$. Let $y>x$. For each $R\in\cF$ we have $a_n(UR)\to g(UR)<y$,
so there is $n$ (common to the finitely many $R\in\cF$) with $a_n(UR)\le y$, i.e.\
$f(UV^n\cdot R)\le y+nf(V)$ for all $R\in\cF$. Since $y+nf(V)\ge0$, (G4) for $f$ (with $UV^n$ in place
of $U$) gives $f(UV^nT)\le y+nf(V)$, i.e.\ $a_n(UT)\le y$, and $g(UT)\le a_n(UT)\le y$. As $y>x$
was arbitrary, $g(UT)\le x$.
\end{proof}

\begin{lemma}\label{b1:inf-good}
Let $(g_i)_{i\in J}$ be a nonempty family of good functions which is directed downwards
(for $i,j\in J$ there is $k$ with $g_k\le g_i$ and $g_k\le g_j$ pointwise). If $\Bld$ obeys the rules, then
$g=\inf_i g_i$ (pointwise) is good.
\end{lemma}

\begin{proof}
The infimum exists since $g_i\ge0$, and $g\ge0$.
(G2): given $i,j$ choose $k$ as above; then $g(TU)\le g_k(TU)\le g_k(T)+g_k(U)\le g_i(T)+g_j(U)$;
take the infimum over $i$ and $j$.
(G3): $\inf_i ng_i(T)=n\inf_ig_i(T)$ for $n\ge0$.
(G4): let $x\ge0$, $\Bld(T,\cH)$, $g(UR)\le x$ for $R\in\cH$; take finite $\cF\subseteq\cH$ with
$\Bld(T,\cF)$ and $y>x$. For $R\in\cF$ choose $i_R$ with $g_{i_R}(UR)<y$. By directedness and
finiteness there is $k$ with $g_k\le g_{i_R}$ for all $R\in\cF$ (if $\cF=\emptyset$ take any $k$).
Then $g_k(UR)\le y$ for $R\in\cF$, and (G4) for $g_k$ gives $g(UT)\le g_k(UT)\le y$.
\end{proof}

Call $W\in M$ \emph{$f$-translational with increment $c$} if $f(UW)=f(U)+c$ for all $U\in M$.

\begin{theorem}[Extraction of a price]\label{b1:zorn}
Assume $\Bld$ obeys the rules and $f$ is good. Then there is a price $\mu\le f$ such that
$\mu(W)=c$ whenever $W$ is $f$-translational with increment $c$.
\end{theorem}

\begin{proof}
\proofstep{A minimal element} Let $\cS$ be the set of good functions $q$ such that every $f$-translational $W$ with
increment $c$ satisfies $q(UW)=q(U)+c$ for all $U$. Then $f\in\cS$. Order functions pointwise.
If $\mathcal C\subseteq\cS$ is a nonempty chain (the empty chain is bounded below by $f$), its pointwise infimum $q_0$ is good by
Lemma~\ref{b1:inf-good} (a chain is directed), and for translational $W$,
$q_0(UW)=\inf_{q\in\mathcal C}(q(U)+c)=q_0(U)+c$; so $q_0\in\cS$ is a lower bound of $\mathcal C$.
By Zorn's lemma (applied to $\{q\in\cS:q\le f\}$ with the reversed order) there is a minimal
element $\mu\in\cS$ with $\mu\le f$.

\proofstep{Additivity} Fix $V$. The marginal $\mu_V$ is good (Lemma~\ref{b1:marg-good}), satisfies
$\mu_V\le\mu$ (Lemma~\ref{b1:marg-basic}(b)) and lies in $\cS$: if $W$ is $f$-translational with
increment $c$, then $\mu(UW)=\mu(U)+c$ for all $U$ since $\mu\in\cS$, hence
$\mu_V(UW)=\mu_V(U)+c$ by Lemma~\ref{b1:marg-basic}(d). By minimality $\mu_V=\mu$, and
Lemma~\ref{b1:marg-basic}(c) gives $\mu(TV)=\mu_V(TV)=\mu_V(T)+\mu(V)=\mu(T)+\mu(V)$.

\proofstep{The remaining properties} $\mu\ge0$ by (G1). The building property of a price is (G4) with
$U=1$. If $W$ is translational with increment $c$, then $\mu(W)=\mu(1\cdot W)=\mu(1)+c=c$ by
Lemma~\ref{b1:marg-basic}(a).
\end{proof}

\begin{definition}[Tariffs]\label{b1:tariff}
A \emph{tariff} is a relation $\Psi(R,x)$ between $R\in M$ and $x\in\R$ such that
$\Psi(1,0)$; $\Psi(R,x)\wedge\Psi(S,y)\Rightarrow\Psi(RS,x+y)$;
$\Psi(R,x)\wedge x\le y\Rightarrow\Psi(R,y)$; and for every $R$ there is $x$ with $\Psi(R,x)$.
A price (or any function) $\mu$ is \emph{dominated by $\Psi$} if $\mu(R)\le y$ whenever $y\ge0$
and $\Psi(R,y)$.
\end{definition}

\begin{lemma}\label{b1:tariff-pow}
If $\Psi$ is a tariff and $\Psi(R,x)$, then $\Psi(R^n,nx)$ for all $n\in\N$.
\end{lemma}
\begin{proof}Induction on $n$, using $\Psi(1,0)$ and multiplicativity.\end{proof}

\begin{definition}[Affordability]\label{b1:affords}
$T$ is \emph{affordable at level $x$} if there is $n\ge1$ with $\Bld(T^n,\{R:\Psi(R,nx)\})$.
\end{definition}

\begin{lemma}\label{b1:aff-eventually}
Assume the rules and let $\Psi$ be a tariff. If $T$ is affordable at level $x$, with $n$ as in
Definition~\ref{b1:affords}, and $x\le y$, then for every $j\ge n$ and every $m\ge1$,
$\Bld\bigl(T^{m\,j!},\{R:\Psi(R,m\,j!\,y)\}\bigr)$.
\end{lemma}

\begin{proof}
Since $n\mid j!$, write $mj!=nd$ with $d\ge1$. By \ref{b1:R-pow},
$\Bld((T^n)^d,\{R^d:\Psi(R,nx)\})$. For each such $R$, Lemma~\ref{b1:tariff-pow} gives
$\Psi(R^d,dnx)$, and $dnx=mj!x\le mj!y$, so $\Psi(R^d,mj!y)$ and \ref{b1:R-refl} gives
$\Bld(R^d,\{S:\Psi(S,mj!y)\})$. Conclude by \ref{b1:R-cut}.
\end{proof}

\begin{theorem}[The affordability function]\label{b1:exists-good}
Assume the rules and let $\Psi$ be a tariff. Put
$f(T)=\inf\{x\ge0: T\text{ is affordable at level }x\}$. Then
\begin{enumerate}[label=(\alph*)]
\item $f$ is good;
\item if $x\ge0$ and $\Psi(R,x)$ then $f(R)\le x$;
\item if $f(T)<x$ then $T$ is affordable at level $x$.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{Part (b)} If $\Psi(R,x)$ then $R$ is affordable at level $x$ (take $n=1$ and \ref{b1:R-refl}). Every $T$ has
some $z$ with $\Psi(T,z)$, hence $\Psi(T,|z|)$, so the set in the definition of $f(T)$ is
nonempty and $f(T)\in[0,\infty)$; also $f(T)\le x$ whenever $x\ge0$ and $T$ is affordable at level
$x$. This gives (b).

\proofstep{Part (c)} \emph{Claim.} If $f(T)<y$ then for all large $j$ and all $m\ge1$,
$\Bld(T^{mj!},\{R:\Psi(R,mj!y)\})$. Indeed there is $x<y$, $x\ge0$, with $T$ affordable at level
$x$; apply Lemma~\ref{b1:aff-eventually}. In particular ($m=1$) $\Bld(T^{j!},\{R:\Psi(R,j!y)\})$
for large $j$, which proves (c).

\proofstep{Part (a): (G1) and (G2)} (G1) is clear. For (G2), let $x>f(T)$, $y>f(U)$. Choose $j$ with $\Bld(T^{j!},\{R:\Psi(R,j!x)\})$ and
$\Bld(U^{j!},\{S:\Psi(S,j!y)\})$. By \ref{b1:R-mul}, $\Bld(T^{j!}U^{j!},\{T^{j!}S\})$; for each such
$S$, again by \ref{b1:R-mul}, $\Bld(ST^{j!},\{SR\})$, and $\Psi(SR,j!(x+y))$. By \ref{b1:R-cut} and
\ref{b1:R-refl}, $\Bld((TU)^{j!},\{Q:\Psi(Q,j!(x+y))\})$, so $f(TU)\le x+y$. Hence
$f(TU)\le f(T)+f(U)$.

\proofstep{Part (a): (G3)} For $n=0$, $\Psi(1,0)$ gives $f(1)=0$. Let $n\ge1$. If $y>f(T)$, the Claim with $m=n$ gives
$\Bld((T^n)^{j!},\{R:\Psi(R,j!\cdot ny)\})$, so $f(T^n)\le ny$; thus $f(T^n)\le nf(T)$. If
$y>f(T^n)$, the Claim gives $\Bld((T^n)^{j!},\{R:\Psi(R,j!y)\})$, i.e.\ $T$ is affordable at level
$y/n$, with $nj!$ in place of $n$ in Definition~\ref{b1:affords}; so $f(T)\le y/n$, and $nf(T)\le f(T^n)$.

\proofstep{Part (a): (G4)} Let $x\ge0$, $\Bld(T,\cH)$ and $f(UR)\le x$ for $R\in\cH$; take finite $\cF\subseteq\cH$ with
$\Bld(T,\cF)$ and let $y>x$. By the Claim there is one $j$ with
$\Bld((UR)^{j!},\{Q:\Psi(Q,j!y)\})$ for all $R\in\cF$. By \ref{b1:R-mul} and \ref{b1:R-pow},
$\Bld((UT)^{j!},\{(UR)^{j!}:R\in\cF\})$, and \ref{b1:R-cut} gives
$\Bld((UT)^{j!},\{Q:\Psi(Q,j!y)\})$. So $f(UT)\le y$, and $f(UT)\le x$.
\end{proof}

\begin{theorem}[Duality]\label{b1:duality}
Assume $\Bld$ obeys the rules and $\Psi$ is a tariff. Let $V,T\in M$, $c\ge0$ with $\Psi(V,c)$,
and $x\in\R$. Suppose every price $\mu$ dominated by $\Psi$ with $\mu(V)\ge c$ satisfies $\mu(T)<x$.
Then there is $l\in\N$ such that $TV^l$ is affordable at level $x+lc$.
\end{theorem}

\begin{proof}
Let $f$ be as in Theorem~\ref{b1:exists-good}. By part (c) it suffices to find $l$ with
$f(TV^l)<x+lc$. By part (b), $f(V)\le c$.

\proofstep{Case $f(V)<c$} Choose $l$ with $l(c-f(V))>f(T)-x$. Then
$f(TV^l)\le f(T)+lf(V)<x+lc$ by (G2), (G3).

\proofstep{Case $f(V)=c$} Let $g=f_V$ and $h=g_T$; both are good (Lemma~\ref{b1:marg-good}). Let $\mu\le h$
be the price of Theorem~\ref{b1:zorn} applied to $h$. Then $\mu\le h\le g\le f$
(Lemma~\ref{b1:marg-basic}(b)), so $\mu$ is dominated by $\Psi$ by Theorem~\ref{b1:exists-good}(b).
By Lemma~\ref{b1:marg-basic}(c) for $f$, $g(UV)=g(U)+f(V)$ for all $U$; by
Lemma~\ref{b1:marg-basic}(d) for $g$, $h(UV)=h(U)+f(V)$; so $V$ is $h$-translational with increment
$f(V)=c$, and $\mu(V)=c$. By Lemma~\ref{b1:marg-basic}(c) for $g$, $h(UT)=h(U)+g(T)$, so
$\mu(T)=g(T)$. The hypothesis gives $g(T)=\mu(T)<x$, i.e.\ $\inf_l(f(TV^l)-lc)<x$, and some $l$
has $f(TV^l)<x+lc$.
\end{proof}

\begin{remark}\label{b1:rem-duality-used}
We use Theorem~\ref{b1:duality} only with $V=1$, $c=0$ (and $\Psi(1,0)$), where it reads:
\emph{if every price dominated by $\Psi$ has $\mu(T)<x$, then $T$ is affordable at level $x$.}
\end{remark}

\subsection{Tensors on a set of points}\label{b1:sec-tensors}

\sectionopening{In this subsection, we define tensors on a finite set of
points and the restriction preorder (Definition~\ref{b1:restriction}), and the
stock $\cS(P)$, a commutative partially ordered monoid
(Definition~\ref{b1:stock}, Lemma~\ref{b1:stock-monoid}). We prove the basic
rules for classes, tensor powers and pushforwards (Lemmas~\ref{b1:st-basic},
\ref{b1:st-power} and~\ref{b1:push}), which are used throughout
Subsections~\ref{b1:sec-wires}--\ref{b1:sec-sums}.}

Fix a field $K$ and a finite nonempty set $P$ (the \emph{points}).

\begin{definition}[Tensors and restriction]\label{b1:restriction}
A \emph{tensor on $P$} is a function $f\colon L^P\to K$ where $L$ is a finite set (the
\emph{coordinate set}; the same set is used at every point). Elements of $L^P$ are written
$x=(x_p)_{p\in P}$. For tensors $f\colon L^P\to K$, $g\colon L'^P\to K$ we say $f$ is a
\emph{restriction} of $g$, $f\preceq g$, if there are matrices $M_p\in\Mat_{L\times L'}(K)$
($p\in P$) with
\[
f(x)=\sum_{y\in L'^P}\Bigl(\prod_{p\in P}M_p(x_p,y_p)\Bigr)g(y)\qquad(x\in L^P).
\]
\end{definition}

\begin{lemma}\label{b1:res-basic}
Let $f\colon L^P\to K$, $g\colon L'^P\to K$, $h\colon L''^P\to K$.
\begin{enumerate}[label=(\alph*)]
\item If $f\preceq g$ and $g\preceq h$ then $f\preceq h$; and $f\preceq f$.
\item (Pull) If $u_p\colon L\to L'$ and $f(x)=g((u_p(x_p))_p)$ for all $x$, then $f\preceq g$.
\item (Contraction) If $\Gamma$ is finite, $m_p\colon L\times\Gamma\to K$, $u_p\colon L\times\Gamma\to L'$ and
\[
 f(x)=\sum_{z\in\Gamma^P}\prod_pm_p(x_p,z_p)\,g\bigl((u_p(x_p,z_p))_p\bigr),
\]
then $f\preceq g$.
\item (Local factor) If $a\in P$, $\varphi\colon L\to K$, $u_p\colon L\to L'$ and
$f(x)=\varphi(x_a)g((u_p(x_p))_p)$, then $f\preceq g$.
\item If $f\preceq g$ and $f\ne0$ then $g\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $M$ realises $f\preceq g$ and $N$ realises $g\preceq h$, then the products $M_pN_p$ realise
$f\preceq h$ (expand and exchange the finite sums). The identity matrices give $f\preceq f$.
(b) Take $M_p(a,c)=\ind{u_p(a)=c}$. (c) Take $M_p(a,c)=\sum_{z\in\Gamma}m_p(a,z)\ind{u_p(a,z)=c}$ and
expand the product. (d) is (c) with $\Gamma$ a singleton, $m_a=\varphi$ and $m_p=1$ for $p\ne a$.
(e) If $g=0$ the defining formula gives $f=0$.
\end{proof}

The \emph{tensor product} of $f\colon L^P\to K$ and $g\colon L'^P\to K$ is
$f\otimes g\colon(L\times L')^P\to K$, $(f\otimes g)(x)=f(x^{(1)})g(x^{(2)})$, where $x^{(1)},x^{(2)}$
are the coordinatewise first and second components. If $f,g\ne0$ then $f\otimes g\ne0$. If
$M,N$ realise $f\preceq f'$, $g\preceq g'$, then $M_p\otimes N_p$ realise $f\otimes g\preceq f'\otimes g'$.
The $k$-th power $f^{\otimes k}\colon(L^k)^P\to K$ is $f^{\otimes k}(x)=\prod_{i\in[k]}f((x_p(i))_p)$.

\begin{definition}[The stock]\label{b1:stock}
Nonzero tensors $f,g$ (with arbitrary coordinate sets; we take coordinate sets to be finite sets lying in a fixed set-theoretic universe, e.g.\ subsets of $V_\omega$, so that $\cS(P)$ is a set; every finite set is in bijection with such a set, and a bijection of coordinate sets preserves classes by Lemma~\ref{b1:stock-monoid}) are \emph{equivalent} if $f\preceq g\preceq f$.
The \emph{stock} $\cS(P)=\cS_K(P)$ is the set of equivalence classes, partially ordered by
$\preceq$. For any tensor $f$ put $\cl f=$ the class of $f$ if $f\ne0$, and $\cl 0:=\mathbf 1$, where
$\mathbf 1$ is the class of the constant function $1$ on a one-point coordinate set. Every element of
$\cS(P)$ is $\cl f$ for some nonzero $f$.
\end{definition}

\begin{lemma}\label{b1:stock-monoid}
$\cS(P)$ is a commutative partially ordered monoid under $\cl f\cdot\cl g=\cl{f\otimes g}$ (for
$f,g\ne0$) with unit $\mathbf 1$, and $s\le s'$, $t\le t'$ imply $st\le s't'$. Moreover, if
$u\colon L\to L'$ is surjective and $f(x)=g((u(x_p))_p)$ for all $x$, then $f$ and $g$ are equivalent.
\end{lemma}

\begin{proof}
Products of restrictions are restrictions, so the product is well defined and monotone. For the
last statement, $f\preceq g$ by pulling along $u$, and $g\preceq f$ by pulling along a right inverse
$s$ of $u$, since $g(y)=g((u(s(y_p)))_p)=f((s(y_p))_p)$. Associativity, commutativity and the unit
law follow from this by the surjections $(L\times L')\times L''\to L\times(L'\times L'')$,
$L\times L'\to L'\times L$ and $\{*\}\times L\to L$.
\end{proof}

\begin{lemma}\label{b1:st-basic}
Let $f,f'\colon L^P\to K$ and $g\colon L'^P\to K$ be tensors and $s,t\in\cS(P)$.
\begin{enumerate}[label=(\alph*)]
\item $\cl{f\otimes g}=\cl f\cl g$ if $f,g\ne0$.
\item $\mathbf 1\le t$ for every $t\in\cS(P)$; hence $t^m\le t^n$ for $m\le n$.
\item If $f\preceq g$ then $\cl f\le\cl g$; if $\cl f\le\cl g$ and $g\ne0$ then $f\preceq g$.
\item (Pull) If $f(x)=g((u_p(x_p))_p)$ then $\cl f\le\cl g$.
\item (Local) If $a\in P$ and $\varphi\colon L\to K$ then $\cl{x\mapsto\varphi(x_a)}=\mathbf 1$; in
particular constants have class $\mathbf 1$.
\item (Products) If $\cl f\le s$ and $\cl{f'}\le t$ then $\cl{x\mapsto f(x)f'(x)}\le st$. Consequently, for a
finite family, $\cl{x\mapsto\prod_if_i(x)}\le\prod_it_i$ whenever $\cl{f_i}\le t_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the definition. (b) Let $t=\cl h$ with $h\ne0$ and choose $x^0$ with $h(x^0)\neq0$. Fix
$a\in P$. The constant $1$ on a one-point coordinate set equals $h(x^0)^{-1}\cdot h((x^0_p)_p)$, which is
of the form in Lemma~\ref{b1:res-basic}(d) (with $u_p\equiv x^0_p$), so $\mathbf 1\le t$; then
$t^n=t^m t^{n-m}\ge t^m$. (c) If $f=0$ then $\cl f=\mathbf 1\le\cl g$ by (b); otherwise $g\ne0$ by
Lemma~\ref{b1:res-basic}(e). Conversely if $f=0$ use $M=0$. (d) follows from (c) and
Lemma~\ref{b1:res-basic}(b). (e) $\varphi(x_a)=\varphi(x_a)\cdot1$ is a local factor times the unit
tensor, so the class is $\le\mathbf 1$; and $\ge\mathbf 1$ by (b). (f) If $ff'=0$ the class is $\mathbf 1$.
Otherwise $f,f'\ne0$ and $ff'(x)=(f\otimes f')((x_p,x_p)_p)$, so by (d) and (a)
$\cl{ff'}\le\cl f\cl{f'}\le st$. The finite version follows by induction.
\end{proof}

\begin{lemma}\label{b1:st-power}
$\cl{f^{\otimes k}}=\cl f^k$ for every tensor $f$ and $k\in\N$.
\end{lemma}

\begin{proof}
$\le$: $f^{\otimes k}(x)=\prod_i f((x_p(i))_p)$ and each factor is a pull of $f$; use
Lemma~\ref{b1:st-basic}(f). $\ge$: trivial if $f=0$ or $k=0$. Otherwise $f^{\otimes k}\neq0$ (take all
coordinates equal to a point where $f\ne0$), and $f\otimes f^{\otimes k}$ is a pull of
$f^{\otimes(k+1)}$ along the bijection $L\times L^k\to L^{k+1}$; induct on $k$.
\end{proof}

\begin{lemma}[Pushforward]\label{b1:push}
Let $\pi\colon P\to Q$ with $Q$ finite nonempty. For $f\colon L^P\to K$ define
$\pi_*f\colon(L^P)^Q\to K$ by $(\pi_*f)(y)=f\bigl((y_{\pi(p)}(p))_{p\in P}\bigr)$. Then $f\preceq g$ implies
$\pi_*f\preceq\pi_*g$; hence $\pi_*\cl f:=\cl{\pi_*f}$ is a well-defined, monotone monoid homomorphism
$\cS(P)\to\cS(Q)$.
\end{lemma}

\begin{proof}
More generally let $u_p\colon\Gamma\to L$ and $F(y)=f((u_p(y_{\pi p}))_p)$ for $y\in\Gamma^Q$, and
$G(Y)=g((Y_{\pi p}(p))_p)$ for $Y\in(L'^P)^Q$. Suppose $M$ realises $f\preceq g$. If $L'=\emptyset$ then
$L'^P=\emptyset$ (as $P\ne\emptyset$), so the defining sum is empty, $f=0$, $F=0$ and $F\preceq G$ trivially. Otherwise fix $d\in L'^P$ and
put, for $q\in Q$, $a\in\Gamma$ and $Y_q\in L'^P$,
\[
N_q(a,Y_q)=\prod_{p:\ \pi p=q}M_p(u_p(a),Y_q(p))\prod_{p:\ \pi p\ne q}\ind{Y_q(p)=d_p}.
\]
In $\sum_Y\prod_qN_q(y_q,Y_q)G(Y)$ only $Y$ with $Y_q(p)=d_p$ for $\pi p\ne q$ contribute; these are
in bijection with $z\in L'^P$ via $Y_q(p)=z_p$ if $\pi p=q$, and then $G(Y)=g(z)$ and the product
is $\prod_pM_p(u_p(y_{\pi p}),z_p)$. Summing over $z$ gives $F(y)$. Taking $\Gamma=L^P$ and
$u_p(a)=a(p)$ gives $\pi_*f\preceq\pi_*g$. Also $\pi_*f\ne0$ iff $f\ne0$. The homomorphism property follows
from Lemma~\ref{b1:stock-monoid} via the bijection $(L\times L')^P\cong L^P\times L'^P$, and
$\pi_*$ of the unit is a constant.
\end{proof}

\subsection{Wires}\label{b1:sec-wires}

\sectionopening{In this subsection, we define links, wires and stars
(Definition~\ref{b1:link}) and bound the classes of tensors obtained by
sharing a variable, joining, sending and forking, and summing
(Lemmas~\ref{b1:share}--\ref{b1:st-sum}); every class lies below a power of a
star (Lemma~\ref{b1:le-star}). These bounds are used in
Subsections~\ref{b1:sec-sums}, \ref{b1:sec-crossing} and~\ref{b1:sec-far}.}

\begin{definition}[Links, wires, stars]\label{b1:link}
For $a,b\in P$ and a finite set $X$ the \emph{link} is $\ell_{ab}(X)=\cl{x\mapsto\ind{x_a=x_b}}$
(coordinate set $X$). The \emph{wire} is $w_{ab}=\ell_{ab}(\{0,1\})$ and the \emph{star} at $a$ is
$\st_a=\prod_{p\in P}w_{ap}$.
\end{definition}

\begin{lemma}\label{b1:link-basic}
Let $a,b\in P$ and $X,Y$ finite.
\begin{enumerate}[label=(\alph*)]
\item $\ell_{aa}(X)=\mathbf 1$, $\ell_{ab}(X)=\ell_{ba}(X)$, $\ell_{ab}(\emptyset)=\mathbf 1$.
\item If $|X|\le|Y|$ then $\ell_{ab}(X)\le\ell_{ab}(Y)$.
\item $\ell_{ab}(X)^k=\ell_{ab}(X^k)$.
\item If $|X|\le2^k$ then $\ell_{ab}(X)\le w_{ab}^k$; if $2^k\le|X|$ then $w_{ab}^k\le\ell_{ab}(X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\ind{x_a=x_a}$ is constant; symmetry is clear; for $X=\emptyset$ the function has empty
domain and is $0$. (b) Pull along an injection $X\to Y$. (c) By Lemma~\ref{b1:st-power},
$\ell_{ab}(X)^k$ is the class of $x\mapsto\prod_i\ind{x_a(i)=x_b(i)}=\ind{x_a=x_b}$ with coordinate set $X^k$.
(d) follows from (b), (c) as $|\{0,1\}^k|=2^k$.
\end{proof}

\begin{lemma}[Sharing a variable]\label{b1:share}
Let $S\subseteq P$, $a\in S$, $Y$ finite, $g\colon L'^P\to K$, $u_p\colon L\times Y\to L'$ with
$u_p(z,y)$ independent of $y$ for $p\notin S$, and $f(x)=\sum_{y\in Y}g((u_p(x_p,y))_p)$. Then
$\cl f\le\bigl(\prod_{p\in S}\ell_{ap}(Y)\bigr)\cl g$.
\end{lemma}

\begin{proof}
If $Y=\emptyset$ then $f=0$. Otherwise fix $y_0\in Y$ and define $h$ with coordinate set $L\times Y$ by
$h(x)=\prod_{p\in S}\ind{x_a^{(2)}=x_p^{(2)}}\cdot g\bigl((u_p(x_p^{(1)},x_p^{(2)}))_p\bigr)$. Each indicator
is a pull of $x\mapsto\ind{x_a=x_p}$ along the second projection, and the last factor is a pull of $g$,
so $\cl h\le\prod_{p\in S}\ell_{ap}(Y)\cl g$ by Lemma~\ref{b1:st-basic}(d),(f). Now apply
Lemma~\ref{b1:res-basic}(c) with $\Gamma=Y$, $m_p(z,y)=\ind{p\in S\text{ or }y=y_0}$ and
$u'_p(z,y)=(z,y)$:
\[
\sum_{y\in Y^P}\prod_p\ind{p\in S\vee y_p=y_0}\,h((x_p,y_p)_p).
\]
Only $y$ with $y_p=y_0$ off $S$ and $y_p=y_a$ on $S$ contribute; for such $y$ the value of $h$ is
$g((u_p(x_p,y_a))_p)$ by the independence assumption. Summing over $y_a\in Y$ gives $f(x)$. Hence
$f\preceq h$ and $\cl f\le\cl h$.
\end{proof}

\begin{lemma}[Joining]\label{b1:join}
Let $a,b\in P$, $Y$ finite, $G\colon L^P\times Y\times Y\to K$ with $f(x)=\sum_{y\in Y}G(x,y,y)$, and
$t\in\cS(P)$ with $\cl{x\mapsto G(x^{(1)},x_a^{(2)},x_b^{(2)})}\le t$ (coordinate set $L\times Y$). Then
$\cl f\le\ell_{ab}(Y)\,t$.
\end{lemma}

\begin{proof}
If $Y=\emptyset$, $f=0$. Otherwise fix $y_0$ and apply Lemma~\ref{b1:share} with $S=\{a,b\}$,
$u_p(z,y)=(z,y)$ for $p\in\{a,b\}$ and $u_p(z,y)=(z,y_0)$ otherwise, and
$g(x)=G(x^{(1)},x^{(2)}_a,x^{(2)}_b)$. The product $\prod_{p\in\{a,b\}}\ell_{ap}(Y)$ equals
$\ell_{ab}(Y)$ since $\ell_{aa}=\mathbf 1$.
\end{proof}

\begin{lemma}[Sending, forking, pairing, triangle]\label{b1:send-fork}
Let $a,b,c\in P$ and $X,Y$ finite.
\begin{enumerate}[label=(\alph*)]
\item If $u\colon L\to Y$, $G\colon L^P\times Y\to K$ and $\cl{x\mapsto G(x^{(1)},x_b^{(2)})}\le t$
(coordinate set $L\times Y$), then $\cl{x\mapsto G(x,u(x_a))}\le\ell_{ab}(Y)\,t$.
\item If $u\colon L\to X$, $v\colon L\to Y$, $\varphi\colon X\times Y\times L\to K$, then
$\cl{x\mapsto\varphi(u(x_a),v(x_b),x_c)}\le\ell_{ac}(X)\,\ell_{bc}(Y)$.
\item If $u\colon L\to X$, $\varphi\colon X\times L\to K$, then $\cl{x\mapsto\varphi(u(x_a),x_b)}\le\ell_{ab}(X)$.
\item $\ell_{ac}(X)\le\ell_{ab}(X)\,\ell_{bc}(X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $G(x,u(x_a))=\sum_y G'(x,y,y)$ with $G'(x,y,z)=\ind{u(x_a)=y}G(x,z)$ and apply
Lemma~\ref{b1:join}: the function $x\mapsto\ind{u(x^{(1)}_a)=x^{(2)}_a}\,G(x^{(1)},x^{(2)}_b)$ has class
$\le\mathbf 1\cdot t$ by Lemma~\ref{b1:st-basic}(e),(f).
(b) Apply (a) at $(a,c)$ with $G(x,y)=\varphi(y,v(x_b),x_c)$; it remains to bound the class of
$x\mapsto\varphi(x_c^{(2)},v(x_b^{(1)}),x_c^{(1)})$ (coordinate set $L\times X$) by $\ell_{bc}(Y)$. Apply (a) again at
$(b,c)$ with $u'=v\circ\mathrm{pr}_1$; the remaining function with coordinate set $(L\times X)\times Y$
depends only on the $c$-coordinate, so its class is $\mathbf 1$.
(c) Apply (a) with $G(x,y)=\varphi(y,x_b)$; the function $x\mapsto\varphi(x_b^{(2)},x_b^{(1)})$ is local.
(d) Apply (b) with points $(a,c,b)$, $u=v=\mathrm{id}$ and $\varphi(y,z,\cdot)=\ind{y=z}$: the class of
$\ind{x_a=x_c}$ is $\le\ell_{ab}(X)\ell_{cb}(X)$.
\end{proof}

\begin{lemma}[Sums]\label{b1:st-sum}
Let $a\in P$, $Y$ finite with $|Y|\le2^k$, $t\in\cS(P)$ and $f_y\colon L^P\to K$ with $\cl{f_y}\le t$ for all
$y\in Y$. Then $\cl{\sum_yf_y}\le\st_a^k\,t$.
\end{lemma}

\begin{proof}
Write $t=\cl g$, $g\ne0$, and choose matrices $M^y_p$ realising $f_y\preceq g$. Define $G$ with coordinate set
$L\times Y$ by $G(x)=\sum_z\prod_pM_p^{x_p^{(2)}}(x_p^{(1)},z_p)g(z)$; then $G\preceq g$ (matrices
$((l,y),z)\mapsto M^y_p(l,z)$) and $\sum_yf_y(x)=\sum_yG((x_p,y)_p)$. Lemma~\ref{b1:share} with
$S=P$ gives $\cl{\sum_y f_y}\le\prod_p\ell_{ap}(Y)\cdot t\le\prod_pw_{ap}^k\cdot t=\st_a^k t$ by
Lemma~\ref{b1:link-basic}(d).
\end{proof}

\begin{lemma}\label{b1:le-star}
For every $a\in P$ and $t\in\cS(P)$ there is $n\in\N$ with $t\le\st_a^n$.
\end{lemma}

\begin{proof}
Let $t=\cl f$, $f\colon L^P\to K$. Then $f(x)=\sum_{y\in L^P}f(y)\prod_p\ind{x_p=y_p}$, and each summand
is a constant times a product of local functions, of class $\le\mathbf 1$. Take $n=|L|^{|P|}$, so
$|L^P|\le2^n$, and apply Lemma~\ref{b1:st-sum}.
\end{proof}

\begin{lemma}\label{b1:push-link}
For $\pi\colon P\to Q$: $\pi_*\ell_{ab}(X)=\ell_{\pi a,\pi b}(X)$; and $\mathrm{id}_*t=t$.
\end{lemma}

\begin{proof}
$\pi_*\ell_{ab}(X)$ is the class of $y\mapsto\ind{y_{\pi a}(a)=y_{\pi b}(b)}$ with coordinate set $X^P$. This is
$\le\ell_{\pi a,\pi b}(X)$ by Lemma~\ref{b1:send-fork}(c) and $\ge$ by pulling along $x\mapsto$ (the
constant function with value $x$). For $\mathrm{id}_*$: $\mathrm{id}_*f(y)=f((y_p(p))_p)$ is a pull of $f$, and $f$
is a pull of $\mathrm{id}_*f$ along $x\mapsto(\text{constant }x)$.
\end{proof}

\subsection{Building and prices on tensors}\label{b1:sec-building}

\sectionopening{In this subsection, we define splitting and the building
relation on the stock $\cS(P)$ (Definitions~\ref{b1:def-splits}
and~\ref{b1:builds}), show that it obeys the rules of
Definition~\ref{b1:rules} and is compatible with pushforwards
(Proposition~\ref{b1:builds-rules}), derive the basic properties of prices on
$P$ (Lemmas~\ref{b1:tprice-basic} and~\ref{b1:tprice-link}), and extend
prices along maps of point sets (Theorem~\ref{b1:extend}), using
Subsection~\ref{b1:sec-duality}.}

\begin{definition}[Splitting]\label{b1:def-splits}
Let $t\in\cS(P)$ and let $(r_i)_{i\in I}$ be a finite family in $\cS(P)$. We say $t$ \emph{splits into}
$(r_i)$ if every tensor $f$ with $\cl f\le t$ can be written $f=\sum_{i\in I}g_i$ with $\cl{g_i}\le r_i$.
\end{definition}

\begin{lemma}\label{b1:splits}
\begin{enumerate}[label=(\alph*)]
\item If $f\ne0$, $f=\sum_ig_i$ and $\cl{g_i}\le r_i$, then $\cl f$ splits into $(r_i)$.
\item If $t$ splits into $(r_i)$ and $s\in\cS(P)$ then $st$ splits into $(sr_i)$.
\item Let $\iota\colon Q\to P$, $t\in\cS(Q)$, and suppose $\iota_*t$ splits into $(r_i)$. Let
$\pi_i\colon P\to R$ and $\sigma\colon Q\to R$ with $\pi_i\circ\iota=\sigma$ for all $i$. Then
$\sigma_*t$ splits into $(\pi_{i*}r_i)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $\cl{f'}\le\cl f$ then $f'\preceq f$ (Lemma~\ref{b1:st-basic}(c)) via some $M$; put
$g'_i(x)=\sum_y\prod_pM_p(x_p,y_p)g_i(y)$. Then $f'=\sum g'_i$ and $g'_i\preceq g_i$, so
$\cl{g'_i}\le r_i$.
(b) Let $t=\cl f$, $s=\cl u$ with $f,u\ne0$; split $f=\sum g_i$. Then $u\otimes f=\sum_iu\otimes g_i$ and
$\cl{u\otimes g_i}\le sr_i$ (it equals $s\cl{g_i}$ if $g_i\ne0$, and $\mathbf 1$ otherwise). Apply (a) to
$u\otimes f$, whose class is $st$.
(c) Let $t=\cl f$, $f\colon L^Q\to K$ nonzero, and fix $d\in L^Q$. Then $\iota_*t=\cl F$ with
$F(x)=f((x_{\iota q}(q))_q)$ for $x\in(L^Q)^P$; split $F=\sum_ig_i$, $\cl{g_i}\le r_i$. For
$x\in(L^Q)^R$ let $\tilde x\in(L^Q)^P$ be $\tilde x_p(q)=x_{\sigma q}(q)$ if $\iota q=p$ and $d_q$ otherwise,
and put $g'_i(x)=g_i(\tilde x)$. Since $\tilde x_{\iota q}(q)=x_{\sigma q}(q)$,
$\sum_ig'_i(x)=F(\tilde x)=f((x_{\sigma q}(q))_q)=(\sigma_*f)(x)$. Moreover $g'_i$ is a pull of
$\pi_{i*}g_i$: indeed $(\pi_{i*}g_i)(z)=g_i((z_{\pi_ip}(p))_p)$, and taking
$z_r(p)(q)=x_r(q)$ if $\iota q=p$, $d_q$ otherwise (a function of $x_r$ alone) gives
$z_{\pi_ip}(p)(q)=x_{\pi_i\iota q}(q)=x_{\sigma q}(q)=\tilde x_p(q)$ when $\iota q=p$. Hence
$\cl{g'_i}\le\pi_{i*}\cl{g_i}\le\pi_{i*}r_i$ by monotonicity of $\pi_{i*}$, and (a) applies.
\end{proof}

\begin{definition}[Building]\label{b1:builds}
For $t\in\cS(P)$ and $\cH\subseteq\cS(P)$, $\Bld(t,\cH)$ means: there is a finite family
$(r_i)_{i\in I}$ of elements of $\cH$ such that for every $k\in\N$, $t^k$ splits into $(r_i^k)$.
\end{definition}

\begin{proposition}\label{b1:builds-rules}
\begin{enumerate}[label=(\alph*)]
\item If $s\le t\in\cH$ then $\Bld(s,\cH)$.
\item The relation $\Bld$ on the commutative monoid $\cS(P)$ obeys the rules of Definition~\ref{b1:rules}.
\item Let $\iota\colon Q\to P$, $t\in\cS(Q)$, $\Bld(\iota_*t,\cH)$, $\sigma\colon Q\to R$, $\cG\subseteq\cS(R)$, and
suppose every $r\in\cH$ admits $\pi\colon P\to R$ with $\pi\circ\iota=\sigma$ and $\pi_*r\in\cG$. Then
$\Bld(\sigma_*t,\cG)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) One-element family $(t)$: if $\cl f\le s^k$ then $\cl f\le t^k$.
(b) \ref{b1:R-refl} is (a). \ref{b1:R-cut}: if $t^k$ splits into $(r_i^k)$ and each $r_i^k$ splits into
$(s_{ij}^k)_j$, then $t^k$ splits into $(s_{ij}^k)_{i,j}$ (split twice). \ref{b1:R-mul}: $(UT)^k=U^kT^k$
splits into $(U^kr_i^k)=((Ur_i)^k)$ by Lemma~\ref{b1:splits}(b). \ref{b1:R-pow}: $(T^n)^k=T^{nk}$
splits into $(r_i^{nk})=((r_i^n)^k)$. \ref{b1:R-one}: $\mathbf 1\le T$ and (a). \ref{b1:R-fin}: take
$\cF=\{r_i\}$.
(c) Choose $\pi_i$ for each $r_i$. Since pushforwards are homomorphisms,
$(\iota_*t)^n=\iota_*(t^n)$, and Lemma~\ref{b1:splits}(c) shows that $(\sigma_*t)^n=\sigma_*(t^n)$
splits into $(\pi_{i*}r_i^n)=((\pi_{i*}r_i)^n)$.
\end{proof}

\begin{definition}\label{b1:tprice}
A \emph{price on $P$} is a price (Definition~\ref{b1:price}) for the monoid $\cS(P)$ with the
relation $\Bld$ of Definition~\ref{b1:builds}.
\end{definition}

\begin{lemma}\label{b1:tprice-basic}
Let $\mu$ be a price on $P$.
\begin{enumerate}[label=(\alph*)]
\item $\mu(\mathbf 1)=0$, $\mu(\prod_it_i)=\sum_i\mu(t_i)$, $\mu(t^n)=n\mu(t)$.
\item If $s\le t$ then $\mu(s)\le\mu(t)$.
\item For $\pi\colon Q\to P$, $t\mapsto\mu(\pi_*t)$ is a price on $Q$.
\item For $c>0$, $\mu/c$ is a price on $P$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) From additivity. (b) $\Bld(s,\{t\})$ and $\mu(t)\ge0$. (c) Nonnegativity and additivity are
clear since $\pi_*$ is a homomorphism. If $x\ge0$, $\Bld(T,\cH)$ in $\cS(Q)$ and $\mu(\pi_*R)\le x$ for
$R\in\cH$, then since $T=\mathrm{id}_*T$, Proposition~\ref{b1:builds-rules}(c) (with $\iota=\mathrm{id}$,
$\sigma=\pi$, and $\pi$ itself for every $r$) gives $\Bld(\pi_*T,\{r:\mu(r)\le x\})$, so
$\mu(\pi_*T)\le x$. (d) is immediate.
\end{proof}

\begin{lemma}\label{b1:tprice-link}
For a price $\mu$ on $P$, $a,b\in P$ and $X$ finite: $\mu(\ell_{ab}(X))=\lgb|X|\cdot\mu(w_{ab})$.
\end{lemma}

\begin{proof}
If $X=\emptyset$ both sides vanish. Otherwise put $\lambda=\mu(\ell_{ab}(X))$, $\omega=\mu(w_{ab})\ge0$. For
$k\ge1$ let $n=\lfloor\lgb|X|^k\rfloor$, so $2^n\le|X|^k<2^{n+1}$. By
Lemma~\ref{b1:link-basic}(c),(d), $w_{ab}^n\le\ell_{ab}(X)^k\le w_{ab}^{n+1}$, so
$n\omega\le k\lambda\le(n+1)\omega$, while $n\le k\lgb|X|<n+1$. Hence
$k|\lambda-\lgb|X|\,\omega|\le\omega$ for all $k$, which forces equality.
\end{proof}

\begin{theorem}[Extension of prices]\label{b1:extend}
Let $\mu$ be a price on $P$, $Q$ finite nonempty, $\iota\colon P\to Q$, $I$ a finite nonempty set and
$\pi_i\colon Q\to P$ ($i\in I$) with $\pi_i\circ\iota=\mathrm{id}_P$. Let $H\in\cS(P)$. Then there is a price
$\mu'$ on $Q$ with
\[
\mu(H)\le\mu'(\iota_*H)\qquad\text{and}\qquad\mu'(t)\le\E_{i\in I}\,\mu(\pi_{i*}t)\ \text{ for all }t\in\cS(Q),
\]
where $\E_i$ is the average over $I$.
\end{theorem}

\begin{proof}
On $\cS(Q)$ let $\Psi(t,x)$ mean $\E_i\mu(\pi_{i*}t)\le x$. This is a tariff (the average is additive,
vanishes at $\mathbf 1$, and is finite). Let $f$ be the good function of Theorem~\ref{b1:exists-good};
then $f(R)\le\E_i\mu(\pi_{i*}R)$ for all $R$ (part (b) with $x=\E_i\mu(\pi_{i*}R)\ge0$). Let $g=f_{\iota_*H}$
and let $\mu'\le g$ be the price of Theorem~\ref{b1:zorn} for $g$. By Lemma~\ref{b1:marg-basic}(c),
$\iota_*H$ is $g$-translational with increment $f(\iota_*H)$, so $\mu'(\iota_*H)=f(\iota_*H)$; and
$\mu'(t)\le g(t)\le f(t)\le\E_i\mu(\pi_{i*}t)$.

It remains to show $\mu(H)\le f(\iota_*H)$. Let $x>f(\iota_*H)$; then $x>0$ since $f\ge0$,
and by Theorem~\ref{b1:exists-good}(c) there is $n\ge1$ with
$\Bld\bigl((\iota_*H)^n,\{R:\E_i\mu(\pi_{i*}R)\le nx\}\bigr)$. Now $(\iota_*H)^n=\iota_*(H^n)$. For each $R$
in that set some $i$ has $\mu(\pi_{i*}R)\le nx$, and $\pi_i\circ\iota=\mathrm{id}_P$. By
Proposition~\ref{b1:builds-rules}(c) with $\sigma=\mathrm{id}_P$,
$\Bld(H^n,\{r:\mu(r)\le nx\})$ (using $\mathrm{id}_*H^n=H^n$). The price property gives
$n\mu(H)=\mu(H^n)\le nx$. Hence $\mu(H)\le f(\iota_*H)$.
\end{proof}

\subsection{Sums and polynomial separation}\label{b1:sec-sums}

\sectionopening{In this subsection, we bound the price of a sum of tensors
(Lemmas~\ref{b1:add} and~\ref{b1:sum}) and deduce that a polynomial separates
a tensor of large price from all tensors of small price
(Theorem~\ref{b1:separate}). This is used in the proof of
Theorem~\ref{b1:strip-far}.}

\begin{lemma}\label{b1:builds-add}
Let $a\in P$, $f,g\colon L^P\to K$ with $f+g\ne0$, and $m\in\N$. Then
\[
\Bld\Bigl(\cl{f+g}^m,\ \bigl\{\st_a^m\cl f^{j+1}\cl g^{m-j}:0\le j\le m\bigr\}\Bigr).
\]
\end{lemma}

\begin{proof}
Use the family $r_j=\st_a^m\cl f^{j+1}\cl g^{m-j}$, $j\in\{0,\dots,m\}$. Fix $k$; for $k=0$ the
statement is trivial ($\mathbf 1$ splits into any family containing an element $\ge\mathbf 1$: write
$f'=f'+0+\dots+0$). Let $k\ge1$. By Lemma~\ref{b1:st-power},
$\cl{f+g}^{mk}=\cl{(f+g)^{\otimes mk}}$, and $(f+g)^{\otimes mk}\ne0$. Expanding,
\[
(f+g)^{\otimes mk}(x)=\sum_{S\subseteq[mk]}\ \prod_{i\in S}f((x_p(i))_p)\prod_{i\notin S}g((x_p(i))_p).
\]
For $S\subseteq[mk]$ let $J(S)=\lfloor|S|/k\rfloor\in\{0,\dots,m\}$, and let $G_j$ be the sum of the terms
with $J(S)=j$ (terms with $J(S)\ne j$ replaced by $0$). Each term with $J(S)=j$ has class
$\le\cl f^{|S|}\cl g^{mk-|S|}\le\cl f^{(j+1)k}\cl g^{(m-j)k}$, by Lemma~\ref{b1:st-basic}(f), the pulls
$x\mapsto(x_p(i))_p$ and Lemma~\ref{b1:st-basic}(b), since $|S|<(j+1)k$ and $mk-|S|\le(m-j)k$. There
are $2^{mk}$ subsets, so Lemma~\ref{b1:st-sum} gives $\cl{G_j}\le\st_a^{mk}\cl f^{(j+1)k}\cl g^{(m-j)k}=r_j^k$.
Lemma~\ref{b1:splits}(a) concludes.
\end{proof}

\begin{lemma}[Adding two tensors]\label{b1:add}
Let $\mu$ be a price on $P$, $a\in P$, $x\in\R$, and $f,g\colon L^P\to K$ with $\mu(\cl f)\le x$ and
$\mu(\cl g)\le x$. Then $\mu(\cl{f+g})\le x+\mu(\st_a)$.
\end{lemma}

\begin{proof}
Put $s=\mu(\st_a)\ge0$; note $x\ge0$. If $f+g=0$ the left side is $0$. Otherwise suppose
$\mu(\cl{f+g})>x+s$ and choose $m$ with $m(\mu(\cl{f+g})-x-s)>x$. For $j\le m$,
$\mu(\st_a^m\cl f^{j+1}\cl g^{m-j})=ms+(j+1)\mu(\cl f)+(m-j)\mu(\cl g)\le ms+(m+1)x$. By
Lemma~\ref{b1:builds-add} and the price property (with the bound $m(x+s)+x\ge0$),
$m\mu(\cl{f+g})=\mu(\cl{f+g}^m)\le m(x+s)+x$, a contradiction.
\end{proof}

\begin{lemma}[Adding many tensors]\label{b1:sum}
Let $\mu$ be a price on $P$, $a\in P$, $x\ge0$, $(f_i)_{i\in I}$ tensors with a common coordinate set $L$ with $\mu(\cl{f_i})\le x$, and
$s\subseteq I$ finite with $|s|\le2^j$. Then $\mu(\cl{\sum_{i\in s}f_i})\le x+j\mu(\st_a)$.
\end{lemma}

\begin{proof}
Induction on $j$. For $j=0$, $s$ is empty (class $\mathbf 1$, price $0\le x$) or a singleton. For $j+1$,
split $s$ into $t\subseteq s$ with $|t|=\lfloor|s|/2\rfloor$ and $s\setminus t$; both have at most $2^j$
elements, so both partial sums have price $\le x+j\mu(\st_a)$, and Lemma~\ref{b1:add} gives
$x+(j+1)\mu(\st_a)$.
\end{proof}

\begin{theorem}[Separation]\label{b1:separate}
Let $\mu$ be a price on $P$, $L$ and $I$ finite sets, $T\colon L^P\to I$ a map, $t\colon I\to K$, and
$x\ge0$ with $x<\mu(\cl{t\circ T})$. Then there is a polynomial $F\in K[y_i:i\in I]$ with $F(t)\ne0$ and
$F(s)=0$ for every $s\colon I\to K$ with $\mu(\cl{s\circ T})\le x$.
\end{theorem}

\begin{proof}
Fix $a\in P$, put $\sigma=\mu(\st_a)$ and $\Delta=\mu(\cl{t\circ T})-x>0$. Since $(j+1)/2^j\to0$, choose
$j\in\N$ with
\begin{equation}\label{b1:eq-j}
(j+1)\,|I|\,\sigma<2^j\Delta.
\end{equation}
Let $\mathcal M=[2^{j+1}]^I$ and $\nu\colon K^I\to K^{\mathcal M}$, $\nu(s)_m=\prod_{i\in I}s_i^{m_i}$. Let
$\Sigma=\{s:\mu(\cl{s\circ T})\le x\}$ and $W=\operatorname{span}_K\nu(\Sigma)$.

\emph{Claim: $\nu(t)\notin W$.} Given the claim, there is a linear form $\varphi$ on $K^{\mathcal M}$ with
$\varphi|_W=0$ and $\varphi(\nu(t))\ne0$, and $F=\sum_{m\in\mathcal M}\varphi(e_m)\prod_iy_i^{m_i}$ satisfies
$F(s)=\varphi(\nu(s))$ for all $s$, as required.

Suppose $\nu(t)\in W$. Choose a basis $\nu(s_1),\dots,\nu(s_r)$ of $W$ with $s_l\in\Sigma$, so
$r\le|\mathcal M|=2^{(j+1)|I|}$, and write $\nu(t)=\sum_lc_l\nu(s_l)$. For $y\in(L^{2^j})^P$ and $s\colon I\to K$,
\[
(s\circ T)^{\otimes2^j}(y)=\prod_{k\in[2^j]}s\bigl(T((y_p(k))_p)\bigr)=\prod_is_i^{m_i(y)}=\nu(s)_{m(y)},
\]
where $m_i(y)=\#\{k:T((y_p(k))_p)=i\}\le2^j<2^{j+1}$. Hence
$(t\circ T)^{\otimes2^j}=\sum_lc_l(s_l\circ T)^{\otimes2^j}$. Each term has price at most
$\mu(\cl{(s_l\circ T)^{\otimes 2^j}})=2^j\mu(\cl{s_l\circ T})\le2^jx$ (Lemma~\ref{b1:st-basic}(e),(f),
Lemma~\ref{b1:st-power}). Lemma~\ref{b1:sum} with $2^jx\ge0$ and $r\le2^{(j+1)|I|}$ gives
$2^j\mu(\cl{t\circ T})\le2^jx+(j+1)|I|\sigma$, i.e.\ $2^j\Delta\le(j+1)|I|\sigma$, contradicting
\eqref{b1:eq-j}.
\end{proof}

\section{The crossing defect, strips and farness}\label{sec:shortcross}

\sectionopening{In this section, we continue Section~\ref{sec:shortwords}, with its
notation, and complete the proof of Theorem~\ref{b1:main}. We combine
Theorem~\textup{(X)} with the duality of Theorem~\ref{b1:duality} to obtain a price
with a crossing defect (Theorem~\ref{b1:square}), prove its rational analogue
using Theorem~\textup{(XQ)} (Theorem~\ref{xq:square}), discretize the price into
quadrilaterals and strips (Propositions~\ref{b1:exists-quad}
and~\ref{b1:exists-strip}), and deduce farness from strips
(Theorem~\ref{b1:strip-far}).}

\subsection{The crossing defect}\label{b1:sec-crossing}

\sectionopening{In this subsection, we combine Theorem~\textup{(X)} with the
duality of Theorem~\ref{b1:duality}. Cycle networks and the thin tariff
$\Theta$ (Definition~\ref{b1:net}, Lemma~\ref{b1:thin-tariff}) show that
$T_\times$ is not affordable at level $1+\gamma_X$
(Proposition~\ref{b1:not-affords}), and this gives a price with a crossing
defect (Theorem~\ref{b1:square}). The price is discretized in
Subsection~\ref{b1:sec-strips}.}

Throughout this subsection $P=[4]=\{0,1,2,3\}$, $p$ is a prime and $K$ is a field algebraic over $\F_p$.

\begin{definition}[Cycle networks]\label{b1:net}
Let $L,U,V$ be finite and $m=(m_0,\dots,m_3)$ with $m_r\colon L\times U\times V\to K$. The \emph{net}
of $m$ is the tensor
\[
\mathrm{net}(m)(x)=\sum_{i,k\in V}\ \sum_{j,l\in U}m_0(x_0,l,i)\,m_1(x_1,j,i)\,m_2(x_2,j,k)\,m_3(x_3,l,k)
\qquad(x\in L^4).
\]
(The four points form a cycle $0\!-\!1\!-\!2\!-\!3\!-\!0$; the edges $01$ and $23$ carry $V$-indices
$i,k$, the edges $12$ and $30$ carry $U$-indices $j,l$.) For $F\subseteq K$ and $y\in\R$, a tensor $f$
is \emph{$(F,y)$-cyclic} if $f=\mathrm{net}(m)$ for some $u,v\in\N$ with $U=[2^u]$, $V=[2^v]$, $u+v\le y$,
and all values of all $m_r$ in $F$. Put
\[
\mathrm{cyc}(u,v)=(w_{03}w_{12})^u(w_{01}w_{32})^v\in\cS([4]).
\]
\end{definition}

\begin{lemma}\label{b1:res-net}
If $f\colon L^4\to K$ and $f\preceq\mathrm{net}(m)$ with $m_r\colon L'\times U\times V\to K$, then
$f=\mathrm{net}(m')$ for some $m'_r\colon L\times U\times V\to K$.
\end{lemma}

\begin{proof}
If $M$ realises the restriction, $m'_r(a,i,j)=\sum_bM_r(a,b)m_r(b,i,j)$ works (expand and exchange sums).
\end{proof}

\begin{lemma}\label{b1:exists-net}
If $f\colon L^4\to K$ and $\cl f\le\mathrm{cyc}(u,v)$, then $f=\mathrm{net}(m)$ with $U=[2^u]$, $V=[2^v]$.
\end{lemma}

\begin{proof}
By Lemma~\ref{b1:link-basic}(d), $\mathrm{cyc}(u,v)\le\ell_{03}(U)\ell_{12}(U)\ell_{01}(V)\ell_{32}(V)=\cl h$
where $h$, with coordinate set $(U\times U)\times(V\times V)$, is
\[
h(x)=\ind{x_0^{U,1}=x_3^{U,1}}\,\ind{x_1^{U,2}=x_2^{U,2}}\,\ind{x_0^{V,1}=x_1^{V,1}}\,\ind{x_3^{V,2}=x_2^{V,2}},
\]
the superscripts naming the four components. Let $\delta_r(a,i,j)=\ind{a=(i,j)}$ with coordinate set $U\times V$.
Then $\mathrm{net}(\delta)(y)=\ind{y_0^U=y_3^U,\ y_1^U=y_2^U,\ y_0^V=y_1^V,\ y_2^V=y_3^V}$, and $h$ is
the pull of $\mathrm{net}(\delta)$ along the maps sending the coordinate at the points $0,1,2,3$ to
$(x^{U,1},x^{V,1})$, $(x^{U,2},x^{V,1})$, $(x^{U,2},x^{V,2})$, $(x^{U,1},x^{V,2})$ respectively. Hence
$f\preceq h\preceq\mathrm{net}(\delta)$ (Lemma~\ref{b1:st-basic}(c); $h\ne0$) and Lemma~\ref{b1:res-net} applies.
\end{proof}

\begin{lemma}[Products of cyclic tensors]\label{b1:cyc-prod}
Let $F\subseteq K$ be closed under multiplication and contain $1$, $n\in\N$, $x,y\in\R$ with $nx\le y$, and
let $f_t\colon L^4\to K$ ($t\in[n]$) be $(F,x)$-cyclic. For any map $e\colon L'\to L^n$, the tensor
$z\mapsto\prod_{t}f_t\bigl((e(z_r)_t)_r\bigr)$ on $L'^4$ is $(F,y)$-cyclic.
\end{lemma}

\begin{proof}
Write $f_t=\mathrm{net}(m^t)$ with $U_t=[2^{u_t}]$, $V_t=[2^{v_t}]$. Identify $[2^{\sum u_t}]$ with
$\prod_t U_t$ and $[2^{\sum v_t}]$ with $\prod_tV_t$ by bijections, and put
$m_r(a,i,j)=\prod_tm_r^t(e(a)_t,i_t,j_t)$. Its values lie in $F$; $\sum_t(u_t+v_t)\le nx\le y$; and the net
of $m$ is the product of the nets by distributivity.
\end{proof}

\begin{lemma}\label{b1:isthin}
Let $k\ge1$, $u,v\in\N$, $\delta\ge0$ with $u+v\le(1+\delta)k$, and let $G$ be a
$(2^v,2^u,2^v,2^u,1,1)$-square on $[2^k]^4$. Then $G$ is $\delta$-thin at scale $k$.
\end{lemma}

\begin{proof}
Take $\theta=\min(k,v)/k\in[0,1]$. We need $v\le\min(k,v)+\delta k$ and $u\le k-\min(k,v)+\delta k$ (and
$0\le\delta k$, for the sizes $1$). If $v\le k$: the first is clear and the second is $u+v\le(1+\delta)k$. If
$v>k$: the first follows from $v\le u+v\le(1+\delta)k$, the second from $u\le(1+\delta)k-v<\delta k$.
\end{proof}

\begin{lemma}[Expansion into thin squares]\label{b1:cyc-squares}
Let $F\subseteq K$ be finite, $k\ge1$, $\delta\ge0$, and $f\colon[2^k]^4\to K$ be $(F,(1+\delta)k)$-cyclic. Then
there are integer functions $G_c$ on $[2^k]^4$, $c\in F^4$, each $\delta$-thin at scale $k$, with
$f(x)=\sum_{c\in F^4}G_c(x)\,c_0c_1c_2c_3$ for all $x$.
\end{lemma}

\begin{proof}
Let $f=\mathrm{net}(m)$, $U=[2^u]$, $V=[2^v]$, $u+v\le(1+\delta)k$. Put
\[
G_c(x)=\sum_{i,k'\in V}\sum_{j,l\in U}\ind{m_0(x_0,l,i)=c_0}\ind{m_1(x_1,j,i)=c_1}\ind{m_2(x_2,j,k')=c_2}\ind{m_3(x_3,l,k')=c_3}.
\]
This is a $(2^v,2^u,2^v,2^u,1,1)$-square with $A(x_0,l,i,\cdot)=\ind{m_0(x_0,l,i)=c_0}$,
$B(x_1,i,j,\cdot)=\ind{m_1(x_1,j,i)=c_1}$, $C(x_2,j,k',\cdot)=\ind{m_2(x_2,j,k')=c_2}$,
$D(x_3,k',l,\cdot)=\ind{m_3(x_3,l,k')=c_3}$, hence thin by Lemma~\ref{b1:isthin}. For fixed $(i,j,k',l)$,
exactly one $c\in F^4$ makes the product of indicators nonzero, namely the tuple of the four values of
$m$, and then $c_0c_1c_2c_3$ is the corresponding product of entries. Summing over $(i,j,k',l)$ gives $f$.
\end{proof}

\begin{lemma}[The thin tariff]\label{b1:thin-tariff}
On $\cS([4])$ let $\Theta(R,x)$ mean: there are $u,v\in\N$ with $R\le\mathrm{cyc}(u,v)$ and $u+v\le x$. Then
$\Theta$ is a tariff.
\end{lemma}

\begin{proof}
$\mathrm{cyc}(0,0)=\mathbf 1$; $\mathrm{cyc}(u,v)\mathrm{cyc}(u',v')=\mathrm{cyc}(u+u',v+v')$ and products are monotone;
monotonicity in $x$ is clear. Totality: by Lemma~\ref{b1:le-star}, $R\le\st_0^n$ for some $n$. Put
$Y=w_{03}w_{12}w_{01}w_{32}$. Each $w_{0r}\le Y$: $w_{00}=\mathbf 1$; $w_{01},w_{03}$ are factors of $Y$
(and the other factors are $\ge\mathbf 1$); $w_{02}\le w_{03}w_{32}\le Y$ by Lemma~\ref{b1:send-fork}(d).
Hence $\st_0\le Y^4$ and $R\le Y^{4n}=\mathrm{cyc}(4n,4n)$, so $\Theta(R,8n)$.
\end{proof}

Write $T_\times=w_{02}w_{13}\in\cS([4])$. ``Affordable'' below refers to the relation $\Bld$ and the
tariff $\Theta$.

\begin{lemma}\label{b1:one-size}
Suppose $T_\times$ is affordable at level $x$ and let $\delta>0$. Then there are $n\ge1$, a finite set $I$
with $|I|\le2^{\delta n}$, a finite subset $F\subseteq K$ closed under multiplication and containing $1$,
and functions $g_i$ ($i\in I$) on $[2^n]^4$, each $(F,nx)$-cyclic, such that
$\ind{z_0=z_2\wedge z_1=z_3}=\sum_ig_i(z)$ in $K$ for all $z\in[2^n]^4$.
\end{lemma}

\begin{proof}
There is $n_0\ge1$ with $\Bld(T_\times^{n_0},\{R:\Theta(R,n_0x)\})$: a finite family $(r_i)_{i\in I}$ with
$r_i\le\mathrm{cyc}(u_i,v_i)$, $u_i+v_i\le n_0x$, such that $T_\times^{n_0k}$ splits into $(r_i^k)$ for every $k$.
Since $2^{\delta n_0}>1$ choose $k\ge1$ with $|I|\le2^{\delta n_0k}$, and put $n=n_0k$. The crossing tensor
$\chi(z)=\ind{z_0=z_2}\ind{z_1=z_3}$ with coordinate set $[2^n]$ has
$\cl\chi\le\ell_{02}([2^n])\ell_{13}([2^n])\le w_{02}^nw_{13}^n=T_\times^{n}$ (Lemmas~\ref{b1:st-basic}(f),
\ref{b1:link-basic}(d)). So $\chi=\sum_ig_i$ with $\cl{g_i}\le r_i^k\le\mathrm{cyc}(u_ik,v_ik)$, and by
Lemma~\ref{b1:exists-net} $g_i=\mathrm{net}(m^i)$ with $U=[2^{u_ik}]$, $V=[2^{v_ik}]$; note
$u_ik+v_ik\le kn_0x=nx$. Let $F$ be the $\F_p$-subalgebra of $K$ generated by the finitely many values of all
$m^i_r$. Since these values are algebraic over $\F_p$, $F$ is a finite-dimensional $\F_p$-vector space
(a finitely generated algebra of algebraic elements is a finite extension; e.g.\ Lang, \emph{Algebra},
Ch.~V, Prop.~1.6), hence a finite set; it is closed under multiplication and contains $1$.
\end{proof}

\begin{proposition}\label{b1:not-affords}
By Theorem~\textup{(X)} at $p$ there is $\gamma_X>0$ such that $T_\times$ is not affordable at level $1+\gamma_X$.
\end{proposition}

\begin{proof}
Suppose $T_\times$ is affordable at every level $1+\gamma$, $\gamma>0$. We show that for every $\delta>0$ and all
sufficiently large $k$ a family $\cF$ as in Theorem~\textup{(X)} exists, contradicting (X).

Fix $\delta>0$. Apply Lemma~\ref{b1:one-size} with level $x=1+\delta/2$ and with $\delta/2$: we get $n\ge1$,
$I$ with $|I|\le2^{\delta n/2}$, a finite multiplicatively closed $F\ni1$ and $(F,n(1+\delta/2))$-cyclic $g_i$
with $\chi_{2^n}=\sum_ig_i$ in $K$. Choose $D\in\N$ with $|F|^4<2^D$. Let $k\ge1$ with
\begin{equation}\label{b1:eq-k}
\tfrac{\delta}{2}k\ge n(1+\tfrac{\delta}{2})+D,
\end{equation}
and choose $j\in\N$ with $k\le nj\le k+n$. Fix an injection $e\colon[2^k]\to[2^n]^j$.

For $\sigma\colon[j]\to I$ the function $z\mapsto\prod_{t\in[j]}g_{\sigma(t)}((e(z_r)_t)_r)$ is $(F,(1+\delta)k)$-cyclic by
Lemma~\ref{b1:cyc-prod}, because
$jn(1+\frac\delta2)\le(k+n)(1+\frac\delta2)=k+\frac\delta2k+n(1+\frac\delta2)\le k+\delta k-D\le(1+\delta)k$
by \eqref{b1:eq-k}. By Lemma~\ref{b1:cyc-squares} it equals $\sum_{c\in F^4}G_{\sigma,c}(z)\,c_0c_1c_2c_3$ with
$G_{\sigma,c}$ $\delta$-thin at scale $k$. Let $\cF=\{G_{\sigma,c}\}$. Then
\[
|\cF|\le|I|^j|F|^4\le2^{\delta nj/2+D}\le2^{\delta(k+n)/2+D}\le2^{\delta k},
\]
since $\frac\delta2k\ge n(1+\frac\delta2)+D\ge\frac\delta2n+D$ by \eqref{b1:eq-k}.

Because $e$ is injective, $\chi_{2^k}(z)=\prod_t\chi_{2^n}((e(z_r)_t)_r)=\prod_t\sum_ig_i((e(z_r)_t)_r)
=\sum_\sigma\prod_tg_{\sigma(t)}((e(z_r)_t)_r)$, so in $K$
\[
\chi_{2^k}(z)\cdot1_K=\sum_{\sigma}\sum_{c\in F^4}G_{\sigma,c}(z)\,c_0c_1c_2c_3.
\]
Let $\varphi\colon K\to\F_p$ be $\F_p$-linear with $\varphi(1)=1$ (extend $\{1\}$ to an $\F_p$-basis of $K$). Applying
$\varphi$ and using that the $G_{\sigma,c}(z)$ are integers,
$\overline{\chi_{2^k}}=\sum_{\sigma,c}\varphi(c_0c_1c_2c_3)\,\overline{G_{\sigma,c}}$, which lies in the $\F_p$-span of
$\{\overline G:G\in\cF\}$. This holds for every $k\ge1$ satisfying \eqref{b1:eq-k}, i.e.\ for all large $k$.
\end{proof}

\begin{theorem}[Price with a crossing defect]\label{b1:square}
Apply Theorem~\textup{(X)} at $p$, and let $K$ be algebraic over $\F_p$. There is a price $d$ on $[4]$ such that,
writing $d_{rs}=d(w_{rs})$,
\[
d_{03}+d_{12}\le1,\qquad d_{01}+d_{32}\le1,\qquad d_{02}+d_{13}>1.
\]
\end{theorem}

\begin{proof}
Let $\gamma_X$ be as in Proposition~\ref{b1:not-affords}. Suppose no such price exists. Let $d$ be any price
dominated by $\Theta$. Since $\Theta(w_{03}w_{12},1)$ (as $w_{03}w_{12}=\mathrm{cyc}(1,0)$) and
$\Theta(w_{01}w_{32},1)$, domination gives $d_{03}+d_{12}\le1$ and $d_{01}+d_{32}\le1$; by assumption
$d(T_\times)=d_{02}+d_{13}\le1<1+\gamma_X$. By Theorem~\ref{b1:duality} with $V=\mathbf 1$, $c=0$
(Remark~\ref{b1:rem-duality-used}; $\Theta(\mathbf 1,0)$ holds) and Proposition~\ref{b1:builds-rules}(b), $T_\times$
is affordable at level $1+\gamma_X$, contradicting Proposition~\ref{b1:not-affords}.
\end{proof}

\subsection{A rational crossing obstruction and the prices it yields}
\label{xq:sec}

\sectionopening{In this subsection, we prove an analogue of
Theorem~\ref{b1:square} over $\Q$, for integer arrays, by applying the theorem on
near spans over $\Q$ (Theorem~\ref{xq:hypXQ}) in place of Theorem~\textup{(X)}:
the rational price with a crossing defect (Theorem~\ref{xq:square}) and its
form on two chains of points (Theorem~\ref{xq:exists-rows}). Building is
replaced by the quantitative relation $\Bldq$ (Definition~\ref{xq:builds},
Proposition~\ref{xq:rules}), and near spans are controlled by
Lemma~\ref{lem:latabshull}. These prices are used in
\S\S\ref{sec:latabsprice}--\ref{sec:latnet}.}

We write $\chi_N(x)=\ind{x_0=x_2\wedge x_1=x_3}$ for the
crossing tensor on $[N]^4$, as in \S\ref{b1:sec-crossing}, and for a finite
set $\cF\subset\Z^I$ and $\epsilon>0$
\[
 \cN_\epsilon(\cF)
  =\operatorname{span}_{\Q}\bigl\{Z\in\Z^I:\ \exists\,U\in\operatorname{span}_{\R}\cF,\
        \|Z-U\|_\infty\le\epsilon\bigr\},
\]
which is the near span of \S\ref{sec:latabsprice}.

\subsubsection{The rational crossing theorem}
\label{xq:hyp}

\begin{theorem}[\textup{(XQ)}]\label{xq:hypXQ}
There are $\delta>0$ and $\gamma>0$ such that for arbitrarily large
$k\in\N$ the following holds. For every finite set $\cF$ of functions
$[2^k]^4\to\Z$ with $|\cF|\le2^{\delta k}$, each $\delta$-thin at scale $k$
in the sense of Definition~\ref{b1:def-thin}, one has
\[
       \chi_{2^k}\notin\cN_{2^{-\gamma k}}(\cF).
\]
The parameter $\theta$ of Definition~\ref{b1:def-thin} may be chosen
independently for each member of $\cF$.
\end{theorem}

We apply \cite[Theorem~27.275]{LiuCover} in the following notation.
Here $X_{2^k}$ denotes the crossing array
(our $\chi_{2^k}$), $N_\Q(\varepsilon,\cF)$ the near span (our
$\cN_\varepsilon(\cF)$), and $\delta$-thin squares are as in the dictionary
below:
\begin{quote}
\emph{There are $\delta>0$ and $\gamma>0$ such that for arbitrarily large
integers $k$ the following holds. For every family $\mathcal F$ of at most
$2^{\delta k}$ many $\delta$-thin squares on $[2^k]^4$,
\[
                         X_{2^k}\notin N_\Q(2^{-\gamma k},\mathcal F).
\]
The parameter $\theta$ of the definition of thin squares may be chosen
independently for each square.}
\end{quote}

\begin{remark}[Notation dictionary]\label{xq:dict}
\begin{enumerate}[label=(\alph*)]
\item \emph{Crossing array.} $X_N$ there is $\chi_N$ here: the indicator of
$x_0=x_2\wedge x_1=x_3$ on $[N]^4$, $[N]=\{0,\dots,N-1\}$. The symbol $X$
stays free for the exchange matrix (Remark~\ref{b1:rem-hypX}(d)).
\item \emph{Squares.} A square there has dimensions
$(n_{01},n_{12},n_{23},n_{30},n_{02},n_{13})$ and is defined by Boolean
$A(x,l,i,p)$, $B(x,i,j,q)$, $C(x,j,k,p)$, $D(x,k,l,q)$ counted over
$(i,j,k,l,p,q)$. This is Definition~\ref{b1:def-square} under
$(n_{01},n_{12},n_{23},n_{30},n_{02},n_{13})=(ab,bc,cd,da,ac,bd)$ and
$(i,j,k,l,p,q)=(i,j,k,l,s,t)$; the two counting formulas agree term by term.
\item \emph{Thinness.} $\delta$-thin there, with $N=2^k$, means
$n_{01},n_{23}\le2^{(\theta+\delta)k}$, $n_{12},n_{30}\le2^{(1-\theta+\delta)k}$,
$n_{02},n_{13}\le2^{\delta k}$ for some $\theta\in[0,1]$; under (b) this is
Definition~\ref{b1:def-thin}.
\item \emph{Near span.} There $N_K(\varepsilon,\cF)\subset K^I$ is the
$K$-span of the integer arrays within sup-distance $\varepsilon$ of the real
span of $\cF$. For $K=\Q$, $I=[2^k]^4$ this is $\cN_\varepsilon(\cF)$.
\item \emph{Order of the constants.} $\delta$ and $\gamma$ first, then the infinite set
of $k$, then $\cF$. The conclusion is asserted for \emph{arbitrarily large}
$k$, not for all large $k$. It is used only through
Proposition~\ref{xq:not-affords}, whose proof produces families for
\emph{all} large $k$, and Corollary~\ref{cor:latabssquare}, which restates it.
\item \emph{Characteristic zero.} The source also shows that membership in a
near span is unchanged under extension of scalars in characteristic zero. We
use only the case $\Q$.
\end{enumerate}
\end{remark}

\subsubsection{Relations, bounded restrictions and spanning}
\label{xq:budget}

In place of the exact splittings of \S\ref{b1:sec-building} we use integer
arrays, an explicit bound on the restriction matrices, and the annihilator
form of a splitting.

Fix a finite nonempty $P$. A \emph{relation} on $P$ is $T=(L,r)$ with $L$ a
nonempty finite coordinate set and $\emptyset\ne r\subseteq L^P$; its \emph{array}
is $T^\flat(x)=\ind{x\in r}$. Write $T\le R$, for $R=(L',r')$, if there are
$m_p\subseteq L$ and $f_p\colon L\to L'$ ($p\in P$) with
\[
 x\in r\iff\bigl(\forall p,\ x_p\in m_p\bigr)\wedge\bigl(f_p(x_p)\bigr)_p\in r'
 \qquad(x\in L^P)
\]
(restriction to subsets and pull). This is a preorder; the quotient is again written $\cS(P)$.
It is a commutative partially ordered monoid under
$(L,r)\cdot(L',r')=(L\times L',r\times r')$, with unit the relation $\mathbf 1$ on a
one-point set, and $\mathbf 1\le t$ for all $t$. Links
$\ell_{ab}(X)=\cl{(X,\{x:x_a=x_b\})}$, wires $w_{ab}=\ell_{ab}(\{0,1\})$ and
stars $\st_a=\prod_pw_{ap}$ are defined as in Definition~\ref{b1:link}. For
$\pi\colon P\to Q$ the push-forward $\pi_*(L,r)=(L^P,\{y:(y_{\pi p}(p))_p\in r\})$
is a monotone monoid homomorphism $\cS(P)\to\cS(Q)$, as in
Lemma~\ref{b1:push}.

\begin{lemma}\label{xq:link-basic}
Lemma~\ref{b1:link-basic} holds in $\cS(P)$ for nonempty $X,Y$.
\end{lemma}

\begin{proof}
(a) is immediate. (b) An injection $X\to Y$ is a pull realising
$\ell_{ab}(X)\le\ell_{ab}(Y)$. (c) The product of the equality relations on
$X$ is the equality relation on $X^k$, up to the bijection of coordinate sets.
(d) follows from (b) and (c), since $w_{ab}^k=\ell_{ab}(\{0,1\}^k)$.
\end{proof}

The preorder is \emph{not} the restriction preorder of
Definition~\ref{b1:restriction}, and the two facts of \S\ref{b1:sec-wires}
that involve summation do not transfer: $w_{ac}\le w_{ab}w_{bc}$ fails (the
middle coordinate must be summed out), and so does $R\le\st_0^n$. They are
replaced by Lemmas~\ref{xq:triangle} and~\ref{xq:star} below.

\begin{definition}[Mass, bounded restriction]\label{xq:res}
For $\ell\colon I\to\Z$ put $\mass(\ell)=\sum_{i}|\ell_i|$. For $b\ge0$ and
integer arrays $f\colon L^P\to\Z$, $g\colon L'^P\to\Z$ write $f\preceq_bg$ if
there are $M_p\in\Mat_{L\times L'}(\Z)$ with $\mass(M_p(a,\cdot))\le b$ for all
$p,a$, and
\[
 f(x)=\sum_{y\in L'^P}\Bigl(\prod_{p}M_p(x_p,y_p)\Bigr)g(y).
\]
Then $f\preceq_bg\preceq_{b'}h$ implies $f\preceq_{bb'}h$ (products of
matrices; the maximum absolute row sum is submultiplicative), and $T\le R$ implies
$T^\flat\preceq_1R^\flat$ (take $M_p(a,c)=\ind{a\in m_p}\ind{f_p(a)=c}$).
If $f\preceq_bg$ via $(M_p)$, then $f^{\otimes k}\preceq_{b^k}g^{\otimes k}$
via $(M_p^{\otimes k})$, since the maximum absolute row sum is multiplicative under Kronecker
products, and $u\otimes f\preceq_b u\otimes g$ via $(1\otimes M_p)$ for every
integer array $u$.
\end{definition}

\begin{definition}[Spanning]\label{xq:spans}
Let $I$ be finite, $H,M\ge0$, and $\cE$ a property of integer arrays on $I$.
An array $T\colon I\to\Z$ is \emph{$(H,M)$-spanned by $\cE$} if there is a
family $\cG$ of at most $M$ arrays on $I$, each with $\cE$, such that every
$\ell\in\Z^I$ with $\mass(\ell)\le H$ and $\ell\cdot G=0$ for all $G\in\cG$
satisfies $\ell\cdot T=0$.
\end{definition}

The following closure properties are used throughout.
\begin{enumerate}[label=(S\arabic*)]
\item\label{xq:S-self} If $T$ has $\cE$ and $M\ge1$, then $T$ is
$(H,M)$-spanned by $\cE$.
\item\label{xq:S-trans} If $T$ is $(H,M)$-spanned by $\cE$ and every array
with $\cE$ is $(H,M')$-spanned by $\cE'$, then $T$ is $(H,MM')$-spanned by
$\cE'$. \emph{Proof:} take the union of the families; an admissible $\ell$
killing the union kills each member of the first family, hence $T$.
\item\label{xq:S-lin} Let $\Phi\colon\Z^I\to\Z^J$ be linear,
$(\Phi T)_j=\sum_i\phi_{ji}T_i$, with $\mass(\phi_{j\cdot})\le c$ for all $j$.
If $T$ is $(Hc,M)$-spanned by $\cE$, then $\Phi T$ is $(H,M)$-spanned by
$\{\Phi f:f\text{ has }\cE\}$. \emph{Proof:} $\ell\cdot\Phi f=(\Phi^{\mathsf T}\ell)\cdot f$
and $\mass(\Phi^{\mathsf T}\ell)\le\sum_j|\ell_j|\mass(\phi_{j\cdot})\le c\,\mass(\ell)$.
\item\label{xq:S-res} In particular, if $f\preceq_bg$ and $g$ is
$(Hb^{|P|},M)$-spanned by $\cE$, then $f$ is $(H,M)$-spanned by
$\{h:\ h\preceq_be\text{ for some }e\text{ with }\cE\}$: the linear map
$g\mapsto f$ has row $x$ equal to $\bigotimes_pM_p(x_p,\cdot)$, of mass at most
$b^{|P|}$.
\end{enumerate}

\begin{definition}[Quantitative building]\label{xq:builds}
For $\cR\subseteq\cS(P)$ and $b\ge0$ let $\cE_{b,\cR}(f)$ mean: $f\preceq_bR^\flat$
for some relation $R$ with $\cl R\in\cR$. Say $\Made(b,H,M,t,\cR)$ if for every
relation $T$ with $\cl T\le t$ the array $T^\flat$ is $(H,M)$-spanned by
$\cE_{b,\cR}$. Let $\Bldq(t,\cH)$ mean: there are a finite $\cF\subseteq\cH$
and $b\ge1$ such that for every $H\ge0$ and every $M>1$,
\[
 \Made\bigl(b^k,H^k,M^k,t^k,\{r^k:r\in\cF\}\bigr)\quad\text{for all large }k .
\]
\end{definition}

\begin{enumerate}[label=(S\arabic*),resume]
\item\label{xq:S-made} If $T^\flat$ is $(H,M)$-spanned by $\cE_{b,\cR}$ then
$\Made(b,H,M,\cl T,\cR)$. \emph{Proof:} if $S\le T$ then $S^\flat\preceq_1T^\flat$;
apply \ref{xq:S-lin} with $c=1$, and note $h\preceq_1f\preceq_bR^\flat$ gives
$h\preceq_bR^\flat$.
\item\label{xq:S-mono} If $\Made(b,H,M,t,\cR)$, $b\le b'$, $H'\le H$,
$M\le M'$, $s\le t$, and every $r\in\cR$ is $\le$ some $g\in\cG$, then
$\Made(b',H',M',s,\cG)$. (Use $R\le G\Rightarrow R^\flat\preceq_1G^\flat$.)
\end{enumerate}

\begin{proposition}\label{xq:rules}
$\Bldq$ obeys the rules of Definition~\ref{b1:rules} on $\cS(P)$, and
$s\le t$ implies $\Bldq(s,\{t\})$.
\end{proposition}

\begin{proof}
\proofstep{$s\le t$, \ref{b1:R-refl}, \ref{b1:R-one}} If $\cl T\le s^k\le t^k$, then
$T^\flat\preceq_1R^\flat$ for $R$ with $\cl R=t^k$, so $T^\flat$ has
$\cE_{1,\{t^k\}}$ and \ref{xq:S-self} applies ($M^k>1$); take $b=1$.
\ref{b1:R-refl} is the case $s=t\in\cH$ and \ref{b1:R-one} the case
$\mathbf1\le T$. \ref{b1:R-fin} is built into the definition.

\proofstep{\ref{b1:R-mul}} Let $(\cF,b)$ realize $\Bldq(t,\cH)$ as in Definition~\ref{xq:builds}, and let $U$, $T$
be relations with $\cl U=u^k$, $\cl T=t^k$. Then
$(U\cdot T)^\flat=U^\flat\otimes T^\flat$, and $g\mapsto U^\flat\otimes g$ is
linear with rows of mass $\le1$. By \ref{xq:S-lin}, $(U\cdot T)^\flat$ is
$(H^k,M^k)$-spanned by $\{U^\flat\otimes f: f\text{ has }\cE_{b^k,\{r^k\}}\}$,
and $f\preceq_{b^k}R^\flat$ gives
$U^\flat\otimes f\preceq_{b^k}U^\flat\otimes R^\flat=(U\cdot R)^\flat$, with
$\cl{U\cdot R}=(ur)^k$. By \ref{xq:S-made},
$\Made(b^k,H^k,M^k,(ut)^k,\{(ur)^k:r\in\cF\})$.

\proofstep{\ref{b1:R-pow}} Let $(\cF,b)$ realize $\Bldq(t,\cH)$; we show that
$(\{r^n:r\in\cF\},b^n)$ realizes $\Bldq(t^n,\cH^n)$. Let $H\ge0$ and $M>1$.
Put $H_1=H^{1/n}$, the nonnegative root, and $M_1=M^{1/n}>1$. By the choice of $(\cF,b)$
there is $k_0$ with
$\Made\bigl(b^{k'},H_1^{k'},M_1^{k'},t^{k'},\{r^{k'}:r\in\cF\}\bigr)$ for all
$k'\ge k_0$. For $k\ge k_0$ take $k'=nk\ge k_0$. Since $H_1^{nk}=H^k$,
$M_1^{nk}=M^k$, $b^{nk}=(b^n)^k$, $t^{nk}=(t^n)^k$ and $r^{nk}=(r^n)^k$, this
is $\Made\bigl((b^n)^k,H^k,M^k,(t^n)^k,\{(r^n)^k:r\in\cF\}\bigr)$, as required.
No negative $H$ occurs: in Definition~\ref{xq:builds}, and in
Lemma~\ref{xq:grid} below, $H$ ranges over $[0,\infty)$.

\proofstep{\ref{b1:R-cut}} Let $(\cF,b)$ realize $\Bldq(t,\cH)$ and, for $r\in\cF$,
$(\cF_r,b_r)$ realize $\Bldq(r,\cG)$. Put $\cF'=\bigcup_r\cF_r$ and
$b'=b\max(1,\max_rb_r)$. Given $H$ and $M>1$, apply Definition~\ref{xq:builds} to $(\cF,b)$ with
$(H,\sqrt M)$ and to each $(\cF_r,b_r)$ with $(Hb^{|P|},\sqrt M)$. For all large
$k$ all of these hold. Let $\cl T\le t^k$. Then $T^\flat$ is
$(H^k,\sqrt M^k)$-spanned by arrays $f\preceq_{b^k}R^\flat$ with
$\cl R=r^k$, $r\in\cF$; by the choice of $(\cF_r,b_r)$, $R^\flat$ is
$\bigl((Hb^{|P|})^k,\sqrt M^k\bigr)$-spanned by $\cE_{b_r^k,\{s^k:s\in\cF_r\}}$;
by \ref{xq:S-res} (with bound $b^k$, so factor $(b^k)^{|P|}$) each $f$ is
$(H^k,\sqrt M^k)$-spanned by $\cE_{(bb_r)^k,\{s^k\}}$; by \ref{xq:S-trans},
$T^\flat$ is $(H^k,M^k)$-spanned by $\cE_{b'^k,\{s^k:s\in\cF'\}}$.
\end{proof}

\begin{lemma}[Restriction gives building]\label{xq:W}
Let $S,T$ be relations on $P$ and $c\ge1$ with $S^\flat\preceq_cT^\flat$. Then
$\Bldq(\cl S,\{\cl T\})$.
\end{lemma}

\begin{proof}
$(S^k)^\flat=(S^\flat)^{\otimes k}\preceq_{c^k}(T^\flat)^{\otimes k}=(T^k)^\flat$
by Definition~\ref{xq:res}. So $(S^k)^\flat$ has $\cE_{c^k,\{\cl T^k\}}$, is
$(H^k,M^k)$-spanned by it by \ref{xq:S-self}, and \ref{xq:S-made} gives
$\Made(c^k,H^k,M^k,\cl S^k,\{\cl T^k\})$ for every $k$; take $b=c$.
\end{proof}

\begin{lemma}[Triangle]\label{xq:triangle}
For $a,b,c\in P$, $\Bldq(w_{ac},\{w_{ab}w_{bc}\})$. Consequently every price
$p$ for $\Bldq$ satisfies $p(w_{ac})\le p(w_{ab})+p(w_{bc})$.
\end{lemma}

\begin{proof}
If $a=c$ then $w_{ac}=\mathbf 1$; if $b\in\{a,c\}$ the claim is
$w_{ac}\le w_{ac}\cdot\mathbf1$. Otherwise let $S$ be the equality relation
$x_a=x_c$ on $\{0,1\}$ and $T$ the relation $z_a^{(1)}=z_b^{(1)}\wedge z_b^{(2)}=z_c^{(2)}$
on $\{0,1\}^2$, so $\cl T=w_{ab}w_{bc}$. Put
\begin{gather*}
 M_a(x,z)=\ind{z=(x,0)},\quad M_c(x,z)=\ind{z=(0,x)},\\
 M_b(x,z)=\ind{z^{(1)}=z^{(2)}},\quad M_q(x,z)=\ind{z=(0,0)}\ (q\ne a,b,c).
\end{gather*}
Row masses are $1,1,2,1$. In $\sum_z\prod_qM_q(x_q,z_q)T^\flat(z)$ only
$z_b=(\beta,\beta)$ contributes, giving
$\sum_\beta\ind{x_a=\beta}\ind{\beta=x_c}=S^\flat(x)$. So $S^\flat\preceq_2T^\flat$
and Lemma~\ref{xq:W} applies. The inequality is the building property
(Definition~\ref{b1:price}) with $x=p(w_{ab}w_{bc})$.
\end{proof}

\begin{lemma}[Star]\label{xq:star}
Let $T=(L,r)$ be a relation on $P$, $a\in P$, and $2^n\ge|L|$. Then
$\Bldq(\cl T,\{\st_a^n\})$.
\end{lemma}

\begin{proof}
Let $R=\prod_p\ell_{pa}(L)$, realised with coordinate set $L^P$ (one copy of $L$
per link), so $R^\flat(z)=\prod_p\ind{z_p(p)=z_a(p)}$. Fix $e\in L$ and put
$M_a(x,z)=\ind{z\in r}\ind{z(a)=x}$ (maximum absolute row sum $\le|r|$), and for $p\ne a$
$M_p(x,z)=\ind{z(p)=x\wedge z(q)=e\ (q\ne p)}$. Then
$\sum_z\prod_pM_p(x_p,z_p)R^\flat(z)=\#\{y\in r:y=x\}=T^\flat(x)$: the factor at $a$
runs over $y\in r$ and the factor at each $p$ imposes $y_p=x_p$ on its link. Hence
$T^\flat\preceq_{|r|}R^\flat$ and $\Bldq(\cl T,\{\cl R\})$ by Lemma~\ref{xq:W}.
Finally $\ell_{pa}(L)\le w_{pa}^n$ by Lemma~\ref{xq:link-basic}(d), so
$\cl R\le\st_a^n$; conclude by Proposition~\ref{xq:rules} and \ref{b1:R-cut}.
\end{proof}

\begin{lemma}\label{xq:link}
For a price $p$ for $\Bldq$ on $\cS(P)$, $a,b\in P$ and $X\ne\emptyset$ finite,
$p(\ell_{ab}(X))=\lgb|X|\cdot p(w_{ab})$; and $s\le t$ implies $p(s)\le p(t)$.
\end{lemma}

\begin{proof}
Monotonicity: $\Bldq(s,\{t\})$ and the building property. The identity is
the proof of Lemma~\ref{b1:tprice-link}, using Lemma~\ref{xq:link-basic}.
\end{proof}

Lemma~\ref{xq:link}, Proposition~\ref{xq:rules} and the fact that
Definitions~\ref{b1:good}--\ref{b1:affords}, Lemmas~\ref{b1:marg-basic}--\ref{b1:aff-eventually}
and Theorems~\ref{b1:zorn}, \ref{b1:exists-good}, \ref{b1:duality} concern an
arbitrary commutative monoid with a relation obeying the rules, are all that
is used below; those statements apply to $\Bldq$ without change of proof.
Lemmas~\ref{b1:splits}--\ref{b1:sum} and Theorem~\ref{b1:separate} are not
used.

\begin{proposition}[Push-forward]\label{xq:push}
Let $\iota\colon Q\to P$, $t\in\cS(Q)$, $\Bldq(\iota_*t,\cH)$,
$\sigma\colon Q\to R$, and $\cG\subseteq\cS(R)$. Suppose every $r\in\cH$ admits
$\pi_r\colon P\to R$ with $\pi_r\circ\iota=\sigma$ and $\pi_{r*}r\in\cG$. Then
$\Bldq(\sigma_*t,\cG)$. In particular, for $\pi\colon P\to R$ and a price $p$
for $\Bldq$ on $\cS(R)$, $t\mapsto p(\pi_*t)$ is a price for $\Bldq$ on
$\cS(P)$.
\end{proposition}
(The symbol $R$ denotes the target point set in this proposition and its
proof. Relations are written $T_0$, $R_0$.)

\begin{proof}
Let $(\cF,b)$ realize $\Bldq(\iota_*t,\cH)$; we show that $(\{\pi_{r*}r:r\in\cF\},b^{|P|})$
realizes $\Bldq(\sigma_*t,\cG)$. Fix $H$, $M>1$, $k$ large, and a relation
$T_0=(L_0,\tau_0)$ on $Q$ with $\cl{T_0}=t^k$, so that
$\cl{\sigma_*T_0}=(\sigma_*t)^k$. By \ref{xq:S-made} it suffices to show that
$(\sigma_*T_0)^\flat$ is $(H^k,M^k)$-spanned by
$\cE_{b^{k|P|},\{(\pi_{r*}r)^k\}}$. Fix $d\in L_0^Q$. For $x\in(L_0^Q)^R$ define $\tilde x\in(L_0^Q)^P$ by
$\tilde x_p(q)=x_{\sigma q}(q)$ if $\iota q=p$ and $d_q$ otherwise. Then
$(\sigma_*T_0)^\flat(x)=(\iota_*T_0)^\flat(\tilde x)$, and
$G\mapsto G(\tilde{\,\cdot\,})$ is a pull, of maximum absolute row sum $1$. By hypothesis and
\ref{xq:S-lin}, $(\sigma_*T_0)^\flat$ is $(H^k,M^k)$-spanned by arrays
$x\mapsto f(\tilde x)$ with $f\preceq_{b^k}R_0^\flat$, $\cl{R_0}=r^k$,
$r\in\cF$. For such $f$, via matrices $M_p$, write $\pi=\pi_r$ and put, for
$s\in R$,
\[
 N_s(x_s,Z_s)=\prod_{p:\ \pi p=s}M_p\bigl(\tilde x_p,Z_s(p)\bigr)
              \prod_{p:\ \pi p\ne s}\ind{Z_s(p)=e_p}
\]
with $e\in\Lambda^P$ a fixed tuple, where $\Lambda$ is the coordinate set of
$R_0=(\Lambda,r_0)$. Here $Z_s\in\Lambda^P$ is a coordinate of $\pi_*R_0$ at
$s\in R$, and $(\pi_*R_0)^\flat(Z)=\ind{(Z_{\pi p}(p))_{p\in P}\in r_0}$.

\proofstep{$N_s$ is a matrix at $s$} For $\pi p=s$ the tuple $\tilde x_p$ has
coordinates $x_{\sigma q}(q)$ for $\iota q=p$, and then
$\sigma q=\pi\iota q=\pi p=s$. Its other coordinates are the constants $d_q$.
So $\tilde x_p$, and hence $N_s(x_s,\cdot)$, depends on $x$ only through
$x_s$.

\proofstep{Row mass} For fixed $x_s$, $N_s(x_s,Z_s)$ is a product of factors
in the separate coordinates $Z_s(p)$, so, using $b\ge1$,
\[
 \sum_{Z_s}|N_s(x_s,Z_s)|=\prod_{\pi p=s}\mass\bigl(M_p(\tilde x_p,\cdot)\bigr)\le
 (b^k)^{|\pi^{-1}(s)|}\le(b^k)^{|P|}.
\]

\proofstep{The identity} A family $Z=(Z_s)_{s\in R}$ is the same as a family of
elements $Z_s(p)\in\Lambda$ indexed by $(s,p)\in R\times P$. The product
$\prod_sN_s(x_s,Z_s)$ is the product over all pairs $(s,p)$ of
\[
 \phi_{s,p}\bigl(Z_s(p)\bigr)=
 \begin{cases}M_p\bigl(\tilde x_p,Z_s(p)\bigr),&\pi p=s,\\
              \ind{Z_s(p)=e_p},&\pi p\ne s.\end{cases}
\]
The factor $(\pi_*R_0)^\flat(Z)$ depends only on the diagonal coordinates
$z_p:=Z_{\pi p}(p)$, one for each $p$. Each off-diagonal coordinate $Z_s(p)$,
$s\ne\pi p$, occurs only in the factor $\ind{Z_s(p)=e_p}$, so summing over it
gives $1$, and
\[
 \sum_{Z}\prod_sN_s(x_s,Z_s)\,(\pi_*R_0)^\flat(Z)
  =\sum_{z\in\Lambda^P}\prod_{p}M_p(\tilde x_p,z_p)\,\ind{z\in r_0}
  =\sum_{z}\prod_pM_p(\tilde x_p,z_p)\,R_0^\flat(z)=f(\tilde x).
\]
Hence $x\mapsto f(\tilde x)$ satisfies $f(\tilde{\,\cdot\,})\preceq_{b^{k|P|}}(\pi_*R_0)^\flat$
via $(N_s)_{s\in R}$. Since $\pi_*$ is a monoid homomorphism,
$\cl{\pi_*R_0}=\pi_*(r^k)=(\pi_*r)^k$. So each spanning array has
$\cE_{b^{k|P|},\{(\pi_{r*}r)^k\}}$, and \ref{xq:S-made} gives the claim.
For the last assertion take $Q=P$, $\iota=\mathrm{id}$, $\sigma=\pi_r=\pi$:
then $\Bldq(T,\cH)$ implies $\Bldq(\pi_*T,\pi_*\cH)$, which is the building
property of $p\circ\pi_*$; nonnegativity and additivity are clear.
\end{proof}

\subsubsection{The rational crossing defect}
\label{xq:defect}

Now $P=[4]$. Recall $\mathrm{cyc}(u,v)=(w_{03}w_{12})^u(w_{01}w_{32})^v$ and
$T_\times=w_{02}w_{13}$.

\begin{definition}\label{xq:tariff}
On $\cS([4])$ let $\Theta^{\mathrm q}(R,x)$ mean: there are $u,v\in\N$ with
$\Bldq(R,\{\mathrm{cyc}(u,v)\})$ and $u+v\le x$.
\end{definition}

\begin{lemma}\label{xq:tariff-ok}
$\Theta^{\mathrm q}$ is a tariff (Definition~\ref{b1:tariff}).
\end{lemma}

\begin{proof}
$\Theta^{\mathrm q}(\mathbf1,0)$ since $\mathrm{cyc}(0,0)=\mathbf1$. If
$\Bldq(R,\{\mathrm{cyc}(u,v)\})$ and $\Bldq(S,\{\mathrm{cyc}(u',v')\})$, then by
\ref{b1:R-mul} twice and \ref{b1:R-cut},
$\Bldq(RS,\{\mathrm{cyc}(u+u',v+v')\})$. Monotonicity in $x$ is clear.
Totality: by Lemma~\ref{xq:star}, $\Bldq(R,\{\st_0^n\})$ for some $n$. Now
$\st_0=w_{01}w_{02}w_{03}$ (as $w_{00}=\mathbf1$), and by
Lemma~\ref{xq:triangle}, \ref{b1:R-mul} and \ref{b1:R-cut},
$\Bldq(\st_0,\{w_{01}w_{03}^2w_{32}\})$; and
$w_{01}w_{03}^2w_{32}\le\mathrm{cyc}(2,1)$. With \ref{b1:R-pow} and \ref{b1:R-cut},
$\Bldq(R,\{\mathrm{cyc}(2n,n)\})$, so $\Theta^{\mathrm q}(R,3n)$.
\end{proof}

``Affordable'' refers to $\Bldq$ and $\Theta^{\mathrm q}$ (Definition~\ref{b1:affords}).

\begin{lemma}[Integer digits]\label{xq:digits}
For every $D\in\N$ there are $c_0,\dots,c_D\in\Z$ such that every $z\in\Z$
with $-2^D\le z<2^D$ is $\sum_{i=0}^Dc_i\beta_i$ with $\beta_i\in\{0,1\}$.
\end{lemma}

\begin{proof}
For $D=0$ take $c_0=-1$. If $c_0,\dots,c_D$ work for $D$, then
$(1,2c_0,\dots,2c_D)$ works for $D+1$: for $-2^{D+1}\le z<2^{D+1}$ write
$z=(z\bmod2)+2\lfloor z/2\rfloor$ with $-2^D\le\lfloor z/2\rfloor<2^D$.
\end{proof}

\begin{lemma}[Bounded cyclic nets]\label{xq:exists-net}
Let $f\colon L^4\to\Z$, $u,v\in\N$, $b\ge1$, and $f\preceq_bR^\flat$ for a
relation $R$ with $\cl R\le\mathrm{cyc}(u,v)$. Then
\[
 f(x)=\sum_{i,k\in V}\sum_{j,l\in U}m_0(x_0,l,i)\,m_1(x_1,j,i)\,m_2(x_2,j,k)\,m_3(x_3,l,k)
\]
with $U=[2^u]$, $V=[2^v]$ and $m_r(a,s,t)\in\Z$, $|m_r(a,s,t)|\le b$.
\end{lemma}

\begin{proof}
By Lemma~\ref{xq:link-basic}(d), $\mathrm{cyc}(u,v)\le\cl C$ for the cycle
relation $C$ with coordinate set $U\times V$, with array
$C^\flat(y)=\ind{y_0^U=y_3^U,\ y_1^U=y_2^U,\ y_0^V=y_1^V,\ y_3^V=y_2^V}$
for $y_r=(y_r^U,y_r^V)$. So
$R^\flat\preceq_1C^\flat$ and $f\preceq_bC^\flat$ via matrices $M_r$.
Contracting with $C^\flat$ gives the displayed form with
$m_r(a,s,t)=\sum_{c}M_r(a,c)$, the sum over the elements $c$ of the coordinate set at point $r$
whose two indices are $(s,t)$: a sum of entries of the row $M_r(a,\cdot)$,
hence of modulus at most $\mass(M_r(a,\cdot))\le b$.
\end{proof}

\begin{lemma}[Thin expansion with integer coefficients]\label{xq:cyc-squares}
Let $k\ge1$, $\delta\ge0$, $D\in\N$, and let $f\colon[2^k]^4\to\Z$ be as in
Lemma~\ref{xq:exists-net} with $b<2^D$ and $u+v\le(1+\delta)k$. With
$c_0,\dots,c_D$ from Lemma~\ref{xq:digits} there are functions $G_t$,
$t\in[D+1]^4$, each $\delta$-thin at scale $k$, with
$f=\sum_t\bigl(\prod_rc_{t_r}\bigr)G_t$.
\end{lemma}

\begin{proof}
For $|z|\le b$ fix $\beta(z)\in\{0,1\}^{D+1}$ with $z=\sum_ic_i\beta(z)_i$. Put
\[
 G_t(x)=\sum_{i,k'\in V}\sum_{j,l\in U}
   \beta(m_0(x_0,l,i))_{t_0}\,\beta(m_1(x_1,j,i))_{t_1}\,
   \beta(m_2(x_2,j,k'))_{t_2}\,\beta(m_3(x_3,l,k'))_{t_3}.
\]
This is a $(2^v,2^u,2^v,2^u,1,1)$-square (Definition~\ref{b1:def-square}), hence
$\delta$-thin at scale $k$ by Lemma~\ref{b1:isthin}. Expanding each
$m_r=\sum_{t_r}c_{t_r}\beta(m_r)_{t_r}$ and exchanging finite sums gives the
identity.
\end{proof}

\begin{proposition}[Rational analogue of Proposition~\ref{b1:not-affords}]
\label{xq:not-affords}
Apply Theorem~\textup{(XQ)} with constants $\delta,\gamma$. Then $T_\times$ is
not affordable at level $1+\gamma_X$, where $\gamma_X=\delta/2$.
\end{proposition}

\begin{proof}
Suppose $T_\times$ is affordable at level $1+\delta/2$. We show that for
\emph{all} sufficiently large $k$ there is a family $\cF$ of at most
$2^{\delta k}$ functions $[2^k]^4\to\Z$, each $\delta$-thin at scale $k$, with
$\chi_{2^k}\in\cN_{2^{-\gamma k}}(\cF)$, contradicting (XQ).

\proofstep{Step 1} There is $m\ge1$ with
$\Bldq(T_\times^m,\{R:\Theta^{\mathrm q}(R,m(1+\delta/2))\})$. Every such $R$
satisfies $\Bldq(R,\cG)$ for $\cG=\{\mathrm{cyc}(u,v):u+v\le m(1+\delta/2)\}$,
so \ref{b1:R-cut} gives $\Bldq(T_\times^m,\cG)$: there are a finite
$\cF_0\subseteq\cG$ and $b\ge1$ such that for all $H$, $M>1$ and all large $j$,
\begin{equation}\label{xq:eq-made}
 \Made\bigl(b^j,H^j,M^j,T_\times^{mj},\{r^j:r\in\cF_0\}\bigr).
\end{equation}
Fix $D\in\N$ with $b<2^D$.

\proofstep{Step 2} Put $E=\max(16,2^\gamma)$, and once and for all
\[
 H=\bigl(2^4\cdot3^7E^7\bigr)^m,\qquad M=2^{\delta/4}>1 .
\]
For $k\ge1$ let $j=\lfloor k/m\rfloor+1$; then
\begin{equation}\label{xq:eq-j}
 k\le mj\le k+m,\qquad j\le2k ,
\end{equation}
and $j\to\infty$ with $k$, so \eqref{xq:eq-made} holds for all large $k$. Take
$k$ so large also that
\begin{equation}\label{xq:eq-k}
 \tfrac\delta2k\ge m\bigl(1+\tfrac\delta2\bigr),\qquad
 2^{\delta k/2}\ge(2Dk+1)^4 .
\end{equation}

\proofstep{Step 3} Let $T$ be the relation with coordinate set $[2^k]$ given by
$x_0=x_2\wedge x_1=x_3$, so $T^\flat=\chi_{2^k}$ and
$\cl T\le\ell_{02}([2^k])\ell_{13}([2^k])\le T_\times^k\le T_\times^{mj}$
(Lemma~\ref{xq:link-basic}(d), $\mathbf1\le T_\times$). By \eqref{xq:eq-made},
$\chi_{2^k}$ is $(H^j,M^j)$-spanned by $\cE_{b^j,\{r^j:r\in\cF_0\}}$.

\proofstep{Step 4} Let $f\preceq_{b^j}R^\flat$ with
$\cl R=\mathrm{cyc}(u,v)^j=\mathrm{cyc}(uj,vj)$, $u+v\le m(1+\delta/2)$. By
Lemma~\ref{xq:exists-net}, $f$ is a cycle net with $U=[2^{uj}]$, $V=[2^{vj}]$
and entries of modulus $\le b^j<2^{Dj}$, and
\[
 uj+vj\le(k+m)\bigl(1+\tfrac\delta2\bigr)
   =k+\tfrac\delta2k+m\bigl(1+\tfrac\delta2\bigr)\le(1+\delta)k
\]
by \eqref{xq:eq-j}, \eqref{xq:eq-k}. Lemma~\ref{xq:cyc-squares} with $Dj$ in
place of $D$ gives $f=\sum_t\bigl(\prod_rc_{t_r}\bigr)G_t$ with integers
$c_{t_r}$ and $(Dj+1)^4$ functions $G_t$, $\delta$-thin at scale $k$. Hence,
for $\ell\in\Z^{[2^k]^4}$, $\ell\cdot G_t=0$ for all $t$ implies
$\ell\cdot f=\sum_t\bigl(\prod_rc_{t_r}\bigr)\,\ell\cdot G_t=0$. So $f$ is $(H^j,(Dj+1)^4)$-spanned by thinness.

\proofstep{Step 5} By \ref{xq:S-trans}, $\chi_{2^k}$ is
$(H^j,M^j(Dj+1)^4)$-spanned by thinness, via a family $\cF$ with
\[
 |\cF|\le M^j(Dj+1)^4\le2^{\delta j/4}(2Dk+1)^4\le2^{\delta k/2}2^{\delta k/2}=2^{\delta k}
\]
by \eqref{xq:eq-j} and \eqref{xq:eq-k}.

\proofstep{Step 6} Put $\mathcal D=2^{4k}$ (the number of coordinates),
$H'=3^7E^{7k}$, $h=\lfloor H'\rfloor$ and $\epsilon=\tfrac13E^{-k}$. Since
$mj\ge k$,
\[
 H^j\ge\bigl(2^4\cdot3^7E^7\bigr)^k\ \ge\ \mathcal D\cdot3^7E^{7k}=\mathcal DH' .
\]
An $\ell\in\Z^{[2^k]^4}$ with $\|\ell\|_\infty\le h$ has
$\mass(\ell)\le\mathcal DH'\le H^j$; so $\chi_{2^k}$ passes the tests
\eqref{eq:latabshull} of size $H'$ for $\cF$. Moreover
$\log(4h\epsilon^2)=5k\log E+O(1)$ while
$\log(\mathcal D\log(2h+1))=4k\log2+O(\log k)$, and $5\log E\ge20\log2$; so
$4h\epsilon^2>\mathcal D\log(2h+1)$ for large $k$. Lemma~\ref{lem:latabshull}
gives $\chi_{2^k}\in\cN_{3\epsilon}(\cF)=\cN_{E^{-k}}(\cF)\subseteq\cN_{2^{-\gamma k}}(\cF)$,
as $E\ge2^\gamma$.
\end{proof}

\begin{theorem}[Rational price with a crossing defect]\label{xq:square}
Apply Theorem~\textup{(XQ)}, and let $\gamma_X=\delta/2$. There is a price $d$
for $\Bldq$ on $\cS([4])$ with, writing $d_{rs}=d(w_{rs})$,
\[
 d_{03}+d_{12}\le1,\qquad d_{01}+d_{32}\le1,\qquad d_{02}+d_{13}\ge1+\gamma_X .
\]
It is nonnegative, additive, monotone, and $d_{ac}\le d_{ab}+d_{bc}$.
\end{theorem}

\begin{proof}
Otherwise every price $d$ dominated by $\Theta^{\mathrm q}$ has
$d(T_\times)<1+\gamma_X$: the first two inequalities hold for it by domination,
since $w_{03}w_{12}=\mathrm{cyc}(1,0)$ and $w_{01}w_{32}=\mathrm{cyc}(0,1)$.
Theorem~\ref{b1:duality} with $V=\mathbf1$, $c=0$ (using
Proposition~\ref{xq:rules} and Lemma~\ref{xq:tariff-ok}) makes $T_\times$
affordable at level $1+\gamma_X$, contradicting
Proposition~\ref{xq:not-affords}. Monotonicity and the triangle inequality are
Lemmas~\ref{xq:link} and~\ref{xq:triangle}.
\end{proof}

\subsubsection{Two chains of points}
\label{xq:rows}

\begin{theorem}[Two chains of points]\label{xq:exists-rows}
Apply Theorem~\textup{(XQ)}, and let $\gamma_X=\delta/2$. For every $n\ge1$,
on $P_n=\{0,1\}\times\{0,\dots,n\}$ there is a price $p$ for $\Bldq$ such that,
with $d(a,i;b,j)=p(w_{(a,i)(b,j)})$,
\begin{align}
 &d(0,0;1,n)+d(0,n;1,0)\ \ge\ 1+\gamma_X,\label{xq:eq-defect}\\
 &d(0,0;1,0)+d(0,n;1,n)\ \le\ 1,\label{xq:eq-sides}\\
 &d(0,0;0,i)+d(0,i;0,n)+d(1,0;1,j)+d(1,j;1,n)\ \le\ 1\qquad(0\le i,j\le n),\label{xq:eq-rows}\\
 &d(a,i;a,i+1)\ \le\ 1/n\qquad(a\in\{0,1\},\ 0\le i<n).\label{xq:eq-steps}
\end{align}
\end{theorem}

\begin{proof}
For $0\le c<n$ let $\kappa_c\colon P_n\to[4]$ send $(0,i)$ to $0$ if $i\le c$
and to $1$ if $i>c$, and $(1,i)$ to $3$ if $i\le c$ and to $2$ if $i>c$. Let
$\iota\colon[4]\to P_n$ be $0\mapsto(0,0)$, $1\mapsto(0,n)$, $2\mapsto(1,n)$,
$3\mapsto(1,0)$; then $\kappa_c\circ\iota=\mathrm{id}$ for every $c$. On
$\cS(P_n)$ let $\Psi(R,x)$ mean: there is $y\colon\{0,\dots,n-1\}\to\R$ with
$\Theta^{\mathrm q}(\kappa_{c*}R,y_c)$ for all $c$ and $\sum_cy_c\le nx$. By
Lemma~\ref{xq:tariff-ok} applied for each $c$, $\Psi$ is a tariff.

\proofstep{Existence of $p$} Suppose every price $p$ dominated by $\Psi$ has
$p(\iota_*T_\times)<1+\gamma_X$. Theorem~\ref{b1:duality} ($V=\mathbf1$, $c=0$)
gives $m\ge1$ with $\Bldq\bigl((\iota_*T_\times)^m,\{R:\Psi(R,m(1+\gamma_X))\}\bigr)$,
and $(\iota_*T_\times)^m=\iota_*(T_\times^m)$. For each such $R$, since
$\sum_cy_c\le nm(1+\gamma_X)$, some $c=c(R)$ has $y_c\le m(1+\gamma_X)$, hence
$\Theta^{\mathrm q}(\kappa_{c(R)*}R,m(1+\gamma_X))$. Proposition~\ref{xq:push}
with $Q=R=[4]$, $\sigma=\mathrm{id}$ and $\pi_R=\kappa_{c(R)}$ (each $R$ with its
own cut) gives $\Bldq(T_\times^m,\{S:\Theta^{\mathrm q}(S,m(1+\gamma_X))\})$: $T_\times$
is affordable at level $1+\gamma_X$, contradicting
Proposition~\ref{xq:not-affords}. So some $p$ dominated by $\Psi$ has
$p(\iota_*T_\times)\ge1+\gamma_X$; as $\iota_*T_\times=w_{(0,0)(1,n)}w_{(0,n)(1,0)}$,
this is \eqref{xq:eq-defect}.

\proofstep{The other inequalities} If $\Theta^{\mathrm q}(\kappa_{c*}R,1)$ for all
$c$, then $\Psi(R,1)$ (take $y\equiv1$), so $p(R)\le1$. For
$R=w_{(0,0)(1,0)}w_{(0,n)(1,n)}$, every cut gives $w_{03}w_{12}=\mathrm{cyc}(1,0)$;
this is \eqref{xq:eq-sides}. For
$R=w_{(0,0)(0,i)}w_{(0,i)(0,n)}w_{(1,0)(1,j)}w_{(1,j)(1,n)}$, every cut sends one
factor of each pair to $w_{00}$ or $w_{11}$, $w_{22}$, $w_{33}$ (that is,
$\mathbf1$) and the other to $w_{01}$, resp.\ $w_{32}$, so
$\kappa_{c*}R=w_{01}w_{32}=\mathrm{cyc}(0,1)$; this is \eqref{xq:eq-rows}. For
$R=w_{(a,i)(a,i+1)}$ take $y_c=\ind{c=i}$: for $c\ne i$ the cut identifies the
two points and $\kappa_{c*}R=\mathbf1$, for $c=i$ it is $w_{01}$ or $w_{32}$,
which is $\le\mathrm{cyc}(0,1)$; $\sum_cy_c=1=n\cdot\frac1n$, so $\Psi(R,1/n)$;
this is \eqref{xq:eq-steps}. Additivity of $p$ was used to split each $p(R)$
into wire values.
\end{proof}

\subsection{Lengths, quadrilaterals and strips}\label{b1:sec-strips}

\sectionopening{In this subsection, we define lengths, the pseudometrics
induced by prices (Definition~\ref{b1:length},
Lemmas~\ref{b1:length-of-price} and~\ref{b1:metric}), and the configurations
$\mathrm{Quad}$ and $\mathrm{Strip}$ (Definition~\ref{b1:quad-strip}). From
the price of Theorem~\ref{b1:square} we obtain quadrilaterals and then strips
at arbitrarily small scales (Propositions~\ref{b1:exists-quad}
and~\ref{b1:exists-strip}); strips give farness in
Subsection~\ref{b1:sec-far}.}

Fix a field $K$.

\begin{definition}[Lengths]\label{b1:length}
Let $X$ be a set. A function $d\colon X\times X\to\R$ is a \emph{length} if for every finite nonempty set $P$ and
every map $\pi\colon P\to X$ there is a price $\mu$ on $P$ with $\mu(w_{xy})=d(\pi x,\pi y)$ for all $x,y\in P$.
\end{definition}

\begin{lemma}\label{b1:length-of-price}
If $\mu$ is a price on a finite nonempty set $X$, then $d(x,y)=\mu(w_{xy})$ is a length.
\end{lemma}

\begin{proof}
Given $\pi\colon P\to X$, $t\mapsto\mu(\pi_*t)$ is a price on $P$ (Lemma~\ref{b1:tprice-basic}(c)) and
$\pi_*w_{xy}=w_{\pi x,\pi y}$ (Lemma~\ref{b1:push-link}).
\end{proof}

\begin{lemma}\label{b1:metric}
A length is a pseudometric: $d\ge0$, $d(a,a)=0$, $d(a,b)=d(b,a)$, $d(a,c)\le d(a,b)+d(b,c)$.
\end{lemma}

\begin{proof}
Use $P=[3]$, $\pi=(a,b,c)$ and the resulting price $\mu$: nonnegativity; $w_{00}=\mathbf 1$; $w_{01}=w_{10}$;
and $w_{02}\le w_{01}w_{12}$ (Lemma~\ref{b1:send-fork}(d)) with monotonicity and additivity.
\end{proof}

\begin{definition}[Quadrilaterals and strips]\label{b1:quad-strip}
Let $\rho,e\in\R$. $\mathrm{Quad}(\rho,e)$ means: there are a set $X$, a length $d$ on $X$ and
$a,b,a',b'\in X$ with
\[
d(a,a')=1,\quad d(a,b)\le\rho,\quad d(a',b')\le\rho,\quad e\le d(a,b')+d(b,a')-d(a,a')-d(b,b').
\]
$\mathrm{Strip}(\rho,e)$ means: there are $X$, a length $d$ and $a,b,a',b',c,c'\in X$ with
\begin{gather*}
d(a,a')=1,\quad d(a,c)=d(c,c')=d(a',c')=\tfrac13,\quad d(a,b)\le\rho,\quad d(a',b')\le\rho,\\
e\le d(a,b')+d(b,a')-d(a,a')-d(b,b'),\qquad d(b,c)+\tfrac13+d(b',c')\le d(b,b')+18e.
\end{gather*}
\end{definition}

\begin{lemma}[Rescaling]\label{b1:quad-scale}
If $d$ is a length on $X$ and $a,b,a',b'\in X$ satisfy $d(a,a')>0$, $d(a,b)\le\rho\,d(a,a')$,
$d(a',b')\le\rho\,d(a,a')$ and $e\,d(a,a')\le d(a,b')+d(b,a')-d(a,a')-d(b,b')$, then $\mathrm{Quad}(\rho,e)$.
\end{lemma}

\begin{proof}
$d/d(a,a')$ is a length by Lemma~\ref{b1:tprice-basic}(d); divide all inequalities by $d(a,a')$.
\end{proof}

\begin{lemma}[Two chains of points]\label{b1:rows}
Let $d$ be a length on $X$, $a,b,a',b'\in X$ and $n\ge1$. There are a set $Y$, a length $D$ on $Y$ and
sequences $(x_i)_{i\in\N}$, $(y_i)_{i\in\N}$ in $Y$ such that
\begin{enumerate}[label=(\alph*)]
\item $D(x_0,y_0)=d(a,b)$, $D(x_n,y_n)=d(a',b')$, $D(x_0,x_n)=d(a,a')$, $D(y_0,y_n)=d(b,b')$,
$D(x_0,y_n)=d(a,b')$, $D(y_0,x_n)=d(b,a')$;
\item $D(x_i,y_i)\le\max\{d(a,b),d(a',b')\}$ for all $i$;
\item for $i\le j$: $D(x_i,x_j)\le(j-i)\,d(a,a')/n$ and $D(y_i,y_j)\le(j-i)\,d(b,b')/n$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $P_0=\{0,1\}\times\{0,1\}$ and $\pi_0(0,0)=a$, $\pi_0(0,1)=a'$, $\pi_0(1,0)=b$, $\pi_0(1,1)=b'$ (first
coordinate: $0$ for $a,a'$ and $1$ for $b,b'$; second: unprimed or primed). Let $\mu$ be a price on $P_0$ with
$\mu(w_{uv})=d(\pi_0u,\pi_0v)$. Let $Q=\{0,1\}\times\{0,\dots,n\}$, $z(s,i)=(s,\min(i,n))$,
$\iota(s,0)=z(s,0)$, $\iota(s,1)=z(s,n)$, and for $c\in[n]$ let $\pi_c\colon Q\to P_0$,
$\pi_c(s,m)=(s,\ind{c<m})$. Then $\pi_c\circ\iota=\mathrm{id}$ and $\pi_c(z(s,i))=(s,\ind{c<i})$.
Apply Theorem~\ref{b1:extend} with $I=[n]$ and $H=\prod_{u,v\in P_0}w_{uv}$: there is a price $\mu'$ on $Q$ with
$\mu(H)\le\mu'(\iota_*H)$ and $\mu'(t)\le\E_c\mu(\pi_{c*}t)$.

For $u,v\in P_0$: $\mu'(w_{\iota u,\iota v})\le\E_c\mu(w_{\pi_c\iota u,\pi_c\iota v})=\mu(w_{uv})$. Over all
$(u,v)$ the left sides sum to $\mu'(\iota_*H)\ge\mu(H)$, the sum of the right sides; hence
$\mu'(w_{\iota u,\iota v})=d(\pi_0u,\pi_0v)$ for all $u,v$.

Put $D(y,y')=\mu'(w_{yy'})$ (a length by Lemma~\ref{b1:length-of-price}), $x_i=z(0,i)$, $y_i=z(1,i)$.
(a) is the previous equality, since $x_0=\iota(0,0)$, $x_n=\iota(0,1)$, $y_0=\iota(1,0)$, $y_n=\iota(1,1)$.
(b) $D(x_i,y_i)\le\E_c\mu(w_{(0,\ind{c<i}),(1,\ind{c<i})})$ and each term is $d(a,b)$ or $d(a',b')$.
(c) For $i\le j$ and $s\in\{0,1\}$, $D(z(s,i),z(s,j))\le\frac1n\sum_{c\in[n]}\mu(w_{(s,\ind{c<i}),(s,\ind{c<j})})$. The term
is $\mu(w_{(s,0),(s,1)})$ if $i\le c<j$ and $\mu(\mathbf 1)=0$ otherwise; there are at most $j-i$ such $c$. Finally
$\mu(w_{(0,0),(0,1)})=d(a,a')$ and $\mu(w_{(1,0),(1,1)})=d(b,b')$.
\end{proof}

\begin{lemma}\label{b1:quad-le}
$\mathrm{Quad}(\rho,e)$ implies $e\le2\rho$.
\end{lemma}

\begin{proof}
$d(a,b')\le d(a,b)+d(b,b')$ and $d(b,a')\le d(b,a)+d(a,a')$, so
$d(a,b')+d(b,a')-d(a,a')-d(b,b')\le2d(a,b)\le2\rho$.
\end{proof}

\begin{lemma}[One step of refinement]\label{b1:quad-step}
If $\mathrm{Quad}(\rho,e)$ and not $\mathrm{Quad}(3\rho,27e)$, then $\mathrm{Strip}(\rho,e)$.
\end{lemma}

\begin{proof}
Take the data of $\mathrm{Quad}(\rho,e)$ and apply Lemma~\ref{b1:rows} with $n=3$. Then
$D(x_i,y_i)\le\rho$, $D(x_i,x_{i+1})\le\frac13$ and $D(y_i,y_{i+1})\le\frac13D(y_0,y_3)$. Since
$1=D(x_0,x_3)\le D(x_0,x_1)+D(x_1,x_2)+D(x_2,x_3)$, all three equal $\frac13$.

\emph{Claim.} If $D(x_i,x_j)=\frac13$ then $D(x_i,y_j)+D(y_i,x_j)-D(y_i,y_j)<\frac13+9e$. Otherwise
Lemma~\ref{b1:quad-scale} applied to $(x_i,y_i,x_j,y_j)$ gives $\mathrm{Quad}(3\rho,27e)$: indeed
$D(x_i,y_i)\le\rho=3\rho\cdot\frac13$, $D(x_j,y_j)\le3\rho\cdot\frac13$, and
$27e\cdot\frac13=9e\le D(x_i,y_j)+D(y_i,x_j)-\frac13-D(y_i,y_j)$.

Take $a\mapsto x_0$, $b\mapsto y_0$, $a'\mapsto x_3$, $b'\mapsto y_3$, $c\mapsto x_1$, $c'\mapsto x_2$. Then
$D(x_0,x_3)=1$, $D(x_0,x_1)=D(x_1,x_2)=D(x_3,x_2)=\frac13$, $D(x_0,y_0),D(x_3,y_3)\le\rho$, and the
mixed difference is the original one, which is $\ge e$, by Lemma~\ref{b1:rows}(a). For the last inequality,
the Claim at $(0,1)$ and $(2,3)$ gives
\[
D(y_0,x_1)+D(x_2,y_3)<\tfrac23+18e+D(y_0,y_1)+D(y_2,y_3)-D(x_0,y_1)-D(y_2,x_3),
\]
and $1=D(x_0,x_3)\le D(x_0,y_1)+D(y_1,y_2)+D(y_2,x_3)$. Hence
$D(y_0,x_1)+D(x_2,y_3)<-\frac13+18e+\sum_{i<3}D(y_i,y_{i+1})\le-\frac13+18e+D(y_0,y_3)$ (by Lemma~\ref{b1:rows}(c), $D(y_i,y_{i+1})\le\frac13D(y_0,y_3)$), i.e.
$D(y_0,x_1)+\frac13+D(y_3,x_2)\le D(y_0,y_3)+18e$.
\end{proof}

\begin{proposition}[Quadrilaterals]\label{b1:exists-quad}
Apply Theorem~\textup{(X)} at $p$ and let $K$ be algebraic over $\F_p$. Let $\gamma=d_{02}+d_{13}-1>0$ for the price $d$ of
Theorem~\ref{b1:square}, and $c_0=\gamma^3/8$. For every $\rho_0>0$ there is $\rho\in(0,\rho_0)$ with
$\mathrm{Quad}(\rho,c_0\rho^2)$.
\end{proposition}

\begin{proof}
Let $L(r,s)=d(w_{rs})$, a length on $[4]$ (Lemma~\ref{b1:length-of-price}). Choose $n\ge1$ with
$\frac{2}{\gamma n}<\rho_0$, and apply Lemma~\ref{b1:rows} with $(a,b,a',b')=(0,3,1,2)$: we get $D$, $x_i$,
$y_i$ with $D(x_0,y_0)=L_{03}$, $D(x_n,y_n)=L_{12}$, $D(x_0,y_n)=L_{02}$, $D(y_0,x_n)=L_{31}$,
$D(x_i,x_j)\le(j-i)L_{01}/n$, $D(y_i,y_j)\le(j-i)L_{32}/n$ for $i\le j$.

For $i,j<n$ let
$\Delta(i,j)=\bigl[D(x_i,y_{j+1})-D(x_i,y_j)\bigr]-\bigl[D(x_{i+1},y_{j+1})-D(x_{i+1},y_j)\bigr]$. Telescoping in
$j$ and then $i$,
\[
\sum_{i,j<n}\Delta(i,j)=D(x_0,y_n)-D(x_0,y_0)-D(x_n,y_n)+D(x_n,y_0)=L_{02}+L_{13}-L_{03}-L_{12}\ge1+\gamma-1=\gamma.
\]
So some $(i,j)$ has $\Delta(i,j)\ge\gamma/n^2$. Next,
\begin{equation}\label{b1:eq-h4}
D(x_0,x_i)+D(x_i,x_n)+D(y_0,y_j)+D(y_j,y_n)\le L_{01}+L_{32}\le1.
\end{equation}
By the triangle inequality, $L_{02}=D(x_0,y_n)\le D(x_0,x_i)+D(x_i,y_j)+D(y_j,y_n)$ and
$L_{13}=D(y_0,x_n)\le D(y_0,y_j)+D(y_j,x_i)+D(x_i,x_n)$; adding and using \eqref{b1:eq-h4},
$1+\gamma\le1+2D(x_i,y_j)$, so $\delta_0:=D(x_i,y_j)\ge\gamma/2>0$. Put $\rho=\frac2{\gamma n}\in(0,\rho_0)$; then
$\frac1n\le\rho\delta_0$. Apply Lemma~\ref{b1:quad-scale} to $(x_i,x_{i+1},y_j,y_{j+1})$:
\begin{itemize}
\item $D(x_i,x_{i+1})\le L_{01}/n\le1/n\le\rho\delta_0$ (as $L_{01}\le1-L_{32}\le1$);
\item $D(y_j,y_{j+1})\le L_{32}/n\le1/n\le\rho\delta_0$;
\item $\delta_0\le D(x_i,x_0)+D(x_0,y_0)+D(y_0,y_j)\le1+L_{03}\le2$ by \eqref{b1:eq-h4} and $L_{03}\le1$, so
$c_0\rho^2\delta_0\le\frac{\gamma^3}8\cdot\frac{4}{\gamma^2n^2}\cdot2=\frac{\gamma}{n^2}\le\Delta(i,j)$, and
$\Delta(i,j)=D(x_i,y_{j+1})+D(x_{i+1},y_j)-D(x_i,y_j)-D(x_{i+1},y_{j+1})$ is the required mixed difference.
\end{itemize}
Hence $\mathrm{Quad}(\rho,c_0\rho^2)$.
\end{proof}

\begin{proposition}[Strips]\label{b1:exists-strip}
In the situation of Proposition~\ref{b1:exists-quad}, for every $\rho_0>0$ there are $\rho,e$ with
$0<\rho<\rho_0$, $c_0\rho^2\le e\le2\rho$ and $\mathrm{Strip}(\rho,e)$.
\end{proposition}

\begin{proof}
Choose $\rho\in(0,c_0\rho_0^2/2)$ with $\mathrm{Quad}(\rho,c_0\rho^2)$. \emph{Observation:} if $t>0$ and
$\mathrm{Quad}(t\rho,t\,c_0(t\rho)^2)$, then $tc_0(t\rho)^2\le2t\rho$ by Lemma~\ref{b1:quad-le}, so
$c_0(t\rho)^2\le2\rho<c_0\rho_0^2$ and $t\rho<\rho_0$.

Suppose the conclusion fails. We show by induction that $\mathrm{Quad}(3^j\rho,E_j)$ with
$E_j=3^jc_0(3^j\rho)^2$ for all $j$. For $j=0$ this is the choice of $\rho$. If it holds for $j$ but not for $j+1$,
note $3^{j+1}\rho=3\cdot3^j\rho$ and $E_{j+1}=27E_j$, so Lemma~\ref{b1:quad-step} gives
$\mathrm{Strip}(3^j\rho,E_j)$; but $\rho'=3^j\rho$ satisfies $0<\rho'<\rho_0$ (Observation),
$c_0\rho'^2\le E_j$ (as $3^j\ge1$) and $E_j\le2\rho'$ (Lemma~\ref{b1:quad-le}), contradicting the
assumption. Hence $3^j\rho<\rho_0$ for all $j$ by the Observation, which is absurd.
\end{proof}

\subsection{Corners and farness}\label{b1:sec-far}

\sectionopening{In this subsection, we define the corner tensor of a matrix
(Definition~\ref{b1:corners}), bound its class for the exchange matrix, for
sums of Kronecker products and for matrices of bounded rank
(Lemmas~\ref{b1:corners-exchange}--\ref{b1:corners-rank}), and deduce
farness from a strip (Theorem~\ref{b1:strip-far}) by the separation of
Theorem~\ref{b1:separate}.}

\begin{definition}[Corner tensor of a matrix]\label{b1:corners}
Let $P$ be finite nonempty, $a,b,a',b'\in P$, $A,B$ finite and $M\in\Mat_{B\times A}(K)$ (rows and columns
indexed by $B\times A$). On the coordinate set $(B\times A)\times(B\times A)$ write the coordinate at $p$ as
$((\beta_p,\alpha_p),(\beta'_p,\alpha'_p))$ and put
\[
\kappa_M(x)=M\bigl((\beta_{b'},\alpha_{a'}),(\beta'_b,\alpha'_a)\bigr),\qquad \mathrm{cor}(M)=\cl{\kappa_M}.
\]
Note $\kappa_{M+M'}=\kappa_M+\kappa_{M'}$.
\end{definition}

\begin{lemma}\label{b1:corners-exchange}
Let $\iota,Z$ be finite nonempty and take $B=\iota$, $A=\iota\times Z$, so that the exchange matrix
$X_Z$ of Definition~\ref{b1:def-exchange} lies in $\Mat_{B\times A}(K)$. Then
\[
\ell_{ab'}(\iota)\,\ell_{ba'}(\iota)\,\ell_{aa'}(Z)\le\mathrm{cor}(X_Z).
\]
\end{lemma}

\begin{proof}
The left side is the class of $h(z)=\ind{z^1_a=z^1_{b'}}\ind{z^2_b=z^2_{a'}}\ind{z^3_a=z^3_{a'}}$ with coordinate set
$\iota\times\iota\times Z$, $z_p=(z^1_p,z^2_p,z^3_p)$ (the three links are nonzero, so the class of the product
tensor is the product of classes). Pull $\kappa_{X_Z}$ along
$u(z^1,z^2,z^3)=\bigl((z^1,(z^2,z^3)),(z^2,(z^1,z^3))\bigr)$: the row index becomes
$(z^1_{b'},(z^2_{a'},z^3_{a'}))$ and the column index $(z^2_b,(z^1_a,z^3_a))$, and $X_Z$ of these is
$\ind{z^1_{b'}=z^1_a,\ z^2_{a'}=z^2_b,\ z^3_{a'}=z^3_a}=h(z)$. Hence $\cl h\le\mathrm{cor}(X_Z)$ by
Lemma~\ref{b1:st-basic}(d).
\end{proof}

\begin{lemma}\label{b1:corners-words}
Let $\cL$ be a finite set, $W\colon\cL\to\Mat_B(K)$, $\alpha^\sharp\colon\cL\to\Mat_A(K)$. Then
\[
\mathrm{cor}\Bigl(\sum_{w\in\cL}W(w)\otimes\alpha^\sharp(w)\Bigr)\le\ell_{ab}(\cL)\,\ell_{bb'}(B)\,\ell_{aa'}(A).
\]
\end{lemma}

\begin{proof}
\[
 \kappa(x)=\sum_{w}W(w)(\beta_{b'},\beta'_b)\,\alpha^\sharp(w)(\alpha_{a'},\alpha'_a)=\sum_wG(x,w,w)
\]
with $G(x,y,z)=W(z)(\beta_{b'},\beta'_b)\,\alpha^\sharp(y)(\alpha_{a'},\alpha'_a)$. By Lemma~\ref{b1:join} at $(a,b)$ with $Y=\cL$ it
suffices to bound the class of
\[
 x\mapsto W(x_b^{(2)})(\beta_{b'},\beta'_b)\cdot\alpha^\sharp(x_a^{(2)})(\alpha_{a'},\alpha'_a)
\]
with the extended coordinate set.
The first factor is of the form $\varphi(u(x_{b'}),x_b)$, so its class is $\le\ell_{b'b}(B)$ by
Lemma~\ref{b1:send-fork}(c); likewise the second is $\le\ell_{a'a}(A)$. Lemma~\ref{b1:st-basic}(f) and
symmetry of links conclude.
\end{proof}

\begin{lemma}\label{b1:corners-rank}
For $c,c'\in P$ and $E\in\Mat_{B\times A}(K)$ of rank $r$,
\[
\mathrm{cor}(E)\le\ell_{cc'}([r])\cdot\ell_{bc}(B)\,\ell_{ac}(A)\cdot\ell_{b'c'}(B)\,\ell_{a'c'}(A).
\]
\end{lemma}

\begin{proof}
Choose vectors $U_0,\dots,U_{r-1}\in K^{B\times A}$ spanning the column space of $E$ and coefficients with
$E(\mathrm{row},\mathrm{col})=\sum_{z\in[r]}V(\mathrm{col},z)U_z(\mathrm{row})$. Then
$\kappa_E(x)=\sum_zV((\beta'_b,\alpha'_a),z)\,U_z((\beta_{b'},\alpha_{a'}))$. Lemma~\ref{b1:join} at $(c,c')$
with $Y=[r]$ reduces to bounding
$x\mapsto V((\beta'_b,\alpha'_a),x^{(2)}_c)\cdot U_{x^{(2)}_{c'}}((\beta_{b'},\alpha_{a'}))$; the first factor has class
$\le\ell_{bc}(B)\ell_{ac}(A)$ and the second $\le\ell_{b'c'}(B)\ell_{a'c'}(A)$ by Lemma~\ref{b1:send-fork}(b).
\end{proof}

\begin{theorem}[Strips give farness]\label{b1:strip-far}
Let $K$ be any field and suppose $\mathrm{Strip}(\rho,e)$ with $\rho\le1$. Let $\iota$ be finite with $|\iota|=2^q$,
$7\le qe\le16$, and $\cL\subseteq\Mat_\iota(\Z)$ finite with $\rho\lgb|\cL|\le1$. Then $\cL$ is $\varepsilon$-far for
every $\varepsilon\le2^{-864}$.
\end{theorem}

\begin{proof}
Let $Z$ be finite nonempty; $\iota\ne\emptyset$. Take the strip data $d$, $a,b,a',b',c,c'$, and apply the length
property to $P=[6]$ with $\pi=(a,b,a',b',c,c')$: a price $\mu$ on $[6]$ with $\mu(w_{rs})=d_{rs}$, where we write
$d_{rs}=d(\pi r,\pi s)$. Thus
\[
d_{02}=1,\ d_{04}=d_{45}=d_{25}=\tfrac13,\ d_{01}\le\rho,\ d_{23}\le\rho,\ 
e\le d_{03}+d_{12}-d_{02}-d_{13},\ d_{14}+\tfrac13+d_{35}\le d_{13}+18e.
\]
By Lemma~\ref{b1:tprice-link}, $\mu(\ell_{rs}(Y))=\lgb|Y|\,d_{rs}$; here $\lgb|\iota|=q$ and
$\lgb|\iota\times Z|=q+\lgb|Z|$. Use corners with $(a,b,a',b')=(0,1,2,3)$, $B=\iota$, $A=\iota\times Z$, and set
\[
x:=q\,d_{13}+q+\lgb|Z|+1\ \ge0.
\]

\proofstep{Step 1: the price of the exchange matrix} By Lemma~\ref{b1:corners-exchange} and monotonicity,
\[
\mu(\mathrm{cor}(X_Z))\ge q\,d_{03}+q\,d_{12}+\lgb|Z|\,d_{02}\ge q(e+d_{02}+d_{13})+\lgb|Z|\ge7+q+q\,d_{13}+\lgb|Z|=x+6>x+5.
\]

\proofstep{Step 2: separation} Let $I=(\iota\times\iota\times Z)^2$ (matrix positions) and $T\colon L^{[6]}\to I$ the map
reading off $\bigl((\beta_3,\alpha_2),(\beta'_1,\alpha'_0)\bigr)$, so that $s\circ T=\kappa_s$ for every matrix $s\colon I\to K$.
By Theorem~\ref{b1:separate} (threshold $x+5\ge0$) there is a polynomial $F$ in the matrix entries with
$F(X_Z)\ne0$ and $F(s)=0$ whenever $\mu(\mathrm{cor}(s))\le x+5$. It remains to show
$\mu(\mathrm{cor}(\Sigma+E))\le x+5$ for $\Sigma=\sum_{w\in\cL}w\otimes\alpha(w)$, any $\alpha$, and any $E$ with
$\rk E\le\varepsilon|\iota|^2|Z|$.

\proofstep{Step 3: the price of short words} By Lemma~\ref{b1:corners-words} (with $W(w)=w$ cast to $K$),
\[
\mu(\mathrm{cor}(\Sigma))\le\lgb|\cL|\,d_{01}+q\,d_{13}+(q+\lgb|Z|)\,d_{02}\le\rho\lgb|\cL|+q\,d_{13}+q+\lgb|Z|\le x,
\]
using $\lgb|\cL|\ge0$, $d_{01}\le\rho$ and $\rho\lgb|\cL|\le1$.

\proofstep{Step 4: the price of matrices of low rank} If $r=\rk E=0$ then $E=0$, $\kappa_E=0$ and $\mu(\mathrm{cor}(E))=0\le x$.
Otherwise $r\le2^{-864}|\iota|^2|Z|$, so $\lgb r\le2q+\lgb|Z|-864$. Lemma~\ref{b1:corners-rank} with $(c,c')=(4,5)$ gives
\begin{align*}
\mu(\mathrm{cor}(E))&\le\lgb r\,d_{45}+q\,d_{14}+(q+\lgb|Z|)d_{04}+q\,d_{35}+(q+\lgb|Z|)d_{25}\\
&\le\tfrac13(2q+\lgb|Z|-864)+\tfrac23(q+\lgb|Z|)+q(d_{14}+d_{35})\\
&\le\tfrac43q+\lgb|Z|-288+q\bigl(d_{13}+18e-\tfrac13\bigr)=q+\lgb|Z|+q\,d_{13}+18qe-288\le x-1,
\end{align*}
since $18qe\le18\cdot16=288$.

\proofstep{Step 5: adding} By Lemma~\ref{b1:add} at the point $0$,
$\mu(\mathrm{cor}(\Sigma+E))\le x+\mu(\st_0)=x+\sum_{s\in[6]}d_{0s}$. Here $d_{00}=0$, $d_{01}\le\rho\le1$, $d_{02}=1$,
$d_{03}\le d_{02}+d_{23}\le2$, $d_{04}=\frac13$, $d_{05}\le d_{04}+d_{45}=\frac23$; the sum is $\le5$.
Hence $F(\Sigma+E)=0$, while $F(X_Z)\ne0$.
\end{proof}

\subsection{Proof of the main theorem}\label{b1:sec-main}

\sectionopening{In this subsection, we choose the constants and prove
Theorem~\ref{b1:main} from Proposition~\ref{b1:exists-strip} and
Theorem~\ref{b1:strip-far}.}

\begin{proof}[Proof of Theorem~\ref{b1:main}]
Let $K$ be algebraic over $\F_p$ (e.g.\ $K=\overline{\F}_p$) and $c_0=\gamma^3/8$ as in
Proposition~\ref{b1:exists-quad}. Put $\varepsilon=\min\{\sqrt{c_0/8},2^{-864}\}>0$. We show that for every
$N_0\in\N$ there is $n\ge N_0$ such that every $\iota,q,\cL$ with $|\iota|=2^q$, $n\le q\le2n$ and
$|\cL|\le2^{\varepsilon\sqrt n}$ give an $\varepsilon$-far $\cL$; this is $\mathrm{ShortWords}(K)$ with $c=\varepsilon$.

Apply Proposition~\ref{b1:exists-strip} with $\rho_0=1/(N_0+2)$: we get $\rho,e$ with $0<\rho<1/(N_0+2)$,
$c_0\rho^2\le e\le2\rho$ and $\mathrm{Strip}(\rho,e)$; so $e>0$ and $\rho(N_0+2)<1$. Let $n=\lceil7/e\rceil$. Then
$ne\ge7$ and $ne<7+e\le7+2\rho\le8$. Moreover $N_0e\le2N_0\rho<2-4\rho<7\le ne$, so $n\ge N_0$.

Let $|\iota|=2^q$ with $n\le q\le2n$ and $|\cL|\le2^{\varepsilon\sqrt n}$. Then $qe\ge ne\ge7$, $qe\le2ne\le16$,
$\rho\le1$ and $\varepsilon\le2^{-864}$. If $\cL=\emptyset$ then $\rho\lgb|\cL|=0\le1$. Otherwise
$\lgb|\cL|\le\varepsilon\sqrt n\le\sqrt{c_0n/8}$, and $(\rho\sqrt{c_0n/8})^2=c_0\rho^2n/8\le en/8\le1$, so
$\rho\lgb|\cL|\le1$. Theorem~\ref{b1:strip-far} shows that $\cL$ is $\varepsilon$-far.
\end{proof}

\begin{remark}[Where each ingredient enters]
Theorem~\textup{(X)} enters only through Proposition~\ref{b1:not-affords}. That $K$ is algebraic over $\F_p$ is used only in Lemma~\ref{b1:one-size} (finiteness of the coefficient set $F$); Proposition~\ref{b1:not-affords} uses only $\operatorname{char}K=p$ (for $\varphi$). Theorem~\ref{b1:strip-far} holds over every field. The constant $2^{-864}$ comes
from $864=3\cdot288$ and $288=18\cdot16$ in Step~4.
\end{remark}

\section{Many copies of a flag}\label{sec:manyflags}

\sectionopening{In this section, we define a distance between finite flags
and prove its triangle and quadrilateral inequalities
(Lemma~\ref{lem:flagmetric}, Subsection~\ref{c05:distance}), construct flags
on many blocks of coordinates that are moved far by the full exchange and
little by each prescribed matrix on one block (Theorem~\ref{thm:register},
Subsection~\ref{c05:operators}), and project flags to flags repeated at one
block (Proposition~\ref{prop:projection},
Subsection~\ref{sec:cutprojections}). We then select blocks
(Lemma~\ref{lem:selection}, Subsection~\ref{c05:selection}), center on
successive quotients (Proposition~\ref{prop:grading},
Subsection~\ref{sec:centering}), and construct an exchangeable family with
independent dimensions (Theorems~\ref{thm:exchangeable}
and~\ref{thm:conditioning}, Subsections~\ref{sec:independentsites}
and~\ref{sec:conditioning}). These results are used in
Section~\ref{sec:scales}.}

\emph{Dependence.} Theorem~\ref{thm:register} applies
Theorem~\ref{thm:subspace}, and so depends on Theorem~\textup{(X)} of Section~\ref{sec:shortwords} (at the characteristic $p$ of $k$). Every result in this section and in
Sections~\ref{sec:scales}--\ref{sec:linked} that uses
Theorem~\ref{thm:register}, directly or through later results,
uses the same crossing bound. This applies in particular
to Lemma~\ref{lem:selection} and Theorems~\ref{thm:separating}
and~\ref{thm:hardflag}. The metric inequalities themselves
apply in any family with the stated properties. 

\emph{Purpose.} This section and Section~\ref{sec:scales} are abstract
statements about dimension functions on subspace lattices over the countable
field $k=\overline{\mathbf F}_p$. They yield
Theorem~\ref{thm:separating}, used in Section~\ref{sec:width}
to prove \eqref{eq:hardflag}. The application in
Corollary~\ref{cor:latabsolute} uses these flags through
the comparison of diagrams. It suffices there to control
the coherent tests of Section~\ref{sec:latcoherent}.

\subsection{Distance and interpolation}\label{c05:distance}

\sectionopening{In this subsection, we attach to two finite flags the joint
law \eqref{eq:flaglaw} of their jump points, define the distance, the pairing
and the norm, and prove the triangle and quadrilateral inequalities by
interpolation (Lemma~\ref{lem:flagmetric}) and the bound \eqref{eq:involutions}
for commuting involutions (Corollary~\ref{c05:cor-involutions}). These are
used throughout Subsections~\ref{c05:operators}--\ref{sec:conditioning}.}

Use families of subspaces and a dimension $\delta$ as in
Theorem~\ref{thm:subspace}. Write $V=H^I$ for $I$ finite
nonempty and use only subspaces in the family. Exactness
gives
\[
 \delta(U+W)+\delta(U\cap W)=\delta(U)+\delta(W),
 \qquad \delta(V)=|I|.
\]
Indeed the kernel of addition on $U\times W$ is the signed
diagonal of the intersection. A finite flag $F$ is a map $t\mapsto F(t)$ from $\R$ to
subspaces of $V$ with finitely many jumps such that
\[
 F(s)\supseteq F(t)\ (s\le t),\qquad F(t)=\bigcap_{s<t}F(s),\qquad
 F(t)=V\ (t\ll0),\qquad F(t)=0\ (t\gg0).
\] Its jump points are included in
the cut before the jump. The constant flag with jump point zero
is denoted by $0$.

For two flags $F,G$ use random variables $u,v$ on the product
of the two sets of jump points with upper quadrant probabilities
\begin{equation}\label{eq:flaglaw}
   \Pr(u\ge a,v\ge b)
            =\frac{\delta(F(a)\cap G(b))}{|I|}.
\end{equation}
Indeed for a pair $(a,b)$ of jump points the mass times $|I|$ is
\[
 \delta(F(a)\cap G(b))-
 \delta\big((F(a+)\cap G(b))+(F(a)\cap G(b+))\big),
\]
where $a+,b+$ mean the cuts just above the jump points. These
numbers are nonnegative and telescope by the dimension
identity. Define
\[
   d(F,G)^2=\mathbb E(u-v)^2,\qquad
   \langle F,G\rangle=\mathbb E(uv),\qquad
   \|F\|^2=d(F,0)^2.
\]
For an invertible scalar matrix $g$ the pair $(gF,gG)$ has the
law of $(F,G)$; repeating each flag independently in several
coordinate blocks also preserves the law. If
$fF(t)\subseteq G(t-b)$ for every $t$, we say that $f$ lowers
the jump points by at most $b$. For $f=\mathrm{id}$ this gives
$u\le v+b$ almost surely, by the quadrant formula at each
jump point $u$. Hence, for $b\ge0$,
\[
 F(t)\subseteq G(t-b)\ \text{and}\ G(t)\subseteq F(t-b)\ \ (t\in\R)
 \ \Longrightarrow\ d(F,G)\le b,
\]
and $d(F,G)=0$ implies $F=G$, by strict increase of dimension.

\begin{lemma}\label{lem:flagmetric}
For flags $A,B,C,D$ one has $d(A,C)\le d(A,B)+d(B,C)$ and
\begin{equation}\label{eq:quadflag}
  d(A,C)^2+d(B,D)^2\le
  d(A,B)^2+d(B,C)^2+d(C,D)^2+d(D,A)^2 .
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{The interpolated flag} For $0\le\lambda\le1$ define a flag
\[
 M(t)=\sum_{\lambda a+(1-\lambda)b\ge t} F(a)\cap G(b)
\]
using the pairs of jump points of $F,G$. We claim that
\[
 \delta(M(t))/|I|=\Pr\bigl(\lambda u+(1-\lambda)v\ge t\bigr)\qquad(t\in\R).
\]
In general
take a set of pairs closed under increasing either entry.
Sum their intersection spaces in descending order, respecting
the two partial orders. When adding $(a,b)$ the intersection
with the preceding sum is
\[
       (F(a+)\cap G(b))+(F(a)\cap G(b+)).
\]
Indeed both terms have already been included. Every preceding
pair is strictly larger in at least one coordinate, so the
preceding sum lies in $F(a+)+G(b+)$. In a decomposition of
an element of $F(a)\cap G(b)$ in that sum, the first part
then belongs also to $G(b)$ and the second also to $F(a)$.
This proves the assertion by \eqref{eq:flaglaw}.

\proofstep{Degrees and pairings} For a cut $U$ of a third flag, let
$\deg_F U=\sum_a a\bigl(\delta(F(a)\cap U)-\delta(F(a+)\cap U)\bigr)$,
the sum over the jump points $a$ of $F$ (no normalization by $|I|$).
Equivalently, for a common bound $B$ on the jump points,
\[
     \deg_F U=\int_{-B}^B\delta(F(t)\cap U)\,dt-B\delta(U).
\]
The interpolation of the flags restricted to $U$ is contained
cut by cut in the restriction of $M$. Its total degree is
$\lambda\deg_F U+(1-\lambda)\deg_G U$ by the distribution
just proved. Equality holds for $U=V$. Consequently
\[
   \langle M,J\rangle\ge
      \lambda\langle F,J\rangle+(1-\lambda)\langle G,J\rangle
\]
for any third flag $J$. Indeed
$|I|\langle M,J\rangle=\int_{-B}^B\deg_MJ(t)\,dt-B\deg_MV$
for $B$ sufficiently large. Expanding the
squares and using the distribution of the jump point of $M$ gives
\begin{equation}\label{eq:interpolation}
 d(M,J)^2\le
 \lambda d(F,J)^2+(1-\lambda)d(G,J)^2
        -\lambda(1-\lambda)d(F,G)^2 .
\end{equation}
\proofstep{The two inequalities} Divide by $\lambda(1-\lambda)$ and use nonnegativity on
the left. The infimum over $0<\lambda<1$ of
$d(F,J)^2/(1-\lambda)+d(G,J)^2/\lambda$ is
$(d(F,J)+d(G,J))^2$, giving the triangle inequality.
For the quadrilateral use the interpolation of $A,C$
at $\lambda=1/2$ and
$d(B,D)^2\le2d(B,M)^2+2d(M,D)^2$, then apply
\eqref{eq:interpolation} twice.
\end{proof}

\begin{corollary}\label{c05:cor-involutions}
Let $g_1,\ldots,g_r$ be commuting isometric involutions on flags. Then for
every flag $F$
\begin{equation}\label{eq:involutions}
     d(F,g_1\cdots g_r F)^2\le\sum_i d(F,g_i F)^2.
\end{equation}
\end{corollary}
\begin{proof}
For two involutions apply \eqref{eq:quadflag} to the
four flags $F,g_1 F,g_1g_2 F,g_2 F$. Since the $g_i$ are commuting
isometric involutions,
\[
 d(g_1F,g_2F)=d(F,g_1g_2F),\quad d(g_1F,g_1g_2F)=d(F,g_2F),\quad
 d(g_1g_2F,g_2F)=d(g_1F,F),
\]
so \eqref{eq:quadflag} gives
$2d(F,g_1g_2F)^2\le2d(F,g_1F)^2+2d(F,g_2F)^2$.
Now use induction.
\end{proof}

\subsection{Operators on disjoint sets of coordinates}\label{c05:operators}

\sectionopening{In this subsection, we define the displacement
$D_{\mathcal R}(Y)$ of a flag under the exchange of a set $\mathcal R$ of
positions between two copies. Applying Theorem~\textup{(X)}, we construct for every
sequence of integer matrices a flag on $M$ blocks of $n$ positions such that
each matrix of the sequence and each matrix unit lowers the jump points by a
bounded amount on one block, while $D_{\rm all}(Y)^2\ge c_1Mn$
(Theorem~\ref{thm:register}). The proof applies Theorem~\ref{thm:subspace} to
the words of bounded length in a set of generators and uses
Corollary~\ref{c05:cor-involutions}.}

For a finite set $\mathcal P$ of positions write
$K_{\mathcal P}=\{0,1\}^{\mathcal P}$. A matrix on
$K_{\mathcal R}$ for $\mathcal R\subseteq\mathcal P$
acts on $H^{K_{\mathcal P}}$ independently for each fixed
assignment on the complement. Let $Y$ be a flag on the latter
space. On $H^{K_{\mathcal P}\times K_{\mathcal P}}$ repeat
$Y$ on the first coordinate for every value of the second,
calling the result $\widehat Y$. Define
\[
 D_{\mathcal R}(Y)=d(\widehat Y,\sigma_{\mathcal R}\widehat Y)
\]
where $\sigma_{\mathcal R}$ swaps just the positions in
$\mathcal R$ between the two factors $K_{\mathcal P}$. By \eqref{eq:involutions},
\[
 D_{\mathcal R\triangle\mathcal T}(Y)^2
       \le D_{\mathcal R}(Y)^2+D_{\mathcal T}(Y)^2.
\]
Write $D_{\rm all}$ for the case of all positions.

\begin{theorem}\label{thm:register}
Apply Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$. Use
$k=\overline{\mathbf F}_p$ as in Section~\ref{sec:addrank}, let $c_{\rm X}$
be the constant of Theorem~\ref{thm:exchange}, and put
\[
   c_1=c_{\rm X}^3/64,\qquad n_0=\lceil 92416\,c_{\rm X}^{-3}\rceil .
\]
For $n\ge n_0$, every sequence $s_t$ of matrices with integer entries on
$\{0,1\}^n$ (that is, $s_t\in M_{2^n}(\Z)$, viewed over $k$),
indexed by $t\in\Z_{\ge0}$, and every $M\ge1$, the following hold for some
$H$ with dimension as in Theorem~\ref{thm:subspace} and some
finite flag $Y$ on $H^{K_{\mathcal P}}$. Here $\mathcal P$
consists of $M$ disjoint sets of $n$ positions, called blocks.
\begin{enumerate}
\item On any one block $s_t$ lowers the jump points of $Y$ by at
most $t+3$ for every $t$. Every matrix unit at the block
lowers the jump points by at most $2n+9$.
\item The full exchange has
$D_{\rm all}(Y)^2\ge c_1 Mn$.
\end{enumerate}
\end{theorem}
\begin{proof}
\proofstep{Choice of the auxiliary dimension} Since $\mathcal N_{\rm X}$ is
infinite, choose $\nu\in\mathcal N_{\rm X}$ with
\[
   \nu\ \ge\ \max\bigl\{Mn,\ 16(M+1)^2c_{\rm X}^{-2}\bigr\}.
\]
Let $a\ge0$ be the least integer with $2^aMn\ge\nu$, and put $Q=2^aMn$.
Then $\nu\le Q<2\nu$. Indeed, if $a=0$ then $\nu\le Mn=Q\le\nu$, so
$Q=\nu$. If $a\ge1$, minimality gives $2^{a-1}Mn<\nu$, that is, $Q<2\nu$.
From $Q\ge\nu\ge16(M+1)^2c_{\rm X}^{-2}$ we get
\begin{equation}\label{eq:registerM}
   M+1\le c_{\rm X}\sqrt Q/4 .
\end{equation}

\proofstep{Generators and their lengths} Replace each block
by $2^a$ layers of $n$ positions indexed by $\{0,1\}^a$.
On each enlarged block take the following generators, and
consider words in them.
\begin{itemize}
\item $s_t$ on the layer with index $0$, of length $t+3$,
\item for $0\le t<a$, the interchange of each layer with the layer
whose index differs in coordinate $t$, of length
$h_t=t+3+\mathbf 1_{t\ge6}$,
\item any matrix unit on the layer with index $0$, of
length $2n+9$.
\end{itemize}
Each generator is $s_t$, a permutation matrix or a matrix unit, tensored
with identity matrices on the other positions, hence an integer matrix on
the $2^Q$ coordinates; so is every word, and every product of words at
different blocks.
The length $\mathrm{len}(w)$ of a word $w$ is the sum of the lengths of its
generators. The sum of $2^{-\mathrm{len}}$ over the generators at one block is
at most $2\sum_{t\ge0}2^{-t-3}=1/2$. Indeed, extending the
sum over the interchanges to infinity, the extra unit of length for $t\ge6$
lowers that sum by $2^{-9}$, which is the contribution of the $2^{2n}$ matrix units.
Hence, summing over all words $w$ at one block, including the
empty word,
\[
 \sum_w2^{-\mathrm{len}(w)}\le\sum_{m\ge0}2^{-m}=2 .
\]
Operators at different blocks commute. Thus it suffices to
count tuples of one word per block, and their total weight
is at most $2^M$. Put
\[
   W=\lceil c_{\rm X}\sqrt Q/4\rceil .
\]
Each tuple of total length at most $W$ has weight at least $2^{-W}$, so the
number of resulting operators of total length at most $W$ is at most
$2^{M+W}$. By \eqref{eq:registerM}, $W<c_{\rm X}\sqrt Q/4+1$ and $Q<2\nu$,
\[
   M+W\ <\ (M+1)+c_{\rm X}\sqrt Q/4\ \le\ c_{\rm X}\sqrt Q/2
   \ <\ c_{\rm X}\sqrt{2\nu}/2\ <\ c_{\rm X}\sqrt\nu .
\]
So this family has at most $2^{c_{\rm X}\sqrt\nu}$ members, all in
$M_{2^Q}(\Z)$, and $\nu\le Q\le2\nu$ with $\nu\in\mathcal N_{\rm X}$.

\proofstep{The flag $F$} Apply Theorem~\ref{thm:subspace} with this $\nu$, with $q=Q$, on $N=2^Q$
coordinates, to this family. With the resulting $S,S'$ put
\[
 V_j=\sum_{\mathrm{len}(w)\le j} w S\quad(0\le j\le W),
 \qquad V_j=0\ (j<0),\qquad V_j=H^N\ (j>W).
\]
The finite flag $F(t)=V_{\lfloor-t\rfloor}$ obeys the bound for every
generator $g$, that is, $gV_j\subseteq V_{j+\mathrm{len}(g)}$ for all $j$,
by appending $g$ and commuting different blocks. Also $F(0)=S$ and $F(-W)\subseteq S'$. On repeating
and swapping the two factors entirely, \eqref{eq:rowcol} gives
\[
    \Pr(u\ge0,\ v<-W)\ge c_{\rm X},\qquad
    D_{\rm all}(F)\ge c_{\rm X}^{1/2} W\ge c_{\rm X}^{3/2}\sqrt Q/4 .
\]
Indeed the first event has mass the normalized loss of dimension
when intersecting the space with one set of $S$ conditions
with the space imposing $F(-W)$ in the other orientation. This loss is at
least $\bigl(\delta(\mathcal U)-\delta(\mathcal U\cap\mathcal V)\bigr)/N^2\ge
c_{\rm X}$. On that event $u-v>W$, so
$D_{\rm all}(F)^2=\mathbb E(u-v)^2\ge c_{\rm X}W^2$.

\proofstep{Descent to one layer} Let $\mathcal R_t$ consist of all positions on layers whose
indices are supported on the first $t$ coordinates (numbering from
zero), at all $M$ blocks. Write $D_t=D_{\mathcal R_t}(F)$, so that
$D_a=D_{\rm all}(F)$.
Let $g_t$ change coordinate $t$ of the layer indices at every block.
The interchange at one block is an involution with lowering bound
$h_t$, so it and its inverse move $F$ by at most $h_t$.
The $M$ interchanges commute, and \eqref{eq:involutions} gives
$d(F,g_t F)\le h_t\sqrt M$. Acting on both factors by
$g_t$ moves $\widehat F$ by the same distance, since the
second action only permutes repeated copies. Conjugation
carries $\sigma_{\mathcal R_t}$ to
$\sigma_{\mathcal R_{t+1}\setminus\mathcal R_t}$.
The triangle inequality therefore bounds the displacement
for the latter by $D_t+2h_t\sqrt M$. Applying
\eqref{eq:involutions} once more gives
\[
       D_{t+1}\le\sqrt2\big(D_t+2h_t\sqrt M\big).
\]
Divide successively by $2^{(t+1)/2}$ and sum. With
$z=2^{-1/2}$, the constant
$2\sum_{t\ge0}h_t z^t=2z/(1-z)^2+(6+2z^6)/(1-z)$
is less than $38$. Since $2^{-a/2}\sqrt Q=\sqrt{Mn}$,
\[
 D_0\ge 2^{-a/2}D_a-38\sqrt M
       \ge \tfrac14c_{\rm X}^{3/2}\sqrt{Mn}-38\sqrt M
       \ge \tfrac18c_{\rm X}^{3/2}\sqrt{Mn}.
\]
The last inequality is $\sqrt n\ge304\,c_{\rm X}^{-3/2}$, i.e.\
$n\ge 92416\,c_{\rm X}^{-3}$, which holds for $n\ge n_0$, independently of
$M$ and of the sequence.

\proofstep{Removing the auxiliary layers} Finally include the coordinates outside $\mathcal R_0$ in
the coefficient space. More explicitly replace $H$ by
$H^{2^{Q-Mn}}$ with dimension divided by $2^{Q-Mn}$.
The enlarged families inherit exactness by expanding each
coordinate and using block scalar matrices. The original
$F$ is now a flag $Y$ on the required $2^{Mn}$ coordinates,
and the first and third types of generators act as prescribed.
To compute $D_0$ for $F$, the second factor outside
$\mathcal R_0$ merely indexes copies. Dropping those copies
and including the unused positions of the first factor in
$H$ gives $D_{\rm all}(Y)$ with the same normalized law.
Thus $D_{\rm all}(Y)^2=D_0^2\ge c_{\rm X}^3Mn/64=c_1Mn$.
\end{proof}

\subsection{Completeness and projections}\label{sec:cutprojections}

\sectionopening{In this subsection, we show that the dimension families may be
taken complete for the metric $d_1$ (Lemmas~\ref{c05:lem-d1}
and~\ref{lem:limitingfamilies}), extend flags, distances and pairings to
bounded flags on complete families, and construct the nearest flag $P_sF$
repeated at a block $s$ (Proposition~\ref{prop:projection}). The projections
$P_s$ are used in Subsection~\ref{c05:selection}.}

For two subspaces of the same finite power
write
\[
       d_1(U,V)=\delta(U)+\delta(V)-2\delta(U\cap V).
\]

\begin{lemma}\label{c05:lem-d1}
$d_1$ is a metric. Intersection or sum with a fixed
space, and image or inverse image by a fixed matrix, are
nonexpanding for $d_1$.
\end{lemma}
\begin{proof}
Intersecting inside $V$,
$\delta(U\cap W)\ge\delta(U\cap V)+\delta(V\cap W)-\delta(V)$, hence
\[
 d_1(U,W)\le\delta(U)+\delta(W)-2\delta(U\cap V)-2\delta(V\cap W)+2\delta(V)
 =d_1(U,V)+d_1(V,W).
\]
Definiteness
follows from strict increase. For the operations, nonexpansion on
comparable subspaces follows
from dimension additivity or exactness, and in general one
passes through the intersection of the two subspaces.
\end{proof}

\begin{lemma}\label{lem:limitingfamilies}
One may take limits of families as in
Theorem~\ref{thm:subspace}(1) over the same countable field
along any ultrafilter. The subspaces in each finite power of
the resulting space are represented by sequences of subspaces
in the corresponding powers, modulo $d_1$ tending to zero
along the ultrafilter. All the indicated operations are
coordinatewise, and dimensions are ultralimits. If the
ultrafilter contains a decreasing sequence of sets with empty
intersection, the resulting families are complete in $d_1$.
In particular a single family can be enlarged to a complete
one by embedding its subspace lattices with all their
dimensions and operations. No embedding of the underlying
vectors is required.
\end{lemma}
\begin{proof}
\proofstep{Systems of conditions} Use one subspace condition for each family of subspaces of
fixed arity indexed by the ultrafilter. Consider finite
systems of homogeneous linear equations and memberships of
linear tuples in these conditions, with auxiliary variables
allowed. Assign each such system the ultralimit of the
dimensions of the subspaces it defines, bounded by the number
of its non-auxiliary variables. All equations of exactness, product additivity
and dimension additivity for sums and intersections still
hold, as does monotonicity for universal inclusion.

\proofstep{Realizing the inclusions} We now ensure that formal inclusions are realized
by actual subspaces. With countably many conditions the
argument of Lemma~\ref{lem:module} applies. In the generic
presentation for a system take a vector space on its
variables modulo the imposed linear equations. Interpret
each condition as the span of the tuples prescribed to
belong to it. At any solution of the system in another
space the map from this presentation respects all conditions.
Consequently every further membership satisfied by a tuple
in the presentation gives the corresponding universal
inclusion on solution spaces. Force each inclusion
$X\preceq Y$ by adjoining auxiliary vectors for $Y$ whenever a tuple
satisfies $X$, including the new prescribed memberships.
Exactly as in Lemma~\ref{lem:module}, each step has full
dimension on projecting to the preceding solution space,
so a prescribed failure of inclusion of positive dimension
loss can be preserved throughout. All conditions in the
limit are spans of their prescribed tuples, hence membership
and every required auxiliary vector use only finitely many steps.
Take direct sums over the failures to realize exactly the
inclusions of zero dimension loss.

\proofstep{Arbitrary families} For any number of conditions, take these realizations on
finite sublists and interpret omitted conditions as zero.
Take their ordinary vector space ultraproduct over an
ultrafilter containing the sets of sublists extending each
fixed finite one. Such a filter exists since these sets have
the finite intersection property. Membership of a tuple in
a condition means membership on a set in the ultrafilter.
The same rule holds for each of our systems, because there
are finitely many conditions and the auxiliary vectors can be chosen
coordinatewise on that set. Thus an inclusion holds exactly
when it holds on a set in the ultrafilter, taking tuples
showing its failure on the complementary set if necessary.
All the zero-loss inclusions, and only those, are therefore
realized. Every system defines a subspace of the family, since its
coordinatewise value is itself among the conditions and
the two prescriptions include each other with zero loss.
The dimension on the realized families is well defined and
strictly increasing, with the asserted operations.

\proofstep{Completeness} For completeness choose a subsequence of a Cauchy sequence
with distances between successive terms strictly less than
$2^{-j}$ at step $j$, and represent each term at every
coordinate. Take decreasing sets in the ultrafilter with
empty intersection on whose $j$th member the first $j$
strict bounds hold coordinatewise. At each coordinate use
the last term covered by those bounds, or the first term
if there are none. The resulting family is within
$\sum_{i\ge j}2^{-i}$ of term $j$ in the limit. This proves
completeness. Constant families over a free ultrafilter on
$\mathbb N$ give the last assertion by the constant
subspace conditions.
\end{proof}

For a flag on this complete family we now allow infinitely
many jumps or continuous variation, with a finite bound on
the jump points. Require left continuity for $d_1$. Limits of
monotone sequences of cuts exist, since distances are
differences of dimensions. They give the required infima
or suprema by continuity of intersection. Rounding jump points
down to a mesh of size $\eta$ gives the finite flag
$F_\eta(t)=F(\eta\lceil t/\eta\rceil)$, and
\[
 F(t+\eta)\subseteq F_\eta(t)\subseteq F(t),\qquad
 d(F_\eta,F_{\eta'})\le\eta+\eta' .
\]

We thus use limits for the distance, norm
and pairing. The formulas by integration of degrees persist.
Indeed the dimensions of nested cuts have at most countably
many discontinuities, and intersections converge at continuity
points by the $d_1$ bound. Bounded monotone functions have
upper and lower sums differing by at most the mesh times
their total variation. Applying this in each variable also
justifies convergence of the corresponding double integrals.

Equivalently the joint law is still specified by
\eqref{eq:flaglaw}, by taking limits of the finite laws with
jump points rounded on nested meshes. One can construct it by
subdividing a unit interval into pieces of the given masses
and refining the pieces with each dyadic subdivision.
The rounded jump points converge uniformly and the upper quadrant
formula follows by left continuity. Distance zero again gives
equality of cuts. All the distance inequalities persist by
limits.

Use the product of $M$ blocks as above. Say that a subspace
is repeated at the block $s$ if for each of the $2^n$ values at
that block its remaining coordinates belong independently
to one common subspace. This is equivalent to stability under
all matrix units acting at $s$. Indeed those units allow
one to extract any slice and place it at any value.
Repetition for flags means repetition of all cuts. This
condition is closed by continuity of images and intersection.

\begin{proposition}\label{prop:projection}
(Applying Theorem~\textup{(X)} of Section~\ref{sec:shortwords}.)
Let the families be complete (Lemma~\ref{lem:limitingfamilies}) and let $F$ be
a bounded flag on the product of the blocks. Then for every such $F$ there is a unique nearest flag
$P_s F$ repeated at $s$. For every other repeated flag $G$
one has
\begin{equation}\label{eq:normalproj}
 d(F,G)^2\ge d(F,P_s F)^2+d(P_s F,G)^2.
\end{equation}
The operator $P_s$ is nonexpanding, $d(P_sF,P_sF')\le d(F,F')$
for bounded flags $F,F'$, and preserves lowering bounds at other
blocks. It preserves the mean jump point. If all
matrix units at $s$ lower $F$ by at most $l\ge0$, then
\begin{equation}\label{eq:shiftbound}
          F(t+l)\subseteq (P_s F)(t)\subseteq F(t-l).
\end{equation}
\end{proposition}
\begin{proof}
\proofstep{The greatest maximizer} For each $t$ maximize the continuous function
\[
     h_t(U)=\deg_F U-t\delta(U)
\]
on subspaces repeated at $s$. It is supermodular, meaning
$h_t(U+V)+h_t(U\cap V)\ge h_t(U)+h_t(V)$. Indeed at each
cut of $F$ the intersection of $U+V$ with the cut contains
the sum of the intersections. If $H$ is the supremum, take
spaces with values at least $H-2^{-j}$. Finite sums from
index $j$ onward have values at least
$H-\sum_{i\ge j}2^{-i}$ by supermodularity. Increasing limits
give the same for each infinite tail sum. The decreasing
limit of these tail sums therefore attains $H$. Sums of
maximizers are maximizers. By taking increasing sums from
a sequence whose dimensions approach their supremum, we
obtain a maximizer of greatest dimension, which by strict
increase contains every other maximizer.

\proofstep{The flag $P_sF$} Write $X_t$ for this greatest maximizer. For $u>t$ use
$X_t+X_u$ as a competitor at $t$ and $X_t\cap X_u$ at
$u$. The two increments of $h_t$ and $h_u$ sum to at least
$(u-t)(\delta(X_u)-\delta(X_u\cap X_t))$, so $X_u\subseteq X_t$.
Limits from below again maximize and contain $X_t$, giving
left continuity. For $t$ strictly below all jump points the
maximizer is the full space and for $t$ strictly above them
it is zero, by the degree formula. Thus these cuts form a
bounded flag $P_sF$. For any repeated flag $G$ with cuts
$G(t)$ and a common bound $B$ on the jump points,
\[
     d(F,G)^2=\text{constant}
       -\frac{2}{|I|}\int_{-B}^B h_t(G(t))\,dt
\]
where the constant depends only on $B,F$. This follows by
integrating $2t\,\delta(G(t))$ for the second moment and
$\deg_F G(t)$ for the pairing. Hence the constructed flag
minimizes distance.

\proofstep{Uniqueness and nonexpansion} Interpolate between finite approximations of $P_s F$ and
$G$ with respective weights $1-\lambda,\lambda$. The result
is repeated at $s$, so its squared distance to $F$ is at
least the minimum. Apply \eqref{eq:interpolation} and pass
to the limit of the approximations. Subtract the minimum,
divide by $\lambda>0$ and let $\lambda\to0$ to get
\eqref{eq:normalproj}, hence uniqueness. For flags $F,F'$
with projections $X,X'$, the two cross distances satisfy
\[
 d(F,X')^2+d(F',X)^2\ge
 d(F,X)^2+d(F',X')^2+2d(X,X')^2 .
\]
By \eqref{eq:quadflag} the left side is at most
$d(F,X)^2+d(F',X')^2+d(X,X')^2+d(F,F')^2$.
This gives nonexpansion. Shifting every jump point of $X$ by a
real constant gives another repeated flag. The resulting
quadratic distance to $F$ has its minimum at zero shift,
so the two mean jump points agree.

\proofstep{Preservation of lowering bounds} Suppose $fF(r)\subseteq F'(r-b)$
for all $r$ and $f$ acts away from $s$. Put $U=X_t$ and
$V=(P_sF')(t-b)$. Both $U'=U\cap f^{-1}V$ and $V'=V+fU$
are repeated at $s$. Put
$e=\delta(U)-\delta(U')=\delta(V')-\delta(V)$, the dimension lost from $U$ and added to $V$. At each cut $r$ that loss for
$U\cap F(r)$ is at most the corresponding increase for
$V\cap F'(r-b)$. Indeed the image of $U\cap F(r)$ modulo
$V$ has the dimension of the loss by exactness, and is
contained in the image modulo $V$ of $V'\cap F'(r-b)$.
Integrate from $-B$ to $B$, taking $B$ larger than all
bounds on the jump points plus $|b|$. The constant terms in the degree
formula give
\[
      \deg_F U-\deg_F U'
           \le \deg_{F'} V'-\deg_{F'} V+be .
\]
Thus the sum of the two increments in the maximizations at
$t,t-b$ is nonnegative. Both increments must vanish, whence
$V'=V$ by maximality, as required. This also proves
preservation of repetition at other blocks by taking their
matrix units with $b=0$.

\proofstep{The shift bound} Finally let $J(U)=\sum_E EU$, the sum over all
matrix units $E$ at $s$. This is the smallest repeated subspace
containing $U$. Under the hypothesis of \eqref{eq:shiftbound},
$J(F(t+l))\subseteq F(t)$. Adding this subspace to $X_t$
cannot decrease $h_t$ since the extra dimension occurs
at all cuts through $t$. Thus it is contained in $X_t$.
Conversely intersecting $X_t$ with $J(F(t))$ loses no
dimension at or above $t$, and any strictly positive
dimension loss would strictly increase $h_t$. Indeed by
left continuity some of the lost dimension would be absent
also on an interval just below $t$. Hence
$X_t\subseteq J(F(t))\subseteq F(t-l)$, as asserted.
\end{proof}

\subsection{Selection of blocks}\label{c05:selection}

\sectionopening{In this subsection, we start from the flag of
Theorem~\ref{thm:register}, apply the projections of
Proposition~\ref{prop:projection} at suitable blocks, and select $r$ blocks
at which the defects are large and nearly independent
(Lemma~\ref{lem:selection}). The resulting flags are centered in
Subsection~\ref{sec:centering}.}

Fix $n$ as in Theorem~\ref{thm:register}, put $b=2^n$ and
$D=c_1n$, with $c_1=c_{\rm X}^3/64$ as in Theorem~\ref{thm:register}. Put $l=2n+9$, the bound for matrix units
from that theorem. The one-block bounds below include this
bound for the units as well as $t+3$ for the listed matrices.

\begin{lemma}\label{lem:selection}
(Applying Theorem~\textup{(X)} of Section~\ref{sec:shortwords}.)
Fix $n\ge n_0$ and the sequence $(s_t)$ of Theorem~\ref{thm:register}.
For every $r\ge1$ and $\eta>0$ with $\eta^2<D/100$,
on a common coefficient space $H$ of dimension one in our
normalization, carrying a complete dimension family, there are a bounded flag $A$ on $H$ and
bounded flags $F_1,\ldots,F_r$ on $H^b$ satisfying the
one-block lowering bounds for the fixed $(s_t)$. Write $A^b$ for repetition.
Each $F_i$ has the same mean jump point as $A$ and contains
$A^b$ up to shifts by $l$ in both directions. Put
$e_i=\min_G d(F_i,G^b)^2$, with $G$ ranging over bounded
flags on $H$. Then
\begin{align*}
 e_i&\ge D/32-\eta^2,\qquad d(F_i,A^b)^2\le e_i+\eta^2,\\
 d(F_i^{(1)},F_j^{(2)})^2&\le e_i+e_j+4\eta^2\qquad(i\ne j),
\end{align*}
where the last pair of flags acts on opposite coordinates of
$H^{b\times b}$ by repetition.
\end{lemma}
\begin{proof}
\proofstep{Defects} Start with the flag of Theorem~\ref{thm:register} on $M$
blocks, with $M$ to be chosen. Enlarge its families by
Lemma~\ref{lem:limitingfamilies}. Define the defect of a
current flag $Y$ at a block $s$ by
$a_s(Y)=d(Y,P_sY)^2$. The lowering bounds at every block
persist under any sequence of projections. At a projected
block every matrix preserves every repeated cut, and the
other blocks use Proposition~\ref{prop:projection}.
Thus $a_s\le l^2$ by \eqref{eq:shiftbound}. Moreover
\[
         a_s(P_tY)\le a_s(Y)
\]
by using $P_tP_sY$ as a competitor for $P_sP_tY$ and
nonexpansion. A swap of the block $s$ alone between repeated
copies fixes $P_sY$, so its displacement is at most
$2\sqrt{a_s(Y)}$. The swaps
commute, so
\[
           D_{\rm all}(Y)^2\le4\sum_s a_s(Y).
\]
The displacement can decrease by at most $2l$ per projection
by the triangle inequality. For any fixed number $J$ of
projections we may therefore choose $M$ so large that after
at most $J$ projections the average defect is still at least
$D/16$, since $\sqrt{DM}-2Jl\ge\sqrt{DM}/2$.

\proofstep{Choice of the blocks} Fix a small $\kappa>0$. Whenever possible perform a word of
at most $r$ projections decreasing the average defect by more
than $\kappa$. This stops within
$J=r\lceil l^2/\kappa\rceil$ projections. At the resulting
flag $Y$, at least a fraction $\gamma=D/(32l^2)$ of the
blocks have defect at least $D/32$. Choose $r$ blocks
independently and uniformly from this set. For a fixed
selected index and a fixed word of length at most $r$
in the other selected indices, condition on all the other
choices. The expected loss at the remaining index is at most
$\kappa/\gamma$, since every loss is nonnegative and the
average loss over all blocks is at most $\kappa$.
There are at most $r\sum_{j=0}^r r^j$ such pairs of an index
and a word. Choosing $\kappa$ with
$r\sum_{j=0}^r r^j\cdot\kappa/(\gamma\eta^2)<1$ ensures a choice
where none of these losses exceeds $\eta^2$. These choices are
distinct, since projection at the same block would remove
its entire defect.

\proofstep{The flags $A$ and $F_i$} In a fixed order project all the chosen blocks to obtain
$A_0$. Write $B_i$ for the result omitting $i$ and $C_{ij}$
for the result omitting $i,j$. Put $e_i=a_i(B_i)$; then $|e_i-a_i(Y)|\le\eta^2$.
Nonexpansion of the composite of the projections after the omitted one
gives
\[
 d(B_i,A_0)^2\le a_i(Y),\qquad
 d(C_{ij},B_i)^2\le a_j(Y).
\]
On the other hand with $C=C_{ij}$ one has
\[
 d(C,A_0)^2\ge a_i(C)+a_j(P_i C)
              \ge a_i(Y)+a_j(Y)-2\eta^2 .
\]
The first inequality uses \eqref{eq:normalproj} and repetition
of $A_0$ at both blocks. The second uses the chosen loss bound
on each of the two words, which omit the index considered.
The quadrilateral inequality on $C,B_i,A_0,B_j$ now gives
\[
 d(B_i,B_j)^2\le a_i(Y)+a_j(Y)+2\eta^2
                   \le e_i+e_j+4\eta^2.
\]

Absorb the unchosen blocks into the coefficient space, dividing
dimension by their number of assignments as in the proof of
Theorem~\ref{thm:register}. The flag $A_0$ is repeated at
all chosen blocks, so comes from one flag $A$ on the new
coefficient space. Similarly $B_i$ comes from a flag $F_i$
at $i$ alone. The minimizing projection of $B_i$ at $i$
remains repeated at all other chosen blocks, so its squared
distance $e_i$ equals the claimed minimum for $F_i$.
The means agree since projections preserve means. The shift
bounds between $B_i$ and $A_0$ hold at the omitted projection
by \eqref{eq:shiftbound} and persist through the subsequent
projections by the lowering assertion for the identity
in both directions. All distances are unchanged on dropping
common repeated coordinates.
\end{proof}

\subsection{Centering on successive quotients}\label{sec:centering}

\sectionopening{In this subsection, we remove the common flag $A$ of
Lemma~\ref{lem:selection}, with an error tending to zero, by passing to the
successive quotients of a rounding of $A$. The resulting flags are
approximately semistable of mean zero and have almost nonnegative opposite
pairings (Proposition~\ref{prop:grading}); they are used in
Subsection~\ref{sec:independentsites}.}

If $A$ is a flag on $H$, $A^b$ denotes repetition on $H^b$,
as above. For a flag $G$ on $H^b$, call it semistable of
mean zero when
\[
          \deg_G H^b=0,\qquad \deg_G U^b\le0
                   \quad\text{for every subspace }U\subset H
\]
in the chosen family.

\begin{proposition}\label{prop:grading}
(Applying Theorem~\textup{(X)} of Section~\ref{sec:shortwords}.)
For $n,b,D,l$ as in Lemma~\ref{lem:selection}, and every
$r\ge1$ and $\epsilon>0$, there is a common dimension family
as above and there are flags $G_1,\ldots,G_r$ on $H^b$ with
jump points in $[-l-1,l+1]$, obeying all the one-block lowering
bounds, such that
\begin{align}
  \|G_i\|^2&\ge D/100,&
       |\deg_{G_i} H^b|&\le\epsilon,&
       \deg_{G_i} U^b&\le\epsilon\quad(U\subseteq H),\notag\\
  \langle G_i^{(1)},G_j^{(2)}\rangle
       &\ge-\epsilon\quad(i\ne j).
       \label{eq:almostflags}
\end{align}
\end{proposition}
\begin{proof}
\proofstep{Rounding} Use Lemma~\ref{lem:selection} for $\eta<1$ small. Round the
jump points $x$ of $A$ by the rule
$x\mapsto\eta\lfloor(x+u)/\eta\rfloor$ for one common
$u$ uniform on $[0,\eta)$. In terms of cuts the rounded
flag $R$ has $R(j\eta)=A(j\eta-u)$ and is constant
between successive mesh points, left continuously.
For each $x$,
\[
 \mathbb E_u\bigl(\eta\lfloor(x+u)/\eta\rfloor\bigr)=x,\qquad
 \bigl|\eta\lfloor(x+u)/\eta\rfloor-x\bigr|\le\eta .
\] By the joint law with $F_i$,
\[
       \mathbb E_u d(F_i,R^b)^2
              \le d(F_i,A^b)^2+\eta^2\le e_i+2\eta^2 .
\]
Since $d(F_i,R^b)^2\ge e_i$ for each $i$, we may choose $u$ with
\[
 \sum_{i=1}^r\bigl(d(F_i,R^b)^2-e_i\bigr)\le2r\eta^2 .
\]

\proofstep{The quotient space} Put $R_j=R(j\eta)$ and
$H'=\bigoplus_j R_j/R_{j+1}$, retaining only nonzero
summands. Give its powers the subspaces whose inverse
images in powers of $\bigoplus_j R_j$ are in the old family.
Their dimension is the dimension of the inverse image
minus the dimension of the kernel of the quotient.
By telescoping,
$\delta(H')=\sum_j\bigl(\delta(R_j)-\delta(R_{j+1})\bigr)=\delta(H)=1$. In detail,
if $q:E\to E/E_0$ is the relevant quotient and a matrix
$f$ acts on powers, the inverse images of the image and of
the kernel on a subspace with inverse image $U$ are
$fU+E_0^{\rm target}$ and $U\cap f^{-1}(E_0^{\rm target})$.
Applying exactness to $f$ and subtracting the dimensions
of the respective kernel spaces gives exactness on the
quotients. The same formulas give the required closure
properties and strict increase.

\proofstep{The flags $G_i$} On the $j$th summand of $(H')^b$ give $G_i(t)$ the image of
\[
                   F_i(t+j\eta)\cap R_j^b .
\]
Take the direct sum over $j$. Left continuity follows by
monotonicity and continuity of dimensions under these operations.
Every one-block operator preserves the $R_j^b$, so all lowering
bounds descend. The joint distribution of the jump points of
$F_i,R^b$ assigns to the event of second jump point $j\eta$ and
first jump point at least $a$ exactly the normalized dimension
\[
 \frac{\delta(F_i(a)\cap R_j^b)-
                   \delta(F_i(a)\cap R_{j+1}^b)}{b}.
\]
Thus, if $(u,v)$ are the jump points of $(F_i,R^b)$, the jump
point of $G_i$ has the law of $u-v$. Its support lies in $[-l-\eta,l+\eta]$
by the shift bounds. Its mean has magnitude at most $\eta$
and
\[
       \|G_i\|^2=d(F_i,R^b)^2\ge e_i .
\]
\proofstep{Pairings} For two flags induced in this way on the same powers, their
distance does not increase. Before subtracting $j\eta$ on
each summand, each marginal law is preserved by telescoping.
For any two thresholds the intersection of the images on
each summand contains the image of the intersection.
Summing gives at least the original intersection dimension.
Integrating the quadrant formula over a common bounding
square thus gives a pairing at least the original one,
as the marginal terms cancel. This proves the distance
bound before subtraction. Subtracting the same $j\eta$ on
a common summand preserves its contribution to squared
distance by direct addition of the joint laws. Repetition
on either coordinate commutes with the construction. Hence
Lemma~\ref{lem:selection} yields
\[
      2\langle G_i^{(1)},G_k^{(2)}\rangle
       \ge e_i+e_k-d(F_i^{(1)},F_k^{(2)})^2
       \ge-4\eta^2 \quad(i\ne k).
\]

\proofstep{Approximate semistability} For a subspace $U\subset H'$ let $U_j$ be the image on
the $j$th summand of its part supported on indices $\le j$.
Exactness of successive coordinate projections gives
$\sum_j\delta(U_j)=\delta(U)$, using $\delta$ also on
quotients. Applying these projections to $G_i(t)\cap U^b$
gives subspaces in the respective intersections with $U_j^b$.
Consequently
\[
        \deg_{G_i} U^b\le
                   \deg_{G_i}\left(\bigoplus_j U_j\right)^b .
\]
Let $Y_j$ denote the inverse image of $U_j$ between
$R_{j+1}$ and $R_j$. Form a new flag $R'$ on the old
coefficient space by replacing the cut at $(j+1)\eta$
by $Y_j$ for each $j$ and taking constant cuts up to that
endpoint from the left. The inclusions
$R_{j+1}\subseteq Y_j\subseteq R_j$ ensure that this is a
flag. For omitted summands keep the original cut.

Expanding the squared distance gives
\begin{align*}
 &d(F_i,(R')^b)^2-d(F_i,R^b)^2\\
 &\quad=\sum_j\left((2j+1)\eta^2\delta(U_j)-
       \frac{2\eta}{b}\big(\deg_{F_i}Y_j^b-
                                  \deg_{F_i}R_{j+1}^b\big)\right)\\
 &\quad=\eta^2\delta(U)-\frac{2\eta}{b}
           \deg_{G_i}\left(\bigoplus_j U_j\right)^b .
\end{align*}
For the first equality integrate the change of cuts over
$(j\eta,(j+1)\eta]$ in the second moment and pairing.
For the second, the restriction on the quotient to $U_j^b$
is induced from $F_i(t+j\eta)\cap Y_j^b$, with kernel
$F_i(t+j\eta)\cap R_{j+1}^b$. Thus its degree is the displayed
difference of degrees minus $j\eta b\,\delta(U_j)$.
The left side is at least $e_i-d(F_i,R^b)^2\ge-2r\eta^2$.
It follows that
\[
           \deg_{G_i} U^b\le b(r+1/2)\eta .
\]
All the bounds in \eqref{eq:almostflags} now follow by taking
$\eta$ sufficiently small for the fixed $r,b,\epsilon$ and
renaming $H'$ as $H$.
\end{proof}

\subsection{An exchangeable family}\label{sec:independentsites}

\sectionopening{In this subsection, we introduce the bias $B_G(U)$ of a
subspace for a flag $G$, prove its basic inequality
(Lemma~\ref{c05:lem-bias}) and the closure properties of unbiased subspaces
(Lemma~\ref{c05:lem-unbiased}), and construct from
Proposition~\ref{prop:grading} and Lemma~\ref{lem:limitingfamilies} a family
of semistable flags indexed by an uncountable set, with an action of the
finite permutations (Theorem~\ref{thm:exchangeable}). The family is refined
in Subsection~\ref{sec:conditioning}.}

If $G$ is a bounded flag on $H^b$, and $U\subseteq H^m$,
write
\[
  B_G(U)=\int_{-L}^L
       \delta\big(G(t)^m\cap U^b\big)\,dt-Lb\delta(U),
\]
where $L$ bounds the jump points. The intersection is inside
arrays of size $m$ by $b$, imposing $G(t)$ on rows and $U$
on columns.

\begin{lemma}\label{fix4:lem-supermod}
Let $G$ be a bounded flag on $H^b$ and $m\ge1$. The number $B_G(U)$ does not
depend on the bound $L$, one has $B_G(U)=\deg_G U^b$ for $m=1$, and
\begin{equation}\label{fix4:eq-supermod}
 B_G(U+U')+B_G(U\cap U')\ge B_G(U)+B_G(U')\qquad(U,U'\subseteq H^m).
\end{equation}
\end{lemma}
\begin{proof}
Write $V=H^{m\times b}$ for the arrays, $W_t=G(t)^m\subseteq V$ for the arrays
with every row in $G(t)$, and $X^b\subseteq V$ for the arrays with every
column in $X\subseteq H^m$. All these are in the families, as products,
coordinate permutations and intersections of members.

\proofstep{The bound $L$} If $L'>L$ both bound the jump points, then
$G(t)=H^b$ for $t<-L$ and $G(t)=0$ for $t>L$. Hence $W_t\cap U^b=U^b$ on
$[-L',-L)$ and $W_t\cap U^b=0$ on $(L,L']$. Since $\delta(U^b)=b\,\delta(U)$,
passing from $L$ to $L'$ adds $(L'-L)b\,\delta(U)$ to the integral and to
$Lb\,\delta(U)$, so $B_G(U)$ is unchanged.

\proofstep{The case $m=1$} Here $W_t=G(t)$ and
$U^b\subseteq H^b$, so the integral is that in the definition of
$\deg_GU^b$, and $Lb\,\delta(U)=L\,\delta(U^b)$.

\proofstep{Supermodularity} For $X,X'\subseteq H^m$ one has
\[
 (X+X')^b=X^b+X'^b,\qquad (X\cap X')^b=X^b\cap X'^b .
\]
The second identity and the inclusion $\supseteq$ in the first are clear. If
every column $c_j$ of an array lies in $X+X'$, write $c_j=x_j+x'_j$ with
$x_j\in X$, $x'_j\in X'$; the arrays with columns $x_j$ and $x'_j$ lie in
$X^b$ and $X'^b$ and sum to the given array. Now let $W,P,P'\subseteq V$ be
members. The dimension identity for $W\cap P$ and $W\cap P'$, whose
intersection is $W\cap P\cap P'$, gives
\[
\begin{gathered}
 \delta(W\cap P)+\delta(W\cap P') \\
   =\delta\big((W\cap P)+(W\cap P')\big)+\delta(W\cap P\cap P') \\
   \le\delta\big(W\cap(P+P')\big)+\delta(W\cap P\cap P'),
\end{gathered}
\]
using $(W\cap P)+(W\cap P')\subseteq W\cap(P+P')$ and that $\delta$ is
increasing. Apply this with $W=W_t$, $P=U^b$, $P'=U'^b$. By the two
identities above,
\[
 \delta\big(W_t\cap(U+U')^b\big)+\delta\big(W_t\cap(U\cap U')^b\big)
   \ge\delta(W_t\cap U^b)+\delta(W_t\cap U'^b)
\]
for every $t$. Each side is a nonincreasing bounded function of $t$, so we
may integrate over $[-L,L]$; the same holds for any grid sums approximating
these integrals, and hence for their limits. Finally
\[
 \delta(U+U')+\delta(U\cap U')=\delta(U)+\delta(U'),
\]
by the dimension identity, so the terms $Lb\,\delta(\cdot)$ cancel in
\eqref{fix4:eq-supermod}, which proves it.
\end{proof}

\begin{lemma}\label{c05:lem-bias}
Let $G$ be a bounded flag on $H^b$ and $U\subseteq H^m$. If $f$ is a scalar
matrix on the $m$ coordinates, then
\begin{equation}\label{eq:biassub}
   B_G(U)\le B_G(U\cap\ker f)+B_G(fU).
\end{equation}
If $G$ is semistable of mean zero, then $B_G(U)\le0$ for every $m$ and every
$U$, and
\[
 D_{\rm all}(G)^2\ge2\|G\|^2.
\]
\end{lemma}
\begin{proof}
At every cut the columns map into $fU$, the rows still
belong to $G(t)$, and the kernel imposes $U\cap\ker f$ on
columns. This proves \eqref{eq:biassub} by exactness. For
a semistable mean-zero flag, $B_G(U)\le0$
for every $m$ by successive coordinate projections.
For the full exchange,
\[
 D_{\rm all}(G)^2=2\|G\|^2-2\langle G^{(1)},G^{(2)}\rangle,\qquad
 \langle G^{(1)},G^{(2)}\rangle=b^{-2}\int_{-L}^L B_G(G(t))\,dt\le0;
\]
the formula for the pairing uses the zero total degree.
\end{proof}

For a semistable flag $G$ of mean zero call a subspace $U$ unbiased if
$B_G(U)=0$.

\begin{lemma}\label{c05:lem-unbiased}
Let $G$ be a bounded semistable flag of mean zero on $H^b$. The unbiased
subspaces are closed under products, intersections, sums, images and inverse
images by scalar matrices. The graph of a linear endomorphism of $H$
preserving every cut of $G$ is unbiased whenever it is in the family.
\end{lemma}
\begin{proof}
For products $B_G(U\times U')=B_G(U)+B_G(U')$. If $U,U'$ are unbiased, then
\eqref{fix4:eq-supermod} of Lemma~\ref{fix4:lem-supermod} gives
$B_G(U+U')+B_G(U\cap U')\ge0$, while both terms are $\le0$ by
Lemma~\ref{c05:lem-bias}; hence both vanish. This gives the two lattice
operations, and \eqref{eq:biassub} gives
images and kernels on unbiased spaces. For inverse images
intersect the graph with the product of the whole source and
the prescribed target, then project. The graph of a scalar matrix is
unbiased as it is an image of the full space.

For the graph of an endomorphism preserving every cut of $G$, its
intersection with the two repeated row conditions at $t$
projects isomorphically to $G(t)$ by the first row. The
inverse of this projection on the image has the same
dimension by exactness, proving the assertion.
\end{proof}

\begin{theorem}\label{thm:exchangeable}
(Applying Theorem~\textup{(X)} of Section~\ref{sec:shortwords}.)
For the data $n,b,D,l$ of Lemma~\ref{lem:selection} there is
a complete dimension family, with an uncountable set
$\mathcal S$ of indices, carrying the following objects.
\begin{enumerate}
\item At every $s\in\mathcal S$ there is a bounded
semistable mean-zero flag $G_s$ on $H^b$ with jump points in
$[-l-1,l+1]$, squared norm at least $D/100$ and the one-block
lowering bounds. For $s\ne t$ every cut of $G_t$ is
unbiased for $G_s$.
\item Each finite permutation $\sigma$ of the indices acts
by a linear automorphism $\theta_\sigma$ of $H$, carrying
$G_s$ to $G_{\sigma s}$ componentwise. At each $s$ there
is a unital homomorphism
\[
   u_s:\prod_{m\ge1} M_{m!}(k)\longrightarrow
                                  \operatorname{End}_k(H)
\]
identifying eventually equal sequences, preserving every
flag and satisfying
$\theta_\sigma u_s(a)\theta_\sigma^{-1}=u_{\sigma s}(a)$.
The images at distinct indices commute. The graphs of
all these operators belong to the families.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{A finite set of indices} First fix a nonempty finite $I\subset\mathcal S$, of size
$m$, and obtain $m$ flags $F_s$ by Proposition~\ref{prop:grading}
with error $1/m$. Replace the coefficient space by a direct
sum of copies indexed by
\[
             (\pi,j)\in\operatorname{Sym}(I)
                          \times\{1,\ldots,m!\}^I,
\]
normalizing dimension by the number of copies. At index
$s\in I$ take the direct sum flag using $F_{\pi^{-1}s}$
in copy $(\pi,j)$. The normalized mean, norm and
opposite-coordinate pairing are averages of the corresponding
quantities. The bound on $\deg_G U^b$ remains true for every
new coefficient subspace $U$. Order the copies, project the
part of $U$ supported in the first $a$ copies onto copy $a$,
and sum the degree bounds for the projected subspaces as in
Proposition~\ref{prop:grading}. The sum is divided by the
number of copies.

\proofstep{The operators} For a permutation preserving $I$ and $s\in I$ use
\begin{align*}
  (\theta_\sigma v)(\pi,j)&=v(\sigma^{-1}\pi,j\circ\sigma),\\
  (u_s(a)v)(\pi,j)&=\sum_{i=1}^{m!}(a_m)_{j_s i}
                                      v(\pi,j[s\leftarrow i]).
\end{align*}
Here $j[s\leftarrow i]$ changes just entry $s$.
The first formula is a left action, and the second is
ordinary matrix multiplication in one index. It preserves
every flag since the selected summand flag is independent
of $j$. The permutation sends the flag at $s$ to that at
$\sigma s$, since $(\sigma^{-1}\pi)^{-1}s=\pi^{-1}\sigma s$.
Reindexing the second formula by $j\circ\sigma$ gives the
claimed conjugation law.

\proofstep{The limit} Take the limit of Lemma~\ref{lem:limitingfamilies} over the
finite sets $I$ along an ultrafilter containing every tail
$\{I:I\supseteq I_0\}$ for $I_0$ finite. For each fixed
finite collection of indices and finite permutations all
definitions and identities above hold on a tail. Arbitrary
definitions outside that tail do not matter. The sets
$m\ge j$ belong to the ultrafilter and have empty intersection.
The limiting families are thus complete. A family of graphs
gives an actual graph since projection to the domain is
surjective and has zero kernel by dimensions and strict
increase. Equations between operators pass to the limit
because addition and composition of graphs use products,
linear equations and projections. In particular the maps
$u_s$ identify eventually equal sequences.

\proofstep{The limiting flags} For the flags take the limiting cuts first at rational
thresholds, then at each real threshold take the limit from
below through rationals. The cuts are nested, so these are
left-continuous flags. Lowering and preservation pass to
the limit by closedness, first on the original rational
cuts, then by left limits. Here the lowering amounts $t+3$
are integers. All our integrated quantities are limits of
the corresponding finite-system quantities. To verify this
without an interchange of limits, approximate the single
and double integrals on a fixed rational grid. Every grid
sum using the original rational cuts passes to the limit
termwise by construction. The errors are bounded by a constant
times the mesh, by monotonicity in each variable and the
common bounds on dimensions and jump points. The original
limiting rational cuts lie between the one-sided limits
of the resulting flags, which obey the same sum bounds.
This also works for arbitrary limiting coefficient
subspaces using their representatives.

Thus the mean and semistability assertions follow from
\eqref{eq:almostflags}. For distinct indices $s\ne t$, by the same estimate,
\[
 0\le\langle G_s^{(1)},G_t^{(2)}\rangle=b^{-2}\int B_{G_s}(G_t(u))\,du,
 \qquad B_{G_s}(G_t(u))\le0,
\]
the integral over the common interval $[-L,L]$, where $L=l+1$.
For any bounded flag $G$ on $H^b$ with the same bound and any
$U,U'\subseteq H^m$ in the family,
\begin{equation*}
             |B_G(U)-B_G(U')|\le Lb\,d_1(U,U').
\end{equation*}
Indeed, first let $U'\subseteq U$ and put
$\Delta=\delta(U)-\delta(U')$. By product additivity and
Lemma~\ref{c05:lem-d1}, for $W=G(v)^m$ we have
\[
 0\le\delta(W\cap U^b)-\delta(W\cap U'^b)
       =d_1(W\cap U^b,W\cap U'^b)
       \le d_1(U^b,U'^b)=b\Delta .
\]
Integrating over $[-L,L]$ and subtracting $Lb\Delta$ gives
$|B_G(U)-B_G(U')|\le Lb\Delta$. For arbitrary
$U,U'$ pass through $U\cap U'$, since
$d_1(U,U')=\big(\delta(U)-\delta(U\cap U')\big)+\big(\delta(U')-\delta(U\cap U')\big)$.

Thus $u\mapsto B_{G_s}(G_t(u))$ is left continuous. Its integral is
zero by the two opposite inequalities above. A negative value at any
$u\in(-L,L]$ would give a strictly negative integral on a left
neighborhood and hence on the whole interval. At and below $-L$ the
cut is full, with $B_{G_s}(H^b)=b\deg_{G_s}H^b=0$ by product
additivity and the zero mean of $G_s$. Above $L$
the cut is zero, again of bias zero.
\end{proof}

\subsection{Obtaining independent dimensions by conditioning}
\label{sec:conditioning}

\sectionopening{In this subsection, we refine the family of
Theorem~\ref{thm:exchangeable} by maximizing dimensions and conditioning on
subspaces. This gives an action of all permutations, countable supports and
the multiplicativity \eqref{eq:independent} for subspaces with disjoint
supports (Theorem~\ref{thm:conditioning}), which is used in
Section~\ref{sec:scales}. No measure of arithmetic height enters; only the
dimension functions constructed above enter the optimization.}

For $X\subseteq H^i$ and $Y\subseteq H^j$ put
\[
 X\boxtimes Y=\{v\in H^{i\times j}:\text{each column is in }X,
                              \ \text{each row is in }Y\}.
\]
A permutation of $\mathcal S$ acts on the families if it
gives dimension-preserving bijections of their subspace
lattices commuting with intersections and scalar images
and inverse images, with the usual composition law.
A countable set supports a subspace if every permutation
fixing this set pointwise fixes the subspace.

\begin{theorem}\label{thm:conditioning}
(Applying Theorem~\textup{(X)} of Section~\ref{sec:shortwords}.)
In Theorem~\ref{thm:exchangeable} one can further arrange that
all permutations act on the families, extending the actions
of the finite permutations, and every subspace has a
countable support. Each $G_s(t)$ and each graph of $u_s(a)$
is supported on $\{s\}$. Moreover
\begin{equation}\label{eq:independent}
       \delta(X\boxtimes Y)=\delta(X)\delta(Y)
            \quad\text{if $X,Y$ have disjoint supports}.
\end{equation}
For every $j\ge1$ there is a subspace $Q\subseteq H$ and
a linear isomorphism $Q^j\to H$ with graph in the family.
If a permutation fixes a countable set $R$ pointwise then
its action on any one subspace can be approximated in $d_1$
to arbitrary accuracy by an automorphism of $H$ whose graph
has a finite support disjoint from $R$.
\end{theorem}
\begin{proof}
\proofstep{The class of systems}
Keep all the conditions of Theorem~\ref{thm:exchangeable}
except the lower bound on the norm. For the optimization
keep the cuts only at rational numbers, nested and bounded
as before, without imposing left continuity yet. Use
integrals given by limits of rational grid sums, including
in the definition of semistability. Require unbiasedness
of every rational cut at a different index. A finite expression
for a subspace starts from these cuts, the graphs of
$u_s(a),\theta_\sigma$, and zero or full spaces, and uses
intersections and scalar images or inverse images. Products
can be written with intersections and inverse images under
projections. Attach to each expression the finite set of indices
it uses, including those moved by any finite permutation
in it. A reindexing of this set preserves the dimension
of the expression, since a finite permutation implementing the
reindexing acts by $\theta$ and its conjugation on the
operators. An invertible operator with graph in the family
acts isometrically on subspaces by exactness of the two
projections of the restricted graph.

Consider the set of vectors of dimensions of all finite
expressions, adjoining the common squared norm of the flags as
one further coordinate. It lies in a product of bounded
closed intervals, one for each prescribed expression and one for
the norm. This set is compact. Indeed, for a limit point
take an ultrafilter on realizable vectors tending to it
and choose a realizing system for each. Apply
Lemma~\ref{lem:limitingfamilies} with these choices.
Completeness can be ensured afterwards by a constant
ultrapower. This preserves all equations and inequalities
among the rational cuts. The integral conditions pass by
the uniform grid bounds of Theorem~\ref{thm:exchangeable}.
In particular semistability holds for every subspace of
the limiting family, since each such subspace has
representatives. For a common bound $L$ on the jump points use
\[
    \|G_s\|^2=L^2+\frac1b
                    \int_{-L}^L2t\,\delta(G_s(t))\,dt ,
\]
with the same uniform approximation on each mesh.
Thus the set is closed, hence compact.

First maximize the squared norm. Its maximum is at least
$D/100$ by Theorem~\ref{thm:exchangeable}. Next maximize the dimensions of all
expressions successively, ordered first by the number of
direct image operations, then by the size of the expression,
and then by any well-ordering within a given pair.
An inverse image is counted only in the expression size.
At each step maximize on the closed set of previous
maximizers. At a limit step take the intersection, nonempty
by compactness. Fix a system with the resulting vector.

\proofstep{Restriction and quotient}
Take a subspace $Y\subset H^m$ given by an expression with finite index set $J$, and
write $a=\delta(Y)$. Discard the indices in $J$. Every
remaining operator, using only indices outside $J$, acts
componentwise on $H^m$ preserving $Y$. Indeed, the
operator preserves all cuts at indices in $J$ and commutes
with every operator used in the expression for $Y$. It therefore
preserves the initial subspaces in that expression and then every
successive operation. Moreover $Y$ is unbiased for each
remaining flag. The initial subspaces are unbiased by
the graph observation and the different-index condition,
and unbiasedness is stable under the indicated operations.

Use $Y$ and $H^m/Y$ as new coefficient spaces, omitting
any branch of dimension zero. For each $j$ take the old
members $V\subseteq Y^j$ and the quotient subspaces $U$
whose full inverse images $\widetilde U$ are old members.
Their respective dimensions are
\[
 \delta_-(V)=\frac{\delta(V)}a,\qquad
 \delta_+(U)=\frac{\delta(\widetilde U)-ja}{m-a}.
\]
On restriction, scalar images and kernels are unchanged
and inverse images are intersected with the domain $Y^j$.
For a scalar $i\times j$ matrix write $F$
for its action on the old spaces with blocks of size $m$.
On the quotient, inverse images lift to inverse images.
The image of $U$ and the kernel on $U$ lift respectively to
$F\widetilde U+Y^i$ and $K=\widetilde U\cap F^{-1}(Y^i)$.
Since $FK=F\widetilde U\cap Y^i$, modularity and exactness give
\[
 \delta(F\widetilde U+Y^i)-ia
 =\delta(F\widetilde U)-\delta(FK)
 =\delta(\widetilde U)-\delta(K),
\]
the required exactness after division by $m-a$.
Both families are complete. They correspond to closed
intervals in the old family, and their metrics scale by
$1/a$ and $1/(m-a)$ since intersections lift to intersections
and the offsets cancel.

Write $G=G_s$ for a remaining flag. On $Y$ take
the cuts $G(t)^m\cap Y^b$, and on the quotient take the
images of $G(t)^m$. All remaining operators restrict or
descend, with graphs in the induced families. The lowering
bounds, algebraic identities and equivariance persist.
For a subspace $U\subseteq Y^j$ its new bias is
$B_G(U)/a$, using $U\subseteq H^{mj}$. For a subspace
of the quotient with inverse image $\widetilde U$ it is
\[
       \frac{B_G(\widetilde U)-B_G(Y^j)}{m-a}.
\]
Indeed, write $W_t=G(t)^{mj}$ and let $P$ be the quotient
on the array space with kernel $(Y^j)^b$. Then
\[
 P(W_t)\cap U^b=P(W_t\cap\widetilde U^b).
\]
The dimension of this image in the new family is
\[
 \frac{\delta(W_t\cap\widetilde U^b)
                 -\delta(W_t\cap(Y^j)^b)}{m-a}.
\]
Integrating and subtracting $Lb\delta_+(U)$ gives the
asserted bias. On restriction the intersection with $U^b$
already lies in $(Y^j)^b$, giving the first formula.
Because $B_G(Y^j)=0$, both new flags have zero mean and are
semistable. At a different index the cuts are still
unbiased. In the first case they are intersections of
unbiased spaces and in the second their inverse images are
sums of unbiased spaces. Thus both systems obey the required
conditions.

Reindex the remaining indices by a bijection
$\mathcal S\to\mathcal S\setminus J$ fixing any prescribed
finite set disjoint from $J$. The old dimensions of
expressions on the reindexed indices are unchanged by
finite permutation invariance. In particular the following
comparison applies simultaneously to every expression in the
original well-order. Use weights $a/m,1-a/m$ for the two
new systems. At each rational cut the weighted average of the
new dimensions equals the old dimension, by exactness on
$G(t)^m$ and $\delta(G(t)^m)=m\delta(G(t))$.
This identity holds also when a zero weight branch is
omitted. The squared norm formula above is affine in these
dimensions on each grid and hence in the limit.
Thus the averages give the maximum squared
norm and both positive weight systems are norm maximizers.

\proofstep{Maximization gives exact restriction}
We prove in the chosen order that both new systems have the
same dimension as the old one for each expression $X\subseteq H^i$.
At the same time we prove that their values as subspaces
are exactly the intersection of $X^m$ with $Y^i$ and the
projection of $X^m$ modulo $Y^i$, respectively, using the
reindexed indices for the old expression. In a zero weight branch
this latter assertion is automatic. By induction both new
dimensions are at most the old one, since all earlier
maximizations have been respected.

For initial expressions the descriptions of the subspaces are
exact by construction, including the graphs since the
operators preserve $Y$. Hence the weighted average of
dimensions is the old dimension and each positive weight
gives equality. For an intersection or inverse image,
restriction is exact and the quotient value contains the
projection of $X^m$. Thus the weighted average is at least
the old dimension. Equality is forced again, including
equality of the quotient spaces by strict increase of
dimension.

For a direct image $X=fU$, the two expressions $U$ and
$U\cap\ker f$ each have strictly fewer direct image
operations than $X$. Their dimensions therefore already
agree in all three systems. Exactness gives equality of
the dimensions for $X$. The quotient image is the image
of the projection. The restriction is contained in the
intersection of $X^m$ with $Y^i$, and equality follows
since there can be no loss in the weighted average. This
establishes both assertions by induction. In particular,
if the original indices for $X$ are disjoint from $J$,
choose the reindexing fixing them. The dimension in the
restriction is $\delta(X\boxtimes Y)/a$ for $a>0$.
This proves \eqref{eq:independent} for disjoint finite
expressions, also trivially when $a=0$.

\proofstep{Closure and permutations}
Pass to the $d_1$-closures, in each power $H^j$, of the
subspaces given by finite expressions. These remain complete families by continuity of
the operations. They contain the left limits through
rational thresholds, which we use for the final flags.
The integrals, lowering, and unbiasedness conditions persist
by the grid argument and continuity of bias. Reindexing
any expression by an arbitrary permutation can be carried out on
its finite indices by a finite permutation. This action
preserves distances between any two expressions by applying the
same finite permutation to their union of indices. It
therefore extends to the closures, preserving the operations
and the composition rule. Every element is supported on a
countable union of finite index sets, using any sequence
of approximating expressions.

Given disjoint countable supports $S,T$ of $X,Y$,
approximate each by a finite expression. Move the indices of
the first approximant outside $S$ to fresh indices off
$S\cup T$ by a permutation fixing $S$. This does not
change its distance to $X$. Now move the indices of the
second approximant outside $T$ to fresh indices avoiding
the first approximant, fixing $T$. The resulting expressions
use disjoint sets of indices, so continuity gives \eqref{eq:independent}.
Similarly if $\sigma$ fixes $R$ pointwise, its restriction
to the indices of a given approximant can be extended to
a finite permutation $\tau$ fixing $R$ pointwise, by
completing the finite partial bijection outside $R$.
Then $\theta_\tau$ implements the desired action on the
approximant. Its graph is supported outside $R$, since
conjugation by a permutation fixing the moved indices
leaves $\tau$ unchanged. The error on the given subspace
is bounded by twice its distance to the approximant.

Finally for fixed $j$ and $m\ge j$ use $j$ by $j$ matrix
units repeated $m!/j$ times inside $M_{m!}(k)$, and use
arbitrary entries for $m<j$. Applying $u_s$ gives actual
matrix units $e_{ik}$ on $H$ summing on the diagonal to
the identity, since all the equations hold eventually.
Their graphs and images are in the family. For
$Q=e_{11}H$ the map
$(v_i)\mapsto\sum_i e_{i1}v_i$ has inverse
$v\mapsto(e_{1i}v)_i$. Its graph is obtained from the
given graphs by intersections and scalar projections.
\end{proof}

\section{Separating flags at all large sizes}\label{sec:scales}

\sectionopening{In this section, we keep a single family of subspaces while
the number of positions grows, and prove the separation estimate of
Theorem~\ref{thm:separating}. Subsection~\ref{sec:splitting} records the
support properties of the families of Theorem~\ref{thm:conditioning}
(Section~\ref{sec:conditioning}), the absorption of unused coordinates and
the splitting of chains (Lemmas~\ref{lem:fresh}, \ref{lem:complement}
and~\ref{c06:lem-chain}). Subsection~\ref{c06:dyadic} bounds the exchange
displacements of initial segments of positions (Lemma~\ref{lem:prefix}) and
gives flags at all dyadic sizes (Proposition~\ref{prop:allsizes});
Subsection~\ref{c06:truncation} bounds the effect of truncating the jump
points (Lemma~\ref{lem:cutoff}); Subsection~\ref{c06:auxiliary} proves
Theorem~\ref{thm:separating}, which is used in Section~\ref{sec:width}.}

On restricting the positions, the unused coordinates have to be
absorbed back into the same coefficient space (by \eqref{eq:absorb}),
and the absolute bound on the jump points after centering may depend
badly on the number of positions (Lemma~\ref{lem:cutoff}). The existence of such families uses
Theorem~\textup{(X)} of Section~\ref{sec:shortwords} via Theorem~\ref{thm:conditioning}; the lemmas of
this section are statements about any such family.

\subsection{Moving and splitting subspaces}\label{sec:splitting}

\sectionopening{In this subsection, we list the three support properties
of the complete families of Theorem~\ref{thm:conditioning}, prove that
operators with disjoint supports preserve subspaces and that unused
coordinates can be absorbed (Lemma~\ref{lem:fresh}), pass these properties
to ultrafilter limits with complements (Lemma~\ref{lem:complement}), and
split finite chains of subspaces (Lemma~\ref{c06:lem-chain}). These facts
are used in Subsections~\ref{c06:dyadic}--\ref{c06:auxiliary} and in
Sections~\ref{sec:hallflags}--\ref{sec:diagrams}.}

Throughout this section take the countable field $k$ of
Section~\ref{sec:addrank} and a fixed uncountable set of
indices $\mathcal S$. Use complete families as in
Theorem~\ref{thm:conditioning}, retaining the following
properties independently of the choice of flags.
\begin{enumerate}
\item Permutations act on the subspace families, each subspace
has countable support and \eqref{eq:independent} holds.
\item At any one index there are the operators $u_s(a)$ of
Theorem~\ref{thm:exchangeable} with their algebra relations,
graphs supported at that index and equivariance of graphs
under permutations.
\item For every countable $R$, every permutation fixing $R$
pointwise, every subspace and every positive tolerance, the
action on that subspace can be approximated within the
tolerance by an automorphism acting coordinatewise, whose
graph is in the family and has a countable support disjoint
from $R$.
\end{enumerate}
We call these the three support properties. They involve
only the subspaces and dimensions. The permutation action
itself need not be an action on individual vectors.

\begin{lemma}\label{lem:fresh}
Let $X\subset H^m$ be in such a family and $s$ be outside a
support of $X$.
\begin{enumerate}
\item Every endomorphism with graph supported at $s$
preserves $X$ under coordinatewise action.
\item Given $j\ge1$, use the matrix units at $s$ in
Theorem~\ref{thm:conditioning} and $Q=e_{11}H$. For
$X\subseteq H^{j\times b}$ with $m=jb$ the replacement
\begin{equation}\label{eq:absorb}
      X\longmapsto
       \left\{\left(\sum_{i=1}^j e_{i1}v_{ih}\right)_{h=1}^b:
                  v\in X\cap Q^{j\times b}\right\}
                       \subseteq H^b
\end{equation}
divides dimension by $j$. On subspaces with a common
support avoiding $s$ it commutes with intersections,
repetitions, and all scalar images and inverse images
on the $b$ coordinates.
\item There is a subspace of $H$ supported at $s$ of
any prescribed dimension in $[0,1]$.
\end{enumerate}
\end{lemma}
\begin{proof}
For an endomorphism $T$ with the indicated graph,
$X\boxtimes\operatorname{graph}(T)$ projects injectively
into $X$, with image $X_T=\{x\in X:Tx\in X\}$, and
\[
   \delta(X_T)=\delta\big(X\boxtimes\operatorname{graph}(T)\big)=\delta(X)
\]
by \eqref{eq:independent}. Strict increase of dimension gives
$X_T=X$, that is, $TX\subseteq X$.

For the second, $\delta(Q)=1/j$ by the matrix units.
Intersection with $Q^{j\times b}$ is the product in
\eqref{eq:independent} with $Q$, and the displayed sum is
an isomorphism on the full power of $Q$. All subspaces
involved are in the family by use of the graphs. The
intersection is also the image of $X$ under the diagonal
action of $e_{11}$ by the first assertion. A scalar image
therefore commutes with this operation, and inverse images
on the restricted powers of $Q$ commute by the definition.
Intersections and repetitions are immediate, and the
isomorphism on the powers of $Q$ commutes with all these
operations. In particular if $X$ is the repetition $U^j$
then its replacement is $U$. Indeed a support of $U^j$
supports $U$ by projection. Both $e_{i1}$ and $e_{1i}$
therefore preserve $U$, so the sum in \eqref{eq:absorb}
takes values in $U$ and its inverse $u\mapsto(e_{1i}u)_i$
takes values in $U^j\cap Q^{j\times b}$.

For $0\le x\le1$ use $u_s$ of the sequence of projections
on the first $\lfloor x m!\rfloor$ entries. For a rational
$x$ the image has dimension $x$ by grouping the coordinates
for all sufficiently large $m$ into equal consecutive blocks
and using the corresponding matrix units. For general $x$
the images are nested as $x$ increases, so the rational
values determine all dimensions.
\end{proof}

\begin{lemma}\label{lem:complement}
A limit of such systems along a free ultrafilter on
$\mathbb N$ over the same $k,\mathcal S$ again has the three
support properties. In the third property a single
automorphism in the limiting family can implement the
permutation \emph{exactly} on any prescribed countable
family of subspaces, retaining the required restriction on
the support of its graph. In addition every subspace of
$H$ in the limiting family has a complement in the family.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:limitingfamilies} and the componentwise
permutation actions. The union of countably many supports of
representatives is a support in the limit. To check the
product formula, take limiting subspaces $X,Y$ with disjoint
supports $S,T$. Let $A,B$ be the respective unions of supports
of representatives. Since $\mathcal S$ is uncountable, choose
disjoint copies of $A\setminus S$ and $B\setminus T$ outside
$A\cup B\cup S\cup T$. Swap each difference with its copy,
using one permutation per sequence at all coordinates.
These permutations fix $S$ and $T$ respectively, so the
limit classes are unchanged. The new supports lie in the
union of $S$ with the first copy and the union of $T$ with
the second copy, respectively, and are disjoint at every
coordinate. Now apply \eqref{eq:independent}
coordinatewise. The graphs at single indices pass to the
limit as in Theorem~\ref{thm:exchangeable}. For the third
property represent every subspace of the countable family
by a sequence. At coordinate $j\ge1$ use the given
permutation and the same prescribed set $R$ in the third
property. Choose an approximating automorphism with error
less than $1/j$ on the external direct sum of the first $j$
entries there, using all entries if there are fewer.
The action commutes with products, which are intersections
of inverse images under projections. Since intersections
of products are computed componentwise and dimensions add,
the direct sum error in $d_1$ is the sum of the individual
errors. Thus each fixed entry has limiting error zero.
For the limiting graph both coordinate projections have
full image and zero kernel, since these image and kernel
dimensions pass to the limit and dimension is strictly
increasing. Hence the graph defines an automorphism.
The union of the supports chosen for the approximating
graphs is countable, supports the limiting graph and avoids $R$. Images of subspaces under the automorphism are
computed by intersecting with the graph and projecting.
These operations pass to the limit, proving the exact
assertion.

We prove an approximate complement assertion in each
original system. Given $X\subset H$ of dimension $x$,
choose $C$ of dimension $1-x$ by Lemma~\ref{lem:fresh}.
Write
\[
    A=X\cap C,\qquad a=\delta(A),\qquad
    B=X+C,\qquad \delta(B)=1-a.
\]
For $\eta>0$ choose an automorphism $T$ such that
$T^{-1}B$ is within $\eta$ in $d_1$ of a translate of $B$
with support disjoint from that of $A$. This uses the third
property with $R$ empty, followed by inversion. Then
\[
       \delta(A\cap T^{-1}B)\le a(1-a)+\eta
\]
by independence and nonexpansion of intersection. In $H^2$
replace $C^2$ by
\[
         U=\{(u,v+Tu):u,v\in C\}.
\]
The shear $(u,v)\mapsto(u,w)$ is defined by
$(u,w-v)\in\operatorname{graph}(T)$. Hence its graph belongs
to the family, and exactness on the two projections of the
restricted graph gives $\delta(U)=2(1-x)$.
Projection of $U\cap X^2$ to its first coordinate has
kernel of dimension $a$ and image contained in
$A\cap T^{-1}B$. Use \eqref{eq:absorb} with $j=2,b=1$ at
a fresh index for $X^2,U$. This sends $X^2$ to $X$ and
$U$ to $C'$ of dimension $1-x$, with
\[
          \delta(X\cap C')\le a-\tfrac12 a^2+\tfrac12\eta .
\]
Starting with $C_0=C$, write $a_n=\delta(X\cap C_n)$.
If $a_n=0$ keep $C_n$ thereafter. Otherwise take
$\eta=a_n^2/2$ in the preceding construction to obtain
$a_{n+1}\le a_n(1-a_n/4)$. While $a_{n+1}>0$ this yields
\[
 \frac1{a_{n+1}}\ge\frac1{a_n}+\frac1{4-a_n}
                  \ge\frac1{a_n}+\frac14 .
\]
Thus $a_n\le4/(4+n)$ in all cases since $a_0\le1$.
At coordinate $j$ of a representing sequence perform $j$
steps. The intersection dimensions tend to zero along the
ultrafilter since it contains every tail of $\mathbb N$.
In the limit $X$ and the limiting complement $C$ satisfy
$\delta(X\cap C)=0$ and $\delta(X+C)=1$, hence $X\cap C=0$ and
$X+C=H$.
\end{proof}

\begin{lemma}\label{c06:lem-chain}
In a limit as in Lemma~\ref{lem:complement}, let $R_j$ be a finite
decreasing chain in the family from $H$ to zero, and let $C_j$ be a
complement of $R_{j+1}$ in $H$ in the family. Then
$R_j=R_{j+1}\oplus(R_j\cap C_j)$, and the addition of these summands
identifies $\bigoplus_j R_j/R_{j+1}$ with $H$, preserving dimensions.
Every subspace in the family on $H$ pulls back to one in the quotient
families of Proposition~\ref{prop:grading}.
\end{lemma}
\begin{proof}
The complements $C_j$ exist by Lemma~\ref{lem:complement}. Then
$R_j=R_{j+1}\oplus(R_j\cap C_j)$ by the modular identity.
The addition of these summands identifies
$\bigoplus_j R_j/R_{j+1}$ with $H$. Both directions on
subspaces are given by the relations
$v_j-w_j\in R_{j+1}$, $v_j\in R_j$, $w_j\in R_j\cap C_j$
and $w=\sum_j w_j$. These use only intersections and
scalar images and inverse images in the original family.
Thus the identification preserves dimensions, and every
subspace in the family on $H$ pulls back to one in the
quotient families of Proposition~\ref{prop:grading}.
\end{proof}

\subsection{Exchanges of initial segments}\label{c06:dyadic}

\sectionopening{In this subsection, we bound the displacement $D[h](F)$
of the exchange of the first $h$ positions under the conditions
\eqref{eq:regular} (Lemma~\ref{lem:prefix}), using commuting involutions as
in Theorem~\ref{thm:register}, and produce semistable flags at all dyadic
sizes with large exchange displacement (Proposition~\ref{prop:allsizes}).
Both results are used in Subsections~\ref{c06:truncation}
and~\ref{c06:auxiliary}.}

Use $q$ positions numbered $0,\ldots,q-1$. Write $D[h]$
for $D_{\{0,\ldots,h-1\}}$ and $p_i$ for the permutation
interchanging the first two consecutive blocks of $2^i$
positions, whenever $2^{i+1}\le q$. Permuting positions
acts on the coordinate tuples and hence on flags. Suppose
for a constant $W>0$ that
\begin{equation}\label{eq:regular}
 \begin{split}
 &\text{each matrix unit on position zero lowers $F$ by at
 most $W$,}\\
 &p_i\text{ lowers $F$ by at most }(i+1)W.
 \end{split}
\end{equation}
As usual $F$ is bounded. The matrix exchanging position
zero with its copy on a second factor is a sum of
$E_{ab}\otimes E_{ba}$ on those two positions. Each summand
lowers the repeated flag by at most $W$, and the sum does
as well. This exchange and the $p_i$ are involutions. If
such an involution $g$ lowers the (repeated) flag $F$ by at most $w$, then
\[
   gF(t)\subseteq F(t-w),\qquad F(t)=g\big(gF(t)\big)\subseteq gF(t-w)
   \qquad(t\in\R),
\]
and the joint jump points $(u,v)$ of $(F,gF)$ satisfy $|u-v|\le w$
almost surely; in particular $d(F,gF)\le w$. Indeed, by the quadrant
formula the event $\{u\ge t>v+w\}$ or $\{v\ge t>u+w\}$ has probability
zero for each rational $t$; take the union over rational $t$.

\begin{lemma}\label{lem:prefix}
Let $q\ge1$ and let $F$ be a bounded flag satisfying
\eqref{eq:regular}. More generally, it suffices that for some
$W\ge0$ one has
\[
 D[1](F)\le W,\qquad d(F,p_iF)\le(i+1)W
 \quad(i\ge0,\ 2^{i+1}\le q).
\]
Put
\[
      M_0=1+2\sum_{i\ge0}(i+1)2^{-i/2}.
\]
For integers $0\le a\le b$ with $2^b\le q$,
\begin{align}
     \frac{D[2^b](F)}{\sqrt{2^b}}
       &\le\frac{D[2^a](F)}{\sqrt{2^a}}+
                   2W\sum_{i=a}^{b-1}(i+1)2^{-i/2},
                   \label{eq:dyad}\\
     D[2^a](F)&\le M_0 W\sqrt{2^a}.\notag
\end{align}
When $q$ is a power of two there is an absolute $M_1$ with
$D[h](F)\le M_1W\sqrt h$ for $0\le h\le q$.
\end{lemma}
\begin{proof}
The preceding lowering argument gives the two displacement
bounds under \eqref{eq:regular}. We now use only those bounds.
Fix $i$ with $2^{i+1}\le q$ and let $P_i$ act by $p_i$ on
both factors. Since the second action permutes repeated copies
and repetition scales the intersection dimensions and the
ambient dimension by the same factor,
\[
 d(\widehat F,P_i\widehat F)=d(F,p_iF).
\]
For $1\le r\le2^i$ let $A=[0,r)$ and $B=[2^i,2^i+r)$
denote intervals of integer positions. Then
$\sigma_B=P_i\sigma_A P_i^{-1}$. By isometry and the triangle
inequality,
\[
 D_B(F)=d(P_i^{-1}\widehat F,\sigma_A P_i^{-1}\widehat F)
       \le D[r](F)+2d(F,p_iF).
\]
The exchanges on $[0,2^i)$ and $B$ commute and their product
exchanges $[0,2^i+r)$. Thus \eqref{eq:involutions} gives
\[
 D[2^i+r](F)^2\le D[2^i](F)^2+
                 \big(D[r](F)+2d(F,p_iF)\big)^2 .
\]
For $r=2^i$ this gives
\[
 D[2^{i+1}](F)\le\sqrt2\big(D[2^i](F)+2d(F,p_iF)\big).
\]
Divide by $\sqrt{2^{i+1}}$ and use $d(F,p_iF)\le(i+1)W$:
\[
  \frac{D[2^{i+1}](F)}{\sqrt{2^{i+1}}}\le
    \frac{D[2^i](F)}{\sqrt{2^i}}+2(i+1)W2^{-i/2}.
\]
Summing over $a\le i<b$ gives \eqref{eq:dyad}. Taking $0$ and $a$ in
place of $a$ and $b$, and $D[1](F)\le W$, gives
$D[2^a](F)/\sqrt{2^a}\le W\big(1+2\sum_{i\ge0}(i+1)2^{-i/2}\big)=M_0W$. For a strictly intermediate size
$2^i<h<2^{i+1}$ with $q$ a power of two we have $2^{i+1}\le q$.
Take $r=h-2^i$ in the same squared bound and use
$\sqrt{x^2+y^2}\le x+y$ for $x,y\ge0$ to get
\[
    D[h](F)\le D[2^i](F)+D[h-2^i](F)+2(i+1)W .
\]
Iterate over the binary digits of $h$. The contribution of digit
$i$ is at most $(M_0+2S)W2^{i/2}$ for
$S=\sum_{j\ge0}(j+1)2^{-j/2}$. Sum the geometric progression
downwards from the leading digit. This gives
$M_1=(M_0+2S)/(1-2^{-1/2})$, including $h=0$ trivially.
\end{proof}

\begin{proposition}\label{prop:allsizes}
(Applying Theorem~\textup{(X)} of Section~\ref{sec:shortwords}.)
For each $i\ge0$ prescribe a family of at most $r$ matrices
on $2^{i+1}$ positions with integer entries, with $r$ fixed.
There exist a single family with the three support properties
and constants $c>0$ (depending only on $c_{\rm X}$) and $W>0$ (depending only on $r$) such that for
every sufficiently large $a$ there is a bounded semistable
mean-zero flag $F_a$ on $2^a$ positions with
\begin{equation}\label{eq:allsizes}
    D_{\rm all}(F_a)\ge c\sqrt{2^a}.
\end{equation}
It satisfies \eqref{eq:regular} and every prescribed matrix
at level $i<a$ on the initial $2^{i+1}$ positions lowers
it by at most $(i+1)W$.
\end{proposition}
\begin{proof}
\proofstep{The flag $Y$} First take an arbitrarily large integer $b$. Use
Theorem~\ref{thm:conditioning} with $n=2^b$, choosing
$\mathcal S$ fixed throughout. For each $i\ge0$ fill the slots
$t=(r+5)i+d$, $0\le d\le r+4$, of the sequence in order
with the four matrix units on position zero, $p_i$ and the
$r$ prescribed matrices on the initial block. Use identities
when a matrix is absent or does not fit. Since
\[
 t+3\le (r+5)(i+1)+2\le(r+8)(i+1),
\]
we may take $W=r+8$, using the slots for $i=0$ for the
first-position units. Use one of the resulting flags $Y=G_s$. It satisfies
\eqref{eq:regular} and
\[
    D[2^b](Y)\ge c_0\sqrt{2^b},
                 \qquad c_0=\sqrt{c_1}/10=c_{\rm X}^{3/2}/80 .
\]
Indeed $D[2^b](Y)=D_{\rm all}(Y)$, semistability gives
$D_{\rm all}(Y)^2\ge2\|Y\|^2$, and the norm bound with $n=2^b$ gives
$\|Y\|^2\ge D/100=c_1 2^b/100$, so $D_{\rm all}(Y)^2\ge c_12^b/50\ge c_0^22^b$. Choose $a_0$ independently of $b$ so that
$2^{a_0}\ge n_0$ and
$2W\sum_{i\ge a_0}(i+1)2^{-i/2}\le c_0/2$.
Restrict to $b\ge a_0$. Then
\eqref{eq:dyad} gives
\[
    D[2^a](Y)\ge (c_0/2)\sqrt{2^a}
                          \qquad(a_0\le a\le b).
\]
Take a constant ultrapower as in Lemma~\ref{lem:complement},
retaining the cuts of $Y$ and hence their laws and bounds.
All coefficients used for this $b$ will now belong to this
same enlarged family.

\proofstep{Absorbing the unused positions} Fix $a$ in the displayed range. With $m=2^{2^a}$ retain
the first $2^a$ positions, and regard the other positions as
indexing $j=2^{2^b-2^a}$ copies of their $m$ coordinates.
Apply \eqref{eq:absorb} to all cuts of $Y$, using a fresh
index. A common countable support exists by taking the
union for rational cuts and using left continuity. The
resulting flag $Z$ on $H^m$ has the same lowering bounds
for operators on the retained positions. Repetition and
exchange of these positions use only scalar operations on
the retained indices. For each pair of thresholds the intersection defining
the joint upper quadrant on the two copies of $Y$ repeats
$j$ times over the unused positions of the second factor.
Removing these copies divides both its dimension and the
ambient dimension by $j$. The remaining array has $j$
rows of $m^2$ coordinates, indexed by the unused positions
of the first factor. By \eqref{eq:absorb}, absorption
commutes with the intersection, repetition and permutation
on the retained coordinates, and divides both dimensions by
$j$ once more. The resulting normalized quadrant is thus
unchanged, proving $D_{\rm all}(Z)=D[2^a](Y)$.
Every matrix unit on these $2^a$ positions lowers $Z$ by a
bound $l_a$ independent of $b$. In fact each position can
be reached from zero by the $p_i$, $i<a$, by using the
nonzero binary digits of the position in increasing order.
Conjugate the first-position units by such words, and
multiply one unit per position. We can take
\[
            l_a=2^a W\big(1+a(a+1)\big).
\]

\proofstep{Rounding} Let $A^m$ be the nearest repeated flag of
Proposition~\ref{prop:projection}. It has the mean of $Z$,
and their cuts are within shifts $l_a$. Since $A^m$ is
fixed under exchange after repetition,
\[
       e=d(Z,A^m)^2\ge \tfrac14 D_{\rm all}(Z)^2.
\]
Apply the rounding argument of Proposition~\ref{prop:grading}
to this single flag and its exact minimizer. For a mesh $\eta\in(0,1)$
the unbiased rounding of $A$ gives
$\mathbb E\,d(Z,R^m)^2\le e+\eta^2$ since $A$ minimizes
exactly. Fix a realization with $d(Z,R^m)^2\le e+\eta^2$.
Grade by its cuts and identify the resulting coefficient
space with $H$ by the splitting of
Lemma~\ref{c06:lem-chain}. In detail, on the summand for
$R_d/R_{d+1}$ take the image of $Z(t+d\eta)\cap R_d^m$,
represented in $(R_d\cap C_d)^m$. All the indicated scalar
operators on positions act identically on the coefficient
summands. This preserves their lowering bounds. Denote
the resulting flag by $V_{a,b}$. The degree computation in
Proposition~\ref{prop:grading} gives
\[
 \begin{split}
 &\text{jump points in }[-l_a-1,l_a+1],\qquad
                  \|V_{a,b}\|^2\ge e,\\
 &|\deg_{V_{a,b}}H^m|\le m\eta,\qquad
       \deg_{V_{a,b}} U^m\le m\eta\quad\text{for every }U\subset H
                        \text{ in the family}.
 \end{split}
\]
Indeed, pull $U$ back by the splitting and let $U_d$ be the
projection onto grade $d$ of the part in grades $\le d$.
This applies even when $U$ depends on the complements.
With $R'$ formed from the inverse images of the $U_d$ as
in Proposition~\ref{prop:grading}, one has
\[
 -\eta^2\le d(Z,(R')^m)^2-d(Z,R^m)^2
 =\eta^2\delta(U)-\frac{2\eta}{m}
   \deg_{V_{a,b}}\left(\bigoplus_d U_d\right)^m .
\]
The degree of $U^m$ is at most that of the graded subspace
by successive projections, hence at most
$m\eta(1+\delta(U))/2\le m\eta$.

\proofstep{The limit} Take $\eta=1/(b+2)$. For $a>b$ set
$V_{a,b}$ equal to the flag with all jumps zero. Use one
free ultrafilter on the integers $b\ge a_0$ and take the
limit of the enlarged families by Lemma~\ref{lem:complement}.
For every fixed $a\ge a_0$ the same ultrafilter contains
the tail $b\ge a$, and $m\eta=2^{2^a}/(b+2)$ tends to zero
on that tail. No uniform convergence in $a$ is required.
Use rational cuts and left limits as in
Theorem~\ref{thm:exchangeable}. The bounds $l_a+1$ are fixed
in this limit for each $a$, so moments, degree bounds for all
subspaces and lowering pass by the same uniform mesh argument.
The resulting $F_a$ is semistable of mean zero and
$\|F_a\|\ge(c_0/4)\sqrt{2^a}$. Thus
\eqref{eq:allsizes} holds with $c=c_0/4$ by the
opposite-coordinate pairing inequality.
\end{proof}

\subsection{Truncating to a common interval of jump points}\label{c06:truncation}

\sectionopening{In this subsection, we truncate the jump points of a flag
to an interval $[-A,A]$ and bound the distance moved for flags satisfying
\eqref{eq:regular} (Lemma~\ref{lem:cutoff}), using Lemma~\ref{lem:prefix}
and the metric inequality \eqref{eq:metriccs} (Lemma~\ref{c06b:lem-metriccs}). The truncation is applied in
Subsection~\ref{c06:auxiliary}.}

For a bounded flag $F$ and $A>0$ let $F^{[A]}$ be the flag
obtained by truncating the jump points to $[-A,A]$. More
generally a continuous nondecreasing function of the jump points
gives a flag by taking the corresponding upper cuts. For
a pair of such transformations of a pair of flags the
joint law is the corresponding image of the old law, by
the quadrant formula. In particular
$d(F^{[A]},G^{[A]})\le d(F,G)$.

\begin{lemma}\label{c06b:lem-metriccs}
For four flags $U,V,J,O$,
\begin{equation}\label{eq:metriccs}
 d(U,J)^2+d(V,O)^2-d(V,J)^2-d(U,O)^2
                    \le 2d(U,V)d(J,O).
\end{equation}
\end{lemma}
\begin{proof}
It suffices by rounding to
consider finite flags. The quadrilateral inequality first bounds its left side by $d(U,V)^2+d(J,O)^2$.
Subdivide the pair $U,V$ into $m$ equal steps and $J,O$
into $n$ equal steps using interpolation
\eqref{eq:interpolation}. The intermediate distances are
the corresponding fractions by the upper bounds to the
endpoints and the triangle inequality, using successive
interpolation towards the final endpoint. Sum the
quadrilateral bounds over the $mn$ rectangles. The left
sides telescope, and the right side is
$(n/m)d(U,V)^2+(m/n)d(J,O)^2$. Taking the infimum over
positive rational ratios proves the result, also when a
distance is zero.
\end{proof}

\begin{lemma}\label{lem:cutoff}
Put $q=2^a$ and $C=M_0W$. Let $F$ be a bounded semistable
mean-zero flag on $q$ positions satisfying \eqref{eq:regular}.
For a jump point $u$ with the law of $F$ we have
\[
 M_4:=\mathbb E u^4\le \tfrac94 C^4 q^2,\qquad
 d(F,F^{[A]})^2\le
 \min\left\{\frac{C^2q}{2},\frac{9C^4q^2}{64A^2}\right\}
 \qquad(A>0).
\]
\end{lemma}
\begin{proof}
\proofstep{Pairing across the two factors}
Write $m=2^q$. For any bounded flag $Z$ on the same
coordinates, choose a common bound $L$ for the absolute jump
points. By the quadrant formula and the zero mean of $F$,
\[
 \langle Z^{(1)},F^{(2)}\rangle
 =m^{-2}\int_{-L}^L B_F(Z(t))\,dt\le0
\]
by Lemma~\ref{c05:lem-bias}. No semistability or centering
of $Z$ is needed. Apply \eqref{eq:metriccs} in the order
$(Z^{(1)},Z^{(2)},F^{(2)},F^{(1)})$. Swapping factors
identifies the two positive terms and the two negative
terms. Expanding the distances therefore gives
\[
 4\langle Z,F\rangle
 \le 4\big(\langle Z,F\rangle-\langle Z^{(1)},F^{(2)}\rangle\big)
 \le 2D_{\rm all}(Z)D_{\rm all}(F).
\]
With $Z=F$ this gives $2\|F\|^2\le D_{\rm all}(F)^2\le C^2q$
by Lemma~\ref{lem:prefix}.

\proofstep{The cubic transformation}
Now let $Z$ have jumps $u^3$ obtained from $F$ by the
increasing cubic function, so $\langle Z,F\rangle=M_4$.
For the first-position exchange after repetition and for each
$p_i$, the joint jumps $u,v$ of the original and transformed
copies of $F$ have equal marginal laws and satisfy $|u-v|\le w$
with $w=W$ and $w=(i+1)W$, respectively, by \eqref{eq:regular}.
Cubing commutes with repetition and these permutations.
Since
\[
 (u^2+uv+v^2)^2\le\tfrac94(u^2+v^2)^2
                   \le\tfrac92(u^4+v^4),
 \qquad
 \mathbb E|u^3-v^3|^2\le9w^2M_4,
\]
Lemma~\ref{lem:prefix} in its displacement form applies to
$Z$ with constant $3W\sqrt{M_4}$. Consequently
\[
 M_4\le\tfrac12 D_{\rm all}(Z)D_{\rm all}(F)
 \le\tfrac32 C^2q\sqrt{M_4}.
\]
Dividing by $\sqrt{M_4}$ (trivial if $M_4=0$) gives the fourth-moment bound.

Finally $4A(x-A)\le x^2$ for $x\ge A$ by $(x-2A)^2\ge0$.
Thus $d(F,F^{[A]})^2=\mathbb E(|u|-A)_+^2$ is at most
both $\|F\|^2$ and $M_4/(16A^2)$. Their stated upper bounds
also give $3C^3q^{3/2}/(8\sqrt2\,A)$ by the geometric mean.
\end{proof}

\subsection{Adding auxiliary positions}\label{c06:auxiliary}

\sectionopening{In this subsection, we define the displacement
$\operatorname{mov}(V,g)$ of a flag by a matrix acting also on auxiliary
positions, and prove Theorem~\ref{thm:separating} by combining
Proposition~\ref{prop:allsizes}, Lemmas~\ref{lem:prefix}
and~\ref{lem:cutoff} and the absorption \eqref{eq:absorb}.
Theorem~\ref{thm:separating} is the form of Theorem~\textup{(X)} used in
Section~\ref{sec:width}.}

For a flag $V$ on tuples indexed by a set $A$ and a matrix $g$
on tuples indexed by $B\sqcup A$, with $g$ invertible, put
\[
        \operatorname{mov}(V,g)=d(V^{(A)},g V^{(A)}),
\]
where $V^{(A)}$ imposes $V$ on $A$ for each assignment on
$B$. Coordinate sets in this notation may be renamed by
bijections.

\begin{theorem}\label{thm:separating}
(Applying Theorem~\textup{(X)} of Section~\ref{sec:shortwords}.)
Fix $r\ge1$. For each $i\ge0$ put $q=2^i$. Prescribe at
most $r$ matrices $g$ with integer entries and determinant $\pm1$ on tuples indexed by
$B_g\sqcup A$, where $|A|=q$, $h_g=|B_g|\le q$. There
is a single complete family over $k$ satisfying the three
support properties and there are constants $\gamma>0$ and
$C_1>0$ depending only on $r$ and $c_{\rm X}$ with the following property.
For every sufficiently large $i$ one can choose a flag
$V_i$ on $H^{K_A}$ with jump points in $[-1,1]$ such that
\begin{equation}\label{eq:separating}
   D_{\rm all}(V_i)\ge\gamma,\qquad
   \operatorname{mov}(V_i,g)
         \le C_1\,\frac{\sqrt{h_g}+i+1}{\sqrt q}
          \quad\text{for every prescribed }g .
\end{equation}
\end{theorem}
\begin{proof}
\proofstep{The flag $J$} At level $i$ use the last $q$ of the $2q$ positions for $A$
and the first $h_g$ for $B_g$. Extend each $g$ and $g^{-1}$
by the identity on unused positions. These are integer matrices, since $\det g=\pm1$. Apply
Proposition~\ref{prop:allsizes} to these families with bound
$2r$. Write $F=F_{i+1}$ at size $2q$. Let $A'$ be the
first $q$ positions. Conjugation by $p_i$ gives
$D_{A'}(F)\le D_A(F)+2(i+1)W$, as in the proof of
Lemma~\ref{lem:prefix}. The two exchanges commute, so
\eqref{eq:involutions} gives
\[
 2c^2q\le D_{\rm all}(F)^2\le D_A(F)^2+D_{A'}(F)^2
       \le 2\big(D_A(F)+2(i+1)W\big)^2.
\]
Hence $D_A(F)\ge c\sqrt q-2(i+1)W\ge(c/2)\sqrt q$ for large $i$.
Take $K=6(M_0W)^2/c$.
Lemma~\ref{lem:cutoff} at size $2q$ gives
\[
    J=F^{[K\sqrt q]},\qquad
    d(F,J)^2\le \frac{9(M_0W)^4 q}{16K^2}\le c^2 q/64.
\]
Since $|D_A(F)-D_A(J)|\le2d(F,J)$,
\[
   D_A(J)\ge D_A(F)-2d(F,J)\ge\tfrac c2\sqrt q-\tfrac c4\sqrt q
        =\tfrac c4\sqrt q .
\]

\proofstep{The displacement by $g$} Choose one index outside a common
countable support of the rational cuts of $J$, hence of all
its cuts by left continuity. Use \eqref{eq:absorb} with
$j=2^q$ to absorb the $A'$ positions of $J$ there, obtaining
$Y$ on $H^{K_A}$. As in Proposition~\ref{prop:allsizes},
$D_{\rm all}(Y)=D_A(J)$.

For each prescribed $g$, repeat $J$ over a new set $B$ of
$h_g$ positions to give a flag $J_B$. Let $g_B$ act on
$B\sqcup A$, using the chosen identification with $B_g\sqcup A$.
It acts independently of $A'$. Thus absorption at the same
index commutes with $g_B$, repetition over $B$ and intersection
of cuts. Both the intersection dimensions in the quadrant
formula and the ambient dimension are divided by $j$, giving
\[
 \operatorname{mov}(Y,g)=d(J_B,g_BJ_B).
\]
Estimate the right side before absorption. Let $T$ exchange
$B$ with the first $h_g$ positions of $A'$ in the chosen
order. Then $Tg_BT$ is the prescribed extension repeated
over $B$, and $d(J_B,TJ_B)=D[h_g](J)$ since the remaining
positions of a second full factor merely repeat the flag.
For $h_g=0$ this is the identity exchange, and for $h_g=q$
it exchanges all of $A'$ with $B$, still fixing $A$.

On the analogous repetition of $F$, the extension and its
inverse lower by at most $(i+1)W$. The two resulting cut
inclusions bound the absolute difference of the joint jumps
by $(i+1)W$. Truncation commutes with these invertible actions
and contracts distance, so $d(J_B,Tg_BTJ_B)\le(i+1)W$.
Likewise $D[h_g](J)\le D[h_g](F)$. By the triangle inequality
and Lemma~\ref{lem:prefix} at size $2q$,
\[
 \operatorname{mov}(Y,g)
 \le 2d(J_B,TJ_B)+d(J_B,Tg_BTJ_B)
 \le 2M_1W\sqrt{h_g}+(i+1)W .
\]
Absorption preserves the jump law by normalized dimension
scaling. Dividing the jumps of $Y$ by $K\sqrt q$ therefore
gives a flag $V_i$ with jumps in $[-1,1]$, and scales all
these distances by the same factor $1/(K\sqrt q)$. We may take
\[
 \gamma=\frac{c}{4K},\qquad C_1=\frac{W}{K}\max\{2M_1,1\}.
\]
\end{proof}

\paragraph{Scope of Theorem~\ref{thm:separating}.}\label{rem:separatingscope}
For this construction we apply Theorem~\textup{(X)} of
Section~\ref{sec:shortwords} at the characteristic $p$ of
$k=\overline{\mathbf F}_p$. Theorem~\ref{b1:main} yields
Theorem~\ref{thm:exchange}, whose obstruction holds for every
multiplicity $d$. It is applied in
Theorems~\ref{thm:subspace} and~\ref{thm:register}, and hence
in the existence of the families in Theorem~\ref{thm:conditioning}
and Proposition~\ref{prop:allsizes}. The metric estimates for
given flags require only their stated hypotheses.
For fixed $r$, Theorem~\ref{thm:separating} gives a single
family for the whole prescribed sequence, with $\gamma,C_1$
independent of $i$ even as the number $2^{h_g}$ of repetitions
ranges up to $2^q$. This is the uniform estimate used in
Theorem~\ref{thm:hardflag}. The spherical argument through
these results, including the extension of coefficient families
in Proposition~\ref{prop:fieldlimits}, therefore uses
\textup{(X)} as described in
Section~\ref{subsec:outB}.

\section{Large width with a small permutation displacement}
\label{sec:width}

\sectionopening{In this section, we pass from the displacement estimates
of Theorem~\ref{thm:separating} (Section~\ref{sec:scales}) to the sign
estimate \eqref{eq:hardflag} of Theorem~\ref{thm:hardflag}, used in
Section~\ref{sec:hallflags} to compare families of linear maps.
Subsection~\ref{c06:width} defines the width of a flag
(Lemma~\ref{lem:width}); Subsection~\ref{c06:shear} bounds the exchange
displacement by the width and two shears (Lemma~\ref{lem:sheartest});
Subsection~\ref{c06:gauss} proves a Gaussian comparison for the width
(Lemma~\ref{c06:lem-gauss}); Subsection~\ref{c06:sign} proves
Theorem~\ref{thm:hardflag}.}

Here all pairings and flag distances retain the probability
normalization of \eqref{eq:flaglaw}. The matrices in the proof of
Theorem~\ref{thm:hardflag} are
integral, with determinant $\pm1$, so the argument applies
also in characteristic two.

\subsection{Width of a flag}\label{c06:width}

\sectionopening{In this subsection, we define the width $W_F$ and the
function $M_F$ of a flag on $H^\alpha$, and prove that $W_F$ is a seminorm
obtained by integrating the submodular function $M_F$ over level sets
(Lemma~\ref{lem:width}). The width is used in
Subsections~\ref{c06:shear}--\ref{c06:sign} and in
Section~\ref{sec:hallflags}.}

For a finite nonempty set $\alpha$ put $d_0=|\alpha|$.
If $S\subseteq\alpha$, write $H^S$ also for the coordinate
subspace of $H^\alpha$ obtained by inserting zeroes outside
$S$. For $f\in\R^\alpha$ let $[f](t)=H^{\{a:f(a)\ge t\}}$.
For a flag $F$ on $H^\alpha$ with jump points in $[-1,1]$ put
\begin{align*}
   W_F(f)&=-\langle F,[f]\rangle-\langle F,[-f]\rangle,\\
   u_X(S)&=\delta(X)-\delta(X\cap H^S)-\delta(X\cap H^{S^c}),\\
   M_F(S)&=d_0^{-1}\int_{-1}^1 u_{F(t)}(S)\,dt .
\end{align*}

\begin{lemma}\label{lem:width}
The function $M_F$ is nonnegative, symmetric under
complementation, zero at $\varnothing$ and $\alpha$, and
submodular. We have
\begin{equation}\label{eq:width}
 \begin{aligned}
  W_F(f)&=\int_\R M_F(\{a:f(a)\ge t\})\,dt,\\
  W_F(f)&\le \frac{2}{d_0}\min_{c\in\R}\sum_a|f(a)-c|
      \le 2\left(d_0^{-1}\sum_a f(a)^2\right)^{1/2}.
 \end{aligned}
\end{equation}
Moreover $W_F$ is a seminorm, is unchanged by adding a
constant to every coordinate, and satisfies
\[
    W_F(f\vee g)+W_F(f\wedge g)\le W_F(f)+W_F(g),
\]
where the maximum and minimum are taken coordinatewise.
\end{lemma}
\begin{proof}
We have $(X\cap H^S)\oplus(X\cap H^{S^c})\subseteq X$, so
$u_X\ge0$. The function $S\mapsto\delta(X\cap H^S)$ is
supermodular, since
\[
  (X\cap H^S)+(X\cap H^T)\subseteq X\cap H^{S\cup T},\qquad
  (X\cap H^S)\cap(X\cap H^T)=X\cap H^{S\cap T}.
\]
Complementation preserves
supermodularity. This proves the assertions on $M_F$.

Write $S_t=\{a:f(a)\ge t\}$ and take $B\ge\max(1,\|f\|_\infty)$.
The degree formula in the proof of Lemma~\ref{lem:flagmetric}
gives
\[
 d_0\langle F,[f]\rangle
 =\int_{-B}^B\deg_F H^{S_t}\,dt-B\deg_F H^\alpha .
\]
Indeed, by \eqref{eq:flaglaw} the integrand divided by $d_0$
is the expectation of the first jump times the indicator
that the second jump is at least $t$. Thus the formula
also holds for bounded flags. For $[-f]$ reverse the sign
of the threshold. Outside the finitely many values of $f$
the resulting level set is $S_t^c$. Consequently
\[
 d_0 W_F(f)=\int_{-B}^B
 \big(\deg_F H^\alpha-\deg_F H^{S_t}-\deg_F H^{S_t^c}\big)\,dt .
\]
Expanding the three degrees over $[-1,1]$ cancels their
constant terms since $|S_t|+|S_t^c|=d_0$. The integrand
is therefore $d_0M_F(S_t)$, which vanishes outside $[-B,B]$.
The assertion for maxima and minima follows by integrating
submodularity, and constant translations change only the
variable of integration.

For each ordering $a_1,\ldots,a_{d_0}$ use the vector $v$
of successive differences
$v_{a_i}=M_F(T_i)-M_F(T_{i-1})$, where $T_i$ is the
initial segment of size $i$. We have $\sum_a v_a=0$ and
$\sum_{a\in S}v_a\le M_F(S)$ for every subset $S$. Indeed,
on adding $a_i\in S$ to $S\cap T_{i-1}$ the increase is
at least that for $T_{i-1}$ by submodularity. Thus
\[
 v\cdot f=\sum_a v_a(f(a)+B)
 =\int_{-B}^B\sum_{a\in S_t}v_a\,dt\le W_F(f).
\]
For an ordering by decreasing $f$, with ties broken arbitrarily,
every $S_t$ is an initial segment, giving equality by telescoping.
Thus $W_F$ is the maximum of these linear forms, so is
subadditive and positively homogeneous. Evenness follows
from its definition, proving the seminorm assertion.

Applying the subset bound to $\{a\}$ and its complement gives
$|v_a|\le M_F(\{a\})$. If $\pi_a$ projects onto coordinate $a$,
exactness gives
\[
 u_X(\{a\})=\delta(\pi_a X)-\delta(X\cap H^{\{a\}})\le1.
\]
Hence $|v_a|\le2/d_0$. Subtracting any constant $c$ from $f$
does not change $v\cdot f$, so maximizing over $v$ and then
minimizing over $c$ gives the first bound in \eqref{eq:width}.
A median minimizes this sum, since between successive values
$\frac{d}{dc}\sum_a|f(a)-c|=|\{a:f(a)<c\}|-|\{a:f(a)>c\}|$.
Taking $c=0$ and using Cauchy--Schwarz gives the second.
\end{proof}

\subsection{Two shear tests}\label{c06:shear}

\sectionopening{In this subsection, we bound the exchange displacement
$D_{\rm all}(F)$ of a flag on $H^\alpha$, $\alpha=\{0,1\}^q$, by the mean
of $M_F$ and the displacements under the two shears $S_\pm$
(Lemma~\ref{lem:sheartest}). The lemma is applied in the proof of
Theorem~\ref{thm:hardflag} in Subsection~\ref{c06:sign}.}

Take $\alpha=\{0,1\}^q$. Let
\[
  U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
  L=\begin{pmatrix}1&0\\1&1\end{pmatrix},\qquad
  S_+=U^{\otimes q},\quad S_-=L^{\otimes q}.
\]

\begin{lemma}\label{lem:sheartest}
Let $F$ be a flag on $H^\alpha$ with jump points in $[-1,1]$.
If $d(F,S_\pm F)\le\epsilon$ for both signs, then
\[
       D_{\rm all}(F)^2\le
                  40\,\mathbb E_{S\subseteq\alpha}M_F(S)
                    +8\epsilon
\]
with the uniform average on the subsets.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:limitingfamilies} we may first pass to
a complete family. This preserves the cuts, scalar operations
and dimensions, hence all the quantities in the assertion.

\proofstep{An invariant subspace} For a subspace $X\subseteq H^\alpha$ let $\tau_S$ interchange
the two copies of each coordinate in $S$ in $H^\alpha\oplus
H^\alpha$, leaving the others fixed. Then
\[
          d_1(X^2,\tau_S X^2)=2u_X(S).
\]
Indeed, for $z=y-x$ and $\pi_S$ the coordinate projection
zeroing entries outside $S$, one has
$\tau_S(x,y)=(x+\pi_S z,y-\pi_S z)$. Thus the change of variables $(x,y)\mapsto(x,y-x)$
identifies the intersection with
$X\times((X\cap H^S)+(X\cap H^{S^c}))$.

Minimize $\mathbb E_S d_1(Y,\tau_S X^2)$ over the entire
subspace family in the doubled space. Its negative is
continuous and supermodular, as a sum of intersection
dimensions with nonnegative coefficients and a multiple
of dimension. Thus the greatest maximizer of the negative
exists by the tail-sum proof of
Proposition~\ref{prop:projection}. Since $\tau_T\tau_S=\tau_{T\triangle S}$
and $S$ is uniform, each $\tau_T$ preserves the objective, so its greatest maximizer $Y$ is invariant
under every $\tau_S$. Comparing with $X^2$ gives
\[
           d_1(X^2,Y)\le 2\,\mathbb E_S u_X(S).
\]
For the projection $p$ onto the second copy and inclusion
$j:x\mapsto(x,0)$ put
$Z=\{x:e_ax_a\in pY\ \text{for every }a\}$, where $e_a$
inserts a single coordinate. The individual interchanges and addition
give $j^{-1}Y\subseteq Z\subseteq pY$. Also $Z$ is a direct
sum of coordinate subspaces with possibly different allowed
subspaces of $H$. The directed loss
$\delta(V)-\delta(V\cap W)$ cannot increase on taking
images or inverse images by a fixed matrix on both arguments.
For images use the image of the intersection, and for inverse
images map to $V$ with the kernel common to both. Applying
this first to $X^2,Y$ by $j^{-1}$ and then to $Y,X^2$ by
$p$ gives
\begin{equation}\label{eq:splitcost}
           d_1(X,Z)\le d_1(X^2,Y)\le 2\mathbb E_S u_X(S).
\end{equation}

\proofstep{The exchange as a product of four shears}
Order the basis by the flag factor first and the auxiliary factor
second. For two by two blocks write
\[
 D(A,B)=\operatorname{diag}(A,B),\qquad
 U(P)=\begin{pmatrix}I&P\\0&I\end{pmatrix},\qquad
 L(Q)=\begin{pmatrix}I&0\\Q&I\end{pmatrix}.
\]
The exchange $E$ swaps the two middle basis vectors. Put
\[
 P=\begin{pmatrix}1&1\\1&0\end{pmatrix},\quad
 Q=\begin{pmatrix}-1&-1\\-1&0\end{pmatrix},\quad
 R=\begin{pmatrix}-1&0\\0&1\end{pmatrix},\quad
 A=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 B=\begin{pmatrix}0&-1\\-1&1\end{pmatrix}.
\]
All five matrices have determinant $\pm1$. Direct multiplication
over the integers gives
\[
 U(-P)E L(-Q)=
 \begin{pmatrix}
 0&-1&0&-1\\1&0&1&0\\0&1&0&0\\1&0&0&1
 \end{pmatrix}
 =\begin{pmatrix}A&A\\RA&RA+B\end{pmatrix}.
\]
Thus in every characteristic, including two,
\[
 E=U(P)L(R)D(A,B)U(I)L(Q).
\]
For any invertible $T$ we have
\[
 U(T)=D(T,I)U(I)D(T^{-1},I),\qquad
 L(T)=D(I,T)L(I)D(I,T^{-1}).
\]
Combining consecutive diagonal factors leaves at most five
factors of type $D$ and two each of $U(I)$ and $L(I)$.
Take the $q$-fold tensor power, grouping flag and auxiliary
positions separately. The four shear factors act by $S_+$
or $S_-$ on the flag coordinates for each auxiliary tuple.

Each tensor power of type $D$ preserves $Z^{d_0}$ in
$H^{\alpha\times\alpha}$ since it acts separately on the
auxiliary tuples at each fixed flag tuple. Its displacement
of $X^{d_0}$ in $d_1$ is at most $2d_0d_1(X,Z)$ by the
triangle inequality. A shear factor moves it by
$d_0d_1(X,S_\pm X)$. Therefore,
writing $\tau$ for the full exchange, \eqref{eq:splitcost}
and isometry under scalar invertible matrices give
\begin{align*}
 d_1(X^{d_0},\tau X^{d_0})\le
 d_0\left(20\mathbb E_S u_X(S)+2d_1(X,S_+X)+2d_1(X,S_-X)\right).
\end{align*}

\proofstep{Integration over the cuts} Apply this to $X=F(t)$ and integrate. For two flags $F',G'$
on $d'$ coordinates with joint jump points $(u,v)$,
\[
   \frac1{d'}\int_\R d_1\big(F'(t),G'(t)\big)\,dt=\mathbb E|u-v|
        \le d(F',G'),
\]
by integrating the probabilities of exactly one of the two jump
points being at least the threshold, and by Cauchy--Schwarz. For jump
points in $[-1,1]$ also $d(F',G')^2=\mathbb E(u-v)^2\le2\,\mathbb E|u-v|$.
We use $d'=d_0^2$ for the exchange, $d'=d_0$ for $S_\pm$, and
$\int_\R u_{F(t)}(S)\,dt=d_0M_F(S)$:
\[
 \begin{aligned}
  D_{\rm all}(F)^2
   &\le\frac2{d_0^2}\int_\R d_1\big(F(t)^{d_0},\tau F(t)^{d_0}\big)\,dt\\
   &\le40\,\mathbb E_SM_F(S)
     +\frac4{d_0}\int_\R d_1\big(F(t),S_+F(t)\big)\,dt
     +\frac4{d_0}\int_\R d_1\big(F(t),S_-F(t)\big)\,dt\\
   &\le40\,\mathbb E_SM_F(S)+4\epsilon+4\epsilon .
 \end{aligned}
\]
\end{proof}

\subsection{Gaussian comparison}\label{c06:gauss}

\sectionopening{In this subsection, we prove that the expected width of a
centered Gaussian vector increases with its increments
(Lemma~\ref{c06:lem-gauss}), using the submodularity of
Lemma~\ref{lem:width}. The comparison is applied in
Subsection~\ref{c06:sign}.}

\begin{lemma}\label{c06:lem-gauss}
Let $F$ be a flag on $H^\alpha$ with jump points in $[-1,1]$.
Suppose $X,Y$ are centered real Gaussian vectors on
$\alpha$, allowed to be singular, with
\[
     \mathbb E(X_a-X_b)^2\ge\mathbb E(Y_a-Y_b)^2
                          \quad\text{for all }a,b .
\]
Then
\begin{equation}\label{eq:widthgauss}
                  \mathbb E W_F(X)\ge\mathbb E W_F(Y).
\end{equation}
More generally, if $\rho\ge0$ and
$\mathbb E(X_a-X_b)^2+\rho^2\ge\mathbb E(Y_a-Y_b)^2$
for every pair, then
\[
 \mathbb E W_F(Y)\le\mathbb E W_F(X)+2\rho/\sqrt\pi .
\]
\end{lemma}
\begin{proof}
\proofstep{Smoothing}
Write $d_0=|\alpha|$ and use Euclidean length $|x|$.
By the seminorm property and \eqref{eq:width},
$|W_F(x)-W_F(y)|\le 2|x-y|/\sqrt{d_0}$.
Convolve $W_F$ with the probability density $\phi_\eta$
proportional to $\exp(-1/(\eta^2-|x|^2))$ inside the ball
of radius $\eta>0$ and zero outside. This is smooth since
the exponential vanishes faster than every power at the
boundary. The convolution $w$ has the same Lipschitz bound
and $\sup|w-W_F|\le 2\eta/\sqrt{d_0}$. For each first or
second partial derivative $\partial^\beta$ we have
\[
 \partial^\beta w(x)=\int
 (W_F(x-z)-W_F(x))\,\partial^\beta\phi_\eta(z)\,dz .
\]
Indeed we may differentiate the translated kernel by compact
support and local boundedness, and its derivative integrates
to zero. Thus the derivatives are bounded for fixed $\eta$.

Invariance under addition of a constant vector passes to $w$,
so its Hessian $H$ has zero row sums. The inequality for
maxima and minima in Lemma~\ref{lem:width} also passes to $w$
by averaging translates. Applied to $x+h e_a,x+h e_b$ for
$a\ne b$ and $h>0$, it gives
\[
 w(x+h e_a+h e_b)-w(x+h e_a)-w(x+h e_b)+w(x)\le0.
\]
Divide by $h^2$ and let $h$ decrease to zero to obtain
$H_{ab}\le0$.

\proofstep{Interpolation}
Only the marginal laws matter. Take independent realizations
$X=Ag$, $Y=Bh$ with $g,h$ vectors of independent standard
normals. The matrices may be rectangular or rank deficient.
Write $C_X=AA^{\mathsf T}$, $C_Y=BB^{\mathsf T}$ and
$\Delta=C_X-C_Y$. For $0<t<1$ put $X_t=\sqrt t X+\sqrt{1-t}Y$.
On compact subintervals the derivative of $w(X_t)$ is bounded
by a constant times $|X|+|Y|$, so differentiation commutes
with expectation. Integration by parts in each normal variable
gives
\[
 \mathbb E[X_a\partial_a w(X_t)]
 =\sum_j A_{aj}\mathbb E[g_j\partial_a w(X_t)]
 =\sqrt t\sum_b(C_X)_{ab}\mathbb E H_{ab}(X_t).
\]
Here the boundary terms vanish since $\partial_a w$ is bounded
and the normal density tends to zero. The differentiated
integrands are integrable by the Hessian bound. The same
identity for $Y$ has factor $\sqrt{1-t}$. Consequently
\begin{align*}
 \frac{d}{dt}\mathbb E w(X_t)
 &=\tfrac12\sum_{a,b}\Delta_{ab}\mathbb E H_{ab}(X_t)\\
 &=-\tfrac12\sum_{a<b}\mathbb E H_{ab}(X_t)
       (\Delta_{aa}+\Delta_{bb}-2\Delta_{ab}) .
\end{align*}
The second equality replaces $H_{aa}$ by $-\sum_{b\ne a}H_{ab}$
and uses symmetry. Since
$\Delta_{aa}+\Delta_{bb}-2\Delta_{ab}=\mathbb E(X_a-X_b)^2-\mathbb E(Y_a-Y_b)^2\ge0$
and $H_{ab}\le0$, the derivative is nonnegative. As $t$ tends to zero
or one, $X_t$ converges in mean to $Y$ or $X$, respectively.
The Lipschitz bound thus gives $\mathbb E w(Y)\le\mathbb E w(X)$.
Letting $\eta$ tend to zero proves \eqref{eq:widthgauss}.

\proofstep{An additive error}
For a vector $G$ of independent standard normals independent
of $X$, put $Z=X+\rho G/\sqrt2$. For $i\ne j$,
$\operatorname{Var}(Z_i-Z_j)=\operatorname{Var}(X_i-X_j)+\rho^2$. Apply the exact comparison
to $Z$ and $Y$. By subadditivity and \eqref{eq:width},
\[
 \mathbb E W_F(Y)-\mathbb E W_F(X)
 \le \frac{\rho}{\sqrt2}\mathbb E W_F(G)
 \le \frac{\sqrt2\,\rho}{d_0}\sum_a\mathbb E|G_a|
 =\frac{2\rho}{\sqrt\pi},
\]
using $2\int_0^\infty x e^{-x^2/2}\,dx/\sqrt{2\pi}=\sqrt{2/\pi}$.
\end{proof}

\subsection{The sign and permutation estimate}\label{c06:sign}

\sectionopening{In this subsection, we prove Theorem~\ref{thm:hardflag}
by combining Theorem~\ref{thm:separating}, Lemma~\ref{lem:sheartest} and
Lemma~\ref{c06:lem-gauss}. Its flag and array are the data of
Section~\ref{sec:hallflags}.}

\begin{theorem}\label{thm:hardflag}
Apply Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at the
prime $p$ and let $k=\overline{\mathbf F}_p$.
There is a single complete family over $k$ with the three
support properties of Section~\ref{sec:splitting}, and a
constant $K\ge1$, such that the following data exist for
every sufficiently large power of two $n$. There are finite
nonempty sets $\Sigma,\alpha$, permutations $\pi_a$ of
$\Sigma$ for $a\in\alpha$, an array
$y\in\{-1,1\}^{\Sigma\times\{1,\ldots,n\}}$ and a flag
$F$ on $H^\alpha$ with jump points in $[-1,1]$. For
$m=|\Sigma|$ let $Q$ act by reindexing coordinates via
\[
           (x,a)\longmapsto(x\circ\pi_a,a),
          \qquad x\in\{0,1\}^{\Sigma}.
\]
Let $\widehat F$ impose $F$ independently for each $x$.
Then
\begin{equation}\label{eq:hardflag}
 \begin{aligned}
      d(\widehat F,Q\widehat F)&\le K/\sqrt n,\qquad
                            \|F\|\le1,\\
      \mathbb E_\xi W_F\left(
       a\longmapsto\frac1{\sqrt m}
               \sum_{i\in\Sigma}\sum_{l=1}^n
                          \xi_{il} y_{\pi_a(i),l}\right)
                           &\ge \sqrt n/K ,
 \end{aligned}
\end{equation}
where the $\xi_{il}$ are independent uniform signs. The
deduction from \eqref{eq:separating} itself uses only
the preceding greatest-maximizer argument on a dimension family complete for $d_1$, elementary finite-dimensional calculations and
\eqref{eq:widthgauss}.
\end{theorem}

\begin{proof}
\proofstep{The permutations} Write $n=2^j$, $m=2^{4n}$, $N=j+4n$, and
$q=nm=2^N$. Take $|\Sigma|=m$ and $\alpha=\{0,1\}^q$.
Choose the $\pi_a$ so that
\[
   |\{i\in\Sigma:\pi_a(i)\ne\pi_b(i)\}|>m/2\qquad(a\ne b).
\]
Indeed the number of permutations at
distance at most $m/2$ from any one is at most
$\sum_{k=0}^{m/2}\binom mk m^k\le2^m m^{m/2}$ by choosing the exceptional indices and
their images. Greedily selecting a permutation and removing
this ball thus gives at least
\[
      \frac{m!}{2^m m^{m/2}}
       \ge \left(\frac{\sqrt m}{2e}\right)^m
       \ge 2^{nm}=|\alpha|
\]
for $n\ge3$. The first inequality uses
$\log(m!)\ge\int_1^m\log x\,dx$ and the second uses
$\sqrt m=2^{2n}$ and $2^n\ge 2e$.

\proofstep{The flag} For each such $N$ prescribe the matrices $Q,S_+,S_-$ of this
section with $m,0,0$ auxiliary positions respectively.
Here $m\le q$, as required.
They have integer entries and determinant $\pm1$: $Q$ is a permutation
matrix of the coordinates, and $S_\pm$ are tensor powers of the unipotent
integer matrices $U,L$.
The indices $N$ strictly increase. At all unused indices
take identities. Apply Theorem~\ref{thm:separating} with
$r=3$ to this entire sequence. For all sufficiently large
$j$ the flag $F=V_N$ satisfies
\[
    D_{\rm all}(F)\ge\gamma,\quad
    d(F,S_\pm F)\le\frac{C_1(N+1)}{\sqrt{nm}}
                          \le\gamma^2/24,\quad
    d(\widehat F,Q\widehat F)\le\frac{2C_1}{\sqrt n},
\]
since $(N+1)/\sqrt m\to0$ and the bound for $Q$ is
$C_1(\sqrt m+N+1)/\sqrt{nm}$. This choice of $F$ precedes
all the random choices below. The direction of reindexing is
immaterial here, as a permutation and its inverse give
equal displacement. Lemma~\ref{lem:sheartest} with
$\epsilon=\gamma^2/24$ gives
\[
   \gamma^2\le D_{\rm all}(F)^2\le40\,\mathbb E_SM_F(S)+\gamma^2/3,
\]
so some subset $S$ has $M_F(S)\ge\gamma^2/60$.

\proofstep{A Gaussian vector of large width} Choose $m$ vectors $v_i\in[-1,1]^n$ from the grid with
$64$ equally spaced values per coordinate, including the
endpoints. A ball of Hamming radius $\lfloor n/6\rfloor$
has cardinality at most
\[
 \sum_{k\le n/6}\binom nk 63^k\le 2^n64^{n/6}=2^{2n}.
\]
Greedy removal therefore gives at least $64^n/2^{2n}=m$
vectors differing pairwise in more than $n/6$ places.
Since the spacing is $2/63$, they satisfy
$|v_i-v_{i'}|^2\ge 2n/(3\cdot63^2)$ for $i\ne i'$.
For independent standard normals $g_{il}$ put
\[
        X_a=(mn)^{-1/2}
                \sum_{i\in\Sigma}\sum_{l=1}^n
                                  g_{il}v_{\pi_a(i),l}.
\]
When $a\ne b$ the two distance conditions yield
\[
  \mathbb E(X_a-X_b)^2
       =\frac1{mn}\sum_{i\in\Sigma}
                     |v_{\pi_a(i)}-v_{\pi_b(i)}|^2
       \ge\frac1{3\cdot63^2}>\frac1{110^2}.
\]
Compare with $Y_a=110^{-1}g\,\mathbf 1_S(a)$ for a
single standard normal $g$. By \eqref{eq:widthgauss} and
$W_F(\mathbf 1_S)=M_F(S)$ we have
\[
       \mathbb E W_F(X)\ge
             \frac{\sqrt{2/\pi}\,\gamma^2}{6600}
                     =:\lambda>0 .
\]

\proofstep{Clipping}
We have $\gamma\le2$ since the jumps lie in $[-1,1]$, so
$0<\lambda<4$. Set $B=2\sqrt{\log(4/\lambda)}$ and clip
each $g_{il}$ to $[-B,B]$, obtaining $g'_{il}$ and the
corresponding $X'_a$. For the standard normal density $\phi$,
$\phi(B+x)\le e^{-B^2/2}\phi(x)$ when $x\ge0$. Thus
\[
 \mathbb E(g_{il}-g'_{il})^2
 =2\int_0^\infty x^2\phi(B+x)\,dx\le e^{-B^2/2}.
\]
The errors are independent and centered by symmetry, so
$\mathbb E(X_a-X'_a)^2\le e^{-B^2/2}$ since $|v_{il}|\le1$.
By the seminorm property, \eqref{eq:width} and Cauchy--Schwarz,
with $d_0=|\alpha|$,
\[
 \mathbb E|W_F(X)-W_F(X')|
 \le \frac{2}{d_0}\sum_a\mathbb E|X_a-X'_a|
 \le 2e^{-B^2/4}=\lambda/2 .
\]

\proofstep{Signs} Conditionally on the normals choose all signs independently
with means $g'_{il}/B$ for the array $\xi$ and $v_{il}$ for
a second array $y$, using probability $(1+u)/2$ for the
positive sign at mean $u$. The conditional distribution of $y$ does not
depend on the normals, so $y$ is independent of the pair
$(g,\xi)$, where $g$ denotes the entire normal array.
Each conditional sign probability for $\xi_{il}$ depends
only on $g_{il}$ and averages to $1/2$ by symmetry.
Independence of the normals therefore makes the joint law
of $\xi$ the uniform product law. The conditional mean of the vector
\[
       a\longmapsto(mn)^{-1/2}
             \sum_{i,l}\xi_{il} y_{\pi_a(i),l}
\]
is $X'/B$. By convexity of $W_F$ its expected width is at least
$B^{-1}\mathbb E\,W_F(X')\ge B^{-1}(\lambda-\lambda/2)=\lambda/(2B)$. Since $\xi$ and $y$ are independent,
this lower bound holds on average over $y$ for the expected
width with respect to uniform $\xi$. Fix one deterministic
$y$ attaining at least that average. Multiplication by
$\sqrt n$ gives the second line of \eqref{eq:hardflag} with
$K=\max(1,2C_1,2B/\lambda)$. The first line follows from
the displacement and the bound on the jump points. All choices of flags
were made in the one family of Theorem~\ref{thm:separating}.
\end{proof}

\paperpart{Dimension functions, diagrams and phase cuts}\label{part:cuts}
\section{Weighted dimension inequalities for a family of maps}
\label{sec:hallflags}

\sectionopening{In this section, we prove the weighted dimension
inequality of Theorem~\ref{thm:weightedhall} for a family of automorphisms,
using Theorem~\textup{(X)} through \eqref{eq:hardflag}
(Section~\ref{sec:width}). Subsection~\ref{c06:projections} records
projections onto split flags and fixed flags
(Lemmas~\ref{c06:lem-sublattice} and~\ref{c06:lem-groupcenter});
Subsection~\ref{c06:reading} projects the flag of
Theorem~\ref{thm:hardflag} to a flag split by a tuple (Lemma~\ref{c06:lem-wordprojection}) and chooses
two orderings (Lemma~\ref{lem:orderdifference});
Subsection~\ref{c06:involutions} makes the involutions act at separate
positions (Lemma~\ref{lem:wordmotion}); Subsection~\ref{c06:indicators}
proves a dimension estimate by independent indicators
(Lemma~\ref{lem:ordershares}); Subsection~\ref{c06:selection} completes the
proof. The theorem is used in Section~\ref{sec:operators}.}

Fix the family of Theorem~\ref{thm:hardflag}. By
Lemma~\ref{lem:complement} we may and do require the
countable exact version of the third support property.
Indeed a constant ultrapower preserves the cuts in
\eqref{eq:hardflag} and all their joint laws. The theorem
of this section uses Theorem~\textup{(X)} of Section~\ref{sec:shortwords}
through \eqref{eq:hardflag} alone.

For two subspaces of the same power define the directed
loss
\[
             e(U,V)=\delta(U)-\delta(U\cap V).
\]
A subspace $X\subseteq H^I$ \emph{splits} for a map $f:I\to B$ if
\[
   X=\bigoplus_{b\in B}\big(X\cap H^{f^{-1}(b)}\big),
\]
equivalently if $\operatorname{pr}_{f^{-1}(b)}X\subseteq X$ for every
$b\in B$, where $\operatorname{pr}_{f^{-1}(b)}$ is the coordinate
projection onto the fiber. A flag splits when all its cuts do.
For a family $X_p\subseteq H$, write
$\operatorname{diag}(X_p)$ for the subspace imposing
$x_p\in X_p$ independently at each coordinate $p$.
We use only subspaces in the dimension family. An
automorphism of $H$ will be called supported on $S$ when
its graph belongs to the family and is supported on $S$.

\begin{theorem}\label{thm:weightedhall}
Let $J,A,C$ be finite nonempty sets, $b\ge1$ an integer
with $2^b\le|A|$, and $S_0$ a countable set of indices.
For each $\ell\in J$ take an involution $\tau_\ell$ of $C$
and automorphisms $u_{\ell,a,v}$ of $H$ supported on $S_0$,
for $a\in A$, $v\in C$, with
\[
              u_{\ell,a,v}\,u_{\ell,a,\tau_\ell v}=1 .
\]
Write $r=|J|$. There are a nonempty finite set $\beta$,
a map $\lambda:\beta\to A$, a countable set $S$ disjoint from
$S_0$, a subspace $Y\subset H^{C\times\beta}$ splitting
for the first projection, two weights $w^+,w^-$ on $A$
and a real $\epsilon\ge0$ as follows. For $\nu=+,-$,
\begin{align}
   0\le w^\nu_a&\le |C|\cdot |\lambda^{-1}(a)|,\qquad
     \sum_{a\in A}w^\nu_a=\delta(Y),\notag\\
   \epsilon&<\frac{200r^2 K^3}{\sqrt b}
                       \sum_{a\in A}|w^+_a-w^-_a| .
                          \label{eq:weightslack}
\end{align}
For every collection of subspaces $X_{a,v}\subset H$
admitting supports disjoint from $S$, we have
\begin{equation}\label{eq:weightedhall}
 \delta\big(Y\cap\operatorname{diag}(X_{\lambda(h),v})_{(v,h)}\big)
       \le\sum_{a\in A} w^\nu_a\,
           \frac{1}{|C|}\sum_{v\in C}\delta(X_{a,v})+\epsilon .
\end{equation}
For every $\ell\in J$ the involution
\[
       (U_\ell x)_{v,h}=
              u_{\ell,\lambda(h),v}\,x_{\tau_\ell v,h}
       \quad\text{satisfies}\quad e(Y,U_\ell Y)\le\epsilon .
\]
The constant $K$ is the one in \eqref{eq:hardflag}.
\end{theorem}

\subsection{Projections onto split flags and fixed flags}\label{c06:projections}

\sectionopening{In this subsection, we prove that the nearest flag with
cuts in a closed sublattice exists and has the properties of
Proposition~\ref{prop:projection} (Lemma~\ref{c06:lem-sublattice}), apply
this to the sublattices of split subspaces and of subspaces fixed by an
involution (Lemmas~\ref{c06b:lem-splitproj} and~\ref{c06b:lem-fixproj}),
and find a fixed flag for a finite group
(Lemma~\ref{c06:lem-groupcenter}). These projections are used in
Subsections~\ref{c06:reading} and~\ref{c06:involutions}.}

We work with bounded flags in a dimension family complete
for $d_1$. A closed sublattice is closed for $d_1$ and
under finite sums and intersections. Automorphisms acting
on flags here preserve the subspace family in both directions,
its lattice operations and its dimension. In particular
a linear automorphism whose graph belongs to the family
has these properties by exactness on its graph.

\begin{lemma}\label{c06:lem-sublattice}
If $\mathcal L$ is a closed sublattice containing zero and
the full space, there is a unique nearest flag $X$ to $F$
with all cuts in $\mathcal L$. For every flag $J$ with
cuts in $\mathcal L$,
\[
 d(F,J)^2\ge d(F,X)^2+d(X,J)^2 .
\]
The projection preserves the mean, is nonexpanding and
keeps jump points in the same closed interval.
\end{lemma}
\begin{proof}
More generally, for a finite nonempty list of flags $F_i$
minimize $\Phi(J)=\mathbb E_i d(F_i,J)^2$ with uniform weights.
At each $t$ take the greatest maximizer in $\mathcal L$ of
\[
 h_t(U)=\mathbb E_i\deg_{F_i}U-t\delta(U).
\]
As in Proposition~\ref{prop:projection}, this function is
continuous and supermodular. Its supremum is finite by
boundedness of the flags. For a sequence within $2^{-j}$
of the supremum at step $j$, the sum from $j$ through $k$
is within $\sum_{i=j}^k2^{-i}$ by supermodularity.
Each tail sum exists as a limit in $\mathcal L$ since
monotone sequences are $d_1$-Cauchy by bounded monotone
dimension. The decreasing limit of the tail sums attains
the supremum. Taking increasing sums of maximizers whose
dimensions approach the supremal maximizing dimension gives
the greatest maximizer, since sums of maximizers maximize.

For $s<t$ compare the maximizers at $s,t$ with their sum
and intersection, respectively. The increase in the sum is at least
$(t-s)$ times the dimension lost from the second space on
intersection, so this loss is zero. Limits from below
maximize by continuity and contain the greatest maximizer,
hence equal it. Below and above a common closed jump interval
the maximizing cuts are respectively full and zero.
They therefore define a flag $X$ minimizing $\Phi$, by
averaging the integral formula for squared distance in
Proposition~\ref{prop:projection}.

For $0<\lambda<1$ interpolate finite roundings of $X,J$
with weights $1-\lambda,\lambda$. Each interpolated cut
is a finite sum of intersections of cuts in $\mathcal L$.
The interpolated flag therefore has energy at least $\Phi(X)$.
Apply \eqref{eq:interpolation} against each $F_i$, first
approximating this third flag by finite roundings and passing
to the limit. Average and let the mesh for $X,J$ tend to zero.
This gives
\[
 \Phi(X)\le(1-\lambda)\Phi(X)+\lambda\Phi(J)
                   -\lambda(1-\lambda)d(X,J)^2 .
\]
Rearranging, dividing by $\lambda$ and letting $\lambda$
decrease to zero yields $\Phi(J)\ge\Phi(X)+d(X,J)^2$,
in particular uniqueness. For a single target this is the
stated inequality. Applying it to each of two targets with
the other's projection as competitor and using
\eqref{eq:quadflag} gives nonexpansion as in
Proposition~\ref{prop:projection}. Shifting all jumps
of $X$ by $c$ keeps the cuts admissible and changes the
squared distance to $F$ by
$c^2+2c(\mathbb E u_X-\mathbb E u_F)$ for the respective
jumps $u_X,u_F$. Minimality at zero gives equality of means.
\end{proof}

Lemma~\ref{c06:lem-sublattice} applies to splitting for any map $f$.
Indeed stability under every fiber projection $p$ is
preserved by sums and intersections and is closed since
it is expressed by $e(pU,U)=0$.
Write $P_f$ for this projection.

\begin{lemma}\label{c06b:lem-splitproj}
Let $f,g,f_1,\ldots,f_k$ be maps defined on $I$ and $F$ a flag on $H^I$.
\begin{enumerate}[label=(\alph*)]
\item $P_f$ commutes with every isometry induced by a linear
automorphism preserving the class of subspaces split for $f$ in both
directions, and with the actions of permutations of the support
indices. In particular every support of $F$ supports $P_fF$.
\item If $F$ splits for $g$, then $P_fF$ splits for $g$.
\item If $P$ is a composition of projections $P_{g_1},\ldots,P_{g_h}$,
then $d(PF,P_fPF)\le d(F,P_fF)$.
\item If $F$ splits for each $f_j$, then $F$ splits for
$x\mapsto(f_1(x),\ldots,f_k(x))$.
\item Repeating $F$ and $f$ leaves $d(F,P_fF)$ unchanged.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) follows from uniqueness in Lemma~\ref{c06:lem-sublattice}.
For (b), in the proof of Proposition~\ref{prop:projection}
apply the preservation of lowering, with lowering bound zero, to each
coordinate projection onto a fiber of $g$. Its images and inverse
images preserve splitting for $f$ because these projections commute.
For (c), $PP_fF$ splits for $f$ by (b), so nonexpansion gives
\[
   d(PF,P_fPF)\le d(PF,PP_fF)\le d(F,P_fF).
\]
Part (d) follows by multiplying the coordinate projections. For (e),
the nearest flag for the repeated problem splits also by copy, since
the original does. The minimization among flags split by copy
separates into the individual problems, as squared distances are
their average by \eqref{eq:flaglaw}. Thus it is the repetition of the
original minimizer.
\end{proof}

\begin{lemma}\label{c06:lem-groupcenter}
For a finite group of automorphisms acting on flags and every flag $Y$,
the nearest fixed flag $X$ satisfies
\begin{equation}\label{eq:groupcenter}
              d(X,Y)^2\le\tfrac12\mathbb E_g d(Y,gY)^2 .
\end{equation}
\end{lemma}
\begin{proof}
Apply the averaged argument of Lemma~\ref{c06:lem-sublattice}
to $\Phi(J)=\mathbb E_g d(J,gY)^2$ on the full family.
The unique minimizer $X$ is fixed since the group acts
isometrically and permutes the list of targets.
For every fixed $J$ we have $\Phi(J)=d(J,Y)^2$, so $X$ is
the nearest fixed flag. Taking $Y$ itself as competitor
in the averaged inequality gives
\[
 \mathbb E_g d(Y,gY)^2=\Phi(Y)\ge\Phi(X)+d(X,Y)^2=2d(X,Y)^2 .
\]
\end{proof}

For an involution $g$ let $P_g^{\rm fix}$ be the projection of
Lemma~\ref{c06:lem-sublattice} onto the flags fixed by $g$, for the
closed sublattice of $g$-invariant cuts.

\begin{lemma}\label{c06b:lem-fixproj}
Let $g$ be an involution and $F$ a flag.
\begin{enumerate}[label=(\alph*)]
\item $P_g^{\rm fix}$ commutes with every automorphism commuting
with $g$, and for every flag $G$ fixed by $g$,
\[
   d(P_g^{\rm fix}F,G)^2\le d(F,G)^2-d(F,P_g^{\rm fix}F)^2 .
\]
\item If $g$ carries each subspace split for a map $f$ to a subspace
split for $f$, and $F$ splits for $f$, then $P_g^{\rm fix}F$ splits
for $f$.
\item If the graph of $g$ and $F$ have support in $V$, so does
$P_g^{\rm fix}F$.
\end{enumerate}
\end{lemma}
\begin{proof}
In (a) the commutation follows from uniqueness, and the inequality is
\eqref{eq:normalproj}. For (b), the splitting projection $P_f$
commutes with $g$, so $P_fP_g^{\rm fix}F$ is fixed by $g$, and
\[
   d(F,P_fP_g^{\rm fix}F)=d(P_fF,P_fP_g^{\rm fix}F)\le d(F,P_g^{\rm fix}F).
\]
Uniqueness gives $P_fP_g^{\rm fix}F=P_g^{\rm fix}F$. For (c), every
index permutation fixing $V$ pointwise fixes the graph.
It therefore commutes with the action on cuts, since
$gU=\operatorname{pr}_2(\operatorname{graph}(g)\cap(U\times H^I))$.
Uniqueness then gives the assertion.
\end{proof}

\subsection{Splitting by a tuple and choosing an ordering}\label{c06:reading}

\sectionopening{In this subsection, we make the permutations $\pi_s$
uniform, project the repeated flag of Theorem~\ref{thm:hardflag} to the
flag $Y_1$ split by the tuple $v\circ\pi_s$
(Lemma~\ref{c06:lem-wordprojection}), express pairings with $Y_1$ through
orderings of the coordinates, and choose two orderings as in
Lemma~\ref{lem:orderdifference}. These data are used in
Subsections~\ref{c06:involutions}--\ref{c06:selection}.}

Put $k_0=\lceil\log_2|C|\rceil$. Choose $n$ in Theorem~\ref{thm:hardflag} so large that
\[
        n\ge 4b,\qquad
        n\ge128(k_0+1)K^4.
\]
In particular $n$ is chosen \emph{after} $C$.
We may assume that the permutations $\pi_s$ are uniform
when $s$ is uniform in $\alpha$. To achieve this repeat
the flag in \eqref{eq:hardflag} over all permutations
$\rho$ of $\Sigma$ and replace $\pi_s$ in block $\rho$
by $\pi_s\circ\rho$. For fixed $s$ this runs through all
permutations exactly once. In each block, permuting $x$ by
precomposition with $\rho$ after the original reindexing
does not change the displacement, since the repeated
flag is invariant under that permutation. The expected
width in each block is unchanged by permuting the row
indices of $\xi$. Indeed the substitution $j=\rho(i)$
replaces $\xi_{il}$ by $\xi_{\rho^{-1}(j),l}$ and leaves
$y_{\pi_s(j),l}$ as the other factor. Both squared distances
and widths are
averages of those in the blocks, as seen directly from
\eqref{eq:flaglaw}. Linearity of expectation suffices even
though the same signs occur in every block. Retain the symbols $F,\alpha,\pi_s$
for the resulting data. The countable union of supports
of the rational cuts supports the entire flag by left
continuity. Using a permutation of support indices we can also arrange that the cuts of $F$ are
supported on a countable $T$ disjoint from $S_0$.
This action preserves dimensions and commutes with scalar
operations, hence preserves the distances and widths.

Set $P=C^\Sigma\times\alpha$, $N=|P|$, $m=|\Sigma|$,
and write $p=(v,s)$ and $j_i(p)=\pi_s(i)$.
Let $Y_0$ be the repetition of $F$ for each $v$, and
$Y_1$ its projection to splitting for the tuple map
$p\mapsto v\circ\pi_s$.

\begin{lemma}\label{c06:lem-wordprojection}
We have
\begin{equation}\label{eq:wordprojection}
                       d(Y_0,Y_1)\le \sqrt{2(k_0+1)}\,K/\sqrt n\le 1/(8K).
\end{equation}
The flag $Y_1$ is supported on $T$ and invariant under applying one
common permutation of $C$ to the entire tuple $v$.
\end{lemma}
\begin{proof}
\proofstep{Binary maps}
When $k_0=0$ the tuple map is constant and $Y_1=Y_0$.
Otherwise repeat $Y_0$ over $x\in\{0,1\}^\Sigma$ and
denote this flag by $Z$. Embed $C$ in $\{0,1\}^{k_0}$,
and write $v^{(h)}$ for the tuple of $h$th coordinates. Consider
the maps on $(x,v,s)$ given by
\[
 f_0=x\circ\pi_s,\qquad
 f_h=(x\oplus v^{(h)})\circ\pi_s\quad(1\le h\le k_0)
\]
with addition modulo two. Each admits a split flag within
$D=K/\sqrt n$ of $Z$. Indeed $Q$ carries the coordinate
at $(x,v,s)$ to the one at $(x\circ\pi_s,v,s)$, so $Q^{-1}Z$
splits for $f_0$ since $Z$ splits by $x$. The distance
bound follows from \eqref{eq:hardflag} by repetition over
$v$. The change of index $x\mapsto x\oplus v^{(h)}$
preserves $Z$ and carries the splitting for $f_0$ to that
for $f_h$.

\proofstep{Combining the splittings}
For each $h$ choose a scalar diagonal matrix $A_h$ having
one distinct nonzero eigenvalue per fiber of $f_h$.
This is possible since $k=\overline{\mathbf F}_p$ is infinite.
Each $A_h$ has finite order since its finitely many entries
lie in a common finite field. A cut split for $f_h$ is
invariant under $A_h$. Conversely, if the cut is invariant,
it is stable under the projection onto each fiber with
eigenvalue $\lambda$, given by
\[
 \prod_{\mu\ne\lambda}\frac{A_h-\mu I}{\lambda-\mu},
\]
where $\mu$ ranges over the other eigenvalues.
Thus the nearby split flag is fixed by every power of $A_h$,
and $\Delta(g):=d(Z,gZ)\le2D$ on the cyclic group it generates.

For commuting isometries $g,h$ the quadrilateral inequality
\eqref{eq:quadflag} on $Z,gZ,ghZ,hZ$ gives
\[
 \Delta(gh)^2+\Delta(g^{-1}h)^2
       \le 2\Delta(g)^2+2\Delta(h)^2.
\]
For independent $g,h$ with $g$ uniform on a finite subgroup,
the two terms on the left have the same expectation.
Consequently the mean squared displacement of a product of
independent uniform powers of the $A_h$ is at most
$4(k_0+1)D^2$, by induction. The product is uniform on the
generated group since the multiplication homomorphism has
fibers of equal size. By \eqref{eq:groupcenter} a common
fixed flag lies within $\sqrt{2(k_0+1)}D$ of $Z$.

This flag splits jointly for all $f_h$ by
Lemma~\ref{c06b:lem-splitproj}(d). Their values determine
$v\circ\pi_s$ since $f_0\oplus f_h=v^{(h)}\circ\pi_s$.
Thus it also splits for the tuple map, whose fibers are unions
of joint fibers. Its distance bounds the distance to the
nearest flag split for the tuple map. By
Lemma~\ref{c06b:lem-splitproj}(e) the latter distance is
$d(Y_0,Y_1)$ after removing the $x$ copies, proving
\eqref{eq:wordprojection}.

The support and invariance assertions for $Y_1$ follow from
uniqueness; for the invariance, a common permutation of $C$
applied to $v$ permutes the fibers of the tuple map.
\end{proof}

For an ordering of $P$ let $E_p$ be the coordinate
subspace through $p$ and $E_{p-}$ its immediate predecessor,
with $E_{p-}=0$ at the first position.
Define
\[
    Y_{1,p}(t)=\operatorname{pr}_p(Y_1(t)\cap E_p),
     \qquad
    \omega(p)=\deg_{Y_1}E_p-\deg_{Y_1}E_{p-}.
\]

\begin{lemma}\label{c06b:lem-omega}
For every ordering of $P$,
\[
   \omega(p)\in[-1,1],\qquad \sum_{p\in P}\omega(p)=\deg_{Y_1}H^P .
\]
For $D=\operatorname{diag}(D_p)$ and every $t$,
\begin{equation}\label{eq:levels}
      \delta(Y_1(t)\cap D)\le
             \sum_{p\in P}\delta(Y_{1,p}(t)\cap D_p).
\end{equation}
For $B\subseteq P$ one has $\deg_{Y_1}H^B\le\sum_{p\in B}\omega(p)$,
with equality for initial segments. For $f\in\R^P$,
\[
       N\langle Y_1,[f]\rangle
                =\min_{\rm orders}\sum_p \omega(p)f(p),\qquad
       NW_{Y_1}(f)=\max_{\rm orders}\sum_p \omega(p)f(p)
                  -\min_{\rm orders}\sum_p \omega(p)f(p).
\]
\end{lemma}
\begin{proof}
By exactness $\omega(p)$ is the mean of the scalar flag
$Y_{1,p}$, which gives the first two assertions. For
\eqref{eq:levels} use successive coordinate projections: the
projection at $p$ of the part on $E_p$ has
kernel the part on $E_{p-}$ and is contained in the
indicated intersection. For $D=H^B$, integration
over $[-1,1]$ and subtraction of $|B|$ gives the degree
inequality. For an initial segment it is an equality by
telescoping the defining increments. Let $L\ge\max(1,\|f\|_\infty)$
and write $B_t=\{p:f(p)\ge t\}$. As in Lemma~\ref{lem:width},
\[
 \begin{aligned}
 N\langle Y_1,[f]\rangle
 &=\int_{-L}^L\deg_{Y_1}H^{B_t}\,dt-L\deg_{Y_1}H^P\\
 &\le\sum_p\omega(p)(f(p)+L)-L\sum_p\omega(p)
 =\sum_p\omega(p)f(p).
 \end{aligned}
\]
Equality holds for decreasing $f$ with ties ordered arbitrarily,
since each $B_t$ is then an initial segment. Applying the same
minimum formula to $-f$ gives the maximum for increasing $f$
and hence the asserted difference of extrema.
\end{proof}

\begin{lemma}\label{lem:orderdifference}
There exist a function $a_*:\Sigma\to A$ and two
orderings giving $\omega^+,\omega^-$ such that, with
\[
      \Delta_i=\sum_{a\in A}\left|
         \sum_{p:\,a_*(j_i(p))=a}
                     (\omega^+(p)-\omega^-(p))\right|,
\]
one has
\begin{equation}\label{eq:orderdifference}
              \sum_i\Delta_i\ge
                        \frac{N\sqrt{bm}}{4K\sqrt{n\log(32K)}}
             \ge\frac{N\sqrt{bm}}{8K^2\sqrt n}.
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Truncation}
Partition $\{1,\ldots,n\}$ into $\lceil n/b\rceil$ nonempty
blocks of size at most $b$. Put $\tau=2\sqrt{b\log(32K)}$ and
$T_\tau(x)=\max(-\tau,\min(x,\tau))$. For each $p$ write
\[
 R_{iB}(p)=\sum_{l\in B}\xi_{il}y_{j_i(p),l},\qquad
 f_B(p)=m^{-1/2}\sum_i T_\tau(R_{iB}(p)).
\]
Set $f=\sum_B f_B$ and let $f'$ be the corresponding sum
with $T_\tau(x)$ replaced by $x-T_\tau(x)$. At fixed $p$ the sums
$R_{iB}(p)$ for distinct pairs $(i,B)$ are independent and
symmetric. Both transformations are odd and hence centered.

Write $R=R_{iB}(p)$ and $s=|B|$. Then
$\mathbb E T_\tau(R)^2\le\mathbb E R^2=s$.
For $z\ge0$ independence gives
$\mathbb E e^{zR}=(\cosh z)^s\le e^{sz^2/2}$ by
$(2j)!\ge2^j j!$ in the power series.
Applying Markov's inequality with $z=u/s$ to both tails
gives $\Pr(|R|>u)\le2e^{-u^2/(2s)}$ for $u>0$. Hence
\[
 \begin{aligned}
 \mathbb E(R-T_\tau(R))^2
 &=\int_0^\infty 2x\,\Pr(|R|>\tau+x)\,dx\\
 &\le 4e^{-\tau^2/(2s)}\int_0^\infty x e^{-x^2/(2s)}\,dx
 =4s(32K)^{-2b/s}\le\frac{s}{256K^2}.
 \end{aligned}
\]
Summing variances at fixed $p$ and dividing by $m$ bounds
the second moments of $f(p),f'(p)$ by $n,n/(256K^2)$,
respectively. No independence across $p$ is needed.
Consequently, writing $|f|_2^2=N^{-1}\sum_p f(p)^2$,
\[
        \mathbb E_\xi |f|_2\le\sqrt n,\qquad
        \mathbb E_\xi |f'|_2\le\sqrt n/(16K).
\]
\proofstep{Width of the truncated sum} For any bounded flags $D,E$ and a third flag $J$, expansion
of \eqref{eq:metriccs} (Lemma~\ref{c06b:lem-metriccs}) with $O=0$ and both orders of
$D,E$ gives
\[
       |\langle D,J\rangle-\langle E,J\rangle|
                                  \le d(D,E)\,\|J\|.
\]
Thus $|W_{Y_0}(f)-W_{Y_1}(f)|\le2d(Y_0,Y_1)|f|_2$. Both $Y_0$ and $f+f'$ repeat the data of
\eqref{eq:hardflag} in every $v$ block, so the expected
width before truncation is at least $\sqrt n/K$.
By \eqref{eq:width}, $W_{Y_0}(f')\le2|f'|_2$. Applying
the triangle inequality for $W_{Y_0}$ to $f+f'$ and using
\eqref{eq:wordprojection} thus gives
\[
     \mathbb E_\xi W_{Y_1}(f)\ge
        \frac{\sqrt n}{K}-\frac{\sqrt n}{4K}
                           -\frac{\sqrt n}{8K}
         =\frac{5\sqrt n}{8K}.
\]
\proofstep{Choice of the block}
By subadditivity $\sum_B\mathbb E_\xi W_{Y_1}(f_B)$ is at
least $5\sqrt n/(8K)$. Since $\lceil n/b\rceil\le5n/(4b)$,
one fixed block $B$ has expected width at least
$b/(2K\sqrt n)$. Fix a realization of the signs attaining
at least this value for that block.

Choose a single injection $\iota:\{-1,1\}^B\to A$,
possible since $2^{|B|}\le2^b\le|A|$. Put
$a_*(j)=\iota((y_{jl})_{l\in B})$ and define
\[
 f_i(\iota(z))=m^{-1/2}T_\tau\left(\sum_{l\in B}\xi_{il}z_l\right),
 \qquad f_B(p)=\sum_i f_i(a_*(j_i(p))),
\]
extending $f_i$ by zero elsewhere. Choose the maximizing
and minimizing orders for this one function $f_B$ in
Lemma~\ref{c06b:lem-omega}. Grouping the difference by $i$
and the value of $a_*$ gives
\[
 \frac{Nb}{2K\sqrt n}\le NW_{Y_1}(f_B)
 \le \frac{\tau}{\sqrt m}\sum_i\Delta_i .
\]
This proves \eqref{eq:orderdifference}, since
$\log(32K)\le4+(K-1)\le4K^2$ for $K\ge1$.
\end{proof}

\subsection{Involutions acting at separate positions}\label{c06:involutions}

\sectionopening{In this subsection, we move the operators $u_{\ell,a,v}$
to disjoint copies $S_j$ of $S_0$, define involutions $T_{\ell i}$ commuting at distinct positions, and find a flag $Z$ split by the tuple map and nearly fixed by
all of them (Lemma~\ref{lem:wordmotion}), using the reindexing $Q$ of
\eqref{eq:hardflag} and Lemma~\ref{c06:lem-groupcenter}. The flag $Z$ is
used in Subsections~\ref{c06:indicators} and~\ref{c06:selection}.}

For each $j\in\Sigma$ take a fresh copy $S_j$ of $S_0$,
the copies pairwise disjoint and disjoint from $S_0\cup T$.
Let $\sigma_j$ exchange $S_0$ with $S_j$ by the chosen
bijection and fix everything else. Denote by
$u^{(j)}_{\ell,a,v}$ the operator given by the image of
the graph of $u_{\ell,a,v}$ under $\sigma_j$.
This is again an automorphism, by the dimension and kernel
conditions on the projections of the graph. The equations
for inverses are preserved since graph composition uses
only intersection and scalar projections. Operators on
disjoint supports commute. Indeed the argument proving
Lemma~\ref{lem:fresh}(1) applies to any graph with a
support disjoint from that of the given subspace. In
particular it preserves the graph of a second operator
when acting on both coordinates, which gives commutation.

Write $v[j\leftarrow v']$ for the tuple replacing the
entry at $j$ by $v'$. Act on the coordinates $x_v$, $v\in C^\Sigma$, by
\[
       (G_{\ell j} x)_v=
          u^{(j)}_{\ell,a_*(j),v_j}
                      x_{v[j\leftarrow\tau_\ell v_j]}.
\]
These involutions commute at different $j$, even for
distinct $\ell$. Acting on $H^P$ by the same formula
for every $s$, they preserve $Y_0$ since each coefficient
operator preserves the cuts of $F$ by disjoint supports.
Now define $T_{\ell i}$ on $H^P$ by using $G_{\ell,\pi_s(i)}$
in column $s$. This involution carries the tuple
$v\circ\pi_s$ to the same tuple with the coordinate at $i$
transformed by $\tau_\ell$. Thus it preserves the splitting
condition defining $Y_1$. In each column $s$, distinct positions $i,i'$ use
distinct indices $\pi_s(i),\pi_s(i')$. Thus $T_{\ell i}$
commutes with $T_{\ell' i'}$ for $i\ne i'$, even if
$\ell\ne\ell'$. We need no commutation at a common position.
The graphs are obtained from the coefficient graphs by
scalar projections, inverse images and intersections, so
all are supported on $V=T\cup\bigcup_j S_j$, disjoint from $S_0$.

\begin{lemma}\label{lem:wordmotion}
Put $d_*=\sqrt2 K/\sqrt n$. There is a flag $Z$ with support
in $V$, split by the tuple map, with jump points in $[-1,1]$
and the same mean as $Y_1$, such that for
$m_i=\max_\ell d(Z,T_{\ell i}Z)$ one has
\begin{equation}\label{eq:wordmotion}
 d(Y_1,Z)\le 2r d_*,
 \qquad
 \sum_i m_i\le 2\sqrt m\,d_*\min\{r^2-1,2r\sqrt{r-1}\}.
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{A common fixed flag for each $\ell$}
Repeat $Y_0$ over $x\in\{0,1\}^\Sigma$, obtaining $\widehat Y_0$.
For fixed $\ell$, let $A_\ell$ act by $\prod_jG_{\ell j}^{x_j}$
in block $x$. This preserves $\widehat Y_0$. Extend the binary
reindexing $Q$ of \eqref{eq:hardflag} independently of $v$.
Since $Q$ and $Q^{-1}$ each have displacement at most
$K/\sqrt n$, the triangle inequality gives
\[
 d(\widehat Y_0,QA_\ell Q^{-1}\widehat Y_0)\le 2K/\sqrt n.
\]
The preimage of $(x,s)$ under $Q$ is $(x\circ\pi_s^{-1},s)$.
Thus in column $s$ of target block $x$ the conjugate acts by
\[
 \prod_j G_{\ell j}^{x_{\pi_s^{-1}(j)}}
       =\prod_i G_{\ell,\pi_s(i)}^{x_i}.
\]
Consequently the operator on block $x$ is
$\prod_i T_{\ell i}^{x_i}$. Squared distance averages over
these blocks. Projection to the splitting for the tuple map commutes
with each product by Lemma~\ref{c06b:lem-splitproj}(a)
and is nonexpanding, so
\[
 \mathbb E_x d\left(Y_1,\prod_i T_{\ell i}^{x_i}Y_1\right)^2
      \le 4K^2/n=2d_*^2 .
\]
Uniform $x\in\{0,1\}^\Sigma$ induces the uniform distribution on the generated
group, since the product map is a surjective homomorphism
with equal fiber sizes. By \eqref{eq:groupcenter} the
involutions for this $\ell$ have a common fixed flag $X_\ell$
within $d_*$ of $Y_1$.

\proofstep{Successive projections}
Order $J$ as $\ell_1,\ldots,\ell_r$. Start at $Z_0=Y_1$.
In pass $h$ project once onto the fixed flags of each
$T_{\ell_h i}$ in turn, ending at $Z_h$. Write $l_{hi}$
for the length of the step at $i$. By
Lemma~\ref{c06b:lem-fixproj} each step preserves the fixed
conditions already achieved in this pass, as well as the
splitting for the tuple map and support in $V$. The mean and jump
interval are preserved by Lemma~\ref{c06:lem-sublattice}.
Put $Z=Z_r$.

The distance to $X_{\ell_h}$ cannot increase in pass $h$.
Thus $d(Z_h,Y_1)\le d(Z_{h-1},Y_1)+2d_*\le2h d_*$
by induction. Both endpoints of this pass are within
$(2h-1)d_*$ of $X_{\ell_h}$. Summing the drops in squared
distance and using \eqref{eq:metriccs} gives
\[
 \begin{aligned}
 \sum_i l_{hi}^2
 &\le d(Z_{h-1},X_{\ell_h})^2-d(Z_h,X_{\ell_h})^2\\
 &\le d(Z_{h-1},Y_1)^2-d(Z_h,Y_1)^2
                      +2d(Z_{h-1},Z_h)d_* .
 \end{aligned}
\]
The first line bounds the sum by $(2h-1)^2d_*^2$.
In the second use $d(Z_{h-1},Z_h)\le2(2h-1)d_*$ and sum
over $h$. The terms involving $Y_1$ telescope, giving
\[
 d(Z,Y_1)^2+\sum_{h,i} l_{hi}^2\le4r^2d_*^2 .
\]

At the end of its own pass each involution has zero
displacement. In any later pass a step at another position
cannot increase its displacement, by commutation with that
projection and nonexpansion. At its own position the increase
is at most twice the step length by the triangle inequality.
Thus $m_i\le2\sum_{h=2}^r l_{hi}$, including $m_i=0$ if $r=1$.
Cauchy--Schwarz within each pass gives
\[
 \sum_i m_i\le2\sqrt m\,d_*\sum_{h=2}^r(2h-1)
             =2\sqrt m\,d_*(r^2-1).
\]
Applying it instead to all $(r-1)m$ steps together gives
$\sum_i m_i\le 4r\sqrt{(r-1)m}\,d_*$ by the telescoping
bound. This proves \eqref{eq:wordmotion}.
\end{proof}

\subsection{A dimension estimate by independent indicators}\label{c06:indicators}

\sectionopening{In this subsection, we bound the degrees $\deg_Z D_i$ of
diagonal subspaces by the increments $\omega$ of an ordering and the
averaged dimensions of the test spaces, with errors controlled by
$d(Z,Y_1)$ (Lemma~\ref{lem:ordershares}). The proof inserts the test spaces
one at a time, as for a sum of independent Bernoulli variables. The lemma
is applied in Subsection~\ref{c06:selection}.}

For $i,j\in\Sigma$ and $u\in C$ let $X_{iju}\subset H$
have a countable support contained in $S_j\cup V^c$.
Put
\[
    D_i=\operatorname{diag}
        (X_{i,j_i(p),v_{j_i(p)}})_{p\in P},\qquad
    x_i(p)=\delta(X_{i,j_i(p),v_{j_i(p)}}).
\]

\begin{lemma}\label{lem:ordershares}
Put $\kappa_1=1/2$ and $\kappa_m=\tfrac12\sqrt{m/(m-1)}$
for $m\ge2$. For each ordering defining $\omega$ there are
numbers $e_i\ge0$ independent of the test spaces, satisfying
\begin{align}
 \left(\sum_i e_i^2\right)^{1/2}
    &\le N\kappa_m d(Z,Y_1),\notag\\
 \deg_Z D_i &\le
           \sum_{p\in P}\omega(p)\frac1{|C|}
                        \sum_{u\in C}\delta(X_{i,j_i(p),u})+e_i .
                     \label{eq:ordershares}
\end{align}
In particular $\sum_i e_i\le N\sqrt m\,\kappa_m d(Z,Y_1)$.
\end{lemma}
\begin{proof}
\proofstep{Moving the supports}
Fix arbitrary tests for all $i$. For each $i$ take the
union of the parts outside $V$ of the chosen supports of its
$X_{iju}$. Swap each such countable union with a fresh copy,
choosing the copies pairwise disjoint and outside $V$ and all
original unions. Use a separate permutation for each $i$.
It fixes $V$ pointwise, so preserves $\deg_Z D_i$ and every
$x_i(p)$ for that $i$. At a fixed $p$ the scalar spaces in
the $D_i$ now have disjoint supports avoiding $T$, since
the $j_i(p)$ are distinct. We need no independence between
different coordinates $p$.

\proofstep{Weighted insertion}
Take nonnegative integers $c_i$ and write $M=\sum_i c_i$.
Start with $U_k=H^P$ for $k\le0$ and $U_k=0$ for $k>0$.
Insert each $D_i$ once, changing all positive cuts simultaneously by
\[
 U'_k=U_k+(U_{k-c_i}\cap D_i),\qquad k\ge1.
\]
These cuts remain diagonal and nested, vanishing above the
sum of the weights inserted so far. For any subspace $B$,
\[
 \delta(B\cap U'_k)-\delta(B\cap U_k)
 \ge\delta(B\cap U_{k-c_i}\cap D_i)-\delta(B\cap U_k\cap D_i).
\]
Indeed the sum of the two intersections lies in $B\cap U'_k$
and $U_k\subseteq U_{k-c_i}$. There is equality for $B=H^P$.
Summing for $k\ge1$ leaves $c_i\delta(B\cap D_i)$ on the
right, including zero for $c_i=0$. Integrate for $B=Z(t)$
and use equality for $B=H^P$ in the constant term of the
degree. For the final flag $U$ with cut $U_k$ on $(k-1,k]$
we get
\begin{equation}\label{eq:indicator}
 \sum_i c_i\deg_Z D_i\le\sum_{k=1}^M\deg_Z U_k=N\langle Z,U\rangle .
\end{equation}
The equality follows from the quadrant formula since the
integer jump of $U$ is the sum of its upper indicators
at $1,\ldots,M$.

\proofstep{The variance}
At coordinate $p$ let $q_k$ denote the dimension of the
current scalar cut. Its support lies in the union of the
supports used earlier in this coordinate. Modularity and
\eqref{eq:independent} therefore give
\[
 q'_k=(1-x_i(p))q_k+x_i(p)q_{k-c_i}.
\]
This is the recursion for adding $c_i$ times one independent
Bernoulli variable with success probability $x_i(p)$.
The normalized law of $U$ averages these laws over uniform
$p$. Write $s_p=\sum_i c_i x_i(p)$, $\mu_i=\mathbb E_p x_i(p)$
and $\mu=\mathbb E_p s_p$. Thus
\begin{equation}\label{eq:bernoullivariance}
 \|U-\mu\|^2
 =\mathbb E_p\left(\sum_i c_i^2 x_i(p)(1-x_i(p))+(s_p-\mu)^2\right)
 \le\kappa_m^2\sum_i c_i^2 .
\end{equation}
To prove the inequality put
$b_i(j)=|C|^{-1}\sum_u\delta(X_{iju})-\mu_i$.
For $i\ne h$, the pair $j_i,j_h$ is uniform on distinct
ordered indices by the permutation construction. Conditional
on this pair the two entries of $v$ are independent and
uniform in $C$. Since $\sum_j b_i(j)=0$, we obtain
\[
 \operatorname{Cov}(x_i,x_h)
 =\frac1{m(m-1)}\sum_{j\ne l} b_i(j)b_h(l)
 =-\frac{\langle b_i,b_h\rangle}{m-1}
\]
with the inner product averaged over $\Sigma$. For $m\ge2$
the variance is consequently
\[
 \sum_i c_i^2\mu_i(1-\mu_i)
 +\frac{\sum_i c_i^2\|b_i\|^2-\|\sum_i c_i b_i\|^2}{m-1}.
\]
Both $\mu_i(1-\mu_i)$ and $\|b_i\|^2$ are at most $1/4$,
the latter being the variance of a variable in $[0,1]$.
This proves the bound. For $m=1$ only the first sum occurs.

\proofstep{Comparison and uniformity}
Since $Z,Y_1$ have the same mean, centering $U$ leaves the
difference of their pairings with $U$ unchanged.
Equations \eqref{eq:metriccs} and \eqref{eq:bernoullivariance}
bound its absolute value by $\kappa_m\|c\|_2 d(Z,Y_1)$,
where $\|c\|_2^2=\sum_i c_i^2$.
The flag $Y_{1,p}$ for any ordering is supported on $T$,
disjoint from the supports of the scalar cuts $U_{k,p}$.
Thus \eqref{eq:independent} gives
$\deg_{Y_{1,p}} U_{k,p}=\omega(p)\delta(U_{k,p})$.
Integrating \eqref{eq:levels} for each $U_k$ and using
$\sum_{k=1}^M\delta(U_{k,p})=s_p$ yields
$N\langle Y_1,U\rangle\le\sum_p\omega(p)s_p$.
Together with \eqref{eq:indicator} this gives
\[
 \sum_i c_i\deg_Z D_i
 \le\sum_p\omega(p)s_p+N\kappa_m\|c\|_2 d(Z,Y_1).
\]

Transport only the ordering by each common permutation of
$C$. By the invariance of $Y_1$ the increments are transported
with it. After changing variables on the right and averaging,
each $x_i(p)$ is replaced by
$|C|^{-1}\sum_u\delta(X_{i,j_i(p),u})$.
Define $e_i$ as the supremum over the original tests for $i$
of the excess of $\deg_Z D_i$ over the main term in
\eqref{eq:ordershares}. This is nonnegative by the zero
tests and at most $2N$ by the jump bounds. For each $i$
choose tests within $\eta$ of this supremum. The preceding
argument applies to all these choices simultaneously, and
moving their supports preserved the excesses. Letting
$\eta$ decrease to zero gives
\[
 \sum_i c_i e_i\le N\kappa_m\|c\|_2 d(Z,Y_1).
\]
The $e_i$ are independent of $c$. Clearing denominators
and then using continuity extends the inequality to all
nonnegative real weights. Taking $c_i=e_i$ proves the
claimed square sum bound, immediately if every $e_i$ is
zero and otherwise by division by $\|e\|_2$. The last
assertion follows by Cauchy--Schwarz.
\end{proof}

\subsection{Selection and passage to a single subspace}\label{c06:selection}

\sectionopening{In this subsection, we prove Theorem~\ref{thm:weightedhall}:
we choose a position $i$ with small error, stack the cuts of $Z$ into one
subspace $Y_*$, and put the original operators back by
Lemma~\ref{lem:complement}. The ingredients are
Lemmas~\ref{lem:orderdifference}, \ref{lem:wordmotion}
and~\ref{lem:ordershares}.}

\begin{proof}[Proof of Theorem~\ref{thm:weightedhall}]
\proofstep{Choice of the position $i$} Use Lemma~\ref{lem:ordershares} for both orders from
Lemma~\ref{lem:orderdifference}. Put
\[
 \epsilon_i=\max\{e_i^+,e_i^-,N m_i/2\},\qquad d_0=d(Z,Y_1).
\]
Recall the step lengths $l_{hi}$ from Lemma~\ref{lem:wordmotion}.
Its proof gives $m_i\le2\sum_{h=2}^r l_{hi}$ and
$d_0^2+\sum_{h,i}l_{hi}^2\le4r^2d_*^2$, where
$d_*=\sqrt2 K/\sqrt n$. By Cauchy--Schwarz and the two
square sum bounds of Lemma~\ref{lem:ordershares},
\[
 \sum_i\epsilon_i^2
 \le N^2\left(2\kappa_m^2 d_0^2+(r-1)\sum_{h,i}l_{hi}^2\right)
 \le 4N^2r^3 d_*^2
\]
since $2\kappa_m^2\le1$ and $r\ge1$. For $r=1$ the
empty sum in the bound on $m_i$ is zero. Hence
\eqref{eq:orderdifference} yields
\[
 \sum_i\epsilon_i\le 2\sqrt2\,Nr^{3/2}K\sqrt{m/n}
 \le\frac{8\sqrt2\,r^{3/2}K^2\sqrt{\log(32K)}}{\sqrt b}
       \sum_i\Delta_i .
\]
As $\sum_i\Delta_i>0$ and $8\sqrt2<12$, some $i$ satisfies
\begin{equation}\label{eq:slackposition}
 \epsilon_i<L_*\Delta_i,\qquad
 L_*=\frac{12r^{3/2}K^2\sqrt{\log(32K)}}{\sqrt b}.
\end{equation}
Fix this $i$ before choosing test spaces. Both versions of
\eqref{eq:ordershares} hold with error at most $\epsilon_i$.
Since $T_{\ell i}$ preserves dimension, the directed loss
at each cut is half its $d_1$ displacement. The cut integral
in the proof of Lemma~\ref{lem:sheartest} therefore gives
\[
 \int_{-2}^2 e(Z(t),T_{\ell i}Z(t))\,dt
 \le \tfrac N2 d(Z,T_{\ell i}Z)\le \epsilon_i
 \qquad(\ell\in J).
\]

\proofstep{Stacking the cuts}
Choose an integer $M\ge4$ with
$M>4N/(L_*\Delta_i-\epsilon_i)$.
Use a direct sum of $M$ subspaces
\[
           Y_*=\bigoplus_{j=0}^{M-1} Z(-2+4j/M).
\]
For every $D\subset H^P$ the function
$\phi_D(t)=\delta(Z(t)\cap D)$ is decreasing with values in
$[0,N]$, so
\[
   \tfrac M4\int_{-2}^2\phi_D\le\sum_{j=0}^{M-1}\phi_D(-2+4j/M)
        \le\tfrac M4\int_{-2}^2\phi_D+N .
\]
In particular the nonnegative quantity
\[
    E=\delta(Y_*)-\tfrac M4(\deg_Z H^P+2N)
\]
is at most $N$. Set $a(p)=a_*(j_i(p))$ and
$n_a=|\{p:a(p)=a\}|$. Define
\[
     w^\nu_a=\frac M4\sum_{p:\,a(p)=a}(\omega^\nu(p)+2)
                         + E\, n_a/N .
\]
Since the means agree,
$\sum_p\omega^\nu(p)=\deg_{Y_1}H^P=\deg_ZH^P$. With
$|\omega^\nu|\le1$, $0\le E\le N$ and $M\ge4$ this gives
\[
 \begin{aligned}
 \sum_a w^\nu_a&=\tfrac M4(\deg_ZH^P+2N)+E=\delta(Y_*),\\
 0\le w^\nu_a&\le\tfrac{3M}4 n_a+n_a\le Mn_a,\\
 \sum_a|w^+_a-w^-_a|&=\tfrac M4\Delta_i .
 \end{aligned}
\]
The choice of $M$ gives
\[
 \epsilon:=\tfrac M4\epsilon_i+N
 <\tfrac M4 L_*\Delta_i=L_*\sum_a|w^+_a-w^-_a|.
\]
Since $\log(32K)\le4K^2$, we have
$L_*\le24r^2K^3/\sqrt b$, which implies \eqref{eq:weightslack}.
For a test $D_i$ as in
Lemma~\ref{lem:ordershares} put
$\bar x_j=|C|^{-1}\sum_u\delta(X_{iju})$. The sum estimate
and \eqref{eq:ordershares} give
\begin{align}
 \delta(Y_*\cap D_i^M)
     &\le \frac M4 \sum_{p\in P}
           (\omega^\nu(p)+2)\,\bar x_{j_i(p)}+\epsilon .
                                    \label{eq:stackhall}
\end{align}
Here $\delta(D_i)=\sum_p\bar x_{j_i(p)}$ since each
fixed $s$ sees equally many tuples with each element of $C$ at
$\pi_s(i)$. The endpoint error is uniform in $D$ because the
difference between the left and right sums telescopes to
$\phi_D(-2)-\phi_D(2)\le N$. For motion, apply the upper
bound to $\delta(Z(t))$ and the lower bound to the decreasing
function $\delta(Z(t)\cap T_{\ell i}Z(t))$. Subtraction gives
\[
 e(Y_*,T_{\ell i}^{\oplus M}Y_*)\le
 \tfrac M4\int_{-2}^2 e(Z(t),T_{\ell i}Z(t))\,dt+N
 \le\epsilon .
\]
Thus the same grid works for every test and every involution.

\proofstep{The original operators} For each $j$ use the exact assertion of
Lemma~\ref{lem:complement} for $\sigma_j$, with
$R=V\setminus S_j$, on the finite family of all original
graphs. Indeed $\sigma_j$ exchanges $S_0$ and $S_j$,
so fixes $R$ pointwise since $S_0\cap V=\varnothing$.
This gives an automorphism $\theta_j$ supported off
$V\setminus S_j$ with
\[
       \theta_j u_{\ell,a,v}=u^{(j)}_{\ell,a,v}\theta_j .
\]
The equality follows because application on both coordinates
of a graph is conjugation. Use $\theta_{j_i(p)}$ on coordinate
$p$ in every summand and denote the resulting automorphism
by $\Theta$. Set $S=V$ and use $Y=\Theta^{-1}Y_*$, with
the following reindexing of the coordinates. Display the
coordinate at $j_i(p)$ first. More precisely, use
\[
 \beta=\{(t,s,w):0\le t<M,\ t\in\mathbb Z,\ s\in\alpha,\
                       w\in C^{\Sigma\setminus\{\pi_s(i)\}}\}.
\]
The coordinate $(t,v,s)$ corresponds to $(v_{\pi_s(i)},h)$
with $h=(t,s,v|_{\Sigma\setminus\{\pi_s(i)\}})$.
Put $\lambda(h)=a_*(\pi_s(i))$. Then
$|C|\,|\lambda^{-1}(a)|=Mn_a$. The tuple map determines
the displayed coordinate, and $\Theta$ acts separately at
each coordinate, so $Y$ splits for the displayed coordinate.
Also $\Theta U_\ell\Theta^{-1}$ becomes the direct sum of
the $T_{\ell i}$, since the updated tuple leaves $j_i(p)$
unchanged. This proves the required motion inequality.

\proofstep{The test spaces} Finally given the spaces in \eqref{eq:weightedhall}, use
$X_{iju}=\theta_j X_{a_*(j),u}$ in \eqref{eq:stackhall}.
Other test rows may be set to zero. The graph of
$\theta_j$ has a support in $S_j\cup V^c$ and $X_{a,u}$
has one in $V^c$. Their union supports the image space,
obtained by intersection with the graph and projection.
This argument allows $X_{a,u}$ to use indices in $S_0$. Each $\theta_j$ preserves dimension. The diagonal space on the left
of \eqref{eq:stackhall} is the image under $\Theta$ of the
diagonal space of \eqref{eq:weightedhall}. Grouping the
right side by $a$ gives the claimed bound since the extra
term $E n_a/N$ in the weights is nonnegative. This proves
all the assertions.
\end{proof}

\section{Simultaneous selection with prescribed dimension bounds}
\label{sec:rado}

\sectionopening{In this section, we work in a complete dimension family
with complements (Lemma~\ref{c06:lem-complements}) and prove a Hall-type
equality for the largest value $b_K$ (Theorem~\ref{thm:finitehall},
Subsection~\ref{c06:finitehall}) and a simultaneous selection of subspaces
$B_i\subseteq z_iH$ of bounded dimension under finitely many tests
(Theorem~\ref{thm:rado}, Subsection~\ref{c06:several}). The selection is
used in Section~\ref{sec:operators}.}

In this section use any complete dimension family with the
three support properties, the countable exact property and
complements of subspaces of $H$, as in
Lemma~\ref{lem:complement}. A subspace is \emph{off $S$}
if it admits a countable support disjoint from $S$. A map
between subspaces in the family is understood to have its
graph in the family. Its rank is the dimension of its
image. Images, inverse images and kernels of these maps
are in the family by intersection with the graph and
projection. Exactness follows by applying dimension
additivity to the two coordinate projections of the graph.
Composition and addition of maps are obtained by taking
the common solutions of their graph equations and projecting
by scalar matrices, and thus satisfy the same convention.
Intersections, finite sums and all these operations preserve
any common support.

\begin{lemma}\label{c06:lem-complements}
\begin{enumerate}
\item Every subspace of $H^m$ has a complement in the family.
Intersecting a complement with any larger space gives a relative
complement, and projections along such complements have graphs in the
family.
\item If the data have a common countable support disjoint from
a countable $R$, these choices can be made off $R$. More generally,
any finite list of objects satisfying permutation-equivariant subspace
and dimension relations on these data can be chosen off $R$.
\end{enumerate}
\end{lemma}
\begin{proof}
The case $m=1$ holds by assumption. For $X\subset H^{m-1}\times H$
let $U$ be its first projection and $V$ its kernel in the last factor.
Choose complements $C,D$ of $U,V$ by induction. An element of
$X\cap(C\times D)$ has first coordinate in $U\cap C=0$, then last
coordinate in $V\cap D=0$. Exactness gives
$\delta(C\times D)=m-\delta(U)-\delta(V)=m-\delta(X)$,
so $E=C\times D$ complements $X$. For $X\subseteq B$, decomposing
each element of $B$ gives $B=X\oplus(B\cap E)$. The projection graph
is the scalar matrix image of $X\times(B\cap E)$ under
$(x,y)\mapsto(x+y,x)$.

Fix the common support $T$ of the data. Swap the union of the
supports of the chosen objects outside $T$ with a fresh copy disjoint from that
union and from $R\cup T$. This is possible by countability and
the uncountable index set. The permutation fixes the data and
preserves all the relations, including the graph equations.
\end{proof}

\subsection{A finite Hall equality}\label{c06:finitehall}

\sectionopening{In this subsection, we prove that the supremum $b_K$ of
$f_K$ over subspaces off $S$ equals the infimum of $\delta(K\cap G^m)$ over
subspaces $G\subseteq H$ off $R$ of dimension $p$
(Theorem~\ref{thm:finitehall}). The proof builds a chain of spaces $W_j$
and absorbs it by \eqref{eq:absorb}. The theorem is applied in
Subsection~\ref{c06:several}.}

Let $S,R$ be disjoint countable sets of indices.
For $K\subseteq H^m$ supported on $S\cup R$, $0\le p\le1$,
put
\[
 f_K(A)=\delta(K\cap A)-(1-p)\delta(A),\qquad
 b_K=\sup_{A\subseteq H^m\text{ off }S} f_K(A).
\]

\begin{theorem}\label{thm:finitehall}
There is a greatest subspace attaining $b_K$ among subspaces
off $S$, and it is supported on $R$. One has
\begin{equation}\label{eq:finitehall}
       b_K=\inf_{\substack{G\subseteq H\text{ off }R\\
                              \delta(G)=p}}\delta(K\cap G^m).
\end{equation}
Given finitely many tests $K$ of possibly different sizes
with the same $S,R,p$, the same $G$ can come within any
positive tolerance of every infimum.
\end{theorem}
\begin{proof}
\proofstep{Attainment on the supremum side}
Write $b=b_K$. Subspaces off $S$ form a $d_1$-closed sublattice,
since the union of countably many chosen supports avoiding $S$
also supports the limit by isometry. The function $f_K$ is continuous
and supermodular by dimension additivity and
$(K\cap A)+(K\cap B)\subseteq K\cap(A+B)$.
Choose $A_i$ with $f_K(A_i)\ge b-2^{-i}$. Supermodularity bounds
the deficit of $\sum_{i=j}^k A_i$ by $\sum_{i=j}^k2^{-i}$.
Monotone sequences converge by completeness since $d_1$ on nested
spaces is the difference of dimensions. Letting $k$ and then $j$
tend to infinity gives a maximizer. Sums of maximizers maximize,
so increasing partial sums of maximizers approaching the supremal
maximizing dimension give a maximizer $M$ of that dimension.
For every maximizer $A$, $M+A$ thus equals $M$.

Every permutation fixing $S\cup R$ pointwise fixes $M$ by uniqueness.
Given $\sigma$ fixing $R$, move the part outside $R$ of an off-$S$
support of $M$ by such a permutation to a fresh set $T$ avoiding
$S\cup R\cup\sigma^{-1}S$. Thus $R\cup T$ still supports $M$.
The bijection $T\to\sigma T$ extends to a permutation fixing
$S\cup R$, since both complements in the remaining uncountable
index set have the same cardinality. It agrees with $\sigma$ on
$R\cup T$, hence $\sigma M=M$.

\proofstep{The inequality $g\ge b$} Write $g$ for the infimum,
whose domain is nonempty by Lemma~\ref{lem:fresh}. Each trial $G$
has support disjoint from $R$, so $\delta(M\cap G^m)=p\delta(M)$.
Intersecting inside $M$ gives
$\delta(K\cap G^m)\ge\delta(K\cap M)-(1-p)\delta(M)=b$.
Thus $g\ge b$. For $p=0$ both are zero.

\proofstep{A relative bound} If
$U\subseteq H$ is off $S\cup R$ and $Z\subseteq U^m$ is
off $S$, then
\begin{equation}\label{eq:relativehall}
                f_K(Z)\le\delta(U)b .
\end{equation}
Choose a complement $C$ of $U$ off $S\cup R$ by
Lemma~\ref{c06:lem-complements}. For $B=M\cap C^m$ independence
of $C$ from $M$ and $K\cap M$ gives $f_K(B)=\delta(C)b$.
Since $Z\cap B=0$ and $Z+B$ is off $S$, supermodularity yields
$f_K(Z)+\delta(C)b\le f_K(Z+B)\le b$, proving \eqref{eq:relativehall}.
Equality holds for $Z=M\cap U^m$ by the same independence.

\proofstep{The chain} Suppose $p>0$ and fix a trial $G$ giving the value
$h=\delta(K\cap G^m)$. For each $j\ge0$ we construct
$W_j\subseteq H^j$ of dimension $jp$, and a linear map
$\lambda_j:H^j\to H$, both off $R$. Also construct
$U_j\subseteq H$ off $S\cup R$, of dimension $p^j$.
Write
\[
 D_j=W_j\boxtimes K,\qquad O_j=\lambda_j^m(D_j),\qquad
 d_j=\delta(D_j).
\]
The arrays in $D_j$ have $j$ rows in $K$ with each column
in $W_j$. The map applies $\lambda_j$ to each column.
We maintain $Z_j\subseteq O_j\cap U_j^m$ off $S$, and put
$z_j=\delta(Z_j)$. Start at $j=0$ with the zero space and
map, $U_0=H$, $Z_0=0$.

\proofstep{The inductive step} At this step reindex the trial $G$ fixing $S\cup R$ so that
its support outside $S$ avoids a support for $U_j$. This
leaves $h$ unchanged. For this reindexing put
\[
   V=G^m,\quad U=U_j^m,\quad Z=Z_j,\quad
   r_j=e(Z,K+V),\quad P=V\cap\big((K\cap U)+Z\big).
\]
Take a permutation $\sigma$ interchanging $S$ with a fresh
copy, disjoint from all supports currently used. It fixes
$R$ and the chosen supports of $U_j,Z_j$ pointwise.
Choose an automorphism $L$ off $R$ implementing $\sigma$
on $P$ by the exact support property. Define
\begin{align*}
      W_{j+1}&=\{(w,u):w\in W_j,\ u+\lambda_j w\in G\},\\
      \lambda_{j+1}(w,u)&=L(u+\lambda_j w),\\
      U_{j+1}&=\sigma(G\cap U_j),\qquad
      Z_{j+1}=\sigma P .
\end{align*}
The first space is isomorphic to $W_j\oplus G$ by a shear,
and $G\cap U_j$ has dimension $p^{j+1}$ by independence.
Their new supports satisfy the requirements, since $\sigma$
moves $S$ away from itself without moving any previous
support into $S$. For an array in $D_{j+1}$ its new row
lies in $K$ and the sum of this row with the old value
lies in $V$. Thus
\[
       O_{j+1}=L^m\big(V\cap(K+O_j)\big).
\]
The reverse inclusion holds by choosing any preimage of
the old value in $D_j$. Hence $Z_{j+1}\subseteq O_{j+1}$,
and $P\subseteq V\cap U$ gives $Z_{j+1}\subseteq U_{j+1}^m$.

Forgetting the new row on $D_{j+1}$ has kernel $K\cap V$.
The image consists of those elements of $D_j$ whose old
value lies in $K+V$. Exactness and $Z\subseteq O_j$ give
\begin{equation}\label{eq:chainrank}
 d_{j+1}=d_j+h-e(O_j,K+V)\le d_j+h-r_j .
\end{equation}
To compute $z_{j+1}$, note that
\[
            (K+V)\cap U=(K\cap U)+(V\cap U).
\]
Indeed the right side is included, and independence of
$U_j$ from the joint support of $K,G$ gives dimension
$p^j\delta(K+V)$ on both sides by dimension additivity.
Put $A=K\cap U$, $B=V\cap U$. Then
$\delta(A\cap B)=p^j h$, and $Z\subseteq U$ gives
$e(Z,A+B)=r_j$. Therefore
\begin{align*}
 z_{j+1}=\delta(B\cap(A+Z))
   &=\delta(A\cap B)+e(Z,A)-e(Z,A+B)\\
   &=p^j h+e(Z,K)-r_j\\
   &\ge p z_j+p^j(h-b)-r_j ,
\end{align*}
since $e(Z,K)=p\delta(Z)-f_K(Z)$ and
\eqref{eq:relativehall} applies. Iteration gives for $n\ge1$
\[
       mp^n\ge z_n\ge n p^{n-1}(h-b)-\sum_{j<n}r_j .
\]

\proofstep{Absorption} Use \eqref{eq:absorb} at an index fresh for all the spaces
and outside $S\cup R$ to absorb the $n$ coordinates of
$W_n$. This gives a trial space of dimension $p$ off $R$.
On the $n$ by $m$ arrays, $W_n$ repeated in each column
is carried to that trial space in each of the $m$ entries,
while $K$ repeated in every row is carried to $K$ itself.
Thus their intersection has dimension $d_n/n$. By
\eqref{eq:chainrank},
\[
                ng\le d_n\le nh-\sum_{j<n}r_j .
\]
Hence $\sum_{j<n}r_j\le n(h-g)$, and the bound for $z_n$ gives
\[
   mp^n\ge np^{n-1}(h-b)-n(h-g).
\]
Letting trial values $h$ tend to $g$ gives $g-b\le mp/n$ for every
$n\ge1$, hence $g=b$.

\proofstep{Several tests} For finitely many tests $K_t$ apply the equality to the
block direct sum $K$. The supremum $b_K$ is the sum of
the individual suprema. Direct sums give one inequality.
For the other, filter any competitor $A$ by the initial
coordinate blocks and project each part to its last block
to get spaces $A_t$ off $S$. As in \eqref{eq:levels},
$\delta(A)=\sum_t\delta(A_t)$ and
$\delta(K\cap A)\le\sum_t\delta(K_t\cap A_t)$. This proves
additivity. For a trial $G$ the block intersection is the
sum of the individual intersections, each of dimension at
least its own infimum. Approximating the sum of the infima
therefore approximates all of them simultaneously.
\end{proof}

\subsection{Selection under several tests}\label{c06:several}

\sectionopening{In this subsection, we choose subspaces $B_i\subseteq
z_iH$ of dimension at most $r_i$ satisfying \eqref{eq:rado} for finitely
many tests simultaneously (Theorem~\ref{thm:rado}), by applying
Theorem~\ref{thm:finitehall} to matrix units at a fresh index. The theorem
is applied in Subsection~\ref{c06:common}.}

\begin{theorem}\label{thm:rado}
Let $S_0,S$ be disjoint countable sets of indices, and let
$z_i:H\to H$ for $i$ in a finite set $I$ be endomorphisms
supported on $S$. Give each $i$ a bound $r_i\ge0$.
Use finitely many tests consisting of a subset $I_t\subseteq I$
and a subspace $Y_t\subseteq H$ for each $t$.
For every $\eta>0$ there are simultaneous choices
\[
      B_i\subseteq z_iH\ \text{off }S_0,\qquad
                              \delta(B_i)\le r_i ,
\]
such that for each $t$ there are $X_i\subseteq H$ off $S$
and a subspace $Z\subseteq H$, possibly depending on $t$,
with $z_i X_i\subseteq Z$ for all $i$ and
\begin{equation}\label{eq:rado}
      \sum_{i\in I_t} r_i(1-\delta(X_i))+e(Z,Y_t)
                \le e\left(\sum_{i\in I_t}B_i,Y_t\right)+\eta .
\end{equation}
More precisely, fix a countable $R$ disjoint from $S$ containing
$S_0$ such that $S\cup R$ supports every $Y_t$. Then for each $t$
\[
 \sup_{\substack{D_i\text{ off }R\\\delta(D_i)\le r_i}}
 e\left(\sum_{i\in I_t}z_iD_i,Y_t\right)
 =
 \min_{\substack{X_i\text{ supported}\\\text{on }R}}
 \left\{\sum_{i\in I_t}r_i(1-\delta(X_i))+
 e\left(\sum_{i\in I_t}z_iX_i,Y_t\right)\right\}.
\]
One tuple $(D_i)_{i\in I}$ approximates every supremum
within $\eta$, with $B_i=z_iD_i$.
\end{theorem}
\begin{proof}
Such an $R$ exists by adjoining to $S_0$ the portions outside $S$
of chosen supports of the $Y_t$. For $I$ empty take $Z=0$.
We first prove \eqref{eq:rado} with $X_i$ supported on $R$ and
$B_i=z_iD_i$ as above.

\proofstep{Equal bounds} Otherwise first suppose all
bounds equal $\rho\in[0,1]$. Use matrix units $E_{ij}$
on $H$ indexed by $I\sqcup\{0\}$, where $0\notin I$,
at an index outside $S\cup R$.
Let $S'$ be $S$ enlarged by this index. Write $N=|I|+1$, $p=\rho/N$, and define
\[
       F:H^I\to E_{00}H,\qquad
                 F(x)=\sum_{i\in I} z_i E_{0i}x_i .
\]
By Lemma~\ref{lem:fresh} the matrix units preserve every
$Y_t$ and every graph of $z_i$, hence commute with $z_i$. For $L_t=H^{I_t}\subseteq H^I$ let
$K_t=L_t\cap F^{-1}Y_t$. These tests are supported on
$S'\cup R$. By Theorem~\ref{thm:finitehall} with $S',R,p$
choose $G$ off $R$ of dimension $p$ and for each $t$ a
greatest maximizer $A_t$ supported on $R$, so that
\[
       \delta(K_t\cap G^I)
           \le \delta(K_t\cap A_t)-(1-p)\delta(A_t)+\eta/N .
\]
Only the infima require approximation. Replace $A_t$ by
$A_t\cap L_t$, which keeps its support and the intersection
with $K_t$ and can only increase the right side. As $\delta(L_t\cap G^I)=p|I_t|$, exactness of $F$
rewrites the inequality as
\[
 p(|I_t|-\delta(A_t))+e(F A_t,Y_t)
              \le e(F(L_t\cap G^I),Y_t)+\eta/N .
\]
For $W\subseteq E_{00}H$ let
$P(W)=\sum_k E_{k0}W$. This is a direct sum of $N$
isomorphic copies of $W$. Its intersection with $Y_t$
is the direct sum of the images of $W\cap Y_t$ by the
same maps, by invariance of $Y_t$ under $E_{0k},E_{k0}$.
Thus
\[
                    e(P(W),Y_t)=N e(W,Y_t).
\]
Take
\[
     D_i=\sum_k E_{ki}G,\quad B_i=z_iD_i,\quad
     X_i=\operatorname{pr}_i A_t,\quad Z=P(F A_t).
\]
Each $D_i$ is off $R$ of dimension at most $Np=\rho$,
so $B_i$ is off $S_0$ and obeys the same bound. Also $P(F(L_t\cap G^I))$ is contained
in $\sum_{i\in I_t}B_i$. For $x\in A_t$, applying $E_{ik}$
to every coordinate keeps it in $A_t$, by disjoint
supports. The new $F$ value is $z_i E_{0k}x_i$.
Applying $E_{k0}$ and summing over $k$ proves
$z_i X_i\subseteq Z$. The $X_i$ are supported on $R$ and
$\delta(A_t)\le\sum_{i\in I_t}\delta(X_i)$.
Multiply the preceding inequality for $A_t$ by $N$ and
use the formula for $P$ to get \eqref{eq:rado}.

\proofstep{Arbitrary bounds} For arbitrary bounds choose $0<\rho\le1$ with
$(|I|+1)\rho\le\eta$. Duplicate index $i$ exactly
$\lfloor r_i/\rho\rfloor$ times, including all its copies
in a test precisely when $i\in I_t$. Use the result for
equal bounds with error $\rho$. For each $i$ sum the
spaces $D$ over its copies and likewise sum the spaces
$X$ for the individual test, using zero for an empty sum.
The new $B_i=z_iD_i$ is the sum of the old images, and
$\delta(D_i)\le\rho\lfloor r_i/\rho\rfloor\le r_i$.
All inclusions and support conditions persist. Writing
$r_i=k_i\rho+\theta_i$ with $0\le\theta_i<\rho$, we have
\[
 r_i(1-\delta(X_i))\le
 \rho\sum_{j=1}^{k_i}(1-\delta(X_{ij}))+\theta_i
\]
since the sum $X_i$ contains each copy $X_{ij}$. Thus the total
error is at most $(1+|I|)\rho\le\eta$, proving \eqref{eq:rado}.

\proofstep{Duality and attainment}
Fix a test. Write $T(X)=\sum_{i\in I_t}z_iX_i$ and denote the
objective on the minimum side by $\Phi(X)$. For any admissible
$D,X$, passage first modulo $Y_t$ and then modulo $Y_t+T(X)$ gives
\[
 e(T(D),Y_t)\le e(T(X),Y_t)+\sum_{i\in I_t}e(D_i,X_i)
 \le \Phi(X).
\]
Indeed each summand map into the last quotient kills $D_i\cap X_i$,
and independence gives $e(D_i,X_i)=\delta(D_i)(1-\delta(X_i))$.
Conversely the simultaneous choices above satisfy $T(X)\subseteq Z$,
so $\Phi(X)\le e(T(D),Y_t)+\eta$ for each test with its own $X$.
This proves equality with the infimum and simultaneous approximation.

To see attainment, put $J(X)=Y_t+T(X)$. The map $J$ preserves
coordinatewise sums and sends intersections into intersections.
Thus $\delta(J(X))$ is submodular by dimension additivity, and so
is $\Phi$, since $e(T(X),Y_t)=\delta(J(X))-\delta(Y_t)$.
The same quotient estimate in both directions bounds the change
of this loss by $\sum_{i\in I_t}d_1(X_i,X'_i)$, so $\Phi$ is continuous.
Tuples supported on $R$ form a closed sublattice as common fixed
points of isometries. Choose tuples within $2^{-j}$ of the infimum
at step $j$. By submodularity their intersection from $j$ through
$k$ has excess at most $\sum_{h=j}^k2^{-h}$. Letting $k$ and then
$j$ tend to infinity gives a minimizing tuple by monotone convergence
in each complete dimension lattice.
\end{proof}

\section{Comparison maps for two disjoint systems of weights}
\label{sec:operators}

\sectionopening{In this section, we turn the weights of
Theorem~\ref{thm:weightedhall} into two families of orthogonal idempotents
with disjoint supports and comparison maps $\phi_v$ between their images
(Theorem~\ref{thm:oprelation}). Subsection~\ref{c06:packing} reduces to
subspaces of $H$ (Lemma~\ref{c06:lem-packed}); Subsection~\ref{c06:common}
removes the common part of the two weights by Theorem~\ref{thm:rado}
(Lemma~\ref{c06:lem-cancel}); Subsection~\ref{c06:lifting} constructs the
maps $\phi_v$. The theorem is used in Section~\ref{sec:diagrams}.}

Write $\operatorname{rk}(f)=\delta(\operatorname{im} f)$
for maps with graphs in the family. Then
$\operatorname{rk}(f+g)\le\operatorname{rk}(f)+\operatorname{rk}(g)$
and, by exactness,
$\operatorname{rk}(fg)\le\min(\operatorname{rk}(f),\operatorname{rk}(g))$.
An idempotent is a linear map $q:H\to H$
with $q^2=q$. Orthogonality here means $q_iq_j=0$ for
$i\ne j$ in both orders. No inner product is used.

\begin{theorem}\label{thm:oprelation}
Assume the family and data of Theorem~\ref{thm:weightedhall}
with the exact support and complement properties. Put
\[
       D=\frac{200r^2K^3}{\sqrt b},\qquad \theta=8D .
\]
There exist two families of orthogonal idempotents
$q_a^\nu$ for $\nu=+,-$, $a\in A$, all off $S_0$, with
\[
 \begin{gathered}
     Q^\nu=\sum_a q_a^\nu,\qquad
     \operatorname{rk}(Q^+)=\operatorname{rk}(Q^-)=\sigma>0,\\
     \text{for each }a,\quad q_a^+=0\quad\text{or}\quad q_a^-=0 .
 \end{gathered}
\]
For $v\in C$ there are maps $\phi_v:Q^+H\to Q^-H$ such that,
writing
$U^\nu_{\ell v}=\sum_a u_{\ell,a,v}q_a^\nu$ on $Q^\nu H$,
\begin{align}
       \mathbb E_v\,2(\sigma-\operatorname{rk}\phi_v)
                        &<\theta\sigma,\notag\\
       \mathbb E_v\,\operatorname{rk}
            (\phi_v U^+_{\ell v}-U^-_{\ell v}\phi_{\tau_\ell v})
                        &<6D\sigma\qquad(\ell\in J).
                        \label{eq:oprelation}
\end{align}
Thus the two probability weights
$\operatorname{rk}(q^\nu_a)/\sigma$ have disjoint supports.
\end{theorem}

\subsection{Reducing the ambient power}\label{c06:packing}

\sectionopening{In this subsection, we absorb the coordinates $\beta$ of
the subspace $Y$ of Theorem~\ref{thm:weightedhall} by \eqref{eq:absorb},
obtaining subspaces $Y_v\subset H$ and idempotents $e_a$, and rewrite the
conclusions of that theorem as \eqref{eq:packedmotion} and
\eqref{eq:packedhall} (Lemma~\ref{c06:lem-packed}). These are used in
Subsection~\ref{c06:common}.}

Take the data $Y,\lambda,S,w^\nu,\epsilon$ of
Theorem~\ref{thm:weightedhall}. Split $Y$ over $v\in C$,
with components $Y_v^*\subset H^\beta$. Put $d_0=|\beta|$
and take matrix units $E_{hh'}$ indexed by $\beta$ at an
index $s$ outside $S_0$, the original set $S_{\rm old}=S$
and a chosen support of $Y$. Henceforth write
$S=S_{\rm old}\cup\{s\}$, still disjoint from $S_0$.
Use \eqref{eq:absorb} in each component to get
$Y_v\subset H$. Define
\[
    e_a=\sum_{\lambda(h)=a}E_{hh},\quad
    p_a=\operatorname{rk}(e_a)=|\lambda^{-1}(a)|/d_0,\quad
    V_{\ell v}=\sum_a e_a u_{\ell,a,v}.
\]
The $e_a$ are orthogonal with sum one, and commute with
all the $u_{\ell,a,v}$. Thus $V_{\ell v}$ is invertible
with inverse $V_{\ell,\tau_\ell v}$. Divide all weights
and $\epsilon$ by $d_0|C|$, retaining the same notation.

\begin{lemma}\label{c06:lem-packed}
With this notation,
\begin{align}
  0\le w_a^\nu\le p_a,\qquad
     \sum_a w^\nu_a&=\mathbb E_v\delta(Y_v),\qquad
     \epsilon<D\sum_a |w_a^+-w_a^-|,\notag\\
   \mathbb E_v e(V_{\ell v}Y_{\tau_\ell v},Y_v)
                             &\le\epsilon .\label{eq:packedmotion}
\end{align}
For arbitrary $X_{a,v}\subset H$ off the enlarged $S$
and any $L_v\subset H$ with $e_a X_{a,v}\subseteq L_v$,
one has
\begin{equation}\label{eq:packedhall}
     \sum_a (p_a-w^\nu_a)\mathbb E_v\delta(X_{a,v})
                \le\mathbb E_v e(L_v,Y_v)+\epsilon .
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{The change of coordinates}
Choose $h_0\in\beta$ and put $Q=E_{h_0h_0}H$. The isomorphism
and its inverse in \eqref{eq:absorb} are
\[
 P:Q^\beta\to H,\qquad P(x)=\sum_h E_{h h_0}x_h,\qquad
 P^{-1}(y)=(E_{h_0h}y)_h .
\]
Write $\mathcal A(W)=P(W\cap Q^\beta)$. For spaces $W,W'$
supported away from $s$, Lemma~\ref{lem:fresh} gives
\[
 \delta(\mathcal A(W))=\delta(W)/d_0,\qquad
 e(\mathcal A(W),\mathcal A(W'))=e(W,W')/d_0
\]
by preservation of intersections. In particular $Y_v=\mathcal A(Y_v^*)$,
and $\mathbb E_v\delta(Y_v)=\delta(Y)/(d_0|C|)$ by splitting.
This and the stated rescaling give the first line of
\eqref{eq:packedmotion}.

\proofstep{Transport of motion}
Let $T_v$ act diagonally by $u_{\ell,\lambda(h),v}$ on coordinate
$h$, with $\ell$ fixed. The matrix units preserve the graphs
of these operators by Lemma~\ref{lem:fresh}. Thus $T_v$ preserves
$Q^\beta$ in both directions and
\[
 PT_vP^{-1}=\sum_h E_{hh}u_{\ell,\lambda(h),v}=V_{\ell v}.
\]
Both $Y_v^*$ and $T_vY_{\tau_\ell v}^*$ have supports avoiding $s$.
Consequently
\[
 \mathbb E_v e(V_{\ell v}Y_{\tau_\ell v},Y_v)
 =\frac{e(U_\ell Y,Y)}{d_0|C|}
 =\frac{e(Y,U_\ell Y)}{d_0|C|}\le\epsilon .
\]
The middle equality uses equality of the total dimensions.
On individual components the reverse loss at $v$ equals the
forward loss at $\tau_\ell v$ by applying $V_{\ell v}^{-1}$.

\proofstep{Transport of the Hall tests}
Each $X_{a,v}$ is off $S_{\rm old}$, hence admissible in
\eqref{eq:weightedhall}, and is also preserved by all the matrix
units since it is off $\{s\}$. Put
\[
 D_v^*=\operatorname{diag}(X_{\lambda(h),v})_{h\in\beta},\qquad
 D_v=\mathcal A(D_v^*)=\bigoplus_a e_a X_{a,v}.
\]
Indeed the $h$-th summand of $P$ takes values in
$E_{hh}X_{\lambda(h),v}$ and $E_{h_0h}$ supplies the inverse
on that summand. Grouping by $a$ gives the formula because
each $E_{hh}$ preserves $X_{a,v}$. Thus
$\delta(D_v)=\delta(D_v^*)/d_0=\sum_a p_a\delta(X_{a,v})$.
By splitting and preservation of intersections,
\[
 \mathbb E_v\delta(D_v\cap Y_v)
 =\frac{\delta\big(Y\cap\bigoplus_v D_v^*\big)}{d_0|C|}
 \le\sum_a w_a^\nu\mathbb E_v\delta(X_{a,v})+\epsilon .
\]
Subtracting from the average dimension of $D_v$ gives
\eqref{eq:packedhall} first for $L_v=D_v$, then for any
$L_v\supseteq D_v$ by monotonicity of $e(\,\cdot\,,Y_v)$.
No support restriction on $L_v$ is needed.
\end{proof}

\subsection{Removal of the common part}\label{c06:common}

\sectionopening{In this subsection, we apply Theorem~\ref{thm:rado} with
three copies of each $e_a$ to obtain the idempotents $q_a^\nu$, and bound
the defects $h_v^\nu$, $k_v^\nu$ and the motion of $Z_v=Y_v+B$
(Lemma~\ref{c06:lem-cancel}), using Lemma~\ref{c06:lem-packed}. The bounds
are used in Subsection~\ref{c06:lifting}.}

Set $m_a=\max(w_a^+,w_a^-)$ and
\[
          \sigma=\sum_a(m_a-w^\nu_a)
             =\tfrac12\sum_a|w_a^+-w_a^-|>0.
\]
It is independent of $\nu$ since
$\sum_a w_a^+=\sum_a w_a^-$, and positive since
$\epsilon<D\sum_a|w_a^+-w_a^-|$. Choose supports of all $Y_v$ and let $R$ be
the union of their portions outside $S$ with $S_0$. Thus
$R\cap S=\varnothing$, and $S\cup R$ supports every $Y_v$.
Apply Theorem~\ref{thm:rado} with this $R$ and
$\eta=(2D\sigma-\epsilon)/2>0$. Use three copies of the
operator $e_a$ for each $a$, of respective bounds
\[
        d_a^0=p_a-m_a,\qquad d^\pm_a=m_a-w^\pm_a .
\]
Test $(\nu,v)$ uses the subspace $Y_v$ and all copies
numbered $0,\nu$. The graphs of the $e_a$ are supported on $S$.
Choose $B_a^0,B_a^\pm\subseteq e_aH$ off $S_0$ as in the simultaneous
approximation of Theorem~\ref{thm:rado}. In particular the same
$B_a^0$ works for both signs and all $v$. Enlarge $B_a^\nu$ within $e_aH$ to the image
of an idempotent $q_a^\nu$ off $S_0$ of rank $d^\nu_a$
satisfying
\[
       e_a q_a^\nu=q_a^\nu e_a=q_a^\nu .
\]
Indeed $0\le\delta(B_a^\nu)\le d_a^\nu\le p_a$.
Choose a complement $F$ of $B_a^\nu$ in $e_aH$ off $S_0$
by Lemma~\ref{c06:lem-complements}. If $\delta(F)>0$, take
a space $W$ supported at a fresh index outside $S_0$ and a
support of $F$, of dimension
\[
      \frac{d_a^\nu-\delta(B_a^\nu)}{\delta(F)}\in[0,1]
\]
by Lemma~\ref{lem:fresh}. Then $B_a^\nu\oplus(F\cap W)$
has dimension $d_a^\nu$ by \eqref{eq:independent}.
If $\delta(F)=0$, $B_a^\nu$ already has that dimension.
Project within $e_aH$ onto the resulting space along a new
relative complement off $S_0$, and precompose with $e_a$.
This gives the required graph off $S_0$ by
Lemma~\ref{c06:lem-complements}. Orthogonality follows from
$e_a e_b=0$ for $a\ne b$. The ranks sum to $\sigma$ for each
sign, and $d_a^+d_a^-=0$ makes at least one idempotent zero
at each $a$.

Recall why disjoint supports give preservation even for
two countable supports. For a subspace $X$ and an
operator $u$ with graph supported away from $X$,
$X\boxtimes\operatorname{graph}(u)$ projects injectively
into $\{x\in X:ux\in X\}$, with $u$ acting on each
coordinate. Its dimension is $\delta(X)$ by
\eqref{eq:independent}. Strict increase of dimension gives
preservation, with equality for invertible $u$ by applying
the same argument to the inverse. In particular preservation
of an operator graph gives commutation. The $V_{\ell v}$
commute with $Q^\nu$, as all the $u_{\ell,a,v}$ commute
with the chosen idempotents. Their restrictions to $Q^\nu H$
are exactly $U^\nu_{\ell v}$.

Put $B=\sum_a B_a^0$, $Z_v=Y_v+B$ and
\[
     h_v^\nu=1-\delta(Z_v+Q^\nu H),\qquad
     k_v^\nu=\delta(Z_v\cap Q^\nu H).
\]
\begin{lemma}\label{c06:lem-cancel}
With these definitions,
\begin{equation}\label{eq:cancel}
 \begin{aligned}
       \mathbb E_v k_v^\nu\le\mathbb E_v h_v^\nu
                                     &\le\epsilon+\eta<2D\sigma,\\
       \mathbb E_v e(V_{\ell v}Z_{\tau_\ell v},Z_v)
                                     &\le\epsilon .
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Each $B_a^0$ is invariant under the $u_{\ell,a,v}$ by
disjoint supports, so $V_{\ell v}B=B$. Adding $B$ to
both arguments of the directed loss cannot increase it,
giving the second inequality by \eqref{eq:packedmotion}.

\proofstep{Merging the two copies}
Fix $\nu$. For test $(\nu,v)$ the minimum in
Theorem~\ref{thm:rado} equals
\[
 M_v^\nu=\min_{X_a\text{ supported on }R}
 \left\{\sum_a(p_a-w^\nu_a)(1-\delta(X_a))
       +e\left(\sum_a e_a X_a,Y_v\right)\right\}.
\]
Indeed replacing $X_a^0,X_a^\nu$ by their sum leaves the image
sum unchanged and can only decrease the penalty, since
$d_a^0+d_a^\nu=p_a-w_a^\nu$. Conversely, taking both copies
equal to $X_a$ recovers the displayed value. A minimizing tuple
therefore exists by Theorem~\ref{thm:rado}. Choose one for each
$v$, denoted by $(X_{a,v})_a$. These spaces are off $S$ because
$R\cap S=\varnothing$. Apply \eqref{eq:packedhall} with
$L_v=\sum_a e_aX_{a,v}$ to obtain
\[
 \mathbb E_v M_v^\nu\ge\sum_a(p_a-w_a^\nu)-\epsilon
   =1-\mathbb E_v\delta(Y_v)-\epsilon .
\]
On the other hand simultaneous approximation and
$B_a^\nu\subseteq q_a^\nu H$ give
\[
 M_v^\nu-\eta\le e\left(B+\sum_a B_a^\nu,Y_v\right)
 \le e(B+Q^\nu H,Y_v)=1-h_v^\nu-\delta(Y_v).
\]
Averaging yields $\mathbb E_v h_v^\nu\le\epsilon+\eta<2D\sigma$.

\proofstep{The difference of the defects}
Dimension additivity gives $h_v^\nu-k_v^\nu=1-\sigma-\delta(Z_v)$.
Since $B$ is a direct sum and
$\sum_a d_a^0=1-\sigma-\mathbb E_v\delta(Y_v)$, we obtain
\[
 \mathbb E_v h_v^\nu-\mathbb E_v k_v^\nu
 =\sum_a\big(d_a^0-\delta(B_a^0)\big)
     +\mathbb E_v\delta(Y_v\cap B)\ge0 .
\]
This proves the remaining bound in \eqref{eq:cancel}.
\end{proof}

\subsection{Lifting a comparison through a quotient}\label{c06:lifting}

\sectionopening{In this subsection, we prove Theorem~\ref{thm:oprelation}
by choosing the maps $\phi_v$ through complements and bounding their
defects by Lemma~\ref{c06:lem-cancel}.}

\begin{proof}[Proof of Theorem~\ref{thm:oprelation}]
\proofstep{A projection killing $Z_v$}
Use the idempotents just constructed. Put $K_v=Z_v\cap Q^-H$.
Choose a complement $F_v$ of $K_v$ inside $Q^-H$ and a complement
$T_v$ of $Z_v+Q^-H$ in $H$. Then
\[
 Q^-H=K_v\oplus F_v,\qquad H=Z_v\oplus F_v\oplus T_v,\qquad
 \delta(K_v)=k_v^-,\quad \delta(T_v)=h_v^- .
\]
Let $P_v$ be projection onto $F_v$ along $Z_v\oplus T_v$.
These choices and the graph of $P_v$ belong to the family by
Lemma~\ref{c06:lem-complements}. In particular
\[
 P_v Z_v=0,\qquad (1-P_v)Q^-H=K_v.
\]
Set $\phi_v=P_v|_{Q^+H}$ and $R_v=(1-P_v)|_{Q^+H}$. Then
$\operatorname{im}R_v\subseteq Z_v\oplus T_v$.
On $\ker\phi_v$ the map $R_v$ is the identity, so projection
along $Z_v$ to $T_v$ on this kernel has rank at most $h_v^-$
and kernel $Q^+H\cap Z_v$. Hence
\[
 \sigma-\operatorname{rk}\phi_v=\delta(\ker\phi_v)
 \le h_v^-+k_v^+ .
\]
By \eqref{eq:cancel},
\[
 2\mathbb E_v(\sigma-\operatorname{rk}\phi_v)
 \le 4(\epsilon+\eta)<8D\sigma=\theta\sigma .
\]

\proofstep{The comparison defects}
For fixed $\ell$ write $v'=\tau_\ell v$ and $V=V_{\ell v}$.
Since $V$ restricts to $U^\nu_{\ell v}$ on $Q^\nu H$, inserting
$x=R_{v'}x+\phi_{v'}x$ for $x\in Q^+H$ gives
\[
 \phi_v U^+_{\ell v}-U^-_{\ell v}\phi_{v'}
   =P_v V R_{v'}-(1-P_v)U^-_{\ell v}\phi_{v'} .
\]
The first image lies in $P_v V Z_{v'}+P_v V T_{v'}$.
On $V Z_{v'}$ the projection kills at least $V Z_{v'}\cap Z_v$,
so the first space in this sum has dimension at most
$e(V Z_{v'},Z_v)$. The second has dimension at most $h_{v'}^-$.
The remaining term of the displayed difference takes values in
$K_v$. Thus the rank is bounded by
\[
 e(V Z_{v'},Z_v)+h_{v'}^-+k_v^- .
\]
Since $v\mapsto v'$ is a permutation, \eqref{eq:cancel} bounds
the mean rank by $\epsilon+2(\epsilon+\eta)<6D\sigma$.
This proves \eqref{eq:oprelation}.
\end{proof}

\section{Averaging diagrams of bounded total dimension}
\label{sec:diagrams}

\sectionopening{In this section, we turn the two systems of idempotents of
Theorem~\ref{thm:oprelation} (Section~\ref{sec:operators}) into a
comparison of finite diagrams with arbitrary arrows
(Theorem~\ref{thm:diagram}). Subsection~\ref{c06:coefficients} constructs
the families over an arbitrary coefficient field and their limits
(Proposition~\ref{prop:fieldlimits}); Subsection~\ref{c06:category}
introduces the abelian category $\mathcal A$, its length and functors of
every scale (Lemmas~\ref{lem:rankcomparison} and~\ref{c06:lem-scale});
Subsection~\ref{c06:means} defines means and the error
\eqref{eq:diagramerror}; Subsection~\ref{c06:unit} treats vertices of
length at most one (Lemma~\ref{c06:lem-unitmatching});
Subsection~\ref{c06:independent} proves Theorem~\ref{thm:diagram}. The
theorem is used in Section~\ref{sec:colours}.}

The hypotheses of Theorem~\ref{thm:diagram} bound only the
vertex degrees and $\sum_v m_v$, not $|V|$.

\subsection{Coefficients and passage to limits}\label{c06:coefficients}

\sectionopening{In this subsection, we allow supports of cardinality at
most $\kappa$, let a coefficient field $L$ act by scalar endomorphisms, and
show that such families exist and pass to limits
(Proposition~\ref{prop:fieldlimits}), so that the results of
Sections~\ref{sec:hallflags}--\ref{sec:operators} hold in them.}

Fix an infinite cardinal $\kappa$ and choose
the index set $\mathcal S$ for the construction above with
$|\mathcal S|>\kappa$. In this section allow a support to
have cardinality at most $\kappa$. It still means that
every permutation fixing the support pointwise fixes the
subspace. Use complete families with
\begin{enumerate}
\item the three support properties of
Section~\ref{sec:splitting} for this size of support, with
the exact version for a countable family in
Lemma~\ref{lem:complement},
\item complements in $H$, and
\item the flags of \eqref{eq:hardflag} for unbounded $n$
with the same $K$.
\end{enumerate}
We retain the countable field $k=\overline{\mathbf F}_p$, $p$ the prime at
which Theorem~\textup{(X)} is applied, for the underlying subspace
operations.
A coefficient field $L$ will act by a unital ring homomorphism
$L\to\operatorname{End}(H)$ whose values, the scalar endomorphisms,
have graphs in the family with empty support.
It is injective since $H\ne0$. Each scalar preserves every subspace
in the family by disjoint supports. Applied to a graph, this
says that every map whose graph belongs to the family is
$L$-linear. In particular these scalars commute with every
endomorphism having such a graph. The two actions need only agree
over their common prime field when no larger identification
is specified.

\begin{proposition}\label{prop:fieldlimits}
By Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at
$p$, such a family exists for every $L$ of characteristic $p$ and
cardinality at most $\kappa$. One may subsequently take
constant-family limits over index sets of cardinality at
most $\kappa$ along ultrafilters containing a decreasing
sequence of sets with empty intersection, preserving all
the properties, the field action and the constant objects.
Theorems~\ref{thm:weightedhall}, \ref{thm:finitehall},
\ref{thm:rado} and~\ref{thm:oprelation} hold in these
systems with the enlarged support convention.
\end{proposition}
\begin{proof}
\proofstep{Supports of cardinality at most $\kappa$} Begin with the countable supports from the construction
above after Lemma~\ref{lem:complement}. Independence still
holds if disjoint supports $A,B$ of size at most $\kappa$
are supplied. Take countable supports of the two subspaces.
Denote them by $A',B'$. Swap $A'\setminus A$ and
$B'\setminus B$ with disjoint fresh copies outside
$A\cup B\cup A'\cup B'$, using a separate permutation for
each subspace. The respective permutations fix $A$ and $B$
pointwise, so the subspaces are unchanged and have disjoint
countable supports after the swaps. This proves independence.
For the exact permutation property
let $R$ of size at most $\kappa$ be fixed pointwise by the
permutation $\sigma$. Choose a countable joint support
$T$ of the prescribed countable family. Implement $\sigma$
with an automorphism supported off $T\cap R$. Reindex its
graph, fixing $T\cup\sigma T$, so that all remaining
support avoids $R$. This is possible since
$(T\cup\sigma T)\cap R=T\cap R$. The graph still implements
the same substitutions, since both the subspaces and their
images are unchanged.

\proofstep{Limits} Apply Lemma~\ref{lem:limitingfamilies} over the
original countable $k$. The decreasing sets ensure completeness.
Constant representatives embed the subspace lattices and their
graph operations isometrically, without requiring a map on the
underlying vectors. Permutations act on representatives coordinatewise
since they preserve $d_1$. The union of their supports for a given
subspace has size at most $\kappa\cdot\kappa=\kappa$.
For limit classes with disjoint supports $A,B$, repeat the preceding
swaps with $A',B'$ the respective unions. Use the same two permutations
at every coordinate. They preserve the limit classes and now give
disjoint supports at each coordinate, so \eqref{eq:independent} passes
to the limit.

For a permutation fixing $R$ as above, represent each member of
the prescribed countable family at all coordinates. At each coordinate
choose one automorphism implementing the permutation on the entire
list there, with graph supported off $R$. The union of the chosen
graph supports still avoids $R$ and has size at most $\kappa$.
Both projections of the limiting graph have full image and zero
kernel by passage of these relations to the limit. The resulting
automorphism implements all the substitutions since images are
computed by intersection with the graph followed by projection.
Complement identities and matrix unit relations likewise pass
coordinatewise. The flags in
\eqref{eq:hardflag} can be taken by constant cuts, preserving
their joint laws. A given field action passes by constant
graphs. All the arguments for weighted dimension inequalities,
selection and comparison maps use only finite or countable
unions of supports, movement to fresh indices, the stated
independence, complements and exact implementation on finite
families. Their proofs apply unchanged with this convention.

\proofstep{The field action} For a new field $L$ take the directed set of pairs $(E,n)$
of a finite subset $E\subset L$ and an integer $n\ge1$,
ordered by inclusion and increasing $n$. This set has cardinality at most $\kappa$.
Take an ultrafilter containing every tail, possible since any finite
collection of tails contains a common tail. The sets $n\ge j$ for
$j\ge1$ decrease to the empty set. At each coordinate form
\[
 A_E=\mathbf F_p[E,x^{-1}\ (x\in E,\ x\ne0)]\subseteq L .
\]
This nonzero finitely generated algebra has a maximal ideal.
By \cite[Theorem 10.34.1(1), finite type case]{Stacks}
(\href{https://stacks.math.columbia.edu/tag/00FV}{Tag 00FV}),
the residue field is finite over $\mathbf F_p$. Embed it in
$k=\overline{\mathbf F}_p$ to obtain a homomorphism $a_E:A_E\to k$.
Every nonzero member of $E$ has nonzero image because it is a unit
in $A_E$.

For $x\in L$ use the graph of multiplication by $a_E(x)$ if $x\in E$,
and the zero map's graph otherwise. Its limit is the graph of a map,
as the source projection is an isomorphism at every coordinate.
For fixed $x,y$ the tail containing $0,1,x,y,x+y,xy$ in $E$
ensures preservation of zero, one, addition and multiplication
for these entries. Graph addition and composition pass to the limit,
giving a unital homomorphism on $L$, hence an injection.
All the representative graphs are given by scalar matrix equations
over $k$, so every permutation fixes them. The limiting graphs
therefore have empty support.
\end{proof}

\subsection{The category, lengths and rescaling}\label{c06:category}

\sectionopening{In this subsection, we show that the subspaces in the
family form an $L$-linear abelian category $\mathcal A$ with an additive
length in which every short exact sequence splits, compare objects by
length (Lemma~\ref{lem:rankcomparison}), construct functors of every scale
(Lemma~\ref{c06:lem-scale}) and the external action
\eqref{eq:externalaction}. These are used in
Subsections~\ref{c06:means}--\ref{c06:independent} and in
Section~\ref{sec:colours}.}

Let $\mathcal A$ be the category whose objects are the
specified subspaces of finite powers of $H$, including
the zero object. A morphism is a linear map whose graph
is in the family. Take the length of an object to be
$\delta(X)$.

\begin{lemma}\label{c06b:lem-abelian}
The category $\mathcal A$ is additive with finite direct sums,
$L$-linear and abelian, every short exact sequence in $\mathcal A$
splits, and $\delta$ is a real-valued additive length, positive on
nonzero objects.
\end{lemma}
\begin{proof}
The graph operations of Section~\ref{sec:rado} give addition,
composition and finite biproducts with the coordinate injections
and projections. By Proposition~\ref{prop:fieldlimits}, all the
maps are $L$-linear and multiplication of a map by a scalar is
composition with a scalar endomorphism of its target. Thus the
morphism spaces are $L$-vector spaces with bilinear composition.

For $f:X\to Y$ split $X=\ker f\oplus X'$ and
$Y=\operatorname{im}f\oplus Y'$ by Lemma~\ref{c06:lem-complements}.
The inclusion of $\ker f$ is a kernel since a map killed by $f$
factors uniquely through it by restriction of codomain.
Projection to $Y'$ is a cokernel since a map killing the image
factors uniquely by restriction to $Y'$. These restrictions have
graphs in the family. The induced coimage-to-image map
$X'\to\operatorname{im}f$ is an isomorphism, with inverse given
by reversing its graph. This proves abelianness. For an epimorphism
$Y'=0$, so this inverse followed by inclusion gives a section.
Every short exact sequence therefore splits, and dimension
additivity on direct sums gives additivity of $\delta$.
Strict increase of dimension gives positivity on nonzero objects.
\end{proof}

\begin{lemma}\label{lem:rankcomparison}
If $\delta(X)\le\delta(Y)$, there is an injection
$X\to Y$ in $\mathcal A$, an isomorphism in case of
equality. Every length between zero and $\delta(X)$
occurs on a summand of $X$.
\end{lemma}
\begin{proof}
\proofstep{Summands of prescribed length}
For $0\le t\le\delta(X)$ with $X\ne0$, choose $G\subset H$ of
dimension $t/\delta(X)$ at an index outside a support of
$X\subseteq H^m$ by Lemma~\ref{lem:fresh}. Then $X\cap G^m$
has dimension $t$ by \eqref{eq:independent} and is a summand
by Lemma~\ref{c06:lem-complements}. For $X=0$ take zero.

\proofstep{Matching subspaces of $H$}
Let $X,Y\subseteq H$ have lengths $x\le y$.
Choose a complement $C$ of $Y$ in $H$. Swap a support of $X$
with a fresh copy disjoint from a support of $C$, and implement
the permutation on $X$ by an automorphism $T$ using
Proposition~\ref{prop:fieldlimits} with empty forbidden set.
Then $\delta(TX\cap C)=x(1-y)$ by independence, so composing
$T|_X$ with projection along $C$ to $Y$ gives rank $xy$.
A complement of the kernel maps isomorphically onto the image.

Repeat on the remaining summands of $X$ and $Y$, starting
at $x_0=x$, $y_0=y$. The residual lengths satisfy
\[
 x_{j+1}=x_j-x_jy_j,\qquad y_{j+1}=y_j-x_jy_j,\qquad
 0\le x_{j+1}\le x_j(1-x_j).
\]
If $x_j=0$ the matching is complete. Otherwise, while
$x_{j+1}>0$, we have $1/x_{j+1}\ge1/x_j+1$, so
$x_j\le x/(1+jx)$.

Let $\Gamma_j\subseteq X\oplus Y$ be the direct sum of the
graphs of the first $j$ matches. Both coordinate projections
are injective on $\Gamma_j$, whose dimension is $x-x_j$.
These graphs increase, so for $i\ge j$ their distance is
$d_1(\Gamma_i,\Gamma_j)=x_j-x_i$. Completeness gives a limit
$\Gamma$ of dimension $x$ containing each $\Gamma_j$ and
contained in $X\oplus Y$, since inclusion is the closed
condition of zero directed loss. Both projections of $\Gamma$
therefore have rank at least $x-x_j$ for every $j$, hence rank
$x$ and zero kernel. The first maps onto $X$, so $\Gamma$
is the graph of the desired injection, surjective if $x=y$.

\proofstep{Finite powers}
Pad by zeros to put $X,Y$ in a common $H^m$, $m\ge1$.
Take matrix units $E_{ij}$ at an index fresh for both objects,
acting coordinatewise, and put $Q=E_{11}H$. For $W=X,Y$,
Lemma~\ref{lem:fresh} gives
\[
 W=\bigoplus_{i=1}^m E_{ii}W
   \simeq (W\cap Q^m)^{\oplus m},
\]
since $E_{11}W=W\cap Q^m$ and $E_{i1},E_{1i}$ give inverse
isomorphisms between the first and $i$th summands.
The isomorphism $Q^m\to H$ in \eqref{eq:absorb} carries
$W\cap Q^m$ to a subspace of length $\delta(W)/m$.
Compare the two resulting subspaces of $H$ by the preceding
argument and transport the direct sum of $m$ copies back
through these isomorphisms.
\end{proof}

A functor of scale $s\ge0$ will mean an additive exact
$L$-linear functor $\Phi$ with $\operatorname{rk}(\Phi f)=s\operatorname{rk}(f)$
for every $f$. Taking $f=1_X$, it multiplies lengths by $s$.

\begin{lemma}\label{c06:lem-scale}
There are endofunctors of $\mathcal A$ of every scale $s\ge0$. More precisely,
if $q$ is an idempotent off $S_0$, where $|S_0|\le\kappa$,
there is such a functor of scale $\operatorname{rk}(q)$
which sends $H$ to $qH$ and any endomorphism of $H$
supported on $S_0$ to its restriction.
\end{lemma}
\begin{proof}
\proofstep{Reindexing}
Choose a support $B$ of the graph of $q$ disjoint from $S_0$.
There is an injection $\iota:\mathcal S\to\mathcal S$ fixing
$S_0$ pointwise with image disjoint from $B$, since deleting
$S_0\cup B$ leaves a set of cardinality $|\mathcal S|$.
For an object or graph $W$ with support $T$, put
$\iota W=\pi W$ for a permutation $\pi$ agreeing with $\iota$
on $T$. Such an extension exists since $T$ and $\iota(T)$
have size at most $\kappa<|\mathcal S|$, so their complements
have equal cardinality. Two extensions differ on the right
by a permutation fixing $T$ pointwise. Using an extension
on the union of two supports also proves independence of
the support chosen. Conjugating the pointwise stabilizer
of $T$ by $\pi$ shows that $\iota(T)$ supports $\iota W$.

For finitely many objects and maps take a single extension
on the union of their supports. It preserves dimensions,
intersections and scalar images and inverse images, hence
the graph equations for maps, identities, composition and
addition. This defines an additive rank-preserving functor.
It is $L$-linear since every scalar graph for $L$ has empty
support, and exact by Lemma~\ref{c06b:lem-abelian}.

\proofstep{Compression}
Put $Q=qH$. For $X\subseteq H^m$, $Y\subseteq H^n$ and $f:X\to Y$
set
\[
 T_qX=\iota X\cap Q^m,\qquad T_qf=(\iota f)|_{T_qX}.
\]
By disjoint supports, $q$ acting coordinatewise preserves
$\iota X$, $\iota Y$ and the graph of $\iota f$. Thus
$q^n(\iota f)=(\iota f)q^m$ on $\iota X$, where superscripts
denote coordinatewise actions. The restriction takes values in
$T_qY$ and its graph is obtained by intersecting with
$Q^m\times Q^n$. In fact
\[
 \operatorname{im}(T_qf)=\iota(\operatorname{im}f)\cap Q^n .
\]
For the reverse inclusion take any lift in $\iota X$ and
apply $q^m$ to it, since $q^n$ fixes the proposed image.
Formula~\eqref{eq:independent} now gives rank
$\operatorname{rk}(f)\operatorname{rk}(q)$. Restriction
preserves composition, identities, addition and scalar
multiplication, so this functor too is exact by splitting.
It sends $H$ to $Q$, and reindexing fixes every graph
supported on $S_0$, giving the asserted restriction there.

For any $s\ge0$ take $\lfloor s\rfloor$ copies of the identity
functor and one compression for a projection onto a summand
of $H$ of length $s-\lfloor s\rfloor$, available by
Lemma~\ref{lem:rankcomparison} with $S_0$ taken empty
for the compression. Their direct sum has scale $s$.
\end{proof}

\begin{lemma}\label{c06b:lem-external}
Let $\iota_1,\iota_2:\mathcal S\to\mathcal S$ be injections with
disjoint images and let $J(X)=\iota_1X$ be the reindexing functor
of Lemma~\ref{c06:lem-scale}. For $u\in\operatorname{End}_{\mathcal A}(H)$
the coordinatewise action of $\iota_2u$ gives a natural endomorphism
$\rho(u)$ of $J$, and $u\mapsto\rho(u)$ is an injective unital
$L$-algebra homomorphism. For every $f:X\to Y$,
\begin{equation}\label{eq:externalaction}
        \operatorname{rk}(\rho(u)_Y J(f))
                =\operatorname{rk}(u)\operatorname{rk}(f).
\end{equation}
\end{lemma}
\begin{proof}
Here no common fixed set is prescribed. Such injections exist
by partitioning $\mathcal S$ into two sets of its own cardinality.
The graph of $\iota_2u$ has support inside the second image,
so its operator preserves every $J(X)$ and every graph of $J(f)$
by disjoint supports. Restriction therefore defines morphisms
satisfying $\rho(u)_Y J(f)=J(f)\rho(u)_X$. Reindexing and these
restrictions preserve sums, products, scalars and the identity.
Evaluation at $H$ recovers $\iota_2u$, of the same rank as $u$,
proving injectivity.

For $Y\subseteq H^n$ put $M=J(\operatorname{im}f)=\operatorname{im}J(f)$.
The kernel of $\rho(u)_Y$ on $M$ is
$M\cap(\iota_2\ker u)^n$. By \eqref{eq:independent} its dimension
is $\operatorname{rk}(f)(1-\operatorname{rk}(u))$. Subtracting
from $\delta(M)=\operatorname{rk}(f)$ proves \eqref{eq:externalaction}.
\end{proof}

\subsection{Means and errors}\label{c06:means}

\sectionopening{In this subsection, we define means between $L$-linear
abelian categories with a length and the error $\mathcal E(\phi)$ of
comparison maps between two means on a diagram \eqref{eq:diagramerror},
and state Theorem~\ref{thm:diagram}, proved in
Subsection~\ref{c06:independent}.}

Let $\mathcal C$ be an $L$-linear abelian category with
a nonnegative additive real length $\ell$, zero only on
the zero object. Put $\operatorname{rk}(f)=\ell(\operatorname{im}f)$.
We require a functor of scale one from
$\mathcal C$ to a category $\mathcal A$ as above.
In particular we can use $\mathcal C=\mathcal A$.

For a finite set $A$, a \emph{mean} from $\mathcal C$
to $\mathcal A$ consists of probability weights $p_a$
and functors $T_a$ of scale $p_a$. It sends a tuple of
objects or maps $(X_a)$ to $\bigoplus_a T_a X_a$,
denoted by $M X$. In particular
\[
               \operatorname{rk}(M f)=\sum_a p_a
                                             \operatorname{rk}(f_a).
\]
Two means, of weights $p_a^+$ and $p_a^-$, are disjoint when
$p_a^+p_a^-=0$ for all $a$. Composition with any functor of scale one
preserves this structure. Composing a mean on each argument by
a common scale $c>0$ and on the value by scale $1/c$
also gives a mean with the same weights.

For a finite directed graph with vertex set $V$, arrows
$E$, sources $s(x)$ and targets $t(x)$, take diagrams
$(X_{v,a},f_{x,a})$ indexed by $a\in A$. Each arrow goes
from the object at its source to that at its target.
Write $X_v=(X_{v,a})_a$, $f_x=(f_{x,a})_a$. Given two
means $M^+,M^-$ and maps
$\phi_v:M^+X_v\to M^-X_v$ put
\begin{align}
  I(\phi)&=\ell(\ker\phi)+\ell(\operatorname{coker}\phi)
       =\ell(\operatorname{source}\phi)+\ell(\operatorname{target}\phi)
                                      -2\operatorname{rk}(\phi),\notag\\
  \mathcal E(\phi)&=\sum_v I(\phi_v)+
       \sum_x\operatorname{rk}
       \big(\phi_{t(x)}M^+ f_x-M^- f_x\,\phi_{s(x)}\big).
                       \label{eq:diagramerror}
\end{align}
Lengths in the target use its own dimension. Thus the
error is invariant under diagram isomorphisms, and
$\mathcal E(T\phi)=s\,\mathcal E(\phi)$ when a functor $T$ of
scale $s$ is applied to all the data in the target.

\begin{theorem}\label{thm:diagram}
Under the family and realization hypotheses of this section,
fix a nonnegative integer $d$, $c\ge0$, and $\eta>0$.
There is an integer
$R=R(K,d,c,\eta)$ with the following property. For any
finite directed graph having at most $d$ incoming and
$d$ outgoing arrows per vertex, suppose
\[
        \ell(X_{v,a})\le m_v\quad(v\in V,\ a\in A),
       \qquad \sum_{v\in V}m_v\le c,\qquad |A|\ge R .
\]
There are disjoint means and maps $\phi_v$ as above with
$\mathcal E(\phi)\le\eta$.
Explicitly, with $C_d=1+\tfrac94(d+1)$, one may take
\[
 \begin{gathered}
 B_d=1600 C_d(2d+3)^2K^3,\qquad
 \lambda=\max\{1,4cd/(3\eta)\},\\
 R=2^b,\qquad b=\max\left\{1,\left\lceil
 \left(\frac{4c B_d(e^\lambda-1)}{\eta\lambda}\right)^2
 \right\rceil\right\}.
 \end{gathered}
\]
\end{theorem}

\subsection{Matching vertices of length at most one}\label{c06:unit}

\sectionopening{In this subsection, we realize comparisons between means
by Theorem~\ref{thm:oprelation}, extend them to arrows arranged in
permutations and then to graphs of bounded degree with objects of length
at most one (Lemma~\ref{c06:lem-unitmatching}). The lemma is applied in
Subsection~\ref{c06:independent}.}

\begin{lemma}\label{c06:lem-unitmatching}
Under the family and realization hypotheses of this section, let $d\ge0$
and $b\ge1$ be integers with $2^b\le|A|$. For diagrams indexed by $A$ on a
finite directed graph of incoming and outgoing degrees at most $d$, with objects of length at
most one, there are disjoint means and maps $\phi_v$ as in
Subsection~\ref{c06:means} with
\begin{equation}\label{eq:unitmatching}
       \mathcal E(\phi)\le
       C_d\theta\, |V|,\qquad
 C_d=1+\tfrac94(d+1),\qquad
 \theta=\frac{1600(2d+3)^2K^3}{\sqrt b}.
\end{equation}
\end{lemma}
\begin{proof}
First apply the assumed scale-one realization to the diagrams.
This preserves the lengths and ranks. We can precompose the resulting
means with this realization on each argument, so we work in
$\mathcal A$. If $V$ is empty use point masses on two distinct
indices, possible since $|A|\ge2$, with identity and zero functors.
Assume henceforth that $V$ is nonempty.

\proofstep{Comparisons from Theorem~\ref{thm:oprelation}}
Given objects all equal
to $H$ and operators on them supported in $S_0$, the
maps of Theorem~\ref{thm:oprelation} realize a comparison
between means. Namely use $\bigoplus_a T_{q_a^\nu}$
on tuples, identifying its value on the constant tuple
$H$ with $Q^\nu H$ by orthogonality. Each tuple of the
given operators acts as its restriction on the corresponding
summands, since the injections for the functors fix $S_0$.
Postcompose both sums and the comparison maps by the same
functor of scale $1/\sigma$ from Lemma~\ref{c06:lem-scale}.
This gives disjoint means of weights $\operatorname{rk}(q_a^\nu)/\sigma$.
After scaling, the average of $I$ is at most $\theta$ since
both original objects have length $\sigma$. The average rank
error for each involution is at most $6D=3\theta/4$
by \eqref{eq:oprelation}. Choose $S_0$ as a union of supports
after forming all the operators to which this argument is applied,
including the units below.

\proofstep{Arrows arranged in permutations} Suppose now that arrows on the constant object $H$ are
arranged into $j$ permutations of the vertices, with
one operator $x_{v,a}$ on each directed edge, allowed
to be zero. Every such operator is the difference of
two units. To verify this take two-by-two matrix units
on a fresh index, commuting with $x=x_{v,a}$. Under the
identification $H=Q^2$ by these units, $x$ acts diagonally
by two equal copies of its restriction to $Q$. In this
notation use
\[
    \begin{pmatrix}x&0\\0&x\end{pmatrix}
     =\begin{pmatrix}x&1\\1&0\end{pmatrix}
      -\begin{pmatrix}0&1\\1&-x\end{pmatrix}.
\]
The two matrices on the right are inverses, and their
graphs are in the family by the matrix units.

\proofstep{Doubling the vertices} Double the vertex set to left and right copies. For each
permutation $\pi$ and each of the two choices of unit,
exchange $v$ on the left with $\pi(v)$ on the right.
Use the unit in the left-to-right direction and its inverse
on the return edge. Add the involution exchanging the copies
of each vertex by the identity. These are $2j+1$
involutions of the precise form above, with $u_{\ell,a,v}$
indexed at the target of its edge. Use the preceding
comparison with
\[
       \theta=\frac{1600(2j+1)^2K^3}{\sqrt b},\qquad
                               2^b\le|A|,\quad b\ge1 .
\]
Write $\phi_v^L,\phi_v^R$ for the resulting maps. Keep the
side with smaller total $I$, which is at most $\theta|V|$.
For a unit on an edge $v\to w$ denote its two mean maps by
$A^\pm$. The forward and reverse defects are
\[
 E=\phi_w^R A^+-A^-\phi_v^L,\qquad
 -(A^-)^{-1}E(A^+)^{-1}.
\]
Their ranks agree. Thus the forward sum for one involution
is at most $(3\theta/4)|V|$, half the doubled bound.
In particular $\sum_v\operatorname{rk}(\phi_v^R-\phi_v^L)$
has this bound by the identity exchange. Subtracting the two
unit comparisons gives a bound of $(3\theta/2)|V|$. Now replace
the right target maps by the left ones if retaining the left
side, or the left source maps by the right ones otherwise.
Each vertex occurs once in the affected position, so this
adds at most one more such bound. The total defect for each original permutation
is therefore at most $(9\theta/4)|V|$.

\proofstep{Graphs of bounded degree}
Embed each object as a summand of $H$ by
Lemma~\ref{lem:rankcomparison}, with projection $e_{v,a}$,
and extend each arrow by zero on the complementary summand.
Make a bipartite multigraph on source and target copies of $V$,
with one edge per arrow. Pair missing incidences on opposite
sides arbitrarily, adding zero arrows to make the graph
$d$-regular. Both sides lack $d|V|-|E|$ incidences.

A positive $r$-regular bipartite graph of this form has a
perfect matching. Indeed take a maximum matching. From an
unmatched left vertex follow unmatched edges to the right
and matched edges to the left. A reached unmatched right
vertex would give an alternating path along which switching
the matching increases its size. Otherwise every reached right
vertex is matched to a reached left vertex distinct from the
start. Thus the reached sets $L',R'$ satisfy $|L'|>|R'|$.
All neighbors of $L'$ lie in $R'$, including each reached
left vertex's matched neighbor when present. Counting edges
gives $r|L'|\le r|R'|$, a contradiction.
Removing successive perfect matchings gives $d$ permutations,
including none when $d=0$. This works also for loops and parallel
arrows. Add one identity permutation carrying $e_{v,a}$, so
$j=d+1$ and the bound for $\theta$ is as stated.

\proofstep{Compression}
At a vertex write $P,Q$ for the two mean projections and
$\phi$ for the retained map. In the decompositions by these
projections write
\[
 \phi=\begin{pmatrix}a&b'\\c'&d'\end{pmatrix},\qquad
 \phi P-Q\phi=\begin{pmatrix}0&-b'\\c'&0\end{pmatrix}.
\]
Use $a:\operatorname{im}P\to\operatorname{im}Q$ as the new map.
On $\ker a$ the image under $\phi$ lies in $\operatorname{im}c'$,
so $\ell(\ker a)\le\ell(\ker\phi)+\operatorname{rk}c'$.
Projection to $\operatorname{im}Q$ induces a surjection from
$\operatorname{coker}\phi$ onto
$\operatorname{im}Q/(\operatorname{im}a+\operatorname{im}b')$.
Hence $\ell(\operatorname{coker}a)\le
\ell(\operatorname{coker}\phi)+\operatorname{rk}b'$ and
\[
 I(a)\le I(\phi)+\operatorname{rk}(\phi P-Q\phi),
\]
since the off-diagonal images form a direct sum. For an original
arrow the new defect is the old one restricted to the source
summand and projected onto the target summand, by the zero
extensions. Its rank cannot increase. Summing gives the vertex
bound $\theta|V|$ plus at most $(9\theta/4)|V|$ for each of
the $d$ arrow permutations and the projection permutation.
This proves \eqref{eq:unitmatching}.
\end{proof}

\subsection{Making the bound independent of the number of vertices}\label{c06:independent}

\sectionopening{In this subsection, we prove Theorem~\ref{thm:diagram} by grouping
vertices according to the logarithms of their length bounds. Shifting
the group boundaries controls both the contribution of arrows between groups
and the number of repetitions needed in Lemma~\ref{c06:lem-unitmatching}.}

\begin{proof}[Proof of Theorem~\ref{thm:diagram}]
\proofstep{Normalization}
Delete vertices with $m_v=0$ and all incident arrows, which can
be restored with zero maps. If no vertices remain, in particular
if $c=0$, use point masses on two distinct indices with the given
realization and zero functors. Otherwise apply the realization
followed by a functor of scale $1/c$ from Lemma~\ref{c06:lem-scale}.
Write $m_v$ for the normalized bounds, so $0<m_v\le1$ and
$\sum_v m_v\le1$. We restore scale $c$ at the end.

\proofstep{Choosing a common shift}
Put $t_v=-\log m_v$. For $u$ uniform on $[0,\lambda)$ define
\[
 j_v=\lfloor(t_v+u)/\lambda\rfloor,\qquad
 a_v=t_v+u-j_v\lambda,\qquad
 N_j=\lfloor\exp(\max\{j\lambda-u,0\})\rfloor .
\]
Since $j_v\lambda-u=t_v-a_v$, we have $1\le N_{j_v}\le1/m_v$.
Also $\lfloor z\rfloor\ge z/2$ for $z\ge1$, so
$1/N_{j_v}\le2m_v e^{a_v}$. Translation modulo $\lambda$
makes $a_v$ uniform on $[0,\lambda)$, giving
\[
 \mathbb E_u\sum_v\frac1{N_{j_v}}
 \le\frac{2(e^\lambda-1)}{\lambda}\sum_v m_v
 \le\frac{2(e^\lambda-1)}{\lambda}.
\]
For an arrow joining $v,w$, put $h=|t_v-t_w|$. If $h<\lambda$,
separation requires the remainder at the smaller level to be
at least $\lambda-h$. Thus in all cases
$\Pr(j_v\ne j_w)\le h/\lambda$. Its expected contribution is bounded by
\[
 \Pr(j_v\ne j_w)\min(m_v,m_w)
 \le\frac{m_v+m_w}{\lambda}\frac{h}{1+e^h}
 \le\frac{m_v+m_w}{3\lambda},
\]
since $1+e^h\ge2+h+h^2/2=3h+(h-2)^2/2$.
Counting both ends and using the degree bounds, choose a single
shift for which
\[
 \frac{B_d}{\sqrt b}\sum_v\frac1{N_{j_v}}
 +\sum_{\substack{x:v\to w\\j_v\ne j_w}}\min(m_v,m_w)
 \le\frac{2B_d(e^\lambda-1)}{\lambda\sqrt b}+\frac{2d}{3\lambda}.
\]
Indeed the right side bounds the expectation of the entire left side.

\proofstep{Repetition and recovery}
Remove separated arrows. Choose a positive common multiple $M$ of
the $N_j$ for the finitely many nonempty classes. Within class $j$
replace objects and arrows by direct sums of $N_j$ copies, then
take $M/N_j$ disjoint copies of this diagram. Degrees are unchanged
by repetition and all lengths are at most one. Apply
Lemma~\ref{c06:lem-unitmatching} once to the union, with
$M\sum_v 1/N_{j_v}$ vertices. This gives one pair of disjoint means.

For each original vertex take the direct sum of its comparison maps
over the copies. By additivity each side identifies with $M$ copies
of the corresponding mean on the normalized tuple. Order the blocks
consistently throughout each class, so these identifications respect
all retained arrows. Take the $M$-fold direct sum of each component
functor and postcompose with a common functor of scale $1/M$,
applying it also to the comparison maps. The weights are unchanged.
Errors add on direct sums and scale by $1/M$, so the vertex and
retained arrow errors together are bounded by the first term on
the left of the shift estimate, since $C_d\theta=B_d/\sqrt b$.
Every restored arrow contributes at most $\min(m_v,m_w)$, the
smaller bound on the lengths of the source and target of its
defect. This accounts for the second term.

Precomposing with the initial normalization and postcomposing by
scale $c$ gives means on the original category with the same
weights. The resulting error is at most
\[
 c\left(\frac{2B_d(e^\lambda-1)}{\lambda\sqrt b}
          +\frac{2d}{3\lambda}\right)\le\eta ,
\]
since the choices of $b$ and $\lambda$ bound each contribution
by $\eta/2$. Neither choice depends on the number of vertices.
\end{proof}

\section{Matching with measurable projections}\label{sec:colours}

\sectionopening{In this section, we impose a partition hypothesis on a
measure-preserving action and prove that the comparison of
Theorem~\ref{thm:diagram} (Section~\ref{sec:diagrams}) can be chosen to
intertwine systems of projections indexed by measurable sets
(Theorem~\ref{thm:colourmatch}). Subsection~\ref{c06:congruence} realizes
the projections and translations for the congruence probability space of
Lemma~\ref{lem:waves} (Proposition~\ref{c06:prop-congruence}). The theorem
is used in Section~\ref{sec:linked}.}

Let a group $\Gamma$ act on a probability space
$(\Omega,\mu)$ preserving the measure and a Boolean algebra
$\mathcal B$ of measurable sets. Assume $|\mathcal B|\le\kappa$.
We impose the following partition hypothesis. For each finite
$\Delta\subset\Gamma$ and $\epsilon>0$ there is an
integer $D$ such that for every finite
$\mathcal B_0\subseteq\mathcal B$ and $\tau>0$ one can
find a finite disjoint family $(C_i)$ in $\mathcal B$
with the following properties.
\begin{enumerate}
\item Its union $U$ satisfies $\mu(U^c)\le\epsilon$.
\item For $B\in\mathcal B_0$, $B\cap U$ differs from a
union of cells by a set of measure at most $\tau$.
\item For each $\gamma\in\Delta$ each $\gamma C_i$ meets
at most $D$ cells in positive measure.
\end{enumerate}
\begin{lemma}\label{c06b:lem-cells}
For the probability space in
Lemma~\ref{lem:waves}, with $\mathcal B$ the completed
Borel algebra or an invariant subalgebra containing the
congruence cylinders, the partition hypothesis holds with $D=1$ and
$\epsilon=0$, using the cells modulo a power of the prime.
\end{lemma}
\begin{proof}
On $\GL_{12}(\Z_r)$, reduction modulo $r^j$ gives a finite
partition into cylinders. Every left translation permutes the
cells, so the full partition has $U=\Omega$ and $D=1$.
These partitions refine one another and their cells form a
countable basis of the topology, hence generate the Borel
sigma algebra.

Among completed measurable sets, those approximable in measure
by finite unions of cylinders form a sigma algebra. Indeed
complementation preserves symmetric difference in measure.
For a countable union first truncate to a finite union with
error less than half the tolerance by continuity from below.
Approximate its finitely many terms with total error smaller
than the other half and take their union. The approximable sets
include all cylinders and all null sets, hence the entire
completion. For a finite test list take a common refinement of
the approximating levels. This uses only cylinders and their
finite unions, so works also in the stated subalgebras.
The same argument applies to finite products with coordinatewise
translations, using product cylinders at a common level.
\end{proof}

On an object $X$ define a system of projections to be a
function $B\mapsto P_X(B)$ with values in endomorphisms
of $X$ such that
\[
 P_X(\Omega)=1,\quad P_X(B)P_X(C)=P_X(B\cap C),\quad
 P_X(B\sqcup C)=P_X(B)+P_X(C)
\]
for disjoint sets in the last formula. Impose the bound
\begin{equation}\label{eq:density}
                  \operatorname{rk} P_X(B)\le c\,\mu(B) .
\end{equation}
A map $f:X\to X'$ respects translation by $\gamma$ if
$fP_X(B)=P_{X'}(\gamma B)f$ for all $B$. Call a map
local for $\Delta$ when it is a sum of maps respecting
the individual translations in this finite set.
A mean preserves the projection identities, the bound
and the conditions on the maps, by additivity, composition
and its rank formula.

\begin{theorem}\label{thm:colourmatch}
Use the family and realization hypotheses of
Section~\ref{sec:diagrams}. Fix a finite directed graph,
a finite $\Delta\subset\Gamma$, $c\ge0$ and $\eta>0$.
There is a threshold $R$ such that for any $|A|\ge R$
the following holds for diagrams indexed by $A$ on this
graph. Assume the vertices carry systems of projections
satisfying \eqref{eq:density} and that all arrows are local
for $\Delta$. There are two disjoint means to a common
category of the same kind, possibly obtained by one further
limit, and comparison maps $\phi_v$ with
$\mathcal E(\phi)\le\eta$ such that for every vertex $v$
and every $B\in\mathcal B$,
\begin{equation}\label{eq:colourmatch}
     \phi_v M^+((P_{X_{v,a}}(B))_a)
             =M^-((P_{X_{v,a}}(B))_a)\phi_v .
\end{equation}
Given also a fixed finite set $D_0$, each vertex may have
a decomposition by orthogonal idempotents indexed by $D_0$
summing to its identity and commuting with all its
$P_X(B)$. The comparison can be required to intertwine
these idempotents exactly as well, with $R$ allowed to
depend on $|D_0|$. The threshold does not depend on the
diagrams or the coefficient field.
\end{theorem}

\begin{proof}
\proofstep{Choice of the constants}
Apply the given scale-one realization $\mathcal C\to\mathcal A$
to all data. It preserves ranks, projection identities and
translation relations. We construct the means on $\mathcal A$
and precompose with this realization at the end. Thus all
simultaneous choices below range over sets of subspaces and
graphs in the fixed family.

First omit the extra decompositions. Write $E$ for the original
arrow set. For each arrow and each $a$ choose its decomposition
over $\Delta$, padding by zeros. This gives an expanded graph with
one arrow per pair in $E\times\Delta$, of specified translation
$\gamma_x$ for each expanded arrow $x$. Let $d$ be the maximum
of its incoming and outgoing degrees, counting multiplicity
and taking zero for an empty graph. If $\Delta$ is empty all
original arrows vanish.

Choose $\epsilon>0$ with $2c\epsilon(|V|+|E|)<\eta/2$.
Use the partition hypothesis for $\Delta\cup\Delta^{-1}$ with
this $\epsilon$. Choose $R$ from Theorem~\ref{thm:diagram}
with degree bound $dD$, total dimension bound $|V|c$ and
tolerance $\eta/2$. In particular $R$ is fixed before choosing
the finite tests or their fineness.

\proofstep{The diagram of cells}
For $\mathcal B_0$ finite and $\tau>0$ choose cells as in the
hypothesis. At $(v,i)$ use the objects
$\operatorname{im}P_{X_{v,a}}(C_i)$. For an expanded arrow
$x:s\to t$ retain the block from $i$ to $j$ precisely when
$\mu(\gamma_x C_i\cap C_j)>0$. Every omitted block vanishes since
\[
 P_{X_{t,a}}(C_j)f_{x,a}P_{X_{s,a}}(C_i)
   =P_{X_{t,a}}(C_j\cap\gamma_x C_i)f_{x,a}
\]
and \eqref{eq:density} makes a null projection zero. In particular
null cells contribute only zero objects. For fixed $i$ there are
at most $D$ choices of $j$ per outgoing arrow. For fixed $j$ use
$\mu(\gamma_x C_i\cap C_j)=\mu(C_i\cap\gamma_x^{-1}C_j)$
to get the same bound per incoming arrow. The length bounds
$c\mu(C_i)$ sum over $(v,i)$ to $|V|c\mu(U)\le |V|c$.

Apply Theorem~\ref{thm:diagram} to this graph. Orthogonal cell
projections give separate summands with sum the image of the
projection on $U$, and the means preserve their inclusions
and retractions. Take the direct sum of the comparison maps
at each vertex and extend by zero on the complement.

\proofstep{Reassembling}
Write $P_v^\pm(B)$ for the mean projections and put
$C_v^\pm=P_v^\pm(U)$. Then $\phi_v=C_v^-\phi_v C_v^+$.
The zero extensions add at most $2c\epsilon$ to $I$ per
vertex, the sum of the two complementary lengths.
For an original arrow $s\to t$ write $A^\pm$ for its mean maps
and $F=\phi_t A^+-A^-\phi_s$. We have
\[
 F=C_t^- F C_s^+ +\phi_t A^+(1-C_s^+)
                   -(1-C_t^-)A^-\phi_s .
\]
The first term is the sum of the retained block defects over
all translations for this arrow, composed with the corresponding
inclusions and projections. Its rank is at most the sum of
their ranks. The other terms each have rank at most $c\epsilon$
by their source or target projection. Thus the complements
contribute only once per original arrow, giving total error
\[
 \mathcal E(\phi)\le\eta/2+2c\epsilon(|V|+|E|)<\eta .
\]

The maps intertwine projections on unions of cells exactly.
For sets disjoint from $U$ both composites vanish. Given
$B\in\mathcal B_0$, choose a union of cells $B'$ with
$\mu((B\cap U)\triangle B')\le\tau$. For any two sets the
difference of their projections factors through the projection
on their symmetric difference, by additivity on disjoint sets.
Replacing $B\cap U$ by $B'$ therefore introduces an error of at most $c\tau$
on each side of \eqref{eq:colourmatch}. The defect has rank
at most $2c\tau$.

\proofstep{A common limit for the means}
Index the finite constructions by pairs $i=(\mathcal B_0,n)$
ordered by inclusion and increasing $n\ge1$, with $\tau=1/n$.
Take an ultrafilter containing every tail. The index set has
size at most $\kappa$, and the tails $n\ge j$ decrease to the
empty set, so Proposition~\ref{prop:fieldlimits} supplies a
single complete limiting family with the same scalar action
on constant graphs.

Fix a sign and $a\in A$. Write $T_i$ for the corresponding
component functor at $i$, of weight $p_i$, and $p$ for the
ultralimit of $p_i$. For every object $X$ put
$m_X=\max(1,\lceil\ell(X)\rceil)$. Since
$\delta(T_iX)=p_i\ell(X)\le m_X$, Lemma~\ref{lem:rankcomparison}
identifies $T_iX$ with a subspace of $H^{m_X}$.
Choose one such identification per object and index and
transport all incident maps by it. The limiting subspaces
define $TX$. For $f:X\to Y$ take the limit of the transported
graphs in the fixed power of arity $m_X+m_Y$. Its projection
to $TX$ is onto with zero kernel, since the image and kernel
relations pass to the limit. Thus it gives a map $Tf:TX\to TY$.
Graph operations preserve identities, composition and addition,
and the constant scalar graphs give $L$-linearity.

The rank of $Tf$ is $p\operatorname{rk}(f)$ by taking limits of
image dimensions. In a short exact sequence the first map
therefore stays injective and the last stays surjective.
The composite remains zero, and the image of the first map
and kernel of the last have equal length, hence coincide.
This also handles $p=0$, when every image object is zero.
The relations $\sum_a p_a^\pm=1$ and $p_a^+p_a^-=0$ for the
limiting weights persist, by finiteness of $A$.
We have obtained two disjoint means.

\proofstep{Simultaneous intertwining}
Transport the comparison maps by the direct sums of the same
identifications. Their limiting graphs define maps between the
limiting means since only finitely many summands occur.
Every term of \eqref{eq:diagramerror} passes to the limit by
the rank formula for images of graphs, so the total is at most
$\eta$. For any fixed $B\in\mathcal B$ and $j\ge1$, the tail
$\mathcal B_0\ni B$, $n\ge j$ bounds the rank defect in
\eqref{eq:colourmatch} by $2c/j$. The limiting defect thus
has rank zero and vanishes. The same ultrafilter works for
each $B$ separately, without intersecting infinitely many tails.

\proofstep{The extra decompositions}
Write $e_{v,a,b}$ for the given idempotents, $b\in D_0$.
For $D_0$ empty all objects are zero, so disjoint point masses
suffice for $|A|\ge2$. Otherwise use vertices $(v,b)$ with
objects $\operatorname{im}e_{v,a,b}$. Since $e_{v,a,b}$ commutes
with the measurable projections, these restrict to a system
on the summand with the same bound \eqref{eq:density}.
For every original arrow $x:s\to t$ use all blocks
\[
 e_{t,a,b'}f_{x,a}|_{\operatorname{im}e_{s,a,b}}
       \colon (s,b)\longrightarrow(t,b')\qquad(b,b'\in D_0).
\]
Each translated summand of $f_{x,a}$ satisfies the same translation
relation after restriction and projection, by commutation at both
ends. This fixed graph has $|V||D_0|$ vertices and each degree
bound increases by a factor of at most $|D_0|$.

Apply the first assertion once to the expanded diagram with
tolerance $\eta$. At each original vertex take the direct sum
of the resulting comparison maps over $b$. Additivity of the
means identifies the two sums of objects with the original
mean objects. The map intertwines the decomposition projections
by construction and the measurable projections on each summand.
Vertex errors add, and each original arrow defect is the block
matrix of the new defects, of rank at most the sum of their
ranks. Thus the total error remains at most $\eta$. Precomposition
with the realization now gives the assertion on $\mathcal C$.
\end{proof}

\subsection{An action for the congruence probability space}\label{c06:congruence}

\sectionopening{In this subsection, we realize, for the probability space
of Lemma~\ref{lem:waves}, the translations and the projections on
measurable sets by operators in the family
(Proposition~\ref{c06:prop-congruence}), using the operator homomorphism of
Theorem~\ref{thm:exchangeable} and the external action
\eqref{eq:externalaction}.}

\begin{proposition}\label{c06:prop-congruence}
For $\Omega=\GL_{12}(\Z_r)$ of Lemma~\ref{lem:waves}, fix one
index $s\in\mathcal S$ in the family of Proposition~\ref{prop:fieldlimits}.
There are operators $U_g$ for $g\in\Omega$ and projections $P(B)$
for completed measurable sets modulo null sets, all with graphs
supported on $\{s\}$, satisfying the Boolean identities and
\[
 U_1=1,\qquad U_g U_{g'}=U_{gg'},\qquad
 U_g P(B)=P(gB)U_g,\qquad \operatorname{rk}P(B)=\mu(B).
\]
Moreover $\operatorname{rk}(U_g-1)=1-1/\operatorname{ord}(g)$,
where $1/\infty=0$. Restriction gives the arithmetic group action.
On the functor $J$ of Lemma~\ref{c06b:lem-external} these operators
induce natural translations and projections satisfying the same
relations, with projection ranks $\mu(B)\delta(X)$ on $J(X)$.
\end{proposition}
\begin{proof}
\proofstep{Passing ranks through the operator homomorphism}
Use the unital homomorphism $u_s$ of Theorem~\ref{thm:exchangeable},
retained with graphs supported on $\{s\}$ by the second support
property of Subsection~\ref{sec:splitting}. For
$a=(a_m)_m\in\prod_m M_{m!}(k)$ we claim
\[
 \operatorname{rk}u_s(a)=\alpha
 \quad\text{if}\quad
 \frac{\operatorname{rank}_k(a_m)}{m!}\longrightarrow\alpha .
\]
For positive integers $n,l$ with $n\alpha<l$, the direct sum of
$n$ copies of $a_m$ eventually factors through $k^{l m!}$ by
factoring through its image. Write the two factors as rectangular
arrays of $m!$ by $m!$ blocks, filling exceptional initial terms
with zeros. Apply $u_s$ entrywise. Since it identifies eventually
equal sequences, $u_s(a)^{\oplus n}$ factors through $H^l$, giving
$n\operatorname{rk}u_s(a)\le l$. If $l<n\alpha$, the identity
on $k^{l m!}$ eventually factors through $a_m^{\oplus n}$.
Indeed choose $l m!$ vectors with independent images, send the
standard basis to these vectors and retract their images to that
basis. The same block argument gives $l\le n\operatorname{rk}u_s(a)$.
Rational approximation proves the claim.

\proofstep{Congruence cylinders}
Put $G_j=\GL_{12}(\Z/r^j\Z)$ for $j\ge1$ and take $G_0$ trivial.
Reduction onto $G_j$ is surjective since lifting the entries
preserves invertibility modulo $r$. Each fiber has measure
$1/|G_j|$ by translation invariance. Let $j(m)$ be the largest
$j\le m$ with $|G_j|$ dividing $m!$. Then $j(m)\to\infty$ since
each fixed $|G_j|$ divides $m!$ eventually.

At coordinate $m$ take $m!/|G_{j(m)}|$ copies of the left regular
permutation action of $G_{j(m)}$. For $g\in\Omega$ use its reduction,
and for a finite union of cylinders use the diagonal projection
onto its subset at level $j(m)$ once that level suffices, using
zero earlier. Every fixed group, covariance or Boolean identity
holds eventually, hence holds after applying $u_s$. The normalized
matrix rank of each such projection is eventually its measure,
so the claim gives the required rank.

If $o_j$ is the order of the reduction of $g$, every cycle of
its left translation has length $o_j$. The kernel of translation
minus identity consists of vectors constant on each cycle in
every characteristic. The normalized rank is therefore
$1-1/o_{j(m)}$. The orders divide successive orders. If bounded
they stabilize, and the stabilized power of $g$ is the identity
since the reductions separate points. Thus their limit equals
$\operatorname{ord}(g)$ also in the infinite case, proving the formula.

\proofstep{Completion in rank}
For two cylinder unions $B,C$ the difference of their projections
has rank $\mu(B\triangle C)$, since it acts by $1,-1$ on the two
disjoint differences and by zero elsewhere. For family operators
$a,b$, intersection of their graphs identifies with $\ker(a-b)$,
so
\[
 d_1(\operatorname{graph}(a),\operatorname{graph}(b))
      =2\operatorname{rk}(a-b).
\]
A rank Cauchy sequence thus has a limiting subspace of dimension
one by completeness. Its first projection has full image by
continuity of scalar images, hence zero kernel by exactness.
It is a graph, still supported on $\{s\}$ if the approximating
graphs are, since permutations act isometrically.

By Lemma~\ref{c06b:lem-cells} and its proof, approximation in
symmetric difference now defines $P(B)$ uniquely modulo null
sets. Rank is continuous by subadditivity, and
$\operatorname{rk}(ab-a'b')\le\operatorname{rk}(a-a')+
\operatorname{rk}(b-b')$ by expanding the difference.
Intersection, complement and translation are continuous in
symmetric difference. Thus the product, complement and covariance
identities persist, and disjoint additivity follows from
$P(B\cup C)=P(B)+P(C)-P(B)P(C)$. Finally apply the unital
homomorphism $\rho$ of Lemma~\ref{c06b:lem-external} and use
\eqref{eq:externalaction} with $f=1_X$ for the projection ranks.
\end{proof}

This construction gives no automatic
bound on the geometric test charges in \eqref{eq:charged}.

\section{Compatible comparisons on a product of finite sets}
\label{sec:linked}

\sectionopening{In this section, we construct comparisons along the edges
of the cube of corners of a grid $\prod_{i=1}^s[R_i]$, with tolerance
$\epsilon_i$ in direction $i$ depending only on $R_1,\ldots,R_{i-1}$
(Proposition~\ref{prop:diagramcube}), by repeated use of
Theorem~\ref{thm:colourmatch} (Section~\ref{sec:colours}). In
Subsection~\ref{c07:kernels} we bound the loss on restricting solutions of
linear equations to faces of the cube (Theorem~\ref{thm:linked}). These
results are used in Sections~\ref{sec:classdescent}
and~\ref{sec:transfercuts}.}

Throughout this section impose the hypotheses on the
family and on the realization of $\mathcal C$ from
Section~\ref{sec:diagrams}, and the partition hypothesis
of Section~\ref{sec:colours}. Thus the application with
the families constructed in this paper uses
Theorem~\textup{(X)} of Section~\ref{sec:shortwords}. Write $[r]=\{1,\ldots,r\}$,
and let $s\ge1$. The grid and its corners are
\[
      A=\prod_{i=1}^s [R_i],\qquad \mathcal P=\{+,-\}^s .
\]
A face is given by fixing a subset of the signs. An
edge $u\to v$ in direction $i$ has $u_i=+$, $v_i=-$ and
$u_l=v_l$ for $l\ne i$.
A mean at $u$ acts on tuples indexed by $A$, and
we write $X_u=M_u X$ for its value on $X=(X_a)_{a\in A}$.
It has diagonal endomorphisms
\[
             D_{u,X}(g)=M_u((g(a)1_{X_a})_a),
                    \qquad g:A\longrightarrow L .
\]

\begin{proposition}\label{prop:diagramcube}
Fix a finite graph, $c\ge0$, finite
$\Delta\subset\Gamma$, and positive functions
$\epsilon_i(R_1,\ldots,R_{i-1})$. There exist integers
$R_i\ge2$ with the following property for any diagrams
indexed by $A$ with projection systems satisfying
\eqref{eq:density} and arrows local for $\Delta$.

There are means $M_u$ into a common category obtained by at most
$s$ successive limits of the kind in Theorem~\ref{thm:colourmatch},
with supports in
$\prod_i A_i^{u_i}$ for disjoint sets
$A_i^+,A_i^-\subseteq [R_i]$. For each edge $u\to v$
in direction $i$ there are maps
$\Phi_{vu,X}:X_u\to X_v$ at every vertex $X$. They
intertwine all measurable projections and every $D(g)$
for which $g$ is independent of $a_i$. They satisfy
\begin{align}
 I(\Phi_{vu,X})&\le\epsilon_i,\notag\\
 \operatorname{rk}\bigl(\Phi_{vu,Y} f_u-f_v\Phi_{vu,X}\bigr)
     &\le\epsilon_i \qquad(f:X\to Y\text{ an arrow}),\label{eq:cuberanks}\\
 \operatorname{rk}\bigl(\Phi_{wv,X}\Phi_{vu,X}
                 -\Phi_{wv',X}\Phi_{v'u,X}\bigr)&\le\epsilon_i
                         \label{eq:cubesquare}
\end{align}
where the last line refers to each square in directions
$l<i$ and $i$, with paths from $u$ to $w$ through $v,v'$.
More precisely, fix $i$ and the signs in positions $i+1,\ldots,s$.
Sum the first two left sides over all edges in direction $i$
with these signs and over all graph vertices and arrows,
respectively. Add the last left side for every graph vertex
and every square with these signs in directions $l<i$ and $i$,
counting each square once. The resulting total is at most
$\epsilon_i$.
\end{proposition}

\begin{proof}
\proofstep{Averaging previous choices} Given means
$F_y$ on $A$ with weights $p_{y,a}$, and a mean $M$ on the
finite index set of $y$ with weights $q_y$, use the composite
$X\mapsto M((F_y X)_y)$. Its component at $a$ is the
direct sum over $y$ of the composite component functors
$M_y\circ (F_y)_a$, writing subscripts here for individual
functors. Its weight is $\sum_y q_y p_{y,a}$. The canonical
rearrangement of sums respects all morphisms. On tuples
of comparison maps, $M$ preserves every stated exact
identity and averages all ranks, including $I$ by its length
formula. This works for the products in
\eqref{eq:cubesquare} since composition is componentwise
before applying $M$.

\proofstep{Choice of the sizes} At step $i$ we use the graph consisting of one copy
of the original graph at each of the $2^{i-1}$ old corners,
with an extra arrow at each vertex along each old edge.
Use $\Delta\cup\{1\}$, the same bound $c$ and the extra
decompositions indexed by
\[
                      D_0=\prod_{l<i}[R_l].
\]
Let $r_i$ be a threshold in Theorem~\ref{thm:colourmatch}
with this graph and tolerance $\epsilon_i(R_1,\ldots,R_{i-1})$.
Put
\[
 N_i=\prod_{l<i}(2^{R_l}-2),\qquad
 R_i=1+N_i\big(\max(2,r_i)-1\big).
\]
Here $N_1=1$. These choices are recursive and precede all
diagrams. In particular $r_i$ uses only the old sizes.
Proposition~\ref{prop:fieldlimits} retains the same $K$ and
support bound through the successive limits, so the threshold
of Theorem~\ref{thm:colourmatch} applies at every required step
with the specified graph and parameters.

\proofstep{The induction}
For each fixed grid suffix $(a_i,\ldots,a_s)$ suppose the
construction has been made in the first $i-1$ directions.
The means are concentrated on that suffix. Within each such
construction the support sets in an old direction are common
to all corners, but they may depend on the suffix. We keep
the total error assertion for every earlier direction with
the subsequent signs already constructed fixed. Initially use
point masses at individual grid points with the given realization
at the chosen point and zero functors elsewhere.

Fix $z=(a_{i+1},\ldots,a_s)$ and vary $a_i=y$.
For each $y$ and each $l<i$ assign a sign to every member of
$[R_l]$ agreeing with the old disjoint support sets, filling
unused positions arbitrarily. Both signs occur since the means
at corners of either sign have total weight one. Thus the number
of possible sign assignments across all $l<i$ is at most $N_i$.
By the choice of $R_i$ there is a set $Y_z$ of at least
$\max(2,r_i)$ values of $y$ with a common sign assignment.

For $y\in Y_z$ form the enlarged diagram described above.
Means preserve the density bound and translation relations,
and the extra arrows respect the identity translation by
the old exact intertwining. At each old corner take the
diagonal projections of the indicators of the possible
prefixes $(a_1,\ldots,a_{i-1})\in D_0$. These are orthogonal,
sum to the identity and commute with all measurable projections.

\proofstep{The new layer}
Apply Theorem~\ref{thm:colourmatch} on $Y_z$, using the
identity realization of the current target. All suffixes $z$
can use the same target at this step. Indeed the ultrafilter
in that proof can be fixed on finite measurable test lists
and positive integers independently of the diagrams. Choose
the finite comparisons separately and take all their limits
in that one family, using the constant embedding for any
case requiring no limit.

For each new sign compose the corresponding outer mean with
the old means as above. The shared sign assignment supplies the old
disjoint support sets, and the two outer supports in $Y_z$
supply the new pair. The weight formula proves the support
inclusions. For an old edge use the outer mean of its comparison
maps. For a new edge use the comparison provided at its old
corner. Its measurable intertwining is exact. If $g$ is
independent of $a_i$, then on the relevant grid points
$g(a)=g(a_1,\ldots,a_{i-1},y,z)$ has coefficients independent
of $y$. Its diagonal operator is therefore the same linear
combination of the prefix projections on both sides, in the
sense of the two means. Components of weight zero contribute
zero objects. The exact prefix intertwining and $L$-linearity
give the required diagonal identity.

\proofstep{The total errors}
The vertex and original arrow terms of the enlarged diagram
give the errors in \eqref{eq:cuberanks} and the vertex losses
in direction $i$. Each extra arrow along an old edge gives
exactly the difference of the two composites around the
corresponding square in \eqref{eq:cubesquare}. Thus for fixed
$z$ their entire sum is at most $\epsilon_i$.
For an earlier direction, fix all subsequent signs so far,
including the new sign. Every term of its total is averaged
with the same outer weights on $Y_z$, since that mean is
common to the entire enlarged graph. The total is consequently
an average of old totals and retains its bound. All exact
relations on old edges persist by the same functoriality.
This completes the induction.
\end{proof}

\subsection{Kernels, images and restriction of tuples}\label{c07:kernels}

\sectionopening{In this subsection, we define the solution objects
$W_b(F)$ of the edge equations \eqref{eq:faceedges} on the faces $F$ of
the cube and prove that restriction to a half face loses at most
$\eta_i$ (Theorem~\ref{thm:linked}), using the comparisons of
Proposition~\ref{prop:diagramcube}. Theorem~\ref{thm:linked} is used in
Subsection~\ref{c07:order}.}

A comparison need not carry one kernel into the next exactly; we bound
the number of linear conditions needed for this. For a subobject
$X'\subseteq X$ write
$\operatorname{codim}_X X'=\ell(X)-\ell(X')$. Then
\[
 \operatorname{codim}_X(X'\cap X'')\le
   \operatorname{codim}_X X'+\operatorname{codim}_X X'',\qquad
 \operatorname{codim}_X g^{-1}(Y')\le\operatorname{codim}_Y Y'
\]
for $g:X\to Y$ and $Y'\subseteq Y$; the first by mapping into
$X/X'\oplus X/X''$.
All estimates below are made in the split category after
taking means. In particular an arrow whose image contains
a given subobject has a lift of the inclusion of that
subobject. This follows by splitting its map onto the image.

Fix a nonempty finite set $N$ and put $H_0=[s]\times N$.
In the application $N$ indexes the coefficients in a
finite jet. Use a finite list of systems indexed by $b$.
At each grid point let $J$ be common to the systems.
Each system consists of maps
\[
            j_{i,x}:W\longrightarrow J\qquad ((i,x)\in H_0).
\]
Here and below we suppress $a$ and $b$ when working
pointwise. Assume
\begin{enumerate}
\item for each $i$ the combined map $W\to J^N$ is monic,
\item there exist objects $U,V$, maps $d:U\to V$,
$r_{i,x}:U\to J$, and an epimorphism
$q:\ker d\to W$ with $j_{i,x}q=r_{i,x}|_{\ker d}$,
\item $U,V,J$ have projection systems as above with
bound $c$, and $d,r_{i,x}$ are local for $\Delta$.
\end{enumerate}
The objects $W$ need no projection systems.

Take means at the corners and comparisons $\Phi_{vu}$
on $J$ along the edges. For a face $F$ and system $b$
define $W_b(F)$ as the subobject of
$\bigoplus_{u\in F} W_u$ cut out by
\begin{equation}\label{eq:faceedges}
            \Phi_{vu}j_{u,i,x}z_u=j_{v,i,x}z_v
       \qquad (u\longrightarrow v\text{ in } F
                    \text{ along } i,\ x\in N).
\end{equation}
That is, $W_b(F)$ is the kernel of the map of differences
into the direct sum of the targets. Restrictions to subfaces
compose exactly.

\begin{theorem}\label{thm:linked}
Given $s,c,\Delta,N$, the size of the list, and any
positive functions $\eta_i(R_1,\ldots,R_{i-1})$, one can
choose the sizes $R_i$ before all the systems. There are
then means and comparisons on $J$ as in
Proposition~\ref{prop:diagramcube}, with its support and
exact intertwining properties, such that simultaneously
for all $b$ and faces $F$ with largest free index $i$,
\begin{equation}\label{eq:faceloss}
             I\big(W_b(F)\longrightarrow
                       W_b(F\cap\{u_i=\sigma\})\big)
                \le\eta_i,\qquad \sigma\in\{+,-\}.
\end{equation}
Restriction to the plus half is monic. Moreover, for any
collection of pairwise disjoint faces with the same largest
free index $i$ and the same fixed signs after $i$, the sum of
the losses in \eqref{eq:faceloss} is at most $\eta_i$, choosing
one system and one sign per face.
\end{theorem}

\begin{proof}
\proofstep{The graph and its errors}
Put $n=|N|$ and apply Proposition~\ref{prop:diagramcube} with
\[
                    \epsilon_i=\frac{\eta_i}{i n}.
\]
Use a single vertex for $J$ and separate vertices for each
system's $U,V$, retaining $d$ and all the $r_{l,x}$ as distinct
arrows. The graph is fixed before the grid sizes. Kernels,
epimorphisms and joint injectivity are preserved by the means
by exactness and additivity.

Fix a system and a face $F$ as in the statement. Write
$F^\pm=F\cap\{u_i=\pm\}$ and call the edges across the face
vertical. For a vertical edge $p:u\to v$ write $a:U_u\to U_v$,
$b':V_u\to V_v$ for the comparisons on the auxiliary objects.
Let $A_p$ be the sum of the ranks of
\[
 b'd_u-d_va,\qquad
 \Phi_{vu}r_{u,l,x}-r_{v,l,x}a\quad ((l,x)\in H_0)
\]
and put $B_p=\ell(\operatorname{coker}a)+\ell(\ker b')$,
$K_p=\ell(\ker\Phi_{vu})$. Write $A_F,B_F,K_F$ for the
respective sums over vertical edges and $S_F$ for the sum
of the square defects \eqref{eq:cubesquare} on $J$ over
squares in $F$ involving direction $i$. Then
\[
                  A_F+B_F+K_F+S_F\le\epsilon_i .
\]
Indeed these sums are bounded by distinct terms of the
total estimate in Proposition~\ref{prop:diagramcube}, since
all other free indices are smaller than $i$.

\proofstep{Solving all jet equations across one edge}
Consider the relation on $W_u\oplus W_v$ given by
\begin{equation}\label{eq:fulljet}
                \Phi_{vu}j_{u,l,x}z_u=j_{v,l,x}z_v
                      \qquad ((l,x)\in H_0).
\end{equation}
Its projection to $W_u$ has image of codimension at most $A_p$.
Indeed lift $z_u$ by a section of $q_u$ to $\ker d_u$.
Impose vanishing of all the displayed defects defining $A_p$
on that lift. This imposes codimension at most $A_p$ by the intersection
bound. Applying $a$ now lands in $\ker d_v$, and applying
$q_v$ gives a partner satisfying \eqref{eq:fulljet}.

The other projection has image of codimension at most $A_p+B_p$.
Lift from $W_v$ by a section of $q_v$ into $\ker d_v$ and
impose membership in $\operatorname{im}a$, of codimension at most
$\ell(\operatorname{coker}a)$. Lift through $a$ to $U_u$
and impose the same defects there in codimension at most $A_p$.
The image under $d_u$ now lies in $\ker b'$, so making it
zero imposes codimension at most $\ell(\ker b')$. Applying $q_u$ gives the
required partner. All lifts are morphisms by splitting.

\proofstep{Kernels of restriction}
Write $\pi_\pm$ for the restrictions to $F^\pm$.
If the plus coordinates vanish, every minus coordinate has
all its direction-$i$ jets zero by \eqref{eq:faceedges}, so
$\ker\pi_+=0$. If the minus coordinates vanish, the $n$ jets
of each plus coordinate land in the kernel of the corresponding
$\Phi_{vu}$. Joint injectivity thus embeds $\ker\pi_-$ in
the direct sum of these kernels repeated $n$ times, giving
$\ell(\ker\pi_-)\le nK_F$.

\proofstep{Extending a half-face solution}
On $W_b(F^\pm)$ pull back the appropriate projection images
of \eqref{eq:fulljet} along the corner maps and intersect them.
The codimension is at most $A_F$ from the plus side and $A_F+B_F$
from the minus side. Choose opposite coordinates by sections of
the projections onto these images. This enforces all vertical
equations. For a remaining direction $l<i$ consider a square
\[
\begin{array}{ccc}
 u&\xrightarrow{\ l\ }&v\\
 \downarrow i&&\downarrow i\\
 u'&\xrightarrow{\ l\ }&v'
\end{array}
\]
with the top in $F^+$. For fixed $x\in N$ denote the left
side minus the right side of \eqref{eq:faceedges} at the
top and bottom by $e,e'$ respectively. By \eqref{eq:fulljet},
\[
       \Phi_{v'v}e-e'
        =(\Phi_{v'v}\Phi_{vu}-\Phi_{v'u'}\Phi_{u'u})
                                                   j_{u,l,x}z_u .
\]
For $e=0$ the rank of $e'$ is bounded by the square defect.
For $e'=0$ the rank of $e$ is bounded by that defect plus
$K_{v\to v'}$, by restricting $\Phi_{v'v}$ to the image of $e$.
Each vertical edge occurs on the right of at most $i-1$
such squares, one per earlier direction. Imposing the missing
equations for all $x$ therefore gives
\[
 \begin{aligned}
 \ell(\operatorname{coker}\pi_+)&\le A_F+nS_F,\\
 \ell(\operatorname{coker}\pi_-)&\le A_F+B_F+nS_F+n(i-1)K_F .
 \end{aligned}
\]
Indeed the chosen extensions on the resulting subobject now
lift its inclusion through the restriction. Adding the kernel
lengths gives
\[
 I(\pi_\pm)\le i n\,(A_F+B_F+K_F+S_F)\le\eta_i .
\]
For disjoint faces with the stated common signs, the vertical
edges and squares are disjoint subsets of the same total in
Proposition~\ref{prop:diagramcube}. Choosing one system and sign
per face therefore permits the same bound after summation.
\end{proof}

These estimates concern only the kernels $W_b(F)$. A
geometric application also needs an identification of the
spaces of sections with these kernels, with the same
presentations for all twists in the finite list, and bounds
on the masses of cones in a category with a central charge.
The comparison maps alone give neither.

\section{Averaging the errors of phase cuts}\label{sec:phasecuts}

\sectionopening{In this section, we work in a triangulated category with
phase cuts and a central charge, define the mass $m$ and the restricted
projections $r_\alpha$ (Subsection~\ref{c07:conventions},
Lemmas~\ref{c07:lem-nesting} and~\ref{c07:lem-mass}), prove the triangle
inequality (Lemma~\ref{lem:trianglerank}), bound the defects of the cuts
of a map (Proposition~\ref{prop:defect}) and choose cuts by averaging
(Corollary~\ref{cor:simcuts}) in Subsection~\ref{c07:triangle}. These
results are used in Sections~\ref{sec:classdescent}--\ref{sec:straighten}.}

This passage from small errors in a diagram to a statement about its
class does not use the flags. To combine it with
Theorem~\ref{thm:linked} one compares the errors measured by $I$ there
with the masses of cones here (Section~\ref{sec:transfercuts}).

\subsection{Conventions and elementary identities}\label{c07:conventions}

\sectionopening{In this subsection, we state the hypotheses on the cuts
and the central charge, prove the nesting of cuts
(Lemma~\ref{c07:lem-nesting}) and the basic properties of the mass and of
the restricted projections (Lemma~\ref{c07:lem-mass}), which are used
throughout Sections~\ref{sec:phasecuts}--\ref{sec:straighten}.}

Work in a triangulated category $\mathcal D$ with
translation $[1]$. A triangle will mean a distinguished
triangle. We write $C(f)$ for any cone of $f$. We follow
\cite[Definition 13.3.2]{Stacks}
(\href{https://stacks.math.columbia.edu/tag/05QK}{Tag 05QK}).
In particular the rotation of $A\xrightarrow{f} B\to C\to A[1]$
ends in $-f[1]$. For the exact sequences of $\operatorname{Hom}$,
uniqueness of cones up to isomorphism and finite direct sums
of triangles we use \cite[Lemmas 13.4.2, 13.4.7 and 13.4.10]{Stacks}
(\href{https://stacks.math.columbia.edu/tag/05QN}{Tag 05QN}).
The cone of a zero map $A\to B$ is isomorphic to
$B\oplus A[1]$ by taking the sum of two trivial triangles
after rotation. For composable $f,g$ the
octahedral axiom (TR4) gives a triangle
\begin{equation}\label{eq:trianglechain}
                C(f)\longrightarrow C(gf)\longrightarrow C(g)
                         \longrightarrow C(f)[1].
\end{equation}
By \cite[Proposition 13.4.23]{Stacks} a commutative square
extends to a $3\times3$ diagram of triangles, with the lower
right square involving the connecting maps anticommutative.
Thus one can choose maps between the horizontal cones and
between the vertical cones whose cones are isomorphic.
We use only this existence assertion. Any required naturality
will follow separately.

Impose the following hypotheses.
\begin{enumerate}
\item For every $t\in\R$ there are two full subcategories
written $E\le t$ and $E>t$. Each is the appropriate
orthogonal of the other, with $\operatorname{Hom}(A,B)=0$
for $A\le t$ and $B>t$. The lower categories increase
with $t$, and $E[1]\le t$ if and only if $E\le t+\pi$.
Each $E$ has some lower and upper bounds and has, at
every $t$, a triangle
\begin{equation}\label{eq:phasetriangle}
            E_{\le t}\longrightarrow E\longrightarrow E_{>t}
                       \longrightarrow E_{\le t}[1]
\end{equation}
with $E_{\le t}\le t$, $E_{>t}>t$.
\item An isomorphism-invariant central charge $Z(E)\in\C$
is additive on triangles, so $Z(B)=Z(A)+Z(C)$ for
$A\to B\to C$. If $a<E\le b$, by which we mean $E>a$
and $E\le b$, with $b-a\le\pi$, then either $E=0$ or
$Z(E)=r e^{it}$ with $r>0$ and $a<t\le b$.
\end{enumerate}
We do not assume a finite filtration by individual phases.

Both classes at $t$ are closed under extensions by exactness
of $\operatorname{Hom}$, and their intersection consists of zero
objects since an identity there must vanish. The shift equivalence
takes the lower class at $t+\pi$ onto the lower class at $t$,
hence also their right orthogonals onto one another. Thus
$E[1]>t$ if and only if $E>t+\pi$.

For $A\le t$ and $B>t$, applying the two $\operatorname{Hom}$
functors to \eqref{eq:phasetriangle} gives natural bijections
\[
 \operatorname{Hom}(A,E_{\le t})\simeq\operatorname{Hom}(A,E),
 \qquad
 \operatorname{Hom}(E_{>t},B)\simeq\operatorname{Hom}(E,B).
\]
Indeed $E_{>t}[-1]>t+\pi$ and $E_{\le t}[1]\le t-\pi$,
so the adjacent terms vanish by orthogonality.
The lower cut is therefore right adjoint to the inclusion of
the lower class and the upper cut left adjoint to that of
the upper class. This makes both cuts additive functors,
unique up to canonical isomorphism. In particular for $a<b$,
\[
 (E_{\le b})_{\le a}\simeq E_{\le a},\qquad
 (E_{>a})_{>b}\simeq E_{>b},
\]
by applying the respective bijections twice.

For a map with cone $C>t$, both $C[-1]$ and $C$ are above $t$.
Exactness thus gives a bijection on maps from every $A\le t$,
so the map on lower cuts is an isomorphism. Dually, if
$C[-1]\le t$, then $C[-1]$ and $C$ are both below or at $t$.
Applying $\operatorname{Hom}(-,B)$ for every $B>t$ gives an
isomorphism on upper cuts.

For $a<b$ put $E_{(a,b]}=(E_{\le b})_{>a}$.

\begin{lemma}\label{c07:lem-nesting}
For $a<b$ there is a triangle
$E_{(a,b]}\to E_{>a}\to E_{>b}$ with the canonical second map, and
$E_{(a,b]}\simeq(E_{>a})_{\le b}$ naturally. In particular, splitting
an interval at an interior point gives a triangle of its two pieces with
the original slice as middle term.
\end{lemma}
\begin{proof}
The canonical composite $E_{\le a}\to E_{\le b}\to E$
is the lower cut map at $a$. Its first arrow is the lower
cut map of $E_{\le b}$ at $a$, so we may use $E_{(a,b]}$
as its cone. By rotation this cone is an extension of
$E_{\le a}[1]$ by $E_{\le b}$. Since $E_{\le a}[1]\le a-\pi$,
we obtain $a<E_{(a,b]}\le b$.

Apply \eqref{eq:trianglechain} to this composite with the
specified cut triangles. The resulting triangle is
\[
 E_{(a,b]}\xrightarrow{h}E_{>a}\xrightarrow{k}E_{>b}
                         \longrightarrow E_{(a,b]}[1].
\]
The morphisms of triangles in TR4 give
$k(E\to E_{>a})=(E\to E_{>b})$ and
$h(E_{\le b}\to E_{(a,b]})=(E_{\le b}\to E\to E_{>a})$.
The upper adjunction at $a$ determines each map uniquely
from these composites, so both are natural in $E$.
The outer terms of this triangle lie in the lower and upper
classes at $b$, respectively. Hence $h$ identifies
$E_{(a,b]}$ naturally with $(E_{>a})_{\le b}$.

Finally cut $E_{(a,b]}$ at $a<c<b$. Using the latter
description for the lower cut and the defining description
for the upper cut gives the triangle
\[
 E_{(a,c]}\longrightarrow E_{(a,b]}\longrightarrow E_{(c,b]}
                            \longrightarrow E_{(a,c]}[1].
\]
\end{proof}

For any interval $(a,b]$ bounding $E$, define its mass
\[
        m(E)=\sup_{a=t_0<\cdots<t_n=b}
                     \sum_{j=1}^n |Z(E_{(t_{j-1},t_j]})|.
\]
A sum increases weakly under refinement and extending
the bounding interval has no effect. For $\alpha\in\R$ put
\[
 p_\alpha(E)=\Re(e^{-i\alpha}Z(E)),\qquad
 r_\alpha(E)=p_\alpha(E_{(\alpha-\pi/2,\alpha+\pi/2]}),
\]
and let $k(x)=\cos x$ for $|x|\le\pi/2$ and $k(x)=0$ otherwise.

\begin{lemma}\label{c07:lem-mass}
Let $E$ be an object.
\begin{enumerate}
\item If $a<E\le a+h$ with $0<h\le\pi/2$, then
\begin{equation}\label{eq:bisector}
           \cos(h/2)m(E)\le |Z(E)|\le m(E).
\end{equation}
\item $m(E)<\infty$, $m$ is additive across fixed cuts, $m(E)>0$ if
$E\ne0$, and $m(E[1])=m(E)$.
\item For partitions of mesh at most $h\to0$, with any $t_J\in J$ for
each interval $J$,
\begin{equation}\label{eq:phaseintegration}
  Z(E)=\lim\sum_J e^{it_J}m(E_J),\qquad
  r_\alpha(E)=\lim\sum_J k(t_J-\alpha)m(E_J),
\end{equation}
uniformly in $\alpha$. For $0<h\le\pi/2$ the respective
errors are at most $2\sin(h/2)m(E)$ and $\sin(h)m(E)$.
\item The function $\alpha\mapsto r_\alpha(E)$ is
$m(E)$-Lipschitz, additive
across cuts, $0\le r_\alpha(E)\le m(E)$, and
\begin{equation}\label{eq:intmass}
                 \int_\R r_\alpha(E)\,d\alpha=2m(E).
\end{equation}
\item Both $r_\alpha$ and $m$ are additive on direct sums.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Refinements and finiteness}
By Lemma~\ref{c07:lem-nesting}, cutting a slice at an interior
point expresses its charge as the sum of the two new charges.
The triangle inequality in $\C$ gives monotonicity under
refinement. In a larger bounding interval insert the old
endpoints. All exterior pieces vanish by the cut adjunctions,
so the supremum is unchanged.

For a bounding interval of width $h\le\pi/2$, project the
charge of each piece onto the ray through the midpoint angle.
By the charge hypothesis this projection is at least
$\cos(h/2)$ times the modulus. Summation and the one-piece
partition give \eqref{eq:bisector}. For a general interval,
inserting any finite set of cuts leaves the supremum unchanged,
and refinement in the pieces is independent. Hence mass adds
across those cuts. Subdivision into intervals of width at most
$\pi/2$ now gives finiteness. A nonzero object has a nonzero
piece in this subdivision by the splitting triangles, and that
piece has nonzero charge. Finally rotation gives
$Z(E[1])=-Z(E)$, and shifting the cut triangles translates
the bounding interval and every partition by $-\pi$. This
proves shift invariance of mass.

\proofstep{Uniform estimates for tagged sums}
Fix a partition of $(a,b]$ into intervals $J$ of lengths at
most $h\le\pi/2$ and tags $t_J\in J$. Given $\alpha$ and
$\delta>0$, refine it by inserting the two endpoints of
$(\alpha-\pi/2,\alpha+\pi/2]$ that lie in the interior of
$(a,b]$, if any, and all cuts of a partition within $\delta$
of the supremum. For each refined interval $I$ write
$Z(E_I)=r_I e^{i\theta_I}$ with $r_I\ge0$ and $\theta_I\in I$,
using any angle in $I$ when $r_I=0$. By nesting,
\[
 Z(E)=\sum_I r_I e^{i\theta_I},\qquad
 r_\alpha(E)=\sum_I r_I k(\theta_I-\alpha).
\]
Indeed each refined piece lies inside the indicated semicircle
interval or outside it, and the endpoint cosine is zero.
Moreover
\[
 m(E_J)-\sum_{I\subseteq J}r_I\ge0,\qquad
 \sum_J\left(m(E_J)-\sum_{I\subseteq J}r_I\right)\le\delta .
\]
For $I\subseteq J$ replacing $\theta_I$ by $t_J$ changes the
unit complex number by at most $2\sin(h/2)$ and the kernel
value by at most $\sin h$. For the latter write
$k(x)=\sin(\max\{0,\pi/2-|x|\})$. The inner function is
$1$-Lipschitz, and for $0\le u\le v\le\pi/2$ the addition
formula gives $\sin v-\sin u\le\sin(v-u)$.
After replacement, passing from the summed coefficients to
$m(E_J)$ introduces an error of at most $\delta$ in total in either formula.
Letting $\delta$ decrease to zero proves both stated error
bounds, independently of $\alpha$ and the tags.

\proofstep{Integration}
The tagged sums for $r_\alpha$ lie between zero and $m(E)$,
are $m(E)$-Lipschitz since $k$ is $1$-Lipschitz, and vanish
outside $[a-\pi/2,b+\pi/2]$. Each integrates to $2m(E)$
since $\int_{\R} k(x)\,dx=2$. Uniform convergence on this
common support proves \eqref{eq:intmass} and the same function
bounds for $r_\alpha$. Taking partitions containing any fixed
cut gives additivity across that cut. Additivity of the cut
functors and of $Z$ on direct sums gives direct-sum additivity
of $r_\alpha$, hence also of $m$ by \eqref{eq:intmass}.
\end{proof}

\subsection{Triangle inequality and truncation error}\label{c07:triangle}

\sectionopening{In this subsection, we prove the triangle inequality for
$r_\alpha$ and $m$ (Lemma~\ref{lem:trianglerank}), bound the masses of
the cones of the cuts of a map by the defects $d_t$
(Proposition~\ref{prop:defect}), and choose common cuts by averaging
(Corollary~\ref{cor:simcuts}). These are used in
Sections~\ref{sec:classdescent}--\ref{sec:straighten}.}

\begin{lemma}\label{lem:trianglerank}
For a triangle $A\xrightarrow f B\to C$ one has
\[
     r_\alpha(B)\le r_\alpha(A)+r_\alpha(C),\qquad
           m(B)\le m(A)+m(C).
\]
\end{lemma}
\begin{proof}
Complete the commutative square
\[
 \begin{array}{ccc}
 A_{\le t}&\longrightarrow&A\\
 {\scriptstyle f_{\le t}}\downarrow&&\downarrow{\scriptstyle f}\\
 B_{\le t}&\longrightarrow&B
 \end{array}
\]
by \cite[Proposition 13.4.23]{Stacks}. By uniqueness of cones up
to isomorphism fixing the first two terms, identify the two rows
with the cut triangles and the middle column with the given
triangle. The resulting map $A_{>t}\to B_{>t}$ agrees with
$f_{>t}$ by the upper adjunction, since its composite with
$A\to A_{>t}$ is $A\to B\to B_{>t}$. The third row gives
\begin{equation}\label{eq:cutcones}
         D_t=C(f_{\le t})\longrightarrow C
                           \longrightarrow C(f_{>t}) .
\end{equation}
Rotation puts $D_t$ between $B_{\le t}$ and $A_{\le t}[1]$,
and $C(f_{>t})$ between $B_{>t}$ and $A_{>t}[1]$. Hence
$D_t\le t$ and $C(f_{>t})>t-\pi$ by extension closure.

By the lower adjunction the first map in \eqref{eq:cutcones}
factors uniquely through $C_{\le t}$. Let $I_t$ be a cone
of $D_t\to C_{\le t}$. Rotation gives $I_t\le t$ since
$D_t[1]\le t-\pi$. Applying \eqref{eq:trianglechain} to
$D_t\to C_{\le t}\to C$ and rotating gives
\[
 C_{>t}[-1]\longrightarrow I_t\longrightarrow C(f_{>t}).
\]
The outer terms are above $t-\pi$, so $t-\pi<I_t\le t$.
Additivity on the two triangles defining $D_t,I_t$ gives
\[
 Z(A_{\le t})+Z(C_{\le t})-Z(B_{\le t})=Z(I_t).
\]
With $t_\pm=\alpha\pm\pi/2$, subtract the identity at $t_-$
from that at $t_+$ and project onto angle $\alpha$. By nesting,
\[
 r_\alpha(A)+r_\alpha(C)-r_\alpha(B)
 =p_\alpha(I_{t_+})-p_\alpha(I_{t_-})\ge0 .
\]
Indeed the upper correction lies in the phase interval
$(\alpha-\pi/2,\alpha+\pi/2]$ and the lower in
$(\alpha-3\pi/2,\alpha-\pi/2]$. Their projections are
respectively nonnegative and nonpositive, with zero allowed
on the boundary rays. Integration using \eqref{eq:intmass}
proves the mass inequality.
\end{proof}

Write
\[
        K_t(f)=(D_t)_{>t-\pi},\qquad d_t(f)=m(K_t(f)).
\]

\begin{proposition}\label{prop:defect}
For each $f:A\to B$ with cone $C$, the function $d_t(f)$
has a nonnegative integrable majorant of integral at most
$\pi m(C)$. This constant is sharp for $f:0\to C$ with $C\ne0$. Moreover for $a<b$,
\begin{align}
 m(C(f_{\le t}))&=m(C_{\le t-\pi})+d_t(f),
                                            \label{eq:lowcost}\\
 m(C(f_{>t}))&\le m(C_{>t-\pi})+d_t(f),    \label{eq:highcost}\\
 m(C(f_{(a,b]}))&\le m(C_{(a-\pi,b-\pi]})+
                               d_a(f)+d_b(f). \label{eq:slicecost}
\end{align}
\end{proposition}
\begin{proof}
\proofstep{The three cone estimates}
The last term of \eqref{eq:cutcones} is above $t-\pi$.
The cone criterion of Subsection~\ref{c07:conventions} thus gives
$(D_t)_{\le t-\pi}\simeq C_{\le t-\pi}$ by the first arrow.
Mass additivity at this cut gives \eqref{eq:lowcost}.
Under this isomorphism the composite
$(D_t)_{\le t-\pi}\to D_t\to C$ is the lower cut map by
naturality. Its cone is therefore isomorphic to $C_{>t-\pi}$.
Applying \eqref{eq:trianglechain} to the composite gives
\begin{equation}\label{eq:Ktriangle}
            K_t(f)\longrightarrow C_{>t-\pi}
                          \longrightarrow C(f_{>t}).
\end{equation}
Lemma~\ref{lem:trianglerank} applied here and after rotation,
with shift invariance of mass, gives the stronger form of
\eqref{eq:highcost}
\[
 \big|m(C(f_{>t}))-m(C_{>t-\pi})\big|\le d_t(f).
\]

Apply this estimate at $a$ to $f_{\le b}$, with cone $D_b$.
Natural nesting identifies $(f_{\le b})_{\le a}$ with
$f_{\le a}$ and $(f_{\le b})_{>a}$ with $f_{(a,b]}$.
In particular $d_a(f_{\le b})=d_a(f)$, since isomorphic
arrows have isomorphic cones. Cutting the isomorphism
$(D_b)_{\le b-\pi}\simeq C_{\le b-\pi}$ further at $a-\pi$
gives $(D_b)_{\le a-\pi}\simeq C_{\le a-\pi}$. Thus
\[
 m((D_b)_{>a-\pi})=m(D_b)-m(C_{\le a-\pi})
                  =m(C_{(a-\pi,b-\pi]})+d_b(f)
\]
by \eqref{eq:lowcost} and mass additivity. Substitution gives
\[
 \big|m(C(f_{(a,b]}))-m(C_{(a-\pi,b-\pi]})-d_b(f)\big|
 \le d_a(f),
\]
which implies \eqref{eq:slicecost}.

\proofstep{Integrating one side of the phase interval}
Fix $t$ and write $K=K_t(f)$ and $S=C_{(t-\pi,t]}$.
Both objects have phases in $(t-\pi,t]$. For $\alpha\le t-\pi/2$,
rotate \eqref{eq:Ktriangle} to put $K$ in the middle.
Since $C(f_{>t})[-1]>t$, its restricted projection vanishes.
Lemma~\ref{lem:trianglerank} and additivity across the cut at $t$
give
\[
 r_\alpha(K)\le r_\alpha(C_{>t-\pi})=r_\alpha(S).
\]
For $0\le v\le\pi$ we have
\[
 \int_0^\pi k(v-\pi/2-u)\,du
       =\int_0^v\sin(v-u)\,du=1-\cos v .
\]
Consequently for any $t-\pi<E\le t$,
\[
 \int_0^\pi r_{t-\pi/2-u}(E)\,du=m(E)-p_t(E).
\]
Indeed apply this kernel identity to each tag with $v$ equal
to $t$ minus the tag, and use uniform convergence in
\eqref{eq:phaseintegration}. Applying the formula first to
$K$, then to $S$, proves
\begin{equation}\label{eq:majdefect}
 d_t(f)\le p_t(K)+m(S)-p_t(S).
\end{equation}
Since $(D_t)_{\le t-\pi}\simeq C_{\le t-\pi}$, additivity gives
$p_t(K)=p_t(B_{\le t})-p_t(A_{\le t})-p_t(C_{\le t-\pi})$.
The last term cancels upon subtracting $p_t(S)$. Thus the
right side of \eqref{eq:majdefect} equals
\begin{equation}\label{eq:firsttermK}
 G_f(t)=m(S)+p_t(B_{\le t})-p_t(A_{\le t})-p_t(C_{\le t}).
\end{equation}

\proofstep{Integration of the majorant}
The last three terms together have bounded support by
additivity of $Z$. For $a<E\le b$ we claim
\begin{equation}\label{eq:intlower}
               \int_a^b p_t(E_{\le t})\,dt=p_{b-\pi/2}(E).
\end{equation}
For a partition of mesh at most $h$, approximate
$Z(E_{\le t})$ by the sum of $Z(E_J)$ for intervals
whose right endpoints $v_J$ are at most $t$. The error
within each interval $J$ is at most $m(E_J)$ by
additivity of mass across cuts. The real and imaginary
parts are Riemann integrable since their oscillation on
each closed $J$ is bounded by $m(E_J)$, so the errors
in their integrals are bounded by $h m(E)$. Integrating
the projected approximation gives
\[
             p_{b-\pi/2}(E)-\sum_J p_{v_J-\pi/2}(E_J).
\]
The sum has modulus at most $h m(E)$ for $h<1$, by
the phase bound on each interval. This proves
\eqref{eq:intlower}. Choose common bounds $a,b$ for $A,B,C$.
By \eqref{eq:intlower} and $Z(B)=Z(A)+Z(C)$ the last three
terms of \eqref{eq:firsttermK} together integrate to zero.

Finally $M(t)=m(C_{\le t})$ is nondecreasing by nesting and
mass additivity, zero for $t\le a$ and equal to $m(C)$ for
$t\ge b$. Thus $m(S)=M(t)-M(t-\pi)$ is Riemann integrable
with bounded support. Integrating this difference from $a$
to $b+\pi$ gives $\pi m(C)$ by translation. We obtain
\[
 G_f(t)\ge d_t(f)\ge0,\qquad \int_\R G_f(t)\,dt=\pi m(C).
\]
For $f:0\to C$ we have $K_t(f)\simeq S$, so equality holds
pointwise in \eqref{eq:majdefect}. The bound requires no
measurability assumption on the assignment $t\mapsto K_t(f)$.
\end{proof}

\begin{corollary}\label{cor:simcuts}
Give finitely many arrows $f$ weights $c_f\ge0$ and put
$e=\sum_f c_f\,m(C(f))$.
\begin{enumerate}
\item On any interval of length $a>0$ there is a single $t$ with
\[
 \sum_f c_f\,m(C(f_{\le t}))\le(1+\pi/a)e,\qquad
 \sum_f c_f\,m(C(f_{>t}))\le(1+\pi/a)e.
\]
\item Given $w>0$, there is $\theta\in\R$ such that, with
$t_n=\theta+nw$,
\[
 \sum_{n\in\Z}\sum_f c_f\,m(C(f_{(t_{n-1},t_n]}))
       \le(1+2\pi/w)e .
\]
\end{enumerate}
For at most $s\ge1$ systems of weights either choice can be made
simultaneously with respective factors $1+s\pi/a$ and $1+2s\pi/w$,
using each system's own $e$.
\end{corollary}
\begin{proof}
Index the systems by $j$. If $e_j=0$, every arrow with positive
weight in that system has zero cone by positivity of mass, hence
is an isomorphism. Its cuts are isomorphisms too. Omit these
systems and form the nonnegative compactly supported function
\[
 G(t)=\sum_{j:e_j>0}\frac1{e_j}\sum_f c_{j,f}G_f(t),
 \qquad \int_\R G(t)\,dt\le s\pi .
\]
Some point of the given interval has $G(t)\le s\pi/a$ by
averaging. For each remaining system its weighted defect
sum there is at most $e_jG(t)$. Equations \eqref{eq:lowcost}
and \eqref{eq:highcost} give the first bound, since either
part of the cone has mass at most the whole.

For $0\le\theta<w$ the sum $\sum_{n\in\Z}G(\theta+nw)$
has only finitely many potentially nonzero terms, uniformly
in $\theta$. Its integral over this period is $\int_\R G$,
so choose a translate with sum at most $s\pi/w$.
On summing \eqref{eq:slicecost}, each boundary defect enters
twice, while the shifted intervals partition the line and
their cone masses sum to the original cone mass by additivity.
This gives the second assertion. The grids may be truncated
outside common bounds for the finitely many objects and shifted
cones. Taking one system gives the individual bounds.
\end{proof}

\section{Descent of the class at a corner}\label{sec:classdescent}

\sectionopening{In this section, we prove an identity with quantitative
estimates in $K_0(\mathcal D)$ for cubes of objects satisfying root
conditions (Theorem~\ref{thm:classdescent}). Subsection~\ref{c07:twists}
introduces twists, sections and root conditions
(Lemmas~\ref{lem:twistclosure} and~\ref{lem:commonmap});
Subsection~\ref{c07:onedirection} treats one direction
(Proposition~\ref{prop:narrowroof}); Subsection~\ref{c07:cube} proves
Theorem~\ref{thm:classdescent} with the cuts of
Corollary~\ref{cor:simcuts} (Section~\ref{sec:phasecuts});
Subsection~\ref{c07:finitely} deduces the criterion of
Corollary~\ref{cor:finitecube} for Section~\ref{sec:finitetest}.}

The identity allows the charge of a class to be evaluated after all
choices of cuts, so that the cuts do not depend on individual
coordinates of the charge.

\subsection{Twists and root conditions}\label{c07:twists}

\sectionopening{In this subsection, we fix commuting twists $T_i$ with
natural sections $x_i,y_i$, define the root conditions
\eqref{eq:rootcondition}, and prove their stability under cuts and specified
upper cuts of cones (Lemma~\ref{lem:twistclosure}). We prove that a power
of $x_i$ kills maps factoring through objects with disjoint roots (Lemma~\ref{lem:commonmap}). Both are
used in Subsections~\ref{c07:onedirection} and~\ref{c07:cube} and in
Corollary~\ref{cor:commonlow}.}

Use Section~\ref{sec:phasecuts} and take $\mathcal D$
essentially small and $L$-linear for a field $L$. Write
$K_0(\mathcal D)$ for the abelian group on isomorphism
classes modulo $[B]=[A]+[C]$ for every triangle
$A\to B\to C$. In particular $[A[1]]=-[A]$. When we
bound the mass of a \emph{presentation}
$\sum_j n_j[E_j]$ we mean $\sum_j |n_j|m(E_j)$.
All bounds refer to actual finite presentations.

Fix $s$ commuting $L$-linear exact autoequivalences $T_i$.
Use coherent identifications of their composites, and
suppose we are given natural sections
$x_i,y_i:1\to T_i$ compatible with translation and with
all twists, including their own. Thus they can be multiplied
as commuting homogeneous variables with values in the
corresponding twists. Write $T_i$ also for the induced
maps on $K_0$. Assume for $c\ge1$
\begin{align}
    m(T_i E)&\le c\,m(E),&
    E>t&\Longrightarrow T_i E>t-\pi/6,\label{eq:twistcost}\\
    F_i(T_i E)&\simeq F_i(E),&
          F_i(E)&= C(x_{i,E}:E\to T_i E).
                                           \label{eq:sectioncone}
\end{align}
For example, \eqref{eq:sectioncone} follows if $y_i$
is invertible on $F_i(E)$, since exactness gives
$F_i(T_i E)\simeq T_i F_i(E)$. Also
$E\le t\Rightarrow T_i^{-1} E\le t+\pi/6$ by testing
against every object above $t+\pi/6$.

For direction $i$ and a finite $\Lambda\subset L$ the
root condition on $E$ means
\begin{equation}\label{eq:rootcondition}
       x_{i,E}\text{ is invertible},\qquad
       \prod_{\lambda\in\Lambda}
                   (x_{i,E}^{-1}y_{i,E}-\lambda)=0
                  \quad\text{in }\operatorname{End}(E).
\end{equation}
It is unchanged by twists in any direction. An empty
set requires $E=0$.

\begin{lemma}\label{lem:twistclosure}
Suppress the index $i$. Then
\begin{enumerate}
\item $A\le t$ implies $F(A)\le t$, and $A>t$ implies
$F(A)>t-\pi$. If $f:A\to B$ with $F(A),C(f)\le t$,
then $F(B)\le t$.
\item Invertibility of $x$ passes to both phase cuts,
and so does the root condition.
\item Given $h:O\to P\oplus N$ with $O\le\theta+\pi$,
if $x_O$ is invertible and $P,N$ satisfy the same root condition, then
$C(h)_{>\theta}$ satisfies it.
\end{enumerate}
\end{lemma}
\begin{proof}
The first upper bound follows by writing
$F(A)\simeq C(T^{-1}A\to A)$ using
\eqref{eq:sectioncone}, since
$(T^{-1}A)[1]\le t+\pi/6-\pi$. The lower bound follows
from $TA\to F(A)\to A[1]$. For the propagation assertion
compare the two composites in the square
\[
\begin{array}{ccc}
 T^{-1}A&\xrightarrow{x}&A\\
 \downarrow T^{-1}f&&\downarrow f\\
 T^{-1}B&\xrightarrow{x}&B .
\end{array}
\]
The cone of the diagonal is below $t$ by the upper path
and \eqref{eq:trianglechain}. By the lower path its
cone maps to $F(T^{-1}B)$ with third term
$(T^{-1}C(f))[1]\le t$. This proves the assertion.

Now write $A\to E\to B$ for the cut at $t$ of an
object with invertible $x_E$. Compare the composites
$A\to E\to TE$ and $A\to TA\to TE$. Their common cone
is isomorphic to $B$, so \eqref{eq:trianglechain} gives
$F(A)\to B\to TB$. Hence $F(A)>t$, since both $B$ and
$(TB)[-1]$ are above $t$. But $F(A)\le t$, so $x_A$
is an isomorphism. Naturality of $x$, including for
translations, gives a morphism of triangles, and
therefore $x_B$ is an isomorphism too. On objects with
invertible $x$, the ratio $x^{-1}y$ is natural. The
polynomial relation on $E$ thus passes to $A$ after
composing into $E$, and to $B$ after precomposing from
$E$. The two universal properties of the cuts remove
these compositions.

Finally invertibility of $x$ on $O,P,N$ gives invertibility
on $C(h)$ by the morphism of triangles, hence on
$B=C(h)_{>\theta}$. A map $B\to X$ with $X>\theta$
is determined by its composite from $P\oplus N$. Indeed
first precompose from $C(h)$, which suffices by the
upper universal property, then use exactness and
$\operatorname{Hom}(O[1],X)=0$ since $O[1]\le\theta$. The polynomial in the
ratio on $B$ vanishes after this precomposition by
naturality on $P\oplus N$ and $B$. Take $X=B$ to conclude.
\end{proof}

\begin{lemma}\label{lem:commonmap}
Suppose $P,N$ satisfy the two root conditions in one
direction with disjoint sets $\Lambda^+,\Lambda^-$ of
combined size at most an integer $R$. For a map $e:O\to U$ factoring
through each of $P,N$ one has $x_U^R e=0$, with powers
formed using the twists. If both sets are nonempty, the exponent
$|\Lambda^+|+|\Lambda^-|-1$ already suffices.
\end{lemma}
\begin{proof}
The homogeneous polynomials
$H^\pm(x,y)=\prod_{\lambda\in\Lambda^\pm}(y-\lambda x)$
kill $e$ by naturality and the two factorizations. For
instance their evaluations on the corresponding endpoint
vanish by composing \eqref{eq:rootcondition} with the
appropriate power of $x$. If either set is empty $e=0$.
Otherwise put $d_\pm=|\Lambda^\pm|$. The map
\[
  (A,B)\longmapsto A(t)H^+(1,t)+B(t)H^-(1,t),
      \qquad \deg A<d_-,\quad\deg B<d_+
\]
is injective, since evaluating at the $d_-$ roots of
$H^-$ forces $A=0$, and then $B=0$. The target of
polynomials of degree $<d_++d_-$ has the same dimension.
Represent $1$ and homogenize $A,B$ to degrees $d_--1,d_+-1$
respectively. This gives
\[
 x^{d_++d_--1}=A^{\rm hom}H^++B^{\rm hom}H^-.
\]
Evaluate on $U$ and precompose with $e$. Each summand vanishes
by applying its $H^\pm$ first, then the coefficient on the resulting
twist. Further applications of $x$ give the stated bound for $R$.
\end{proof}

\subsection{One direction}\label{c07:onedirection}

\sectionopening{In this subsection, we write the class of $P$ in a
diagram $P\leftarrow O\rightarrow N$ in one direction as an error of mass
at most $(2/\sqrt3)w\,m(P)+5e$ plus $(1-T)$ times a class of mass at most
$\sqrt2 R(m(P)+e)$ (Proposition~\ref{prop:narrowroof}), using
Lemmas~\ref{lem:trianglerank}, \ref{lem:twistclosure}
and~\ref{lem:commonmap}. This is the inductive step in
Subsection~\ref{c07:cube}.}

Fix a direction, omitting $i$, and let
\begin{equation}\label{eq:narrowroof}
              P\xleftarrow{p}O\xrightarrow{n}N,
                \qquad e=m(C(p))+m(C(n)).
\end{equation}
Suppose $\phi-w<E\le\phi$ for all three objects, with
$0<w\le1$. Let $P,N$ satisfy the two root conditions
of Lemma~\ref{lem:commonmap}, with $R\ge1$.

Form the triangle
\[
      O\xrightarrow{(p,-n)}P\oplus N
                         \xrightarrow{(u,v)}U\longrightarrow O[1].
\]
Then $up=vn$ and $C(u)\simeq C(n)$. For the latter
assertion apply \eqref{eq:trianglechain} to the inclusion
$P\to P\oplus N$ and the map to $U$. The map on the
outside terms after rotation is $O\xrightarrow{\pm n}N$
by compatibility in the octahedral axiom, since it is
the projection of $(p,-n)$ onto $N$, up to sign.

For any $\theta_0,\ldots,\theta_R$ in
$[\phi-\pi/2,\phi-\pi/3]$ take the following cuts
\begin{equation}\label{eq:successivecuts}
  D_0\to U\to B_0\quad\text{at }\theta_0,\qquad
  D_{j+1}\to TB_j\to B_{j+1}\quad\text{at }\theta_{j+1}
                         \quad(0\le j<R),
\end{equation}
with $D$ low and $B$ high. The error in \eqref{eq:smallroof}
below is independent of $R$.
\begin{proposition}\label{prop:narrowroof}
In $K_0(\mathcal D)$ one has
\begin{equation}\label{eq:singleidentity}
    [P]=(1-T)\sum_{j=0}^{R-1}[B_j]
             +[B_R]+\sum_{j=0}^R[D_j]-[C(u)].
\end{equation}
The presentations satisfy
\begin{align}
        m(B_R)+\sum_{j=0}^R m(D_j)+m(C(u))
                  &\le (2/\sqrt3)w m(P)+5e,\label{eq:smallroof}\\
        \sum_{j=0}^{R-1}m(B_j)&\le \sqrt2 R(m(P)+e).
                                            \label{eq:largeroof}
\end{align}
\end{proposition}

\begin{proof}
\proofstep{The identity} Since $[U]=[P]+[C(u)]$, the cut identities
telescope to \eqref{eq:singleidentity}. The triangle $P\oplus N\to U\to O[1]$
gives $\phi-w-\pi<U\le\phi$. Also $m(U)\le m(P)+e$
by the triangle for $u$ and Lemma~\ref{lem:trianglerank}.

\proofstep{Phases of the $B_j$} We claim, for all $j$,
\begin{equation}\label{eq:invariantphase}
        \phi-\pi/2<B_j\le\phi,\qquad F(B_j)\le\phi-\pi .
\end{equation}
Indeed $F(P\oplus N)=0$, and the cone of the map to
$U$ is $O[1]\le\phi-\pi$. Thus $F(U)\le\phi-\pi$ by
Lemma~\ref{lem:twistclosure}. All projections onto the
upper parts in \eqref{eq:successivecuts} have cones
$D_j[1]\le\phi-\pi$. This proves the claim at $0$.
Given the claim at $j$,
\[
           \phi-2\pi/3<TB_j\le\phi
\]
by \eqref{eq:twistcost} for the lower bound and
$B_j\to TB_j\to F(B_j)$ for the upper bound.
Now $F(TB_j)\simeq F(B_j)$ and another application of
Lemma~\ref{lem:twistclosure} proves the claim at $j+1$.

\proofstep{The masses of $D_j$ and $B_j$} Set $\alpha=\phi-\pi/2$ and
$\beta=\phi-\pi/4$. In $K_0$,
\[
       [B_j]=[F(B_j)[-1]]+[D_{j+1}]+[B_{j+1}].
\]
Here $F(B_j)[-1]$ has phases in $(\phi-\pi/2,\phi]$
by \eqref{eq:invariantphase} and the lower bound on
$F$ in Lemma~\ref{lem:twistclosure}. Also $D_{j+1}$
has phases in $(\phi-2\pi/3,\phi-\pi/3]$. Thus all
three terms have nonnegative projection at both angles.
At $\alpha$ the projection of $D_{j+1}$ is at least
$(\sqrt3/2)m(D_{j+1})$. Summing gives
\[
 \sum_{j=1}^R m(D_j)\le (2/\sqrt3)p_\alpha(B_0)
                    =(2/\sqrt3)r_\alpha(B_0).
\]
To include $D_0$, take $\gamma=\phi-\pi$. For every phase
$\phi-d$ of $D_0$ we have $\pi/3\le d\le\pi+1$ and
\[
  (2/\sqrt3)k(\pi/2-d)+2k(\pi-d)\ge1 .
\]
Indeed up to $\pi/2$ the first term suffices. From $\pi/2$ to
$\pi$ the sum is concave with both endpoint values at least one.
Beyond $\pi$ the second term is at least $2\cos 1>1$.
Use \eqref{eq:phaseintegration}, additivity across the first cut,
and Lemma~\ref{lem:trianglerank} for $u$ to obtain
\[
 \sum_{j=0}^R m(D_j)\le (2/\sqrt3)r_\alpha(U)+2r_\gamma(U)
 \le (2/\sqrt3)w m(P)+(4/\sqrt3)e .
\]
Here $r_\gamma(P)=0$ since $w<\pi/2$, and
$r_\alpha(P)\le(\sin w)m(P)$. For $C(u)$ the weighted sum of
the two kernels is bounded by $4/\sqrt3$ by Cauchy--Schwarz,
since $k(z-\alpha)^2+k(z-\gamma)^2\le1$ for every $z$
by $\alpha-\gamma=\pi/2$. At $\beta$ we have
\[
 m(B_j)/\sqrt2\le p_\beta(B_j)
            \le p_\beta(B_0)\le m(U)\le m(P)+e.
\]
This gives \eqref{eq:largeroof}.

\proofstep{The last term} To bound $B_R$, start with
$O\xrightarrow{up}U$, project
to $B_0$, and continue by the sections $x_{B_j}$ followed
by the projections $TB_j\to B_{j+1}$. Write $q_j$ for the projections
in \eqref{eq:successivecuts}. By naturality the composite is
\[
  q_R\,T(q_{R-1})\cdots T^R(q_0)\,x_U^R\,up=0,
\]
since $up=vn$ and Lemma~\ref{lem:commonmap} applies.
The cone of $up$ has
mass at most $e$ by \eqref{eq:trianglechain}. The cones
of every subsequent section and projection are below
$\phi-\pi$, so their $r_\beta$ vanish, since
$\beta-\pi/2=\phi-3\pi/4$. By repeated use of
\eqref{eq:trianglechain} and Lemma~\ref{lem:trianglerank},
the cone of the composite has $r_\beta$ at most $e$.
It is isomorphic to $B_R\oplus O[1]$ as the cone of a zero map.
Thus $m(B_R)\le\sqrt2\,r_\beta(B_R)\le\sqrt2\,e$.
Adding $m(C(u))\le e$ to the bounds for $B_R$ and the $D_j$
gives \eqref{eq:smallroof}, since $1+4/\sqrt3+\sqrt2<5$.
\end{proof}

\subsection{From one direction to a cube}\label{c07:cube}

\sectionopening{In this subsection, we apply
Proposition~\ref{prop:narrowroof} to diagrams (Lemma~\ref{c07:lem-costpush}),
define cubes and their errors $E_i$, and prove
Theorem~\ref{thm:classdescent} by treating the directions in order,
with the cuts of Corollary~\ref{cor:simcuts}. The theorem is used in
Subsection~\ref{c07:finitely} and in Section~\ref{sec:transfercuts}.}

Take a finite diagram of \eqref{eq:narrowroof}, with
common $\phi,w$. For each arrow consider the square on
$(p,-n)$ and choose a map $f_U$ of the two $U$'s using the
$3\times3$ completion of \cite[Proposition 13.4.23]{Stacks}.
Fix a triangle at each vertex once and transport each completion
to these triangles by isomorphisms identical on the first two terms.

\begin{lemma}\label{c07:lem-costpush}
If the arrow gives maps $f_O,f_P,f_N$, then
\begin{equation}\label{eq:costpush}
        m(C(f_U))\le m(C(f_O))+m(C(f_P))+m(C(f_N)).
\end{equation}
\end{lemma}
\begin{proof}
The bottom row is a triangle
\[
 C(f_O)\to C(f_P)\oplus C(f_N)\to C(f_U)\to C(f_O)[1],
\]
using the direct sum of triangles for the middle column.
Rotate and apply Lemma~\ref{lem:trianglerank} and shift invariance of mass.
\end{proof}

The choices $f_U$ need not compose. On taking the common upper cut at
$\theta_0$, the map on $B_0$ is uniquely determined by
its composite from $P\oplus N$, since $O[1]\le\theta_0$
and the target is above $\theta_0$, as in the proof of
Lemma~\ref{lem:twistclosure}. Writing $a:P\oplus N\to B_0$ for the composite
and using primes at the target, the induced map $b$ satisfies
$b a=a'(f_P\oplus f_N)$. This equation holds for identities and
is preserved by composition, so uniqueness gives both functor laws. Further $B_j$'s are diagrams
by functoriality of the twists and cuts. Any common root
condition in another direction on $O,P,N$ at a vertex
is inherited there by all $B_j$ by the same lemma.
These claims only require the indicated conditions at
the respective vertices.

A cube in $\mathcal D$ is a diagram on the faces of
$\mathcal P$ from Section~\ref{sec:linked} with arrows
given by restriction to subfaces. Write a face as a
tuple in $\{*,+,-\}^s$, with $*$ a free coordinate. The
distinguished corner is $\mathbf +$. For each direction
$i=1,\ldots,s$ single out the arrows changing $*$ to
a sign at $i$ when every later coordinate is $+$, leaving
all earlier coordinates unchanged. There are $2\cdot3^{i-1}$
such arrows. Put
\[
             E_i(X)=\sum_f m(C(X(f))),
\]
summing over this list. Impose the root condition on
$X(F)$ for each signed coordinate $i$ of $F$, with
sets $\Lambda_i^+,\Lambda_i^-$ disjoint and of combined
size at most a prescribed positive integer $R_i$.
No condition in direction $i$
is imposed at a star in that coordinate.

\begin{theorem}\label{thm:classdescent}
Given $s,c$, $M\ge0$ and $\delta>0$, there are positive
functions $\tau_i(R_1,\ldots,R_{i-1})$ and a finite bound
$B(R_1,\ldots,R_s)$ such that, for any cube as above
satisfying
\[
          m(X(\mathbf +))\le M,\qquad E_i(X)\le\tau_i,
\]
one has in $K_0(\mathcal D)$
\begin{equation}\label{eq:cubedecomposition}
          [X(\mathbf +)]=E+\prod_{i=1}^s(1-T_i)Y
\end{equation}
with presentations of $E,Y$ of masses at most
$\delta,B$ respectively. These bounds are independent
of $\mathcal D$, the field, the twists and the actual
roots, subject to the stated assumptions.
\end{theorem}
\begin{proof}
If $s=0$ take $E=0$, $Y=[X(\mathbf +)]$, $B=M$.
Otherwise treat the directions in order.

\proofstep{One step} Start with a finite
list of cubes on directions $i,\ldots,s$, of total
distinguished mass $m_*$, and let $e_l$ be the sum of the
$E_l$ over the list, $l\ge i$. Fix $0<w\le1$ and write
\[
                    A=1+2(s-i+1)\pi/w,\qquad H_i=1+6(s-i) .
\]
Use Corollary~\ref{cor:simcuts} for the list, with the
weights defining $E_l$, $l\ge i$, to split into slices
of width $w$. There are $s-i+1$ weight systems and only
finitely many nonzero slices by boundedness and finiteness of the list
and its diagrams. The sum of the distinguished classes is
unchanged, their masses sum to $m_*$, and each new sum $e_l$
is at most $Ae_l$. Every root condition persists.
In each slice regard direction $i$ as the diagram of
\eqref{eq:narrowroof} over the remaining coordinates.
Here the $*$, $+$ and $-$ layers give $O,P,N$ respectively.
The sum of $e$ in \eqref{eq:narrowroof} at the
distinguished corners of the remaining coordinates is
at most $Ae_i$.

Apply Proposition~\ref{prop:narrowroof} at these corners.
The sum of the distinguished classes of the given list
is the sum of an error of presentation mass at most
$(2/\sqrt3)w m_*+5Ae_i$ and $(1-T_i)$ times the sum of
distinguished classes of a new list of cubes, with total
distinguished mass at most
\[
                         \sqrt2 R_i(m_*+Ae_i).
\]
Use precisely the $B_j$, $0\le j<R_i$, as new cubes.

\proofstep{Later directions} We may simultaneously arrange that,
for $l>i$, the new sum of the $E_l$ is at most
\begin{equation}\label{eq:propagatecost}
                    AH_i\sum_{j=0}^{R_i-1}(H_i c)^j e_l .
\end{equation}
In fact each selected arrow in direction $l$ occurs in
one of the three layers, and all three appearances of an
arrow of the smaller cube are selected in the original
list. By Lemma~\ref{c07:lem-costpush} the total mass of the
cones of the maps $f_U$ is therefore at most $Ae_l$. For each sliced
cube choose a common $\theta_0$ for the chosen arrows
on $U$ using Corollary~\ref{cor:simcuts}. The permitted
interval has length $\pi/6$. The $s-i$ remaining systems of
weights therefore give the factor $H_i$. If $i=s$ there are
no such constraints.
Summing over the sliced cubes gives the same factor for
the list. The resulting $B_0$'s are diagrams by the
uniqueness just proved. Each further twist and upper
cut multiplies these sums by at most $cH_i$, by exactness,
\eqref{eq:twistcost} and the same choice of cut. This
proves \eqref{eq:propagatecost}. The final cut for
$B_{R_i}$ can be arbitrary in the indicated interval.

\proofstep{Choice of the constants} Put $B_1=M$, $L_1=1$. Before
treating direction
$i$, use $B_i$ for a bound on $m_*$ and $L_i E_l(X)$
for bounds on $e_l$, $l\ge i$. Set
\begin{align*}
     d_i&=\frac{\delta}{s(1+c)^{i-1}},&
     w_i&=\min\left(1,\frac{\sqrt3\,d_i}{4(B_i+1)}\right),\\
     A_i&=1+2(s-i+1)\pi/w_i,&
     \tau_i&=\frac{\min(1,d_i/10)}{A_i L_i}.
\end{align*}
These choices do not involve $R_i$. Take $w=w_i$.
Then $A_i e_i\le1$ and
$(2/\sqrt3)w_i m_*+5A_i e_i\le d_i/2+d_i/2=d_i$. After specifying $R_i$ put
\[
    B_{i+1}=\sqrt2 R_i(B_i+1),\qquad
    L_{i+1}=L_i A_i H_i\sum_{j=0}^{R_i-1}(H_i c)^j .
\]
The estimates prove the required induction bounds.
Substitution of the successive identities gives
\eqref{eq:cubedecomposition}. The error at step $i$
is acted on by $\prod_{l<i}(1-T_l)$, which increases
its presentation mass by at most $(1+c)^{i-1}$ by
\eqref{eq:twistcost}. Thus the total error has the
claimed bound, and $B=B_{s+1}$ works for $Y$.
\end{proof}

\subsection{Testing just finitely many coordinates}\label{c07:finitely}

\sectionopening{In this subsection, we group the twists into blocks
(Lemma~\ref{c07:lem-blockfactor}) and deduce from
Theorem~\ref{thm:classdescent} the estimate \eqref{eq:finiteestimate} of
Section~\ref{sec:finitetest} for finite lists
(Corollary~\ref{cor:finitecube}).}

Let $\mathfrak B$ partition $[s]$ into blocks, with $i\in B(i)\in\mathfrak B$.
Write $T_B=\prod_{i\in B}T_i$.

\begin{lemma}\label{c07:lem-blockfactor}
As endomorphisms of $K_0(\mathcal D)$,
\begin{equation}\label{eq:blockfactor}
       \prod_{i=1}^s(1-T_{B(i)})
               =d\prod_{i=1}^s(1-T_i),\qquad
                     d=\prod_{B\in\mathfrak B}|B|! .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:sectioncone},
$[T_i^2 E]-[T_i E]=[T_i E]-[E]$, so $u_i=1-T_i$
satisfies $u_i^2=0$. In each factor on the left the
constant term is zero and the linear term is
$\sum_{l\in B(i)}u_l$. A surviving product must choose a
linear term everywhere and use each $u_l$ once. Counting
these choices proves the identity.
\end{proof}

We divide by $d$ only in real vector spaces.

Fix $I,J$ in Section~\ref{sec:finitetest}, and let $K$
index the target rows of $D_I,Q_J$. Write $\mathcal V_S$
for the real vector space of tuples of bounded finitely
additive real charges on $\mathcal E$ indexed by $S$.
They act on tuples of real step functions.
The following criterion allows all geometric objects to
depend on the finite lists. In particular, no extension
of one of these charges to all cycle symbols is assumed.

\begin{corollary}\label{cor:finitecube}
Suppose there are fixed $s,c,M$ as in
Theorem~\ref{thm:classdescent}. For each sufficiently
small $\delta>0$ take common finite root bounds $R_i$
and use the tolerances of that theorem. Let $L_0\in
\mathcal V_I$ be a common baseline, and put
\[
                    L_E=L_0+\int_E P_I
                       \qquad(E\in\mathcal E).
\]
For each of $L_*=L_0,L_E$ suppose there is a category,
twists and cube as in that theorem, with additive maps
\[
       q_I:K_0(\mathcal D)\to\mathcal V_I,\qquad
       q_K:K_0(\mathcal D)\to\mathcal V_K
\]
satisfying, for all $z\in K_0(\mathcal D)$,
\begin{align}
    q_I([X(\mathbf +)])&=L_*, & Q_J^* q_K(z)&=0,\notag\\
    q_I\left(\prod_{i=1}^s(1-T_{B(i)})z\right)
                              &=D_I^* q_K(z). \label{eq:classcharges}
\end{align}

Assume for each object $V$ and set $A\in\mathcal E$
\[
      |q_I([V])_i(A)|\le b_i m(V),\qquad
      |q_K([V])_k(A)|\le b'_k m(V)
\]
with finite nonnegative bounds uniform in $E$ and in both
choices. The bounds and $R_i$ may depend on $\delta$. Assume
$\delta\sum_{i\in I} b_i\to0$. Then
\eqref{eq:finiteestimate} holds for these lists for
every $\epsilon>0$. For a common baseline it suffices to present
only the $L_E$. The conclusion also holds for a baseline depending
on $E$ if both presentations are supplied for each $E$.
\end{corollary}
\begin{proof}
Let $B$ be the mass bound in Theorem~\ref{thm:classdescent}.
Use its presentation with $E'$ denoting the error.
By Lemma~\ref{c07:lem-blockfactor} and \eqref{eq:classcharges},
for real step functions $f,u$,
\[
          L_*(f)=q_I(E')(f)+
                     d^{-1}q_K(Y)(D_I f-Q_Ju).
\]
Each coordinate of the first charge has variation at most
$2\delta b_i$ by the presentation and the partition argument
of Section~\ref{sec:finitetest}. Similarly the second
charge before division has coordinate variations at most
$2B b'_k$. Thus for every choice,
\[
 |L_*(f)|\le 2\delta\sum_i b_i\,\|f\|_\infty+
             (2B/d)\sum_k b'_k\,\|D_I f-Q_Ju\|_\infty .
\]
Take $E=\{P_I f\ge0\}\in\mathcal E$. The common baseline cancels in
$L_E(f)-L_{E^c}(f)=\|P_I f\|_1$, so twice the displayed bound
suffices. Even if the baseline depends on the set, four times
the bound suffices by subtracting the respective baseline at each
of $E,E^c$ before taking the difference.

For complex step tuples apply the real estimate to
$\Re(e^{it}f),\Re(e^{it}u)$. The matrices have real coefficients,
so neither supremum norm on the right increases. Average over
$0\le t\le2\pi$. The mean of $|\Re(e^{it}z)|$ is $2|z|/\pi$
by integration of $|\cos t|$. On the left this applies separately
on each cell of a finite partition. Only the resulting numerical
inequality is averaged, so no measurable choice of cubes is needed.
For the common baseline we obtain
\[
 \|P_I f\|_1\le 2\pi\delta\sum_i b_i\,\|f\|_\infty+
       \frac{2\pi B}{d}\sum_k b'_k\,\|D_I f-Q_Ju\|_\infty .
\]
Double both coefficients for varying baselines.
For the fixed lists choose $\delta$ so the first coefficient is at
most $\epsilon$. The second is then a finite $W$ independent of
$f,u$ and all sign sets. Uniform approximation gives
\eqref{eq:finiteestimate} since each matrix entry is a finite sum
of scalar multiples of translations.
\end{proof}

For an application based on Theorem~\ref{thm:linked},
the required mass error per selected arrow is
$\tau_i/(2\cdot3^{i-1})$, which depends only on $R_1,\ldots,R_{i-1}$.
The restriction estimate supplies this order of
choices in a category with a length. It remains essential
to construct the corresponding cubes with phase cuts and
to compute the charge at the retained corner. In
particular, the functors acting on classes in
\eqref{eq:classcharges} need an actual comparison with
the operator on cycle symbols.

\section{Comparing errors in spaces of sections and in cones}
\label{sec:transfercuts}

\sectionopening{In this section, we supply the mass hypotheses of
Theorem~\ref{thm:classdescent} (Section~\ref{sec:classdescent})
quantitatively. Subsection~\ref{c07:comparison} compares restricted
projections under an exact functor (Lemma~\ref{lem:projectcompare}),
bounds the masses of approximations (Proposition~\ref{prop:lowcomparison})
and chooses a common lower cut (Corollary~\ref{cor:commonlow},
Lemma~\ref{c07:lem-lifts}); Subsection~\ref{c07:basis} computes the
direct image of line bundles under $\lambda:(\mathbf P^1)^r\to\mathbf P^r$
(Proposition~\ref{prop:orderedbasis}, Lemma~\ref{c07:lem-lambda});
Subsection~\ref{c07:range} bounds the approximations by lengths of
cohomology in a finite range of degrees (Lemma~\ref{c07:lem-farangles},
Proposition~\ref{prop:window}); Subsection~\ref{c07:order} fixes the order
of choices with Theorem~\ref{thm:linked}
(Proposition~\ref{c07:prop-order}). The hypothesis \eqref{eq:largeupper}
is constructed in Sections~\ref{sec:roughcuts}
and~\ref{sec:straighten}.}

There are two operations: the first approximates an
object by one in a category with a central charge, the
second chooses a common lower cut of these approximations.
We make explicit what is required of the first.

\subsection{A comparison inequality}\label{c07:comparison}

\sectionopening{In this subsection, we prove that an exact functor moving
phases by at most $d$ does not decrease $r_\alpha$
(Lemma~\ref{lem:projectcompare}), bound the masses of the approximations
$A_X$ and of the cones of $a_f$ (Proposition~\ref{prop:lowcomparison}),
and choose a common lower cut (Corollary~\ref{cor:commonlow},
Lemma~\ref{c07:lem-lifts}). These results are used in
Subsection~\ref{c07:order} and Section~\ref{sec:straighten}.}

Let $(\mathcal D,\sigma)$ and $(\mathcal D',\tau)$
satisfy the phase hypotheses of Section~\ref{sec:phasecuts},
using $\sigma,\tau$ to distinguish all the corresponding
structures. Let $U:\mathcal D\to\mathcal D'$ be exact,
preserving $Z$. Assume for some $0\le d\le1/80$ that
\begin{equation}\label{eq:turns}
    E\le_\sigma t\ \Longrightarrow\ UE\le_\tau t+d,
 \qquad E>_\sigma t\ \Longrightarrow\ UE>_\tau t-d .
\end{equation}

\begin{lemma}\label{lem:projectcompare}
For every $\alpha$ and $E$,
\[
                 r^\sigma_\alpha(E)\le r^\tau_\alpha(UE).
\]
In particular $m_\sigma(E)\le m_\tau(UE)$.
\end{lemma}
\begin{proof}
Put $a=\alpha-\pi/2$, $b=\alpha+\pi/2$, and
$V=E_{(a,b]}$ using the source cuts. By \eqref{eq:turns},
$UV$ has phases in $(a-d,b+d]$. On the two parts
outside $(a,b]$ the projection at $\alpha$ is nonpositive.
Thus
\[
      r^\sigma_\alpha(E)=p^\tau_\alpha(UV)
                               \le r^\tau_\alpha(UV).
\]
The source cut triangles, after rotation and application
of $U$, give triangles
\[
 UE_{\le b}\to UV\to (UE_{\le a})[1],\qquad
 (UE_{>b})[-1]\to UE_{\le b}\to UE.
\]
The two shifted outside terms have zero $r^\tau_\alpha$
by \eqref{eq:turns} and $d<\pi$. The triangle inequality
twice proves the assertion. Integrate using
\eqref{eq:intmass}.
\end{proof}

We allow embeddings as full triangulated subcategories
$\mathcal D\subset\widetilde{\mathcal D}$ and
$\mathcal D'\subset\widetilde{\mathcal D}'$ with an
exact extension of $U$. Call the objects of the smaller
categories finite. For a possibly nonfinite $Q$ write
$Q\succ_\sigma t$ when $\operatorname{Hom}(A,Q)=0$
for every finite $A\le_\sigma t$, and similarly for
$\tau$. On finite objects this is exactly $>t$.
The condition is closed under extensions and under
$[-1]$ by orthogonality.

Consider a finite diagram of objects $X$ in
$\widetilde{\mathcal D}$. For each one assume we have
finite $A_X$ and $L_X$ in the respective categories and
maps
\begin{align}
    i_X:A_X\to X,\qquad&
     A_X\le_\sigma 3,\quad C(i_X)\succ_\sigma3,\quad
                  U C(i_X)\succ_\tau 3-d ,\label{eq:largeupper}\\
    j_X:L_X\to UX,\qquad&
                  C(j_X)\succ_\tau\pi-d .\label{eq:sectionupper}
\end{align}
Given $f:X\to Y$ the composite $f i_X$ lifts uniquely
through $i_Y$ by orthogonality of $A_X$ to both
$C(i_Y)$ and $C(i_Y)[-1]$. Write $a_f:A_X\to A_Y$ for
this lift. The $A_X,a_f$ form a diagram. For a fixed
selection of arrows suppose also that we have maps
$l_f:L_X\to L_Y$ with
\begin{equation}\label{eq:ordinarylift}
                         j_Y l_f=(Uf) j_X.
\end{equation}
No compatibility of the choices $l_f$ with composition
is required.

\begin{proposition}\label{prop:lowcomparison}
Under these hypotheses put $h_0=9/4-d-\pi/2$. Then
\begin{align}
    m_\sigma(A_X)&\le \frac{2}{1+\cos d}\,m_\tau(L_X),\label{eq:masscorner}\\
    m_\sigma\big(C(a_f)_{\le3/4}\big)&\le \frac{2}{1+\sin h_0}\,m_\tau(C(l_f)).
                                               \label{eq:masscut}
\end{align}
\end{proposition}

\begin{proof}
\proofstep{The maps $k_X$} As $3+d<\pi-d$, the maps $U i_X$ lift
uniquely through
$j_X$ to maps $k_X:UA_X\to L_X$ by \eqref{eq:turns}
and \eqref{eq:sectionupper}. Uniqueness implies
\[
                       k_Y U a_f=l_f k_X .
\]
Applying \eqref{eq:trianglechain} to $j_X k_X$ and
rotating gives
\[
               C(j_X)[-1]\to C(k_X)\to U C(i_X),
\]
so $C(k_X)>_\tau3-d$. Indeed both outside terms satisfy
$\succ_\tau3-d$ and the middle term is finite.

\proofstep{Proof of \eqref{eq:masscorner}} For $\alpha\le3+\pi/2-d$, the
object $C(k_X)[-1]$ has zero
$r^\tau_\alpha$ since $\alpha+\pi/2\le3-d+\pi$. We obtain
\[
      r^\sigma_\alpha(A_X)\le r^\tau_\alpha(UA_X)
                                       \le r^\tau_\alpha(L_X)
\]
by Lemmas~\ref{lem:projectcompare} and~\ref{lem:trianglerank}.
For any object $V$ in either category and $0\le h\le\pi/2$,
\begin{equation}\label{eq:halfkernel}
          (1+\sin h)m(V_{\le t})\le\int_{-\infty}^{t+h} r_\alpha(V)\,d\alpha.
\end{equation}
Indeed each phase $v\le t$ contributes a translate of
$k(v-\alpha)$ whose integral on this half-line is
$1+\sin(\min\{\pi/2,t+h-v\})\ge1+\sin h$.
Apply \eqref{eq:phaseintegration} to the lower piece, integrating
the uniformly convergent sums on their common bounded support,
and use additivity and nonnegativity for the other piece.
Taking $t=3$, $h=\pi/2-d$ and using \eqref{eq:intmass} for
$L_X$ proves \eqref{eq:masscorner}.

\proofstep{Proof of \eqref{eq:masscut}} For $\alpha\le3/4+h_0$, both
$C(k_Y)[-1]$ and $C(k_X)$
have zero $r^\tau_\alpha$, since $\alpha+\pi/2\le3-d$.
Applying \eqref{eq:trianglechain} to the two factorizations
of the diagonal gives
\begin{align*}
     r^\sigma_\alpha(C(a_f))
          &\le r^\tau_\alpha(C(U a_f))\\
          &\le r^\tau_\alpha(C(k_Y U a_f))
                        + r^\tau_\alpha(C(k_Y)[-1])\\
          &\le r^\tau_\alpha(C(k_X))+r^\tau_\alpha(C(l_f))
                      = r^\tau_\alpha(C(l_f)).
\end{align*}
Use \eqref{eq:halfkernel} at $t=3/4$, $h=h_0$ and
\eqref{eq:intmass} on the right. Since $\pi/6\le h_0<\pi/2$,
the factor in \eqref{eq:masscut} is at most $4/3$.
In what follows we may bound both factors by $2$.
\end{proof}

\begin{corollary}\label{cor:commonlow}
Let $q$ be the number of selected arrows. Given
$\eta_f\ge0$ with $m_\tau(C(l_f))\le\eta_f$, there is
one $t\in[2/5,3/5]$ such that on replacing every $A_X$
by $A_X^t=(A_X)_{\le t}$ one has
\begin{equation}\label{eq:uniformlow}
      m_\sigma(C((a_f)_{\le t}))\le \tfrac43(1+5\pi q)\eta_f
           \quad\text{for all selected }f .
\end{equation}
The maps $i_X^t:A_X^t\to A_X\to X$ have
$C(i_X^t)\succ_\sigma t$ and $UC(i_X^t)\succ_\tau t-d$.
If the twists of Section~\ref{sec:classdescent} extend
as $L$-linear exact autoequivalences to the larger
$L$-linear category with $L$-linear inclusion and both
natural sections, retaining all the coherence and
translation compatibilities of that section, each root
condition on $X$ is inherited by $A_X^t$.
\end{corollary}
\begin{proof}
\proofstep{Reduction to $C(a_f)_{\le3/4}$} Factor each $a_f$ into
$h_f g_f$ with
$C(g_f)\simeq C(a_f)_{\le3/4}$ and
$C(h_f)\simeq C(a_f)_{>3/4}$. In detail, complete
$A_Y\to C(a_f)\to C(a_f)_{>3/4}$ to a triangle with
this composite as second map. The octahedral axiom
for that composite gives the indicated factorization
with $h_f:M\to A_Y$ the first map of this triangle.
Indeed the triangle of cones starts with
$A_X[1]\to M[1]\to(C(a_f)_{\le3/4})[1]$.
Desuspending gives $g_f$, with $h_f g_f=a_f$ by commutativity
in the octahedron. For all
$t\le3/4$ the map $(h_f)_{\le t}$ is an isomorphism,
so the cone mass in \eqref{eq:uniformlow} is unchanged
on replacing $a_f$ by $g_f$.

\proofstep{Choice of $t$} Proposition~\ref{prop:lowcomparison}
gives $m_\sigma(C(g_f))\le(4/3)\eta_f$. For $q>0$ apply
Corollary~\ref{cor:simcuts}(1) on the interval of length $1/5$
with one weight system per arrow, giving weight one to that
arrow alone. The common factor is $1+5\pi q$, proving
\eqref{eq:uniformlow}. Zero cone masses cause no restriction
since cuts preserve isomorphisms. If $q=0$ any $t$ in the interval
works. The weaker factor $2(30q+1)$ will also suffice below.
The bounds on $C(i_X^t)$ follow from
\eqref{eq:trianglechain}, \eqref{eq:largeupper} and
\eqref{eq:turns} applied to $(A_X)_{>t}$.

\proofstep{Root conditions} Put $A=A_X^t$, $Q=C(i_X^t)$,
and suppose $x_X$ is invertible in a given direction.
We have $TQ\succ_\sigma t-\pi/6$, since inverse twists
of finite objects below $t-\pi/6$ are finite and below
$t$. The comparison of the two paths $A\to TX$ gives
$F(A)\to Q\to TQ$ as in Lemma~\ref{lem:twistclosure}.
For finite $V\le_\sigma t$ we have $V[1]\le_\sigma t-\pi$,
so $\operatorname{Hom}(V,(TQ)[-1])=0$. Hence
$F(A)\succ_\sigma t$ by rotation, whereas
$F(A)\le_\sigma t$. Thus $x_A$ is invertible. The
polynomial in the ratio on $A$ vanishes after composing
into $X$ by naturality. The induced map
$\operatorname{Hom}(A,A)\to\operatorname{Hom}(A,X)$
is injective since $Q[-1]\succ_\sigma t$. This proves
the assertion.
\end{proof}

\begin{lemma}\label{c07:lem-lifts}
In the situation of Corollary~\ref{cor:commonlow}, let $Q=C(i_X^t)$.
\begin{enumerate}
\item Every endomorphism of $X$ lifts uniquely to $A_X^t$ along
$i_X^t$; in particular automorphisms lift to automorphisms.
\item Assume the extension hypothesis on the twists of
Corollary~\ref{cor:commonlow}. Let $x$ be a monomial in the first
sections acting invertibly on $X$, and $y$ a natural section of the same
total twist on the larger category, compatible with translation and
acting invertibly on $X$. Then $y$ acts invertibly on $Q$.
\end{enumerate}
\end{lemma}
\begin{proof}
The first assertion follows from the argument in the proof of
Corollary~\ref{cor:commonlow}, with existence by
$\operatorname{Hom}(A_X^t,Q)=0$; the lift
preserves compositions and identities. For the second, fix any
factor $x_i$ in $x$, and write $z$ for the remaining product
with twist $S$. Commutation gives
\[
 x_X=T_i(z_X)\,x_{i,X}=S(x_{i,X})\,z_X.
\]
The first expression gives a left inverse of $x_{i,X}$ and the
second a right inverse of $S(x_{i,X})$. Since $S$ is an
autoequivalence, $x_{i,X}$ also has a right inverse and is
invertible. Thus the proof of Corollary~\ref{cor:commonlow} makes each first section occurring
in $x$ invertible on $A_X^t$. Naturality identifies the lift of $x^{-1}y$
with the same ratio on $A_X^t$. Hence $y$ acts
invertibly there. Compatibility with translation and
the morphism of triangles give the assertion on
$Q$.
\end{proof}

\subsection{A basis for the passage to a product of lines}\label{c07:basis}

\sectionopening{In this subsection, we verify the degree and multiplicity
calculation that permits the use of a finite list of spaces of sections:
a basis of $D_e$ over $S$ (Proposition~\ref{prop:orderedbasis}), the
direct image of $\mathcal O(-e)$ under $\lambda:(\mathbf P^1)^r\to\mathbf P^r$
(Lemma~\ref{c07:lem-lambda}) and the cohomology formula
\eqref{eq:sectionsymmetric}. They give the shifts $d_\rho$ used in
Subsection~\ref{c07:range}.}

Let $r\ge1$ and take over $\Z$ the polynomial rings
\[
       S=\Z[Z_0,\ldots,Z_r],\qquad
       T=\Z[u_1,v_1,\ldots,u_r,v_r].
\]
Give $S$ its usual grading and $T$ the grading by
$\Z^r$ in which both variables of the $i$-th pair
have the $i$-th standard degree. Use the ring map
\[
        Z_j\mapsto E_j=[t^j]\prod_i(u_i+v_i t).
\]
For $e\in\{0,1\}^r$ put
$D_e=\bigoplus_{m\in\Z}T_{m\mathbf 1-e}$, a graded
$S$-module with the displayed summand in degree $m$.

Choose distinct numbers $\zeta_i\in(0,1/2)$ and write
$h_i=e_i/2+\zeta_i$. For a permutation $\rho$ of
$[r]$, set
\[
  a_j=\mathbf1_{\{h_{\rho(j)}<h_{\rho(j+1)}\}}
           \quad (1\le j<r),\qquad
  d_\rho=e_{\rho(1)}+\sum_{j=1}^{r-1}a_j,\qquad
  b_{\rho(j)}=\sum_{k=j}^{r-1}a_k.
\]
The dependence on $e$ is understood.
\begin{proposition}\label{prop:orderedbasis}
There is a graded isomorphism
\[
         \bigoplus_{\rho\in\mathfrak S_r} S(-d_\rho)
                         \xrightarrow{\ \sim\ }D_e
\]
sending the generator at $\rho$ to
$B_\rho=\prod_i u_i^{d_\rho-e_i-b_i}v_i^{b_i}$.
In particular all $r!$ shifts lie in $[0,r]$, and
the same formula holds after any base change.
\end{proposition}

\begin{proof}
\proofstep{The monomials of $D_e$} A monomial in degree $m$ has
exponents of $v_i$ equal
to integers $n_i$ with $0\le n_i\le m-e_i$. Sort the
distinct numbers $n_i+h_i$ in decreasing order, giving
$\rho$. For this order the exact conditions are
\begin{equation}\label{eq:sortconditions}
     n_{\rho(r)}\ge0,\quad
     n_{\rho(j)}-n_{\rho(j+1)}\ge a_j,\quad
     m-n_{\rho(1)}\ge e_{\rho(1)} .
\end{equation}
Indeed the middle inequalities describe the sorting since
$0<h_i<1$. They make the $n_{\rho(j)}$ nonincreasing.
The only potentially stronger upper bound occurs for
$e_{\rho(1)}=0$ and $e_{\rho(j)}=1$. Then
$h_{\rho(j)}>h_{\rho(1)}$, so the drop in exponent
is at least one. This proves sufficiency, and necessity
is immediate. Equality throughout gives the proposed
generator in degree $d_\rho$.

\proofstep{Triangularity} Put
\[
 q_0=m-n_{\rho(1)}-e_{\rho(1)},\qquad q_r=n_{\rho(r)},\qquad
 q_j=n_{\rho(j)}-n_{\rho(j+1)}-a_j\quad(1\le j<r).
\]
These nonnegative integers recover the degree and exponents by
\[
 m=d_\rho+\sum_{k=0}^r q_k,\qquad
 n_{\rho(j)}=b_{\rho(j)}+\sum_{k=j}^r q_k .
\]
Conversely these formulas give exactly the slacks $q_k$ in
\eqref{eq:sortconditions}, so the recovered order is $\rho$.
Thus in degree $m$ the target monomials correspond bijectively to
the monomials $\prod_k Z_k^{q_k}$ in the summands indexed by $\rho$.
We check the matrix of the map in these bases. In
$B_\rho\prod_j E_j^{q_j}$, from each factor
$E_j$, counted with multiplicity, select the term having $v_i$ precisely on the
first $j$ positions of $\rho$. This produces the monomial
with exponents $n_i$. It occurs with coefficient one
and every other choice has strictly smaller value of
\[
                         \sum_i(n_i+h_i)^2.
\]
To see this, let $S_l$ be the subsets selected by any
choice, of prescribed sizes, so the exponents obtained
are $b_i+\sum_l\mathbf1_{i\in S_l}$. On expanding the
sum of squares the nonconstant part is
\[
         2\sum_l\sum_{i\in S_l}(b_i+h_i)
                       +\sum_{l,l'}|S_l\cap S_{l'}|.
\]
The first term is uniquely maximized by the specified
initial segments, since the $b_i+h_i$ have strict order
$\rho$. The second is then maximal too, since the sets
are nested. Thus the matrix is triangular with diagonal
one in order of this weight, resolving any ties
arbitrarily and using the same order on both sides.
In each degree this finite matrix has determinant one.
Both graded pieces have the indicated monomial bases after any
change of coefficient ring, and the same matrix remains invertible
there. In particular no division by $r!$ is required.
\end{proof}

Here are two interpretations of the calculation. For
graded modules the right adjoint of the diagonal functor
$M\mapsto\bigoplus_m M_{m\mathbf1}$ with $S$ acting via
the $E_j$ has the explicit formula
\[
    (\mathcal R Y)_a=
       \operatorname{Hom}^{0}_S
                \left(\bigoplus_m T_{m\mathbf1-a},Y\right)
                       \qquad(a\in\Z^r).
\]
The superscript denotes degree-preserving maps.
An element of $T_\beta$ acts by precomposition with
multiplication from the module for $a+\beta$ to that
for $a$. For the adjunction, a map $g$ on the diagonal
gives $x\in M_a\mapsto (t\mapsto g(tx))$, and evaluation
at $1$ on the diagonal gives the inverse. Indeed, if $F$ is
a graded $T$-map into $\mathcal R Y$, then $F(tx)(1)=F(x)(t)$
whenever the degrees of $t,x$ sum to a diagonal degree.
For $a=c\mathbf1+e$ the module in the Hom is $D_e(-c)$,
since its degree $m$ term is $(D_e)_{m-c}$. Evaluating at the
generators of degrees $c+d_\rho$ from
Proposition~\ref{prop:orderedbasis} gives
\begin{equation}\label{eq:coindformula}
             (\mathcal R Y)_{c\mathbf1+e}
                    \simeq \bigoplus_{\rho} Y_{c+d_\rho}.
\end{equation}
Under this identification $E_j$ acts from $c$ to $c+1$
by $Z_j$ on each summand, since $\ell(E_j t)=Z_j\ell(t)$ for a
functional $\ell$ in the graded Hom. This is natural in $Y$,
so the formula also holds term by term for
complexes and on their cohomology in the displayed
degrees. The formula respects additional module actions
commuting with the variables. In particular we take no
invariants or coinvariants of a permutation group.

Over any commutative base ring, use the base changes of
$S,T,D_e$ and let $\lambda:(\mathbf P^1)^r\to\mathbf P^r$
be the morphism with homogeneous coordinates $E_j$.
At each point of the product choose homogeneous coordinates
over its residue field. The product of the resulting nonzero
binary linear forms is nonzero, so the $E_j$ have no common zero.

\begin{lemma}\label{c07:lem-lambda}
We have
\begin{equation}\label{eq:lambdadirect}
      \lambda_*\mathcal O(-e)
               \simeq\bigoplus_\rho\mathcal O(-d_\rho),
        \qquad
      \lambda^*\mathcal O(1)=\mathcal O(\mathbf1).
\end{equation}
In particular $\lambda$ is finite locally free of
degree $r!$.
\end{lemma}
\begin{proof}
The product is $\operatorname{Proj}D_0$ by the
Segre coordinates, after base change. To see the charts
directly, the diagonal ring is generated by the products
$w$ choosing one of $u_i,v_i$ for each $i$. On inverting
$w$ its degree-zero ring is the polynomial ring in the
ratios of the other variables to the chosen ones.
The ratios are independent by the monomial description
and generate by cancellation. The transitions are the
usual ones on the product. Similarly on that chart
the degree-zero part of $D_e[1/w]$ is free on the
reciprocal of the product of the chosen variables
at positions with $e_i=1$. These local descriptions
identify the associated sheaf with $\mathcal O(-e)$.
The preimage of the $j$-th standard affine open in
$\mathbf P^r$ is the chart inverting $E_j$ in the
diagonal ring. Its sections are the degree-zero part
of $D_e[1/E_j]$, by the graded sheaf construction
\cite[Lemmas 27.8.4 and 27.8.7]{Stacks}
(\href{https://stacks.math.columbia.edu/tag/01M3}{Tag 01M3}).
Proposition~\ref{prop:orderedbasis} makes these sections
the corresponding localizations of
$\bigoplus_\rho S(-d_\rho)$ in degree zero, compatibly
on intersections. For $e=0$ this gives finiteness and
local freeness on every base chart. The pullback assertion
follows from the trivializations by the $E_j$.
\end{proof}

For a quasi-coherent sheaf $\mathcal Y$ on $\mathbf P^r$,
let $\lambda^!\mathcal Y$ be defined over an affine chart
$\operatorname{Spec} A$ with preimage $\operatorname{Spec} B$
by $\operatorname{Hom}_A(B,Y)$, where $Y$ is the module
of $\mathcal Y$ and $B$ acts by precomposition. These
descriptions glue and are exact because $B$ is finite
projective over $A$. Indeed it is a summand of a finite free
module, so $\operatorname{Hom}_A(B,-)$ is exact and commutes
with localization. The affine equivalence and restriction
formulas used here are \cite[Lemmas 26.7.3, 26.7.5]{Stacks}
(\href{https://stacks.math.columbia.edu/tag/01I6}{Tag 01I6}).
For $P$ the module of $\mathcal O(-e)$ on this preimage,
\[
    \operatorname{Hom}_B(P,\operatorname{Hom}_A(B,Y))
                                  =\operatorname{Hom}_A(P,Y)
\]
up to canonical isomorphism, by evaluation at $1$ with
inverse $g\mapsto(p\mapsto(b\mapsto g(bp)))$.

Since $P$ is invertible over $B$, it is also finite projective
over $A$ by transitivity of finite projectivity. Thus both
sides localize compatibly. The left side computes the twist by
$e$ and the right side dualizes the summands
$\mathcal O(-d_\rho)$ of \eqref{eq:lambdadirect} against
$\mathcal Y$. Tensoring by $\mathcal O(c)$ on the base adds
$c\mathbf1$ upstairs, as is seen in the same local trivializations.
Consequently
\[
 \lambda_*\big((\lambda^!\mathcal Y)(c\mathbf1+e)\big)
                           \simeq\bigoplus_\rho\mathcal Y(c+d_\rho).
\]
Since $\lambda$ is affine and the sheaves quasi-coherent,
\cite[Lemma 30.2.4]{Stacks}
(\href{https://stacks.math.columbia.edu/tag/01X8}{Tag 01X8}) gives
\begin{equation}\label{eq:sectionsymmetric}
 H^j\big((\mathbf P^1)^r,(\lambda^!\mathcal Y)(c\mathbf1+e)\big)
            \simeq\bigoplus_\rho H^j(\mathbf P^r,\mathcal Y(c+d_\rho)).
\end{equation}
The same identity on a bounded complex of quasi-coherent sheaves holds for the
total cohomology of the \v Cech complexes for the
standard affine cover and its inverse image, since
the isomorphisms are natural and hold on each intersection.
For single quasi-coherent sheaves these covers compute
cohomology by \cite[Lemma 30.2.6]{Stacks}, as the
intersections on the base are affine and $\lambda$ is
affine. For more general coefficient constructions the
formula we need is stated explicitly below.

\subsection{A finite range of degrees}\label{c07:range}

\sectionopening{In this subsection, we fix the numerical constants,
bound two arguments (Lemma~\ref{c07:lem-farangles}), and, under three
hypotheses on the comparison category, construct the objects $L_X$ and
maps $l_f$ of Subsection~\ref{c07:comparison} with masses bounded by
lengths of cohomology in the degrees $[b_0,b_1]$
(Proposition~\ref{prop:window}), using the shifts of
Proposition~\ref{prop:orderedbasis}.}

For the following numerical bounds fix $r\ge1$, an
integer $b_0$, an integer $v\ge0$ and $0<\varepsilon\le1/10$.
Use
\begin{align*}
      h&=1+\left\lfloor512 r(r+1)/\varepsilon^2\right\rfloor,
          & c_0&=b_0+2h(v+1),\\
      b_1&=b_0+(2h+r)(v+1),&d&=\varepsilon/8,\\
      z&=b_0+h(v+1)+64i(r+1)(v+1)/\varepsilon .
\end{align*}
Then $[c_0,c_0+r]\subseteq[b_0,b_1]$.

\begin{lemma}\label{c07:lem-farangles}
For principal arguments,
\begin{equation}\label{eq:farangles}
        r\arg(z-b_0)<d,\qquad r\arg(1+c_0-z)>-d .
\end{equation}
\end{lemma}
\begin{proof}
Both real parts are at least $h(v+1)$, and
$|\arg x|\le|\Im x|/\Re x$ for $\Re x>0$. Thus $r$ times this
bound is at most $64r(r+1)/(\varepsilon h)<d$.
\end{proof}

Here are sufficient hypotheses on the comparison category.
They isolate a mass bound and a cohomological truncation
from the calculation of the range. Use additive cohomology
functors $H^j_n$ on the first large category, for
$n\in\Z$, and $G^j_a$ on the second, for $a\in\Z^r$,
with values in an abelian category with additive length
and with the usual long exact sequences of triangles.
We only measure lengths of finite values. Assume
\begin{enumerate}
\item for each $e\in\{0,1\}^r$ and $a=c_0\mathbf1+e$
there are natural identifications on the diagram
\begin{equation}\label{eq:windowformula}
           G^j_a(UX)=\bigoplus_\rho H^j_{c_0+d_\rho}(X).
\end{equation}
Here the shifts are those of
Proposition~\ref{prop:orderedbasis} for $e$.
\item The second large category admits truncation
triangles $L\to W\to V$ in which $G^j_a(L)=0$ for $j>0$
and $G^j_a(V)=0$ for $j\le0$ at all these $a$. Objects
satisfying the first vanishing are left orthogonal to
objects satisfying the second. The second vanishing
implies $V\succ_\tau t$ for every $t<\pi+r\arg(1+c_0-z)$.
\item Put $h_a(W)=\sum_j\ell(G^j_a(W))$, allowing infinity.
Objects with only finitely many nonzero $G^j_a$ of finite
length on the indicated box are finite. For finite objects
assume
\begin{equation}\label{eq:boxbound}
      m_\tau(W)\le C_0\sum_{e\in\{0,1\}^r} h_e(W),\qquad
      h_{a\pm e_i}(W)\le 2h_a(W)+h_{a\mp e_i}(W)
\end{equation}
for all degrees $a$ and unit vectors $e_i$ in the second
bound. The recurrence, for example, follows from the
triangles given by the two coordinates of a projective
line
\[
 W(a-e_i)\to W(a)^{\oplus2}\to W(a+e_i)
\]
by summing the image bounds from the long exact sequence.
For sheaves the maps are $(-v_i,u_i)$ and $(u_i,v_i)$,
a split exact sequence on the charts where either
coordinate is a unit.
\end{enumerate}

Put $p_0=p_1=1$ and $p_{n+2}=2p_{n+1}+p_n$ for $n\ge0$.
Write $I(u)=\ell(\ker u)+\ell(\operatorname{coker}u)$.

\begin{proposition}\label{prop:window}
Assume the preceding three conditions and on the diagram
suppose $H^j_n(X)=0$ for $j<0$ and $\ell(H^0_n(X))<\infty$
for $c_0\le n\le c_0+r$. The objects $L_X$ and maps $l_f$
of \eqref{eq:sectionupper}--\eqref{eq:ordinarylift} can
then be chosen with
\begin{align}
  m_\tau(L_X)&\le C_1\max_{c_0\le n\le c_0+r}\ell(H^0_n(X)),
                                               \label{eq:windowobject}\\
  m_\tau(C(l_f))&\le C_1\max_{c_0\le n\le c_0+r} I(H^0_n(f)),
                                               \label{eq:windowmap}\\
  C_1&=C_0\big(p_{|c_0|}+p_{|c_0|+1}\big)^r r! \le C_0\,2^r 3^{r|c_0|}r! .\notag
\end{align}
\end{proposition}
\begin{proof}
\proofstep{The truncation} Take the specified truncation of $UX$.
The negative
vanishing transfers by \eqref{eq:windowformula}, and
all the shifts occur in the given interval. By the long
exact sequence $L_X$ has only degree zero cohomology
in this box, the same as $UX$ there. Thus it is finite,
and \eqref{eq:sectionupper} follows by Lemma~\ref{c07:lem-farangles}.
The lifting in \eqref{eq:ordinarylift} follows by
orthogonality of $L_X$ to $V_Y$. It is unique since
$G_a^j(V_Y[-1])=G_a^{j-1}(V_Y)=0$ for $j\le0$ throughout the
box, so $L_X$ is also left orthogonal to $V_Y[-1]$.
The triangle for $l_f$ now gives, at each box degree $a$,
\[
 0\to G_a^{-1}(C(l_f))\to G_a^0(UX)
 \xrightarrow{G_a^0(Uf)}G_a^0(UY)\to G_a^0(C(l_f))\to0
\]
and zero cone cohomology in every other degree. Consequently the maximum $h_a$ there is
at most $r!$ times the maximum on the right in
\eqref{eq:windowmap}, by naturality and additivity of
$I$. The same argument applies to $L_X$ with ordinary
lengths as in \eqref{eq:windowobject}.

\proofstep{Moving the box} Let $M$ bound $h_a$ for either
object on $\{c_0,c_0+1\}^r$, and set $N=|c_0|$.
Along one axis, if both starting values are at most $D$,
the pair at $0,1$ is bounded componentwise by
$D(p_{N+1},p_N)$ for $c_0\ge0$ and by $D(p_N,p_{N+1})$
otherwise. Indeed each outward step uses at most twice the
nearer value plus the farther one by \eqref{eq:boxbound}.
Denote the ordered pair of multipliers by $(w_0,w_1)$.
After moving $k$ coordinates the bound at the new positions
$e_1,\ldots,e_k$ is $M\prod_{i=1}^k w_{e_i}$, uniformly in
the remaining starting positions, by applying the pair estimate
to the next axis. Summing at $k=r$ gives at most
$M(p_N+p_{N+1})^r$. Apply the first inequality of
\eqref{eq:boxbound} and the preceding bounds for $M$.
Finally $p_n\le p_{n+1}\le3^n$ by induction. Both estimates
remain valid with the maxima enlarged to $[b_0,b_1]$.
\end{proof}

\subsection{Order of choices for the combined estimates}\label{c07:order}

\sectionopening{In this subsection, we combine Theorem~\ref{thm:linked}
(Subsection~\ref{c07:kernels}), Corollary~\ref{cor:commonlow},
Proposition~\ref{prop:window} and Theorem~\ref{thm:classdescent}, and fix
the tolerances $\eta_i$ before the grid
(Proposition~\ref{c07:prop-order}).}

Work under the hypotheses of Theorem~\ref{thm:linked}, with
$s\ge1$ and a nonempty finite list of systems. Suppose that for
the grid and comparisons obtained with the tolerances below one
can form a cube $X$ of large objects satisfying the hypotheses
above, including \eqref{eq:largeupper} and those of
Proposition~\ref{prop:window}. Require the extension of twists
in Corollary~\ref{cor:commonlow} and the root conditions on the
large objects with common disjoint sets $\Lambda_i^+,\Lambda_i^-$
in each direction, of combined size at most the grid size $R_i$.
Suppose further that
\begin{equation}\label{eq:inputframe}
 \begin{split}
   \max_n\ell(H^0_n(X(\mathbf +)))&\le M_0,\\
   \max_n I(H^0_n(X(f)))&\le
                       C_2\max_b I(W_b(f))
 \end{split}
\end{equation}
where $f$ ranges over the selected face restrictions,
$n$ ranges from $b_0$ to $b_1$ and $b$ ranges over the
fixed list of systems. Here $W_b(f)$ denotes the map
in \eqref{eq:faceloss}. All numerical bounds and the
range and sizes of systems in
Theorem~\ref{thm:linked} must be fixed before the grid.
We may assume $C_1,C_2\ge1$.

Fix $\delta>0$ and the twist bound $c$ independently of
the grid. Take $M=2C_1M_0$ in Theorem~\ref{thm:classdescent}.

\begin{proposition}\label{c07:prop-order}
Under these hypotheses, apply Theorem~\ref{thm:linked} with
\[
        \eta_i=
        \frac{\tau_i(R_1,\ldots,R_{i-1})}
             {2^i\,\tfrac43(1+5\pi s)C_1 C_2} .
\]
There is a common $t\in[2/5,3/5]$ for which the cube of
the $A_X^t$ satisfies the hypotheses of Theorem~\ref{thm:classdescent}.
\end{proposition}
\begin{proof}
Each $\eta_i$ is positive and depends only on $R_1,\ldots,R_{i-1}$, so
Theorem~\ref{thm:linked} fixes the sizes before the systems
are supplied. Let $\mathcal F_i$ denote the selected arrows
in direction $i$. Their source faces have largest free index
$i$ and all later signs positive. Group the arrows by the
subset of $[i-1]$ left free and by the sign imposed at $i$.
In each group distinct source faces disagree at a fixed coordinate
and are disjoint. Choose a maximizing system separately for each
face in the group. The last assertion of Theorem~\ref{thm:linked}
bounds the sum in each group by $\eta_i$, giving
\[
 \sum_{f\in\mathcal F_i}\max_b I(W_b(f))\le 2^i\eta_i .
\]

Use the factorizations $a_f=h_fg_f$ in the proof of
Corollary~\ref{cor:commonlow}. Apply Corollary~\ref{cor:simcuts}(1)
to the $g_f$ on the interval of length $1/5$ with the $s$
indicator weights of the lists $\mathcal F_i$. For the resulting
common cut the directional sums satisfy
\begin{align*}
 \sum_{f\in\mathcal F_i}m_\sigma(C((a_f)_{\le t}))
 &\le (1+5\pi s)\sum_{f\in\mathcal F_i}m_\sigma(C(g_f))\\
 &\le (1+5\pi s)\tfrac43\sum_{f\in\mathcal F_i}m_\tau(C(l_f))\\
 &\le (1+5\pi s)\tfrac43 C_1 C_2\,2^i\eta_i=\tau_i
\end{align*}
by \eqref{eq:masscut}, \eqref{eq:windowmap} and \eqref{eq:inputframe}.
This choice needs only the sums, without imposing the individual
estimates \eqref{eq:uniformlow} at the same cut.
The root argument of Corollary~\ref{cor:commonlow} applies at every
such $t$. Finally the lower cut does not increase mass, so
\eqref{eq:windowobject}, \eqref{eq:masscorner} and
\eqref{eq:inputframe} give the corner bound $M$.
\end{proof}

This proves the asserted
transfer with no assumption about the growth rate of the
matching thresholds.

The hypotheses on phases in this section require actual
constructions. Finite generation of a graded piece or a
comparison on the far box alone does not construct
\eqref{eq:largeupper}, \eqref{eq:turns}, or the stability
on the product of lines with \eqref{eq:boxbound}. The
charges in Corollary~\ref{cor:finitecube} must be
computed for the retained cube. A calculation on $X$
alone requires control of the cone of $i_X^t$.

\section{Lifting a cut through an adjunction}
\label{sec:roughcuts}

\sectionopening{In this section, we take the first step towards the
existence hypothesis \eqref{eq:largeupper} of
Section~\ref{sec:transfercuts}: phase cuts on the source whose images
under $U$ deviate by at most $\epsilon$, with no sector bound yet for
their central charge. Subsection~\ref{c07:factorization} proves a
factorization through finite objects (Lemma~\ref{lem:finitefactor});
Subsection~\ref{c07:lower} constructs the lower objects
(Theorem~\ref{thm:roughcut}), the slicing $\rho$
(Corollary~\ref{cor:roughslicing}) and the maps \eqref{eq:largeupper}
(Proposition~\ref{c07:prop-largeupper}). The phases are adjusted to a
central charge in Section~\ref{sec:straighten}, and the convergence
hypothesis \eqref{eq:telefinite} is verified in
Section~\ref{sec:largelength}.}

We state the construction for countable sums and for all small
coproducts; the latter allows free modules of arbitrary rank.

Use the large categories and full finite triangulated
subcategories of Section~\ref{sec:transfercuts}. For now
only the target $\mathcal D'$ has phase data $\tau$.
Fix either countable indexing sets or all small indexing
sets, calling the chosen coproducts allowed. Suppose both
large categories admit the allowed coproducts.

Coproducts of triangles are triangles. Indeed complete
the sum of the first maps to a triangle, lift the
inclusions to morphisms of triangles, and apply
$\operatorname{Hom}(-,V)$ to the resulting map from the sum
of third objects.
Products of exact sequences of abelian groups are exact
by componentwise lifting. The two long exact sequences
and the isomorphisms on the first two objects and their
shifts give bijectivity on the third, hence an isomorphism.

For a sequence $J_n\xrightarrow{f_n}J_{n+1}$, $n\ge0$,
call any third term of the following triangle a telescope
\begin{equation}\label{eq:sumtele}
    \bigoplus_n J_n\xrightarrow{D}\bigoplus_n J_n
          \xrightarrow{g} J_\infty,\qquad
               D\iota_n=\iota_n-\iota_{n+1}f_n,
\end{equation}
where $\iota_n$ are the inclusions. The maps $g\iota_n$
are compatible with the transitions. A compatible system
of maps $J_n\to B$ extends to a map $J_\infty\to B$
by exactness. We do not assert uniqueness.

Assume that for a sequence of finite objects in the
target with common phase bounds,
\begin{equation}\label{eq:telefinite}
               \sum_n m_\tau(C(f_n))<\infty
                   \quad\Longrightarrow\quad
                      J_\infty\text{ is finite}.
\end{equation}
A criterion for this assumption is given in
Proposition~\ref{prop:convergence}.

Write $\mathcal L_t$ for the class in the large target
generated by finite objects $\le_\tau t$ under
isomorphisms, extensions, $[1]$ and allowed coproducts.
Thus $\mathcal L_t[1]\subseteq\mathcal L_{t-\pi}$, and
$\operatorname{Hom}(Y,V)=0$ for $Y\in\mathcal L_t$ and
$V\succ_\tau t$. To see the latter, take the class left
orthogonal to all such $V$ and use closure of the
upper class under $[-1]$. For finite objects membership
in $\mathcal L_t$ is equivalent to $\le_\tau t$.
We will omit the subscript $\tau$ during this construction.

\subsection{A finite factorization lemma}\label{c07:factorization}

\sectionopening{In this subsection, we bound the masses of comparisons
between finite approximations of a finite object $B$
\eqref{eq:growmass} and factor every map from $\mathcal L_{t+1}$ to $B$
through a finite object (Lemma~\ref{lem:finitefactor}), using the
telescopes \eqref{eq:sumtele}. The lemma is used in
Subsection~\ref{c07:lower}.}

For a finite object $B$ consider maps $j:J\to B$ with
$J$ finite, $J\le t+1$ and $C(j)>t$. Order these by
factorization. A map $f:J\to J'$ over $B$ is unique
when it exists since $C(j')[-1]>t+\pi$. For such a map
\begin{equation}\label{eq:growmass}
                m(C(f))\le 2(p_t(J')-p_t(J)).
\end{equation}
Indeed $C(f)\le t+1$, and by \eqref{eq:trianglechain}
it is an extension of $C(j)$ by $C(j')[-1]$ and hence
above $t$. Now use $\cos 1>1/2$ on the relevant phase
interval and additivity of $Z$. All such maps factor
through $B_{\le t+1}\to B$, so $p_t(J)$ is bounded
above by $p_t(B_{\le t+1})$. Also $J>\min(a,t)$ if
$B>a$, by rotation.

\begin{lemma}\label{lem:finitefactor}
Every $y:Y\to B$ with $Y\in\mathcal L_{t+1}$ and $B$
finite factors as
\begin{equation}\label{eq:finitefactor}
       Y\xrightarrow{u}J\xrightarrow{j} B,\qquad
       C(u)\in\mathcal L_t,\quad J\text{ finite},\quad C(j)>t.
\end{equation}
Then $J\le t+1$. This factorization is initial among all
$y=j'u'$ with $J'$ finite, $J'\le t+1$ and $C(j')>t$.
If $Y$ is an allowed coproduct of objects of $\mathcal L_{t+1}$,
the same $j$ already gives an initial factorization on some
countable subsum.
\end{lemma}
\begin{proof}
\proofstep{Comparison} Whenever \eqref{eq:finitefactor} holds,
$J$ lies in $\mathcal L_{t+1}$ by extension, so $J\le t+1$.
Given $y=j'u'$ as above, the composite $J\to B\to C(j')$
vanishes on $u$, so factors through $C(u)$ and is zero by
orthogonality. Exactness gives $f:J\to J'$ with $j'f=j$.
Since $C(j')[-1]>t+\pi$, neither $J$ nor $Y$ has a nonzero
map to $C(j')[-1]$. Thus $f$ is unique and $fu=u'$.
In particular two factorizations satisfying \eqref{eq:finitefactor}
are uniquely isomorphic over $B$ and under $Y$.

\proofstep{Admissible objects} Call $W$ admissible in this proof if it
fits in a
triangle $D\to W\to Q$ with $D\in\mathcal L_t$ and
$Q$ finite above $t$. This includes all finite objects,
by cutting at $t$. An extension of an admissible object
by an object of $\mathcal L_t$ is admissible. Indeed
compose the map onto the admissible term with its map
to $Q$ and use \eqref{eq:trianglechain} to identify the
fibre as an extension of two objects in $\mathcal L_t$.

\proofstep{The property} Consider the property of $Y$ that for every map
$Y\to W$ with $W$ admissible, the cone is admissible.
It is stable under extension of $Y$, by restricting
the map to the first term of the extension and applying
\eqref{eq:trianglechain} to that composite. Explicitly
for $Y_1\to Y\to Y_2$ the intermediate triangle is
$Y_2\to C(Y_1\to W)\to C(Y\to W)$.
The property gives \eqref{eq:finitefactor}. Apply it
to $W=B$, take $C(y)\to Q$ as above and let $J$
be the fibre of $B\to C(y)\to Q$. Then $J$ is finite,
$C(j)\simeq Q$ and the octahedral axiom gives $u$
with $C(u)\simeq D$.

\proofstep{A converse criterion} Conversely, it suffices that all maps
to finite targets
factor through some finite $J$ with $C(u)\in\mathcal L_t$,
without a condition on $C(j)$. Indeed take $Y\to W$
and factor the composite to $Q$ that way. Its cone is
an extension of the finite $C(j)$ by $C(u)$ and is
admissible. The cone of $Y\to W$ is an extension of
this admissible object by $D$, again by
\eqref{eq:trianglechain}. This proves the converse.
In particular the property holds for finite $Y$ by
taking $J=Y$, and for $Y\in\mathcal L_t$ by factoring
through $B_{\le t}$ by orthogonality. Both ends of the
first arrow are then in $\mathcal L_t$, so its cone is
there too. This also handles the shift $[1]$ of any
object in $\mathcal L_{t+1}$.

\proofstep{Countable sums} We prove closure under countable sums of
objects $Y_i$ in $\mathcal L_{t+1}$ having the property.
For $y:\bigoplus_iY_i\to B$ let $Y^{(n)}$ be the first
$n+1$ summands. Apply \eqref{eq:finitefactor} to the
restrictions to obtain $u_n,j_n,J_n$. Restricting the next factorization to $Y^{(n)}$
and applying the comparison just proved gives a unique
$f_n:J_n\to J_{n+1}$ over $B$ carrying $u_n$ to the
restriction of $u_{n+1}$.

By \eqref{eq:growmass} the sum of masses of transition
cones is finite, since the differences telescope and are
bounded in sum. All $J_n$ have common phase bounds by
the observations after \eqref{eq:growmass}. Thus
\eqref{eq:telefinite} gives a finite telescope $J_\infty$
mapping to $B$. Any extension of the $j_n$ suffices, since
a map out of the coproduct is determined by its restrictions
to the summands.
The compatible composites into the telescope give
a map $u:\bigoplus_iY_i\to J_\infty$ factoring $y$.
Its precomposition with the sum of inclusions
\[
           v:\bigoplus_n Y^{(n)}\longrightarrow \bigoplus_iY_i
\]
is $g(\bigoplus_n u_n)$ with $g$ as in
\eqref{eq:sumtele}. Both $C(g)\simeq(\bigoplus_n J_n)[1]$
and $\bigoplus_n C(u_n)$ belong to $\mathcal L_t$,
hence so does $C(uv)$. Also $C(v)[1]\in\mathcal L_t$
since both ends of $v$ are in $\mathcal L_{t+1}$.
The triangle $C(uv)\to C(u)\to C(v)[1]$ completes
the proof of the converse criterion for the sum.

\proofstep{Arbitrary allowed sums} For a general allowed sum, apply
the countable case to
each countable subset $S$ of the index set $I$, including
the finite subsets. Write $Y_S$ for the partial sum and
choose factorizations $u_S,j_S,J_S$ as in
\eqref{eq:finitefactor}. Whenever $S\subseteq S'$ the
same argument as for $f_n$ gives a unique comparison
$J_S\to J_{S'}$ over $B$ compatible with the restrictions.
Choose $S_*$ for which $p_t(J_{S_*})$ attains its supremum.
Indeed take the countable union of any sequence of subsets
approaching the supremum and use monotonicity from
\eqref{eq:growmass}. Hence each comparison from $J_{S_*}$
to $J_{S_*\cup\{i\}}$ is an isomorphism. Transport the
maps from $Y_i$ by the inverses of these isomorphisms
to obtain $u:Y_I\to J_{S_*}$ with $j_{S_*}u=y$ and
$u|_{Y_{S_*}}=u_{S_*}$. By \eqref{eq:trianglechain}
its cone is an extension of $Y_{I\setminus S_*}[1]$
by $C(u_{S_*})$, both in $\mathcal L_t$. This proves
closure for all allowed sums. The property is invariant under
isomorphisms and holds for the generators, hence throughout
$\mathcal L_{t+1}$ by its defining minimality. The construction
with $S_*$ now applies to any allowed sum of such objects.
Since $C(u)\in\mathcal L_t$ and $u|_{Y_{S_*}}=u_{S_*}$, the
comparison at the start gives initiality for both maps with
the same $j_{S_*}$.
\end{proof}

\subsection{Constructing the lower object}\label{c07:lower}

\sectionopening{In this subsection, we use an exact left adjoint $F$ of
$U$ satisfying \eqref{eq:freebound} and Lemma~\ref{lem:finitefactor} to
construct cuts in the source (Theorem~\ref{thm:roughcut}), the slicing
$\rho$ (Corollary~\ref{cor:roughslicing}) and the maps
\eqref{eq:largeupper} (Proposition~\ref{c07:prop-largeupper}). They are
used in Corollary~\ref{cor:freeadjust}.}

Assume $U:\widetilde{\mathcal D}\to\widetilde{\mathcal D}'$
is exact, preserves allowed coproducts, preserves and
reflects finiteness and detects zero objects. Suppose
it has an exact left adjoint $F$, and for some
$0\le\epsilon\le1$,
\begin{equation}\label{eq:freebound}
     B\in\mathcal D',\quad B\le t
                 \quad\Longrightarrow\quad UF B\in\mathcal L_{t+\epsilon}
               \qquad(t\in\R).
\end{equation}
Let $\mathcal A_t$ in the large source consist of objects
$A$ such that
\[
         UA\in\mathcal L_{t+\epsilon},\qquad
         \operatorname{Hom}(A,Q)=0\quad
                           \text{if }UQ\succ t.
\]
The classes $\mathcal A_t$ increase with $t$ and are
closed under extensions, allowed sums and the shift
$[1]$, with $\mathcal A_{t+\pi}[1]\subseteq\mathcal A_t$.
Consequently they are closed under cones of maps between
their objects. By \eqref{eq:freebound} and closure,
$UF$ sends $\mathcal L_t$ into $\mathcal L_{t+\epsilon}$,
since the left adjoint preserves sums by adjunction.
Orthogonality and adjunction show
$F(\mathcal L_t)\subseteq\mathcal A_t$. Thus every map
$Y\to UN$ with $Y\in\mathcal L_t$ factors through
$U a$ for some $a:A\to N$, $A\in\mathcal A_t$, by
taking $A=FY$ and $a$ the adjoint map.

\begin{theorem}\label{thm:roughcut}
Suppose there is a triangle
\[
                 B\xrightarrow{b} UN\longrightarrow V
        \qquad (B\text{ finite},\ V\succ t+\epsilon).
\]
Then there is a triangle
\[
                    A\xrightarrow{a}N\longrightarrow Q
        \qquad (A\text{ finite in }\mathcal A_t,\ UQ\succ t).
\]
For every $A'\in\mathcal A_t$, composition with $a$ gives a bijection
$\operatorname{Hom}(A',A)\to\operatorname{Hom}(A',N)$.
In particular $a$ is unique up to unique isomorphism over $N$.
For this theorem alone we may omit the assumptions that $U$
preserves finiteness and detects zero objects.
\end{theorem}

\begin{proof}
\proofstep{The family of factorizations} Consider the maps $y:Y\to B$
such that
$Y\in\mathcal L_{t+\epsilon}$ and
\begin{equation}\label{eq:factorover}
                   by=(U a)v,\qquad
           v:Y\to UA,\quad a:A\to N,\quad A\in\mathcal A_t .
\end{equation}
This family contains the zero map from zero and is
closed under sums into $B$, using sums of $A$'s.
It also has the following enlargement property. Suppose
$u:Y\to Y'$ has $C(u)\in\mathcal L_t$ and $y'u=y$
with $y$ in the family. Then $Y'\in\mathcal L_{t+\epsilon}$
by extension. Project $by'$ to $U C(a)$. The composite
vanishes on $Y$ by \eqref{eq:factorover}, so it factors
through $C(u)$. By adjunction this factorization continues
through $U f$ for some $f:A_1\to C(a)$,
$A_1\in\mathcal A_t$. Take the fibre $A'$ of
$N\to C(a)\to C(f)$. The octahedral axiom gives
$A\to A'\to A_1$, so $A'\in\mathcal A_t$. Since
$by'$ maps to zero in $U C(f)$, it lifts to $UA'$.
This proves the enlargement property.

\proofstep{A largest member} By Lemma~\ref{lem:finitefactor} and
enlargement each member factors through a member $j:J\to B$ with $J$
finite and $C(j)>t$. Indeed $\epsilon\le1$ puts the source in
$\mathcal L_{t+1}$, and enlargement applies to the first arrow
in \eqref{eq:finitefactor}. Among these finite members choose a
sequence $j_n:J_n\to B$ with $p_t(J_n)$ tending to the supremum,
finite by the bound after \eqref{eq:growmass}. The map
$\bigoplus_n J_n\to B$ is in the family. Factoring it as above
gives one finite member $j:J\to B$ with $C(j)>t$ dominating
every $j_n$, so $p_t(J)$ attains the supremum by
\eqref{eq:growmass}. For any other member take the sum with
$j$ and factor again. The comparison from $J$ to this common
enlargement has cone of mass zero by \eqref{eq:growmass}, so is
an isomorphism. Hence every member factors through $j$.

\proofstep{Factorization through $k$} Write $k=bj$. Its cone satisfies $C(k)\succ t$ by
\eqref{eq:trianglechain}. For every $a:A\to N$ with
$A\in\mathcal A_t$, the map $U a$ lifts through $b$
since $V\succ t+\epsilon$. This lift belongs to the family
and hence factors through $j$. We obtain
\[
             U a=k p,\qquad p:UA\to J .
\]
Such $p$ is unique because $C(k)[-1]\succ t+\pi$.
Conversely \eqref{eq:factorover} for $j$ gives at least
one $a_0:A_0\to N$ with $A_0\in\mathcal A_t$ and a
map $s_0:J\to UA_0$ such that $(U a_0)s_0=k$.

\proofstep{Realizing $k$ in the image of $U$} Given
$a_n,s_n$ with these properties, let $p_n$ denote the
corresponding factor above. Then $p_n s_n=1_J$ by
uniqueness after composition with $k$. The endomorphism
$1-s_n p_n$ is killed by $U a_n$. Write $i_n:K_n\to A_n$ for the fibre map of $a_n$.
Exactness gives $w_n:UA_n\to UK_n$ with
$(U i_n)w_n=1-s_n p_n$. Take the adjoint
$\widehat w_n:D_n=F(UA_n)\to K_n$. For the unit $\eta$ we have
\[
 U(i_n\widehat w_n)\eta_{UA_n}=1-s_n p_n.
\]
Since $UA_n\in\mathcal L_{t+\epsilon}$, we have
$D_n\in\mathcal A_{t+\epsilon}$ and $D_n[1]\in\mathcal A_t$
by $\epsilon<\pi$. Complete $i_n\widehat w_n$ to a triangle
$D_n\to A_n\xrightarrow{t_n} A_{n+1}$.
Then $A_{n+1}\in\mathcal A_t$, $(U t_n)(1-s_n p_n)=0$,
and $a_n$ extends to $a_{n+1}$ by exactness. Take
$s_{n+1}=(U t_n)s_n$. We have achieved
\[
            U t_n=s_{n+1}p_n,\qquad (U a_{n+1})s_{n+1}=k .
\]

\proofstep{The telescope} Take the telescope $A$ of these $t_n$.
It belongs to
$\mathcal A_t$ by closure, and the $a_n$ extend to
$a:A\to N$. Under $U$ the telescope triangle becomes
\eqref{eq:sumtele} for $J_n=UA_n$, $f_n=s_{n+1}p_n$.
In this triangle $D$ has a left inverse $R$ given by
\[
             R\iota_n=\iota_n-\sum_{l=1}^n\iota_l s_l p_n ,
\]
since
$R\iota_{n+1}s_{n+1}p_n=-\sum_{l=1}^n\iota_l s_l p_n$
by $p_{n+1}s_{n+1}=1$. Thus $RD\iota_n=\iota_n$ even at $n=0$.
Hence
$g$ is epic, since the next arrow in the triangle
vanishes by the splitting of $D[1]$.

Write $\gamma_n=g\iota_n$. All $\gamma_n s_n$ coincide,
by the transition identities. Denote this map by $s$.
The compatible $p_n$ give a map $p:UA\to J$ with
$p\gamma_n=p_n$, so $ps=1$. Also
$\gamma_n=\gamma_{n+1}s_{n+1}p_n=sp\gamma_n$, whence
$sp=1$ by the epimorphism just proved. Thus $UA\simeq J$,
and $Ua=kp$ since the two maps agree on every
$\gamma_n$. Now $A$ is finite by reflection and
$U C(a)\simeq C(k)\succ t$. With $Q=C(a)$ both $UQ$ and
$U(Q[-1])$ are above $t$ in the sense of $\succ$.
Thus $\operatorname{Hom}(A',Q[-1])=\operatorname{Hom}(A',Q)=0$
for $A'\in\mathcal A_t$, proving the bijection by exactness.
Applying it to two choices of the lower object gives mutually
inverse comparison maps by uniqueness.
\end{proof}

Call the cut axioms of Section~\ref{sec:phasecuts}
without the assertion about $Z$ a \emph{slicing}. The
next consequence will give the preliminary slicing.
\begin{corollary}\label{cor:roughslicing}
There is a slicing $\rho$ on $\mathcal D$ for which
\begin{align}
      E>_\rho t &\ \Longleftrightarrow\ UE>_\tau t,
                                        \label{eq:roughabove}\\
      UE\le_\tau t &\ \Longrightarrow\ E\le_\rho t
         \ \Longleftrightarrow\ E\in\mathcal A_t
         \ \Longrightarrow\ UE\le_\tau t+\epsilon .
                                        \label{eq:roughbelow}
\end{align}
\end{corollary}
\begin{proof}
Use \eqref{eq:roughabove} as definition and take the
left orthogonal as the lower class. The upper classes decrease
with $t$, so the lower ones increase. Exactness of $U$ identifies
the shift by $[1]$ of the upper class at $t+\pi$ with the upper
class at $t$, hence likewise for the left orthogonals.
By definition every finite member of $\mathcal A_t$ lies in
the lower class. For $N=E$ finite, $UE$ is finite by preservation,
so apply Theorem~\ref{thm:roughcut}
with $b=1_{UE}$. This gives a triangle $A\to E\to Q$
with $A$ finite in $\mathcal A_t$. Then $Q$ is finite by
closure under cones, so $UQ\succ_\tau t$ places $Q$ in the
upper class. The upper
class is exactly the right orthogonal of the lower one.
Indeed for $E$ in that orthogonal $A\to E$ vanishes,
and $\operatorname{Hom}(A,Q[-1])=0$, so $A=0$ by
exactness. Dually for $E$ in the lower class $Q=0$
using $\operatorname{Hom}(A[1],Q)=0$, giving
$E\in\mathcal A_t$.

If $UE\le_\tau t$, then $UQ\le_\tau t$ by rotation
since $(UA)[1]\le_\tau t+\epsilon-\pi$ and $t+\epsilon-\pi\le t$.
This forces $UQ=0$, hence $Q=0$ by detection on finite objects. This proves
\eqref{eq:roughbelow}. Boundedness follows by applying
the two implications to bounds for $UE$.
\end{proof}

The approximate cut gives the hypothesis \eqref{eq:largeupper} once a
compatible slicing $\sigma$ on finite objects has been constructed.

\begin{proposition}\label{c07:prop-largeupper}
Let $\sigma$ be a slicing on finite objects and suppose the two
implications in \eqref{eq:turns} hold with $d\ge0$. Fix $\theta\in\R$.
If $j_X:L_X\to UX$ has finite source and
$C(j_X)\succ_\tau\theta+d+\epsilon$, there exists
$i_X:A_X\to X$ with $A_X$ finite and
\[
 A_X\le_\sigma\theta,\qquad C(i_X)\succ_\sigma\theta,\qquad
 UC(i_X)\succ_\tau\theta-d .
\]
In particular \eqref{eq:sectionupper} suffices for
\eqref{eq:largeupper} whenever $2d+\epsilon\le\pi-3$.
\end{proposition}
\begin{proof}
Apply Theorem~\ref{thm:roughcut} at $t=\theta+d$ with $b=j_X$.
Write the result as $A\to X\to Q$. For every finite $E$,
\[
 E\le_\sigma\theta\ \Longrightarrow\ UE\le_\tau\theta+d
 \ \Longrightarrow\ E\le_\rho\theta+d
 \ \Longrightarrow\ E\in\mathcal A_{\theta+d}
\]
by \eqref{eq:turns} and \eqref{eq:roughbelow}.
Thus $UQ\succ_\tau\theta+d$ gives $Q\succ_\sigma\theta$
by the defining orthogonality of $\mathcal A_{\theta+d}$.
Take $A_X=A_{\le_\sigma\theta}$ with its composite to $X$.
By \eqref{eq:trianglechain} there is a triangle
\[
 A_{>_\sigma\theta}\to C(i_X)\to Q .
\]
Both outer terms satisfy $\succ_\sigma\theta$, and their images
satisfy $\succ_\tau\theta-d$ by \eqref{eq:turns} and $d\ge0$.
Extension closure proves both bounds. For $\theta=3$ the stated
numerical condition gives $\pi-d\ge3+d+\epsilon$, as required.
\end{proof}

Thus the construction of this approximation is reduced to the adjoint
bound, convergence and the adjustment of phases on finite objects.

\section{Lengths of modules and convergence of diagrams}
\label{sec:largelength}

\sectionopening{In this section, we give a criterion for
\eqref{eq:telefinite} (Section~\ref{sec:roughcuts}) and a corresponding
criterion for inverse systems. Subsection~\ref{c07:length} defines a
length on all modules over $R=\operatorname{End}_{\mathcal A}(H)$
(Proposition~\ref{prop:largelength}, Lemma~\ref{lem:projectiveinjective});
Subsection~\ref{c07:difference} bounds kernels and cokernels of difference
operators (Lemmas~\ref{lem:producterror} and~\ref{c07:lem-sumerror});
Subsection~\ref{c07:convergence} proves the convergence criterion
(Proposition~\ref{prop:convergence}), which Subsection~\ref{c07:quotient}
extends to a Verdier quotient (Lemma~\ref{c07:lem-quotsums},
Corollary~\ref{cor:quotconverge}); Subsection~\ref{c07:point} gives the
model at a point (Lemma~\ref{c07:lem-moduleapprox},
Proposition~\ref{prop:pointmodel}). These results are used in
Section~\ref{sec:straighten}.}

The module estimates are verified for
the split categories of Section~\ref{sec:diagrams}. The
argument uses the completeness of the subspace lattice
and the existence of complements. In particular it applies
to any of the extended categories used there; their construction
via Proposition~\ref{prop:fieldlimits} uses
Theorem~\textup{(X)} of Section~\ref{sec:shortwords}. The module estimates themselves require no flags.

\subsection{A length on all modules}\label{c07:length}

\sectionopening{In this subsection, we identify $\mathcal A$ with the
finitely generated projective right $R$-modules, extend the length to all
right $R$-modules (Proposition~\ref{prop:largelength}) and prove that
finite projectives are injective (Lemma~\ref{lem:projectiveinjective}).
These are used in Subsections~\ref{c07:difference}--\ref{c07:point}.}

Let $R=\operatorname{End}_{\mathcal A}(H)$ with
multiplication given by composition, and use right
$R$-modules. The action of $L$ on $H$ is central. The
functor $X\mapsto\operatorname{Hom}_{\mathcal A}(H,X)$
identifies $\mathcal A$ with the category of finitely
generated projective right $R$-modules. Indeed on finite
powers of $H$ both sides use the same matrices, with
the same composition. Every object is a summand of a
finite power, and every finitely generated projective
is a summand of a finite free module. Taking the images
of the corresponding idempotents on both sides gives
the claim.

For brevity in this section we call a finitely generated
projective a finite projective and use $\delta$ for its
length from $\mathcal A$. Every finitely generated
submodule of such a projective is a direct summand.
It is the image of a map from a finite free module, and
kernels and images of these maps split in $\mathcal A$.
Since the functor above takes split decompositions to
split decompositions, it takes those kernels and images
to the actual ones. Hence ordinary finite sums and
intersections of these submodules agree with the lattice
operations.

An increasing sequence of such submodules
of a fixed $P$ has a least upper bound among the finite
projective submodules. Its dimension is the limit of
their dimensions. Indeed nested subspaces have $d_1$
distance equal to their dimension difference, order
is closed and the lattice is complete. The analogous
decreasing limit is the actual intersection, since
every element of the intersection generates a finite
projective submodule in it. The increasing limit need
not be the algebraic union.

Define for every right module $M$
\[
            \ell(M)=\sup_{P\subseteq M}\delta(P)\in[0,\infty],
\]
where $P$ ranges over finite projective submodules.
Thus $\ell=\delta$ on finite projectives, while $\ell(M)=0$
is possible for $M\ne0$.

\begin{proposition}\label{prop:largelength}
For every short exact sequence $0\to M'\to M\to M''\to0$ and every
directed union $M=\bigcup_k M_k$,
\[
 \ell(M)=\ell(M')+\ell(M''),\qquad
 \ell(M)=\sup_{N}\ell(N),\qquad
 \ell(M)=\sup_k\ell(M_k),
\]
with $N$ ranging over finitely generated submodules of $M$.
For a descending sequence of submodules
$M_0\supseteq M_1\supseteq\cdots$ of $M$ with zero intersection,
\begin{equation}\label{eq:lengthquot}
                  \ell(M)=\sup_i\ell(M/M_i).
\end{equation}
For countable families,
$\ell(\prod_i M_i)=\ell(\bigoplus_i M_i)=\sum_i\ell(M_i)$.
\end{proposition}
\begin{proof}
\proofstep{Quotients of finite projectives} For $K\subseteq P$ with $P$
finite projective we show
\begin{equation}\label{eq:quotlength}
               \ell(P/K)=\delta(P)-\ell(K).
\end{equation}
Choose an increasing sequence of finite projectives
$K_n\subseteq K$ with dimensions tending to $\ell(K)$,
using finite sums. The least upper bound $\bar K$ among
finite projective submodules of $P$ contains $K$. Indeed
for any cyclic submodule $D\subseteq K$,
$\delta(D+K_n)\le\ell(K)$, so
$\delta(D+\bar K)\le\ell(K)$ by continuity of lattice
addition. Strict increase forces $D\subseteq\bar K$.
Moreover any finite projective submodule containing $K$
contains every $K_n$, hence contains $\bar K$. Thus $\bar K$
is the least such submodule and $\delta(\bar K)=\ell(K)$.
A complement of $\bar K$ therefore embeds in $P/K$,
giving the lower bound. Any finite projective embedded
in $P/K$ lifts to an isomorphic one in $P$ disjoint from
$K$, hence of dimension at most $\delta(P)-\delta(K_n)$
for all $n$. This proves \eqref{eq:quotlength}.

\proofstep{Additivity} For a short exact sequence
$0\to M'\to M\to M''\to0$, take $P$ in the defining supremum for $M$. Apply
\eqref{eq:quotlength} with $K=P\cap M'$, using
$P/K\subseteq M''$. This proves the upper inequality.
Conversely each finite projective in $M''$ lifts to
one in $M$ disjoint from $M'$. Adjoining any finite
projective in $M'$ yields the lower inequality. The
assertions about finitely generated submodules and
directed unions follow immediately from the supremum
since a finite generating set lies in some member of
a directed union.

\proofstep{Proof of \eqref{eq:lengthquot}} Fix a finite projective
$P\subseteq M$ and write $N_i=P\cap M_i$. Given
$\epsilon>0$ choose finite projective
$K_i\subseteq N_i$ with
$\ell(N_i/K_i)<2^{-i-1}\epsilon$ for $i\ge0$.
Then $D_n=\bigcap_{i=0}^n K_i$ decreases to zero, so
$\delta(D_n)\to0$. The diagonal injection
\[
                  N_n/D_n\longrightarrow
                           \bigoplus_{i=0}^n N_i/K_i
\]
shows $\limsup_n\ell(N_n)\le\epsilon$. Let $\epsilon$
tend to zero. The embeddings $P/N_n\subseteq M/M_n$
and \eqref{eq:quotlength} give one inequality, and
additivity gives the other. Apply \eqref{eq:lengthquot}
to the kernels of projection to initial finite products.
The direct sum formula follows by directed unions.
\end{proof}

\begin{lemma}\label{lem:projectiveinjective}
Every finite projective is injective in the category of
all right modules, and contains no nonzero submodule of
zero length. More precisely, for finite projectives $P,Q$
and any submodule $K\subseteq P$, every map $f:K\to Q$
extends uniquely to the least finite projective submodule
$\bar K\subseteq P$ containing $K$.
\end{lemma}
\begin{proof}
Every nonzero element of $Q$ generates a nonzero finite
projective submodule, of positive length. For the extension
assertion let $\Gamma\subseteq P\oplus Q$ be the graph of $f$.
Apply the construction in the proof of \eqref{eq:quotlength}
to both $\Gamma$ and $K$. Projection of $\bar\Gamma$ onto
the first coordinate has finite projective image containing
$K$, hence containing $\bar K$. But
\[
 \delta(\bar\Gamma)=\ell(\Gamma)=\ell(K)=\delta(\bar K).
\]
The projection therefore has zero kernel and image $\bar K$,
by additivity and strict positivity on finite projectives.
Thus $\bar\Gamma$ is the graph of an extension to $\bar K$.
Every such extension has finite projective graph containing
$\Gamma$, hence containing $\bar\Gamma$, and equality follows
from equality of dimensions. Splitting off $\bar K$ in $P$
now gives an extension to $P$ by zero on a complement.

Finally take a map from a submodule of any module $M$ into $Q$.
By Zorn's lemma it has a maximal partial extension $f':M'\to Q$,
since chains admit unions. If $x\in M\setminus M'$, the map
$r\mapsto f'(xr)$ on the right ideal $\{r\in R:xr\in M'\}$
extends to $g:R\to Q$ by the preceding argument with $P=R$.
Then $m+xr\mapsto f'(m)+g(r)$ on $M'+xR$ is well defined
by agreement on that ideal, contradicting maximality.
\end{proof}

\subsection{Products with a difference operator}\label{c07:difference}

\sectionopening{In this subsection, we bound the lengths of the kernel
and cokernel of the difference operators of inverse and direct sequences
of modules (Lemmas~\ref{lem:producterror} and~\ref{c07:lem-sumerror}).
They are used in the proof of Proposition~\ref{prop:convergence}.}

Let $f_i:M_{i+1}\to M_i$ be an inverse sequence of
right modules. Write $P=\prod_{i\ge0}M_i$ and set
\[
       D:P\to P,\qquad (Dx)_i=x_i-f_i(x_{i+1}),\qquad
       D_n:P\to P\oplus M_n,\quad D_n x=(Dx,x_n).
\]
No surjectivity of transition maps is assumed.
\begin{lemma}\label{lem:producterror}
For every $n\ge0$,
\[
 \ell(\ker D_n)\le\sum_{i\ge n}\ell(\ker f_i),\qquad
 \ell(\operatorname{coker} D_n)
                 \le\sum_{i\ge n}\ell(\operatorname{coker} f_i).
\]
In particular $\ell(\operatorname{coker}D)=0$ if
$\sum_i\ell(\operatorname{coker}f_i)<\infty$.
The same conclusion holds without summability if for every
$i$ some composite $f_{i,k}:M_k\to M_i$ with $k>i$ has
image of finite length. This includes all sequences of modules
of finite length, with no uniform bound required.
\end{lemma}

\begin{proof}
On $\ker D_n$ the first $n+1$ coordinates are zero.
Let $P_i$ be its image on coordinates $0,\ldots,i$.
For $i\ge n$ the projection $P_{i+1}\to P_i$ is onto with
kernel embedding in $\ker f_i$ by the last coordinate.
Thus $\ell(P_{i+1})\le\ell(P_i)+\ell(\ker f_i)$, starting
at $P_n=0$. The kernels of the projections to these images
decrease to zero, so \eqref{eq:lengthquot} proves the kernel bound.

For the cokernel take any finite projective $Q$ embedded
in it. Lift the inclusion to a map $(b,a):Q\to P\oplus M_n$.
We solve the equations
\[
       x_n=a,\qquad x_i-f_i x_{i+1}=b_i
\]
on a suitable submodule of $Q$. The equations with $i<n$
are solved backwards with no loss. Start with $Q_n=Q$.
Given $x_i$ on the finite projective $Q_i$ for $i\ge n$,
restrict to the kernel of
\[
         Q_i\xrightarrow{x_i-b_i} M_i
                         \longrightarrow \operatorname{coker} f_i .
\]
Given $\epsilon>0$, this kernel contains a finite projective
$Q_{i+1}$ with
\[
 \delta(Q_i)-\delta(Q_{i+1})
           \le\ell(\operatorname{coker} f_i)+2^{-i-1}\epsilon
\]
by additivity and the defining supremum. Projectivity
now lifts $(x_i-b_i)|_{Q_{i+1}}$ through the surjection
$M_{i+1}\to\operatorname{im} f_i$, giving $x_{i+1}$. Restricting all the maps
to the intersection of the $Q_i$ gives a solution in
the product. Since $Q$ was embedded in the cokernel,
the intersection must be zero. Thus $\delta(Q_i)\to0$,
and summing proves the bound after $\epsilon\to0$.
Finally $\operatorname{coker}D$ is a quotient of every
$\operatorname{coker}D_n$, so its length is bounded by
each tail.

\proofstep{Finite images} Put $f_{i,i}=1_{M_i}$. Under the
alternative hypothesis choose $0=n_0<n_1<\cdots$ recursively
so that $F_j=f_{n_j,n_{j+1}}$ has image $B_j$ with
\[
 \ell(B_j)<2^{-j}+\inf_{k>n_j}\ell(\operatorname{im} f_{n_j,k}).
\]
This infimum is finite. Since $F_j(B_{j+1})$ is the image from
$n_{j+2}$, the induced map $B_{j+1}\to B_j$ has cokernel of
length at most $2^{-j}$. Thus the corresponding difference
operator $D_B$ has cokernel of length zero by the summable case.

Let $D_F$ be the difference operator on $\prod_j M_{n_j}$.
Every tuple $b$ is congruent modulo its image to
$b-D_F b=(F_j b_{j+1})_j\in\prod_j B_j$.
Hence $\operatorname{coker}D_B$ surjects onto
$\operatorname{coker}D_F$. Finally the map
\[
 (Tb)_j=\sum_{k=n_j}^{n_{j+1}-1}f_{n_j,k}b_k
\]
is onto by using tuples supported at the $n_j$, and
$T(Dx)=D_F((x_{n_j})_j)$ by cancellation. If $Tb=D_F z$,
set $x_{n_j}=z_j$ and solve $x_k=b_k+f_k x_{k+1}$ backwards
for $n_j<k<n_{j+1}$ in each block. The equation at $n_j$
then holds by the assumed equality. Thus $T$ induces an
isomorphism on cokernels, proving the zero length assertion.
This argument does not require a zero-length module to vanish.
\end{proof}

For a direct sequence $g_i:M_i\to M_{i+1}$ let $S$ be
the sum, with $D\iota_i=\iota_i-\iota_{i+1}g_i$ as in
\eqref{eq:sumtele}. For $D_n=(D,\iota_n):S\oplus M_n\to S$
we have the following bounds.

\begin{lemma}\label{c07:lem-sumerror}
For every $n\ge0$,
\begin{equation}\label{eq:sumerror}
 \ell(\ker D_n)\le\sum_{i\ge n}\ell(\ker g_i),\qquad
 \ell(\operatorname{coker}D_n)
                    \le\sum_{i\ge n}\ell(\operatorname{coker}g_i).
\end{equation}
\end{lemma}
\begin{proof}
$D$ is injective, by the first nonzero coordinate, and
$\operatorname{coker}D=\varinjlim M_i$ by the defining relations.
The kernel of $D_n$ identifies by the second projection
with the kernel of $M_n\to\varinjlim M_i$, since
$Dx=-\iota_n y$ has a unique solution precisely when $y$
maps to zero in the limit. The
cokernel is the quotient of this limit by the image of $M_n$. The kernel is the
increasing union of the kernels of the composites
$M_n\to M_k$, $k>n$, since every relation has finite support.
Their lengths are bounded by the corresponding sums by
mapping each successive kernel into the next transition
kernel with the preceding one as kernel. The cokernel is
the union of images from the corresponding cokernels
for $k>n$. Each has length at most the analogous
sum, since the cokernel of a composite $hg$ is an
extension of $\operatorname{coker}h$ by a quotient of
$\operatorname{coker}g$. Directed continuity proves
\eqref{eq:sumerror}.
\end{proof}

\subsection{A convergence criterion}\label{c07:convergence}

\sectionopening{In this subsection, we prove that telescopes and their
duals of sequences with summable $\nu$ of the transition cones are finite,
with the tail bound \eqref{eq:tailerror}
(Proposition~\ref{prop:convergence}), using
Subsections~\ref{c07:length} and~\ref{c07:difference}. In particular
\eqref{eq:telefinite} holds when $\nu\le Cm_\tau$.}

Let a triangulated category with countable products and
coproducts have a full finite triangulated subcategory
and cohomological sequences $H^j_a$ to right $R$-modules
with $a$ in a fixed finite set. We require the usual
long exact sequences with
$H_a^j(E[1])\simeq H_a^{j+1}(E)$. Write
\[
                   \nu(E)=\sum_{a,j}\ell(H_a^j(E)).
\]
Assume the following.
\begin{enumerate}
\item There is a slicing on the finite subcategory.
Finiteness is detected by finite $\nu$ and bounded degree
support in length, that is, the lengths vanish outside
a bounded interval of $j$. For finite $E$, $\nu(E)=0$
only if $E=0$. Common phase
bounds on finite objects give common degree bounds in
length.
\item On sequences with these common bounds the
cohomological functors compute countable coproducts and
products componentwise for purposes of length. More
precisely the canonical maps from sums of cohomologies
to cohomology of the sum, and from cohomology of the
product to products of cohomologies, have kernels and
cokernels of zero length.
\end{enumerate}

The detection assumption fails in the ordinary derived
category of all $R$-modules with ordinary cohomology. Indeed choose nested summands $P_n\subset R$
with lengths $1-2^{-n}$ by Lemma~\ref{lem:rankcomparison},
splitting the successive complements. Their union $I$ is
proper since it does not contain $1$. But $\ell(R/I)=0$
by additivity, so $(R/I)[0]$ would be finite of zero size.
One must account for the zero-length modules.

\begin{proposition}\label{prop:convergence}
Let $J_n$ be finite objects with common phase bounds,
with arrows $f_n:J_n\to J_{n+1}$ or all arrows reversed.
Suppose $\sum_n\nu(C(f_n))<\infty$. In the first case
the telescope $J_\infty$ in \eqref{eq:sumtele} is finite
and satisfies
\begin{equation}\label{eq:tailerror}
        \nu(C(J_n\to J_\infty))\le\sum_{i\ge n}\nu(C(f_i)).
\end{equation}
In the second case the fibre of the product difference
map $D$ is finite and satisfies the same estimate for
the maps $J_\infty\to J_n$. In both cases
\[
 \sum_{a,j}\big|\ell(H^j_a(J_n))-\ell(H^j_a(J_\infty))\big|
      \le \sum_{i\ge n}\nu(C(f_i)).
\]
Even without summability, the lengths for $J_\infty$ vanish
outside the original common degree interval.
Compatible maps to a fixed
object in the first case, or from a fixed object in the
second, extend through $J_\infty$. In particular
\eqref{eq:telefinite} holds when $\nu\le C m_\tau$
on the finite category carrying $\tau$.
\end{proposition}
\begin{proof}
\proofstep{The cones} For the direct sequence, with $S=\bigoplus_i J_i$, the
cone of $J_n\to J_\infty$ is isomorphic to a cone of
$D_n=(D,\iota_n):S\oplus J_n\to S$. Indeed apply
\eqref{eq:trianglechain} to $S\to S\oplus J_n\to S$,
using the first inclusion. The induced map from the
first cone $J_n$ to the cone of $D$ is $g\iota_n$ by
commutation with the split projection onto $J_n$.
For the inverse sequence take the triangle
$J_\infty\to P\xrightarrow{D}P$ with $P=\prod_i J_i$.
Apply \eqref{eq:trianglechain} to
$P\xrightarrow{D_n}P\oplus J_n\to P$, using the first
projection and $D_n=(D,\operatorname{pr}_n)$. It
gives a triangle
\[
 C(D_n)\longrightarrow J_\infty[1]\longrightarrow J_n[1]
       \longrightarrow C(D_n)[1].
\]
The connecting map for the first projection is the split
inclusion of $J_n[1]$ into $(P\oplus J_n)[1]$ up to sign.
By the octahedral diagram, composing the middle arrow with
this inclusion gives the connecting map for $D$ followed by
$D_n[1]$, up to sign. Projecting onto the second summand
therefore identifies the middle arrow with the shift of
$J_\infty\to P\to J_n$ up to sign. Rotating and shifting
back identifies its unshifted cone with $C(D_n)$. The assertions on extending maps
follow by exactness against the two defining triangles.

\proofstep{Lengths} For every map $h$ the long exact sequence gives
\[
      \nu(C(h))=\sum_{a,j}
             \bigl(\ell(\ker H^j_a(h))+
                       \ell(\operatorname{coker}H^j_a(h))\bigr).
\]
In the sum case the cohomology maps for $D_n$ can be
replaced here by the corresponding maps on sums, and
in the product case by the maps on products. Indeed
the natural squares commute and the vertical maps have
kernels and cokernels of length zero. To see explicitly
that these do not affect either length, for a composite
$h g$ use the exact sequence
\[
 0\to\ker g\to\ker(hg)\to\ker h\to
       \operatorname{coker}g\to\operatorname{coker}(hg)
                                \to\operatorname{coker}h\to0 .
\]
The middle arrow here sends a vector to its residue
class modulo the image of $g$, and exactness follows
by lifting through $g$ or $h$ where possible. Thus if
either factor has kernel and cokernel of zero length
both lengths of the composite equal those of the other
factor. Apply this observation to the two paths around
each square.

\proofstep{Summation} We can therefore sum
Lemma~\ref{c07:lem-sumerror}, or Lemma~\ref{lem:producterror}, over $a,j$. All terms are
nonnegative, so the result is the claimed estimate.
For the comparison arrow in either direction the absolute
difference between the two lengths in each degree is at most
the sum of its kernel and cokernel lengths, by additivity.
Indeed the image has finite length since one endpoint is
$H_a^j(J_n)$, and both defects have finite length by the
summable bound. Summing proves the second estimate and gives
$\nu(J_\infty)<\infty$.

\proofstep{Degree support} This part uses no summability.
Apply the same comparison of squares to $D$ itself.
For the direct sequence $H_a^{j+1}(D)$ has kernel of length
zero since the algebraic sum difference is injective.
For the inverse sequence $H_a^{j-1}(D)$ has cokernel of
length zero by Lemma~\ref{lem:producterror}, since every
$H_a^{j-1}(J_i)$ has finite length. Thus the long exact
sequences give
\[
 \ell(H_a^j(J_\infty))=
 \begin{cases}
 \ell(\operatorname{coker} H_a^j(D)) & \text{for the telescope},\\
 \ell(\ker H_a^j(D)) & \text{for the fibre}.
 \end{cases}
\]
Outside the common interval the ambient sum or product in
degree $j$ has length zero by Proposition~\ref{prop:largelength}
and the comparison hypothesis. Both displayed alternatives
then vanish. With summability the finiteness criterion now
applies to $J_\infty$.
\end{proof}

\subsection{Passing through a quotient}\label{c07:quotient}

\sectionopening{In this subsection, we prove a variant of
Proposition~\ref{prop:convergence} in which the cohomological functors are
defined before passing to the Verdier quotient by the objects with $\nu=0$
(Lemma~\ref{c07:lem-quotsums}, Corollary~\ref{cor:quotconverge}). This is
needed because of the example $R/I$ of Subsection~\ref{c07:convergence},
and is applied in Subsection~\ref{c07:point}.}

Let $\mathcal T$ be a triangulated category with
countable products and sums and such sequences $H^j_a$
defined on $\mathcal T$. Suppose the comparison arrows
for sums and products have kernel and cokernel of length
zero for \emph{all} sequences. Take the full subcategory
$\mathcal N$ of objects with $\nu=0$. It is triangulated
and closed under summands by the long exact sequences,
and under countable sums and products by
Proposition~\ref{prop:largelength}. Work in a universe
large enough for the localization. The Verdier quotient
$\mathcal T/\mathcal N$ is triangulated, with exact
quotient functor and kernel $\mathcal N$, by
\cite[Proposition 13.5.6, Lemma 13.6.6, Definition 13.6.7
and Lemma 13.6.9]{Stacks}. Its denominators are the
maps with cone in $\mathcal N$. We use both presentations
of morphisms by fractions
\cite[Definitions 4.27.4, 4.27.12 and Lemmas 4.27.6,
4.27.14, 4.27.19]{Stacks}. In particular a map is zero
after localization exactly when it vanishes after
precomposition by a suitable denominator, or equivalently
after postcomposition by one.

\begin{lemma}\label{c07:lem-quotsums}
The quotient functor $\mathcal T\to\mathcal T/\mathcal N$ preserves
countable sums and countable products.
\end{lemma}
\begin{proof}
To construct a map from the sum with given restrictions,
present each restriction by a denominator on its source.
Take the sum of the denominators and combine the remaining
arrows into the common target. The sum is a denominator
since sums preserve triangles. For uniqueness, present
a map whose restrictions are zero using one denominator
on its target. Each restriction of the numerator is
killed by some denominator on its source. The sum of
these kills the numerator. Dually the quotient functor
preserves countable products, since the opposite argument
uses closure of $\mathcal N$ under products, and products
of triangles are triangles by the dual of the argument
in Section~\ref{sec:roughcuts}.
\end{proof}

The individual lengths $\ell(H^j_a)$ are unchanged under
denominators, by the long exact sequence. Thus these
numbers are isomorphism invariants in the quotient.
Indeed an isomorphism can be written with both arrows
denominators, since a numerator invertible in the
quotient has cone in its kernel. Also a triangle there
is isomorphic to an image of a triangle, by writing its
first map as a fraction and using uniqueness of the cone.
The full subcategory defined by finite $\nu$ and bounded
degree support in length is therefore triangulated.

\begin{corollary}\label{cor:quotconverge}
The conclusions of Proposition~\ref{prop:convergence}
hold in the quotient, given a slicing on the indicated
finite subcategory for which common phase bounds imply
common degree bounds in length. Only the lengths of
the cohomology groups are asserted to descend.
\end{corollary}
\begin{proof}
Write $Q$ for the quotient functor and $J_i=QY_i$ for the
given sequence. We construct representatives $X_i$ and
isomorphisms $e_i:QX_i\to J_i$, starting with the identity
at the first index. For $u_i:J_i\to J_{i+1}$ write
\[
 u_i e_i=(Qs)^{-1}Qg,\qquad
 g:X_i\to X_{i+1},\quad s:Y_{i+1}\to X_{i+1}
\]
with $s$ a denominator. Set $e_{i+1}=(Qs)^{-1}$.
For $u_i:J_{i+1}\to J_i$ instead write
\[
 e_i^{-1}u_i=Qg(Qs)^{-1},\qquad
 g:X_{i+1}\to X_i,\quad s:X_{i+1}\to Y_{i+1}
\]
with $s$ a denominator and set $e_{i+1}=Qs$. In both
cases $g$ is the new transition and no preceding choice
changes. Thus the $e_i$ identify the sequences.

By Lemma~\ref{c07:lem-quotsums} these isomorphisms intertwine
the corresponding difference maps after applying $Q$.
Completing the resulting square to a morphism of triangles
gives an isomorphism on the cones as well, by the long
exact Hom sequences. It respects the comparison arrows
since these use the individual inclusions or projections.
The same argument identifies the transition cones in the
quotient. Hence the lengths of all terms, common degree bounds
in length and transition bounds transfer to the representatives.
The numerical proof of Proposition~\ref{prop:convergence}
in $\mathcal T$ now applies without any slicing or zero
detection there. Its estimates descend by invariance of
lengths, and the resulting finiteness criterion and any
mass comparison are applied in the quotient.
Compatible maps to or from another object of the quotient
factor by applying Hom exactness to the telescope or fibre
triangle there. No simultaneous lift of those maps is needed.
\end{proof}

\subsection{The category at a point}\label{c07:point}

\sectionopening{In this subsection, we apply
Subsection~\ref{c07:quotient} to complexes of right $R$-modules: modules of
finite length are approximated by finite projectives
(Lemma~\ref{c07:lem-moduleapprox}), and the finite part of the quotient is
the category of bounded graded objects of $\mathcal A$, with a slicing
satisfying both convergence conclusions
(Proposition~\ref{prop:pointmodel}).}

This gives an explicit model. Take $\mathcal T$
to be the homotopy category of unbounded cochain complexes
of right $R$-modules with its usual triangles
\cite[Proposition 13.10.3]{Stacks}, and one cohomological
sequence given by ordinary cohomology. We use
$(E[1])^j=E^{j+1}$, with differential negated.
The countable sums and products are represented
componentwise, by the corresponding property for chain
maps and homotopies. Both commute with cohomology since
kernels and images are componentwise, taking products of
surjections by choice. Denote the quotient just constructed
by $\mathcal T_R$.

\begin{lemma}\label{c07:lem-moduleapprox}
Every right $R$-module $M$ with $\ell(M)<\infty$ admits a map
$M\to P$ to a finite projective $P$ with kernel and cokernel of length
zero.
\end{lemma}
\begin{proof}
Start with $Q_0=0$. Given a finite projective
$Q_n\subset M$, choose a finite projective $B_n\subset M/Q_n$
with $\ell((M/Q_n)/B_n)<2^{-n}$ by the definition of length
and additivity. Lift its inclusion along $M\to M/Q_n$ by
projectivity. The lift is injective and its image meets
$Q_n$ trivially, since the composite is the inclusion.
Their direct sum $Q_{n+1}$ has $\ell(M/Q_{n+1})<2^{-n}$.
Choose
$P$ of dimension $\ell(M)$, possible by
Lemma~\ref{lem:rankcomparison} in a sufficiently large
finite power. Embed the $Q_n$ compatibly into $P$,
using the rank comparison for the successive complements.
This embeds their union. Extend to $M$ by
Lemma~\ref{lem:projectiveinjective}. The image has length
$\ell(M)$ by directed continuity, giving the assertion
by additivity.
\end{proof}

\begin{proposition}\label{prop:pointmodel}
The finite subcategory of $\mathcal T_R$ is equivalent,
as an additive category, to the category of bounded
graded objects of $\mathcal A$ with degree-preserving
maps. It admits the slicing by phases $j\pi$ on degree
$j$, with central charge
\[
             Z(E)=\sum_j(-1)^j\ell(H^j(E))
\]
and mass $\nu(E)$. It satisfies both convergence
conclusions of Proposition~\ref{prop:convergence}.
\end{proposition}
\begin{proof}
\proofstep{Representatives} For a finite complex in the sense of the
quotient apply Lemma~\ref{c07:lem-moduleapprox} to each $H^j(E)$, taking
$P_j=0$ if the length is zero. The maps of cycles
into $P_j$ kill boundaries. Extend to maps $E^j\to P_j$
by injectivity. They form a chain map to the bounded
complex with terms $P_j$ and zero differentials. This
map is a denominator by the cone formula, giving the
asserted representatives.

\proofstep{Maps into $P$} For any complex $X$ and such a bounded
complex $P$,
\[
        \operatorname{Hom}_{\mathcal T}(X,P)
             \simeq\bigoplus_j\operatorname{Hom}_R(H^j(X),P_j).
\]
Surjectivity follows by extension from cycles.
A chain map inducing zero on cohomology vanishes on
cycles. In degree $j$ factor it through the image of
the differential in $X^{j+1}$ and extend to $X^{j+1}$
by injectivity. The resulting maps give a null homotopy.
For $X\in\mathcal N$ this Hom group is zero by
Lemma~\ref{lem:projectiveinjective}. Thus precomposition
by a denominator gives a bijection into $P$ by the
exact sequence of a triangle, including the shifted
cone. Thus for a fraction $X\xleftarrow{s}Y\xrightarrow{g}P$
there is a unique $h:X\to P$ with $hs=g$ in $\mathcal T$.
This proves fullness, and if $h$ becomes zero then $hs=0$
for some denominator $s$, so $h=0$. This proves faithfulness
and completes the equivalence.

\proofstep{Triangles} Under this equivalence the first arrow
$f$ of any triangle decomposes degree by degree as
\[
 (I\xrightarrow{1}I)\oplus(K\to0)\oplus(0\to B),
 \qquad I=\operatorname{im}f,\quad K=\ker f,\quad
 B=\operatorname{coker}f,
\]
since kernels and images split in $\mathcal A$.
Complete the three arrows by identity triangles and their
rotations and take their direct sum. An isomorphism on the
first arrows extends to an isomorphism of triangles by
the long exact Hom sequences. Hence the third object is
isomorphic to $B\oplus K[1]$. The connecting map on $K[1]$
is the inclusion up to sign. Since the shift negates $Z$
and direct sums add charges, this proves additivity on
triangles.

\proofstep{The slicing} The split triangles for the summands of
the representatives give the prescribed cuts, with
orthogonality and its converse by the description of
maps. Translation lowers degrees by one. An interval
$(a,b]$ of width at most $\pi$ contains at most one
of the phases $j\pi$, which proves the sector condition
and gives the mass formula by refinement. Common phase
bounds give common degree bounds, so
Corollary~\ref{cor:quotconverge} applies.
\end{proof}

This proves the required length and convergence properties
for an actual coefficient model at a point. An exact
$L$-linear length-preserving functor into $\mathcal A$
gives one into all right $R$-modules by composition,
since exact sequences in $\mathcal A$ split. Applying
it degree by degree preserves equations between actions,
provided the action maps are morphisms before applying
the functor. This requires a realization of the given
category. For an iterated construction changing the
length by an Euler characteristic, this observation does
not give the realization at the next step.

Nor can one automatically replace $R$ by a polynomial
ring. The map $tR[t]\to R[t]$ taking $tp$ to $p$ has
no extension to the whole ring for $R\ne0$. In addition,
requiring only finitely many raw graded components to
vanish does not define a null class stable under all
grading shifts. A nonzero projective coefficient in a
single degree outside this finite set of degrees, with
variables acting by zero, gives a counterexample. We will
use a finite diagram in which changes of these degrees are
computed by exact triangles.

\section{Adjusting the phases to a central charge}
\label{sec:straighten}

\sectionopening{In this section, we take the second step after
Corollary~\ref{cor:roughslicing} (Section~\ref{sec:roughcuts}) and adjust
a slicing to a central charge. Subsection~\ref{c07:optimization} sets up
the optimization problem (Lemma~\ref{lem:wideperp});
Subsection~\ref{c07:attainment} proves that the optimum is attained
(Lemmas~\ref{c07:lem-chainbound} and~\ref{lem:optcut});
Subsection~\ref{c07:nesting} proves the slicing axioms, the sector
condition and the mass bound (Theorem~\ref{thm:phaseadjustment});
Subsections~\ref{c07:afteradjunction} and~\ref{c07:twofunctors} apply this
after an adjunction (Lemma~\ref{c07:lem-closedtails},
Corollary~\ref{cor:freeadjust}, which gives \eqref{eq:largeupper} of
Section~\ref{sec:transfercuts}) and to two functors with different phase
shifts (Corollary~\ref{cor:pairadjust}). The completeness hypothesis is
supplied by Section~\ref{sec:largelength}.}

With real-valued lengths a sequence of strict improvements of a cut may
never terminate; we prove attainment using both increasing and decreasing
sequences.

\subsection{The optimization problem}\label{c07:optimization}

\sectionopening{In this subsection, we state the hypotheses
\eqref{eq:thinprojection} and \eqref{eq:optwindow}, define wide triangles
and the low and high classes, and prove their orthogonality and the
replacement of wide triangles by eligible ones
(Lemma~\ref{lem:wideperp}). These are used in
Subsections~\ref{c07:attainment} and~\ref{c07:nesting}.}

Let $\rho$ be a slicing of an essentially small
triangulated category, $Z$ an additive complex charge (no sector condition yet)
and $\mu$ a finite nonnegative isomorphism invariant,
positive on nonzero objects, zero at zero, invariant under
translation and subadditive on triangles. Require the
following completeness property. For a sequence
$E_n\to E_{n+1}$ with common $\rho$-phase bounds and
summable $\mu$ of the transition cones there is an object
$E_\infty$ with compatible maps from the $E_n$, such
that the $\mu$ of their cones tends to zero. Every
compatible family $E_n\to V$ factors through these maps.
Impose also the dual assertion for maps $E_{n+1}\to E_n$.
There is no uniqueness requirement. These are the
conclusions of Proposition~\ref{prop:convergence} for
$\nu$, and they persist for any comparable $\mu$
bounded above and below by positive multiples of $\nu$.

For a fixed $0\le\phi<\pi/2$ suppose
\begin{align}
   |Z(E)|&\le\mu(E),\notag\\
   p_t(E)&\ge\cos(w+\phi)\,\mu(E)
      \quad\text{if } t-w<_\rho E\le_\rho t+w,\quad
                             0\le w\le\pi/2-\phi .
                                    \label{eq:thinprojection}
\end{align}
Write $p_t(E)=\Re(e^{-it}Z(E))$ as before and
$I_t(E)=\Im(e^{-it}Z(E))=p_{t+\pi/2}(E)$.
Here $I_t$ on objects is unrelated to the quantity $I$ of a map
measuring its kernel and cokernel.

For each $t$ require two classes $\mathcal P_t,\mathcal Q_t$,
numbers $\phi<\beta<\gamma<\pi/2$ and a real additive
function $r$ on triangles. These data may depend on $t$ and must satisfy
\begin{equation}\label{eq:optwindow}
\begin{split}
   \{A\le_\rho t+\beta\}
         &\subseteq\mathcal P_t\subseteq\{A\le_\rho t+\gamma\},\\
   \{B>_\rho t-\beta\}
         &\subseteq\mathcal Q_t\subseteq\{B>_\rho t-\gamma\},\\
            \mu(C)&\le r(C)\quad
                   \text{if }t-\gamma<_\rho C\le_\rho t+\gamma.
\end{split}
\end{equation}
Each class must be closed under extensions and under
the following limits. If arrows between $E_n$ in the
class and a fixed object $E$, in either direction, have
cones of $\mu$ tending to zero, then $E$ belongs to the
class. Here $r$ denotes an auxiliary additive
function, distinct from the restricted projections in
Section~\ref{sec:phasecuts}.

Fix $t$. Call a triangle $A\to E\to B$ wide at $t$
when
\[
                    A\le_\rho t+\pi/2,\qquad B>_\rho t-\pi/2.
\]
Define the two desired classes as follows.
\begin{itemize}
\item $E$ is low at $t$ if $E\le_\rho t+\pi/2$ and
$I_t(B)\le0$ for every wide triangle with middle term $E$.
\item $E$ is high at $t$ if $E>_\rho t-\pi/2$ and
$I_t(A)>0$ for every such triangle with $A\ne0$.
\end{itemize}
For any $\phi<\lambda<\pi/2$ we have
\begin{equation}\label{eq:closetophase}
   E\text{ low }\ \Longrightarrow\ E\le_\rho t+\lambda,
   \qquad
   E\text{ high }\ \Longrightarrow\ E>_\rho t-\lambda .
\end{equation}
Indeed let $\phi\le\lambda<\pi/2$. The two projections
in \eqref{eq:thinprojection} at $t\pm\pi/2$ with radius
$\pi/2-\lambda$ give
\[
\begin{aligned}
 I_t(U)&\ge\sin(\lambda-\phi)\mu(U)
    &&(t+\lambda<_\rho U\le_\rho t+\pi/2),\\
 -I_t(V)&\ge\sin(\lambda-\phi)\mu(V)
    &&(t-\pi/2<_\rho V\le_\rho t-\lambda).
\end{aligned}
\]
Here $p_{t-\pi/2}=-I_t$. For a low object take $U$ to
be its upper piece at $t+\lambda$, and for a high object
take $V$ to be its lower piece at $t-\lambda$. Both cuts
are wide. For $\lambda>\phi$ the low inequality forces
$U=0$. The strict inequality for nonzero lower pieces of a high
object forces $V=0$ even at $\lambda=\phi$. Thus high
objects satisfy the sharper bound $E>_\rho t-\phi$.

\begin{lemma}\label{lem:wideperp}
A low object at $t$ is left orthogonal to every high
object at $t$. Every wide triangle $A\to E\to B$ admits
a replacement $A'\to E\to B'$ with $A'\in\mathcal P_t$,
$B'\in\mathcal Q_t$ and $I_t(A')\le I_t(A)$. If equality
holds we may take the original triangle.
\end{lemma}
\begin{proof}
For a map $f:L\to H$ from a low to a high object, let
$K$ be its fibre. Cut $K$ at $t+\pi/2$ in $\rho$ into
$K_-,K_+$. The cone $J$ of $K_-\to K\to L$ gives
triangles
\[
                 K_-\to L\to J,\qquad J\to H\to K_+[1]
\]
through which $f$ factors, by \eqref{eq:trianglechain}.
Rotate to $L\to J\to K_-[1]$ and $K_+\to J\to H$.
Extension closure gives $J\le_\rho t+\pi/2$ and
$J>_\rho t-\pi/2$, respectively. Also $K_+[1]>_\rho
t-\pi/2$ since translation lowers phases by $\pi$.
Thus the two displayed triangles are wide. The first
gives $I_t(J)\le0$, whereas the second gives $I_t(J)>0$
if $J\ne0$. Hence $J=0$ and $f=0$.

For the second assertion take the $\rho$-cut of $A$ at
$t+\beta$, with pieces $A_-,A_+$. The triangle
$A_-\to E\to W$ obtained by composition has
$A_+\to W\to B$, so $W>_\rho t-\pi/2$. Cut $W$ at
$t-\beta$ into $W_-,W_+$. The triangle
$A'\to E\to W_+$ has $A_-\to A'\to W_-$ by
\eqref{eq:trianglechain}. This gives the required classes,
and
\[
                I_t(A')=I_t(A)-I_t(A_+)+I_t(W_-).
\]
Apply the two projection bounds with $\lambda=\beta$ to
$U=A_+$ and $V=W_-$. We obtain
\[
 I_t(A)-I_t(A')\ge
 \sin(\beta-\phi)\bigl(\mu(A_+)+\mu(W_-)\bigr).
\]
Thus equality of the two objective values forces both
pieces to vanish. Then $A\simeq A_-$ and $B\simeq W\simeq W_+$,
so the original triangle already satisfies the required bounds.
\end{proof}

\subsection{Attainment of the optimum}\label{c07:attainment}

\sectionopening{In this subsection, we prove that chains of eligible
triangles have bounds (Lemma~\ref{c07:lem-chainbound}) and that every
object has a cut with low left term and high right term
(Lemma~\ref{lem:optcut}), using Lemma~\ref{lem:wideperp} and the
completeness hypothesis. Both are used in
Theorem~\ref{thm:phaseadjustment}.}

Call a triangle $A\to E\to B$ eligible if $A\in\mathcal P_t$
and $B\in\mathcal Q_t$. The ordinary cut at $t$ is
eligible, and all eligible triangles are wide. Order their
isomorphism classes with fixed middle term by factorization
over $E$ on the left terms. A comparison $A\to A'$ over
$E$ is unique if it exists. Indeed the difference of two
such maps factors through $B'[-1]$ by exactness, and
\[
 A\le_\rho t+\gamma,\qquad
 B'[-1]>_\rho t-\gamma+\pi
\]
give $\operatorname{Hom}(A,B'[-1])=0$. Thus comparisons
in both directions are inverse, and the resulting
isomorphism extends to the triangles. For a comparison
with cone $C$, \eqref{eq:trianglechain} gives
\[
                     A\to A'\to C,\qquad C\to B\to B'.
\]
Rotating gives $A'\to C\to A[1]$ and $B'[-1]\to C\to B$.
Hence $t-\gamma<_\rho C\le_\rho t+\gamma$ by extension closure,
and
\begin{equation}\label{eq:optchange}
        |I_t(A')-I_t(A)|\le\mu(C)\le r(A')-r(A).
\end{equation}
Every eligible left term factors through
$E_{\le_\rho t+\gamma}$, and $E_{\le_\rho t-\gamma}$
factors through that term, by orthogonality. The same
estimate applies to these comparisons, since both
ordinary cut triangles satisfy the outer bounds of
\eqref{eq:optwindow}. Thus both $r(A)$ and $I_t(A)$
are bounded above and below for this fixed $E$.

\begin{lemma}\label{c07:lem-chainbound}
Every increasing chain $(A_n\to E\to B_n)_{n\in\mathbf N}$ of eligible
triangles has an eligible upper bound $A_\infty\to E\to B_\infty$ with
$I_t(A_\infty)=\lim_n I_t(A_n)$. Every decreasing chain has an
eligible lower bound with this property. In both cases,
writing $u_i$ for the consecutive comparisons and $v_n$
for the comparison with the bound on left terms, we have
\[
 |I_t(A_\infty)-I_t(A_n)|\le\mu(C(v_n))
 \le\sum_{i\ge n}\mu(C(u_i))
 \le\big|\lim_m r(A_m)-r(A_n)\big|.
\]
\end{lemma}
\begin{proof}
Write $f_n:A_n\to E$ for the given arrows. Fix $a<_\rho E$.
The rotation $B_n[-1]\to A_n\to E$ gives common bounds
\[
 \min(a,t-\gamma+\pi)<_\rho A_n\le_\rho t+\gamma .
\]
By \eqref{eq:optchange}, $r(A_n)$ is bounded and monotone,
and $\mu(C(u_i))\le |r(A_{i+1})-r(A_i)|$. Summing and
telescoping proves the last bound and summability.

For an increasing chain, completeness gives compatible
$v_n:A_n\to A_\infty$ and extends the $f_n$ to a map
$f_\infty:A_\infty\to E$. For a decreasing chain take
the compatible $v_n:A_\infty\to A_n$ given by inverse
completeness. Now $f_nv_n=f_nu_nv_{n+1}=f_{n+1}v_{n+1}$,
so their common value defines $f_\infty$. In both cases
$\mu(C(v_n))\to0$. Complete $f_\infty$ to a triangle
with right term $B_\infty$. The comparison triangles
above give $B_n\to B_\infty$ in the increasing case and
$B_\infty\to B_n$ in the decreasing case, with cone
$C(v_n)[1]$. Translation invariance and limit closure
therefore give $A_\infty\in\mathcal P_t$ and
$B_\infty\in\mathcal Q_t$.

For $m>n$, compatibility expresses $v_n$ as a composite
of $v_m$ and the intervening $u_i$, in the order dictated
by the arrows. Repeated use of \eqref{eq:trianglechain}
and subadditivity yields
\[
 \mu(C(v_n))\le\mu(C(v_m))+\sum_{i=n}^{m-1}\mu(C(u_i)).
\]
Let $m\to\infty$. The first inequality of the lemma follows
by additivity of $I_t$ and $|Z|\le\mu$. No continuity
of $r$ at the bound is needed.
\end{proof}

\begin{lemma}\label{lem:optcut}
For every $E$ there is a triangle $A\to E\to B$ with
$A$ low and $B$ high at $t$.
It can be chosen as the greatest minimizer of $I_t(A)$
among wide triangles with middle term $E$, ordered by
factorization over $E$.
\end{lemma}
\begin{proof}
\proofstep{Extremal chains} Fix either the given order on
eligible triangles or its reverse. Write $\preceq$ for
the chosen order, $q=r$ in the first case and $q=-r$
in the second. Evaluate $q$ and $I_t$ on left terms.
Starting at any eligible triangle $T_0$, put
\[
 \mathcal U_n=\{T:T_n\preceq T,\ I_t(T)\le I_t(T_n)\}.
\]
This set contains $T_n$ and $q$ is bounded above on it.
Choose $T_{n+1}\in\mathcal U_n$ with
$q(T_{n+1})\ge\sup_{\mathcal U_n}q-1/(n+1)$.
Lemma~\ref{c07:lem-chainbound} gives a bound $T_*$ above
all $T_n$ in the chosen order, with
$I_t(T_*)=\lim I_t(T_n)\le I_t(T_n)$ for every $n$.
If $T_*\preceq T$ and $I_t(T)\le I_t(T_*)$, then
$T\in\mathcal U_n$ for every $n$. Monotonicity gives
\[
 q(T_*)\le q(T)\le q(T_{n+1})+1/(n+1)
                  \le q(T_*)+1/(n+1).
\]
Thus $q(T)=q(T_*)$. By \eqref{eq:optchange} the comparison
cone has zero $\mu$, so the comparison is an isomorphism.

\proofstep{Upward improvement} Use the given order and
write $T_*=(A\to E\to B)$.
At this point $B$ is high. Otherwise some wide triangle
$X\to B\to Y$ has $X\ne0$ and $I_t(X)\le0$. By
Lemma~\ref{lem:wideperp} we may make this triangle
eligible with $X$ still nonzero. Indeed in case of
strict improvement the new $I_t(X)$ is negative.
For the fibre $D$ of $E\to B\to Y$ the octahedral
axiom gives $A\to D\to X$. Thus $D\to E\to Y$ is
eligible by extension closure of $\mathcal P_t$, and
$I_t(D)=I_t(A)+I_t(X)\le I_t(A)$. Its comparison cone
$X$ is nonzero, a contradiction.

\proofstep{Downward improvement} Now use the reverse order
starting from any eligible triangle. The resulting $A$ is low. Otherwise some
wide $X\to A\to Y$ has $I_t(Y)>0$. Its replacement can
be taken eligible with $I_t(X)<I_t(A)$. Then $X\to A\to E$
gives a strict improvement, eligible since its cone is
in a triangle $Y\to C(X\to E)\to B$ and $\mathcal Q_t$ is
extension closed. Thus either operation, separately,
can be performed with no increase in the objective.

\proofstep{Attainment of the infimum} We prove that the infimum over
all eligible triangles is attained. Start with one having a low left term $A$.
In particular $A$ is left orthogonal to all high objects.
Given any eligible triangle with this orthogonality, we can enlarge $A$
to do at least as well as any other eligible triangle.
Indeed first improve the other triangle upwards so its
right term $B'$ is high. Then $A\to E$ lifts to its
left term $A'$. Put $C=C(A\to A')$. We have
$C\in\mathcal P_t$ since $A'\to C\to A[1]$ is a
triangle and $A[1]\le_\rho t+\gamma-\pi\le t+\beta$.
Apply the downward improvement to $C\to C\to0$. We get
an eligible $X\to C\to Y$ with $X$ low and
$I_t(X)\le I_t(C)$. The triangle $C\to B\to B'$
and the map $X\to C$ give a triangle $X\to B\to W$
with $Y\to W\to B'$ by \eqref{eq:trianglechain}.
In particular $W\in\mathcal Q_t$. Let $\widetilde A$
be the fibre of $E\to B\to W$. Then
$A\to\widetilde A\to X$ exhibits an eligible enlargement,
still left orthogonal to highs by exactness, and
\[
       I_t(\widetilde A)=I_t(A)+I_t(X)
                 \le I_t(A)+I_t(C)= I_t(A').
\]
Let $m$ be the finite infimum over eligible triangles.
At step $n\ge0$ choose a competitor of value below
$m+1/(n+1)$. The construction gives an increasing chain
with $m\le I_t(A_{n+1})<m+1/(n+1)$. Lemma~\ref{c07:lem-chainbound}
gives an eligible upper bound of value $m$. Only the
finite steps require orthogonality to the high objects.

\proofstep{Greatest minimizer} Lemma~\ref{lem:wideperp}
shows that every wide triangle has value at least $m$
and that equality forces eligibility. Every minimizer
has low left term, since otherwise the strict downward
improvement above contradicts minimality. Apply upward
improvement to the bound just constructed. The result
$A_*\to E\to B_*$ still minimizes and has high right
term. For any minimizer $A\to E\to B$, Lemma~\ref{lem:wideperp}
gives $\operatorname{Hom}(A,B_*)=0$. Exactness therefore
lifts $A\to E$ through $A_*\to E$, as required.
\end{proof}

\subsection{Nesting, sectors and mass}\label{c07:nesting}

\sectionopening{In this subsection, we prove that the low and high classes
form a slicing $\sigma$ with central charge $Z$, satisfying the sector
condition, \eqref{eq:adjustdistance} and \eqref{eq:adjustmass}
(Theorem~\ref{thm:phaseadjustment}), using Lemmas~\ref{lem:wideperp}
and~\ref{lem:optcut}. The theorem is applied in
Subsections~\ref{c07:afteradjunction} and~\ref{c07:twofunctors}.}

\begin{theorem}\label{thm:phaseadjustment}
With \eqref{eq:thinprojection}, \eqref{eq:optwindow}
and the completeness and closure hypotheses above,
the low and high classes at each $t$ are respectively
the lower and upper classes of a slicing $\sigma$ with
central charge $Z$ satisfying the sector condition.
Moreover
\begin{align}
   E\le_\rho t-\phi &\ \Longrightarrow\ E\le_\sigma t
          \ \Longrightarrow\ E\le_\rho t+\lambda
                       &&(\lambda>\phi),\label{eq:adjustdistance}\\
   \mu(E)\cos\phi &\le m_\sigma(E). \label{eq:adjustmass}
\end{align}
The upper bounds dual to \eqref{eq:adjustdistance}
follow by orthogonality.
\end{theorem}
\begin{proof}
\proofstep{Orthogonality} For a fixed $t$ the two classes are mutual
orthogonals
by Lemmas~\ref{lem:wideperp} and~\ref{lem:optcut}.
To check the converse inclusions, in the cut triangle
$A\to E\to B$ we have
$\operatorname{Hom}(A[1],B)=0$ by the wide bounds and
$\rho$-orthogonality. If $E$ is left orthogonal to
all highs, exactness forces $B=0$. If it is right
orthogonal to all lows, it forces $A=0$. Consequently
each class is extension closed. Translation by $[1]$
carries the classes at $t+\pi$ to those at $t$ by
the definitions and $Z(E[1])=-Z(E)$.

\proofstep{Proof of \eqref{eq:adjustdistance}} The second implication
of \eqref{eq:adjustdistance} is
\eqref{eq:closetophase} and monotonicity in $\rho$.
For the first, every high object at $t$ lies strictly
above $t-\phi$ in $\rho$ by the endpoint argument after
\eqref{eq:closetophase}. Thus $E\le_\rho t-\phi$ makes $E$
left orthogonal to all highs, hence low at $t$. Conversely,
an object above $t+\lambda$ in $\rho$ is right orthogonal
to all lows at $t$, hence high. The phase bounds for
$\rho$ therefore supply both bounds for the new cuts.

\proofstep{A projection estimate} Suppose $E$ is high at $t$.
For any $-\pi/2<b<\pi/2$, put $F=E_{\le_\rho t+b}$.
We claim
\begin{equation}\label{eq:tangentsum}
          \mu(F)\cos\phi\le p_t(F)+\tan b\,I_t(F)
                          =p_{t+b}(F)/\cos b .
\end{equation}
Choose $-\pi/2<a<\min(b,-\phi)$, so $E_{\le_\rho t+a}=0$.
Partition $[a,b]$ at $a=s_0<\cdots<s_n=b$ with mesh
$h<\pi/2-\phi$. Use the $\rho$-slices $E_j$ for
$(t+s_{j-1},t+s_j]$. By Lemma~\ref{c07:lem-nesting}
their successive extensions give the lower cuts of $E$,
ending at $F$. In particular
\[
 S_j=\sum_{k=1}^j I_t(E_k)=I_t(E_{\le_\rho t+s_j})\ge0.
\]
Indeed the cut of $E$ at $t+s_j$ is wide, so the high
condition applies directly to its left term. We need
no high condition on $F$ or on the individual slices.
By \eqref{eq:thinprojection} at $t+s_j$ with radius $h$,
\[
     \cos(h+\phi)\mu(E_j)
       \le \cos s_j\,\big(p_t(E_j)+\tan s_j\,I_t(E_j)\big).
\]
The bracket is nonnegative because the left side is
nonnegative and $\cos s_j>0$. Replacing $\cos s_j$ by
one therefore preserves the inequality. Since tangent
is increasing and $S_0=0$, summation by parts gives
\[
  \sum_{j=1}^n\tan s_j\,I_t(E_j)
     =\tan b\,I_t(F)
      -\sum_{j=1}^{n-1}(\tan s_{j+1}-\tan s_j)S_j
     \le\tan b\,I_t(F).
\]
Sum the slice estimates, use $\mu(F)\le\sum_j\mu(E_j)$
and let $h\downarrow0$. This proves \eqref{eq:tangentsum}.
In particular we may take $F=E$ whenever $E\le_\rho t+b$.

\proofstep{Nesting} Put $g=(\pi/2-\phi)/4$ and $\lambda=\phi+2g$.
For a nonzero $E$ high at $t$ and low at $s$ with
$|s-t|\le g$, \eqref{eq:closetophase} applied with
$\phi+g$ gives $E\le_\rho t+\lambda$ and
$E>_\rho s-\pi/2$. The trivial triangles with left
term $E$ at $t$ and right term $E$ at $s$ are wide.
Thus $I_t(E)>0$ and $I_s(E)\le0$. Choose the argument
of $Z(E)$ in $(t,t+\pi)$. Estimate \eqref{eq:tangentsum}
with $b=\lambda$ gives $p_{t+\lambda}(E)>0$.
Thus the argument is less than
$t+\lambda+\pi/2=t+\pi-2g<s+\pi$.
Since it is greater than $s-\pi$, it must be at most
$s$. In particular such a nonzero intersection is
impossible when $s\le t$.

Now if $E$ is low at $s$ and $s\le t\le s+g$, take its
cut $A\to E\to B$ at $t$. We have
$A[1]\le_\rho t+\phi+g-\pi\le s-\phi$, so $A[1]$
is low at $s$ by \eqref{eq:adjustdistance}. Thus $B$
is also low at $s$ by rotation and extension closure.
Being high at $t$, it must vanish. This gives nesting
for this step and hence for any number of steps.
We have proved all slicing axioms.

\proofstep{The sector condition} The same intersection argument gives
the sector condition
on intervals of width at most $g$. For a longer interval
of width at most $\pi$, subdivide and sum the charges
on the resulting $\sigma$-slices. The nonzero ones all
have arguments in the original half-open interval. A
finite nonempty set of such arguments has spread strictly
less than $\pi$. Projecting onto the bisector of the
extreme rays gives a positive result, and the sum lies
between the extreme rays by the two bounding half-planes.
At least one slice is nonzero when the object is nonzero,
which proves the sector condition.

\proofstep{The mass bound} Subdivide an interval bounding $E$ in
$\sigma$
into intervals of lengths at most $h<g$. For each slice
$W$ starting at $t$ we have $W$ high at $t$ and
$W\le_\rho t+h+\phi+g\le t+\lambda$ by
\eqref{eq:adjustdistance}. Its charge has argument in
$(t,t+h]$ when nonzero, so $I_t(W)\le h|Z(W)|$.
Formula \eqref{eq:tangentsum} with $b=\lambda$ gives
\[
          \mu(W)\cos\phi\le (1+h\tan\lambda)|Z(W)|.
\]
Sum and let $h\to0$, using subadditivity of $\mu$ and
the definition of $m_\sigma$.
\end{proof}

\subsection{The adjustment after an adjunction}\label{c07:afteradjunction}

\sectionopening{In this subsection, we verify the closure hypotheses of
\eqref{eq:optwindow} for classes defined by a slicing with central charge
(Lemma~\ref{c07:lem-closedtails}) and apply
Theorem~\ref{thm:phaseadjustment} to the slicing $\rho$ of
Corollary~\ref{cor:roughslicing} (Corollary~\ref{cor:freeadjust}). This
gives \eqref{eq:largeupper} of Section~\ref{sec:transfercuts} from
\eqref{eq:sectionupper}.}

We verify the auxiliary hypotheses instead of presupposing
closedness of an arbitrary slicing.

\begin{lemma}\label{c07:lem-closedtails}
Let $\tau$ be a slicing with central charge satisfying the sector
condition. Each of the classes
\begin{equation}\label{eq:closedtails}
     V\le_\tau a,\qquad
     V>_\tau b\ \text{for every }b<a
\end{equation}
is closed under extensions and under limits in the
sense of \eqref{eq:optwindow}, with $\mu=m_\tau$.
More precisely, let $U$ belong to the first or second class,
and let $C$ be the cone of a map between $U$ and $V$ in either
direction. For $0<\epsilon\le\pi$ put
\[
 T_+=V_{>a+\epsilon},\qquad T_-=V_{\le a-\epsilon}.
\]
For the first class use the plus sign and for the second
the minus sign. Then
\[
 m_\tau(T_\pm)\le
 \bigl(1+\tfrac12\cot(\epsilon/2)\bigr)m_\tau(C).
\]
\end{lemma}
\begin{proof}
Extension closure follows from that of the individual
cut classes and passage to intersections. Write $m=m_\tau$,
$d_\pm=a\pm\pi/2$, $c=\cot(\epsilon/2)\ge0$ and put
\[
 L_\pm(X)=c\,r_{d_\pm}(X)+
         \int_0^\infty r_{d_\pm\pm u}(X)\,du .
\]
For the first class $r_\alpha(U)=0$ when $\alpha>a+\pi/2$.
For the second it vanishes when $\alpha<a-\pi/2$, since
one can take $\alpha+\pi/2<b<a$ and $U>_\tau b$.
Continuity gives vanishing at the respective endpoints,
so $L_\pm(U)=0$. For a map $U\to V$ put $D=C$ and for
$V\to U$ put $D=C[-1]$. By Lemma~\ref{lem:trianglerank}
and rotation, $r_\alpha(V)\le r_\alpha(U)+r_\alpha(D)$.
Hence \eqref{eq:intmass} gives
\[
 L_\pm(V)\le L_\pm(D)\le(c+2)m(C).
\]

By cut additivity and nonnegativity $L_\pm(V)\ge L_\pm(T_\pm)$.
Apply \eqref{eq:phaseintegration} to this last object,
using a bounding interval in the indicated tail. The tagged
sums converge uniformly and have common compact support
in the projection variable since $k$ has compact support.
Thus we may integrate them term by term and pass to the limit.
A tag $a\pm x$ with $x\ge\epsilon$ contributes its slice
mass times the weight
\[
 c\,k(x-\pi/2)+\int_0^\infty k(x-\pi/2-u)\,du
 =\begin{cases}
  c\sin x+1-\cos x,&\epsilon\le x\le\pi,\\
  2,&x>\pi .
 \end{cases}
\]
Here we used evenness of $k$ for the minus sign. In the
first range the excess over two is
$\sin x\bigl(c-\cot(x/2)\bigr)\ge0$. Summing gives
$2m(T_\pm)\le L_\pm(T_\pm)$, proving the estimate.

Even if the endpoints $a_n$ for the approximants tend to $a$,
the fixed tails at $a\pm\epsilon$ have zero mass in the limit.
Indeed for large $n$ these tails of $V$ lie within those
at $a_n\pm\epsilon/2$, whose masses tend to zero by the
estimate and the hypothesis on the comparison cones.
By positivity both fixed tails vanish for their respective
classes. In the second case this gives $V>_\tau b$ for
every $b<a$. In the first case $V\le_\tau a+\epsilon$
for every small $\epsilon>0$. If $V_{>a}$ were nonzero,
its fixed charge would have an argument in $(a,a+\epsilon]$
modulo $2\pi$ for every such $\epsilon$, contrary to the
open left endpoint. Thus $V\le_\tau a$.
\end{proof}

\begin{corollary}\label{cor:freeadjust}
Under the hypotheses of Section~\ref{sec:roughcuts}
work in a universe in which the finite source is essentially
small. Assume also $0\le\epsilon\le1/10$, and completeness in the
sense of this section for $\rho$ with $\mu(E)=m_\tau(UE)$.
Then $\mathcal D$ has a slicing $\sigma$ with central
charge $Z_\tau U$ satisfying the sector condition,
\eqref{eq:adjustdistance} with $\phi=\epsilon$, and
\begin{align}
 E\le_\sigma t&\ \Longrightarrow\ UE\le_\tau t+\epsilon,
            & E>_\sigma t&\ \Longrightarrow\ UE>_\tau t-\epsilon,
                                                \label{eq:freeangles}\\
                  \mu(E)\cos(\epsilon/2)&\le m_\sigma(E)\le\mu(E).
                                                \label{eq:freemass}
\end{align}
In particular, with $\epsilon=\varepsilon/16$ as in
the finite range of Section~\ref{sec:transfercuts},
\eqref{eq:sectionupper} implies the existence of
\eqref{eq:largeupper}.
\end{corollary}
\begin{proof}
\proofstep{Centering the charge} Put $\delta=\epsilon/2$ and
$Z'(E)=e^{-i\delta}Z_\tau(UE)$. Exactness, detection of zero
objects and Lemma~\ref{lem:trianglerank} give additivity of
$Z'$ and the required properties of $\mu$, including
$|Z'(E)|\le\mu(E)$ by the definition of mass. The one-sided
error in \eqref{eq:roughabove}--\eqref{eq:roughbelow} gives
\[
 t-w<_\rho E\le_\rho t+w
 \quad\Longrightarrow\quad
 (t+\delta)-(w+\delta)<_\tau UE\le_\tau(t+\delta)+(w+\delta).
\]
For $w+\delta\le\pi/2$ every tag in this target interval
projects onto the ray of angle $t+\delta$ with cosine at
least $\cos(w+\delta)$. Thus \eqref{eq:phaseintegration}
gives \eqref{eq:thinprojection} for $Z'$ with $\phi=\delta$.

For \eqref{eq:optwindow} take $\beta=1/5$, $\gamma=3/5$ and
$r(E)=2\Re(e^{-it}Z'(E))$. Use the classes
\[
 \mathcal P_t=\{E:UE\le_\tau t+2/5\},\qquad
 \mathcal Q_t=\{E:UE>_\tau b\text{ for all }b<t-2/5\}.
\]
They are closed by Lemma~\ref{c07:lem-closedtails} and
exactness of $U$. For the first class the inner inclusion
uses $1/5+\epsilon\le2/5$, and the outer one uses
$UE\le_\tau t+2/5\Rightarrow E\le_\rho t+2/5$.
For the second class use \eqref{eq:roughabove} in both
directions, taking $b=t-1/2$ for the outer inclusion.
The rank inequality follows since
$\cos(3/5+\delta)\ge1-(3/5+\delta)^2/2>1/2$.

\proofstep{Restoring the phases} Apply Theorem~\ref{thm:phaseadjustment}
to obtain $\sigma'$ with charge $Z'$. Define the cuts of
$\sigma$ at $t$ to be those of $\sigma'$ at $t-\delta$.
This translates every phase by $\delta$, so the sector
condition holds with charge $e^{i\delta}Z'=Z_\tau U$.
Partition sums correspond by translation, giving
$m_\sigma=m_{\sigma'}$. By \eqref{eq:adjustdistance}
for $\sigma'$ we have, for every $\eta>0$,
\[
 E\le_\rho t-\epsilon\ \Longrightarrow\
 E\le_\sigma t\ \Longrightarrow\ E\le_\rho t+\eta ,
\]
using $\lambda=\delta+\eta$. This implies the asserted
distance estimate. For a low object the last bound gives
$UE\le_\tau t+\epsilon+\eta$ for every $\eta>0$, hence
$UE\le_\tau t+\epsilon$ by the endpoint argument in
Lemma~\ref{c07:lem-closedtails}. For a high object the
first implication gives $E>_\rho t-\epsilon$ by orthogonality,
so \eqref{eq:roughabove} proves the other half of
\eqref{eq:freeangles}. The lower mass bound is
\eqref{eq:adjustmass} for $\sigma'$. For the upper bound
use Lemma~\ref{lem:projectcompare} with $d=\epsilon$.
Its proof uses only $d<\pi$ to keep the two exterior
projections nonpositive and the shifted terms outside the
projection interval. At $\epsilon=0$ both masses agree
and the cuts coincide with those of $\rho$ by
\eqref{eq:roughabove} and orthogonality.
When $\epsilon=\varepsilon/16$,
Proposition~\ref{c07:prop-largeupper} applies with $d=\varepsilon/8$,
by \eqref{eq:freeangles} and $2d+\epsilon=5\varepsilon/16<\pi-3$.
\end{proof}

For example, the completeness assumption in
Corollary~\ref{cor:freeadjust} follows when both large
categories admit countable products and the target category
has finite telescopes in both directions with comparison
cones tending to zero in mass for phase-bounded
sequences with summable transition cone masses. Indeed
take the telescope or the corresponding fibre in the
large source. The functor $U$ preserves countable sums by
hypothesis and products by adjunction, since maps from $Y$
into the image of a product are families of maps from $FY$
to the factors. Thus the image under $U$ is the corresponding
one in the target, with the defining maps. The bounds
on phases transfer by \eqref{eq:roughabove} and
\eqref{eq:roughbelow}. Finiteness follows by reflection,
the bounds on the cones follow by definition of $\mu$,
and the factorization statements hold by exactness.
This applies to Proposition~\ref{prop:convergence} or
Corollary~\ref{cor:quotconverge} when total cohomology
length and mass are comparable in both directions.

\subsection{Combining two functors}\label{c07:twofunctors}

\sectionopening{In this subsection, we apply
Theorem~\ref{thm:phaseadjustment} to a slicing detected by two exact
functors, with the central charge $\sum_j a_je^{i\alpha_j}Z_\tau U_j$
(Corollary~\ref{cor:pairadjust}), using
Lemma~\ref{c07:lem-closedtails}.}

Suppose $U_0,U_1$ are exact functors into a category
with phase data $\tau$. Work in a universe in which the source
is essentially small. Suppose the source has a slicing
$\rho_0$ detected by the pair, in the sense that
\begin{equation}\label{eq:jointphases}
 \begin{split}
    E\le_{\rho_0}t&\quad\Longleftrightarrow\quad
                   U_j E\le_\tau t\quad(j=0,1),\\
    E>_{\rho_0}t&\quad\Longleftrightarrow\quad
                   U_j E>_\tau t\quad(j=0,1).
 \end{split}
\end{equation}
The pair then detects zero objects, and each functor
carries the cuts in $\rho_0$ to the corresponding ones
in $\tau$ by uniqueness. Assume completeness for
$\rho_0$ and the sum of the two image masses.
Choose
\[
 a_0,a_1>0,\qquad \alpha_0\le\alpha_1<\alpha_0+\pi,\qquad
 u=\tfrac12(\alpha_0+\alpha_1),\quad
 \phi=\tfrac12(\alpha_1-\alpha_0).
\]
\begin{corollary}\label{cor:pairadjust}
There is a slicing $\sigma$ with central charge
and size function
\[
 Z(E)=\sum_{j=0}^1 a_j e^{i\alpha_j} Z_\tau(U_j E),
   \qquad \mu(E)=\sum_{j=0}^1 a_j m_\tau(U_j E)
\]
such that the sector condition holds and
\begin{align}
 \big(\forall j,\ U_j E\le_\tau t-\alpha_j\big)
      &\Longrightarrow E\le_\sigma t
            \Longrightarrow
                 \big(\forall j,\ U_j E\le_\tau t-\alpha_0\big),
                                                     \label{eq:pairadjustlow}\\
 \big(\forall j,\ U_j E>_\tau t-\alpha_j\big)
      &\Longrightarrow E>_\sigma t
            \Longrightarrow
                 \big(\forall j,\ U_j E>_\tau t-\alpha_1\big),
                                                     \label{eq:pairhigh}\\
             \mu(E)\cos\phi&\le m_\sigma(E)\le\mu(E).
                                                     \label{eq:pairmass}
\end{align}
In particular completeness holds for $\sigma,m_\sigma$.

More generally the conclusions hold for a finite family
indexed by $J\supseteq\{0,1\}$, with $a_j>0$ and
$\alpha_0\le\alpha_j\le\alpha_1$ for every $j$. In this
case take all sums and simultaneous image conditions over
$J$, including those in \eqref{eq:jointphases} and the
completeness hypothesis. Only joint detection by the full
family is required. Moreover for every real $v$,
\[
 r^\sigma_v(E)\le\sum_{j\in J}a_j r^\tau_{v-\alpha_j}(U_j E).
\]
\end{corollary}

\begin{proof}
\proofstep{The hypotheses of Theorem~\ref{thm:phaseadjustment}} Use
$\rho$ given by increasing all $\rho_0$ phases by
$u$, so the cut at $t$ is the old one at $t-u$.
Bounds in $\rho$ of radius $w$ about $t$ give bounds
of radius $w$ about $t-u$ for all images. After
rotating by $\alpha_j$ the phases are within $w+\phi$
of $t$. This proves \eqref{eq:thinprojection} by
\eqref{eq:phaseintegration}. The other hypotheses on
$\mu$ follow from joint detection, exactness and
comparability to the unweighted sum.

Choose $\phi<\beta<\lambda<\gamma<\pi/2$. For
$\mathcal P_t$ require all images below $t-u+\lambda$,
and for $\mathcal Q_t$ require all above every
$b<t-u-\lambda$. These classes are closed by
Lemma~\ref{c07:lem-closedtails}, since $\mu$ controls each
image mass. The inclusions in \eqref{eq:optwindow}
follow from \eqref{eq:jointphases}. For its last condition
take the additive function
\[
             r(E)=\frac1{\cos\gamma}
                     \sum_{j\in J} a_j p^\tau_{t-u}(U_j E).
\]
Here we project the image charges before the separate
rotations. For an object in the stated interval
\eqref{eq:phaseintegration} gives $r(E)\ge\mu(E)$.
Theorem~\ref{thm:phaseadjustment} now applies. The second
implications in \eqref{eq:pairadjustlow}--\eqref{eq:pairhigh}
follow from \eqref{eq:adjustdistance}, orthogonality
and \eqref{eq:jointphases}, taking the lower endpoint
limit for the images as in \eqref{eq:closedtails}.

\proofstep{The first implication in \eqref{eq:pairadjustlow}} The
given $E$ satisfies $E\le_\rho t+\phi$. For any wide
triangle $A\to E\to B$, the images of $B$ satisfy
\[
     t-u-\pi/2<_\tau U_j B\le_\tau t-\alpha_j .
\]
The upper bound follows from rotation since the images
of $A[1]$ are below $t-u-\pi/2$. After rotating by
$\alpha_j$ the phases therefore lie in $(t-\pi,t]$.
This gives $I_t(B)\le0$.

\proofstep{The first implication in \eqref{eq:pairhigh}} We
have $E>_\rho t-\phi$, and now
\[
       t-\alpha_j<_\tau U_j A\le_\tau t-u+\pi/2 .
\]
Indeed $U_j(B[-1])$ is above $t-u+\pi/2$. The rotated
charges of nonzero $U_j A$ have arguments strictly
between $t$ and $t+\pi$ by the sector condition in the
target. Thus $I_t(A)>0$ whenever $A\ne0$, as required.

\proofstep{Projection comparison} Translate the target phases by
$\alpha_j$ and its charge by the factor $e^{i\alpha_j}$,
writing $\tau_j$ for the resulting phase data. The second
implications of \eqref{eq:pairadjustlow} and \eqref{eq:pairhigh}
give
\[
 E\le_\sigma t\Rightarrow U_jE\le_{\tau_j}t+d,\qquad
 E>_\sigma t\Rightarrow U_jE>_{\tau_j}t-d,
 \qquad d=\alpha_1-\alpha_0<\pi .
\]
Only the weighted sum of the target charges is prescribed
on the source. We therefore give the projection argument
of Lemma~\ref{lem:projectcompare} before summing.

Set $l=v-\pi/2$, $b=v+\pi/2$ and $V=E_{(l,b]}$ in
$\sigma$. The phases of $U_jV$ in $\tau_j$ lie in
$(l-d,b+d]$. On $(l-d,l]$ and $(b,b+d]$ the cosine
relative to $v$ is nonpositive since $d<\pi$. Thus
$p^{\tau_j}_v(U_jV)\le r^{\tau_j}_v(U_jV)$ by
\eqref{eq:phaseintegration}. Apply $U_j$ to the triangles
\[
 E_{\le b}\to V\to E_{\le l}[1],\qquad
 E_{>b}[-1]\to E_{\le b}\to E .
\]
The shifted terms have image phases at most $l+d-\pi$
and strictly above $b-d+\pi$, respectively. Their
restricted projections vanish. Lemma~\ref{lem:trianglerank}
therefore gives
\[
 r^{\tau_j}_v(U_jV)\le r^{\tau_j}_v(U_j E_{\le b})
 \le r^{\tau_j}_v(U_j E)=r^\tau_{v-\alpha_j}(U_j E).
\]
Multiply by $a_j$ and sum, using
$r^\sigma_v(E)=p^\sigma_v(V)=\sum_{j\in J}a_j p^{\tau_j}_v(U_j V)$.
Integration by \eqref{eq:intmass} yields the upper mass
bound. The lower bound is \eqref{eq:adjustmass}.

\proofstep{Completeness} Put $M(E)=\sum_{j\in J}m_\tau(U_j E)$.
Then
\[
 (\min_j a_j)\cos\phi\, M(E)\le m_\sigma(E)
                     \le(\max_j a_j) M(E).
\]
The first constant is positive for every fixed family
under consideration. Common $\sigma$-bounds give common
$\rho_0$-bounds by \eqref{eq:pairadjustlow}--\eqref{eq:pairhigh}
and \eqref{eq:jointphases}. Thus summability of transition
cone masses transfers to $M$, and convergence to zero of
comparison cone masses transfers back to $m_\sigma$.
The same compatible maps and factorizations work in
both directions.
\end{proof}

\section{Stability for a product of projective lines}
\label{sec:kronecker}

\sectionopening{In this section, we construct the finite category
$\mathcal D_r$ of diagrams of complexes on the cube $B_r=\{0,1\}^r$
(Subsection~\ref{c08:diagram}), identify it with a localized category of
complexes of multigraded modules (Subsection~\ref{c08:polynomial},
Proposition~\ref{prop:cubeequivalence}), prove a rigidity lemma for
slicings (Subsection~\ref{c08:rigidity}, Lemma~\ref{lem:turnrigid}) and
construct a continuous family of slicings $\sigma_{\mathbf z}$ on
$\mathcal D_r$ (Subsection~\ref{c08:family},
Theorem~\ref{thm:lineslicing}). This gives a target for
Proposition~\ref{prop:window} satisfying its second and third hypotheses
(Corollary~\ref{cor:linewindow}); it is used in
Sections~\ref{sec:symadj} and~\ref{sec:discard}.}

The target uses only two adjacent degrees on each line and the two
coordinate maps between them. The comparison of section functors is a
separate question.

\subsection{The diagram category}\label{c08:diagram}

\sectionopening{In this subsection, we define the categories
$\widetilde{\mathcal D}_r\supseteq\mathcal D_r$ of diagrams over the
length $\ell$ of Section~\ref{sec:largelength}
(Lemma~\ref{c08:lem-serre}), and prove the presentation
\eqref{eq:quiverpresentation} (Lemma~\ref{c08:lem-quiver}), the slicing
induced from $\mathcal D_{r-1}$ (Lemma~\ref{c08:lem-joint}) and the
standard truncations (Lemma~\ref{c08:lem-stdtrunc}).}

Fix the ring and length of Section~\ref{sec:largelength}.

\begin{lemma}\label{c08:lem-serre}
Right modules $X$ with $\ell(X)=0$ form a Serre subcategory. The quotient
functor is exact and inverts maps with kernel and cokernel of length zero,
and $\ell$ descends to an additive function on the quotient.
The full subcategory where $\ell<\infty$ is equivalent
to the category of finite projective right modules.
Here finiteness concerns the numerical function $\ell$,
with no assumption of finite composition length.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:largelength}, zero length is
preserved by subobjects, quotients and extensions.
Thus \cite[Lemmas 12.10.2 and 12.10.6]{Stacks} give an
exact quotient functor $Q$ with precisely these modules
as its kernel. In the construction of the latter lemma
the denominators are the maps $s$ with kernel and cokernel
of length zero. By exactness and the kernel description
these are exactly the maps inverted by $Q$.

Write an arrow $QX\to QY$ as a fraction
$X\xleftarrow{s}W\xrightarrow{g}Y$ with $s$ a denominator,
using \cite[Definition 4.27.12 and Lemma 4.27.19]{Stacks}.
We have $\ell(X)=\ell(\operatorname{im}s)=\ell(W)$.
If the arrow is invertible then $g$ is also a denominator,
so $\ell(X)=\ell(Y)$. Thus $\ell(QX)=\ell(X)$ is well
defined on isomorphism classes. For a general arrow $f$
represented by this fraction, its kernel and image are
isomorphic to $Q(\ker g)$ and $Q(\operatorname{im}g)$
by exactness. Consequently
\[
 \ell(QX)=\ell(W)=\ell(\ker g)+\ell(\operatorname{im}g)
         =\ell(\ker f)+\ell(\operatorname{im}f).
\]
Taking $f$ to be an epimorphism proves additivity even
at infinite length, since no subtraction is involved.

If $Y=P$ is finite projective, $g$ kills $\ker s$,
since its image there has zero length and
Lemma~\ref{lem:projectiveinjective} excludes nonzero
such submodules of $P$. The induced map on
$\operatorname{im}s$ extends to $h:X\to P$ by injectivity.
The extension is unique since every map from
$\operatorname{coker}s$ to $P$ vanishes for the same
reason. Thus the fraction equals $Qh$. If $Qh=0$,
exactness gives $\ell(\operatorname{im}h)=0$, so $h=0$.
This proves full faithfulness on finite projectives.
Lemma~\ref{c07:lem-moduleapprox} supplies a denominator
from any module of finite numerical length to such a
projective, proving essential surjectivity.
\end{proof}

For cohomology we use this Serre quotient, and we continue to write
$\ell$ for the length on it.

Let $B_r=\{0,1\}^r$. At each vertex put a complex of
right modules, with two chain maps $p_j,q_j$ from
the layer $0$ to the layer $1$ in direction $j$,
commuting across distinct directions. These are complexes
in an abelian category, since kernels and cokernels
of the diagrams are computed at the vertices. Use the
homotopy category with the usual mapping-cone triangles
\cite[Proposition 13.10.3]{Stacks}. Divide by the thick
subcategory of complexes with cohomology of length zero
at every vertex, as in Subsection~\ref{c07:quotient}.
Denote the resulting Verdier quotient by
$\widetilde{\mathcal D}_r$. For $a\in B_r$ and $n\in\Z$,
ordinary vertex cohomology followed by the exact Serre
quotient functor gives $G^n_a(E)=Q(H^n(E_a))$.
Indeed if a map has cone in the thick subcategory,
applying $Q$ to the long exact sequence at $a$ shows
that the map induces isomorphisms in every degree.
Thus these functors descend. Their joint vanishing
detects zero objects by the definition of the thick
subcategory. Every triangle is isomorphic to the image
of a triangle before localization, so the descended
functors still give long exact sequences.

Countable products and sums have the properties used
in Corollary~\ref{cor:quotconverge} by the same componentwise
calculation as for $\mathcal T_R$. Let $\mathcal D_r$
be the full triangulated category of objects with
\[
          T(E)=\sum_{a\in B_r,n\in\Z}\ell(G^n_a(E))<\infty
\]
and with these lengths supported in bounded degrees.
This is the finite category. The case $r=0$ is exactly
the point in Proposition~\ref{prop:pointmodel}.

In any one direction write
$E=(A\overset{p,q}\rightrightarrows B)$, suppressing
the other directions, and let $U_0E=A$, $U_1E=B$ be the two evaluations.

\begin{lemma}\label{c08:lem-quiver}
The functors $U_0,U_1$ have left adjoints
\[
 F_0(X)=(X\rightrightarrows X\oplus X),\qquad
 F_1(X)=(0\rightrightarrows X),
\]
with the two inclusions in $F_0$. All four functors are exact and
preserve finiteness, and there is a triangle
\begin{equation}\label{eq:quiverpresentation}
 F_1(A\oplus A)\longrightarrow F_0(A)\oplus F_1(B)
                         \longrightarrow E .
\end{equation}
The category $\mathcal D_r$ is essentially small and has small Hom sets.
\end{lemma}
\begin{proof}
\proofstep{Adjunctions} A map $F_0(X)\to E$ is determined by
$h:X\to A$, since its other component must be $(ph,qh)$.
A map $F_1(X)\to E$ is just a map $X\to B$. The same
formulas identify homotopies, giving both adjunctions
in the homotopy categories. Evaluations, finite sums and
insertion of zero commute with shifts and mapping cones,
and preserve the vertexwise null condition and finiteness.
Thus the functors descend to exact functors on the
quotients. Naturality of the units and counits for
denominators implies naturality for their inverses, hence
for all fractions. The two triangle identities pass to the
quotients, proving the adjunctions there.

\proofstep{Presentation} Write $K=F_1(A\oplus A)$ and
$M=F_0(A)\oplus F_1(B)$. The map $M\to E$ is the
identity on $A$ and $((p,q),1)$ on $A^{\oplus2}\oplus B$.
It is surjective in each degree with kernel $i:K\to M$
given on the second layer by $u\mapsto(u,-(p,q)u)$.
Projection onto $M$ followed by $M\to E$ defines a chain
map $C(i)\to E$ since the composite from $K$ is zero.
Its kernel identifies with $C(1_K)$, which is contractible
by the homotopy $(x,y)\mapsto(0,x)$ in the convention
$C(1_K)^n=K^n\oplus K^{n+1}$ with differential
$(x,y)\mapsto(dx+y,-dy)$. Thus $C(i)\to E$ induces
isomorphisms on ordinary vertex cohomology and becomes
invertible in the quotient. This gives \eqref{eq:quiverpresentation}.

\proofstep{Morphisms} For $E'=(A'\overset{p',q'}\rightrightarrows B')$
write $H^k(X,Y)=\operatorname{Hom}_{\mathcal D_{r-1}}(X,Y[k])$
for finite objects in the smaller cube. Define
\[
\begin{aligned}
 \Delta^k:H^k(A,A')\oplus H^k(B,B')&\longrightarrow H^k(A,B')^{\oplus2},\\
 (a,b)&\longmapsto(p'[k]a-bp,\ q'[k]a-bq).
\end{aligned}
\]
This is precomposition by $i$ under the adjunctions,
by the formula for its second component. The long exact
sequence obtained by mapping the presentation into $E'$
therefore gives
\[
 0\longrightarrow\operatorname{coker}\Delta^{-1}
 \longrightarrow\operatorname{Hom}_{\mathcal D_r}(E,E')
 \xrightarrow{(U_0,U_1)}\ker\Delta^0\longrightarrow0 .
\]
Indeed precomposition with $M\to E$ gives precisely the two
evaluations. Thus compatible pairs lift, with ambiguity
measured by the indicated cokernel.

\proofstep{Size} At $r=0$ use Proposition~\ref{prop:pointmodel},
since finite projectives are represented by idempotent
matrices of finite size. Inductively the two outer groups
in the short exact sequence are small, hence so is the
middle group, a union of a small family of cosets of a
small group. Choose representatives for $A,B$ from a
small set and transport $i$ along the corresponding
isomorphisms. For each pair the possible first arrows
belong to a small set by the adjunction for $F_1$.
Choosing one cone for each such arrow suffices up to
isomorphism by the presentation and uniqueness of cones.
\end{proof}

\begin{lemma}\label{c08:lem-joint}
If $\tau$ is a slicing on $\mathcal D_{r-1}$, then
\eqref{eq:jointphases} defines a slicing on $\mathcal D_r$.
\end{lemma}
\begin{proof}
\proofstep{Orthogonality} Call an object lower or upper at $t$
when both evaluations satisfy the corresponding bound.
If $E$ is lower and $E'$ upper, the two groups
$\operatorname{Hom}(U_jE,U_jE')$ vanish. So does
$\operatorname{Hom}(U_0E,U_1E'[-1])$, since the shift
$[-1]$ raises phases by $\pi$. The short exact sequence
in Lemma~\ref{c08:lem-quiver} now gives
$\operatorname{Hom}(E,E')=0$.

\proofstep{Cuts} Put $A=U_0E$. Form triangles
\[
 F_0(A_{\le t})\longrightarrow E\longrightarrow W,\qquad
 F_1((U_1 W)_{\le t})\longrightarrow W\longrightarrow V
\]
whose first maps correspond by adjunction to the lower
cut maps of $A$ and $U_1 W$, respectively.
Since $U_jF_j$ is the identity and $U_0F_1=0$, we have
$U_0V\simeq U_0W\simeq A_{>t}$ and
$U_1V\simeq(U_1W)_{>t}$. For the fibre $L$ of $E\to V$
the octahedral axiom gives
\[
 F_0(A_{\le t})\longrightarrow L\longrightarrow
 F_1((U_1 W)_{\le t}).
\]
Both outer terms are lower, since $U_1F_0$ takes a direct
sum of two copies. Hence $L$ is lower by extension closure.

If $E$ is left orthogonal to all upper objects, $E\to V$
is zero and exactness lifts $1_E$ to a section of $L\to E$.
Thus $E$ is lower by closure under summands. Dually,
if $E$ is right orthogonal to all lower objects, $L\to E$
is zero and $E$ is a summand of $V$. Monotonicity and
translation follow by evaluation. Common bounds exist
by taking the minimum of the two lower phase bounds
and the maximum of the two upper phase bounds.
\end{proof}

Starting with the degree slicing of Proposition~\ref{prop:pointmodel},
iteration of Lemma~\ref{c08:lem-joint} gives the standard
slicing. Its lower class at $t$ requires $n\pi\le t$ for
each $G^n_a(E)\ne0$, and its upper class requires $n\pi>t$.
These conditions are independent of the order of the directions.

\begin{lemma}\label{c08:lem-stdtrunc}
For every $k\in\Z$ the objects of $\widetilde{\mathcal D}_r$ have standard
truncation triangles at $k$. If $G^n_a(X)=0$ for all $a$ and all $n>k$,
and $G^n_a(Y)=0$ for all $a$ and all $n\le k$, then
$\operatorname{Hom}(X,Y)=0$, also for unbounded complexes.
On finite objects the truncations at $k=\lfloor t/\pi\rfloor$
give the standard slicing cuts at $t$.
\end{lemma}
\begin{proof}
For a representative complex $E$ let $L_kE$ agree with
$E$ below $k$, end with $\ker d^k$ in degree $k$ and
vanish above. Let $R_kE$ begin with $\operatorname{coker}d^k$
in degree $k+1$ and agree with $E$ thereafter, with
differential induced by $d^{k+1}$. These constructions
are taken in the abelian category of diagrams.
The cone of $L_kE\to E$ maps by a quasi-isomorphism to
$E/L_kE$ as in Lemma~\ref{c08:lem-quiver}. This quotient
can still have a term in degree $k$. Its projection to
$R_kE$ has kernel the two-term complex
\[
 E^k/\ker d^k\xrightarrow{\ \sim\ }\operatorname{im}d^k
\]
in degrees $k,k+1$. Thus $L_kE\to E\to R_kE$ gives a
triangle after localization. The maps identify the vertex
cohomology in degrees $\le k$ and $>k$, respectively,
with zero cohomology on the complementary ranges.

Under the stated vanishing assumptions $Y\to R_kY$ is a
denominator, since it induces isomorphisms on all $G^n_a$.
Represent a map into this new target by a fraction
$X\xleftarrow{s}Z\to R_kY$. Since $s$ is a denominator,
$G^n_a(Z)=0$ for $n>k$, so $L_kZ\to Z$ is also a
denominator. After this precomposition the numerator
vanishes degree by degree. This proves orthogonality
without a boundedness assumption.

Consequently maps into $E$ from objects supported in
degrees $\le k$ in cohomology factor uniquely through
$L_kE$, by exactness and orthogonality to both $R_kE$
and $(R_kE)[-1]$. Dually $R_kE$ has the corresponding
universal property for maps out of $E$. This identifies
the truncations independently of the representative.
For finite $E$ both terms remain finite by their cohomology
description, which places them in the required slicing
classes for $k=\lfloor t/\pi\rfloor$. Uniqueness of cuts
proves the last assertion.
\end{proof}

\subsection{A polynomial realization}\label{c08:polynomial}

\sectionopening{In this subsection, we realize $\widetilde{\mathcal D}_r$
by complexes of multigraded modules over the ring $T$ of
Proposition~\ref{prop:orderedbasis} (Subsection~\ref{c07:basis}): the
two-chart complex $\mathcal C$ (Lemma~\ref{c08:lem-chart}) gives an
equivalence $\Phi$ compatible with twists
(Proposition~\ref{prop:cubeequivalence}), used in
Subsection~\ref{c08:family} and Section~\ref{sec:symadj}.}

Return to the multigraded ring $T$ of
Proposition~\ref{prop:orderedbasis}, with notation
$M(a)_b=M_{a+b}$ for a twist. A graded module will
have also a commuting right $R$-action of degree zero.
Use the functor $\mathcal C$ on complexes of these
modules given by totalizing the tensor product of the
two-chart complexes in each direction, applied to the
given complex. The single direction operator is
\[
 M[u_i^{-1}]\oplus M[v_i^{-1}]
               \longrightarrow M[(u_i v_i)^{-1}]
\]
in degrees $0,1$, with differential the first restriction
minus the second. There is a natural augmentation
$\eta_M:M\to\mathcal C M$ by the diagonal maps.
Put the chart directions first, in coordinate order,
and $M$ last. In chart degree $p$ the differential is
$d_{\rm chart}+(-1)^p d_M$. Exchanging two directions
of degrees $p,q$ introduces $(-1)^{pq}$, as follows
by applying the differential to a homogeneous tensor.
The comparison $\mathcal C(M[1])\to(\mathcal C M)[1]$
multiplies by $(-1)^p$, since the chart differential
raises $p$ by one and the internal differential preserves
it. For a map $f:M\to N$, this sign on the shifted
source and the identity on the target identify
$\mathcal C(C(f))$ with $C(\mathcal C f)$. The off-diagonal
term in the former differential is $(-1)^p f$.
The same sign on a homotopy makes the chart differential
terms cancel, so $\mathcal C$ acts on homotopy categories.

\begin{lemma}\label{c08:lem-chart}
\begin{enumerate}
\item The functor $\mathcal C$ preserves quasi-isomorphisms, and both maps
$\mathcal C M\to\mathcal C^2 M$ obtained by augmentation are
quasi-isomorphisms.
\item For any $a$ there is, in the derived category of right modules, a
triangle
\begin{equation}\label{eq:adjacenttriangle}
 (\mathcal C M)_{a-e_i}\xrightarrow{(-v_i,u_i)}
 (\mathcal C M)_a^{\oplus 2}\xrightarrow{(u_i,v_i)}
                         (\mathcal C M)_{a+e_i} .
\end{equation}
The same holds for the entire diagram indexed by the degrees in
the other coordinates.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{The two augmentations} Localization at a coordinate
is exact, since each equality of fractions can be checked
after clearing denominators. Filter by chart degrees
$\ge p$. On each successive quotient we have a finite
sum of shifted localizations of $M$. Thus a quasi-isomorphism
induces one on each quotient and hence on the total complex
by the long exact sequences of this finite filtration.
No bound on the degrees of $M$ is needed.

For either $\mathcal C(\eta_M)$ or $\eta_{\mathcal C M}$,
filter by the old chart degree in source and target.
The two chart blocks may be interchanged with the sign
above, which is one on the inserted diagonal of degree zero.
In each filtration quotient treat each old localization
summand $N$ separately. For each $i$ at least one of
$u_i,v_i$ is invertible there. If $u_i$ is invertible,
write $N_v=N[v_i^{-1}]$. The new chart in that direction
is
\[
 N\oplus N_v\longrightarrow N_v,\qquad
 (x,y)\longmapsto x|_v-y .
\]
The diagonal identifies $N$ with the kernel, and
$z\mapsto(0,-z)$ splits the differential in the chart
direction. Thus the complement is a contractible
identity complex. If $v_i$ is invertible instead use
$z\mapsto(z,0)$ on the first summand. These splittings
commute with the internal differential and persist
under all remaining localizations. Inserting the new
directions successively therefore gives a quasi-isomorphism
on every filtration quotient, proving both assertions.

\proofstep{Adjacent degrees} Fix a localization summand
$N$ in one chart degree and put $u=u_i$, $v=v_i$.
If $u$ is invertible, the row $(u,v)$ has section
$z\mapsto(u^{-1}z,0)$, and a pair $(x,y)$ in its kernel
is $(-v,u)u^{-1}y$. If $v$ is invertible use the section
$z\mapsto(0,v^{-1}z)$ and write the pair as
$(-v,u)(-v^{-1}x)$. These expressions also prove
injectivity of the column. The inverses lower multidegree
by $e_i$ and commute with the other variables and the
right $R$-action. Hence the displayed maps in
\eqref{eq:adjacenttriangle} form a short exact sequence
in every total degree, also as diagrams in the remaining
coordinates. The maps commute with both differentials.
The cone argument of Lemma~\ref{c08:lem-quiver} gives
the triangle without requiring the chosen sections
to commute with the chart differential.
\end{proof}

Let $\mathcal P_r$ denote the homotopy category of
these complexes localized by killing $M$ with
$h^n_a=\ell H^n((\mathcal C M)_a)=0$ for all $a,n$.
These null objects form a triangulated subcategory
closed under summands by exactness and additivity.
The long exact sequence of \eqref{eq:adjacenttriangle}
gives
\[
 h^n_{a+e_i}\le 2h^n_a+h^{n+1}_{a-e_i},\qquad
 h^n_{a-e_i}\le 2h^n_a+h^{n-1}_{a+e_i}.
\]
Thus if $h^n_a=h^n_{a+e_i}=0$ for all $n$, then
$h^n_{a+ke_i}=0$ for all $n$ and all $k\in\Z$.
Starting from $B_r$, free one coordinate at a time
to obtain vanishing on $\Z^r$. Write
$\Phi M=(\mathcal C M)|_{B_r}$, with arrows given by
multiplication by $u_i,v_i$. Hence $\Phi$ gives an
exact functor to $\widetilde{\mathcal D}_r$ detecting
zero objects.

\begin{proposition}\label{prop:cubeequivalence}
The functor $\Phi:\mathcal P_r\to\widetilde{\mathcal D}_r$ is an equivalence. It transports all
graded twists to exact autoequivalences preserving the
finite subcategory. If $G_a^n$ for arbitrary $a$ denotes
cohomology at $a$ after applying $\mathcal C$, taken
in the Serre quotient, then
\[
              G^n_b(E(a))=G^n_{a+b}(E)
\]
under the natural identifications.
\end{proposition}

\begin{proof}
\proofstep{The resolution $\Psi$} A diagram $D$ has actions $T_{b-a}\otimes D_a\to D_b$
for vertices $a\le b$ in the componentwise order. Here
and in the following construction the tensor products
are over $\Z$. The actions are well-defined by the
commuting squares, since each monomial uses at most
one variable of each pair. Use a complex $\Psi D$ of
graded modules with the following terms in resolution
degree $-p$, $0\le p\le r$, totalized with the degree in
$D$.
\[
 \bigoplus_{a_0<\cdots<a_p}
 T(-a_p)\otimes T_{a_p-a_{p-1}}\otimes\cdots\otimes
                   T_{a_1-a_0}\otimes D_{a_0}.
\]
Delete a vertex with sign $(-1)^j$ for vertex $a_j$.
Deletion of the first uses the action on $D$, internal
deletions multiply adjacent factors, and deletion of
the last multiplies into the free polynomial factor.
Deleting two vertices in opposite orders gives equal
maps by associativity and opposite signs, since the
larger index drops by one when the smaller is deleted
first. Thus the resolution differential squares to zero.
Add the internal differential $(-1)^p d_D$ in resolution
degree $-p$, with the same sign on a homotopy in the
coefficient complex. In degree $p=0$ there is only this
internal differential. As for the chart complex, the
sign $(-1)^p$ on the shifted source identifies the image
of a cone with the cone of the image. Thus $\Psi$ is
exact on homotopy categories.

\proofstep{Exactness at each vertex} At $b\in B_r$ only
summands with $a_p\le b$ contribute. Define
$\pi_b:(\Psi D)_b\to D_b$ by the action in resolution
degree zero and zero elsewhere. It is a chain map since
the two faces for $p=1$ have the same action with opposite
signs. Multiplication by an arrow out of $b$ followed by
the action at its target equals the action at $b$ followed
by that arrow. Thus the $\pi_b$ form a natural diagram map.

At this vertex let $i_b$ insert $D_b$ in the $p=0$ summand
indexed by $b$ with polynomial factor $1$. We have
$\pi_b i_b=1$. On a chain ending in $a_p<b$, define $h$
by appending $b$ with sign $(-1)^{p+1}$, putting $1$ in
the new leading polynomial factor and moving the old
factor $T_{b-a_p}$ to the adjacent position. Set $h=0$
if $a_p=b$. Then
\[
 dh+hd=1-i_b\pi_b .
\]
Indeed for $a_p<b$ the last deletion after insertion
gives the identity. Earlier deletions cancel with those
before insertion, except at $p=0$ where deletion of the
old vertex contributes $-i_b\pi_b$. For $a_p=b$ and
$p>0$, only deletion of $b$ followed by reinsertion
contributes, with sign $(-1)^p(-1)^p=1$. For $p=0$ and
$a_0=b$ both sides vanish. The internal terms cancel
since insertion changes the parity of $p$. This proves
the assertion vertexwise without requiring the sections
$i_b$ to respect the arrows.

\proofstep{The augmentation on the box} The augmentation
\[
               (\Psi D)|_{B_r}\longrightarrow\Phi\Psi D
\]
is a quasi-isomorphism at each vertex. For a summand
ending in $a_p$ one considers the polynomial factor in
degree $b-a_p\in\{-1,0,1\}^r$. For one pair of variables consider a Laurent
monomial of the prescribed degree. The chart at $u$
contains it if the exponent of $v$ is nonnegative,
and the chart at $v$ contains it if the exponent of
$u$ is nonnegative. Both exponents cannot be negative.
If both are nonnegative, the kernel of the difference
is the diagonal copy from the polynomial ring. If
just one is nonnegative, the difference is an isomorphism
on that monomial. This is a split calculation over $\Z$,
hence holds for the product and after tensoring with
arbitrary complexes of coefficients. The assertion
follows by the finite filtration by resolution degree.

\proofstep{The equivalence} Write $P|_{B_r}$ for restriction
of a graded complex to the box. The natural diagram maps
\[
 D\xleftarrow{\ \pi\ }(\Psi D)|_{B_r}
       \xrightarrow{\ \eta_{\Psi D}|_{B_r}\ }\Phi\Psi D
\]
are vertexwise quasi-isomorphisms. Thus for a null diagram
$D$ the complex $\Psi D$ is null, by the criterion on the box.
Consequently $\Psi$ descends to the quotients, where the
display gives $\Phi\Psi\simeq1$.

For the other composite put $P=\Psi\Phi M$.
Multiplication in resolution degree zero gives a natural
map $e:P\to\mathcal C M$, zero on the other resolution
degrees. The two faces at $p=1$ cancel by associativity.
On the box this is precisely $\pi$ for $D=\Phi M$.
Consider the naturality square
\[
 \begin{array}{ccc}
 P&\xrightarrow{\ e\ }&\mathcal C M\\
 \scriptstyle\eta_P\downarrow&&
                  \downarrow\scriptstyle\eta_{\mathcal C M}\\
 \mathcal C P&\xrightarrow{\ \mathcal C e\ }&\mathcal C^2 M .
 \end{array}
\]
On the box the top arrow is a quasi-isomorphism, as is the left
arrow by the box calculation for $\Psi$. The right arrow
is a quasi-isomorphism by Lemma~\ref{c08:lem-chart}.
Thus the bottom arrow induces isomorphisms on vertex
cohomology. Since $\Phi$ detects null cones, $e$ becomes
invertible in $\mathcal P_r$. Separately,
$\mathcal C(\eta_M)$ is a quasi-isomorphism by the same
lemma, so $\eta_M$ also becomes invertible. In particular
$\mathcal C$ preserves null objects, and the natural maps
$\Psi\Phi M\to\mathcal C M\leftarrow M$ give
$\Psi\Phi\simeq1$ on the quotient.

\proofstep{Twists and finiteness} The formula for twists is
immediate on graded representatives. The long exact
sequences from \eqref{eq:adjacenttriangle} show by
induction on the number of steps that bounded support
in cohomological degree and finite total length propagate
to each translate of the box, in both directions.
\end{proof}

In particular the products used in $\mathcal P_r$
are transported from the diagram category. Raw graded
products need not work. For $r=1$ the modules
$(T/(u^n,v^n))\otimes_{\Z}R$, $n\ge1$, are null, but
in their graded product the constant tuples of elements
of $R$ inject into degree zero cohomology after applying
$\mathcal C$. Indeed the two restrictions agree, and
for every $k\ge0$ the component $n>k$ of a constant
tuple with value $x\ne0$ remains nonzero after multiplication
by $u^k$, since $u^k$ belongs to the monomial basis modulo
$(u^n,v^n)$. Thus the first restriction is injective on
this copy of $R$. There are no degree-zero boundaries, so
the cohomology has length at least $\ell(R)>0$.

\subsection{Rigidity}\label{c08:rigidity}

\sectionopening{In this subsection, we prove that two slicings with equal
charges and a turn bound at most $\pi$ agree, and that a small change of
the charge gives a small turn bound (Lemma~\ref{lem:turnrigid}); this is
used in the proof of Theorem~\ref{thm:lineslicing}.}

Call $\beta\ge0$ a turn bound between two slicings $\sigma,\tau$ if for
all $t$
\[
 E\le_\sigma t\ \Longrightarrow\ E\le_\tau t+\beta,\qquad
 E\le_\tau t\ \Longrightarrow\ E\le_\sigma t+\beta .
\]
Equivalently one has \eqref{eq:turns}
with $U=1,d=\beta$ as far as the two implications
are concerned, by orthogonality. Turn bounds add under
composition. Call a family continuous if arbitrarily
small positive turn bounds hold between a given member
and all sufficiently near members.

\begin{lemma}\label{lem:turnrigid}
Let $\sigma,\tau$ have turn bound $\beta\le\pi$ and
satisfy the sector condition. If their charges agree
then the slicings agree. If $\beta<\pi$ and
\begin{equation}\label{eq:chargeperturb}
   |Z_\sigma(V)-Z_\tau(V)|\le\delta m_\sigma(V)
              \qquad\text{for all }V ,
\end{equation}
then $\arcsin\delta$ is a turn bound whenever
\[
 0\le\delta<
 \begin{cases}
 1,&0\le\beta\le\pi/2,\\
 \sin\beta,&\pi/2<\beta<\pi .
 \end{cases}
\]
In particular $2\delta$ is a turn bound in this range.
\end{lemma}
\begin{proof}
\proofstep{Equal charges} For $E>_\sigma t$ the lower $\tau$-piece $A$ at $t$
has phases in $(t-\pi,t]$ for $\tau$ and $(t,t+\pi]$
for $\sigma$. For the last lower bound, the upper
piece shifted by $[-1]$ is above $t$ for $\sigma$,
so use the rotated triangle. The two half-open sectors
are disjoint modulo $2\pi$. Thus equal charges give
$A=0$, and interchanging the slicings gives equality.

\proofstep{Perturbed charges} Suppose $0<\eta\le\beta$, $\eta+\beta\le\pi$. For
$E\le_\sigma t$ consider its upper $\tau$-piece $V$
at $t+\eta$. The two intervals for $V$ are
\[
            (t+\eta,t+\beta]_\tau,\qquad
            (t+\eta-\beta,t]_\sigma.
\]
Indeed the lower piece shifted by $[1]$ is below
$t+\eta+\beta-\pi\le t$ for $\sigma$. For $E>_\sigma t$
consider its lower $\tau$-piece $V$ at $t-\eta$.
The upper piece shifted by $[-1]$ is above
$t-\eta-\beta+\pi\ge t$ for $\sigma$, giving the intervals
\[
             (t-\beta,t-\eta]_\tau,\qquad
             (t,t+\beta-\eta]_\sigma.
\]
For $\xi=\sigma,\tau$ put
$I^\xi_c(V)=\Im(e^{-ic}Z_\xi(V))$. Project at the
endpoint $c=t+\eta$ in the first case and $c=t-\eta$
in the second. In the first case every $\sigma$-tag
lies below $c$ at distance in $[\eta,\beta]$. Throughout
this interval $\sin x\ge\sin\eta$, since
$\eta\le\beta\le\pi-\eta$. The $\tau$-tags are on the
other side at distance at most $\beta-\eta$. Hence
\eqref{eq:phaseintegration} gives
\[
 I^\sigma_c(V)\le -m_\sigma(V)\sin\eta,\qquad
 I^\tau_c(V)\ge0 .
\]
In the second case the $\sigma$-tags lie above $c$ at
distance in $[\eta,\beta]$, while the $\tau$-tags lie
at or below $c$ at distance at most $\beta-\eta$. Thus
\[
 I^\sigma_c(V)\ge m_\sigma(V)\sin\eta,\qquad
 I^\tau_c(V)\le0 .
\]
In either case
\[
 m_\sigma(V)\sin\eta
 \le |I^\sigma_c(V)-I^\tau_c(V)|
 \le |Z_\sigma(V)-Z_\tau(V)|\le\delta m_\sigma(V).
\]
If $\delta<\sin\eta$ the relevant piece vanishes by
positivity of mass. The two vanishings give the two
implications of \eqref{eq:turns} for the identity, so
$\eta$ is a turn bound.

\proofstep{The endpoint} Put $d=\arcsin\delta$. If
$\beta\le d$ there is nothing to prove. Otherwise the
assumed range gives $d<\min(\beta,\pi-\beta)$.
Every $\eta$ strictly between $d$ and that minimum is
a turn bound by the preceding argument. Letting $\eta$
decrease to $d$ in the two lower-class implications gives
the bound $d$ by the endpoint argument of
Lemma~\ref{c07:lem-closedtails} for each slicing.
Finally $\sin d\ge 2d/\pi$ by concavity on $[0,\pi/2]$.
\end{proof}

The angular estimate is attained already in the point
category of Proposition~\ref{prop:pointmodel}. Take its
degree slicing $\sigma$ and translate every phase by
$0\le\theta<\pi/2$, with charge
$Z_\tau=e^{i\theta}\cos\theta\,Z_\sigma$. The positive
rescaling preserves the sector condition after translation.
The least turn bound is $\theta$, as seen on a nonzero
object concentrated in degree zero, at $t=0$. Since $|1-e^{i\theta}\cos\theta|=\sin\theta$,
\eqref{eq:chargeperturb} holds with $\delta=\sin\theta$,
with equality on this object.

\subsection{The family and its twists}\label{c08:family}

\sectionopening{In this subsection, we construct the family
$\sigma_{\mathbf z}$ with charge \eqref{eq:linecharge} by applying
Corollary~\ref{cor:pairadjust} (Section~\ref{sec:straighten}) one
direction at a time (Theorem~\ref{thm:lineslicing}), and deduce the
hypotheses of Proposition~\ref{prop:window}
(Corollary~\ref{cor:linewindow}), used in
Theorem~\ref{thm:sourcecuts}.}

Write $\mathbf z=(z_1,\ldots,z_r)$ with each $z_j$
in the open upper half-plane and use the principal
arguments
\[
      l(z)=\arg(1-z),\qquad u(z)=\arg z,\qquad
      L=\sum_j l(z_j),\qquad H=\sum_j u(z_j).
\]
Thus $l(z)<0<u(z)$ and $u(z)-l(z)<\pi$, since
$|1-z|\,|z|\sin(u(z)-l(z))=\Im z>0$. Put
$\chi_a(E)=\sum_n(-1)^n\ell(G^n_a(E))$ for $E$ finite.

\begin{theorem}\label{thm:lineslicing}
There is a continuous family $\sigma_{\mathbf z}$ on
$\mathcal D_r$ satisfying the phase hypotheses of
Section~\ref{sec:phasecuts}, with charge
\begin{equation}\label{eq:linecharge}
 Z_{\mathbf z}(E)=\sum_{a\in B_r}\chi_a(E)
                     \prod_{j=1}^r z_j^{a_j}(1-z_j)^{1-a_j}.
\end{equation}
Write $c_a(\mathbf z)$ for the coefficient of $\chi_a(E)$
in this formula and set
\[
 S_{\mathbf z}(E)=\sum_{a\in B_r}|c_a(\mathbf z)|
                       \sum_n\ell(G^n_a(E)),\qquad
 C_{\mathbf z}=\prod_j\cos\bigl((u(z_j)-l(z_j))/2\bigr).
\]
Then
\[
 C_{\mathbf z}S_{\mathbf z}(E)\le m_{\sigma_{\mathbf z}}(E)
                         \le S_{\mathbf z}(E).
\]
In particular the mass is comparable with $T(E)$ for fixed
$\mathbf z$. Both convergence conclusions of
Corollary~\ref{cor:quotconverge} hold with length $T$,
and the standard slicing satisfies
\begin{align}
 E\le_{\mathbf z}t&\ \Longrightarrow\
 E\le_{\rm std}t-L,\qquad
 E\le_{\rm std}t\ \Longrightarrow\ E\le_{\mathbf z}t+H ,
                                                \label{eq:standardlower}\\
 E>_{\mathbf z}t&\ \Longrightarrow\
 E>_{\rm std}t-H,\qquad
 E>_{\rm std}t\ \Longrightarrow\ E>_{\mathbf z}t+L .
                                                \label{eq:standardupper}
\end{align}
The family commutes with simultaneous permutations
of the coordinates and parameters. For $b\in\Z^r$,
\begin{equation}\label{eq:linecovariance}
 E(b)\le_{\mathbf z} t\quad\Longleftrightarrow\quad
                E\le_{\mathbf z+b}t,\qquad
 Z_{\mathbf z}(E(b))=Z_{\mathbf z+b}(E).
\end{equation}
For any real vector $h$ a turn bound between
$\sigma_{\mathbf z}$ and $\sigma_{\mathbf z+h}$ is
\begin{equation}\label{eq:lineturn}
 2\sum_j\operatorname{arsinh}\!\left(\frac{|h_j|}{2\Im z_j}\right)
       \le\sum_j\frac{|h_j|}{\Im z_j}.
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{Completeness and convergence} Start with Proposition~\ref{prop:pointmodel} and proceed
one direction at a time, initially in any fixed order.
Let the parameter in the last direction be $z$ and
the previous slicing be $\tau$. The joint slicing of
the two evaluations has completeness for the sum of
their masses. Indeed that sum is comparable with $T(E)$
by induction, since $T(E)=T(A)+T(B)$. Common phase
bounds for the joint slicing give common degree bounds
by \eqref{eq:standardlower}--\eqref{eq:standardupper}
for $\tau$. Thus Corollary~\ref{cor:quotconverge}
applies, and the convergence estimates for $T$ imply
the required ones for the sum.

\proofstep{The charge and the mass} Apply Corollary~\ref{cor:pairadjust} with
\[
              a=|1-z|,\qquad b=|z|,\qquad
              \alpha_0=l(z),\quad\alpha_1=u(z),
              \qquad\phi=(u(z)-l(z))/2 ,
\]
using weights $a,b$ respectively. This gives
\[
          Z(E)=(1-z)Z_\tau(A)+z Z_\tau(B)
\]
and hence \eqref{eq:linecharge}. Write $\mathbf w$ for the
previous tuple. Grouping the vertices by their last coordinate gives
\[
 S_{\mathbf z}(E)=aS_{\mathbf w}(A)+bS_{\mathbf w}(B),
 \qquad C_{\mathbf z}=C_{\mathbf w}\cos\phi .
\]
The claimed mass estimate follows by inserting the inductive
bounds in \eqref{eq:pairmass}, starting with equality at the
point. In particular, with
$c_-=C_{\mathbf z}\min_a|c_a(\mathbf z)|$ and
$c_+=\max_a|c_a(\mathbf z)|$, we have
$0<c_-\le c_+$ and $c_-T\le m_{\sigma_{\mathbf z}}\le c_+T$.

Write $L',H'$ for the previous angular sums. If
$E\le_{\mathbf z}t$, both evaluations lie below or at
$t-l(z)$ for $\tau$, hence below or at $t-l(z)-L'$
for the standard slicing. Conversely, a standard upper
bound $t$ gives both evaluations a $\tau$-upper bound
$t+H'$. This suffices for $E\le_{\mathbf z}t+H'+u(z)$
by \eqref{eq:pairadjustlow}. Orthogonality gives
\eqref{eq:standardupper}. Thus common phase bounds give
common degree bounds, so Corollary~\ref{cor:quotconverge}
applies to the new slicing as well. The comparison cone
estimate transfers from $T$ to mass with factor $c_+/c_-$,
by bounding the comparison cone from above and each
transition cone from below.

\proofstep{Continuity} If the preceding slicings turn by at
most $\epsilon$ and the last parameters are $z,z'$,
a turn bound is
\[
        \epsilon+\max\{u(z')-l(z),\,u(z)-l(z')\}.
\]
Indeed $E\le_{\mathbf z}t$ places both evaluations below
or at $t-l(z)$ for the previous slicing, hence below
or at $t-l(z)+\epsilon$ for its perturbation. Apply
\eqref{eq:pairadjustlow} at $t-l(z)+\epsilon+u(z')$
and then interchange the tuples. By induction and continuity
of the two arguments we may fix any $\beta$ strictly between
$u(z)-l(z)$ and $\pi$ as a common turn bound between
$\mathbf z$ and all sufficiently nearby $\mathbf z'$.
Put
\[
 \delta=\frac{1}{C_{\mathbf z}}\max_{a\in B_r}
       \left|1-\frac{c_a(\mathbf z')}{c_a(\mathbf z)}\right|.
\]
No coefficient vanishes. Since
$|\chi_a(E)|\le\sum_n\ell(G^n_a(E))$, the charge difference
is bounded by $\delta C_{\mathbf z} S_{\mathbf z}(E)$,
hence by $\delta m_{\sigma_{\mathbf z}}(E)$.
As $\mathbf z'\to\mathbf z$ we have $\delta\to0$.
Lemma~\ref{lem:turnrigid} thus gives the local turn bound
$\arcsin\delta$ and proves continuity.

\proofstep{Independence of the order} The charge and the
standard bounds are independent of the order of construction.
For $z_j=1/2+iv$ for every $j$, with $v>0$ sufficiently
small, two orders have turn bound
$H-L=2r\arctan(2v)<\pi$ by \eqref{eq:standardlower}.
They agree there by Lemma~\ref{lem:turnrigid}.
At a point of equality, continuity gives a neighborhood
on which each family has turn bound $\pi/3$ from the common
value. Hence the two have turn bound $2\pi/3$ from each
other at each nearby tuple, and equality follows by rigidity
at that tuple. Conversely, at a limit point of equality
compare both values there through a common value at a nearby
point of equality. The same bound gives equality at the limit.
The parameter space is connected, so the two families agree
everywhere. Relabeling the cube by a permutation preserves
the standard slicing and merely reindexes the charge sum
when the parameters are permuted as well. The transported
family therefore satisfies the same comparison argument.
This proves the symmetry and permits any direction to be
chosen last.

\proofstep{Covariance} In that last direction, write $sE=E(-e_j)$ and use the
two evaluations $C,A$ of $sE$. By
\eqref{eq:adjacenttriangle} there is a triangle
$C\to A^{\oplus2}\to B$. Thus
\[
    -z Z_\tau(C)+(1+z)Z_\tau(A)=
                  (1-z)Z_\tau(A)+zZ_\tau(B).
\]
We compare the slicing at $z$ on $E$ with the one at
$z+1$ on $sE$, all other parameters unchanged. Write
$l=l(z), u=u(z), l'=l(z+1), u'=u(z+1)$. We have
$l'=u-\pi<l$ and $u'<u$. If $E\le_z t$, both $A,B$
are below $t-l$ for $\tau$, so $C$ is below $t-l+\pi$
by rotation. Then $sE\le_{z+1}t+\pi$ by
\eqref{eq:pairadjustlow}, using $u'-l<\pi$ and $l'\le l$.
Conversely if $sE\le_{z+1} t$, both $C,A$ are below
$t-l'$, hence so is $B$ by rotation, giving
$E\le_z t+\pi$ since $u-l'=\pi$. The pullback by $s$
is a slicing by Proposition~\ref{prop:cubeequivalence}.
Rigidity at turn $\pi$ proves equality. Iterating the
equivalence and its inverse proves \eqref{eq:linecovariance}.

\proofstep{A slope estimate by twisting} Keep the last direction
fixed and suppress the other parameters. Write $y=\Im z$,
$X=Z_\tau(A)$, $d=Z_\tau(B)-X$ and $M=m_{\mathbf z}(E)$.
We claim
\[
                         y|d|\le M .
\]
Indeed the adjacent triangle gives $Z_\tau(C)=2X-Z_\tau(B)$.
Inductively the two evaluation charges of $s^n E$ are
$X-nd$ and $X+(1-n)d$. At the parameter $z+n$ this
object still has mass $M$ by \eqref{eq:linecovariance},
since the equivalence identifies the cuts and their
charges and hence every partition sum.

Put $a_n=|1-z-n|$, $b_n=|z+n|$ and
$\phi_n=(u(z+n)-l(z+n))/2$. The lower bound of
\eqref{eq:pairmass} at this translated parameter gives
\[
 \begin{aligned}
 M&\ge\cos\phi_n\bigl(a_n|X-nd|+b_n|X+(1-n)d|\bigr)\\
  &\ge\frac y2\left(\frac{|X-nd|}{b_n}
                    +\frac{|X+(1-n)d|}{a_n}\right),
 \end{aligned}
\]
since $y=a_nb_n\sin(2\phi_n)\le2a_nb_n\cos\phi_n$.
Both ratios tend to $|d|$ as $n\to\infty$, proving the claim.
This uses the pointwise mass estimate at each translate
without any uniform lower bound on $\cos\phi_n$.

\proofstep{The turn bound \eqref{eq:lineturn}} For any other
last parameter $w$ in the upper half-plane,
\[
 |Z_w(E)-Z_z(E)|=|w-z|\,|d|
              \le \frac{|w-z|}{\Im z}\,m_{\mathbf z}(E).
\]
Along a compact $C^1$ path $z(t)$, $0\le t\le1$, continuity
gives turn bound $1$ for sufficiently close parameter times,
uniformly by compactness (compare through a common center
with bound $1/2$). For a sufficiently fine partition of
$[0,1]$, set $z_i=z(t_i)$. The ratios
$\delta_i=|z_{i+1}-z_i|/\Im z_i$ are uniformly less than
one, since the imaginary part has positive minimum.
Lemma~\ref{lem:turnrigid} and composition give the turn bound
\[
 \sum_i\arcsin\delta_i\ \longrightarrow\
                    \int_0^1\frac{|z'(t)|}{\Im z(t)}\,dt .
\]
Indeed the sums of $\delta_i$ converge to this integral by
uniform continuity of $z'$, and $\arcsin x/x\to1$ at zero.
The limit is itself a turn bound by closure of the lower
classes at the endpoint as in Lemma~\ref{lem:turnrigid}.

For a horizontal displacement $h_j$ let $c$ be the midpoint
of the real parts and $R=\sqrt{y^2+h_j^2/4}$. The arc
\[
 c+R\bigl(\tanh t+i/\cosh t\bigr),\qquad
 |t|\le\operatorname{arsinh}(|h_j|/(2y)),
\]
joins the two points in one of the two orders. Its speed
is $R/\cosh t$, equal to its imaginary part. Thus the
integral is twice the endpoint parameter in absolute value.
Adding over the coordinates and using
$\operatorname{arsinh}x\le x$ for $x\ge0$ proves
\eqref{eq:lineturn}.

The linear coefficient cannot be decreased uniformly.
For one direction take $E=F_1(P)$ with $P$ a nonzero
finite projective in degree zero. Its evaluations are
$0,P$, so the first implications of
\eqref{eq:pairadjustlow} and \eqref{eq:pairhigh} put it
at phase $\arg z$ exactly. A turn bound must dominate
the change of this phase. At $z=iy$ the absolute derivative
of $\arg(iy+h)$ at $h=0$ is $1/y$.
\end{proof}

\begin{corollary}\label{cor:linewindow}
Use $\tau=\sigma_{\mathbf z}$ for $\mathbf z=(z,\ldots,z)$
with the parameters of Proposition~\ref{prop:window}.
Its second and third hypotheses hold with
$C_0=\max(|z|,|1-z|)^r$. Under the remaining hypotheses
of that proposition one may use
\[
 C_1=r!\bigl(|z-c_0|+|1+c_0-z|\bigr)^r
\]
in \eqref{eq:windowobject} and \eqref{eq:windowmap}.
For $\max_i|b_i|\le v$ any composite of coordinate
permutations and a single twist by $b$ has turn bound
at most $\varepsilon/64$ in the sense of the implications
of \eqref{eq:turns}.
\end{corollary}

\begin{proof}
\proofstep{Truncation and orthogonality} Put $q=c_0\mathbf1$.
Truncate $W(q)$ at degree zero by Lemma~\ref{c08:lem-stdtrunc}
and twist back by $-q$. Since $G^n_e(W(q))=G^n_{q+e}(W)$,
this gives the required triangle on the translated box.
The same lemma applied after twisting both arguments by
$q$ proves orthogonality in the large category.

Suppose $G^n_{q+e}(V)=0$ for all $e\in B_r$ and $n\le0$.
For finite $A\le_{\mathbf z}t$ with
$t<\pi+r\arg(1+c_0-z)$, covariance
\eqref{eq:linecovariance} gives $A(q)\le_{\mathbf z-q}t$.
By \eqref{eq:standardlower} every nonzero $G^n_e(A(q))$
therefore satisfies
\[
             n\pi\le t-r\arg(1+c_0-z)<\pi.
\]
Thus $n\le0$ and $\operatorname{Hom}(A,V)=0$, as required
for $V\succ_\tau t$. The strict inequality excludes degree
one, and \eqref{eq:farangles} gives it at $t=\pi-d$.

\proofstep{Mass on a translated box} Finiteness on the
translated box means that $W(q)$ is finite, hence so is $W$
by Proposition~\ref{prop:cubeequivalence}. Summing the
two length inequalities following Lemma~\ref{c08:lem-chart}
over cohomological degrees gives the recurrence in
\eqref{eq:boxbound}. For any finite $W$ and any
$b\in\Z^r$, covariance identifies all cut charges and gives
\[
 m_\tau(W)=m_{\sigma_{\mathbf z-b}}(W(b))
 \le\sum_{e\in B_r}|c_e(\mathbf z-b)|\,h_{b+e}(W)
\]
by Theorem~\ref{thm:lineslicing}. Taking $b=0$ gives the
stated $C_0$. Taking $b=q$ gives a sum of coefficients
equal to $(|z-c_0|+|1+c_0-z|)^r$ by the binomial theorem.
Under the remaining hypotheses, the truncation step of
Proposition~\ref{prop:window} bounds each $h_{q+e}$ of
$L_X$ and $C(l_f)$ by $r!$ times the corresponding maximum
in \eqref{eq:windowobject} and \eqref{eq:windowmap}.
Substitution gives the stated $C_1$ directly.

\proofstep{Permutations and twists} Permutations preserve
the slicing since all parameters agree. For a twist,
\eqref{eq:linecovariance} transfers the two phase comparisons
to those between $\mathbf z$ and $\mathbf z+b$.
By \eqref{eq:lineturn} their turn is at most
\[
 \frac{rv}{\Im z}
 =\frac{\varepsilon rv}{64(r+1)(v+1)}
 <\frac{\varepsilon}{64}.
\]
Preceding or following the twist by permutations does
not change this bound.
\end{proof}

\section{The adjunction over projective space}
\label{sec:symadj}

\sectionopening{In this section, we prove the section formula and the
adjoint bound for a class of graded algebras: the diagonal restriction
$P$ and its right adjoint $Q$ (Subsections~\ref{c08:saturated}
and~\ref{c08:rightadjoint}, Proposition~\ref{prop:symadjunction}), the
filtration of $QP$ by permuted twists
(Theorem~\ref{thm:graphfiltration}), the functor $D$ for a second graded
algebra $B$ and its left adjoint $F_B$ (Lemmas~\ref{lem:raydetection}
and~\ref{lem:rayfree}), and the resolution of
Proposition~\ref{prop:rayresolution}. With Section~\ref{sec:kronecker}
they give the phase cuts of Theorem~\ref{thm:sourcecuts}, used in
Sections~\ref{sec:discard} and~\ref{sec:frobpoles}.}

We work over $k=\mathbf F_p$
for a prime $p$, requiring the coefficient ring $R$
of Section~\ref{sec:largelength} with its length and
completeness properties to be a $k$-algebra. Apply base change
from $\Z$ to $k$ to $S,T$ of
Proposition~\ref{prop:orderedbasis} and the polynomial
description of Section~\ref{sec:kronecker}. This does
not change the coefficient diagrams, since the right
$R$-modules are killed by $p$. All tensor products in
this section without a specified ring are over $k$.

\subsection{Saturated representatives}\label{c08:saturated}

\sectionopening{In this subsection, we introduce the \v Cech complex
$C_x$, the quotient by null objects and saturated representatives
(Lemma~\ref{c08:lem-saturated}), compare $C_E$ with the functor
$\mathcal C$ of Subsection~\ref{c08:polynomial}
(Lemma~\ref{c08:lem-CE}) and define the diagonal restriction $P$.}

Given a ring with an abelian grading and central
homogeneous elements $x_0,\ldots,x_r$ of common degree
$h$, put
\[
       C_x M=\operatorname{Tot}
        \left(\bigoplus_{|J|=q+1} M[(\prod_{j\in J}x_j)^{-1}]
                                      \right)_{0\le q\le r}
\]
for a graded complex with a commuting right $R$-action.
Use the alternating \v Cech differential, with restriction
omitting the $i$-th index of the receiving tuple having
sign $(-1)^i$, starting at zero. For a central element
$x$ localization means the direct limit under multiplication
by $x$, with the degrees adjusted. A complex $M$ is null if all degree
components of the cohomology of $C_xM$ have length zero, and saturated if
$M\to C_x M$ is a quasi-isomorphism. We use the quotient of the homotopy
category by null objects.

\begin{lemma}\label{c08:lem-saturated}
\begin{enumerate}
\item Localization at $x$ is exact, and the two maps $C_x M\to C_x^2 M$
from augmentation are quasi-isomorphisms.
\item The quotient is equivalent to the quotient of the full triangulated
subcategory of saturated complexes by its null objects. On saturated
complexes cohomology can be calculated before applying $C_x$.
\item Small coproducts and countable products exist in the quotient and
can be taken componentwise on saturated representatives.
In each grading and cohomological degree the length for
either operation is the sum of the individual lengths.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Localization and augmentation} For a central
homogeneous $x$ of degree $g$, the component of degree $a$
of the localization is the direct limit of the components
of degrees $a+ng$ under multiplication by $x$. A class
mapping to zero in a localized quotient does so at a
finite later stage, where it lifts from the submodule.
The same criterion for vanishing proves preservation of injections,
and surjections lift at the representing stage. Thus
localization is exact.

Write $\eta_M:M\to C_xM$ for the augmentation and
$x_J=\prod_{j\in J}x_j$. If $x_i$ acts invertibly on a
complex $N$, the augmented chart complex of $N$ contracts.
View its cochains as alternating families indexed by
ordered tuples, with repeated entries giving zero.
The homotopy sends a family $f$ to the family with value
$f_{i,j_0,\ldots,j_{q-1}}$ on $(j_0,\ldots,j_{q-1})$,
identifying the extra localization at $x_i$ with the
original term. This includes the empty tuple in the
augmentation degree. In $dh+hd$ for the chart differential,
deleting the inserted index gives the identity and the
other deletions cancel in pairs. The internal terms
cancel because insertion changes the chart degree by one.

As in Lemma~\ref{c08:lem-chart}, finite filtration by
chart degree shows that $C_x$ preserves quasi-isomorphisms,
and the sign $(-1)^q$ in chart degree $q$ on shifted
terms and homotopies gives exactness on the homotopy
category. For both $C_x\eta_M$ and $\eta_{C_xM}$ filter by
the old chart degree, interchanging chart blocks with the
usual degree sign if necessary. On each summand of the
associated graded the new augmentation is applied to
$M[x_J^{-1}]$ with $J$ nonempty. Every $x_i$ for $i\in J$
acts invertibly there by centrality. The contraction
therefore applies, and the finite filtration proves (1).

\proofstep{The quotient} Naturality of $\eta$ and the long
exact sequences for cones show that saturation is invariant
under quasi-isomorphism and closed under shifts and cones.
The null class is thick by exactness of $C_x$ and the
Serre property of zero length. Part (1) gives saturation
of $C_xM$ and shows that $C_x$ preserves null objects.
Hence $C_x$ and inclusion induce functors on the stated
quotients. In the full category $\eta_M$ is a denominator
because applying $C_x$ to its cone gives an acyclic complex.
On saturated objects $\eta_M$ is itself a quasi-isomorphism.
These natural maps identify both composites with the
respective identities and prove (2).

\proofstep{Sums and products} Take saturated $M_i$.
Direct sums commute with every localization by the
finite support of their elements, and preserve
quasi-isomorphisms. Thus their sum is saturated.
For products consider the quasi-isomorphism
\[
 \prod_i M_i\longrightarrow\prod_i C_x M_i
\]
given by the product of the augmentations. Indeed kernels
and images are computed componentwise, using choice of
preimages for products. Filter the target by chart degree.
There are finitely many $J$ in each degree, so the filtration
quotients are finite direct sums of shifts of
\[
                    \prod_i\bigl(M_i[x_J^{-1}]\bigr).
\]
Each such product has $x_j$ invertible for $j\in J$,
with inverse given componentwise in the shifted grading.
Thus each summand is saturated by the contraction above.
The filtration is split in each degree as graded modules,
so its short exact sequences give triangles in the homotopy
category. Extension closure gives saturation of the target,
and hence of the source. This avoids interchanging
localization with products.

On these representatives the cohomology in each grading
is the corresponding sum or product of the individual
cohomologies. For small sums its length is the supremum
of the finite subsums by directed continuity. For countable
products the length formula is Proposition~\ref{prop:largelength}.
In particular the saturated null class is closed under
the operations in (3). They are sums and products in
the homotopy category since maps and homotopies have the
respective universal properties. The fraction argument of
Lemma~\ref{c07:lem-quotsums} now passes them to the quotient,
using small sums in place of countable sums throughout
the coproduct argument. Finally a denominator between
saturated complexes induces cohomology maps with kernel
and cokernel of length zero by its cone sequence. Thus the
length formulas are independent of the representatives.
\end{proof}

Here we take the
coefficient and grading data in a fixed universe and
work in a larger one for the quotients, the sets of
isomorphism classes and the suprema. In
Section~\ref{sec:roughcuts} only small coproducts in
the original universe are used.

Write $\mathcal S$ for this category for $S$ with
$x_j=Z_j$. Use the notation $C_Z$, and write $H^i_n$
for degree $n$ cohomology in cochain degree $i$ after
$C_Z$, valued in the Serre quotient. For $T$, write
$C_E$ using $E_0,\ldots,E_r$.

\begin{lemma}\label{c08:lem-CE}
There are natural quasi-isomorphisms
\[
              C_E M\longrightarrow \mathcal C C_E M
                 \longleftarrow \mathcal C M.
\]
Hence $C_E$ yields the same quotient and cohomology as $\mathcal C$ in
Section~\ref{sec:kronecker}.
\end{lemma}
\begin{proof}
First suppose that a finite list of homogeneous elements
generates the unit ideal in a commutative graded ring.
The augmentation to its chart complex is a quasi-isomorphism
for any complex of modules. Indeed, after inverting any
one of these elements the cone contracts by the insertion
in Lemma~\ref{c08:lem-saturated}. For the two-chart
differential of Subsection~\ref{c08:polynomial} one
changes the sign in chart degree one to match that convention.
By exactness of localization each cohomology class of
the cone is therefore killed by a power of each element.
These powers still generate the unit ideal, since any
maximal ideal containing them would contain the original
list. Thus the class is zero. This argument in the
underlying module gives exactness in every grading.

On a chart of $C_E$ some $E_j$ is invertible. Every
monomial in $E_j$ lies in $(u_i,v_i)$ for each $i$,
so each pair generates the unit ideal there. Apply the
two-chart augmentations successively, since further
localizations preserve this property. Filtering by
$C_E$ chart degree now proves the assertion for the left arrow.

Conversely, on any product chart at least one member
of each pair is invertible. Modulo any maximal ideal
of its localized polynomial ring the polynomial
$\prod_i(u_i+v_it)$ is a product of nonzero polynomials
over a field. Hence some coefficient survives and
the $E_j$ generate the unit ideal there. The right
arrow applies the $C_E$ augmentation on each such
chart, since the localizations commute. Filtering by
product chart degree proves the assertion. Both
filtrations are finite even for unbounded $M$.
The two arrows agree after precomposition with the
respective augmentations from $M$, by the diagonal
maps in chart degree zero. Thus they identify the
cohomologies naturally, with the same null objects
and the same saturated representatives.
\end{proof}

Let $P:\mathcal P_r\to\mathcal S$ be the diagonal
restriction $(PM)_n=M_{n\mathbf1}$ with the action of
$S$ via $Z_j\mapsto E_j$. On complexes we have the
natural identification
\begin{equation}\label{eq:diagcech}
                         C_Z P M=P C_E M .
\end{equation}
Indeed for a nonempty index set $J$ write
$E_J=\prod_{j\in J}E_j$. In degree $n$ both chart
terms are the direct limit of
$M_{(n+d|J|)\mathbf1}$ for $d\ge0$ with transition
multiplication by $E_J$. For $J\subseteq K$ the
restriction at stage $d$ multiplies by
$\prod_{j\in K\setminus J}E_j^d$ on either side.
Thus the identifications commute with differentials
and with augmentation at stage zero. Taking diagonal
components is exact, so $P$ carries null objects to
null objects and descends to the quotient. It also
carries saturated representatives to saturated
representatives. On these, small sums and countable
products are computed componentwise on both sides
by Lemma~\ref{c08:lem-saturated}, hence preserved by $P$.

\subsection{The right adjoint}\label{c08:rightadjoint}

\sectionopening{In this subsection, we construct the right adjoint $Q$ of
$P$ (Lemma~\ref{c08:lem-Q}, Proposition~\ref{prop:symadjunction}) and
describe finiteness through $Q$ (Lemma~\ref{c08:lem-Qfinite}).}

Use the graded coinduction $\mathcal R$ of
\eqref{eq:coindformula} and put $QY=\mathcal R C_Z Y$.
These formulas first give functors on complexes
preserving cones and homotopies.

\begin{lemma}\label{c08:lem-Q}
For each $Y$, $QY$ is saturated for $C_E$, and for all $c\in\Z$ and
$e\in B_r$
\begin{equation}\label{eq:Qformula}
             G^i_{c\mathbf1+e}(QY)\simeq
                              \bigoplus_\rho H^i_{c+d_\rho}(Y).
\end{equation}
The functor $Q$ takes null objects to null objects, defines an exact
functor on the quotients, preserves small sums and countable products,
detects zero and satisfies
\begin{equation}\label{eq:Qt}
                          Q(Y(n))=(QY)(n\mathbf1).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Saturation in all degrees}
For any $a\in\Z^r$ write $D_a=\bigoplus_m T_{m\mathbf1-a}$
with the summand indexed by $m$ in degree $m$. Then
$D_{a+n\mathbf1}=D_a(-n)$, so
\[
  (\mathcal R W)_{a+n\mathbf1}
        =\operatorname{Hom}^0_S(D_a,W(n)).
\]
This reindexing commutes with precomposition by multiplication
in $T$. Since $C_Z$ commutes with twists, this proves
\eqref{eq:Qt}. In particular the map given by $E_j$ from
degree $a$ to $a+\mathbf1$ is postcomposition by
$Z_j:W\to W(1)$, by $S$-linearity of the functionals.

Filter $C_Z Y$ by chart degree. The filtration splits in
each cochain degree as graded modules, so it stays exact
under the additive functor $\mathcal R$. Each layer after
coinduction is a finite direct sum of shifted complexes
$\mathcal R W$ with $W=Y[(\prod_{j\in J} Z_j)^{-1}]$
for nonempty $J$. Fixing any $j\in J$ makes the preceding
postcomposition invertible. Thus each summand is saturated
by the contraction in Lemma~\ref{c08:lem-saturated}, and
finite extension gives saturation of $QY$. This argument
requires no exactness of graded Hom on arbitrary short
exact sequences.

\proofstep{Calculation on translated boxes}
At $a=c\mathbf1+e$ with $e\in B_r$, the free generators
of $D_e(-c)$ have degrees $c+d_\rho$. Evaluation gives
an isomorphism of complexes
\[
 (QY)_{c\mathbf1+e}\simeq
       \bigoplus_\rho (C_ZY)_{c+d_\rho}
\]
by \eqref{eq:coindformula}. Saturation and
Lemma~\ref{c08:lem-CE} now give \eqref{eq:Qformula}.
If $Y$ is null, taking $c=0$ gives vanishing on $B_r$
in the Serre quotient. The propagation argument before
Proposition~\ref{prop:cubeequivalence} gives nullity of $QY$.
Since the construction preserves homotopies and cones, it
therefore induces an exact functor on the quotients.
Conversely take $e=0$ and order the $\zeta_i$ decreasingly.
All the $a_j$ in the basis formula vanish for this
permutation, so $d_\rho=0$. Thus for every $c,i$ the
object $H^i_c(Y)$ is a direct summand of
$G^i_{c\mathbf1}(QY)$. This proves zero detection.

\proofstep{Sums and products}
Choose $C_Z$-saturated representatives $Y_\lambda$.
For a small sum or a countable product denote the
componentwise operation by $F$. Both $F(Y_\lambda)$ and
$F(QY_\lambda)$ are saturated in their respective
categories by Lemma~\ref{c08:lem-saturated}. The canonical
comparison goes from $F(QY_\lambda)$ to $Q(F(Y_\lambda))$
for sums and in the reverse direction for products.
At each vertex of $B_r$ the complex formula above
identifies it with a finite direct sum of comparisons
between $F(C_ZY_\lambda)$ and $C_Z F(Y_\lambda)$ in
specified degrees. In either direction the comparison
commutes with the augmentations from $F(Y_\lambda)$.
Both augmentations are quasi-isomorphisms by saturation
and exactness of componentwise sums and products.
Consequently the comparison has null cone by the same
propagation argument. This proves both assertions.
\end{proof}

\begin{proposition}\label{prop:symadjunction}
We have $P\dashv Q$ on the quotients.
\end{proposition}
\begin{proof}
\proofstep{Unit and counit}
Write $C=C_Z$ with augmentation $a$.
Let $u,v$ be the unit and counit of the graded adjunction
before \eqref{eq:coindformula}, applied termwise. Set
\[
 \eta_M=\mathcal R(a_{PM})\,u_M:M\longrightarrow QPM,
 \qquad
 \epsilon_Y=a_Y^{-1}v_{CY}:PQY\longrightarrow Y.
\]
Here $a_Y$ is inverted in the quotient by
Lemma~\ref{c08:lem-saturated}. These formulas are
natural for ordinary maps. Since $P,Q$ descend, the
naturality squares commute also for inverses of
denominators and hence for all quotient morphisms.

\proofstep{Comparing the two augmentations}
In $C^2Y$ use outer and inner tuples $I,J$ of lengths
$p+1,q+1$. For an alternating chart cochain $f$ of
degree $p+q+1$ define the $(p,q)$ component of a
degree $-1$ operator $H:CY\to C^2Y$ by
\[
                   (Hf)_{I,J}=(-1)^p f_{I\,J},
\]
where $I\,J$ is concatenation and repeated indices give
zero. The successive localizations identify canonically
with localization at the combined list. Then
\[
                  dH+Hd=a_{CY}-Ca_Y .
\]
Indeed, in $Hd$ deletion of index $s$ in $I$ has sign
$(-1)^{p+s}$ and deletion of index $t$ in $J$ has
sign $(-1)^{1+t}$, numbering from zero in each block.
For $p>0$ the first terms cancel the outer differential
of $H$, whose signs are $(-1)^{p-1+s}$. For $q>0$ the
second terms cancel the inner differential of $H$,
whose signs are $(-1)^t$. The deletion formula remains
valid on repeated tuples since the alternating
differential vanishes there by cancellation.
The surviving deletions for $p=0$ and $q=0$ give
the two augmentations with opposite signs.
Internal differentials cancel because $H$ lowers
total chart degree by one.

\proofstep{Triangle identities}
Naturality of $v$ and the ordinary first triangle give
\[
 \epsilon_{PM}\,P\eta_M
 =a_{PM}^{-1}v_{CPM}\,P\mathcal R(a_{PM})\,Pu_M
 =v_{PM}\,Pu_M=1.
\]
For the other triangle, naturality of $a$ for
$v_{CY}:P\mathcal R CY\to CY$ and the ordinary second
triangle give
\[
\begin{aligned}
 Q\epsilon_Y\,\eta_{QY}
 &= (Qa_Y)^{-1}\mathcal R(Cv_{CY})\,
                   \mathcal R(a_{PQY})\,u_{QY}\\
 &= (Qa_Y)^{-1}\mathcal R(a_{CY})\,
                   \mathcal R(v_{CY})\,u_{QY}\\
 &= (Qa_Y)^{-1}\mathcal R(a_{CY})=1.
\end{aligned}
\]
For the last equality, termwise additive coinduction
preserves the displayed homotopy, so $\mathcal R(a_{CY})$
equals $\mathcal R(Ca_Y)=Qa_Y$ in the homotopy category.
Only $Q$ is applied to an inverse in the quotient.
\end{proof}

Call $Y$ finite if, for $0\le n\le r$, $\ell H^i_n(Y)<\infty$ for all $i$
and $H^i_n(Y)=0$ for $|i|$ large.

\begin{lemma}\label{c08:lem-Qfinite}
$Y$ is finite if and only if $QY$ is finite.
If the initial degrees $0\le n\le r$ have cohomology
supported in $[A,B]$, then $H^i_n(Y)$ vanishes outside
$[A-r,B]$ for $n>r$ and outside $[A,B+r]$ for $n<0$.
For finite $Y$ all these lengths are finite, with
$\sum_i\ell H^i_n(Y)=O_Y((1+|n|)^r)$.
\end{lemma}
\begin{proof}
\proofstep{The initial interval}
By \eqref{eq:Qformula} at $c=0$, the direct sum over
$e\in B_r$ of $G^i_e(QY)$ consists of $2^r r!$
summands drawn from the $H^i_n(Y)$ for $0\le n\le r$.
Every index occurs. Indeed, for $e=0$ arrange the
$\zeta_i$ in a permutation with exactly $n$ ascents
for $0\le n<r$, by placing the largest $n+1$ in
increasing order and then the rest in decreasing order.
For $n=r$ take $e=\mathbf1$ and increasing order.
The formula for $d_\rho$ gives the desired index
in each case. Thus the cohomological supports agree
and finiteness is equivalent in both directions.

\proofstep{A resolution for the two tails}
For $d\ge1$ let $\mathfrak m=(Z_0,\ldots,Z_r)$.
We construct a graded free resolution $L_\bullet$ of
$\mathfrak m^d$ with
\[
 L_j=S(-d-j)^{\beta_j},\qquad
 \beta_j=\binom{d+j-1}{j}\binom{d+r}{r-j}
                         \quad (0\le j\le r).
\]
Adjoin the degree $d$ monomials in decreasing lexicographic
order with $Z_0$ first. For the ideal $I$ of terms preceding
$u$ and the largest index $h$ of a variable dividing $u$,
\[
                    (I:u)=(Z_0,\ldots,Z_{h-1}).
\]
Indeed replacing $Z_h$ by an earlier variable produces
a preceding term. Conversely if $wu$ is divisible by a
preceding monomial $v$, the first exponent increase of
$v$ over $u$ must occur before $h$ since both have
degree $d$. Thus that variable divides $w$. It
suffices to check monomials since $I$ is monomial.

The quotient $(I+(u))/I$ is therefore resolved by the
Koszul complex on those $h$ variables twisted by $-d$.
Indeed it is the tensor product over $k$ of the
one-variable resolutions by multiplication by the
variable and the remaining polynomial ring, followed by
the twist. Exactness follows by splitting over $k$.
Combine this resolution with that of $I$ by taking
direct sums of free terms. Explicitly, lift the degree
zero free generators of the quotient resolution to
$I+(u)$ and include the old generators. The kernel
surjects onto the kernel for the quotient, since a
lift of a relation can be corrected by old generators.
Its kernel under this surjection is precisely the old
relation module. Repeat on these short exact sequences
of kernels, always lifting homogeneously. This constructs
the resolution and stops when both kernels vanish.
There are $\binom{d+h-1}{h}$ choices of $u$ with largest
index $h$, by removing one $Z_h$. Hence the rank in
degree $j$ is
\[
 \sum_{h=j}^r\binom{d+h-1}{h}\binom hj
 =\binom{d+j-1}{j}\sum_{h=j}^r\binom{d+h-1}{h-j}
 =\beta_j
\]
by factorial cancellation and Pascal's identity.

\proofstep{Bounds}
Put $L_j$ in cochain degree $-j$ and write $L^\vee$
for the graded $S$-dual complex. The augmentation
$L\to S$ induced by inclusion of the ideal becomes
a homotopy equivalence on every chart. Indeed some
$Z_i^d$ becomes a unit and the augmented exact sequence
splits successively from the free target, each kernel
being projective. The dual $S\to L^\vee$ has the same
property. Tensoring both maps over $S$ with $C_ZY$
therefore gives quasi-isomorphisms by finite filtration
in chart degree. Filtering instead by resolution degree
and using the long exact sequences gives
\[
\begin{aligned}
 \ell H^i_{r+d}(Y)&\le\sum_{j=0}^r\beta_j\,\ell H^{i+j}_{r-j}(Y),\\
 \ell H^i_{-d}(Y)&\le\sum_{j=0}^r\beta_j\,\ell H^{i-j}_{j}(Y).
\end{aligned}
\]
Indeed the terms at the indicated gradings are copies of
$(C_ZY)_{r-j}[j]$ and $(C_ZY)_j[-j]$, respectively.
This proves the support assertions and, on summing over
$i$, the length bound since each $\beta_j$ has degree $r$
in $d$.

\proofstep{Sharpness}
Take a right coefficient module $U$ of positive finite
length when available. The chart cohomology of $S\otimes U$
has a copy of $U$ in degree zero for each monomial with
nonnegative exponents and in degree $r$ for each Laurent
monomial with all exponents negative. Indeed a monomial
occurs precisely on subsets containing its negative
indices. If any index lies outside this set, insertion
of that index contracts the corresponding complex,
including the empty subset only when there are no
negative indices. In that case removing the empty subset
leaves one copy in degree zero. If all indices are negative
only the full subset occurs. Thus $S(-r)\otimes U$ has
initial support $\{0\}$ and nonzero $H^r_{-1}$, while
$S(-r-1)\otimes U$ has initial support $\{r\}$ and
nonzero $H^0_{r+1}$. Counting nonnegative monomials
of degree $n$ gives $\binom{n+r}{r}$, so the growth
exponent is sharp as well.
\end{proof}

\subsection{The permutation filtration}\label{c08:permutation}

\sectionopening{In this subsection, we prove that $QPM$ is an iterated
extension of the permuted twists $(w^*M)(u(w))$, $w\in\mathfrak S_r$
(Theorem~\ref{thm:graphfiltration}), used in
Theorem~\ref{thm:sourcecuts}.}

For a permutation $w$ of $[r]$ use
$(w^*M)_n=M_{n\circ w^{-1}}$ with the $i$-th pair of
variables acting by the old $w(i)$-th pair. Define
\[
      u_i(w)=\#\{j:(i-j)(w(i)-w(j))<0\}.
\]
Thus $0\le u_i(w)\le r-1$.

\begin{theorem}\label{thm:graphfiltration}
For every $M$ in $\mathcal P_r$, $QPM$ is obtained
by successive extensions from the $r!$ objects
\[
                          (w^*M)(u(w))
                       \qquad(w\in\mathfrak S_r),
\]
using each permutation once in increasing lexicographic
order of $(w(1),\ldots,w(r))$. The first map
$M\to QPM$ is the adjunction unit. In particular there is
no cochain shift and no restriction on $p$ relative
to $r$.
\end{theorem}

\begin{proof}
\proofstep{The graph algebra} Use two sets of variables $x_j=(x_{j0},x_{j1})$ and
$y_i=(y_{i0},y_{i1})$ for the pairs in $T$, and form
\[
  W=T_x\otimes_S T_y
      =k[x,y]/(E_m(y)-E_m(x):0\le m\le r).
\]
Grade by
$G=(\Z^r\oplus\Z^r)/\Z(\mathbf1,-\mathbf1)$, using
the first and second factors for $x$ and $y$.
For a graded quotient $D$ of $W$ and a graded $T_x$-module
$N$, regard $N$ as $G$-graded using the first factor,
and use the $T_y$-module
\[
      \mathcal H_{b,c}(D,N)_n=
             \operatorname{Hom}_{T_x}^{(b,c+n)}(D,N),
                  \qquad b,c,n\in\Z^r.
\]
The superscript denotes maps raising degree by the
indicated class in $G$. Multiplication by $y$ acts
by precomposition. We have
\begin{equation}\label{eq:graphhom}
               \mathcal H_{0,0}(W,N)=\mathcal R P N.
\end{equation}
Indeed restrict a functional to $1\otimes T_y$.
An element of $y$-degree $a$ must have image in class
$(0,a+n)$, which belongs to the first factor exactly
when $a+n=m\mathbf1$ for some $m\in\Z$. Its class
is then $(m\mathbf1,0)$. The balancing relation over
$S$ therefore gives a degree-preserving $S$-linear map
\[
                  \bigoplus_m (T_y)_{m\mathbf1-n}
                               \longrightarrow PN .
\]
Conversely extend this map by zero on all other degrees
of $T_y$. It remains $S$-linear because adding a diagonal
degree preserves both the indicated coset and its complement.
Thus $f$ so extended gives the inverse functional
$x\otimes y\mapsto x f(y)$. Both constructions commute with
precomposition by multiplication in $T_y$, giving
\eqref{eq:graphhom} by the graded coinduction formula.
Since $C_ZPM=PC_EM$ by \eqref{eq:diagcech}, the complex
representing $QPM$ is $\mathcal H_{0,0}(W,C_E M)$,
with $x$-variables on $M$.

\proofstep{Matching over a chart}
Work over $A=T_x[E_m(x)^{-1}]$ for any $m$.
Write $[s,t]=s_0t_1-s_1t_0$ and $L_s=s_0U+s_1V$.
Match $y_1,\ldots,y_{i-1}$ to distinct
$x_{w(1)},\ldots,x_{w(i-1)}$ by imposing
$[y_j,x_{w(j)}]=0$. Denote the resulting quotient of
$W$ by $D$ and put $D_A=A\otimes_{T_x}D$.
Every coordinate pair generates the unit ideal since
$E_m(x)=E_m(y)$ is invertible and expansion in the
chosen pair expresses it as a linear combination of
the two entries. For a matched pair $s=x_{w(j)}$,
$t=y_j$, choose $c,d$ with $cs_0+ds_1=1$ by dividing
this expansion by $E_m(x)$. Both coefficients have
degree $(-e_{w(j)},0)$. The matrix
\[
           \begin{pmatrix}s_0&s_1\\-d&c\end{pmatrix}
\]
has determinant one. Multiplying the row $t$ by its
inverse gives $(ct_0+dt_1,[s,t])=(\lambda_j,0)$.
Hence $t=\lambda_j s$ and $\lambda_j$ is a unit since
$t$ generates the unit ideal. Applying the row $(c,d)$
to this equality shows uniqueness, hence compatibility
on intersections of charts.

\proofstep{The next factor}
The displayed matrix gives an invertible change of
variables taking $U$ to $L_s$ in $D_A[U,V]$.
Multiplication by $U$ is injective over any coefficient
ring, so multiplication by $L_s$ is injective even if
$D_A$ has zero divisors. Cancelling the matched factors
from $\prod_j L_{y_j}=\prod_j L_{x_j}$ gives
\[
       \left(\prod_{j<i}\lambda_j\right)
       \prod_{j\ge i} L_{y_j}=\prod_{j\ {\rm unused}} L_{x_j}.
\]
For $i\le r$ evaluate at $(U,V)=(-y_{i1},y_{i0})$ to get
\begin{equation}\label{eq:nextfactor}
                \prod_{j\ {\rm unused}} [y_i,x_j]=0
                           \quad\text{in }D_A .
\end{equation}
For $i=r+1$ we get $\prod_j\lambda_j=1$. Thus after
all matches there is a graded isomorphism
\begin{equation}\label{eq:finalgraph}
    D_A\simeq A[\lambda_1^{\pm1},\ldots,\lambda_r^{\pm1}]
                        /(\textstyle\prod_i\lambda_i-1),
    \qquad \deg\lambda_i=(-e_{w(i)},e_i).
\end{equation}
Indeed the degrees sum to zero in $G$. Sending the
Laurent generators to the ratios defines one map.
Conversely $y_i\mapsto\lambda_i x_{w(i)}$ respects the
determinants and preserves the product of the binary
forms, hence all coefficient relations. These maps are
inverse by the ratio formula. Eliminating $\lambda_r$
gives a free $A$-module with basis indexed by
$\Z^{r-1}$, including the rank-one case $r=1$.

\proofstep{Split exact sequences}
For the current $i$ choose an unused target $j$, let
$t=[y_i,x_j]$ and put $g=\prod_{a\in J}[y_i,x_a]$
for a subset $J$ of the other unused targets. We claim
\begin{equation}\label{eq:graphsplit}
  0\to D_A/(g)\xrightarrow{\ t\ }D_A/(tg)
                              \to D_A/(t)\to0
\end{equation}
is exact and split over $A$, with all three modules
admitting homogeneous $A$-bases. Multiplication by $t$
has degree $\delta=(e_j,e_i)$ in $G$.

Induct on the number of unmatched pairs, proving for
every partial matching that $D_A$ has a homogeneous
$A$-basis. For zero unmatched pairs use the Laurent
basis in \eqref{eq:finalgraph}. At a fixed partial
matching with unmatched pairs, prove the same assertion
for the quotient by any product of distinct factors
$[y_i,x_a]$ over unused $a$, by induction on the number
of factors. The empty product gives the zero module.
For a nonempty product $tg$, the left term of
\eqref{eq:graphsplit} has a homogeneous basis by the
inner induction. The right term has one by the outer
induction, since it adds the match $i\mapsto j$.

The kernel of the quotient on the right is $(t)/(tg)$,
the image of the first map. For injectivity suppose
$tz=tgq$ in $D_A$. Then the class of $z$ modulo $g$
is killed by both $t$ and $g$. Set
\[
                    d=\prod_{a\in J}[x_j,x_a]\in A .
\]
In $D_A/(t)$ we have $y_i=\lambda x_j$ for a unit
$\lambda$, hence $g=\lambda^{|J|}d$ there. Lifting
$\lambda^{-|J|}$ to $D_A$ shows that $d\in(t,g)$.
Thus $d$ kills the class of $z$. Each determinant in
$d$ is a difference of distinct monomials, so $d$ is
nonzero in the localized polynomial domain $A$.
Freeness of $D_A/(g)$ over $A$ forces the class to vanish.

Lift each homogeneous basis element of the right term
to the component of the same degree in the middle.
Together with $t$ times the basis of the left term these
lifts give a homogeneous basis by exactness. This proves
the splitting and completes the inner induction.
Taking the full product gives $D_A$ itself by
\eqref{eq:nextfactor}, completing the outer induction.
In particular no determinant $[x_j,x_a]$ was inverted.

\proofstep{Passage to functionals}
Write $N=C_E M$. We obtain the short exact sequence
of complexes
\[
 0\to\mathcal H_{b,c}(D/(t),N)
 \to\mathcal H_{b,c}(D/(tg),N)
 \xrightarrow{\,t^*\,}\mathcal H_{b+e_j,c+e_i}(D/(g),N)
 \to0 .
\]
Here the arrows are precomposition with quotient and
multiplication by $t$, respectively, before localization.
They commute with the $T_y$-action by commutativity
and with the right $R$-action on values.

To check exactness, work in each cochain degree and
each of its finitely many chart summands. On such a
summand some $E_m(x)$ acts invertibly. Every homogeneous
functional extends uniquely to the corresponding
localized argument by sending $z/E_m(x)^l$ to
$E_m(x)^{-l}f(z)$. Thus we may apply
\eqref{eq:graphsplit}. The basis splitting gives a
retraction of multiplication by $t$ of degree $-\delta$,
by sending $t$ times each basis vector back to that
vector and the chosen lifts to zero. Composing with
this retraction lifts every functional of degree
$(b+e_j,c+e_i+n)$ to one of degree $(b,c+n)$.
A functional killing the image of multiplication by
$t$ factors uniquely through the right quotient,
proving exactness.

Only the defining arrows need to commute with chart
restrictions, which they do by precomposition. The
chosen splittings serve solely to prove surjectivity.
The cone of the injection maps onto the last complex
with kernel isomorphic to the cone of the identity
of the first complex. This quasi-isomorphism becomes
invertible in the quotient by
Lemma~\ref{c08:lem-saturated}, giving the required
triangle. For the full product, passage from $D$ to
its quotient by that product leaves the functionals
unchanged since the product vanishes on every chart
by \eqref{eq:nextfactor}.

\proofstep{The weights}
Fix a complete matching $w$. On a chart the Laurent
basis in \eqref{eq:finalgraph} is indexed by
$h\in\Z^r/\Z\mathbf1$, since $\prod_i\lambda_i=1$.
The degree of $\lambda^h$ is $(-h\circ w^{-1},h)$
in $G$. A functional of degree $(b,c+n)$ can therefore
be nonzero only on the basis class satisfying
$h+c+n=l\mathbf1$ for some integer $l$. Its value
has $x$-degree
\[
 b-h\circ w^{-1}+l\mathbf1
       =b+(c+n)\circ w^{-1}
       =(n+c+b\circ w)\circ w^{-1}.
\]
Evaluation at $\lambda^{-c-n}$ is bijective onto this
component of the chart summand of $N=C_EM$, with inverse
given by extending $A$-linearly and setting the other
basis values to zero. The ratios agree on intersections,
so these evaluations commute with chart restrictions.
They also commute with the internal differential and
the right $R$-action. For $\nu=0,1$ the equality
\[
 y_{i\nu}\lambda^{-c-n-e_i}
       =x_{w(i),\nu}\lambda^{-c-n}
\]
shows that precomposition gives exactly the permuted
action. Thus the complete graph contributes the complex
$(w^*N)(c+b\circ w)$ without a cochain shift.

\proofstep{Order and multiplicities}
Consider the unused targets for $y_i$ in increasing order.
In the short exact sequence of functionals the subcomplex
for $D/(t)$ matches $y_i$ with the current target, and one
passes to $y_{i+1}$. The quotient for $D/(g)$ omits this target
and passes to the next one for $y_i$. Omitting all targets
gives the zero complex since the empty product is one.
In each sequence first take the filtration of the
subcomplex, then the inverse images of the filtration
of the quotient, omitting its initial zero. Consecutive
inverse images have the same successive quotients as
the original filtration by surjectivity. This constructs
a filtration by subcomplexes on representatives. Its
nonempty choices enumerate all permutations exactly
once in increasing lexicographic order.

Starting at $b=c=0$, the omitted targets for a given
$w$ at step $i$ are precisely $w(j)$ with $j>i$ and
$w(j)<w(i)$. Each such omission adds $e_i$ to $c$ and
$e_{w(j)}$ to $b$, hence $e_j$ to $b\circ w$. Thus
$c+b\circ w=u(w)$, counting each inversion at both
ends. Passing to triangles in the quotient replaces
$N$ by $M$ via the augmentation, since permutations
and twists preserve denominators.

\proofstep{The first map}
For the identity permutation each $y_i$ is matched with
the first unused target, so the inclusion of the first term is precomposition
with the quotient onto the identity graph. For
$z\in N_n$ and a homogeneous $f(y)$ of degree
$l\mathbf1-n$, on that graph we have
\[
              f(y)=\lambda^{l\mathbf1-n}f(x)
                   =\lambda^{-n} f(x).
\]
Thus under \eqref{eq:graphhom} the inclusion sends
$z$ to the functional $f\mapsto f(x)z$.
Composing with $M\to N$ gives the ordinary graded unit
followed by coinduction of $PM\to PN=C_ZPM$.
This is precisely the unit of
Proposition~\ref{prop:symadjunction}.
\end{proof}

\subsection{A second graded algebra}\label{c08:secondalg}

\sectionopening{In this subsection, we introduce a graded algebra $B$ with
central coordinates satisfying \eqref{eq:raystrong}, the category
$\mathcal B$ and the functor $D:\mathcal B\to\mathcal S$, and prove that
$D$ and $U=QD$ detect zero (Lemma~\ref{lem:raydetection}).}

Let $B$ be a unital associative $k$-algebra graded by an
abelian group $\Gamma$, with central $x_0,\ldots,x_r$
in common degree $h$. Assume that for all $g\in\Gamma$
and all $i$ there is a nonnegative integer $N$ such that
\begin{equation}\label{eq:raystrong}
            x_i^N\in\sum_{n\in\Z} B_{g+(N-n)h}B_{nh-g}.
\end{equation}
The products here denote additive spans. Projecting
to degree $Nh$, this is equivalent to
$x_i^N\in\sum_n B\,B_{nh-g}$ for some $N\ge0$. Use the large category
$\mathcal B$ given by $C_x$ above, for graded left
$B$-modules with commuting right $R$-action. Take
\[
       D:\mathcal B\longrightarrow\mathcal S,\qquad
       (DX)_n=X_{nh},\quad Z_j\text{ acting by }x_j.
\]
If $h$ has finite order this uses a separate copy for
each $n$. Independently of
\eqref{eq:raystrong} we have $C_Z D=D C_x$. Indeed
for a nonempty chart index set $J$, both localizations
in degree $n$ have terms $X_{(n+l|J|)h}$ for $l\ge0$
and transition multiplication by $\prod_{j\in J}x_j$.
These identifications preserve restrictions and augmentations.
Thus $D$ preserves null objects and saturated representatives.
It descends as an exact functor and preserves small sums
and countable products by componentwise calculation on
saturated representatives in
Lemma~\ref{c08:lem-saturated}.

\begin{lemma}\label{lem:raydetection}
$D$ detects zero. Conversely, if some right $R$-module
has positive length, detection of zero by $D$ requires
\eqref{eq:raystrong}. If we call $X$ finite when $DX$ is
finite, then under \eqref{eq:raystrong} the functor
$U=QD$ preserves and reflects finiteness, detects zero
and satisfies \eqref{eq:windowformula} with
$H^i_n(X)=H^i_n(DX)$ on every box.
\end{lemma}
\begin{proof}
\proofstep{Testing on the charts}
A complex $X$ is null exactly when each
$X[x_i^{-1}]$ has cohomology of length zero in every
grading. Indeed localization preserves this vanishing
condition by exactness and directed continuity of length.
More explicitly, in degree $g$ the localized cohomology
is a directed union of images from the degrees $g+lh$.
Each image has length zero if the corresponding source
does, or even if some later transition from that source
has image of length zero. If $X$ is null, apply this
to $C_xX$ and use the contraction of the localized
augmentation in Lemma~\ref{c08:lem-saturated}.
Conversely the single-chart condition persists on
intersections, so finite filtration by chart degree
gives the required vanishing for $C_xX$.

\proofstep{Sufficiency}
Suppose $DX=0$. Fix $i$ and a cohomological degree
$j$, and put $L=H^j(X[x_i^{-1}])$ before taking the
Serre quotient. By the chart test applied to $DX$,
$\ell L_{nh}=0$ for every $n\in\Z$. For fixed $g$
write \eqref{eq:raystrong} as a finite sum
$x_i^N=\sum_s a_s b_s$ with
$b_s\in B_{n_sh-g}$ and $a_s\in B_{g+(N-n_s)h}$.
The composite of right $R$-linear maps
\[
 L_g\xrightarrow{\,z\mapsto(b_sz)_s\,}
 \bigoplus_s L_{n_sh}
 \xrightarrow{\,(z_s)\mapsto x_i^{-N}\sum_s a_s z_s\,}
 L_g
\]
is the identity. Hence $\ell L_g=0$ and the chart test
gives $X=0$. This uses the indicated order of the factors
even for noncommutative $B$. Neither a common exponent
over all $g$ nor distinct degrees $n_sh$ are required.

\proofstep{Necessity}
If \eqref{eq:raystrong} fails at $g,i$, let $I$ be the
graded left ideal generated by $\bigcup_n B_{nh-g}$.
No power of $x_i$ belongs to $I$. Take a right
$R$-module $V$ of positive length and place
\[
                 X=(B/I)(-g)\otimes_k V
\]
in cochain degree zero. Every component $X_{nh}$
vanishes, whereas the class of $1$ in degree $g$
survives localization at $x_i$. Indeed its vanishing
would put a power of $x_i$ in $I$. Tensoring the line
spanned by this localized class with $V$ embeds $V$
in $X[x_i^{-1}]_g$ since $k$ is a field. Thus $X$ is
nonzero by the chart test although $DX=0$.

Finally, Lemma~\ref{c08:lem-Qfinite} applied to $DX$
gives the finiteness equivalence. Lemma~\ref{c08:lem-Q}
gives zero detection for the composite and the natural
formula \eqref{eq:Qformula} at $c=c_0$, which is
\eqref{eq:windowformula}.
\end{proof}

\subsection{An explicit left adjoint}\label{c08:leftadjoint}

\sectionopening{In this subsection, we construct the Koszul resolution
$P_\bullet$ (Lemma~\ref{c08:lem-koszul}) and the left adjoint $F_B$ of $D$
(Lemma~\ref{lem:rayfree}), on unbounded complexes.}

For
a graded $S$-module complex $Y$ take the Koszul complex
$P_\bullet Y$ of the operators
\[
                    Z_j\otimes1-1\otimes Z_j
                       \quad\text{on } S\otimes Y .
\]
Thus the term in resolution degree $-a$ is
$(S\otimes Y)(-a)\otimes\bigwedge^a k^{r+1}$, with
differential the sum of the operators times the exterior
contractions, and cochain differential $(-1)^a \partial_Y$.
Write $P_\bullet$ throughout for the total complex,
distinguishing it from diagonal restriction $P$.
The augmentation $d_Y:P_\bullet Y\to Y$ is multiplication
in resolution degree zero.

\begin{lemma}\label{c08:lem-koszul}
The augmentation $d_Y:P_\bullet Y\to Y$ is a quasi-isomorphism.
The two maps $d_{P_\bullet Y},P_\bullet d_Y:P_\bullet^2Y\to
P_\bullet Y$ have a common natural section on complexes.
\end{lemma}
\begin{proof}
\proofstep{Contraction}
Use copies $S_0,S_1$ of $S$ with variables $Z_j^{(0)},Z_j^{(1)}$.
Before tensoring over $S_1$ with $Y$, the resolution is
the complex $K_{01}$ on $S_0\otimes S_1$ with exterior
generators $e_j^{01}$ of cochain degree $-1$ and internal
degree one. Its differential is the graded derivation
\[
             \partial e_j^{01}=Z_j^{(0)}-Z_j^{(1)}=z_j .
\]
Thus $\partial$ preserves internal degree. The variables
$z_j$ freely generate the polynomial ring over $S_1$ by
the inverse substitution $Z_j^{(0)}=z_j+Z_j^{(1)}$.
The augmentation sets all $z_j$ and exterior generators
equal to zero.

In a single factor $k[z]e\to k[z]$ with $\partial e=z$,
let $p$ project onto the constants and let $s$ send
$z^m$ to $z^{m-1}e$ for $m\ge1$, vanishing on $1$ and
on $k[z]e$. Directly $\partial s+s\partial=1-p$.
On the tensor product in increasing index order take
\[
            H=\sum_{j=0}^r p^{\otimes j}\otimes s
                                      \otimes 1^{\otimes(r-j)}
\]
with the sign $(-1)^{\sum_{i<j}q_i}$ on tensor factors
of cochain degrees $q_i$, extending over $S_1$.
Differentials on the other factors cancel in the
anticommutator. The remaining terms telescope to
$1-p^{\otimes(r+1)}$. This contraction preserves internal
degree and is right $S_1$-linear. Thus it tensors with
$Y$, where the two terms involving $\partial_Y$ cancel since
$H$ changes the parity of the resolution degree.
The projection becomes augmentation followed by
$y\mapsto1\otimes y$. This proves the quasi-isomorphism
even for unbounded $Y$. The contraction respects the
right $R$-action but need not be left $S_0$-linear.

\proofstep{A common section}
Introduce a third copy $S_2$. The map
\[
 K_{02}\longrightarrow K_{01}\otimes_{S_1} K_{12},
 \qquad e_j^{02}\longmapsto e_j^{01}\otimes1+1\otimes e_j^{12}
\]
uses the outer copies $S_0,S_2$ on coefficients.
With the graded tensor signs these images square to
zero and anticommute, so the map extends to the exterior
algebra in every characteristic. Its differential on
each generator is $Z_j^{(0)}-Z_j^{(2)}$ by cancellation
of the middle variable. Augmenting either factor
identifies the adjacent coefficient rings and kills
just its own exterior generators, so either composite
is the identity after relabelling. Tensoring over $S_2$
with $Y$ gives the asserted section $\Delta_Y$.
Unlike the contraction, it is linear over the left
copy of $S$.
\end{proof}

For a graded $S$-complex $L$ put $B\otimes_S L$ in
the $\Gamma$-grading by giving $b_g\otimes l_n$ degree
$g+nh$, using $Z_j\mapsto x_j$. The balancing relation
moves degree $h$ from one factor to the other, so
this grading also works when $h$ has finite order. Define
\[
                        F_B Y=B\otimes_S P_\bullet Y .
\]
For a homotopy $s$ on the coefficient complexes use
$(-1)^a(1\otimes s)$ in resolution degree $-a$,
acting trivially on the exterior factor. The signs
cancel the two resolution terms and remove the sign
on the internal differential. Likewise the identity on
the target and $(-1)^a$ on the shifted source identify
$P_\bullet(\operatorname{Cone} f)$ with
$\operatorname{Cone}(P_\bullet f)$, since the
off-diagonal term in the former is $(-1)^a f$.
Only finitely many resolution terms enter each total
degree. Tensoring with $B$ preserves these homotopies
and cone identifications by additivity, proving exactness
on homotopy categories without flatness of $B$.

\begin{lemma}\label{lem:rayfree}
There is a natural adjunction $F_B\dashv D$ on the
quotients. With $V=\bigoplus_n B_{nh}$ in its integer
grading we have
\begin{equation}\label{eq:raytensor}
               D F_B Y=V\otimes_S P_\bullet Y .
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Null homotopies}
Write $K=P_\bullet$ and $L=B\otimes_S-$, so $F_B=LK$.
The total complex $F_B Y$ is the Koszul complex of
$x_j\otimes1-1\otimes Z_j$ on $B\otimes Y$.
Let $s_j$ denote exterior multiplication on the left by
the $j$-th basis vector. It has cochain degree $-1$ and
internal degree $h$. With $\iota_i$ denoting exterior
contraction we have $\iota_i s_j+s_j\iota_i=\delta_{ij}$
by the alternating deletion formula, and the signed
coefficient differential anticommutes with $s_j$.
Thus for the total differential $\partial$,
\[
       \partial s_j+s_j\partial=x_j\otimes1-1\otimes Z_j.
\]
In particular the two actions on cohomology agree also
after localizing either set of variables.

\proofstep{Comparison with \v Cech complexes}
If one chart variable acts invertibly on the cohomology
of a complex, augmentation to the corresponding chart
complex for the entire list is a quasi-isomorphism.
Indeed localization at that variable is then a
quasi-isomorphism by exactness and the direct limit
description. The chart functor preserves this
quasi-isomorphism by finite filtration. On the localized
complex the augmentation is a quasi-isomorphism by
the insertion homotopy of Lemma~\ref{c08:lem-saturated}.
The claim follows from the naturality square.

Apply this observation to the arrows
\[
           C_x F_B Y\longrightarrow C_x F_B C_Z Y
                             \longleftarrow F_B C_Z Y .
\]
In the Koszul description, localization on the $Y$ side
is localization at the operators $1\otimes Z_j$ since
the tensor product is over $k$. Both lists act in the
common $\Gamma$-grading. Moving a chart direction of
degree $q$ past resolution degree $-a$ introduces
$(-1)^{aq}$, the sign that exchanges the two total
differentials. The augmentations enter in chart degree
zero and acquire no sign. For the left arrow filter by
$x$-chart degree. Each summand in a layer has some $x_j$
invertible, so $1\otimes Z_j$ acts invertibly on its
cohomology by the homotopy above. The observation gives
a quasi-isomorphism on every layer. For the right arrow
filter by $Z$-chart degree and use the same observation
with $x_j$ acting invertibly on cohomology. Both
filtrations are finite, proving the two comparisons
for unbounded $Y$.

\proofstep{Descent and the grading}
If $Y$ is null, filter $F_B C_ZY$ by resolution degree.
In degree $g$ the layer of resolution degree $-a$ is
a sum of $\binom{r+1}{a}$ copies of
\[
       \bigoplus_{j\in\Z} B_{g-(j+a)h}\otimes_k
                                  (C_ZY)_j[a].
\]
Even if $h$ has finite order, the integer indices $j$
are retained. Choosing homogeneous coefficient bases
over $k$ reduces this to a sum of shifted components
of $C_ZY$. Its cohomology has length zero by exactness
of sums and directed continuity of length. The two
comparisons therefore give nullity of $F_B Y$, proving
descent.

More generally, for any $g\in\Gamma$ put
$V^{(g)}_m=B_{g+mh}$ with a separate copy for each $m$.
For a graded $S$-complex $W$ we have
\[
           D((LW)(g))=V^{(g)}\otimes_S W .
\]
Indeed in integer degree $n$ both sides start with
$\bigoplus_j B_{g+(n-j)h}\otimes_k W_j$ and impose
the relations $b x_i\otimes w=b\otimes Z_i w$
between adjacent summands. The actions agree since
$x_i$ is central. Taking $g=0$ and $W=KY$ gives
\eqref{eq:raytensor}.

\proofstep{Unit and counit}
Before localization $L\dashv D$ by the maps
$\iota_W:w\mapsto1\otimes w$ and
$\pi_X:b\otimes x\mapsto bx$, applied termwise.
They respect degrees and balancing and satisfy both
triangles on pure tensors. On the quotients set
\[
 \eta_Y=\iota_{KY}\,d_Y^{-1},\qquad
 \epsilon_X=\pi_X\,L(d_{DX}).
\]
The augmentation is invertible there by
Lemma~\ref{c08:lem-koszul}. Both composites are natural
on ordinary maps and hence on inverses of denominators
since their endpoint functors descend. Only the composite
$LK$ needs to descend on the left.

Naturality of $\iota$ and the ordinary triangle give
\[
 D\epsilon_X\,\eta_{DX}
 =D\pi_X\,DL(d_{DX})\,\iota_{KDX}\,d_{DX}^{-1}
 =D\pi_X\,\iota_{DX}=1.
\]
For the other triangle apply naturality of $d$ to
$\iota_{KY}:KY\to DLKY$ and use the ordinary triangle
at $KY$. This gives
\[
\begin{aligned}
 \epsilon_{F_B Y}\,F_B\eta_Y
 &=\pi_{LKY}\,L(d_{DLKY})\,LK(\iota_{KY})\,(F_B d_Y)^{-1}\\
 &=\pi_{LKY}\,L(\iota_{KY})\,L(d_{KY})\,(F_B d_Y)^{-1}\\
 &=L(d_{KY})\,(F_B d_Y)^{-1}.
\end{aligned}
\]
By Lemma~\ref{c08:lem-koszul}, $L(\Delta_Y)$ is a
right inverse to both $F_B d_Y$ and $L(d_{KY})$ on
complexes. Since $F_B d_Y$ is invertible in the
quotient, its inverse there is $L(\Delta_Y)$. The last
display is therefore the identity.
\end{proof}

\subsection{A finite list of twists with arbitrary multiplicities}\label{c08:finitelist}

\sectionopening{In this subsection, we prove that under
\eqref{eq:rayregular} the object $DF_BY$ is an iterated extension of sums
of $Y(-m-j)[j]$, $0\le j\le r$ (Proposition~\ref{prop:rayresolution});
the argument is used again in Section~\ref{sec:splitray}.}

For the application assume that for some integer $a$,
\begin{equation}\label{eq:rayregular}
               H^i(C_Z V)_n=0\qquad(i>0,\ n\ge a).
\end{equation}
Here $V$ is an ordinary graded $S$-module, without an
$R$-action, and vanishing is literal. Set $m=a+r$
in this application.

\begin{proposition}\label{prop:rayresolution}
Under \eqref{eq:rayregular}, $D F_B Y$ is obtained in
$\mathcal S$ by extensions of sums of
\[
                      Y(-m-j)[j],\qquad 0\le j\le r .
\]
More generally this holds for any integer $m$ satisfying
\[
                  H^q(C_Z V)_{m-q}=0\qquad(1\le q\le r).
\]
These $r$ vanishings are necessary and sufficient for
$M=\bigoplus_{n\ge m}H^0(C_Z V)_n$ to have a graded
free resolution of length at most $r$ with term in
homological degree $j$ a sum of copies of $S(-m-j)$.
There is no finite generation assumption on $V$.
\end{proposition}

\begin{proof}
\proofstep{Reduction to sections}
For $m=a+r$ the stated vanishings follow since
$m-q\ge a$. For any $m$, both maps
$V\to H^0(C_Z V)\leftarrow M$ become isomorphisms on
localizing at any coordinate. For the first use exact
localization and the chart contraction. For the second,
multiply a homogeneous section by a high enough power
of the inverted coordinate to reach degree at least $m$.
Thus $C_ZM$ and $C_ZV$ have the same cohomology.

\proofstep{Propagation from one diagonal}
Let $K$ be the Koszul complex on $Z_0,\ldots,Z_r$
with $K_j=S(-j)\otimes_k\bigwedge^j k^{r+1}$. It resolves
$k$ by the one-variable contractions in
Lemma~\ref{c08:lem-koszul}. In internal degree $n$ use
the double complex
\[
       (K_j\otimes_S C_Z^q V)_n,\qquad
          \text{total degree }q-j,\qquad
          \partial=\partial_K+(-1)^j\partial_C .
\]
The total complex is acyclic. Indeed in each chart
summand exterior multiplication by the basis vector
of an inverted coordinate divided by that coordinate
contracts the Koszul row. Filter by chart degree,
which ranges from zero to $r$.

We claim $H^q(C_Z V)_n=0$ for $q>0$ and $d=n+q-m\ge0$.
Induct simultaneously in $q$ on $d$, starting with
the assumed vanishings and using chart width for $q>r$.
For $d>0$ a chart cycle at $(0,q)$ is a total cycle.
Write it as $\partial w$. The components of $w$ lie
at $(j,q+j-1)$. If the largest occupied $j$ is positive,
its component is chart-closed, since $\partial_K$ lowers
$j$ and the given cycle lies in column zero. Its chart
cohomology vanishes by induction since
\[
               (n-j)+(q+j-1)-m=d-1 .
\]
Subtract from $w$ the total differential of a primitive
for $(-1)^j\partial_C$ in this column. This removes the
component and alters only lower columns, keeping
$\partial w$ fixed. Iterating leaves a chart primitive
in column zero, proving the claim.

\proofstep{Koszul homology of the truncation}
Consider the section complex
\begin{equation}\label{eq:sectionkoszul}
            \big(K\otimes_S H^0(C_Z V)\big)_n .
\end{equation}
It is exact at position $j$ when $n\ge m+j+1$.
Indeed a section cycle at $(j,0)$ is a total cycle,
since sections are the kernel of the first chart
differential. Its total primitive has components at
$(j+1+q,q)$. As above, remove the highest column for
as long as $q>0$. This is possible by the preceding
claim since $n-j-1-q\ge m-q$. The remaining primitive
at $(j+1,0)$ is chart-closed and gives the required
section boundary. At $j=r+1$ the cycle is zero for
every $n$ since there is no possible primitive position.

Passing to $M$ deletes the terms $j>n-m$.
Whenever $n\ge m+j+1$ the terms needed for exactness
at $j$ are retained. For $n<m+j$ the term itself is
zero. Consequently
\[
 H_j(K\otimes_S M)_n=0\quad(n\ne m+j),\qquad H_{r+1}(K\otimes_S M)=0 .
\]

\proofstep{A linear resolution}
For any bounded below graded module $N$, lift a
homogeneous basis of $N/(Z_0,\ldots,Z_r)N$ to obtain
a map from a graded free module $L$ onto $N$.
Indeed after subtracting a linear combination of the
lifts, every homogeneous element is a sum of coordinates
times elements of lower degree. Degree induction proves
surjectivity even for infinite bases. For the kernel
$N'$ the long exact sequence gives
\[
        H_j(K\otimes_S N')\simeq H_{j+1}(K\otimes_S N)
                                \qquad(j\ge0),
\]
since $L$ is free and the map on $H_0$ is an isomorphism.
Iterating from $M$, the generators at step $j$ are
therefore indexed by a basis of $H_j(K\otimes_S M)_{m+j}$.
All kernels remain bounded below. The kernel after
step $r$ has zero quotient by the coordinate ideal
and vanishes by the same degree induction.

\proofstep{Necessity}
Conversely apply $C_Z$ to such a free resolution.
It computes $C_ZM$ by exactness of the localizations
and finite chart width. In internal degree $m-q$ the
contribution to total degree $q>0$ from column $j$
after chart cohomology is a sum of copies of
$H^{q+j}(C_Z S)_{-q-j}$. These vanish. Indeed for
$q+j<r$ there is no positive intermediate cohomology,
and for $q+j=r$ a monomial with all $r+1$ exponents
negative has degree at most $-r-1$, by the monomial
calculation in Lemma~\ref{c08:lem-Qfinite}. Higher
degrees exceed chart width. Filtering by resolution
degree proves the required vanishing for $M$ and
hence for $V$.

\proofstep{Passage to $Y$}
The initial chart isomorphisms remain isomorphisms
after tensoring with $P_\bullet Y$ on each chart.
Tensor the resolution of $M$ with $P_\bullet Y$.
Each term of the latter is free over $S$ by a homogeneous
$k$-basis of the coefficient spaces, so the augmented
resolution rows remain exact. The total augmented
complex is acyclic even for unbounded $Y$: in a total
cycle the component at the rightmost occupied resolution
column is a row cycle. Subtract the total differential
of a row primitive one column to its left. The new
component can occur only farther left, and the finite
width ends the iteration. Filtering the unaugmented
total complex from the right gives sums of
$P_\bullet Y(-m-j)[j]$, with sign $(-1)^j$ on the
internal differential. The augmentation $d_Y$ and
\eqref{eq:raytensor} now give the asserted extensions.
\end{proof}

\subsection{Phase cuts and an estimate for twists}\label{c08:phasecuts}

\sectionopening{In this subsection, we construct phase cuts on the finite
category of $\mathcal B$ (Theorem~\ref{thm:sourcecuts}) from the results
above and Corollaries~\ref{cor:roughslicing} and~\ref{cor:freeadjust},
and bound arbitrary grading twists (Lemma~\ref{lem:factortriangle},
Proposition~\ref{prop:alltwists}, Corollary~\ref{cor:alltwists},
Lemma~\ref{c08:lem-koszulpair}). These are used in
Sections~\ref{sec:discard} and~\ref{sec:frobpoles}.}

We combine the results, using $r\ge1$ and
$b_0,\varepsilon,v,z,d$ of
Section~\ref{sec:transfercuts}. Use
$\tau=\sigma_{(z,\ldots,z)}$ on the finite category of
the product of lines. In what follows a central
homogeneous element of $B$ acts on graded complexes
as a natural map into the corresponding twist.
These operations descend since $C_x$ commutes with
twists and central actions. They commute with translation
and obey the graded multiplication laws.

\begin{theorem}\label{thm:sourcecuts}
Assume \eqref{eq:raystrong}, \eqref{eq:rayregular} and
\[
                      v\ge |m|+r .
\]
There are phase cuts $\sigma$ on the finite category of
$\mathcal B$ with charge $Z_\tau U$, satisfying all the
phase hypotheses of Section~\ref{sec:phasecuts} and
\begin{align}
 E\le_\sigma t&\ \Longrightarrow\ UE\le_\tau t+d,
        &E>_\sigma t&\ \Longrightarrow\ UE>_\tau t-d ,
                                      \label{eq:rayphases}\\
 m_\tau(UE)\cos(\varepsilon/16)
        &\le m_\sigma(E)\le m_\tau(UE).
                                      \label{eq:raymass}
\end{align}
For every finite diagram in $\mathcal B$ with
$H^i_n(X)=0$ for $i<0$ and $\ell(H^0_n(X))<\infty$
throughout $[c_0,c_0+r]\subseteq[b_0,b_1]$, the conclusions of
Proposition~\ref{prop:window}, \eqref{eq:largeupper}
and Corollary~\ref{cor:commonlow} on the common cut
and error bounds apply. Inheritance of root conditions
retains the extension hypotheses of that corollary.

More generally, keeping \eqref{eq:raystrong}, it suffices
to choose an integer $m$ with
\[
 H^q(C_Z V)_{m-q}=0\quad(1\le q\le r),\qquad
 \delta=\frac{r\max(|m|,|r-1-m|)}{\Im z}
                        \le\frac{\varepsilon}{16}.
\]
In both versions one may replace $d$ in \eqref{eq:rayphases}
by $\delta$ and the cosine in \eqref{eq:raymass} by
$\cos(\delta/2)$.
\end{theorem}
\begin{proof}
\proofstep{The free bound}
Write $y=\Im z$ and $D_m=\max(|m|,|r-1-m|)$.
Under the original assumptions $m=a+r$ satisfies the
vanishings by Proposition~\ref{prop:rayresolution}, and
$D_m\le v$ implies
\[
       \delta\le\frac{\varepsilon rv}{64(r+1)(v+1)}
                                      <\frac{\varepsilon}{64}.
\]
We prove the more general assertion.

We have $F=F_B P\dashv QD=U$ by
Proposition~\ref{prop:symadjunction} and
Lemma~\ref{lem:rayfree}. Both functors are exact.
By Lemmas~\ref{c08:lem-saturated}, \ref{c08:lem-Q}
and \ref{lem:raydetection}, the large categories have
small sums and countable products, $U$ preserves these,
detects zero and preserves and reflects finiteness.
Take a finite $M\le_\tau t$. Applying $Q$ to the
extensions of Proposition~\ref{prop:rayresolution}
for $PM$ and using \eqref{eq:Qt} expresses $UFM$
by extensions of small sums of
\[
           (QPM)(-(m+j)\mathbf1)[j],\qquad 0\le j\le r .
\]
By Theorem~\ref{thm:graphfiltration} the successive
pieces in each summand are
$(w^*M)(u(w)-(m+j)\mathbf1)[j]$. They are finite
by Proposition~\ref{prop:cubeequivalence}. Permutations
preserve $\tau$ since its parameters coincide. Since
$0\le u_i(w)\le r-1$, the turn estimate
\eqref{eq:lineturn} and covariance \eqref{eq:linecovariance}
bound the upper phase after translation by $[j]$ by
\[
 t+\frac{1}{y}\sum_i|u_i(w)-m-j|-j\pi
 \ \le\ t+\delta+j(r/y-\pi)\ \le\ t+\delta .
\]
Here $r/y<\pi$ by the formula for $z$. Closure under
extensions and small sums now gives
$UFM\in\mathcal L_{t+\delta}$, which is
\eqref{eq:freebound} with $\epsilon=\delta$. This
argument allows infinite multiplicities throughout.

\proofstep{Convergence and adjustment}
Work in the larger universe specified in
Subsection~\ref{c08:saturated}. Theorem~\ref{thm:lineslicing}
compares target mass in both directions with total
cohomology length, and \eqref{eq:standardlower}--\eqref{eq:standardupper}
convert common phase bounds to common cohomological bounds.
Hence the two conclusions of Corollary~\ref{cor:quotconverge}
give \eqref{eq:telefinite} and its inverse-system counterpart,
with the masses of the comparison cones tending to zero.
Corollary~\ref{cor:roughslicing} therefore supplies $\rho$.
By \eqref{eq:roughabove}--\eqref{eq:roughbelow} common
$\rho$-bounds transfer to common $\tau$-bounds after $U$.
The source telescope and the fibre for an inverse system
map to their target counterparts since $U$ is exact and
preserves countable sums and products. Finiteness reflects
back, and the estimates on cones transfer for
$\mu(E)=m_\tau(UE)$. This verifies the completeness
criterion following Corollary~\ref{cor:freeadjust}.
Apply that corollary with $\epsilon=\delta\le1/10$.
Equations \eqref{eq:freeangles} and \eqref{eq:freemass}
give precisely the strengthened estimates, hence also
\eqref{eq:rayphases} and \eqref{eq:raymass}.

\proofstep{The common cut}
Keep $d=\varepsilon/8\le1/80$ for the diagram.
Lemma~\ref{lem:raydetection} supplies \eqref{eq:windowformula}
and Corollary~\ref{cor:linewindow} gives the other two
hypotheses of Proposition~\ref{prop:window}. Applying it
on $[c_0,c_0+r]$ gives \eqref{eq:sectionupper} and
\eqref{eq:ordinarylift} with the mass bounds there.
Since $2d+\delta\le5\varepsilon/16<\pi-3$,
Proposition~\ref{c07:prop-largeupper} at $\theta=3$
gives \eqref{eq:largeupper}. The charge is preserved
by construction. Thus Proposition~\ref{prop:lowcomparison}
and Corollary~\ref{cor:commonlow} apply to the selected
arrows, with the same $d$.
\end{proof}

For arbitrary grading shifts we give an explicit argument, which needs
no bound on the regularity of the object being shifted.

\begin{lemma}\label{lem:factortriangle}
Given a triangle $A\to B\to C$ and maps
$X\xrightarrow{f}B\xrightarrow{g}Y$, suppose $X\to C$
factors through $D$ and $A\to Y$ through $E$. Then
$gf$ factors through an object in a triangle
$E\to W\to D$.
\end{lemma}
\begin{proof}
Write $A\xrightarrow{u}B\xrightarrow{v}C$ and choose
$vf=qp$ through $X\xrightarrow{p}D\xrightarrow{q}C$
and $gu=lk$ through $A\xrightarrow{k}E\xrightarrow{l}Y$.
Take a fibre $V\xrightarrow{s}B\oplus D$ of $(v,-q)$.
Since $(v,-q)(f,p)=0$, exactness lifts $(f,p)$ to a
map $h:X\to V$. Applying the octahedral axiom to the
inclusion $B\to B\oplus D$ followed by $(v,-q)$ gives
a triangle $A\xrightarrow{a}V\to D$. Indeed the fibres
of the composite and the second map are $A,V$, and the
cone of the inclusion is $D$. The map of fibre triangles
gives $sa=(u,0)$.

Take $W$ to be the cone of $(a,-k):A\to V\oplus E$.
The map $(g\operatorname{pr}_B s,l)$ kills $(a,-k)$
and hence extends to $W\to Y$. The composite
$X\xrightarrow{h}V\to V\oplus E\to W\to Y$ is $gf$.
The octahedron for $A\to V\oplus E\to V$ gives the
triangle $W\to D\to E[1]$, since the composite is $a$
and the projection has cone $E[1]$. Rotate to conclude.
\end{proof}

\begin{proposition}\label{prop:alltwists}
Assume \eqref{eq:raystrong}. For each $g\in\Gamma$ there is a fixed finite list of
integers $n$ with shifts $[-b]$, $b\ge0$, such that
$D(X(g))$ is a retract of a successive extension of the
objects $(DX)(n)[-b]$ for that list. The list depends
only on $g$ and the algebra with its coordinates.
More precisely, choose expressions
\[
 x_i^{N_i}=\sum_{s\in I_i} a_{is}b_{is},\qquad
 b_{is}\in B_{n_{is}h-g},\qquad
 a_{is}\in B_{g+(N_i-n_{is})h}
\]
as in \eqref{eq:raystrong}. Take one entry
\[
      (n,b)=\left(n_{is}+\sum_{k\in J}N_k,\ |J|\right)
\]
for each $0\le i\le r$, $s\in I_i$ and
$J\subseteq\{0,\ldots,i-1\}$, including repetitions.
\end{proposition}
\begin{proof}
\proofstep{Iterated fibres}
On representative complexes put $L_0=D(X(g))$ and set
\[
 K_i=[S\xrightarrow{Z_i^{N_i}}S(N_i)],\qquad
 T_i=K_{i-1}\otimes_S\cdots\otimes_S K_0,\qquad
 L_i=T_i\otimes_S L_0 ,
\]
where $K_i$ occupies degrees $0,1$ and $T_0=S$.
The differential of $K_i\otimes_S L_i$ sends $(x,y)$
to $(dx,Z_i^{N_i}x-dy)$. The identification
$(x,y)\mapsto(-y,x)$ with the shifted mapping cone
therefore gives a triangle
\[
 L_{i+1}\longrightarrow L_i
                  \xrightarrow{Z_i^{N_i}} L_i(N_i).
\]
After inverting $Z_i$, the inverse to the differential
of $K_i$ contracts that factor. With the sign from
the preceding cochain degrees it contracts the entire
localized tensor product. Thus $L_{r+1}$ is zero on
every chart up to homotopy and is zero in $\mathcal S$.

\proofstep{Factorization of powers}
On $L_0$ we have a factorization
\[
 L_0\xrightarrow{(b_{is})_s}
              \bigoplus_{s\in I_i}(DX)(n_{is})
                    \xrightarrow{(a_{is})_s}L_0(N_i)
\]
of multiplication by $Z_i^{N_i}$. Indeed in degree
$l$ the first multipliers take $X_{lh+g}$ to
$X_{(l+n_{is})h}$ and the second take these to
$X_{(l+N_i)h+g}$. They commute with the right $R$-action
and are $S$-linear by centrality of the coordinates.
Tensor these chain maps with $T_i$ to obtain
\begin{equation}\label{eq:powerfactor}
 L_i\longrightarrow
 H_i=T_i\otimes_S\bigoplus_{s\in I_i}(DX)(n_{is})
 \longrightarrow L_i(N_i).
\end{equation}
Balancing over $S$ identifies the composite with
$Z_i^{N_i}$ on $L_i$. In particular the exponents
chosen at the start suffice throughout.

Filter $H_i$ by retaining tensor degrees at least $b$
in $T_i$. A subset $J$ of size $b$ selects the degree
one terms of precisely those factors. Its contribution
for $s$ is $(DX)(n_{is}+\sum_{k\in J}N_k)[-b]$,
since the coefficient differential has sign $(-1)^b$.
These are the claimed entries for $i$.

\proofstep{Factorization of the identity}
Start with $W_{r+1}=0$ through which $1_{L_{r+1}}$
factors in the quotient. If $1_{L_{i+1}}$ factors
through $W_{i+1}$, so does $L_{i+1}\to L_i$.
The second arrow of the fibre triangle factors through
$H_i$ by \eqref{eq:powerfactor}. Apply
Lemma~\ref{lem:factortriangle} with both middle maps
equal to $1_{L_i}$. This factors $1_{L_i}$ through
$W_i$ in a triangle $W_{i+1}\to W_i\to H_i$.
Descending to zero gives the retraction through $W_0$.
The list has $\sum_i 2^i|I_i|$ entries with $b\le r$.
For a common power $N$ each $s\in I_i$ contributes
$\binom{i}{b}$ copies with $n=n_{is}+bN$.
\end{proof}

\begin{corollary}\label{cor:alltwists}
Use the hypotheses and slicing of Theorem~\ref{thm:sourcecuts}.
For a fixed finite set of $g$ the corresponding twists
and their inverses preserve finiteness and satisfy
\eqref{eq:twistcost} for $v$ sufficiently large.
Both the lower bound on $v$ and the mass constant $c$
can be chosen independently of $\varepsilon,b_0,R$
and the objects. More precisely, use the lists
$\Lambda_g$ in Proposition~\ref{prop:alltwists} for both
signs of each $g$. Require $v\ge |n|$ for all their
entries $(n,b)$. Then the turn is at most $3\varepsilon/32$
and one may take
\[
 c=\max\left\{1,\frac{\exp(1/640)}{\cos(1/320)}
                            \max_g|\Lambda_g|\right\},
\]
counting repetitions and taking the empty maximum as zero.
\end{corollary}
\begin{proof}
\proofstep{Finiteness and phases}
Apply $Q$ to Proposition~\ref{prop:alltwists}. By
\eqref{eq:Qt} the pieces are $(UX)(n\mathbf1)[-b]$.
These are finite for finite $X$ by
Proposition~\ref{prop:cubeequivalence}. Finiteness
is closed under extensions and retracts by cohomology,
and $U$ reflects finiteness by Lemma~\ref{lem:raydetection}.

Write $\delta\le\varepsilon/16$ for the improved error
in Theorem~\ref{thm:sourcecuts}. If $X>_\sigma t$,
then $UX>_\tau t-\delta$. By
Corollary~\ref{cor:linewindow} the pieces lie above
$t-\delta-\varepsilon/64$ for $\tau$, since $[-b]$
raises phases by $b\pi$. So does $U(X(g))$ by closure
under extensions and retracts. By \eqref{eq:roughabove}
the same lower bound holds for $X(g)$ in $\rho$.
The centering argument in Corollary~\ref{cor:freeadjust}
gives $E\le_\sigma s\Rightarrow E\le_\rho s+\eta$
for every $\eta>0$. Taking right orthogonals with
$\eta=\varepsilon/64$ gives
\[
                  X(g)>_\sigma t-3\varepsilon/32 .
\]
Applying this to the inverse twist and taking left
orthogonals gives $X\le_\sigma t\Rightarrow
X(g)\le_\sigma t+3\varepsilon/32$.
In particular $3\varepsilon/32<\pi/6$.

\proofstep{Mass under a horizontal change of parameter}
Change a single parameter of the product of lines by
a real increment $s$ at height $y>0$ and set $a=|s|/y$.
Write $m,Z$ and $m',Z'$ for the two masses and charges.
We claim $m'(E)\le e^a m(E)$. The slope estimate in
the proof of Theorem~\ref{thm:lineslicing}, applied
after permuting the chosen coordinate to the last
position, gives $|Z'(W)-Z(W)|\le a\,m(W)$ for every
finite $W$. The turn is at most $a$ by
\eqref{eq:lineturn}.

Initially suppose $a<\pi/4$. Cut $E$ in the first
slicing into pieces $W$ in intervals of width at most
$u$, with $u+2a\le\pi/2$. In the new slicing each
interval expands by at most $a$ at either end. Thus
\eqref{eq:bisector} gives
\[
 \cos(a+u/2)m'(W)\le |Z'(W)|
                         \le(1+a)m(W).
\]
Sum using subadditivity for $m'$ and cut additivity
for $m$ (Lemmas~\ref{lem:trianglerank}
and~\ref{c07:lem-mass}), then let $u$ decrease to zero.
For arbitrary $a$, divide the increment into $N$
equal steps with $a/N<\pi/4$. At each step the height
is unchanged. The resulting factor is
\[
 \left(\frac{1+a/N}{\cos(a/N)}\right)^N\longrightarrow e^a,
\]
since $\log\cos x=O(x^2)$ near zero. This proves the claim.

\proofstep{Uniform bound for the twists}
Applying the claim successively to all coordinates
and using covariance \eqref{eq:linecovariance} for the
cuts and their charges gives
\[
 m_\tau((UX)(n\mathbf1)[-b])
   =m_{\mathbf z+n\mathbf1}(UX)
   \le \exp(r|n|/\Im z)\,m_\tau(UX).
\]
Here the cochain shift leaves mass unchanged. Since
$|n|\le v$, the exponent is at most
$\varepsilon/64\le1/640$. A retract is a direct
summand by the split triangle, so additivity on direct
sums gives monotonicity on retracts. Subadditivity on
the extensions and Theorem~\ref{thm:sourcecuts} yield
\[
 m_\sigma(X(g))\le m_\tau(U(X(g)))
 \le |\Lambda_g|e^{1/640}m_\tau(UX)
 \le \frac{|\Lambda_g|e^{1/640}}{\cos(1/320)}m_\sigma(X),
\]
using $\delta/2\le1/320$. The lists were fixed before
the scale parameters were chosen.
\end{proof}

\begin{lemma}\label{c08:lem-koszulpair}
Let $x\in B_g$ and $y\in B_{g'}$ be central. Suppose that
for each coordinate $x_j$, $0\le j\le r$, some power
$x_j^{N_j}$ with $N_j\ge1$ belongs to $Bx+By$.
Then for every $E$ in $\mathcal B$, multiplication by
$y$ induces an isomorphism
\[
       F_x(E)\longrightarrow F_x(E)(g'),\qquad
       F_x(E)=C(x:E\to E(g)).
\]
If some right $R$-module has positive length, the power
condition is also necessary for this assertion on all
of $\mathcal B$. For $g'=g$ the isomorphism implies
\eqref{eq:sectioncone} for multiplication by $x$.
\end{lemma}
\begin{proof}
\proofstep{The two homotopies}
Choose a representative of $E$ and write
$F=F_x(E)$ and $G=C(y:F\to F(g'))$ on complexes.
For a map $f:A\to B'$ use the cone
$B'\oplus A[1]$ with differential
$(b,a)\mapsto(db+fa,-da)$. On $F$ the cochain
degree $-1$ map $H:F\to F(g)$ given by
$H(b,a)=(0,b)$ satisfies
\[
            (dH+Hd)(b,a)=(xb,xa).
\]
On $G$ the corresponding homotopy for $x$ is
$\operatorname{diag}(H(g'),-H)$ with target $G(g)$.
The negative sign compensates for the shifted
differential on the second summand, and the cross term
is $H(g')y-yH=0$. The outer cone has its own homotopy
$(b,a)\mapsto(0,b)$ for multiplication by $y$.
Thus both elements kill cohomology, also after every
central localization.

Write $x_j^{N_j}=a_jx+b_jy$ in $B$. On the chart where
$x_j$ is inverted, this power acts both invertibly
and by zero on cohomology. This uses the left module
action on cohomology and requires no centrality of
$a_j,b_j$. Hence the chart test of
Lemma~\ref{lem:raydetection} makes $G$ zero in
$\mathcal B$. The asserted map on $F$ is therefore
invertible. When $g'=g$, exactness of the twist
identifies $F_x(E)(g)$ with $F_x(E(g))$, as required.

\proofstep{Necessity for invertibility}
Suppose no positive power of $x_j$ lies in $I=Bx+By$.
Take a right $R$-module $V$ of positive length and
$E=(B/I)\otimes_k V$ in cochain degree zero. Centrality
makes both $x$ and $y$ act by zero on $E$. But $E$
is nonzero in the quotient, since the localized class
of $1$ at $x_j$ spans a line whose tensor with $V$
embeds in the localized module in degree zero.
Now $F=E(g)\oplus E[1]$ is nonzero and $y$ acts on it
by zero. This proves necessity. The conclusion
\eqref{eq:sectioncone} alone is weaker. For example,
when $g=g'=0$ and $x=y=0$ the twist is the identity,
so that conclusion holds even if a coordinate is
not nilpotent.
\end{proof}

For any finite list of equal-degree pairs satisfying
the power condition, Corollary~\ref{cor:alltwists} and
Lemma~\ref{c08:lem-koszulpair} give the two twist
requirements of Section~\ref{sec:classdescent}.
Indeed internal twists compose by addition of degrees
and commute with cochain translation on representatives.
Multiplication by a central homogeneous element is a
natural map to its twist with the same components after
any other twist or translation. Its naturality square
for a denominator commutes also after inverting that
denominator, so the identities hold on the large quotient
and restrict to its finite category.

For root conditions over a larger field $L$ one needs
a compatible scalar action. For instance an embedding
$L\hookrightarrow Z(B)\cap B_0$ acts on each complex
by central endomorphisms of degree zero. These commute
with every map and hence with all inverses of denominators.
Thus multiplication of a morphism by a scalar agrees
at source and target, giving $L$-bilinear composition.
The twists, sections and inclusion of the finite
category in the large one respect this action. The
root equations themselves remain hypotheses on the
objects to which they are applied.

\section{Localizing the discarded cone}
\label{sec:discard}

\sectionopening{In this section, we prove that the third term $W$ in the
triangle of a phase cut becomes zero after inverting a central section
(Theorem~\ref{thm:offcone}), and deduce this from estimates on poles and
on higher cohomology (Corollary~\ref{cor:smallpoles},
Proposition~\ref{prop:scalarpole}). We use the truncations of
Section~\ref{sec:kronecker}, the functors of Section~\ref{sec:symadj} and
the slicing of Theorem~\ref{thm:sourcecuts}; the results are used in
Section~\ref{sec:frobpoles}.}

For the pairing at the retained corner one has to control this third
term. One can prove that some sections act invertibly on it, as after
Corollary~\ref{cor:commonlow}, or that its localization by a different
section is zero; here we prove the latter. We use only one slicing
on the product of lines, even when the module used to
control poles does not have an action of the entire
graded algebra.

\subsection{Standard truncations and a product of maps}\label{c08:truncations}

\sectionopening{In this subsection, we prove a vanishing criterion for
maps in a translated box (Lemma~\ref{lem:boxghost}) and the consequences
\eqref{eq:nearboxlow}--\eqref{eq:farboxhigh} of \eqref{eq:farangles}
(Lemma~\ref{c08:lem-boxes}), used in Theorem~\ref{thm:offcone}.}

For $c\in\Z$ the standard truncations on the large
category of the product of lines at the translated
box $c\mathbf1+B_r$ mean those of
Section~\ref{sec:kronecker} after twisting by $c\mathbf1$,
transported back by its inverse. We write $W_{\le j}^c$
and $W_{>j}^c$ for the pieces. The index $j$ is a
cochain degree.

\begin{lemma}\label{lem:boxghost}
Suppose $X$ has no cohomology above $j$ in this box,
$Y$ none below $j$, and a map $X\to Y$ induces zero
in cohomological degree $j$ at every vertex in the box.
Then the map is zero. More generally, consider
\[
             W_0\xrightarrow{f_0} W_1\longrightarrow\cdots
                         \xrightarrow{f_{k-1}} W_k .
\]
If $W_0$ is supported in degrees $\le j$ on this box
and $f_i$ kills cohomology in degree $j-i$ there for
$0\le i<k$, the composite factors through
$(W_k)^c_{\le j-k}$. In particular for $j=k=r$
it suffices that every arrow kill all positive
cohomology there.
\end{lemma}
\begin{proof}
\proofstep{One degree}
Write $f:X\to Y$ for the map and complete it to a
triangle $F\xrightarrow{p}X\xrightarrow{f}Y$.
Put $A=F^c_{\le j}$ and let $u:A\to X$ be the
composite through $p$. Since $fu=0$, exactness of
$\operatorname{Hom}(-,Y)$ on the triangle of $u$
factors $f$ through $C(u)$. At every vertex of the
box the cohomology sequence for the first triangle
has a surjection in degree $j$ from $F$ to $X$,
since $f$ acts by zero. Truncation preserves that
degree, so $u$ is also surjective there. The exact
sequence for $u$ and vanishing above $j$ for both
$A$ and $X$ give vanishing in degrees $\ge j$ for
$C(u)$. These calculations take place in the Serre
quotient and require no boundedness below.
By Lemma~\ref{c08:lem-stdtrunc} after the box twist,
$\operatorname{Hom}(C(u),Y)=0$. Hence $f=0$.

\proofstep{Successive degrees}
At step $i$ put $l=j-i$. The composite
\[
 (W_i)^c_{\le l}\longrightarrow W_i
        \xrightarrow{f_i} W_{i+1}
        \longrightarrow (W_{i+1})^c_{>l-1}
\]
is zero by the first assertion. Thus the first two
arrows together lift to $(W_{i+1})^c_{\le l-1}$
by the truncation triangle. This lift is unique
since $(W_{i+1})^c_{>l-1}[-1]$ has no cohomology
below $l+1$ in the box. Composing the lifts, starting
with $W_0\simeq (W_0)^c_{\le j}$, proves the claim.
\end{proof}

\begin{lemma}\label{c08:lem-boxes}
For $\tau$ of Theorem~\ref{thm:sourcecuts} and $c,j\in\Z$,
\[
\begin{aligned}
 W\text{ finite},\quad W\simeq W^c_{\le j}
     &\ \Longrightarrow\ W\le_\tau j\pi+r\arg(z-c),\\
 V\simeq V^c_{>j}
     &\ \Longrightarrow\ V\succ_\tau t
       \quad\text{for every }t<(j+1)\pi+r\arg(1+c-z).
\end{aligned}
\]
In particular
\begin{align}
  W\text{ finite},\quad W\simeq W^{b_0}_{\le0}
            &\quad\Longrightarrow\quad W\le_\tau d ,
                                             \label{eq:nearboxlow}\\
  V\simeq V^{c_0}_{>0}
            &\quad\Longrightarrow\quad V\succ_\tau\pi-d .
                                             \label{eq:farboxhigh}
\end{align}
The isomorphisms mean that the canonical truncation
maps are invertible.
\end{lemma}
\begin{proof}
Put $q=c\mathbf1$. By Proposition~\ref{prop:cubeequivalence}
$W(q)$ is finite, and the assumed support puts it
below or at $j\pi$ for the standard slicing.
Apply the second implication of \eqref{eq:standardlower}
at parameter $\mathbf z-q$. Its upper angle sum is
$r\arg(z-c)$, so covariance \eqref{eq:linecovariance}
gives the first bound.

For the second take any finite $A\le_\tau t$. By the
same covariance and the first implication of
\eqref{eq:standardlower}, each nonzero cohomology
degree $n$ of $A(q)$ on $B_r$ satisfies
\[
                  n\pi\le t-r\arg(1+c-z)<(j+1)\pi.
\]
Thus $n\le j$, while $V(q)$ has no cohomology in
those degrees. Lemma~\ref{c08:lem-stdtrunc} gives
$\operatorname{Hom}(A,V)=\operatorname{Hom}(A(q),V(q))=0$,
which is the stated large-category bound. The strict
inequality excludes degree $j+1$. Finally take $j=0$
and use \eqref{eq:farangles} with $c=b_0$ for the first
bound and $c=c_0$ for the second.
\end{proof}

\subsection{Inverting a central element}\label{c08:inverting}

\sectionopening{In this subsection, we compute the localization
$X[w^{-1}]$ by a telescope, record its compatibility
\eqref{eq:loccommute} with $U$, and prove that telescopes vanish under a
factorization condition (Lemma~\ref{lem:telescopecommute}).}

Use the notation of Section~\ref{sec:symadj}. For
$w\in B$ central homogeneous of degree $nh$, $n>0$,
write $X[w^{-1}]$ for the localized graded complex.
It is defined on $\mathcal B$ since it commutes with
$C_x$, and a component after localization is a directed
union of images of components before localization.
Thus it preserves null objects. This exact functor can
also be computed by the telescope
\[
                 X\xrightarrow{w}X(nh)
                  \xrightarrow{w}X(2nh)\longrightarrow\cdots .
\]
Indeed on graded representatives the first map in
\eqref{eq:sumtele} is injective by looking at the
first nonzero component. In grading $g$ the map
from the second sum sending the $i$-th entry $u$ to
$u/w^i$ identifies the cokernel with the localization.
Every fraction is attained, and modulo the difference
relations any finite sum can be moved into a single summand.
If it represents zero, multiplication by some further
power kills its numerator, so the relations already
make the sum zero. The cone projects to this cokernel
with contractible kernel, the cone of the identity on
the first sum. Sums of arbitrary representatives may
be used here since the sum of the augmentations to
saturated representatives is a denominator by
Lemma~\ref{c08:lem-saturated} and commutation of $C_x$
with sums.

Let $T$ in the next two statements denote the twist
by $n\mathbf1$ on the product of lines. For a map
$z:W\to TW$ there, use $z^{(a)}$ for its $a$-fold
iterate with the successive twists, and write $W[z^{-1}]$
for a telescope of this sequence. In particular
\begin{equation}\label{eq:loccommute}
        U(X[w^{-1}])\simeq (UX)[(Uw)^{-1}].
\end{equation}
Indeed $D$ reindexes the action of $w$ as a map of
degree $n$, and \eqref{eq:Qt} respects iterates by its
construction on graded components. Thus exactness and
preservation of sums by $U$ identify the first two
terms and the difference map of the telescope triangles.
Completing this square to a morphism of triangles gives
an isomorphism on third terms by the long exact Hom
sequences. No canonical choice of cones is required.
The same argument applies to $Q$ on a graded $S$-complex
with an $S$-linear degree $n$ operator.

\begin{lemma}\label{lem:telescopecommute}
Suppose $v:E\to H$ intertwines $z:E\to TE$ and
$y:H\to TH$, that is $(Tv)z=yv$. Suppose
$z^{(r)}$ factors through $v$ and $H[y^{-1}]=0$.
Then $E[z^{-1}]=0$. The conclusion holds with any
positive iterate in place of $r$, without requiring
the second factor to intertwine the operators.
\end{lemma}
\begin{proof}
\proofstep{Cohomology of a telescope}
Countable sums in the Serre quotient of coefficients
are represented by ordinary sums. Indeed express maps
out of the summands by fractions with denominators on
the sources as in Lemma~\ref{c08:lem-serre}. The sum of
the denominators is a denominator by exactness of
ordinary sums and closure of length-zero modules under
sums. This gives existence of the map from the sum.
For uniqueness write a map from the sum with a
denominator on its target. If its restrictions vanish,
the numerator on each summand has image of length zero,
hence so does the full numerator. Also the projections
from a sum are jointly monic. For a map into the sum
use a denominator on its source. If all component maps
vanish, the numerator has image contained in the direct
sum of its component images of length zero.

For a sequence in this quotient let $S$ on its direct
sum send each summand to the next by the transition.
Then $1-S$ is monic, since its kernel has zero projection
to each summand by induction starting at the first.
Fix any vertex and cohomological degree on the product
of lines. The cohomology functor there preserves sums
by componentwise calculation on saturated representatives
and the preceding paragraph. The long exact sequence
of \eqref{eq:sumtele} therefore identifies cohomology
of the telescope with the cokernel of $1-S$, using
monicity also in the next cohomological degree.

\proofstep{Passing to the image}
At the fixed vertex and degree write $A,B$ for the
sums of cohomologies of $T^iE,T^iH$ over $i\ge0$.
The maps $T^iv$ give $f:A\to B$ with $fS_A=S_B f$.
Write $f=ip$ through its image $I$, with $p$ epic and
$i$ monic. The operator $S_B$ restricts to $S_I$ on
$I$ and induces $S_C$ on $C=B/I$. This last object
is the sum of the individual cokernels by the
coproduct universal property, so $1-S_C$ is monic.
Meanwhile $1-S_B$ is invertible since the target
telescope is zero. Its inverse preserves $I$. Indeed composing
$(1-S_B)^{-1}i$ with $B\to C$ gives a map killed by
$1-S_C$, hence zero. Restriction thus makes $1-S_I$
invertible as well.

Write $z^{(r)}=kv$. The maps $T^ik$ give on cohomology
a map $K:B\to A$ landing from summand $i$ in summand
$i+r$, with $S_A^r=Kf$. For the cokernel map $q$ of
$1-S_A$ we obtain
\[
                 q=qS_A^r=qKip .
\]
Put $u=qKi$. Then $u(1-S_I)p=q(1-S_A)=0$.
Epimorphy of $p$ and invertibility of $1-S_I$ give
$u=0$, hence $q=0$. This works at every vertex and
in every degree, proving vanishing by
Proposition~\ref{prop:cubeequivalence}. Only the single
factorization was used.
\end{proof}

\subsection{A criterion for the discarded part}\label{c08:criterion}

\sectionopening{In this subsection, we prove that $W[w^{-1}]=0$ for the
third term $W$ of a cut under three conditions on an auxiliary object of
$\mathcal S$ (Theorem~\ref{thm:offcone}), using
Lemmas~\ref{lem:boxghost}, \ref{c08:lem-boxes}
and~\ref{lem:telescopecommute}.}

Let $X$ belong to $\mathcal B$ with a triangle
\[
              A\xrightarrow{u}X\longrightarrow W
                    \longrightarrow A[1]
\]
such that $A$ is finite, $UA\le_\tau1$ and
$UW\succ_\tau 1/4$. These hold for the common cut in
Corollary~\ref{cor:commonlow} since $3/5+d<1$ and
$2/5-d>1/4$. In Theorem~\ref{thm:offcone} the auxiliary object $M$
lies in $\mathcal S$; no regularity condition is imposed on any
intermediate graded algebra.

\begin{theorem}\label{thm:offcone}
Let $w\in B_{nh}$ be central with $1\le n$ and $rn\le v$.
Let $f:M\to DX$ in $\mathcal S$ commute with a map
$w_M:M\to M(n)$ and $Dw$. Complete it to a triangle
\[
                   M\xrightarrow{f} DX\to J\to M[1]
\]
carrying a map to its $n$-th twist with the indicated
first two components and third component $w_J$.
Assume the following conditions.
\begin{enumerate}
\item For $c_0\le b\le c_0+r$, $M$ and $DX$ have
no negative cohomology $H^i_b$, and $H^0_b(f)$ is an
isomorphism.
\item For $b_0\le b\le b_0+r$ the cohomology $H^i_b(M)$
is zero above $r$. At $b+rn$ it is zero below zero
and of finite length in degree zero. For $0\le l<r$
put $i=r-l$. The maps
\[
          H^i_{b+ln}(M)\xrightarrow{w_M}
                               H^i_{b+(l+1)n}(M)
\]
vanish.
\item $J[w_J^{-1}]$ is zero in $\mathcal S$, where the
telescope here uses twist by $n$ on $\mathcal S$.
\end{enumerate}
Then $W[w^{-1}]=0$ in $\mathcal B$.
\end{theorem}

\begin{proof}
\proofstep{Notation} Write $A'=UA$, $N=UX$, $P=QM$, $E=UW$ and $H=QJ$.
We have triangles
\[
           A'\xrightarrow{Uu}N\xrightarrow{p} E,\qquad
           P\xrightarrow{Qf} N\xrightarrow{q} H .
\]
Denote the maps into the respective $T$-twists of
$P,N,E,H$ by $x_P,x_N,x_E,x_H$, induced respectively
by $w_M,w,w,w_J$. Thus the squares involving $Qf,p,q$
commute. We do not need these four operators to be
values of a single natural transformation on the product
of lines.

\proofstep{The comparison $\alpha$} By the first hypothesis and \eqref{eq:Qformula},
the triangle of $Qf$ gives zero negative cohomology
for $H$ in the far box. In degree $-1$ this uses
injectivity of $H^0_b(f)$, while surjectivity makes
$q$ act by zero in degree zero. By Lemma~\ref{lem:boxghost} the composite
$N^{c_0}_{\le0}\to N\xrightarrow{q} H$ is zero. Now
$Uu$ factors through $N^{c_0}_{\le0}$ by
\eqref{eq:farboxhigh} since $1<\pi-d$. Thus $q Uu=0$ and exactness
gives $\alpha:E\to H$ with $\alpha p=q$.

\proofstep{Proof of $(T\alpha)x_E=x_H\alpha$} Both sides agree after
composition with $p$ by the two squares just mentioned.
Their difference factors through $A'[1]$, which is
below $1-\pi$ for $\tau$. Since $H$ is supported in degrees
$\ge0$ in the far box, Lemma~\ref{c08:lem-boxes}
with $j=-1$ and \eqref{eq:farangles} give $H\succ_\tau-d$.
For $1\le l\le r$ we have
\[
 V\succ_\tau t\quad\Longrightarrow\quad
 T^l V\succ_\tau t-\varepsilon/64 .
\]
Indeed the inverse twist sends each finite test object
of phase at most $t-\varepsilon/64$ to one of phase
at most $t$ by Corollary~\ref{cor:linewindow}, since
$ln\le rn\le v$. Thus $\operatorname{Hom}(A'[1],TH)=0$
as $1-\pi<-d-\varepsilon/64$, proving the equality.

\proofstep{Factorization of $x_E^{(r)}$} By
\eqref{eq:Qformula} and \eqref{eq:Qt}, at a near vertex
$b_0\mathbf1+e$ the degree $i$ cohomology of $T^l P$ is
\[
             \bigoplus_\rho H^i_{b_0+d_\rho+ln}(M),
                 \qquad 0\le d_\rho\le r.
\]
Thus $P$ starts in degrees $\le r$ there and $T^l x_P$
kills degree $r-l$ for $0\le l<r$. Lemma~\ref{lem:boxghost}
with $j=k=r$ factors $x_P^{(r)}$ through
$L=(T^r P)^{b_0}_{\le0}$.
It is finite since in the near box it has only
degree zero cohomology of finite length. Consequently
$L\le_\tau d$ by \eqref{eq:nearboxlow}. On the other
hand
\[
                     T^r E\succ_\tau 1/4-\varepsilon/64>d
\]
by the same inverse twist argument, since $rn\le v$.
Thus
\[
               x_E^{(r)}\,p\,Qf=
                       T^r(p\,Qf)\,x_P^{(r)}=0 .
\]
Exactness gives $k:H\to T^r E$ with $kq=x_E^{(r)}p$.
Hence $(x_E^{(r)}-k\alpha)p=0$. The difference factors
through $A'[1]$, hence vanishes by orthogonality since $1-\pi<d$. This gives $x_E^{(r)}=k\alpha$, with
no equivariance requirement on $k$.

\proofstep{Conclusion} We have $H[x_H^{-1}]=0$ by the third assumption and
preservation of sums by $Q$. Lemma~\ref{lem:telescopecommute}
gives $E[x_E^{-1}]=0$, and \eqref{eq:loccommute} and
detection of zero by $U$ prove the assertion.
\end{proof}

\subsection{A sufficient bound on poles}\label{c08:poles}

\sectionopening{In this subsection, we deduce the hypotheses of
Theorem~\ref{thm:offcone} from the pole bounds
\eqref{eq:polegrowth}--\eqref{eq:polehigher} for an ordinary graded
module (Corollary~\ref{cor:smallpoles}) and fix the order of the
numerical choices (Lemma~\ref{c08:lem-polescale}).}

Let $X$ be an ordinary graded module
in cochain degree zero with right $R$-action. Put
$N=DX$, using the actual graded module. Suppose the
canonical maps
\begin{equation}\label{eq:polesaturation}
             N_b\longrightarrow H^0(C_Z N)_b
        \quad (b\ge0)
\end{equation}
are isomorphisms of modules of finite length.
Fix $y\in B_{mh}$ central with $m>0$. Assume there is
a graded $S$-submodule $P\subseteq N$ stable under $y$
and $R$, and numbers $\lambda>0$, $C\in\Z_{\ge0}$, such
that for all $b,l\in\Z_{\ge0}$
\begin{align}
      \lambda b+C\le lm
          &\quad\Longrightarrow\quad y^l N_b\subseteq P_{b+lm},
                                                     \label{eq:polegrowth}\\
                y^C H^i(C_Z P)_b&=0\qquad (i>0).
                                                     \label{eq:polehigher}
\end{align}
In these formulas we use ordinary modules before taking
the Serre quotient.

\begin{corollary}\label{cor:smallpoles}
Use $b_0=0$ and the hypotheses on the triangle of $u$
in Theorem~\ref{thm:offcone}. If there is an integer
$j>0$ satisfying
\begin{equation}\label{eq:polescale}
                 \lambda b_1+C\le jm,\qquad
                        r(C+j)m\le v ,
\end{equation}
then $W[y^{-1}]=0$. The same conclusion holds with
$c_0+r$ in place of $b_1$ in the first inequality.
\end{corollary}
\begin{proof}
\proofstep{The triangle and the first two conditions} Take $w=y^{C+j}$, $n=(C+j)m$ and the inclusion
\[
          f:M=\{s\in N:y^j s\in P\}\longrightarrow N .
\]
Since $y$ commutes with $S$ and $R$ and preserves $P$,
$M$ is a graded $S$-submodule stable under $R$ and $y$,
and $P\subseteq M$. The exact sequence with quotient
$J=N/M$ gives a triangle carrying the indicated actions
of $w$ by functoriality on complexes.

The \v Cech complexes have terms only in degrees $0$
through $r$. Localization on each intersection of charts
is exact, so $H^0(C_Z M)_b\to H^0(C_Z N)_b$ is injective
for every $b$. In particular at $b+rn$ for $0\le b\le r$
its source has finite length by \eqref{eq:polesaturation}.
For $c_0\le b\le c_0+r$ we have $M_b=N_b$ by
\eqref{eq:polegrowth} with $l=j$ even under the weaker
inequality, since $c_0+r\le b_1$. The composite
\[
 M_b\longrightarrow H^0(C_Z M)_b\longrightarrow H^0(C_Z N)_b
\]
is the augmentation for $N_b$ by naturality, hence
surjective. This proves the far-box isomorphism.

\proofstep{Vanishing on positive cohomology} On $M$ the map $w$ factors as
\[
      M\xrightarrow{y^j} P(jm)
           \xrightarrow{y^C} P(n)\longrightarrow M(n)
\]
and the middle arrow acts by zero in positive
cohomological degrees at grading $b+ln$ by
\eqref{eq:polehigher} applied at $b+ln+jm\ge0$ for
$0\le b\le r$, $0\le l<r$. This includes degree $r-l$.

\proofstep{The third condition} For a homogeneous class
in $J_b$ with $b\ge0$, choose $k$ with $kn\ge\lambda b+C$.
Then $w^k$ takes any representative into $P\subseteq M$
by \eqref{eq:polegrowth} with $l=k(C+j)$. If $b<0$,
first apply a power of $w$ to reach nonnegative grading,
which is possible since $n>0$. Thus the telescope is
zero already on graded modules, since every element is
killed by some power of $w$. Theorem~\ref{thm:offcone} now gives
$W[w^{-1}]=0$. Inverting $w$ also inverts $y$, with
inverse $y^{C+j-1}w^{-1}$, proving the claim.
\end{proof}

The numerical order of choices is important here. Put
$\varepsilon=1/10$, $B_*=2h+r$ with $h$ the integer in
Section~\ref{sec:transfercuts}, so $b_1=B_*(v+1)$.

\begin{lemma}\label{c08:lem-polescale}
Assume
\begin{equation}\label{eq:polerate}
                    \lambda\le \frac1{2r(B_*+1)} .
\end{equation}
For integers $m\ge1$, $C\ge0$ and $v_*\ge0$ put
\[
        v=2rm(v_*+2C+1),\qquad j=v_*+3C+2 .
\]
Then $v\ge v_*$ and \eqref{eq:polescale} holds.

More generally, for $\lambda>0$ and fixed $m,C$, consider
the two possible upper endpoints $a v+B_*$, with
$a=B_*$ for $b_1$ and $a=2h$ for $c_0+r$.
There are integers $v\ge v_*$ and $j>0$ satisfying the
corresponding inequalities for every prescribed lower
bound $v_*$ if and only if $\lambda r a<1$.
\end{lemma}
\begin{proof}
Clearly $v\ge v_*$ and $r(C+j)m=rm(v_*+4C+2)\le v$. Since $m\ge1$,
\[
 \lambda b_1+C\le\frac{v+1}{2r}+C\le m(v_*+2C+1)+1+C\le jm .
\]

For either endpoint the two inequalities imply
\[
 \lambda(av+B_*)+C\le jm\le v/r-Cm.
\]
Since $\lambda B_*>0$, this forces $\lambda r a<1$.
Conversely, if this strict inequality holds, choose
an integer $j>0$ so large that
\[
 rm(C+j)\ge v_*,\qquad
 m(1-\lambda r a)j\ge \lambda(armC+B_*)+C.
\]
Setting $v=rm(C+j)$ gives the required inequalities.
The necessity concerns only these numerical inequalities.
\end{proof}

The bound \eqref{eq:polerate} depends only on $r$ and $h$, since $B_*=2h+r$. In particular $v$ and the finite
degree range can be fixed before the diagram if the
bounds have common $m,C$. Any number of such bounds may
then be applied to the same discarded object. If several
degrees $m$ occur in a fixed finite list, one may pass
to common positive multiples by replacing $y$ by a
power. Equations \eqref{eq:polegrowth} and
\eqref{eq:polehigher} persist with unchanged $C$,
and enlarging $C$ preserves both conditions.

\subsection{Obtaining both bounds from coordinates}\label{c08:coordinates}

\sectionopening{In this subsection, we deduce the pole bounds
\eqref{eq:polegrowth}--\eqref{eq:polehigher} from the scalar bounds
\eqref{eq:scalarpole} on coordinates (Proposition~\ref{prop:scalarpole}),
using the vanishing of Lemma~\ref{lem:finitecech}; the scalar bounds are
proved in Section~\ref{sec:frobpoles}.}

The criterion allows an arbitrary number of coordinates and requires only
finite sums on each individual element. The same constants work for
different coefficient rings with the same bounds on the scalar functions.
We first treat a field $K$.

\begin{lemma}\label{lem:finitecech}
If a graded $K[Z_0,\ldots,Z_r]$-module $V$ is finitely
generated, there is $a\ge0$ with
\[
                 H^i(C_Z V)_b=0\qquad(i>0,\ b\ge a).
\]
\end{lemma}
\begin{proof}
\proofstep{Free modules} For the polynomial ring itself and any $b$, split the
\v Cech complex into Laurent monomials. The summands
for an exponent tuple of total degree $b$ are indexed
by nonempty subsets of the variables containing every
index with negative exponent. If some exponent
is nonnegative, inserting its index in the alternating
cochain formula contracts the summand in positive degrees.
Indeed removing this index never loses a required index,
so the insertion preserves the allowed support. In the
sum of the two orders of insertion and differential,
the term deleting the inserted index is the identity
and the other terms cancel in pairs. If every exponent
is negative, only the full set occurs, in degree $r$,
and $b\le-r-1$. Thus a free generator of degree $d$
contributes no intermediate cohomology in any grading
and no top cohomology for $b\ge d-r$.

\proofstep{Finite generation of kernels} The kernels of homogeneous finite free
covers are finitely generated. Order module monomials
by total degree of the monomial, then lexicographically
and by basis index, and take leading terms in each
basis position. There are finitely many minimal
exponents for divisibility in each position. Otherwise
a sequence of distinct minimal tuples would have
a pair nondecreasing in every coordinate, by passing
successively to infinite nondecreasing subsequences
of each coordinate. Such a subsequence in $\Z_{\ge0}$
exists by an infinite repetition or by unboundedness
of every tail. Lift the minimal terms, using homogeneous
components if necessary. Subtracting multiples reduces
the leading term strictly until nothing remains,
since the order is well founded. This proves finite
generation.

\proofstep{An explicit cutoff}
Write $K_0=V$ and take homogeneous finite free covers
$F_j\to K_j$ with kernels $K_{j+1}$ for $0\le j<r$.
The chart complexes preserve short exact sequences by
exactness of localization. For $1\le i\le r$, the
connecting maps give, in every grading,
\[
 H^i(C_Z V)\hookrightarrow H^r(C_Z K_{r-i})
       \longleftarrow H^r(C_Z F_{r-i}).
\]
The first map is the composite of injections since
the free terms have no cohomology in degrees $i$ through
$r-1$, and is the identity for $i=r$. The second is
surjective since the complexes end in degree $r$.
Thus one may take the maximum of $0$ and all $d-r$
for generator degrees $d$ of the $r$ free terms.
\end{proof}

Let $k\subseteq K\subseteq F$ be fields with $k=\mathbf F_p$.
Consider a commutative nonnegatively graded $k$-algebra
$D_*=\bigoplus_{b\ge0}D_b$ with a graded map
$S\to D_*$. Let $k_0\subseteq K$ be a field of
definition containing $k$, with $D_*$ a graded $k_0$-algebra with $k_0\subseteq D_0$,
finite as a module over $k_0[Z_0,\ldots,Z_r]$.
Suppose a ring map $\rho:D_*\to F$ over $k_0$ is
given. Define
\[
         V_b=\operatorname{span}_K\rho(D_b)\subseteq F,
      \qquad V_*=\bigoplus_{b\ge0} V_b t^b\subseteq F[t],
\]
and take $V_b=0$ for $b<0$. The algebra $V_*$ is a
quotient of $K\otimes_{k_0} D_*$, hence a finite module
over $K[Z_0,\ldots,Z_r]$, with $Z_i$ acting by its
value times $t$. Choose $a$ from Lemma~\ref{lem:finitecech}
for $V_*$. This is a choice involving only scalar data.

Suppose that the nonnegative part of the graded module
$N$ of \eqref{eq:polesaturation} carries a graded $D_*$-action
by $R$-linear maps extending the $S$-action. Require the
action of $y$ on that part to be given by $s\in D_m$.
Assume there are additive embeddings
\[
                e_b:N_b\longrightarrow E\qquad (b\ge0)
\]
into an $F$-vector space, with $K$-linear images and
$e_{b+j}(qx)=\rho(q)e_b(x)$ for $q\in D_j$.
No $F$-structure on the modules $N_b$ is required.
For $D\ge0$ fix elements $w_i\in N_D$ and $F$-linear
forms $\alpha_i:E\to F$ indexed by a set $I$,
such that for each $x\in N_b$ with $b\ge0$
\begin{equation}\label{eq:scalarexpansion}
         \sum_{i\in J}\alpha_i(e_b x)e_D(w_i)=e_b x
      \qquad\text{for all sufficiently large finite }J\subset I.
\end{equation}
Here sufficiently large means $J\supseteq I_x$ for a finite
$I_x\subset I$ depending on $x$. Suppose for some $C_0\ge0$
and every $b,l\ge0$ integral we have
\begin{equation}\label{eq:scalarpole}
  \lambda b+C_0\le lm
   \quad\Longrightarrow\quad
    \rho(s)^l\alpha_i(e_b x)\in V_{b+lm-D}
                  \qquad (i\in I,\ x\in N_b).
\end{equation}

\begin{proposition}\label{prop:scalarpole}
Equations \eqref{eq:polegrowth}--\eqref{eq:polehigher}
hold with the same $\lambda$ and any nonnegative
integer $C$ such that
\[
             C\ge C_0,\qquad
             Cm\ge\max(\lambda D+C_0,a+D).
\]
Thus \eqref{eq:polerate} suffices for localization
after choosing the scale in \eqref{eq:polescale}.
\end{proposition}

\begin{proof}
\proofstep{Proof of \eqref{eq:polegrowth}} Use $P=D_*N_D$, the submodule generated by the whole
degree $D$ piece. It is stable under $y$ and $R$.
We have
\[
                     e_b(P_b)=V_{b-D}\,e_D(N_D)
\]
in the sense of finite sums of products. Indeed the
$K$-coefficients can be absorbed into $e_D(N_D)$.
This also shows how to use $V_*$ even though the
actions of its individual elements on the image need
not come from $R$-linear endomorphisms. Apply
\eqref{eq:scalarpole} and \eqref{eq:scalarexpansion}
to obtain $e_{b+lm}(y^l x)\in e_{b+lm}(P_{b+lm})$
whenever $\lambda b+C\le lm$. Injectivity proves
\eqref{eq:polegrowth}.

\proofstep{Proof of \eqref{eq:polehigher}} For each $i$ there are graded $S$-module maps, after
forgetting the right $R$-action,
\[
             P\xrightarrow{u_i}V_*(Cm-D)
                      \xrightarrow{v_i}P(Cm).
\]
Set $u_i=0$ on $P_b=0$ for $b<D$. For $b\ge D$,
write $e_b(x)=\sum_j h_j e_D(x_j)$ with $h_j\in V_{b-D}$
and $x_j\in N_D$. Omitting the grading variable, put
\[
 u_i(x)=\rho(s)^C\alpha_i(e_b x)
       =\sum_j h_j\rho(s)^C\alpha_i(e_D x_j)
       \in V_{b-D}V_{Cm}\subseteq V_{b+Cm-D}.
\]
Here \eqref{eq:scalarpole} is needed only at $D,C$,
since $Cm\ge\lambda D+C_0$. On the component of
degree $b$ put $v_i(t')=e_{b+Cm}^{-1}(t'e_D(w_i))$
when $b+Cm\ge D$, and zero on the zero source otherwise.
The formula for $e_{b+Cm}(P_{b+Cm})$ ensures existence
of this inverse image. Both maps commute with each
$Z_j$ by the evaluation rule and $F$-linearity of
$\alpha_i$.

Discard indices with $w_i=0$, which leaves
\eqref{eq:scalarexpansion} valid. For fixed homogeneous
$x\in P_b$, $b\ge D$, take a finite $J\supseteq I_x$. Comparing $J$ and $J\cup\{i\}$
for each $i\notin J$ gives
$\alpha_i(e_b x)e_D(w_i)=0$. Since $e_D(w_i)\ne0$,
the coefficient vanishes. Every element has finitely
many homogeneous components, so we have an actual
factorization of graded $S$-module maps
\[
 P\xrightarrow{(u_i)_i}\bigoplus_i V_*(Cm-D)
    \xrightarrow{\sum_i v_i}P(Cm)
\]
of $y^C$, by \eqref{eq:scalarexpansion} and injectivity
in the target degree. Localization commutes with direct
sums by clearing the finitely many denominators of each
element. The chart cover is finite and direct sums are
exact, so positive cohomology of the middle term in
degree $b\ge0$ is a sum of groups vanishing by
$b+Cm-D\ge a$. This proves \eqref{eq:polehigher} on
underlying additive groups, hence also for the original
$R$-linear action.
\end{proof}

The hypothesis of finiteness over the coordinates can
be arranged in the following elementary situation. If
a commutative $k_0$-algebra with an abelian grading
is generated by finitely many homogeneous elements
of degrees $g_i$, its ray algebra on a degree $H$
is generated by finitely many homogeneous elements.
Indeed the solutions
\[
           \sum_i a_i g_i=bH,\qquad a_i,b\in\Z_{\ge0}
\]
form a monoid generated by its nonzero minimal tuples
for componentwise comparison. There are finitely many
by the argument in Lemma~\ref{lem:finitecech}, and
subtraction of a smaller solution is permitted. Use
the corresponding monomials in the ray algebra, with
degree $b$. If the degree-zero part is finite dimensional
over $k_0$, take a common positive multiple $d$ of all
positive generator degrees, using $1$ if there are none.
The $d$-th Veronese algebra, retaining only degrees
$bd$ and reindexing them as $b$, is a finite module over
the polynomial ring acting by powers of the generators
of degree $d$ in the old grading. Indeed take out those
powers, leaving bounded exponents and a coefficient in
the degree-zero part. These coordinates depend only
on the scalar algebra. For a geometric use one must
also check that their pullbacks cover the required
charts, \eqref{eq:raystrong} and \eqref{eq:rayregular}
for the algebra with the operator action, and the
embeddings in \eqref{eq:scalarexpansion}. Finiteness
as an algebra over the coordinates would not by itself
give Lemma~\ref{lem:finitecech}.

\paperpart{Formal sections and operators}\label{part:operators}
\section{Frobenius and uniform bounds for scalar coordinates}
\label{sec:frobpoles}

\sectionopening{In this section, we obtain an arbitrarily small slope
$\lambda$ in \eqref{eq:scalarpole} (Section~\ref{sec:discard}): a
Frobenius estimate on charts (Proposition~\ref{prop:frobchart}), a
bounded number of coordinates (Lemma~\ref{c08:lem-homreduce},
Proposition~\ref{prop:fixedcoords}), the slope estimate
(Theorem~\ref{thm:scalarslope}) and the resulting uniform localization
(Corollary~\ref{cor:uniformdiscard}), which is used in
Section~\ref{sec:formalray}.}

The argument uses regularity of local rings, finite dimensionality of
certain spaces of fractions, and a bounded number of auxiliary
coordinates. The last restriction is important: increasing the number of
coordinates after the choice of slope can invalidate
\eqref{eq:polerate}.

\subsection{One application of flatness}\label{c08:flatness}

\sectionopening{In this subsection, we define the spaces $H_j$ of near
fractions and prove the Frobenius estimate \eqref{eq:froball}
(Proposition~\ref{prop:frobchart}) by Kunz's theorem.}

Let $k_0$ be perfect of characteristic $p>0$ and let
$k_0\subseteq K\subseteq F$ be fields, with $K$ infinite.
Let $A$ be a commutative graded domain generated over
$A_0=k_0$ by finitely many elements of degree one.
Take a homomorphism $\rho:A\to F$ over $k_0$ which is
injective on each homogeneous component; values of
elements of different degrees may coincide. Let $\mathcal T$ be a nonempty set of
homogeneous primes of $A$ none of which contains $A_1$.
At each such $z$, suppose the degree-zero local ring
\[
              A_{(z)}=\{a/b:\ a,b\text{ homogeneous of
                    equal degree},\ b\notin z\}
\]
is regular local. For $j\in\Z$ write $H_j$ for the set
of $f\in F$ such that for every $z\in\mathcal T$ one
can write
\begin{equation}\label{eq:nearfrac}
      f=\rho(a)/\rho(b),\quad b\notin z,\quad
           \deg a=\deg b+j
\end{equation}
with homogeneous elements. Allow zero as a homogeneous
element of any degree. Suppose $K\subseteq H_0$.
Then each $H_j$ is a $K$-space and $H_i H_j\subseteq
H_{i+j}$, by clearing denominators at each prime.
Products of spaces throughout this section mean spans
of products over $K$. Write $V_j^A=\operatorname{span}_K
\rho(A_j)$. In particular $V_j^A\subseteq H_j$.
When $H_j$ is finite dimensional, at any one $z$ we
can clear denominators simultaneously for this space,
i.e. there is a homogeneous $b\notin z$ such that
\begin{equation}\label{eq:clearscalar}
                    \rho(b)H_j\subseteq V^A_{\deg b+j}.
\end{equation}
Use the product of denominators of a basis.

\begin{proposition}\label{prop:frobchart}
There is an integer $h>0$ and a finite list of
$s\in A_h$ such that each $z\in\mathcal T$ avoids at
least one $s$ on the list and every listed $s$ satisfies
\begin{equation}\label{eq:froball}
          \rho(s)^Q H_{Qmh}\ \subseteq\ (H_{(m+1)h})^Q
              \qquad(m\ge0,\ Q=p^l,\ l\ge0).
\end{equation}
Here the power on the right denotes the $K$-span of
$Q$-fold products. In fact the same list gives
$\rho(s)^Q H_{Qj}\subseteq H_{j+h}^Q$ for every
integer $j\ge0$.
\end{proposition}
\begin{proof}
\proofstep{The Frobenius module} Use the graded $A$-module $M$ with $M_j=A_{pj}$ and
action $a\cdot f=a^p f$. It is finite. Indeed in a
monomial in the degree-one generators take out $p$-th
powers, leaving all exponents below $p$. For total
degree divisible by $p$ the remainder also has total
degree divisible by $p$, and coefficients have $p$-th
roots in $k_0$. Denote these finite homogeneous
generators by $u_i\in A_{pe_i}$ and fix the surjection
\[
                  \pi:\bigoplus_i A(-e_i)\to M,\qquad
                          (a_i)\longmapsto\sum_i a_i^p u_i .
\]
The ring $A$ is Noetherian by the polynomial leading
term argument in Lemma~\ref{lem:finitecech} and passage
to a quotient. In particular $M$ is finitely presented.

\proofstep{Localization at a prime} At $z\in\mathcal T$ choose $t\in A_1\setminus z$.
Writing $C=(A[t^{-1}])_0$, we have
$A[t^{-1}]=C[t,t^{-1}]$ by the grading, with $C$
generated over $k_0$ by the ratios of the original
generators to $t$. Let $\mathfrak q$ be the restriction
of $z A[t^{-1}]$ to $C$. Then $C_{\mathfrak q}=A_{(z)}$
by taking equal powers of $t$ from numerator and
denominator. Over $C[t,t^{-1}]$ the localization of
$M$ is the extension from $C$ of the module $C$ with
scalar action by $p$-th powers. Indeed in degree zero
its elements have the form $f/t^{pj}$ with $f\in A_{pj}$,
giving all of $C$ by increasing the exponent in the
denominator to a multiple of $p$. The remaining
components follow by multiplication by the unit $t$
for the module action.

After localizing also at $C\setminus\mathfrak q$, this
degree-zero module is finite free over $C_{\mathfrak q}$.
To see this, its identification with the Frobenius
module persists under localization, since denominators
may be replaced by $p$-th powers. It is finite by the
same monomial argument on the finitely generated algebra
$C$. The ring $C_{\mathfrak q}$ is Noetherian, regular
local of characteristic $p$. Its further localizations
are regular by \cite[Lemma 10.110.6, \href{https://stacks.math.columbia.edu/tag/0AFS}{0AFS}]{Stacks}. Thus
Kunz's theorem \cite[Lemma 51.17.6, \href{https://stacks.math.columbia.edu/tag/0EC0}{0EC0}]{Stacks} gives
flatness of the Frobenius action, and
\cite[Lemma 10.78.5, \href{https://stacks.math.columbia.edu/tag/00NZ}{00NZ}]{Stacks} gives freeness.
Since $A_z$ is a further localization of
$C_{\mathfrak q}[t,t^{-1}]$, the localized module
$M_z$ is free, and $\pi$ splits there.

\proofstep{A splitting with denominator} Clear the denominators of a splitting to get a map
$\theta:M\to\bigoplus_i A(-e_i)$ with
$\pi\theta=b\,1_M$ for some $b\notin z$. Indeed lift
the images of the finitely many generators with common
denominator and multiply by further elements outside
$z$ to ensure the finitely many relations and the
identity on generators. Taking the homogeneous component
of a degree $c$ for which $b_c\notin z$, the same
identity holds with $b_c$ and a homogeneous map of
degree $c$. Here on an element of degree $j$ we take
the component of degree $j+c$ of its image, which respects the graded
action. The elements $b_c$ so obtained generate an
ideal generated by finitely many of them. This gives
a finite list avoiding all the primes in the stated
sense. Choose $c\ge1$ at least as large as the
degrees of this finite list and all $e_i$. For each
listed $b'$ of degree $c'$ take all
$b=b' x^{c-c'}$ as $x$ runs over the original
degree-one generators. At any prime avoiding $b'$
one can choose $x$ outside that prime as well.
Multiplying the corresponding splitting map by
$x^{c-c'}$ preserves its identity with the new scalar.
For each element $b$ on this new list
there are additive maps $\theta_i$ with
\[
        \theta_i(A_{pj})\subseteq A_{j+c-e_i},\qquad
        \theta_i(a^p f)=a\theta_i(f),\qquad
                    b^p f=\sum_i \theta_i(f)^p u_i .
\]

\proofstep{One Frobenius step} Given $f\in H_{pj}$, rewrite a representation at any
one $z$ as $f=\rho(a)/\rho(t)^p$ with
$a\in A_{p(j+\deg t)}$, by multiplying the numerator
by the $(p-1)$-st power of the denominator. The numbers
$\rho(\theta_i(a))/\rho(t)$ are independent of this
representation. Indeed for a second pair $a',t'$,
injectivity of $\rho$ in degree $p(j+\deg t+\deg t')$
gives $a(t')^p=a't^p$, hence
$t'\theta_i(a)=t\theta_i(a')$. This comparison also
applies to pairs chosen at different primes.
Thus they belong to
$H_{j+c-e_i}$ since the construction works at every
$z$. For $j\ge0$ it follows that
\begin{equation}\label{eq:frobsingle}
                \rho(b)^p H_{pj}\subseteq H_{j+c}^p ,
\end{equation}
since for $g_i=\rho(\theta_i(a))/\rho(t)$ the splitting gives
\[
             \rho(b)^p f=\sum_i g_i^p\rho(u_i).
\]
Each $u_i$ is a sum of products of $p$ elements in
$A_{e_i}$ by grouping degree-one generators.
Multiplying each of those $p$ factors after evaluation
by $g_i$ puts it in $H_{j+c}$.

\proofstep{Iteration} For $Q=p^l$ we claim
$\rho(b)^{2Q}H_{Qj}\subseteq H_{j+2c}^Q$.
This holds for $Q=1$. Given the claim for $Q$, apply
it at $pj$ and then use, separately on the $Q$ factors,
\[
       \rho(b)^{2p-2} H_{pj+2c}
          \subseteq \rho(b)^p H_{p(j+c)}
          \subseteq H_{j+2c}^p
\]
where the first inclusion uses
$\rho(b)^{p-2}H_{pj+2c}\subseteq H_{p(j+c)}$
(including $p=2$) and the second uses \eqref{eq:frobsingle}.
Thus the total exponent on $\rho(b)$ is
$2Q+(2p-2)Q=2pQ$, as required. Take $h=2c$ and
$s=b^2$, then specialize to $j=mh$ for \eqref{eq:froball}.
\end{proof}

For fixed $h$ write $A'_j=A_{jh}$, $U_j=H_{jh}$ and
$V_j=V^A_{jh}$ in the rest of this section. Local
fractions of degree $jh$ can always be expressed with
numerator and denominator in $A'$ by multiplying both
by a suitable power of a degree-one element avoiding
the given prime.

\subsection{A bounded number of coordinates}\label{c08:coordbound}

\sectionopening{In this subsection, we prove an elementary homogeneous
normalization (Lemma~\ref{c08:lem-homreduce}) and choose a bounded number
$N$ of coordinates controlling the Frobenius estimate
(Proposition~\ref{prop:fixedcoords}).}

Assume $\operatorname{trdeg}_K F=d<\infty$ and $\dim_K U_j<\infty$ for
$j\ge0$.

\begin{lemma}\label{c08:lem-homreduce}
For every finite dimensional $K$-space $V\subset F$ there are
$W\subseteq V$ with $\dim_K W\le d+1$ and $e\ge0$ such that
\begin{equation}\label{eq:homreduce}
                           V^{e+1}=W V^e .
\end{equation}
\end{lemma}
\begin{proof}
If $V$ has basis $x_1,\ldots,x_n$ with $n>d+1$, the
$n-1>d$ ratios $x_i/x_n$ for $i<n$ satisfy a nonzero
polynomial relation $P$ over $K$. With $D=\deg P>0$,
the polynomial
$q(X)=X_n^D P(X_1/X_n,\ldots,X_{n-1}/X_n)$
is homogeneous and vanishes at $x$. It is nonzero
since its specialization at $X_n=1$ is $P$. Since $K$ is infinite choose
$a\in K^n$ with $q(a)\ne0$, by induction on the number
of variables using the univariate root bound. Take a
linear functional on $V$ with values $a_i$ at $x_i$,
kernel $V'$ and value one on some $y\in V$.
Writing $x_i=a_i y+(x_i-a_i y)$ in the relation gives
$y^D\in V' V^{D-1}$, so $V^D=V' V^{D-1}$. Reduction
is transitive. Indeed $V^{h+1}=V' V^h$ implies
$V^{h+i}=(V')^i V^h$ for all $i\ge0$ by multiplying
by $V$ and applying the original equality at each step,
with zeroth powers interpreted as $K$.
If also
$(V')^{j+1}=W(V')^j$, then
$V^{h+j+1}=(V')^{j+1}V^h=W V^{h+j}$. Induct on $n$,
taking $W=V$, $e=0$ if $n\le d+1$.
\end{proof}

\begin{proposition}\label{prop:fixedcoords}
There is an integer $N>0$ such that, for every integer
$M\ge1$, there are $L\ge M$ and $x_1,\ldots,x_N\in U_L$
with the following property. For every $z\in\mathcal T$
there exist $s\in A'_1$ and $t\in A'_q$, both outside
$z$, and an index $j$ with $x_j=\rho(s)^L$, such that
for all $a,B,r'\in\Z_{\ge0}$,
\begin{equation}\label{eq:blockfrob}
 \begin{split}
      a+B=r'L,\quad a\ge2\max(1,\lfloor B/M\rfloor)-1
             \quad\Longrightarrow\quad
        \rho(t)\rho(s)^a U_B\subseteq V_q\,W^{r'},
          \qquad W=\operatorname{span}_K\{x_i\}.
 \end{split}
\end{equation}
One may take $N=d+1$ plus the size of the list of
Proposition~\ref{prop:frobchart}. Every positive multiple
$L$ of $\operatorname{lcm}(1,\ldots,pM+1)$ works.
For fixed $M,L$ the degree $q$ may be chosen uniformly
in $z$, with $t$ ranging over a finite list.
\end{proposition}
\begin{proof}
\proofstep{The coordinates} Fix any such $L$, so $L\ge pM+1$.
Apply Lemma~\ref{c08:lem-homreduce} to $U_L$. Use a basis of
the resulting subspace, extended by zeros to $d+1$
entries and append $\rho(s)^L$ for all the listed $s$.
Their span $W$ still satisfies
$U_L^{e+1}=W U_L^e$ for the same $e$. Fix $z$ and
choose an avoiding $s$ on the list.

\proofstep{A Frobenius bound} We claim
\[
                       \rho(s)^a U_B\subseteq U_L^{r'}
\]
under the displayed integer conditions. Set $b=\lfloor
B/M\rfloor$, and choose the largest power $Q$ of $p$
at most $\max(1,b)$. Then $Q\le\max(1,b)$ and $b<pQ$,
so $B<pQM$. Put $m=\lceil B/Q\rceil$ and $u=Qm-B$.
Thus $0\le u<Q$ and $1\le m+1\le pM+1$, including
$m=u=0$ for $B=0$. Since $a\ge 2Q-1\ge Q+u$,
\[
       a-Q-u=r'L-Q(m+1)
\]
is nonnegative and divisible by $m+1$ by the choice of $L$.
Apply
\eqref{eq:froball} to $\rho(s)^u U_B\subseteq U_{Qm}$.
This uses another $Q$ factors $\rho(s)$, giving
$Q$ factors in $U_{m+1}$. The remaining $a-Q-u$
powers group into $(a-Q-u)/(m+1)$ more factors in
that space. The total count is $r'L/(m+1)$. Grouping
in blocks of $L/(m+1)$ gives $r'$ factors in $U_L$
by $U_iU_j\subseteq U_{i+j}$.

\proofstep{Clearing denominators} Choose $t_0\in A'_{q_0}\setminus z$ with
$\rho(t_0)U_{eL}\subseteq V_{q_0+eL}$ by
\eqref{eq:clearscalar} and adjustment of the degree.
These choices can be made from a finite list.
Indeed the ideal of $A$ generated by the denominators
so obtained is generated by finitely many of them,
since $A$ is Noetherian. At each $z$ some retained
denominator lies outside $z$. Raise their degrees
to the largest $q_0$ in the list by multiplying each
by powers of the various listed $s\in A'_1$, keeping
all choices. This preserves the clearing inclusion
by $V_i V_j\subseteq V_{i+j}$ and preserves coverage
since some $s$ avoids each $z$.
Put $t=t_0 s^{Le}$ and $q=q_0+Le$. Since
$\rho(s)^{Le}\in U_L^e$, the left side of
\eqref{eq:blockfrob} is contained in
\[
             \rho(t_0)U_L^{e+r'}
                    =\rho(t_0)U_L^e W^{r'}
                    \subseteq V_q W^{r'} .
\]
This proves the proposition.
\end{proof}

\subsection{Product coordinates and the slope}\label{c08:slope}

\sectionopening{In this subsection, we prove the slope estimate
\eqref{eq:scalarslope} on the diagonal subalgebra $D^0$
(Theorem~\ref{thm:scalarslope}) from Proposition~\ref{prop:fixedcoords}.}

Form the ring with its natural bigrading
\[
            A'[Y_1,\ldots,Y_N],\qquad
      \deg A'_b=(b,0),\qquad \deg Y_i=(0,1),
\]
and its diagonal subalgebra
$D^0_b=A'_b\otimes_{k_0}k_0[Y_1,\ldots,Y_N]_b$
in degree $b\ge0$. Let $\widetilde\rho$ be evaluation
by $\rho$ on the first factor and $Y_i\mapsto x_i$.
We have $\operatorname{span}_K\widetilde\rho(D^0_b)=V_b W^b$. We use primes $w$ of the
bigraded ring lying over $z\in\mathcal T$ in the sense
that for homogeneous $u\in A'$ we have $u\in w$ if
and only if $u\in z$, with at least one $Y_i\notin w$.

\begin{theorem}\label{thm:scalarslope}
For every $\lambda>0$ choose $M\ge1$ with
$\lambda M\ge5$, and take $L,x_i$ from
Proposition~\ref{prop:fixedcoords}. For every such $w$,
every integer $D\ge0$ and every $c\in A'_\gamma$
outside $z$, there are $m\ge1$,
$\xi\in D^0_m\setminus w$ and $C_0\ge1$ such that
\begin{equation}\label{eq:scalarslope}
 \begin{split}
    &\rho(c)f\in U_{\gamma+(b-D)(1+L)},\qquad
          \lambda b+C_0\le lm\\
    &\hspace{16mm}\Longrightarrow\quad
        \widetilde\rho(\xi)^l f
              \in \operatorname{span}_K\widetilde\rho(D^0_{b+lm-D})
                 \qquad(b,l\in\Z_{\ge0},\ f\in F).
 \end{split}
\end{equation}
When the degree on the right is negative the space is
understood to be zero. More precisely, for given $M,L$
and coordinates as above it suffices that
\[
       \lambda\ge \frac1L+\frac{2(1+L)}{ML}.
\]
The integers $m,C_0$ can be fixed for given $\gamma,D$
independently of $w,c$. For fixed $c$ a finite list of
such $\xi$ covers the primes under consideration, in
the sense that each prime omits a member of the list.
\end{theorem}
\begin{proof}
\proofstep{Uniform degrees}
For each $z$ use a common denominator $b'\notin z$
in $A'$ to write all $x_i=\rho(a_i)/\rho(b')$ with
$\deg a_i=\deg b'+L$. Such a denominator is obtained
by multiplying individual denominators. Finitely many
tuples suffice since the ideal of $A$ generated by all
these $b'$ is generated by finitely many of them.
Let $d'$ be the largest retained denominator degree
in $A'$. Use the common degree $q$ of
Proposition~\ref{prop:fixedcoords}. Choose $m_1\ge1$
so that $m_1+D(1+L)\ge\gamma$ and
\[
 m=m_1+D(1+L)+q\ge L+d',
 \qquad C_0=D+3m_1+2 .
\]
For $z$ choose $s,t,j$ from that proposition and a
retained tuple with $b'\notin z$. Multiplying the tuple
by $s^{m-L-\deg b'}$ lets us assume $\deg b'=m-L$
and $\deg a_i=m$. Only finitely many choices arise.
The bound on $lm$ in \eqref{eq:scalarslope} forces
$l\ge1$.

\proofstep{Case $Y_j\in w$} Take $Y_i\notin w$ and put
\[
               \xi=(b's^L Y_i-a_iY_j)Y_i^{m-1}.
\]
Both terms have bidegree $(m,m)$. The first lies outside
$w$ and the second in it. Since $x_j=\rho(s)^L$ and
$\rho(b')x_i=\rho(a_i)$, we have $\widetilde\rho(\xi)=0$.
Thus \eqref{eq:scalarslope} follows from $l\ge1$.

\proofstep{Case $Y_j\notin w$} Put
\[
        u=s^{m_1+D(1+L)-\gamma},\qquad
        \xi=c\,u\,t\,Y_j^m\in D^0_m .
\]
The element $\xi$ is outside $w$.
Write
\[
        B=m_1+b(1+L),\quad
        a=lmL-b-m_1-DL,\quad r'=b+lm-D.
\]
Then $a+B=r'L$ and $a\ge2(\lfloor B/M\rfloor+1)$.
Indeed
\[
 \begin{split}
       b+m_1+2B/M+2
       &\le b(1+2(1+L)/M)+3m_1+2\\
       &\le L(\lambda b+3m_1+2)
        \le L(lm-D)
 \end{split}
\]
by the sharper slope bound, which follows from
$\lambda M\ge5$ since $M/L+2+2/L\le5$.
In particular $a,r'$ are nonnegative. The assumption on $f$ gives
$\rho(cu)f\in U_B$. By \eqref{eq:blockfrob} the number
$\rho(t)\rho(s)^a\rho(cu)f$ belongs to $V_q W^{r'}$.
Multiply by
\[
                     \rho\big((cut)^{l-1}s^{b+m_1+DL}\big).
\]
This is the value of an element of degree $r'-q$,
since $(l-1)m+b+m_1+DL=r'-q$. The resulting product
is exactly $\widetilde\rho(\xi)^l f$, which now belongs
to $V_{r'}W^{r'}$. This proves \eqref{eq:scalarslope}.
For fixed $c$ both constructions use only the finite
choices specified above, proving the covering assertion.
\end{proof}

The $x_i$ also admit a single rational presentation
of degree $L$ regular along $\mathcal T$. More precisely,
choose any one point there and use a common denominator
to get $x_i=\rho(a_i)/\rho(b)$ for all $i$,
$\deg a_i=L+\deg b$. At each $z\in\mathcal T$ there
are $b_z\notin z$ and $a_{zi}$ with
$b_z a_i=b a_{zi}$ by equality of homogeneous values.
On overlaps we obtain $b_{z'}a_{zi}=b_z a_{z'i}$
by cancelling the nonzero element $b$ in the domain
before passing to any residue field.
Some $a_{zj}$ avoids $z$, since we can use
$a_{zj}=b_z s^L$ for the coordinate supplied by
Proposition~\ref{prop:fixedcoords}. Hence these tuples
give well-defined projective coordinates at all these
points even if $b$ vanishes. This explains why allowing
primes outside the prescribed coordinate chart in
Theorem~\ref{thm:scalarslope} was necessary.

\subsection{Uniform choices before the degree interval}\label{c08:uniform}

\sectionopening{In this subsection, we combine Sections~\ref{sec:discard}
and~\ref{sec:frobpoles} to prove that the discarded objects $W$
vanish after localization, with a common degree interval for all modules
satisfying the scalar hypotheses (Corollary~\ref{cor:uniformdiscard}).
This is used in
Section~\ref{sec:formalray}.}

Fix the domain, fields and primes as in this section
with all the hypotheses above. Choose $h,N$ by
Propositions~\ref{prop:frobchart} and~\ref{prop:fixedcoords},
and take a positive integer $d_0$. Use
\[
                     D_b=D^0_{d_0 b}\qquad (b\ge0)
\]
with its reindexed grading. The diagonal ring and
this Veronese are generated over $k_0$ in degree one.
Indeed every monomial on the first factor in a given
degree of $A'$ splits into factors of degree one in
$A'$ by the generation of $A$, and the variables on
the second factor can be grouped accordingly. Choose
$Z_0,\ldots,Z_r$ mapping to a finite spanning list in
$D_1$ over $k_0$, using repetitions if necessary so
$r\ge1$. In particular $D_*$ is a quotient of
$k_0[Z_0,\ldots,Z_r]$. The list can be chosen before
$L$ is known, since $N,h,d_0$ are already fixed.

Consider the hypotheses of Theorem~\ref{thm:sourcecuts}
for an algebra $B$ with a map from $D_*$ to its center,
sending $D_b$ to degree $bh$ in the notation of that
theorem. Here the degree in the grading group of $B$
is unrelated to the positive integer $h$ used to
define $A'$. Require that the images of the coordinate
list are the central coordinates used for $B$.
Choose $\lambda>0$ by \eqref{eq:polerate}, then $L,x_i$
by Theorem~\ref{thm:scalarslope} for this $\lambda$.
In Proposition~\ref{prop:scalarpole} use
$\widetilde\rho$ on $D_*$ and the action on the ray
module induced by the central map. In \eqref{eq:frameinput}
below $N_b$ denotes the degree $b$ piece of $DX$.

\begin{corollary}\label{cor:uniformdiscard}
Use $b_0=0$, $\varepsilon=1/10$ and the fixed algebra
$B$ above, with \eqref{eq:raystrong} and
\eqref{eq:rayregular}. After $L,x_i$ and before $v$,
suppose we have fixed pairs $(c,D)$ with
$c\in A'_\gamma$, $D\ge0$ integral, whose $c$ avoid
every prime in $\mathcal T$ in the sense that each prime
omits at least one of them. Suppose the modules $X$
of interest satisfy \eqref{eq:polesaturation}, the
embedding hypotheses of Proposition~\ref{prop:scalarpole}
and, for each pair, admit \eqref{eq:scalarexpansion}
with
\begin{equation}\label{eq:frameinput}
    \rho(c)\alpha_i(e_b x)\in
             U_{\gamma+d_0(b-D)(1+L)}
               \quad (x\in N_b,\ b\ge0).
\end{equation}
Then there is a fixed finite list of forms of common
positive degree in $D_*$ such that each prime $w$ of
Theorem~\ref{thm:scalarslope} omits one of them. There
is a common choice of $v$ and the finite degree interval,
independent of these modules, such that for every
triangle at the start of Theorem~\ref{thm:offcone}
for one of these $X$ the discarded object $W$ becomes zero upon inverting
the central image of any listed form. In fact every
sufficiently large integer $v$ works with its corresponding
degree interval.
\end{corollary}

\begin{proof}
\proofstep{Finite choices before the modules}
The ideal of $A$ generated by all the $c$ is generated
by finitely many of them since $A$ is Noetherian.
Retain their pairs $(c_\delta,D_\delta)$. If a prime
contained all retained elements, it would contain the
whole ideal, so the covering property persists.
For each $\delta$ apply Theorem~\ref{thm:scalarslope}
with $d_0D_\delta$ in place of $D$. This gives finitely
many $\xi\in D^0_{m_\delta}$ of common positive degree
and a constant $C_\delta$ for this pair. These forms
cover the primes over $z$ with $c_\delta\notin z$.

\proofstep{Passing to the Veronese}
Take a common positive multiple $m$ of the $m_\delta$.
For each form associated with $\delta$ put
\[
       s=\xi^{d_0m/m_\delta}\in D_m,\qquad
       E_\delta=\lceil C_\delta/d_0\rceil .
\]
Taking positive powers preserves avoidance of primes.
Suppose $\lambda b+E_\delta\le lm$. Then
\[
 b'=d_0b,\qquad l'=d_0lm/m_\delta,\qquad
 \lambda b'+C_\delta\le l'm_\delta .
\]
By \eqref{eq:frameinput} for the pair $\delta$, the
first premise of \eqref{eq:scalarslope} holds for
$f=\alpha_i(e_b x)$ at $b'$ with shift $d_0D_\delta$.
The target degree on the original diagonal is
$b'+l'm_\delta-d_0D_\delta=d_0(b+lm-D_\delta)$.
Since $\xi^{l'}=s^l$, we obtain \eqref{eq:scalarpole}
for $s$ with constant $E_\delta$.

\proofstep{Uniform choice of the interval}
Take $a$ from Lemma~\ref{lem:finitecech} for the scalar
module $V_*$ of Proposition~\ref{prop:scalarpole}.
It depends only on the fixed evaluation and coordinates.
Choose an integer $C$ with
\[
 C\ge E_\delta,\qquad
 Cm\ge\max(\lambda D_\delta+E_\delta,a+D_\delta)
 \qquad\text{for every retained }\delta .
\]
Proposition~\ref{prop:scalarpole} gives both pole
bounds for each listed $s$, with this common $C$,
even though the submodules generated in degree
$D_\delta$ may differ.

Use $B_*$ of Lemma~\ref{c08:lem-polescale}.
By \eqref{eq:polerate}, $1/r-\lambda B_*>0$.
In addition to the lower bound $|a_{\rm ray}+r|+r$
of Theorem~\ref{thm:sourcecuts}, where $a_{\rm ray}$
is the integer in \eqref{eq:rayregular}, impose
\[
 v\ge rm(C+1),\qquad
 (1/r-\lambda B_*)v\ge \lambda B_*+C+(C+1)m .
\]
For each such $v$ put $j=\lfloor v/(rm)\rfloor-C$.
Then $j\ge1$, $r(C+j)m\le v$ and
\[
           jm\ge v/r-(C+1)m\ge\lambda B_*(v+1)+C.
\]
This is \eqref{eq:polescale} since $b_1=B_*(v+1)$.
For each listed $s$ separately, Corollary~\ref{cor:smallpoles}
gives $W[y^{-1}]=0$ for its central image $y$.
\end{proof}

This proves a reduction to the spaces of near fractions
and the reconstruction \eqref{eq:scalarexpansion} with
\eqref{eq:frameinput}. The hypothesis $\dim_K U_b<\infty$
for every $b$ is genuine. Also,
if the grading comes from a multigraded projective
construction, the identification of its near fractions
and local rings with those for the indicated ray needs
verification.

\section{A uniform splitting over a regular locus}\label{sec:splitray}

\sectionopening{In this section, we prove that a common multiplier splits
the linear presentation of the module $M$ of sections over a regular
locus under the two cohomological bounds \eqref{eq:deepbounds}
(Theorem~\ref{thm:unitsplit}), by local duality
(Subsection~\ref{c08:freeres}), the dualizing complex on a regular chart
(Subsection~\ref{c08:dualizing}), the diagonal
(Subsection~\ref{c08:absdiag}) and descent
(Subsection~\ref{c08:descent}). We use
Proposition~\ref{prop:rayresolution} (Section~\ref{sec:symadj}); the
theorem is used in Section~\ref{sec:formalray}.}

The number of generators of the modules in a reconstruction such as
\eqref{eq:scalarexpansion} (Section~\ref{sec:discard}) can be unbounded,
but a \emph{common} multiplier still suffices. There are two different
ground fields in the argument. We resolve the diagonal
over a perfect field to bound the obstruction in high
homological degrees. To reach the first obstruction we
use a polynomial ring over the given field, which may
be imperfect.

Let $K$ be a finitely generated field extension of a
perfect field $k_0$. Take a standard graded domain $B$
over $K$ and a graded surjection
\[
                 S=K[X_0,\ldots,X_N]\longrightarrow B ,
                 \qquad N\ge1.
\]
Standard means generated by finitely many degree-one
elements over $B_0=K$. We suppose $B_1\ne0$.
For $0\ne t\in B_1$ put $C=(B[t^{-1}])_0$. The
ratios of the degree-one generators to $t$ generate
$C$ over $K$, and $B[t^{-1}]=C[t,t^{-1}]$ since
every homogeneous component is $C$ times the
corresponding power of $t$. Distinct powers have
distinct degrees, so $t$ is transcendental over
the fraction field of $C$. Both $C$ and $B$ are
finite type domains over $K$. Hence
\cite[Lemma 10.116.1, \href{https://stacks.math.columbia.edu/tag/00P0}{00P0}]{Stacks}
gives $\dim C=\dim B-1$. The charts $\operatorname{Spec} C$
cover $Y=\operatorname{Proj} B$ and have common generic
point $(0)$. Thus $Y$ is integral of dimension
$d=\dim B-1$, and we set $c=N-d$. Indeed any chain
of specializations lies in a chart containing its
most special point.

Write $C_X$ for the nonaugmented \v Cech
complex on these $N+1$ variables as in
Section~\ref{sec:symadj}, allowing empty charts.
We use twists $M(u)_j=M_{j+u}$ and write $M^{(J)}$
for a direct sum.

\begin{theorem}\label{thm:unitsplit}
Fix integers $a,a'$ and $b\ge a+d$. Let $\mathcal Z$
be a subset of $Y$ at each of whose points $z$
the ordinary local ring $B_z$ at the homogeneous prime
is regular. There is a finite list of nonzero homogeneous
$s\in B$ such that each $z\in\mathcal Z$ omits one of
them and with the following property.

For any graded $B$-module $V$, of arbitrary cardinality,
assume
\begin{equation}\label{eq:deepbounds}
 \begin{array}{ll}
      H^i(C_X V)_n=0 & (i>0,\ n\ge a),\\
      H^i(C_X V)_n=0 & (0\le i<d,\ n\le a').
 \end{array}
\end{equation}
Put $M=\bigoplus_{n\ge b}H^0(C_X V)_n$ and let
$\pi:B(-b)^{(J)}\to M$ send the generators to a
$K$-basis of $M_b$. This map is onto. For each listed
$s$ there is a $B$-linear map $u:M\to B(-b)^{(J)}$
of degree $\deg s$ satisfying
\begin{equation}\label{eq:commonsection}
                            \pi u=s\,1_M.
\end{equation}
In particular, both the ordinary localization $M_z$
and the degree-zero stalk $M_{(z)}$ are projective
over their respective local rings at all indicated
points. The list may be taken in a single, arbitrarily
large degree.
\end{theorem}

\begin{lemma}\label{c08:lem-regularchart}
For $z\in Y$ the local rings $B_{(z)}$ and $B_z$ have
the same dimension and embedding dimension. Thus
either regularity condition may be used in
Theorem~\ref{thm:unitsplit}.
\end{lemma}
\begin{proof}
Choose $t\in B_1\setminus z$ and put
$\mathfrak q=zB[t^{-1}]\cap C$. Homogeneity and the
invertibility of $t$ show that $zB[t^{-1}]$ is
generated by $\mathfrak q$. Dividing numerators and
denominators of equal degree by the same power of $t$
identifies $R=B_{(z)}$ with $C_{\mathfrak q}$.
Writing $\mathfrak m=\mathfrak q R$ and
$\kappa=R/\mathfrak m$, we get
\[
 R'=B_z=R[t,t^{-1}]_{\mathfrak m R[t,t^{-1}]},
 \qquad \mathfrak m'=\mathfrak m R',\qquad
 R'/\mathfrak m'=\kappa(t).
\]
Apply \cite[Lemma 10.116.3, \href{https://stacks.math.columbia.edu/tag/00P1}{00P1}]{Stacks}
to $C$ and $C[t,t^{-1}]$ at the indicated primes.
In each case every nonempty principal open has the
same dimension as the ambient spectrum by the
fraction field calculation above. Thus the local
ring dimension is the transcendence degree of the
fraction field over $K$ minus that of the residue
field. Both transcendence degrees increase by one,
so $\dim R'=\dim R$.

Laurent polynomial extension is free and localization
is exact. Tensoring the inclusion $\mathfrak m^2\subseteq
\mathfrak m\subseteq R$ with $R'$ therefore gives
\[
 \mathfrak m'/(\mathfrak m')^2
 \simeq (\mathfrak m/\mathfrak m^2)\otimes_\kappa\kappa(t).
\]
This proves equality of embedding dimensions. For
these Noetherian local rings regularity means precisely
that this dimension equals the ring dimension.
\end{proof}

\subsection{Free resolutions and the negative twists}\label{c08:freeres}

\sectionopening{In this subsection, we recall graded
$\underline{\operatorname{Ext}}$, construct the linear resolution of $M$
(Lemma~\ref{c08:lem-Mres}) and compute
$\underline{\operatorname{Ext}}_S(T,S^{(J)})$ in negative degrees by
local duality (Lemma~\ref{lem:laurentdual}).}

For graded modules write $\underline{\operatorname{Hom}}$
for the sum of the spaces of homogeneous maps of all
integer degrees. Use $\underline{\operatorname{Ext}}^i$
for the cohomology of this functor on a graded free
resolution in the first slot. Such resolutions exist
by taking homogeneous generators repeatedly. The
usual comparison works in each degree. Lift the
given map to the generators, then lift each successive
map on generators through the surjection onto cycles.
For two such lifts, lift their difference in degree zero
through the first differential. Inductively subtract
the homotopy term already constructed from the next
difference, which puts it in cycles, and lift again.
This gives the chain homotopy. In particular
multiplication by a homogeneous scalar in either
variable gives the same map on these groups. A short
exact sequence in the second variable gives a long
exact sequence degree by degree since each free term
allows independent lifts of all generator images.
Cutting a resolution at the $q$-th syzygy identifies
$\underline{\operatorname{Ext}}^{q+i}$ with
$\underline{\operatorname{Ext}}^i$ from that syzygy
for $i>0$, simply by keeping the resolution tail.

\begin{lemma}\label{c08:lem-Mres}
Use the notation of Theorem~\ref{thm:unitsplit}.
For this lemma assume only the first vanishing in
\eqref{eq:deepbounds} and $b\ge a+d$.
Then $M$ has a graded $S$-free resolution of
length at most $N$ with terms $S(-b-j)^{(I_j)}$ in homological degree
$j$, whose augmentation may be taken to be
\[
 S(-b)^{(J)}\longrightarrow B(-b)^{(J)}
                      \xrightarrow{\pi}M
\]
with the first map induced by the given quotient.
In particular $\pi$
is onto, and $C_X M$ and $C_X V$ have the same cohomology.
\end{lemma}
\begin{proof}
\proofstep{A cover with at most $d+1$ charts}
Starting with $Y$, successively cut the remaining
closed set by a positive degree form avoiding the
generic points of all its irreducible components.
Here is a construction over any field. At a nonempty
step let $\mathfrak p_i$ be the finitely many
incomparable homogeneous primes of those points.
For each $i$ multiply a linear form outside $\mathfrak p_i$
by one homogeneous element of
$\mathfrak p_j\setminus\mathfrak p_i$ for each $j\ne i$.
Raise these products to powers making their degrees
equal and add them. Modulo each $\mathfrak p_i$ just
one term survives. Each surviving component of the
cut lies properly inside a previous component, so the
dimension drops. Thus at most $d+1$ forms $f_j$ have
empty common zero set on $Y$.

\proofstep{Comparison of covers}
On a nonempty coordinate chart the ratios
$f_j/X_i^{\deg f_j}$ generate the unit ideal of the
degree-zero ring, since a prime containing them would
give a common zero. Hence the $f_j$ generate the unit
ideal after inverting $X_i$. Conversely after inverting
$f_j$ the images of the $X_i$ generate the unit ideal
since $f_j$ belongs to their ideal. Write $C_f$ for
the chart complex on the new list. The two augmentations
\[
              C_X V\longrightarrow C_f C_X V
                   \longleftarrow C_f V
\]
are quasi-isomorphisms by the unit ideal argument in
the proof of Lemma~\ref{c08:lem-CE}, filtering by
the respective original chart degrees. Both filtrations
are finite. Thus $H^q(C_X V)=0$ for $q>d$ even for
arbitrary $V$.

\proofstep{The resolution}
Now $H^q(C_X V)_{b-q}=0$ for $1\le q\le N$.
Indeed $b-q\ge a$ for $q\le d$, and the comparison
handles the rest. Apply the section argument of
Proposition~\ref{prop:rayresolution} with $r=N$ and
$m=b$. It uses only the polynomial ring over the
ground field and these diagonal vanishings.
In detail, for $T=H^0(C_XV)$ the maps
$V\to T\leftarrow M$ become isomorphisms on each
coordinate chart by contraction and by multiplying
up to degree $b$, respectively. Hence they give
the asserted cohomology comparison. The Koszul
homology of $M$ in position $j$ is concentrated
in degree $b+j$ and vanishes for $j=N+1$ by that
proposition. Lifting bases successively gives the
claimed resolution, since the successive kernels
are bounded below regardless of the basis cardinalities.
In degree zero of the resolution we can use the
prescribed basis since $M/(X_0,\ldots,X_N)M=M_b$
placed in degree $b$. The augmentation factors through
the indicated quotient because $S$ acts through $B$.
\end{proof}

The bound cannot in general be lowered by one.
Take $B=V=S$, so $d=N\ge1$, and $a=-N$.
In the Laurent monomial calculation of
Lemma~\ref{lem:finitecech}, positive cohomology occurs
only in degree $N$ and internal degrees $\le-N-1$.
Also $H^0(C_XS)=S$, since sections lie in the
intersection of all $S[X_i^{-1}]$ inside the fraction
field and membership in each localization forces all
Laurent exponents to be nonnegative. Thus even the second vanishing
in \eqref{eq:deepbounds} holds for $a'=-1$. But at
$b=a+d-1=-1$ we have $M_b=0$ and $M_0=K$, so $\pi$
is not surjective.

Write $A_X^\bullet(T)$ for the augmented chart complex
with $T$ in degree zero, $C_X^q T$ in degree $q+1$
and the natural augmentation as first differential.
Thus, writing $\eta:T\to H^0(C_X T)$, we have
\[
 H^0(A_X^\bullet(T))=\ker\eta,\qquad
 H^1(A_X^\bullet(T))=\operatorname{coker}\eta,\qquad
 H^q(A_X^\bullet(T))=H^{q-1}(C_X T)\quad(q\ge2).
\]

\begin{lemma}\label{lem:laurentdual}
For any graded $S$-module $T$, set $J$, integer $n$
and $i\ge0$, there is a natural isomorphism
\[
 \underline{\operatorname{Ext}}_S^i(T,S^{(J)})_{-n-N-1}
    \simeq \operatorname{Hom}_K
              \big(H^{N+1-i}(A_X^\bullet(T))_n,K^{(J)}\big).
\]
For $i<N$ or $T_n=0$ the group inside the dual may
be replaced by $H^{N-i}(C_X T)_n$, taking negative
cohomology to be zero. For $T=M$ in
Theorem~\ref{thm:unitsplit} one has
\[
 \underline{\operatorname{Ext}}_S^i(M,S^{(J)})_l=0
           \qquad(i>c,\ l\ge -a'-N-1).
\]
\end{lemma}
\begin{proof}
\proofstep{The Laurent pairing}
For $S(-e)$ take Laurent monomials of degree $n-e$.
A monomial occurs on the subsets of the variables
containing every index with negative exponent, now
including the empty subset when all exponents are
nonnegative. If any index is optional, the alternating
insertion contraction of Lemma~\ref{lem:finitecech}
works in every degree, including the augmentation.
Thus only degree $N+1$ cohomology remains, with
basis the all-negative monomials. Pair these with
$S_{e-n-N-1}$ by extracting the coefficient of
$(X_0\cdots X_N)^{-1}$ from the product.
The basis element with exponent vector $\alpha$
pairs with exactly the monomial of exponent
$-\mathbf1-\alpha$. Both spaces are finite dimensional.
A term with any nonnegative exponent cannot contribute
to this coefficient after polynomial multiplication,
so the pairing descends through the top boundaries
and polynomial multiplication is adjoint to itself.

\proofstep{An arbitrary free resolution}
Choose a graded free resolution $L_\bullet\to T$.
In column $j\ge0$ take $A_X^q(L_j)_n$ with total
degree $q-j$ and differential
$\partial_L+(-1)^j\partial_A$.
The augmentation to $A_X^\bullet(T)_n$ is a
quasi-isomorphism by exact localization in each row
and the finite filtration by $0\le q\le N+1$.
Alternatively project each column onto its top
cohomology, placing this in row $N+1$. The kernel
has exact columns by the Laurent calculation and
exactness of direct sums. A total cocycle in the
kernel has a largest occupied column $j$, since
each diagonal is finite. Its component there is
vertically closed. Subtract the total differential
of a primitive for $(-1)^j\partial_A$ in that column,
changing only smaller columns besides the one removed.
Descending to column zero proves acyclicity of the
kernel even for an infinite resolution. Consequently
the homology at position $i$ of the chain complex
\[
                  H^{N+1}(A_X^\bullet(L_\bullet))_n
\]
with differential induced by $\partial_L$ is
$H^{N+1-i}(A_X^\bullet(T))_n$.

\proofstep{Dualizing}
Apply $\operatorname{Hom}_K(-,K^{(J)})$, exact by
splitting vector spaces. For each free summand
$S(-e)$ the pairing identifies the resulting space
with $(S_{e-n-N-1})^{(J)}$, using finite dimensionality
of the individual Laurent space. A direct sum of free
summands gives the product of these spaces, precisely
the maps of degree $-n-N-1$ to $S^{(J)}$. Each generator
has a finitely supported image, with no common support
required. Because each column of a matrix describing
a map of free modules is finitely supported, the
polynomial adjunction identifies the dual differential
with precomposition by $\partial_L$. This proves the
formula and, by comparison of resolutions, naturality.
In particular multiplication by a form of degree
$\delta$ from grading $n$ to $n+\delta$ dualizes to
multiplication on Ext from $-n-\delta-N-1$ to $-n-N-1$.

\proofstep{The threshold}
The replacements follow from the description of the
augmentation, including the cokernel at $i=N$ and
the kernel at $i=N+1$. For $M$ take $n=-l-N-1\le a'$.
If $c<i<N$, then $0<N-i<d$, so the required vanishing
follows from Lemma~\ref{c08:lem-Mres} and
\eqref{eq:deepbounds}. If $i=N>c$ then $d>0$ and
the same hypotheses give $H^0(C_X M)_n=0$, so the
cokernel vanishes. For $i>N$ use the resolution
length in Lemma~\ref{c08:lem-Mres}.
\end{proof}

\subsection{The dualizing complex on a regular chart}\label{c08:dualizing}

\sectionopening{In this subsection, we compute the graded groups
$D^i=\underline{\operatorname{Ext}}^i_S(B,S)$ at a regular point
(Lemma~\ref{c08:lem-dualchart}), construct the injective complexes
$I^\bullet_J$ and deduce a uniform annihilator of the higher
$\underline{\operatorname{Ext}}_B(M,B^{(J)})$
(Lemma~\ref{lem:uniformhigh}).}

\begin{lemma}\label{c08:lem-dualchart}
A finite graded $S$-module has a finite resolution by finite graded free
modules. The graded groups
\[
                  D^i=\underline{\operatorname{Ext}}_S^i(B,S)
\]
are finite and zero for $i\notin[0,N+1]$, their localizations compute
their ordinary local analogues, and the action on them factors through
$B$. For $z\in Y$ as in Theorem~\ref{thm:unitsplit},
\begin{equation}\label{eq:dualchart}
          (D^i)_z=0\quad(i\ne c),\qquad
          (D^c)_z\simeq B_z .
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Finite resolutions}
Let $T_0$ be a finite graded $S$-module. Inductively
choose a free cover $F_j\to T_j$ by lifting a homogeneous
basis modulo $\mathfrak m=(X_0,\ldots,X_N)$, and put
$T_{j+1}$ equal to its kernel. Each $T_j$ is finite
by Noetherianity, hence bounded below, so the degree
induction of Proposition~\ref{prop:rayresolution}
applies. Write $K_\bullet$ for the Koszul resolution
of $S/\mathfrak m$. Since each cover is an isomorphism
modulo $\mathfrak m$, successive connecting maps give
\[
 T_j/\mathfrak m T_j\simeq H_j(K_\bullet\otimes_S T_0).
\]
The right side vanishes at $j=N+2$ by the length of
$K_\bullet$. Thus $T_{N+2}=0$ by degree induction,
giving a resolution of length at most $N+1$.

\proofstep{Localization}
Take $T_0=B$. Dualizing gives finite cohomology
modules $D^i$ in the asserted range. Multiplication
by any homogeneous element of $\ker(S\to B)$ on
the resolution lifts the zero map, hence is homotopic
to zero by comparison. Its dual therefore acts by
zero on every $D^i$. This gives the $B$-action.
Each map $F_j\to S$ is a finite sum of homogeneous
maps because there are only finitely many generators
and each image has finite homogeneous support.
Thus after forgetting grading the dual complex is
the ordinary Hom complex. Finite freeness allows
localization of Hom term by term. For the preimage
$\mathfrak p$ of $z$ in $S$, exact localization gives
\[
 (D^i)_z\simeq
 \operatorname{Ext}^i_{S_{\mathfrak p}}(B_z,S_{\mathfrak p}).
\]

\proofstep{The defining sequence}
Put $R=S_{\mathfrak p}$. This ring is regular local by
\cite[Proposition 10.114.2, \href{https://stacks.math.columbia.edu/tag/00OQ}{00OQ}]{Stacks},
and $B_z$ is regular local by hypothesis.
The finite type $K$-domains $S,B$ have dimensions
$N+1,d+1$ and the two local rings have the same
residue field. Thus the dimension formula used in
Lemma~\ref{c08:lem-regularchart} gives
\[
              \dim R-\dim B_z=(N+1)-(d+1)=c .
\]
By \cite[Lemma 10.106.4, \href{https://stacks.math.columbia.edu/tag/00NR}{00NR}]{Stacks}
the kernel of $R\to B_z$ is generated by an initial
segment of a minimal generating set of the maximal
ideal of $R$. By
\cite[Lemma 10.106.3, \href{https://stacks.math.columbia.edu/tag/00NQ}{00NQ}]{Stacks}
this segment is a regular sequence and its length
equals the dimension drop. Denote it by $f_1,\ldots,f_c$.

\proofstep{Local Ext}
Set $R_j=R/(f_1,\ldots,f_j)$, beginning with $R_0=R$.
We claim that $\operatorname{Ext}_R^i(R_j,R)$ vanishes
except at $i=j$, where it is isomorphic to $R_j$.
This is immediate for $j=0$. For $j<c$ apply
$\operatorname{Hom}_R(-,R)$ and its derived functors to
\[
 0\longrightarrow R_j\xrightarrow{f_{j+1}}R_j
    \longrightarrow R_{j+1}\longrightarrow0 .
\]
The only possible groups for $R_{j+1}$ in degrees
$j,j+1$ are respectively the kernel and cokernel
of multiplication by $f_{j+1}$ on $R_j$, since
precomposition by this scalar induces scalar
multiplication on Ext. The kernel is zero by
regularity and the cokernel is $R_{j+1}$.
Taking $j=c$ in the claim proves \eqref{eq:dualchart},
including the empty sequence when $c=0$.
\end{proof}

For a graded $S$-module $T$ let $P_\bullet T$ be the
diagonal Koszul resolution of Lemma~\ref{c08:lem-koszul}
over $K$. Put
\[
    I_J^\bullet=
       \underline{\operatorname{Hom}}_S(P_\bullet B,S^{(J)}).
\]
This is a complex of graded $B$-modules, with the
action on the argument through the second tensor
factor of $S\otimes_K B$. Its terms are graded
injectives. Indeed for any graded $B$-module $T$
the adjunction
\begin{equation}\label{eq:injectivediag}
       \underline{\operatorname{Hom}}_B(T,I_J^\bullet)
         \simeq \underline{\operatorname{Hom}}_S
                          (P_\bullet T,S^{(J)})
\end{equation}
comes from $(P_\bullet B)\otimes_B T=P_\bullet T$.
Indeed a homogeneous map sends each $t\in T$ to a
map on $P_j B$, and evaluation on $p\otimes t$ is
balanced precisely by $B$-linearity. In resolution
degree $j$ the functor $P_j T$ is a finite sum of shifted
copies of $S\otimes_K T$. Thus a degreewise $K$-linear
splitting induces a graded $S$-linear splitting on
each term, proving exactness on the right in every
internal degree. In particular the degree-zero part
of the left side proves graded injectivity.
The cohomology of $I_J^\bullet$ is $(D^i)^{(J)}$,
with the canonical map from the direct sum of copies
of $I_{\{1\}}^\bullet$ inducing these isomorphisms.
Compute on the finite free resolution just proved,
where Hom commutes with direct sums, and use comparison.
The action from the second tensor factor computes the
usual action because it lifts multiplication on $B$.

Choose a homogeneous element of $D^c$ of degree
$\gamma$ generating at $z$. One of a finite homogeneous
generating set suffices by \eqref{eq:dualchart}, since
its localization is a free line over a local ring.
Choose a representing cocycle of $I_{\{1\}}^\bullet$
and use its copies to define
\begin{equation}\label{eq:conecomparison}
         B(-\gamma)^{(J)}[-c]\longrightarrow I_J^\bullet .
\end{equation}
Denote its cone by $C_J^\bullet$ and use $C_1^\bullet$
for a singleton. Its cohomology is finite and vanishes
at $z$ by \eqref{eq:dualchart}. Moreover
\[
                   H^q(C_1^\bullet)=0\qquad(q<c\text{ or }q>N).
\]
Indeed $D^q=0$ for $0\le q<c$ by Lemma~\ref{lem:laurentdual}
applied to $B$, since $N-q>d$ and the cover argument
of Lemma~\ref{c08:lem-Mres} gives vanishing above $d$
for every $B$-module. Also $D^{N+1}=0$, since
$B\to H^0(C_X B)$ is injective by localization at
any nonzero coordinate in the domain $B$.
Finally the map $B(-\gamma)\to D^c$ is injective:
its kernel vanishes at $z$ and its source is torsion
free. The cohomology sequence now gives the assertion.

For each $c\le q\le N$ choose a homogeneous
$u_q\notin z$ annihilating $H^q(C_1^\bullet)$.
For each homogeneous generator take an annihilator
outside $z$, select a homogeneous component outside
$z$ and multiply these choices. Put $u_q=1$ for
all zero groups. These same elements annihilate
$H^q(C_J^\bullet)$ for every $J$. Indeed the direct
sum of the singleton cones maps quasi-isomorphically
to $C_J^\bullet$ by the cohomology comparison above
and the long exact sequences. This requires no
termwise commutation of Hom with arbitrary sums.

\begin{lemma}\label{lem:uniformhigh}
For $z$ fixed put
\[
        s_2=\prod_{q=c}^N u_q,\qquad
        l_0=-a'-N-1-\gamma .
\]
Then $s_2\notin z$ and uniformly in $V,J$ we have
\[
       s_2\cdot
       \underline{\operatorname{Ext}}_B^i(M,B^{(J)})_l=0
                      \qquad(i>0,\ l\ge l_0).
\]
\end{lemma}
\begin{proof}
\proofstep{Annihilating the cone}
For a graded free $B$-resolution $F_\bullet\to M$
apply $\underline{\operatorname{Hom}}_B(F_p,-)$ to
\eqref{eq:conecomparison} and its cone. In bidegree
$(p,q)$ use total degree $p+q$ and differential
$d_v+(-1)^q d_h$, with $d_v$ induced by the target
and $d_h$ by precomposition. This makes the total
complex for $C_J^\bullet$ the cone of the map of
totals, since the shifted source has the opposite
horizontal sign. Each diagonal is finite as
$-1\le q\le N+1$.

In column $p$ the vertical cohomology in degree $q$
is $\underline{\operatorname{Hom}}_B(F_p,H^q(C_J^\bullet))$:
one lifts independently on each free generator in
each internal degree. Thus $u_q$ kills this group.
For a total cocycle take its first nonzero column
$p$. Its component there is vertically closed.
Multiply by $u_q$ and subtract the total differential
of a vertical primitive to remove the component.
Only column $p+1$ can also change. Each repetition
strictly decreases $q$ on this diagonal, so no
factor is used twice. Multiplication by any unused
factors now proves that $s_2$ kills total cohomology.
There are at most $N-c+1=d+1$ nontrivial factors.

\proofstep{The two ends of \eqref{eq:conecomparison}}
For $I_J^\bullet$ the augmented horizontal complexes
are exact by graded injectivity. Filtering by the
finitely many vertical degrees reduces the total to
\eqref{eq:injectivediag} at $T=M$, which computes
Ext over $S$. For the source only row $c$ occurs,
with horizontal differential $(-1)^c d_h$.
Thus in total degree $c+i$ and internal degree
$l+\gamma$ the comparison induces
\[
 \underline{\operatorname{Ext}}_B^i(M,B^{(J)})_l
       \longrightarrow
 \underline{\operatorname{Ext}}_S^{c+i}(M,S^{(J)})_{l+\gamma}.
\]
For $i>0$ and $l\ge l_0$ the target vanishes by
Lemma~\ref{lem:laurentdual}. Each source element
therefore comes from total cone cohomology in degree
$c+i-1$. Since the connecting map is $B$-linear,
$s_2$ kills every such element.
\end{proof}

\subsection{The absolute diagonal}\label{c08:absdiag}

\sectionopening{In this subsection, we prove a uniform annihilator $s_0$ of
all $\underline{\operatorname{Ext}}^i_B$, $i>q$
(Lemma~\ref{lem:absdiag}), from the regularity of $B\otimes_{k_0}B$ along
the diagonal.}

\begin{lemma}\label{lem:absdiag}
Put
\[
 q=\operatorname{trdeg}_{k_0}\operatorname{Frac}(B)
   =d+1+\operatorname{trdeg}_{k_0}K\ge1.
\]
For $z$ as in Theorem~\ref{thm:unitsplit} there is
a homogeneous $s_0\notin z$ such that
for all graded $B$-modules $T,L$ one has
\[
             s_0\,\underline{\operatorname{Ext}}_B^i(T,L)=0
                                    \qquad(i>q).
\]
\end{lemma}

\begin{proof}
\proofstep{Noetherianity} Use $R'=B\otimes_{k_0}B$ with total grading,
$\mu:R'\to B$ multiplication and
$\mathfrak r=\mu^{-1}(z)$. This ring is Noetherian.
Indeed write $K$ as the fraction field of a finite
type $k_0$-domain, and take the $k_0$-subalgebra
$B'$ of $B$ generated by that domain and the images
of the variables. Thus $B$ and $R'$ are localizations
of $B'$ and $B'\otimes_{k_0}B'$ respectively.

\proofstep{Regularity along the diagonal}
Put $z'=z\cap B'$, $P=B'\otimes_{k_0}B'$ and
$\mathfrak p=\mathfrak r\cap P$.
Multiplication gives a surjection
$P_{\mathfrak p}=R'_{\mathfrak r}\to B'_{z'}=B_z$
with common residue field $\kappa$. Since $k_0$ is
perfect, $\kappa/k_0$ is separable
\cite[Definition 10.45.1 and Lemma 10.45.2,
\href{https://stacks.math.columbia.edu/tag/05DU}{05DU}]{Stacks}.
The regularity of $B_z$ therefore implies smoothness
of the finite type $k_0$-algebra $B'$ on a principal
neighborhood of $z'$ by
\cite[Lemma 10.140.5, \href{https://stacks.math.columbia.edu/tag/00TV}{00TV}]{Stacks}.
The prime $\mathfrak p$ contracts to $z'$ on both
factors. Tensoring this smooth neighborhood with
itself gives a smooth neighborhood of $\mathfrak p$
by base change and composition
\cite[Lemmas 10.137.3 and 10.137.13,
\href{https://stacks.math.columbia.edu/tag/00T4}{00T4} and
\href{https://stacks.math.columbia.edu/tag/00TD}{00TD}]{Stacks}.

\proofstep{The dimension drop}
By \cite[Lemma 10.140.3, \href{https://stacks.math.columbia.edu/tag/00TT}{00TT}]{Stacks},
$P_{\mathfrak p}$ is regular and the dimensions of
the two spectra at the indicated points equal the
dimensions of their differential fibres over $\kappa$.
For $B'$ this number is $q$, since every nonempty
principal open in this finite type domain has fraction
field $\operatorname{Frac}(B)$, as in
Lemma~\ref{c08:lem-regularchart}. For $P$ it is $2q$.
Indeed restriction to the factors identifies a
$k_0$-derivation of $P$ into $\kappa$ with two
derivations of $B'$ into $\kappa$. The inverse sends
$(D_1,D_2)$ to
\[
       x\otimes y\longmapsto \bar y D_1(x)+\bar x D_2(y),
\]
where bars denote residues. These derivation spaces
are the duals of the finite dimensional differential
fibres by definition. Subtracting the same
$\operatorname{trdeg}_{k_0}\kappa$ on both sides by
\cite[Lemma 10.116.3, \href{https://stacks.math.columbia.edu/tag/00P1}{00P1}]{Stacks}
gives
\[
          \dim R'_{\mathfrak r}-\dim B_z=2q-q=q .
\]
This calculation allows $P$ to have several components.

\proofstep{A projective syzygy}
As in Lemma~\ref{c08:lem-dualchart}, the kernel of
this regular local quotient is generated by a regular
sequence of length $q$. Its Koszul complex resolves
$B_z$ over $R'_{\mathfrak r}$ in length $q$: adjoining
each successive generator takes the cone of multiplication
by a nonzerodivisor on the preceding quotient.
Take a graded $R'$-free resolution of $B$ with finite
terms by Noetherianity and let $G$ be its $q$-th
syzygy. After localization, for every $R'_{\mathfrak r}$-module
$U$ we have
\[
 \operatorname{Ext}^1_{R'_{\mathfrak r}}(G_{\mathfrak r},U)
   \simeq \operatorname{Ext}^{q+1}_{R'_{\mathfrak r}}(B_z,U)=0 .
\]
Taking $U$ to be the kernel of the localized free
cover of $G_{\mathfrak r}$ shows that the identity
lifts through that cover.

After clearing denominators in this lift, a homogeneous
$w\in R'\setminus\mathfrak r$ acts on $G$ through
a free $R'$-module. Explicitly, $G$ is finitely
presented, so one common denominator suffices for
the images of generators, their relations and the
identity on generators. Retain a homogeneous component
of this denominator outside the homogeneous prime
and take the same degree component of the lift,
as the cover has degree zero. Put $s_0=\mu(w)$.

\proofstep{Base change to $T$} The resolution is split exact after augmentation
over the right copy of $B$. Indeed each term is
graded free on that side by a homogeneous $k_0$-basis
of the other factor, and splitting starts with $B$
itself and continues with projective kernels.
Tensor on the right with $T$. We obtain a free
resolution of $T$ on the left, since
\[
                R'\otimes_B T=B\otimes_{k_0} T
\]
is free on the left by choosing a homogeneous
$k_0$-basis of $T$. The right-hand splittings identify
the $q$-th syzygy with $G\otimes_B T$
in the tensorized resolution. On this syzygy the map
induced by $w$ still factors through a graded free
module. On the augmented module $T$ its action is
multiplication by $s_0$. Indeed the induced chain map and multiplication by
$s_0$ on the left are lifts of the same endomorphism
of $T$ of degree $\deg w$ and are homotopic by
comparison after shifting the target. Thus in degrees $i>q$
multiplication by $s_0$ on Ext can be computed by
precomposing on the $q$-th syzygy with the map
induced by $w$. This gives zero in degree $i-q>0$
by the free factorization.
\end{proof}

\subsection{Descent to the first obstruction}\label{c08:descent}

\sectionopening{In this subsection, we prove Theorem~\ref{thm:unitsplit}
from Lemmas~\ref{lem:uniformhigh} and~\ref{lem:absdiag}.}

\begin{proof}[Proof of Theorem~\ref{thm:unitsplit}]
\proofstep{Uniform generating degrees}
Lemma~\ref{c08:lem-Mres} proves surjectivity of $\pi$
at the stated cutoff, including when $\mathcal Z$ is
empty. For the multiplier fix $z\in\mathcal Z$.
Use $q,s_0$ from Lemma~\ref{lem:absdiag} and $l_0,s_2$
from Lemma~\ref{lem:uniformhigh}. Starting with $M_0=M$
construct a graded $B$-free resolution by the sequences
\[
       0\longrightarrow M_{j+1}\longrightarrow F_j
                        \longrightarrow M_j\longrightarrow0
                      \qquad(j\ge0).
\]
Lift homogeneous bases modulo $B_+$ at each step,
starting with the specified $\pi$. Boundedness below
ensures surjectivity by degree induction. Since each
cover induces an isomorphism modulo $B_+$, we have
$M_{j+1}\subseteq B_+ F_j$. By induction all generators
of $F_j$ have degree $\ge b+j$.

Write $K_i(T)$ for Koszul homology on the images of
the variables with coefficients in $T$. The $K_i(B)$
are finite $B$-modules by Noetherianity and annihilated
by $B_+$ since exterior multiplication by a basis vector
is a homotopy for multiplication by the corresponding
variable. They are thus finite dimensional over $K$,
and only $0\le i\le N+1$ occur. Choose an integer
$H\ge1$ with $K_i(B)_l=0$ for all $i$ and $l>(i+1)H$.

We claim $K_i(M_j)_l=0$ for $l>b+(i+j)H$.
For $j=0$ the proof of Lemma~\ref{c08:lem-Mres}
puts $K_i(M)$ in degree $b+i$. Given the claim for
$j$, the generators of $F_j$ have degrees at most
$b+jH$ by the bound for $K_0(M_j)$. Koszul homology
commutes with direct sums, so $K_i(F_j)$ vanishes
above $b+jH+(i+1)H$. The exact sequence
\[
       K_{i+1}(M_j)\longrightarrow K_i(M_{j+1})
                     \longrightarrow K_i(F_j)
\]
now proves the claim at $j+1$.

\proofstep{Descent of the obstruction}
Put $l_1=\max(0,l_0+b+qH)$. For $1\le j\le q$
group $F_j$ by its finitely many generator degrees
$b+j\le e\le b+jH$. For a group of summands
$B(-e)^{(I)}$, the internal degree $l$ of Ext
corresponds to $l-e$ for target $B^{(I)}$. Thus
Lemma~\ref{lem:uniformhigh} gives
\[
      s_2\,\underline{\operatorname{Ext}}^i_B(M,F_j)_l=0
               \qquad(i>0,\ 1\le j\le q,\ l\ge l_1).
\]
Here we use additivity only over the finite set of
degrees, since the lemma already allows arbitrary $I$.

Choose $t\in B_1\setminus z$ and start with
$\eta_0=t^{l_1}1_M$. For $0\le j\le q$ let
$\eta_{j+1}$ be the connecting image of $\eta_j$ under
\[
 \underline{\operatorname{Ext}}_B^j(M,F_j)
 \longrightarrow \underline{\operatorname{Ext}}_B^j(M,M_j)
 \xrightarrow{\delta_j}
 \underline{\operatorname{Ext}}_B^{j+1}(M,M_{j+1}).
\]
All $\eta_j$ have internal degree $l_1$.
Lemma~\ref{lem:absdiag} gives $s_0\eta_{q+1}=0$.
For $1\le j\le q$, if $v\eta_{j+1}=0$ with $v$
homogeneous and nonzero, then $\delta_j(v\eta_j)=0$
by $B$-linearity. Exactness lifts $v\eta_j$ to the
first group in degree $l_1+\deg v\ge l_1$.
Hence $s_2 v\eta_j=0$. Descending from $q$ to $1$
gives $s_2^q s_0\eta_1=0$. Exactness at $j=0$ now
gives a lift through $\pi$ of $s1_M$ for
\[
                      s=s_2^q s_0 t^{l_1}\notin z .
\]
Its internal degree is $\deg s$, as required.
The choices determining $s$ precede the choice of
$V$ and the basis of $M_b$.

\proofstep{Finitely many multipliers}
Since $B$ is Noetherian, finitely many of these
products generate their ideal and therefore still
cover $\mathcal Z$. For any prescribed degree $e$
at least their maximum degree, replace each retained
$s$ by all $X_i^{e-\deg s}s$ using the coordinate
images in $B$. Multiplying the corresponding lift by
the same power preserves \eqref{eq:commonsection},
and some $X_i$ avoids each $z$.
Discard any zero products. At each indicated $z$ choose
$s\notin z$ from the list. By \eqref{eq:commonsection},
$s^{-1}u$ splits $\pi$ over $B_z$, proving projectivity.
The same map has degree zero after inverting just the
homogeneous elements outside $z$. Taking degree zero
gives a splitting over $B_{(z)}$ with ambient free
basis $t^{-b}e_j$ for $j\in J$, where $e_j$ are the
degree $b$ generators and $t\in B_1\setminus z$.
This works for arbitrary $J$ since each element of
the localized direct sum still has finite support.
\end{proof}

\section{Formal sections over complete intersections}\label{sec:formalray}

\sectionopening{In this section, we verify the finiteness hypothesis of
Section~\ref{sec:frobpoles} for a class of generic fibres. Formal sections
along a complete intersection in a regular projective scheme are global
sections (Subsection~\ref{c09:base}, Proposition~\ref{prop:baseformal});
after a dominant morphism they are sections near the closed set, with a
common homogeneous denominator (Subsection~\ref{c09:pullback},
Theorem~\ref{thm:relativeformal}); this applies to the generic fibre of a
parameter map (Subsection~\ref{c09:generic},
Proposition~\ref{prop:genfield}). The results are used in
Sections~\ref{sec:graphframe} and~\ref{sec:rootspace}.}

For a coherent sheaf $\mathcal E$ and a coherent ideal sheaf
$\mathcal I$ on a Noetherian scheme $X$, put
\[
 \widehat\Gamma_{\mathcal I}(X,\mathcal E)
   =\varprojlim_{n\ge1} H^0(X,\mathcal E/\mathcal I^n\mathcal E).
\]
Cofinal filtrations give the same limit, by compatible restrictions.
In particular $\widehat\Gamma_{\mathcal I}$ depends only on
$\sqrt{\mathcal I}$: if $\sqrt{\mathcal I}=\sqrt{\mathcal I'}$, then on a
finite affine cover $\mathcal I^N\subseteq\mathcal I'$ and
$\mathcal I'^N\subseteq\mathcal I$ for some $N\ge1$, by taking powers of
the generators and the pigeonhole principle.

\subsection{The base}\label{c09:base}

\sectionopening{In this subsection, we prove that formal sections of
$\cO_X(a)$ along the common zero scheme $Z_0$ of fewer than $D$ forms are global sections
(Proposition~\ref{prop:baseformal}), also for sections of powers of an
ample line bundle (Lemma~\ref{c09:lem-baseH}), using
Lemmas~\ref{lem:laurentdual} and~\ref{lem:finitecech} and
\eqref{eq:dualchart}.}

Let $X$ be an integral regular projective scheme of
dimension $D\ge1$ over a field $K$, embedded in
$\mathbf P^m_K$ with homogeneous coordinate domain
$A_X$. Take $0\le h<D$ homogeneous forms $t_i$ of
degrees $e_i>0$ in $A_X$, and let $\mathcal I$
define their common zero scheme $Z_0$. We allow redundant equations.

\begin{proposition}\label{prop:baseformal}
The set $Z_0$ is nonempty and for each $a\in\Z$
the canonical map
\[
        H^0(X,\cO_X(a))
          \longrightarrow
        \widehat\Gamma_{\mathcal I}(X,\cO_X(a))
\]
is an isomorphism of finite dimensional $K$-spaces.
\end{proposition}
\begin{proof}
\proofstep{$Z_0\ne\emptyset$} If $Z_0=\emptyset$,
the homogeneous ideal $(t_1,\ldots,t_h)$ would have radical the
irrelevant maximal ideal. Indeed, if a coordinate
were outside the radical, its chart in the quotient
would have nonzero degree-zero ring and hence a
point. For any nonzero coordinate $X_i$, the localization
$(A_X)_{X_i}$ is the Laurent polynomial ring in $X_i$ over
its degree-zero part, by the grading. The latter part has
fraction field $K(X)$ of transcendence degree $D$.
Thus the irrelevant maximal ideal has height $D+1$ by
\cite[Lemma 10.116.1, \href{https://stacks.math.columbia.edu/tag/00P0}{00P0}]{Stacks}, contradicting the
height bound \cite[Lemma 10.60.12(1), \href{https://stacks.math.columbia.edu/tag/0BBZ}{0BBZ}]{Stacks}.

\proofstep{Vanishing in negative degrees} We verify
\begin{equation}\label{eq:negprojective}
            H^i(X,\cO_X(n))=0
                    \qquad(0\le i<D,\ n\ll0).
\end{equation}
These groups are the degree-$n$ parts of the chart
cohomology of $A_X$. Use
\cite[Lemmas 27.8.4 and 30.2.6,
\href{https://stacks.math.columbia.edu/tag/01M7}{01M7} and
\href{https://stacks.math.columbia.edu/tag/01XD}{01XD}]{Stacks} for the
twists and computation on the standard affine charts,
whose finite intersections are affine.
For $S=K[X_0,\ldots,X_m]$ and $B=A_X$ the finite
modules $D^j$ of \eqref{eq:dualchart} vanish at every
projective point when $j>m-D$. Regularity on the
charts implies regularity at the homogeneous primes
as shown after Theorem~\ref{thm:unitsplit}.
The calculation \eqref{eq:dualchart} and
Lemma~\ref{lem:laurentdual} work over any field.
The homogeneous annihilator of each such $D^j$
has no projective zero by finite generation.
Thus $X_i^N\in\operatorname{Ann}D^j$ for some $N$ and all $i$, so
$D^j_n=0$ for $n\gg0$, by considering any
finite list of homogeneous generators.
For $0\le i<D$ and $n<0$, Lemma~\ref{lem:laurentdual}
with a singleton identifies the dual of the chart group in
\eqref{eq:negprojective} with $D^{m-i}_{-n-m-1}$, since
$(A_X)_n=0$. Here $m-i>m-D$, giving the asserted vanishing.

\proofstep{Finiteness} For fixed $a$, $\dim_KH^0(X,\cO_X(a))<\infty$
follows from the same resolution. On the polynomial
ring the Laurent calculation contributes only
the all-negative monomials at the top and the
nonnegative monomials in cohomology degree zero,
both finite lists in any given degree. The latter
contribution uses the nonaugmented simplex complex
for a monomial requiring no inverted variable.
Successive long exact sequences give finiteness.

For $h=0$ the ideal is zero and this proves the claim.
Suppose $h>0$.

\proofstep{The complexes of powers}
Put $\mathcal J_r=(t_1^r,\ldots,t_h^r)$ in local trivializations,
$r\ge1$, and $Q_r=\cO_X(a)/\mathcal J_r\cO_X(a)$.
Let $K_r$ be the Koszul complex of these powers twisted by $a$,
with terms
\[
 K_r^{-j}=\bigoplus_{|E|=j}\cO_X\Big(a-r\sum_{i\in E}e_i\Big).
\]
For $s\ge r$ the transition from $K_s$ to $K_r$ multiplies
the $E$-summand by $\prod_{i\in E}t_i^{s-r}$.
Deleting one index in the differential shows that this is a chain map.
It is the identity in degree zero and induces reduction on $Q_s$.
Write $T$ for the total complex of the nonaugmented \v Cech
complexes on the standard charts. For all large $r$ the inclusion
of the degree-zero term induces an isomorphism
\[
 V=H^0(X,\cO_X(a))\ \xrightarrow{\ \sim\ }\ H^0(TK_r).
\]
Indeed, in the quotient by that term, each column $-j$,
$1\le j\le h$, has zero chart cohomology in degrees $j-1,j$
by \eqref{eq:negprojective}, since $j<D$.
Filtering by columns gives zero total cohomology in degrees $-1,0$
of the quotient. The isomorphisms respect transitions.

\proofstep{Extra homology disappears under transition}
Fix $r$ and a nonempty chart intersection with coordinate ring $R$.
Trivialize using an invertible coordinate and write $f_i$ for
the local equations and $I=(f_1,\ldots,f_h)$. For $j>0$ let
$Z\subset F$ be the cycles in the free term of degree $-j$ of $K_r$.
Cycles of $K_s$ map into
\[
 Z\cap I^{s-r}F\subset I^{s-r-c}Z\qquad(s-r\ge c)
\]
for some $c$. Indeed $\bigoplus_{n\ge0}(Z\cap I^nF)u^n$
is a submodule of the finite free module
$\bigoplus_{n\ge0}I^nF u^n$ over the Noetherian ring
$R[f_1u,\ldots,f_hu]$, a finite type $K$-algebra.
Take $c$ to bound the degrees of homogeneous generators of the
submodule. Now $I^{h(r-1)+1}\subset(f_1^r,\ldots,f_h^r)$
by counting factors, and each $f_i^r$ kills homology since exterior
multiplication by the $i$-th basis vector gives a homotopy
$dH+Hd=f_i^r$. Thus all these images are boundaries for $s$
sufficiently large, uniformly over the finitely many intersections
and degrees at fixed $r$.

\proofstep{Passage to formal sections}
Let $C_r$ be the mapping cone of $K_r\to Q_r$ with $Q_r$
in degree zero. On each intersection the augmentation identifies
degree-zero cohomology with $Q_r$ there. The remaining cone
cohomology consists of the negative-degree Koszul cohomology
shifted by one. Hence a sufficiently distant transition kills
cohomology in each fixed chart degree before taking chart differentials.
On $H^*(TC_r)$ this raises the filtration by chart degree by at
least one. Indeed the first component of a filtered cocycle becomes
a boundary in that chart degree, so subtracting a total boundary
removes it. Composing $m+1$ such transitions, choosing each
successive source sufficiently far out, kills total cohomology
since the chart degrees range from $0$ to $m$.

The cone exact sequence now shows that the kernels and cokernels
of $V\to H^0(X,Q_r)$ have zero transition maps from index $s$ to
index $r$, for each fixed large $r$ and all sufficiently large $s$. For kernels the maps are
inclusions, so the kernels eventually vanish. For any compatible
family of sections its component at each large $r$ lifts to $V$,
by reducing a sufficiently distant component and using the cokernel
assertion. Uniqueness makes all these lifts equal. Finally
$\mathcal I^{h(r-1)+1}\subseteq\mathcal J_r\subseteq\mathcal I^r$,
so reduction in both directions identifies the two inverse limits.
\end{proof}

\begin{lemma}\label{c09:lem-baseH}
In Proposition~\ref{prop:baseformal} one may take
$t_i\in H^0(X,\mathcal H^{e_i})$, $e_i>0$, where
$\mathcal H^u\simeq\cO_X(1)$ for some $u>0$.
Moreover the restriction isomorphism and finiteness hold
with any finite locally free sheaf $\mathcal E$ in place of
$\cO_X(a)$.
\end{lemma}
\begin{proof}
\proofstep{Polynomial representatives}
For any closed subscheme of $\mathbf P^m_K$ with homogeneous
ideal $L\subset S=K[X_0,\ldots,X_m]$, the chart complexes
of $0\to L\to S\to S/L\to0$ form a short exact sequence
by exactness of localization and taking graded parts.
By Lemma~\ref{lem:finitecech}, $H^1(C_X L)_n=0$ for all
sufficiently large $n$, since $L$ is finitely generated.
Thus all sections of the $n$-th twist on the subscheme lift
to degree-$n$ polynomials in that range. Indeed, for $n\ge0$
the compatible degree-$n$ Laurent polynomials on the ambient
charts are precisely $S_n$, as is seen monomial by monomial.

Choose one $N\ge1$ with every $Ne_i$ in this range for $X$.
Then $t_i^{uN}$ is represented by a form of degree $Ne_i$.
For the ideal sheaf $\mathcal J$ of these powers,
\[
 \mathcal I^{h(uN-1)+1}\subseteq\mathcal J
       \subseteq\mathcal I^{uN}
\]
by counting factors locally. Thus the underlying zero set is
unchanged and the powers of the two ideals are cofinal, also
when $h=0$. Proposition~\ref{prop:baseformal} gives the result
for every $\cO_X(a)$.

\proofstep{Vector bundles}
Every vector bundle on $X$ is generated after a sufficiently
large twist by finitely many global sections. Indeed choose
finite generators on each nonempty standard chart $U_i$.
On $U_j$ a generator from $U_i$ restricts to a section on
the principal open where $X_i/X_j$ is invertible.
Multiplication by a large power of that ratio clears its
denominator in the module of sections on $U_j$. A common
exponent $b$ works for all generators and charts. In the
trivializations by $X_j^b$ these extensions agree on overlaps,
since they represent the same section multiplied by $X_i^b$
over the dense open $U_i$ and the twisted bundle is locally
free on an integral scheme. They generate since $X_i^b$
trivializes the twist on $U_i$.

Take a surjection $\cO_X(-b)^p\to\mathcal E^\vee$ and then
a surjection $\cO_X(-c)^q$ onto its kernel. Both surjections
split locally, the first kernel being locally free.
Dualizing gives
\[
 0\longrightarrow\mathcal E\longrightarrow\cO_X(b)^p
       \longrightarrow\cO_X(c)^q
\]
exact through the middle even after reduction modulo any
$\mathcal I^n$, by these splittings. Global sections and
inverse limits preserve kernels. The two restriction
isomorphisms for the sums of twists therefore identify the
kernels, which are finite dimensional as subspaces of
$H^0(X,\cO_X(b))^p$.
\end{proof}

\subsection{Pullback along a dominant morphism}\label{c09:pullback}

\sectionopening{In this subsection, we identify formal sections of a torsion-free
coherent sheaf along $Z=f^{-1}(Z_0)$ with sections near $Z$, for a dominant
morphism $f:Y\to X$, and find a common homogeneous denominator
(Theorem~\ref{thm:relativeformal}), using
Proposition~\ref{prop:baseformal}.}

Let $f:Y\to X$ be a dominant morphism over $K$ from
an integral projective scheme. Then $f$ is proper
and onto. Indeed $Y$ is proper and $X$ separated
over $K$ by projectivity, so $f$ is proper by
\cite[Lemmas 29.44.5 and 29.42.7(2),
\href{https://stacks.math.columbia.edu/tag/01WC}{01WC} and
\href{https://stacks.math.columbia.edu/tag/01W6}{01W6}]{Stacks}. Its
image is closed and dense. Write
$\mathcal J=\mathcal I\cO_Y$ and $Z=f^{-1}(Z_0)$.
A section near $Z$ means a section on an open
neighborhood of $Z$, with two sections identified
if they agree after restriction to a smaller such
neighborhood.

\begin{theorem}\label{thm:relativeformal}
For every torsion-free coherent sheaf $\mathcal L$ on $Y$, restriction
identifies sections near $Z$ with
$\widehat\Gamma_{\mathcal J}(Y,\mathcal L)$, and
$\dim_K\widehat\Gamma_{\mathcal J}(Y,\mathcal L)<\infty$.
For each $y\in Z$ there exists $n\ge1$ such that the map
\[
 \widehat\Gamma_{\mathcal J}(Y,\mathcal L)
       \longrightarrow\mathcal L_y/\mathfrak m_y^n\mathcal L_y
\]
is injective, where $\mathfrak m_y$ is the maximal ideal of
$\cO_{Y,y}$. If $Y=\operatorname{Proj}B$
for a standard graded coordinate domain and
$\mathcal L=\cO_Y(j)$, then for each $y\in Z$ there is a
homogeneous $s\in B\setminus y$ such that, for every section
$\sigma$ of $\cO_Y(j)$ near $Z$, $s\sigma$ is the restriction
of an element of $B_{j+\deg s}$. One may take $s$ of positive
degree and prescribe any sufficiently large degree for it.
\end{theorem}

\begin{proof}
\proofstep{The sheaf $\mathcal G$} Put $\mathcal G=f_*\mathcal L$. This sheaf is coherent
by \cite[Proposition 30.19.1, \href{https://stacks.math.columbia.edu/tag/02O5}{02O5}]{Stacks}, since $X$ is
Noetherian, $f$ proper and $\mathcal L$ coherent.
It is torsion free. Indeed every nonempty open of
$X$ has nonempty inverse image, and sections there
are determined at the generic point of $Y$ by torsion freeness. A
nonzero function on the open remains nonzero at
that generic point by dominance.

\proofstep{An embedding into a twist} Choose a basis of the generic fibre of $\mathcal G$
over the function field of $X$. There is an embedding
\[
                   \mathcal G\ \lhook\joinrel\longrightarrow\
                       \mathcal E=\cO_X(a)^l
\]
where $l$ is the generic rank. In fact take finite
module generators on each of the standard affine
charts. Their finitely many coordinates are rational
functions on $X$, hence fractions of homogeneous
polynomials of equal degree by using any nonempty
chart. Multiply by the product of the nonzero
denominators, of degree $a$. This puts all the
generator images in the indicated twists. Relations
and agreement on overlaps hold as they hold
generically, and injectivity follows by torsion
freeness. Write $\mathcal Q$ for the cokernel.

\proofstep{Formal sections of $\mathcal G$} We have canonical maps
\begin{equation}\label{eq:formalinj}
 \widehat\Gamma_{\mathcal J}(Y,\mathcal L)
 \ \simeq\ \widehat\Gamma_{\mathcal I}(X,\mathcal G)
 \ \lhook\joinrel\longrightarrow\
           \widehat\Gamma_{\mathcal I}(X,\mathcal E)
 \ \simeq\ H^0(X,\mathcal E).
\end{equation}
For the first isomorphism use the theorem on formal
functions \cite[Theorem 30.20.5, \href{https://stacks.math.columbia.edu/tag/02OC}{02OC}]{Stacks} in degree
zero on each affine chart $\operatorname{Spec}R$ of
$X$ and its intersections. The ring $R$ is Noetherian
and the restriction of $f$ is proper by base change
\cite[Lemma 29.42.5, \href{https://stacks.math.columbia.edu/tag/01W4}{01W4}]{Stacks}.
For $I=\mathcal I(\operatorname{Spec}R)$, it
identifies the completion of
$\mathcal G(\operatorname{Spec}R)$ with the limit
of the sections on the inverse images cut out by
$I^n$. The maps are induced by restriction of
sections and commute with further restriction,
so the isomorphisms glue. More explicitly, on each side take
the equalizer of the two restriction maps from the product over
charts to the product over pairwise intersections. A compatible
family in this equalizer is precisely a family satisfying the
gluing conditions at every order, since limits commute with
equalizers. For the injection use
\cite[Lemma 10.97.1, \href{https://stacks.math.columbia.edu/tag/00MA}{00MA}]{Stacks} on the same affines,
where completion is exact on the sequence of finite
modules for $\mathcal G,\mathcal E,\mathcal Q$.
The injection is obtained only for the limits: at a finite
order, reduction need not preserve it. The last isomorphism is
Proposition~\ref{prop:baseformal}.

\proofstep{Lifting} Given a formal section, its image $e\in H^0(X,\mathcal E)$
maps to zero in the completion of $\mathcal Q$ on
every such affine. At $x\in Z_0$ its image therefore
belongs to $\bigcap_n\mathcal I_x^n\mathcal Q_x=0$
by Krull intersection \cite[Lemma 10.51.4, \href{https://stacks.math.columbia.edu/tag/00IP}{00IP}]{Stacks}
for the finite module over the Noetherian local ring
and the proper ideal $\mathcal I_x$. Hence $e$
lifts uniquely to a section of $\mathcal G$ on a
neighborhood of $Z_0$, by exactness of the sheaf
sequence and gluing the unique lifts. Its completion
there agrees with the given section by the injection
in \eqref{eq:formalinj} restricted to that neighborhood.
All the quotients have support on the indicated closed
sets, so restricting the neighborhood loses no formal
data. The lift gives a section of $\mathcal L$ near
$Z$. Conversely a section near $Z$ restricting to
zero formally has zero germ at a point of the nonempty
set $Z$, by the same Krull intersection argument
on $Y$. It is zero since $Y$ is integral and
$\mathcal L$ torsion free. This proves the first claim,
including finiteness by \eqref{eq:formalinj}.

\proofstep{Detection at one point}
For fixed $y\in Z$, take the germ of the order-$n$ component
and reduce modulo $\mathfrak m_y^n$, which is possible since
$\mathcal J_y\subseteq\mathfrak m_y$. The resulting kernels
decrease with $n$ and stabilize by finite dimensionality.
A section in their intersection has a lift near $Z$ whose
germ lies in $\bigcap_n\mathfrak m_y^n\mathcal L_y=0$
by the same intersection theorem. The lift vanishes on a
nonempty open, hence everywhere on its domain by torsion
freeness. Thus the stable kernel is zero.

\proofstep{A common denominator} For the last assertion choose a basis, and use a
common neighborhood of $Z$ on which its elements
extend. Fix $y$ as in the statement and choose a
homogeneous $t\notin y$ of positive degree with $D_+(t)$ inside this
neighborhood. Write the basis elements on this
chart as $a_i/t^{n_i}$, with $a_i\in B_{j+n_i\deg t}$
by \cite[Lemma 27.8.4, \href{https://stacks.math.columbia.edu/tag/01M7}{01M7}]{Stacks}. Take $s=t^n$ with
$n\ge1$ at least as large as every $n_i$. The numerators
are now $a_it^{n-n_i}$ and have common degree $j+n\deg t$. The cleared identities
extend over the common neighborhood by integrality
and invertibility. Linear combinations yield the
same $s$ for every formal section. As $B$ is standard graded,
some $v\in B_1$ lies outside $y$. Multiplying $s$ and all
numerators by the same power of $v$ realizes every larger
denominator degree.
\end{proof}

\subsection{Generic parameters and homogeneous denominators}\label{c09:generic}

\sectionopening{In this subsection, we apply
Theorem~\ref{thm:relativeformal} to the generic fibre $Y$ of a parameter
map $q$, and describe $Y$, the points of $Z$ and the spaces $H_j$ of
\eqref{eq:nearfrac} by homogeneous fractions of $A$
(Proposition~\ref{prop:genfield}).}

Take $k_0$ infinite perfect of characteristic $p>0$.
Let $P=\operatorname{Proj}A$ be an integral projective
scheme with a fixed embedding and standard graded
coordinate domain $A$ over $k_0$. Consider morphisms
\[
       g:P\to X_0,\qquad
       q:P\to U_0=\prod_{\nu=1}^l\mathbf P^{r_\nu}_{k_0}.
\]
Here $X_0$ satisfies the assumptions on $X$ at
the start of this section over $k_0$, with its
corresponding closed set $Z_{00}$. Suppose $(g,q)$
is dominant. Explicitly this means that $g$ is
dominant, the generic image under $q$ belongs to
the product chart below, and the pullbacks $u_1,\ldots,u_e$ of the
affine coordinates of the standard product chart are
algebraically independent over $k_0(X_0)$, with
$e=\sum_\nu r_\nu$. Indeed on this chart the
function field is the purely transcendental extension
in those coordinates, and the generic point of $P$
maps to the generic point precisely when the induced
map on an affine coordinate domain of the product
is injective.

Identify $K=k_0(u_1,\ldots,u_e)$ with a subfield of
$k_0(P)$. The latter is the field of degree-zero
fractions of $A$, by any standard chart. Define
\[
 \begin{split}
       X&=(X_0)_K,\qquad
       Y=P\times_{U_0}\operatorname{Spec}K,\qquad
                f:Y\longrightarrow X,\\
       Z_0&=(Z_{00})_K,\qquad
       Z=f^{-1}(Z_0),\\
       \mathcal T
        &=\{z\in g^{-1}(Z_{00}): q(z)\text{ is the generic point of }U_0\}.
 \end{split}
\]
Write $F=\operatorname{Frac} A$ and let $\rho:A\to F$
be the inclusion. In particular $F/K$ is finitely
generated. We keep the homogeneous variable in this
field, even though each $u_i$ has degree zero.

\begin{proposition}\label{prop:genfield}
With the preceding data, put $B=K[A_1]\subset F$
with the induced grading. Then $Y=\operatorname{Proj}B$
is integral and $f$ is dominant. Projection gives a bijection
$Z\to\mathcal T$, $y\mapsto z$, with
$A_{(z)}\simeq B_{(y)}$, and $\mathcal T\ne\emptyset$. The spaces
$H_j$ in \eqref{eq:nearfrac} satisfy
\begin{equation}\label{eq:nearH}
   K\subseteq H_0,\qquad
   H_j=\{\text{rational sections of }\cO_Y(j)
                         \text{ regular near }Z\}\subset F,
   \qquad \dim_K H_j<\infty .
\end{equation}
For each $z\in\mathcal T$, with corresponding point $y\in Z$,
and each homogeneous
$\sigma\in B$ there are homogeneous $a,b\in A$ with
\[
  \sigma=a/b,\qquad b\notin z,\qquad \deg a-\deg b=\deg\sigma,
\]
and $a\notin z$ if $\sigma\notin y$.
Moreover, for each fixed $j$ and all sufficiently large $d$
there is a finite list of $s\in A_d$ such that every
$z\in\mathcal T$ omits some listed $s$, and each satisfies
\[
       sH_j\subset B_{j+d}=\operatorname{span}_K A_{j+d}.
\]
\end{proposition}

\begin{proof}
\proofstep{The base $X$} On the base-changed affine cover of $X$ the rings are localizations of polynomial
extensions of the corresponding affine domains of
$X_0$ at all nonzero polynomials in the parameters
over $k_0$. They are domains of the same dimension
as the original domains by \cite[Lemma 10.116.1, \href{https://stacks.math.columbia.edu/tag/00P0}{00P0}]{Stacks},
now computing transcendence degree over $K$. Their
generic points agree on the overlaps. They are also
regular. At a contracted prime on $X_0$, the
finite type algebra is smooth over $k_0$ on a
neighborhood since its residue field is separable over the perfect field
$k_0$ by \cite[Definition 10.45.1, \href{https://stacks.math.columbia.edu/tag/05DU}{05DU}]{Stacks}.
Here we use
\cite[Lemma 10.140.5, \href{https://stacks.math.columbia.edu/tag/00TV}{00TV}]{Stacks}. Smoothness persists
over $K$ by \cite[Lemma 10.137.3, \href{https://stacks.math.columbia.edu/tag/00T4}{00T4}]{Stacks}, so
\cite[Lemma 10.140.3, \href{https://stacks.math.columbia.edu/tag/00TT}{00TT}]{Stacks} gives regularity.
Base change preserves the embedding and the positive
degrees of the $h<D$ defining equations. Thus
Proposition~\ref{prop:baseformal} applies without any
assumption on their independence.

\proofstep{The generic fibre $Y$} Over the product affine chart of $U_0$, taking the
generic fibre localizes affine coordinate rings of
$P$ by all nonzero polynomials in the $u_i$. Each
nonempty affine involved is integral and the
localizing elements are nonzero by dominance.
The resulting charts share the generic point with
function field $k_0(P)$. Consequently $Y$ is integral,
the projection on points is a bijection onto the
points lying over the generic point and the local
rings there do not change. The condition defining
$Z$ gives exactly $\mathcal T$. The morphism $f$ is
dominant by the inclusion $K(X)\hookrightarrow k_0(P)$
induced by $(g,q)$.

\proofstep{$Y$ is projective} $Y$ embeds as a closed subscheme of
$P_K$. The graph of $q$ in $P\times U_0$ is closed
by pulling back the diagonal of $U_0$, cut out in
each projective factor by the proportionality
equations. Take its fibre over the generic point
of the second projection. On an affine chart
$D_+(t)$ of $P$ with $0\ne t\in A_1$, the generic
point of $Y$ belongs to the corresponding chart.
Its integral affine coordinate ring there is the
image in $k_0(P)$ of
\[
                  K\otimes_{k_0}(A[t^{-1}])_0.
\]
This is $(B[t^{-1}])_0$, since $B$ is generated over
$K$ by $A_1$. The grading of $B$ is direct since the
coefficients in $K$ can be written as homogeneous fractions
of degree zero. Clearing their denominators shifts every
degree in any finite relation by the same amount, so the
relation splits by degree in $A$. These chart descriptions
agree on overlaps by localization. They identify projection
with the map induced by $A\subseteq B$, hence $y\cap A=z$.
The twist on $Y$ is the pullback of that on $P$, as seen
from the same ratios of linear coordinates.
In particular $Y$ is projective, so $Z$ is nonempty
by Proposition~\ref{prop:baseformal} and surjectivity
of the proper dominant map $f$.

\proofstep{Denominators at $\mathcal T$} At $z\in\mathcal T$, $u_1,\ldots,u_e\in A_{(z)}$ and
$k_0[u_1,\ldots,u_e]\setminus\{0\}\subset A_{(z)}^\times$ by the condition on $q(z)$.
Hence $K\subset A_{(z)}$. Each homogeneous
$\sigma\in B_j$ is a finite $K$-linear combination
of elements of $A_j$. Expressing those coefficients
as equal-degree fractions with denominators avoiding
$z$, and clearing the denominators, proves the last
assertion, using contraction of the point for
nonvanishing.

\proofstep{The spaces $H_j$} Consider the space of homogeneous fractions of degree
$j$, i.e. ratios of degree difference $j$ together
with zero. For $B$ these are the
rational sections of $\cO_Y(j)$ by the chart formula
\cite[Lemma 27.8.4, \href{https://stacks.math.columbia.edu/tag/01M7}{01M7}]{Stacks}. Regularity at $y$ amounts
to a denominator avoiding $y$. Applying the preceding
description to numerator and denominator gives
exactly \eqref{eq:nearfrac} at $z$, and the converse
follows from contraction. The resulting local expressions
agree on overlaps by integrality. This proves
\eqref{eq:nearH}, including finiteness by
Theorem~\ref{thm:relativeformal}.

\proofstep{One denominator for a whole space}
At fixed $z,j$, take the common multiplier $\sigma\in B\setminus y$
of Theorem~\ref{thm:relativeformal} for $\cO_Y(j)$. Write
$\sigma=a/b$ as above, with both $a,b$ outside $z$.
Then $aH_j=b\sigma H_j\subseteq B_{j+\deg a}$.
The opens $D_+(a)$ cover $\mathcal T$ and a finite subcover
suffices since every subspace of a Noetherian space is
quasi-compact. To reach any degree $d$ at least the maximum
of the selected degrees, replace each $a$ by the list
$a v^{d-\deg a}$ as $v$ runs over a basis of $A_1$.
Each point omits some $v$, so coverage persists, and the
inclusions follow by multiplication. The scalar extension
in the conclusion is essential when $e>0$. Already
$sH_0$ contains $sK$ for $s\ne0$, an infinite dimensional
$k_0$-space which cannot be contained in $A_d$.
\end{proof}

In particular, if $P$ is regular at the points of
$\mathcal T$, Lemma~\ref{c08:lem-regularchart} transfers regularity
from $A_{(z)}=B_{(y)}$ to $B_y$. Thus the local hypotheses of
Proposition~\ref{prop:frobchart} and
Theorem~\ref{thm:unitsplit} both hold. The morphism
$q$ is required on the whole of $P$ in this argument.
For rational parameters with base points, closing
the generic fibre can introduce points where the
denominator argument needs a separate check.

\section{Reconstruction on a graph of rational coordinates}\label{sec:graphframe}

\sectionopening{In this section, we combine Sections~\ref{sec:splitray}
and~\ref{sec:formalray} to establish \eqref{eq:scalarexpansion} and
\eqref{eq:frameinput} uniformly for a family of modules
(Theorem~\ref{thm:graphreconstruction}). We change the twisting line
bundle (Subsection~\ref{c09:twist}), reconstruct sections near $Z$ by
finite sums (Subsection~\ref{c09:near}), pass to shifted
summands of saturated modules (Subsection~\ref{c09:retract}) and identify
the diagonal pieces of a graph (Subsection~\ref{c09:diagonal}). The
result feeds Corollary~\ref{cor:uniformdiscard} and is used in
Section~\ref{sec:rootspace}.}

The family includes modules obtained by taking summands with shifts. A
splitting for a single coherent sheaf would not give the common finite
list of forms in Corollary~\ref{cor:uniformdiscard}.

Use Proposition~\ref{prop:genfield}, assuming $P$
regular at all $z\in\mathcal T$. Write $d=\dim Y$.
Throughout this section $B=K[A_1]$ is the coordinate
domain of $Y$. The algebra carrying the operators
of Section~\ref{sec:symadj} will be denoted by
$\mathfrak B$. Choose a finite list $X_0,\ldots,X_m$
of degree-one generators of $B$ with $m\ge1$.

\subsection{Changing the twist}\label{c09:twist}

\sectionopening{In this subsection, we show that the vanishing bounds
\eqref{eq:twisteddepth} may be taken for any fixed finite rank vector bundle, uniformly
in $\mathcal V$, and that chart cohomology computes sheaf cohomology
(Lemma~\ref{lem:changebound}).}

We work with quasi-coherent sheaves $\mathcal V$ on
$Y$ without any finite rank assumption. We allow a
family satisfying fixed bounds
\begin{equation}\label{eq:twisteddepth}
 \begin{array}{ll}
 H^i(Y,\mathcal V\otimes\mathcal L_+(n))=0
                              &(i>0,\ n\ge a_+),\\
 H^i(Y,\mathcal V\otimes\mathcal L_-(n))=0
                              &(0\le i<d,\ n\le a_-),
 \end{array}
\end{equation}
for fixed line bundles $\mathcal L_+,\mathcal L_-$
and integers $a_+,a_-$. The twists $(n)$ use the
chosen embedding of $Y$. It suffices to have the bounds for
the powers $\mathcal H^{n}$, $n\in\Z$, of a line bundle $\mathcal H$ with
$\mathcal H^{u}$ giving this embedding for some $u>0$: pass to the
subsequences $n\in u\Z$.

\begin{lemma}\label{lem:changebound}
For any fixed finite rank vector bundle $\mathcal E$ one may replace
both line bundles in \eqref{eq:twisteddepth} by
$\mathcal E$, with new thresholds independent of
$\mathcal V$. Moreover the graded module of all sections
of $\mathcal V\otimes\mathcal E$ in all twists has
chart cohomology equal in every degree to the corresponding
sheaf cohomology.
\end{lemma}

\begin{proof}
\proofstep{Sections on a chart} Let $\mathcal D$ be any quasi-coherent sheaf
and $T=\bigoplus_n H^0(Y,\mathcal D(n))$. For any
chart $U_i=D_+(X_i)$, localization gives
\[
                  (T[X_i^{-1}])_0\simeq \Gamma(U_i,\mathcal D).
\]
Indeed a section on $U_i$ becomes on $U_i\cap U_j$
an element of the module on $U_j$ localized at
$X_i/X_j$, by the affine formula for quasi-coherent
sheaves \cite[Lemmas 26.7.3(1) and 26.7.5,
\href{https://stacks.math.columbia.edu/tag/01I9}{01I9} and
\href{https://stacks.math.columbia.edu/tag/01IB}{01IB}]{Stacks}.
Multiplication by $X_i^n$ as a section of $\cO_Y(n)$
therefore extends it to sections of $\mathcal D(n)$
on each $U_j$ for one $n\ge0$. The differences
on the double intersections vanish on $U_i$, so
some further common power of $X_i$ kills them.
These data glue and prove surjectivity. If a numerator
restricts to zero on $U_i$, its restriction to each $U_j$
is killed by a power of $X_i/X_j$ in the chart trivialization.
Taking the largest exponent gives injectivity. The powers
depend on the individual sections, so no finite generation
of $\mathcal D$ is needed. Applying this argument to
$\mathcal D(n)$ gives the formula in degree $n$.
On finite intersections one further localizes by coordinate
ratios. These intersections are affine, so the resulting
complex computes sheaf cohomology by
\cite[Lemma 30.2.6, \href{https://stacks.math.columbia.edu/tag/01XD}{01XD}]{Stacks}.
The comparison persists after truncating $T$ below any degree,
since multiplying numerator and denominator by a power of
$X_i$ puts the numerator above the cutoff on $U_i$.

\proofstep{The positive bound} Every vector bundle of finite rank thus has a
surjection from a finite sum of line bundles
$\cO_Y(-n)$, using finitely many generators on each
affine chart. Such a surjection splits locally and
has vector bundle kernel, since near any point one
can lift a basis and choose a nonsingular maximal
minor. Starting with
$\mathcal P_0=\mathcal E\otimes\mathcal L_+^{-1}$, construct
$m$ locally split sequences
\[
 0\longrightarrow\mathcal P_{r+1}\longrightarrow
 \cO_Y(-b_r)^{p_r}\longrightarrow\mathcal P_r
 \longrightarrow0\qquad(0\le r<m).
\]
One common $b_r\ge0$ at each step suffices by raising the
powers of the chart coordinates used to extend the generators.
Tensor by $\mathcal D_+=\mathcal V\otimes\mathcal L_+(n)$.
Local splitting preserves exactness for every $\mathcal V$.
For $n\ge a_++\max_{r<m} b_r$, the middle terms have
zero positive cohomology by \eqref{eq:twisteddepth}, since
$n-b_r\ge a_+$. Thus for $i>0$ the connecting maps give
\[
 H^i(Y,\mathcal V\otimes\mathcal E(n))
 \lhook\joinrel\longrightarrow
 H^{i+m}(Y,\mathcal D_+\otimes\mathcal P_m)=0,
\]
the last vanishing following from the $m+1$ affine charts.

\proofstep{The negative bound}
For $d>0$ repeat the construction with
$\mathcal R_0=\mathcal E^\vee\otimes\mathcal L_-$,
using $d$ steps with middle terms $\cO_Y(-c_r)^{q_r}$
and successive kernels $\mathcal R_{r+1}$.
Dualize and tensor by $\mathcal D_-=\mathcal V\otimes\mathcal L_-(n)$.
The resulting locally split sequences are
\[
 0\longrightarrow\mathcal D_-\otimes\mathcal R_r^\vee
 \longrightarrow\mathcal D_-(c_r)^{q_r}
 \longrightarrow\mathcal D_-\otimes\mathcal R_{r+1}^\vee
 \longrightarrow0 .
\]
For $n\le a_--\max_{r<d}c_r$ all middle terms have zero
cohomology in degrees $0\le i<d$, since $n+c_r\le a_-$.
For $0<i<d$ the degree-$i$ group on the left is therefore
a quotient of the degree-$(i-1)$ group on the right.
After $i$ steps the degree-zero group on the left at step
$i$ injects into zero. This also handles $i=0$ directly.
Since $\mathcal D_-\otimes\mathcal R_0^\vee
=\mathcal V\otimes\mathcal E(n)$, the desired vanishing
follows. For $d=0$ the negative condition is empty.
All shifts were chosen before tensoring with $\mathcal V$.
\end{proof}

In what follows $\mathcal L$ denotes a fixed line bundle on $Y$.

\subsection{Sections near the closed set}\label{c09:near}

\sectionopening{In this subsection, we reconstruct the sections $W_n$ near
$Z$ by finite sums with coefficients in the spaces $H_j$
of \eqref{eq:nearH}, uniformly for the family
\eqref{eq:twisteddepth} (Proposition~\ref{prop:nearframe},
Lemma~\ref{c09:lem-nearunif}), using Theorem~\ref{thm:unitsplit} and
Proposition~\ref{prop:genfield}.}

Let $W_n$ be the sections of
$\mathcal V\otimes\mathcal L(n)$ near $Z$ and
$W=\bigoplus_{n\in\Z} W_n$. This is a graded
$B$-module. Put $W_F=F\otimes_B W$, with
$F=\operatorname{Frac}A=\operatorname{Frac}B$ as
in Proposition~\ref{prop:genfield}.

\begin{proposition}\label{prop:nearframe}
There exist an integer $b\ge0$ and a finite list of
nonzero homogeneous $s\in A$ covering $\mathcal T$
(each $z\in\mathcal T$ omits some $s$) with
the following properties for the whole family of
\eqref{eq:twisteddepth}: $W_n\hookrightarrow W_F$ naturally, and
for each $\mathcal V$ there are a set $J$ and elements
$w_i\in W_b$ common to all listed multipliers.
For each listed $s$ of degree $e$ there are $F$-linear forms
$\beta_i$ on $W_F$ such that for all $n\in\Z$ and $x\in W_n$
\begin{equation}\label{eq:nearframe}
        \beta_i(x)\in H_{e+n-b},\qquad
        \sum_{i\in J}\beta_i(x)w_i=s x\quad\text{in }W_F,
\end{equation}
with only finitely many nonzero coefficients for
each $x$. Both $b$ and the list of $s$ are fixed
before the choice of $\mathcal V$. If $a$ is the positive-side
threshold of Lemma~\ref{lem:changebound} for $\mathcal L$,
one may take $b=\max(0,a+d)$ and prescribe any sufficiently
large common degree $e$ for the list.
\end{proposition}

\begin{proof}
\proofstep{The truncation $M$} Apply Lemma~\ref{lem:changebound} and
Theorem~\ref{thm:unitsplit} with $\mathcal Z=Z$ and
$b=\max(0,a+d)$, using the graded module
of all global sections in all twists. The result
concerns its truncation
\[
                  M=\bigoplus_{n\ge b}
                      H^0(Y,\mathcal V\otimes\mathcal L(n)).
\]
Indeed by the chart formula the map to zeroth chart
cohomology is already an isomorphism. The sheaf on
$Y$ associated to $M$ is $\mathcal V\otimes\mathcal L$,
since truncation does not change the module on the
charts after localization. The stalks at $y\in Z$
have no torsion over $\cO_{Y,y}$. Indeed
the identity \eqref{eq:commonsection} gives a splitting
after inverting just one homogeneous element outside
$y$. Thus the homogeneous localization is a summand
of a free module over a domain, and its degree-zero
piece is torsion free over the degree-zero ring.
This also holds in every twist.

\proofstep{Embedding in $W_F$} Each homogeneous section near $Z$ is determined by
its generic value. A zero generic value gives zero
in each stalk along $Z$, hence zero on a neighborhood.
More explicitly put $M_F=F\otimes_B M$. The generic
value in degree $n$ is represented by $m/t$ with
$m\in M_{n+\deg t}$, $t\ne0$ homogeneous, by
\cite[Lemma 27.8.4(5), \href{https://stacks.math.columbia.edu/tag/01M7}{01M7}]{Stacks}
applied to $M(n)$. It gives a well-defined
element of $M_F$. A homogeneous fraction vanishing
there already vanishes at the generic point, since a
nonzero annihilator of its numerator has a nonzero
homogeneous component annihilating it. Thus each
$W_n$ embeds in $M_F$. The resulting $B$-linear
evaluation $W\to M_F$ and restriction $M\to W$ induce
inverse maps after scalar extension to $F$. Indeed
their composite on $M_F$ is the identity and, for
$x\in W_n$ with value $m/t$, the section $tx$ is
the restriction of $m$ by generic determination.
This proves the claim about $W_F$.

\proofstep{Reconstruction} For a multiplier $\sigma\in B$ from
Theorem~\ref{thm:unitsplit}, the coordinates of
$u$ in \eqref{eq:commonsection} give linear forms
on $M_F$ after tensoring. Their values on any one
element have finite support since the codomain
is a direct sum. Choose the basis of $M_b$ defining $\pi$
once for this $\mathcal V$, and let $w_i$ be its restrictions.
Only the splitting map $u$ needs to vary with $\sigma$.
The resulting sum reconstructs $\sigma x$ over $F$.
At every $y\in Z$ we can express the germ of $x$
by $m/t$ as above with $t\notin y$. Each coordinate
of $u(m)$ belongs to $B_{n+\deg t+\deg\sigma-b}$ by
the shift $B(-b)$. Dividing it by $t$ gives a rational
section regular at $y$ in degree $\deg\sigma+n-b$. By \eqref{eq:nearH} it belongs
to $H_{\deg\sigma+n-b}$.

\proofstep{Clearing denominators} For every $z\in\mathcal T$ choose a multiplier
$\sigma$ avoiding the corresponding $y$ and
use Proposition~\ref{prop:genfield} to write
$\sigma=s/r$ with $s,r\in A$ homogeneous outside
$z$. Multiply the linear forms by $r$. This gives
\eqref{eq:nearframe} for $s$ since $r H_j\subseteq
H_{j+\deg r}$. A finite sublist suffices by
Noetherianity of $A$. The denominator choices
involve only the fixed $\sigma$ and the points.
For any $e$ at least the largest degree on this finite
list, replace each $s$ by all $sv^{e-\deg s}$ with $v$
running over a basis of $A_1$. Multiply the corresponding
linear forms by $v^{e-\deg s}$ as well. Some $v$ avoids
each $z$, so this preserves coverage and shifts the
coefficient degrees as required.
\end{proof}

\paragraph{Why the index set can be infinite.}
Take $P=X_0=\mathbf P^d_{k_0}$ with $d\ge1$, $g$ the identity,
$q$ the map to a point and $h=0$, so $K=k_0$ and $Z=Y=P$.
Take all three line bundles trivial and
$\mathcal V=\bigoplus_{i\in I}\cO_Y$ for infinite $I$.
The finite affine chart complex commutes with direct sums,
since on each affine intersection sections are given by the
corresponding module. The Laurent monomial calculation in
Lemma~\ref{lem:finitecech} gives zero intermediate cohomology,
top cohomology only for $n\le-d-1$ and global sections
$B_n^{(I)}$ in degree $n$ (zero for $n<0$).
Thus $a_+=-d$, $a_-=-1$ work, and $b=0$ is allowed.
Here $W_F=F^{(I)}$. For any nonzero multiplier $s$, applying
\eqref{eq:nearframe} to the coordinate vectors shows that
the $w_i$ must span this whole space over $F$. Each expansion
has finite support, but no finite family suffices.

\begin{lemma}\label{c09:lem-nearunif}
Fix integers $n_0\le n_1$ and $z\in\mathcal T$, with corresponding
$y\in Z$. There is one homogeneous $t\in A\setminus z$ such that
for every $\mathcal V$ in the family of \eqref{eq:twisteddepth}
both assertions hold.
\begin{enumerate}
\item For $n_0\le n\le n_1$, $tW_n$ lies in the image of
$M_{n+\deg t}$.
\item For every $n\ge n_0$, multiplication by $t$ kills the kernel
of the restriction $H^0(Y,\mathcal V\otimes\mathcal L(n))\to W_n$.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose a splitting multiplier $\sigma\notin y$ as in the proof
of Proposition~\ref{prop:nearframe}. Clear it to $s=r\sigma$
with $s,r\in A\setminus z$ homogeneous, so that
\eqref{eq:nearframe} holds with $e=\deg s$.
Take $v\in A_1\setminus z$ and $c=\max(0,b-n_0)$.
For each $n_0\le k\le n_1$ choose homogeneous $r_k\in A\setminus z$
with $r_k H_{e+k-b}\subseteq B_{\deg r_k+e+k-b}$ by
Proposition~\ref{prop:genfield}. Set
\[
              R=v^c\prod_{k=n_0}^{n_1}r_k,\qquad t=Rs.
\]
These choices are independent of $\mathcal V$.

\proofstep{Lifting} For $x\in W_n$ in the indicated interval,
$R\beta_i(x)\in B_{\deg t+n-b}$ and $n+\deg t\ge b$.
Use these finitely supported coefficients with the chosen lifts
of $w_i$ in $M_b$. The resulting global section restricts to
$tx$ by \eqref{eq:nearframe} and injectivity of
$W_{n+\deg t}\to W_F$.

\proofstep{The kernel} For $n\ge n_0$ and a section $x$ restricting
to zero, $v^cx$ belongs to $M$ and has zero image in $M_F$ by
the comparison with $W_F$. Its image under the splitting map
$u$ is zero since the free target embeds in its extension to $F$.
Thus $\sigma v^cx=\pi u(v^cx)=0$. Multiplying by
$r\prod_{k=n_0}^{n_1}r_k$ gives $tx=0$.
\end{proof}

\paragraph{Why lifting needs a degree bound.}
Take $q$ to be the map to a point, $K=k_0$, and $P=Y$ the
surface in $D=\mathbf P^2_K\times\mathbf P^1_K$ defined by
$XT=VS$ in coordinates $[X:V:U],[S:T]$. Let $g$ be first projection
and take $Z_{00}$ to be the line $U=0$ in $X_0=\mathbf P^2_K$.
Away from $[0:0:1]$ the projection is an isomorphism, with
$[S:T]=[X:V]$. Over that point the two charts $U=S=1$ and
$U=T=1$ are affine planes with equations $V=XT$ and $X=VS$,
respectively. Each meets the isomorphism locus densely, so the
surface is integral and regular. Use the Segre embedding with
twist $\cO_D(1,1)|_Y$ by
\cite[Lemma 27.13.6, \href{https://stacks.math.columbia.edu/tag/01WD}{01WD}]{Stacks}.

Take $\mathcal V$ and all three line bundles trivial.
On $D$, $\cO_D(j,j)$ has no positive cohomology for $j\ge0$
and no cohomology below degree three for $j<0$ by the Laurent
calculation of Lemma~\ref{lem:finitecech} on each factor and
the K\"unneth formula
\cite[Lemma 33.29.1, \href{https://stacks.math.columbia.edu/tag/0BED}{0BED}]{Stacks}
for separated quasi-compact schemes over a field.
Multiplication by the defining equation embeds
$\cO_D(n-1,n-1)$ into $\cO_D(n,n)$ with quotient the pushforward
of $\cO_Y(n)$. The quotient cohomology is computed on the
induced affine charts of $Y$, hence the long exact sequence
gives \eqref{eq:twisteddepth} with $a_+=1$, $a_-=-1$ and $d=2$.

The expressions $U^2S/X$ and $U^2T/V$ agree on their common
domain and give a section $w\in W_1$ near $Z=g^{-1}(Z_{00})$.
On $U=S=1$ its rational value is $1/X$.
In the same trivialization every nonzero homogeneous multiplier
of degree $l$ restricts to a nonzero polynomial in $X,T$ of
$X$-degree at most $l$, because each Segre coordinate has
$X$-degree at most one after substituting $V=XT$.
If the product with $w^n$ extends globally for $n>0$, this
polynomial must be divisible by $X^n$, by equality at the
generic point. Hence $l\ge n$. Even for this single sheaf no
fixed nonzero multiplier works for all large $n$.

\subsection{Saturation and a shifted summand}\label{c09:retract}

\sectionopening{In this subsection, we define saturation
(Lemma~\ref{c09:lem-nearsat}) and extend the reconstruction of
Proposition~\ref{prop:nearframe} to saturated modules $M'$ which are
shifted summands of modules of sections near $Z$
(Lemma~\ref{lem:localretract}).}

Let $R$ be a commutative ring graded by an abelian group $G$,
$L$ a graded $R$-module and $\mathcal P$ a set of primes of $R$.
A list of homogeneous elements covers $\mathcal P$ if each prime
omits at least one member. We call $L$ \emph{saturated on $\mathcal P$}
if for every finite covering list $(s_i)$, every $g\in G$ and all
$x_i\in L_{g+\deg s_i}$ with $s_i x_j=s_j x_i$
there is a unique $x\in L_g$ with $s_i x=x_i$ for all $i$.
Taking all $x_i=0$ gives separation. We include the empty
cover of the empty set, which forces $L=0$ in that case.

\begin{lemma}\label{c09:lem-nearsat}
Saturation is equivalent to exactness, for every such list and degree, of
\[
 0\longrightarrow L_g\longrightarrow
 \prod_i (L[s_i^{-1}])_g\longrightarrow
 \prod_{i,j}(L[(s_is_j)^{-1}])_g ,
\]
where the last arrow takes differences on overlaps.

Let $T$ be any subset of a scheme $S$ and let $\mathcal D$ be
any $\cO_S$-module. Take line bundles $\mathcal L_g$ with
$\mathcal L_0=\cO_S$ and associative, symmetric, unital identifications
$\mathcal L_g\otimes\mathcal L_h\simeq\mathcal L_{g+h}$.
Suppose $R$ maps as a graded ring to the ring of sections of these
bundles near $T$, where sections near $T$ are taken up to restriction
to smaller open neighborhoods of $T$. Then
\[
 L_g=\varinjlim_{U\supseteq T}
     \Gamma(U,\mathcal D\otimes\mathcal L_g)
\]
defines a saturated graded module for the covering condition that
at every point of $T$ some $s_i$ has nonzero fibre value.
\end{lemma}
\begin{proof}
\proofstep{Localization}
Assume saturation. An element vanishing in every localization
is killed by a common power of each $s_i$, hence is zero by
separation for the list of powers. Write compatible fractions as
$m_i/s_i^N$ with common $N\ge1$. For a common $k\ge0$ we have
\[
 (s_i s_j)^k(s_j^N m_i-s_i^N m_j)=0
\]
for every pair, by finiteness. Apply saturation to $s_i^{N+k}$
and $s_i^k m_i$ to obtain a preimage.
Conversely, exactness glues the compatible $x_i/s_i$ to $x$.
After inverting $s_j$ one has $s_i x=s_i x_j/s_j=x_i$ for
every $i$. Left injectivity in degree $g+\deg s_i$ proves these
equalities in $L$, and in degree $g$ gives uniqueness.

For quasi-compact $\mathcal P$ in the Zariski topology,
separation also applies if each prime omits some homogeneous
annihilator, by passing to a finite subcover. The gluing rule
for arbitrary, possibly inhomogeneous $x_i$ follows by taking
their components of degrees $g+\deg s_i$ simultaneously and
summing the solutions over the finitely many relevant $g$.

\proofstep{Sections near a subset}
Only homogeneous nonvanishing matters. At $p\in T$ map $R$ to
the fibre algebra $\bigoplus_g\mathcal L_g(p)$.
Every nonzero homogeneous element of this algebra is a unit by
the pairing with degree $-g$. Hence the inverse image of any
prime of the fibre algebra detects the required nonvanishing,
even if $G$ has torsion.

Choose representatives for the $s_i,x_i$ on a common neighborhood
of $T$ where all the stated relations hold, possible by finiteness.
On the open where $s_i$ trivializes its line bundle put $x=x_i/s_i$.
These opens cover a neighborhood of $T$. The quotients agree on
overlaps, and on the entire $i$-th open one has $s_jx=x_j$ for
every $j$ by division by $s_i$ alone. Gluing gives the required
section, unique near $T$ by the same local divisions.
\end{proof}

\paragraph{A distinction about localization.}
Sections near $T$ localized at $s$ need not give all sections
near $T\cap D(s)$. In the affine plane over $K$ take
$T=\{(0,0),(1,1)\}$, $s=x$ and the structure sheaf with
trivial grading. The germ $1/y$ at $(1,1)$ cannot equal
$f/x^n$ for $f$ regular near $T$. Equality at the generic point
would force $yf=x^n$ at the origin, impossible modulo $y$.

Let $M'$ be a graded $A$-module saturated on
$\mathcal T$. Consider a fixed covering list of
nonzero forms $c_j\in A_{e_j}$ and integers $a_j$.
Assume that for each $j$ there exist a module $W^j$
as in Proposition~\ref{prop:nearframe} and homogeneous
$A$-linear maps
\begin{equation}\label{eq:retractframe}
       M'\xrightarrow{u_j} W^j\xrightarrow{v_j} M',
    \qquad \deg u_j=a_j,\qquad\deg v_j=e_j-a_j,\qquad
                    v_j u_j=c_j\,1_{M'} .
\end{equation}
The modules may vary, with fixed bounds for each
$j$. The line bundles may depend on $j$ and are
fixed in advance.

\begin{lemma}\label{lem:localretract}
Let $E=F\otimes_A M'$. The natural map $M'\to E$ is injective.
In $E$ we have $H_r M'_n\subseteq M'_{n+r}$ for all integers
$r,n$. In particular each $M'_n$ is a $K$-subspace.

Fix positive integers $h,H$. For every sufficiently large integer
$D\ge0$ and then every sufficiently large integer $\gamma$, there
is a finite covering list of nonzero forms $c\in A_{h\gamma}$,
with the thresholds and list independent of the modules.
For each module there are elements $w_i'\in M'_{DH}$ common
to the list and, for each $c$, $F$-linear forms $\beta'_i$
on $E$ satisfying
\begin{equation}\label{eq:reconstructretract}
       \sum_i\beta_i'(x)w_i'=c x,\qquad
       \beta_i'(x)\in H_{h\gamma+n-DH}
                             \quad(x\in M'_n).
\end{equation}
Only finitely many coefficients are nonzero for each $x\in E$.
For each listed $c$, the module $M'[1/c]$ is projective over
$H_\bullet[1/c]$, where $H_\bullet=\bigoplus_r H_r\subset F$.
\end{lemma}

\begin{proof}
\proofstep{Injectivity} Retain a finite subcover of the fixed
$c_j$, possible since $\mathcal T$ is a subset of a Noetherian space.
For any $B$-module $W$ the map $F\otimes_A W\to F\otimes_B W$
is an isomorphism, since $A\subseteq B\subseteq F=\operatorname{Frac}A$
implies $(A\setminus\{0\})^{-1}B=F$.
Thus we can extend \eqref{eq:retractframe} over $F$.
If $x\in M'_n$ vanishes in $E$, then $u_jx=0$ for every $j$
by Proposition~\ref{prop:nearframe}, so $c_j x=v_ju_jx=0$
for every $j$, and $x=0$ by separation.
If any nonzero element of $M'$ vanishes in $E$, it is killed
by a nonzero element of $A$. Taking highest homogeneous components
gives a nonzero homogeneous element killed by a nonzero homogeneous
scalar, contradicting the preceding injectivity.

\proofstep{Scalar action} Products of the $H_r$ respect degrees by
\eqref{eq:nearfrac}, and their sum is direct since clearing a common
homogeneous denominator in any finite relation preserves the degree
differences. For $\lambda\in H_r$ choose a finite covering family
of denominators $q_i$ with $\lambda=p_i/q_i$ in $F$,
$p_i,q_i\in A$ homogeneous and $\deg p_i=\deg q_i+r$.
Such a family exists by \eqref{eq:nearfrac} and quasi-compactness.
For $x\in M'_n$ we have $q_i p_j x=q_j p_i x$.
Saturation therefore gives $y\in M'_{n+r}$ with $q_i y=p_i x$.
Division by any one $q_i$ in $E$ yields $y=\lambda x$.
The assertion for $K$ follows from $K\subseteq H_0$.

\proofstep{Reconstruction} For each $j$ use Proposition~\ref{prop:nearframe}
with generator degree $b_j$. For each of its multipliers $s$ of
degree $e$, compose its coefficient forms with $(u_j)_F$ and apply
$(v_j)_F$ to the reconstructed vector. This yields
\[
 \sum_i \beta_i((u_j)_F x)\,v_j w_i=sc_j x,\qquad
 \beta_i((u_j)_F x)\in H_{e+n+a_j-b_j}
           =H_{\deg(sc_j)+n-d_j}\quad(x\in M'_n),
\]
where $d_j=b_j+e_j-a_j$ is the degree of $v_j w_i$.
The products $sc_j$ cover $\mathcal T$ since at each point we
can first choose $c_j$ and then $s$ outside its prime.

\proofstep{Normalizing degrees} Take $D\ge0$ with
$DH\ge d_j$ for every $j$. For each $j,s$ put
\[
       p_j=DH-d_j,\qquad q_{j,s}=h\gamma-\deg(sc_j)-p_j .
\]
Take $\gamma$ large enough that all $q_{j,s}$ are nonnegative.
For every member $v$ of a fixed basis of $A_1$ use
\[
 c=sc_jv^{p_j+q_{j,s}},\qquad
 w'_i=v^{p_j}v_j w_i,\qquad
 \beta'_i=v^{q_{j,s}}\bigl(\beta_i\circ(u_j)_F\bigr).
\]
Some $v$ avoids each prime in $\mathcal T$, so coverage persists.
The generator degree is $DH$ and the coefficient degree is
$\deg(sc_j)+n-d_j+q_{j,s}=h\gamma+n-DH$.
This proves \eqref{eq:reconstructretract}. Use the disjoint union
of the index sets over $(j,v)$, setting the forms on the other
summands to zero for each multiplier. Proposition~\ref{prop:nearframe}
allows the same $w_i$ for all $s$ at fixed $j$.
Finite support on homogeneous elements implies finite support on
$E$ since their images span $E$ over $F$.

\proofstep{Projectivity} For fixed $c$ the coefficient map
$x\mapsto(\beta'_i(x))_i$ sends $M'$ into the free $H_\bullet$-module
$\bigoplus_i H_\bullet$ and is $H_\bullet$-linear by $F$-linearity.
Sending the basis vectors back to $w_i'$ gives a composite equal to
multiplication by $c$. After localization divide the first map by
$c$ to exhibit $M'[1/c]$ as a direct summand of a free module.
\end{proof}

\subsection{Identifying the diagonal pieces}\label{c09:diagonal}

\sectionopening{In this subsection, we identify the diagonal pieces $N_b$
of a bigraded module killed by the graph ideal $\mathfrak g$ with the
pieces $M'_{bH}$ of its first axis (Lemma~\ref{lem:graphshift}), and
deduce \eqref{eq:scalarexpansion} and \eqref{eq:frameinput} from
Lemma~\ref{lem:localretract} (Theorem~\ref{thm:graphreconstruction}).}

Take the integer $h$ of Proposition~\ref{prop:frobchart}
and write $n_*$ for the number of auxiliary coordinates
in Proposition~\ref{prop:fixedcoords}. Use the
choice of $L,x_i$ in Theorem~\ref{thm:scalarslope}.
In this subsection we use the original grading of
$A$, so $x_i\in H_{Lh}$. Put
\[
 \begin{gathered}
       C=A[Y_1,\ldots,Y_{n_*}],\qquad
       \deg A_j=(j,0),\qquad\deg Y_i=(0,1),\\
       D_b=C_{(d_0bh,d_0 b)},\qquad
                      H=d_0 h(1+L)
 \end{gathered}
\]
for fixed $d_0\ge1$. These are the same $D_b$ as
in Corollary~\ref{cor:uniformdiscard}. The homomorphism
$\widetilde\rho:C\to F$ is the inclusion on $A$ and
sends $Y_i$ to $x_i$. Use the bihomogeneous ideal
$\mathfrak g$ generated by all bihomogeneous
elements of its kernel. Equivalently one can
substitute the common numerators in any single
presentation $x_i=a_i/b'$, $b'\ne0$. For a
bihomogeneous polynomial of second degree $j$,
this multiplies its evaluated value by $(b')^j$,
so vanishing is unchanged. All equalities are in
the coordinate domain, with any homogeneous
relations defining $P$ already imposed.

Let $\mathcal P$ be a set of primes of $C$ above
points of $\mathcal T$, each omitting some $Y_i$.
Only membership for homogeneous elements of $A$ is
needed for the specified contractions. In particular
one can use contractions from another space over the
product. Let $\mathcal N$ be a bigraded $C$-module,
saturated on $\mathcal P$ and killed by $\mathfrak g$.
We use the graded modules
\[
             M'_n=\mathcal N_{(n,0)},\qquad
             N_b=\mathcal N_{(d_0 b h,d_0 b)} .
\]
Then $M'$ is saturated on $\mathcal T$, since every
cover by forms of $A$ of that set covers $\mathcal P$
and the gluing degree has second component zero.

\begin{lemma}\label{lem:graphshift}
The $A$-action on $\mathcal N$ extends uniquely to an
$H_\bullet$-action commuting with $C$, with $H_r$ acting
in bidegree $(r,0)$. There is an automorphism $\theta$ of the ungraded
$C$-module $\mathcal N$, homogeneous of degree
$(Lh,-1)$, giving isomorphisms
\[
                     \kappa_b=\theta^{d_0b}:
                         N_b\longrightarrow M'_{bH}
                                   \qquad(b\in\Z).
\]
For $q\in D_j$, $j\ge0$, and $v\in N_b$ one has in $M'_{(b+j)H}$
\begin{equation}\label{eq:graphshift}
                   \kappa_{b+j}(qv)=
                          \widetilde\rho(q)\,\kappa_b(v).
\end{equation}
For any finite $k_0$-spanning list of $D_1$, say
$Z_0,\ldots,Z_r$, the canonical maps
$N_b\to H^0(C_Z N)_b$ are isomorphisms.
\end{lemma}

\begin{proof}
\proofstep{Acting by fractions}
For $f\in H_r$ choose a finite family $f=p_i/q_i$ as in
Lemma~\ref{lem:localretract}, with denominators covering
$\mathcal T$, hence also $\mathcal P$. For homogeneous $v$
define $fv$ to be the unique solution $w$ of
$q_iw=p_i v$ in the bidegree of $v$ plus $(r,0)$.
It exists by saturation since $q_i p_j=q_j p_i$.
Two choices give the same solution by multiplying the two
systems by one another's denominators and using separation
for the product cover. Uniqueness gives additivity in $v$
and commutation with homogeneous elements of $C$.
For a second scalar $f'=p'_j/q'_j$, multiplication by
$q_iq'_j$ sends $f(f'v)$ to $p_i p'_jv$, and, for equal
scalar degrees, sends $fv+f'v$ to $(p_iq'_j+q_ip'_j)v$.
Separation gives the product and sum laws. Denominator $1$
recovers the $A$-action. Extending by additivity gives the
claimed action, necessarily unique by the defining equations.
After scalar extension to $F$ on the first axis this agrees
with ordinary multiplication in $F\otimes_A M'$ by division
by any denominator. No injectivity into that space is needed.

\proofstep{The automorphism $\theta$} At every $z\in\mathcal T$ there is a list
$x_i=a_{\nu i}/b_\nu$ with $a_{\nu i},b_\nu\in A$
homogeneous of degree difference $Lh$, and with
$b_\nu$ and at least one numerator outside $z$.
Use the presentation following
Theorem~\ref{thm:scalarslope}. Retain finitely many
such lists covering $\mathcal T$, by considering
the ideal generated by all $b_\nu a_{\nu i}$.
The two families
\[
                  s_{\nu i}=b_\nu Y_i,\qquad
                  t_{\nu i}=a_{\nu i}
\]
each cover $\mathcal P$. In the first family one
may use any $Y_i$ outside the given prime. All
cross differences $s_{\nu i}t_{\mu j}-s_{\mu j}t_{\nu i}$
belong to $\mathfrak g$ by evaluation and homogeneity.
Consequently for every homogeneous $v$ the equations
\[
                         s_{\nu i}\theta(v)=t_{\nu i}v
\]
have a unique solution of the asserted degree by
saturation. Uniqueness gives additivity and commutation
with homogeneous multiplication, hence $C$-linearity.
Interchanging the families gives a map $\psi$ with
$t_{\nu i}\psi(v)=s_{\nu i}v$. Thus
$s_{\nu i}\theta\psi(v)=s_{\nu i}v$ and
$t_{\nu i}\psi\theta(v)=t_{\nu i}v$. Separation for the
two covers gives both inverse identities. In particular
$\theta^{d_0b}$ shifts $(d_0bh,d_0b)$ to $(bH,0)$ even
for negative $b$.

\proofstep{Proof of \eqref{eq:graphshift}}
The equations $b_\nu\theta(Y_i v)=a_{\nu i}v$ show that
$\theta(Y_i v)=x_i v$ by separation for the $b_\nu$.
Moreover $\theta$ commutes with every fraction action,
since applying it to $q_iw=p_iv$ gives the defining
system for $f\theta(v)$. For a monomial
$q=aY_{i_1}\cdots Y_{i_{d_0j}}$ with $a\in A_{d_0jh}$
we therefore have
\[
 \theta^{d_0(b+j)}(qv)=
 a\Big(\prod_{\ell=1}^{d_0j}x_{i_\ell}\Big)\theta^{d_0b}(v).
\]
The scalar has degree $d_0jh+d_0jLh=jH$.
Additivity proves the identity for all $q\in D_j$.

\proofstep{Sections on the charts $Z_i\ne0$} Every prime of $\mathcal P$ omits some $Z_i$, as
a product of the $d_0 h$-th power of a coordinate
outside its contraction and the $d_0$-th power of
some $Y_j$ is outside the prime. This product is a
$k_0$-linear combination of the $Z_i$, so at least one
$Z_i$ is outside that prime. A section in
$H^0(C_Z N)_b$ is represented by fractions
$m_i/Z_i^{r'}$ with common exponent $r'>0$ and
$m_i\in N_{b+r'}$. Pairwise agreement means
\[
        (Z_i Z_j)^t (Z_i^{r'}m_j-Z_j^{r'}m_i)=0
\]
for one sufficiently large $t$ and all pairs.
Replace $m_i$ by $Z_i^t m_i$ and $r'$ by $r'+t$.
The new cross differences vanish exactly, so
saturation on $\mathcal P$ at the diagonal degree
gives the required preimage. A section going to
zero is killed by common powers of the $Z_i$ and
therefore vanishes by separation.
\end{proof}

\begin{theorem}\label{thm:graphreconstruction}
Assume \eqref{eq:retractframe} for the first-axis
module $M'$ with a fixed list and bounds. Then the
diagonal module $N$ has the embeddings required in
Proposition~\ref{prop:scalarpole}. For every sufficiently
large $D\ge0$ and then every sufficiently large $\gamma$
there is a finite list of nonzero $c\in A'_\gamma$ covering
$\mathcal T$, independent of the module, for which
\eqref{eq:scalarexpansion} and \eqref{eq:frameinput} hold.
For each module the same elements $w_i\in N_D$ work for
the entire list, with the forms $\alpha_i$ allowed to depend
on $c$. These assertions hold in all degrees $b\in\Z$.
\end{theorem}
\begin{proof}
Take $E=F\otimes_A M'$ and let $e_b$ be $\kappa_b$
followed by the natural map to $E$. By
Lemmas~\ref{lem:localretract} and~\ref{lem:graphshift},
$e_b$ is injective with image $M'_{bH}$ inside $E$,
a $K$-subspace. For $q\in D_j$, $j\ge0$,
\eqref{eq:graphshift} gives
$e_{b+j}(qx)=\widetilde\rho(q)e_b(x)$.
Choose $D,\gamma$ and the covering list of
Lemma~\ref{lem:localretract} for $h$ and $H=d_0h(1+L)$.
For each $c\in A_{h\gamma}=A'_\gamma$ take
\[
 w_i=\kappa_D^{-1}(w_i'),\qquad
 \alpha_i=c^{-1}\beta_i' .
\]
Division is in $F$, since $A$ is a domain and $c\ne0$.
For $x\in N_b$, apply \eqref{eq:reconstructretract}
to $\kappa_b(x)\in M'_{bH}$ and divide by $c$ to obtain
\[
 \sum_i\alpha_i(e_b x)e_D(w_i)=e_b x,\qquad
 c\alpha_i(e_b x)\in H_{h\gamma+(b-D)H}
               =U_{\gamma+d_0(b-D)(1+L)} .
\]
Every finite partial sum containing the support of the
coefficients gives this same value. This proves both
assertions, including when the coefficient degree is negative,
since $U_j=H_{jh}$ was defined using local fractions for
every integer $j$.
\end{proof}

\paragraph{Application to the discarded object.}
Use the operator hypotheses and notation of
Corollary~\ref{cor:uniformdiscard}, writing $\mathfrak B$
for its algebra. In particular assume \eqref{eq:raystrong}
and \eqref{eq:rayregular}, with the fixed central map from
$D_*$ and the corresponding coordinate list spanning $D_1$
over $k_0$. Take $b_0=0$ and $\varepsilon=1/10$.
The number $n_*$ in Proposition~\ref{prop:fixedcoords}
is independent of the slope parameter. Thus after fixing
$h,n_*,d_0$ one can fix the coordinate list with $r\ge1$,
choose $\lambda>0$ by \eqref{eq:polerate} and only then
take $L,x_i$ from Theorem~\ref{thm:scalarslope}.
Fix the list and bounds in \eqref{eq:retractframe} and
choose $D,\gamma,c$ as above before choosing $v$ or its
degree interval.

Suppose $N=DX$ is the actual ray of an ordinary graded
operator module $X$ in cochain degree zero with commuting
right $R$-action. Require the diagonal action to agree with
the central action and each $N_b$ for $b\ge0$ to have finite
length over $R$. Then the chart isomorphisms of
Lemma~\ref{lem:graphshift} are $R$-linear by naturality of
localization, giving \eqref{eq:polesaturation}. Only the
action on $N$ needs this compatibility. The embeddings
and coefficient forms are used in the scalar calculation
of Proposition~\ref{prop:scalarpole}.

Consequently Corollary~\ref{cor:uniformdiscard} gives a fixed
finite list of forms of common positive degree in $D_*$.
For every sufficiently large $v$, with its corresponding
interval, and every triangle $A\to X\to W\to A[1]$
with $A$ finite, $UA\le_\tau1$ and $UW\succ_\tau1/4$
as in Theorem~\ref{thm:offcone}, inverting the central
image of any listed form kills $W$.
Indeed the forms cover $\mathcal P$ as well.
For $\mathfrak p\in\mathcal P$ above $z$, its contraction
to $A'[Y_1,\ldots,Y_{n_*}]$ still omits some $Y_i$ and
contains a homogeneous $u\in A'$ exactly when $z$ does.
It is therefore among the primes of
Theorem~\ref{thm:scalarslope}. Each final form belongs to
this subring, so its avoidance there is unchanged in $C$.
Only the two grading directions of $C$ enter this argument.

\section{The graded algebra of operators}\label{sec:wordop}

\sectionopening{In this section, we construct a graded algebra $\mathcal W$
of sequences of noncommutative polynomials
(Subsection~\ref{c09:words}, Lemma~\ref{c09:lem-W}) with the two
properties \eqref{eq:raystrong} and \eqref{eq:rayregular}
(Subsection~\ref{c09:negative}, Theorem~\ref{thm:wordsregular}), after
reducing several twists to a single ray (Subsection~\ref{c09:ray}). We
then prove regularity of sequences at points which need not be regular
(Subsection~\ref{c09:ambient}, Proposition~\ref{prop:ambientpd}) and pass
to a flat cover (Subsection~\ref{c09:change},
Proposition~\ref{prop:operatorpull}). The algebra is used in
Sections~\ref{sec:rootspace}, \ref{sec:formalop}
and~\ref{sec:levelaction}.}

A homogeneous $a\in A$ acts on the term of index $e$ by $a^{p^e}$
(see \eqref{eq:wordcentral}), while the denominator of an element is
fixed across the sequence (see \eqref{eq:wordfraction}). This makes it
possible to kill certain cohomology classes without inverting the
central action of a nonunit.

\subsection{Several twists and a single ray}\label{c09:ray}

\sectionopening{In this subsection, we prove the chart formula
\eqref{eq:chartseveral} and \eqref{eq:raystrong} for a $\Gamma$-graded
ring of sections (Lemma~\ref{c09:lem-strong}), identify saturated modules
with modules of sections (Lemma~\ref{c09:lem-satsections}), and reduce
the shifts in \eqref{eq:retractframe} to integer shifts along the ray.}

Take an integral projective $X$ over a perfect field
$k_0$ of characteristic $p>0$, with a regular point.
Write $d=\dim X$. For an abelian group $\Gamma$
take line bundles $\mathcal L_g$, $g\in\Gamma$,
with unit $\mathcal L_0=\cO_X$ and fixed multiplication
isomorphisms $\mathcal L_g\otimes\mathcal L_{g'}
\simeq\mathcal L_{g+g'}$ compatible with the unit,
associativity and symmetry. This includes the
tensor powers, positive and negative, of any
finite list of line bundles indexed by a free
abelian group. Suppose $h\in\Gamma$ has infinite
order and $\mathcal L_h$ gives a projective
embedding, with coordinates $x_0,\ldots,x_m$,
$m\ge1$. Allow redundant coordinates. Write
$\cO_X(n)=\mathcal L_{nh}$ and
\[
         A=\bigoplus_{g\in\Gamma}
               A_g,\qquad A_g=H^0(X,\mathcal L_g).
\]
The subalgebra $k_0[x_0,\ldots,x_m]\subseteq A$
is the standard homogeneous coordinate domain.
If $a\in A_g$, $a'\in A_{g'}$ are nonzero, then $aa'\ne0$, by evaluation
at the generic point.

\begin{lemma}\label{c09:lem-strong}
Let $U_i=\{x_i\ne0\}$ and $g\in\Gamma$.
\begin{enumerate}
\item One has
\begin{equation}\label{eq:chartseveral}
          (A[x_i^{-1}])_g=\Gamma(U_i,\mathcal L_g).
\end{equation}
\item There are $u_j\in(A[x_i^{-1}])_g$ and $v_j\in(A[x_i^{-1}])_{-g}$
with $1=\sum_j u_j v_j$.
\item For every graded $A$-module $T$, multiplication is an isomorphism
\[
     (A[x_i^{-1}])_g\otimes_{(A[x_i^{-1}])_0}
                     (T[x_i^{-1}])_0
                  \ \xrightarrow{\ \sim\ }\ (T[x_i^{-1}])_g ,
\]
with inverse $y\mapsto\sum_j u_j\otimes v_j y$.
\item \eqref{eq:raystrong} holds for $A$, and for every graded algebra
with a unital central graded map from $A$. More precisely,
for each $g$ there is $l\ge1$ such that for every $i$ and
all integers $a,b\ge l$ one has
\[
             x_i^{a+b}\in A_{g+ah}A_{bh-g}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{The chart formula}
The left side of \eqref{eq:chartseveral} is the direct limit
of $H^0(X,\mathcal L_g(n))$ for $n\ge0$ with maps given
by $x_i$. Division by $x_i^n$ identifies this limit with
sections on $U_i$ by the chart argument of
Lemma~\ref{lem:changebound} for $\mathcal D=\mathcal L_g$.
These identifications respect products by the prescribed
multiplication isomorphisms. If $U_i$ is empty then $x_i=0$
by integrality, and localization gives the zero ring.

\proofstep{Opposite degrees}
Write $R=A[x_i^{-1}]$. The multiplication
$R_g\otimes_{R_0}R_{-g}\to R_0$ is an isomorphism.
Indeed on the affine scheme $U_i$ it is induced by
$\mathcal L_g\otimes\mathcal L_{-g}\simeq\cO_X$.
To check this on modules, localize on principal opens
trivializing both bundles, using
\cite[Lemmas 26.7.3(1) and 26.7.5,
\href{https://stacks.math.columbia.edu/tag/01I9}{01I9} and
\href{https://stacks.math.columbia.edu/tag/01IB}{01IB}]{Stacks}.
There the map is an isomorphism of free modules of rank one.
A kernel or cokernel vanishing on such a cover is zero,
since the annihilator of a nonzero element would lie in
a maximal ideal where the element survives.
Take $\sum_j u_j\otimes v_j$ mapping to $1$, with the empty
sum allowed for the zero ring.

For $y\in(T[x_i^{-1}])_g$, multiplication sends the proposed
inverse to $\sum_j u_jv_j y=y$. Conversely for $u\in R_g$
and $z\in(T[x_i^{-1}])_0$, since $v_j u\in R_0$,
\[
 \sum_j u_j\otimes v_j u z
    =\sum_j u_j(v_j u)\otimes z=u\otimes z .
\]

\proofstep{Uniform powers}
Write $u_j=a_j/x_i^n$ and $v_j=b_j/x_i^n$ with a common
$n\ge1$, where $a_j\in A_{g+nh}$ and $b_j\in A_{nh-g}$.
The localized identity gives
$x_i^k(x_i^{2n}-\sum_j a_j b_j)=0$ for some $k\ge0$.
For $a,b\ge n+k$ we therefore have
\[
 x_i^{a+b}=\sum_j (x_i^{a-n}a_j)(x_i^{b-n}b_j).
\]
Taking the largest $n+k$ over the finitely many charts
gives $l$. This proves \eqref{eq:raystrong} with $N=a+b$
and summation index $b$. A unital central graded map sends
the displayed identity to the same ordered product in the
target and keeps the coordinates central, even when the
target is noncommutative.
\end{proof}

On $U_i\cap U_j$ one further inverts the degree-zero ratio
$x_j/x_i$. Thus the modules $(T[x_i^{-1}])_0$ glue to a
quasi-coherent sheaf $\widetilde T$, since both restrictions
are the degree-zero part after inverting $x_i x_j$ and these
identifications agree on triple intersections. Multiplication
in the lemma commutes with restriction, identifying the
degree-$g$ pieces with sections of $\widetilde T\otimes\mathcal L_g$.
On an intersection indexed by a nonempty set $J$, fractions
of degree $nh$ with denominator $(\prod_{j\in J}x_j)^l$
have numerator in $T_{(n+l|J|)h}$. These are exactly the
fractions in degree $n$ of the localized ray $\bigoplus_n T_{nh}$.
The resulting chart cohomology is $H^*(X,\widetilde T(n))$
by \cite[Lemma 30.2.6, \href{https://stacks.math.columbia.edu/tag/01XD}{01XD}]{Stacks},
since all these intersections are affine.

The same conclusions hold for a commutative graded ring $A'$
with a unital graded map $A'\to A$ and chosen lifts
$x'_i\in A'_h$ of the coordinates, provided the induced maps
$A'[(x'_i)^{-1}]\to A[x_i^{-1}]$ are isomorphisms in every
degree. Indeed the local identities transfer, and clearing
powers as above also works with torsion in $A'$. For an empty
chart the zero localization means $(x'_i)^k=0$ for some $k$.
It suffices that for each $g$ the map $A'_{g+nh}\to A_{g+nh}$
be bijective for $n\gg0$, since the two direct systems agree
on a cofinal tail. The cutoff may depend on $g$. We write
$x_i$ also for the chosen lifts.

\begin{lemma}\label{c09:lem-satsections}
Let $A'$ be $A$ or a graded ring as above, $T$ a graded
$A'$-module and $S\subseteq X$ any subset. Then $T$ is
saturated along $S$ if and only if for every $g\in\Gamma$
the natural map
\[
 T_g\longrightarrow\varinjlim_{U\supseteq S}
      H^0(U,\widetilde T\otimes\mathcal L_g)
\]
is an isomorphism. In particular for $S=X$ one recovers the
global sections. It suffices to test saturation on finite
covering lists of forms $s=x_i f$ with $f\in A'_{dh}$,
$d\ge0$, where $x_i$ denotes the chosen lift.
\end{lemma}
\begin{proof}
\proofstep{A basis of opens}
For such an $s$, let $X_s$ be the nonvanishing locus of
its image. Then $X_s\subseteq U_i$ and on $U_i$ it is the
principal open of the function $f/x_i^d$. Conversely every
regular function on $U_i$ has this expression by the chart
isomorphism for $A'$ in degree zero. This uses no lift of
the whole coefficient field to $A'$. The $X_s$ therefore
form a basis. They are closed under intersections since
$X_s\cap X_t=X_{st}$ and $st$ is again of the indicated form.

\proofstep{Sections on the full open}
Inverting $x_i f$ inverts both factors. Once $x_i$ is a
unit, inverting $f$ is equivalent to inverting $f/x_i^d$,
which has degree zero. Thus by Lemma~\ref{c09:lem-strong}
and affine localization,
\[
 (T[s^{-1}])_g
   =\big((T[x_i^{-1}])_g\big)[(f/x_i^d)^{-1}]
   \simeq H^0(X_s,\widetilde T\otimes\mathcal L_g).
\]
These identifications commute with restriction to intersections
by the same computation for products. Here the sections are
taken on all of $X_s$. Localizing a module of sections near
$S$ need not recover every section near $S\cap X_s$, as the
example after Lemma~\ref{c09:lem-nearsat} shows.

\proofstep{Passage to neighborhoods}
Suppose saturation holds for the stated lists. Their positive
powers are again of the indicated form, so the common-power
argument of Lemma~\ref{c09:lem-nearsat} gives its exact
localization sequence for each such list. The equalizer is
the space of sections on the union of the corresponding
opens by the sheaf axiom. Thus the natural map from $T_g$
to sections on each such union covering $S$ is an isomorphism.
Every open neighborhood of $S$ contains one of these unions
covering $S$, since $X$ is Noetherian and $S$ is quasi-compact.
The maps agree under refinement, giving the asserted isomorphism
in the limit. For $S=\varnothing$ use the empty list.

Conversely the natural maps in all degrees respect multiplication
by homogeneous elements of $A'$ by construction on the charts.
If they are isomorphisms, Lemma~\ref{c09:lem-nearsat} applied to
$\widetilde T$ gives saturation for every finite covering list.
In particular, two forms of the same degree agreeing as sections
near $S$ act identically on a saturated module.
\end{proof}

\paragraph{Reduction of shifts to the ray.}
We give the hypotheses under which this comparison produces
\eqref{eq:retractframe}. Take $X=P$ as in
Proposition~\ref{prop:genfield}, with $h\in\Gamma$ the degree
of its given embedding. Write $A_{\rm emb}=k_0[x_0,\ldots,x_m]$
for the coordinate domain, graded by assigning the coordinates
degree one. This is the ring called $A$ in
\eqref{eq:retractframe}. Let $\pi:Y\to P$ be projection
from the generic fibre. Then $\pi^*\mathcal L_h=\cO_Y(1)$
for the embedding of $Y$ in $P_K$.

Let $M,T_j$ be graded $A'$-modules saturated along $\mathcal T$.
Suppose we have a fixed finite covering list $c_j\in A'_{g_j}$
of $\mathcal T$ and homogeneous $A'$-linear maps
\[
 M\xrightarrow{u_j}T_j\xrightarrow{v_j}M,\qquad
 \deg u_j=a_j,\quad \deg v_j=g_j-a_j,\quad
 v_j u_j=c_j\,1_M .
\]
The shifts are fixed. For each $j$ require the family of
$\mathcal V_j=\pi^*\widetilde T_j$ to satisfy
\eqref{eq:twisteddepth} with fixed bounds and line bundles
on $Y$. This vanishing is a separate hypothesis.

\proofstep{Restriction to the generic fibre}
For every quasi-coherent sheaf $\mathcal D$ on $P$ we have
\[
 \varinjlim_{U\supseteq\mathcal T}\Gamma(U,\mathcal D)
 \ \simeq\
 \varinjlim_{V\supseteq Z}\Gamma(V,\pi^*\mathcal D).
\]
Indeed work inside the inverse image of the product affine
chart $\operatorname{Spec}R$ of the parameter space, where
$K=\operatorname{Frac}R$. This open contains $\mathcal T$.
Localization on affine charts identifies $Y$ topologically
with the subspace of points over the generic point, since
principal opens after localization come from principal opens
before localization. Hence every $V$ on the right is
$\pi^{-1}U$ for some $U$ on the left. For such a $U$,
\[
 \Gamma(\pi^{-1}U,\pi^*\mathcal D)
 =K\otimes_R\Gamma(U,\mathcal D)
 =\varinjlim_{0\ne r\in R}\Gamma(U\cap q^{-1}D(r),\mathcal D),
\]
where the limit uses shrinking principal opens.
To see this, take a finite affine cover of $U$ by
Noetherianity. Its pairwise intersections are affine by
separatedness. On each affine, pullback is tensor product by
\cite[Lemmas 26.7.3(1) and 26.7.5,
\href{https://stacks.math.columbia.edu/tag/01I9}{01I9} and
\href{https://stacks.math.columbia.edu/tag/01IB}{01IB}]{Stacks}.
Localization commutes with the finite products and kernel
computing sections on $U$, both for $R[1/r]$ and for $K$.
Thus any section lifts after one such shrinking, and equality
after restriction also holds after one shrinking. All these
opens still contain $\mathcal T$, proving the comparison.

\proofstep{The module maps}
By Lemma~\ref{c09:lem-satsections} and the comparison,
$(T_j)_{a_j+nh}$ is the space $W_n$ of sections near $Z$
for $\mathcal V_j$ with fixed twist $\pi^*\mathcal L_{a_j}$.
The ray $M'_n=M_{nh}$ is saturated over $A_{\rm emb}$ along
$\mathcal T$ by Lemma~\ref{c09:lem-nearsat} applied to
$\widetilde M$ and the powers of $\mathcal L_h$.
A homogeneous $A'$-linear map of shift $a$ induces a sheaf
map to the target twisted by $\mathcal L_a$. On each chart
localize and take the map from degree zero to degree $a$
using Lemma~\ref{c09:lem-strong}. These local maps commute
with restriction and are linear over the ring of functions.
In degree $g$ the same map is tensored with $\mathcal L_g$,
by the multiplication isomorphism in that lemma. Thus on
sections near $\mathcal T$ the maps commute with the
$A_{\rm emb}$-action even if some coefficients in $k_0$
do not lift to $A'$.

\proofstep{A common degree}
For every sufficiently large $e$ there is a finite list of
$t\in A'_{eh-g_j}$ without common zero for each $j$.
Indeed on each $U_i$ write finite module generators of
$\mathcal L_{-g_j}$ as fractions $t/x_i^l$ by the chart
isomorphism. Replacing $t$ by $x_i^{e-l}t$ works for every
$e$ at least the largest exponent across the finitely many
charts and shifts. Increase $e$ so that every section of
$\cO_P(e)$ is represented by a coordinate polynomial, as
proved in Lemma~\ref{c09:lem-baseH}. For each pair $j,t$,
restrict $u_j$ to $M_{nh}$ and $tv_j$ to $(T_j)_{a_j+nh}$.
The latter lands in $M_{(n+e)h}$. The composite acts by the
degree-$e$ coordinate polynomial representing $tc_j$, since
the two actions agree on sections. Discard products whose
sections are zero. At every point of $\mathcal T$ one may
first choose a nonvanishing $c_j$ and then a nonvanishing
$t$ for this $j$. Thus the remaining polynomials give the
required fixed cover in \eqref{eq:retractframe}, with shifts
$0,e$ independent of the modules.

\subsection{Sequences of noncommutative polynomials}\label{c09:words}

\sectionopening{In this subsection, we define the graded algebra
$\mathcal W$ (Lemma~\ref{c09:lem-W}) and give a criterion for solving
linear systems over $\mathcal W$ coefficient by coefficient
(Lemma~\ref{c09:lem-solve}). It is used in Subsection~\ref{c09:negative}
and Sections~\ref{sec:formalop} and~\ref{sec:levelaction}.}

Fix a vector space $U$ over $k_0$, a basis indexed
by a set $I$, and $\delta\in\Gamma$. Allow $I$
infinite. Write $w$ for a word in the generators $i\in I$,
including the empty word, and $|w|$ for its length.
Let $Q_e=p^e$. Define a homogeneous element of
$\mathcal W_g$ to be a fraction
\begin{equation}\label{eq:wordfraction}
      \frac{(F_e)_{e\ge0}}{c},\qquad
      F_e=\sum_{|w|\le l}a_{e,w} w,\qquad
      a_{e,w}\in A_{Q_e g+\deg c-|w|\delta},
\end{equation}
where $c\in A$ is nonzero homogeneous and $l$ is
fixed for this element. For each $e$ the sum is
finite. Neither the set of generators occurring nor the number
of nonzero coefficients need be bounded as $e$
varies. Two fractions $(F_e)/c$, $(F'_e)/c'$ of degree $g$ are equal if
$c'F_e=cF'_e$ for all $e\gg0$. This is an equivalence relation since
nonzero homogeneous factors cancel on each
coefficient.

\begin{lemma}\label{c09:lem-W}
With sums over common denominators and products by concatenation of
words, $\mathcal W=\bigoplus_g\mathcal W_g$ is a graded associative unital
algebra, and
\begin{equation}\label{eq:wordcentral}
               a\longmapsto (a^{Q_e})_{e\ge0}/1
                          \qquad(a\text{ homogeneous})
\end{equation}
extends to an injective central graded homomorphism
$\iota:A\to\mathcal W$. For homogeneous $c\in A$,
$\iota(c)$ is a unit if and only if $c$ is a unit.
\end{lemma}
\begin{proof}
\proofstep{The grading}
Let $S$ consist of the nonzero homogeneous elements of $A$.
Each acts injectively on $A$ since it acts injectively on
every component and translation preserves distinct degrees.
In particular $A$ embeds in the graded localization $S^{-1}A$.
Give the generators of the free associative algebra
$R=(S^{-1}A)\langle I\rangle$ degree $\delta$.
For each $g$ use a separate copy of the additive group
\[
 P_g=\left(\prod_{e\ge0}R_{Q_e g}\right)
               \Big/\left(\bigoplus_{e\ge0}R_{Q_e g}\right).
\]
Termwise multiplication gives $P_g\times P_{g'}\to P_{g+g'}$,
since changing finitely many entries affects only finitely many
products. Thus $\bigoplus_g P_g$ is an associative graded ring
with unit the constant empty word in degree zero.
A fraction in \eqref{eq:wordfraction} gives the class of
$(F_e/c)_e$ in $P_g$. Two such classes coincide precisely
when the cross products agree in all sufficiently large
indices, by injectivity of $A\to S^{-1}A$ on coefficients.
Hence this realizes each $\mathcal W_g$ inside $P_g$.

Common denominators preserve the required degrees and take
the maximum of two length bounds. Multiplication uses the
product denominator and the sum of the length bounds.
At every $e$ the support of the product is contained in
the finite set of concatenations of the two supports at $e$.
Thus these subgroups form a unital graded subring.

\proofstep{The central map}
Each $Q_e$-power map on the commutative coefficient ring $A$
is additive and multiplicative in characteristic $p$. Thus
\eqref{eq:wordcentral} extends by summing homogeneous images
to a unital homomorphism with central image. A nonzero homogeneous
$a$ has $a^{Q_e}\ne0$ for every $e$, proving injectivity on
each component and hence on the direct sum. The induced
$k_0$-action at index $e$ multiplies by $\lambda^{Q_e}$
for $\lambda\in k_0$.

\proofstep{Units}
Suppose $c\in A_g$ has invertible image. Taking the component
of degree $-g$ of an inverse gives an inverse of the form
$(F_e)/d$ in that degree. The empty-word coefficients give
\[
                    c^{Q_e}a_{e,\varnothing}=d
                    \qquad(e\gg0).
\]
At any zero $x$ of $c$, local trivializations of the line
bundles put the germ of $d$ in
$\mathfrak m_x^{Q_e}(\mathcal L_{\deg d})_x$ for all large
$e$. The intersection is zero by
\cite[Lemma 10.51.4, \href{https://stacks.math.columbia.edu/tag/00IP}{00IP}]{Stacks}
for the finite free module over the Noetherian local ring.
This contradicts nonvanishing of $d$ at the generic point
of the integral scheme $X$. Thus $c$ trivializes $\mathcal L_g$
and its dual section in $A_{-g}$ gives an inverse. The converse
follows from unitality.
\end{proof}

The distinction between the degrees of the summands $P_g$
matters. For example take $X=\mathbf P^1_{k_0}$,
$\Gamma=\Z\oplus\Z/p\Z$ and $\mathcal L_{(n,j)}=\cO_X(n)$
with the usual multiplication. The section $t=1$ of degree
$(0,1)$ satisfies $t^p=1$. The sequences representing
$\iota(t)$ and $\iota(1)$ agree for $e\ge1$, but their
degrees in the direct sum differ. Also, allowing a fixed
denominator $c$ in \eqref{eq:wordfraction} leaves every
homogeneous nonunit $c$ a nonunit under \eqref{eq:wordcentral}.

\begin{lemma}\label{c09:lem-solve}
Let $M=(m_{ij})$ be a finite matrix with $m_{ij}\in A_{h_i-g_j}$.
Write $M^{[Q]}=(m_{ij}^Q)$ and let $M$ act on $\mathcal W$
through \eqref{eq:wordcentral}.
\begin{enumerate}
\item Finitely many elements of $\mathcal W$ admit a common
denominator and length bound across all their homogeneous components.
For $x_j=(G_{j,e})/d$ of degree $g_j$, $Mx=0$ if and only if
for all sufficiently large $e$ and every word $w$,
\[
             M^{[Q_e]}\big([w]G_{j,e}\big)_j=0,
\]
where $[w]$ extracts the coefficient of $w$.
\item Let $y_i=(F_{i,e})/c$ have degree $h_i$ and common
length bound $l$. Then $Mx=y$ with $x_j\in\mathcal W_{g_j}$
is solvable if and only if there is one nonzero homogeneous
$t\in A$ such that
\[
 \exists E\quad\forall e\ge E\quad\forall w\quad
 \exists (u_j)_j\text{ over }A\qquad
 M^{[Q_e]}u=t\big([w]F_{i,e}\big)_i .
\]
Equivalently, one may choose $t$ and $E$ separately for each
word length from $0$ to $l$.
\item For fixed homogeneous $b_1,\ldots,b_s\in A$,
\begin{equation}\label{eq:wordideal}
  a_{e,w}\in(b_1^{Q_e},\ldots,b_s^{Q_e})
       \ \text{for all }w\text{ and all large }e
        \quad\Longrightarrow\quad
     (F_e)/c\in\sum_i b_i\mathcal W.
\end{equation}
Membership on the right is equivalent to the left condition
with $a_{e,w}$ replaced by $t a_{e,w}$ for some fixed
nonzero homogeneous $t$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a), take the product of the denominators and the maximum
of the length bounds, using finite support in the external direct
sum. In row $i$ the numerator over $d$ is
$\sum_j m_{ij}^{Q_e}G_{j,e}$ of total degree $Q_e h_i+\deg d$.
By the equality rule this polynomial must vanish eventually.
Taking the maximum of the row thresholds gives a single threshold
for every word, and conversely coefficientwise vanishing above
that threshold gives the relations.

For necessity in (b), write a solution over $d$ as in (a).
Cross multiplication gives
$c\sum_j m_{ij}^{Q_e}G_{j,e}=d F_{i,e}$ for all rows and
all sufficiently large $e$. Take $t=d$ and $u_j=c[w]G_{j,e}$.
Conversely, at each $e\ge E$ choose solutions only for the
finite union of the supports of the $F_{i,e}$. Use zero
elsewhere, including at $e<E$. Project each $u_j$ to degree
\[
                 Q_e g_j+\deg(tc)-|w|\delta .
\]
Indeed, adding $Q_e(h_i-g_j)$ gives precisely the degree of
$t[w]F_{i,e}$. Translation in $\Gamma$ is bijective, so no
other component contributes, even with torsion. Denote the
projected coefficient by $v_{j,e,w}$. Then
\[
          x_j=\frac{(\sum_w v_{j,e,w}w)_e}{tc}
\]
has length bound $l$ and satisfies $Mx=y$ by the fraction rule.
The supports may vary with $e$.
For separate factors $t_k$ at lengths $k$, use their product
and the maximum threshold, multiplying each length-$k$ solution
by $\prod_{r\ne k}t_r$. Longer words have zero right side.

For (c) apply (b) to the single row $(b_i)_i$ with unknown
degrees $g-\deg b_i$ for a target of degree $g$, omitting zero
generators. An arbitrary ideal representation projects to these
degrees by taking the component of degree $g$.
Taking $t=1$ gives \eqref{eq:wordideal}.
\end{proof}

The converse with $t=1$ fails even on $\mathbf P^1$ with
$A=k_0[X_0,X_1]$ in the usual grading. On the empty word take
$F_e=X_0^{Q_e-1}X_1$ and $c=1$. This degree-one element equals
$\iota(X_0)$ times the degree-zero fraction $(X_1)_e/X_0$,
although $X_0^{Q_e}$ never divides $F_e$.

\subsection{Uniform annihilation on negative twists}\label{c09:negative}

\sectionopening{In this subsection, we find one polynomial killing the
cohomology $H^i(X,\mathcal D(n))$, $0\le i<d$, for all $n\ll0$
(Lemma~\ref{lem:negativekiller}), and deduce \eqref{eq:raystrong} and
\eqref{eq:rayregular} for $\mathcal W$
(Theorem~\ref{thm:wordsregular}), using Lemmas~\ref{c09:lem-strong}
and~\ref{c09:lem-solve}, Lemma~\ref{lem:laurentdual} and
Theorem~\ref{thm:unitsplit}.}

\begin{lemma}\label{lem:negativekiller}
For any fixed finite rank vector bundle $\mathcal D$ on $X$ there
is a nonzero homogeneous polynomial $t$ in the
coordinates, of degree $u$, such that for $n$
sufficiently negative, multiplication by $t$ gives
the zero map
\[
      H^i(X,\mathcal D(n))\longrightarrow
             H^i(X,\mathcal D(n+u))\qquad (0\le i<d).
\]
It can be chosen nonvanishing at any one specified
regular point. For $0<i<d$ the same $t$ works for every
integer $n$. One may use a single $t$ for a finite list
of bundles.
\end{lemma}

\begin{proof}
\proofstep{A finite module $T$} For any finite rank vector bundle, positive
cohomology vanishes on sufficiently large twists.
Indeed this holds for the structure sheaf by
Lemma~\ref{lem:finitecech} on the coordinate
domain. Resolve the bundle through $m+1$ successive
covers by sums of twists of the structure sheaf
and shift cohomology as in
Lemma~\ref{lem:changebound}. Take a finite cover
of $\mathcal D$ in this sense. The kernel is a
vector bundle, so in sufficiently large degrees
global sections of the cover surject onto those
of $\mathcal D$. Sections of the structure sheaf
in high degrees come from polynomials by the
homogeneous ideal calculation. Thus for $b$ large
\[
                     T=\bigoplus_{n\ge b}H^0(X,\mathcal D(n))
\]
is a finite graded module over $S=k_0[X_0,\ldots,X_m]$.
More explicitly the images of the generators of
the cover generate in high degrees. To start in
degree $b$ multiply them by all monomials needed
to bring their degrees up to $b$, taken above all
the generating degrees.

\proofstep{An annihilator away from the chosen point}
Let $B$ be the homogeneous coordinate domain and $z$ the
homogeneous prime of a regular point, taking the generic point
if none was prescribed. Write $\mathfrak p$ for its preimage
in $S$. By the chart calculation of Lemma~\ref{lem:changebound},
truncation below $b$ does not change the localized chart modules.
In particular $T_{(z)}$ is free of rank $\operatorname{rk}\mathcal D$
over $B_{(z)}$. In homogeneous localization all degrees are translates
of degree zero by powers of an inverted coordinate. A basis in
degree zero therefore remains a basis after ordinary localization
at $z$. The ring $B_z$ is regular by
Lemma~\ref{c08:lem-regularchart}.

Put $E^j=\underline{\operatorname{Ext}}^j_S(T,S)$. The finite free
resolution in Lemma~\ref{c08:lem-dualchart} shows that these modules
are finite, vanish for $j>m+1$ and localize to the ordinary Ext
groups by termwise localization of the dual resolution. Thus
\eqref{eq:dualchart} applied to the free $B_z$-module $T_z$ gives
$(E^j)_{\mathfrak p}=0$ for $j>m-d$. For each homogeneous generator
of these finitely many possibly nonzero modules, some element
outside $\mathfrak p$ kills it. Each homogeneous component of
that element still kills the generator, and some component lies
outside $\mathfrak p$. Multiply the chosen components to obtain
$t\notin\mathfrak p$ of degree $u$, using $1$ for an empty product.

\proofstep{The two twists}
For $0\le i<d$ put $j=m-i>m-d$. By
Lemma~\ref{lem:laurentdual} with $N=m$ and one copy of $S$,
and the chart comparison above, the dual of the asserted map is
\[
       E^j_{-n-u-m-1}\xrightarrow{\ t\ }E^j_{-n-m-1}.
\]
Indeed the Laurent pairing moves multiplication by $t$ to
the other factor. For $i>0$ we have $j<m$, so this comparison
holds in every twist. For $i=0$ it holds when $n+u<b$, since
then $T_n=T_{n+u}=0$ and the augmentation contributes in neither
degree. The displayed map vanishes by construction. Linear
functionals separate points, so the original map vanishes as
well. For a finite list apply the result to the direct sum.
\end{proof}

\begin{theorem}\label{thm:wordsregular}
Let $V_n=\mathcal W_{nh}$ with polynomial variables
acting by \eqref{eq:wordcentral}. Then
\begin{align}
     V_n&\ \xrightarrow{\ \sim\ }\ H^0(C_x V)_n
                                         &&(n\in\Z),\\
     H^i(C_x V)_n&=0                       &&(n\ge0,\ i>0),
                                            \label{eq:wordpos}\\
     H^i(C_x V)_n&=0                       &&(n<0,\ 0\le i<d).
                                            \label{eq:wordneg}
\end{align}
In particular $\mathcal W$ satisfies
\eqref{eq:raystrong} and \eqref{eq:rayregular}.
The stalks of $\widetilde{\mathcal W}$ are projective
at every regular point of $X$.
\end{theorem}

\begin{proof}
\proofstep{Reduction to a fixed $r$} For an integer $r>0$ use the nonaugmented cochain
Koszul complex with component
\[
                    \bigoplus_{|J|=j} V_{n+rj}
                    \qquad\text{in degree }j-1,\quad j\ge1,
\]
over subsets of $\{0,\ldots,m\}$, with the alternating
differential adjoining $i$ by multiplication by
$x_i^r$. For the comparison with global sections include $V_n$
in degree $-1$ for every $n$. The direct limit over $r$, with transition
to $r+1$ given in component $J$ by multiplication
by $x_J=\prod_{j\in J}x_j$, gives the degree-$n$ chart
complex with the same choice of augmentation.
The transition commutes with the differential since $x_{J\cup\{i\}}x_i^r=x_Jx_i^{r+1}$
for $i\notin J$. On the empty set it is the identity.
The $J$-component represents fractions with
denominator $x_J^r$ and its transition
is exactly the equivalence by increasing that exponent.
It suffices to prove the required cohomology vanishes
at each sufficiently large $r$, since any cocycle in
the limit is represented at some index $r$ and its
differential vanishes at some larger index.

\proofstep{Coefficient cocycles} Fix $r>\max(0,-n)$ and a cocycle. Give its finitely
many entries a common denominator $c$ and a word
length bound $l$ in \eqref{eq:wordfraction}. For each
$0\le v\le l$ put $\mathcal D_v=\mathcal L_{\deg c-v\delta}$.
By Lemma~\ref{c09:lem-solve}(a) there is one threshold
for all words and rows. Frobenius fixes the alternating signs.
For all sufficiently large $e$, the coefficients
for each word of length $v$ give an ordinary cocycle
with terms
\begin{equation}\label{eq:termword}
           \bigoplus_{|J|=j} H^0\big(X,
                           \mathcal D_v(Q_e(n+rj))\big)
\end{equation}
and differential adjoining $i$ by $x_i^{Q_e r}$.
All terms with $j\ge1$ are global sections of sheaves
with vanishing positive cohomology by the first
paragraph of the proof of Lemma~\ref{lem:negativekiller}.
There are only finitely many $v,j$.

\proofstep{Global sections in every twist} The corresponding augmented complex of sheaves is
exact, since at every point one of the coordinate
sections is a unit after local trivialization and
removal of that index divided by its power contracts
the complex. Global sections preserve injectivity at the
augmentation and exactness at the next term by left exactness.
This requires no vanishing for $\mathcal D_v(Q_e n)$.
Consequently a kernel element at $V_n$ has zero numerator
coefficients for all large $e$. A cocycle at the next term
lifts to $V_n$ by Lemma~\ref{c09:lem-solve}(b) with $t=1$.
Passing to the limit proves the isomorphism for every $n$.

\proofstep{Higher cohomology}
The nonaugmented complex
\eqref{eq:termword} computes
$H^*(X,\mathcal D_v(Q_e n))$. More explicitly,
apply the chart complex to the sheaf resolution.
Sections are exact on each intersection by affineness,
and chart cohomology in positive degrees vanishes on
each resolving term. Taking the two orders gives
the assertion by finite width, compatibly with maps
between these resolutions. For $n>0$ the sheaf
$\mathcal D_v(Q_e n)$ of the augmentation term also has zero
higher cohomology, so the augmented complex of
sections is exact. Therefore the cocycle for
$\mathcal W$ is a boundary by
Lemma~\ref{c09:lem-solve}(b) with $t=1$.
Passing to the limit gives \eqref{eq:wordpos} for $n>0$.

For $n=0$ choose $u$ large enough that all the finitely many
$\mathcal D_v(u)$ have zero higher cohomology. Let $t=x_k^u$
for a coordinate nonzero on $X$. The same chart calculation
applies to the twisted resolutions for all sufficiently large
$e$, since $rj>0$ for $j\ge1$. Ordinary multiplication by
$t$ therefore sends every positive-degree coefficient class
to zero in the twisted complex. Lemma~\ref{c09:lem-solve}(b)
gives a primitive over $tc$ for the original cocycle over $c$.
The multiplier on numerators is $t$ itself, independent of
$e$, since we are changing the denominator. Passing to the
limit proves \eqref{eq:wordpos} also at zero.

\proofstep{Negative degrees} Suppose $n<0$. In degrees $0\le i<d$, apply
Lemma~\ref{lem:negativekiller} to each $\mathcal D_v$
and take the product $t$ of the resulting nonzero
polynomials. For all sufficiently large $e$,
multiplication by $t$ sends the cohomology class
in \eqref{eq:termword} to zero in the complex with
$\mathcal D_v$ replaced by $\mathcal D_v(\deg t)$.
Here we use the compatible chart calculation for
these finitely many further twists too. Hence each
coefficient cocycle becomes a boundary after this
fixed multiplication. For $i=0$ the multiplied
cocycle itself vanishes. Indeed we use the nonaugmented
complex here, so there is no incoming differential in degree
zero. Cancellation of $t$ gives vanishing of the original
coefficients in that case. In positive cohomological degrees
apply Lemma~\ref{c09:lem-solve}(b) with original denominator
$c$ and multiplier $t$, obtaining primitives over $tc$.
This proves \eqref{eq:wordneg} after passage to the limit.

\proofstep{Projective stalks}
Lemma~\ref{c09:lem-strong}(d) applied to \eqref{eq:wordcentral}
gives \eqref{eq:raystrong}, and \eqref{eq:wordpos} gives
\eqref{eq:rayregular} with $a=0$. Apply
Theorem~\ref{thm:unitsplit} over the standard coordinate
domain with $K=k_0$, $a=1$, $a'=-1$, $b=d+1$ and
$\mathcal Z$ the regular locus. Lemma~\ref{c08:lem-regularchart}
verifies regularity at the ordinary homogeneous-prime local rings.
The comparison just proved identifies the module $M$ there
with $V_{\ge b}$. On each coordinate chart multiplying numerator
and denominator by further powers of that coordinate identifies
the degree-zero localizations of this truncation, $V$ and
$\mathcal W$. Hence projectivity of $M_{(z)}$ gives the claim.
\end{proof}

\subsection{Cutting at points which need not be regular}\label{c09:ambient}

\sectionopening{In this subsection, we deduce from bounds of the type
\eqref{eq:wordpos}--\eqref{eq:wordneg} a projective dimension bound over
the ambient projective space, also at singular points of $X$, and the
regularity of sequences cutting out a set of the expected dimension
(Proposition~\ref{prop:ambientpd}). It is used in
Subsection~\ref{c09:change} and Section~\ref{sec:formalop}.}

\begin{proposition}\label{prop:ambientpd}
Let $\mathcal E$ be quasi-coherent on $X$, with the
two bounds \eqref{eq:twisteddepth}. On each affine
coordinate chart of the ambient $\mathbf P^m$ the
module of sections of $\mathcal E$ over the part of
$X$ in that chart has projective dimension at most $c=m-d$ over
the ambient polynomial
ring in $m$ variables, with projective terms of possibly infinite
rank.

Suppose $s_1,\ldots,s_k$ are sections of line bundles
with common zero set $V\subseteq X$, $\dim V\le d-k$. For every
$x\in V$ and $1\le j\le k$, in local
trivializations, $s_j$ is injective on
$(\mathcal E/(s_1,\ldots,s_{j-1})\mathcal E)_x$. In particular the
Koszul complex with coefficients in $\mathcal E$
is exact in positive homological degrees. Both
conclusions apply to $\widetilde{\mathcal W}$.
\end{proposition}
\begin{proof}
\proofstep{The projective resolution} Apply Lemma~\ref{lem:changebound}
with the auxiliary bundle $\cO_X$ to obtain thresholds $a,a'$
in \eqref{eq:deepbounds} for the full section module of
$\mathcal E$. Choose $b\ge a+d$ and put
$M=\bigoplus_{n\ge b}H^0(X,\mathcal E(n))$.
Its chart sheaf is $\mathcal E$ by the same lemma.
Lemma~\ref{c08:lem-Mres} gives the linear resolution over
$S=k_0[X_0,\ldots,X_m]$ with terms
$F_j=S(-b-j)^{(I_j)}$ for $0\le j\le m$ and syzygies
$M_j$, where $M_0=M$. Fix any integer
$l\ge\max(0,b-a'-1)$. For every $j$ in this range,
$l-b-j\ge-a'-m-1$, so Lemma~\ref{lem:laurentdual} gives
\[
 \underline{\operatorname{Ext}}_S^i(M,F_j)_l
 =\underline{\operatorname{Ext}}_S^i(M,S^{(I_j)})_{l-b-j}
 =0\qquad(i>c).
\]
This applies directly to the entire free target regardless
of its rank.
Descending from $M_{m+1}=0$ in
\[
             0\longrightarrow M_{j+1}\longrightarrow
                   F_j\longrightarrow M_j\longrightarrow0
\]
gives the same vanishing with $F_j$ replaced by $M_j$,
using the next Ext from $M$ into $M_{j+1}$. Thus
\[
          \underline{\operatorname{Ext}}^1_S(M_c,M_{c+1})_l
          \simeq
          \underline{\operatorname{Ext}}^{c+1}_S(M,M_{c+1})_l=0
                         \qquad(l\ge\max(0,b-a^\prime-1)).
\]
Indeed, the first isomorphism uses the resolution tail,
including the identity comparison if $c=0$. The connecting map
for the sequence at $j=c$ therefore vanishes on all degree-$l$
endomorphisms of $M_c$. In particular every $X_i^l\,1_{M_c}$ for such $l$ lifts to $F_c$.
On inverting $X_i$, divide the lift by $X_i^l$ and
take degree zero. The resulting localized degree-zero
syzygy is a summand of a free module over
$(S[X_i^{-1}])_0$, since every localized twist is
free there in degree zero. Truncate the resolution
at that syzygy and use the chart interpretation of
$M$. This gives the asserted resolution. No
localization formula for Ext of an infinite module
has been used.

\proofstep{Heights} For the second assertion work at a common zero $x$.
On an affine coordinate chart, shrink around $x$
to trivialize the bundles and lift the local equations
to a principal open of the ambient affine space.
This is possible by the affine chart description of
the closed immersion. Let $R$ be the local ring at
$x$ in the ambient space and $T$ the module of the
stalk of $\mathcal E$, so $T$ is killed by the ideal $I_X$
of $X$. We claim
\[
  \operatorname{ht}\mathfrak p\ge c+j\qquad
  \text{for every prime }\mathfrak p\supseteq I_X+(s_1,\ldots,s_j)\text{ of }R .
\]
Contract primes to the ambient principal open with coordinate
ring $P$. Heights are unchanged because all smaller primes
survive localization. For a contracted prime $\mathfrak a$,
\[
          \operatorname{ht}\mathfrak a=m-\dim(P/\mathfrak a).
\]
Indeed apply \cite[Lemmas 10.114.5 and 10.116.4,
\href{https://stacks.math.columbia.edu/tag/00OT}{00OT} and
\href{https://stacks.math.columbia.edu/tag/00P2}{00P2}]{Stacks}
to $P\to P/\mathfrak a$ at the generic point of the quotient.
Both are finite type domains, so the dimensions of the spaces
at this point are their global dimensions. For $j=k$ the
closed set of the contracted prime lies in $V$ on this open,
giving height at least $m-(d-k)=c+k$, even when $x$ is not closed.
For $j<k$ take a prime
$\mathfrak p$ as indicated and a minimal prime
$\mathfrak q$ over $\mathfrak p+(s_{j+1},\ldots,s_k)$
in $R$. This ideal is proper as $x$ is a common zero. Then
\[
  k-j\ \ge\ \operatorname{ht}(\mathfrak q/\mathfrak p)
     =\operatorname{ht}\mathfrak q-\operatorname{ht}\mathfrak p
     \ \ge\ c+k-\operatorname{ht}\mathfrak p,
\]
by \cite[Lemma 10.60.12(2),
\href{https://stacks.math.columbia.edu/tag/0BBZ}{0BBZ}]{Stacks}, the
same dimension formula applied before localization, and the case $j=k$.
Thus $\operatorname{ht}\mathfrak p\ge c+j$.

\proofstep{Injectivity} Induct on $j$, starting with
$\operatorname{pd}_R T\le c$. The preceding injections
give a projective resolution of
$T'=T/(s_1,\ldots,s_{j-1})T$ of length at most $c+j-1$,
by taking the cone of multiplication by each preceding
equation on a projective resolution. If $s_j$ killed
a nonzero element of $T'$, choose one with maximal
annihilator among such elements by Noetherianity.
The annihilator $\mathfrak p$ is prime. Indeed if
$ab$ kills that element and $b$ does not, use the
nonzero multiple by $b$, still killed by $s_j$, and
maximality. The annihilator contains the ideal of $X$
and the first $j$ equations. The element gives an
injection of the residue field of $R_{\mathfrak p}$
into $T'_{\mathfrak p}$.

But $R_{\mathfrak p}$ is regular local of dimension
$r\ge c+j$ by the height estimate and
\cite[Proposition 10.114.2 and Lemma 10.110.6,
\href{https://stacks.math.columbia.edu/tag/00OQ}{00OQ} and
\href{https://stacks.math.columbia.edu/tag/0AFS}{0AFS}]{Stacks}.
Ext from its residue field into a free module is
zero in degrees below $r$, by the finite Koszul
resolution on regular parameters
\cite[Lemma 10.106.3,
\href{https://stacks.math.columbia.edu/tag/00NQ}{00NQ}]{Stacks} and the complementary
exterior pairing. This works for arbitrary free
rank and hence for projective targets by taking
summands. Using the resolution of $T'_{\mathfrak p}$
of length $<r$, each Hom from the residue field
injects successively into higher Ext groups from it
into the syzygies and finally into zero. This
contradicts the injection. The induction proves
the claim, and successive cones give the Koszul
exactness at the common zeros. Elsewhere the
complex is contractible because one equation is a
unit. Theorem~\ref{thm:wordsregular} supplies the two required
bounds for $\widetilde{\mathcal W}$ using the chart comparison
and the trivial line bundles. No nonvanishing of the final
quotient of an arbitrary $\mathcal E$ is required.
\end{proof}

In particular the dimension hypothesis holds if the
equations are a regular sequence on $\cO_X$ at their
common zeros. At each generic point of their zero
set, the successive nonzerodivisors drop the local
dimension by one by \cite[Lemma 10.60.13,
\href{https://stacks.math.columbia.edu/tag/00KW}{00KW}]{Stacks}.
The ideal remains proper, so the local dimension
is at least $k$. Apply the prime quotient dimension
formula on the integral affine chart of $X$ to get
the required bound.

\subsection{Changing the space}\label{c09:change}

\sectionopening{In this subsection, we prove \eqref{eq:raystrong} and
\eqref{eq:rayregular} for the algebra $\mathfrak B=A_T\otimes_A\mathcal W$
on a flat cover $f:T\to X$, and for its quotients by suitable regular
sequences (Proposition~\ref{prop:operatorpull}), using
Theorem~\ref{thm:wordsregular} and Proposition~\ref{prop:ambientpd}.}

Let $f:T\to X$ be a flat morphism from a projective
scheme over $k_0$, possibly reducible or nonreduced.
Use a system of line bundles $\mathcal M_g$ on $T$
as above, indexed by a group $\Lambda$, with
$\Gamma\to\Lambda$ written $\iota$ and compatible
identifications $f^*\mathcal L_g=\mathcal M_{\iota g}$.
Use its full ring of sections $A_T$ and put
\begin{equation}\label{eq:operatorpull}
                 \mathfrak B=A_T\otimes_A\mathcal W
\end{equation}
graded by $\Lambda$, with the tensor product over the
central action \eqref{eq:wordcentral}. Fix a degree
$H$ whose line bundle has a positive very ample power.
Take finitely many sections $Z_0,\ldots,Z_r$ in that
degree with no common zero, $r\ge1$. They need not
give an embedding themselves.

\begin{proposition}\label{prop:operatorpull}
The algebra \eqref{eq:operatorpull} satisfies
\eqref{eq:raystrong} and \eqref{eq:rayregular}
for these sections. One may also use a commutative
graded ring mapping to $A_T$ with homogeneous lifts
of the indicated sections and with isomorphisms in
every degree after localizing on their charts,
provided the graded map from $A$ lifts compatibly.
The same assertions hold for the quotient by the
images of a finite ordered list of homogeneous scalar sections in the chosen
ring whose local equations act successively injectively
on $f^*\widetilde{\mathcal W}$ at their common
zeros. This includes the pullbacks of a list
satisfying the dimension condition in
Proposition~\ref{prop:ambientpd}.
\end{proposition}
\begin{proof}
\proofstep{Affine charts and \eqref{eq:raystrong}} The opens $\{Z_i\ne0\}$ are affine. To see this, take
a multiple $bH$ giving a projective embedding, and
raise $Z_i^b$ to a sufficiently high power so that
it is a homogeneous polynomial on that embedding,
by the homogeneous ideal argument in the proof of
Lemma~\ref{c09:lem-baseH}. This works for
arbitrary projective schemes since it used only
finite generation of the homogeneous ideal and
Lemma~\ref{lem:finitecech}. The open is a standard
affine open in that presentation, and so are
intersections by taking products. Clearing by powers
of $Z_i$ gives \eqref{eq:chartseveral} for $A_T$ and
these charts. Indeed the proof by a finite affine
cover still works after choosing charts trivializing
both the twisting line bundle and $\mathcal M_H$,
where inverting $Z_i$ means ordinary localization.
Consequently \eqref{eq:raystrong} holds by the
same product identity, also in the alternative presentation by
the localized ring hypothesis. In clearing an equality of localized fractions
one may have to multiply by a further power of $Z_i$ after
clearing the displayed denominators. This suffices for
\eqref{eq:raystrong} even if $Z_i$ is a zero divisor.
An empty chart gives the zero localized ring, so a power of
$Z_i$ is already zero there in the original presentation.

Write $C$ for the alternative ring and $z_i$ for the lifts.
On each indicated chart we have graded isomorphisms
\[
 (C\otimes_A\mathcal W)[z_i^{-1}]
 \simeq C[z_i^{-1}]\otimes_A\mathcal W
 \simeq A_T[Z_i^{-1}]\otimes_A\mathcal W .
\]
The first map sends $(a\otimes w)/z_i^q$ to
$(a/z_i^q)\otimes w$ and has the evident inverse by balancedness.
The second uses the given isomorphism and compatibility over $A$.
Further localization gives the same comparison on intersections.
Taking quotients by the corresponding equations preserves these
isomorphisms, and the power identities pass to quotients.

\proofstep{Associated sheaves} For any graded module over $A_T$ one may use
either these charts or the charts from the very
ample multiple to define the associated sheaf.
On an intersection of charts for sections $Z_i$
and $z$ of degree $bH$, use the further localization
by $z/Z_i^b$ or $Z_i^b/z$ respectively. Both give
the same degree-zero module of fractions with the
two sections inverted. This proves the identification,
and the chart computation on the $Z_i$ computes
the cohomology in twist $nH$ of the associated
sheaf. Indeed on each intersection multiplication identifies
the component of degree $\lambda$ with the degree-zero component
tensored with $\mathcal M_\lambda$ on that open, by the inverse
formula of Lemma~\ref{c09:lem-strong}(c). In the ray complex the
term indexed by $n$ thus uses degree $nH$, even if different
integers give the same degree.

\proofstep{Stalks} For \eqref{eq:operatorpull} this sheaf is
$f^*\widetilde{\mathcal W}$. We verify this on stalks, to account
for the change of grading.
On either space localize at the homogeneous
sections nonvanishing at the point. In each degree
this gives the stalk of the corresponding twist
of the associated sheaf. Indeed fractions with
denominators powers of forms of the embedding
give these stalks by the chart calculation, and
in the resulting graded stalk every further
allowed denominator is already a homogeneous unit
by local trivialization. At $x=f(y)$ the localized
graded module of $\mathcal W$ thus equals
\[
             \left(\bigoplus_{g\in\Gamma}
                  \mathcal L_{g,x}\right)
                     \otimes_{\cO_{X,x}}
                   \widetilde{\mathcal W}_x .
\]
The identification comes from multiplication as
in \eqref{eq:chartseveral}. Write $A(x)=\bigoplus_g\mathcal L_{g,x}$ and
$A_T(y)=\bigoplus_\lambda\mathcal M_{\lambda,y}$.
Pullbacks of sections nonvanishing at $x$ are units in the
graded stalk at $y$. Thus we can localize the tensor product
also on the $X$ side. Give $A(x)$ and its graded modules the
$\Lambda$-grading obtained by taking in degree $\lambda$ the
direct sum over $\iota g=\lambda$. The resulting localized
tensor product is
\[
 A_T(y)\otimes_{A(x)}
   \big(A(x)\otimes_{\cO_{X,x}}\widetilde{\mathcal W}_x\big)
 \ \simeq\
 A_T(y)\otimes_{\cO_{X,x}}\widetilde{\mathcal W}_x .
\]
Explicitly $a\otimes(b\otimes w)$ maps to
$af^*b\otimes w$, with inverse $a\otimes w\mapsto
a\otimes(1\otimes w)$. The scalar $b$ acts on the word
factor through \eqref{eq:wordcentral} and crosses the tensor
sign as its ordinary pullback. The isomorphism preserves
degrees even if $\iota$ has a kernel. Only now do we take
degree zero, giving $\cO_{T,y}\otimes_{\cO_{X,x}}
\widetilde{\mathcal W}_x$. These
are the stalk identifications for the natural map
$f^*\widetilde{\mathcal W}\to\widetilde{\mathfrak B}$
induced by $w\mapsto 1\otimes w$ on local fractions. In particular this argument
requires no regularity of $T$.

\proofstep{Proof of \eqref{eq:allregular}} For every fixed line bundle $\mathcal D$ on $T$
we claim
\begin{equation}\label{eq:allregular}
   H^i(T,f^*\widetilde{\mathcal W}\otimes\mathcal D
                    \otimes\mathcal M_{nH})=0
                            \qquad(i>0,\ n\gg0).
\end{equation}
The sheaf $\widetilde{\mathcal W}$ has resolutions
on $X$ to any prescribed finite depth by sums of
twists with finitely many distinct generating
degrees at each step. Indeed take the truncation
in the proof of Theorem~\ref{thm:wordsregular}
and its free resolution over the standard coordinate
domain of $X$. The Koszul degree induction in the
proof of Theorem~\ref{thm:unitsplit} works for any
fixed number of steps. More precisely, with $b$ the cutoff
and $L$ the integer called $H$ in that induction, the generator
degrees at step $j$ lie between $b+j$ and $b+jL$. Thus no
bound on multiplicities is needed. Sheafify using exact
localization and taking graded components. Pull
the resolution back by $f$, which is exact by
flatness. Each term after twisting by $\mathcal D$
is now a sum of copies of finitely many fixed line
bundles on $T$. Their positive cohomology vanishes
after a sufficiently large twist by $nH$, by the
argument with successive vector bundle covers in
Lemma~\ref{lem:negativekiller}, applied to a very
ample multiple of $H$ and each of the finitely
many residue classes of $n$. That argument works
over nonintegral schemes as well. Arbitrary direct
sums commute with cohomology here by the finite
affine chart complex. For the first $r+1$ terms take the
maximum of the finitely many thresholds. The short exact
sequences of successive kernels identify cohomology in degree
$i>0$ of the twisted target with that of the last kernel in
degree $i+r+1$. This is zero since the $r+1$ affine charts
give a complex ending in degree $r$. This proves
\eqref{eq:allregular}. Taking $\mathcal D=\cO_T$
gives \eqref{eq:rayregular}.

\proofstep{Quotients} For the quotient the sheaf is the quotient by
the same local equations by exactness on the
charts. Its Koszul resolution has finitely many
terms of the type treated in \eqref{eq:allregular},
by successive injectivity at the common zeros
and contraction away from them. Shifting cohomology
through this resolution gives the same vanishing.
For the indicated pullbacks, the injectivity in
Proposition~\ref{prop:ambientpd} is preserved by
flatness at every point over the common zeros.
\end{proof}

These results concern the algebra itself. Defining
its action on a particular module requires further
data. In particular an inverse for a fixed
denominator on an entire coefficient space cannot
be assumed from \eqref{eq:wordfraction}.

\section{Ordered linear factors and the choice of coordinates}
\label{sec:rootspace}

\sectionopening{In this section, we give a geometric setting in which the
coordinates can be chosen before the slope and the auxiliary graph
(Corollary~\ref{cor:rootdiscard}). We give a criterion for dominance of
the parameter map (Subsection~\ref{c09:params},
Lemma~\ref{c09:lem-dominant}), prove that passing to ordered linear
factors is finite locally free, also over repeated factors in positive
characteristic (Subsection~\ref{c09:cover},
Proposition~\ref{prop:rootflat}), describe the graded rings of the cover
(Subsection~\ref{c09:degrees}) and add auxiliary projective coordinates
(Subsection~\ref{c09:aux}). We use Sections~\ref{sec:formalray},
\ref{sec:graphframe} and~\ref{sec:wordop}.}

\subsection{Homogeneous parameters}\label{c09:params}

\sectionopening{In this subsection, we give a sufficient condition for the
dominance of $(g,q)$, so that Proposition~\ref{prop:genfield} applies
(Lemma~\ref{c09:lem-dominant}).}

Take the geometric data of Proposition~\ref{prop:genfield},
leaving the dominance of $(g,q)$ to be proved.
For each block $j$ of size $r_j>0$ take a line bundle
$\mathcal D_j$ on $P$ and sections
\[
               b_j,a_{j1},\ldots,a_{jr_j}
\]
with no common zero. These give a morphism
$q:P\to\prod_j\mathbf P^{r_j}$ by their projective
coordinates. An empty block with nowhere vanishing
$b_j$ may simply be dropped. Fix a projective embedding of $X_0$.

Write $R$ for the resulting homogeneous coordinate domain.
Use indeterminates $B_j,A_{j1},\ldots,A_{jr_j}$ in block $j$.

\begin{lemma}\label{c09:lem-dominant}
The following conditions are equivalent.
\begin{enumerate}[label=(\alph*)]
\item For each $d\ge0$ and each list of block degrees $n_j\ge0$,
substitution of $b_j,a_{jv}$ and pullback of coefficients by $g$
give an injection
\[
 R_d\otimes_{k_0}\bigotimes_j k_0[B_j,A_{j1},\ldots,A_{jr_j}]_{n_j}
 \longrightarrow H^0\left(P,g^*\cO_{X_0}(d)\otimes
                    \bigotimes_j\mathcal D_j^{\otimes n_j}\right).
\]
\item The map $g$ is dominant, each $b_j$ is nonzero, and
the ratios $a_{jv}/b_j$ are algebraically independent over
$k_0(X_0)$ in $k_0(P)$.
\item The map $(g,q)$ is dominant.
\end{enumerate}
In this case Proposition~\ref{prop:genfield} applies.
The injections in (a) and the dominance in (c) persist
after any field extension of $k_0$.
\end{lemma}
\begin{proof}
Assume (a). Taking all $n_j=0$ shows that $g$ is dominant.
Indeed a proper closed image closure in $\operatorname{Proj} R$
lies in the zero set of a nonzero homogeneous form, whose
pullback would vanish at the generic point and hence on the
integral scheme $P$. Applying (a) to $B_j$ gives $b_j\ne0$.

Suppose $\sum_\alpha c_\alpha U^\alpha$ is a nonzero relation
among the ratios, written over its finite support. Each coefficient
is a fraction of two homogeneous forms of equal degree, since
on a standard chart the coordinate ring consists of degree-zero
fractions and its fraction field is $k_0(X_0)$. Multiplying by
the product of the denominators gives coefficients $C_\alpha$
all in the same $R_d$. Put $m_j(\alpha)=\sum_v\alpha_{jv}$ and
$n_j=\max_\alpha m_j(\alpha)$. Then
\[
  \sum_\alpha C_\alpha
       \prod_j\left(B_j^{n_j-m_j(\alpha)}
                      \prod_v A_{jv}^{\alpha_{jv}}\right)
\]
is nonzero because its exponents on the $A_{jv}$ distinguish
the terms. Its substituted section vanishes at the generic point
of $P$ and hence everywhere, contradicting (a). This proves (b).

Conversely, choose a nonzero linear coordinate $\ell$ on $X_0$.
Under (b), divide the substituted section at the generic point
by $(g^*\ell)^d\prod_j b_j^{n_j}$. This gives a polynomial
in the ratios with coefficients pulled back from $C_\alpha/\ell^d$.
The exponents on the $B_j$ are determined by the other exponents
and $n_j$, so no two distinct monomials coalesce. Independence
forces each coefficient to vanish, proving (a).

On a nonempty affine chart $\operatorname{Spec}D$ of $X_0$
and the product chart $B_j\ne0$, the target has coordinate
ring $D[U_{jv}]$. Condition (b) sends the generic point into
this chart and makes the map to $k_0(P)$ injective, so its
image is the generic point. Conversely dominance gives this
injection, which extends after inverting $D\setminus\{0\}$.
This proves the equivalence with (c).

Finally, on either projective scheme compute sections of a
line bundle by the equalizer on a finite affine trivializing
cover and its pairwise intersections, which are affine by
separatedness. Extension of the ground field preserves this
equalizer by exactness of tensoring vector spaces, and on each
affine the computation is scalar extension. The pieces $R_d$
also commute with extension, being images of degree-$d$ forms
in the corresponding section spaces. This proves persistence
of (a). For (c) take any nonempty affine open of the target.
Its coordinate ring injects into sections on the inverse image
by dominance and integrality. The same finite affine cover
argument on this quasi-compact inverse image preserves the
injection after extension. A nonempty principal open missed
by the new image would have defining function pulling back
to a nilpotent on every member of that finite cover, hence
some common power would pull back to zero. Injectivity excludes
this. Thus the new image is dense without requiring geometric
integrality.
\end{proof}

\subsection{The cover}\label{c09:cover}

\sectionopening{In this subsection, we construct the cover $\pi:Q\to P$
by ordered linear factors and prove that it is finite locally free of
degree $\prod_jr_j!$ (Proposition~\ref{prop:rootflat}).}

Put $s=\sum_j r_j$. Partition $\{1,\ldots,s\}$ into
blocks $J_j$ of the indicated sizes. On
$(\mathbf P^1)^s$ take coordinates $[u_i:v_i]$
and send the $j$-th block to the coefficients of
\[
             \prod_{i\in J_j}(u_i+v_i T).
\]
This gives a morphism to the product of projective
spaces since over each residue field a product of
nonzero polynomials is nonzero. Let $Q$ be the
fibre product with $P$ over the product of projective
spaces, with projection $\pi:Q\to P$. The scheme $Q$
is projective, being the closed subscheme of the
product defined by proportionality of the coefficient
vectors. We use its scheme structure.

\begin{proposition}\label{prop:rootflat}
The morphism $\pi$ is finite locally free of degree
$\prod_j r_j!$. Write $\mathcal E_i$ for the line
bundle pulled back from $\cO_{\mathbf P^1}(1)$ on the
$i$-th factor to $Q$.
There are canonical identifications
\[
             \bigotimes_{i\in J_j}\mathcal E_i
                      \simeq \pi^*\mathcal D_j
\]
under which the coefficient vectors agree, in
particular $\prod_{i\in J_j}u_i=\pi^* b_j$.
At a point of $Q$ the following conditions are
equivalent.
\begin{enumerate}
\item Its image on $P$ maps to the generic point of
the parameter product.
\item All $u_i$ are nonzero there and the $s$ ratios
$v_i/u_i$ in the residue field are algebraically
independent over $k_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\proofstep{Line bundles} No dominance assumption on $(g,q)$
is needed here. The line bundle identifications can be seen on
charts by dividing corresponding nonvanishing
coefficients. The proportionality equations give
agreement on overlaps and the two generating tuples
give inverse identifications.

\proofstep{Local equations} Work on an affine open of $P$ trivializing the
$\mathcal D_j$. For a block write
$f(T)=b+\sum_{i=1}^r a_i T^i$ in this trivialization.
Fix $r+1$ distinct constants in $k_0$, possible since
$k_0$ is infinite. The principal opens where $f(c)$ is a
unit for one of these constants cover the base, since at each
point the residue polynomial is nonzero of degree at most $r$.
Intersect the chosen opens over the blocks, allowing $c$ to
depend on the block. Write $R$ for the resulting affine base ring.
The line bundle identification sends $\prod_i(u_i+cv_i)$
to the pullback of $f(c)$, so each factor trivializes its
line bundle there. The chart and its inverse are
\[
         z_i=-v_i/(u_i+cv_i),\qquad
         [u_i:v_i]=[1+cz_i:-z_i].
\]
After division by the values at $c$, proportionality is equality
of the coefficient vectors. This holds over every $R$-algebra since
the equations of the minors imply equality after normalization
by taking the linear combination of columns with weights
$1,c,\ldots,c^r$, and the converse follows by multiplication.
Thus the polynomial identity is
$\prod_i(1-z_i(T-c))=f(T)/f(c)$. Substitution
$T=c+Z^{-1}$ and multiplication by $Z^r$ give
\begin{equation}\label{eq:splitpoly}
          \prod_i (Z-z_i)
                  = Z^r f(c+Z^{-1})/f(c).
\end{equation}
Translation by $c$ and reversal of the $r+1$ coefficients
are invertible linear operations over $R$. Thus this gives
the defining ideal on the chart, including its nilpotents.

\proofstep{The splitting algebra}
Call the monic right side of \eqref{eq:splitpoly} $G_0(Z)$
and put $R_0=R$. Number the factors in this block from $1$
to $r$. Inductively set
\[
 R_i=R_{i-1}[z_i]/(G_{i-1}(z_i)),\qquad
 G_{i-1}(Z)=(Z-z_i)G_i(Z)\quad\text{in }R_i[Z].
\]
Monic division gives the identity since its remainder is
$G_{i-1}(z_i)=0$. Thus $G_i$ is monic of degree $r-i$
and $G_r=1$. At step $i$ the powers of $z_i$ from $0$ to
$r-i$ form a basis over $R_{i-1}$, since the leading term
of a nonzero multiple of a monic polynomial cannot disappear.
Consequently $R_r$ is free over $R$ with basis
\[
               \prod_{i=1}^r z_i^{e_i},\qquad 0\le e_i\le r-i .
\]
The successive identities give \eqref{eq:splitpoly} in $R_r$.
Conversely in the coefficient quotient, evaluation at the first
root gives the first adjoining relation. Cancelling the monic
factor $Z-z_1$ then gives the product identity for $G_1$.
Repeating constructs a map from $R_r$ to that quotient inverse
on all generators to the map in the other direction.

The blocks have disjoint variables and relations over $R$,
so their tensor product has the product basis. This proves
finite local freeness of the claimed rank. Each fibre has
positive vector space dimension and hence is nonempty.
For example a quadratic $G_0=(Z-a)^2$ over a field $K$
gives $K[\epsilon]/(\epsilon^2)$ with ordered roots
$a+\epsilon,a-\epsilon$. The rank remains two even in
characteristic two, when these two elements agree.

\proofstep{The generic parameters} On the chart where every $b_j$ is nonvanishing the
ratios $a_{jv}/b_j$ pull back to elementary symmetric
polynomials in the corresponding $v_i/u_i$. The
field generated by the latter ratios is algebraic
over that generated by the former. Indeed in a block of
size $r$ each $v_i/u_i$ is a root of
\[
       Z^r+\sum_{v=1}^r(-1)^v(a_{jv}/b_j)Z^{r-v}.
\]
The two
lists have the same cardinality $s$, so algebraic
independence is equivalent by transcendence degree.
On the affine parameter chart, genericity means precisely
injectivity of the polynomial coordinate ring into the residue
field, hence independence of the coefficient ratios.
Finally the pulled-back $b_j$ are nonvanishing
exactly when every $u_i$ is. The residue field at
the image injects in that at the original point,
so the same independence criterion applies there. This
proves the equivalence.
\end{proof}

\subsection{Keeping the individual degrees}\label{c09:degrees}

\sectionopening{In this subsection, we grade the cover $Q$ of
Subsection~\ref{c09:cover} by an enlarged group, and prove a lifting
property (Lemma~\ref{c09:lem-rootlift}) and the chart formula
\eqref{eq:rootchart} (Lemma~\ref{c09:lem-rootchart}) for its polynomial
presentation $A_Q'$.}

Use the grading of Section~\ref{sec:wordop} for $P$
and assume it contains all the $\mathcal D_j$ with
degrees $d_j$. One can take a free grading on the
list of line bundles, including the embedding.
For each block fix a representative $i_j\in J_j$.
Extend the grading group by one independent copy
of $\Z$ with basis vector $e_i$ for each
nonrepresentative $i$. Assign both $u_i,v_i$ degree
\begin{equation}\label{eq:rootweight}
      l_i=
        \begin{cases}
         (0,e_i) & i\ne i_j,\quad i\in J_j,\\
         (d_j,-\sum_{a\in J_j,\ a\ne i_j}e_a)&i=i_j .
        \end{cases}
\end{equation}
The product identifications in
Proposition~\ref{prop:rootflat} realize these degrees
by line bundles. Projection $\nu$ to the original
group retracts the inclusion $\iota$. Put $p_i=1$
for a nonrepresentative and $p_{i_j}=b_j$. Then
$\deg p_i=\nu(l_i)$, and all $p_i$ avoid every
point over the generic parameters.

Let $A_Q'$ be the ring obtained from the graded section ring of $P$ by
adjoining the variables $u_i,v_i$ of
\eqref{eq:rootweight} and imposing
\[
  \prod_{i\in J_j}(u_i+v_iT)=b_j+\sum_v a_{jv}T^v
  \qquad\text{(coefficientwise, for every block }j).
\]

\begin{lemma}\label{c09:lem-rootlift}
Let $\phi$ be a homomorphism from the graded section ring of $P$ to a
commutative ring $R$, and let $\lambda_i\in R$ satisfy
\[
           \phi(a_{jv})= \phi(b_j)\,
                   e_v\big((\lambda_i)_{i\in J_j}\big)
                         \quad\text{in } R
\]
for all $j,v$, where $e_v$ denotes the elementary symmetric polynomial.
Then $u_i\mapsto\phi(p_i)$, $v_i\mapsto\lambda_i\phi(p_i)$ extends $\phi$
to $A_Q'$, even if some $\phi(b_j)$ vanish.
\end{lemma}
\begin{proof}
In each block $\prod_{i\in J_j}p_i=b_j$, so the prescribed
images satisfy
\[
 \prod_{i\in J_j}\phi(p_i)(1+\lambda_iT)
   =\phi(b_j)\prod_{i\in J_j}(1+\lambda_iT)
   =\phi(b_j)+\sum_{v=1}^{r_j}\phi(a_{jv})T^v .
\]
Thus the polynomial evaluation annihilates the defining ideal
and descends uniquely. No factor was cancelled. This is a ring
map, graded via $\nu$ when $\phi$ preserves the original grading
and each $\lambda_i$ has degree zero. If a pair maps to $(0,0)$
over a field, that pair does not define a projective point.
\end{proof}

\begin{lemma}\label{c09:lem-rootchart}
Let $x$ be a nonzero homogeneous coordinate form of
positive degree on the chosen embedding of $P$, $P_x=\{x\ne0\}$, and
$\mathcal M_a$ the line bundle corresponding to a grading degree $a$. Then
\begin{equation}\label{eq:rootchart}
       (A_Q'[x^{-1}])_a
       \xrightarrow{\ \sim\ }
       H^0(\pi^{-1}(P_x),\mathcal M_a)
\end{equation}
for every $a$.
\end{lemma}
\begin{proof}
\proofstep{The comparison map}
Write $\Gamma$ for the original grading group and $I$ for
the nonrepresentatives. For $a=(g,\mathbf n)\in\Gamma\oplus\Z^I$
we use
\[
    \mathcal M_a=\pi^*\mathcal L_g\otimes
                 \bigotimes_{i\in I}\mathcal E_i^{\otimes n_i},
\]
using duals for negative exponents. The block identification
of Proposition~\ref{prop:rootflat} identifies $\mathcal M_{l_{i_j}}$
with $\mathcal E_{i_j}$. The universal sections therefore
satisfy the defining coefficient identities and give the map
in \eqref{eq:rootchart} by dividing by powers of $\pi^*x$.

The open $P_x$ is affine. In every original degree $g$, the
base section ring localized at $x$ gives
$\Gamma(P_x,\mathcal L_g)$ by the argument of
Lemma~\ref{c09:lem-strong}(a). Indeed on the standard charts
one clears powers of $x$ in a trivialization of its positive
embedding twist, and a common further power kills differences
on overlaps. Thus both sides of \eqref{eq:rootchart} are
modules over $\cO(P_x)$, and the right side localizes on
principal opens by affineness of $\pi$. It suffices to test
the map on a principal open cover of $P_x$ where all
$\mathcal D_j$ are trivial and constants $c_j$ have been
chosen as in \eqref{eq:splitpoly}.

\proofstep{The localized presentation}
On one such open $U=\operatorname{Spec}R$ put
$L=\bigoplus_g\Gamma(U,\mathcal L_g)$ and let $B$ be the
ordered splitting algebra over $R$ of Proposition~\ref{prop:rootflat},
so $\pi^{-1}U=\operatorname{Spec}B$. Write
$s_j=b_j+\sum_v a_{jv}c_j^v\in L_{d_j}$.
Its inverse in $L_{-d_j}$ is the dual trivialization.
For $i\in J_j$ put $h_i=u_i+c_jv_i$. In the presentation
over $L$ we have $\prod_{i\in J_j}h_i=s_j$, hence every
$h_i$ is a homogeneous unit. The presentation is isomorphic to
\[
                  (L\otimes_R B)[h_i^{\pm1}:i\in I],
\]
where $B$ has degree zero. Indeed $z_i=-v_i/h_i$ satisfies
\eqref{eq:splitpoly} because the ratios of coefficients to
$s_j$ are ordinary functions on $U$. Conversely put
\[
 h_{i_j}=s_j\prod_{i\in J_j\setminus\{i_j\}}h_i^{-1},
 \qquad v_i=-z_i h_i,\qquad u_i=(1+c_jz_i)h_i\quad(i\in J_j).
\]
Reversing \eqref{eq:splitpoly} gives the required coefficient
identities, and the two maps are inverse on the generators.
This calculation uses the whole algebra $B$, including any
nilpotents.

In degree $(g,\mathbf n)$ the result is exactly
\[
               (L_g\otimes_R B)\prod_{i\in I} h_i^{n_i}.
\]
Each extra degree fixes one exponent, independently of any
torsion in $\Gamma$. On $\pi^{-1}U$ the $h_i$ trivialize
the corresponding $\mathcal E_i$, while $L_g\otimes_R B$
is the module of the pulled-back line bundle by the affine
tensor formula. Thus the displayed identification is the
restriction of the original section map. The local isomorphisms
therefore give \eqref{eq:rootchart} without any compatibility
requirement on the choices of $c_j$.
\end{proof}

In particular finiteness of the morphism of
projective schemes is compatible with the presence
of extra Laurent variables in the full graded rings.

\subsection{The space with auxiliary projective coordinates}\label{c09:aux}

\sectionopening{In this subsection, we form $T=Q\times\mathbf P^{n_*-1}$,
prove that its ray bundle has a very ample power
(Lemma~\ref{c09:lem-ample}), verify the hypotheses of
Proposition~\ref{prop:operatorpull} (Lemma~\ref{c09:lem-Tcoords}) and
state the order of choices (Corollary~\ref{cor:rootdiscard}), using
Theorem~\ref{thm:graphreconstruction} and
Corollary~\ref{cor:uniformdiscard}.}

Let $n_*,h,d_0$ and $D_*$ be as in the last
subsection of Section~\ref{sec:graphframe}. Here
$h$ again denotes the positive integer used for the
Veronese of the coordinate domain of $P$. Put
\[
             T=Q\times\mathbf P^{n_*-1}_{k_0},\qquad
             f=\pi\circ\operatorname{pr}_1:T\to P .
\]
The map $f$ is flat by Proposition~\ref{prop:rootflat}
and polynomial extension on the standard affine
charts. Extend the grading by one more copy of $\Z$
for the second factor. Denote the embedding bundle
of $P$ by $\mathcal H$. The ray on $T$ uses the bundle
\begin{equation}\label{eq:rootpolar}
       \mathcal M_H=f^*\mathcal H^{h d_0}
                \otimes \operatorname{pr}_2^*\cO(d_0).
\end{equation}

\begin{lemma}\label{c09:lem-ample}
For every sufficiently large integer $n$, the bundle
$\mathcal M_H^{\otimes n}$ is very ample.
\end{lemma}
\begin{proof}
The bundle
$\pi^*\mathcal H\otimes\bigotimes_i\mathcal E_i$
is very ample on $Q$ by its closed embedding in
$P\times(\mathbf P^1)^s$ followed by the Segre
embedding. It equals
$\pi^*(\mathcal H\otimes\bigotimes_j\mathcal D_j)$.
For all large $a$, the bundle
$\mathcal H^{a-1}\otimes\bigotimes_j\mathcal D_j^{-1}$
is generated by finitely many sections on $P$ by
Lemma~\ref{lem:changebound} and multiplication by
coordinates. Tensoring the first embedding bundle
on $Q$ with the pullback of this generated bundle
makes $\pi^*\mathcal H^a$ very ample. Indeed take
the graph of the morphism given by the generating
sections together with the original embedding. The graph is
closed by the diagonal equations of projective space. Compose
with the Segre embedding. Now take $a=nhd_0$ for $n$ large
enough and use the product of this embedding of $Q$ and the
embedding by all monomials of degree $nd_0$ on the second
factor, followed again by Segre. Its embedding bundle is
exactly $\mathcal M_H^{\otimes n}$.

In the monomial map of degree $e>0$, write
$W_\alpha$ for the coordinate indexed by the exponent vector
$\alpha$ and $W_i'$ for the pure power coordinates. The image
lies in the closed locus $W_\alpha^e=\prod_i(W_i')^{\alpha_i}$,
covered by the charts $W_i'\ne0$. On each such chart the
coordinate ring map is onto since the ratios include
$Y_i^{e-1}Y_j/Y_i^e$ for every $j$. This proves closed immersion.
For two factors the Segre map likewise induces surjections
on each product coordinate chart, since the ratios give the
coordinate ratios of both factors. Iteration gives the general
case. These arguments are valid on nonreduced closed subschemes.
\end{proof}

Write $h_P$ for the original degree of $\mathcal H$. The ray
degree is $H=(hd_0 h_P,0,d_0)$. Pullback on the base and
substitution of the auxiliary coordinates send each
$D_b=A_{hd_0 b}\otimes_{k_0}k_0[Y_1,\ldots,Y_{n_*}]_{d_0 b}$
into degree $bH$ of either presentation below. Here $A$ is
the homogeneous coordinate domain of $P$. For the coordinate
list take the images of a spanning list of nonzero monomials
in $D_1$, repeating entries if needed to have at least two.
At every point some embedding coordinate $X$ of the base
and some $Y_i$ are nonzero. Since $X^{hd_0}Y_i^{d_0}$ lies in
the span, a listed section is nonzero there. This argument
requires no embedding by the chosen list.

\begin{lemma}\label{c09:lem-Tcoords}
Proposition~\ref{prop:operatorpull} applies with $X=P$ both to the full
ring of sections of $T$ and to $A_Q'[Y_1,\ldots,Y_{n_*}]$, with the
$Y_i$ of degree one in the last component of the grading. For each pulled-back pair
$u_i,v_i$, there is a common exponent $N>0$ such that every chosen coordinate $Z$ satisfies $Z^N\in(u_i,v_i)$
in both presentations and in their operator algebras.
\end{lemma}
\begin{proof}
\proofstep{The two chart rings}
For a listed monomial $Z=xY^\alpha$ of bidegree $(hd_0,d_0)$,
inverting the product inverts both factors, so
\[
 (A_Q'[Y_1,\ldots,Y_{n_*}])[Z^{-1}]
 \simeq A_Q'[x^{-1}]\otimes_{k_0}
                  k_0[Y_1,\ldots,Y_{n_*}][(Y^\alpha)^{-1}].
\]
In degree $(a,m)$ this is the tensor product of the pieces
of degrees $a$ and $m$ respectively. By \eqref{eq:rootchart}
and the projective chart formula these are sections of
$\mathcal M_a$ on $\pi^{-1}(P_x)$ and of $\cO(m)$ on
$\{Y^\alpha\ne0\}$. Their tensor product gives sections
of the external product on the affine product, since the
two modules pull back by extension of scalars. This works
also for negative $m$ and with nilpotents. The comparison
with the localized full section ring follows by the chart
calculation of Proposition~\ref{prop:operatorpull}. The map
from the base section ring already lifts by the definition
of $A_Q'$. Thus the proposition applies in both presentations.

\proofstep{A common power}
For $i\in J_j$ the sections $b_j,a_{j1},\ldots,a_{jr_j}$
generate $\mathcal D_j$ on $P_x$. Tensor the generating
surjection with $\mathcal D_j^{-1}$ and take sections on
this affine open. This expresses $1$ as a combination of
the listed coefficients with dual sections. By the chart
calculation in Lemma~\ref{c09:lem-rootchart} these dual
sections are fractions over powers of $x$. Clearing them
and multiplying by a further power if necessary gives
\[
 x^N\in (b_j,a_{j1},\ldots,a_{jr_j})
\]
in the full graded section ring of $P$. In $A_Q'$ every
coefficient on the right lies in $(u_i,v_i)$ by expanding
the defining product. Multiplication by $(Y^\alpha)^N$
gives the claim for $Z$ in the polynomial presentation.
The identity passes to the full section ring and to both
operator algebras by the central maps. Increasing $N$ preserves
membership, so take the maximum over all coordinates and pairs.
\end{proof}

Only after choosing $L$ do we use the graph retraction
\[
 (g,\mathbf e,m)\longmapsto g+mLh\,h_P .
\]
It fixes the original degrees and sends the degree of each
$Y_i$ to that of the substituted section $x_i$. Thus $H$
maps to $d_0 h(1+L)h_P$, in agreement with
Lemma~\ref{lem:graphshift}.

\begin{corollary}\label{cor:rootdiscard}
Use the hypotheses of Proposition~\ref{prop:genfield}
with $q$ given by the blocks above. Assume that
$P$ is regular at $\mathcal T$. The following order
of choices is possible.
\begin{enumerate}
\item Choose $h,n_*,d_0$, the space $T$, the algebra
\eqref{eq:operatorpull} and its coordinate list and
pairs before choosing the slope.
\item Choose the slope, graph and its ideal as in
Corollary~\ref{cor:uniformdiscard} and
Section~\ref{sec:graphframe}. Then fix the finite
list and bounds of \eqref{eq:retractframe}. One may
fix finitely many alternative sets of these data.
\item Choose a finite list of common-degree forms,
a scale $v$ and a finite interval as in
Corollary~\ref{cor:uniformdiscard}, uniformly for
the following modules.
\end{enumerate}
Take an ordinary graded module $X$ for the algebra in
cochain degree zero, with commuting right $R$-action as
in that corollary. Assume the
following.
\begin{itemize}
\item It is saturated as a scalar module for lists covering
$f^{-1}(\mathcal T)$ by fibrewise nonvanishing
and annihilated by the graph equations.
\item Its restriction in the degrees of the embedding
of $P$ satisfies \eqref{eq:retractframe} for one of the
fixed sets of data. The forms $c_j$, shifts $a_j$, line bundles
and thresholds in \eqref{eq:twisteddepth} are fixed within each
set, while the modules $W^j$ and the maps may vary.
\item Its nonnegative ray pieces have finite length.
\end{itemize}
Then the forms in $D_*$ cover $f^{-1}(\mathcal T)$.
For $b_0=0$ and $\varepsilon=1/10$ every sufficiently large
integer $v$ works with its corresponding interval. More
precisely, for every triangle
$A_0\to X\to W\to A_0[1]$ as at the start of
Theorem~\ref{thm:offcone}, with $A_0$ finite,
$UA_0\le_\tau 1$ and $UW\succ_\tau 1/4$, inverting the
central image of any one listed form kills $W$. The scale
can also meet the bounds of Corollary~\ref{cor:alltwists}
for any fixed finite list of line pairs.
\end{corollary}
\begin{proof}
\proofstep{The slope}
Propositions~\ref{prop:frobchart} and~\ref{prop:fixedcoords}
fix $h$ and $n_*$ independently of the slope. Fix $d_0\ge1$.
Lemmas~\ref{c09:lem-ample} and~\ref{c09:lem-Tcoords} give
the two algebra bounds and the central action of $D_*$
with the chosen list of $r+1$ coordinates. Thus $r\ge1$
is known when choosing $\lambda>0$ by \eqref{eq:polerate}.
Only then take $L,x_i$ by Theorem~\ref{thm:scalarslope} and
form the graph ideal $\mathfrak g$ in $C=A[Y_1,\ldots,Y_{n_*}]$.

\proofstep{The two grading directions}
For each $y\in f^{-1}(\mathcal T)$ choose bases in the fibres
of the two embedding bundles and evaluate $C$ in
$\kappa(y)[U,V]$, multiplying a value of bidegree $(n,m)$ by
$U^n V^m$. The kernel is a bihomogeneous prime independent
of the bases. It contracts on $A$ to the point ideal of
$f(y)$ and omits some $Y_i$. Let $\mathcal P$ consist of these
kernels. This uses only two integer degrees, so no primality
assumption on a point ideal for the entire grading is needed.

Set $\mathcal N_{(n,m)}=X_{(nh_P,0,m)}$. A bihomogeneous list
covering $\mathcal P$ pulls back to a list covering the indicated
points of $T$. Compatible elements of $\mathcal N$ therefore
glue uniquely in $X$ in the specified degree, which is precisely
the required component of $\mathcal N$. Thus $\mathcal N$ is
saturated on $\mathcal P$ and is killed by $\mathfrak g$ by
hypothesis. The same argument on the first axis gives saturation
of $M'_n=\mathcal N_{(n,0)}$ on $\mathcal T$. The diagonal
$N_b=\mathcal N_{(hd_0b,d_0b)}$ is exactly $(DX)_b$ with its
given central action. Lemma~\ref{lem:graphshift} gives
\eqref{eq:polesaturation}, since the chart maps commute with
the right action and the required lengths are finite.

\proofstep{Common scalar data}
Apply Theorem~\ref{thm:graphreconstruction} separately for
each fixed set of data indexed by $\delta$. Choose one sufficiently
large $D$ for them all, then degrees $\gamma_\delta$ and the
corresponding covering lists of $c_\delta\in A'_{\gamma_\delta}$.
Use all products $c=\prod_\delta c_\delta$ with one choice
from each list. These cover $\mathcal T$ by primality.
For a module of type $\delta$ use its expansion for $c_\delta$
unchanged. Multiplying the coefficient bound \eqref{eq:frameinput}
by $\prod_{\eta\ne\delta}\rho(c_\eta)$ gives
\[
 \rho(c)\alpha_i(e_b x)\in
 U_{\sum_\eta\gamma_\eta+d_0(b-D)(1+L)}
 \qquad(x\in N_b,\ b\ge0),
\]
since multiplication by a form of $A'_j$ sends $U_t$ into
$U_{t+j}$ by regularity near $Z$. Hence the same scalar list
works for every allowed module.

Corollary~\ref{cor:uniformdiscard} now gives the final forms
and the uniform lower bound for $v$. Indeed the contraction
of each prime of $\mathcal P$ to $A'[Y_1,\ldots,Y_{n_*}]$
still omits some $Y_i$ and has the prescribed membership
on homogeneous base forms. Thus one final form avoids it,
which says exactly that the form is nonzero at $y$.
Increasing the lower bound on $v$ to accommodate both signs
of the finitely many twists in Corollary~\ref{cor:alltwists}
leaves the forms unchanged.
\end{proof}

The assertions about saturation, the shifted
summands and length in this corollary are hypotheses
on the modules. Flatness of the ordered
cover and the existence of the graded algebra
alone do not give them.

\section{From formal sections to operators}\label{sec:formalop}

\sectionopening{In this section, we show how a compatible family of
sections on infinitesimal neighborhoods gives a formal section of degree
zero of the algebra $\mathcal W$ of Section~\ref{sec:wordop}
(Theorem~\ref{thm:formaloperator}, Lemma~\ref{c09:lem-testext}). We
define formal sections with markings and restrict them to sheets
(Subsection~\ref{c09:markings}, Lemma~\ref{lem:sheetrestriction}), lift
sections on thickenings of increasing order using powers of a
\emph{fixed} denominator (Subsection~\ref{c09:frobenius},
Lemma~\ref{lem:froblift}), and construct the operators
(Subsection~\ref{c09:operators}). The result is used in
Section~\ref{sec:levelaction}.}

The lifting pulls back a partial resolution by Frobenius and uses
flatness only on the support.

\subsection{Markings along specializations}\label{c09:markings}

\sectionopening{In this subsection, we define sheets and formal sections
with markings in a group $G$, and glue their germs on a sheet to a
section modulo an ideal (Lemma~\ref{lem:sheetrestriction}).}

Keep $X,k_0,\Gamma,\mathcal L_g,h,\mathcal W$ of
Section~\ref{sec:wordop}. Take a coherent ideal
$\mathcal I$ with nonempty zero set $Z$ along
which $X$ is regular. Write $x\preceq y$ if $y$
is a specialization of $x$. Let $G$ be a group
and take elements $m_{xy}\in G$ for comparable
points in $Z$ satisfying
\[
        m_{xy}m_{yz}=m_{xz}\qquad(x\preceq y\preceq z).
\]
Thus $m_{xx}=1$. Transport of a marking $\gamma\in G$ at
$x$ to $y$ gives $\gamma m_{xy}$. A sheet consists
of a closed subset $S\subset Z$ and a
marking $\gamma_x\in G$ at every $x\in S$ with $\gamma_y=\gamma_xm_{xy}$
for $x\preceq y$ in $S$. We use the following explicit
condition.
\begin{equation}\label{eq:sheet}
\begin{gathered}
 \text{For each }y\in Z,\ \gamma\in G,\ \text{there is
 a sheet containing all }x\in Z,\ x\preceq y,\\
       \text{with markings }\gamma_x=\gamma m_{xy}^{-1}
                           \text{ at those points.}
\end{gathered}
\end{equation}
In this condition one may restrict $S$ to the
union of the irreducible components of $Z$ containing
$y$. Indeed it contains their generic points and
is closed. We do not assume that a sheet extends
to all of $Z$.

For a quasi-coherent sheaf $\mathcal E$, a \emph{formal
section with markings} assigns elements
\[
        \phi(x,n,\gamma)\in
            (\mathcal E/\mathcal I^n\mathcal E)_x
                \qquad(x\in Z,\ n\ge1,\ \gamma\in G)
\]
compatible with decrease in $n$, such that
\[
  \phi(y,n,\gamma)|_x=\phi(x,n,\gamma m_{xy}^{-1})
  \qquad(x\preceq y\text{ in }Z),
\]
where $|_x$ denotes the image in the stalk at $x$.
Along $x\preceq y\preceq z$ the two successive restrictions
use $\gamma m_{yz}^{-1}m_{xy}^{-1}=\gamma m_{xz}^{-1}$,
so no commutativity of $G$ is required. Equivalently,
given $y,n,\gamma$, a single local representative
works for all $x\preceq y$ in $Z$ with these markings
and for all orders at most $n$. Choose a representative
of the germ at $y$ lifting to $\mathcal E_y$ and
use the compatibility. In the graded presentation
one may use a homogeneous fraction on a chart
through $y$.

\begin{lemma}\label{lem:sheetrestriction}
Let $\mathcal J$ be a coherent ideal with zero set
contained in the base $S$ of a sheet. Suppose
either that $\mathcal E$ is flat at every point of
$V(\mathcal J)$ or that $\mathcal E/\mathcal J\mathcal E$
is coherent. A
formal section $\phi$ with markings has a unique restriction
on the sheet in
$H^0(X,\mathcal E/\mathcal J\mathcal E)$, whose germ at $x\in V(\mathcal J)$
is $\phi(x,n,\gamma_x)$ modulo $\mathcal J$ for any $n$ with
$\mathcal I^n\subseteq\mathcal J$. The construction
is compatible with increasing the ideal and with
restriction to smaller sheets.
\end{lemma}

\begin{proof}
\proofstep{Compatible germs} We have $\mathcal I\subseteq\sqrt{\mathcal J}$.
On each of finitely many affine charts choose generators
$f_i$ for $\mathcal I$ and exponents $d_i\ge1$ with
$f_i^{d_i}\in\mathcal J$. A product of $1+\sum_i(d_i-1)$
generators contains such a power. Taking the largest bound
gives a global $n$. Compatibility in the order gives the
same reduced germs for all larger $n$. For $x\preceq y$
in $V(\mathcal J)$ we have $\gamma_y m_{xy}^{-1}=\gamma_x$,
so these germs agree under generization.

\proofstep{A finite detecting set}
Put $\mathcal F=\mathcal E/\mathcal J\mathcal E$.
On an affine chart $\operatorname{Spec}R$, take a prime
filtration of the finite module for $\mathcal F$ in the
coherent case, and of $R/J$ in the flat case, where $J$
defines $\mathcal J$ on the chart. To construct it, choose
a nonzero element with maximal annihilator, which is prime
by the argument of Proposition~\ref{prop:ambientpd}. Its
cyclic submodule is $R/\mathfrak p$. Continue in the
quotient. The resulting ascending chain stops by Noetherianity.
Every factor is supported on $V(J)$.

In the flat case tensor the filtration with $\mathcal E$.
This preserves exactness on $V(J)$ by flatness, and away
from it the original terms are zero. In either case each
resulting factor is a flat sheaf on the integral closed
subscheme $\operatorname{Spec}(R/\mathfrak p)$. In the tensor
case this follows stalkwise since tensoring a module over
$R/\mathfrak p$ with the reduced coefficient module is just
tensoring it over $R$ with the original coefficients.

A section of such a factor on any open meeting that subscheme
is detected by its germ at the generic point. Indeed at every
point of the intersection the flat stalk injects into its
localization at the fraction field, by tensoring the inclusion
of the local domain into that field. If the open misses the
generic point it misses the whole subscheme. Induction through
the filtration now detects sections of $\mathcal F$ on any
open of the chart. A section zero at the listed points maps
to zero in the last factor and hence lies in the preceding
subsheaf, where its germs are still zero at those points.
Take the union of the lists over the finite affine cover.

\proofstep{Gluing} Represent the prescribed germ at each $y$
of the support by a section on an open about $y$.
Shrink the open by deleting the closures of all
listed points not generizing $y$. At every listed
point still present the representative gives the
prescribed germ. Thus any two representatives
agree on their overlap by the detection just
proved. They glue, taking zero off the support.
The germ at each point is the one prescribed
there by using its own neighborhood. Uniqueness
and compatibility follow from equality of germs.
\end{proof}

The hypothesis on the coefficients matters. Take
$X=\mathbf P^1_{k_0}$, $\mathcal I=\mathcal J=0$, the trivial
group and the whole sheet. Let $\mathcal E$ be the direct sum
of the residue field skyscraper sheaves at all rational points
of the affine line. These give a quasi-coherent sheaf by the
affine module description. Prescribe $1$ at each such point
and zero at every other point, independently of the order.
All restrictions to the generic point are zero, so the germs
are compatible. A global section of this direct sum is locally
supported in finitely many summands, hence globally so by
quasi-compactness. Since $k_0$ is infinite, no such section
has the prescribed germs.

For later use fix $y,n,\gamma$, and take the sheet
of \eqref{eq:sheet} restricted to the union just
described. Let $\mathcal K$ be the reduced ideal
of that union. At $y$ this ideal is the radical
of $\mathcal I_y$, since the remaining finitely
many components miss $y$. For $b$ large enough,
\begin{equation}\label{eq:sheetsupported}
        \mathcal J=\mathcal I^n+\mathcal K^b
             \quad\text{satisfies}\quad
       V(\mathcal J)=S,\qquad \mathcal J_y=\mathcal I_y^n.
\end{equation}
In fact choose $q\ge1$ with $(\sqrt{\mathcal I})^q
\subseteq\mathcal I$ by the same finite-generator argument.
Then $b=qn$ works simultaneously for all $y$ and markings.
On the complement of the union of the components missing
$y$, the ideals $\mathcal K$ and $\sqrt{\mathcal I}$ agree.
Thus $\mathcal J=\mathcal I^n$ on this open neighborhood of
$y$, including all its generizations. Globally the zero set
is $Z\cap S=S$.

\subsection{Powers of a single denominator}\label{c09:frobenius}

\sectionopening{In this subsection, we prove that sections modulo the
Frobenius powers $\mathcal J^{[Q]}$ lift to global forms and that
$\mathcal J^{[Q]}$-sections are combinations of the $b_i^Q$, in degrees
$g+QNh$ with $N$ independent of $Q$, and find one multiplier $t$ whose
powers $t^Q$ kill local vanishing (Lemma~\ref{lem:froblift}).}

For $Q=p^e$ write $\mathcal J^{[Q]}$ for the ideal
locally generated by the $Q$-th powers of elements
of $\mathcal J$. It has the same zero set as
$\mathcal J$. For $n\in\Z$ write
$\cO_X(n)=\mathcal L_{nh}$.

\begin{lemma}\label{lem:froblift}
Let $\mathcal J$ be a coherent ideal with
$V(\mathcal J)\subseteq Z$. Choose finitely
many forms $b_i\in A_{d_i}$ generating $\mathcal J$
as an ideal sheaf, meaning that
$\bigoplus_i\mathcal L_{-d_i}\to\mathcal J$ is onto.
One can always use forms of positive degrees on
the embedding ray. For every fixed $g\in\Gamma$,
all sufficiently large $N$ and all $Q=p^e$, both
of the following maps are surjective.
\begin{align*}
   A_{g+QN h} &\longrightarrow
            H^0(X,\mathcal L_{g+QN h}/
                    \mathcal J^{[Q]}\mathcal L_{g+QN h}),\\
   \bigoplus_i A_{g+QN h-Qd_i}
             &\xrightarrow{(b_i^Q)}
             H^0(X,\mathcal J^{[Q]}\mathcal L_{g+QN h}).
\end{align*}
There is also a threshold $N_*$ independent of $g$ such
that, for each $g$, both maps are onto for all $N\ge N_*$
and all $Q\ge Q_0(g)$. The same statements hold for direct sums of copies
of these maps indexed by any set, with $g,\mathcal J$
and $(b_i)$ fixed. Further, there is a finite list of
homogeneous coordinate forms such that for each $x\in X$
one can choose from it a form
$t\in A_{uh}$ with $t(x)\ne0$ such that
for every $Q$ and every line bundle $\mathcal D$,
\[
  \sigma\in H^0(X,\mathcal D/\mathcal J^{[Q]}\mathcal D),\quad
  \sigma_x=0\quad\Longrightarrow\quad t^Q\sigma=0 .
\]
\end{lemma}

\begin{proof}
\proofstep{A partial resolution} Start a resolution of $\cO_X/\mathcal J$ by
$\cO_X$ and $\bigoplus_i\mathcal L_{-d_i}$.
Continue through at least $m+2$ more steps by
finite sums of twists of the structure sheaf
where $m+1$ is the number of embedding coordinates.
Indeed every kernel is coherent since $X$ is
Noetherian. Finitely many local generators extend
after multiplying by powers of coordinates, as
in Lemma~\ref{lem:changebound}. This also proves
the assertion about the choice of $b_i$.

\proofstep{Frobenius pullback} Pull this partial resolution back by absolute
Frobenius to power $e$. We only claim exactness
at the terms to the right of the leftmost free term. On $V(\mathcal J)$
the local rings are Noetherian regular of
characteristic $p$, so every iterated Frobenius
on them is flat by \cite[Lemma 51.17.6,
\href{https://stacks.math.columbia.edu/tag/0EC0}{0EC0}]{Stacks},
using \cite[Lemma 10.110.6,
\href{https://stacks.math.columbia.edu/tag/0AFS}{0AFS}]{Stacks} for regularity
of further localizations. At all other points
the quotient is zero and the resolution of its
stalk splits successively, since the terms are
free. Pullback of a line bundle is its $Q$-th
power by the transition functions, and pullback
of the first maps gives the powers $b_i^Q$ and
the quotient by $\mathcal J^{[Q]}$.

\proofstep{Uniform vanishing} After the twist by $\mathcal L_{g+QN h}$ all
the finitely many specified sums of line bundles
have zero positive cohomology, uniformly in $Q$
for $N$ sufficiently large. We justify this even
for a summand $\mathcal L_{-d_i}$ off the ray.
For any fixed line bundle $\mathcal D$, choose
$r$ so that $\mathcal D(r)$ is generated by $a$
global sections, by the coordinate extension
argument. Write $\mathcal B=\mathcal D(r)$.
For all $j\ge0$ and $l$ sufficiently large
independently of $j$,
\begin{equation}\label{eq:generatedpowers}
             H^i(X,\mathcal L_g(l)\otimes\mathcal B^j)=0
                                        \qquad(i>0).
\end{equation}
First handle $0\le j<a$ by ordinary large-twist
vanishing proved in Lemma~\ref{lem:negativekiller}.
For $j\ge a$ use the Koszul complex on the
generating sections. It is exact by local contraction.
After twisting to end in
$\mathcal L_g(l)\otimes\mathcal B^j$, all earlier
terms are sums with exponents $j-1,\ldots,j-a$.
Breaking the complex into short exact sequences shifts
each positive cohomology group of the final term to higher
cohomology of an earlier kernel and eventually to positive
cohomology of the leftmost term, which is zero. This proves
\eqref{eq:generatedpowers} by induction.

For each summand $\mathcal D$ before Frobenius pullback
fix such an $r_{\mathcal D}\ge0$ independently of $g$, and
take a common nonnegative threshold $l_0(g)$ in
\eqref{eq:generatedpowers} over this finite list. Put
$r_*=\max_{\mathcal D}r_{\mathcal D}$. The twisted summand is
\[
  \mathcal L_g\big(Q(N-r_{\mathcal D})\big)\otimes
                        \mathcal D(r_{\mathcal D})^{\otimes Q}.
\]
Thus $N\ge r_*+l_0(g)$ works for every $Q$, and $N_*=r_*+1$
works whenever $Q\ge\max(1,l_0(g))$.

\proofstep{The surjections}
Write $P_0,P_1,\ldots$ for the twisted pulled-back terms,
starting with $P_0=\mathcal L_{g+QNh}$. Write $K_0$ for
the kernel of the augmentation and $K_j$ for the kernel
at $P_j$ for $j\ge1$. Then $K_0=\mathcal J^{[Q]}P_0$ and
$0\to K_j\to P_j\to K_{j-1}\to0$ is exact for $1\le j\le m+2$.
For $i>0$ this identifies $H^i(K_{j-1})$ with
$H^{i+1}(K_j)$. Starting at $K_0$ or $K_1$ reaches a degree
above $m$, where cohomology vanishes by the affine coordinate
cover. In particular $H^1(K_0)=H^1(K_1)=0$, giving the two
surjections. The finite affine chart complex commutes with
arbitrary direct sums, so the argument applies to such sums.

\proofstep{A finite list of multipliers}
Put $\mathcal F=\cO_X/\mathcal J$. On each of the standard
affine charts fix a prime filtration of $\mathcal F$ as in
Lemma~\ref{lem:sheetrestriction}. Let $L\ge1$ bound their
lengths and let $\Sigma$ be the finite set of all factor
generic points. For $x\in X$ choose a homogeneous coordinate
form $s$ nonvanishing at $x$ and vanishing at each
$\eta\in\Sigma$ that does not generize $x$. Indeed for each
$\eta$ fix finitely many homogeneous equations cutting out
its closure, possible by Noetherianity. For each such $\eta$
whose closure misses $x$, take one of its equations nonzero
at $x$ and multiply these choices, with empty product $1$.
Only finitely many $s$ occur.

Set $t=s^L$. For every homogeneous coordinate form $a$
nonvanishing at $x$ we claim, as subsheaves of $\mathcal F$,
\[
                       \ker(a)\subseteq\ker(t),
\]
where the targets carry the appropriate twists. Work in a
chart trivialization. On a factor whose generic point
generizes $x$, the form $a$ is nonzero at that generic point,
hence acts injectively on the prime quotient. On every other
factor $s$ acts by zero. A germ killed by $a$ therefore moves
down at least one step of the filtration on multiplication
by $s$, and remains killed by $a$. Iterating proves the claim.
Pulling the inclusion back by Frobenius gives
$\ker(a^Q)\subseteq\ker(t^Q)$ on $\cO_X/\mathcal J^{[Q]}$.
Indeed the kernel sequences are supported on $V(\mathcal J)$,
where Frobenius is flat, and are zero elsewhere. Tensoring
with any line bundle preserves the inclusion.

If a section as in the statement vanishes as a
germ at $x$, it vanishes on a principal open
defined by an embedding form $w$ nonvanishing
at $x$. Some power of $w$ kills it globally by
clearing on finitely many charts. Enlarge the
power to a multiple of $Q$ and use the kernel
inclusion for the corresponding power of $w$.
This proves the last assertion, also coefficient
by coefficient for a direct sum.
\end{proof}

\subsection{Formal operators of degree zero}\label{c09:operators}

\sectionopening{In this subsection, we attach to a formal section $\phi$
with markings of $\mathcal L_g\otimes_{k_0}U$ and a denominator $c$ a
formal section $\Psi_c(\phi)$ of $\widetilde{\mathcal W}$ of degree zero
(Theorem~\ref{thm:formaloperator}), using
Lemmas~\ref{lem:sheetrestriction}, \ref{lem:froblift}
and~\ref{lem:rootagree}, and extend its characterizing property
(Lemma~\ref{c09:lem-testext}).}

Fix $g$ and $0\ne c\in A_{g+\delta}$. Let $\phi$
be a formal section with markings for
$\mathcal L_g\otimes_{k_0} U$. In particular, for
each $x,\gamma$ and each coherent $\mathcal J$
supported in the sense $V(\mathcal J)\subseteq Z$,
reduction at $x$ modulo $\mathcal J^{[Q]}$ makes
sense. Use an order $n$ with
$\mathcal I^n\subseteq\mathcal J^{[Q]}$ in the
compatible family. For $s\in A_a$ and a sequence
\[
                v_e\in A_{g+Q_e a}\otimes_{k_0}U
\]
write $\ell(v_e)$ for the polynomial of length
one given by its coefficients in the chosen basis
of $U$, and put
\[
                  z(s,v)=\frac{(\ell(v_e))_e}{c}
                            \in\mathcal W_a .
\]
The degree formula follows from
$\deg c=g+\delta$ in \eqref{eq:wordfraction}.
Say that the data represent $\phi$ at
$(x,\gamma)$ modulo $\mathcal J$ if for all
sufficiently large $e$ one has
\begin{equation}\label{eq:rootrepresent}
               v_e=s^{Q_e}\phi(x,\,\cdot\,,\gamma)
                       \pmod{\mathcal J^{[Q_e]}_x}.
\end{equation}
The unspecified order on the right is any order
as just described. Sections and their values here
are in the corresponding twists. Here $s(x)=0$ is allowed.

\begin{lemma}\label{lem:rootagree}
If two sets of data $(s,v),(s',v')$ represent
the same $\phi$ at $(x,\gamma)$ modulo $\mathcal J$,
then
\[
              s' z(s,v)-s z(s',v')=0
       \quad\text{in }
         \big((\widetilde{\mathcal W}/\mathcal J\widetilde{\mathcal W})
                    \otimes\mathcal L_{a+a'}\big)_x ,
\]
where the twist applies to the whole quotient.

More generally, fix $b\in\Gamma$ and generators $b_i\in A_{d_i}$
of $\mathcal J$ as in Lemma~\ref{lem:froblift}. There are an
integer $N$ and a finite list in $A_{Nh-b}$ with the following
property. At each $x\in X$ one can choose a listed $d$ with
$d(x)\ne0$ such that for every presentation
$z=(F_e)_e/c_0\in\mathcal W_b$ as in \eqref{eq:wordfraction},
\[
 \left.
 \begin{gathered}
  \text{For all sufficiently large }e\text{ and all words }w,\\
  [w]F_e\equiv0\pmod{\mathcal J_x^{[Q_e]}}
 \end{gathered}
 \right\}
 \quad\Longrightarrow\quad
 \iota(d)z\in\sum_i\iota(b_i)\mathcal W_{Nh-d_i}.
\]
The congruence is in the stalk of the corresponding line bundle.
\end{lemma}

\begin{proof}
\proofstep{Choosing the multiplier}
Use the finite list of $t\in A_{uh}$ in Lemma~\ref{lem:froblift}.
For all sufficiently large $N$ the bundles
$\mathcal L_{(N-u)h-b}$ for this list are generated by finitely
many sections, by the coordinate extension argument in
Lemma~\ref{lem:changebound}. Fix one such $N\ge N_*$,
where $N_*$ is the threshold independent of the offset in
Lemma~\ref{lem:froblift}. For each $t$ include the products
$rt$ with the chosen generators $r$ of this bundle. At $x$
take a $t$ having the multiplier property there and then an
$r$ nonvanishing there. This fixes $d=rt$ before $z$ is given.

\proofstep{From germs to a homogeneous ideal}
For a word of length $j$ put $g_j=\deg c_0-j\delta$ and
$Q=Q_e$. The coefficient $[w]F_e$ lies in $A_{g_j+Qb}$.
Its reduction modulo $\mathcal J^{[Q]}$ vanishes at $x$ by
hypothesis for all large $e$, uniformly over the words.
Multiplication by $t^Q$ kills this reduction globally. Hence
\[
 d^Q[w]F_e\in H^0(X,\mathcal J^{[Q]}\mathcal L_{g_j+QNh})
             =\sum_i b_i^Q A_{g_j+QNh-Qd_i}
\]
once $Q\ge Q_0(g_j)$, by the second surjection in
Lemma~\ref{lem:froblift}. Only finitely many lengths occur
in the presentation. Take the maximum threshold over them,
which may depend on the presentation. No bound on the union
of the word supports is needed. By \eqref{eq:wordcentral}
the numerator of $\iota(d)z$ over $c_0$ is $d^Q F_e$ at
level $e$. Apply \eqref{eq:wordideal} and project to degree
$Nh$ to obtain the asserted membership. For the empty list
of generators this just says the numerator is eventually zero.

\proofstep{Comparison}
Take $b=a+a'$ and
$z=\iota(s')z(s,v)-\iota(s)z(s',v')$. Over the common
denominator $c$ the numerator is
$\ell((s')^Q v_e-s^Q v'_e)$. Its coefficients satisfy the
congruence because both terms reduce to
$(ss')^Q\phi(x,\,\cdot\,,\gamma)$ by \eqref{eq:rootrepresent},
using the same sufficiently high order at each $e$.
The membership just proved gives a zero germ for $dz$ modulo
$\mathcal J$ in twist $\mathcal L_{Nh}$, since the local
equations $b_i$ generate $\mathcal J$. Here the central
action is ordinary scalar multiplication on the associated
sheaf, by the chart identification of Lemma~\ref{c09:lem-strong}(c).
Multiplication by $d$ identifies the two twists at $x$ because
$d(x)\ne0$. This proves the comparison without dividing by
$s$, $s'$ or $c$ at $x$.
\end{proof}

\begin{theorem}\label{thm:formaloperator}
Assume \eqref{eq:sheet}. There is a unique formal
section with markings $\Psi_c(\phi)$ of
$\widetilde{\mathcal W}$ in degree zero such that
for any representing data as in
\eqref{eq:rootrepresent}, at every order $n$,
\begin{equation}\label{eq:universalformal}
           s\,\Psi_c(\phi)(x,n,\gamma)
              = z(s,v)\pmod{(\mathcal J+\mathcal I^n)_x}
\end{equation}
in the stalk with twist $\mathcal L_a$. The assignment
commutes with simultaneous left translations of
the markings. For each fixed $\mathcal J$ as above there is one
$N_0$ such that for every $N\ge N_0$, every $s\in A_{Nh}$,
every $\phi$ and every marking of $V(\mathcal J)$ as a sheet,
one sequence $(v_e)$ works simultaneously at all points of
that marked sheet in \eqref{eq:rootrepresent}, for every $e$.
For fixed $n$ the threshold can also be taken uniformly over
the ideals of \eqref{eq:sheetsupported} with $b=qn$ and $S$
the union of the components through the chosen point.
\end{theorem}

\begin{proof}
\proofstep{Common representatives} We first prove the last claim. For each $e$ use
Lemma~\ref{lem:sheetrestriction} with
$\mathcal J^{[Q_e]}$. Its zero set is unchanged
and the sheaf with fibre $U$ tensored by a line
bundle is flat. Multiply the resulting section by
$s^{Q_e}$ and lift to $v_e$ by the first surjection
of Lemma~\ref{lem:froblift}. That lemma gives one
threshold for $N$ independent of $e,\phi,s$ and the marking.
The lifts themselves may depend on these data. For fixed $n$
there are only finitely many possible unions of components
of the Noetherian space $Z$, hence only finitely many reduced
ideals $\mathcal K$ and ideals $\mathcal I^n+\mathcal K^{qn}$.
Take the maximum of their thresholds.
Each lift is a finite sum in the chosen basis of
$U$, which is enough for \eqref{eq:wordfraction}.

\proofstep{Definition of the value} For fixed $y,n,\gamma$ take the sheet in
\eqref{eq:sheet} and the ideal $\mathcal J_0$
of \eqref{eq:sheetsupported}. Use the construction
just made with $s_0$ a sufficiently high power of
a coordinate nonvanishing at $y$. Define the value
at $y,n,\gamma$ to be
\[
                     z(s_0,v^0)/s_0
             \quad\text{modulo }\mathcal I_y^n .
\]
This is a local fraction in degree zero. Its
denominator here acts by the central map
\eqref{eq:wordcentral}. The form $c$ in the
definition of $z$ occurs as the fixed denominator
of a sequence. No assumption $c(y)\ne0$ is needed.

\proofstep{Proof of \eqref{eq:universalformal}} To verify \eqref{eq:universalformal} at $y$ for
any other representing data, use
Lemma~\ref{lem:rootagree} with ideal
$\mathcal J+\mathcal J_0$. Both reductions are
valid because increasing an ideal increases
its Frobenius powers. The stalk of the sum is
$\mathcal J_y+\mathcal I_y^n$. In this quotient we have
\[
 s_0 z(s,v)=s z(s_0,v^0)
           =s_0 s\,\Psi_c(\phi)(y,n,\gamma).
\]
Since $s_0$ trivializes its line bundle at $y$, cancellation
gives the claimed identity even when $s(y)=0$. In particular it
fixes the value uniquely by using the original
data $(s_0,v^0)$ with $\mathcal J_0$. Any other construction
also satisfies this identity for the original data and
therefore gives the same value.

\proofstep{Compatibility and equivariance} For $x\preceq y$ in $Z$ and $m\le n$ the same
$(s_0,v^0)$ represent $\phi$ at
$(x,\gamma m_{xy}^{-1})$ modulo $\mathcal J_0$.
Now $(\mathcal J_0)_x=\mathcal I_x^n\subseteq
\mathcal I_x^m$ and $s_0$ remains nonvanishing.
Apply the identity already proved at $x,m$ to
show the compatibility of the values under
generization and change of order. Indeed both values
at $x$ modulo $\mathcal I_x^m$ are represented by the
same fraction $z(s_0,v^0)/s_0$. Thus they form a formal
section with markings. For $\eta\in G$ the action
$(\eta\phi)(x,n,\gamma)=\phi(x,n,\eta^{-1}\gamma)$
respects transport since left and right multiplication
commute. The representing equations transform by this
same substitution, so uniqueness gives equivariance.
\end{proof}

\begin{lemma}\label{c09:lem-testext}
Let $\mathcal H$ be a coherent ideal and $F_e$ as in
\eqref{eq:wordfraction} for degree $a$, with denominator $c$. Assume that
there are positive integers $m_e$ with $m_e/Q_e\to\infty$
such that for every sufficiently large $e$
\[
  F_e\equiv s^{Q_e}\ell(\phi(x,m_e,\gamma))
  \pmod{\mathcal H_x^{[Q_e]}+\mathcal I_x^{m_e}}
\]
simultaneously for all word coefficients, using any lifts on
the right. Then \eqref{eq:universalformal} holds with
$z=(F_e)/c$ modulo $\mathcal H_x+\mathcal I_x^n$ for all $n$.
In particular it suffices to have the congruence for every
order at each sufficiently large $e$.
\end{lemma}
Here $\ell$ inserts the generators, so coefficients
of words of length $\ne1$ are compared with $0$.
\begin{proof}
Fix $n$ and put $\mathcal J=\mathcal H+\mathcal I^n$.
Choose $r\ge1$ generators of $\mathcal I_x$, allowing zero
generators. For $Q=Q_e$ we have
\[
  \mathcal I_x^{(n-1)Q+r(Q-1)+1}
       \subseteq(\mathcal I_x^n)^{[Q]}
       \subseteq\mathcal J_x^{[Q]}.
\]
Indeed a monomial of the indicated degree in these generators
has exponents $\alpha_i$ with $\sum_i\lfloor\alpha_i/Q\rfloor
\ge n$, since the remainders sum to at most $r(Q-1)$.
It is therefore divisible by the $Q$-th power of a monomial
of degree $n$. For this fixed $n$ it suffices that $m_e$
eventually reach the displayed exponent.

Take $(s_0,v^0)$ from the construction at $(x,n,\gamma)$.
Since $(\mathcal J_0)_x=\mathcal I_x^n$, both comparisons
reduce modulo $\mathcal J_x^{[Q]}$ using the same germ at
order $m_e$ for all large $e$. Hence every coefficient of
\[
                   s_0^Q F_e-s^Q\ell(v_e^0)
\]
vanishes in that quotient. This is the numerator over $c$
of $\iota(s_0)z-\iota(s)z(s_0,v^0)$. The general assertion
of Lemma~\ref{lem:rootagree} kills the germ of this difference
modulo $\mathcal J_x$, after cancellation of its auxiliary
multiplier. Dividing by $s_0$ at $x$ gives the result.
\end{proof}

\paragraph{Why a fixed order does not suffice.}
Take $X=\mathbf P^1$, $x=[0:1]$, $\mathcal I=(X_0)$,
$\mathcal H=0$, trivial markings, $\phi=0$, and the usual
integer grading with $g=\delta=0$, $c=1$, $s=X_1$.
Use the empty word with coefficient
$F_e=X_0^e X_1^{Q_e-e}$. For each fixed $m$ the congruence
modulo $\mathcal I_x^m$ holds once $e\ge m$. Nevertheless
$z=(F_e)/1$ has nonzero germ modulo $\mathcal I$.
Indeed vanishing would give a homogeneous $t$ nonzero at $x$
with $\iota(t)z\in\iota(X_0)\mathcal W$. To see this,
trivialize the degree of $z$ by $X_1$ on its chart and take
the graded quotient by $\iota(X_0)$. A function nonzero at
$x$ would annihilate the resulting class on the chart.
Write that function as a form divided by a power of $X_1$
and clear further powers of $X_1$ in the localization to
obtain $t$. Lemma~\ref{c09:lem-solve}(c) would then give a
fixed nonzero homogeneous $d$ such that
$X_0^{Q_e}$ divides $d\,t^{Q_e}F_e$ for all large $e$.
The exponent of $X_0$ in this product is
$\operatorname{ord}_{X_0}(d)+e<Q_e$ eventually, a contradiction.

Thus a family of twisted formal sections indexed by
measurable sets and equivariant under a group action
supplies a family of degree-zero formal operators
with the same equivariance. Projection identities
on an actual module require data on the
action of the generators; they do not follow from
equivariance alone.

\section{The action on a limit of section spaces}\label{sec:levelaction}

\sectionopening{In this section, we treat two issues in applying
Theorem~\ref{thm:formaloperator}: ordinary multiplication by a fixed
denominator must be an isomorphism between two families in the limit,
and the generators must give prescribed endomorphisms on the formal
neighborhoods. We pass bounded families to an ultralimit
(Subsection~\ref{c09:limit}, Lemma~\ref{lem:boundeddiagrams}), give a
criterion for an action of $\mathfrak B$ and for the second property
(Subsection~\ref{c09:criterion}, Propositions~\ref{prop:levelaction}
and~\ref{prop:evalgerm}), prove a growth estimate
(Subsection~\ref{c09:estimate}, Lemma~\ref{lem:degreeestimate}) and
construct section spaces with the first property
(Subsection~\ref{c09:seed}, Theorem~\ref{thm:seedaction}). We use
Sections~\ref{sec:wordop} and~\ref{sec:formalop}.}

\subsection{Passing finite diagrams to the limit}\label{c09:limit}

\sectionopening{In this subsection, we define the ultralimit functor
$\lim_{\mathcal U}$ on families of bounded length and its behaviour on
ranks (Lemma~\ref{lem:boundeddiagrams}), using
Section~\ref{sec:diagrams}.}

Use a free ultrafilter $\mathcal U$ on the nonnegative
integers. Take $k_0$-linear abelian categories
$\mathcal D_e$ equipped with additive nonnegative
real lengths and exact $k_0$-linear functors preserving
length into a common $\mathcal A$ of
Section~\ref{sec:diagrams}, with coefficient field
containing $k_0$. We use the category after one further
limit in Proposition~\ref{prop:fieldlimits}, denoted by
$\mathcal A_\infty$. The particular existence result
for these categories in that proposition retains
its dependence on Theorem~\textup{(X)} of Section~\ref{sec:shortwords}.
Write $\ell$ for length and $\operatorname{rk}$ for
the length of an image.

\begin{lemma}\label{lem:boundeddiagrams}
Families $(V_e)$ of length bounded on a member of $\mathcal U$
and componentwise
maps admit an additive $k_0$-linear exact functor
$\lim_{\mathcal U}$
into $\mathcal A_\infty$ with
\[
      \operatorname{rk}(\lim_{\mathcal U} u_e)
                  =\lim_{\mathcal U}\operatorname{rk} u_e .
\]
In particular, for families $(u_e),(u'_e)$ with the same sources and
targets, $\lim_{\mathcal U}u_e=\lim_{\mathcal U}u'_e$ if and only if
$\lim_{\mathcal U}\operatorname{rk}(u_e-u'_e)=0$, and
$\lim_{\mathcal U}u_e$ is invertible if and only if
\[
          \lim_{\mathcal U}
        \big(\ell(\ker u_e)+\ell(\operatorname{coker}u_e)\big)=0 .
\]
A pair $U_e\xrightarrow{u_e} V_e\xrightarrow{v_e} W_e$
becomes exact at the middle object if and only if
\[
 \lim_{\mathcal U}\operatorname{rk}(v_eu_e)=0,\qquad
 \lim_{\mathcal U}\big(\ell(V_e)-\operatorname{rk}u_e
                             -\operatorname{rk}v_e\big)=0.
\]
The pairs need not be complexes at the individual indices.
\end{lemma}

\begin{proof}
\proofstep{Objects} The full subcategory of these families
in the product is abelian. Additivity and nonnegativity
of length give closure under subobjects and quotients, and for
finite sums we intersect the finitely many sets giving bounds.
For each family choose such a set and a positive integer $m$
bounding its lengths there. Apply the given functors and embed
the resulting objects on this set in $H^m$ by
Lemma~\ref{lem:rankcomparison}, since $\delta(H^m)=m$.
Use the zero subspace elsewhere. Lemma~\ref{lem:limitingfamilies}
gives a limiting subspace of $H_\infty^m$ of length
$\lim_{\mathcal U}\ell(V_e)$. Representatives agreeing on
a member of $\mathcal U$ have distance tending to zero
along $\mathcal U$, hence give the same subspace.

\proofstep{Graphs} For $u=(u_e)$ use the transported graph
on the intersection of the two chosen sets and the graph
of the zero map between the chosen subspaces elsewhere.
The first projection of the limiting relation has image the
whole limiting source and kernel zero. Indeed the image is
a projection and the kernel is obtained by imposing first
coordinate zero, both operations of
Lemma~\ref{lem:limitingfamilies}. This defines a map with
graph in the family. The second projection gives its image,
hence the rank formula since the given exact functors
preserve images and lengths.

For any finite diagram work on the intersection of all its
chosen sets, since replacing arrows by zero elsewhere may
disrupt composition. Identities have diagonal graphs.
Writing $\Gamma_u$ for a graph, we have
\[
 \begin{aligned}
 (x,z)\in\Gamma_{vu}
   &\iff \exists y\ \big((x,y)\in\Gamma_u,\ (y,z)\in\Gamma_v\big),\\
 (x,z)\in\Gamma_{u+u'}
   &\iff \exists y,y'\ \big((x,y)\in\Gamma_u,\
         (x,y')\in\Gamma_{u'},\ z=y+y'\big).
 \end{aligned}
\]
These finite systems pass to the limit by the same lemma.
Multiplication by an element of $k_0$ uses composition with
the constant graph of its specified coefficient action on
the target power, restricted to the target subspace, by
Proposition~\ref{prop:fieldlimits}. Thus we obtain a
$k_0$-linear additive functor. With the initial functors fixed,
the transported identities between two choices of sets and
embeddings give a natural isomorphism, since the inverse and
naturality equations hold on the corresponding intersections.

\proofstep{Detection and exactness} By
Lemma~\ref{c06b:lem-abelian} in $\mathcal A_\infty$ a map
vanishes exactly when its rank is zero. Apply this to the
difference of two maps and to the composite of the pair.
Once the limiting composite is zero, the image of
the first limiting map lies in the kernel of the second.
The kernel modulo this image has length equal by additivity
to the second limit in the pair criterion. Positivity
therefore proves that criterion. Coordinatewise exact pairs
satisfy both conditions, proving exactness of the functor.
Finally, for $u_e:V_e\to V'_e$ at each index,
\[
 \ell(\ker u_e)+\ell(\operatorname{coker}u_e)
   =\ell(V_e)+\ell(V'_e)-2\operatorname{rk}u_e .
\]
Passing to the limit gives the same formula for the limiting
map, where the left side vanishes precisely for an isomorphism.
\end{proof}

We may also take the associated right modules by
Section~\ref{sec:largelength}, with the ring now
$\operatorname{End}_{\mathcal A_\infty}(H_\infty)$.
The passage to these modules preserves all finite
exact sequences. Below we first pass degree by
degree and then form localizations, or directed
unions, in ordinary modules. No assertion that an
infinite direct sum commutes with the limit is used.

\subsection{A criterion for an action}\label{c09:criterion}

\sectionopening{In this subsection, we give conditions on levelwise
evaluations under which the ultralimit carries a graded
$\mathfrak B$-action (Proposition~\ref{prop:levelaction}), and a criterion
for the pullback of $\Psi_c(\phi)$ to act by a prescribed endomorphism
(Proposition~\ref{prop:evalgerm}), using
Lemma~\ref{lem:boundeddiagrams} and Theorem~\ref{thm:formaloperator}.}

Let $f:T\to X$ have a presentation as in
Section~\ref{sec:wordop} with degree map
$\iota:\Gamma\to\Gamma_T$ and pullback
$f^*:A\to A_T$. Use $\mathfrak B=A_T\otimes_A\mathcal W$
with the grading in which $\mathcal W_a$ contributes
$\iota a$. Put $\mathcal P=A\otimes_{k_0}
\bigoplus_{j\ge0} U^{\otimes j}$, with word
multiplication and $U$ in degree $\delta$.
At level $e$ let $M_e(g,b)$ be objects of
$\mathcal D_e$, for $g\in\Gamma$, $b\in\Gamma_T$,
with lengths bounded in $e$ for every fixed pair.
Use an ordinary graded action $D_e$ of $A_T$ in
the $b$ variable, and additive evaluations
\begin{equation}\label{eq:levelP}
 \begin{split}
   F\in\mathcal P_{Q_e a+l}
       &\ \longmapsto\ P_e(a,l;F),\\
   P_e(a,l;F)&:M_e(g,b)\longrightarrow
                           M_e(g+l,b+\iota a).
 \end{split}
\end{equation}
We omit the starting indices on an operator when
its argument determines them. Require unit and
multiplication in the form
\[
      P_e(0,0;1)=1,\qquad
      P_e(a,l;F)P_e(a',l';F')
            =P_e(a+a',l+l';FF'),
\]
and commutation with $D_e$. Require also
\begin{equation}\label{eq:levelcentral}
      P_e(a,0;x^{Q_e})=D_e(f^*x)\qquad(x\in A_a).
\end{equation}
The pair $(a,l)$ is part of the data of an
evaluation. The total degree alone need not
determine the target.

For $0\ne c\in A_l$ write $R_e(c)=P_e(0,l;c)$.
Impose the following condition, just on the maps
starting with $g=0$, for every $b$ and every such $c$.
\begin{equation}\label{eq:levelroot}
       \ell(\ker R_e(c))+\ell(\operatorname{coker}R_e(c))
                 \ \longrightarrow_{\mathcal U}\ 0.
\end{equation}
Here and below the action of $k_0$ in $D_e$ is
the given scalar action.

\begin{proposition}\label{prop:levelaction}
There is a unique graded $\mathfrak B$-action on
\[
                   M_b=\lim_{\mathcal U} M_e(0,b)
\]
extending the limiting action $D$ of $A_T$ and
satisfying, for $z=(F_e)/c\in\mathcal W_a$,
\begin{equation}\label{eq:leveldef}
              R(c) z =\lim_{\mathcal U}P_e(a,\deg c;F_e)
                    \quad\text{on }M_b ,
\end{equation}
where $R(c)$ on the left is the limit on $M_{b+\iota a}$.
Families of maps respecting the two actions at
every level and in every degree induce module maps.
\end{proposition}

\begin{proof}
\proofstep{Division at auxiliary degree zero}
Write $M_{g,b}=\lim_{\mathcal U}M_e(g,b)$, so $M_{0,b}=M_b$.
For $z=(F_e)/c$ of degree $a$ set $l=\deg c$, $\alpha=\iota a$,
and denote the limiting evaluations with starting indices $g,b$ by
\[
 P_{g,b}(F):M_{g,b}\to M_{g+l,b+\alpha},\qquad
 R_{g,b}(c):M_{g,b}\to M_{g+l,b}.
\]
Here $F$ carries the pair $(a,l)$ and $c$ the pair $(0,l)$.
All object indices are fixed as $e$ varies.
By Lemma~\ref{lem:boundeddiagrams} and \eqref{eq:levelroot},
$R_{0,b+\alpha}(c)$ is invertible. Thus the only possible operator is
\[
 Z_b(z)=R_{0,b+\alpha}(c)^{-1}P_{0,b}(F).
\]
For any nonzero homogeneous $d$ the multiplication law gives
\[
 R_{0,b+\alpha}(dc)Z_b(z)
 =R_{l,b+\alpha}(d)P_{0,b}(F)=P_{0,b}(dF).
\]
For another presentation $(G_e)/d$ of the same element in
$\mathcal W_a$ the two candidates have the same composite with
$R_{0,b+\alpha}(dc)$, since $dF_e=cG_e$ eventually by
\eqref{eq:wordfraction} and every cofinite set belongs to $\mathcal U$.
Cancelling proves independence. For two elements of the same degree,
the same expansion puts both over the product denominator.
Additivity of the evaluations then gives additivity of $Z_b$.

\proofstep{Order of multiplication}
Take $z'=(G_e)/d$ of degree $a'$ and put $h=\deg d$,
$\beta=\iota a'$, $B=b+\beta+\alpha$. Then
\[
\begin{aligned}
 R_{0,B}(cd)Z_{b+\beta}(z)Z_b(z')
 &=R_{l,B}(d)P_{0,b+\beta}(F)Z_b(z')\\
 &=P_{h,b+\beta}(F)R_{0,b+\beta}(d)Z_b(z')\\
 &=P_{h,b+\beta}(F)P_{0,b}(G)=P_{0,b}(FG).
\end{aligned}
\]
The second line uses centrality of $d$ in $\mathcal P$.
The last evaluation carries $(a+a',l+h)$ with words in the
order $F_eG_e$. Cancelling $R_{0,B}(cd)$ proves multiplicativity
without inverting any map starting in nonzero auxiliary degree.
The unit acts by the identity by the unit law.

\proofstep{Balancing and maps}
For $y\in (A_T)_t$ write $D_{g,b}(y)$ for its limiting action.
With $C=b+\alpha+t$ we have
\[
 R_{0,C}(c)D_{0,b+\alpha}(y)Z_b(z)
 =D_{l,b+\alpha}(y)P_{0,b}(F)
 =P_{0,b+t}(F)D_{0,b}(y).
\]
Cancellation gives commutation. Denote the central map
\eqref{eq:wordcentral} by $j$. For $x\in A_r$ the denominator
of $j(x)$ is $1$, so \eqref{eq:levelcentral} gives
$Z_b(j(x))=D_{0,b}(f^*x)$. In particular the numerator for
$\lambda\in k_0$ is $\lambda^{Q_e}$ and the resulting operator
is multiplication by $\lambda$. Thus assigning to $y\otimes z$
the operator $D_{0,b+\alpha}(y)Z_b(z)$ gives the same action
for $yf^*x\otimes z$ and $y\otimes j(x)z$. This proves balancing.
Commutation and the two multiplication laws make this a graded
action, unique since the pure tensors generate additively.

Finally let $S_{g,b}$ be the limits of the given intertwining maps
and use primes for the target system. Then
\[
 R'_{0,b+\alpha}(c)S_{0,b+\alpha}Z_b(z)
 =S_{l,b+\alpha}P_{0,b}(F)=P'_{0,b}(F)S_{0,b}.
\]
Cancelling gives intertwining for $z$, and that for $y$ follows
directly by passage to the limit.
\end{proof}

\begin{proposition}\label{prop:evalgerm}
Keep the data of Theorem~\ref{thm:formaloperator}
and Proposition~\ref{prop:levelaction}. Fix $y\in T$,
$x=f(y)\in Z$, a marking $\gamma$ at $x$ and a sheet
containing the generizations of $x$ in $Z$ with
the prescribed markings. Let $\mathcal J$ be a coherent
ideal with zero set contained in that sheet. Suppose
$\pi_e$ are degree-zero endomorphisms of $M_e(0,*)$
commuting with $D_e$. Suppose there is a homogeneous form
$t\in (A_T)_\tau$ nonvanishing at $y$ with the following
property. For every sufficiently large $N$ and
every $s\in A_a$, $a=Nh$, if $v_e$ represents
$s^{Q_e}\phi$ at all marked points of $V(\mathcal J)$ modulo $\mathcal J^{[Q_e]}$
at each level, then on each $M_e(0,b)$
\begin{equation}\label{eq:leveltest}
 D_e(t) P_e(a,\deg c;\ell(v_e))
       =D_e(t)R_e(c)D_e(f^*s)\pi_e
\end{equation}
up to an error of rank tending to zero along
$\mathcal U$ for fixed $N,s,(v_e),b$. Here $\ell(v_e)$
denotes the polynomial of length one, as in
\eqref{eq:rootrepresent}. Then the pullback of
$\Psi_c(\phi)$ acts at $(y,\gamma)$ by the germ of
$\pi=\lim_{\mathcal U}\pi_e$ on $\widetilde M$
modulo $(f^*\mathcal I)^n$ for every $n\ge1$.
\end{proposition}

\begin{proof}
\proofstep{A common lift for two ideals}
Fix $n\ge1$. The given sheet is closed and contains the generic
points of the components of $Z$ through $x$, hence their union.
Use \eqref{eq:sheetsupported} on that union to obtain
$\mathcal J_0$ with $(\mathcal J_0)_x=\mathcal I_x^n$.
Then $\mathcal J'=\mathcal J\cap\mathcal J_0$ satisfies
\[
 V(\mathcal J')=V(\mathcal J)\cup V(\mathcal J_0),\qquad
 \mathcal J'_x\subseteq\mathcal I_x^n .
\]
Both closed sets inherit the same markings on their overlap.
Choose $N$ large enough for the hypothesis and for
Theorem~\ref{thm:formaloperator} with $\mathcal J'$.
Take $s\in A_{Nh}$ nonvanishing at $x$, for instance the
$N$-th power of a coordinate nonvanishing there.
That theorem gives a single sequence $v_e$ representing
$s^{Q_e}\phi$ on the marked union modulo
$(\mathcal J')^{[Q_e]}$ for every $e$. Restricting to
$V(\mathcal J)$ shows that $(v_e)$ satisfies the premise of
\eqref{eq:leveltest}, since
$(\mathcal J')^{[Q_e]}\subseteq\mathcal J^{[Q_e]}$.

\proofstep{Cancellation in the limit}
Put $z=z(s,v)$, $l=\deg c$, $\alpha=\iota a$.
Keep this sequence for every $b$. In the notation of the
preceding proof, Lemma~\ref{lem:boundeddiagrams} gives, for
each fixed $b$,
\[
 D_{l,b+\alpha}(t)P_{0,b}(\ell(v))
 =D_{l,b+\alpha}(t)R_{0,b+\alpha}(c)D_{0,b}(f^*s)\pi_b .
\]
By \eqref{eq:leveldef}, $P_{0,b}(\ell(v))=R_{0,b+\alpha}(c)Z_b(z)$.
Commuting $D(t)$ past $R(c)$ on both sides leaves the common
left factor $R_{0,b+\alpha+\tau}(c)$, invertible by
\eqref{eq:levelroot} and Lemma~\ref{lem:boundeddiagrams}.
Thus
\[
 D_{0,b+\alpha}(t)Z_b(z)
 = D_{0,b+\alpha}(t)D_{0,b}(f^*s)\pi_b .
\]
These equalities in all degrees give equality on the graded module.

\proofstep{Reduction at the marked stalk}
The stalk calculation in the proof of Proposition~\ref{prop:operatorpull}
identifies $\widetilde{\mathfrak B}_y$ with
$\cO_{T,y}\otimes_{\cO_{X,x}}\widetilde{\mathcal W}_x$.
Localizing the action and taking degree zero gives its action on
$\widetilde M_y$, with homogeneous operators interpreted using
the corresponding twists by Lemma~\ref{c09:lem-strong}(c).
By \eqref{eq:universalformal} and the inclusion at $x$ above,
$z$ agrees with $s\Psi_c(\phi)(x,n,\gamma)$ modulo $\mathcal I_x^n$.
This equality pulls back modulo
$\mathcal I_x^n\cO_{T,y}=(\mathcal I_x\cO_{T,y})^n$ by right
exactness of tensor product. The scalar ideal is central, and
$\pi$ is $A_T$-linear, so the actions descend to the same
quotient of $\widetilde M_y$. There the graded identity just proved
says that the pulled-back operator and $\pi$ agree after
multiplication by $t f^*s$. Both factors trivialize their twists
at $y$, proving equality. The condition $c(x)\ne0$ is not required.
\end{proof}

The order of choices in \eqref{eq:leveltest}
allows the sequence of lifts to depend on the order
of thickening. No single threshold in $e$ is needed
for all degrees $b$. The endomorphisms $\pi_e$ need
not commute with the generators.

\subsection{An estimate for ordinary multiplication}\label{c09:estimate}

\sectionopening{In this subsection, we bound the growth of sections of a
coherent sheaf and the cokernel of multiplication by a form
(Lemma~\ref{lem:degreeestimate}). It gives \eqref{eq:levelroot} in
Subsection~\ref{c09:seed}.}

\begin{lemma}\label{lem:degreeestimate}
For a coherent sheaf $\mathcal F$ supported in
dimension at most $r\ge0$ on $X$ and a line
bundle $\mathcal L$,
\[
          h^0(X,\mathcal F\otimes\mathcal L^q)
                          =O_{\mathcal F,\mathcal L}((q+1)^r)
                                  \qquad(q\ge0).
\]
For $0\ne c\in A_l$, multiplication
$c:A_{q b+g}\to A_{q b+g+l}$ is injective and
\[
  \dim_{k_0}\operatorname{coker}(c:A_{qb+g}\to A_{qb+g+l})
     =O_{b,g,c}((q+1)^{d-1})\qquad(d\ge1);
\]
for $d=0$ it is an isomorphism.
\end{lemma}

\begin{proof}
\proofstep{Avoiding a finite set over the ground field}
Suppose $\mathcal F\ne0$. For a line bundle $\mathcal D$
take a finite affine cover trivializing both $\mathcal D$ and
$\cO_X(1)$. On each chart take a prime filtration of the
module of $\mathcal F$ as in the proof of
Lemma~\ref{lem:sheetrestriction}. Record the corresponding
points and the generic points of the components of the support.
A section of $\mathcal D(a)$ nonvanishing at all recorded
points acts injectively on $\mathcal F$. Indeed in the chosen
bases it multiplies each prime factor by a nonzero element
of a domain, and injectivity follows up the filtration.

Such a section exists for every sufficiently large $a$,
even over a finite field. Retain those recorded points $x_i$
having no proper specialization in the list. For each $i$
take a section of some $\mathcal D(a_i)$ nonvanishing at $x_i$,
using the generation by twists in the proof of
Lemma~\ref{lem:changebound}. For every $j\ne i$ choose a
homogeneous polynomial vanishing at $x_j$ and nonvanishing
at $x_i$, possible since the homogeneous primes are incomparable.
Multiply the section by their product and then by a power of
a coordinate nonvanishing at $x_i$ to reach twist $a$.
For $a$ large enough this works for all $i$. At each $x_i$
exactly one summand of the sum is nonzero. Its nonvanishing
locus being open, the sum avoids zero also at all the original
points, each of which specializes to a retained point.

\proofstep{Growth by induction on support dimension}
Choose one $a\ge1$ working for both $\mathcal D=\cO_X$ and
$\mathcal D=\mathcal L^{-1}$. The first section gives
\[
 0\longrightarrow\mathcal F\longrightarrow\mathcal F(a)
   \longrightarrow\mathcal G\longrightarrow0 .
\]
The support of $\mathcal G$ misses every component generic
point of the support of $\mathcal F$, so it has dimension
at most $r-1$. Put $H(q)=h^0(X,\mathcal F(aq))$.
All these dimensions are finite by
\cite[Proposition 30.19.1, \href{https://stacks.math.columbia.edu/tag/02O5}{02O5}]{Stacks}
in degree zero for the proper map from $X$ to the spectrum of
the field $k_0$. Twisting the sequence by $\cO_X(aq)$ gives
\[
 0\le H(q+1)-H(q)\le h^0(X,\mathcal G\otimes\cO_X(a)^q).
\]
For $r=0$ the sheaf $\mathcal G$ is zero. For $r\ge1$ the
induction hypothesis bounds the right side by $C(q+1)^{r-1}$.
Summing gives $H(q)=O((q+1)^r)$ in either case.
The second section raised to the $q$-th power injects
$\mathcal F\otimes\mathcal L^q$ into $\mathcal F(aq)$,
since locally it acts by the $q$-th power of an injective
multiplier. This proves the first assertion.

\proofstep{Multiplication by $c$}
The map $\mathcal L_g\xrightarrow{c}\mathcal L_{g+l}$ is
injective by integrality. Its cokernel $\mathcal C$ misses
the generic point. Tensoring with $\mathcal L_b^q$ and taking
sections gives an injection of the stated cokernel into
$H^0(X,\mathcal C\otimes\mathcal L_b^q)$. For $d\ge1$ apply
the first assertion with $r=d-1$. For $d=0$ the support
is empty, so the multiplication map is an isomorphism.
\end{proof}

\subsection{Section spaces with operator coefficients}\label{c09:seed}

\sectionopening{In this subsection, we construct levelwise spaces
$M_e(g,b)=A_{Q_eb+g}\otimes_eW_e$ satisfying the hypotheses of
Proposition~\ref{prop:levelaction}, compute the lengths of the limit and
prove its saturation and cohomology vanishing
(Theorem~\ref{thm:seedaction}), using Lemmas~\ref{lem:boundeddiagrams}
and~\ref{lem:degreeestimate} and Theorem~\ref{thm:unitsplit}.}

Take $T=X$ and $f$ the identity. For each $e$ let
$W_e\in\mathcal D_e$, let $C_e$ be a unital
$k_0$-algebra and suppose given a unital ring
homomorphism semilinear for inverse Frobenius
\[
        \rho_e:C_e\longrightarrow\operatorname{End}(W_e),
        \qquad
        \rho_e(\lambda)=\lambda^{1/Q_e}1_{W_e}
                    \qquad(\lambda\in k_0).
\]
Choose $k_0$-linear maps $\sigma_e:U\to A_\delta\otimes_{k_0} C_e$
and a constant $\nu\ge0$ with
$\ell(W_e)=\nu/Q_e^d$. Evaluation on the generators gives
a graded homomorphism
\[
      \widehat\sigma_e:\mathcal P\to A\otimes_{k_0}C_e
\]
with $\widehat\sigma_e(a)=a\otimes1$ for $a\in A$.
No commutation of different generators is imposed.
For a finite dimensional $k_0$-space $V$, write
$V\otimes_e W_e$ for the sum of copies of $W_e$
in a basis of $V$, with linear maps on $V$ acting
by their matrices with each entry raised to
$1/Q_e$. This is functorial and independent of bases
up to the indicated change of basis since $k_0$
is perfect.

\begin{theorem}\label{thm:seedaction}
The spaces
\[
         M_e(g,b)=A_{Q_e b+g}\otimes_e W_e
\]
satisfy the hypotheses of Proposition~\ref{prop:levelaction}
with multiplication on the first factor and evaluation
on the generators as below. For fixed $g,b,l$ and nonzero $c\in A_l$ the
quantity $\ell(\ker R_e(c))+\ell(\operatorname{coker}R_e(c))$ of \eqref{eq:levelroot}, even starting at
$M_e(g,b)$, is $O(Q_e^{-1})$ uniformly in $c$ of this degree.
For every $b$ one has
\begin{equation}\label{eq:seedlength}
         \ell(M_b)=\nu\lim_{\mathcal U}
                  \frac{h^0(X,\mathcal L_b^{Q_e})}{Q_e^d}.
\end{equation}
In the right module realization the resulting $M$
is saturated in all degrees, and for every $b$
with $\mathcal L_b$ ample,
\begin{align*}
   H^i(X,\widetilde M\otimes\mathcal L_b)&=0 &&(i>0),\\
   H^i(X,\widetilde M\otimes\mathcal L_{-b})&=0 &&(0\le i<d).
\end{align*}
In particular the stalks of $\widetilde M$ at
regular points are projective over the local rings
of $X$ after forgetting the right module action.
\end{theorem}

\begin{proof}
\proofstep{The action}
Fix $e$ and abbreviate $Q=Q_e$, $\theta(\lambda)=\lambda^{1/Q}$.
For a linear map $B:V\to V'$ between finite dimensional spaces
and $u\in\operatorname{End}(W_e)$ use the block matrix
\[
 (B\otimes_e u)_{ij}=\theta(B_{ij})u .
\]
Since $\theta$ is a field automorphism and scalar endomorphisms
are central, matrix multiplication gives
\[
 (B'\otimes_e u')(B\otimes_e u)=(B'B)\otimes_e(u'u).
\]
Thus basis changes give isomorphisms intertwining the formulas.
In particular $B\mapsto B\otimes_e 1_{W_e}$ is an additive
functor, exact because every short exact sequence of vector
spaces splits. Reducing $B$ by invertible row and column
operations to an identity block and zeros gives
\[
 \operatorname{rk}(B\otimes_e u)
 =\operatorname{rank}_{k_0}(B)\,\ell(\operatorname{im}u)
\]
by additivity of length on finite sums.

For $F$ as in \eqref{eq:levelP} write
$\widehat\sigma_e(F)=\sum_j v_j\otimes r_j$ with
$v_j\in A_{Qa+l}$. With $m_v$ denoting multiplication by $v$, set
\[
 P_e(a,l;F)=\sum_j m_{v_j}\otimes_e\rho_e(r_j),\qquad
 m_{v_j}: A_{Qb+g}\longrightarrow A_{Q(b+a)+g+l}.
\]
This gives the required shift $(g,b)\mapsto(g+l,b+a)$.
The formula is additive in each tensor factor, and multiplying
either factor by $\lambda$ multiplies the operator by
$\theta(\lambda)$, so the tensor relation holds. The unit acts
by the identity. In a product with a second evaluation having
terms $v'_k\otimes r'_k$, the composite has terms
$m_{v_jv'_k}\otimes_e\rho_e(r_jr'_k)$ by the matrix identity.
This proves the multiplication law with the indicated word order.

For $x\in A_a$ take $D_e(x)=m_{x^Q}\otimes_e 1_{W_e}$ with
shift $(g,b)\mapsto(g,b+a)$. The $Q$-power map is a ring
homomorphism and $\theta(\lambda^Q)=\lambda$, so this is an
ordinary $k_0$-linear action. Its operators commute with the
evaluations since multiplication by $x^Q$ commutes with every
$m_{v_j}$. The identity $\widehat\sigma_e(x^Q)=x^Q\otimes 1$
gives \eqref{eq:levelcentral}.

\proofstep{Lengths and \eqref{eq:levelroot}}
Additivity gives
\[
 \ell(M_e(g,b))=\frac{\nu}{Q^d}\dim_{k_0} A_{Qb+g}.
\]
This is bounded for fixed $g,b$ by Lemma~\ref{lem:degreeestimate}
with $\mathcal F=\mathcal L_g$ and $\mathcal L=\mathcal L_b$.
Taking the ultralimit at $g=0$ gives \eqref{eq:seedlength}
by Lemma~\ref{lem:boundeddiagrams} applied to identities.

For $0\ne c\in A_l$ the map $R_e(c)=m_c\otimes_e 1_{W_e}$
is a split injection since $m_c$ is an injection of vector spaces.
Consequently
\[
 \ell(\operatorname{coker}R_e(c))
 =\frac{\nu}{Q^d}
  \big(\dim_{k_0} A_{Qb+g+l}-\dim_{k_0} A_{Qb+g}\big).
\]
For $d\ge1$ Lemma~\ref{lem:degreeestimate} bounds this by
$O_{b,g,l}(\nu/Q)$, since one may apply the lemma to any
one nonzero form of degree $l$ and the displayed difference
is independent of the form. For $d=0$ the map is an isomorphism.
This proves \eqref{eq:levelroot} and completes the verification
of Proposition~\ref{prop:levelaction}'s hypotheses.

\proofstep{Saturation}
Fix $b\in\Gamma$. For each $r\ge1$ the embedding coordinates give
a sequence
\[
 0\longrightarrow M_b\xrightarrow{u_r}
 \bigoplus_i M_{b+rh}\xrightarrow{v_r}
 \bigoplus_{i<j} M_{b+2rh},\qquad
 \begin{aligned}
  u_r(m)_i&=x_i^r m,\\
  v_r(y)_{ij}&=x_i^r y_j-x_j^r y_i .
 \end{aligned}
\]
We prove exactness at the first two nonzero positions.
Before applying $\otimes_e W_e$ these maps at level $e$ come
from the corresponding sequence of line bundles starting at
$\mathcal L_{Q_e b}$, with $x_i^r$ replaced by
$s_i=x_i^{rQ_e}$ by the formula for $D_e$. On $U_k$ the section
$s_k$ trivializes its line bundle. Thus the first map is injective
there, and a tuple in the kernel of the second has
$y_i=s_i(y_k/s_k)$ for every $i$. The opens $U_k$ cover $X$.
Taking global sections preserves this kernel identification.
The resulting finite dimensional sequence stays exact at these
positions under the additive exact functor $\otimes_e W_e$.

For fixed $r$ only finitely many fixed degrees occur, with lengths
bounded in $e$ as proved above. Lemma~\ref{lem:boundeddiagrams}
therefore gives the asserted exactness in $\mathcal A_\infty$.
It persists in right modules since
$\operatorname{Hom}_{\mathcal A_\infty}(H_\infty,-)$ preserves
split exact sequences and every short exact sequence splits
by Lemma~\ref{c06b:lem-abelian}.

Now pass from $r$ to $r+1$ by the identity on $M_b$ and by
multiplication by $x_i$ and $x_i x_j$ on the respective summands.
These maps commute with the differentials, since in the last
position both terms acquire the same factor $x_i x_j$.
The direct limit remains exact at the first two positions:
an element mapping to zero in the limit already maps to zero
at some larger $r$, where exactness applies. The resulting
sequence is
\[
 0\longrightarrow M_b\longrightarrow
 \bigoplus_i (M[x_i^{-1}])_b\longrightarrow
 \bigoplus_{i<j}(M[(x_i x_j)^{-1}])_b .
\]
Indeed a component of index $r$ represents the fraction with
denominator $x_i^r$ or $(x_i x_j)^r$, respectively, and equality
of fractions is exactly equality at a common larger $r$.
The last arrow takes differences of restrictions, in the order
$j$ minus $i$. By Lemma~\ref{c09:lem-strong}(c) and the chart
identifications following it, its kernel is the space of global
sections of $\widetilde M\otimes\mathcal L_b$. The first map
sends $m$ to the restrictions of $m$ itself. Thus the canonical
section map is an isomorphism for every $b$, proving saturation
on $X$ by Lemma~\ref{c09:lem-satsections}.

\proofstep{Very ample twists}
Fix $\mathcal L_b$ ample and choose $a>0$ with $\mathcal L_{ab}$
very ample. By the generation argument in the proof of
Lemma~\ref{lem:changebound}, choose $r_0$ so that both
$\mathcal L_{\pm b+r_0h}$ are generated by global sections.
For $r>r_0$ positive and $j\ge1$ the bundles
\[
 \mathcal L_{\pm b+rjh}
 =\mathcal L_{\pm b+r_0h}\otimes\cO_X(rj-r_0)
\]
are very ample. Indeed the second factor gives a closed
embedding by the Veronese construction. Pairing it with
the morphism from generators of the first factor is still
a closed embedding, by closedness of the graph. Composing
with the Segre embedding gives the product sections.

\proofstep{Comparison at fixed $r$}
Fix such an $r$, an offset $g\in\Gamma$ and a sign
$\epsilon\in\{1,-1\}$. With $Q=Q_e$ use the resolution
of $\mathcal L_{g+\epsilon Qb}$ whose term in degree $j-1$ is
\[
 \mathcal K^{j-1}=
 \bigoplus_{|J|=j}
 \mathcal L_g\otimes\mathcal L_{\epsilon b+rjh}^{Q},
 \qquad 1\le j\le m+1 .
\]
The differential adjoins an index $i$ by multiplication by
$x_i^{rQ}$ with sign $(-1)^{|\{k\in J:k<i\}|}$, including
the augmentation from $J=\varnothing$. On $U_k$ the homotopy
removing $k$ with the corresponding sign and dividing by
$x_k^{rQ}$, zero on sets missing $k$, contracts the augmented
complex. Indeed adjoining and removing distinct indices
cancel in pairs, while adjoining and removing $k$ in the
permitted order contributes the identity.

Since $X$ is proper over the field and $\mathcal L_g$ is
coherent, \cite[Lemma 30.17.1(1)--(2),
\href{https://stacks.math.columbia.edu/tag/0B5U}{0B5U}]{Stacks}
gives vanishing of higher cohomology on all the resolving
terms for sufficiently large $e$. There are finitely many
$j$ at fixed $r$. Consequently
\[
 H^i\big(\Gamma(X,\mathcal K^\bullet)\big)
 \simeq H^i(X,\mathcal L_{g+\epsilon Qb})\qquad(i\ge0).
\]
Indeed, for the images $\mathcal Z^i$ entering $\mathcal K^i$,
with $\mathcal Z^0=\mathcal L_{g+\epsilon Qb}$, the sequences
$0\to\mathcal Z^i\to\mathcal K^i\to\mathcal Z^{i+1}\to0$
identify the cohomology of sections in degree $i>0$ with
$H^1(X,\mathcal Z^{i-1})$ and hence, by successive connecting
maps, with $H^i(X,\mathcal Z^0)$. Degree zero follows by
left exactness. These identifications commute with multiplication
by a fixed form between offsets, taking $e$ large for both.

\proofstep{Positive twists}
For $\epsilon=1$ and $g=0$ the same vanishing theorem applies
to $\mathcal L_b^Q$ itself. The complex of sections is therefore
exact in positive degrees for all large $e$. Applying
$\otimes_e W_e$ preserves this exactness and gives precisely
the level maps for the signed powers $x_i^r$, since $D_e$
uses their $Q$-th powers and Frobenius fixes the signs.
At fixed $r$ all terms have bounded length. Lemma~\ref{lem:boundeddiagrams}
and the split right module realization give exactness in
positive degrees for the complex with terms
$\bigoplus_{|J|=j}M_{b+rjh}$.

On component $J$ the transition to $r+1$ multiplies by
$x_J=\prod_{i\in J}x_i$, since $x_{J\cup\{i\}}x_i^r=x_Jx_i^{r+1}$
for $i\notin J$. The direct limit gives the chart complex with
components $(M[x_J^{-1}])_b$ as in the saturation argument.
A cocycle there is represented by a cocycle for sufficiently
large $r$, so positive cohomology vanishes in the limit.
This computes the required sheaf cohomology by
\cite[Lemma 30.2.6, \href{https://stacks.math.columbia.edu/tag/01XD}{01XD}]{Stacks},
since the sheaf is quasi-coherent and the coordinate
intersections are affine. No bound on $e$ uniform in $r$ is needed.

\proofstep{Growth in negative twists}
Put $L=\mathcal L_b$. For each coherent sheaf $\mathcal F$ on $X$
and each $i\ge0$ we claim
\[
 H_i(q):=h^i(X,\mathcal F\otimes L^{-q})
       =O_{\mathcal F,L,i}((q+1)^i)\qquad(q\ge0).
\]
All dimensions are finite by
\cite[Proposition 30.19.1, \href{https://stacks.math.columbia.edu/tag/02O5}{02O5}]{Stacks}
for the proper structure map over $k_0$.
Induct on $i$ for all coherent sheaves simultaneously.
For $\mathcal F\ne0$ use the avoidance argument of
Lemma~\ref{lem:degreeestimate} in the embedding by $L^a$.
It gives a positive multiple $s$ of $a$ and a section of
$L^s$ acting injectively on $\mathcal F$. Thus for a fixed
coherent cokernel $\mathcal G$ we have
\[
 0\longrightarrow\mathcal F\otimes L^{-s}
 \longrightarrow\mathcal F\longrightarrow\mathcal G
 \longrightarrow0 .
\]
Tensoring by $L^{-q}$ gives $H_0(q+s)\le H_0(q)$, so
$H_0(q)\le\max_{0\le v<s}H_0(v)$. For $i>0$ the
cohomology sequence and induction give
\[
 H_i(q+s)\le H_i(q)+h^{i-1}(X,\mathcal G\otimes L^{-q})
          \le H_i(q)+C(q+1)^{i-1}.
\]
Writing $q=ks+v$ with $0\le v<s$ and summing yields
$H_i(q)\le H_i(v)+Ck(q+1)^{i-1}$, proving the claim.

\proofstep{Negative twists in the limit}
For $d=0$ the range is empty. Otherwise fix $0\le i<d$ and
$r>r_0$ positive. Use the nonaugmented section complex above
with $\epsilon=-1$ and $g=0$. After applying $\otimes_e W_e$
let its degree-$i$ cohomology object be $B_e^i$. The functor
is exact, so for all sufficiently large $e$ the comparison
and the length formula for finite sums give
\[
 \ell(B_e^i)=\frac{\nu}{Q_e^d}\,h^i(X,L^{-Q_e})
        =O(\nu Q_e^{i-d})\longrightarrow0 .
\]
This includes $i=0$, where the cohomology is the kernel of
the first differential. At fixed $r$ all terms have
bounded lengths. In each degree the middle length minus the
two adjacent ranks equals the cohomology length, with missing
arrows taken to be zero. The composites vanish identically,
so Lemma~\ref{lem:boundeddiagrams} gives exactness in every
indicated degree in the ultralimit. Passing to right modules
and then to the direct limit in $r$ as for the positive twists
proves $H^i(X,\widetilde M\otimes L^{-1})=0$ for $0\le i<d$.

\proofstep{Projectivity at regular points}
Forget the right module action. Use the standard homogeneous
coordinate domain $B=k_0[x_0,\ldots,x_m]\subset A$ of the
original embedding, with $x_i$ of degree one, and put
$V_n=M_{nh}$ for $n\in\Z$. By the chart identifications after
Lemma~\ref{c09:lem-strong},
\[
 H^i(C_x V)_n=H^i(X,\widetilde M\otimes\mathcal L_{nh}).
\]
Indeed a fraction on a coordinate intersection of degree $nh$
with denominator $x_J^r$ has numerator in $M_{(n+r|J|)h}$,
so the entire chart complex uses only this ray.
For $n\ne0$ apply the two vanishings just proved to the ample
bundle $\mathcal L_{|n|h}$, using the sign of $n$.
This gives \eqref{eq:deepbounds} with thresholds $1,-1$,
including the empty negative range if $d=0$.

Apply Theorem~\ref{thm:unitsplit} with $K=k_0$ perfect,
$N=m\ge1$, cutoff $d+1$ and $\mathcal Z$ the regular locus.
Indeed $B_1\ne0$ since the coordinates cover $X$, and
Lemma~\ref{c08:lem-regularchart} gives regularity of $B_z$
at the homogeneous prime of each $z\in\mathcal Z$ from that
of $B_{(z)}=\cO_{X,z}$. By saturation the module of sections
in that theorem is $V_{\ge d+1}$. Its associated sheaf is
$\widetilde M$, since multiplying numerator and denominator
by further powers of a chart coordinate puts every numerator
above the cutoff and preserves equality of fractions.

Choose at $z$ a multiplier $s\notin z$ supplied
by the theorem. The lift in \eqref{eq:commonsection} divided
by $s$ gives a degree-zero splitting of the free presentation
after inverting the homogeneous elements outside $z$.
Taking degree zero exhibits $\widetilde M_z$ as a summand
of a free $\cO_{X,z}$-module. Indeed if $t\in B_1\setminus z$
and $e_j$ are the free generators of degree $d+1$, the elements
$t^{-(d+1)}e_j$ form a basis of this degree-zero part,
also for an infinite index set since each vector has finite
support. This proves projectivity and hence flatness over
$\cO_{X,z}$ without requiring the splitting to preserve the
right action.
\end{proof}

\section{Testing the action on a closed support}\label{sec:compacttest}

\sectionopening{In this section, we compare the limit modules of
Subsection~\ref{c09:seed} with the cohomology of coherent sheaves
$\mathcal V$ supported on the regular locus $Z$, the operations of the
generators being allowed to vary with the Frobenius level
(Subsection~\ref{c10:cohom}, Theorem~\ref{thm:compactcohom}). We compute
the normalized Euler characteristic (Subsection~\ref{c10:euler},
Proposition~\ref{prop:eulerlimit}), let formal coefficients act
(Subsection~\ref{c10:coeff}, Proposition~\ref{c10:prop-act}), and show that
conjugation by a pair of formal matrices with product a scalar form $c_2$
gives projections on every test sheaf (Subsection~\ref{c10:conj},
Theorem~\ref{thm:compactcolour}), also when $c_2$ vanishes identically on
the test support; no inverse of multiplication by $c_2$ on an individual
thickening is used. Subsection~\ref{c10:variation}
(Proposition~\ref{c10:prop-variation}) varies the coefficient object. We
use Theorem~\ref{thm:seedaction} and Section~\ref{sec:formalop}; the
results feed Sections~\ref{sec:letters}, \ref{sec:factorinput}
and~\ref{sec:factorial}.}

\subsection{A cohomology comparison}\label{c10:cohom}

\sectionopening{In this subsection, we prove
Theorem~\ref{thm:compactcohom}, identifying the limit of the twisted
section spaces of $F_e^*\mathcal V$ with
$\widetilde{M^{(g)}}\otimes\mathcal V$ and its cohomology, using
Lemmas~\ref{lem:froblift} and~\ref{lem:degreeestimate}
(Subsections~\ref{c09:frobenius} and~\ref{c09:estimate}).}

Use the notation of Theorem~\ref{thm:seedaction},
retaining the regularity of $X$ along $Z$ from
Section~\ref{sec:formalop}.
Denote the absolute $e$-fold Frobenius by $F_e$,
with $Q_e=p^e$. For a coherent sheaf $\mathcal V$
on $X$ supported on $Z$, set
\begin{align*}
      \mathcal V_e(g,b)
         &=F_e^*\mathcal V\otimes\mathcal L_{g+Q_e b},\\
      M^{(g)}_b
         &=\lim_{\mathcal U} M_e(g,b),\\
      N^{(g)}(\mathcal V)_b
         &=\lim_{\mathcal U}
             \big(H^0(X,\mathcal V_e(g,b))\otimes_e W_e\big).
\end{align*}
The boundedness for the last expression is
verified in Theorem~\ref{thm:compactcohom}. A scalar
form $x\in A$ acts on the $b$ grading by $x^{Q_e}$,
and the auxiliary shift $R(x)$ in $g$ uses $x$.
The superscript in $M^{(g)}$ is an auxiliary degree,
not a twist in the $b$ grading; $M^{(0)}=M$.

\begin{lemma}\label{c10:lem-shift}
For $0\ne x\in A_l$ the auxiliary multiplication
$R_g(x):M^{(g)}\to M^{(g+l)}$ is a graded $A$-linear
isomorphism commuting with the right action.
In particular $M^{(g)}\simeq M$ for every $g$.
\end{lemma}

\begin{proof}
For each fixed $b$ the map at level $e$ is multiplication
by $x$ from $A_{Q_e b+g}$ to $A_{Q_e b+g+l}$ followed by
the functor $\otimes_e W_e$. The estimate in
Theorem~\ref{thm:seedaction} applies at this starting degree
$g$, so Lemma~\ref{lem:boundeddiagrams} gives an isomorphism
in the limit. For homogeneous $y\in A$ the two orders of
multiplication by $x$ and $y^{Q_e}$ agree at each level.
Thus the maps preserve the $b$ grading and commute with
the $A$-action, as do their inverses. Right linearity follows
from the module realization. This argument concerns a fixed
$x$. Scaling the auxiliary form by $\lambda\in k_0$ scales
the level map by $\lambda^{1/Q_e}$.

For nonzero homogeneous $u,v$ with $\deg u-\deg v=l$ put
\[
 T_g(u/v)=R_{g+l}(v)^{-1}R_g(u):
                M^{(g)}\longrightarrow M^{(g+l)}.
\]
This depends only on the fraction. In fact, for a second
pair $u',v'$ of the same degree difference, ordinary
multiplication at each level gives
\[
 R_{g+l}(vv')\big(T_g(u/v)-T_g(u'/v')\big)
       =R_g(uv'-u'v),
\]
where $R_g(0)$ denotes the zero map of the indicated degree.
The product $vv'$ is nonzero by integrality. Equal fractions
therefore give equal maps, while for distinct fractions the
difference of the two maps is itself an isomorphism.

Take $l=-g$. For $n$ sufficiently large the bundle
$\mathcal L_{-g}(n)$ is generated by global sections by
the proof of Lemma~\ref{lem:changebound}. Choose a nonzero
section $u\in A_{nh-g}$ and take $v$ to be the $n$-th power
of a nonzero embedding coordinate. This one choice gives
$T_g(u/v):M^{(g)}\xrightarrow{\sim}M$ in all degrees $b$.
When $M\ne0$, distinct such fractions give distinct
identifications.
\end{proof}

The argument uses the section spaces on $X$ before inserting
$\mathcal V$. No
inverse on the individual Frobenius pullbacks is required.

\begin{theorem}\label{thm:compactcohom}
For fixed $g,b$ and $i\ge0$,
$h^i(X,\mathcal V_e(g,b))=O(Q_e^d)$. In the
right module realization,
\begin{align}
  \widetilde{N^{(g)}(\mathcal V)}
      &\simeq \widetilde{M^{(g)}}\otimes_{\cO_X}\mathcal V,
                       \label{eq:compacttensor}\\
 H^i\big(X,\widetilde{M^{(g)}}\otimes\mathcal V
                           \otimes\mathcal L_b\big)
      &\simeq \lim_{\mathcal U}
            \big(H^i(X,\mathcal V_e(g,b))\otimes_e W_e\big).
                       \label{eq:compactcohom}
\end{align}
In particular $N^{(g)}(\mathcal V)$ is saturated
in all degrees, the cohomology consists of finite
projectives, and for $b=b_0+nh$ with
$g,b_0,\mathcal V$ fixed it vanishes in degrees
$i>0$ for $n\gg0$. The isomorphisms
are natural in $\mathcal V$ and for multiplication
in both gradings.
\end{theorem}

\begin{proof}
\proofstep{A resolution}
Let $m$ be the dimension of the embedding space. Choose
\[
  \mathcal P_{m+2}\to\cdots\to\mathcal P_1\to
          \mathcal P_0\to\mathcal V\to0,
  \qquad \mathcal P_j=\textstyle\bigoplus\cO_X(-a)
       \quad\text{(finite sums)},
\]
exact except possibly at $\mathcal P_{m+2}$. Indeed, take
successive surjections onto $\mathcal V$ and then each kernel
by the generation argument in Lemma~\ref{lem:froblift}.
All kernels are coherent since $X$ is Noetherian.

Absolute Frobenius fixes the underlying points. At a point of
the support of $\mathcal V$ the local ring is Noetherian regular
of characteristic $p$ by the hypothesis on $Z$. Its localizations
are regular by \cite[Lemma 10.110.6,
\href{https://stacks.math.columbia.edu/tag/0AFS}{0AFS}]{Stacks}.
Hence Frobenius is flat by Kunz's theorem
\cite[Lemma 51.17.6, \href{https://stacks.math.columbia.edu/tag/0EC0}{0EC0}]{Stacks},
and so are its iterates. Elsewhere the stalk of $\mathcal V$
is zero. The first kernel there is the free stalk of $\mathcal P_0$,
and each subsequent surjection onto a projective kernel splits,
leaving another projective kernel. These splittings survive any
base change. Thus $F_e^*$ preserves the stated exactness everywhere.

\proofstep{The ray $b=b_0+nh$}
Write $Q=Q_e$ and $P'_j=F_e^*\mathcal P_j\otimes\mathcal L_{g+Qb}$.
Choose $r$ with $\mathcal B=\mathcal L_{b_0}(r)$ generated
by global sections, and take a nonnegative threshold $l_0$
in \eqref{eq:generatedpowers} for $\mathcal L_g$ and $\mathcal B$.
For every exponent $a$ in the resolution the corresponding
summand of $P'_j$ is
\[
 \mathcal L_g\otimes(\mathcal L_{b_0}(n-a))^Q
 =\mathcal L_g\big(Q(n-a-r)\big)\otimes\mathcal B^Q ,
\]
since Frobenius raises transition functions to the $Q$-th power.
Choose $n$ with $n\ge a+r+l_0$ for all these finitely many
$a$. Then $Q(n-a-r)\ge l_0$ even for $Q=1$, so every $P'_j$
has zero higher cohomology simultaneously for all $e$.

Set $K_0=\mathcal V_e(g,b)$ and $K_{j+1}=\ker(P'_j\to K_j)$.
For $0\le j\le m+2$ the sequences
$0\to K_{j+1}\to P'_j\to K_j\to0$ are exact, with no
vanishing assumption on $K_{m+3}$. For $i>0$ and $j=0,1,2$,
the connecting maps give
\[
 H^i(X,K_j)\simeq H^{i+m+3-j}(X,K_{m+3})=0 .
\]
Indeed the exponent exceeds $m$ and the $m+1$ coordinate
charts have affine intersections, so the bound follows from
\cite[Lemma 30.2.6, \href{https://stacks.math.columbia.edu/tag/01XD}{01XD}]{Stacks}.
In particular $H^1(X,K_1)=H^1(X,K_2)=0$, so sections of
$P'_0$ and $P'_1$ surject onto those of $K_0$ and $K_1$
respectively. Thus
\[
 H^0(X,\mathcal V_e(g,b))\simeq
 \operatorname{coker}\big(H^0(X,P'_1)\to H^0(X,P'_0)\big).
\]
For each fixed $n$ in this range, Lemma~\ref{lem:degreeestimate}
applied with $\mathcal F=\mathcal L_g$ and
$\mathcal L=\mathcal L_{b_0}(n-a)$ bounds the dimension of
sections of each summand of $P'_0$ by $O(Q^d)$. This gives
the same bound for the cokernel, with the constant allowed
to depend on $n$.

\proofstep{Arbitrary twists}
Fix $g,b$. Use the ray estimate with $b_0=b$ and take $r_0\ge1$
so that it applies to all $b+rjh$ for $r\ge r_0$ and $j\ge1$.
For $Q=Q_e$ put $\mathcal E_e=\mathcal V_e(g,b)$. Resolve
$\mathcal E_e$ by the complex with terms
\[
 \mathcal K_{e,r}^{j-1}
 =\bigoplus_{|J|=j}\mathcal E_e(rQj)
 =\bigoplus_{|J|=j}\mathcal V_e(g,b+rjh),
 \qquad 1\le j\le m+1 ,
\]
with differential adjoining $i$ by signed multiplication by
$x_i^{rQ}$ as in Theorem~\ref{thm:seedaction}. The local
contraction of the augmented complex there tensors with
$\mathcal E_e$, so exactness requires no flatness of this sheaf.
The resolving terms have zero higher cohomology for every $e$.
The connecting maps used in that theorem therefore identify
the cohomology of the nonaugmented complex of sections with
$H^i(X,\mathcal E_e)$, naturally for maps of these resolutions.

For any one fixed $r\ge r_0$ the terms on sections have
dimension $O_r(Q^d)$ by the preceding ray bound. Each cohomology
space is a subquotient of such a term, hence has the asserted
bound independently of $\nu$, including when $\nu=0$.
In particular the defining limits of $N=N^{(g)}(\mathcal V)$
exist in every degree, since applying $\otimes_e W_e$ multiplies
dimension by $\nu/Q^d$ to give length.

\proofstep{Transition maps and cohomology}
At fixed $r$ apply $\otimes_e W_e$ to the complex of sections,
then take the ultralimit. Both functors preserve kernels,
images and cokernels by Theorem~\ref{thm:seedaction}'s matrix
construction and Lemma~\ref{lem:boundeddiagrams}. All the
intermediate subquotients have bounded length. Thus the complex
with terms $\bigoplus_{|J|=j}N_{b+rjh}$ and signed maps
$x_i^r$ has cohomology objects
\[
 B^i=\lim_{\mathcal U}\big(H^i(X,\mathcal E_e)\otimes_e W_e\big).
\]
For $x_J=\prod_{k\in J}x_k$ the transition from $r$ to $r+1$
on the $J$ summand at level $e$ multiplies by $x_J^Q$.
It commutes with the differential because
$x_{J\cup\{i\}}^Q x_i^{rQ}=x_J^Q x_i^{(r+1)Q}$ for $i\notin J$.
On the augmentation source it is the identity. By naturality
of the connecting maps it induces the identity on
$H^i(X,\mathcal E_e)$, hence also on $B^i$.

Pass to right modules as in Subsection~\ref{c07:length}, an
exact operation since the sequences split. Now take the direct
limit in $r$. Cohomology commutes with this limit: cocycles
are represented by cocycles at some $r$, and an equality
to a boundary in the limit already holds at a larger $r$.
Since the maps on $B^i$ are identities, the result is the
same finite projective right module representing $B^i$.
The transitions on terms are multiplication by $x_J$, giving
$(N[x_J^{-1}])_b$ on each summand by sending a numerator of
index $r$ to the fraction with denominator $x_J^r$.
This is the chart complex for $\widetilde N\otimes\mathcal L_b$
by Lemma~\ref{c09:lem-strong}(c). Its cohomology is sheaf
cohomology by the affine intersection calculation above.
This proves \eqref{eq:compactcohom} with $\widetilde N$ in
place of $\widetilde{M^{(g)}}\otimes\mathcal V$.
For $i=0$ the augmentation sends $w\in N_b$ to $(x_i^r w)_i$,
so the resulting isomorphism is the canonical section map.
Lemma~\ref{c09:lem-satsections} gives saturation. On the high
ray the earlier vanishing for every $e$ gives $B^i=0$ for $i>0$.

\proofstep{The canonical map in \eqref{eq:compacttensor}}
For $v\in H^0(X,\mathcal V\otimes\mathcal L_c)$ let
\[
 \mu_{v,b}:M^{(g)}_b\longrightarrow N_{b+c}
\]
be induced by multiplication by $F_e^*v$, which adds $Q_ec$
to the level twist. For $y\in A_l$, pullback of $yv$ is
$y^{Q_e}F_e^*v$. Hence for $w\in M^{(g)}_b$ we have
\[
 \mu_{yv,b}(w)=y\mu_{v,b}(w)=\mu_{v,b+l}(yw).
\]
The maps are additive in $v$ and $w$. In particular for
$\lambda\in k_0$ the scalar $\lambda^{Q_e}$ from pullback
acts by $\lambda$ after the inverse Frobenius on matrix entries.

On $U_i=D_+(x_i)$ define the map from the tensor product to
$\widetilde N$ by
\[
 \frac{w}{x_i^r}\otimes\frac{v}{x_i^a}
       \longmapsto \frac{\mu_{v,rh}(w)}{x_i^{r+a}},
 \qquad w\in M^{(g)}_{rh},\quad v\in H^0(X,\mathcal V(a)).
\]
Such fractions suffice by the chart calculation in the proof
of Lemma~\ref{lem:changebound}. The identity above permits
multiplying either numerator and denominator by $x_i$.
Two equal fractions have equal numerators after passing to
a common denominator and multiplying by a further power of
$x_i$, so both choices of representatives are harmless.
The same identity balances $y/x_i^k$ for every $y\in A_{kh}$,
hence all functions on $U_i$ by \eqref{eq:chartseveral}.
On $U_i\cap U_j$ one may use powers of $x_ix_j$ as denominators:
multiply the two numerators by $x_j^r$ and $x_j^a$ respectively
to rewrite the displayed formula. This gives the same rule
starting on either chart, so the maps glue.

\proofstep{The presentation}
Write $\mathcal P_j=\bigoplus_k\cO_X(-a_{jk})$ for $j=0,1$.
For all sufficiently large $n$ the cokernel calculation on
the ray, followed by the two exact functors, gives
\[
 \bigoplus_k M^{(g)}_{(n-a_{1k})h}\longrightarrow
 \bigoplus_k M^{(g)}_{(n-a_{0k})h}\longrightarrow
 N_{nh}\longrightarrow0 .
\]
An entry $y$ of the presentation acts through $y^{Q_e}$ at
level $e$, hence by the graded action of $y$ in this sequence.
The last map uses $\mu$ for the sections of $\mathcal V(a_{0k})$
given by the generators of $\mathcal P_0$. All arrows commute
with the coordinates. After localization on a coordinate chart
and passage to degree zero this sequence remains exact, since
every fraction can be represented above the cutoff by increasing
its denominator exponent. By Lemma~\ref{c09:lem-strong}(c)
the first arrow sheafifies to the presentation map tensored
with $\widetilde{M^{(g)}}$. Its cokernel is therefore
$\widetilde{M^{(g)}}\otimes\mathcal V$ by right exactness.
On the generators the resulting isomorphism to $\widetilde N$
is precisely the chart map just constructed. This proves
\eqref{eq:compacttensor} and completes \eqref{eq:compactcohom}.

\proofstep{Naturality}
A map of test sheaves carries the formula for $v$ to that for
its image. Ordinary multiplication by a fixed $x$ in the auxiliary
degree commutes with multiplication by $F_e^*v$, as does the
$Q_e$-th power action in the other grading. These operations
also commute with the coordinate differentials and transitions.
Taking $r$ large for both the source and the target, the
connecting maps therefore give the asserted naturality in
cohomology. In particular for homogeneous $x\ne0$ the auxiliary
map on the sheaf corresponds to $R_g(x)\otimes1_{\mathcal V}$.
This is invertible by Lemma~\ref{c10:lem-shift}, hence so are
the maps on all the cohomology limits and, by saturation, on
$N^{(g)}(\mathcal V)$ with the corresponding shift in $g$.
\end{proof}

\subsection{The normalized Euler characteristic}\label{c10:euler}

\sectionopening{In this subsection, we prove that the normalized Euler
characteristic $\chi_\infty(\mathcal V,b)$ is an ordinary limit, given by
\eqref{eq:projectiond} (Proposition~\ref{prop:eulerlimit}), and express
it by Frobenius pushforward (Lemma~\ref{c10:lem-pushforward}); it enters
\eqref{eq:colouredeuler} in Subsection~\ref{c10:conj}.}

Set
\[
 \chi_\infty(\mathcal V,b)=
          \lim_{e\to\infty} Q_e^{-d}
              \chi\big(X,F_e^*(\mathcal V\otimes\mathcal L_b)\big).
\]
This ordinary limit exists
(Proposition~\ref{prop:eulerlimit}), which distinguishes it from the
cohomology in a single degree. Let $G_Z(X)$
be the Grothendieck group of coherent sheaves
supported on $Z$, with the relations from short
exact sequences there, and $\Phi$ the pullback
by the absolute Frobenius, exact on
these sheaves by regularity on $Z$. Let
\[
  D^j=\big\langle[\mathcal V]:
     \dim\cO_{X,x}\ge j\ \text{for all}\ x\in\operatorname{Supp}\mathcal V\big\rangle
  \subseteq G_Z(X),
\]
so $D^0=G_Z(X)$ and $D^{d+1}=0$.

\begin{proposition}\label{prop:eulerlimit}
On $G_Z(X)$ one has
\[
        (\Phi-p^j)D^j\subset D^{j+1}
               \qquad(0\le j\le d).
\]
Consequently $\chi_\infty(\mathcal V,b)$ is
rational and additive in $\mathcal V$ for each fixed
$b$, and is given by
\begin{equation}\label{eq:projectiond}
  \chi_\infty(\mathcal V,b)=
       \chi\left(X,\prod_{j=0}^{d-1}
         \frac{\Phi-p^j}{p^d-p^j}\,
                    [\mathcal V\otimes\mathcal L_b]\right).
\end{equation}
For fixed $\mathcal V,b$,
\[
  Q_e^{-d}\chi\big(X,F_e^*(\mathcal V\otimes\mathcal L_b)\big)
    -\chi_\infty(\mathcal V,b)=O(p^{-e}).
\]
With $\chi_\ell$ denoting alternating sums of lengths,
\[
  \chi_\ell\big(X,\widetilde M\otimes\mathcal V
                                \otimes\mathcal L_b\big)
                       =\nu\,\chi_\infty(\mathcal V,b).
\]
\end{proposition}

\begin{proof}
\proofstep{Reduction to generic lengths}
Let $[\mathcal V]$ be a generator of $D^j$. Strict specialization
increases local dimension by at least one, since in an affine
neighborhood of the specialization one can append a prime
to a chain. Hence the points $x$ of the support with
$\dim\cO_{X,x}=j$ are among its finitely many component
generic points. At each such $x$ the finite module $\mathcal V_x$
is supported at the closed point of $\operatorname{Spec}\cO_{X,x}$.
Its annihilator thus has radical $\mathfrak m_x$, so a power
of this finitely generated maximal ideal kills the module.
The successive quotients by its powers are finite dimensional
over the residue field, giving finite length $m_x$.

Write $Y_x=\overline{\{x\}}$ with the reduced structure. We claim
\[
 [\mathcal V]\equiv\sum_x m_x[\cO_{Y_x}]\pmod{D^{j+1}} .
\]
If the sum of the lengths is zero, the support already satisfies
the condition for $D^{j+1}$. Otherwise choose $x$ with $m_x>0$.
Let $\mathcal E\subseteq\mathcal V$ be the subsheaf killed by
the ideal of $Y_x$. It is coherent and its formation commutes
with localization, being locally the common kernel of finitely
many multiplications. Thus $\mathcal E_x$ contains the last
nonzero power of $\mathfrak m_x$ applied to $\mathcal V_x$.
Choose $a\ge0$ with $\mathcal E(a)$ generated by global sections
as in the proof of Lemma~\ref{lem:changebound}. Choose a section
with nonzero germ in $\mathcal E(a)_x$. Its image in the fibre
of $\mathcal V(a)$ need not be nonzero.

The induced map $\cO_{Y_x}(-a)\to\mathcal V$ is injective:
its kernel is generically zero and the source is locally free
of rank one on the integral scheme $Y_x$. Its cokernel has
length $m_x-1$ at $x$ and unchanged lengths at the other
listed points, which lie outside $Y_x$. Multiplication by the
$a$-th power of a coordinate nonvanishing at $x$ embeds
$\cO_{Y_x}(-a)$ into $\cO_{Y_x}$ with cokernel supported on
proper specializations of $x$. Thus the two classes agree
modulo $D^{j+1}$, proving the claim by induction.

\proofstep{The local Frobenius length}
At such a point $R=\cO_{X,x}$ is regular local of dimension
$j$. Minimal generators $t_1,\ldots,t_j$ of $\mathfrak m_x$
form a regular sequence by \cite[Lemma 10.106.3,
\href{https://stacks.math.columbia.edu/tag/00NQ}{00NQ}]{Stacks}.
Put
\[
 R_i=R/(t_1^p,\ldots,t_i^p),\qquad S_i=R/(t_1,\ldots,t_i).
\]
We show that $R_i$ has a filtration with $p^i$ factors
isomorphic to $S_i$. This holds at $i=0$. For $i<j$ put
$t=t_{i+1}$. Since $t$ acts injectively on $S_i$, reducing
the filtration modulo $t^p$ preserves its short exact sequences.
Indeed for a step $U\subseteq V$ with quotient $S_i$, if
$t^p v\in U$ then $v\in U$, so $U\cap t^pV=t^pU$.
Each resulting factor $S_i/t^pS_i$ has a filtration by powers
of $t$ with $p$ factors $S_{i+1}$, by cancellation of $t$
in $S_i$. This proves the induction.

\proofstep{Frobenius on the filtration}
Absolute Frobenius fixes every point. Its pullback is exact
on the sheaves in question by the same stalk argument as in
Theorem~\ref{thm:compactcohom}, using Kunz's theorem on $Z$
and zero stalks elsewhere. In particular it preserves $D^j$.
Writing $F$ for Frobenius on $R$, we have
\[
 R\otimes_{R,F}\kappa(x)
 \simeq R/\mathfrak m_x^{[p]}=R_j .
\]
This has length $p^j$ since $S_j=\kappa(x)$, including
length one when $j=0$. The computation uses no perfection
of $\kappa(x)$. Pulling back a composition series therefore
multiplies $m_x$ by $p^j$. Applying the generic length
congruence to both sheaves gives
$(\Phi-p^j)D^j\subseteq D^{j+1}$.
Successively applying these inclusions from $D^0$ to
$D^{d+1}=0$ gives $\prod_{j=0}^d(\Phi-p^j)=0$ on $G_Z(X)$.

\proofstep{An exact polynomial for the Euler characteristic}
Coherent cohomology is finite dimensional by properness over
$k_0$ and vanishes above $m$ by the coordinate cover
\cite[Proposition 30.19.1 and Lemma 30.2.6,
\href{https://stacks.math.columbia.edu/tag/02O5}{02O5} and
\href{https://stacks.math.columbia.edu/tag/01XD}{01XD}]{Stacks}.
The long exact sequence therefore makes $\chi(X,-)$ an
additive integer-valued function on $G_Z(X)$. It kills torsion
and extends to a linear functional $\chi_{\Q}$ on
$G_Z(X)\otimes_{\Z}\Q$. Write $v=[\mathcal V\otimes\mathcal L_b]$
also for its image there. Set
\[
 E_j(T)=\prod_{\substack{0\le l\le d\\l\ne j}}
              \frac{T-p^l}{p^j-p^l},
 \qquad a_j=\chi_{\Q}\big(E_j(\Phi)v\big).
\]
For every $e\ge0$ the polynomial
$T^e-\sum_{j=0}^d p^{je}E_j(T)$ vanishes at the distinct points
$p^0,\ldots,p^d$. It is divisible by $\prod_{j=0}^d(T-p^j)$,
so substitution of $\Phi$ gives zero by the filtration argument.
This requires no finite dimensionality of the rationalized group.
Since $\Phi^e v$ is the class of the iterated pullback,
\[
 \chi\big(X,F_e^*(\mathcal V\otimes\mathcal L_b)\big)
      =\sum_{j=0}^d a_j Q_e^j .
\]
In fact if $v$ comes from $D^k$, then $a_j=0$ for $j<k$:
each such $E_j$ contains all factors $T-p^l$ for $k\le l\le d$,
whose product annihilates $D^k$ after substitution.

For fixed $\mathcal V,b$ the normalized difference from $a_d$
has absolute value at most $Q_e^{-1}\sum_{j<d}|a_j|$.
Thus the ordinary limit is $a_d$, giving \eqref{eq:projectiond}.
It is rational and additive since tensoring with $\mathcal L_b$
is exact. For $d=0$ the empty product gives $E_0=1$ and
the error is identically zero.

\proofstep{Alternating lengths}
The pullback of $\mathcal L_b$ has transition functions raised
to the $Q_e$-th power, so
$\mathcal V_e(0,b)=F_e^*(\mathcal V\otimes\mathcal L_b)$.
By \eqref{eq:compactcohom} and Lemma~\ref{lem:boundeddiagrams}
applied to identities, the length in degree $i$ is
\[
 \lim_{\mathcal U}\frac{\nu}{Q_e^d}\,
                        h^i(X,\mathcal V_e(0,b)).
\]
These sequences are bounded by Theorem~\ref{thm:compactcohom}.
Taking the finite alternating sum for $0\le i\le m$ gives
the ultralimit of $\nu Q_e^{-d}\chi(X,\mathcal V_e(0,b))$.
The ordinary convergence just proved forces this ultralimit
to be $\nu a_d$, since $\mathcal U$ contains every cofinite set.
This includes $\nu=0$ and uses ordinary convergence only for
the alternating sum.
\end{proof}

\begin{lemma}\label{c10:lem-pushforward}
For every $e\ge0$, the sheaf $F_{e,*}\cO_X$ is coherent and
for every coherent $\mathcal E$ on $X$ and every $i\ge0$,
\[
 h^i(X,F_e^*\mathcal E)=h^i(X,\mathcal E\otimes F_{e,*}\cO_X).
\]
In particular,
\[
  \chi\big(X,F_e^*(\mathcal V\otimes\mathcal L_b)\big)
    =\chi\big(X,\mathcal V\otimes\mathcal L_b\otimes F_{e,*}\cO_X\big).
\]
This comparison requires no smoothness or support restriction.
\end{lemma}

\begin{proof}
Write $Q=Q_e$. Absolute Frobenius fixes each point since
$r^Q\in\mathfrak p$ exactly when $r\in\mathfrak p$ for a prime
$\mathfrak p$. On an affine chart $\operatorname{Spec}R$ choose
algebra generators $t_1,\ldots,t_s$ over $k_0$. Divide each
monomial exponent by $Q$ with remainder and take $Q$-th roots of
the scalar coefficients in the perfect field $k_0$. Thus
$\prod_j t_j^{a_j}$ with $0\le a_j<Q$ span $R$ over $R^Q$,
even in the presence of nilpotents. This proves finiteness of
$F_e$ and coherence of $F_{e,*}\cO_X$ since $R$ is Noetherian.

Write $F_*R$ for the additive group of $R$ with action
$r\cdot z=r^Qz$. If $\mathcal E$ corresponds to $P$ on this chart,
the map
\[
 P\otimes_R F_*R\longrightarrow F_*(R\otimes_{R,F_e}P),
 \qquad w\otimes z\longmapsto z\otimes w
\]
is $R$-linear and balanced since $z\otimes rw=r^Qz\otimes w$.
The same relation gives the inverse by interchanging the factors.
This is the affine pullback description of
\cite[Lemma 26.7.3(1), \href{https://stacks.math.columbia.edu/tag/01I9}{01I9}]{Stacks}
followed by restriction of scalars. The maps commute with restriction
to principal opens since inverting $f^Q$ inverts $f$ and conversely.
They therefore identify $\mathcal E\otimes F_{e,*}\cO_X$ with
$F_{e,*}F_e^*\mathcal E$ without any flatness assumption.

On the affine cover and its finite intersections the latter sheaf
has the same additive sections and restriction maps as $F_e^*\mathcal E$.
The resulting additive bijection from the tensor product cohomology
to the pullback cohomology takes $\lambda v$ to $\lambda^Q$ times
the image of $v$. Indeed this holds on the entire \v Cech complex.
The intersections are affine by separatedness, and cohomology is
finite dimensional by properness over $k_0$
\cite[Lemma 30.2.6 and Proposition 30.19.1,
\href{https://stacks.math.columbia.edu/tag/01XD}{01XD} and
\href{https://stacks.math.columbia.edu/tag/02O5}{02O5}]{Stacks}.
Since $\lambda\mapsto\lambda^Q$ is an automorphism, the bijection
takes a basis to a basis. Taking alternating sums for
$\mathcal E=\mathcal V\otimes\mathcal L_b$ proves the last equality.
\end{proof}

\subsection{Evaluating formal coefficients}\label{c10:coeff}

\sectionopening{In this subsection, we let formal sections with markings
and coefficients in $C_e$ act on the limit modules $N^{(g)}(\mathcal V)$
and on their cohomology (Proposition~\ref{c10:prop-act}), using
Lemma~\ref{lem:sheetrestriction} and Theorem~\ref{thm:compactcohom}; the
maps \eqref{eq:compactact} are used in Subsection~\ref{c10:conj}.}

Fix a sheet with base containing
$\operatorname{Supp}\mathcal V$, and put
$\mathcal J=\operatorname{Ann}(\mathcal V)$.
For each $e$ let $\beta_e$ be a formal section
with markings for
$\mathcal L_{l+Q_e a}\otimes_{k_0} C_e$, with
$l,a$ fixed. Keep $(l,a)$ as part of the data.
Write $Q=Q_e$ and $I_e=\mathcal J^{[Q]}$.
Locally the $Q$-th powers of finite generators of $\mathcal J$
generate $I_e$ by additivity of Frobenius. Thus $I_e$ is coherent
with zero set $V(\mathcal J)=\operatorname{Supp}\mathcal V$ by
finite generation of $\mathcal V$. The coefficient sheaf is flat
as a direct sum of line bundles. Hence Lemma~\ref{lem:sheetrestriction}
gives a unique section modulo $I_e$ on the chosen sheet.
Reduction respects sums, the unit and ordered products by equality
on the prescribed germs at any common sufficiently large order.

For $u\in\mathcal J$ and a local tensor in $F_e^*\mathcal V$,
$u^Qz\otimes w=z\otimes uw=0$. Local lifts of the reduced section
therefore act identically on overlaps, giving multiplication
\[
  \mathcal V_e(g,b)\longrightarrow
  \mathcal V_e(g+l,b+a)\otimes_{k_0}C_e .
\]
Indeed the twists add to $(g+l)+Q(b+a)$. For a quasi-coherent
sheaf $\mathcal H$ the canonical map
\[
 H^0(X,\mathcal H)\otimes_{k_0}C_e
 \longrightarrow H^0(X,\mathcal H\otimes_{k_0}C_e)
\]
is an isomorphism. In a basis of $C_e$ a section has only
finitely many nonzero components on each affine chart, hence
on the finite cover, and each component glues separately.
This applies both to the reduced line bundle and to the target.
Write $B_e(\beta;g,b)$ for the resulting matrix on sections
in column coordinates, with entries in $C_e$. Apply $\rho_e$
entrywise to obtain a map between the corresponding sums of
copies of $W_e$.

\begin{proposition}\label{c10:prop-act}
\textup{(a)} The resulting maps
\begin{equation}\label{eq:compactact}
   [\beta]: N^{(g)}(\mathcal V)_b
              \longrightarrow N^{(g+l)}(\mathcal V)_{b+a}
\end{equation}
are additive, multiplicative with the indicated
shifts, unital, and commute with the graded
$A$-action. For a scalar section $x$ in
auxiliary degree $l$, $[x]$ is $R(x)\otimes1_{\mathcal V}$ in
\eqref{eq:compacttensor}, while
$x^{Q_e}$ gives the $A$-action in the
$b$ grading; in particular $[x]$ is invertible
for $0\ne x\in A_l$, even if $x$ induces zero on the reduced support
before Frobenius pullback.

\textup{(b)} The maps $[\beta]$ act on all cohomology in
\eqref{eq:compactcohom}, by the same calculation
at each level. No uniform bound on the number
of coefficients is required.

\textup{(c)} If $\beta_e$ comes from global
sections on $X$, the action on
\eqref{eq:compacttensor} is that of
those sections on the $M$ factor tensored with
$1_{\mathcal V}$. In particular for
$z=(F'_e)/t\in\mathcal W_a$ the induced action
is characterized by
\begin{equation}\label{eq:compactword}
        R(t)z=[(\widehat\sigma_e(F'_e))_e]
\end{equation}
on the corresponding tensor product.
\end{proposition}

\begin{proof}
(a) If new source and target bases have columns $S,T$ in the
old ones, the new matrix is $T^{-1}B_eS$. Its image is
\[
 (T^{(1/Q)})^{-1}\rho_e(B_e)S^{(1/Q)},
\]
where the scalar matrices have entrywise roots acting on copies
of $W_e$. These are exactly the coordinate changes for
$\otimes_e W_e$. No basis of $C_e$ enters the map itself.

For a second section $\gamma_e$ with shifts $(l',a')$, extend
multiplication by $\beta_e$ right $C_e$-linearly on the coefficient
factor. A term with coefficient $c$ then sends a section with
coefficient $d$ to a term with coefficient $cd$. Thus
\[
 B_e(\beta\gamma;g,b)=
 B_e(\beta;g+l',b+a')B_e(\gamma;g,b).
\]
Entrywise evaluation preserves this matrix product, sums and
identities because $\rho_e$ is a unital ring homomorphism.
Multiplication by $y^Q$ for $y\in A_c$ commutes with each term
and adds $c$ to $b$. After evaluation this is the prescribed
$A$-action, including $\rho_e(\lambda^Q)=\lambda 1_{W_e}$
for scalars. Theorem~\ref{thm:compactcohom} bounds the lengths
at each fixed pair of indices, so Lemma~\ref{lem:boundeddiagrams}
passes these identities to the limits in \eqref{eq:compactact}.

For ordinary multiplication by $x\in A_l$ with shifts $(l,0)$,
naturality in Theorem~\ref{thm:compactcohom} identifies the
sheaf map with $R_g(x)\otimes1_{\mathcal V}$ in
\eqref{eq:compacttensor}. For $x\ne0$ its inverse is induced by
the inverse in Lemma~\ref{c10:lem-shift}. Saturation recovers
the isomorphism in every $b$ by taking twisted global sections.
This uses no inverse on an individual Frobenius thickening.

(b) Put $\mathcal E_e=\mathcal V_e(g,b)$ and
$\mathcal E'_e=\mathcal V_e(g+l,b+a)$. Write the reduced section
as $\sum_{s\in S_e}u_{es}\otimes c_{es}$ with $S_e$ finite.
Multiplication by $u_{es}$ gives $f_{es}:\mathcal E_e\to\mathcal E'_e$
since $I_e$ kills both sheaves. We claim that the map under
\eqref{eq:compactcohom}, with target twist $b+a$, is
\[
 \lim_{\mathcal U}\left(
   \sum_{s\in S_e} H^i(X,f_{es})\otimes_e\rho_e(c_{es})
                    \right).
\]
The block convention in Theorem~\ref{thm:seedaction}
balances the two factors over $k_0$ since moving a scalar
between them gives the same inverse Frobenius scalar.

Take the larger of the two ray thresholds in the arbitrary
twist calculation of Theorem~\ref{thm:compactcohom} for
$(g,b)$ and $(g+l,b+a)$. For every $r$ at least this large
the two resolutions compute cohomology on sections for all $e$.
The threshold depends only on the two families of terms.
On the summand indexed by $J$ of size $j$, use the twist
$f_{es}(rQ_e j)$ with target $\mathcal V_e(g+l,b+a+rjh)$.
These maps commute with the signed multiplications by
$x_i^{rQ_e}$ and the transitions by $x_J^{Q_e}$.
By naturality of the connecting maps they induce $H^i(X,f_{es})$
on the cohomology of sections.

After applying $\otimes_e W_e$, compose each such cochain map
with the diagonal action of $\rho_e(c_{es})$ on the target.
This action commutes with the scalar differentials and acts
diagonally also on cohomology, as seen in bases adapted
to boundaries inside cycles inside each term. Exactness and
additivity give the displayed sum at level $e$. On terms
it is precisely the matrix of part~\textup{(a)} with starting
twist $b+rjh$.

For fixed $r$ the terms have bounded length in $e$ on both
sides by Theorem~\ref{thm:compactcohom}. Apply
Lemma~\ref{lem:boundeddiagrams} to the single cochain map
already summed at each level. Exactness gives the claimed
ultralimit on cohomology without passing a varying sum through
the limit. The transitions in $r$ induce identities on both
cohomology objects. In the right module realization the direct
limit on the $J$ summand sends $w/x_J^r$ to
$[\beta](w)/x_J^r$ by part~\textup{(a)}. Thus the resulting
map is the chart map of the sheafified action with the stated
twists. The direct limit comparison of
Theorem~\ref{thm:compactcohom} proves the claim.

(c) Here $A_d=H^0(X,\mathcal L_d)$ for every degree $d$.
Thus a global lift of $\beta_e$ lies in
$A_{l+Q_e a}\otimes_{k_0}C_e$ by the finite cover argument above.
Multiplication with these coefficients, evaluated by $\rho_e$
as in Theorem~\ref{thm:seedaction}, gives in the limit a map
\[
 P_{g,b}:M^{(g)}_b\longrightarrow M^{(g+l)}_{b+a}.
\]
It commutes with the graded action since $y^{Q_e}$ is central.
Write $\mu^{(g)}_{v,b}$ for the maps of
Theorem~\ref{thm:compactcohom} for
$v\in H^0(X,\mathcal V\otimes\mathcal L_c)$. Then
\[
 [\beta]\mu^{(g)}_{v,b}
     =\mu^{(g+l)}_{v,b+a}P_{g,b}.
\]
Indeed at level $e$ each scalar section in the lift can multiply
before or after $F_e^*v$, and the coefficient endomorphism
commutes with the scalar matrix of multiplication by $F_e^*v$.
Reduction modulo $I_e$ leaves the result unchanged.
Sum at that level and pass to the limit.

On $U_i$ take $b=rh$, $c=sh$ and divide this equality on $w$
by $x_i^{r+s}$. Under \eqref{eq:compacttensor} it carries
\[
 \frac{w}{x_i^r}\otimes\frac{v}{x_i^s}
 \longmapsto
 \frac{P_{g,rh}(w)}{x_i^r}\otimes\frac{v}{x_i^s},
\]
where the first fraction on the right has degree $a$ and
therefore accounts for the target twist by $\mathcal L_a$
by Lemma~\ref{c09:lem-strong}(c). These tensors generate on
the chart by the construction of \eqref{eq:compacttensor}.
Thus all lifts with the same reductions give the same action
after tensoring with $\mathcal V$.

For the word take $l=\deg t$ and use the global lifts
$\widehat\sigma_e(F'_e)$. At $g=0$ the resulting $P_{0,b}$
is precisely the right side of \eqref{eq:leveldef}.
More generally apply Proposition~\ref{prop:levelaction} to
the family with auxiliary index $j$ replaced by $g+j$.
The evaluation laws are unchanged and the estimate of
Theorem~\ref{thm:seedaction} gives \eqref{eq:levelroot}
at this new origin. Thus the word action $Z^{(g)}_b(z)$ satisfies
\[
 R_{g,b+a}(t)Z^{(g)}_b(z)=P_{g,b}:
 M^{(g)}_b\longrightarrow M^{(g+l)}_{b+a}.
\]
Sheafify, tensor with $\mathcal V$ and take sections after
twisting by $\mathcal L_b$. By saturation and the chart calculation
this gives \eqref{eq:compactword} from $N^{(g)}(\mathcal V)_b$
to $N^{(g+l)}(\mathcal V)_{b+a}$. Part~\textup{(a)} makes
the factor $R(t)$ invertible there, proving uniqueness.
\end{proof}

\subsection{Conjugating a family of projections}\label{c10:conj}

\sectionopening{In this subsection, we prove
Theorem~\ref{thm:compactcolour}: under the identities
\eqref{eq:framedidentity} and \eqref{eq:framedcommute}, the formal
operators $\Psi_c(\phi_B)$ of Theorem~\ref{thm:formaloperator} act on
every test sheaf as projections of relative length $\mu(B)$. We use
Theorem~\ref{thm:compactcohom}, Proposition~\ref{prop:eulerlimit} and
Proposition~\ref{c10:prop-act}; the hypotheses are produced in
Sections~\ref{sec:letters}, \ref{sec:factorinput}
and~\ref{sec:factorial}.}

Let $\mathcal B$ be a Boolean algebra with probability
measure $\mu$ and a measure preserving left action
of $G$. Fix $g$ and formal sections with markings
$\phi_B$ for $\mathcal L_g\otimes_{k_0}U$ indexed
by $B\in\mathcal B$, additive over disjoint unions,
with
\[
       \phi_{\eta B}(x,n,\eta\gamma)
                        =\phi_B(x,n,\gamma)\qquad(\eta\in G).
\]
Fix nonzero homogeneous $c_1,c_2\in A$, and use
$c=c_1c_2$, $\delta=\deg c-g$. Assume
\eqref{eq:sheet} and the following data in
Theorem~\ref{thm:seedaction}.

\begin{enumerate}
\item In $C_e$ let $E_e(B)$ be commuting idempotents
preserving the unit, intersection by multiplication
and disjoint union by addition, with
\begin{equation}\label{eq:proportion}
         \operatorname{rk}\rho_e(E_e(B))
                         =\mu(B)\ell(W_e).
\end{equation}
\item Let $\mathsf A_e,\mathsf H_e$ be formal sections with
markings and coefficients in $C_e$, of fixed degrees
$f,\deg c_2-f$ respectively, with
\[
                  \mathsf A_e\mathsf H_e=\mathsf H_e \mathsf A_e=c_2\cdot 1,
\]
a form denoting its image
in the germ at every point, order
and marking.
\item For each $e$ require the formal identities
\begin{align}
       \sigma_e(\phi_B)&=c_1\mathsf H_e E_e(B) \mathsf A_e,
                                  \label{eq:framedidentity}\\
       [\sigma_e(u),\mathsf H_e E_e(B) \mathsf A_e]&=0
                                  \qquad(u\in U).
                                  \label{eq:framedcommute}
\end{align}
Here $[\,,]$ is
the commutator, and \eqref{eq:framedidentity} uses the
coefficientwise extension of $\sigma_e$ followed
by multiplication in the line bundles (a finite sum at each
germ).
\end{enumerate}

\begin{theorem}\label{thm:compactcolour}
Under these hypotheses let $\mathcal V$ be a coherent
sheaf supported in the base of a fixed sheet. Then
$\Psi_c(\phi_B)$ acts on
$\widetilde M\otimes\mathcal V$ along this sheet
as a projection $\Pi_{\mathcal V}(B)$. The projections
satisfy the Boolean identities of $E_e$, commute with
every word operator (with its twist), and
\begin{align}
 \ell\big(H^i(X,\operatorname{im}\Pi_{\mathcal V}(B)
                                      \otimes\mathcal L_b)\big)
      &=\mu(B)\ell\big(H^i(X,\widetilde M
                         \otimes\mathcal V\otimes\mathcal L_b)\big),
                                           \label{eq:exactproportion}\\
 \chi_\ell\big(X,\operatorname{im}\Pi_{\mathcal V}(B)
                                      \otimes\mathcal L_b\big)
      &=\mu(B)\nu\,\chi_\infty(\mathcal V,b).
                                           \label{eq:colouredeuler}
\end{align}
Let $\mathcal V'$ be a second test on a possibly different sheet.
For this comparison one may also use a second coefficient object
giving $M'$ with the same word algebra and the same formal
operators $\Psi_c(\phi_B)$. Put $\mathcal T=\widetilde M\otimes\mathcal V$
and $\mathcal T'=\widetilde{M'}\otimes\mathcal V'$.
Let $\kappa:\mathcal T\to\mathcal T'$ be an $\cO_X$-linear
map such that
\[
 (\kappa\otimes 1_{\mathcal L_a})z_{\mathcal T}
       =z_{\mathcal T'}\kappa
       \qquad(a\in\Gamma,\ z\in\mathcal W_a),
\]
where $z_{\mathcal T}$ and $z_{\mathcal T'}$ denote the two actions
with target twisted by $\mathcal L_a$.
At every common point of the supports
where the marking of the second sheet is $\eta$ times that of the
first, $\kappa$ intertwines, stalkwise, $\Pi_{\mathcal V}(B)$ and
$\Pi_{\mathcal V'}(\eta B)$.
\end{theorem}

\begin{proof}
\proofstep{The projections}
Use the direct sum of the right modules $N^{(j)}(\mathcal V)_b$
over $(j,b)$ to record shifts. All limits have already been
taken separately in each bidegree. Write $\mathsf F=[(\mathsf A_e)_e]$,
$\mathsf H=[(\mathsf H_e)_e]$, $\mathsf E(B)=[(E_e(B))_e]$
and $d_2=\deg c_2$. Their shifts are respectively
$(f,0),(d_2-f,0),(0,0)$. Proposition~\ref{c10:prop-act}(a)
gives
\[
 \mathsf H\mathsf F=\mathsf F\mathsf H=R(c_2).
\]
Each auxiliary scalar multiplication $R(t)$ for a nonzero
homogeneous $t$ commutes with all three operators by centrality
at each level. It is invertible on this sum since each component
is an isomorphism onto the corresponding shifted component.
Its inverse therefore also commutes with all three.
Consequently
\[
 \mathsf F^{-1}=R(c_2)^{-1}\mathsf H:
 N^{(j+f)}(\mathcal V)_b\longrightarrow N^{(j)}(\mathcal V)_b .
\]
Indeed $\mathsf H$ first lands in degree $(j+d_2,b)$, and
multiplication on either side by $\mathsf F$ gives the identity.
Set
\[
 \Pi_{\mathcal V}(B)=\mathsf F^{-1}\mathsf E(B)\mathsf F,
 \qquad T(B)=\mathsf H\mathsf E(B)\mathsf F
            =R(c_2)\Pi_{\mathcal V}(B).
\]
Conjugation by the same $\mathsf F$ preserves sums, products
and the unit. Thus $\Pi_{\mathcal V}(B)$ satisfies the Boolean
identities in each bidegree. It commutes with every $R(t)$
and with the graded $A$-action. At $j=0$ sheafification gives
a projection on $\widetilde M\otimes\mathcal V$ by
\eqref{eq:compacttensor}, denoted by the same symbol.

\proofstep{Commutation}
Take a homogeneous word fraction $z=(F'_e)/t$ of degree $a$
with $l=\deg t$. Let $P=[(\widehat\sigma_e(F'_e))_e]$,
of shift $(l,a)$. At each marked germ and order,
\eqref{eq:framedcommute} says that each generator commutes
with $\mathsf H_eE_e(B)\mathsf A_e$. The same holds for scalar
coefficients and hence for the evaluated polynomial, by closure
under sums and products. By Lemma~\ref{lem:sheetrestriction}
this equality persists on the chosen sheet modulo
$\mathcal J^{[Q_e]}$ for $\mathcal J=\operatorname{Ann}(\mathcal V)$.
Apply Proposition~\ref{c10:prop-act}(a) to the entire polynomial
at each level. This gives $PT(B)=T(B)P$, both composites
taking $(j,b)$ to $(j+l+d_2,b+a)$. Since $P$ also commutes
with $R(c_2)$, cancellation gives $P\Pi_{\mathcal V}(B)
=\Pi_{\mathcal V}(B)P$. By \eqref{eq:compactword} the action
of $z$ is $R(t)^{-1}P$, so it too commutes with the projection.
In auxiliary degree zero this is the sheaf commutation with
target twisted by $\mathcal L_a$. Both cancellations use only
the limit isomorphisms.

\proofstep{The action of $\Psi_c(\phi_B)$}
Put $\mathcal T=\widetilde M\otimes\mathcal V$ and
$\mathcal J=\operatorname{Ann}(\mathcal V)$. Restrict the given
markings to the closed subset $V(\mathcal J)=\operatorname{Supp}\mathcal V$,
which is again the base of a sheet with these markings.
Choose $n\ge1$ with $\mathcal I^n\subseteq\mathcal J$ as in the
proof of Lemma~\ref{lem:sheetrestriction}. This order suffices
for the action on $\mathcal T$ since $\mathcal J\mathcal T=0$.
For the level reductions choose $r\ge1$ bounding the number of
generators of $\mathcal J$ on each chart of a finite affine cover.
Then
\[
 m_e=n\big(r(Q_e-1)+1\big),\qquad
 \mathcal I^{m_e}\subseteq\mathcal J^{r(Q_e-1)+1}
                    \subseteq\mathcal J^{[Q_e]},
\]
since some generator occurs at least $Q_e$ times in each
generating monomial of the middle ideal.

Fix $x\in V(\mathcal J)$ and a coordinate $x_i$ nonzero there.
Choose $N\ge1$ above the threshold of Theorem~\ref{thm:formaloperator}
for $\mathcal J$, and put $s=x_i^N$, $a=Nh$. That theorem gives
one sequence $v_e\in A_{g+Q_e a}\otimes_{k_0}U$ satisfying
\[
 v_e\equiv s^{Q_e}\phi_B(y,m_e,\gamma_y)
               \pmod{\mathcal J_y^{[Q_e]}}
 \qquad(y\in V(\mathcal J),\ e\ge0).
\]
Applying $\sigma_e$ to the generators preserves this congruence
by linearity over the local functions after extension of scalars.
By \eqref{eq:framedidentity} the resulting sections satisfy
\[
 \widehat\sigma_e(\ell(v_e))
   \equiv s^{Q_e}c_1\mathsf H_e E_e(B)\mathsf A_e
                    \pmod{\mathcal J^{[Q_e]}}
\]
on the sheet, since the germs agree everywhere on the support
of the quotient. Both sides have degree $Q_e a+g+\delta=Q_e a+d$
where $d=\deg c$. The words have length one, so
$z(s,v)=(\ell(v_e))_e/c$ belongs to $\mathcal W_a$.

By \eqref{eq:compactact} and \eqref{eq:compactword}, as maps
from $N^{(0)}(\mathcal V)_b$ to $N^{(d)}(\mathcal V)_{b+a}$,
\[
 R(c)z(s,v)=D(s)R(c_1)T(B)
           =R(c)D(s)\Pi_{\mathcal V}(B).
\]
Here $D(s)$ uses $s^{Q_e}$ at level $e$, and $T(B)$ shifts
the auxiliary degree by $d_2$. Cancel $R(c)$ starting at
$(0,b+a)$ by Proposition~\ref{c10:prop-act}(a). Sheafification
gives $z(s,v)=s\Pi_{\mathcal V}(B)$ as operators into
$\mathcal T\otimes\mathcal L_a$ by \eqref{eq:wordcentral}.

At $x$ the $\widetilde{\mathcal W}_x$-action on $\mathcal T_x$
factors through the quotient by $\mathcal J_x\widetilde{\mathcal W}_x$
because local functions act centrally and $\mathcal J_x$ kills
$\mathcal T_x$. Thus \eqref{eq:universalformal} at the fixed order
$n$, with $\mathcal J+\mathcal I^n=\mathcal J$, identifies the
same operator with $s\Psi_c(\phi_B)(x,n,\gamma_x)$. Trivialize
$\mathcal L_a$ by $s$ at $x$ to obtain the claimed equality.
Neither $c_1(x)\ne0$ nor $c_2(x)\ne0$ is needed.
Outside $V(\mathcal J)$ the stalk of $\mathcal T$ is zero.

\proofstep{Lengths}
Write $\mathcal T_j=\widetilde{M^{(j)}}\otimes\mathcal V$
and $H^i_b(\mathcal S)=H^i(X,\mathcal S\otimes\mathcal L_b)$.
For an idempotent $P$ on $\mathcal T_j$ we have
$\mathcal T_j=\operatorname{im}P\oplus\operatorname{im}(1-P)$.
Twisting and applying cohomology preserves this finite direct
sum, so $H^i_b(\operatorname{im}P)=\operatorname{im}H^i_b(P)$.
The latter is a direct summand of the finite projective right
module in Theorem~\ref{thm:compactcohom}. Its length is thus
the rank of $H^i_b(P)$ in the realization of
Subsection~\ref{c07:length}.

For $j=f$ take $P=\mathsf E(B)$ and put
$n_e=h^i(X,\mathcal V_e(f,b))$. Since $E_e(B)$ is a constant
coefficient, Proposition~\ref{c10:prop-act}(b) identifies
$H^i_b(P)$ in \eqref{eq:compactcohom} with the limit of
\[
 p_e=\rho_e(E_e(B))^{\oplus n_e}
       \quad\text{on}\quad W_e^{\oplus n_e}.
\]
Indeed the scalar cohomology map is the identity in any basis.
The lengths $n_e\ell(W_e)$ are bounded by
Theorem~\ref{thm:compactcohom} and the normalization of $W_e$.
Apply Lemma~\ref{lem:boundeddiagrams} to the whole maps $p_e$
and to the identities on their domains. By \eqref{eq:proportion},
\[
 \begin{aligned}
 \ell\big(H^i_b(\operatorname{im}P)\big)
   &=\lim_{\mathcal U}\operatorname{rk}p_e
     =\lim_{\mathcal U} n_e\operatorname{rk}\rho_e(E_e(B))\\
   &=\mu(B)\lim_{\mathcal U} n_e\ell(W_e)
     =\mu(B)\ell\big(H^i_b(\mathcal T_f)\big).
 \end{aligned}
\]
No bound on $n_e$ alone or division by a length is needed.

The isomorphism $\mathsf F:\mathcal T_0\to\mathcal T_f$
preserves the twist $b$ and carries the image of
$\Pi_{\mathcal V}(B)$ onto the image of $P$ by conjugation.
Transporting both lengths back gives \eqref{eq:exactproportion}.
The coordinate cover in Theorem~\ref{thm:compactcohom} gives
vanishing above $m$ for the total and hence for the summand.
Taking the alternating sum for $0\le i\le m$ and applying
Proposition~\ref{prop:eulerlimit} to $\mathcal T_0$ proves
\eqref{eq:colouredeuler}, including when $\nu=0$.

\proofstep{Intertwining}
Fix a common point $x$ and a coordinate chart $U_i$ containing it.
By the chart description following Lemma~\ref{c09:lem-strong},
sections of $\widetilde{\mathcal W}$ there are fractions
$z/x_i^r$ with $r\ge0$ and $z\in\mathcal W_{rh}$.
Trivializing the target twist by $x_i^r$ in the hypothesis on
$\kappa$ shows that it intertwines these actions. Passing to
the stalk only inverts further functions nonzero at $x$,
whose inverses commute with $\kappa_x$ by local linearity.
Thus $\kappa_x$ intertwines all of $\widetilde{\mathcal W}_x$.

Choose $n$ at least as large as the two orders used above to
annihilate $\mathcal V$ and $\mathcal V'$ by $\mathcal I^n$.
Both actions then factor through
$\widetilde{\mathcal W}_x/\mathcal I_x^n\widetilde{\mathcal W}_x$,
and $\kappa_x$ intertwines the action of every class by taking
any lift. Write the two markings at $x$ as $\gamma,\eta\gamma$.
Since $\phi_{\eta B}(y,m,\delta')=\phi_B(y,m,\eta^{-1}\delta')$
for all marked germs, left equivariance in
Theorem~\ref{thm:formaloperator} gives in this quotient
\[
 \Psi_c(\phi_{\eta B})(x,n,\eta\gamma)
       =\Psi_c(\phi_B)(x,n,\gamma).
\]
Their respective actions are the two projections by the
identification already proved and compatibility in the order.
Consequently
\[
 \kappa_x\Pi_{\mathcal V}(B)_x
    =\Pi_{\mathcal V'}(\eta B)_x\kappa_x .
\]
Only the relation between the markings at $x$ enters this step.
\end{proof}

\subsection{Variation of the coefficient object}\label{c10:variation}

\sectionopening{In this subsection, we let the coefficient object $W$
vary and obtain an exact functor $W\mapsto M(W)$
(Proposition~\ref{c10:prop-variation}), using
Proposition~\ref{prop:levelaction}, Lemma~\ref{lem:boundeddiagrams} and
Theorem~\ref{thm:compactcolour}; it is used in
Theorems~\ref{thm:coefficientobjects} and~\ref{thm:colourquotient}.}

Suppose now that there is a fixed $k_0$-linear
abelian category $\mathcal D$ with additive length
and exact $k_0$-linear functors
$T_e:\mathcal D\to\mathcal D_e$ of scale
$Q_e^{-d}$. Take $W_e=T_e(W)$ and
$\nu=\ell(W)$ in the preceding results.
Use the same $C_e$ and $\sigma_e$ for every $W$,
with $\rho_e$ taking values in the endomorphisms
of $T_e$ and with the indicated action on scalars.
The Boolean and rank hypotheses are imposed
at each object.

Fix the common category, ultrafilter and limit functor of
Lemma~\ref{lem:boundeddiagrams} for all $W$, together with the
right module realization of $\mathcal A_\infty$ over a single ring $R$
as in Subsection~\ref{c07:length}.

\begin{proposition}\label{c10:prop-variation}
$W\mapsto M(W)$ is an exact $k_0$-linear functor to graded left
$\mathcal W$-modules with commuting right $R$-action. In each
degree $b$ the scale for both lengths and ranks is
\begin{equation}\label{eq:rootscale}
          \lim_{\mathcal U}
                    \frac{h^0(X,\mathcal L_b^{Q_e})}{Q_e^d}.
\end{equation}
The maps $M(u)$ intertwine the projections
of Theorem~\ref{thm:compactcolour} on every test.
\end{proposition}

\begin{proof}
For $u:W\to W'$ and fixed $g,b$, put $n_e(g,b)=\dim_{k_0} A_{Q_e b+g}$.
At level $e$ take $T_e(u)^{\oplus n_e(g,b)}$ in a basis of this
section space. This prescription preserves identities, composition
and addition. Inverse Frobenius acts on the entries of a change
of section basis. The resulting scalar matrix intertwines the two
coordinate descriptions of the direct sum map, since each copy
uses the same $T_e(u)$. For $\lambda\in k_0$ we have
$T_e(\lambda u)=\lambda T_e(u)$, giving ordinary linearity in $u$.

Write $\rho_{e,W}$ for evaluation at $W$. For $r\in C_e$,
\[
 T_e(u)\rho_{e,W}(r)=\rho_{e,W'}(r)T_e(u)
\]
by naturality. Thus the direct sum maps intertwine each block
of the polynomial evaluations of Theorem~\ref{thm:seedaction}
as well as multiplication by $y^{Q_e}$ for homogeneous $y\in A$.
By Lemma~\ref{lem:degreeestimate} with $\mathcal F=\mathcal L_g$,
$n_e(g,b)=O(Q_e^d)$, so $n_e(g,b)Q_e^{-d}\ell(W)$ is bounded
for each fixed $g,b,W$. Lemma~\ref{lem:boundeddiagrams} therefore
passes the maps and their identities to the common limit.
Proposition~\ref{prop:levelaction} gives $\mathcal W$-linearity
at $g=0$: the maps intertwine both numerator and auxiliary
denominator in \eqref{eq:leveldef}, hence also division by that
isomorphism at the target degree.

Each short exact sequence stays exact at level $e$ by exactness
of $T_e$ and finite direct sums. Exactness passes to the limit
by Lemma~\ref{lem:boundeddiagrams} and to right modules by the
split realization. This proves exactness since kernels and
cokernels of graded module maps are computed degreewise.
Moreover $T_e$ preserves images, so the rank formula there gives
\[
 \operatorname{rk}M(u)_b
   =\lim_{\mathcal U} n_e(0,b)Q_e^{-d}\operatorname{rk}u
   =\left(\lim_{\mathcal U}
        \frac{h^0(X,\mathcal L_b^{Q_e})}{Q_e^d}\right)
       \operatorname{rk}u .
\]
Taking $u=1_W$ gives the length assertion even for zero scale.

Finally $\widetilde{M(u)}\otimes1_{\mathcal V}$ intertwines the
homogeneous word actions with their twists by localization.
Both objects use the same $\Psi_c(\phi_B)$ and the same sheet,
so Theorem~\ref{thm:compactcolour} with $\eta=1$ gives the
projection identity at each stalk and hence on the sheaves.
\end{proof}

\section{Producing the operations of the generators}\label{sec:letters}

\sectionopening{In this section, we construct the global sections
$\sigma_e(u)$ and the identities \eqref{eq:framedidentity},
\eqref{eq:framedcommute} assumed in Theorem~\ref{thm:compactcolour}
from separate formal data: the matrices $\mathsf A_e,\mathsf H_e$ and
linear functionals $\lambda_e$ (Subsection~\ref{c10:invariant},
Proposition~\ref{prop:letters}). A common scalar denominator is chosen
before $e$, the coefficient algebras and the objects carrying their
actions, by the scalar extension condition \eqref{eq:nearformal}
(Subsection~\ref{c10:scalar}). Subsection~\ref{c10:combine}
(Lemma~\ref{lem:combineletters}) combines independently given
coefficient actions. The results are applied in
Sections~\ref{sec:factorinput} and~\ref{sec:factorial}.}

\subsection{Scalar extension on the total space}\label{c10:scalar}

\sectionopening{In this subsection, we reformulate condition
\eqref{eq:nearformal} by denominators and transfer it along dominant
morphisms (Lemma~\ref{lem:formaltransfer}), field extensions and
products (Proposition~\ref{prop:formalproduct}), extending
Theorem~\ref{thm:relativeformal} and Proposition~\ref{prop:genfield}
of Section~\ref{sec:formalray}.}

For this subsection use any field $K$, an integral
projective scheme $X$ with a fixed embedding, and
a nonempty closed subset $Z$ with coherent defining
ideal $\mathcal I$. Consider the condition
\begin{equation}\label{eq:nearformal}
 \Gamma(\text{near }Z,\cO_X(j))
    \ \xrightarrow{\ \sim\ }\ 
            \widehat\Gamma_{\mathcal I}(X,\cO_X(j))
      \quad\text{with both spaces finite dimensional}
           \qquad (j\in\Z),
\end{equation}
with notation as in Section~\ref{sec:formalray}.
This condition is used when $Z$ is not given by an ample complete
intersection on $X$.

\begin{lemma}\label{lem:formaltransfer}
Condition~\eqref{eq:nearformal} is equivalent to the
following: for each $j$
and $x\in Z$ there is a homogeneous form $s$ with
$s(x)\ne0$, which can be taken in the homogeneous coordinate domain,
such that
\[
  s\cdot\widehat\Gamma_{\mathcal I}(X,\cO_X(j))\subseteq
  \operatorname{im}\big(H^0(X,\cO_X(j+\deg s))\big).
\]
Under this condition the assertions of
Theorem~\ref{thm:relativeformal} hold for every
dominant $K$-morphism $Y\to X$ from an integral projective $Y$,
with inverse-image support. In particular
on $X$ itself they hold for every line
bundle $\mathcal L$, and the
denominator at $x$ can be chosen simultaneously for formal
sections of $\mathcal L$ with coefficients in every $K$-vector
space $V$.
\end{lemma}

\begin{proof}
\proofstep{Equivalence}
Fix $j$. A section near $Z$ is represented on some open
neighbourhood of $Z$. If its completion vanishes, its germ at
any $x\in Z$ lies in $\bigcap_{n\ge1}\mathcal I_x^n\cO_X(j)_x=0$
by Krull intersection
\cite[Lemma 10.51.4, \href{https://stacks.math.columbia.edu/tag/00IP}{00IP}]{Stacks}
for the proper ideal in the Noetherian local ring and the finite
free stalk. As $Z$ is nonempty, the section vanishes on a
nonempty open. A section of a line bundle on an integral scheme
is determined by its generic value, by trivializing on affine
opens and embedding their rings in the function field. This
proves injectivity for both neighbourhood and global sections
in every twist.

Suppose the denominator condition holds. For a formal section
$\xi$ and each $x\in Z$ let $u_x$ be the unique global section
lifting $s_x\xi$. For $x,y\in Z$ the global section
$s_yu_x-s_xu_y$ has zero completion along all of $Z$, so it is
zero by injectivity. Thus $u_x/s_x$ and $u_y/s_y$ agree on the
whole overlap of their nonvanishing charts, even if that overlap
misses $Z$. They glue on the union of the charts, a neighbourhood
of $Z$. At every order this section reduces to $\xi$ since
$s_x$ trivializes its twist on its chart and these charts cover
the underlying space of every thickening. This proves surjectivity.

Now fix one $x\in Z$. The map $\xi\mapsto u_x$ is linear by
uniqueness and injective since the glued section is determined
by its restriction to the nonempty chart of $s_x$. Its target
is finite dimensional by properness over $K$ and coherence of
$\cO_X(j+\deg s_x)$
\cite[Proposition 30.19.1, \href{https://stacks.math.columbia.edu/tag/02O5}{02O5}]{Stacks}.
This proves the finiteness in \eqref{eq:nearformal}.

Conversely assume \eqref{eq:nearformal}. Represent a finite basis
of formal sections by sections on a common neighbourhood $U$ of
$Z$, taking a finite intersection. Write $B$ for the homogeneous
coordinate domain. For the prescribed $x\in Z$ choose a form
$t\in B$ of positive degree with $x\in D_+(t)\subseteq U$,
using the basis of the Proj topology. On this open the basis
sections have the form $a_i/t^{n_i}$ with
$a_i\in B_{j+n_i\deg t}$ by
\cite[Lemma 27.8.4(2), \href{https://stacks.math.columbia.edu/tag/01M7}{01M7}]{Stacks}
applied to $B(j)$. Choose $N\ge1$ at least as large as every
$n_i$. Multiplication by $s=t^N$ gives the global numerators
$a_it^{N-n_i}$ on this chart, hence on all of $U$ by generic
determination. Completing and taking linear combinations gives
the required single denominator. The empty basis requires no
bound beyond $N\ge1$.

\proofstep{Dominant morphisms}
Let $f:Y\to X$ be as stated, $Z_Y=f^{-1}(Z)$,
$\mathcal J=\mathcal I\cO_Y$, and $\mathcal L$ torsion-free
coherent on $Y$. As in Theorem~\ref{thm:relativeformal}, $f$
is proper and onto. The opens $f^{-1}(U)$ for $U$ containing
$Z$ are cofinal among neighbourhoods of $Z_Y$. Indeed, given
such a neighbourhood $W$, take $U=X\setminus f(Y\setminus W)$,
open by properness. Then $Z\subseteq U$ and $f^{-1}(U)\subseteq W$.

The construction preceding \eqref{eq:formalinj} uses only
properness, dominance and the projective embedding of the
integral base to embed the coherent torsion-free sheaf
$\mathcal G=f_*\mathcal L$ into $\mathcal E=\cO_X(a)^l$.
Write $\mathcal Q$ for the cokernel. The first two arrows
of \eqref{eq:formalinj} and \eqref{eq:nearformal} now give
\[
 \widehat\Gamma_{\mathcal J}(Y,\mathcal L)
 \simeq\widehat\Gamma_{\mathcal I}(X,\mathcal G)
 \lhook\joinrel\longrightarrow\widehat\Gamma_{\mathcal I}(X,\mathcal E)
 \simeq\Gamma(\text{near }Z,\mathcal E).
\]
Indeed on each Noetherian affine open of $X$ the first arrow
uses formal functions in degree zero for the proper restriction
of $f$, and the injection uses exactness of completion on finite
modules \cite[Theorem 30.20.5 and Lemma 10.97.1,
\href{https://stacks.math.columbia.edu/tag/02OC}{02OC} and
\href{https://stacks.math.columbia.edu/tag/00MA}{00MA}]{Stacks}.
These comparisons glue as in \eqref{eq:formalinj}. The last
space is finite dimensional by \eqref{eq:nearformal} applied
to the finite sum of twists.

Represent the image of a formal section by $e$ on a neighbourhood
$U$ of $Z$ and cover $U$ by affine opens contained in $U$.
On each the image of $e$ in $\mathcal Q$ reduces to zero at
every order. Thus its germ at $x\in Z$ lies in
$\bigcap_n\mathcal I_x^n\mathcal Q_x=0$ by the same Krull
intersection theorem. Shrink $U$ to the open where this image
has zero germ. The unique local lifts of $e$ to $\mathcal G$
then glue and give a section of $\mathcal L$ on $f^{-1}(U)$.
Its completion is the prescribed one by the completed injection
on this smaller open, since every quotient at finite order is
supported on $Z$ or $Z_Y$ respectively.

For $y\in Z_Y$ the kernels of reduction to
$\mathcal L_y/\mathfrak m_y^n\mathcal L_y$ decrease since
$\mathcal J_y\subseteq\mathfrak m_y$. A section near $Z_Y$
invisible in all these quotients has zero germ at $y$ by Krull
intersection, hence vanishes by integrality and torsion freeness.
This proves injectivity of completion and, by stabilization of
the kernels in the finite dimensional formal space, detection
by one order for each $y,\mathcal L$. For coordinate twists
on $Y$ the preceding basis argument on $Y$ gives a denominator
with numerators in its coordinate ring. Multiplying them and the
denominator by the same power of a coordinate nonzero at $y$
realizes every sufficiently large denominator degree.

Take $f$ to be the identity for an arbitrary line bundle
$\mathcal L$ on $X$. To clear a basis on a common neighbourhood
of $Z$, choose $t$ of positive degree $q$ as above. On each
coordinate chart $D_+(x_i)$ its intersection with $D_+(t)$
is the principal open of $t/x_i^q$. By the localization
calculation in Lemma~\ref{lem:changebound}, one common power
$t^N$ therefore extends all basis sections to sections of
$\mathcal L(Nq)$ on each chart. They agree on overlaps by
generic determination and glue globally. The cleared identities
hold on the original neighbourhood for the same reason.

\proofstep{Coefficients in $V$}
Put $F_n=H^0(X,\mathcal L/\mathcal I^n\mathcal L)$ and
$F=\varprojlim_n F_n$. For every $K$-vector space $V$ the
order-$n$ section space with coefficients in $V$ is canonically
$F_n\otimes_K V$. Indeed reduction modulo $\mathcal I^n$
commutes with a direct sum of copies of $\mathcal L$.
On a finite affine cover with affine intersections, sections
are the kernel of the difference of the two restriction maps
on finite products. Tensoring over $K$ preserves this kernel
and the finite products, and gives the required sections on
each affine. The identifications commute with reduction.

Write $\pi_n:F\to F_n$ for the projections. The kernels
decrease and have zero intersection. By the finite dimensionality
proved above, some $\pi_{n_0}$ is injective. We claim that
\[
 F\otimes_K V\longrightarrow
 \varprojlim_n(F_n\otimes_K V)
   =\widehat\Gamma_{\mathcal I}(X,\mathcal L\otimes_K V),
 \qquad \xi\otimes v\longmapsto(\pi_n(\xi)\otimes v)_n
\]
is an isomorphism. Injectivity follows already at $n_0$.
For a compatible family $(w_n)$, expand $w_{n_0}$ in the
images under $\pi_{n_0}$ of a basis $\xi_1,\ldots,\xi_m$ of
$F$, extended to a basis of $F_{n_0}$. Every contraction
$(1\otimes\lambda)w_n$ with $\lambda:V\to K$ gives a compatible
scalar family as $n$ varies. Its value at $n_0$ belongs to
$\pi_{n_0}(F)$. Since linear functionals separate vectors
by extension of a basis, the coefficients of the added basis
vectors in $w_{n_0}$ vanish. Thus
$w_{n_0}=\sum_{i=1}^m\pi_{n_0}(\xi_i)\otimes v_i$.
Subtract the image of $\sum_i\xi_i\otimes v_i$. Every contraction
of the difference vanishes at $n_0$, hence at every order.
Expanding in a basis of each $F_n$ and separating coefficients
again proves that the difference is zero.

The comparison is natural in $V$ by its formula. In particular
all orders of a given family use a common coefficient subspace
of dimension at most $\dim_K F$. For fixed $x,\mathcal L$ use
the scalar denominator $s$ chosen above and global lifts $u_i$
of $s\xi_i$. Then $\sum_i u_i\otimes v_i$ lifts the cleared
family. Thus $s$ is independent of both $V$ and the family.
\end{proof}

\begin{proposition}\label{prop:formalproduct}
Condition~\eqref{eq:nearformal} passes to any
extension of the ground field under which $X$
remains integral. It passes to products of pairs
$(X_i,Z_i)$ with that condition, using the product
support and the Segre embedding, provided the
product is integral. In Proposition~\ref{prop:genfield} one may replace
the hypotheses on the base pair from
Proposition~\ref{prop:baseformal} by the following assumptions.
Let $X_0$ be integral projective with a fixed embedding and
$Z_{00}$ a nonempty closed subset satisfying \eqref{eq:nearformal}
on $X_0$. Retain all the other hypotheses of
Proposition~\ref{prop:genfield}. Then its conclusions hold,
and \eqref{eq:nearformal} holds also on $P$ along $g^{-1}Z_{00}$.
\end{proposition}

\begin{proof}
\proofstep{Field extension}
For a field extension $K'/K$ write $p:X'=X_{K'}\to X$,
$\mathcal I'=\mathcal I\cO_{X'}$ and $Z'=p^{-1}(Z)$.
Each $x\in Z$ has a point above it since the fibre is the
spectrum of $\kappa(x)\otimes_K K'$, a nonzero ring by
extension of a vector space basis. We use the extended ideal
even when its quotient is nonreduced.

Fix $j$ and put $\mathcal L=\cO_X(j)$,
$\mathcal L'=p^*\mathcal L=\cO_{X'}(j)$ for the induced embedding.
On an affine chart with ring $R$, ideal $I$ and module $M$
for $\mathcal L$, set $R'=R\otimes_K K'$. Products of generators
give $(IR')^n=I^nR'$, so
\[
 (M\otimes_K K')/(IR')^n(M\otimes_K K')
      \simeq (M/I^nM)\otimes_K K'.
\]
These identifications commute with restriction and reduction.
Since tensoring over $K$ preserves kernels and finite products,
the finite affine cover and its pairwise intersections give
\[
 H^0(X',\mathcal L'/(\mathcal I')^n\mathcal L')
   \simeq H^0(X,\mathcal L/\mathcal I^n\mathcal L)\otimes_K K'.
\]
Apply the coefficient comparison of Lemma~\ref{lem:formaltransfer}
on $X$ with $V=K'$. It follows that the natural map
\[
 \widehat\Gamma_{\mathcal I}(X,\mathcal L)\otimes_K K'
    \longrightarrow
 \widehat\Gamma_{\mathcal I'}(X',\mathcal L')
\]
is an isomorphism, including for extensions of infinite degree.

Given $y\in Z'$, take the denominator $s$ of
Lemma~\ref{lem:formaltransfer} at $x=p(y)$ for this $j$.
Its coordinate polynomial over $K'$ is nonzero at $y$ since
the value at $x$ extends along $\kappa(x)\hookrightarrow\kappa(y)$.
Every formal section upstairs is a finite $K'$-linear combination
of pullbacks by the isomorphism just proved. Multiplying by
$p^*s$ gives the same combination of pullbacks of global
numerators. Thus the denominator criterion applies on the
projective scheme $X'$, integral by hypothesis, with nonempty
support $Z'$. This proves \eqref{eq:nearformal} there without
assuming any comparison for sections on neighbourhoods upstairs.

\proofstep{Products at finite order}
For two factors write $X=X_1\times_K X_2$, and use the same
symbols $\mathcal I_i$ for the ideals extended to $X$.
The product support is defined by $\mathcal I=\mathcal I_1+\mathcal I_2$.
It is nonempty since for $x_i\in Z_i$ the ring
$\kappa(x_1)\otimes_K\kappa(x_2)$ is nonzero.
For $n\ge1$ put $\mathcal J_n=\mathcal I_1^n+\mathcal I_2^n$.
Every product of $2n-1$ factors from the two ideals has
at least $n$ from one of them. Hence
\[
 \mathcal I^{2n-1}\subseteq\mathcal J_n\subseteq\mathcal I^n.
\]
Reduction from order $2n-1$ for $\mathcal I$ to $\mathcal J_n$
and from $\mathcal J_n$ to order $n$ for $\mathcal I$ gives
inverse maps on compatible families of sections. Indeed the two
composites at index $n$ are the ordinary transitions from
$2n-1$ to $n$ in the respective systems.

Let $Y_{i,n}$ be cut out by $\mathcal I_i^n$ on $X_i$, and
let $L_i$ be a line bundle on $X_i$. Write $L_{i,n}$ for its
restriction. On a pair of affine charts with rings $R_i$,
ideals $I_i$ and modules $M_i$ for $L_i$, the quotient by
$\mathcal J_n$ has ring and external product module
\[
 (R_1/I_1^n)\otimes_K(R_2/I_2^n),\qquad
 (M_1/I_1^n M_1)\otimes_K(M_2/I_2^n M_2).
\]
Indeed quotienting the tensor product first by multiples of
$I_1^n$ and then by multiples of $I_2^n$ gives these expressions
by right exactness. Thus the thickening is
$Y_{1,n}\times_K Y_{2,n}$ with bundle $L_{1,n}\boxtimes L_{2,n}$.

Choose finite affine covers of the two thickenings. Let
$d_i:C_i^0\to C_i^1$ take differences of restrictions from
the product of section spaces on the charts to the product
on pairwise intersections, which are affine by separatedness.
The product cover has space of chart families $C_1^0\otimes_K C_2^0$
by the affine formula and finiteness. Its gluing condition is
\[
 \ker(d_1\otimes1)\cap\ker(1\otimes d_2)
       =(\ker d_1)\otimes_K(\ker d_2).
\]
Indeed agreement when just one chart index changes implies
agreement on a mixed overlap by changing the first index and
then the second there. For the equality, take the first kernel
using exactness over $K$, obtaining $(\ker d_1)\otimes_K C_2^0$.
On this subspace the second condition takes the kernel of
$1\otimes d_2$ with first factor $\ker d_1$, giving the formula.
Consequently the external product induces an isomorphism
\[
 H^0(Y_{1,n},L_{1,n})\otimes_K H^0(Y_{2,n},L_{2,n})
 \xrightarrow{\ \sim\ }
 H^0(Y_{1,n}\times_K Y_{2,n},L_{1,n}\boxtimes L_{2,n}).
\]
It respects reduction in $n$ and multiplication of sections
by the affine tensor formulas. The factor spaces are finite
dimensional by projectivity and coherence
\cite[Proposition 30.19.1, \href{https://stacks.math.columbia.edu/tag/02O5}{02O5}]{Stacks}.
No reducedness of the thickenings was used.

\proofstep{Inverse limits}
Let $(V_n),(W_n)$ be inverse sequences of $K$-vector spaces
indexed by $n\ge1$. Put $V=\varprojlim_n V_n$ and
$W=\varprojlim_n W_n$. If $V$ and each $V_n$ are finite
dimensional, the canonical comparison
\[
 V\otimes_K W\longrightarrow\varprojlim_n(V_n\otimes_K W_n),
 \qquad (v_n)_n\otimes(w_n)_n\longmapsto(v_n\otimes w_n)_n
\]
is an isomorphism. No finiteness is needed on the second sequence.

Indeed for fixed $n$ the images of $V_m$ in $V_n$ decrease as
$m$ increases, hence stabilize at a subspace $V'_n$. Choose
$m$ large enough to realize both $V'_{n+1}$ and $V'_n$.
Factoring the transition from $m$ through $n+1$ shows that
$V'_{n+1}$ maps onto $V'_n$. Every element of $V'_n$ therefore
extends to a compatible family by successive lifting for higher
indices and restriction for lower ones. Conversely every
compatible family takes values in the stable images. Thus
$V'_n$ is the image of $V$. The kernels of $V\to V'_n$
decrease with zero intersection and stabilize by finite
dimensionality of $V$. Hence on a tail these projections identify
the system $(V'_n)$ with the constant system $V$.

For a compatible tensor family, its component at $n$ comes
from $V_m\otimes_K W_m$ for any $m\ge n$. Taking $m$ large
for this $n$ shows that it lies in $V'_n\otimes_K W_n$,
a subspace by exactness over $K$. These components remain
compatible in the subspaces, so replacing $V_n$ by $V'_n$
does not change the tensor limit. Restricting to a tail also
preserves the limit since earlier components are determined
by restriction. On that tail a basis of $V$ identifies a
compatible tensor family with $\dim_K V$ compatible families
in $(W_n)$. This proves bijectivity, including when $V=0$.
The displayed formula shows naturality independently of the basis.

Apply this with $V_n=H^0(Y_{1,n},L_{1,n})$ and
$W_n=H^0(Y_{2,n},L_{2,n})$. Their limits are finite dimensional
by Lemma~\ref{lem:formaltransfer} on the factors. The comparison
and the preceding cofinality calculation identify formal sections
of $L_1\boxtimes L_2$ along the product support with the tensor
product of the two formal section spaces, by external multiplication
at each order. In particular every such section is a finite sum
of external products.

\proofstep{A common denominator for the Segre embedding}
For $r\ge1$ factors let $X=\prod_{i=1}^r X_i$ over $K$,
with projections $p_i$. Write $\mathcal I_i$ also for the
extended ideals on $X$. For $\mathcal I=\sum_i\mathcal I_i$
we have
\[
 \mathcal I^{r(n-1)+1}\subseteq\sum_i\mathcal I_i^n
       \subseteq\mathcal I^n
\]
by counting factors in each monomial. The product support is
nonempty since the tensor product over $K$ of the residue fields
of any chosen points in the $Z_i$ is nonzero.
For the middle ideal the thickening is the product of the
$Y_{i,n}$ by the affine quotient formula. Iterating the two
gluing kernels gives the tensor product of their section spaces.
Indeed at each step a product of the preceding affine covers
is again a finite affine cover with affine intersections.
The inverse limit comparison applies successively, taking one
factor as the first sequence and the tensor product of the
remaining sequences as the second. This uses finite dimensionality
on the individual factors alone.

For the Segre embedding,
$\cO_X(j)=\boxtimes_i\cO_{X_i}(j)$ for every integer $j$,
by iterating the construction in
\cite[Lemma 27.13.6, \href{https://stacks.math.columbia.edu/tag/01WD}{01WD}]{Stacks}
on the ambient projective spaces and restricting to the product.
Fix $j$ and a point $y$ of the product support. At $p_i(y)$
choose a clearing form $s_i$ for twist $j$ by
Lemma~\ref{lem:formaltransfer} and a nonvanishing coordinate $u_i$.
Choose $D\ge\max(1,-j,\deg s_1,\ldots,\deg s_r)$ and put
\[
 t_i=s_i u_i^{D-\deg s_i},\qquad t=\boxtimes_i t_i .
\]
The value of $t$ at $y$ is nonzero by the field inclusions
$\kappa(p_i(y))\hookrightarrow\kappa(y)$. It is a coordinate
form of degree $D$ for the Segre embedding. Indeed in each
product of monomials, group the $D$ variables from each factor
into $D$ tuples, each tuple taking one variable from every
factor and thus giving one Segre coordinate.

Every formal section of twist $j$ is a finite sum of external
products $\boxtimes_i\xi_i$ by the comparison just proved.
Each $t_i\xi_i$ lifts to a global section of $\cO_{X_i}(j+D)$.
The external products of these lifts, summed over the chosen
decomposition, therefore lift the section multiplied by $t$
to a global section of $\cO_X(j+D)$. The same $t$ works for
all the formal sections at this $j,y$. Apply the denominator
criterion of Lemma~\ref{lem:formaltransfer} to the full integral
product. No application to an intermediate product is needed.

\proofstep{The generic fibre}
Keep $k_0,P=\operatorname{Proj}A$ and the everywhere defined
maps $g,q$ of Subsection~\ref{c09:generic}, including joint
dominance of $(g,q)$. We explain which parts of the proof of
Proposition~\ref{prop:genfield} survive without regularity of
$X_0$ or a presentation of $Z_{00}$ by fewer than $\dim X_0$
positive-degree equations.

For $K=k_0(u_1,\ldots,u_e)$ the coordinate ring of the base
change of a nonempty affine chart with ring $R$ on $X_0$ is
\[
 (k_0[u_1,\ldots,u_e]\setminus\{0\})^{-1}R[u_1,\ldots,u_e].
\]
It is a domain, and these charts share the generic point with
field $k_0(X_0)(u_1,\ldots,u_e)$. Thus $X=(X_0)_K$ is integral.
The field extension argument gives \eqref{eq:nearformal} for
$X$ along the nonempty $Z_0=(Z_{00})_K$.

The localization and graph arguments of
Proposition~\ref{prop:genfield} concern $P,q$ alone. They give
the integral projective generic fibre $Y=\operatorname{Proj}B$,
$B=K[A_1]\subset\operatorname{Frac}A$, and identify its points
and local rings with those of $P$ over the generic point of
$U_0$. Joint dominance gives the injection
$k_0(X_0)(u_1,\ldots,u_e)\hookrightarrow k_0(P)$, hence dominance
of $f:Y\to X$. Thus $f$ is onto by properness, and
$Z=f^{-1}Z_0$ corresponds to the nonempty $\mathcal T$.
Lemma~\ref{lem:formaltransfer} applied to $f$ now gives finite
dimensionality of the sections of $\cO_Y(j)$ near $Z$.

At corresponding points $y,z$, every nonzero polynomial in the
parameters over $k_0$ is a unit in $A_{(z)}$ since $q(z)$ is
generic. Thus $K\subseteq A_{(z)}$. Clearing the coefficients
of a homogeneous element of $B$ by equal-degree fractions in
$A_{(z)}$ gives its asserted representation, with nonvanishing
detected by $y\cap A=z$. Applying this to both terms of a local
fraction gives \eqref{eq:nearH} exactly as in
Proposition~\ref{prop:genfield}.

Fix $j$ and take a finite $K$-basis of $H_j$.
At each $z\in\mathcal T$ multiply the denominators in
\eqref{eq:nearfrac} of these basis elements to obtain
$s_z\notin z$ with
\[
 s_zH_j\subseteq\operatorname{span}_K A_{j+\deg s_z}
                  =B_{j+\deg s_z}.
\]
The empty product is $1$. Finitely many $D_+(s_z)$ cover
$\mathcal T$ by Noetherianity of $P$. For every $d$ at least
the largest selected degree, multiply each selected $s_z$ by
$v^{d-\deg s_z}$ for every member $v$ of a basis of $A_1$.
These forms still cover since some $v$ is nonzero at each point,
and all clear into $B_{j+d}$.

Finally $g:P\to X_0$ is dominant over $k_0$. Applying
Lemma~\ref{lem:formaltransfer} directly to $g$ and each twist
on $P$ proves \eqref{eq:nearformal} along the full inverse image
$g^{-1}Z_{00}$. Any later requirement of regularity on $P$
along $\mathcal T$ remains a separate hypothesis.
\end{proof}

\subsection{An invariant matrix of formal sections}\label{c10:invariant}

\sectionopening{In this subsection, we prove
Proposition~\ref{prop:letters}: the products
$t\mathsf H_e\lambda_e(u)\mathsf A_e$ have global representatives
$\sigma_e(u)$ satisfying the hypotheses of
Theorem~\ref{thm:compactcolour}, with one denominator $t$, by
Lemmas~\ref{lem:sheetrestriction} and~\ref{lem:formaltransfer}.}

Return to the assumptions of
Section~\ref{sec:formalop}, and suppose
\eqref{eq:nearformal}. Let the Boolean data
$\mathcal B,\mu$, degree $g$ and sections $\phi_B$
be as in Theorem~\ref{thm:compactcolour}.
Fix nonzero homogeneous forms $c_0,c_2$ and an
auxiliary degree $f$. At each level suppose
there are a $k_0$-algebra $C_e$, an object
$W_e$ with the specified action $\rho_e$ and
the idempotents $E_e(B)$ as in
\eqref{eq:proportion}. Suppose also that there
are the following data.
\begin{enumerate}
\item A representation $U_e:G\to C_e^\times$
with $U_e(\eta)E_e(B)=E_e(\eta B)U_e(\eta)$.
\item Formal sections $\mathsf A_e,\mathsf H_e$
as in Theorem~\ref{thm:compactcolour}, with
$\mathsf A_e\mathsf H_e=\mathsf H_e\mathsf A_e=c_2\cdot1$.
Under $\gamma\mapsto\eta\gamma$
they become
\[
          U_e(\eta)\mathsf A_e,\qquad
               \mathsf H_e U_e(\eta)^{-1}
\]
respectively.
\item A $k_0$-linear map $u\mapsto \lambda_e(u)$
on $U$ into formal sections with markings of degree
$\deg c_0-g$ with coefficients in $C_e$. Require
\begin{align}
  \lambda_e(\phi_B)&=c_0 E_e(B),&
  [\lambda_e(u),E_e(B)]&=0 .\label{eq:linearsymbol}
\end{align}
We extend linearly on the coefficient of a
section at each germ, multiplying the scalar
forms. Under $\gamma\mapsto\eta\gamma$,
$\lambda_e(u)$ becomes
$U_e(\eta)\lambda_e(u)U_e(\eta)^{-1}$.
\end{enumerate}

\begin{proposition}\label{prop:letters}
There is a nonzero homogeneous $t$, depending
only on the scalar geometry and on
$\deg c_0+\deg c_2-g$, such that for all these data
there are linear maps $\sigma_e$ satisfying
\eqref{eq:framedidentity} and \eqref{eq:framedcommute}
with
\[
          c_1=t c_0,\qquad
          \delta=\deg(t c_0 c_2)-g .
\]
With $U$ and its basis fixed, the algebra $\mathcal W$ can be
fixed before choosing coefficient objects and realizations.
Under the sheet condition \eqref{eq:sheet}, the same holds for
the formal operators $\Psi_{t c_0 c_2}(\phi_B)$.
\end{proposition}

\begin{proof}
\proofstep{Choosing the denominator}
Put $d_*=\deg c_0+\deg c_2-g$ and fix $x_0\in Z$.
For $a\in\Gamma$ write
$F_a=\widehat\Gamma_{\mathcal I}(X,\mathcal L_a)$.
Apply Lemma~\ref{lem:formaltransfer} to $\mathcal L_{d_*}$
at $x_0$ to choose a homogeneous $t$ with $t(x_0)\ne0$
clearing $F_{d_*}$. Then $\delta=d_*+\deg t$.
The restriction $A_\delta\to F_\delta$ is injective by
Krull intersection at $x_0$ and generic determination as in
that lemma. Hence there is a unique linear map
\[
 L_t:F_{d_*}\longrightarrow A_\delta
 \qquad L_t(\xi)|_{\mathcal I^n}=t\xi_n\quad(n\ge1).
\]
Indeed each cleared section has a unique global lift and uniqueness
preserves linear combinations. For any coefficient space $C$,
$L_t\otimes1_C$ gives the corresponding lifts by the natural
tensor comparison of Lemma~\ref{lem:formaltransfer}. They too
are unique since tensoring over $k_0$ preserves the injection.
Thus this choice precedes all the level data.

\proofstep{Descent from the markings}
At each level set $P_e(u)=\mathsf H_e\lambda_e(u)\mathsf A_e$.
The degrees add to $(\deg c_2-f)+(\deg c_0-g)+f=d_*$.
At every point and order, writing $D=U_e(\eta)$, the change
$\gamma\mapsto\eta\gamma$ sends this product to
\[
 (\mathsf H_eD^{-1})(D\lambda_e(u)D^{-1})(D\mathsf A_e)
     =P_e(u).
\]
Since left translations are transitive, the value is independent
of the marking. The transport rule under generization therefore
reduces to ordinary restriction. Use the trivial group with its
unique marking on all of $Z$, which requires no global sheet
for the original group. The sheaf $\mathcal L_{d_*}\otimes_{k_0}C_e$
is flat as a direct sum of line bundles. Lemma~\ref{lem:sheetrestriction}
with $\mathcal J=\mathcal I^n$ thus gives a section at every order.
The reduction from $n+1$ has the same germs as the section at
$n$, so uniqueness gives compatibility and also linearity in $u$.
We obtain a map $\overline P_e:U\to F_{d_*}\otimes_{k_0}C_e$.

Define
\[
 \sigma_e=(L_t\otimes1_{C_e})\overline P_e:
      U\longrightarrow A_\delta\otimes_{k_0}C_e .
\]
It is $k_0$-linear and its germ at every order and marking is
$t\mathsf H_e\lambda_e(u)\mathsf A_e$ at $u\in U$.

\proofstep{The two formal identities}
Fix $e$ and a marked germ $(x,n,\gamma)$. Write
$\phi_B(x,n,\gamma)=\sum_i r_i\otimes u_i$ with $r_i$ in the
stalk of $\mathcal L_g$ modulo $\mathcal I^n$ and $u_i\in U$.
The sum is finite at this germ. In the following formulas take
all values at the same germ. Multiplication of the scalar line
bundle factors commutes with the coefficient algebra, so
\[
 \begin{aligned}
 \sigma_e(\phi_B)
   &=\sum_i r_i\sigma_e(u_i)
     =t\mathsf H_e\Big(\sum_i r_i\lambda_e(u_i)\Big)\mathsf A_e\\
   &=t c_0\mathsf H_e E_e(B)\mathsf A_e
 \end{aligned}
\]
by \eqref{eq:linearsymbol}. This is \eqref{eq:framedidentity}
in degree $g+\delta=\deg(t c_0 c_2)$. Both sums are independent
of the tensor presentation by $k_0$-linearity.

Set $D=\mathsf H_e E_e(B)\mathsf A_e$. In degree
$\delta+\deg c_2$ the two ordered products are
\[
 \begin{aligned}
 \sigma_e(u)D&=t c_2\mathsf H_e\lambda_e(u)E_e(B)\mathsf A_e,\\
 D\sigma_e(u)&=t c_2\mathsf H_e E_e(B)\lambda_e(u)\mathsf A_e .
 \end{aligned}
\]
Both use $\mathsf A_e\mathsf H_e=c_2\cdot1$ in the middle.
Their difference vanishes by \eqref{eq:linearsymbol}, proving
\eqref{eq:framedcommute} without dividing by any scalar form.
These calculations hold at every order.

\proofstep{Independence of the realization}
For the fixed scalar and marking data, $U$ with its basis,
$c_0,c_2,g$ and $\phi_B$, the choice of $t$ already determines
$\delta$ and hence the word algebra in \eqref{eq:wordfraction}.
The product $c=t c_0 c_2$ is nonzero by integrality and belongs
to $A_{g+\delta}$. Under \eqref{eq:sheet},
Theorem~\ref{thm:formaloperator} therefore defines
$\Psi_c(\phi_B)$ before any evaluation by $\sigma_e$ or $\rho_e$.
The construction of the evaluations above uses
the stated level data.
\end{proof}

\subsection{Combining independently given coefficient actions}\label{c10:combine}

\sectionopening{In this subsection, we give a sufficient condition,
\eqref{eq:movelinear}, for the commutation in \eqref{eq:linearsymbol},
which an arbitrary pair of representations on two objects does not
supply, and deduce the hypotheses of Proposition~\ref{prop:letters}
(Lemma~\ref{lem:combineletters}); it is applied in
Theorem~\ref{thm:coefficientobjects}.}

All categories here
are $k_0$-linear abelian categories with additive
length, taken small or on fixed small skeletons.
Use a fixed level $e$ and write $\iota(a)=a^{1/Q_e}$.
Let
\[
              \mathcal D\xrightarrow{S}\mathcal C
                       \xrightarrow{J}\mathcal D_e
\]
be exact linear functors of scales $Q_e^{-d},1$.
On $S$ assume natural Boolean projections
$P(B)$ of ranks $\mu(B)\ell(SW)$ at $W$, with
a natural representation $V(\eta)$ of $G$ satisfying
$V(\eta)P(B)=P(\eta B)V(\eta)$. Equip the ring
of natural endomorphisms of $S$ with $k_0$-algebra
structure by $a\mapsto\iota(a)1$. Suppose given
the two formal sections in the second condition
above with values in this ring and using $V$
for the translations.

For the linear data use a $k_0$-vector space $L$
with elements $p_B$, and linear maps $m_\eta:L\to L$.
Suppose given a linear map on $U$ to
formal sections with markings $\lambda^0(u)$ of degree $\deg c_0-g$
with coefficients in $L$, satisfying
\[
      \lambda^0(\phi_B)=c_0 p_B,\qquad
      \lambda^0(u)(x,n,\eta\gamma)=
                      m_\eta\lambda^0(u)(x,n,\gamma)
\]
where $m_\eta$ acts only on the coefficient.
For any $Y\in\mathcal C$ equipped with Boolean
projections $P_Y(B)$ of ranks $\mu(B)\ell(Y)$
suppose given an $\iota$-semilinear map
\[
     \alpha_Y:L\to\operatorname{End}(JY),
                 \qquad \alpha_Y(p_B)=J(P_Y(B)).
\]
Here the subscript $Y$ includes the projection
system. Assume
\begin{equation}\label{eq:movelinear}
       J(v)\alpha_Y(l)=\alpha_{Y'}(m_\eta l)J(v)
       \quad\text{whenever}\quad
       vP_Y(B)=P_{Y'}(\eta B)v\quad\text{for all }B .
\end{equation}
It suffices to use $Y=SW$ with the specified projections
$P(B)_W$ and to impose \eqref{eq:movelinear} for the following
pairs of a map and a group element:
\[
 (S(u),1),\qquad (P(B)_W,1),\qquad (V(\eta)_W,\eta)
\]
for all morphisms $u:W\to W'$ and all $W,B,\eta$.

\begin{lemma}\label{lem:combineletters}
With the geometric and marking data of
Proposition~\ref{prop:letters} fixed, these assumptions supply
its coefficient data at level $e$ with $T_e=JS$ and
$C_e=\operatorname{End}(T_e)$, the ring of natural endomorphisms
with $k_0$-action through $\iota$.
\end{lemma}

\begin{proof}
\proofstep{The map $j$}
The composite $T_e$ is exact and $k_0$-linear of scale $Q_e^{-d}$.
Use composition as multiplication. For $W_e=T_e(W)$ evaluation
$\rho_{e,W}:C_e\to\operatorname{End}(W_e)$ is a unital ring
homomorphism with $\rho_{e,W}(a1)=\iota(a)1_{W_e}$.
For $r\in\operatorname{End}(S)$ put $j(r)_W=J(r_W)$.
Applying $J$ to the naturality square for $r$ proves naturality
of $j(r)$. Functoriality and additivity make $j$ a unital ring
map. Since $J$ is linear, it takes $\iota(a)1$ to $\iota(a)1$,
so $j$ is linear for the twisted structures on both rings.

Put $E_e(B)=j(P(B))$ and $U_e(\eta)=j(V(\eta))$.
The Boolean relations, representation law and covariance
pass through $j$. Exactness identifies the image of $J(P(B)_W)$
with $J(\operatorname{im}P(B)_W)$. Since $J$ has scale one,
\[
 \operatorname{rk}\rho_{e,W}(E_e(B))
   =\operatorname{rk}P(B)_W=\mu(B)\ell(SW)=\mu(B)\ell(W_e).
\]
Applying $j$ to the coefficients of the two given formal
sections preserves their ordered products and translation laws,
including both identities with right side $c_2\cdot1$.

\proofstep{The map $j'$}
Write $j'(l)_W=\alpha_{SW}(l)$. With $u=1_W$ and $\eta=1$,
\eqref{eq:movelinear} gives $\alpha_{SW}(m_1 l)=\alpha_{SW}(l)$.
This suffices even if $m_1$ is not the identity on $L$.
For arbitrary $u:W\to W'$ naturality of $P(B)$ permits
$v=S(u)$ with $\eta=1$, giving
\[
 T_e(u)j'(l)_W=\alpha_{SW'}(m_1 l)T_e(u)=j'(l)_{W'}T_e(u).
\]
Thus $j'(l)\in C_e$. The map $j'$ is additive, and
$j'(al)_W=\iota(a)j'(l)_W$ gives $k_0$-linearity into the
twisted algebra. Also $j'(p_B)=E_e(B)$ componentwise.

Because the projections commute, $v=P(B)_W$ satisfies the
premise of \eqref{eq:movelinear} for $\eta=1$. Covariance
gives the same premise for $v=V(\eta)_W$ with group element
$\eta$. Applying the two identities at every $W$ gives
\[
 E_e(B)j'(l)=j'(l)E_e(B),\qquad
 j'(m_\eta l)=U_e(\eta)j'(l)U_e(\eta)^{-1}.
\]
Apply $j'$ to the coefficients of $\lambda^0(u)$ at each germ.
This respects restriction and reduction by linearity. The first
identity gives commutation with $E_e(B)$, the second gives
the translation law, and substitution of $\phi_B$ gives
$c_0j'(p_B)=c_0E_e(B)$. These are the remaining requirements.
Only linearity of $j'$ is used in the substitution.
\end{proof}

Thus the formal operations are reduced to
\eqref{eq:nearformal}, the construction of
the sections $\phi_B$, a matrix $\mathsf A_e$ with inverse $\mathsf H_e$
up to $c_2$, and a linear family satisfying
\eqref{eq:movelinear} and the two displayed
identities for $\lambda^0$. The last three
requirements involve the markings and do not
follow from \eqref{eq:nearformal}.

\section{Coefficient maps from finite quotient actions}\label{sec:state}

\sectionopening{In this section, we construct, for the action of
Lemma~\ref{lem:waves}, simultaneous linear maps from ordinary matrices
indexed by the finite congruence quotients. Two issues arise: a single
row must work at all the marked closed points, and a matrix of small
rank can have every column nonzero, so reading individual columns does
not in general descend to a quotient by vanishing normalized rank. We
handle the former by a counting argument (Subsection~\ref{c10:matrix},
Lemma~\ref{lem:commonrow}) and the latter by projections removing
prescribed errors before reading the columns
(Subsection~\ref{c10:test}, Proposition~\ref{prop:testcolumns}). The
algebras act on objects with projections (Subsection~\ref{c10:actions})
and pass to rectangular matrices (Subsection~\ref{c10:rect}). The
results are used in Sections~\ref{sec:formalinverse},
\ref{sec:factorinput} and~\ref{sec:factorial}.}

\subsection{The matrix algebra}\label{c10:matrix}

\sectionopening{In this subsection, we define the rank quotient $R$ of
matrix sequences and $\Lambda=k_0\otimes_{\mathbf F_p}R$
(Lemmas~\ref{c10:lem-R} and~\ref{c10:lem-Lambda}) and prove that
countably many left unimodular columns admit one common row
(Lemma~\ref{lem:commonrow}), used in Theorem~\ref{thm:coefficientobjects}.}

Work over $k_0=\overline{\mathbf F}_p$. Assume
$G$ acts on the left by measure preserving
transformations on a probability space with a sequence
of refining finite measurable partitions
$(B_{n,a})_{a\in I_n}$, permuted by $G$, with all
cells at level $n$ of measure $1/N_n$,
$N_n=|I_n|\to\infty$. Take $\mathcal B$ an invariant Boolean algebra
of measurable sets containing the cells, with all its members
approximable in measure by unions of cells. For the space of
Lemma~\ref{lem:waves} take congruence cylinders modulo $r^n$.
The full compact group permutes these transitively by left translation,
and each cylinder splits into $r^{144}$ equal parts at the next level
by the independent matrix digits. Approximation for the completed
Borel algebra and positive finite powers follows from the proof of
Lemma~\ref{c06b:lem-cells}, using product cylinders. Denote the permutation of
$I_n$ by $\gamma a$. Take a free ultrafilter
$\omega$ on the levels, independent of the
subsequent coefficient constructions. Set
\[
 R=\prod_n M_{I_n}(\mathbf F_p)\big/\mathcal N,\qquad
 \mathcal N=\left\{(x_n):
          \lim_\omega \frac{\operatorname{rank} x_n}{N_n}=0\right\}.
\]
Let $\operatorname{rk}x=\lim_\omega\operatorname{rank}(x_n)/N_n$ on $R$.
Write $r_\gamma\in R^\times$ for the permutation
matrices $\mathbf e_a\mapsto\mathbf e_{\gamma a}$ on column vectors. For
$B\in\mathcal B$ take unions $B^{(n)}$ of level-$n$ cells
with $\mu(B^{(n)}\triangle B)\to0$, chosen on the whole sequence by
refinement, and let $e_B\in R$ be the class of the diagonal projectors
of the corresponding subsets of $I_n$.

\begin{lemma}\label{c10:lem-R}
\textup{(a)} $\mathcal N$ is a two-sided ideal, $\operatorname{rk}$ is well
defined on $R$, and $\operatorname{rk}x>0$ for $x\ne0$.
\textup{(b)} Every $x\in R$ has $y\in R$ with $xyx=x$.
\textup{(c)} $\operatorname{rk}(x+y)=\operatorname{rk}x+\operatorname{rk}y$
for orthogonal idempotents $x,y$.
\textup{(d)} $e_B$ is independent of choices, the $e_B$ satisfy the
Boolean identities, and
\[
         \operatorname{rk}e_B=\mu(B),\qquad
         r_\gamma e_B=e_{\gamma B}r_\gamma.
\]
\end{lemma}

\begin{proof}
(a) Write $d_n(A)=\operatorname{rank}(A)/N_n$ also for matrices
of size $sN_n$ by $tN_n$ with $s,t$ fixed. These numbers lie in
$[0,\min(s,t)]$. Their $\omega$-limit exists by successively bisecting
this interval and retaining a closed half containing the values on an
$\omega$-large set. Uniqueness and compatibility with sums and inequalities
follow by intersecting finitely many $\omega$-large sets.
The image of a sum lies in the sum of the images and a product
factors through the image of its right factor into that of its left.
Thus
\[
 d_n(A+B)\le d_n(A)+d_n(B),\quad
 |d_n(A)-d_n(B)|\le d_n(A-B),\quad
 d_n(AC)\le\min(d_n(A),d_n(C)).
\]
Since negation preserves rank, these give the ideal property and
independence of representatives. Rank zero means precisely that the
representative belongs to $\mathcal N$.

(b) Invert the restriction of $x_n$ from a complement of its kernel
onto its image and extend by zero on a complement of that image.
The resulting $y_n$ satisfies $x_ny_nx_n=x_n$.

(c) Changing blocks changes $d_n$ by at most the sum of the $d_n$
of the block differences, by inserting each difference into a zero
matrix. For equivalent representatives this finite sum tends to zero
along $\omega$, which need not imply ordinary convergence.
Thus the inequalities descend to rectangular matrices over $R$.
Block diagonal ranks add by direct sum of images. In $R$ itself,
$x^2=x$, $y^2=y$ and $xy=yx=0$ give
\[
       \begin{pmatrix}x\\y\end{pmatrix}
             (x+y)\begin{pmatrix}x&y\end{pmatrix}
                 =\begin{pmatrix}x&0\\0&y\end{pmatrix}.
\]
The product bound gives $\operatorname{rk}(x+y)\ge
\operatorname{rk}x+\operatorname{rk}y$ and subadditivity gives equality.

(d) At each level minimize the approximation error among unions of
cells. The minima decrease to zero by refinement and approximability.
For two level unions $U,V$ write $D_U,D_V$ for their diagonal projections.
Then $d_n(D_U-D_V)=\mu(U\triangle V)$ by counting nonzero diagonal
entries. Hence any two approximations to $B$ give the same class and
$\operatorname{rk}e_B=\mu(B)$, since a free ultrafilter preserves
ordinary limits. Complementation preserves the error, and the error
of an intersection is at most the sum of the errors. Thus the exact
identities $D_{U^c}=1-D_U$ and $D_{U\cap V}=D_UD_V$ descend,
as do $D_\Omega=1$ and $D_{U\cup V}=D_U+D_V-D_{U\cap V}$.
Finally conjugation by the level permutation takes $D_U$ to
$D_{\gamma U}$, and translation preserves approximation errors.
\end{proof}

Put $\Lambda=k_0\otimes_{\mathbf F_p}R\supseteq R$, with the same
notation for elements of $R$.

\begin{lemma}\label{c10:lem-Lambda}
For each finite subfield $K\subset k_0$, the algebra
$K\otimes_{\mathbf F_p}R$ identifies with the rank quotient of
matrix sequences over $K$ for the same $\omega$ and $N_n$.
Every finite subset of $\Lambda$ lies in one such algebra.
The normalized ranks of rectangular block matrices agree under
these inclusions, and an $m$ by $m$ matrix over any of these
algebras or over $\Lambda$ is invertible exactly when its rank is $m$.
\end{lemma}

\begin{proof}
Write $R_K$ for the quotient over $K$. Matrix rank over a field
is unchanged by extending scalars, since row reduction over the
smaller field gives the same pivots over the larger one. Hence
\[
 K\otimes_{\mathbf F_p} R\longrightarrow R_K,\qquad
 \lambda\otimes [A_n]\longmapsto [\lambda A_n]
\]
is well defined by bilinearity and preservation of null sequences.
It is a unital algebra map since scalar matrices are central.

Fix a basis $\beta_1,\dots,\beta_d$ of $K$ over $\mathbf F_p$.
At every level write $X=\sum_i\beta_i X_i$ by expanding the entries.
This gives surjectivity since the same finite basis works at every
level. Moreover
\[
 \operatorname{rank}_K X\le\sum_i\operatorname{rank}_{\mathbf F_p} X_i,
 \qquad
 \operatorname{rank}_{\mathbf F_p} X_i\le d\,\operatorname{rank}_K X .
\]
The first bound follows by subadditivity. For the second, apply the
$i$th coordinate functional entrywise to the $K$-column space of $X$.
Its image contains all columns of $X_i$, and its domain has
$\mathbf F_p$-dimension $d\,\operatorname{rank}_K X$. Dividing by
$N_n$ and passing to $\omega$, the sequence is null precisely when
all coefficient sequences are null. Expanding any tensor in the
chosen basis therefore proves injectivity.

For $K\subset K'$ the displayed map commutes with entrywise inclusion,
which preserves rank also on rectangular blocks. The inclusion
$K\otimes_{\mathbf F_p}R\to\Lambda$ is injective by extending the
basis of $K$ to one of $k_0$. Finitely many tensors use only finitely
many scalars. Adjoining these successively gives a finite field since
each is algebraic of finite degree. Thus a common finite field suffices
for any finite matrix or comparison of two such presentations.

Finally an invertible matrix has rank $m$ by the product bound applied
to its product with its inverse over a common finite field $K$.
Conversely, represent a matrix of rank $m$ there by $X_n$ of size
$mN_n$. Choose $Y_n$ as in Lemma~\ref{c10:lem-R}\textup{(b)}.
Both $X_nY_n$ and $Y_nX_n$ are projections of rank
$\operatorname{rank}_K X_n$, so both identity defects have rank
$mN_n-\operatorname{rank}_K X_n$. After division by $N_n$ this
tends to zero along $\omega$. Each block of each defect has at most
the same rank, so the blocks of $Y_n$ give a two-sided inverse over
$K$.
\end{proof}

\begin{lemma}\label{lem:commonrow}
Let $m\ge1$ be fixed, and let $(x_{ij})_{1\le i\le m}$, $j\in J$, be
a family of
columns over $\Lambda$ with $J$ countable, each left unimodular:
$\sum_i y_{ij}x_{ij}=1$ for some
$y_{ij}\in\Lambda$. Then there is one row $(g_i)$, $g_i\in R$, with
\[
  \textstyle\sum_i g_i x_{ij}\in\Lambda^\times\qquad\text{for every }j\in J .
\]
\end{lemma}

\begin{proof}
\proofstep{Ranks of the columns} If $J$ is empty take every $g_i=0$.
Otherwise enumerate the columns starting at $1$, repeating them if
the family is finite. For each $j$, Lemma~\ref{c10:lem-Lambda}
puts its entries and the entries of a chosen left inverse in
$K_j\otimes_{\mathbf F_p}R$ for some finite field $K_j$.
Lift them to matrices $X_{ij,n},Y_{ij,n}$ over $K_j$.
Stack the $X_{ij,n}$ vertically into $X_{j,n}$ and concatenate the
$Y_{ij,n}$ horizontally into $Y_{j,n}$. Writing
$r_{j,n}=\operatorname{rank}_{K_j}X_{j,n}$, we have
\[
  0\le N_n-r_{j,n}\le
  \operatorname{rank}_{K_j}(1-Y_{j,n}X_{j,n})=o_\omega(N_n)
\]
by the rank inequalities and the left inverse identity.

\proofstep{A random row} At level $n$, choose one $N_n$ by $mN_n$
matrix $G$ with independent uniform entries in $\mathbf F_p$.
Fix $j$ and put $r=r_{j,n}$. Condition on the first $l-1$ rows
of $G$, where $1\le l\le r$. The corresponding rows of $GX_{j,n}$
span a $K_j$-space of dimension at most $l-1$ inside the row space
of $X_{j,n}$. Modulo this span choose $r-l+1$ independent images
of rows of $X_{j,n}$. Fix all coefficients in row $l$ of $G$
except those at the chosen indices. At most one tuple of the
remaining coefficients makes the new row vanish modulo the span,
since the difference of two such tuples would give a relation over
$K_j$. The conditional probability of failure to increase the rank
is therefore at most $p^{-(r-l+1)}$, uniformly in $K_j$.
Each success increases the rank by one. The deficit after all rows
is thus bounded by the number of failures in the first $r$ trials,
also when $r=0$. Averaging gives
\[
 \mathbb E\big(r_{j,n}-\operatorname{rank}_{K_j}(GX_{j,n})\big)
 \le \sum_{a=1}^r p^{-a}\le 1 .
\]

\proofstep{The row} Put $b_n=\lfloor\sqrt{N_n}\rfloor$.
By linearity of expectation, without independence between columns,
some realization $G_n$ satisfies
\[
 \sum_{j=1}^{b_n}
 \big(r_{j,n}-\operatorname{rank}_{K_j}(G_nX_{j,n})\big)\le b_n .
\]
Let $g_i\in R$ be represented by the $i$th successive square block
of $G_n$. For each fixed $j$ we have $j\le b_n$ eventually. Since all
summands are nonnegative, for those $n$ we obtain
\[
 0\le 1-\frac{\operatorname{rank}_{K_j}(G_nX_{j,n})}{N_n}
 \le 1-\frac{r_{j,n}}{N_n}+\frac1{\sqrt{N_n}} .
\]
The right side tends to zero along $\omega$ for this $j$.
Hence $\sum_i g_i x_{ij}$ has rank one and is a unit by
Lemma~\ref{c10:lem-Lambda}. The same sequence $(G_n)$ works for
every $j$, without intersecting countably many $\omega$-large sets.
\end{proof}

\subsection{A linear test for all left unimodular columns}\label{c10:test}

\sectionopening{In this subsection, we construct $k_0$-linear maps
$\alpha_i:\Lambda\to D$ reading columns modulo prescribed errors, which
send every left unimodular column to a unit
(Proposition~\ref{prop:testcolumns}); they are used in
Theorem~\ref{thm:coefficientobjects} and adapted in
Lemma~\ref{lem:readall}.}

Let $t$ be an indeterminate. Index a new
ultrafilter $\mathcal V_0$ by pairs $(E,n)$ with
$E$ a finite subset of $\mathcal N$, using an
ultrafilter $\mathcal F$ on finite
subsets containing every tail and, for each $E$, the ultrafilter
$\omega$ on the second coordinate:
\[
  S\in\mathcal V_0\iff
  \{E:\{n:(E,n)\in S\}\in\omega\}\in\mathcal F .
\]
Such an $\mathcal F$ exists since the tails
$\{E:E\supseteq E_0\}$ have the finite intersection property.
Indeed the filter they generate extends to an ultrafilter by
Zorn's lemma. In the formula above, taking $\omega$-large fibres
commutes with finite intersections and complements, which gives
the ultrafilter axioms for $\mathcal V_0$. In particular, a bound
holding for $\omega$-almost all $n$ for each fixed $E$ holds
$\mathcal V_0$-almost everywhere, even if the good levels depend on $E$.
Use the commutative algebra
\[
     D_0=\prod_{(E,n)}\mathbf F_p(t)^{I_n}
              \bigg/\left\{b:
         \lim_{\mathcal V_0}\frac{\#\{a:b_{E,n}(a)\ne0\}}
                                     {N_n}=0\right\},
       \qquad D=k_0\otimes_{\mathbf F_p}D_0 .
\]
The support condition defines an ideal, since
$\operatorname{supp}(b+b')\subseteq\operatorname{supp}b\cup\operatorname{supp}b'$ and
$\operatorname{supp}(bb')\subseteq\operatorname{supp}b$.
The permutation $(m_\gamma b)(a)=b(\gamma^{-1}a)$ preserves
support size, so acts on $D_0$ and by scalar extension on $D$.
Let $p_B\in D_0$ be the indicator of $B^{(n)}$ on $I_n$ for every $E$.
As in Lemma~\ref{c10:lem-R}\textup{(d)}, replacing the approximants
changes this indicator only on a fraction tending to zero. Thus the
Boolean identities hold and $m_\gamma p_B=p_{\gamma B}$.

\begin{proposition}\label{prop:testcolumns}
There exist $k_0$-linear maps $\alpha_i:\Lambda\to D$,
$i=1,2,\ldots$, taking $R$ into $D_0$, with
\begin{equation}\label{eq:columnlaws}
   \alpha_i(xe_B)=p_B\alpha_i(x),\qquad
   \alpha_i(xr_{\gamma^{-1}})=m_\gamma\alpha_i(x).
\end{equation}
For every left unimodular column
$(x_1,\ldots,x_m)$ over $\Lambda$,
$\sum_{i=1}^m\alpha_i(x_i)\in D^\times$.
\end{proposition}

\begin{proof}
\proofstep{The maps $\alpha_i$} For fixed $E$ take a projection $z_{E,n}$
on $\mathbf F_p^{I_n}$ with
$\ker z_{E,n}=\sum_{d\in E}\operatorname{im}d_n$. Then
$\lim_\omega\operatorname{rank}(z_{E,n})/N_n=1$, since
$N_n-\operatorname{rank}z_{E,n}\le\sum_{d\in E}\operatorname{rank}d_n$. Number the elements of
$I_n$ from $0$ to $N_n-1$ and let
\[
        h_{i,n}=\big(t^{(i-1)N_n+j}\big)_{0\le j<N_n}
\]
be a row. For $x\in R$ with representatives $X_n$,
take on the cell indexed by $a$ the scalar
\begin{equation}\label{eq:readcolumn}
       h_{i,n} z_{E,n} X_n \mathbf e_a ,
\end{equation}
where $\mathbf e_a$ is the coordinate vector.
If $X'_n$ represents the same element, then $(X_n-X'_n)\in\mathcal N$, and
for $E\ni(X_n-X'_n)$ \eqref{eq:readcolumn} is unchanged
for every $a,n$. These $E$ form a tail in $\mathcal F$.
Thus the formula descends to an $\mathbf F_p$-linear map $R\to D_0$.
The projection is essential here since a rank-one matrix with identical
nonzero columns can affect every cell. Extend the maps by scalars to
obtain $\alpha_i$. Right multiplication by the diagonal representative
of $e_B$ retains just the columns indexed by $B^{(n)}$, while the
permutation representing $r_{\gamma^{-1}}$ sends $\mathbf e_a$ to
$\mathbf e_{\gamma^{-1}a}$. This proves \eqref{eq:columnlaws}
without any equivariance assumption on $z_{E,n}$.

\proofstep{Reduction to a finite field} For the given column choose
$y_i$ with $\sum_i y_i x_i=1$. By Lemma~\ref{c10:lem-Lambda} all
$x_i,y_i$ lie in $K\otimes_{\mathbf F_p}R$ for one finite
$K\subset k_0$. With $S=\mathbf F_p[t]\setminus\{0\}$ we have
\[
 K\otimes_{\mathbf F_p}\mathbf F_p(t)=S^{-1}K[t]=K(t).
\]
Indeed a basis of $K$ over $\mathbf F_p$ gives a basis of the
localization over $\mathbf F_p(t)$ by clearing denominators.
Multiplication by a nonzero element of this finite-dimensional
domain is injective, hence surjective. It is therefore a field
containing $K[t]$ inside $K(t)$. Expanding in this same basis
identifies $K\otimes_{\mathbf F_p}D_0$ with the support quotient
for $K(t)$: every array has a unique coordinate expansion before
quotienting, and its support is the union of the finitely many
coordinate supports. Hence nullity is equivalent to nullity in
each coordinate. For any representatives $X_{i,n}$ over $K$,
the same expansion shows that \eqref{eq:readcolumn} computes
$\alpha_i(x_i)$, since the matrices $z_{E,n}$ have prime-field
entries and a single tail handles all the coordinate differences.

\proofstep{Units} Stack the $X_{i,n}$ vertically into $X_n$ and
the $z_{E,n}X_{i,n}$ into $Z_{E,n}$. The left inverse gives
$\operatorname{rank}_K X_n/N_n\to_\omega1$ by the product bound.
For fixed $E$ we have
\[
 0\le N_n-\operatorname{rank}_K Z_{E,n}
 \le N_n-\operatorname{rank}_K X_n+
       m\operatorname{rank}_{\mathbf F_p}(1-z_{E,n}),
\]
since the difference of the stacks has image in the direct sum
of $m$ copies of the image of $1-z_{E,n}$ over $K$.
Dividing by $N_n$ gives limit zero along $\omega$ for every $E$,
hence along $\mathcal V_0$. Each zero column gives an independent
coordinate vector in the kernel, so the fraction of zero columns
also tends to zero. At any other cell the sum of
\eqref{eq:readcolumn} over $i$ is a nonzero polynomial over $K$:
its coefficients at the distinct powers $0,\ldots,mN_n-1$
are precisely that column of $Z_{E,n}$. Take the reciprocal in
$K(t)$ on these cells and zero elsewhere. Its product with the
sum differs from one only on the zero columns. This yields the
required inverse in $K\otimes_{\mathbf F_p}D_0$ and hence in $D$.
\end{proof}

The construction uses
actual permutations of the cells in all finite
quotients. A uniform bound on the number of
cells met by each translate, as used in
Theorem~\ref{thm:colourmatch}, does not give
the formulas \eqref{eq:columnlaws}.

\subsection{Actions on objects with projections}\label{c10:actions}

\sectionopening{In this subsection, we realize the algebras $D$ and
$\Lambda$ by natural endomorphisms of scale-one functors in the
coefficient categories of Proposition~\ref{prop:fieldlimits}
(Lemmas~\ref{c10:lem-cell} and~\ref{c10:lem-Raction}), providing the
data of Lemma~\ref{lem:combineletters}.}

We use Theorem~\textup{(X)} of Section~\ref{sec:shortwords}
at $p$ to take $\mathcal A$ as in Proposition~\ref{prop:fieldlimits}
with the countable coefficient field $k_0(t)$. Use its restriction
to $k_0$ for the linear structure. Choose $\kappa\ge 2^{\aleph_0}$.
Indeed $\mathcal N$ lies in a countable product of finite sets,
so its finite subsets and the pairs $(E,n)$ have cardinality at most
$\kappa$. The tails $n\ge j$ decrease to the empty set and belong
to $\omega$ and, on the pair space, to $\mathcal V_0$ since each
fibre is cofinite. Thus both limits are allowed. The proof of
Lemma~\ref{lem:boundeddiagrams} applies to either index set:
bounds are needed on a filter member, finite diagrams use only
finite intersections, and Proposition~\ref{prop:fieldlimits}
supplies the limiting graph operations and constant scalar actions.
Constant families give exact linear functors of scale one.
For a fixed limit we use the same enlargement for all families
in the common category.

\begin{lemma}\label{c10:lem-cell}
For an object $Y$ with a projection system,
$\operatorname{rk}P_Y(B)=\mu(B)\ell(Y)$,
and $J$ the constant-family functor along
$\mathcal V_0$, the map
\begin{equation}\label{eq:celloperator}
     b\longmapsto
           \lim_{\mathcal V_0}
           \sum_{a\in I_n} b_{E,n}(a) P_Y(B_{n,a})
                          \qquad(b\in D_0)
\end{equation}
is a unital ring homomorphism
$D_0\to \operatorname{End}(JY)$ with $p_B\mapsto J(P_Y(B))$.
A map $v$ with $vP_Y(B)=P_{Y'}(\gamma B)v$ for all $B$ intertwines
the images of $b$ and $m_\gamma b$. Extended to $D$ by
$a\otimes b\mapsto a^{1/Q_e}$ times the image
of $b$, it gives an $\iota$-semilinear ring homomorphism
$\alpha_Y$ satisfying \eqref{eq:movelinear}, where
$\iota(a)=a^{1/Q_e}$. For $b\in D$ represented over a finite
coefficient field $K$ by arrays in $K(t)$, one has
\[
 \operatorname{rk}\alpha_Y(b)=\ell(Y)
 \lim_{\mathcal V_0}\frac{\#\{a:b_{E,n}(a)\ne0\}}{N_n}.
\]
\end{lemma}

\begin{proof}
At each $(E,n)$ the projections $P_Y(B_{n,a})$ are orthogonal
idempotents summing to the identity. Thus $Y$ is the direct sum of
their images, each of length $\ell(Y)/N_n$. On these summands the
sum in \eqref{eq:celloperator} acts by the respective central scalars
$b_{E,n}(a)$. This gives a unital ring action at each index.
A nonzero scalar acts invertibly, so the rank is exactly the support
fraction times $\ell(Y)$. Take the limit of these endomorphisms
of the fixed object $Y$, whose length is bounded independently of
the number of cells. Lemma~\ref{lem:boundeddiagrams} preserves the
ring operations and gives the asserted rank formula for $D_0$.
In particular a change of representative gives a difference of
limiting rank zero, hence the same endomorphism.

For $p_B$ the finite sum is $P_Y(B^{(n)})$. Its difference from
$P_Y(B)$ acts by opposite signs on the two disjoint differences
and vanishes elsewhere, so has rank
$\mu(B^{(n)}\triangle B)\ell(Y)$ tending to zero.
For the stated $v$, moving $v$ past the sum replaces the projection
at $a$ by that at $\gamma a$ on $Y'$, since $v$ commutes with the
field action. The coefficient at $a'$ becomes
$b_{E,n}(\gamma^{-1}a')$. Taking limits proves the intertwining
identity with $J(v)$.

Finally the scalar action $a\mapsto\iota(a)1$ is central and agrees
on $\mathbf F_p$ with the action just constructed. The tensor product
therefore gives the asserted unital extension, with the same
intertwining since $J(v)$ is linear. By the finite field description
in Proposition~\ref{prop:testcolumns}, every $b$ is represented over
some $K(t)$. On these entries the extension applies $\iota$ to
coefficients and fixes $t$: this is the field automorphism obtained
by applying $\iota$ to numerator and denominator, since $\iota$
permutes the finite field $K$. It preserves support, giving the
rank formula on $D$ as well.
\end{proof}

For the second algebra let $Y$ vary in $\mathcal A$ without
specified projections. By Lemma~\ref{c06:lem-scale} choose an exact
$k_0(t)$-linear endofunctor $S_n$ of scale $1/N_n$ for each $n$.

\begin{lemma}\label{c10:lem-Raction}
The functor
\[
 F:\mathcal A\longrightarrow\mathcal A_\omega,\qquad
 F(Y)=\lim_\omega S_n(Y)^{I_n}
\]
is exact, $k_0$-linear and of scale one. The action of matrices on
the summands induces a unital ring map
$\rho:R\to\operatorname{End}(F)$ into the natural endomorphisms.
At level $e$ it extends to an $\iota$-semilinear action $\rho_e$
of $\Lambda$ with
\[
 \operatorname{rk}\rho_e(x)_Y=\operatorname{rk}(x)\ell(Y)
 \qquad(x\in\Lambda).
\]
In particular $\rho(e_B)_Y$ has rank $\mu(B)\ell(Y)$.
The construction also applies after an exact $k_0$-linear
rank-preserving realization of the source category in $\mathcal A$.
\end{lemma}

\begin{proof}
At each index the functor is the direct sum of $N_n$ copies of
$S_n$. It is exact and sends a map $u$ to one of rank
$N_n\operatorname{rk}S_n(u)=\operatorname{rk}u$. Taking $u=1_Y$
gives the uniform length bound $\ell(Y)$, so
Lemma~\ref{lem:boundeddiagrams} gives all the functor assertions.

For $X_n\in M_{I_n}(\mathbf F_p)$ use the matrix with entries
$(X_n)_{ab}1_{S_n(Y)}$. It commutes with the direct sums of
$S_n(u)$ in the naturality square, and matrix products act by
composition. Invertible row and column operations act by
isomorphisms. Reducing to a diagonal of ones and zeros therefore
gives image length
\[
 \operatorname{rank}_{\mathbf F_p}(X_n)\ell(Y)/N_n.
\]
The limit preserves products, sums and identities and takes the
rank limit. Applied to differences this proves independence of
representatives in $R$. In particular the projection formula
follows from Lemma~\ref{c10:lem-R}.

Set $\rho_e(a\otimes x)=\iota(a)\rho(x)$. The scalar is central
and $\iota$ fixes $\mathbf F_p$, giving a well-defined unital
action. Over any $K\otimes_{\mathbf F_p}R$ of Lemma~\ref{c10:lem-Lambda},
expansion in a prime-field basis shows that this acts by applying
$\iota$ entrywise to the representing matrices. This preserves
rank since it preserves the nonvanishing of minors. The same
diagonal reduction proves the formula over $\Lambda$.
More generally the matrix argument works over $k_0(t)$ with
$\iota$ extended by fixing $t$, for any allowed ultrafilter and
positive finite matrix sizes, using the reciprocal sizes as scales.
\end{proof}

To iterate, first realize the incoming category in $\mathcal A$
as in the lemma. Apply a scale-$Q_e^{-d}$ endofunctor from
Lemma~\ref{c06:lem-scale} and then $F$. The resulting functor $S$
has the scale of Lemma~\ref{lem:combineletters}. The images of
$e_B,r_\gamma$ are natural projections and translations on $S$
with the required ranks and covariance by Lemma~\ref{c10:lem-R}.
Now use Lemma~\ref{c10:lem-cell} on $\mathcal A_\omega$ with its
inherited field action. Proposition~\ref{prop:fieldlimits} allows
the further limit along $\mathcal V_0$, giving the scale-one $J$
with target $(\mathcal A_\omega)_{\mathcal V_0}$. Both coefficient
actions use the same $\iota$, while the functors remain linear.
These target categories and filters are independent of $e$.
The matrix enlargement of the actions is treated separately in
Subsection~\ref{c10:rect}.

\subsection{A quotient for rectangular matrices}\label{c10:rect}

\sectionopening{In this subsection, we define the universal normalized
rank $\beta_C$ (Lemma~\ref{c10:lem-beta}), the matrix quotient
$\mathfrak L(C)$ (Lemma~\ref{c10:lem-L}), and the action of
$\mathfrak L(C)$ on enlarged functors (Lemma~\ref{c10:lem-Laction}),
used in Sections~\ref{sec:formalinverse} and~\ref{sec:factorial}.}

Let $C$ be a unital $k_0$-algebra. A test consists of a small abelian
category with nonnegative additive real length $\ell$, an object $W$
of positive length and a unital ring map $\rho:C\to\operatorname{End}(W)$.
No scalar compatibility is required. For an $m$ by $n$ matrix $X$
over $C$ set
\begin{equation}\label{eq:universalmatrix}
    \beta_C(X)=\sup_{\rho,W}
       \frac{\operatorname{rk}(\rho(X):W^n\to W^m)}
            {\ell(W)} .
\end{equation}
Here $\rho(X)$ acts by its entries on the indicated direct sums.
The ratios form a set by separation in $\mathbb R$, since the
existence of a small category with the specified data is a condition
on a real number. Each ratio lies in $[0,\min(m,n)]$:
the image is a quotient of the source and a subobject of the target.
We set $\beta_C(X)=0$ if there are no tests. For $\ell(W)=0$
the same image bound gives rank zero without division. Thus for
$r\ge0$ the inequality $\beta_C(X)\le r$ is equivalent to the
bound $\operatorname{rk}\rho(X)\le r\ell(W)$ for all such actions,
including those on objects of length zero. This definition also
works for any unital ring.

\begin{lemma}\label{c10:lem-beta}
\textup{(a)} $0\le\beta_C(X)\le\min(m,n)$,
$\beta_C(X+X')\le\beta_C(X)+\beta_C(X')$, and
$\beta_C(ZX),\beta_C(XZ')\le\beta_C(X)$.
\textup{(b)} $\beta_{C'}(\varphi(X))\le\beta_C(X)$ for a unital ring
homomorphism $\varphi:C\to C'$ applied to the entries.
\textup{(c)} $\beta_C(X)\le\operatorname{rank}X$ for $X$ over $k_0$.
\textup{(d)} For an $n$ by $m$ matrix $Y$,
\begin{equation}\label{eq:splitmatrix}
  YX=1_n\quad\Longrightarrow\quad
               \beta_C(1_m-XY)\le\max(0,m-n).
\end{equation}
\end{lemma}

\begin{proof}
(a) In each test a sum factors through the direct sum of the two
images. The image of a composite is a quotient of the image of the
first map and a subobject of the image of the second. Hence
\[
 \operatorname{rk}\rho(X+X')\le\operatorname{rk}\rho(X)+\operatorname{rk}\rho(X'),\qquad
 \operatorname{rk}\rho(ZX),\ \operatorname{rk}\rho(XZ')\le\operatorname{rk}\rho(X).
\]
Divide by $\ell(W)$ and take suprema, using
the dimension bound above.

(b) Each test $\rho'$ for $C'$ gives the test $\rho'\circ\varphi$
for $C$ on the same object with the same evaluated matrix.

(c) Let $r$ be the rank over $k_0$. Invertible matrices over $k_0$
reduce $X$ on the left and right to an identity block of size $r$
with zeros elsewhere. Their images remain invertible under every
test because the inverse identities are preserved. Thus the image
is isomorphic to $W^r$ even when the test has no specified
$k_0$-linear structure. The ratio equals $r$ in every test.

(d) Write $A=\rho(X)$ and $B=\rho(Y)$. Since $BA=1$, we have
$W^m=\operatorname{im} A\oplus\ker B$ with first summand isomorphic
to $W^n$. Indeed $AB$ is the identity on $\operatorname{im} A$
and $1-AB$ takes values in $\ker B$ and restricts there to the
identity. Hence $\operatorname{rk}(1-AB)=(m-n)\ell(W)$.
A positive-length test forces $m\ge n$ and gives ratio $m-n$.
If there are no tests, the left side of \eqref{eq:splitmatrix}
is zero by convention.
\end{proof}

For $q_r=p^r$ put $b_r=q_r^d$.
For sequences $(X_r)$, $(X'_r)$ of matrices of the same sizes, with
numbers of rows and columns
$O(b_r)$, put
\[
  (X_r)\sim(X'_r)\iff
                 b_r^{-1}\beta_C(X_r-X'_r)\to0
                    \qquad(r\to\infty).
\]
The same convention is used
for matrices between sequences of finite based
vector spaces of dimensions $O(b_r)$, after
extension of scalars to $C$. We use column vectors in free right
$C$-modules, with matrices acting on the left. Write $\mathfrak L(C)$
for the square sequences of size $b_r$ modulo $\sim$, with the
constant map $c\mapsto[(c1_{b_r})_r]$ from $C$.

\begin{lemma}\label{c10:lem-L}
\textup{(a)} Addition and composition descend modulo $\sim$,
independently of the bases. In particular $\mathfrak L(C)$ is a
ring and the constant map is a unital homomorphism.

\textup{(b)} A sequence of matrices over $k_0$
with kernel and cokernel of dimensions $o(b_r)$
is an isomorphism modulo $\sim$. So is a sequence of
matrices over $C$ with left inverses at every level whose
numbers of rows and columns differ by $o(b_r)$.

\textup{(c)} For fixed finite-dimensional $k_0$-spaces $U,V$,
sequences of maps from $U\otimes_{k_0} k_0^{b_r}$ to
$V\otimes_{k_0} k_0^{b_r}$ after extension to $C$, modulo $\sim$,
identify naturally with
\[
 \operatorname{Hom}_{k_0}(U,V)\otimes_{k_0}\mathfrak L(C)
 \simeq V\otimes_{k_0} U^\vee\otimes_{k_0}\mathfrak L(C).
\]
Here $U^\vee$ is the linear dual. In particular $U=k_0$ gives
$V\otimes_{k_0}\mathfrak L(C)$. This identification respects
composition and fixed linear maps on the finite factors.
\end{lemma}

\begin{proof}
(a) Call $(X_r)$ null if $b_r^{-1}\beta_C(X_r)\to0$.
By Lemma~\ref{c10:lem-beta}(a) null sequences are closed under
addition, negation and multiplication on either side by any
compatible sequence. Thus $\sim$ is an equivalence relation and
\[
 Y_r X_r-Y'_r X'_r=(Y_r-Y'_r)X_r+Y'_r(X_r-X'_r)
\]
is null when corresponding factors are equivalent. The ring and
constant map assertions follow level by level. Multiplication by
an invertible change of basis preserves $\beta_C$ by applying the
product bound first to the change and then to its inverse. Thus
changes of bases induce inverse identifications on the quotients.

(b) For a scalar matrix $X_r$ choose complements to its kernel and
image. Invert the restriction from the first complement to the
image and extend by zero on the second complement, obtaining $Y_r$.
Then $1-Y_rX_r$ and $1-X_rY_r$ project onto the kernel and the
chosen complement of the image, respectively. Their ranks are
$o(b_r)$, so both sequences are null by Lemma~\ref{c10:lem-beta}(c).
In the second case choose the given left inverses $Y_r$. The first
defect is zero and the second has $\beta_C$ at most the absolute
difference of the two sizes by \eqref{eq:splitmatrix}.

(c) Map $f\otimes[A_r]$ to the class of the matrices $f\otimes A_r$.
In bases their blocks are $f_{ij}A_r$. Each block of any matrix
is obtained by composing with a coordinate inclusion on the source
and a projection on the target. Conversely the matrix is a sum of
its blocks inserted by target inclusions and source projections.
Part~(a) thus shows that nullity is equivalent to nullity of each
block, since the number of blocks is fixed. This proves that the
map is well defined and bijective by expanding in matrix units,
and the formula on pure tensors is independent of the chosen bases.
Since $k_0$ acts centrally in $C$, composition on pure tensors is
\[
 (g\otimes B)\circ(f\otimes A)=(g\circ f)\otimes BA .
\]
Taking either coefficient to be the identity gives compatibility
with fixed linear maps on the corresponding side.
\end{proof}

Let $J$ be an exact $k_0$-linear functor of scale one into
$\mathcal A$ or one of its indicated enlargements. Suppose given
unital ring maps $\sigma_Y:C\to\operatorname{End}(JY)$, possibly
depending on a projection system on $Y$ as in \eqref{eq:celloperator}.
On the target choose functors $T'_r$ of scale $1/b_r$ by
Lemma~\ref{c06:lem-scale}. Fix a free ultrafilter $\mathcal U'$ on $r$.

\begin{lemma}\label{c10:lem-Laction}
The functor
\[
 H(Z)=\lim_{\mathcal U'}(T'_r Z)^{b_r}
\]
is exact, $k_0$-linear and of scale one. Each $\sigma_Y$ induces a
unital ring map $\widehat\sigma_Y:\mathfrak L(C)\to
\operatorname{End}(HJY)$ sending a constant $c$ to $H(\sigma_Y(c))$
of the same rank. The induced maps preserve the scalar convention
and every intertwining identity
\[
 J(v)\sigma_Y(c)=\sigma_{Y'}(\varphi(c))J(v)\qquad(c\in C)
\]
for $v:Y\to Y'$ and a unital endomorphism $\varphi$ of $C$,
with $J(v)$ replaced by $HJ(v)$ and $\varphi$ applied entrywise.
\end{lemma}

\begin{proof}
For a morphism $u$ the direct sum of $b_r$ copies of $T'_r(u)$
has rank $b_r\operatorname{rk}(u)/b_r=\operatorname{rk}(u)$.
In particular the lengths on each object are constant. The exact
linear functors thus give the asserted $H$ by
Proposition~\ref{prop:fieldlimits} and Lemma~\ref{lem:boundeddiagrams}.

For a sequence $X=(X_r)$ evaluate each matrix by $\sigma_Y$ on
$(JY)^{b_r}$ and apply $T'_r$, using the canonical identification
of the resulting direct sum with $(T'_r JY)^{b_r}$. These operations
preserve addition, multiplication and identity. By
\eqref{eq:universalmatrix} the rank of the difference for $X,X'$ is
at most
\[
 b_r^{-1}\beta_C(X_r-X'_r)\ell(JY),
\]
including when $\ell(JY)=0$. For $X\sim X'$ this tends to zero in
the ordinary limit, hence along $\mathcal U'$. The equality criterion
of Lemma~\ref{lem:boundeddiagrams} gives a well-defined ring map on
the quotient. A constant diagonal yields exactly $H(\sigma_Y(c))$.
Thus if $a\in k_0$ acts by $\iota(a)1$, its image still acts by
$\iota(a)1$ by linearity of $H$.

By Lemma~\ref{c10:lem-beta}(b), entrywise $\varphi$ preserves null
sequences. The given identity on each entry intertwines the two
evaluated matrices by the direct sum of $b_r$ copies of $J(v)$.
Applying $T'_r$ and passing to the limit proves
\[
 HJ(v)\widehat\sigma_Y([X_r])
 =\widehat\sigma_{Y'}([\varphi(X_r)])HJ(v).
\]
Taking $\varphi$ to be the identity gives naturality whenever the
original action was natural.
\end{proof}

\proofstep{Order of the two enlargements}
First apply this lemma to $F$ of Lemma~\ref{c10:lem-Raction} with
$C=\Lambda$. Precompose the enlarged functor with the incoming
realization followed by the scale-$Q_e^{-d}$ functor as above.
This gives $S$ of Lemma~\ref{lem:combineletters} with the natural
action of $\mathfrak L(\Lambda)$. The constant images of $e_B$
give projections $P(B)$ of the required ranks, and the images of
$r_\eta$ translate them. On this enlarged target apply
Lemma~\ref{c10:lem-cell} to obtain the constant-family functor $J_0$
with its $D$-action. Enlarge $J_0$ by the present lemma with $C=D$,
writing $J$ for the resulting functor. The constant $p_B$ acts
on $JY$ by $J(P_Y(B))$, and $\varphi=m_\eta$ gives
\eqref{eq:movelinear} on $\mathfrak L(D)$. Thus the four limits
are taken successively along $\omega$, a free matrix index filter,
$\mathcal V_0$ and a second free matrix index filter. Each matrix
limit uses a free ultrafilter on its own copy of the positive
integers. Proposition~\ref{prop:fieldlimits} permits this fixed
sequence of enlargements for all $e$ using Theorem~\textup{(X)}.
No interchange of limits is used.

\section{A formal inverse after passage to matrices}\label{sec:formalinverse}

\sectionopening{In this section, we construct for a formal section $u$
with unit closed values an inverse up to a fixed scalar with
coefficients in $\mathfrak L(C)$ (Theorem~\ref{thm:formalinverse});
when the algebra is infinite dimensional, the closed values alone do not
give an inverse in the tensor product with regular functions. Finite
jets give a split injection on each finite section space
(Subsection~\ref{c10:thick}, Lemma~\ref{lem:matrixinverse}); the
complementary summand is controlled by the scalar action, and a uniform
comparison with a free sheaf (Subsection~\ref{c10:free},
Lemma~\ref{lem:boundedframes}) leads back to formal sections
(Subsection~\ref{c10:return}). This also gives the two translation laws
for $\mathcal D(u)$ and its inverse $\mathcal N(u)$. We use
Subsection~\ref{c10:rect}; the result is applied in
Sections~\ref{sec:factorinput} and~\ref{sec:factorial}.}

Keep $X$ integral projective of dimension $d$ over
$k_0=\overline{\mathbf F}_p$, regular on $Z$,
and keep \eqref{eq:sheet}. Use $q_r=p^r$ and
$b_r=q_r^d$ as above. Let $C=k_0\otimes_{\mathbf F_p}C_0$
for a unital $\mathbf F_p$-algebra $C_0$. Write
\[
    \theta_r(\lambda\otimes u)
            =\lambda^{1/q_r}\otimes u
\]
for the automorphism of the underlying ring.
It fixes $C_0$ and commutes with coefficient
homomorphisms extended from $\mathbf F_p$.

\subsection{Uniform comparison with a free sheaf}\label{c10:free}

\sectionopening{In this subsection, we compare $F_{r,*}\cO_X$ with a free
sheaf of rank $b_r$ up to multiplication by a fixed form $s^{2l}$
(Lemma~\ref{lem:boundedframes}), used in
Theorem~\ref{thm:formalinverse}.}

Write $F=F_1$ for absolute Frobenius, and
$\mathcal K_r=F_{r,*}\cO_X$ as a sheaf of
$\cO_X$-modules. On any standard affine chart with coordinate ring $A$,
this is $A$ with scalar action $a\cdot x=a^{q_r}x$. Monomials
in finitely many algebra generators with exponents below $q_r$
generate this module, by perfectness of $k_0$. Thus Frobenius
is finite and $\mathcal K_r$ is coherent. It is torsion free
since $A$ is a domain.

\begin{lemma}\label{lem:boundedframes}
There exist a nonzero embedding form $s$ of
positive degree, a positive integer $l$ divisible
by $p$, and maps
\begin{align*}
       U_r &: \cO_X^{b_r}\longrightarrow
                       \mathcal K_r\otimes\mathcal L_\xi,\\
       V_r &: \mathcal K_r\longrightarrow
                       \mathcal L_\xi^{\oplus b_r},
           \qquad \xi=l\deg s,
\end{align*}
such that
\[
  (V_r\otimes\mathcal L_\xi)\circ U_r=s^{2l},\qquad
  (U_r\otimes\mathcal L_\xi)\circ V_r=s^{2l}.
\]
\end{lemma}

\begin{proof}
\proofstep{Generic rank} Each nonempty standard affine chart
has coordinate ring a finite type domain over $k_0$ with fraction
field $K=k_0(X)$. Hence its dimension is
$\operatorname{trdeg}_{k_0}K$ by
\cite[Lemma 10.116.1, \href{https://stacks.math.columbia.edu/tag/00P0}{00P0}]{Stacks}.
This equals $d$, since a chart containing the most special point
of any finite specialization chain contains the whole chain.
For a transcendence basis $t_i$ let
$K'=k_0(t_1,\ldots,t_d)$. Then
$[K':(K')^p]=p^d$: the monomials with
all exponents $<p$ have distinct
exponent vectors modulo $p$ and span after clearing
denominators by $p$-th powers, $k_0$ being
perfect. Since $[K:K']<\infty$ and
$[K^p:(K')^p]=[K:K']$, the tower formula gives
$[K:K^p]=p^d$. Thus $\mathcal K_1$ has generic
rank $p^d$.

\proofstep{A fixed pair of maps} Choose a generic isomorphism
$\cO_X^{p^d}\to\mathcal K_1$. On a nonempty standard affine chart
both maps of the inverse pair extend after inverting one nonzero
function: clear the denominators of the images of finite generators
in both directions. Relations and the inverse identities hold there
by torsion freeness. Homogenizing this function with the chart
coordinate and multiplying by a positive power of that coordinate
gives an embedding form $s$ of degree $ah$ with $a>0$ whose
nonvanishing open lies in the isomorphism locus.

Write $[j]$ for tensoring with $\mathcal L_{j\deg s}$, on maps as
well as sheaves. On each standard chart trivialize $\mathcal L_{\deg s}$
and write $f$ for the local equation of $s$. On $D(f)$ both maps
are defined. Multiplying by $f^j$ clears the images of all generators
for large $j$, and the relations hold since the targets inject into
their localizations. This extends the maps with target twist $[j]$.
On overlaps the extensions agree generically as maps into the same
twisted targets, hence everywhere by torsion freeness. Since the cover
is finite, choose one exponent $l_0=(p-1)c$ with $c>0$ for both maps.
The resulting maps $U_*,V_*$ have products in either order, with
the second map twisted by $[l_0]$, equal to multiplication by
$s^{2l_0}$ as can be checked on the generic point.

\proofstep{Induction on $r$} Put $l=pc$. At $r=0$ take multiplication
by $s^l$ both ways. For the induction use the natural identification
\[
 F_*(\mathcal E[pc])\simeq (F_*\mathcal E)[c].
\]
Indeed the transition functions on the left are the $p$-th powers
of those for $[c]$, exactly the scalar action on a pushforward.
Write $A=F_*U_r$, $B=F_*V_r$ under this identification. These
maps go between $\mathcal K_1^{\oplus b_r}$ and $\mathcal K_{r+1}$
in opposite directions with target twist $[c]$. Both $B[c]A$ and
$A[c]B$ are multiplication by $s^{2c}$, since its action on the
pushforward is the original multiplication by $s^{2pc}$.

Take $P=U_*^{\oplus b_r}$ and $Q=V_*^{\oplus b_r}$. The free side
has rank $p^d b_r=b_{r+1}$. Set
\[
 U_{r+1}=A[l_0]P,\qquad V_{r+1}=Q[c]B .
\]
The total twist is $[l_0+c]=[l]$. Suppressing twists in the
following products by trivializing the line bundle locally gives
\[
 V_{r+1}U_{r+1}=Q(BA)P=s^{2c}QP=s^{2l},\qquad
 U_{r+1}V_{r+1}=A(PQ)B=s^{2l_0}AB=s^{2l}.
\]
These identities of maps into the twist $[2l]$ therefore hold
globally. The form and exponent are independent of $r$.
\end{proof}

\subsection{Multiplication on a thickened sheet}\label{c10:thick}

\sectionopening{In this subsection, we prove that multiplication by a
nonzero form, and by a formal section with unit closed values, is
invertible modulo $\sim$ on the section spaces of the Frobenius
thickenings (Lemma~\ref{lem:matrixinverse}), using
Theorem~\ref{thm:compactcohom}, Lemma~\ref{lem:degreeestimate} and
\eqref{eq:splitmatrix}.}

Let $Y\subset X$ be the closed subscheme of a
coherent ideal $\mathcal J$ such that $|Y|$ lies
on the chosen sheet, and fix auxiliary degree
$g$ and grading index $b$. Use finite vector
spaces
\[
       V_r(Y,g,b)=H^0(X,F_r^*\cO_Y\otimes
                                \mathcal L_{g+q_r b})
\]
with the scalar action $\lambda\mapsto\lambda^{q_r}$.
In particular
\[
        V_r(Y,0,b)=H^0(Y,\mathcal K_r|_Y\otimes
                                             \mathcal L_b|_Y)
\]
by the affine calculation in the proof of
Lemma~\ref{c10:lem-pushforward}, and
$\dim V_r(Y,g,b)=O(b_r)$ by the section bound in the proof of
Theorem~\ref{thm:compactcohom}.

A formal section $u$ with markings of
$\mathcal L_g$ with coefficients in $C$, restricted on the sheet
modulo $\mathcal J^{[q_r]}$,
gives multiplication matrices
\[
        M_u: V_r(Y,0,b)\longrightarrow V_r(Y,g,b)
\]
over $C$, by using the ordinary section bases
and applying $\theta_r$ entrywise to their matrices
with coefficients; the same notation is used
for their classes in the rectangular quotient
of Subsection~\ref{c10:rect}. This convention is
compatible with the scalar action on
the spaces; in particular multiplication by
$F_r^*v$ for a fixed section $v$ acts with the
usual coefficients of $v$ on the pushed forward
description.

\begin{lemma}\label{lem:matrixinverse}
For fixed $Y,b$ and $0\ne a\in A_g$, $M_a$ is invertible
in the rectangular quotient. If moreover
the value of $u$ at every marked closed
point of $Z$ is a unit of $C$ after trivializing
its line, then $M_u$ is invertible in that
quotient.
\end{lemma}

\begin{proof}
\proofstep{The scalar estimate} Write $q=q_r$ and put
$B_q=q^{d-1}$ if $d\ge1$, $B_q=0$ if $d=0$. We prove that ordinary
multiplication by $a$ from $V_r(Y,0,b)$ to $V_r(Y,g,b)$ satisfies
\[
 \dim\ker M_a+\dim\operatorname{coker}M_a\le C_{Y,b,a} B_q .
\]
This is a statement about vector spaces before extension to $C$.
The empty scheme gives zero spaces. For any other $Y$ we use only
the finite-level presentations in the proof of
Theorem~\ref{thm:compactcohom}, with $\mathcal V=\cO_Y$ and $e=r$.
Indeed $|Y|\subset Z$, so the local rings of $X$ on its support
are regular. The pulled-back resolution is exact in the required
degrees by flatness there and local splitting off the support.
No regularity of $Y$ is required.

For a cochain map $f$ write $K^\bullet,I^\bullet,D^\bullet$ for
its kernel, image and cokernel complexes. Factoring through
$I^\bullet$ and using the two long exact cohomology sequences gives
\[
 \begin{aligned}
 \dim\ker H^0(f)&\le\dim K^0+\dim D^{-1},\\
 \dim\operatorname{coker}H^0(f)&\le\dim K^1+\dim D^0.
 \end{aligned}
\]
Indeed the kernels of the two induced maps are images of
$H^0(K^\bullet)$ and $H^{-1}(D^\bullet)$ respectively, and the
cokernels embed into $H^1(K^\bullet)$ and $H^0(D^\bullet)$.
Each cohomology dimension is bounded by that of its term.

First replace $b$ by $b'=b+nh$ for $n$ sufficiently large.
Choose a single resolution of $\cO_Y$ as in that proof and take the
larger of the two ray thresholds for auxiliary degrees $0,g$.
This threshold is independent of $q$. For each fixed such $n$ the
two section spaces are the degree-zero cohomologies of the
presentations in degrees $-1,0$ from the first two resolution terms.
For every summand $\cO_X(-j)$ the vertical map is
\[
 a:A_{q(b'-jh)}\longrightarrow A_{g+q(b'-jh)} .
\]
These maps commute with the pulled-back differential. By
Lemma~\ref{lem:degreeestimate} each is injective with cokernel
dimension bounded by a constant times $B_q$, including zero
cokernel for $d=0$. The displayed cohomology bounds prove the
claim for each fixed $b'$ in this range.

Finally choose a single positive integer $L$ at least as large as
the common threshold. For $\delta=0,g$ take the nonaugmented
Koszul complex of sections from the same proof, with term
\[
 \bigoplus_{|J|=j}V_r(Y,\delta,b+Ljh)
 \quad\text{in degree }j-1,\qquad 1\le j\le m+1 ,
\]
where $m$ is the dimension of the embedding space. Its differentials
use signed multiplication by $x_i^{Lq}$. The augmentation identifies
$V_r(Y,\delta,b)$ with the kernel of the first differential by
left exactness of sections: the augmented sheaf complex is locally
contractible wherever one $x_i$ is invertible. Multiplication by
$a$ commutes with these differentials and the augmentations.
Only finitely many fixed high twists occur, so applying the same
cohomology bounds proves the estimate at $b$.

The scalar twist preserves dimensions since Frobenius is an
automorphism of $k_0$. As $B_q/b_r\to0$, Lemma~\ref{c10:lem-L}(b)
gives invertibility in the quotient even if
$|Y|\subseteq\operatorname{div}(a)$. This argument uses no length
category and assumes no injectivity on the thickening.

\proofstep{Detecting jets} Fix $r$ and first use the ordinary
$k_0$-structure, before applying $\theta_r$. Put
$Y_r=V(\mathcal J^{[q_r]})$ and
$E_\delta=H^0(Y_r,\mathcal L_{\delta+q_r b}|_{Y_r})$
for $\delta=0,g$. The underlying set of $Y_r$ is $|Y|$, so
Lemma~\ref{lem:sheetrestriction} applies to $u$ with this ideal:
$\mathcal L_g\otimes_{k_0} C$ is flat as a direct sum of line
bundles. Taking sections here commutes with tensoring by $C$,
even of infinite dimension over $k_0$. Indeed on a finite affine
cover with affine intersections the section space is the kernel
of the difference of the two restriction maps on finite products,
and tensoring over the field preserves this kernel and these products.

Every nonzero section of $E_0$ has a nonzero germ at some closed
point $x$ of $Y_r$. Its generated coherent subsheaf has nonempty
closed support. On an affine chart meeting it choose a maximal
ideal in the support. The residue field is $k_0$ by
\cite[Theorem 10.34.1(1), \href{https://stacks.math.columbia.edu/tag/00FV}{00FV}]{Stacks}
for finite type algebras over the algebraically closed field $k_0$,
so the point is closed also in the projective embedding.
The line bundle stalk is a finite module over the Noetherian
local ring $\cO_{Y_r,x}$. By Krull intersection
\cite[Lemma 10.51.4, \href{https://stacks.math.columbia.edu/tag/00IP}{00IP}]{Stacks}
the germ remains nonzero modulo some power of its maximal ideal.

Starting with $E_0$, choose such a jet for a nonzero member of the
joint kernel whenever this kernel is nonzero. Its dimension decreases
strictly, so finitely many jets suffice, none if $E_0=0$.
Write $R_k=\cO_{Y_r,x_k}/\mathfrak m_{x_k}^{j_k}$ for their rings.
They are finite dimensional since the successive maximal ideal
quotients are finite modules over the residue field. Choose local
bases for $\mathcal L_{q_r b}$ and $\mathcal L_g$, using their
product for the target. This gives restriction maps
\[
 P_\delta:E_\delta\longrightarrow\bigoplus_k R_k,\qquad
 \delta=0,g,
\]
with $P_0$ injective. Choose a $k_0$-linear map $T$ with $TP_0=1$.

\proofstep{Left inverses} Extend these maps to free right $C$-modules.
Let $U$ be the ordinary matrix of left multiplication by $u$ from
$E_0\otimes C$ to $E_g\otimes C$. On the $k$th jet write
$u_k\in R_k\otimes_{k_0} C$ for its local multiplier and $u_{k,0}$
for its residue. This residue is the marked closed value in the
chosen basis, hence a unit. With constants embedded in the jet ring,
\[
 \epsilon_k=u_{k,0}^{-1}(u_k-u_{k,0}),\qquad
 u_k^{-1}=\left(\sum_{i=0}^{j_k-1}(-\epsilon_k)^i\right)u_{k,0}^{-1}.
\]
Indeed $\epsilon_k$ lies in $\mathfrak m_{R_k}\otimes C$, whose
$j_k$th power vanishes. The formula inverts
$u_{k,0}(1+\epsilon_k)$ on both sides without commuting the factors.
Writing $L$ for the direct sum of left multiplications by $u_k$,
restriction gives $P_g U=LP_0$. Thus
\[
 (T L^{-1}P_g)U=1 .
\]
Applying the ring automorphism $\theta_r$ entrywise yields a left
inverse for $M_u$. Only this composite inverse enters the rectangular
quotient, so no uniform bound on the jet orders or their number is
needed. The absolute difference of the row and column counts is
$|\dim E_g-\dim E_0|$, at most the sum of the two scalar defects
already bounded above. This is $o(b_r)$, so
Lemma~\ref{c10:lem-L}(b) gives the two-sided inverse in the quotient.
\end{proof}

\subsection{Returning to formal sections}\label{c10:return}

\sectionopening{In this subsection, we prove
Theorem~\ref{thm:formalinverse}, gluing the operators of
Lemma~\ref{lem:matrixinverse}, conjugated by the maps of
Lemma~\ref{lem:boundedframes}, into formal sections with coefficients
in $\mathfrak L(C)$ by Lemma~\ref{lem:sheetrestriction}.}

\begin{theorem}\label{thm:formalinverse}
Let $0\ne a\in A_g$ and $\xi,s,l$ as
in Lemma~\ref{lem:boundedframes}. There is an
additive assignment
\[
                 u\longmapsto \mathcal D(u)
\]
from formal sections with markings of degree $g$
with coefficients in $C$ to
those of degree $2\xi$ with coefficients in
$\mathfrak L(C)$. It respects translations of
the markings and scalar extension of coefficient
homomorphisms over $\mathbf F_p$, in the sense
of the induced maps of matrix quotients. For
$r_1,r_2\in C_0$,
\[
         \mathcal D(r_1 u r_2)=
                   r_1\mathcal D(u)r_2
\]
with constant diagonal matrices on the right.
If $u$ has unit values at all marked closed
points, there is a section $\mathcal N(u)$
of the same degree as $\mathcal D(u)$ with
\begin{equation}\label{eq:formalpair}
       \mathcal D(u)\mathcal N(u)
          =\mathcal N(u)\mathcal D(u)=s^{4l}\cdot 1 .
\end{equation}
The assignment $u\mapsto\mathcal N(u)$ also respects translations
and coefficient homomorphisms, and for
$r_1,r_2\in C_0^\times$,
\[
          \mathcal N(r_1 u r_2)=
                       r_2^{-1}\mathcal N(u)r_1^{-1}.
\]
\end{theorem}

\begin{proof}
\proofstep{The operator $W_u$} Fix $Y$ on a sheet. Write
$H_b=H^0(Y,\mathcal L_b|_Y)$ and use the two systems
\[
 E_b=(H_b^{\oplus b_r})_r,\qquad K_b=(V_r(Y,0,b))_r
\]
in the rectangular quotient, extending matrices to $C$.
Their sizes are $O(b_r)$ by finiteness of $H_b$ and the bound
preceding Lemma~\ref{lem:matrixinverse}. For every $b$ put
\[
 W_b=M_{a,b}^{-1}M_{u,b}:K_b\longrightarrow K_b ,
\]
where the second subscript records the grading index. This is
$W_u$ in degree $b$. It is additive in $u$ and invertible in the
unit case by Lemma~\ref{lem:matrixinverse}.

For a smaller closed subscheme on the same sheet the defining
ideal increases, as does its Frobenius power. Thus restriction
commutes with both multiplication maps by
Lemma~\ref{lem:sheetrestriction}. For $v\in H_w$ multiplication
from grading $b$ to $b+w$ on the thickening uses $F_r^*v$,
which commutes with both multipliers because it is scalar.
Indeed $Y_r\to Y$ is induced locally by $z\mapsto z^{q_r}$
modulo $\mathcal J^{[q_r]}$, independent of the lift of $z$.
Under the identification of $K_b$ with sections of
$\mathcal K_r|_Y\otimes\mathcal L_b|_Y$ this action is ordinary
multiplication by $v$: the scalar action on the pushforward is
by $q_r$th powers. Equivalently $\theta_r$ takes each
$\lambda^{q_r}$ back to $\lambda$ on coefficients. It preserves
all the matrix identities since it is a ring automorphism.

For either type of map let $P,Q$ denote the vertical maps on
the source and target of $M_{a,b}$, and use primes for the
new horizontal maps. From $QM_{a,b}=M'_a P$ we get
$P M_{a,b}^{-1}=(M'_a)^{-1}Q$ in the quotient. The analogous
square for $M_{u,b}$ therefore gives $PW_b=W'P$, and likewise
for the inverses when defined. No vertical map needs to be invertible.

\proofstep{The maps $D_Y,N_Y$} Restrict the maps of
Lemma~\ref{lem:boundedframes} to $Y$, tensor with $\mathcal L_b|_Y$
and take sections to obtain
\[
 U_b:E_b\to K_{b+\xi},\qquad V_b:K_b\to E_{b+\xi}.
\]
These are compatible with restriction and multiplication by $v$
by functoriality and sheaf linearity. Write $m_z$ for multiplication
by a scalar section $z$ on either system. With $z=s^{2l}|_Y$,
\[
 V_{b+\xi}U_b=m_z\ \text{on }E_b,\qquad
 U_{b+\xi}V_b=m_z\ \text{on }K_b .
\]
Define the degree-$2\xi$ maps on $E$ by
\[
 D_b=V_{b+\xi}W_{b+\xi}U_b,\qquad
 N_b=V_{b+\xi}W_{b+\xi}^{-1}U_b
\]
with $N_b$ only in the unit case. In that case
\[
 \begin{aligned}
 D_{b+2\xi}N_b
 &= V_{b+3\xi}W_{b+3\xi}m_z W_{b+\xi}^{-1}U_b\\
 &= V_{b+3\xi}m_z U_b
 =m_z V_{b+\xi}U_b=m_{z^2}.
 \end{aligned}
\]
Here $W_{b+3\xi}m_z=m_zW_{b+\xi}$. Applying the same computation
with $W$ replaced by its inverse gives $N_{b+2\xi}D_b=m_{z^2}$.
This uses no cancellation of $z$, which can vanish on $Y$.

\proofstep{Evaluation at $1$} For $v\in H_b$ let $i_v$ denote
the sequence of maps sending a column $(c_j)_{j=1}^{b_r}$ to
$(v\otimes c_j)_j$. By Lemma~\ref{c10:lem-L}(c),
$D_0 i_1$ and, when defined, $N_0 i_1$ give elements
$D_Y,N_Y$ of $H_{2\xi}\otimes_{k_0}\mathfrak L(C)$.
For the empty scheme these maps are zero. Otherwise
$i_v=m_v i_1$ and hence
\[
 D_b i_v=m_v D_0 i_1,\qquad N_b i_v=m_v N_0 i_1 .
\]
Taking $v$ in a fixed basis of $H_b$ recovers every block by
Lemma~\ref{c10:lem-L}(c). Thus the maps are left multiplication
by $D_Y,N_Y$ on columns with coefficients on the right.
Evaluating the two composites at $1$ now gives
$D_Y N_Y=N_Y D_Y=s^{4l}|_Y\otimes 1$, with coefficient products
in the order of composition.

\proofstep{Germs} Write $T_Y$ for either $D_Y$ or, in the unit
case, $N_Y$. If $Y'\subseteq Y$ has the restricted markings,
the restriction squares above and the fact that $1$ restricts
to $1$ give $T_Y|_{Y'}=T_{Y'}$. Only the markings on $|Y|$
enter the construction: the Frobenius thickenings have this
same underlying set, and Lemma~\ref{lem:sheetrestriction}
determines the restriction of $u$ to each of them from the marked
germs there.

Let $S_x$ be the union of the irreducible components of $Z$
containing $x$, with reduced ideal $\mathcal P_x$ on $X$.
Given $\gamma$ at $x$, condition~\eqref{eq:sheet} gives a sheet
on $S_x$ by restriction. Its markings are unique. For a component
with generic point $z$ and any $y$ in it, the marking at $y$ is
$\gamma m_{zx}^{-1}m_{zy}$, and existence of the sheet guarantees
agreement on overlaps. Fix $h_0\ge1$ with
$(\sqrt{\mathcal I})^{h_0}\subseteq\mathcal I$ as in
\eqref{eq:sheetsupported}. Use the closed subscheme $Y(x,n)$
with ideal
\[
 \mathcal J(x,n)=\mathcal I^n+\mathcal P_x^{h_0n}.
\]
Its support is $S_x$, and its ideal equals $\mathcal I^n$ on the
open complement of the components of $Z$ missing $x$.
Define $T(x,n,\gamma)$ to be the germ of $T_{Y(x,n)}$ at $x$
with the specified sheet. Increasing $h_0$ decreases the ideal
and hence enlarges the subscheme. Restriction back to the original
subscheme induces the identity on the stalk at $x$, so the germ
is unchanged.

If $x'\preceq x$ and $1\le n'\le n$, every component containing
$x'$ contains $x$. Thus $\mathcal P_x\subseteq\mathcal P_{x'}$
and
\[
 \mathcal J(x,n)\subseteq\mathcal J(x',n'),\qquad
 Y(x',n')\subseteq Y(x,n).
\]
The restricted marking at $x'$ is $\gamma m_{x'x}^{-1}$,
so uniqueness identifies the two sheets on $S_{x'}$.
The open neighborhood above contains $x'$. Consequently restriction
to the smaller subscheme at $x'$ is precisely reduction from
$\mathcal I_{x'}^n$ to $\mathcal I_{x'}^{n'}$. This proves both
compatibilities for a formal section. The product identities on
$Y(x,n)$ give \eqref{eq:formalpair} on every marked germ.

\proofstep{Restriction to $Y$} The target sheaf
$\mathcal L_{2\xi}\otimes_{k_0}\mathfrak L(C)$ is flat, being a
direct sum of line bundles. Lemma~\ref{lem:sheetrestriction}
therefore gives a restriction of $T$ to any $Y=V(\mathcal J)$
on its sheet. We check that it equals $T_Y$.
Fix $x\in|Y|$ and let $\mathcal K$ be the reduced ideal of the
union of the components of $|Y|$ through $x$. Then
$(\mathcal K)_x$ equals $\sqrt{\mathcal J_x}$ since the other
components miss $x$. Choose $a$ large enough that
$Y'=V(\mathcal J+\mathcal K^a)$ has the same stalk as $Y$ at $x$.
Each component of $|Y'|$ lies in a component of $Z$ containing
$x$, so $\mathcal P_x\subseteq\mathcal K$ as ideal sheaves.
The given sheet and the one on $S_x$ determined by its marking
at $x$ agree on $|Y'|$: each generic point of $|Y'|$ generizes
$x$, and its marking determines all specializations on that component.

Now choose $n$ with $\mathcal I^n\subseteq\mathcal J$ and $h_0n\ge a$.
Then $\mathcal J(x,n)\subseteq\mathcal J+\mathcal K^a$, so
$Y'$ is a common closed subscheme of $Y(x,n)$ and $Y$.
Both constructed sections restrict to $T_{Y'}$. At $x$ this
identifies the reduction of $T(x,n,\gamma_x)$ modulo $\mathcal J_x$
with the germ of $T_Y$. Equality at every stalk proves the assertion.

\proofstep{Translations and coefficients}
Write $(T_\eta u)(x,n,\gamma)=u(x,n,\eta\gamma)$.
Left multiplication of every marking on a sheet by $\eta$
preserves transport, since
$\eta(\gamma_xm_{xy})=(\eta\gamma_x)m_{xy}$.
By uniqueness in Lemma~\ref{lem:sheetrestriction}, restricting
$T_\eta u$ on the original sheet gives precisely the restriction
of $u$ on the translated sheet. The underlying thickenings, the
scalar comparison maps and evaluation at $1$ are unchanged.
Hence both constructions commute with $T_\eta$ on each thickening
and therefore on germs.

Let $f_0:C_0\to C'_0$ be a unital ring map and put
$f=1\otimes f_0:C\to C'=k_0\otimes_{\mathbf F_p}C'_0$.
It fixes the specified scalars and satisfies
$f\theta_r=\theta'_r f$ on pure tensors, hence everywhere.
Applying $f$ to the coefficients commutes with restriction by
uniqueness and takes each multiplication matrix to that for the
transformed section. By Lemma~\ref{c10:lem-beta}(b) entrywise
application preserves null sequences of every rectangular size.
It respects composition and identities, so it carries the inverses
used to construct $W_b$ and, in the unit case, $W_b^{-1}$ to the
corresponding inverses. Unit closed values remain units. The
fixed blocks in Lemma~\ref{c10:lem-L}(c) therefore transform by
$\mathfrak L(f)$ on the coefficient factor, giving the asserted
functoriality after evaluation and passage to germs.

Finally write $[r_i]$ for a diagonal of the appropriate size with
constant entry $r_i\in C_0$. As $\theta_r$ fixes $C_0$, we have
\[
 M_{r_1ur_2,b}=[r_1]M_{u,b}[r_2].
\]
Here the rightmost diagonal acts on the source by left multiplication
of each coordinate. Every scalar matrix intertwines these diagonals
on its source and target, as does its inverse in the quotient when
defined. Applying this to $M_{a,b}$ gives
\[
 W_b(r_1ur_2)=[r_1]W_b(u)[r_2],\qquad
 W_b(r_1ur_2)^{-1}=[r_2^{-1}]W_b(u)^{-1}[r_1^{-1}],
\]
the latter for units $r_1,r_2$ and unit closed values of $u$.
Moving the diagonals through $U_b,V_{b+\xi}$ and evaluation at
$1$ gives exactly the two stated laws. Additivity of $\mathcal D$
follows since $M_{u,b}$ is additive in $u$ and the other maps in
its construction are fixed.
\end{proof}

The varying inverse Frobenius on coefficients gives no general
$k_0$-linearity assertion for $\mathcal D$. In
Section~\ref{sec:factorinput} the composite
$x\mapsto\mathcal D(\tau_x)\mathcal N(\tau_1)$ is first taken
on $R$ and then extended $k_0$-linearly to $\Lambda$.
Even for $x\in R$ the section $\tau_x$ may have coefficients in
all of $D=k_0\otimes_{\mathbf F_p}D_0$.

\section{From a factorization to the projection theorem}
\label{sec:factorinput}

\sectionopening{In this section, we combine the constructions of
Sections~\ref{sec:formalop}--\ref{sec:formalinverse} and isolate the
geometric hypothesis needed in addition to \eqref{eq:nearformal}: the
finite sum identity \eqref{eq:factorinput}, with no two-sided inverses
among its summands (Subsection~\ref{c10:geomhyp}). Under it we obtain
the projection theorem for every coefficient object
(Theorem~\ref{thm:coefficientobjects}). Section~\ref{sec:factorial}
replaces \eqref{eq:factorinput} by the geometry of
Section~\ref{sec:uniformrows}.}

\subsection{The geometric hypothesis}\label{c10:geomhyp}

\sectionopening{In this subsection, we state the factorization
hypothesis \eqref{eq:factorinput}, derive a left unimodular column
(Lemma~\ref{lem:invertcolumn}) and prove
Theorem~\ref{thm:coefficientobjects}, using Lemma~\ref{lem:commonrow},
Proposition~\ref{prop:testcolumns}, Theorem~\ref{thm:formalinverse},
Lemma~\ref{lem:combineletters} and Proposition~\ref{prop:letters}.}

Use the algebra $\Lambda$ and elements $e_B,r_\eta$
of Section~\ref{sec:state}. Use $X,Z,\mathcal I$
as in Section~\ref{sec:formalinverse}, with
\eqref{eq:nearformal} and \eqref{eq:sheet}, and
assume $G$ countable. Write $\eta\gamma$ for
change of marking by $\eta$ at the same point and
order. Suppose that for each $x\in Z$ there are
a homogeneous $c_*$ with $c_*(x)\ne0$, a
degree $j$, and finite families of formal
sections with markings $f_i,h_i$ with coefficients
in $\Lambda$ of degrees $j,\deg c_*-j$ such
that
\begin{equation}\label{eq:factorinput}
 \begin{gathered}
    f_i(\eta\gamma)=r_\eta f_i(\gamma),
          \qquad h_i(\eta\gamma)=h_i(\gamma) r_\eta^{-1},\\
                 \sum_i f_i h_i=c_*\cdot 1 .
 \end{gathered}
\end{equation}
The identities are required on all of $Z$ in
every order with the indicated markings, even if
$c_*$ vanishes somewhere on $Z$. The degrees
and the number of terms may depend on
$x$. The nonvanishing loci of the $c_*$ cover $Z$ by
hypothesis. Since $Z$ is closed in the Noetherian scheme $X$,
we can choose finitely many factorizations whose nonvanishing
loci still cover $Z$.

\begin{lemma}\label{lem:invertcolumn}
There exist $a\ne0$ homogeneous, of degree $w$,
and finitely many formal sections $u_1,\ldots,u_m$
of degree $w$ with coefficients in $\Lambda$
satisfying
\[
             u_i(\eta\gamma)=u_i(\gamma) r_\eta^{-1},
\]
whose values form a left unimodular column
at every marked closed point of $Z$ in any
trivialization of the line bundle.
\end{lemma}

\begin{proof}
For each factorization on the finite list apply the generation
argument in the proof of Lemma~\ref{lem:changebound}
(\emph{The positive bound}) to $\mathcal L_{j-\deg c_*}$.
It gives a surjection
\[
 \bigoplus_t\cO_X(-n_t)\longrightarrow\mathcal L_{j-\deg c_*}
\]
with finitely many summands. Choose one $N>0$ at least as large
as all the $n_t$ on the list and put $w=Nh$. After twisting by
$\cO_X(N)$ the source is generated by the embedding monomials of
degrees $N-n_t$, since at each point some embedding coordinate
is nonzero. Their images give finite generating families of
sections $v$ of $\mathcal L_{w-\deg c_*+j}$. Take $a$ to be the
$N$th power of any embedding coordinate nonzero at the generic point.

For each factorization and each of its generators $v$, include the
entire block $(v h_i)_i$ in the column. Its entries have degree
$w$ and are defined at all markings and orders. The required
translation law follows from \eqref{eq:factorinput}, since the
ordinary section $v$ is independent of the marking.

Fix a closed point $y\in Z$ and a marking $\gamma$. Its residue
field is $k_0$ by
\cite[Theorem 10.34.1(1), \href{https://stacks.math.columbia.edu/tag/00FV}{00FV}]{Stacks}
applied on a finite type affine chart. Choose a factorization
with $c_*(y)\ne0$ and a generator $v$ for it with $v(y)\ne0$.
Choose any basis of the degree-$w$ fibre and a basis of the
degree-$j$ fibre, using their product in degree $w+j$.
Write $u_i'$ for the coordinates of the chosen block at
$(y,\gamma)$, $f_i'$ for those of the corresponding $f_i$,
and $\lambda$ for the coordinate of $(vc_*)(y)$.
Then $\lambda\in k_0^\times$ and, by centrality of $v$,
\[
 \sum_i f_i' u_i'=\lambda\,1_\Lambda .
\]
Thus the row with entries $\lambda^{-1}f_i'$ on this block and
zero elsewhere is a left inverse. The basis in degree $w$ was
arbitrary, and the column itself was chosen before $y,\gamma$.
\end{proof}

\begin{theorem}\label{thm:coefficientobjects}
Assume the geometric hypotheses of this section,
the probability-space hypotheses of
Section~\ref{sec:state}, and the
coefficient category of that section, using Theorem~\textup{(X)} of Section~\ref{sec:shortwords} in its construction.
Then a single $\mathcal W$ and equivariant formal
operators $\Psi_c(\phi_B)$ can be chosen so that
for any $k_0$-linear abelian category with a
scale-one realization in this category there is
an exact linear functor $W\mapsto M(W)$ to
graded $\mathcal W$-modules in a further
enlargement. The scale in each degree is
\eqref{eq:rootscale}. The modules have the
saturation, cohomology and local projectivity
of Theorem~\ref{thm:seedaction}. On each coherent
test supported on a sheet the indicated operators
give the projections of Theorem~\ref{thm:compactcolour},
including covariance, centrality, and the exact
length and Euler formulas there with $\nu=\ell(W)$.
\end{theorem}

\begin{proof}
\proofstep{The matrices $A',H'$}
Take $a,u_1,\ldots,u_m$ of degree $w$ from
Lemma~\ref{lem:invertcolumn}. Fix one basis of the degree-$w$
fibre at each closed point $y$ of $Z$. These points are rational
as in that lemma, hence form a countable set inside projective
space over the countable field $k_0$. Since $G$ is countable, the
columns $(u_i(y,\gamma))_i$ for all pairs $(y,\gamma)$ form a
countable family of left unimodular columns of the same size.
Lemma~\ref{lem:commonrow} gives one row $(g_i)_i$ over $R$ such
that the formal section
\[
 u=\sum_i g_i u_i
\]
has unit values at every marked closed point. Changing the basis
at a point multiplies its value by a central scalar unit. The row
is fixed before choosing a level or an incoming object. Moreover
\[
 u(\eta\gamma)=\sum_i g_i\big(u_i(\gamma)r_\eta^{-1}\big)
              =u(\gamma)r_\eta^{-1}
\]
at every point and order by associativity.

Fix $s,l,\xi$ as in Lemma~\ref{lem:boundedframes}. Apply
Theorem~\ref{thm:formalinverse} with $C_0=R$, $C=\Lambda$ and
the form $a$, and put
\[
 A'=\mathcal N(u),\qquad H'=\mathcal D(u),\qquad
 c_2=s^{4l},\qquad f=2\xi .
\]
The form $c_2$ is nonzero by integrality of $X$.
The two sections have degrees $f$ and $\deg c_2-f=f$ and satisfy
$A'H'=H'A'=c_2\cdot1$. Since $r_\eta^{-1}\in R^\times$,
the right multiplier of $u$ becomes a left multiplier by its
inverse for $\mathcal N$, whereas $\mathcal D$ retains it on
the right. Thus, with constant diagonals in $\mathfrak L(\Lambda)$,
\[
 A'(\eta\gamma)=r_\eta A'(\gamma),\qquad
 H'(\eta\gamma)=H'(\gamma)r_\eta^{-1}.
\]

For the realization at level $e$ use the first enlargement after
Lemma~\ref{c10:lem-Laction}, under the stated hypothesis on the
coefficient category. Compose the incoming scale-one realization,
a scale-$Q_e^{-d}$ endofunctor and the enlarged scale-one functor
in that order. This gives $S$ with $\ell(SW)=Q_e^{-d}\ell(W)$.
The action
\[
 \mathfrak L(\Lambda)\longrightarrow\operatorname{End}(S)
\]
is $k_0$-linear when the target has scalar map
$\lambda\mapsto\lambda^{1/Q_e}1$. Hence applying it to the
coefficient factor of each germ is balanced over $k_0$, with
the geometric factor unchanged. It preserves both products and
both shifts. The images of $e_B,r_\eta$ give $P(B),V(\eta)$
with covariance and rank $\mu(B)\ell(SW)$ for $P(B)_W$ by
Lemmas~\ref{c10:lem-Raction} and~\ref{c10:lem-Laction}.
This supplies the first data of Lemma~\ref{lem:combineletters}.
The index $r$ in the matrix quotient has already been eliminated
before this level-$e$ realization.

\proofstep{The sections $\tau_x$} For $x\in\Lambda$ set
\[
               \tau_x=\sum_{i=1}^m\alpha_i(u_i x).
\]
At each marking and each order of a germ, the $i$th summand
applies the identity on the geometric factor and
$z\mapsto\alpha_i(zx)$ on the coefficient factor of $u_i$.
The latter map is $k_0$-linear, so the tensor map is well defined
and commutes with reduction, change of basis and generization.
This gives a formal section of degree $w$ with coefficients in $D$,
linear in $x$. At each marked closed point, evaluate the original
column $(u_i)_i$ in a common basis. It is left unimodular by
Lemma~\ref{lem:invertcolumn}. Proposition~\ref{prop:testcolumns}
therefore makes the value of $\tau_1$ a unit in $D$.

Applying \eqref{eq:columnlaws} on each coefficient gives
\begin{equation}\label{eq:taus}
   \tau_{e_B}=p_B\tau_1,\qquad
   \tau_{r_\eta x r_\eta^{-1}}(\eta\gamma)
                           =m_\eta\tau_x(\gamma).
\end{equation}
Indeed the first identity uses right multiplication by $e_B$.
For the second, the shift changes the argument of $\alpha_i$ to
\[
 (u_i(\gamma)r_\eta^{-1})(r_\eta x r_\eta^{-1})
     =(u_i(\gamma)x)r_\eta^{-1},
\]
so the right translation law applies without moving $x$ past $r_\eta$.

\proofstep{The map $\lambda_*$} Apply Theorem~\ref{thm:formalinverse}
with $C_0=D_0$, $C=D$ and the same $a,s,l,\xi$. For $x\in R$ put
\[
 \sigma(x)=\mathcal D(\tau_x)\mathcal N(\tau_1).
\]
Only $\tau_1$ needs unit values. Both factors have degree $2\xi$,
and the second is fixed as $x$ varies. Thus $\sigma$ is additive
with values in formal sections of degree $4\xi$ over $\mathfrak L(D)$.
Additivity implies $\mathbf F_p$-linearity by repeated addition.
The balanced map $(b,x)\mapsto b\sigma(x)$ induces
\[
 \lambda_*:\Lambda=k_0\otimes_{\mathbf F_p}R
       \longrightarrow \{\text{such sections}\},\qquad
 \sum_j b_j\otimes x_j\longmapsto\sum_j b_j\sigma(x_j).
\]
In particular this extension uses no $k_0$-linearity of $\mathcal D$.

Since $p_B\in D_0$, \eqref{eq:taus} and \eqref{eq:formalpair} yield
$\sigma(e_B)=p_B\mathcal D(\tau_1)\mathcal N(\tau_1)=p_B c_2$.
The permutation $m_\eta$ preserves support size and thus induces
an automorphism of $D_0$. Write $m_\eta$ also for its scalar
extension and the induced map on $\mathfrak L(D)$. In
\eqref{eq:taus} taking $x=1$ gives
$\tau_1(\eta\gamma)=m_\eta\tau_1(\gamma)$. Hence by naturality
the two factors of $\sigma(r_\eta x r_\eta^{-1})(\eta\gamma)$
are respectively $m_\eta(\mathcal D(\tau_x)(\gamma))$ and
$m_\eta(\mathcal N(\tau_1)(\gamma))$ for $x\in R$.
Their product is $m_\eta(\sigma(x)(\gamma))$. Conjugation
preserves $R$ and both actions extend $k_0$-linearly, proving
for all $x\in\Lambda$ that
\begin{equation}\label{eq:starlinear}
    \lambda_*(e_B)=c_2 p_B,\qquad
    \lambda_*(r_\eta x r_\eta^{-1})(\eta\gamma)
                   =m_\eta\lambda_*(x)(\gamma).
\end{equation}

\proofstep{The data $\phi_B,\lambda^0$}
Fix one factorization from the finite list in \eqref{eq:factorinput},
of size $n$, and put $g=\deg c_*$, $U=M_n(\Lambda)$ as a
$k_0$-vector space and $L=\mathfrak L(D)$. Set
\[
 \phi_B=(h_i e_B f_j)_{i,j},\qquad
 F(v)=\sum_{i,j} f_i v_{ij}h_j\quad(v\in U).
\]
Both sections have degree $g$ since $j+(g-j)=g$ for the two
degrees in the factorization. The map $F$ is $k_0$-linear, and
$\phi_B$ is additive on disjoint unions by additivity of $e_B$.
Suppressing the point and order, \eqref{eq:factorinput} gives
\[
 \begin{aligned}
 (\phi_{\eta B}(\eta\gamma))_{ij}
 &=h_i(\gamma)r_\eta^{-1}(r_\eta e_B r_\eta^{-1})
                   r_\eta f_j(\gamma)=(\phi_B(\gamma))_{ij},\\
 F(v)(\eta\gamma)&=r_\eta F(v)(\gamma)r_\eta^{-1}.
 \end{aligned}
\]

For a linear map $H$ from a coefficient space to formal sections
of fixed degree, denote by $\widehat H$ its substitution on sections.
At a marked germ $q=(x,N,\gamma)$ put
\[
  (\widehat H z)(q)=\sum_a b_a H(z_a)(q)
      \quad\text{if}\quad z(q)=\sum_a b_a\otimes z_a .
\]
The scalar germs $b_a$ are taken modulo $\mathcal I^N$. The sum
is finite at $q$, and the rule is balanced over $k_0$ by linearity
of $H$. Multiplication adds degrees and commutes with reduction
and restriction. Under generization from $y$ to $x$ both factors
restrict with marking $\gamma m_{xy}^{-1}$, as required.
For a second such map $K$ on the coefficients of the values of $H$,
\[
 \widehat K(\widehat H z)=\widehat{\,\widehat K\circ H\,}z .
\]
Indeed if $H(z_a)(q)=\sum_b d_{ab}\otimes w_{ab}$, both sides
give $\sum_{a,b} b_a d_{ab} K(w_{ab})(q)$.

Put $\lambda^0(v)=\widehat{\lambda_*}F(v)$. This is linear in $v$
with values in sections of degree $g+4\xi$. In a tensor expansion
of $F(v)(\gamma)$ the shift conjugates each coefficient by
$r_\eta$ and leaves the scalar germs fixed. Applying
\eqref{eq:starlinear} termwise gives
$\lambda^0(v)(\eta\gamma)=m_\eta(\lambda^0(v)(\gamma))$.
On a matrix supported at $(i,j)$ with entry $z$, $F$ gives $f_i z h_j$.
Thus substitution at each germ gives
\[
 \widehat F(\phi_B)=\sum_{i,j}f_i h_i e_B f_j h_j
 =\Big(\sum_i f_i h_i\Big)e_B\Big(\sum_j f_j h_j\Big)=c_*^2 e_B .
\]
By the composition rule,
\[
 \widehat{\lambda^0}(\phi_B)
 =\widehat{\lambda_*}(c_*^2 e_B)=c_*^2 c_2 p_B .
\]
This is the required identity $\lambda^0(\phi_B)=c_0p_B$ with
$c_0=c_*^2c_2$ and $\deg c_0-g=g+4\xi$. The form $c_0$ is
nonzero by integrality, and the calculation holds even on the
zero locus of $c_*$ since it uses no division.

\proofstep{The second action}
Fix $e$ and put $\iota(a)=a^{1/Q_e}$. For $Y=SW$ use
$P_Y(B)=P(B)_W$. Apply Lemma~\ref{c10:lem-cell}
on the target of $S$, writing $J_0$ for its constant-family functor.
The action of $D$ on $J_0Y$ sends $p_B$ to $J_0(P_Y(B))$ and
$a\otimes 1$ to $\iota(a)1$. Apply Lemma~\ref{c10:lem-Laction}
with $C=D$ and set $J=HJ_0$. Both functors in this composite are
exact and linear of scale one. The induced action
$\alpha_Y:L\to\operatorname{End}(JY)$ is $\iota$-semilinear since
$H$ preserves the scalar on constant diagonals. Likewise
$\alpha_Y(p_B)=H(J_0(P_Y(B)))=J(P_Y(B))$.

If $vP_Y(B)=P_{Y'}(\eta B)v$ for all $B$, the intertwining
identity of Lemma~\ref{c10:lem-cell} passes to the matrix quotient
by Lemma~\ref{c10:lem-Laction} with $\varphi=m_\eta$. This gives
\eqref{eq:movelinear} for every element of $L$. It applies to
$S(u)$ and $P(B)_W$ with $\eta=1$ by naturality and commutativity
of the projections, and to $V(\eta)_W$ by covariance.
These are the successive enlargements specified after
Lemma~\ref{c10:lem-Laction} using Theorem~\textup{(X)}.

\proofstep{Conclusion}
Lemma~\ref{lem:combineletters} gives the exact linear functor
$T_e=JS$ and the data in $C_e=\operatorname{End}(T_e)$
with scalar map $a\mapsto\iota(a)1$. In particular
\[
 \ell(T_e W)=Q_e^{-d}\ell(W),\qquad
 \operatorname{rk}J(P(B)_W)=\mu(B)Q_e^{-d}\ell(W).
\]
Fix a basis of $U$. By \eqref{eq:nearformal} and
Proposition~\ref{prop:letters}, the degree
$\deg c_0+\deg c_2-g=g+8\xi$ and the scalar geometry suffice
to choose the clearing form $t$ before any level or realization.
Thus with
\[
 c_1=t c_0,\qquad c=c_1c_2=t c_*^2 c_2^2,\qquad
 \delta=\deg c-g
\]
we have a common word algebra and, by \eqref{eq:sheet}, common
operators $\Psi_c(\phi_B)$. Their equivariance follows from
$\phi_{\eta B}(\eta\gamma)=\phi_B(\gamma)$ with unchanged $c$.

At each $e$ the resulting $\sigma_e$ takes values in
$A_\delta\otimes_{k_0} C_e$, so evaluation uses the same natural
endomorphisms for all $W$. Use one outer limit and one right
module realization for all objects of the incoming category.
Theorem~\ref{thm:seedaction} with $\nu=\ell(W)$ gives the module
and its saturation, cohomology and local projectivity.
The rank formula above and \eqref{eq:framedidentity} and
\eqref{eq:framedcommute} from Proposition~\ref{prop:letters}
supply the remaining hypotheses of Theorem~\ref{thm:compactcolour}.
This gives the sheetwise projections, centrality, covariance under
word-intertwining maps and formulas \eqref{eq:exactproportion} and
\eqref{eq:colouredeuler}. Finally Proposition~\ref{c10:prop-variation}
gives exact linear functoriality, compatibility with the projections
and the scale \eqref{eq:rootscale} for lengths and ranks.
\end{proof}

The factorization hypothesis requires sections
transforming by a prescribed representation of
$G$ for \emph{all} the transports, with
a common scalar factor on an entire formal
neighborhood; solving this separately at each
point would not give \eqref{eq:factorinput}.
Also, the argument
uses the permutation partitions of
Section~\ref{sec:state}; an action described on
a fundamental domain by a rational matrix
depending measurably on the point is not thereby
known to have those partitions.

\paperpart{Projection operators and the measured action}\label{part:measured}
\section{Generating formal sections with a uniform twist}\label{sec:uniformrows}

\sectionopening{In this section, we construct, for finite quotient
actions, rows of formal sections generating every fibre at a twist $w$
independent of the dimension of the representation
(Theorem~\ref{thm:uniformrows}), which replaces the factorizations
\eqref{eq:factorinput} in Section~\ref{sec:factorial}. We first allow
each representation its own bound, by counting the obstructed jets
(Subsection~\ref{c10:jets}, Lemma~\ref{lem:jetcount}); Frobenius
contractions then remove the dependence on the representation
(Subsection~\ref{c10:frob}). Subsection~\ref{c10:single} assembles one
formal matrix over a rank quotient (Corollary~\ref{cor:globalrow}). All
matrices are over $k_0=\overline{\mathbf F}_p$.}

\subsection{The geometry and the sections}\label{c10:geometry}

\sectionopening{In this subsection, we fix the conormal hypothesis
\eqref{eq:rowconormal}, construct the bundles $\mathcal E_j$ of rows
with the marking law \eqref{eq:rowlaw}, and prove the finiteness and
vanishing of Lemma~\ref{lem:rowvanish}, using Lemma~\ref{lem:laurentdual}.}

Use $X,k_0,Z,\mathcal I$ as in
Section~\ref{sec:formalinverse}, with
\eqref{eq:sheet}. Write $Z_j=V(\mathcal I^j)$
as a scheme for $j\ge1$, so the topological
support is $Z$. Suppose that $\mathcal I$ is
locally generated along $Z$ by a regular sequence
of length $c$, with
\begin{equation}\label{eq:rowconormal}
 \begin{gathered}
      r=d-c\ge2,\qquad H^{\otimes a}\simeq \cO_{Z_1}(1),
                            \qquad a\ge1,\\
   \mathcal I/\mathcal I^2\text{ has a filtration by
      subbundles with successive quotients }
               H^{-w_i},\quad 1\le i\le c,\quad w_i>0 ,
 \end{gathered}
\end{equation}
where $H$ is a line bundle on $Z_1$ and powers
of $H$ are tensor powers; $Z_1$ need not be
reduced or irreducible. 
\proofstep{The sign of the conormal powers}
A sufficient condition for this filtration is that on a cover
$\mathcal I$ have ordered regular equations valued in powers
$\widetilde H^{w_i}$ of a line bundle extending $H$, with the
$i$-th equations agreeing on overlaps modulo the ideal of the
earlier equations after identifying their line bundles.
In a local basis let the equations be $z_1,\ldots,z_c$.
Their classes freely generate $\mathcal I/\mathcal I^2$.
Indeed a relation modulo $\mathcal I^2$ can be made an exact
relation $\sum_i b_i z_i=0$ by subtracting elements of $\mathcal I$
from its coefficients. Regularity gives $b_c\in(z_1,\ldots,z_{c-1})$.
Substitute such an expression and absorb the resulting multiples
of $z_c$ into the earlier coefficients. Induction, starting with
a single nonzerodivisor, gives $b_i\in\mathcal I$ for every $i$.
The first $i$ classes therefore span a local direct summand $F_i$.
The overlap condition identifies these summands successively,
starting with $F_0=0$. Contraction with the $i$-th equation
induces $H^{-w_i}\to F_i/F_{i-1}$, independent of the chart
because the earlier terms disappear. It sends a local basis to
a basis and hence is an isomorphism.

Take a representation
$\rho:G\to\operatorname{GL}_N(\mathbf F_p)$,
$N\ge1$. We use rows of length $N$ on the
thickenings with coefficients in $\cO_X(t)$ and
with marking law
\begin{equation}\label{eq:rowlaw}
              u(\eta\gamma)=u(\gamma)\rho(\eta)^{-1}.
\end{equation}
\proofstep{Gluing the rows}
For $y\in Z$ remove from $Z$ the finitely many irreducible
components not containing $y$. The resulting open contains $y$
and lies in the sheet of \eqref{eq:sheet}, since that closed
sheet contains the generic point of every component through $y$.
Take a finite subcover $(U_\alpha)$ by quasi-compactness and
write $\gamma_\alpha(x)$ for the markings supplied on each open.
On overlaps put
\[
 h_{\beta\alpha}(x)=\gamma_\beta(x)\gamma_\alpha(x)^{-1}.
\]
For $x\preceq y$ in the overlap, both markings at $x$ acquire the
same right factor $m_{xy}$ at $y$. Thus the ratio is unchanged.
In particular its value at $y$ agrees with that at the generic
point of each component through $y$. Removing components missing
$y$ from the overlap gives a neighbourhood on which the ratio
is constant, by the same comparison at each point there.

The opens have the same underlying spaces on every $Z_j$.
Glue trivial row bundles there by
$u_\beta=u_\alpha\rho(h_{\beta\alpha})^{-1}$.
These matrices are locally constant over $\mathbf F_p$, and on
triple overlaps
\[
 \rho(h_{\beta\alpha})^{-1}\rho(h_{\delta\beta})^{-1}
 =\rho(h_{\delta\beta}h_{\beta\alpha})^{-1}
 =\rho(h_{\delta\alpha})^{-1}.
\]
Thus we obtain rank-$N$ bundles $\mathcal E_j$ with
$\mathcal E_{j+1}|_{Z_j}=\mathcal E_j$ under the given trivializations.
For compatible sections of $\mathcal E_j(t)$ let $u_{\alpha,j}$
be their local rows. Define the marked germ by
\[
 u(x,j,\gamma)=u_{\alpha,j}(x)
       \rho\big(\gamma\gamma_\alpha(x)^{-1}\big)^{-1}.
\]
The transition rule makes this independent of $\alpha$ and gives
\eqref{eq:rowlaw}. The matrices are independent of $j$, so the
germs respect reduction. For $x\preceq y$ choose an open containing
$y$, hence also $x$. Since
$\gamma\gamma_\alpha(y)^{-1}=
(\gamma m_{xy}^{-1})\gamma_\alpha(x)^{-1}$,
restriction from $y$ gives the required germ at $x$ with marking
$\gamma m_{xy}^{-1}$. These are the formal rows used below.

\begin{lemma}\label{lem:rowvanish}
For a vector bundle $\mathcal E$ of finite rank
on $Z_1$, $\dim H^i(Z_1,\mathcal E\otimes H^v)<\infty$, and
\[
  H^i(Z_1,\mathcal E\otimes H^v)=0\quad
  \begin{cases} i>0,\ v\gg0,\\ 0\le i<r,\ v\ll0.\end{cases}
\]
For $v\gg0$, $\mathcal E\otimes H^v$ is generated by global
sections.
\end{lemma}

\begin{proof}
\proofstep{Finiteness and positive vanishing}
Write $v=an+j$ with $0\le j<a$. For the closed immersion
$i:Z_1\hookrightarrow X\hookrightarrow\mathbf P^m$ given by the
chosen twist, put $\mathcal F=i_*(\mathcal E\otimes H^j)$.
Then $\mathcal F(n)=i_*(\mathcal E\otimes H^v)$, and their
cohomology on the two spaces agrees by the identical affine chart
complexes. Write $S=k_0[X_0,\ldots,X_m]$.
Choose finite generators of $\mathcal F$ on each standard chart.
Clearing denominators as in the proof of Lemma~\ref{lem:changebound}
extends each generator after multiplication by a power of the chart
coordinate. The resulting finite sum of line bundles surjects onto
$\mathcal F$, proving global generation after a sufficiently positive
twist, also on $Z_1$. Repeat for the coherent kernel. The resulting
map between sums of twists is a homogeneous polynomial matrix by
the chart calculation of Section~\ref{sec:formalray}. Its graded
cokernel $T$ satisfies $\widetilde T=\mathcal F$ by exactness of
localization and taking degree zero.

Resolve $T$ by finite graded free modules using
Lemma~\ref{c08:lem-dualchart}. For each free summand the Laurent
monomial calculation gives finite cohomology in every twist and
zero higher cohomology for $n\gg0$. Take a common bound for the
finitely many summands. In each successive short exact sequence
of the sheafified resolution, cohomology of the quotient in
degree $q$ lies between that of the free term in degree $q$ and
that of the kernel in degree $q+1$. Induction from the last
free term proves both assertions for $\mathcal F(n)$.

\proofstep{Negative vanishing}
At a closed point of $Z_1$ the local rings of $\mathbf P^m$ and
$X$ have dimensions $m$ and $d$ by
\cite[Lemma 10.116.1, \href{https://stacks.math.columbia.edu/tag/00P0}{00P0}]{Stacks}
applied to the finite type domains on affine charts. Both rings
are regular since $X$ is regular along $Z$. Thus the ideal of
$X$ is generated by the first $m-d$ members of a regular system
of parameters by
\cite[Lemmas 10.106.3 and 10.106.4,
\href{https://stacks.math.columbia.edu/tag/00NQ}{00NQ} and
\href{https://stacks.math.columbia.edu/tag/00NR}{00NR}]{Stacks}.
Appending lifts of the $c$ regular equations of $Z_1$ in $X$
gives a regular sequence of length $m-d+c=m-r$ by the successive
quotient definition. The stalk of $\mathcal F$ is free over the
quotient, so copies of the Koszul resolution resolve it in length
$m-r$. This uses no regularity of $Z_1$.

Put $D^h=\underline{\operatorname{Ext}}^h_S(T,S)$. These modules
are finite by the finite free resolution. Its graded dual sheafifies
to the dual of the sheafified resolution, as is seen on each
twisted free summand. Hence for $h>m-r$ the stalks of
$\widetilde{D^h}$ vanish at the closed points of $Z_1$ by the
preceding resolution and off $Z_1$ by support. A nonempty closed
support in projective space contains a closed point, so
$\widetilde{D^h}=0$. On each chart the degree-zero localization
of $D^h$ is thus zero, hence so is the full localization since
$X_i$ is invertible there of degree one. Each variable therefore
kills all the finitely many generators by some power. Only
bounded monomial degrees can act nontrivially on these generators,
so $D^h_l=0$ for $l\gg0$.

For $0\le q<r$ and $n\ll0$, Lemma~\ref{lem:laurentdual} with
a singleton index set gives
\[
 H^q(Z_1,\mathcal E\otimes H^v)^\vee
       \simeq D^{m-q}_{-n-m-1}=0 .
\]
Indeed $m-q>m-r$ and $-n-m-1$ tends to positive infinity.
At $q=0$ the passage from the augmented complex to ordinary
cohomology uses $T_n=0$ for $n\ll0$, since $T$ is finite graded.
Taking common bounds over the finitely many residue classes
completes the proof.
\end{proof}

\subsection{Counting the missed jets}\label{c10:jets}

\sectionopening{In this subsection, we bound the codimension of the
$n$-jets of formal row vectors at twist $An$ (Lemma~\ref{lem:jetcount}), using
Lemma~\ref{lem:rowvanish}; the bound is used in
Theorem~\ref{thm:uniformrows}.}

Fix a closed point $x\in Z$, a marking there and
a trivialization by a coordinate nonzero at
$x$. Let $D_x=\cO_{X,x}$, with maximal ideal
$\mathfrak m_x$. An $n$-jet at $x$ is
an element of $D_x/\mathfrak m_x^n$; a row at
order $n$ along $Z$ has an $n$-jet, since
$\mathcal I_x^n\subseteq\mathfrak m_x^n$.

\begin{lemma}\label{lem:jetcount}
Choose an integer $A>2+\max(\{0\}\cup\{w_i\})$.
For $t=An$ the image of
\[
 \varprojlim_j H^0(Z_j,\mathcal E_j(t))
        \longrightarrow (D_x/\mathfrak m_x^n)^{1\times N}
\]
has codimension $O_\rho((1+n)^{c-1})$ if $c>0$
and zero if $c=0$, for $n\gg0$;
the implicit constant may depend on the fixed
geometry and $A$.
\end{lemma}

\begin{proof}
\proofstep{The layers}
Regard all sheaves as sheaves on $X$ by closed pushforward.
For $j\ge1$ we have an exact sequence
\[
 0\longrightarrow \mathcal P_j\longrightarrow
 \mathcal E_{j+1}(t)\longrightarrow\mathcal E_j(t)\longrightarrow0,
 \qquad
 \mathcal P_j=\mathcal E_1(t)\otimes_{\cO_{Z_1}}
                         (\mathcal I^j/\mathcal I^{j+1}).
\]
Indeed the restriction map in a local basis is reduction modulo
$\mathcal I^j$ and $\mathcal I$ kills the kernel, so only the
basis on $Z_1$ enters its transition maps. For $j=0$ use the zero
target and $\mathcal P_0=\mathcal E_1(t)$. Multiplication gives
\begin{equation}\label{eq:rowgraded}
  \operatorname{Sym}^j_{\cO_{Z_1}}(\mathcal I/\mathcal I^2)
                      \simeq \mathcal I^j/\mathcal I^{j+1}.
\end{equation}
At each stalk on $Z$ the generators form a regular sequence.
Apply \cite[\href{https://stacks.math.columbia.edu/tag/061M}{Section 10.69},
(10.69.0.1), Definition 10.69.1 and Lemma 10.69.2(1)]{Stacks}
with the local ring as module. The associated graded algebra is
polynomial over the quotient on the degree-one classes, giving
the asserted isomorphism in every degree.

In local bases adapted to \eqref{eq:rowconormal}, order the monomials
by increasing $\sum_i i\alpha_i$, breaking ties in a fixed way.
Under a triangular basis change every term replacing a factor by
an earlier basis vector has strictly smaller weight in this order.
The coefficient of the original monomial is the product of the
diagonal entries to the powers $\alpha_i$. Thus initial spans
glue to subbundles, and after tensoring with $\mathcal E_1(t)$
the successive quotients are
\[
 \mathcal E_1\otimes H^{at-w\cdot\alpha},
 \qquad \alpha\in\mathbf Z_{\ge0}^c,\quad |\alpha|=j .
\]
No factorial is inverted. For $c=0$ only the empty monomial in
degree zero occurs and all positive layers vanish.

\proofstep{All $n$-jets at order $n$}
Write $W=\max(\{0\}\cup\{w_i\})$. For $j<n$ the exponents after
twisting the layer by $-(n-1)$ satisfy
\[
 a(t-n+1)-w\cdot\alpha\ge a+\big(a(A-1)-W\big)n .
\]
The slope is positive independently of $\rho$. For the fixed
$\mathcal E_1$, Lemma~\ref{lem:rowvanish} therefore gives a single
threshold for $n$, possibly depending on $\rho$, above which all
these quotients have zero $H^1$ and $\mathcal E_1(t-n+1)$ is
globally generated. The filtration gives zero $H^1$ for each
twisted layer by induction. The exact sequences for $1\le j<n$
then lift global generators successively to $\mathcal E_n(t-n+1)$.
Their cokernel $Q$ satisfies $Q=\mathcal I Q$, hence
$Q=\mathcal I^nQ=0$.

At $x$ the generators still span after reduction from
$D_x/\mathcal I_x^n$ to $D_x/\mathfrak m_x^n$. Write $X_0$ for
the chosen nonvanishing coordinate and put
$z_i=X_i/X_0-(X_i/X_0)(x)$. These functions generate $\mathfrak m_x$
since $x$ is rational on the affine chart. Their degree-$b$
monomials span $\mathfrak m_x^b/\mathfrak m_x^{b+1}$ over $k_0$,
so every coefficient of a jet is a linear combination of
$z^\beta$ with $|\beta|\le n-1$. Each $X_0^{n-1}z^\beta$ is a
homogeneous polynomial of degree $n-1$. Multiplying the lifted
generators by these polynomials and adding realizes every row jet
by a section of $\mathcal E_n(t)$ in the chosen trivialization.
For $n=1$ the lifting range is empty and the polynomial is constant,
provided generation holds. This argument gives surjectivity at
order $n$ only.

\proofstep{Counting}
Fix $\rho$ and take $n$ sufficiently large for the preceding
surjectivity. Keep $t=An$ fixed while varying $j$. Write
$V_j=H^0(Z_j,\mathcal E_j(t))$ and $R_j:V_{j+1}\to V_j$
for restriction. The layer sequence gives
\[
 0\longrightarrow H^0(Z_1,\mathcal P_j)
 \longrightarrow V_{j+1}\xrightarrow{R_j} V_j
 \longrightarrow H^1(Z_1,\mathcal P_j).
\]
For $j\ge n$ let $I_j$ be the image of $V_j$ in the row jet space
by restriction to $V_n$ and evaluation. Thus $I_n$ is the full
space, $I_{j+1}\subseteq I_j$, and evaluation induces a surjection
$V_j/R_j(V_{j+1})\twoheadrightarrow I_j/I_{j+1}$. Consequently
\[
 \dim(I_j/I_{j+1})\le h^1(Z_1,\mathcal P_j)
 \le\sum_{|\alpha|=j}
 h^1(Z_1,\mathcal E_1\otimes H^{at-w\cdot\alpha}),
\]
where the last inequality follows by the long exact sequences
of the filtration and $h^i$ denotes dimension over $k_0$.

If $c=0$, every $R_j$ for $j\ge1$ is an isomorphism, so every
jet extends to a compatible family. Suppose $c>0$. Since $r\ge2$,
Lemma~\ref{lem:rowvanish} gives an integer $B_\rho\ge0$ such that
$\mathcal E_1\otimes H^v$ has zero $H^1$ for $|v|>B_\rho$
and zero $H^0$ for $v<-B_\rho$. Let $C_\rho$ bound $h^1$
for the finitely many remaining twists $|v|\le B_\rho$.
Choose $J\ge n$ with $J\min_i w_i>at+B_\rho$. For every
$j\ge J$ all layer exponents are below $-B_\rho$, so both
$H^0$ and $H^1$ of $\mathcal P_j$ vanish by the filtration.
Thus $R_j$ is an isomorphism for $j\ge J$. Each element of
$V_J$ determines a unique compatible family by restriction below
$J$ and inverse maps above $J$. In particular the formal image
is precisely $I_J$.

Summing the successive losses from $n$ through $J-1$ gives
\[
 \dim(I_n/I_J)\le C_\rho
 \#\{\alpha\in\mathbf Z_{\ge0}^c:|at-w\cdot\alpha|\le B_\rho\},
\]
since each multi-index occurs only at $j=|\alpha|$. For $i<c$
we have $\alpha_i\le(at+B_\rho)/w_i$. Once these entries are
fixed, $\alpha_c$ lies in an interval of length $2B_\rho/w_c$
and hence has at most $1+\lfloor 2B_\rho/w_c\rfloor$ choices.
This last bound alone suffices for $c=1$. In general we get
$O_\rho((1+t)^{c-1})=O_\rho((1+n)^{c-1})$ since $A$ is fixed.
\end{proof}

\subsection{Frobenius contractions}\label{c10:frob}

\sectionopening{In this subsection, we prove
Theorem~\ref{thm:uniformrows} by contracting formal row vectors with maps
$F_{e,*}\cO_X\to\cO_X(B_e)$ and comparing with Lemma~\ref{lem:jetcount}.}

\begin{theorem}\label{thm:uniformrows}
There is an integer $w\ge1$, depending only on
$X$ and its embedding, such that for
every $N$ and every $\rho$ the
formal row vectors at twist $w$ obtained from the
bundles above evaluate onto $k_0^{1\times N}$
at every marked closed point of $Z$.
\end{theorem}

\begin{proof}
\proofstep{Contractions}
Let $F_e$ be the $e$-fold absolute Frobenius, $q=p^e$, $e\ge1$,
and put $\mathcal K_e=F_{e,*}\cO_X$. The scalar action is
$b\cdot f=b^q f$. On an affine chart of finite type over $k_0$,
monomials in algebra generators with each exponent below $q$
span over the $q$-th powers, since $k_0$ is perfect. Thus
$\mathcal K_e$ is coherent. At every point of $Z$ the local
ring is regular Noetherian of characteristic $p$. Frobenius
is flat by Kunz's theorem
\cite[Lemma 51.17.6, \href{https://stacks.math.columbia.edu/tag/0EC0}{0EC0}]{Stacks},
hence so is its iterate. The finite flat stalk is free by
\cite[Lemma 10.78.5, \href{https://stacks.math.columbia.edu/tag/00NZ}{00NZ}]{Stacks}.
A basis extends to a local basis since the kernel and cokernel
of the resulting map are coherent and vanish at that point.

Choose $B_e\ge0$ so that $\mathcal K_e^\vee(B_e)$ is generated
by global sections, by the coherent sheaf clearing argument in
Lemma~\ref{lem:rowvanish} applied on $X$. This choice depends only
on $e$, $X$ and the embedding. For a global map
$T:\mathcal K_e\to\cO_X(B_e)$ we construct a contraction from
formal rows of twist $qv$ to those of twist $v+B_e$.

Write $\mathcal J^{[q]}$ for the ideal generated by the $q$-th
powers of local sections of $\mathcal J$. At order $j\ge1$ we use
\[
 \mathcal I^{qj+c(q-1)}\subseteq(\mathcal I^j)^{[q]},\qquad
 \mathcal I^j\mathcal K_e=F_{e,*}((\mathcal I^j)^{[q]}).
\]
Indeed in $c$ generators a monomial of the displayed total degree
has $\sum_i\lfloor\alpha_i/q\rfloor\ge j$, so is divisible by the
$q$-th power of a degree-$j$ monomial. For $c=0$ the ideal is zero
along $Z$, and off $Z$ it is the unit ideal. The equality follows
from the scalar action. Thus, in a local basis, reduce the given
row from order $qj+c(q-1)$ modulo $(\mathcal I^j)^{[q]}$ and
apply the induced map from $\mathcal K_e/\mathcal I^j\mathcal K_e$
to $\cO_{Z_j}(B_e)$ entrywise. Higher orders of the given row give
the same result, and reduction to a smaller $j$ commutes with this operation.

In local coordinates $T(b^q f)=bT(f)$. Consequently the transition
factor for the twist $qv$ becomes that for $v$, and the target of
$T$ adds $B_e$. The row transition matrices in \eqref{eq:rowlaw}
have entries in $\mathbf F_p$, fixed by $q$-th powers, so the
contractions glue and obey the same marking law.

\proofstep{The fibre}
Fix a marked closed point $x$ and trivialize twists by powers of
a coordinate nonzero there. The fibre of $\mathcal K_e$ is
$D_x/\mathfrak m_x^{[q]}$ with scalar action by $q$-th powers.
The row $f$ has a well-defined reduction here since
$(\mathcal I_x)^{[q]}\subseteq\mathfrak m_x^{[q]}$ and the
former contains a power of $\mathcal I_x$. The fibre of the
twisted dual in this trivialization is the full linear dual by
local freeness. Global generation therefore realizes each linear
functional as the fibre $T_x$ of a single global map, by taking
a $k_0$-linear combination of generating sections.

Suppose every contraction of $f$ at $x$ annihilates a column
$z\in k_0^N$. For the reduced entries $\bar f_i$ this says
\[
 0=\sum_i z_i T_x(\bar f_i)
   =T_x\Big(\sum_i z_i^q\bar f_i\Big)
\]
for every such functional. Since linear functionals separate
points, we obtain
\begin{equation}\label{eq:rowdetect}
           f z^{[q]}=0\pmod{\mathfrak m_x^{[q]}},
                      \qquad z^{[q]}=(z_i^q)_i.
\end{equation}

\proofstep{Surjectivity at some twist}
Fix $\rho$ and the marked point $x$. For $t\ge0$ let
$S_t\subseteq k_0^{1\times N}$ be the space of values there
of compatible formal rows of twist $t$. Multiplication by the
coordinate used to trivialize twists preserves the value, so
$S_t\subseteq S_{t+1}$. If their union is proper, this subspace
has a nonzero annihilating column $z\in k_0^N$.

Fix $A$ as in Lemma~\ref{lem:jetcount}. For every $q=p^e$ with
$e\ge1$, all contractions of a row of twist $Aq$ have twist
$A+B_e$, so their values kill $z$ regardless of the size of $B_e$.
By \eqref{eq:rowdetect} and $\mathfrak m_x^{[q]}\subseteq\mathfrak m_x^q$,
the image of the formal rows in the $q$-jet space lies in the kernel of
\[
 (D_x/\mathfrak m_x^q)^{1\times N}
 \longrightarrow D_x/\mathfrak m_x^q,\qquad u\longmapsto u z^{[q]} .
\]
This map is onto since one entry $z_i^q$ is a scalar unit.
The regular local ring $D_x$ has dimension $d$ as in the proof
of Lemma~\ref{lem:rowvanish}, and residue field $k_0$. Its $d$
minimal generators of $\mathfrak m_x$ form a regular sequence by
\cite[Lemma 10.106.3, \href{https://stacks.math.columbia.edu/tag/00NQ}{00NQ}]{Stacks}.
Applying the argument of \eqref{eq:rowgraded} to this sequence
gives a polynomial associated graded ring. Thus the jet image
has codimension at least
\[
 \dim_{k_0}(D_x/\mathfrak m_x^q)
 =\sum_{b=0}^{q-1}\binom{b+d-1}{d-1}
 =\binom{q+d-1}{d}\ge q^d/d! .
\]
For $c=0$ this contradicts the zero defect in
Lemma~\ref{lem:jetcount} for large $q$. For $c>0$ its bound
$O_\rho((1+q)^{c-1})$ contradicts the same inequality as
$e\to\infty$, since $d=c+r>c-1$ and $\rho$ is fixed.
The union is therefore full. Taking the largest of the finitely
many twists needed for a basis gives a full $S_t$.

\proofstep{A uniform twist}
Let $t$ be the least nonnegative integer for which $S_t$ is full.
Use $e=1$. The fibre functional $\bar f\mapsto f(x)^{1/p}$
is well defined since $\mathfrak m_x^{[p]}\subseteq\mathfrak m_x$.
It is additive by perfection and linear for the twisted action
since $(b^p f(x))^{1/p}=b f(x)^{1/p}$ for $b\in k_0$.
Choose a global $T$ inducing this functional. Given any target
row $u$, realize its entrywise $p$-th power at twist $t$.
Multiply by the chosen coordinate to the power
$p\lceil t/p\rceil-t$, preserving this value. Contraction by $T$
then realizes $u$ at twist $\lceil t/p\rceil+B_1$. Minimality and
$p\ge2$ give
\[
 t\le\lceil t/p\rceil+B_1\le (t+1)/2+B_1,\qquad t\le 2B_1+1.
\]
Raising the twist by the remaining $2B_1+1-t$ powers of the
coordinate proves the assertion with $w=2B_1+1$. This is positive
even for $B_1=0$. Only the initial full twist and the chosen
functional may vary with the data. The bound uses the single
global generation twist $B_1$ for $X$ and its embedding.
\end{proof}

\subsection{A single formal matrix over a quotient by rank}\label{c10:single}

\sectionopening{In this subsection, we introduce the finite
approximation hypothesis \eqref{eq:finitecolours} and the rank quotient
$R_*$, and combine the rows of Theorem~\ref{thm:uniformrows} into one
formal matrix with unit closed values (Corollary~\ref{cor:globalrow}),
used in Section~\ref{sec:factorial}.}

Let $\mathcal B$ be a probability Boolean algebra
with a measure preserving $G$-action. Suppose
there exist finite $G$-sets $I_n$ of sizes
$N_n\to\infty$, a free ultrafilter $\omega$,
and subsets $B^{(n)}\subset I_n$ for each
$B\in\mathcal B$ satisfying
\begin{equation}\label{eq:finitecolours}
\begin{gathered}
   \lim_\omega |B^{(n)}|/N_n=\mu(B),\\
 B\longmapsto B^{(n)}\ \text{preserves complements,
 intersections and the action up to}\\
       \text{symmetric differences of size }
                                      o_\omega(N_n).
\end{gathered}
\end{equation}
For example the action condition means
$\lim_\omega|(\eta B)^{(n)}\triangle\eta B^{(n)}|/N_n=0$
for fixed $\eta,B$.
The actions on the finite sets are genuine actions. We discard
any initial levels needed to ensure $N_n>0$, which does not change
a free ultrafilter limit.

To deduce \eqref{eq:finitecolours} from Section~\ref{sec:state},
write $U_n(D)$ for the union of the cells indexed by $D\subset I_n$.
Choose $B^{(n)}$ minimizing
$\epsilon_n(B)=\mu(U_n(B^{(n)})\triangle B)$ at each level.
Refinement and approximation in measure give $\epsilon_n(B)\to0$.
The map $U_n$ preserves Boolean operations and commutes with $G$,
and equal cell masses give
\[
  |D\triangle D'|/N_n=\mu(U_n(D)\triangle U_n(D')) .
\]
Thus the mass error is at most $\epsilon_n(B)$. By the triangle
inequality the normalized errors for complement, intersection and
translation are bounded respectively by
\[
 \epsilon_n(B^c)+\epsilon_n(B),\qquad
 \epsilon_n(B\cap C)+\epsilon_n(B)+\epsilon_n(C),\qquad
 \epsilon_n(\eta B)+\epsilon_n(B).
\]
Here changing either set in an intersection affects only its
symmetric difference, and translation preserves measure. These
bounds hold for each fixed $B,C,\eta$. In what follows we
only require \eqref{eq:finitecolours}.

Use the permutation representations $\rho_n$ on
$I_n$ over $\mathbf F_p$. Form
\[
  R_*=\prod_n M_{I_n}(k_0)\bigg/
     \left\{(X_n):\lim_\omega
                   \frac{\operatorname{rank}X_n}{N_n}=0\right\}.
\]
The null sequences form a two-sided ideal, and normalized rank has
a well-defined limit on each class, since
\begin{gather*}
 \operatorname{rank}(X_n+Y_n)\le\operatorname{rank}X_n+\operatorname{rank}Y_n,\qquad
 \operatorname{rank}(X_nY_n)\le\min(\operatorname{rank}X_n,\operatorname{rank}Y_n),\\
 |\operatorname{rank}X_n-\operatorname{rank}Y_n|\le\operatorname{rank}(X_n-Y_n).
\end{gather*} Write $r_\eta$ for the class
of the matrices sending the basis column at $a$ to that at $\eta a$,
and $e_B$ for the class of the diagonal indicators of $B^{(n)}$.
Permutation multiplication gives $r_\eta r_\gamma=r_{\eta\gamma}$.
Two diagonal indicators differ by a matrix of rank exactly the
size of the symmetric difference, also in characteristic two.
Their product indicates the intersection, subtraction from the
identity indicates the complement, and permutation conjugation
indicates the translate. Hence \eqref{eq:finitecolours} gives
\[
 e_{B\cap C}=e_B e_C,\quad e_{B^c}=1-e_B,\quad
 r_\eta e_B r_\eta^{-1}=e_{\eta B},\quad
 \operatorname{rk}e_B=\mu(B).
\]
In particular $e_\varnothing=0$ by rank zero, and disjoint unions
give sums by the complement and intersection laws. In $R_*$ the
fields of definition of the entries may vary with $n$.

\begin{corollary}\label{cor:globalrow}
There is a formal section $u$ of
degree $wh$ with coefficients in $R_*$ whose
values at all marked closed points are units,
with
\[
                   u(\eta\gamma)=u(\gamma)r_\eta^{-1}.
\]
\end{corollary}

\begin{proof}
\proofstep{The matrices $u_n$}
The closed points of $Z$ are rational points in projective space
over the countable field $k_0$. Exhaust them by increasing finite
sets $S_n$ and fix a marking and a basis of the twist fibre at
each point. For each $x\in S_n$, use Theorem~\ref{thm:uniformrows}
for $\rho_n$ to lift the $N_n$ standard basis rows at $x$ to
formal rows of twist $w$. Let $V_n$ be the span of all these lifts.
Evaluation on $V_n$ is surjective at each point separately.

On $V_n^{N_n}$ the determinant of the evaluated rows at $x$ is
a polynomial in their coordinates. It takes value one on the
tuple chosen for $x$. Thus the product of these polynomials over
$S_n$ is nonzero, since the polynomial ring is a domain.
It has a nonzero value over $k_0$: induct on the number of variables,
first keeping a nonzero coefficient in the last variable nonzero
and then avoiding the finitely many roots. This uses infinitude of
$k_0$ only for a finite product at each $n$. Take the corresponding
tuple as the rows of $u_n$. A change of marking multiplies $u_n$
on the right by $\rho_n(\eta)^{-1}$, and a change of fibre basis
rescales by a unit. Hence at every fixed closed point the matrices
are invertible for all markings for all sufficiently large $n$,
since the point eventually belongs to every $S_n$.

\proofstep{Passage to $R_*$}
Put $M_n=M_{I_n}(k_0)$, $P=\prod_n M_n$ and write
$\pi:P\to R_*$ for the quotient. For any $k_0$-vector space $V$
the coordinate map
\[
 \iota_V: V\otimes_{k_0}P\longrightarrow
                \prod_n(V\otimes_{k_0}M_n)
\]
is injective. Indeed write a tensor as $\sum_{i=1}^s v_i\otimes A_i$
with the $v_i$ independent. If every coordinate vanishes, each
$A_i$ vanishes in every coordinate. Its image consists precisely
of sequences lying in $V_0\otimes M_n$ for all $n$ for some
common finite dimensional $V_0\subseteq V$. Necessity follows
from this expression, and expansion in a basis of $V_0$ gives
the converse.

On this image define $Q_V=(1\otimes\pi)\iota_V^{-1}$.
Applying a fixed linear map $L:V\to V'$ sends the coefficients
$v_i$ to $L(v_i)$, hence commutes with passage from $Q_V$ to
$Q_{V'}$. Right multiplication at each level by the corresponding
entry of $A\in P$ replaces $A_i$ by $A_i A$, so the result under
$Q_V$ is right multiplication by $\pi(A)$.

\proofstep{Germs}
Fix $x\in Z$, an order $j\ge1$ and a marking $\gamma$. Put
$V=(\cO_X(w)/\mathcal I^j\cO_X(w))_x$. Choose the closed
subscheme $Y$ of \eqref{eq:sheetsupported} for this triple.
Its ideal equals $\mathcal I_x^j$ at $x$, and its supporting
sheet has marking $\gamma$ there. By Lemma~\ref{lem:sheetrestriction}
applied entrywise, every $u_n(x,j,\gamma)$ belongs to
$V_0\otimes M_n$, where
\[
 V_0=\operatorname{im}\big(H^0(Y,\cO_Y(w))\longrightarrow V\big).
\]
This space is finite dimensional. Indeed the closed pushforward
of $\cO_Y(w)$ is coherent on projective space, so the finite
presentation and free resolution argument in the first part of
Lemma~\ref{lem:rowvanish} applies without any regularity of $Y$.
We can therefore set
\[
 u(x,j,\gamma)=Q_V\big((u_n(x,j,\gamma))_n\big).
\]
The choice of $Y$ only proves membership in the domain of $Q_V$.
The sequence itself is prescribed before choosing $Y$.

Reduction of order and restriction from $y$ to a generization $x$
are fixed linear maps on the scalar germs. By the compatibility
of $Q_V$ with such maps, the levelwise identities pass to $u$,
in particular
$u(y,j,\gamma)|_x=u(x,j,\gamma m_{xy}^{-1})$.
This gives a formal section of degree $wh$. Applying the right
multiplication rule to $(\rho_n(\eta)^{-1})_n$ gives
$u(\eta\gamma)=u(\gamma)r_\eta^{-1}$.
At a closed point, evaluation in a fixed fibre basis is again
linear. Thus the value is the class of the sequence of evaluated
matrices. Take their inverses wherever they exist and zero elsewhere.
Both products with the original sequence are the identity outside
a finite set of levels, hence equal the identity in $R_*$ because
$\omega$ is free.
\end{proof}

\section{Projection operators from the uniform twist}\label{sec:factorial}

\sectionopening{In this section, we prove a version of
Theorem~\ref{thm:coefficientobjects} based on
Corollary~\ref{cor:globalrow}, with the geometry of
\eqref{eq:rowconormal} in place of the identities
\eqref{eq:factorinput} (Theorem~\ref{thm:colourquotient}); the earlier
construction applies when \eqref{eq:factorinput} holds for a quite
general support. Restricting to factorial Frobenius levels makes the
formal inverse $k_0$-linear (Subsection~\ref{c10:inverse},
Lemma~\ref{lem:factorialinverse}); the coefficients are placed in a
common algebra (Subsections~\ref{c10:common} and~\ref{c10:simult}), and
all copies of a column are combined by Lemma~\ref{lem:readall}
(Subsection~\ref{c10:reading}).}

\subsection{An inverse linear over the ground field}\label{c10:inverse}

\sectionopening{In this subsection, we prove that along the factorial
subsequence the assignment $\mathcal D$ of
Theorem~\ref{thm:formalinverse} is $k_0$-linear
(Lemma~\ref{lem:factorialinverse}), and apply it to the section of
Corollary~\ref{cor:globalrow} to obtain \eqref{eq:bigframe}.}

Let $C$ be a unital $k_0$-algebra with ring
automorphisms $\theta_r$ inducing
$\lambda\mapsto\lambda^{1/p^r}$ on $k_0$.
In the rectangular quotient of
Section~\ref{sec:state} restrict the indices to
$r=j!$, $j\ge1$, and write $\mathfrak L_!(C)$
for its square algebra of sizes
$b_{j!}=p^{j!d}$. Define
\[
             C^{\mathrm{fix}}=\{x\in C:
                           \theta_r(x)=x\text{ for all }r\}.
\]

\begin{lemma}\label{lem:factorialinverse}
Theorem~\ref{thm:formalinverse} holds with this
coefficient convention, $\mathfrak L_!(C)$ in
place of $\mathfrak L(C)$ and $C^{\mathrm{fix}}$
in place of $C_0$, using $k_0$-algebra
homomorphisms commuting with all $\theta_r$.
Moreover $\mathcal D$ is $k_0$-linear.
\end{lemma}
\begin{proof}
Keep the geometric hypotheses, $0\ne a\in A_g$ and the scalar
comparison maps of Theorem~\ref{thm:formalinverse}. We check the
coefficient changes in its proof. Fix a sheet thickening $Y$ and
a degree $b$. At each index $r=j!$ form the ordinary multiplication
matrices over $C$ and apply $\theta_r$ entrywise. This respects
matrix products and sums. On scalars it takes $\lambda^{p^r}$ to
$\lambda$, so the matrices for pullbacks of scalar sections still
give ordinary multiplication on the pushed forward spaces.
Restriction squares are preserved for the same reason. None of
these identities compares two different automorphisms.

The scalar kernel and cokernel bounds of
Lemma~\ref{lem:matrixinverse} remain $o(b_r)$ along this subsequence,
so $M_{a,b}$ is invertible in the rectangular quotient.
When $u$ has unit marked closed values, the finite jet left inverse
in that lemma uses only inversion of the residue in $C$ followed
by the finite geometric series for a nilpotent error. Applying
$\theta_r$ to the whole left inverse identity preserves it.
The row and column counts still differ by $o(b_r)$, so
\eqref{eq:splitmatrix} makes $M_{u,b}$ invertible in the quotient.

Thus $W_b=M_{a,b}^{-1}M_{u,b}$ intertwines restriction and
multiplication by scalar sections, as does its inverse when defined.
The two degree-$2\xi$ maps are again
\[
 D_b=V_{b+\xi}W_{b+\xi}U_b,\qquad
 N_b=V_{b+\xi}W_{b+\xi}^{-1}U_b
\]
with the second used only in the unit case. In either ordered
product, the middle $UV$ is multiplication by $s^{2l}$, which
passes through $W$ and its inverse. The remaining $VU$ contributes
another $s^{2l}$. The fixed finite block identification of
Lemma~\ref{c10:lem-L}(c) applies unchanged with sizes $b_{j!}$.
Hence evaluation at $1$ and the compatible restrictions give
the formal sections and \eqref{eq:formalpair} by the germ argument
of Theorem~\ref{thm:formalinverse}.

Translation only changes the markings of $u$. A coefficient map
commuting with every $\theta_r$ takes the multiplication matrices
to the corresponding matrices and preserves null sequences by
Lemma~\ref{c10:lem-beta}(b), hence also preserves quotient inverses.
For $x,y\in C^{\mathrm{fix}}$ the matrix for $xuy$ is
$[x]M_{u,b}[y]$ with constant diagonals. The scalar comparison
maps intertwine these diagonals. This gives the stated order for
$\mathcal D$ and, for units $x,y$ and unit closed values of $u$,
the reversed factors $[y^{-1}]$ and $[x^{-1}]$ for $\mathcal N$.

Finally $\mathcal D$ is additive. For a fixed $\lambda\in k_0$
choose $k$ with $\lambda\in\mathbf F_{p^k}$. Since $k\mid j!$
for $j\ge k$, at every such index
\[
 M_{\lambda u,b}=\lambda^{1/p^{j!}}M_{u,b}=\lambda M_{u,b}.
\]
The exceptional indices form a null sequence. Scalar multiplication
passes through the fixed comparison maps and evaluation, so
$\mathcal D(\lambda u)=\lambda\mathcal D(u)$ at every germ.
The bound on $j$ depends only on $\lambda$. No common field of
definition of the entries of $u$ is required.
\end{proof}

For $C=R_*$ apply inverse Frobenius entrywise on each representing
matrix. The vanishing of each minor is preserved in both directions,
so this operation and its inverse preserve the rank ideal and give
the required automorphism $\theta_r$. The permutation matrices
and diagonal indicators are defined over $\mathbf F_p$, hence
$r_\eta,e_B\in C^{\mathrm{fix}}$. Choose a coordinate nonzero
somewhere on $X$ and let $a_0$ be its $w$-th power, of degree $wh$.
With $s,l,\xi$ from Lemma~\ref{lem:boundedframes}, apply
Lemma~\ref{lem:factorialinverse} to $a_0$ and the section $u$
of Corollary~\ref{cor:globalrow}. Its unit values give
\begin{equation}\label{eq:bigframe}
       A'=\mathcal N(u),\qquad H'=\mathcal D(u),
                \qquad c_2=s^{4l},\qquad
          A'H'=H'A'=c_2\cdot 1.
\end{equation}
Both degrees are $2\xi$. Since translation of $u$ gives the
right factor $r_\eta^{-1}$, the two factor laws give
\[
  A'(\eta\gamma)=r_\eta A'(\gamma),\qquad
  H'(\eta\gamma)=H'(\gamma)r_\eta^{-1}.
\]

\subsection{A common coefficient algebra}\label{c10:common}

\sectionopening{In this subsection, we map $\mathfrak L_!(R_*)$ to a
rank quotient $R^+$ of matrix sequences (Lemma~\ref{c10:lem-block}),
so that $u$, $A'$ and $H'$ have coefficients in one algebra.
We prove injectivity on constant diagonals and exhibit a kernel
element for the full map.}

Write $b_j'=p^{j!d}$, $M_{j,n}=b_j'N_n$. Use
a free ultrafilter on $j$ with $\omega$ on $n$
inside, in the sense of Section~\ref{sec:state}.
Denote this iterated ultrafilter by $\mathcal V$, and set
\[
 R^+=\prod_{j,n} M_{M_{j,n}}(k_0)/\mathcal N^+,
 \qquad
 \mathcal N^+=\left\{X:\lim_{\mathcal V}
          \frac{\operatorname{rank}X_{j,n}}{M_{j,n}}=0\right\}.
\]
\begin{lemma}\label{c10:lem-block}
Lifting each entry and taking the
block matrix gives a unital $k_0$-algebra map
\begin{equation}\label{eq:blockmap}
            \mathfrak L_!(R_*)\longrightarrow R^+ ,
\end{equation}
and $R_*\to\mathfrak L_!(R_*)\to R^+$ (constant diagonals) is injective.
\end{lemma}

\begin{proof}
\proofstep{A rank test}
Use the additive category with objects sequences of standard spaces
$k_0^{d_n}$, $d_n=O(N_n)$, and maps sequences of matrices modulo
those of rank $o_\omega(N_n)$. This is a small category since the
dimension sequences and matrix families form sets. The null maps
form an additive ideal by the rank inequalities. Componentwise
biproducts descend, and every morphism has the following form up
to isomorphisms of source and target:
\[
 K\oplus I\longrightarrow I\oplus L,\qquad (k,i)\longmapsto(i,0).
\]
Indeed choose bases at each level adapted to the kernel and image
of a representative. All three dimension sequences satisfy the
same growth condition, and the changes of basis remain invertible.
In this form the inclusion of $K$ and projection onto $L$ are
a kernel and cokernel by the biproduct identities. The map from
coimage to image is the identity on $I$. Thus the category is
abelian and all short exact sequences split.

Give an object length $\lim_\omega d_n/N_n$. This is invariant
under isomorphism since for mutually inverse classes the two
composites differ from the identities by null maps, so each
dimension is bounded by the other plus $o_\omega(N_n)$.
Length is additive on direct sums and hence on exact sequences.
The displayed form gives the rank of each map as the limit of its
matrix ranks divided by $N_n$. In particular $W=(k_0^{N_n})_n$
has length one and $\operatorname{End}(W)=R_*$.

\proofstep{The block rank}
Fix $j$ and lift the entries of $X_j\in M_{b_j'}(R_*)$ to obtain
block matrices $\widetilde X_{j,n}$ over $k_0$. Changing lifts
changes each of the finitely many blocks by rank $o_\omega(N_n)$,
hence also the whole matrix by subadditivity. We claim
\[
 d_j:=\lim_\omega\frac{\operatorname{rank}\widetilde X_{j,n}}{N_n}
       =\beta_{R_*}(X_j).
\]
The test on $W$ gives $d_j\le\beta_{R_*}(X_j)$ by
\eqref{eq:universalmatrix}. Conversely take positive integers
$h,l$ with $l/h>d_j$. On an $\omega$-large set the direct sum
of $h$ copies of $\widetilde X_{j,n}$ has rank at most $lN_n$
and so factors through $k_0^{lN_n}$ by choosing an image basis.
Use zero factors elsewhere. Partitioning the factors into blocks
of size $N_n$ gives a factorization over $R_*$ of the direct sum
of $h$ copies of $X_j$ through $l$ coordinates. In every test on
an object $Y$, the resulting map therefore has rank at most
$l\ell(Y)$ and exactly $h$ times the rank of the tested $X_j$.
Taking the infimum of these rational bounds proves the claim.

\proofstep{The two limits}
Write $\mathcal U'$ for the outer ultrafilter. The normalized
rank of the lifted array in $R^+$ is
\[
 \lim_{\mathcal U'}\lim_\omega
 \frac{\operatorname{rank}\widetilde X_{j,n}}{b_j'N_n}
 =\lim_{\mathcal U'}\frac{\beta_{R_*}(X_j)}{b_j'} .
\]
Thus a sequence null in the ordinary limit defining
$\mathfrak L_!(R_*)$ maps to zero. Addition and block
multiplication of lifts give lifts of the corresponding operations
at each fixed $j$, and scalar identities lift to scalar identities.
This proves \eqref{eq:blockmap}. For a constant diagonal with
entry $x\in R_*$ the inner normalized rank is exactly
$\operatorname{rk}x$ for every $j$, proving injectivity on $R_*$.
\end{proof}

The full map has a kernel. Choose the parity class of $j$ outside
$\mathcal U'$ and take $X_j$ equal to the identity on that class
and zero elsewhere. Its normalized block ranks alternate between
one and zero, so they do not tend to zero in the ordinary limit,
but their $\mathcal U'$-limit is zero.

We use $u$ via the embedding $R_*\hookrightarrow R^+$, and
$A',H'$ via \eqref{eq:blockmap}; \eqref{eq:bigframe} persists, and
only the unit closed values of $u$ are needed.

\subsection{Combining all copies of a column}\label{c10:reading}

\sectionopening{In this subsection, we adapt
Proposition~\ref{prop:testcolumns} to $R^+$, combining all $b_j'$ copies
of a column into one entry (Lemma~\ref{lem:readall}).}

On the finite subsets $E\subset\mathcal N^+$ take an ultrafilter
$\mathcal F$ containing every tail $\{E:E\supseteq E_0\}$. It
exists as in Section~\ref{sec:state}, since finitely many tails
contain the tail of the union. A set of triples belongs to
$\mathcal V^+$ if for $\mathcal F$-almost every $E$ its $(j,n)$
fibre belongs to $\mathcal V$. In particular the inner limit
is taken with $E$ fixed. With $t$ an
indeterminate put
\[
 D^+=\prod_{E,j,n} k_0(t)^{I_n}\bigg/
   \left\{b:\lim_{\mathcal V^+}
         \frac{\#\{a:b_{E,j,n}(a)\ne0\}}{N_n}=0\right\}.
\]
Use the same permutations $m_\eta$ of functions
and indicators $p_B$ as before. The inverse
Frobenius on $k_0$, extended by $t\mapsto t$, acts
entrywise on $D^+$, preserves supports, commutes
with the $m_\eta$ and fixes all $p_B$.

\begin{lemma}\label{lem:readall}
There is a $k_0$-linear map $\alpha:R^+\to D^+$
taking units to units, satisfying
\[
            \alpha(xe_B)=p_B\alpha(x),\qquad
            \alpha(xr_\eta^{-1})=m_\eta\alpha(x).
\]
\end{lemma}
\begin{proof}
\proofstep{Independence of representatives}
Write $M=M_{j,n}=b_j'N_n$. At each triple choose once and for all
a projection $z=z_{E,j,n}$ on $k_0^M$ with kernel
$\sum_{d\in E}\operatorname{im}d_{j,n}$ by choosing a complement.
For fixed $E$,
\[
 \frac{\dim\ker z}{M}\le
 \sum_{d\in E}\frac{\operatorname{rank}d_{j,n}}{M}
 \longrightarrow 0\quad\text{along }\mathcal V .
\]
For a representative $X$ of $x$ define
\[
 A_X(E,j,n,a)=
 \sum_{\nu=1}^{b_j'}\sum_{i=1}^M
 t^{(\nu-1)M+i-1}(zX_{j,n})_{i,(\nu,a)} .
\]
If $X'$ is another representative, $d=X-X'$ belongs to
$\mathcal N^+$. On the tail $E\ni d$ one has $zd_{j,n}=0$ for
every $j,n$, so the two arrays agree on every cell there.
Their classes in $D^+$ therefore coincide. Since $z$ was chosen
independently of $X$, the resulting map $\alpha(x)=[A_X]$ is
$k_0$-linear.

\proofstep{Right multiplication}
Use the repeated diagonal and permutation representatives from
\eqref{eq:blockmap}. Multiplication on the right by $e_B$
retains the columns $(\nu,a)$ exactly when $a\in B^{(n)}$
and zeros the others. For $r_\eta^{-1}$ the new column
$(\nu,a)$ is the old column $(\nu,\eta^{-1}a)$. Since $z$
acts on the left, these rules give respectively $p_B\alpha(x)$
and $m_\eta\alpha(x)$ without any equivariance requirement on $z$.

\proofstep{Units}
If $x$ is a unit, lift an inverse to $Y$. Since
$M\le\operatorname{rank} X_{j,n}+
\operatorname{rank}(1-X_{j,n}Y_{j,n})$, the normalized rank
of $X_{j,n}$ tends to one along $\mathcal V$. Left multiplication
by $z$ loses at most $\dim\ker z$ dimensions. Thus for each fixed
$E$ the normalized rank of $zX_{j,n}$ also tends to one.
Let $L_{E,j,n}$ be the number of cells where $A_X$ vanishes.
The powers of $t$ have distinct exponents, so a zero forces all
$b_j'$ corresponding columns of $zX_{j,n}$ to vanish.
These columns are disjoint for distinct cells. Hence
\[
 b_j'L_{E,j,n}\le M-\operatorname{rank}(zX_{j,n}),\qquad
 \frac{L_{E,j,n}}{N_n}\le
 1-\frac{\operatorname{rank}(zX_{j,n})}{M}.
\]
The right side tends to zero along $\mathcal V^+$ with no factor
depending on $b_j'$ left over. Taking the reciprocal in $k_0(t)$
on the nonzero cells and zero elsewhere gives an inverse modulo
the support ideal.
\end{proof}

The converse fails. Put $h_j=\lfloor b_j'/2\rfloor$ and let
$X_{j,n}$ project onto the first $h_j$ copies of every cell.
Its class is an idempotent of normalized rank $1/2$, hence is
not a unit. Yet a zero cell now places $h_j$ coordinate vectors
in $\ker z$, so $h_j L_{E,j,n}\le\dim\ker z$. Since
$h_j/b_j'\to1/2$, the lost fraction again tends to zero, and
$\alpha(x)$ is a unit.

\subsection{A simultaneous action}\label{c10:simult}

\sectionopening{In this subsection, we let $R^+$ and $\mathfrak L_!(D^+)$
act in one matrix algebra $C'$ satisfying \eqref{eq:commoncolours}
(Lemma~\ref{c10:lem-common}), realize it on the coefficient categories,
and prove Theorem~\ref{thm:colourquotient}. Only the sets $I_n$ are
used, also for the action of $D^+$; no partition of a realization of
$\mathcal B$ is needed.}

Set
\[
 C^+=\prod_{E,j,n}M_{M_{j,n}}(k_0(t))\bigg/
   \left\{X:\lim_{\mathcal V^+}
       \frac{\operatorname{rank}X_{E,j,n}}{M_{j,n}}=0\right\}.
\]
Let $i:R^+\to C^+$ repeat the matrix for every $E$,
extending the field, and let $k:D^+\to C^+$ act diagonally on $(\nu,a)$ by
the value at $a$. In $C'=\mathfrak L_!(C^+)$ let
\[
   i': R^+\to C',\qquad
   k':\mathfrak L_!(D^+)\to C'
\]
be $i$ followed by constant diagonals, and
$k$ applied to the entries, respectively.

\begin{lemma}\label{c10:lem-common}
The maps $i,k,i'$ are unital $k_0$-algebra embeddings and $k'$
is a unital $k_0$-algebra homomorphism. For every
$b\in\mathfrak L_!(D^+)$,
\begin{equation}\label{eq:commoncolours}
\begin{gathered}
 i'(e_B)=k'(p_B),\qquad [i'(e_B),k'(b)]=0,\\
 i'(r_\eta)k'(b)i'(r_\eta)^{-1}=k'(m_\eta b).
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{The inner matrices}
Extending scalars from $k_0$ to $k_0(t)$ preserves rank by the
minor criterion. Repeating a matrix for every $E$ leaves its
normalized rank limit unchanged by the definition of $\mathcal V^+$.
For a representative of $f\in D^+$ the diagonal matrix at
$(E,j,n)$ has normalized rank
\[
 \frac{b_j'\#\{a:f_{E,j,n}(a)\ne0\}}{M_{j,n}}
   =\frac{\#\{a:f_{E,j,n}(a)\ne0\}}{N_n}.
\]
Thus both maps preserve the respective nullity conditions in both
directions. They preserve sums, products and scalar identities on
representatives, proving the assertions for $i$ and $k$.
On the basis vector indexed by $(\nu,a)$, the two representatives
of $i(e_B)$ and $k(p_B)$ act by the same indicator of $B^{(n)}$.
It commutes with every $k(f)$. Conjugation of $k(f)$ by $i(r_\eta)$
replaces the entry at $(\nu,a)$ by $f_{E,j,n}(\eta^{-1}a)$,
giving $k(m_\eta f)$.

\proofstep{The outer matrices}
Use $h$ for the new factorial index, distinct from $j$. For a
matrix $X_h$ of size $b_h'$ over $D^+$, entrywise application of
$k$ satisfies
\[
 \beta_{C^+}(k(X_h))\le\beta_{D^+}(X_h)
\]
by precomposing each test with $k$, as in
Lemma~\ref{c10:lem-beta}(b). Dividing by $b_h'$ and taking the
ordinary limit for a null sequence proves that $k'$ descends.
The same argument for $m_\eta$ and its inverse gives the
automorphism on $\mathfrak L_!(D^+)$. The map $i'$ sends $x$
to the class of $i(x)1_{b_h'}$. Thus the inner identities apply
entrywise to each outer matrix, proving \eqref{eq:commoncolours}
with $p_B$ viewed as a constant diagonal.

For $y\in C^+$ represented by $Y$ put
$d(y)=\lim_{\mathcal V^+}\operatorname{rank}Y_{E,j,n}/M_{j,n}$.
The block rank calculation in Lemma~\ref{c10:lem-block} gives
\[
 \beta_{C^+}(y1_s)=s\,d(y)\qquad(s\ge1).
\]
Indeed use spaces over $k_0(t)$ indexed by $(E,j,n)$ with
dimensions bounded by a constant times $M_{j,n}$ and take
normalized ranks along $\mathcal V^+$. The same split category
tests the rank of $s$ copies, and the reverse bound uses
factorization through an integer number of copies on an
ultrafilter-large set, exactly as there. Taking $s=b_h'$ gives
normalized bound $d(i(x))$ at every $h$, proving injectivity
of $i'$.
\end{proof}

The map $k'$ can have a kernel even though $k$ is injective.
For each $h\ge1$ let $f_h\in D^+$ indicate any
$\lfloor N_n/h\rfloor$ cells at each level, independently of
$E,j$. For fixed $h$ the limiting support fraction is $1/h$,
so $f_h$ is a nonzero idempotent. The commutative ring $f_hD^+$
with identity $f_h$ has a maximal ideal by Zorn's lemma, since
a chain of proper ideals has proper union. Multiplication by
$f_h$ followed by reduction to the residue field sends $f_h$
to one. Testing on the one-dimensional space over that field
in a small skeleton of finite dimensional vector spaces gives
$\beta_{D^+}(f_h1_{b_h'})=b_h'$ by Lemma~\ref{c10:lem-beta}(a).
In contrast, the preceding block calculation gives
$\beta_{C^+}(k(f_h)1_{b_h'})/b_h'=1/h$.
Thus the sequence of these diagonals is nonzero in
$\mathfrak L_!(D^+)$ and maps to zero in $C'$.

\proofstep{Realizing the common algebra}
Here we use Theorem~\textup{(X)} at $p$ for the category
$\mathcal A$ of Proposition~\ref{prop:fieldlimits}, with field
$L=k_0(t)$ and $\kappa\ge 2^{\aleph_0}$ as in
Section~\ref{sec:state}. Use the restriction of this coefficient
action to $k_0$ for linearity. The arrays in $\mathcal N^+$ have
countably many entries in a countable field. Hence the set of
their finite subsets and the index set of triples $(E,j,n)$
have cardinality at most $\kappa$. The sets $n\ge m$ belong to
$\mathcal V^+$ by the innermost filter $\omega$ and decrease to
the empty set. For the second enlargement fix a free ultrafilter
$\mathcal U'$ on the positive integers $h$, using the tails
$h\ge m$. Thus both enlargements are permitted and their targets
can be fixed independently of the level $e$.

Choose $L$-linear functors $S_{j,n}$ of scale $1/M_{j,n}$ on
$\mathcal A$ by Lemma~\ref{c06:lem-scale}. Put
\[
 F(Y)=\lim_{\mathcal V^+} S_{j,n}(Y)^{\oplus M_{j,n}} .
\]
The copies restore the original length and the rank of every
morphism at each triple. Thus Lemma~\ref{lem:boundeddiagrams},
as applied in Lemma~\ref{c10:lem-Raction}, gives an exact linear
functor of scale one. Fix $e$ and extend
$\lambda\mapsto\lambda^{1/Q_e}$ on $k_0$ to an automorphism
$\iota_e$ of $L$ by fixing $t$. For a representative $X$ of
$x\in C^+$ let $\iota_e(X_{E,j,n})$ act entrywise by scalars
on the indicated sum. This action intertwines direct sums of
$S_{j,n}(v)$ for every morphism $v$ by centrality of $L$.
The field automorphism preserves matrix rank. Row and column
reduction therefore give image length
\[
 \ell(Y)\frac{\operatorname{rank}_L X_{E,j,n}}{M_{j,n}} .
\]
Taking the limit gives $\ell(Y)d(x)$, and applying the formula
to differences proves independence of the representative.
We obtain a unital action $\sigma_e^+:C^+\to\operatorname{End}(F)$
by natural endomorphisms, with scalars acting through $\iota_e$.

On the target of $F$ choose functors $S'_h$ of scale $1/b_h'$
and put $H(Z)=\lim_{\mathcal U'} S'_h(Z)^{\oplus b_h'}$.
Lemma~\ref{c10:lem-Laction} applies with these factorial sizes:
an ordinary null sequence of normalized bounds tends to zero
along $\mathcal U'$. Thus $H$ is exact and linear of scale one,
and $C'$ acts naturally on $HF$. A constant diagonal $x$ acts
by $H(\sigma_e^+(x)_Y)$, preserving its rank and scalar convention.

For any incoming scale-one realization $J$ in $\mathcal A$,
choose an endofunctor $P_e$ of scale $Q_e^{-d}$ there and set
$T_e=HFP_eJ$. This exact $k_0$-linear functor carries the induced
action $\rho_e:C'\to\operatorname{End}(T_e)$. In particular
\[
 \begin{aligned}
 \ell(T_eW)&=Q_e^{-d}\ell(W),&
 \rho_e(\lambda)_W&=\lambda^{1/Q_e}1_{T_eW}\quad(\lambda\in k_0),\\
 \operatorname{rk}\rho_e(i'(e_B))_W
 &=\mu(B)Q_e^{-d}\ell(W).
 \end{aligned}
\]
Indeed $d(i(e_B))=\mu(B)$ by \eqref{eq:finitecolours}, since
each of the $b_j'$ copies has $|B^{(n)}|$ selected coordinates.
Only the coefficient action uses $\iota_e$, and neither limit
requires division by $\ell(W)$.

\begin{theorem}\label{thm:colourquotient}
In the geometry of Section~\ref{sec:uniformrows}
assume also \eqref{eq:nearformal}. Suppose
\eqref{eq:finitecolours} and the coefficient
category of Theorem~\ref{thm:coefficientobjects},
with the same dependence there on
Theorem~\textup{(X)} of Section~\ref{sec:shortwords}. Then the entire
conclusion of that theorem holds. In particular
one obtains \eqref{eq:exactproportion} in each
degree and \eqref{eq:colouredeuler}, without
assuming \eqref{eq:factorinput}.
\end{theorem}
\begin{proof}
\proofstep{The map $\lambda_*$}
Use the section $u$ of Corollary~\ref{cor:globalrow} in $R^+$
via Lemma~\ref{c10:lem-block}. For $x\in R^+$ put
$\tau_x=\alpha(ux)$. More precisely, apply the identity on the
scalar germ and $z\mapsto\alpha(zx)$ on its coefficient factor.
This map is $k_0$-linear by Lemma~\ref{lem:readall}, so the
construction is balanced and respects reductions and generizations.
The result is a formal section of degree $wh$ with coefficients
in $D^+$, linear in $x$. At each marked closed point the value of
$u$ in a local basis is a unit, so the value of $\tau_1$ is a unit by
the same lemma. The two column identities give
\[
 \begin{aligned}
 \tau_{xe_B}&=p_B\tau_x,\\
 \tau_{r_\eta x r_\eta^{-1}}(\eta\gamma)
 &=\alpha\big((u(\gamma)r_\eta^{-1})(r_\eta x r_\eta^{-1})\big)
 =m_\eta(\tau_x(\gamma)).
 \end{aligned}
\]
The last equality uses associativity and the rule for right
multiplication by $r_\eta^{-1}$.

For $D^+$ take $\theta_r$ acting by $p^r$-th roots on $k_0$
and fixing $t$. These automorphisms preserve supports and hence
descend to the quotient. Apply Lemma~\ref{lem:factorialinverse}
with the same $a_0$ of degree $wh$ and the same $s,l,\xi$ as in
\eqref{eq:bigframe}. Set
\[
 \lambda_*(x)=\mathcal D(\tau_x)\mathcal N(\tau_1).
\]
Both factors have degree $2\xi$ over $\mathfrak L_!(D^+)$.
The first is $k_0$-linear in $x$ by the factorial construction,
and the second is fixed. Thus $\lambda_*$ is linear on all of
$R^+$ with values in degree $4\xi$. Only $\tau_1$ needs unit
values. By \eqref{eq:formalpair} and the fixed-factor law for
$\mathcal D$, since $\theta_r(p_B)=p_B$ for every $r$,
\[
 \lambda_*(1)=c_2\cdot1,\qquad
 \lambda_*(xe_B)=p_B\lambda_*(x),\qquad
 \lambda_*(e_B)=c_2p_B .
\]
Here $p_B$ acts as a constant diagonal. Finally $m_\eta$ permutes
cells, so it commutes with every $\theta_r$. The shift formula
above at $x=1$ gives $\tau_1(\eta\gamma)=m_\eta(\tau_1(\gamma))$.
By naturality of both operations, writing $m_\eta$ also for the
induced matrix action, we obtain
\[
 \begin{aligned}
 \lambda_*(r_\eta x r_\eta^{-1})(\eta\gamma)
 &=m_\eta(\mathcal D(\tau_x)(\gamma))\,
   m_\eta(\mathcal N(\tau_1)(\gamma))\\
 &=m_\eta(\lambda_*(x)(\gamma)).
 \end{aligned}
\]
This proves the two identities of \eqref{eq:starlinear} for the
present rings directly.

\proofstep{The data $\phi_B,\lambda^0$}
Take $U=R^+$ as a $k_0$-vector space. Use the images of $A',H'$
under \eqref{eq:blockmap}, which preserve the products and shifts
of \eqref{eq:bigframe} since the map is a unital algebra homomorphism.
For $v\in U$ set
\[
 \phi_B=H'e_B A',\qquad F(v)=A'vH',\qquad
 \lambda^0(v)=\widehat{\lambda_*}F(v).
\]
The hat denotes the linear substitution of
Section~\ref{sec:factorinput}. At each marked germ write
$F(v)=\sum_i a_i\otimes x_i$ with scalar germs $a_i$.
Then $\lambda^0(v)=\sum_i a_i\lambda_*(x_i)$ there.
This finite sum is independent of the expression by
$k_0$-linearity and respects reduction and generization because
both factors restrict with the same transported marking.
Thus $\lambda^0$ is linear in $v$. Both $\phi_B$ and $F(v)$
have degree $g=4\xi$, while substitution adds $4\xi$, giving
$\lambda^0(v)$ degree $8\xi$.

The section $\phi_B$ is additive on disjoint unions by the
corresponding identity for $e_B$. At every point and order,
\[
 \begin{aligned}
 \phi_{\eta B}(\eta\gamma)
 &=H'(\gamma)r_\eta^{-1}(r_\eta e_B r_\eta^{-1})
               r_\eta A'(\gamma)=\phi_B(\gamma),\\
 F(v)(\eta\gamma)&=r_\eta F(v)(\gamma)r_\eta^{-1}.
 \end{aligned}
\]
The second identity conjugates each $x_i$ in the tensor expression
while leaving $a_i$ unchanged. The shift identity for $\lambda_*$
therefore gives $\lambda^0(v)(\eta\gamma)=m_\eta(\lambda^0(v)(\gamma))$.

For any section $z$ with coefficients in $U$, substitution gives
$\widehat F z=A'zH'$ by expanding $z$ in scalar germs.
The composition rule for substitution now gives, for every $x\in R^+$,
\[
 \begin{aligned}
 \widehat{\lambda^0}(H'xA')
 &=\widehat{\lambda_*}\big(A'(H'xA')H'\big)\\
 &=\widehat{\lambda_*}\big((A'H')x(A'H')\big)
   =c_2^2\lambda_*(x).
 \end{aligned}
\]
Only scalar germs have been pulled out of $\widehat{\lambda_*}$.
Taking $x=e_B$ gives $\widehat{\lambda^0}(\phi_B)=c_2^3p_B$
even where $c_2$ vanishes. Put $c_0=c_2^3$, a nonzero form
by integrality. Then $\deg c_0-g=12\xi-4\xi=8\xi$.
The calculation uses the constructed pair \eqref{eq:bigframe}
and requires no factorization hypothesis \eqref{eq:factorinput}.

\proofstep{The coefficient data}
For Proposition~\ref{prop:letters} take $C_e=C'$ and put
\[
 \begin{aligned}
 E_e(B)&=i'(e_B),& U_e(\eta)&=i'(r_\eta),\\
 \mathsf A_e&=i'(A'),& \mathsf H_e&=i'(H'),&
 \lambda_e(v)&=k'(\lambda^0(v)).
 \end{aligned}
\]
On sections these maps act only on the coefficient factor.
The Boolean identities, the representation law and
$U_e(\eta)E_e(B)=E_e(\eta B)U_e(\eta)$ follow by applying $i'$
to the identities in $R^+$. The degrees of the two factors are
$f=2\xi$ and $\deg c_2-f=2\xi$. Their products in either order
equal $c_2\cdot1$ by \eqref{eq:bigframe}, and the shifts have
left factor $U_e(\eta)$ for $\mathsf A_e$ and right factor
$U_e(\eta)^{-1}$ for $\mathsf H_e$.

Since $k'$ is linear, it commutes with substitution into
$\lambda^0$ at every germ. By \eqref{eq:commoncolours},
\[
 \begin{aligned}
 \widehat{\lambda_e}(\phi_B)&=c_0 k'(p_B)=c_0 E_e(B),\\
 [\lambda_e(v),E_e(B)]&=0,\\
 \lambda_e(v)(\eta\gamma)
 &=U_e(\eta)\lambda_e(v)(\gamma)U_e(\eta)^{-1}.
 \end{aligned}
\]
Indeed the last two identities apply entrywise to the coefficients
of $\lambda^0(v)$, using its shift by $m_\eta$ in the last one.
This verifies \eqref{eq:linearsymbol} and covariance without
requiring $k'$ to be injective.

\proofstep{Conclusion}
Fix a basis of $U$. By \eqref{eq:nearformal} and
Proposition~\ref{prop:letters} the scalar clearing form
$t_{\rm clear}$ can be chosen using the scalar geometry and
$\deg c_0+\deg c_2-g=12\xi$. We obtain
\[
 c_1=t_{\rm clear}c_2^3,\qquad
 c_1c_2=t_{\rm clear}c_2^4,\qquad
 \delta=\deg t_{\rm clear}+12\xi .
\]
The sheet condition \eqref{eq:sheet} is part of the geometry of
Section~\ref{sec:uniformrows}. Thus the word algebra with generator
degree $\delta$ and the operators $\Psi_{c_1c_2}(\phi_B)$ are fixed
before choosing an incoming realization. For each $e$ the maps
$\sigma_e$ supplied by the proposition satisfy
\eqref{eq:framedidentity} and \eqref{eq:framedcommute} in the
common coefficient algebra and are independent of the object $W$.

Now use the functors $T_e$ constructed above using
Theorem~\textup{(X)}. With $W_e=T_eW$ and $\nu=\ell(W)$
we have $\ell(W_e)=Q_e^{-d}\nu$. The natural action $\rho_e$
has the required scalar twist, and \eqref{eq:finitecolours}
gave $\operatorname{rk}\rho_e(E_e(B))_W=\mu(B)\ell(W_e)$.
Use a single outer limit over $e$ and a common right module
realization for all $W$. Theorem~\ref{thm:seedaction} gives
saturation, the cohomology assertions and local projectivity.
Theorem~\ref{thm:compactcolour} gives the Boolean projections
on each coherent test supported on a sheet, commutation with
word operators, covariance for word-intertwining maps and
\eqref{eq:exactproportion} and \eqref{eq:colouredeuler}.
Finally Proposition~\ref{c10:prop-variation} gives exact linear
functoriality, the scale \eqref{eq:rootscale} for lengths and
ranks, and compatibility with the projections.
\end{proof}

Residual finiteness gives finite sets on which a prescribed
finite set of nonidentity elements acts without fixed points,
but it prescribes nothing about the joint measures of the
translates of a family of measurable sets. Hence
\eqref{eq:finitecolours} is not inferred from it for the
automorphic action.

\section{Formal generation over a regular coefficient ring}
\label{sec:rankrow}

\sectionopening{In this section, we remove finite dimensionality from the
generation theorem of Section~\ref{sec:uniformrows}. The coefficients lie in
$C=k_0\otimes_{\mathbf F_p}R$ for a von Neumann regular ring $R$ with a
length, so that the group action may be realized by invertible operators
in $R$ when no finite sets satisfying \eqref{eq:finitecolours} exist. We
construct the length $\ell_C$ (Subsection~\ref{c11:lengths}), prove
finiteness and vanishing of cohomology with coefficients in $C$
(Subsection~\ref{c11:cohom}, Lemma~\ref{lem:ringcohom}), and obtain formal
row vectors with unimodular values (Subsection~\ref{c11:surj},
Theorem~\ref{thm:rankrow}). The linear test for the coefficients is
recovered in Sections~\ref{sec:rankreturn} and~\ref{sec:rankstate}.}

\subsection{Lengths and field extensions}\label{c11:lengths}

\sectionopening{In this subsection, we prove that finitely generated
submodules of finite free modules over $R$, $C_K$ and $C$ are direct
summands (Lemmas~\ref{c11:lem-summand} and~\ref{c11:lem-length}) and
construct the normalized length $\ell_C$ (Lemma~\ref{c11:lem-length}),
used in Subsections~\ref{c11:cohom} and~\ref{c11:surj}.}

Keep $k_0=\overline{\mathbf F}_p$. Let $R$
be a unital $\mathbf F_p$-algebra regular
in the sense of von Neumann: for each
$x\in R$ there is $y\in R$ with $xyx=x$. Suppose
$R$ embeds unitally into the endomorphisms
of an object of length one in an abelian
category with positive additive real length.
Throughout this section a finite projective
means a finitely generated projective module.
We require no completeness of the lattice of
submodules.

\begin{lemma}\label{c11:lem-summand}
Every finitely generated right submodule of
$R^m$ is a direct summand. The same holds for
left submodules and in every finite projective.
Hence kernels, images and cokernels of maps of
finite projectives are finite projective, and
the resulting short exact sequences split.
\end{lemma}
\begin{proof}
For $x\in R$ choose $y$ with $xyx=x$. Then $(xy)^2=xy$
and $xR=xyR$, so left multiplication by $xy$ retracts $R_R$
onto $xR$. Conversely every summand of $R_R$ is $eR$ for an
idempotent $e$, the value at $1$ of the corresponding projection.
Starting with $e=0$, adjoin a generator $w$ to a summand $eR$.
With $z=(1-e)w$ we have
\[
 eR+wR=eR\oplus zR,
 \qquad zR\subseteq(1-e)R.
\]
Indeed $w=ew+z$ and $e$ kills $zR$ while fixing $eR$.
Restrict a retraction onto $zR$ to obtain $r:(1-e)R\to zR$.
Then $a\mapsto ea+r((1-e)a)$ retracts $R$ onto the displayed sum.
Induction on the number of generators proves the rank-one case.

Let $N\subset R\oplus R^{m-1}$ be finitely generated, $m>1$,
and let $\pi$ denote first projection on $N$. Its image $I$ is
finitely generated, so there is a retraction $p:R\to I$.
Since $I$ is projective, the surjection $N\to I$ admits a section
$s(a)=(a,u(a))$. Write $\ker\pi=0\oplus K$. This kernel is
the image of $1_N-s\pi$ on $N$, hence finitely generated.
The automorphism
\[
 (a,b)\longmapsto (a,b-u(p(a)))
\]
has inverse obtained by replacing subtraction by addition. It sends
$s(I)$ onto $I\oplus0$ and fixes $0\oplus K$ pointwise, so it takes
$N$ onto $I\oplus K$. By induction $K$ splits off $R^{m-1}$.
Transporting the two coordinate projections back proves the claim
for $N$. Rank zero is immediate.

A finite projective is a summand of a finite free module, since a
surjection from such a module onto it splits. Restrict the retraction
onto any finitely generated submodule to this summand. The same
proof applies to left modules over $R$ by using right modules over
$R^{\mathrm{op}}$, where $xyx=x$ still holds with the same $y$.
Finally for a map $f:P\to Q$ of finite projectives the finitely
generated image splits off $Q$, so it is projective and the
surjection $P\to\operatorname{im}f$ splits as well. Thus the
cokernel and kernel are isomorphic to summands of $Q$ and $P$,
respectively. Such summands are projective and are generated by
the projections of finite generating sets.
\end{proof}

\proofstep{Length and matrix rank}
Write $H$ for the given object of length one and $L$ for the
categorical length. Matrices act on columns of right modules.
Applying $R\hookrightarrow\operatorname{End}(H)$ entrywise to an
$n\times m$ matrix $A$ gives $A_H:H^m\to H^n$ on finite
biproducts, with $(AB)_H=A_H\circ B_H$. For an idempotent $e$
representing a finite projective right module $M\simeq eR^m$, put
\[
                 \ell(M)=L(\operatorname{im}e_H).
\]
Given an isomorphism $eR^m\simeq fR^n$, extend it and its inverse
by zero on the complementary summands. The resulting matrices
$U,V$ satisfy $U=fUe$, $V=eVf$, $VU=e$ and $UV=f$.
These identities also hold on the biproducts, so $U_H,V_H$
restrict to inverse isomorphisms of the two images. Thus $\ell$
is well defined. Block sums give additivity, hence also additivity
on short exact sequences of finite projectives by splitting.
We have $\ell(R)=1$, and if $M\ne0$ then some entry of $e$ is
nonzero. Its action on $H$ is nonzero by injectivity, so
$\operatorname{im}e_H\ne0$ and $\ell(M)>0$.

For a finite projective left module $P$ put
$\ell(P)=\ell(P^*)$, where $P^*=\operatorname{Hom}_R(P,R)$
has the right action on values. Duality preserves finite sums and
takes finite free modules to finite free modules. It therefore
preserves finite projectivity, and evaluation $P\to P^{**}$ is
an isomorphism by restriction from a finite free module, where
this follows on a basis. The same argument starts on the right.
Thus positivity, normalization and additivity hold on both sides.

For $A$ as above, put $I=A R^m$. Lemma~\ref{c11:lem-summand}
gives a projection $R^n\to I$ and a section $I\to R^m$ of the
corestriction of $A$. Their composite $B:R^n\to R^m$ satisfies
$ABA=A$, and $AB$ is idempotent with image $I$. The two
factorizations $(AB)_H=A_H B_H$ and $A_H=(AB)_H A_H$ give
equal images. Consequently
\[
 \operatorname{rk}_R(A):=\ell(I)
     =L(\operatorname{im}A_H)
     =\ell\bigl(R^{1\times n}A\bigr).
\]
Indeed, the dual map on left rows factors as restriction to $I$
followed by precomposition with $R^m\twoheadrightarrow I$.
Restriction is onto by the projection, and precomposition is
injective. The row image is therefore $I^*$, giving the last
equality by biduality. In particular a product has rank at most
that of either factor, since its image is a subobject of the
first image and a quotient of the second. For idempotents $e,f$
with $ef=fe=0$, the image of $e+f$ is the direct sum of their
images, since each projection fixes its own image and kills the
other. Their ranks thus add.

Put
\[
         C_K=K\otimes_{\mathbf F_p}R,\qquad
         C=k_0\otimes_{\mathbf F_p}R
\]
for finite subfields $K\subset k_0$, and let
$\theta$ be the automorphism of $C$ with
\[
                \theta(\lambda\otimes x)
                         =\lambda^{1/p}\otimes x.
\]

\begin{lemma}\label{c11:lem-length}
\begin{enumerate}[label=(\alph*)]
\item Lemma~\ref{c11:lem-summand} holds over
$C_K$ and over $C$.
\item On finite projective $C_K$-modules put
$\ell_{C_K}=\ell/[K:\mathbf F_p]$, with $\ell$
the length of the restricted $R$-module. It is
unchanged by enlarging $K$ and extending scalars,
and by applying an automorphism of $K$ to the
coefficient matrices.
\item There is an additive length $\ell_C$ on
finite projective $C$-modules, positive on
nonzero modules, independent of all choices,
with $\ell_C\circ\theta=\ell_C$ and
$\ell_C(C)=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Splitting over $C_K$}
Write $d_K=[K:\mathbf F_p]$. A basis of $K$ over $\mathbf F_p$
gives a central basis of $C_K$ over $R$ on either side.
Thus a finite free $C_K$-module $V$ is finite free over $R$,
and a finitely generated $C_K$-submodule $N$ is generated over
$R$ by the products of its generators with these basis elements.
Lemma~\ref{c11:lem-summand} gives an $R$-linear retraction
$P:V\to N$. Let $T_\lambda$ be multiplication by $\lambda$ on
the appropriate side. These maps commute with the $R$-action
and preserve $N$. Put
\[
 Q=\frac{1}{|K^\times|}\sum_{\lambda\in K^\times}
                     T_{\lambda}^{-1}P T_\lambda .
\]
The denominator $p^{d_K}-1$ is invertible in $\mathbf F_p$.
Each summand fixes $N$ pointwise and has image in $N$, so $Q$
is a retraction. Conjugating by $T_\mu$ for $\mu\in K^\times$
permutes the summands by $\lambda\mapsto\lambda\mu$.
Hence $Q$ commutes with all scalars, including zero, and is
$C_K$-linear since $K$ and $R$ generate $C_K$. Restriction to
projective summands and splitting maps through their images now
work as in the last paragraph of Lemma~\ref{c11:lem-summand}.

\proofstep{Length over $C_K$}
A finite projective $M$ restricts to a summand of a finite free
$R$-module. Thus $\ell_{C_K}(M)=\ell(M)/d_K$ is additive and
positive for $M\ne0$, and $\ell_{C_K}(C_K)=1$. For a finite
subfield $E\supseteq K$ of $k_0$, the extended module $M_E$
identifies with $E\otimes_K M$ using the central field action.
In fact $C_E=E\otimes_K C_K$, so this follows by associativity
of tensor products on either side. A $K$-basis of $E$ gives
$[E:K]$ copies of $M$ over $R$. Hence
\[
 \ell_{C_E}(M_E)=\frac{[E:K]\ell(M)}{[E:K]d_K}=\ell_{C_K}(M).
\]
For $\sigma\in\operatorname{Aut}(K)$ the coordinatewise action of
$\sigma\otimes 1$ on a free module is an $R$-linear bijection.
It intertwines each idempotent matrix with its transform, so the
restricted images have equal length.

\proofstep{Passage to $C$}
Each $C_K\to C$ is injective, as one sees by extending an
$\mathbf F_p$-basis of $K$ to one of $k_0$. Any finite list of
matrix entries in $C$ involves only finitely many field elements.
They generate a finite extension of $\mathbf F_p$ since each is
algebraic. Thus the matrices and all identities between their
sums and products descend to a common $C_K$.

In particular, present a finitely generated submodule of a finite
free module as the image of a matrix $A$. Over a common $C_K$
the splitting just proved gives $B$ with $ABA=A$. This identity
persists over $C$, so the composite projecting onto the image
of $A$ still fixes that image. This works on left modules as well,
using rows. The argument for projective summands and maps above
proves (a) over $C$.

Represent a finite projective over $C$ by an idempotent and assign
it the normalized length $\ell_{C_K}$ of the image over some $C_K$. For two
presentations of isomorphic modules, descend both idempotents
together with matrices for the isomorphism and its inverse extended
by zero on the complements. The inverse identities on the images
hold over a common $C_K$, and (b) preserves both lengths on passage
to it. This proves independence. Block sums give additivity
by (a), and a nonzero idempotent has nonzero image already over
$C_K$. The identity of rank one gives $\ell_C(C)=1$.
Finally the $p$-power map on each $K$ is injective and therefore
bijective. Applying (b) to its inverse shows that transforming the
presenting idempotent by $\theta$ preserves $\ell_C$.
\end{proof}

\subsection{Cohomology with coefficients}\label{c11:cohom}

\sectionopening{In this subsection, we extend Lemma~\ref{lem:rowvanish}
to locally finite projective modules over
$\mathfrak B=\cO_{Z_1}\otimes_{k_0}C$: their cohomology is finite
projective over $C$, with the same vanishing ranges
(Lemma~\ref{lem:ringcohom}). It is used in Subsection~\ref{c11:surj}.}

Work in the geometry of Section~\ref{sec:uniformrows}.
On $Z_1$ use the sheaf of rings
$\mathfrak B=\cO_{Z_1}\otimes_{k_0} C$. A locally
finite projective left module here means a sheaf
locally a direct summand of a finite sum of copies
of $\mathfrak B$. Its underlying scalar sheaf is
quasi-coherent, since free modules have this
property and it is local and stable under
direct summands. Twisting uses the central
action of $\cO_{Z_1}$.

\begin{lemma}\label{lem:ringcohom}
Let $\mathcal P$ be such a module. Then
$H^i(Z_1,\mathcal P\otimes H^v)$ is a finite
projective left $C$-module. It vanishes for
$i>0$ and $v\gg0$, and for $0\le i<r$ and
$v\ll0$. The positive twists for $v\gg0$
are generated as $\mathfrak B$-modules by
finitely many global sections. The corresponding
statements hold for right modules.
\end{lemma}
\begin{proof}
\proofstep{Generation}
Write $v=an+j$, $0\le j<a$, as in \eqref{eq:rowconormal}.
It suffices to treat twists by $\cO_{Z_1}(n)$ for each of the
finitely many modules $\mathcal P\otimes H^j$, again denoted by
$\mathcal P$. Tensoring with a line bundle preserves the local
summand condition. In the embedding $Z_1\subset\mathbf P^m$ of
Lemma~\ref{lem:rowvanish}, choose a finite cover by opens
$U_f=Z_1\cap D_+(f)$ with $f$ homogeneous of positive degree,
on each of which $\mathcal P$ is a specified summand of a finite
free $\mathfrak B$-module. Such opens form a basis and $Z_1$
is quasi-compact. The projected basis vectors generate on $U_f$.

Fix one such generator $s$ and put $b=\deg f$. On the standard
affine chart $V_i=Z_1\cap D_+(X_i)$ the open $U_f\cap V_i$
is defined by inverting $g_i=f/X_i^b$. By scalar
quasi-coherence its sections are obtained by localizing
$\Gamma(V_i,\mathcal P)$ at $g_i$. Thus for a common $N\ge0$
there are sections $s_i$ of $\mathcal P(Nb)$ on $V_i$ restricting
to $f^N s$ on $U_f\cap V_i$. Indeed, in the basis $X_i^{Nb}$
we need only clear the denominator of $s$ by $g_i^N$.
On each affine $V_i\cap V_h$ the difference $s_i-s_h$
vanishes after localization at $g_i$. By the definition of
localization it is killed by a power of $g_i$, even for a module
of infinite scalar rank. Taking a common exponent $M$ over the
finitely many pairs, the $f^M s_i$ therefore glue to a section
of $\mathcal P((N+M)b)$ extending $f^{N+M}s$.

Doing this for every projected generator gives a surjection
\[
 P_0=\bigoplus_s\mathfrak B(-d_s)\longrightarrow\mathcal P,
 \qquad d_s=(N+M)b
\]
with exponents chosen separately for each $s$. Indeed on $U_f$
the power of $f$ generates the corresponding twist, so we
recover the chosen generators there. For $n$ at least every
$d_s$, each $\mathfrak B(n-d_s)$ is generated by the coordinate
powers $X_i^{n-d_s}$ times its unit, since on $V_i$ that power
is a generator. Their images give finite global generation for every
such $n$. Taking the maximum of the bounds for the residue classes
gives the assertion for $H^v$.

\proofstep{A resolution by twists}
On an open where $\mathcal P$ is a summand of $\mathfrak B^q$,
write $\iota$ and $\pi$ for its inclusion and projection.
Near each point lift the finitely many $\pi(e_i)$ through
$P_0\to\mathcal P$ on a common neighborhood. The lifts define
a map $\mathfrak B^q\to P_0$ whose composite with $\iota$ is
a section of the surjection. Thus $\ker(P_0\to\mathcal P)$
is locally a summand of $P_0$, which is
locally finite free. Repeating the construction for successive
kernels gives, for any prescribed $h\ge1$, an exact sequence
\[
 0\longrightarrow\mathcal K_{h+1}\longrightarrow P_h
 \longrightarrow\cdots\longrightarrow P_0
 \longrightarrow\mathcal P\longrightarrow0
\]
with each $P_j$ a finite sum of twists of $\mathfrak B$ and
$\mathcal K_{h+1}$ locally finite projective. No termination of
the resolution is required. All scalar multiplications used in
gluing are central, and the lifting argument uses a free basis
on the chosen side, so the construction applies to right modules too.

\proofstep{The chart complex}
Write $H^i(\mathcal F)$ for cohomology on $Z_1$.
The $m+1$ standard charts $V_i$ have affine finite intersections,
since each intersection is a principal open in one chart.
For our quasi-coherent scalar sheaves the \v Cech complex on
strictly increasing tuples of chart indices therefore computes
cohomology
\cite[Lemmas 30.2.6 and 20.23.3, 20.23.6,
\href{https://stacks.math.columbia.edu/tag/01XD}{01XD} and
\href{https://stacks.math.columbia.edu/tag/01FG}{01FG}]{Stacks}.
The comparison respects the $C$-action by naturality for each
scalar operator. In particular cohomology vanishes above $m$.
On every chart intersection, sections of $\mathfrak B(u)$ are
sections of $\cO_{Z_1}(u)$ tensored over $k_0$ with $C$, by the
affine module description. The chart sums are finite and tensoring
over a field is exact. Thus for all $u\in\mathbf Z$,
\[
 H^i(\mathfrak B(u))\simeq H^i(\cO_{Z_1}(u))\otimes_{k_0} C.
\]
By Lemma~\ref{lem:rowvanish} these are finite free $C$-modules,
zero for $i>0$ and $u\gg0$.

\proofstep{Finiteness and projectivity}
Descend on $i$ from $m+1$, proving finite projectivity for all
locally finite projective $\mathfrak B$-modules simultaneously.
This includes all their twists. Put $\mathcal K_0=\mathcal P$
and take the first two sequences constructed above,
\[
 0\longrightarrow\mathcal K_{j+1}\longrightarrow P_j
 \longrightarrow\mathcal K_j\longrightarrow0
 \qquad(j=0,1).
\]
The long exact sequences are $C$-linear by naturality. For $j=1$
the quotient of $H^i(\mathcal K_1)$ by the image of $H^i(P_1)$ is
\[
 \ker\bigl(H^{i+1}(\mathcal K_2)\longrightarrow H^{i+1}(P_1)\bigr).
\]
This kernel is finite projective by induction and
Lemma~\ref{c11:lem-length}(a). The image is finitely generated
because $H^i(P_1)$ is finite free. Lifting generators of the
quotient and adjoining generators of the image shows that
$H^i(\mathcal K_1)$ is finitely generated.

Now $D=\operatorname{im}(H^i(\mathcal K_1)\to H^i(P_0))$
is a finitely generated submodule of a finite free module.
It splits off by Lemma~\ref{c11:lem-length}(a). The sequence
for $j=0$ gives
\[
 0\to H^i(P_0)/D\to H^i(\mathcal P)\to
 \ker\bigl(H^{i+1}(\mathcal K_1)\to H^{i+1}(P_0)\bigr)\to0.
\]
The left term is finite projective by the splitting and the
right term by induction and the same lemma. Hence this sequence
splits too, proving the induction step down to $i=0$.

\proofstep{Positive twists}
Descend again from $m+1$, now stopping at $i=1$. For each
$\mathcal P$ the group $H^i(\mathcal P(t))$ lies between
$H^i(P_0(t))$ and $H^{i+1}(\mathcal K_1(t))$ in the long exact
sequence. The former vanishes for large $t$ by the chart calculation
and the latter by induction for the fixed kernel $\mathcal K_1$.
Taking the maximum over the finitely many positive degrees up to
$m$ gives a bound depending on $\mathcal P$.

\proofstep{Negative twists}
For a left module use the sheaf dual
$\mathcal P^\vee=\mathcal{H}\!om_{\mathfrak B}(\mathcal P,\mathfrak B)$
with right multiplication on values. For a right module take
right-linear maps with left multiplication on values. A finite free
module has finite free dual on the other side, and the evaluation
map to its bidual is an isomorphism on a basis. Both facts pass
to summands, with local finite projectivity in place of freeness.
In particular the evaluation isomorphism for $\mathcal P$ can be
checked locally.

Starting with $\mathcal N_0=\mathcal P^\vee$, form the $r$
locally split right module sequences
\[
 0\to\mathcal N_{i+1}\to F_i\to\mathcal N_i\to0
       \qquad(0\le i<r)
\]
from the resolution above. Each $F_i$ is a finite sum of
$\mathfrak B(-d)$ for possibly different $d$. Applying the
right module dual preserves exactness since locally the sequences
are direct sums. With $\mathcal P_i=\mathcal N_i^\vee$ and
$Q_i=F_i^\vee$ this gives
\[
 0\to\mathcal P_i\to Q_i\to\mathcal P_{i+1}\to0,
       \qquad \mathcal P_0\simeq\mathcal P .
\]
The twists are central, so the summands of $Q_i$ are
$\mathfrak B(d)$, as is seen by dualizing their scalar transition
functions. By the chart calculation and Lemma~\ref{lem:rowvanish}
we may choose a single upper bound on $t$ such that
$H^q(Q_i(t))=0$ for all $0\le i,q<r$ whenever $t$ is at most
that bound. Indeed only finitely many scalar twists $t+d$ occur.

For $1\le q<r$ the connecting map
\[
 H^{q-1}(\mathcal P_{i+1}(t))\longrightarrow H^q(\mathcal P_i(t))
\]
is an isomorphism because the adjacent groups of $Q_i(t)$
in degrees $q-1$ and $q$ vanish. Thus for $0\le j<r$ we obtain
\[
 H^j(\mathcal P(t))\simeq H^0(\mathcal P_j(t))
           \hookrightarrow H^0(Q_j(t))=0 .
\]
Here $j=0$ uses only the injection, and $j=r-1$ uses the last
available $Q_{r-1}$. Taking the minimum of the bounds for $t$
over the finitely many replacements $\mathcal P\otimes H^l$,
$0\le l<a$, proves the assertion for $v=at+l\ll0$.
Interchanging left and right throughout proves the right module
statements, since Lemma~\ref{c11:lem-length} holds on both sides.
\end{proof}

\subsection{Surjectivity of evaluation}\label{c11:surj}

\sectionopening{In this subsection, we prove that the formal row vectors
of Section~\ref{sec:uniformrows}, with coefficients in $C$ and twisted by
a homomorphism $\rho:G\to R^\times$, form finite projective $C$-modules
$P_t$ and have left unimodular values at every marked closed point
(Theorem~\ref{thm:rankrow}), using Lemma~\ref{lem:ringcohom},
Lemma~\ref{c11:lem-length} and the contractions of
Theorem~\ref{thm:uniformrows}. The result is used in
Sections~\ref{sec:rankreturn} and~\ref{sec:rankstate}.}

Take a homomorphism $\rho:G\to R^\times$.
Use the same cover and the transition law
\eqref{eq:rowlaw} to form sheaves $\mathcal E_j$
locally free of rank one on the left over
$\cO_{Z_j}\otimes C$, since the transition maps
are right multiplications by constant units. Put
\[
       P_t=\varprojlim_j H^0(Z_j,\mathcal E_j(t)).
\]
In a marked trivialization the sections thus
give formal row vectors valued in $C$.

\begin{theorem}\label{thm:rankrow}
For every $t$, $P_t$ is finite projective over
$C$ and the inverse system defining it stabilizes
by isomorphisms. With $w=2B_1+1$ of
Theorem~\ref{thm:uniformrows} there are finitely
many formal row vectors $u_i$ of degree $wh$ with
$u_i(\eta\gamma)=u_i(\gamma)\rho(\eta)^{-1}$
whose values form a left unimodular
column over $C$ at every marked closed point.
\end{theorem}

\begin{proof}
\proofstep{Finiteness of $P_t$}
In the notation of \eqref{eq:rowlaw}, changing first from
$\alpha$ to $\beta$ and then to $\delta$ multiplies on the right by
\[
 \rho(h_{\beta\alpha})^{-1}\rho(h_{\delta\beta})^{-1}
       =\rho(h_{\delta\beta}h_{\beta\alpha})^{-1}
       =\rho(h_{\delta\alpha})^{-1}.
\]
These maps are left linear and independent of the thickening.
On the common underlying space $Z$ we therefore have, for $j\ge1$,
\[
 0\to\mathcal P_j\to\mathcal E_{j+1}(t)\to\mathcal E_j(t)\to0,
 \qquad
 \mathcal P_j=\mathcal E_1(t)\otimes_{\cO_{Z_1}}
                      (\mathcal I^j/\mathcal I^{j+1}).
\]
Indeed locally the map reduces scalar coefficients modulo
$\mathcal I^j$, tensoring over the field $k_0$ with $C$.
Its kernel is killed by $\mathcal I$, so its transition functions
use only the restriction of the basis to $Z_1$.

Put $w'=(w_1,\ldots,w_c)$. The scalar filtration of
\eqref{eq:rowgraded} in Lemma~\ref{lem:jetcount} is locally split
at each step, so tensoring it with $\mathcal E_1(t)$ gives
successive quotients
\[
 \mathcal E_1\otimes H^{at-w'\cdot\alpha},
 \qquad \alpha\in\mathbf Z_{\ge0}^c,\quad |\alpha|=j .
\]
Here $\cO_{Z_1}(t)=H^{at}$. These quotients and
$\mathcal E_1(t)$ have finite projective left $C$-cohomology
by Lemma~\ref{lem:ringcohom}. To pass this property across
$0\to\mathcal A\to\mathcal B\to\mathcal D\to0$, let
$\delta_q:H^q(\mathcal D)\to H^{q+1}(\mathcal A)$ be the
connecting map, taking negative cohomology to be zero. Then
\[
 0\to\operatorname{coker}\delta_{q-1}\to H^q(\mathcal B)
       \to\ker\delta_q\to0 .
\]
If the cohomology of both outer sheaves is finite projective,
Lemma~\ref{c11:lem-length}(a) gives finite projectivity of both
outer terms here, so this sequence splits. Applying this first
along the filtration and then inductively in $j$ proves finite
projectivity on every thickening.

\proofstep{Stabilization}
Since $r\ge2$, choose $b$ by Lemma~\ref{lem:ringcohom} so that
$H^q(Z_1,\mathcal E_1\otimes H^v)=0$ for $q=0,1$ and $v\le b$.
For $c>0$ put $w_{\min}=\min_i w_i>0$. At fixed $t$ we have
\[
 j\ge J(t):=\max\{1,\lceil(at-b)/w_{\min}\rceil\}
 \quad\Longrightarrow\quad at-w'\cdot\alpha\le at-jw_{\min}\le b
 \quad (|\alpha|=j),
\]
so both groups vanish for every quotient at these orders, hence for $\mathcal P_j$
by the long exact sequences. For $c=0$ the positive symmetric
powers of the zero conormal bundle vanish, so take $J(t)=1$.
Thus restriction on sections is injective by $H^0(\mathcal P_j)=0$
and surjective by $H^1(\mathcal P_j)=0$ for $j\ge J(t)$.
Projection gives $P_t\simeq H^0(Z_{J(t)},\mathcal E_{J(t)}(t))$, since
each section there determines the lower orders by restriction and
the higher orders by unique lifting. In particular $P_t$ is finite
projective.

\proofstep{The jet map}
Put $W=\max(\{0\}\cup\{w_i\})$ and fix an integer $A>2+W$
as in Lemma~\ref{lem:jetcount}. Fix a marked closed point $x$
and a coordinate $X_0$ nonzero there. For $n\ge1$ put $t=An$.
Since $\mathcal I_x^n\subseteq\mathfrak m_x^n$, projection to
order $n$ followed by evaluation in the marked basis and division
by $X_0^t$ defines a left $C$-linear map
\begin{equation}\label{eq:rankjets}
        P_{An}\longrightarrow
              (D_x/\mathfrak m_x^n)\otimes_{k_0} C .
\end{equation}
The target is finite free over $C$ by the scalar monomial
description below. Hence its cokernel under this map is finite
projective by Lemma~\ref{c11:lem-length}(a). We claim
\[
  \ell_C\big(\operatorname{coker}\eqref{eq:rankjets}\big)
    =\begin{cases}O((1+n)^{c-1}),&c>0,\\ 0,&c=0,\end{cases}
    \qquad(n\gg0).
\]

\proofstep{Surjectivity at finite order}
First allow all sections of $\mathcal E_n(t)$ on $Z_n$.
Set $s=t-n+1$. At twist $s$ the exponents in layers $0\le j<n$
satisfy
\[
 as-w'\cdot\alpha\ge a+\bigl(a(A-1)-W\bigr)n
                    \qquad (|\alpha|=j).
\]
Layer zero is $\mathcal E_1(s)$, and the slope $a(A-1)-W$ is positive.
For fixed $\rho$, Lemma~\ref{lem:ringcohom} therefore gives a
threshold for $n$ independent of $x$ such that $\mathcal E_1(s)$
is generated by finitely many global sections and all these
quotients have zero $H^1$. By the filtrations so do the layers.
For $1\le j<n$ the restriction on sections from order $j+1$
to $j$ is thus surjective at twist $s$. Lift the chosen generators
successively to sections $v_1,\ldots,v_l$ of $\mathcal E_n(s)$.
The cokernel $Q$ of the left module map they define from
$(\cO_{Z_n}\otimes_{k_0}C)^l$ satisfies $Q/\mathcal I Q=0$
by generation on $Z_1$. Iteration gives $Q=\mathcal I^n Q=0$.
This uses the nilpotent ideal generated by the central scalars
from $\mathcal I$ and requires no finiteness of $Q$ over $k_0$.

Reduce at $x$ modulo $\mathfrak m_x^n$. The images $\bar v_i$
in the basis given by $X_0^s$ generate the target of
\eqref{eq:rankjets} as a left module over that target ring.
As in Lemma~\ref{lem:jetcount}, the centered affine coordinates
$z_j=X_j/X_0-(X_j/X_0)(x)$ generate $\mathfrak m_x$.
Their monomials of degree $b$ span
$\mathfrak m_x^b/\mathfrak m_x^{b+1}$ over $k_0$, so every jet
has the form
\[
       \sum_{i,\,|\beta|<n} c_{i,\beta} z^\beta\bar v_i,
                   \qquad c_{i,\beta}\in C .
\]
Each $X_0^{n-1}z^\beta$ is a homogeneous polynomial of degree
$n-1$. Thus $\sum_{i,\beta}c_{i,\beta}(X_0^{n-1}z^\beta)v_i$
is a global section of $\mathcal E_n(t)$ giving the prescribed
jet. The coefficients act on the left and commute with the right
transition maps. This proves surjectivity at order $n$.
For \eqref{eq:rankjets} we must still impose lifting to higher
orders.

\proofstep{The cokernel bound}
Keep $t=An$ fixed while increasing the order $j$ from $n$ to
$L=\max\{n,J(t)\}$. Write $V_j=H^0(Z_j,\mathcal E_j(t))$,
let $R_j:V_{j+1}\to V_j$ be restriction, and let $Y_j$ be the
image of $V_j$ in the jet target by restriction to order $n$
and evaluation. For $n$ sufficiently large, $Y_n$ is the full
target by the preceding argument. We have $Y_{j+1}\subseteq Y_j$,
and $Y_L$ is exactly the image of \eqref{eq:rankjets}, since
every section at order $L$ lifts uniquely to a compatible family.
When $c=0$ we have $L=n$, proving the zero bound.

Suppose $c>0$. The layer sequence and evaluation give respectively
\[
 \operatorname{coker} R_j\hookrightarrow H^1(Z_1,\mathcal P_j),
 \qquad
 \operatorname{coker} R_j\twoheadrightarrow Y_j/Y_{j+1}.
\]
For the second map, evaluation sends $R_j(V_{j+1})$ onto
$Y_{j+1}$. All these modules are finite projective by
Lemma~\ref{c11:lem-length}(a) applied first to the restriction
and evaluation maps and then to the inclusions of their images.
Consequently length is additive on the finite filtration by $Y_j$,
and the injection and surjection above give
\[
 \ell_C\bigl(\operatorname{coker}\eqref{eq:rankjets}\bigr)
 =\sum_{j=n}^{L-1}\ell_C(Y_j/Y_{j+1})
 \le\sum_{j=n}^{L-1}\ell_C\bigl(H^1(Z_1,\mathcal P_j)\bigr).
\]
Put $h(v)=\ell_C(H^1(Z_1,\mathcal E_1\otimes H^v))$.
In the exact sequence with connecting maps $\delta_q$ used above,
\[
 \ell_C H^1(\mathcal B)
 =\ell_C(\operatorname{coker}\delta_0)+\ell_C(\ker\delta_1)
 \le\ell_C H^1(\mathcal A)+\ell_C H^1(\mathcal D).
\]
Thus the $j$-th summand on the right is at most
$\sum_{|\alpha|=j}h(at-w'\cdot\alpha)$.

By Lemma~\ref{lem:ringcohom} and $r\ge2$ there is an integer
$B\ge0$ such that $h(v)=0$ for $|v|>B$. Set
$M=\max_{|v|\le B}h(v)$ over integer $v$. Each multi-index
occurs only at $j=|\alpha|$, so the total loss is at most
\[
 M\,\#\{\alpha\in\mathbf Z_{\ge0}^c:
                  |aAn-w'\cdot\alpha|\le B\}.
\]
For $i<c$ we have $0\le\alpha_i\le(aAn+B)/w_i$. Once these
entries are fixed, $\alpha_c$ belongs to an interval of length
$2B/w_c$, giving at most $1+\lfloor2B/w_c\rfloor$ choices.
For $c=1$ this last bound suffices by itself. Hence the loss is
$O((1+n)^{c-1})$, with constants independent of the marked point
for fixed geometry, $A$ and $\rho$.

\proofstep{Contractions with coefficients}
We use the scalar maps constructed in the proof of
Theorem~\ref{thm:uniformrows}. For $q=p^e$, $e\ge1$, and a global
$T:F_{e,*}\cO_X\to\cO_X(B_e)$, define an additive map
$P_{qv}\to P_{v+B_e}$. Its component at order $j$ uses the
argument at order $qj+c(q-1)$. In local bases use
\[
 f\otimes u\longmapsto T(f)\otimes\theta^e(u)
                       \pmod{\mathcal I^j},
 \qquad u\in C .
\]
Changing a lift of $f$ adds an element of
$\mathcal I^{qj+c(q-1)}\subseteq(\mathcal I^j)^{[q]}$,
which $T$ sends into $\mathcal I^j\cO_X(B_e)$ by
$T(b^q f)=bT(f)$. This also shows compatibility under reduction
in $j$. For $\lambda\in k_0$ we have
\[
 T(\lambda f)\otimes\theta^e(u)
  =\lambda^{1/q}T(f)\otimes\theta^e(u)
  =T(f)\otimes\theta^e(\lambda u).
\]
Thus the formula is balanced over $k_0$. The scalar transition
for twist $qv$ becomes that for $v$, and $T$ contributes the
twist $B_e$. Right multiplication by each marking transition
commutes with the formula because $\theta$ fixes $R$ pointwise.
The local maps therefore glue. Multiplication of the argument by a
constant on either side in a local basis multiplies the image
on that same side by its transform under $\theta^e$.

\proofstep{The value ideals}
Fix the marked point $x$ and the coordinate $X_0$ as before.
Let $I_t$ be the image of $P_t$ in $C$ under evaluation in the
basis $X_0^t$. It is a finitely generated left ideal since $P_t$
is finitely generated. Multiplication by $X_0$ preserves this
value, giving $I_t\subseteq I_{t+1}$ for every integer $t$.

For $e=1$ choose $T$ inducing $\bar f\mapsto f(x)^{1/p}$ as
in the proof of Theorem~\ref{thm:uniformrows}. Its contraction
takes the value $\sum_i f_i(x)u_i$ to
$\sum_i f_i(x)^{1/p}\theta(u_i)=\theta(\sum_i f_i(x)u_i)$.
First multiply a row of twist $t$ by $X_0^{p\lceil t/p\rceil-t}$
to apply this contraction. For $t>w=2B_1+1$ the new twist after
contraction is $s=\lceil t/p\rceil+B_1\le(t+1)/2+B_1<t$.
Consequently
\[
       \theta(I_t)\subseteq I_s\subseteq I_{t-1}\subseteq I_t .
\]
The transformed ideal is generated by the transforms of any
finite generating set since $\theta$ is an automorphism.
By Lemma~\ref{c11:lem-length} the ideals and their successive
quotients are finite projective, and
$\ell_C(\theta(I_t))=\ell_C(I_t)$. Additivity and strict
positivity on nonzero modules force every inclusion to be an
equality. In particular $I_t=I_{t-1}$ for $t>w$, so $I_t=I_w$
for all $t\ge w$. Nesting gives $I_t\subseteq I_w$ also for $t<w$.

\proofstep{Unimodularity}
Suppose $I_w$ is proper. By Lemma~\ref{c11:lem-length}(a)
there is a left $C$-linear projection $C\to I_w$. It acts by
right multiplication by its value $f$ at $1$, so $f^2=f$ and
$I_w=Cf$. Thus $z=1-f\ne0$ and $I_tz=0$ for every $t$.

For $q=p^e$ take any $u\in P_{Aq}$. In the fixed basis at $x$
reduce $u$ to
\[
 \bar u=\sum_i b_i\otimes u_i'
       \in (D_x/\mathfrak m_x^{[q]})\otimes_{k_0}C,
\]
where the $b_i$ form an ordinary $k_0$-basis of the first factor.
This reduction is defined since $\mathfrak m_x^{[q]}$ contains
$(\mathcal I_x)^{[q]}$, hence a power of $\mathcal I_x$.
The same $b_i$ form a basis for the twisted scalar action because
the $q$-power map on $k_0$ is bijective. Explicitly the $i$-th
twisted dual functional sends $\sum_j\lambda_j b_j$ to
$\lambda_i^{1/q}$. By the fibre argument in the proof of
Theorem~\ref{thm:uniformrows} each such functional is induced
by a global $T_i$ in the chosen basis. Its contraction of $u$
has value $\theta^e(u_i')$ and twist $A+B_e$. Hence
\[
 \theta^e(u_i')z=0,\qquad
 u_i'\theta^{-e}(z)=0\quad\text{for every }i .
\]
Reducing further by $\mathfrak m_x^{[q]}\subseteq\mathfrak m_x^q$
shows that right multiplication by $z_e=\theta^{-e}(z)$ kills
the entire image of \eqref{eq:rankjets} for $n=q$.

This multiplication is left $C$-linear on the jet target.
Its image is therefore a quotient of the cokernel in
\eqref{eq:rankjets}. In an ordinary basis of $D_x/\mathfrak m_x^q$
the image is one copy of $Cz_e$ per basis element. By the local
dimension calculation in Theorem~\ref{thm:uniformrows} and
Lemma~\ref{c11:lem-length}, we obtain
\[
 \ell_C\bigl(\operatorname{coker}\eqref{eq:rankjets}\bigr)
 \ \ge\ \binom{q+d-1}{d}\ell_C(Cz_e)
 \ \ge\ \frac{q^d}{d!}\ell_C(Cz).
\]
Indeed $\theta^e$ takes $Cz_e$ to $Cz$, so their lengths agree,
and the surjection onto the image splits by projectivity.
The fixed number $\ell_C(Cz)$ is positive since $z\ne0$.
For $c=0$ this contradicts the zero bound for large $q$.
For $c>0$ it contradicts the bound $O((1+q)^{c-1})$ as
$e\to\infty$, since $d=c+r>c-1$.

Thus evaluation of $P_w$ is onto $C$ at every marked closed point.
Choose once and for all finite left generators $u_1,\ldots,u_m$
of $P_w$. In the grading where $\cO_X(1)$ has degree $h$, these
have degree $wh$. At each marked point express a section of value
$1$ in these generators and evaluate. This gives
$\sum_i a_i u_i(x,\gamma)=1$ with $a_i\in C$. The left inverse
may depend on the point and marking, while the column is fixed.
\end{proof}

\section{Returning the inverse to the original rank ring}
\label{sec:rankreturn}

\sectionopening{In this section, we construct a linear map from the
enlarged coefficients, compatible with right translations, to be used in
Section~\ref{sec:rankstate}. The maps of Section~\ref{sec:formalinverse}
take values in a large matrix quotient; for the formal row vectors of
Theorem~\ref{thm:rankrow} this quotient can be taken over the original
$\mathbf F_p$-algebra $R$ before extending scalars
(Subsections~\ref{c11:descent} and~\ref{c11:finitequot},
Proposition~\ref{prop:restrictedinverse}). Completeness in rank then gives
a right $R$-linear retraction $\mathfrak L(R)\to R$
(Subsection~\ref{c11:retract}, Lemma~\ref{lem:rankretract}).}

\subsection{A finite field throughout the orders}\label{c11:descent}

\sectionopening{In this subsection, we prove that finitely many formal
row vectors, and their restrictions modulo $\mathcal J^{[p^r]}$ for all
$r$, are defined over one finite field (Lemma~\ref{lem:orderdescent}),
using Theorem~\ref{thm:rankrow}; this is used in the proof of
Proposition~\ref{prop:restrictedinverse}.}

We use the following convention for a formal row vector
$u\in P_t$. To say it is defined over a finite
subfield $K$ means we use models over $K$ of
the embedded $X$, of its ideal $\mathcal I$
and of the chosen cover with its changes of
markings, and at each order take the row vector by
extension of scalars from these models with
coefficients in $C_K$. For the changes of
markings we only need the locally constant ratios
on the overlaps. The same convention applies
to a finite list of row vectors.

\begin{lemma}\label{lem:orderdescent}
Every finite list of formal row vectors in $P_t$ is
defined over one finite subfield. Moreover,
for any fixed closed subscheme $Y$ supported on
a sheet, we may enlarge this field so that the
restrictions of these row vectors modulo
$\mathcal J^{[p^r]}$ for all $r$, where $\mathcal J$
is the ideal of $Y$, are defined over the enlarged
field.
\end{lemma}
\begin{proof}
\proofstep{Models of the geometric data}
We first descend the closed immersions
$Z_1\subseteq X\subseteq\mathbf P^m_{k_0}$, including their
scheme structures. On each standard affine chart of projective
space take polynomial generators for the two defining ideals,
including those of $X$ among those of $Z_1$. These lists are
finite by \cite[Lemma 10.31.1,
\href{https://stacks.math.columbia.edu/tag/00FM}{00FM}]{Stacks}
since the coordinate rings are polynomial rings over a field.
The coefficients lie in a common finite subfield $K\subset k_0$,
as finitely many algebraic elements generate a finite extension.

On each double intersection the two chart descriptions of the
ideal of $X$ agree over $K$. Indeed, for the two ideals $U,V$ in
the coordinate ring of the intersection over $K$, the modules
$(U+V)/U$ and $(U+V)/V$ become zero over $k_0$. Localization
commutes with field extension, and tensoring a $K$-vector space
with $k_0$ is exact and detects zero by a basis. Thus $U=V$.
The same reasoning applies to $Z_1$. We obtain closed models
$Z_{1,K}\subseteq X_K$, with ideal $\mathcal I_K$ of the first
in the second extending to $\mathcal I$. Products of local
generators show that $\mathcal I_K^j$ extends to $\mathcal I^j$
for every $j$. Hence $Z_{j,K}=V(\mathcal I_K^j)$ is a model of
$Z_j$ over the same field.

\proofstep{Changes of markings}
The underlying space of $Z_1$ is Noetherian by its finite
Noetherian affine cover. Each open in the chosen finite cover
is therefore a finite union of restrictions of homogeneous
principal opens. On each overlap the locally constant ratio
$h_{\beta\alpha}$ has finite image, since its open fibres cover
a quasi-compact space. Each fibre is likewise a finite union of
such basic opens. Enlarge $K$ to include the coefficients of all
these defining forms and base change the preceding models to it.

The projection $Z_1\to Z_{1,K}$ is surjective on points.
Indeed over a point $y$ the fibre has coordinate ring
$\kappa(y)\otimes_K k_0$, which is nonzero and hence has a
prime ideal. Thus the descended opens cover, and the descended
fibres partition each overlap, since these assertions hold after
inverse image. Assign to each fibre its original value in $G$.
The cocycle identity on triple overlaps holds pointwise by the
same surjectivity. Only these locally constant values enter the
transition maps. The spaces $|Z_{j,K}|$ all equal $|Z_{1,K}|$,
and right multiplication by $\rho(h_{\beta\alpha})^{-1}$ uses
units already in $R$, hence in $C_K$. Thus the same transitions
define the modules at every order and commute with all reductions.
The scalar twists descend with the projective coordinates.

\proofstep{Sections at each order}
For $K\subseteq L\subseteq k_0$ put $C_L=L\otimes_{\mathbf F_p}R$
and write $V_j(L)$ for the sections of $\mathcal E_j(t)$ on
the model $Z_{j,L}$ with coefficients in $C_L$. We claim that
the natural maps
\[
 L\otimes_K V_j(K)\longrightarrow V_j(L)
\]
are isomorphisms compatible with restriction in $j$.

Refine the marking cover over $K$ by finitely many homogeneous
principal opens contained in standard charts, so both the marking
and the twist admit trivializations. Use the same opens at every order.
Each open and each double intersection is affine, being a
homogeneous principal open on the projective model. If its
coordinate ring at order $j$ is $A$ over $K$, then in a chosen
basis the sections after extension are
\[
 (L\otimes_K A)\otimes_L C_L
     \simeq L\otimes_K(A\otimes_K C_K).
\]
This uses $C_L=L\otimes_K C_K$ and the affine description
of the free coefficient sheaf. These identifications respect
restriction and the changes of basis. Indeed the scalar transition
functions are defined over $K$, and on each open and closed piece
of an overlap the marking transition is right multiplication by
a fixed unit in $R$. Thus the difference map from the product
of chart sections to the product of double-intersection sections
is obtained by extension of scalars. Both products are finite.
Taking the kernel commutes with tensoring by $L$ by exactness,
proving the claim without any dimension bound on $R$. The
coordinate ring reductions from order $j+1$ to $j$ also extend
by tensoring, giving the asserted compatibility.

\proofstep{One field for the entire list}
Take $j_0=J(t)$ from the proof of Theorem~\ref{thm:rankrow}.
For each $j\ge j_0$ the map $V_{j+1}(K)\to V_j(K)$ becomes
an isomorphism over $k_0$. Its kernel and cokernel therefore
vanish over $K$, and the map remains an isomorphism over every
intermediate field. At order $j_0$ write each given section as
a finite sum $\sum_i\lambda_i\otimes v_i$ with $\lambda_i\in k_0$
and $v_i\in V_{j_0}(K)$. Adjoining all the scalars occurring in
the finite list gives one finite field $E$ over $K$. The same
sums define sections in $V_{j_0}(E)$. Restrict them to lower
orders and lift them uniquely to higher orders over $E$.
After extension to $k_0$ these families agree with the given
ones by uniqueness at every higher order.

\proofstep{The subscheme $Y$}
Fix $Y$ and a sheet containing its support, with markings
$\gamma_x$ there. On $|Y|\cap U_\alpha$ put
$h_\alpha(x)=\gamma_x\gamma_\alpha(x)^{-1}$.
Both markings acquire the same right factor under specialization,
so their ratio is constant on comparable points. At a given point
remove the finitely many irreducible components of $|Y|$ missing
it. Every remaining point of the open lies on a component through
the given point, and the generic point of that component belongs
to the open. Comparison with this generic point proves local
constancy. On overlaps $h_\alpha=h_\beta h_{\beta\alpha}$.

As above, enlarge $E$ once to descend the defining ideal
$\mathcal J$ of $Y$ in $X$ and the finite partitions into fibres
of the $h_\alpha$. The overlap identities persist by surjectivity
on points. Write $\mathcal I_E,\mathcal J_E$ for the two ideals
on $X_E$. For every $q=p^r$, $r\ge0$, the ideal
$\mathcal J_E^{[q]}$ extends to $\mathcal J^{[q]}$:
if the local generators are $g_i$, then the $g_i^q$ generate
the respective ideals on both sides by additivity of the
$q$-power map. All these closed thickenings have the same
underlying space $|Y_E|$.

On each chart choose generators $f_1,\ldots,f_b$ of $\mathcal I_E$.
Since $|Y|\subseteq Z$, some power $f_i^{d_i}$, $d_i\ge1$,
lies in $\mathcal J$ after field extension, hence already in
$\mathcal J_E$ by injectivity on the quotient. Thus
\[
 \mathcal I_E^{\,1+\sum_{i=1}^b(qd_i-1)}
                  \subseteq \mathcal J_E^{[q]}
\]
on this chart, since every product of that many generators
contains $f_i^{qd_i}$ for some $i$. Take $n(q)$ to be the
maximum of these exponents over the finite cover. Only the
required order varies with $q$.

Reduce a row at order $n(q)$ modulo $\mathcal J_E^{[q]}$.
In marking $\alpha$ write its local representative as $u_\alpha$.
After identifying the trivializations of the scalar twist the changed rows agree,
since
\[
 u_\beta\rho(h_\beta)^{-1}
 =u_\alpha\rho(h_{\beta\alpha})^{-1}\rho(h_\beta)^{-1}
 =u_\alpha\rho(h_\alpha)^{-1}.
\]
They glue over $E$ and are unchanged if the order is increased,
by compatibility of the original rows. After extension to $k_0$
their germs are the prescribed ones for the chosen sheet.
Lemma~\ref{lem:sheetrestriction} applies to
$\cO_X(t)\otimes_{k_0}C$, which is locally free as a scalar
module by choosing a $k_0$-basis of $C$, even of infinite rank.
Its uniqueness identifies these sections with the desired
restrictions for every $r$ over the single enlarged field.
\end{proof}

\subsection{Finite extensions and matrix quotients}\label{c11:finitequot}

\sectionopening{In this subsection, we prove that the matrix quotient
$\mathfrak L$ of Section~\ref{sec:state} commutes with finite extension of
scalars (Lemma~\ref{lem:finitequotient}), and deduce from
Lemma~\ref{lem:orderdescent} that the formal inverse of
Theorem~\ref{thm:formalinverse} has coefficients in
$C'=k_0\otimes_{\mathbf F_p}\mathfrak L(R)$
(Proposition~\ref{prop:restrictedinverse}).}

Use the same sizes and the construction of
$\mathfrak L$ in Section~\ref{sec:state} also
for a unital $\mathbf F_p$-algebra, with
\eqref{eq:universalmatrix} unchanged. In this
subsection we retain the full sequence of
exponents.

\begin{lemma}\label{lem:finitequotient}
The natural maps
\[
         K\otimes_{\mathbf F_p}\mathfrak L(R)
                      \longrightarrow\mathfrak L(C_K)
\]
are isomorphisms, compatible with enlarging the
finite field $K$. The analogous assertion holds
for rectangular quotients with fixed sequences
of row and column sizes.
\end{lemma}
\begin{proof}
\proofstep{Two inequalities}
Choose an $\mathbf F_p$-basis $\lambda_1=1,\ldots,\lambda_s$
of $K$, where $s=[K:\mathbf F_p]$. Write an $m$ by $n$ matrix
over $C_K$ uniquely as $X=\sum_i\lambda_i\otimes X_i$ with
$X_i$ over $R$. We claim
\[
 \beta_{C_K}(X)\le\sum_{i=1}^s\beta_R(X_i),
 \qquad \beta_R(X_i)\le s\,\beta_{C_K}(X)\quad(1\le i\le s).
\]
Each test for $C_K$ restricts to one for $R$ on the same object.
Multiplication by $\lambda_i$ is invertible in this test, so
subadditivity gives the first bound.

Conversely fix any test $\rho:R\to\operatorname{End}(W)$ with
$\ell(W)>0$. Since $p\,1_W=0$, the prime field acts by central
multiples of the identity. Write $M(\lambda)$ for the matrix of
multiplication by $\lambda$ on $K$ in the chosen basis. On the
biproduct $W^s$ define
\[
 \widetilde\rho(\lambda\otimes a)
       =\bigl(M(\lambda)_{ij}\rho(a)\bigr)_{1\le i,j\le s}.
\]
This formula is $\mathbf F_p$-bilinear. The regular matrices
commute with the diagonal $R$-action, so multiplicativity of
$M$ and $\rho$ makes $\widetilde\rho$ a unital ring map.
Let $\iota_1:W\to W^s$ insert the first coordinate and
$\pi_i:W^s\to W$ project to the $i$-th. Since the first column
of $M(\lambda_j)$ is the $j$-th basis vector, entrywise we get
\[
 \rho(X_i)=\pi_i^{\oplus m}\circ\widetilde\rho(X)
                        \circ\iota_1^{\oplus n}.
\]
Composition cannot increase rank. The test object for $C_K$
has length $s\ell(W)$, hence
\[
 \operatorname{rk}\rho(X_i)\le
 \operatorname{rk}\widetilde\rho(X)\le s\ell(W)\beta_{C_K}(X).
\]
Divide by $\ell(W)$ and take the supremum. The inequalities
also hold with the empty-test convention of \eqref{eq:universalmatrix}.

\proofstep{The quotient}
Allow the row and column sizes to vary with $r$ as in
Subsection~\ref{c10:rect}. Divide both bounds by the same $b_r$.
Since $s$ is fixed, $(X_r)$ is null if and only if every
coefficient sequence $(X_{i,r})$ is null. Thus on the square
quotient the mutually inverse maps are
\[
 \lambda\otimes[(A_r)]\longmapsto[(\lambda\otimes A_r)],
 \qquad
 [(X_r)]\longmapsto\sum_{i=1}^s\lambda_i\otimes[(X_{i,r})],
\]
where the first formula extends by bilinearity. The same formulas
work for rectangular sizes. They respect composition since for
composable matrices the product of $\lambda\otimes A$ and
$\mu\otimes B$ is $\lambda\mu\otimes AB$, and they preserve
identities. Finally for $K\subseteq E$ finite, both routes from
a pure tensor to the quotient over $C_E$ apply the inclusion
$K\hookrightarrow E$ to its scalar and leave its matrix sequence
unchanged. This proves compatibility independently of the bases.
\end{proof}

\begin{proposition}\label{prop:restrictedinverse}
Suppose a row vector $u\in P_w$ has unit values at
all marked closed points. There are formal
sections $A',H'$ of degree $2\xi$ with coefficients
in
\[
                C'=k_0\otimes_{\mathbf F_p}\mathfrak L(R)
\]
satisfying $A'H'=H'A'=c_2\cdot1$ with $c_2=s^{4l}$
and the transformation laws
\[
        A'(\eta\gamma)=\rho(\eta) A'(\gamma),
          \qquad H'(\eta\gamma)=H'(\gamma)\rho(\eta)^{-1}.
\]
Here the elements of $R$ are constant diagonal
matrices.
\end{proposition}
\begin{proof}
\proofstep{A finite field of definition}
Use the construction of Theorem~\ref{thm:formalinverse} with
$a$ the $w$-th power of an embedding coordinate nonzero somewhere
on $X$. Fix $Y$ on a sheet and take the finite field $K$ of
Lemma~\ref{lem:orderdescent} for $u$ and $Y$. We will allow
a finite enlargement of $K$ for the fixed geometric data in
each comparison, independent of the Frobenius exponent $r$.

\proofstep{Scalar extension for Frobenius}
Let $D$ be an affine coordinate ring over $K$, $M$ a $D$-module,
$q=p^r$ and $K\subseteq L\subseteq k_0$. All these fields are
perfect, since each element belongs to a finite subfield.
Write $F_{r,*}M$ for the additive group of $M$ with action
$d\cdot v=d^qv$. There is a natural $L\otimes_K D$-linear
isomorphism
\[
 L\otimes_K F_{r,*}M\longrightarrow F_{r,*}(L\otimes_K M),
 \qquad \lambda\otimes v\longmapsto\lambda^q\otimes v .
\]
Indeed for $b\in K$ the images of $\lambda b\otimes v$ and
$\lambda\otimes b^qv$ coincide. Multiplication by $\mu\otimes d$
on the source sends $\lambda\otimes v$ to
$\mu\lambda\otimes d^qv$, whose image is
$\mu^q\lambda^q\otimes d^qv$, as required on the target.
The inverse sends $\nu\otimes v$ to $\nu^{1/q}\otimes v$,
since $\nu^{1/q}b^{1/q}\otimes v=\nu^{1/q}\otimes bv$
in the source. Both formulas are additive in each variable.

For $f\in D$ the identification
$(F_{r,*}M)_f\simeq F_{r,*}(M_f)$ sends $v/f^i$ to $v/f^{qi}$.
It is onto by raising denominators to exponents divisible by $q$,
and injective since an element killed by a power of $f$ is killed
by a power of $f^q$. The scalar extension formula commutes with
this identification and with module maps, so it glues on charts.
It agrees with iteration since successive scalar powers $p^r$
and $p^j$ give the power $p^{r+j}$.

\proofstep{Descent of the comparison maps}
Include the coefficients of $s$ from Lemma~\ref{lem:boundedframes}
and of the finitely many scalar sections and bundle transitions
under consideration in $K$. For line bundles one may use a finite
cover by basic opens and record the transition functions and
their inverses as fractions on overlaps. The inverse and cocycle
identities hold over the enlarged field since extension to $k_0$
detects zero. On each chart $F_*\cO_X$ has a finite generating
set over the model by the monomial argument of
Subsection~\ref{c10:free}. By the isomorphism just proved these
generators still generate after scalar extension. For the initial
maps $U_*,V_*$ record the images of the finitely many source
generators as combinations of target generators. Each coefficient
over $k_0$ is a finite sum of scalar multiples of chart functions
over the model. Adjoin the finitely many scalars so obtained.
The maps respect all relations, agree on overlaps and satisfy
the two product identities over this field, because each of these
equalities holds after faithful extension to $k_0$.

Finally the identification $F_*(\mathcal E[pc])=(F_*\mathcal E)[c]$
in the induction of Lemma~\ref{lem:boundedframes} uses only the
$p$-th powers of the scalar transition functions. It is therefore
compatible with the displayed isomorphism. Starting with $s^l$,
each induction step uses pushforward, twists, finite direct sums
and composition with the fixed initial maps. Hence all $U_r,V_r$
are defined over the same enlarged $K$.

\proofstep{Matrices over the finite field}
Fix a grading index $b$ and put $g=wh$. At level $r$ write
$n_r,m_r$ for the dimensions of $V_r(Y,0,b),V_r(Y,g,b)$,
respectively. Choose ordinary section bases over $K$ on the
models, using the finite affine gluing kernels of
Lemma~\ref{lem:orderdescent} for base change. These bases remain
bases with the twisted action of $K$, since taking $q_r$-th
powers permutes $K$. In passing from ordinary to twisted bases
the coordinates of a vector change from $x_i$ to $x_i^{1/q_r}$.
For coefficients in $C_K$ the corresponding change is
$\lambda\otimes z\mapsto\lambda^{1/q_r}\otimes z$.
By the preceding construction the comparison matrices $U,V$
have entries in $K$. The ordinary multiplication matrices for
$a,u$ have entries in $K,C_K$ respectively, since the restriction
of $u$ modulo $\mathcal J^{[q_r]}$ is defined over $K$ for all
$r$ by Lemma~\ref{lem:orderdescent}. Thus the twisted matrices
$M_{a,r},M_{u,r}$ still have entries in $K,C_K$ respectively.

\proofstep{Inverses over $C_K$}
By the finite jet construction in the proof of
Lemma~\ref{lem:matrixinverse}, for every $r$ there is a matrix
$D_r$ over $C$ with $D_rM_{u,r}=1_{n_r}$. Choose a $K$-linear
map $\pi:k_0\to K$ fixing $1$ by extending $1$ to a basis.
Under $C=k_0\otimes_K C_K$ put
$P(\lambda\otimes z)=\pi(\lambda)z$. This fixes $C_K$ and
satisfies $P(xvy)=xP(v)y$ for $x,y\in C_K$ and $v\in C$,
since the field factor is central. Applying $P$ entrywise gives
\[
 N_r M_{u,r}=P(D_rM_{u,r})=1_{n_r},\qquad N_r=P(D_r).
\]
Only right $C_K$-linearity is needed here. In particular the
jets used to find $D_r$ need not be defined over $K$.

For the scalar matrix set
$\delta_r=\dim_K\ker M_{a,r}+\dim_K\operatorname{coker}M_{a,r}$.
Field extension preserves both dimensions, and applying a field
automorphism to the entries preserves rank by the minor criterion.
Thus $\delta_r=o(b_r)$ by the scalar estimate of
Lemma~\ref{lem:matrixinverse}. Rank-nullity gives
$|m_r-n_r|\le\delta_r$, so \eqref{eq:splitmatrix} yields
\[
 \beta_{C_K}(1_{m_r}-M_{u,r}N_r)
          \le\max(0,m_r-n_r)\le\delta_r .
\]
For $M_{a,r}$ choose a complement to its kernel, invert on its
image into that complement and extend by zero on a complement
of the image. The two errors from the identity are projections
onto the kernel and the chosen image complement. Their ranks over
$K$ are at most $\delta_r$, and so are their universal ranks:
a change of bases over $K$ reduces each to an identity block
and zeros in every test. All matrix sizes are $O(b_r)$ by the
bounds in Subsection~\ref{c10:thick}. Dividing by $b_r$ proves
that both multiplication maps are invertible in the rectangular
quotient over $C_K$.

\proofstep{Compatibility in the finite quotients}
Use the notation of Theorem~\ref{thm:formalinverse} over $K$,
writing $H_b(K)=H^0(Y_K,\mathcal L_b|_{Y_K})$. For each
comparison choose a common finite field for the finitely many
schemes, markings, grading indices and scalar sections involved.
This is possible by Lemma~\ref{lem:orderdescent} and the descent
above. Inclusions of the defining ideals hold over this field, since
extension to $k_0$ detects zero in the quotient. The inclusions persist
for every Frobenius power.

Let $P,Q$ denote respectively the maps on the source and target
of the multiplication matrices given by restriction to a smaller
marked subscheme or multiplication by the pullback of a fixed
scalar section $v$ of degree $j$. In the latter case the index
changes from $b$ to $b+j$. At level $r$ the pullback acts by
$q_r$-th powers in local bases, so in the pushed-forward
description it acts by $v$. Both operations commute with the
two multipliers before inversion, since restriction preserves
products and the scalar factor is central. Denoting the new
matrices by primes we thus have, in the rectangular quotient,
\[
 QM_a=M'_aP,\qquad QM_u=M'_uP,\qquad
 PM_a^{-1}=(M'_a)^{-1}Q .
\]
Hence for $W_b=M_{a,b}^{-1}M_{u,b}$ we get
$PW_b=W'P$ and $PW_b^{-1}=(W')^{-1}P$ without inverting $P$.
The comparison maps $U_b,V_b$ commute with the same operations
by sheaf linearity. Put
\[
 D_b=V_{b+\xi}W_{b+\xi}U_b,\qquad
 N_b=V_{b+\xi}W_{b+\xi}^{-1}U_b .
\]
Both inherit these compatibilities. With $z=s^{2l}|_Y$ the
middle product $U_{b+2\xi}V_{b+\xi}$ is multiplication by $z$.
Moving this multiplication past $W$ by the preceding square gives
\[
 D_{b+2\xi}N_b
 =V_{b+3\xi}m_zU_b=m_zV_{b+\xi}U_b=m_{z^2}.
\]
Interchanging $W$ and $W^{-1}$ gives $N_{b+2\xi}D_b=m_{z^2}$
as well, including when $z$ vanishes.

\proofstep{Evaluation and independence of choices}
Evaluate $D_0,N_0$ on the $b_r$ copies of $1$ at each level,
in the sense of the maps $i_1$ of Theorem~\ref{thm:formalinverse}.
In a fixed basis of $H_{2\xi}(K)$ this gives a finite column of
square blocks of size $b_r$. Each block is obtained by projection,
and the column is the sum of the blocks followed by inclusions.
Thus a column is null exactly when all its blocks are null.
By Lemma~\ref{lem:finitequotient} the resulting sections $D_Y,N_Y$
take values in
\[
 H_{2\xi}(K)\otimes_K\mathfrak L(C_K)
 \simeq H_{2\xi}(K)\otimes_{\mathbf F_p}\mathfrak L(R)
 \longrightarrow H_{2\xi}\otimes_{k_0} C',
\]
where the last arrow extends scalars. For an empty scheme take
both sections zero. Since $i_v=m_vi_1$, compatibility gives
$D_b i_v=m_vD_0 i_1$ and likewise for $N_b$. Taking $v$ in a
basis of $H_b(K)$ identifies these operators with left
multiplication by the sections. Consequently
$D_YN_Y=N_YD_Y=s^{4l}|_Y\otimes1$, and the sections restrict
compatibly since $1$ restricts to $1$.

Under a finite extension all inverses map to inverses, hence
agree with the new ones by uniqueness. Changes of intermediate
bases, even varying with $r$, cancel in the composites because
the inverse matrix has the reversed basis changes. On the outer
spaces we use one basis of each $H_b(K)$ for all $r$, so a
basis change there just rewrites the same tensor. Comparing over
a common finite extension proves independence in $C'$ by
Lemma~\ref{lem:finitequotient}. Translating the markings by $\eta$
replaces $M_u$ by $M_u\rho(\eta)^{-1}$ with diagonal factors,
since the coefficient twist fixes $R$. Thus $W$ acquires this
factor on the right and $W^{-1}$ acquires $\rho(\eta)$ on the
left. The scalar comparison matrices commute with these factors,
so $H'_Y=D_Y$ and $A'_Y=N_Y$ have the stated transformation laws.

\proofstep{Formal germs}
Use $S_x,\mathcal P_x,h_0$ of Theorem~\ref{thm:formalinverse}.
For $(x,n,\gamma)$ take the germs of $N_Y,D_Y$ on
$Y=V(\mathcal I^n+\mathcal P_x^{h_0n})$ with the unique sheet
on $S_x$ marked by $\gamma$ at $x$. Near $x$ the defining ideal
equals $\mathcal I^n$. For $x'\preceq x$ and $1\le n'\le n$,
$\mathcal P_x\subseteq\mathcal P_{x'}$, so the scheme for
$(x',n',\gamma m_{x'x}^{-1})$ is a closed subscheme of $Y$
with the restricted sheet. Thus the germs are compatible
under localization and reduction. The product identities pass
to the germs, and left translation of the sheet gives exactly
the asserted laws since it commutes with right transport.

To check restriction to any marked $B=V(\mathcal J)$, apply
Lemma~\ref{lem:sheetrestriction} to the direct sum of lines
$\mathcal L_{2\xi}\otimes_{k_0}C'$. At $x\in|B|$ let $\mathcal K$
define the reduced union of the components of $|B|$ through $x$.
Then $\mathcal P_x\subseteq\mathcal K$ and
$\mathcal K_x=\sqrt{\mathcal J_x}$. Choose $n$ large enough that
$\mathcal I^n\subseteq\mathcal J$ and
$\mathcal K_x^{h_0n}\subseteq\mathcal J_x$, possible by
Noetherianity. The common subscheme
$V(\mathcal J+\mathcal K^{h_0n})$ of $B$ and $Y$ has the same
stalk as $B$ at $x$. With $\gamma$ the marking of $B$ at $x$,
the sheets agree on this common support, since each of its
generic points generizes $x$ and determines the markings on
its closure. Restriction to this subscheme therefore recovers
the germs of $N_B,D_B$ at $x$, proving the claim at every stalk.
No injectivity over the infinite field is needed.
\end{proof}

\subsection{A retraction linear on the right}\label{c11:retract}

\sectionopening{In this subsection, we prove that rank quotients along
ultrafilters are complete (Lemma~\ref{c11:lem-complete}) and, for $R$
complete in rank, construct a right $R$-linear retraction
$\pi:\mathfrak L(R)\to R$ (Lemma~\ref{lem:rankretract}), adapting
Lemma~\ref{lem:projectiveinjective}. It is used in the proof of
Theorem~\ref{thm:rankstate}.}

Assume now $R$ is complete in the distance
$\operatorname{rk}_R(x-y)$. For the rank quotients used below
this follows from the next lemma.

\begin{lemma}\label{c11:lem-complete}
Let $(R_i,d_i)_{i\in I}$ be rings with translation invariant
rank pseudometrics bounded by one, for which left and right
multiplication are nonexpanding. Let $\mathcal V$ be an ultrafilter
on $I$ containing decreasing sets $T_j$ for $j\ge1$ with empty
intersection. Then the product modulo distance zero along
$\mathcal V$ is complete for the limit distance $d$.
\end{lemma}
\begin{proof}
The coordinate distances have ultralimits by compactness of
$[0,1]$. Their limit is a translation invariant pseudometric.
The zero class is a two-sided ideal by the triangle inequality
and the two multiplication bounds, so the quotient is a metric ring.

Let $(y_m)$ be Cauchy in this quotient. Choose strictly increasing
$m_h$ for $h\ge1$ so that $d(y_m,y_n)<2^{-h-1}$ whenever
$m,n\ge m_h$. Fix representatives $(x_i^h)_i$ of $y_{m_h}$. Put
\[
 E_j=T_j\cap\bigcap_{1\le h\le k\le j}
     \{i:d_i(x_i^k,x_i^h)<2^{-h}\}.
\]
Each constraint holds on a member of $\mathcal V$ because its
limit is strictly below the threshold. Thus $E_j\in\mathcal V$
by finite intersection. These sets decrease to the empty set.
For $i\in E_1$ put $k(i)=\max\{j:i\in E_j\}$ and
$x_i=x_i^{k(i)}$, and set $x_i=0$ elsewhere.
On $E_h$ we have $k(i)\ge h$ and the constraint in $E_{k(i)}$
gives $d_i(x_i,x_i^h)<2^{-h}$. Hence the class $x$ satisfies
$d(x,y_{m_h})\le2^{-h}$. For every $m\ge m_h$ the triangle
inequality now gives $d(x,y_m)\le 2^{-h}+2^{-h-1}$.
This proves convergence of the full sequence.
\end{proof}

\begin{lemma}\label{lem:rankretract}
There is a right $R$-linear map
$\pi:\mathfrak L(R)\to R$ restricting to the
identity on diagonal $R$. It induces a right
$C$-linear retraction $\pi_k:C'\to C$.
\end{lemma}

\begin{proof}
\proofstep{The test by left multiplication}
Take the full subcategory of right modules on the images of all
idempotents on $R^m$ for finite $m$. It is small and represents
all finite projectives. By Lemma~\ref{c11:lem-summand} it has
the ambient finite sums, kernels and cokernels up to isomorphism,
so the ambient coimage-to-image isomorphisms make it abelian.
Use the additive length $\ell$ constructed after that lemma.
The unital action of $R$ on $R_R$ by left multiplication is a
test in \eqref{eq:universalmatrix} since $\ell(R_R)=1$.
The image of $x1_{b_r}$ in this test is $(xR)^{b_r}$, whence
\[
 b_r^{-1}\beta_R(x1_{b_r})\ge\ell(xR)=\operatorname{rk}_R(x).
\]
For $x\ne0$ the right side is strictly positive, proving injectivity
of the diagonal map into $\mathfrak L(R)$.

\proofstep{Right ideals}
Fix a right ideal $I$ and a right-linear $f:I\to R$. Let $D\le1$
be the supremum of $\ell(U)$ over finitely generated right ideals
$U\subseteq I$. Choose such $U_n$ with $\ell(U_n)>D-2^{-n}$.
Then $I_n=\sum_{j=1}^n U_j$ has length $d_n$ increasing to $D$.
Choose $R=I_1\oplus J_1$. Given $R=I_n\oplus J_n$, projection
onto $J_n$ maps $I_{n+1}$ onto $I_{n+1}\cap J_n$, since
subtracting the $I_n$-component stays in $I_{n+1}$.
Thus this intersection is finitely generated. Split it off
$J_n$ by Lemma~\ref{c11:lem-summand}, leaving a complement
$J_{n+1}$, so $R=I_{n+1}\oplus J_{n+1}$.

Extend $f|_{I_n}$ by zero on $J_n$. Its value $a_n$ at $1$
determines the extension as left multiplication by $a_n$.
For $m\ge n$ left multiplication by $a_m-a_n$ kills
$I_n\oplus J_m$, of length $d_n+1-d_m$. Its image is therefore
of length at most $d_m-d_n$ by additivity. Hence $(a_n)$ is
rank Cauchy and has a limit $a\in R$ by hypothesis.

The $I_n$ need not exhaust $I$. For any $x\in I$, the map
$y\mapsto f(y)-a_n y$ on $I_n+xR$ factors through
$(I_n+xR)/I_n$, a finite projective of length at most $D-d_n$.
Its image contains $(f(x)-a_n x)R$, so
\[
 \operatorname{rk}_R(f(x)-ax)
 \le D-d_n+\operatorname{rk}_R(a_n-a)\longrightarrow0 .
\]
Here we used the rank bound for right multiplication by $x$.
Faithfulness gives $f(x)=ax$ for every $x\in I$.

\proofstep{Arbitrary submodules}
For a map from a submodule of a right module $M$ to $R_R$,
order its partial right-linear extensions by inclusion of graphs.
A chain has its union as an upper bound, so Zorn's lemma gives
a maximal extension $g:N\to R$. If $x\in M\setminus N$, then
$I=\{r\in R:xr\in N\}$ is a right ideal. Apply the preceding
argument to $r\mapsto g(xr)$ on $I$ to obtain $a\in R$ with
$g(xr)=ar$ there. Now
\[
             n+xr\longmapsto g(n)+ar
\]
is well defined on $N+xR$: if $n+xr=0$ then $r\in I$ and
$g(n)=-ar$. It is right-linear and extends $g$, contradicting
maximality. Thus $N=M$.

\proofstep{Extension of scalars}
Write $\iota$ for the diagonal embedding. Give $\mathfrak L(R)$
the right action $z\cdot r=z\iota(r)$. Extending
$\iota(r)\mapsto r$ gives $\pi$. This map is $\mathbf F_p$-linear,
so $\pi_k=1\otimes\pi$ is defined and splits $1\otimes\iota$.
For $\lambda,\mu\in k_0$, $z\in\mathfrak L(R)$ and $r\in R$,
\[
 \pi_k\big((\lambda\otimes z)(\mu\otimes\iota(r))\big)
 =\lambda\mu\otimes\pi(z)r
 =\pi_k(\lambda\otimes z)(\mu\otimes r).
\]
Additivity proves right $C$-linearity.
\end{proof}

\section{A projection theorem for operator-valued functions}
\label{sec:rankstate}

\sectionopening{In this section, we combine Sections~\ref{sec:rankrow}
and~\ref{sec:rankreturn} with three hypotheses on a measured action
(Subsection~\ref{c11:actiondata}) to obtain the conclusion of
Theorem~\ref{thm:coefficientobjects} without \eqref{eq:finitecolours} or
\eqref{eq:factorinput} (Subsection~\ref{c11:simple},
Theorem~\ref{thm:rankstate}). The translation identity for the linear test
carries an extra multiplier $d_\eta$, which cancels between the two
factors of the linear symbol. The hypotheses are verified in
Sections~\ref{sec:shiftrow}--\ref{sec:logtests}.}

\subsection{The hypotheses on the action}\label{c11:actiondata}

\sectionopening{In this subsection, we define the ring $D$ of
operator-valued functions in \eqref{eq:meanring} and state the three
hypotheses on the action used in Theorem~\ref{thm:rankstate}; the
multipliers $d_\eta$ in \eqref{eq:optest} are units
(Lemma~\ref{c11:lem-dunit}).}

Let $G$ act on a probability space $(\Omega,\mu)$
by measurable measure preserving bijections, and
take $\mathcal B$ the Boolean algebra of measurable
sets. Use a category $\mathcal A$ of
Proposition~\ref{prop:fieldlimits} with $k_0$
acting and distinguished object of length one,
here denoted $H_{\mathcal A}$. We take this to be
the object $H$ itself, with the support structure
of that proposition. Proposition~\ref{prop:fieldlimits} supplies
this category using Theorem~\textup{(X)} at $p$, applied to
the countable field $k_0$. Put
$\mathfrak E=\operatorname{End}(H_{\mathcal A})$
and use the rank given by length in the category.
Take $|I|\le\kappa$ and an ultrafilter $\mathcal V$ on $I$
containing a decreasing sequence of sets with empty intersection,
as required for the subsequent categorical limit. Put
\begin{equation}\label{eq:meanring}
 D_0=\prod_{i\in I}\operatorname{Simple}(\Omega,\mathfrak E)
   \bigg/\left\{b:\lim_{\mathcal V}
              \int_\Omega\operatorname{rk}(b_i(z))\,d\mu(z)=0\right\},
 \qquad D=k_0\otimes_{\mathbf F_p} D_0 .
\end{equation}
At each index we use functions constant on the cells of a
finite measurable partition. Common refinements allow pointwise
ring operations. Write $q(b)$ for the ultralimit in
\eqref{eq:meanring}, which exists in $[0,1]$ since
$H_{\mathcal A}$ has length one. The image of a sum lies in the
sum of the images, and the image of a composite is a quotient
of the image of the first map and a subobject of that of the
second. Integrating and taking limits gives
\[
 q(b+c)\le q(b)+q(c),\qquad q(-b)=q(b),\qquad
 q(bc)\le\min\{q(b),q(c)\}.
\]
Thus the denominator is a two-sided ideal, proper since $q(1)=1$.
Write $p_B$ for the constant family of indicators of $B$ times
the identity. Pullback $m_\eta b_i(z)=b_i(\eta^{-1}z)$ preserves
$q$ by invariance of $\mu$, hence descends to $D_0$ and extends
$k_0$-linearly to $D$. We have $m_\eta m_\zeta=m_{\eta\zeta}$
and $m_\eta(p_B)=p_{\eta B}$.

Assume the following data.
\begin{enumerate}
\item Use $R$ as in Section~\ref{sec:rankreturn},
complete in rank and embedded by a unital
homomorphism in $\mathfrak E$ giving its rank.
There are a homomorphism
$\rho:G\to R^\times$ and Boolean projections
$e_B\in R$ of rank $\mu(B)$, with
$\rho(\eta)e_B\rho(\eta)^{-1}=e_{\eta B}$.
\item For every countable list of left unimodular
columns $x$ of a common finite size over
$C=k_0\otimes_{\mathbf F_p}R$ there is one row
vector $g$ over $R$ with $gx\in C^\times$ for
every $x$ in the list.
\item There is an $\mathbf F_p$-linear map
$R\to D_0$ whose $k_0$-linear extension
$\alpha:C\to D$ sends units to units. Require
elements $d_\eta\in D_0$ such that
\begin{equation}\label{eq:optest}
  \alpha(xe_B)=p_B\alpha(x),\qquad
  \alpha(x\rho(\eta)^{-1})
                       =m_\eta(\alpha(x))d_\eta .
\end{equation}
\end{enumerate}
Only a single linear test is required, since
the second hypothesis first produces a
unit from a column.

\begin{lemma}\label{c11:lem-dunit}
Each $d_\eta$ is a unit of $D_0$. More precisely,
$d_1=1$ and $d_{\eta\zeta}=m_\eta(d_\zeta)d_\eta$.
\end{lemma}
\begin{proof}
Write $j(b)=1\otimes b$. This embedding has a $D_0$-bimodule
retraction $P\otimes1$, where $P:k_0\to\mathbf F_p$ takes
the coordinate of $1$ in a basis containing $1$. Indeed this
map takes $\lambda\otimes b$ to $P(\lambda)b$, commuting with
multiplication on either side by elements of $j(D_0)$.

Put $v=\alpha(1)$, a unit by hypothesis. At $x=1$ the second
identity of \eqref{eq:optest} gives
$\alpha(\rho(\eta)^{-1})=m_\eta(v)j(d_\eta)$.
Taking $\eta=1$ and cancelling $v$ gives $d_1=1$. Since
$\rho(\eta\zeta)^{-1}=\rho(\zeta)^{-1}\rho(\eta)^{-1}$,
applying the same identity twice gives
\[
 m_{\eta\zeta}(v)j(d_{\eta\zeta})
 =m_\eta\big(m_\zeta(v)j(d_\zeta)\big)j(d_\eta).
\]
Cancel the unit $m_{\eta\zeta}(v)$ on the left and apply the
retraction to obtain the stated law. Taking $\zeta=\eta^{-1}$
gives $m_\eta(d_{\eta^{-1}})d_\eta=1$. Interchanging $\eta$
and $\eta^{-1}$ and applying $m_\eta$ gives the reverse product,
so the inverse already lies in $D_0$.
\end{proof}

\subsection{Acting by the simple functions}\label{c11:simple}

\sectionopening{In this subsection, we construct the action of simple
functions (Lemma~\ref{c11:lem-Z}), hence of $D_0$, $D$ and
$\mathfrak L_!(D)$, required in \eqref{eq:movelinear}, and prove
Theorem~\ref{thm:rankstate} from Theorem~\ref{thm:rankrow},
Proposition~\ref{prop:restrictedinverse} and
Lemma~\ref{lem:rankretract}.}

We verify the action required in
\eqref{eq:movelinear}. Start in a fixed enlargement
of $\mathcal A$ as in Proposition~\ref{prop:fieldlimits}.
The constant copy of $\mathfrak E$ acts on the distinguished
object there with unchanged ranks. Choose two injections of the
support set into itself with disjoint images. By
Lemma~\ref{c06b:lem-external}, reindexing along the first gives
a scale-one functor $J_0$, and the second gives a unital action
$\zeta$ of $\mathfrak E$ by natural endomorphisms of $J_0$
satisfying \eqref{eq:externalaction}. Fix an object $Y$ with
Boolean projections $P_Y(B)$ of ranks $\mu(B)\ell(Y)$, as in
\eqref{eq:movelinear}. In particular
$P_Y(\Omega)=1$, $P_Y(B\cap B')=P_Y(B)P_Y(B')$, and
$P_Y(B\sqcup B')=P_Y(B)+P_Y(B')$ for disjoint $B,B'$. For a simple function
$b=\sum_j a_j 1_{B_j}$ on a partition put
\[
   Z_Y(b)=\sum_j\zeta(a_j)_Y J_0(P_Y(B_j)).
\]

\begin{lemma}\label{c11:lem-Z}
The map $Z_Y$ is independent of the partition
and is a unital ring homomorphism, with
\[
         \operatorname{rk} Z_Y(b)
             =\ell(Y)\int_\Omega\operatorname{rk} b(z)\,d\mu(z).
\]
If $v:Y\to Y'$ satisfies
$vP_Y(B)=P_{Y'}(\eta B)v$ for all $B$, then
\[
       J_0(v)Z_Y(b)=Z_{Y'}(m_\eta b)J_0(v).
\]
\end{lemma}
\begin{proof}
Put $Q_B=J_0(P_Y(B))$. Since $J_0$ is additive, subdividing
a cell replaces $Q_B$ by the sum of the corresponding projections.
Any two descriptions have a common refinement, so $Z_Y$ is well
defined. Naturality for the endomorphism $P_Y(B)$ gives
$Q_B\zeta(a)_Y=\zeta(a)_Y Q_B$. On a common partition for
$b$ and $c$, with respective values $a_j$ and $a'_j$, we obtain
\[
 Z_Y(b)Z_Y(c)=\sum_j\zeta(a_j a'_j)_Y Q_{B_j}=Z_Y(bc)
\]
by orthogonality. Addition follows termwise and the one-cell
partition gives $Z_Y(1)=1$. In particular $Z_Y(1_B)=Q_B$.

The orthogonal idempotents $Q_{B_j}$ sum to the identity, so
their images give a direct sum decomposition of $J_0Y$.
Each term $\zeta(a_j)_Y Q_{B_j}$ vanishes on the other summands
and has image in its own summand by commutation. Hence the image
of the sum is the direct sum of the images. Applying
\eqref{eq:externalaction} with $f=P_Y(B_j)$ gives
\[
 \operatorname{rk}Z_Y(b)
 =\sum_j\operatorname{rk}(a_j)\operatorname{rk}P_Y(B_j)
 =\ell(Y)\sum_j\mu(B_j)\operatorname{rk}(a_j).
\]
The same first equality gives an
upper bound by $C_Y\int_\Omega\operatorname{rk} b\,d\mu$ if only
$\operatorname{rk}P_Y(B)\le C_Y\mu(B)$ is known.

Finally, naturality for $v$ and the assumed transport of the
projections give
\[
 J_0(v)\zeta(a_j)_Y Q_{B_j}
 =\zeta(a_j)_{Y'}J_0(P_{Y'}(\eta B_j))J_0(v).
\]
Summing proves the assertion since $m_\eta b$ takes the value
$a_j$ on $\eta B_j$.
\end{proof}

\proofstep{Passage to $D_0$}
Write $J_1$ for $J_0$ followed by the constant-family functor
along $\mathcal V$. We explain the use of Lemma~\ref{lem:boundeddiagrams}
here since its indexing set there was the nonnegative integers.
For each $Y$ represent $J_0Y$ once in a finite power of the
distinguished object and use this same representative at every
$i\in I$. By Lemma~\ref{lem:limitingfamilies} the limit of graphs
of maps between such objects is a graph: projection to the source
remains onto with zero kernel. Projection to the target computes
the image, so rank passes to the ultralimit. Addition and composition
pass to the limit by the finite graph equations in the proof of
Lemma~\ref{lem:boundeddiagrams}. Constant scalar graphs are preserved
by Proposition~\ref{prop:fieldlimits}, applicable by the conditions
on $I,\mathcal V$ in Subsection~\ref{c11:actiondata}. Thus $J_1$
is $k_0$-linear and preserves lengths. It is exact since the
sequences in question split by Lemma~\ref{c06b:lem-abelian}.

For a family $b=(b_i)$ take the limiting endomorphism of $J_1Y$
represented by $Z_Y(b_i)$. This is a unital ring action by
Lemma~\ref{c11:lem-Z} and the graph operations. The rank of the
difference for $b,c$ is precisely $\ell(Y)q(b-c)$, with $q$
as in Subsection~\ref{c11:actiondata}. Hence the action descends to
\[
 T_Y:D_0\longrightarrow\operatorname{End}(J_1Y).
\]
Indeed zero rank implies zero morphism by positivity of length.
Constant indicators and the intertwining identity at each index give
\[
 T_Y(p_B)=J_1(P_Y(B)),\qquad
 J_1(v)T_Y(b)=T_{Y'}(m_\eta b)J_1(v)
\]
for $b\in D_0$ and $v$ as in Lemma~\ref{c11:lem-Z}.

\proofstep{Scalar extension at level $e$}
Put $\iota(\lambda)=\lambda^{1/Q_e}$ on $k_0$. This automorphism
fixes $\mathbf F_p$, and its values act centrally on $J_1Y$.
Consequently
\[
 \widetilde T_Y(\lambda\otimes b)=\iota(\lambda)T_Y(b)
\]
is balanced over $\mathbf F_p$, multiplicative on pure tensors
and unital. It defines an $\iota$-semilinear ring action of $D$.
It still sends $1\otimes p_B$ to $J_1(P_Y(B))$, and the same
intertwining holds because $m_\eta$ fixes the scalar factor and
$J_1(v)$ commutes with scalars.

\proofstep{The factorial matrix action}
Apply the construction of Lemma~\ref{c10:lem-Laction} with
$N_j=b_{j!}=p^{j!d}$ copies at index $j\ge1$. On the target of
$J_1$ choose exact $k_0$-linear functors $F_j$ of scale $1/N_j$
by Lemma~\ref{c06:lem-scale}. With a free ultrafilter $\mathcal U'$
on the positive integers set
\[
 JY=\lim_{\mathcal U'}(F_jJ_1Y)^{N_j},
 \qquad J(v)=\lim_{\mathcal U'}(F_jJ_1(v))^{\oplus N_j}.
\]
At each index the length is $N_j\ell(Y)/N_j=\ell(Y)$.
Thus Lemma~\ref{lem:boundeddiagrams} gives an exact $k_0$-linear
functor of scale one. This further limit is allowed by
Proposition~\ref{prop:fieldlimits} and is taken after the limit
along $\mathcal V$.

For $X_j\in M_{N_j}(D)$ apply $\widetilde T_Y$ entrywise and
then $F_j$ to the resulting map on $(J_1Y)^{N_j}$.
Call the resulting block map $A_j(X_j)$. We have
\[
 \operatorname{rk} A_j(X_j-X'_j)
 \le \frac{\ell(Y)}{N_j}\,\beta_D(X_j-X'_j)
\]
by \eqref{eq:universalmatrix}, since that test requires only a
unital ring action. For $\ell(Y)=0$ the source has length zero.
For equivalent representatives the bound tends to zero in the
ordinary limit over $j$, hence along $\mathcal U'$. Thus
$\alpha_Y([X_j])=\lim_{\mathcal U'}A_j(X_j)$ defines a unital
ring action of $L=\mathfrak L_!(D)$. A constant diagonal with
entry $p_B$ acts by $J(P_Y(B))$, and one with scalar entry
$\lambda$ acts by $\iota(\lambda)1$ since $F_j$ and the limit
functor are linear. This gives the required semilinearity.

Entrywise $m_\eta$ preserves the equivalence relation by
Lemma~\ref{c10:lem-beta}(b). The intertwining for $\widetilde T_Y$
on each entry gives
\[
 (F_jJ_1(v))^{\oplus N_j}A_j(X_j)
 =A'_j(m_\eta X_j)(F_jJ_1(v))^{\oplus N_j},
\]
where the prime denotes the action for $Y'$. Passing to the
limit proves \eqref{eq:movelinear}.

\begin{theorem}\label{thm:rankstate}
Assume the geometry of Section~\ref{sec:uniformrows},
\eqref{eq:nearformal}, and the three hypotheses
of Subsection~\ref{c11:actiondata} with the specified
category and allowed limits. Then the conclusion
of Theorem~\ref{thm:coefficientobjects} holds.
This implication requires neither
\eqref{eq:finitecolours} nor \eqref{eq:factorinput}.
\end{theorem}

\begin{proof}
\proofstep{One row for all marked closed points}
Take the fixed left generators $u_1,\ldots,u_m$ of $P_w$ from
Theorem~\ref{thm:rankrow}. Each closed point of $Z_1$ has
residue field $k_0$: on an affine chart its residue field is
finite over $k_0$ by
\cite[Theorem 10.34.1(1), \href{https://stacks.math.columbia.edu/tag/00FV}{00FV}]{Stacks},
and $k_0$ is algebraically closed. There are at most countably
many such points since $Z_1$ embeds in finite dimensional
projective space and $k_0$ is a countable union of finite fields.

For each such $y$ choose one marking $\gamma_y$ and one basis
of the fibre of $\cO_X(w)$ at $y$. In these coordinates form
the column $v_y=(u_i(y,\gamma_y))_{i=1}^m$ over $C$.
Theorem~\ref{thm:rankrow} gives a row $a_y$ over $C$ with
$a_yv_y=1$. Apply the second hypothesis of
Subsection~\ref{c11:actiondata} to this countable list of columns
of the same size. It gives a single $g=(g_1,\ldots,g_m)$ over
$R$ for which every $gv_y$ is a unit of $C$.

Since $P_w$ is a left $C$-module we can form
$u=\sum_i g_i u_i\in P_w$ using $R\to C$, $r\mapsto1\otimes r$.
The transition maps multiply on the right, so for every $\eta\in G$
\[
 u(y,\eta\gamma_y)=\sum_i g_i u_i(y,\gamma_y)\rho(\eta)^{-1}
                  =(gv_y)\rho(\eta)^{-1}.
\]
Every marking is of this form, and changing the chosen basis
multiplies the value by a central nonzero scalar. Thus the values
are units for all markings, irrespective of the cardinality of $G$.
Proposition~\ref{prop:restrictedinverse} now supplies $A',H'$
over $C'$ with both products equal to $c_2\cdot1$.

\proofstep{The maps $\tau_x$} The diagonal
inclusion $C\to C'$ lets us also use $u$
there. For $x\in C'$ define
\[
               \tau_x=\alpha\big(\pi_k(ux)\big),
\]
applying the two linear maps to the coefficients.
The values of $\tau_1=\alpha(u)$ are units
at all marked closed points. Right $C$-linearity
of $\pi_k$ and \eqref{eq:optest} imply
\begin{align*}
        \tau_{e_B}&=p_B\tau_1,\\
        \tau_{\rho(\eta)x\rho(\eta)^{-1}}(\eta\gamma)
                    &=m_\eta(\tau_x(\gamma))d_\eta .
\end{align*}
Indeed $\pi_k(ue_B)=ue_B$ since $ue_B$ has coefficients in
$C$. For the second identity put $g=\rho(\eta)$. In a local
basis the row transformation gives
\[
 \pi_k\big(u(\eta\gamma)gxg^{-1}\big)
 =\pi_k\big(u(\gamma)g^{-1}gxg^{-1}\big)
 =\pi_k\big(u(\gamma)x\big)g^{-1}.
\]
The cancellation precedes the application of $\pi_k$. Only the
last factor is taken through the map, on the right.
Applying $\alpha$ gives the formula by \eqref{eq:optest}.
These computations hold at every order since the coefficient
maps extend linearly over the local scalar rings.

\proofstep{The symbol $\lambda_*$}
On $D=k_0\otimes_{\mathbf F_p}D_0$ put
$\theta_r(\lambda\otimes b)=\lambda^{1/p^r}\otimes b$.
This is a ring automorphism since inverse Frobenius fixes the
prime field. It commutes with $m_\eta$, which acts on the other
factor, and fixes $p_B$ and $d_\eta$. By Lemma~\ref{c11:lem-dunit}
it fixes $d_\eta^{-1}$ as well.

Each $\tau_x$ is formal of degree $wh$ since multiplication by
$x$ on the right and both coefficient maps are $k_0$-linear
and commute with reduction and localization. Use the same
nonzero $w$-th power $a$ of an embedding coordinate as in
Proposition~\ref{prop:restrictedinverse}, of degree $wh$.
Restrict the comparison maps of Lemma~\ref{lem:boundedframes}
used there to $r=j!$, keeping $s,l$ and $\xi=l\deg s$ unchanged.
Lemma~\ref{lem:factorialinverse} now gives $\mathcal D(\tau_x)$
for all $x$ and $\mathcal N(\tau_1)$ since $\tau_1$ has unit
closed values. Both have degree $2\xi$ and
$\mathcal D(\tau_1)\mathcal N(\tau_1)=c_2\cdot1$ with
$c_2=s^{4l}$. Thus
\[
 \lambda_*(x)=\mathcal D(\tau_x)\mathcal N(\tau_1)
\]
has degree $4\xi$ over $\mathfrak L_!(D)$. It is $k_0$-linear
in $x$ by linearity of $\tau$ and $\mathcal D$, with the second
factor fixed. The fixed-coefficient rule gives
\[
 \lambda_*(e_B)=\mathcal D(p_B\tau_1)\mathcal N(\tau_1)
               =p_B c_2=c_2p_B .
\]

Write $T_\eta$ for replacement of $\gamma$ by $\eta\gamma$.
By the translation and coefficient rules of
Lemma~\ref{lem:factorialinverse}, with $g=\rho(\eta)$,
\begin{align*}
 T_\eta\mathcal D(\tau_{gxg^{-1}})
   &=\mathcal D(m_\eta(\tau_x)d_\eta)
     =m_\eta(\mathcal D(\tau_x))d_\eta,\\
 T_\eta\mathcal N(\tau_1)
   &=\mathcal N(m_\eta(\tau_1)d_\eta)
     =d_\eta^{-1}m_\eta(\mathcal N(\tau_1)).
\end{align*}
The second line uses $g1g^{-1}=1$. Multiplying in this order
cancels the adjacent factors and proves
$T_\eta\lambda_*(gxg^{-1})=m_\eta(\lambda_*(x))$,
without dividing by $c_2$ even on its zero locus.

\proofstep{Substitution at marked germs}
Take $U=C'$ as a $k_0$-vector space. Put $g=4\xi$ for the
degree in Lemma~\ref{lem:combineletters}, and write
$r_\eta=\rho(\eta)$ in $C'$. Define
\[
 \phi_B=H'e_B A',\qquad F(v)=A'vH',\qquad
 \lambda^0(v)=\widehat{\lambda_*}F(v),\qquad c_0=c_2^3 .
\]
Here $\phi_B$ and $F(v)$ have degree $g$. To define the hat,
fix $(y,n,\gamma)$ and write a germ of degree $t$ with
coefficients in $U$ as $\sum_i a_i\otimes x_i$, where
$a_i\in(\mathcal L_t/\mathcal I^n\mathcal L_t)_y$.
Send it to
\[
             \sum_i a_i\lambda_*(x_i)(y,n,\gamma).
\]
The sum is finite even for infinite dimensional $U$.
This rule is balanced over $k_0$ by linearity of $\lambda_*$
and uses multiplication of the scalar line bundles. It commutes
with reduction and generization since both factors restrict
with the same transported marking. It therefore adds $4\xi$
to the degree and makes $\lambda^0$ linear with values of degree
$8\xi=\deg c_0-g$. The form $c_0$ is nonzero by integrality.

Disjoint additivity of $e_B$ gives disjoint additivity of $\phi_B$.
At every order the transformation laws in
Proposition~\ref{prop:restrictedinverse} yield
\begin{align*}
 T_\eta\phi_{\eta B}
 &=H'r_\eta^{-1}(r_\eta e_B r_\eta^{-1})r_\eta A'=\phi_B,\\
 T_\eta F(v)&=r_\eta F(v)r_\eta^{-1}.
\end{align*}
Thus in a tensor expression for $F(v)$ the translated germ has
the same $a_i$ and coefficients $r_\eta x_i r_\eta^{-1}$.
The covariance of $\lambda_*$ gives
$T_\eta\lambda^0(v)=m_\eta(\lambda^0(v))$ term by term.

Finally for any $U$-valued germ $z=\sum_i a_i\otimes x_i$,
the same substitution rule gives
\[
 \widehat{\lambda^0}(z)
 =\sum_i a_i\widehat{\lambda_*}(A'x_iH')
 =\widehat{\lambda_*}(A'zH').
\]
Only scalar germs pass through the hat. In particular,
\[
 \widehat{\lambda^0}(\phi_B)
 =\widehat{\lambda_*}\big((A'H')e_B(A'H')\big)
 =c_2^2\lambda_*(e_B)=c_0p_B .
\]
This uses neither multiplicativity of $\lambda_*$ nor
invertibility of the scalar germ $c_2$.

\proofstep{The first functor}
Let $\mathcal R:\mathcal D\to\mathcal A$ be the given scale-one realization.
Choose a scale-one reindexing functor $K$ on $\mathcal A$ by
Lemma~\ref{c06b:lem-external}. Restrict its natural action along
$R\hookrightarrow\mathfrak E$ and denote the result by $\sigma$.
By \eqref{eq:externalaction} with $f=1_Z$,
\[
 \operatorname{rk}\sigma_Z(x)=\operatorname{rk}_R(x)\ell(Z)
 \qquad (x\in R).
\]
Use the full sequence $b_r=p^{rd}$ here, since $A',H'$ have
coefficients in $k_0\otimes_{\mathbf F_p}\mathfrak L(R)$.
Let $H_R$ denote the scale-one matrix enlargement of
Lemma~\ref{c10:lem-Laction} on the target of $K$.
Its proof applies to $R$ over $\mathbf F_p$: evaluation of
a matrix $X_r$ by $\sigma_Z$ followed by scaling by $1/b_r$
has rank at most $\ell(Z)\beta_R(X_r)/b_r$ by
\eqref{eq:universalmatrix}. Thus null sequences act by zero.
The intertwining identity of that lemma with the identity
endomorphism of $R$ gives a natural action $\widehat\sigma$ of
$\mathfrak L(R)$ on $H_R K$. Constant diagonals preserve the
displayed rank since the $b_r$ copies cancel the scale $1/b_r$.

At level $e$ choose $G_e$ on $\mathcal A$ of scale $Q_e^{-d}$
by Lemma~\ref{c06:lem-scale}. Put $S=H_R K G_e\mathcal R$. This is exact
and $k_0$-linear, with $\ell(SW)=Q_e^{-d}\ell(W)$. For
$\iota(\lambda)=\lambda^{1/Q_e}$ the formula
\[
 \chi_e(\lambda\otimes z)_W
   =\iota(\lambda)\widehat\sigma_{G_e\mathcal R W}(z)
       \qquad(z\in\mathfrak L(R))
\]
gives a unital algebra map $C'\to\operatorname{End}(S)$ with
the scalar convention of Lemma~\ref{lem:combineletters}.
Indeed the two actions commute and agree on $\mathbf F_p$,
and naturality follows by applying that of $\widehat\sigma$
to the image of each morphism under $G_e\mathcal R$. Hence $P(B)=\chi_e(e_B)$ and
$V(\eta)=\chi_e(r_\eta)$ obey the Boolean and group laws,
\[
 V(\eta)P(B)=P(\eta B)V(\eta),\qquad
 \operatorname{rk}P(B)_W=\mu(B)\ell(SW).
\]
Applying $\chi_e$ to the coefficients of $A',H'$ preserves both
products $c_2\cdot1$ and the prescribed translations by $V$.

Take the target of $H_R$ as the fixed enlargement used to
construct $J$ above. The full matrix limit, the limit along
$\mathcal V$ and the factorial matrix limit are taken successively
in that order, with separate free ultrafilters for the two matrix
limits. Proposition~\ref{prop:fieldlimits} permits these choices
independently of $e$. The scalar twists concern the coefficient
actions, while the functors $S,J$ remain $k_0$-linear.

\proofstep{A common denominator and the resulting functor}
For $Y=SW$ use $P_Y(B)=P(B)_W$. The transport condition in
\eqref{eq:movelinear} holds for $S(u)$ with $\eta=1$ by
naturality, for $P(B)_W$ with $\eta=1$ by commutativity of the
projections, and for $V(\eta)_W$ by covariance. Thus
Lemma~\ref{lem:combineletters} applies with $T_e=JS$,
$C_e=\operatorname{End}(T_e)$ and $f=2\xi=\deg c_2-f$.
Evaluation at $W$ acts on scalars by $\iota$ and gives
\[
 W_e=T_eW,\qquad \ell(W_e)=Q_e^{-d}\ell(W),\qquad
 \operatorname{rk}J(P(B)_W)=\mu(B)\ell(W_e).
\]
The last equality uses exactness and scale one of $J$.

Fix a basis of $U=C'$ independently of any realization.
Since $g=4\xi$, $\deg c_0=12\xi$ and $\deg c_2=4\xi$, the degree
to clear in Proposition~\ref{prop:letters} is $12\xi$.
By \eqref{eq:nearformal} its clearing form $t_{\rm clear}$ can
therefore be chosen using only this degree and the scalar geometry.
Put
\[
 c_1=t_{\rm clear}c_0,\qquad
 c=c_1c_2=t_{\rm clear}c_2^4,\qquad
 \delta=\deg t_{\rm clear}+12\xi=\deg c-g .
\]
Integrality gives $c\ne0$. Thus \eqref{eq:wordfraction} fixes
$\mathcal W$ before any choice of level or incoming realization.
By \eqref{eq:sheet} the same is true of $\Psi_c(\phi_B)$,
which are equivariant since $T_\eta\phi_{\eta B}=\phi_B$.

For a given realization, Proposition~\ref{prop:letters} now
gives $\sigma_e:U\to A_\delta\otimes_{k_0}C_e$ satisfying
\eqref{eq:framedidentity} and \eqref{eq:framedcommute}.
Their coefficients are natural endomorphisms, so the same maps
work for every $W$. Use one outer limit over $e$ and one right
module realization for all these objects. Theorem~\ref{thm:seedaction}
with $\nu=\ell(W)$ gives saturation, the stated cohomology
vanishings and local projectivity at regular points.
The displayed rank equality gives \eqref{eq:proportion}, so
Theorem~\ref{thm:compactcolour} gives the Boolean projections
on each coherent test supported on a sheet, commutation with
word operators, covariance under word-intertwining maps and
\eqref{eq:exactproportion}--\eqref{eq:colouredeuler}.
Proposition~\ref{c10:prop-variation} gives exact linear
functoriality, the scale \eqref{eq:rootscale} in every degree
and compatibility of the induced maps with the projections.
\end{proof}

\section{Simultaneous unit values by commuting matrix units}
\label{sec:shiftrow}

\sectionopening{In this section, we prove the second hypothesis of
Theorem~\ref{thm:rankstate} for a rank limit of rings with small commuting
matrix units (Proposition~\ref{prop:stagelimitrow}). Scalar coefficients
from several finite fields are replaced by one shift matrix acting on the
left, of characteristic $p$, so that one vector makes finitely many linear
tests close to units at once (Subsection~\ref{c11:shift},
Lemma~\ref{lem:manyrows}); Subsection~\ref{c11:countable} passes to the
limit. Lemma~\ref{lem:manyrows} also gives the single linear test of
Subsection~\ref{c11:units}.}

\subsection{Replacing scalars by one shift}\label{c11:shift}

\sectionopening{In this subsection, we introduce the condition
\eqref{eq:matrixplaces} and the coefficient distance $|\cdot|_{K,T}$, and
prove that finitely many left linear tests can be made simultaneously
close to units by one vector (Lemma~\ref{lem:manyrows}).}

Let $T$ be a unital $\mathbf F_p$-algebra with
a function $r_T:T\to[0,1]$ vanishing at zero
and equal to $1$ at the identity, subadditive,
and with $r_T(xy)\le\min(r_T(x),r_T(y))$.
Then $r_T(-x)=r_T(x)$. Assume the following
property.
\begin{equation}\label{eq:matrixplaces}
\begin{gathered}
 \text{For any finite subset of }T\text{ and }\epsilon>0
   \text{ there is a unital }\mathbf F_p\text{-algebra map }
           \iota:M_m(\mathbf F_p)\to T\\
 \text{for some }m\ge1,\ \text{commuting with that
 subset and with }r_T(\iota(E_{mm}))<\epsilon .
\end{gathered}
\end{equation}
\proofstep{Matrix units in $\mathfrak E$}
Work in the category of Proposition~\ref{prop:fieldlimits}.
Fix a finite set $F\subset\mathfrak E$ and take $m$ with
$1/m<\epsilon$. Repeatedly split off a summand of length $1/m$
from the remaining complement by Lemma~\ref{lem:rankcomparison}.
This gives $H_{\mathcal A}=\bigoplus_{i=1}^m H_i$, since any
remainder has length zero. By the same lemma choose isomorphisms
$u_i:H_1\to H_i$. With inclusions $j_i$ and projections $p_i$ put
\[
 a_{ij}=j_i u_i u_j^{-1}p_j .
\]
Since $p_jj_k$ vanishes for $j\ne k$ and $p_jj_j=1$, we have
$a_{ij}a_{kl}=\delta_{jk}a_{il}$ and $\sum_i a_{ii}=1$.
Each $a_{ij}$ has image $H_i$ and rank $1/m$.

Take joint supports $S_1,S_2$ for the graphs of the $a_{ij}$
and of the elements of $F$, respectively. Both have cardinality
at most $\kappa$. Since $|\mathcal S|>\kappa$, choose a copy
$S_3$ of $S_1$ outside $S_1\cup S_2$. Exchange $S_1$ and $S_3$
by a single permutation and apply it to all the matrix graphs,
leaving the prescribed operators in $F$ unchanged. The new graphs
define operators $b_{ij}$ supported on $S_3$. Indeed reindexing
preserves projections, dimensions and finite linear relations
on graphs, hence the graph property, ranks, sums and compositions.
Thus $E_{ij}\mapsto b_{ij}$ extends linearly to a unital
$\mathbf F_p$-algebra map.

For $v\in F$ put $X=\operatorname{graph}(v)$ and $b=b_{ij}$.
As in Lemma~\ref{lem:fresh}(1), the subspace
$X\boxtimes\operatorname{graph}(b)$ projects isomorphically onto
$\{x\in X:(b\oplus b)x\in X\}$. By disjoint supports and
\eqref{eq:independent} its dimension is
$\delta(X)\delta(\operatorname{graph}(b))=\delta(X)$.
Strict increase gives $(b\oplus b)X\subseteq X$, or $bv=vb$.
This proves \eqref{eq:matrixplaces} with the required rank.

\proofstep{Coefficient distance}
For $K\subset k_0$ finite and
$x\in K\otimes_{\mathbf F_p}T$ write
\[
     |x|_{K,T}=\max_{\lambda:K\to\mathbf F_p}
                      r_T((\lambda\otimes 1)x)
\]
over $\mathbf F_p$-linear maps $\lambda$. We
say $x$ is within $a$ of a unit if
$|x-u|_{K,T}\le a$ for some unit $u$. The maximum exists since the dual
is finite. For $x=\sum_i b_i\otimes t_i$ in any $\mathbf F_p$-basis
$(b_i)$ of $K$, we have
\[
 \max_i r_T(t_i)\le |x|_{K,T}\le \sum_i r_T(t_i).
\]
The dual basis gives the lower bound. For the upper bound,
multiplication by any nonzero prime-field scalar preserves $r_T$
by applying the product inequality to the scalar and its inverse.
Thus $|1\otimes t|_{K,T}=r_T(t)$, and subadditivity and symmetry
give a translation invariant pseudometric. Moreover for $z\in T$,
\[
 |x(1\otimes z)|_{K,T}\le\min\{|x|_{K,T},r_T(z)\},
\]
since each extraction gives $((\lambda\otimes1)x)z$.
The same holds for a factor on the left.

\begin{lemma}\label{lem:manyrows}
Let $\mathcal M$ be a left $T$-module. For
finitely many indices $h$ let $K_h$ be finite
subfields of $k_0$ and
$L_h:\mathcal M\to K_h\otimes T$ be left
$T$-linear, with tensor over $\mathbf F_p$.
Suppose the $K_h$-span of $L_h(\mathcal M)$
contains an element within $a_h$ of a unit
for each $h$. For any $\epsilon>0$ there exists
a single $v\in\mathcal M$ such that $L_h(v)$
is within $a_h+\epsilon$ of a unit for every $h$.
\end{lemma}

\begin{proof}
\proofstep{Simultaneous induction}
Collect the vectors in all the chosen finite linear combinations
in one list $v_1,\ldots,v_s$, using zero coefficients for absent
terms. Write $y_{hi}=L_h(v_i)$ and let $b_{hi}\in K_h$ be the
coefficients. If $s=0$, take $v=0$. Otherwise put
$\delta=\epsilon/s$. After $j$ steps we require $z_1,\ldots,z_j$
in $T$, common to all $h$, and units $u_{h,j}\in K_h\otimes T$
such that
\[
 X_{h,j}=\sum_{i\le j}(1\otimes z_i)y_{hi}
           +\sum_{i>j} b_{hi}y_{hi},\qquad
 |X_{h,j}-u_{h,j}|_{K_h,T}\le a_h+j\delta .
\]
The hypothesis gives this for $j=0$.

\proofstep{One shift for all fields}
For step $j$ with $1\le j\le s$, expand each $y_{hj}$ and
$u_{h,j-1}$ in a prime-field basis of its own $K_h$. Apply
\eqref{eq:matrixplaces} once to the union of their coefficient
sets in $T$, with error $\delta$. In the resulting $M_m(\mathbf F_p)$
let $S$ send each standard basis vector to the next and the last
to zero. Set $z_j=\iota(S)$. Neither $m$ nor $z_j$ depends on $h$.

Fix $h$ and abbreviate $K=K_h$, $y=y_{hj}$, $u=u_{h,j-1}$,
$b=b_{hj}$. The scalar extension
$\iota_K:M_m(K)\to K\otimes T$ sends $S$ to $1\otimes z_j$
and $bI_m$ to $b\otimes1$. Its image commutes with $y,u$ by
the coefficient choice, hence also with $u^{-1}$.
Let $D_b$ represent multiplication by $X$ on $K[X]/((X-b)^m)$
in the ordered basis $1,X,\ldots,X^{m-1}$. Multiplication by
$(X-b)^m$ is zero and the first $m-1$ columns agree with those
of $S$. Consequently
\[
 (D_b-bI_m)^m=0,\qquad S-D_b=(S-D_b)E_{mm}.
\]

\proofstep{The corrected unit and the error}
Put $N=\iota_K(D_b-bI_m)$ and $w=Nyu^{-1}$. Since $N$ commutes
with $yu^{-1}$ we have $w^m=N^m(yu^{-1})^m=0$. Thus
\[
 u_{h,j}=u+Ny=(1+w)u,\qquad
 u_{h,j}^{-1}=u^{-1}\sum_{r=0}^{m-1}(-w)^r .
\]
No commutation of $y$ with $u$ is required. Subtracting the
previous error gives
\[
 (X_{h,j}-u_{h,j})-(X_{h,j-1}-u)
 =\iota_K(S-D_b)y=y\iota_K(S-D_b).
\]
The last expression equals itself times $1\otimes\iota(E_{mm})$
on the right, so its coefficient distance from zero is bounded
by $r_T(\iota(E_{mm}))<\delta$. Subadditivity gives the claimed
bound at step $j$. Finally $v=\sum_i z_i v_i$ has
$L_h(v)=X_{h,s}$ by left linearity, and $s\delta=\epsilon$.
\end{proof}

\subsection{A countable family in a rank quotient}\label{c11:countable}

\sectionopening{In this subsection, we describe $K\otimes R$ for the rank
limit $R$ of \eqref{eq:stagelimit} (Lemma~\ref{c11:lem-KR}) and prove the
second hypothesis of Theorem~\ref{thm:rankstate} for it
(Proposition~\ref{prop:stagelimitrow}), using Lemma~\ref{lem:manyrows}.}

Let $T_n$ be regular unital $\mathbf F_p$-algebras,
each with a unital map to $\mathfrak E$. Use
the ranks $r_n$ of their images, and assume
\eqref{eq:matrixplaces} for each $T_n$. Write
\begin{equation}\label{eq:stagelimit}
 P=\prod_n T_n,\qquad
 N=\{x:\lim_\omega r_n(x_n)=0\},\qquad R=P/N
\end{equation}
for a free ultrafilter $\omega$ on $\mathbf N$. Denote the given
maps by $\psi_n:T_n\to\mathfrak E$. The distances
$d_n(a,b)=r_n(a-b)$ may be pseudometrics, since $\psi_n$ need
not be injective. They are translation invariant, bounded by one
and nonexpanding under multiplication on either side by the rank
inequalities. Since the tails $\{n:n\ge j\}$ belong to $\omega$
and decrease to the empty set, Lemma~\ref{c11:lem-complete} makes
$N$ a two-sided ideal and $R$ complete in the limit distance.
Also $1\notin N$ since $r_n(1)=1$. For $x=(x_n)\in P$ choose
$y_n$ with $x_ny_nx_n=x_n$. Passing this identity to the quotient
shows that $R$ is regular.

Apply Lemma~\ref{lem:boundeddiagrams} to the constant family of
objects $H_{\mathcal A}$, each of length one. Write $H_\omega$
for its limit in the enlargement of Proposition~\ref{prop:fieldlimits}.
The map
\[
 P\longrightarrow\operatorname{End}(H_\omega),\qquad
 x\longmapsto\lim_\omega\psi_n(x_n)
\]
is a unital ring homomorphism by functoriality and additivity.
Its value has rank $\lim_\omega r_n(x_n)$, so by positivity
its kernel is exactly $N$. Thus $R$ embeds with its limit rank,
and $H_\omega$ has length one by the same calculation on the
identity. This argument does not require \eqref{eq:matrixplaces}.

\begin{lemma}\label{c11:lem-KR}
For each finite subfield $K\subset k_0$ there is a canonical
$K$-algebra isomorphism, with tensors over $\mathbf F_p$,
\[
 K\otimes R\simeq
 \Big(\prod_n(K\otimes T_n)\Big)\Big/
 \Big\{x:\lim_\omega|x_n|_{K,T_n}=0\Big\}.
\]
A sequence $(x_n)$ represents a unit if there are units
$u_n\in K\otimes T_n$ with $\lim_\omega|x_n-u_n|_{K,T_n}=0$.
It suffices to have these approximations on a member of $\omega$.
\end{lemma}
\begin{proof}
Fix a basis $b_1,\ldots,b_d$ of $K$ over $\mathbf F_p$.
The coordinate projections give a unital algebra map
$K\otimes P\to\prod_n(K\otimes T_n)$. Its inverse sends
$(\sum_i b_i\otimes t_{in})_n$ to
$\sum_i b_i\otimes(t_{in})_n$ by uniqueness of basis coefficients.
This sum uses only $d$ tensors, independently of $n$.
Under this identification the map to $K\otimes R$ is onto
by lifting the $d$ coefficients to $P$, and its kernel consists
of the families with $(t_{in})_n\in N$ for every $i$. Indeed
the images of these sequences are exactly the basis coefficients
in $R$. For $x_n=\sum_i b_i\otimes t_{in}$ we have
\[
 \max_i r_n(t_{in})\le |x_n|_{K,T_n}\le\sum_i r_n(t_{in}).
\]
Since $d$ is fixed, the kernel condition is equivalent to
$\lim_\omega |x_n|_{K,T_n}=0$. This proves the formula, and
the maps defining it are independent of the chosen basis.

Extend any family of approximating units by $1$ off the given
member of $\omega$. Then $(x_n)$ and $(u_n)$ have the same
class. The family $(u_n^{-1})$ belongs to the full product and
both its products with $(u_n)$ are identically $1$, proving the
assertion without any estimate on the inverses.
\end{proof}

\begin{proposition}\label{prop:stagelimitrow}
The second hypothesis of Theorem~\ref{thm:rankstate}
holds for \eqref{eq:stagelimit}.
\end{proposition}
\begin{proof}
\proofstep{Descent of each relation}
The empty list permits the zero row. Otherwise enumerate the
columns $x_h=(x_{hi})_{i=1}^m$ for $h\ge1$, repeating them if
necessary. Choose $y_{hi}\in C$ with $\sum_i y_{hi}x_{hi}=1$.
For fixed $h$ only finitely many scalars of $k_0$ occur in
tensor expressions for all $x_{hi},y_{hi}$. They generate a
finite extension $K_h$ of $\mathbf F_p$ since each is algebraic.
The map $K_h\otimes R\to k_0\otimes R$ is injective: extend a
prime-field basis of $K_h$ to one of $k_0$ and project back on
the first factor for a linear left inverse. Thus the relation
holds in $K_h\otimes R$.

Choose representatives $x_{hi,n},y_{hi,n}\in K_h\otimes T_n$
by Lemma~\ref{c11:lem-KR}. The relation gives
\[
 a_{hn}=\left|\sum_i y_{hi,n}x_{hi,n}-1\right|_{K_h,T_n},
 \qquad \lim_\omega a_{hn}=0\quad\text{for each fixed }h .
\]
We do not need the lifted relation to hold exactly at any index.

\proofstep{Choosing a vector at each index $n$}
At $n\ge1$ use the free left module $T_n^{1\times m}$ and the
$n$ left-linear maps
\[
 L_{h,n}(z)=\sum_i(1\otimes z_i)x_{hi,n},\qquad 1\le h\le n.
\]
For a basis $(b_{hk})_k$ of $K_h$ over $\mathbf F_p$ write
$y_{hi,n}=\sum_k b_{hk}\otimes t_{hki,n}$. With
$z_{hk,n}=(t_{hki,n})_{i=1}^m$ we obtain
\[
 \sum_k b_{hk}L_{h,n}(z_{hk,n})
   =\sum_i y_{hi,n}x_{hi,n}.
\]
This lies within $a_{hn}$ of the unit $1$. Lemma~\ref{lem:manyrows}
with error $1/n$ therefore gives one row $g_n$ over $T_n$ and
units $u_{h,n}$ in the respective $K_h\otimes T_n$ with
\[
 |L_{h,n}(g_n)-u_{h,n}|_{K_h,T_n}\le a_{hn}+1/n
                          \qquad(1\le h\le n).
\]

\proofstep{Passage to the quotient}
Let $g\in R^{1\times m}$ be represented entrywise by these
rows, using zero at index zero if present. Fix $h$ only now.
The tail $n\ge h$ belongs to $\omega$, and on it the bound
tends to zero along $\omega$. By Lemma~\ref{c11:lem-KR},
$\sum_i(1\otimes g_i)x_{hi}$ is a unit in $K_h\otimes R$,
with inverse represented on this tail by $(u_{h,n}^{-1})$.
Its image in $C$ is therefore a unit. The same $g$ works for
all $h$ without a common field or uniform convergence in $h$.
The argument uses only \eqref{eq:matrixplaces} and
Lemma~\ref{c11:lem-KR}; regularity of the $T_n$ is not needed.
\end{proof}

\section{A finite approximation criterion for the measured action}
\label{sec:stage}

\sectionopening{In this section, we give a finite approximation criterion
for the three hypotheses of Theorem~\ref{thm:rankstate}
(Theorem~\ref{thm:stage}). The approximating maps are tested on small
subobjects depending on $z\in\Omega$; since the rank in the quotient ring
need not control the error on each subobject, an operator $y$ of small
rank in the first realization is removed before the errors are measured in
the second, as in \eqref{eq:stageerror}. The first two hypotheses are
proved in Subsection~\ref{c11:boolean}, the third in
Subsection~\ref{c11:units}, using Section~\ref{sec:shiftrow}. The
criterion is verified in Sections~\ref{sec:gluestage}
and~\ref{sec:logtests}.}

\subsection{Two actions and the error bounds}\label{c11:twoactions}

\sectionopening{In this subsection, we state the finite approximation,
namely the requirements \eqref{eq:spreadrank}--\eqref{eq:stageproduct},
and the criterion, Theorem~\ref{thm:stage}.}

Use $\mathcal A,H_{\mathcal A},\mathfrak E$
as in Section~\ref{sec:rankstate}, writing
$H_*=H_{\mathcal A}$. Use one category and
one $H_*$ at all finite levels, with support
bound $\kappa\ge2^{\aleph_0}$. If enlargements
are needed, take the compatible embeddings
into a common category first.
Assume $G$ is countable and the probability
space has a countable family of measurable
sets dense in the distance $\mu(B\triangle C)$.
For example, suppose the sigma algebra is countably generated.
The finite Boolean combinations of the generators form a countable
algebra. Its closure in the indicated pseudometric is closed under
complement, an isometry, and finite unions, since the error of a
union is at most the sum of the errors. For a countable union of
sets in the closure, the partial unions approach it by continuity
of the probability measure from below. Thus the closure contains
the generated sigma algebra. Completion adds only sets at distance
zero from old ones. We use only density, so the same argument
applies if the space is given already completed.

Fix a finite set $F\subset G$ containing the
identity, a finite family of measurable sets
$\mathcal P$, and $\epsilon>0$. We ask for a
regular unital $\mathbf F_p$-algebra $T$, with
unital homomorphisms to $\mathfrak E$ and
\[
             \Phi:T\longrightarrow
                        \operatorname{End}_{\mathcal A}(Y)
\]
for an object $Y$. Use $r_T$ from the first
homomorphism and require \eqref{eq:matrixplaces}
for it. Require a simple family of maps
$b_z:H_*\to Y$ for $z\in\Omega$, meaning that
the maps are constant on the parts of a finite
measurable partition. Write
\[
                   [x]_z=\Phi(x)b_z \quad(x\in T).
\]
For simple families $u,v:H_*\to Y$ write
$u\sim_\epsilon v$ when some $y\in T$ satisfies
\begin{equation}\label{eq:stageerror}
   r_T(y)\le\epsilon,\qquad
    \int_\Omega\operatorname{rk}
       \big(\Phi(1-y)(u_z-v_z)\big)\,d\mu(z)\le\epsilon .
\end{equation}
The requirements are as follows.
\begin{enumerate}
 \item For every $x\in T$,
 \begin{equation}\label{eq:spreadrank}
         r_T(x)\le\int_\Omega
                       \operatorname{rk}[x]_z\,d\mu(z)+\epsilon .
 \end{equation}
 \item For each $B\in\mathcal P$ there is
 $a_B\in T$ with $[a_B]\sim_\epsilon 1_B b$.
 \item For $\gamma\in F$ there are $t_\gamma\in T$
 and simple functions $c_\gamma$ valued in
 $\mathfrak E$, with $t_1=1$, such that
 \begin{align}
    [t_\gamma]&\sim_\epsilon
        \big(b_{\gamma z}c_\gamma(z)\big)_z ,
                                  \label{eq:stagemove}\\
    [t_{\gamma\eta}]&\sim_\epsilon[t_\gamma t_\eta]
                  \qquad(\gamma,\eta,\gamma\eta\in F).
                                  \label{eq:stageproduct}
 \end{align}
\end{enumerate}
Neither multiplicativity of $c_\gamma$ nor invertibility
of $t_\gamma$ is assumed.

\proofstep{Meaning of the rank inequality}
For $x\in T$ and a value $b$ of $b_z$, set $f=\Phi(x)b$.
As $g:Y\to H_*$ varies we have
\[
 \min_g\operatorname{rk}(1-gf)=1-\operatorname{rk}f .
\]
Indeed the right side is a lower bound by subadditivity and
$\operatorname{rk}(gf)\le\operatorname{rk}f$. Split the kernel
and image of $f$ by Lemma~\ref{c06b:lem-abelian}. Invert $f$
from the chosen complement of its kernel onto its image and
extend this inverse by zero on the complementary summand of $Y$.
Then $gf$ projects onto that kernel complement, attaining the bound.
There are only finitely many $b$, so for fixed $x$ we can choose
one minimizing $g_b$ for each value. Thus \eqref{eq:spreadrank}
is equivalent to the existence for each $x$ of such a family with
\[
 \int_\Omega\operatorname{rk}(1-g_{b_z}[x]_z)\,d\mu(z)
 \le 1-r_T(x)+\epsilon .
\]
The choice may depend on $x$. This comparison uses no bound
on the rank of $\Phi(y)$ in terms of $r_T(y)$.

\proofstep{Countable reduction}
Choose one element $y$ in \eqref{eq:stageerror} for each of the
finitely many comparisons in the last two requirements.
Let $T^{(0)}$ be the unital prime-field subalgebra generated by
these elements and the selected $a_B,t_\gamma$. Given a countable
$T^{(j)}$, adjoin in $T$ one inner inverse for each of its elements.
Also, for every finite subset of $T^{(j)}$ and every positive
rational error, choose a map in \eqref{eq:matrixplaces} and adjoin
the images of all its matrix units. The algebra $T^{(j+1)}$
generated together with $T^{(j)}$ is countable since there are
countably many choices to make and each expression is finite.
In the union every element has an inner inverse. Every finite
subset lies in some $T^{(j)}$, so $T^{(j+1)}$ provides the required
unital matrix map for any smaller positive rational tolerance.
This proves \eqref{eq:matrixplaces} for every real tolerance.
Restrict both homomorphisms to the union. The inequality
\eqref{eq:spreadrank} persists for every remaining element,
and the chosen elements retain all comparisons with unchanged
$b_z,c_\gamma$. Thus the union can replace $T$.

For a sequence of these countable algebras the product $P$ in
\eqref{eq:stagelimit} has cardinality at most $2^{\aleph_0}$,
as do its subsets and quotients and the scalar extension
$k_0\otimes R$ (each element is a finite sum of pure tensors).
Consequently the pairs of finite lists of null elements and
units used in Subsection~\ref{c11:units}, even with an additional
integer index, have cardinality at most $\kappa$. This bounds
the index set of the limit, without requiring the collection
of measurable sets itself to have that cardinality.

\begin{theorem}\label{thm:stage}
Suppose the finite approximation just described
is available for every $F,\mathcal P,\epsilon$.
Then the three hypotheses of Theorem~\ref{thm:rankstate}
hold in an allowed enlargement of the category.
\end{theorem}

\subsection{The representation of the Boolean algebra and group}\label{c11:boolean}

\sectionopening{In this subsection, we form the rank limit $R$ of
\eqref{eq:stagelimit} from the approximations, with the simultaneous
annihilators of Lemma~\ref{c11:lem-erase} and the relation $\doteq$ of
Lemma~\ref{c11:lem-doteq}, and prove the first two hypotheses of
Theorem~\ref{thm:rankstate} (Proposition~\ref{c11:prop-boolean}).}

Exhaust $G$ by increasing finite sets $F_n$ containing $1$
and a countable dense family of measurable sets by increasing
finite lists $\mathcal P_n$ containing $\varnothing$. For each
$n\ge1$ take one approximation for these data with
$\epsilon_n=1/n$ and countable $T_n$. Form $P,N,R$ as in
\eqref{eq:stagelimit}. For each measurable $B$ choose
$B_n\in\mathcal P_n$ minimizing $\mu(B\triangle B_n)$.
Given $\delta>0$, some member of the dense family has distance
less than $\delta$ from $B$ and belongs to every sufficiently
late list. Hence $\mu(B\triangle B_n)\to0$ for each fixed $B$.
Let $a_{B,n}$ be the element selected for $B_n$ at level $n$
and put $a_B=(a_{B,n})\in P$. Write $t_\gamma=(t_{\gamma,n})$
and $c_\gamma=(c_{\gamma,n})$, using zero and the constant zero
function respectively when $\gamma\notin F_n$. Each fixed triple
$\gamma,\eta,\gamma\eta$ lies in $F_n$ on a common tail.
Write $b$ for the sequence of families $b_{n,z}$ and $[x]$
for that of $\Phi_n(x_n)b_{n,z}$.

\begin{lemma}\label{c11:lem-erase}
For $u_1,\ldots,u_s\in T_n$ there exists
$z\in T_n$ with
\begin{equation}\label{eq:erase}
       z u_j=0\quad(1\le j\le s),\qquad
                     r_n(1-z)\le\sum_j r_n(u_j).
\end{equation}
In particular any finite subset of $N$ has
a simultaneous left annihilator in $P$ whose
class in $R$ is $1$.
\end{lemma}
\begin{proof}
Put $z_0=1$. At step $j$ set $v=z_{j-1}u_j$, choose $w$
with $vwv=v$ by regularity, and put $z_j=(1-vw)z_{j-1}$.
Then $z_j u_j=v-vwv=0$ and every earlier zero is preserved
by left multiplication. Since $1-z_j=(1-z_{j-1})+vwz_{j-1}$,
\[
 r_n(1-z_j)\le r_n(1-z_{j-1})+r_n(v)
             \le r_n(1-z_{j-1})+r_n(u_j).
\]
Iteration gives \eqref{eq:erase} with $z=z_s$, including $s=0$.

For finite $S\subset N$ apply this construction at every $n$
to $(u_n)_{u\in S}$, obtaining $q_n$. Then $q=(q_n)$ satisfies
$qu=0$ in $P$ for every $u\in S$, and
\[
 0\le\lim_\omega r_n(1-q_n)
 \le\sum_{u\in S}\lim_\omega r_n(u_n)=0.
\]
Thus $q$ represents $1$ in $R$, and $q$ is one of the
annihilators allowed in \eqref{eq:same} below.
\end{proof}

For sequences of simple families of maps
$H_*\to Y_n$ write $u\doteq v$ if there is
a finite $S\subset N$ such that for every
$q\in P$ annihilating $S$ on the left,
\begin{equation}\label{eq:same}
 \lim_\omega\int_\Omega
       \operatorname{rk}\big(\Phi_n(q_n)
                         (u_{n,z}-v_{n,z})\big)\,d\mu(z)=0 .
\end{equation}

\begin{lemma}\label{c11:lem-doteq}
\begin{enumerate}[label=(\alph*)]
\item The relation $\doteq$ is an equivalence
relation, preserved by addition, by right
multiplication by any sequence of simple
operator-valued functions, by changing the
argument by a group element, and by left
multiplication by $\Phi(x)$, $x\in P$.
\item Suppose \eqref{eq:stageerror} holds on a tail with
bounds $\alpha_n$ for $r_n(y_n)$ and $\delta_n$ for the integral,
where both bounds tend to zero along $\omega$. Then $u\doteq v$.
\item If $[x]\doteq 1_B b$, then
\begin{equation}\label{eq:spreadlimit}
                         \lim_\omega r_n(x_n)\le\mu(B).
\end{equation}
In particular $[x]\doteq[x']$ implies
$x=x'$ in $R$.
\end{enumerate}
\end{lemma}
\begin{proof}
Denote the integral in \eqref{eq:same} by $D_n(q;u,v)$.
It lies in $[0,1]$ since the source has length one and $\mu$
is a probability measure.

\proofstep{Part (a)} For fixed $q$ these quantities are symmetric,
vanish on the diagonal and satisfy the triangle inequality by
rank subadditivity. Thus the empty list gives reflexivity, and
the union of the two defining lists works for transitivity and
addition, since any annihilator of the union kills both lists.
Right composition by the same simple family of endomorphisms
of $H_*$ can only decrease the rank pointwise. Pulling both
families back by $z\mapsto\gamma z$ leaves the integral unchanged
by measure invariance, since $\Phi_n(q_n)$ is independent of $z$.
For left composition use
\[
 D_n(q;\Phi(x)u,\Phi(x)v)=D_n(qx;u,v).
\]
If $S$ gives $u\doteq v$, then $xS$ is a finite subset of
the ideal $N$, and every $q$ killing $xS$ makes $qx$ kill $S$.
This proves the assertion with the new list $xS$.

\proofstep{Part (b)} Choose elements $y_n$ on the tail and
put $y_n=0$ elsewhere. The first bound gives $y=(y_n)\in N$.
For every $q$ with $qy=0$ we have $q_n=q_n(1-y_n)$, so on the tail
\[
 D_n(q;u,v)\le D_n(1-y;u,v)\le\delta_n
\]
by the rank inequality for left composition. Thus $\{y\}$ works.

\proofstep{Part (c)} For a list giving $[x]\doteq 1_B b$,
choose $q$ killing the list with $1-q\in N$ by
Lemma~\ref{c11:lem-erase}. Apply \eqref{eq:spreadrank} to $q_nx_n$.
Since $[qx]-1_B[q]=\Phi(q)([x]-1_B b)$ and $[q]$ has pointwise
rank at most one, we obtain
\[
 \begin{aligned}
 r_n(x_n)&\le r_n(1-q_n)+r_n(q_nx_n)\\
 &\le r_n(1-q_n)+\mu(B)+D_n(q;[x],1_B b)+\epsilon_n .
 \end{aligned}
\]
Taking the limit gives \eqref{eq:spreadlimit}. Here the rank
defect of $q_n$ is measured by $r_n$ alone. No estimate on
$\Phi_n(1-q_n)$ is needed. Finally $[x]\doteq[x']$ gives
$[x-x']\doteq0$ by additivity, so $B=\varnothing$ yields
$x-x'\in N$.
\end{proof}

\begin{proposition}\label{c11:prop-boolean}
We have $[a_B]\doteq 1_B b$ and, suppressing
level indices,
\begin{equation}\label{eq:movelimit}
    [t_\gamma]\doteq (b_{\gamma z}c_\gamma(z))_z,
                  \qquad
       [t_\gamma t_\eta]\doteq[t_{\gamma\eta}].
\end{equation}
The classes $e_B\in R$ of $a_B$ are Boolean
projections with $\operatorname{rk}e_B=\mu(B)$,
the classes $\rho(\gamma)$ of $t_\gamma$ form a
representation $\rho:G\to R^\times$, and
$e_{\gamma B}\rho(\gamma)=\rho(\gamma)e_B$. The
first two hypotheses of
Theorem~\ref{thm:rankstate} hold for $R$.
\end{proposition}
\begin{proof}
\proofstep{The relations} Keep the element $y_n$ for $B_n$
in \eqref{eq:stageerror}. After left composition by
$\Phi_n(1-y_n)$ the difference between $1_{B_n}b_n$ and
$1_B b_n$ vanishes off $B_n\triangle B$ and has rank at most
one everywhere. Thus the bounds in
Lemma~\ref{c11:lem-doteq}(b) are $\epsilon_n$ and
$\epsilon_n+\mu(B_n\triangle B)$, giving $[a_B]\doteq 1_B b$.
For fixed $\gamma,\eta$ the same lemma applies to
\eqref{eq:stagemove} and \eqref{eq:stageproduct} on the tail
containing $\gamma,\eta,\gamma\eta$, with both bounds equal
to $\epsilon_n$. This gives \eqref{eq:movelimit}.

\proofstep{Boolean projections} For measurable $B,C$,
Lemma~\ref{c11:lem-doteq}(a) gives
\[
 [a_Ba_C]=\Phi(a_B)[a_C]\doteq 1_C[a_B]
 \doteq 1_{B\cap C}b\doteq[a_{B\cap C}].
\]
Here multiplication by an indicator is right composition with
the corresponding scalar endomorphism of $H_*$. For disjoint
$B,C$ we also have $[a_B+a_C]\doteq(1_B+1_C)b=1_{B\cup C}b
\doteq[a_{B\cup C}]$. Since $[1]=b$ and $[0]=0$, part (c) of
the lemma gives $e_\Omega=1$, $e_\varnothing=0$,
$e_Be_C=e_{B\cap C}$ and additivity on disjoint sets.
Thus these are commuting idempotents with $e_{B^c}=1-e_B$.
By subadditivity and \eqref{eq:spreadlimit},
\[
 1=\operatorname{rk}(e_B+e_{B^c})
 \le\operatorname{rk}e_B+\operatorname{rk}e_{B^c}
 \le\mu(B)+\mu(B^c)=1 .
\]
Both individual upper bounds must therefore be equalities.

\proofstep{The representation} The second relation in
\eqref{eq:movelimit} and Lemma~\ref{c11:lem-doteq}(c) give
$\rho(\gamma)\rho(\eta)=\rho(\gamma\eta)$. Since $t_{1,n}=1$
for every $n$, taking the two orders of $\gamma,\gamma^{-1}$
gives a two-sided inverse in $R$.

\proofstep{Conjugation} Pull the comparison for $\gamma B$
back by $z\mapsto\gamma z$ and compose on the right by
$c_\gamma(z)$. Since $1_{\gamma B}(\gamma z)=1_B(z)$, this gives
the second comparison in the first line below.
\[
 \begin{aligned}
 [a_{\gamma B}t_\gamma]_z
 &\doteq\Phi(a_{\gamma B})b_{\gamma z}c_\gamma(z)
 \doteq 1_B(z)b_{\gamma z}c_\gamma(z),\\
 [t_\gamma a_B]_z
 &\doteq 1_B(z)[t_\gamma]_z
 \doteq 1_B(z)b_{\gamma z}c_\gamma(z).
 \end{aligned}
\]
The first comparison on each line uses left composition, and
the last one on the second line uses right composition by the
indicator. Hence $e_{\gamma B}\rho(\gamma)=\rho(\gamma)e_B$
by Lemma~\ref{c11:lem-doteq}(c), without any inverse for
$c_\gamma(z)$. Together with completeness and the rank preserving
embedding into $\operatorname{End}(H_\omega)$ constructed after
\eqref{eq:stagelimit}, this proves the first action hypothesis
of Theorem~\ref{thm:rankstate}. The second follows from
Proposition~\ref{prop:stagelimitrow}, since each $T_n$ satisfies
\eqref{eq:matrixplaces}.
\end{proof}

\subsection{The test on units}\label{c11:units}

\sectionopening{In this subsection, we construct the map
$\alpha:C\to D$ of the third hypothesis of Theorem~\ref{thm:rankstate}
(Proposition~\ref{c11:prop-alpha}), with a further ultrafilter index in
\eqref{eq:meanring} to handle arbitrary changes of representative and
Lemma~\ref{lem:manyrows} for the single linear test, and complete the
proof of Theorem~\ref{thm:stage}.}

Let $\mathcal U_C$ denote the units of $C=k_0\otimes_{\mathbf F_p}R$.
Write $\pi:P\to R$ for the quotient map and take tensors over
$\mathbf F_p$. For $h\in\mathcal U_C$ the finitely many scalars
in tensor expressions for $h,h^{-1}$ generate a finite subfield
$K_h\subset k_0$ since they are algebraic over $\mathbf F_p$.
The map $K_h\otimes R\to C$ is injective, as one sees by extending
a basis of $K_h$ to a basis of $k_0$. Thus the two elements are
already inverse over $K_h$. Lift their coefficients through $\pi$
to obtain $X_h,Y_h\in K_h\otimes P$ mapping to $h,h^{-1}$
respectively. Fix these lifts before choosing any multipliers.

Let $J$ consist of pairs $l=(S,L)$ of finite subsets $S\subset N$,
$L\subset\mathcal U_C$, ordered by inclusion in both entries.
Finite intersections of tails contain the tail of the componentwise
union. Extend the resulting proper filter to a maximal proper
filter $\mathcal W$ by Zorn's lemma, since a nonempty chain has
its union as an upper bound. This is an ultrafilter, for any set
outside it must be disjoint from some member or it could be
adjoined. On $J\times\mathbf N$ put
\[
 A\in\mathcal V\quad\Longleftrightarrow\quad
 \{l\in J:\{n:(l,n)\in A\}\in\omega\}\in\mathcal W .
\]
The condition $\{n:(l,n)\in A\}\in\omega$ respects intersections
and complements in $A$, so $\mathcal V$ is an ultrafilter. It contains all tails in $n$,
which decrease to the empty set. For a property to hold on a
member of $\mathcal V$, it suffices that for every $l$ on a tail
in $J$ it hold on a member of $\omega$ depending on $l$.
The countable product $P$ of countable sets has cardinality at most
$2^{\aleph_0}$, as do $R$ and $C$ by countability of $k_0$ and
finiteness of tensor expressions. Thus $|J\times\mathbf N|\le
2^{\aleph_0}\le\kappa$.

In applying
\eqref{eq:meanring} use the category enlarged
along $\omega$ as in \eqref{eq:stagelimit},
and embed the operators of the finite levels in its operator
ring by constant families. Only the endomorphisms
of $H_*$ enter this limit. The lengths of the
objects $Y_n$ need no common bound.

\begin{proposition}\label{c11:prop-alpha}
There is an $\mathbf F_p$-linear map $R\to D_0$
whose $k_0$-linear extension $\alpha:C\to D$
sends units to units and satisfies
\eqref{eq:optest} with
$d_\eta=[(c_{\eta^{-1},n})_{l,n}]$.
\end{proposition}
\begin{proof}
\proofstep{The multipliers $q_l$ and $u_l$}
Fix $l=(S,L)$. Lemma~\ref{c11:lem-erase} gives $q_l\in P$
with $q_l S=0$ and $\pi(q_l)=1$. Write $x$ for $1\otimes x$
when inserting elements of $P$ into a scalar extension.
For each $h\in L$ expand in an $\mathbf F_p$-basis $(b_{hi})_i$
of $K_h$ as follows.
\[
 Y_h q_l X_h-1=\sum_i b_{hi}\otimes w_{hi}.
\]
Applying $1\otimes\pi$ gives $h^{-1}h-1=0$, so all
$w_{hi}\in N$ by uniqueness of coordinates. Apply
Lemma~\ref{c11:lem-erase} again to the finitely many $w_{hi}$
to obtain a single $u_l\in P$
with $\pi(u_l)=1$ and $u_l w_{hi}=0$ for every $h,i$.
Left multiplication of the expansion now gives the exact identity
\begin{equation}\label{eq:liftidentity}
 (u_lY_h)(q_l X_h)=1\otimes u_l
 \qquad\text{in }K_h\otimes P\quad(h\in L).
\end{equation}
It holds at every coordinate, without interchanging any factors
in $P$ or requiring the lifts to be units.

\proofstep{The tests} Fix $l,n$. The space
$\mathcal M_n=\operatorname{Hom}_{\mathcal A}(Y_n,H_*)$ is a left
$\mathfrak E$-module by postcomposition. For $h\in L$ and each
value $b$ of $b_{n,z}$ put
\[
 A_h=\Phi_n((q_l X_h)_n),\qquad
 B_h=\Phi_n((u_l Y_h)_n),\qquad
 L_{h,b}(g)=(1\otimes g)A_h(1\otimes b)
                        \in K_h\otimes\mathfrak E .
\]
Here we extend $\Phi_n$ and composition by scalars to $K_h$,
without choosing a central copy of $K_h$ in $\mathfrak E$.
Associativity gives $L_{h,b}(eg)=(1\otimes e)L_{h,b}(g)$ for
$e\in\mathfrak E$, and the test is additive. Its $K_h$-linear
extension to $K_h\otimes\mathcal M_n$ therefore has image the
$K_h$-span of its values on $\mathcal M_n$.

Put $f_b=\Phi_n(u_{l,n})b$. As in Subsection~\ref{c11:twoactions},
split its kernel and image to choose $g_b:Y_n\to H_*$ such that
$g_b f_b$ projects onto a complement of its kernel in $H_*$.
By \eqref{eq:liftidentity}, $B_h A_h=1\otimes\Phi_n(u_{l,n})$.
Thus the extended test at $(1\otimes g_b)B_h$ gives
\[
 (1\otimes g_b)B_h A_h(1\otimes b)=1\otimes g_b f_b .
\]
Its coefficient distance to the unit $1$ equals
$\operatorname{rk}(1-g_b f_b)=1-\operatorname{rk}f_b$,
since extracting coefficients of $1\otimes(1-g_b f_b)$ gives
prime-field multiples of $1-g_b f_b$, including the map itself.

The rank on $\mathfrak E$ satisfies \eqref{eq:matrixplaces}
by Subsection~\ref{c11:shift}. Apply Lemma~\ref{lem:manyrows}
once with error $\epsilon_n$ to the finite set of pairs $(h,b)$.
It gives one $g_{l,n}\in\mathcal M_n$ and units $V_{h,b}$ in
$K_h\otimes\mathfrak E$ satisfying
\[
 |L_{h,b}(g_{l,n})-V_{h,b}|_{K_h,\mathfrak E}
 \le 1-\operatorname{rk}f_b+\epsilon_n .
\]
Set $U_{lh,n}(z)=V_{h,b_{n,z}}$. Both this function and its
pointwise inverse are simple on the partition for $b_{n,z}$.
Integrating the pointwise bound gives at most
$1+\epsilon_n-\int_\Omega\operatorname{rk}f_{b_{n,z}}\,d\mu(z)$.
By \eqref{eq:spreadrank} with $x=u_{l,n}$ the integral is at
least $r_n(u_{l,n})-\epsilon_n$. Hence
\begin{equation}\label{eq:stageunit}
\begin{aligned}
  \int_\Omega
      \big|g_{l,n}\Phi_n((q_l X_h)_n)b_{n,z}
                -U_{lh,n}(z)\big|_{K_h,\mathfrak E}\,d\mu(z)
           \ \le\ 1-r_n(u_{l,n})+2\epsilon_n .
\end{aligned}
\end{equation}
For each fixed $l$ we have
$0\le 1-r_n(u_{l,n})\le r_n(1-u_{l,n})\to_\omega 0$
since $\pi(u_l)=1$. Thus for fixed $h$ the bound tends to zero
along $\omega$ for every $l$ on the tail $h\in L$.
No uniform rate in $l$ is required.

\proofstep{Descent of the map}
Let $j:\mathfrak E\to\operatorname{End}(H_\omega)$ be the unital
embedding by constant families. It preserves rank by the constant
case of Lemma~\ref{lem:boundeddiagrams}. Write
\[
 A=\prod_{(l,n)\in J\times\mathbf N}\operatorname{Simple}
      (\Omega,\mathfrak E),\qquad
 \theta:A\longrightarrow D_0
\]
for the product algebra and the unital homomorphism given by
applying $j$ pointwise and passing to \eqref{eq:meanring}. Define
$\beta:P\to A$ by
\[
 \beta(x)_{l,n}(z)=g_{l,n}\Phi_n(q_{l,n}x_n)b_{n,z}.
\]
The functions are simple and $\beta$ is $\mathbf F_p$-linear
since the same $g_{l,n}$ and $q_l$ are used for every $x$.
If $x\in N$, then for all $l=(S,L)$ with $x\in S$ we have
$q_l x=0$. Hence $\beta(x)_{l,n}$ vanishes for every $n$ on
this outer tail, giving $\theta\beta(x)=0$. Thus
$\alpha_0(\pi x)=\theta\beta(x)$ defines a linear map $R\to D_0$.
Put $\alpha=\operatorname{id}_{k_0}\otimes\alpha_0$.

\proofstep{Preservation of units}
Fix $h\in\mathcal U_C$ and put $K=K_h$. The natural map
\[
 K\otimes A\longrightarrow
 \prod_{l,n}\operatorname{Simple}(\Omega,K\otimes\mathfrak E)
\]
is a unital algebra isomorphism. Indeed, in a fixed finite
$\mathbf F_p$-basis $(b_i)$ of $K$, each family on the right
has unique coefficient families in $A$ by pointwise extraction,
which preserves simplicity. Their finite expansion is the inverse
map, and multiplication agrees on simple tensors.
Under this identification let $U$ have entries $U_{lh,n}$
when $h\in L$ and $1$ otherwise. The pointwise inverses are simple
and give an inverse in $K\otimes A$.

Write $(\operatorname{id}_K\otimes\beta)(X_h)-U=\sum_i b_i\otimes E_i$.
By expanding $X_h$ in the same basis, the first term on the left
at $(l,n,z)$ is exactly $g_{l,n}\Phi_n((q_l X_h)_n)b_{n,z}$.
Each dual basis functional is one of the maps $\lambda$ in the
definition of $|\cdot|_{K,\mathfrak E}$. Consequently \eqref{eq:stageunit} gives, for $h\in L$,
\[
 \int_\Omega\operatorname{rk} E_{i,l,n}(z)\,d\mu(z)
 \le 1-r_n(u_{l,n})+2\epsilon_n .
\]
The inner limit is zero for every such $l$, so $\theta(E_i)=0$
for each $i$. Applying $\operatorname{id}_K\otimes\theta$ and
then extending coefficients to $k_0$ identifies $\alpha(h)$
with the image of $U$, since $X_h$ lifts $h$. The same unital
algebra maps send $U^{-1}$ to a two-sided inverse of $\alpha(h)$.
This argument uses only linearity of $\beta$.

\proofstep{The identities \eqref{eq:optest}}
For a sequence $u$ of simple families $H_*\to Y_n$ define
\[
 T(u)_{l,n}(z)=g_{l,n}\Phi_n(q_{l,n})u_{n,z},\qquad
 \Lambda(u)=\theta(T(u)).
\]
Thus $T([x])=\beta(x)$ for $x\in P$. If $u\doteq v$ with
defining list $S_0$, then for every $l=(S,L)$ with $S_0\subseteq S$
we have $q_l S_0=0$. For each such fixed $l$,
\[
 \int_\Omega\operatorname{rk}\big(T(u)_{l,n}(z)-T(v)_{l,n}(z)\big)
 \,d\mu(z)\le D_n(q_l;u,v)\longrightarrow_\omega 0
\]
by the rank inequality for postcomposition and \eqref{eq:same}.
Taking the outer limit gives $\Lambda(u)=\Lambda(v)$.

Fix $x\in P$ and write $r=\pi x$. Left composition by $\Phi(x)$
in Proposition~\ref{c11:prop-boolean} gives
\[
 [xa_B]\doteq 1_B[x],\qquad
 [xt_\gamma]\doteq
 \big([x]_{n,\gamma z}c_{\gamma,n}(z)\big)_{n,z}
\]
by Lemma~\ref{c11:lem-doteq}(a). Applying $T$ to the two
right sides gives, respectively,
\[
 1_B(z)\beta(x)_{l,n}(z),\qquad
 \beta(x)_{l,n}(\gamma z)c_{\gamma,n}(z),
\]
since $g_{l,n},q_{l,n},x_n$ are independent of $z$.
The pullback $m_{\gamma^{-1}}$ evaluates at $\gamma z$, and
$j$ preserves the order of composition. Passing to $D_0$ gives
\[
 \alpha_0(r e_B)=p_B\alpha_0(r),\qquad
 \alpha_0(r\rho(\gamma))=
 m_{\gamma^{-1}}(\alpha_0(r))\,\theta((c_{\gamma,n})_{l,n}).
\]
Set $\gamma=\eta^{-1}$ and use
$\rho(\eta^{-1})=\rho(\eta)^{-1}$. Both sides are linear in
$r$ and their $k_0$-linear extensions give \eqref{eq:optest}
on $C$ with $d_\eta=\theta((c_{\eta^{-1},n})_{l,n})$.
No inverse of a finite level multiplier has been used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stage}]
Under the finite approximation hypothesis, choose the
approximations $T_n$ of Subsection~\ref{c11:boolean}. Proposition~\ref{c11:prop-boolean}
gives the first two action hypotheses in the enlargement along
$\omega$. For that same $R$ and that same enlargement,
Proposition~\ref{c11:prop-alpha} gives the third hypothesis
using the allowed index set $J\times\mathbf N$ and $\mathcal V$.
This establishes the three action hypotheses of
Subsection~\ref{c11:actiondata}. The geometry and
\eqref{eq:nearformal} remain separate assumptions when applying
Theorem~\ref{thm:rankstate}.
\end{proof}

\section{Gluing maps from subspaces on measurable cells}
\label{sec:gluestage}

\sectionopening{In this section, we construct both representations of
Section~\ref{sec:stage} from an estimate for intersections of subspaces
(Subsection~\ref{c11:families}, Theorem~\ref{thm:gluestage}). A geometric
sequence of thresholds divides the space into quotients
(Subsection~\ref{c11:grid}). Maps on different cells need not agree on the
relations defining a quotient; we bound the images of those relations and,
separately, the loss in the composition of two maps
(Subsection~\ref{c11:glue}). The tools are the maximizers of
Subsection~\ref{c11:max}; the hypotheses \eqref{eq:psigain},
\eqref{eq:psimove} are produced in Section~\ref{sec:logtests}.}

\subsection{Maximization on the subspace lattice}\label{c11:max}

\sectionopening{In this subsection, we introduce the maxima $P_f$, the
greatest maximizers $M_f$ and the functional $\mathcal G$ of
\eqref{eq:gibbs} (Lemma~\ref{c11:lem-Pf}), and prove two comparison
properties (Lemma~\ref{c11:lem-twocons}). They are used in
Subsections~\ref{c11:grid}--\ref{c11:glue} and in
Section~\ref{sec:mixflags}.}

Continue with the category $\mathcal A$ of
Section~\ref{sec:stage}. For this argument let
$dU$ denote the length of a subobject $U$ of
a fixed object $V$. We consider functions
\[
                    f(Z)=\sum_i a_i\, d(U_i\cap Z),
                              \qquad a_i\ge0
\]
with finitely many terms. Put $A=\sum_i a_i$. For $Z\subseteq Z'$
the natural map $(U_i\cap Z')/(U_i\cap Z)\to Z'/Z$ is monic,
so $0\le f(Z')-f(Z)\le A(dZ'-dZ)$. Passing through $Z\cap Z'$
for arbitrary $Z,Z'$ gives
\[
 |f(Z)-f(Z')|\le A\,d_1(Z,Z'),\qquad
 d_1(Z,Z')=d(Z+Z')-d(Z\cap Z').
\]
Also $(U_i\cap Z)+(U_i\cap Z')\subseteq U_i\cap(Z+Z')$,
and the intersection of the two summands is $U_i\cap(Z\cap Z')$.
By additivity of length and nonnegativity of the weights,
\[
 f(Z)+f(Z')\le f(Z+Z')+f(Z\cap Z').
\]
For $t\ge0$ put
\[
        P_f(t)=\max_{Z\subset V}(f(Z)-t\,dZ),
              \qquad M_f(t)=\text{the greatest maximizer},
\]
and
\begin{equation}\label{eq:gibbs}
    \mathcal G(f)=\int_{\mathbf R}
       \big(P_f(e^s)-1_{\{s\le0\}} f(V)\big)\,ds .
\end{equation}

\begin{lemma}\label{c11:lem-Pf}
\begin{enumerate}[label=(\alph*)]
\item $P_f(t)$ and $M_f(t)$ exist, $M_f(t)$
decreases with $t$, and $M_f(t)=0$ for
$t>\sum_ia_i$.
\item The integral in \eqref{eq:gibbs} converges
absolutely.
\item Write $m_f(t)=d(M_f(t))$ for the length of the greatest
maximizer. Then $P_f(a)=\int_a^\infty m_f(t)\,dt$ for $a\ge0$.
In particular,
\begin{equation}\label{eq:maxmass}
 \int_0^\infty m_f(t)\,dt
 =\int_{\mathbf R} e^s m_f(e^s)\,ds=f(V).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Part (a)} By the image description in
Lemma~\ref{c06b:lem-abelian}, subobjects of $V$ identify with
members $Z$ of the ambient family satisfying $Z\cap V=Z$.
Indeed each monomorphism is isomorphic over $V$ to its image
inclusion, and every such inclusion has graph in the family.
This condition is closed by Lemma~\ref{c05:lem-d1}, so the
subobject space is complete for $d_1$ by the completeness
assumed in Proposition~\ref{prop:fieldlimits}. The length is
$1$-Lipschitz since $dZ=d_1(Z,0)$.

Fix $t\ge0$. The continuous function $H(Z)=f(Z)-t\,dZ$
is supermodular since length is modular. Set $s=\sup H$, finite
since $0\le s\le f(V)$, and write $\Delta(Z)=s-H(Z)$. Then
\[
 \Delta(X+Y)\le\Delta(X)+\Delta(Y)-\Delta(X\cap Y)
              \le\Delta(X)+\Delta(Y).
\]
For $\epsilon>0$ put $D(\epsilon)=\sup\{dZ:\Delta(Z)\le\epsilon\}$.
These sets are nonempty and $D(\epsilon)$ decreases to a limit
$D_*$ as $\epsilon\downarrow0$. Choose $Z_n$ with
$\Delta(Z_n)\le 1/n$ and $dZ_n\ge D(1/n)-1/n$. Then
$dZ_n\to D_*$ and
\[
 d_1(Z_n,Z_m)=2d(Z_n+Z_m)-dZ_n-dZ_m
 \le 2D(1/n+1/m)-dZ_n-dZ_m\longrightarrow0 .
\]
The limit $Z_*$ has $\Delta(Z_*)=0$ and $dZ_*=D_*$.
For any maximizer $Y$ the sum $Z_*+Y$ also maximizes,
so its length is at most every $D(\epsilon)$, hence at most
$dZ_*$. Strict increase gives $Y\subseteq Z_*$.

For $u>t$ write $X=M_f(t)$ and $Y=M_f(u)$. Comparing $X$ with
$X+Y$ at $t$ and $Y$ with $X\cap Y$ at $u$ gives
\[
 0\ge f(X+Y)+f(X\cap Y)-f(X)-f(Y)
       +(u-t)\big(dY-d(X\cap Y)\big)\ge0.
\]
Thus $Y\subseteq X$. Finally $f(Z)\le A\,dZ$, so for $t>A$
only $Z=0$ can maximize.

\proofstep{Part (b)} The maximum is decreasing in the weak
sense since each competing function of $t$ is. In particular
$P_f$ is measurable. Taking $Z=0$ and $Z=V$ and using monotonicity
of $f$ gives
\[
 \max\{0,f(V)-t\,dV\}\le P_f(t)\le f(V).
\]
Also $P_f(t)=0$ for $t\ge A$ since $f(Z)\le A\,dZ$.
At $t=A$ the greatest maximizer may still be nonzero, for
example when $f(Z)=A\,dZ$ and $V\ne0$.
On $s\le0$ the absolute value of the integrand in \eqref{eq:gibbs}
is at most $e^s dV$. On $s>0$ it is bounded by $f(V)$ and
vanishes for $s\ge\log(1+A)$. This proves absolute convergence
also when $A=0$.

\proofstep{Part (c)} For $0\le t<t'$ taking $Z=M_f(t')$ in $P_f(t)$
and $Z=M_f(t)$ in $P_f(t')$ gives
\[
  (t'-t)m_f(t')\le P_f(t)-P_f(t')\le(t'-t)m_f(t).
\]
Fix $a\ge0$ and $B>\max\{a,A\}$. Summing over a partition of
$[a,B]$ places $P_f(a)-P_f(B)$ between the lower and upper
sums of the decreasing function $m_f$. For mesh $\delta$ their
difference is at most $\delta(m_f(a)-m_f(B))\le\delta\,dV$.
Letting $\delta$ tend to zero proves the integral formula since
$P_f(B)=0$ and $m_f$ vanishes beyond $B$. At $a=0$ we have
$P_f(0)=f(V)$. Finally for $0<r<B$ substitute $t=e^s$ on
$[r,B]$. The omitted integral on $[0,r]$ is at most $r\,dV$,
so sending $r$ to zero gives the logarithmic form of
\eqref{eq:maxmass}.
\end{proof}

\begin{lemma}\label{c11:lem-twocons}
Fix $t\ge0$.
\begin{enumerate}[label=(\alph*)]
\item Let $f,\tilde f$ be of the preceding form.
If $g:V\to V$ is a monomorphism and
\[
      f(Y)-f(X)\le\tilde f(gY)-\tilde f(gX)
                                    \qquad(X\subseteq Y\subseteq V),
\]
then $gM_f(t)\subseteq M_{\tilde f}(t)$.
\item If $f=\sum_A f_A$ is a finite sum of functions of the
preceding form and $\sigma_A\subseteq M_{f_A}(t)$, then
\begin{equation}\label{eq:overlapgain}
 P_f(t)-\sum_A P_{f_A}(t)\ \ge\
           t\left(\sum_A d\sigma_A
                              -d\left(\sum_A\sigma_A\right)\right).
\end{equation}
In particular
$\mathcal G(f)-\sum_A\mathcal G(f_A)\ge0$.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Part (a)} Put $Y=M_f(t)$, $W=M_{\tilde f}(t)$
and $X=Y\cap g^{-1}W$. By injectivity $gX=gY\cap W$
and $g$ preserves the lengths of $X,Y$. Hence
\[
 \begin{aligned}
 \tilde f(W+gY)-\tilde f(W)
 &\ge\tilde f(gY)-\tilde f(gX)\ge f(Y)-f(X)\\
 &\ge t(dY-dX)=t\big(d(W+gY)-dW\big).
 \end{aligned}
\]
The first inequality is supermodularity, the last uses the
optimality of $Y$, and the equality is modularity of length.
Thus $W+gY$ attains at least the objective value of $W$.
Since $W$ is the greatest maximizer, $W+gY=W$.

\proofstep{Part (b)} Write $Z_A=M_{f_A}(t)$ and $Z=\sum_A Z_A$.
Taking $Z$ in $P_f(t)$ yields
\[
 P_f(t)-\sum_A P_{f_A}(t)
 \ge \sum_A\big(f_A(Z)-f_A(Z_A)\big)
       +t\left(\sum_A dZ_A-dZ\right).
\]
The first sum is nonnegative by monotonicity. For any family
$E=(E_A)$ let $K(E)$ be the kernel of the summation map
$\bigoplus_A E_A\to V$. Its image is $\sum_A E_A$, whence
$dK(E)=\sum_A dE_A-d(\sum_A E_A)$. The direct sum of the
inclusions $\sigma_A\hookrightarrow Z_A$ is monic and commutes
with summation, inducing a monomorphism
$K((\sigma_A)_A)\hookrightarrow K((Z_A)_A)$. Since $t\ge0$
this proves \eqref{eq:overlapgain}. At $t=0$ both sides vanish
by $P_f(0)=f(V)=\sum_A f_A(V)$.

Finally set $I_f(s)=P_f(e^s)-1_{\{s\le0\}}f(V)$.
The subtraction terms cancel pointwise, so
\[
 I_f(s)-\sum_A I_{f_A}(s)
 =P_f(e^s)-\sum_A P_{f_A}(e^s)\ge0.
\]
The functions on the left are absolutely integrable by
Lemma~\ref{c11:lem-Pf}(b). Integrating this finite difference
gives the claimed inequality for $\mathcal G$.
\end{proof}

\subsection{The finite families to be glued}\label{c11:families}

\sectionopening{In this subsection, we state the hypotheses
\eqref{eq:psigain} and \eqref{eq:psimove} on two simple families of
subspaces and the gluing theorem, Theorem~\ref{thm:gluestage}, proved in
Subsections~\ref{c11:grid}--\ref{c11:reps}.}

Fix $F,\mathcal P$ as in Section~\ref{sec:stage}.
Let $P$ be a finite measurable partition refining
the sets of $\mathcal P$, and denote by $Pz$
the cell of $z$. Suppose we have $m>0$, an
object $V$, a finite index set $J$, and two
simple families of subspaces
$\psi'_{zj}\subseteq\psi_{zj}\subseteq V$,
$j\in J$. For each cell $A$ put
\[
 f_A(Z)=\int_A\sum_{j\in J}d(\psi_{zj}\cap Z)\,d\mu(z),
              \quad f=\sum_A f_A,
\]
and form $f'_A,f'$ likewise using $\psi'$.
For a common finite partition $\mathcal Q$ on whose cells $D$
the families have constant values $U_{Dj},U'_{Dj}$, we have
\[
 f_A(Z)=\sum_{D\in\mathcal Q}\sum_{j\in J}
           \mu(A\cap D)\,d(U_{Dj}\cap Z)
\]
and likewise for $f'_A$. Thus Lemma~\ref{c11:lem-Pf} applies
with nonnegative weights. The cells of $P$ retain their original
measure, so summing over $A$ gives the integral over $\Omega$.
In particular $f_A=f'_A=0$ for a null cell.
For $\delta>0$ require
\begin{equation}\label{eq:psigain}
\begin{gathered}
          \sum_j d\psi_{zj}\le m\quad(z\in\Omega),
                 \qquad f'(V)\ge (1-\delta)m,\\
              \mathcal G(f)-\sum_A\mathcal G(f_A)
                                                  \le\delta m .
\end{gathered}
\end{equation}
Since $\mu(\Omega)=1$, integrating the pointwise bound and
using $\psi'_{zj}\subseteq\psi_{zj}$ gives
\[
 (1-\delta)m\le f'(V)\le f(V)\le m,\qquad
 0\le f(V)-f'(V)\le\delta m .
\]
Finally suppose for each $\gamma\in F$ and cell
$A$ there is an injective map $g_{\gamma,A}:V\to V$
in the category, with $g_{1,A}=1$. Require
\begin{equation}\label{eq:psimove}
\begin{gathered}
     g_{\gamma,Pz}\psi'_{zj}\subseteq\psi_{\gamma z,j},
          \qquad \gamma\in F,\\
   g_{\gamma,P(\eta z)}g_{\eta,Pz}=g_{\gamma\eta,Pz}
       \quad\text{on }\psi'_{zj}
                    \qquad(\gamma,\eta,\gamma\eta\in F).
\end{gathered}
\end{equation}
These conditions hold for all $z\in\Omega$, $j\in J$.

\begin{theorem}\label{thm:gluestage}
Let $0<a\le1/6$, $\delta\le a$,
$3\delta\le a\log(1+a)$. The data just specified
give an approximation of Section~\ref{sec:stage}
for the same $F,\mathcal P$ with error $6a$.
\end{theorem}

\subsection{A grid of quotients}\label{c11:grid}

\sectionopening{In this subsection, we prove the containments
\eqref{eq:slopecontain} and the excess bound \eqref{eq:slopeexcess}, and
choose a geometric grid of thresholds $t_i$ with small total excess
\eqref{eq:slopegrid}, using Lemmas~\ref{c11:lem-Pf}
and~\ref{c11:lem-twocons}.}

Use
\[
              R(t)=M_f(t),\qquad S_A(t)=M_{f'_A}(t).
\]
We have
\begin{equation}\label{eq:slopecontain}
       g_{\gamma,A}S_A(t)\subseteq R(t),
            \qquad S_A(t)\subseteq M_{f_A}(t) .
\end{equation}
Fix $\gamma\in F$, a cell $A$ and $X\subseteq Y\subseteq V$.
Write $g=g_{\gamma,A}$. For $z\in A$ and $j\in J$ the first
condition of \eqref{eq:psimove} induces a monomorphism
\[
 \frac{\psi'_{zj}\cap Y}{\psi'_{zj}\cap X}
 \longrightarrow
 \frac{\psi_{\gamma z,j}\cap gY}{\psi_{\gamma z,j}\cap gX}.
\]
Indeed the preimage of the target denominator inside
$\psi'_{zj}\cap Y$ is exactly $\psi'_{zj}\cap X$ by injectivity
of $g$. Define the nonnegative simple function
\[
 H(w)=\sum_j\big(d(\psi_{wj}\cap gY)-d(\psi_{wj}\cap gX)\big).
\]
Taking lengths, summing and using measure invariance gives
\[
 f'_A(Y)-f'_A(X)\le\int_A H(\gamma z)\,d\mu(z)
 =\int_{\gamma A}H(w)\,d\mu(w)
 \le f(gY)-f(gX).
\]
The last bound uses the integral over all of $\Omega$, so
$\gamma A$ may meet several cells. Lemma~\ref{c11:lem-twocons}(a)
gives the first containment. For $\gamma=1$ we have $g=1$
and the integral over $A$ itself equals $f_A(Y)-f_A(X)$.
Using this sharper bound in the same lemma gives the second
containment. Both hold for $t\ge0$, even on null cells where
$S_A(t)=0$ for $t>0$ and $S_A(0)=V$.
In particular
$S_A(t)\subseteq R(t)$ by $\gamma=1$.

Write $\lambda=1+a$ and for $t>0$ put
\[
     \Delta(t)=
       \sum_A dS_A(t)-d\left(\sum_A S_A(t)\right)
             +dR(\lambda t)-\sum_A dS_A(\lambda t).
\]
\proofstep{The kernel at adjacent thresholds}
Write $W=\sum_A S_A(t)$ and $R'=R(\lambda t)$.
By \eqref{eq:slopecontain} and monotonicity, summation induces
\[
 \tau_t:\bigoplus_A S_A(t)/S_A(\lambda t)
              \longrightarrow R(t)/R',
 \qquad (v_A)_A\longmapsto\sum_A v_A\bmod R' .
\]
Indeed $S_A(t)\subseteq R(t)$ and
$S_A(\lambda t)\subseteq S_A(t)\cap R'$.
The image is $(W+R')/R'$, of length $dW-d(W\cap R')$.
Subtracting this length from the length of the source gives
the exact decomposition
\[
 \Delta(t)=d(\ker\tau_t)+d\big(R'/(W\cap R')\big).
\]
In particular $\Delta(t)\ge0$. The direct sum of the subobjects
$(S_A(t)\cap R')/S_A(\lambda t)$ lies in $\ker\tau_t$ since
each summand separately maps to zero. Taking lengths yields
\begin{equation}\label{eq:slopeexcess}
 \sum_A\big(d(S_A(t)\cap R(\lambda t))-dS_A(\lambda t)\big)
                                      \le\Delta(t).
\end{equation}

\proofstep{The integrated bound}
All lengths defining $\Delta$ are measurable, since the families
$S_A(t)$, their sum and $R(t)$ decrease with $t$. Put
\[
 O(t)=\sum_A dS_A(t)-d\Big(\sum_A S_A(t)\Big),\qquad
 B(t)=dR(t)-\sum_A dS_A(t).
\]
The inclusion $S_A(t)\subseteq M_{f_A}(t)$ in
\eqref{eq:slopecontain} permits $\sigma_A=S_A(t)$ in
\eqref{eq:overlapgain}. Hence
\[
 0\le tO(t)\le P_f(t)-\sum_A P_{f_A}(t),
\]
where the lower bound follows from the summation kernel.
At $t=e^s$ the upper bound has integral
$\mathcal G(f)-\sum_A\mathcal G(f_A)$ by the cancellation in
Lemma~\ref{c11:lem-twocons}(b). We need no sign condition
on $B$. By \eqref{eq:maxmass} each term in $e^s B(e^s)$ is
absolutely integrable, and translating $s$ by $\log\lambda$ gives
\[
 \int_{\mathbf R}\lambda e^s B(\lambda e^s)\,ds
 =f(V)-\sum_A f'_A(V)=f(V)-f'(V).
\]
Thus $\Delta(t)=O(t)+B(\lambda t)$ gives, by \eqref{eq:psigain},
\begin{align*}
 \int_{\mathbf R}\lambda e^s\Delta(e^s)\,ds
 &\le\lambda\left(\mathcal G(f)-\sum_A\mathcal G(f_A)\right)
                                    +f(V)-f'(V)\\
 &\le(2+a)\delta m\le3\delta m .
\end{align*}

\proofstep{Choosing the grid}
Put $h=\log\lambda>0$. First choose $s_*$ so negative that
$e^{s_*+h}|P|dV\le am$. Next choose an integer $n\ge1$ with
$R(e^{s_*+nh})=0$, possible by Lemma~\ref{c11:lem-Pf}(a).
For every $s\in I=(s_*,s_*+h]$ the thresholds $t_i=e^{s+ih}$
satisfy $t_0\le e^{s_*+h}$ and $t_n\ge e^{s_*+nh}$.
Thus the first two conditions below hold throughout $I$, since
$R$ is decreasing. We claim that for some $s\in I$ we have
\begin{equation}\label{eq:slopegrid}
  t_0|P|dV\le am,\qquad R(t_n)=0,\qquad
     \sum_{i=0}^{n-1}t_{i+1}\Delta(t_i)\le am .
\end{equation}
Indeed let $E(u)=\lambda e^u\Delta(e^u)$. Since
$t_{i+1}=\lambda t_i$, the summand is $E(s+ih)$.
The translates $I+ih$ for $0\le i<n$ partition
$(s_*,s_*+nh]$, so
\[
 \int_I\sum_{i=0}^{n-1} E(s+ih)\,ds
 =\int_{s_*}^{s_*+nh} E(u)\,du
 \le (2+a)\delta m < 3\delta m\le ham .
\]
Here we used nonnegativity of $E$, $\delta m>0$, $a\le1/6$
and the hypothesis $3\delta\le a\log(1+a)$. Since $I$ has
length $h$, the sum is below $am$ on a set of positive measure.
Fix one such $s$.

Use $R_i=R(t_i)$, $S_{iA}=S_A(t_i)$, $\Delta_i=\Delta(t_i)$,
$Q_i=R_i/R_{i+1}$ and $q_i:R_i\to Q_i$ for
the quotient. All sums over $i$ below use
$0\le i<n$ unless stated otherwise. Set
\[
                  w_i=t_{i+1},\qquad Z_*=\sum_i w_i dQ_i .
\]

The weights $w_i$ need not be commensurable, since
Lemma~\ref{c06:lem-scale} allows every positive real scale in
the representation constructed in Subsection~\ref{c11:reps}.

\subsection{Dimensions retained on the quotients}\label{c11:quot}

\sectionopening{In this subsection, we prove the bounds
\eqref{eq:quotmass}--\eqref{eq:quotboth} for the images $\beta_{ij}(z)$ of
the subspaces $\psi'_{zj}$ in the quotients $Q_i$ of
Subsection~\ref{c11:grid}.}

Put
\[
     D_{ij}(z)=\psi'_{zj}\cap S_{i,Pz},
       \qquad \beta_{ij}(z)=q_iD_{ij}(z),\qquad
     B(z)=\sum_{i,j}d\beta_{ij}(z).
\]
By \eqref{eq:slopecontain} and \eqref{eq:slopegrid},
$S_{nA}\subseteq R_n=0$, so $D_{nj}(z)=0$ for every $j,z$.
The $D_{ij}$ and their images for $i<n$ are simple on a common
refinement of $P$ and the partition for $\psi'$. We claim
\begin{align}
      B(z)&\le m,\qquad
          \int_\Omega B\,d\mu\ge(1-3a)m,
                                             \label{eq:quotmass}\\
      \int_\Omega\sum_{i,j}d(\beta_{ij}(z)\cap W_i)\,d\mu(z)
          &\le\sum_i w_i dW_i
                \qquad(W_i\subseteq Q_i),       \label{eq:quotweight}\\
             (1-3a)m&\le Z_*\le(1+a)m .        \label{eq:quotboth}
\end{align}
\proofstep{The loss on each quotient}
Fix $z,j$ and write $A=Pz$. Since $S_{iA}\subseteq R_i$,
the kernel of $q_i$ on $D_{ij}(z)$ is
$D_{ij}(z)\cap R_{i+1}$. This contains $D_{i+1,j}(z)$
by the decrease of $S_{iA}$ and $S_{i+1,A}\subseteq R_{i+1}$.
Define the nonnegative loss
\[
 L_{ij}(z)=d(D_{ij}(z)\cap R_{i+1})-dD_{i+1,j}(z).
\]
Rank-nullity gives the exact telescoping identity
\[
 \sum_{i=0}^{n-1}\big(d\beta_{ij}(z)+L_{ij}(z)\big)
 =\sum_{i=0}^{n-1}\big(dD_{ij}(z)-dD_{i+1,j}(z)\big)
 =dD_{0j}(z).
\]
Thus $B(z)\le\sum_j d\psi'_{zj}\le m$ by \eqref{eq:psigain}.

\proofstep{Mean retained length}
On cell $A$ put $E_{iA}=S_{iA}\cap R_{i+1}$. By the definition
of $f'_A$ and maximality of $S_{i+1,A}$ at $w_i=t_{i+1}$,
\[
 \begin{aligned}
 \int_A\sum_j L_{ij}(z)\,d\mu(z)
 &= f'_A(E_{iA})-f'_A(S_{i+1,A})\\
 &\le w_i\big(dE_{iA}-dS_{i+1,A}\big).
 \end{aligned}
\]
The sum over cells is at most $w_i\Delta_i$ by
\eqref{eq:slopeexcess}. At the initial threshold, comparing $V$
with $S_{0A}$ gives
$f'_A(S_{0A})\ge f'_A(V)-t_0(dV-dS_{0A})$.
Integrating the telescoping identity and summing over $j$ now gives
\[
 \begin{aligned}
 \int_\Omega B\,d\mu
 &\ge \sum_A f'_A(S_{0A})-\sum_i w_i\Delta_i\\
 &\ge f'(V)-t_0|P|dV-\sum_i w_i\Delta_i\\
 &\ge (1-\delta-2a)m\ge (1-3a)m
 \end{aligned}
\]
by \eqref{eq:psigain}, both error bounds in \eqref{eq:slopegrid}
and $\delta\le a$. This proves \eqref{eq:quotmass}.

\proofstep{Subobjects of the quotients}
Fix $i$ and a subobject $W_i\subseteq Q_i$ independent of $z$.
Its inverse image $U_i=q_i^{-1}(W_i)$ inside $R_i$ contains
$R_{i+1}$, with $U_i/R_{i+1}\simeq W_i$. For every $z,j$,
\[
 \beta_{ij}(z)\cap W_i
 =q_i(D_{ij}(z)\cap U_i)
 \subseteq q_i(\psi_{zj}\cap U_i).
\]
Indeed a representative in $D_{ij}(z)$ of an element of $W_i$
already belongs to $U_i$, and $D_{ij}(z)\subseteq\psi'_{zj}
\subseteq\psi_{zj}$. The kernel on $\psi_{zj}\cap U_i$ is
$\psi_{zj}\cap R_{i+1}$. Taking lengths and integrating gives
\[
 \begin{aligned}
 \int_\Omega\sum_j d(\beta_{ij}(z)\cap W_i)\,d\mu(z)
 &\le f(U_i)-f(R_{i+1})\\
 &\le t_{i+1}(dU_i-dR_{i+1})=w_i dW_i .
 \end{aligned}
\]
The last inequality compares $U_i$ with the maximizer $R_{i+1}$
at $t_{i+1}$. Summing proves \eqref{eq:quotweight}.

\proofstep{The normalizing factor}
Take $W_i=Q_i$ for all $i$. By \eqref{eq:quotmass} and
\eqref{eq:quotweight},
\[
 0<m/2\le (1-3a)m\le\int_\Omega B\,d\mu\le Z_*,
\]
since $a\le1/6$. For the other direction compare $R_{i+1}$
with $R_i$ at the earlier threshold $t_i$. This gives
$t_i dQ_i=t_i(dR_i-dR_{i+1})\le f(R_i)-f(R_{i+1})$.
As $w_i=\lambda t_i$ and $R_n=0$, we obtain
\[
 Z_*\le\lambda\sum_i\big(f(R_i)-f(R_{i+1})\big)
 =\lambda f(R_0)\le(1+a)f(V)\le(1+a)m
\]
by \eqref{eq:psigain}. This proves \eqref{eq:quotboth} even
when some $Q_i$ vanish.

\subsection{Gluing and composition}\label{c11:glue}

\sectionopening{In this subsection, we glue the cell maps on each quotient
$Q_i$ up to subspaces $N_i(u)$ with $dN_i(u)\le\Delta_i$
(\eqref{eq:glueidentity}), and bound the errors of composition and
movement (\eqref{eq:compositionerror}, \eqref{eq:movementerror}) by
$m-B(\eta z)$.}

\proofstep{Gluing the maps on one quotient}
Consider a list $u=(u_A)_A$ of maps $V\to V$ satisfying
$u_A S_{kA}\subseteq R_k$ for every $0\le k\le n$.
Write $C_k=\bigoplus_A S_{kA}$. For $0\le i<n$ define
\[
 L_i(u):C_i\to Q_i,\qquad
           (v_A)_A\longmapsto q_i\sum_A u_A v_A,
          \qquad L_i=L_i(1).
\]
Choose $s_i:Q_i\to C_i$ independently of $u$ as follows.
Split the kernel and image of $L_i$ by
Lemma~\ref{c06b:lem-abelian}. Invert the restriction from
a complement of the kernel onto the image and extend by zero
on a complement of the image. Then $L_i s_i L_i=L_i$.
Set
\[
       x_i(u)=L_i(u)s_i+1-L_i s_i,\qquad
       N_i(u)=L_i(u)(\ker L_i).
\]
Thus $x_i(1)=1$ on all of $Q_i$, even if $L_i$ is not onto,
and $N_i(1)=0$. We claim
\begin{equation}\label{eq:glueidentity}
 \begin{gathered}
   x_i(u)q_i v-q_i u_A v\in N_i(u)
                 \quad(v\in S_{iA}),\\
                    dN_i(u)\le\Delta_i .
 \end{gathered}
\end{equation}
Indeed
\[
 x_i(u)L_i-L_i(u)=L_i(u)(s_i L_i-1).
\]
The image of $s_i L_i-1$ is exactly $\ker L_i$, since $L_i$
kills this difference and the difference acts as $-1$ on the
kernel. Restricting to the summand $S_{iA}$ proves the first
claim. Moreover, for any endomorphism $x$ of $Q_i$ the restriction
of $xL_i-L_i(u)$ to $\ker L_i$ is $-L_i(u)$ there. Thus every
subobject containing all the cell errors for $x$ contains
$N_i(u)$, and our choice attains this minimum.

Since $u_A S_{i+1,A}\subseteq R_{i+1}$, both $L_i(u)$ and $L_i$
kill $C_{i+1}\subseteq C_i$. The map induced by $L_i$ on
$C_i/C_{i+1}$ is precisely $\tau_{t_i}$ of
Subsection~\ref{c11:grid}. Consequently $N_i(u)$ is an image of
$\ker L_i/C_{i+1}\simeq\ker\tau_{t_i}$, whose length is at most
$\Delta_i$ by the decomposition preceding \eqref{eq:slopeexcess}.
This includes $i=n-1$ since $C_n=0$.
The construction applies to cell scalars and to
$g_\gamma=(g_{\gamma,A})_A$ by \eqref{eq:slopecontain}.
Write $x_i^\gamma$ and $N_i^\gamma$ for the latter choices.

\proofstep{Loss at the intermediate point}
The inclusion in \eqref{eq:psimove} places the image of
$\psi'_{zj}$ under $g_{\eta,Pz}$ in $\psi_{\eta z,j}$.
To apply the next cell map we need a representative in the
smaller family at $\eta z$ that preserves both projected values.
Fix $\gamma,\eta,\gamma\eta\in F$ and $z,j$. Put
$A=Pz$, $A'=P(\eta z)$, $D_i=D_{ij}(z)$,
$D'_i=D_{ij}(\eta z)$ and, for $0\le i\le n$,
\[
 E_i=\psi_{\eta z,j}\cap R_i\cap g_{\gamma,A'}^{-1}R_i .
\]
These subobjects decrease with $i$ and $E_n=0$. We have
\[
 g_{\eta,A}D_i\subseteq E_i,\qquad
 D'_i+E_{i+1}\subseteq E_i\quad(i<n).
\]
Indeed for $v\in D_i$ the vector $g_{\eta,A}v$ belongs to
$\psi_{\eta z,j}$ by \eqref{eq:psimove} and to $R_i$ by
\eqref{eq:slopecontain}. Since $v\in\psi'_{zj}$, the composition
identity gives $g_{\gamma,A'}g_{\eta,A}v=g_{\gamma\eta,A}v\in R_i$
by \eqref{eq:slopecontain} for $\gamma\eta$. Also
$D'_i\subseteq\psi_{\eta z,j}\cap S_{iA'}$ and
$S_{iA'}\subseteq R_i$ with $g_{\gamma,A'}S_{iA'}\subseteq R_i$.
This proves both inclusions.

Put $\xi_{ij}(z)=d(E_i/(D'_i+E_{i+1}))$ and let $G_i$ be
the kernel of the composite
\[
 D_i\xrightarrow{g_{\eta,A}} E_i\longrightarrow E_i/(D'_i+E_{i+1}).
\]
Then $D_i/G_i$ embeds into the last quotient, while $q_i$ induces
a surjection from $D_i/G_i$ onto $\beta_{ij}(z)/q_iG_i$. Hence
\[
 d\big(\beta_{ij}(z)/q_iG_i\big)\le d(D_i/G_i)\le\xi_{ij}(z).
\]
Every vector of $q_iG_i$ has a lift $v\in G_i$ with
\[
 g_{\eta,A}v=w+u,\qquad w\in D'_i,\quad u\in E_{i+1}.
\]
Only one such lift per vector is needed.

We claim
\begin{equation}\label{eq:badlayers}
             \sum_{i,j}\xi_{ij}(z)\le m-B(\eta z).
\end{equation}
Since $E_{i+1}\subseteq R_{i+1}$, the map $q_i$ on $D'_i$
factors through $D'_i/(D'_i\cap E_{i+1})$ onto
$\beta_{ij}(\eta z)$. Thus
\[
 \begin{aligned}
 \xi_{ij}(z)+d\beta_{ij}(\eta z)
 &\le \xi_{ij}(z)+d\big((D'_i+E_{i+1})/E_{i+1}\big)\\
 &=dE_i-dE_{i+1}.
 \end{aligned}
\]
Summing first over $i$ leaves $dE_0\le d\psi_{\eta z,j}$.
Summing over $j$ and applying \eqref{eq:psigain} at $\eta z$
proves \eqref{eq:badlayers}.

\proofstep{Passing from lifts to images}
For $U,W\subseteq Q_i$ put
$\operatorname{exc}(U,W)=dU-d(U\cap W)$.
If $T:Q_i\to Q_i$ satisfies $T(q_iG_i)\subseteq W$, then
\[
 \operatorname{exc}\big(T\beta_{ij}(z),W\big)
 \le d\big(\beta_{ij}(z)/q_iG_i\big)\le\xi_{ij}(z).
\]
Indeed the left side is the length of the image of
$\beta_{ij}(z)$ under $T$ followed by projection to $Q_i/W$,
and this composite factors through the indicated quotient.

\proofstep{Composition}
For $v\in G_i$ write $g_{\eta,A}v=w+u$ as above.
Both $u$ and $g_{\gamma,A'}u$ belong to $R_{i+1}$ by the
definition of $E_{i+1}$. Thus $q_i g_{\eta,A}v=q_i w$ and
$q_i g_{\gamma\eta,A}v=q_i g_{\gamma,A'}w$ by \eqref{eq:psimove}.
Using \eqref{eq:glueidentity} on $v,w,v$ respectively gives
\[
 \begin{aligned}
 e_1&=x_i^\eta q_i v-q_i w\in N_i^\eta,\\
 e_2&=x_i^\gamma q_i w-q_i g_{\gamma\eta,A}v\in N_i^\gamma,\\
 e_3&=x_i^{\gamma\eta}q_i v-q_i g_{\gamma\eta,A}v
                       \in N_i^{\gamma\eta}.
 \end{aligned}
\]
Consequently
\[
 (x_i^{\gamma\eta}-x_i^\gamma x_i^\eta)q_i v
 =e_3-x_i^\gamma e_1-e_2
 \in N_i^{\gamma\eta}+x_i^\gamma N_i^\eta+N_i^\gamma .
\]
For each fixed pair $\gamma,\eta$ this sum is independent of
$z,j$. Its length is at most $3\Delta_i$ by subadditivity,
\eqref{eq:glueidentity} and the rank bound for images.
Choose a projection $y_i$ onto it by splitting. Then
$T=(1-y_i)(x_i^{\gamma\eta}-x_i^\gamma x_i^\eta)$ kills $q_iG_i$.
Taking $W=0$ in the image estimate and summing by
\eqref{eq:badlayers} gives
\begin{equation}\label{eq:compositionerror}
     \sum_{i,j} d\big((1-y_i)(x_i^{\gamma\eta}
                       -x_i^\gamma x_i^\eta)\beta_{ij}(z)\big)
                                    \le m-B(\eta z).
\end{equation}

\proofstep{Movement}
Now take $\gamma=1$ in the construction of $G_i$. For each
$\eta$ choose $y_i$ projecting onto $N_i^\eta$ alone, of rank
at most $\Delta_i$, again independently of $z,j$.
Since $w\in D'_i$, the first error identity gives
\[
 (1-y_i)x_i^\eta q_i v=(1-y_i)q_i w\in (1-y_i)\beta_{ij}(\eta z).
\]
Apply the image estimate with $T=(1-y_i)x_i^\eta$ and
$W=(1-y_i)\beta_{ij}(\eta z)$, and sum by \eqref{eq:badlayers}.
This gives
\begin{equation}\label{eq:movementerror}
     \sum_{i,j}\operatorname{exc}\big(
        (1-y_i)x_i^\eta\beta_{ij}(z),
                         (1-y_i)\beta_{ij}(\eta z)\big)
                                     \le m-B(\eta z).
\end{equation}
Both left sides are simple functions since the families $\beta_{ij}$
are simple and translation is measurable. By measure invariance and
\eqref{eq:quotmass}, their integrals are bounded by
\[
 \int_\Omega (m-B(\eta z))\,d\mu(z)=m-\int_\Omega B\,d\mu\le3am .
\]

\subsection{The two representations}\label{c11:reps}

\sectionopening{In this subsection, we prove Theorem~\ref{thm:gluestage}:
the ring $T=\prod_i\operatorname{End}(Q_i)$ with the two representations
below satisfies the requirements of Subsection~\ref{c11:twoactions} with
error $6a$, by Subsections~\ref{c11:quot} and~\ref{c11:glue}.}

\begin{proof}[Proof of Theorem~\ref{thm:gluestage}]
\proofstep{The first representation} Take $T=\prod_i\operatorname{End}(Q_i)$ and
\[
               r_T(x)=\frac1{Z_*}
                             \sum_i w_i\operatorname{rk}(x_i).
\]
For each $x_i$ invert its restriction from a complement of
its kernel onto its image and extend by zero on a complement of
the image, using Lemma~\ref{c06b:lem-abelian}. The resulting
$y_i$ satisfies $x_i y_i x_i=x_i$, so $T$ is regular.
A zero quotient contributes only a zero factor and may be omitted.
By \eqref{eq:quotboth} we have $Z_*>0$. Choose functors
$\mathcal F_i$ of scales $w_i/Z_*$ by Lemma~\ref{c06:lem-scale}.
Then $H'=\bigoplus_i\mathcal F_i Q_i$ has length
$\sum_i w_i dQ_i/Z_*=1$. Fix an isomorphism $b:H'\to H_*$
by Lemma~\ref{lem:rankcomparison}. The map
\[
 x\longmapsto b\Big(\bigoplus_i\mathcal F_i(x_i)\Big)b^{-1}
 \quad\text{from }T\text{ to }\mathfrak E
\]
is a unital $\mathbf F_p$-algebra homomorphism by additivity and
functoriality. Its value at $x$ has rank $r_T(x)$ by additivity
of length on direct sums and the rank scaling of each functor.

\proofstep{Property \eqref{eq:matrixplaces}}
Fix a finite subset $F_0\subseteq T$ and $\epsilon>0$.
For each $i$ choose a split inclusion $j_i:Q_i\to H_*^{r_i}$
with retraction $p_i$, using Lemmas~\ref{lem:rankcomparison}
and~\ref{c06b:lem-abelian} with an integer $r_i\ge dQ_i$.
Collect in $\mathfrak E$ all matrix entries of
$j_i p_i$ and $j_i x_i p_i$ for all $i$ and $x\in F_0$.
By the construction in Subsection~\ref{c11:shift}, there are
matrix units $b_{uv}$ on $H_*$ of size $\ell$ with
$1/\ell<\epsilon$ commuting with this finite list.
Let $B_{uv,i}$ act by $b_{uv}$ on each coordinate of $H_*^{r_i}$.
It commutes with the listed matrices entry by entry. Thus it
preserves the image of $j_i p_i$, and
\[
 c_{uv,i}=p_i B_{uv,i}j_i
\]
commutes with each $x_i$ from $F_0$ by restriction. The same
restriction preserves products and the identity, so
$E_{uv}\mapsto(c_{uv,i})_i$ defines a unital algebra map
$M_\ell(\mathbf F_p)\to T$. For fixed $i$ the images of
$c_{uu,i}$ form a direct sum decomposition of $Q_i$, and
$c_{uv,i}$ and $c_{vu,i}$ identify the $v$th and $u$th summands
in opposite directions. Each summand therefore has length
$dQ_i/\ell$. The last diagonal unit has rank
\[
 \frac{1}{Z_*}\sum_i w_i\,\frac{dQ_i}{\ell}
 =\frac1\ell<\epsilon ,
\]
as required.

\proofstep{The second representation}
Since $m>0$, Lemma~\ref{c06:lem-scale} supplies an exact
functor $\mathcal S$ of scale $1/m$. Put
\[
 Y=\bigoplus_{i,j}\mathcal S Q_i,\qquad
 \Phi(x)=\bigoplus_{i,j}\mathcal S(x_i),\qquad
 U_z=\bigoplus_{i,j}\mathcal S\beta_{ij}(z)\subseteq Y .
\]
The block action $\Phi$ is a unital $\mathbf F_p$-algebra
homomorphism by additivity and functoriality. By
\eqref{eq:quotmass}, $dU_z=B(z)/m\le1=dH_*$. For each of the
finitely many values $U$ of $U_z$, choose a monomorphism
$U\to H_*$ by Lemma~\ref{lem:rankcomparison} and a retraction
$r_U:H_*\to U$ by Lemma~\ref{c06b:lem-abelian}. Composing
$r_{U_z}$ with the inclusion into $Y$ gives $b_z$ with image
exactly $U_z$. This family is simple on the common partition
for the $\beta_{ij}$ and is independent of $x$.

\proofstep{Property \eqref{eq:spreadrank}}
Fix $x\in T$. Since $b_z$ maps onto $U_z$ and $\mathcal S$
preserves images, the image of $[x]_z=\Phi(x)b_z$ is the direct
sum of the $\mathcal S(x_i\beta_{ij}(z))$. Rank-nullity on
each $\beta_{ij}(z)$ gives
\[
 m\operatorname{rk}[x]_z
 =\sum_{i,j}d(x_i\beta_{ij}(z))
 =B(z)-\sum_{i,j}d\big(\beta_{ij}(z)\cap\ker x_i\big).
\]
The kernels are independent of $z$, so \eqref{eq:quotweight}
bounds the integral of the last sum by
\[
 \sum_i w_i d(\ker x_i)
 =\sum_i w_i(dQ_i-\operatorname{rk}x_i)=Z_*(1-r_T(x)).
\]
Using \eqref{eq:quotmass}, \eqref{eq:quotboth} and $0\le r_T(x)\le1$
we obtain
\[
 \begin{aligned}
 \int_\Omega\operatorname{rk}[x]_z\,d\mu(z)
 &\ge 1-3a-\frac{Z_*}{m}(1-r_T(x))\\
 &\ge r_T(x)-3a-a(1-r_T(x))\ge r_T(x)-4a .
 \end{aligned}
\]
This suffices for \eqref{eq:spreadrank} with error $6a$.

\proofstep{Ranks of the projections}
For any $y=(y_i)$ with $\operatorname{rk}y_i\le c\Delta_i$
for $c=1$ or $3$, \eqref{eq:slopegrid} and \eqref{eq:quotboth}
give
\[
 r_T(y)\le\frac{c}{Z_*}\sum_i w_i\Delta_i
 \le\frac{ca}{1-3a}\le 2ca\le6a .
\]
Thus projections onto the individual error spaces in
 \eqref{eq:glueidentity} have rank at most $2a$, while the sum of
the three spaces used for \eqref{eq:compositionerror} has rank
at most $6a$.

\proofstep{The colours}
For $B\in\mathcal P$ put $u_A=1$ if $A\subseteq B$ and
$u_A=0$ otherwise. Since $P$ refines $B$, we have
$u_{Pz}=1_B(z)$ for every $z$. Put $a_B=(x_i(u))_i$ and
let $y_i$ project onto $N_i(u)$. Each vector of $\beta_{ij}(z)$
has a lift in $S_{i,Pz}$, so \eqref{eq:glueidentity} shows that
$(1-y_i)(x_i(u)-1_B(z))$ kills $\beta_{ij}(z)$.
After applying $\mathcal S$ on each summand of $U_z$, we obtain
\[
 \Phi(1-y)\big([a_B]_z-1_B(z)b_z\big)=0 .
\]
Together with $r_T(y)\le2a$ this proves the colour requirement.

\proofstep{Products}
Choose $t_\gamma=(x_i^\gamma)_i$ once for each $\gamma\in F$.
Since $g_{1,A}=1$ and $x_i(1)=1$, we have $t_1=1$.
For each $\gamma,\eta,\gamma\eta\in F$ take the projections
of \eqref{eq:compositionerror}. With $x=t_{\gamma\eta}-t_\gamma t_\eta$,
the image formula used for \eqref{eq:spreadrank} gives
\[
 \operatorname{rk}\big(\Phi(1-y)[x]_z\big)
 =\frac1m\sum_{i,j}d\big((1-y_i)x_i\beta_{ij}(z)\big)
 \le\frac{m-B(\eta z)}m .
\]
The integral is at most $3a$ and $r_T(y)\le6a$.
This proves \eqref{eq:stageproduct}.

\proofstep{Movement}
For each $\eta\in F$ take instead the projections in
\eqref{eq:movementerror}, with $r_T(y)\le2a$. Write
\[
 U=\Phi(1-y)\Phi(t_\eta)b_z,\qquad V_0=\Phi(1-y)b_{\eta z},
 \qquad I=\operatorname{im}U,\quad J_0=\operatorname{im}V_0 .
\]
For any $c\in\mathfrak E$, the composite of $U-V_0c$ with
$Y\to Y/J_0$ has image isomorphic to $I/(I\cap J_0)$.
Hence $\operatorname{rk}(U-V_0c)\ge\operatorname{exc}(I,J_0)$.
To attain equality split $I=(I\cap J_0)\oplus I'$ and choose a
section $s:J_0\to H_*$ of $V_0$ onto its image by
Lemma~\ref{c06b:lem-abelian}. Take $c_\eta(z)$ to be the composite
\[
 H_*\xrightarrow{U} I\longrightarrow I\cap J_0
 \lhook\joinrel\longrightarrow J_0\xrightarrow{s} H_* ,
\]
using the indicated projection. Then $U-V_0c_\eta(z)$ has image
$I'$. The pair $(U,V_0)$ is constant on a finite measurable
partition obtained by refining the partition for $b_z$ with
its pullback under $\eta$. Choosing once per pair gives a simple
function $c_\eta$.

By exactness, $\mathcal S$ preserves intersections, since an
intersection is the kernel of the difference map from the direct
sum of the subobjects to the ambient object. The two images
$I,J_0$ are direct sums in the same coordinates, so their
intersection is computed coordinatewise. Thus
\[
 \begin{aligned}
 \operatorname{rk}(U-V_0c_\eta(z))
 &=\frac1m\sum_{i,j}\operatorname{exc}\big(
 (1-y_i)x_i^\eta\beta_{ij}(z),(1-y_i)\beta_{ij}(\eta z)\big)\\
 &\le\frac{m-B(\eta z)}m
 \end{aligned}
\]
by \eqref{eq:movementerror}. Integrating gives at most $3a$
by invariance and \eqref{eq:quotmass}. This proves
\eqref{eq:stagemove}. Each comparison in \eqref{eq:stageerror}
allows its own $y$, independent of $z$. All requirements
therefore hold with error $6a$.
\end{proof}

\proofstep{Choice of parameters}
Fix $F,\mathcal P$ as in Subsection~\ref{c11:twoactions} and
$\epsilon>0$. Set $a=\min\{1/6,\epsilon/6\}$. If the data of
Subsection~\ref{c11:families} are available for arbitrarily small
positive $\delta$ for this pair, take them with
\[
 0<\delta\le\min\{a,a\log(1+a)/3\}.
\]
Theorem~\ref{thm:gluestage} then gives error $6a\le\epsilon$.
Thus availability for every prescribed pair in the common
category of Section~\ref{sec:stage} suffices for
Theorem~\ref{thm:stage}.

\section{Intersection estimates for products of decreasing flags}
\label{sec:mixflags}

\sectionopening{In this section, we prove two inequalities for
$\mathcal G$ of \eqref{eq:gibbs}. The defect of mixing the weights of
finitely many intersection functions is nonnegative, superadditive and
bounded by an entropy (Subsection~\ref{c11:mix},
Lemma~\ref{lem:mixweight}); multiplying each flag of a mixture by a
further flag on a disjoint block is controlled by binary tests
(Subsection~\ref{c11:products}, Proposition~\ref{prop:flagproduct}).
These inequalities lead from binary tests to the quantitative hypothesis
\eqref{eq:psigain} in Section~\ref{sec:logtests}.}

\subsection{Mixing weights}\label{c11:mix}

\sectionopening{In this subsection, we prove that the mixing defect $D_f$
is nonnegative, homogeneous, superadditive and increasing, with the
entropy bound \eqref{eq:mixentropy} (Lemma~\ref{lem:mixweight}), via the
variational formula \eqref{eq:logvariational} over finite positive flags
and Lemma~\ref{c11:lem-twocons}.}

Take $V=H_*$ of length one. As in the preceding
section let $f_v$ be functions of the form
\[
                f_v(Z)=\sum_i a_{vi} d(U_{vi}\cap Z),
                                  \qquad a_{vi}\ge0
\]
for $v$ in a finite set $I$. For a
nonnegative vector $p=(p_v)_{v\in I}$ write
\[
     D_f(p)=\mathcal G\left(\sum_v p_v f_v\right)
                                      -\sum_v\mathcal G(p_v f_v).
\]
Include zero weights throughout, with $0\log 0=0$.

\begin{lemma}\label{lem:mixweight}
The function $D_f$ is nonnegative, homogeneous
of degree one, superadditive, and increasing
in each weight. For any finite family of functions $h_j$ of
the same form with $h_j(V)\le m_j$ and
$M=\sum_j m_j$, one has
\begin{equation}\label{eq:mixentropy}
        0\le\mathcal G\left(\sum_j h_j\right)-\sum_j\mathcal G(h_j)
                 \le\sum_{j:m_j>0}m_j\log(M/m_j).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Convexity and scaling}
Lemma~\ref{c11:lem-twocons}(b) applied to $p_v f_v$ gives
$D_f(p)\ge0$, and applied to $h_j$ gives the lower bound in
\eqref{eq:mixentropy}. Write $I_h(s)=P_h(e^s)-1_{\{s\le0\}}h(V)$.
For a finite family $h_j$ and weights $w_j\ge0$ summing to one,
\[
 P_{\sum_j w_j h_j}(t)
 =\max_Z\sum_j w_j\big(h_j(Z)-t\,dZ\big)
 \le\sum_j w_j P_{h_j}(t).
\]
The subtractions in $I_h$ are linear in $h$, so the same inequality
holds for the integrands. By Lemma~\ref{c11:lem-Pf}(b) we may
integrate to obtain convexity of $\mathcal G$.

For $c>0$, factoring $c$ out of the maximum gives
$P_{ch}(e^s)=cP_h(e^{s-\log c})$, whence
\[
 I_{ch}(s)=cI_h(s-\log c)
 +c\,h(V)\big(1_{\{s\le\log c\}}-1_{\{s\le0\}}\big).
\]
The difference of indicators integrates to $\log c$ in both
orders of the endpoints; for $c<1$ it is $-1_{\{\log c<s\le0\}}$. Translation invariance
of the integral therefore gives
\begin{equation}\label{eq:mixscale}
 \mathcal G(ch)=c\mathcal G(h)+c\log c\,h(V).
\end{equation}
At $c=0$ this holds by $P_0(t)=0$ for $t\ge0$ and our convention.
Applying \eqref{eq:mixscale} to the sum and to the summands
in $D_f(cp)$ cancels the logarithmic terms since
$(\sum_v p_v f_v)(V)=\sum_v p_v f_v(V)$. Thus $D_f(cp)=cD_f(p)$.

\proofstep{The entropy bound}
If $m_j=0$, then $0\le h_j(Z)\le h_j(V)\le m_j$ for every $Z$,
so the term can be omitted. If $M=0$ this proves
\eqref{eq:mixentropy} with both sides zero. Otherwise put
$w_j=m_j/M$ on the remaining indices. Convexity and
\eqref{eq:mixscale} yield
\[
 \begin{aligned}
 \mathcal G\left(\sum_j h_j\right)
 &\le\sum_j w_j\mathcal G(h_j/w_j)\\
 &=\sum_j\mathcal G(h_j)+\sum_j h_j(V)\log(M/m_j).
 \end{aligned}
\]
Since $M\ge m_j>0$, each logarithm is nonnegative and replacing
$h_j(V)$ by $m_j$ proves the upper bound.

\proofstep{A variational formula}
By a finite positive flag $\sigma$ we mean a
decreasing family of subspaces $\sigma(t)$ for
$t>0$, with finitely many values, left continuous,
equal to $V$ for sufficiently small $t$ and zero
for large $t$. Its jump points $x$ are the endpoints of
its nonzero steps. For a subspace $U$ put
\[
 b_x(U)=d(\sigma(x)\cap U)-d(\sigma(x+)\cap U),\qquad
 \deg_\sigma U=\sum_x x\,b_x(U),\qquad
 \deg_{\log\sigma}U=\sum_x b_x(U)\log x,
\]
where $\sigma(x+)$ denotes the value immediately to the right. Then
\begin{equation}\label{eq:logvariational}
 \mathcal G\left(\sum_v p_v f_v\right)
       =\sup_\sigma\left\{\sum_{v,i}p_v a_{vi}
                    \deg_{\log\sigma}U_{vi}-\deg_\sigma V\right\}.
\end{equation}
Write $H=\sum_v p_v f_v$. The drops $b_x(U)$ are nonnegative and sum to $dU$. Left continuity gives
\[
 d(\sigma(e^s)\cap U)=\sum_x b_x(U)1_{\{s\le\log x\}}.
\]
Subtracting $1_{\{s\le0\}}dU$ and integrating gives
$\deg_{\log\sigma}U$, since each difference of indicators
integrates to $\log x$. Multiplying the original identity for
$U=V$ by $e^s$ and integrating gives $\deg_\sigma V$, since
$\int_{-\infty}^{\log x}e^s\,ds=x$. Thus the expression in
braces is the integral of
\[
 J_\sigma(s)=H(\sigma(e^s))-e^s d(\sigma(e^s))
                  -1_{\{s\le0\}}H(V).
\]
Each integral is absolutely convergent by the finite expansions.
Testing the maximum at $\sigma(e^s)$ gives $J_\sigma(s)\le I_H(s)$.

Conversely, given $\varepsilon>0$, take $e^{s_0}<\varepsilon/2$
and $B>s_0$ with $e^B>\sum_{v,i}p_v a_{vi}$. Partition
$[s_0,B]$ at $s_0<s_1<\cdots<s_n=B$ with mesh $\delta$
such that $\delta(e^B-e^{s_0})<\varepsilon/2$. Put $t_j=e^{s_j}$.
Take $\sigma(e^s)=V$ for $s\le s_0$, $M_H(t_j)$ for
$s_{j-1}<s\le s_j$, and zero for $s>B$.
Lemma~\ref{c11:lem-Pf}(a) gives nesting and vanishing beyond
$B$, and the endpoint convention gives left continuity.
On step $j$, writing $t=e^s$, we have
\[
 0\le I_H(s)-J_\sigma(s)
 =P_H(t)-P_H(t_j)-(t_j-t)d(M_H(t_j))
 \le t_j-t_{j-1}.
\]
Indeed every candidate for the maximum increases by at most
$t_j-t$ as the threshold falls from $t_j$ to $t$, since $dV=1$.
The integrated error on the partition is therefore at most
$\delta\sum_j(t_j-t_{j-1})$. Above $B$ the error is zero.
Below $s_0$ it is at most $e^s$ since $P_H(e^s)\le H(V)$.
The total is less than $\varepsilon$, proving
\eqref{eq:logvariational}, also for $H=0$.

\proofstep{Sums of flags} For positive flags $\sigma,\tau$ let $\zeta$
be the flag obtained by summing
$\sigma(x)\cap\tau(y)$ over pairs of jump points $(x,y)$ with
$x+y\ge t$ at threshold $t$. Then
\begin{align}
   \deg_\zeta V&=\deg_\sigma V+\deg_\tau V,\notag\\
   \deg_{\log\zeta} U&\ge
       q\deg_{\log\sigma}U+(1-q)\deg_{\log\tau}U
                       + h(q)dU,\label{eq:flagentropy}\\
   h(q)&=-q\log q-(1-q)\log(1-q)\qquad(0\le q\le1).
                         \notag
\end{align}
Here is the finite calculation behind Lemma~\ref{lem:flagmetric}
with the length $d$. Fix $W\subseteq V$ and put
$A_x=W\cap\sigma(x)$, $B_y=W\cap\tau(y)$, retaining the original
jump points even if a restriction has zero drop. Write $A_{x+}$
and $B_{y+}$ for the right limits. Define
\[
 C_{xy}=A_x\cap B_y,\qquad
 Z_W(t)=\sum_{x+y\ge t}C_{xy}.
\]
This is a left continuous finite flag on $W$, since the smallest
jump points give $C_{xy}=W$ and the sum is empty for large $t$.

Insert the pairs in decreasing order of $x+y$, breaking ties
arbitrarily. If $S$ is the preceding sum at $(x,y)$, then
\[
 C_{xy}\cap S=(A_{x+}\cap B_y)+(A_x\cap B_{y+}).
\]
Indeed each nonzero term on the right comes from the next larger
jump in one coordinate. Every earlier pair has at least one
strictly larger coordinate, so $S\subseteq A_{x+}+B_{y+}$.
Intersecting this upper bound first with $A_x$ and then with
$B_y$ gives the displayed right side by the modular law, since
$A_{x+}\subseteq A_x$ and $B_{y+}\subseteq B_y$.
By modularity of length the increment $d(S+C_{xy})-dS$ is
\[
 m_{xy}=dC_{xy}-dC_{x+,y}-dC_{x,y+}+dC_{x+,y+}\ge0,
\]
where a plus sign in an index uses the corresponding right limit.
Telescoping gives $\sum_y m_{xy}=dA_x-dA_{x+}$ and
$\sum_x m_{xy}=dB_y-dB_{y+}$, so the total mass is $dW$.
The drop at each sum $x+y$ is the sum of all increments tied
there. For $W=V$ we have $Z_V=\zeta$, hence summing
$(x+y)m_{xy}$ gives the first equality of \eqref{eq:flagentropy}.

For $W=U$ each summand lies in $U\cap\zeta(t)$ at its cut.
Thus $Z_U(t)\subseteq U\cap\zeta(t)$, and integrating at $t=e^s$
with the same subtraction $1_{\{s\le0\}}dU$ gives
\[
 \deg_{\log\zeta}U\ge\sum_{x,y}m_{xy}\log(x+y).
\]
For $0<q<1$ apply concavity of $\log$ to $x/q$ and $y/(1-q)$
with weights $q,1-q$ to obtain
\[
 \log(x+y)\ge q\log x+(1-q)\log y+h(q).
\]
At $q=0,1$ this follows from $x+y\ge y,x$ respectively.
Summing against $m_{xy}$ and using both marginals proves
the second assertion of \eqref{eq:flagentropy}.

\proofstep{Superadditivity}
Subtract the individual terms in \eqref{eq:logvariational} and write
\[
 L_p(\sigma)=
 \sum_v\left(p_v\sum_i a_{vi}\deg_{\log\sigma}U_{vi}
                   -\mathcal G(p_v f_v)\right)-\deg_\sigma V,
 \qquad D_f(p)=\sup_\sigma L_p(\sigma).
\]
Given $\varepsilon>0$, choose $\sigma,\tau$ independently with
$L_p(\sigma)>D_f(p)-\varepsilon/2$ and
$L_{p'}(\tau)>D_f(p')-\varepsilon/2$. Form their sum flag
$\zeta$ once for all $v$. Put $r_v=p_v+p'_v$ and take
$q_v=p_v/r_v$ if $r_v>0$, and $q_v=0$ otherwise.
Then $p_v=q_v r_v$ and $p'_v=(1-q_v)r_v$ in every case.

Apply the inequality in \eqref{eq:flagentropy} with
$q=q_v$ to $U_{vi}$, multiply by $r_v a_{vi}\ge0$, and sum over
$i$. The entropy term is $r_v h(q_v)f_v(V)$ since
$\sum_i a_{vi}dU_{vi}=f_v(V)$. Applying \eqref{eq:mixscale}
to $r_v f_v$ with scalars $q_v$ and $1-q_v$ gives exactly
\[
 \mathcal G(r_v f_v)-\mathcal G(p_v f_v)-\mathcal G(p'_v f_v)
 =r_v h(q_v)f_v(V).
\]
This also holds when either weight vanishes, by $0\log 0=0$.
Thus after subtraction the summand for $v$ in $L_r(\zeta)$
dominates the sum of the corresponding summands for $\sigma,\tau$.
The degree terms add by \eqref{eq:flagentropy}, so
\[
 D_f(r)\ge L_r(\zeta)\ge L_p(\sigma)+L_{p'}(\tau)
 >D_f(p)+D_f(p')-\varepsilon.
\]
Letting $\varepsilon\to0$ proves superadditivity.
If $0\le p\le p'$ coordinatewise, applying this to $p$ and
$p'-p$ gives $D_f(p')\ge D_f(p)+D_f(p'-p)\ge D_f(p)$
by nonnegativity.
\end{proof}

\subsection{Products on disjoint blocks}\label{c11:products}

\sectionopening{In this subsection, we define the product $A*B$ of flags
and binary tests, and prove the product formula
\eqref{eq:totalflagproduct} and the test inequality \eqref{eq:testproduct}
for flags supported on disjoint blocks (Proposition~\ref{prop:flagproduct}),
using Lemma~\ref{lem:mixweight}.}

Now allow finite decreasing left continuous
flags $A(t)$, $t>0$, vanishing eventually but
possibly smaller than $V$ at every positive
threshold. They may be entirely zero. Put
\[
           f_A(Z)=\int_0^\infty d(A(t)\cap Z)\,dt .
\]
This is of the form used above, by the lengths
of the steps. Given two flags, define
\[
        (A*B)(t)=\sum_{su\ge t,\ s,u>0}A(s)\cap B(u).
\]
For a nonzero summand move $s,u$ to the right endpoints of
their respective constant steps. Left continuity preserves both
cuts and the product of the thresholds can only increase. Thus
only finitely many pairs of positive endpoints are needed.
Their products give all possible jumps, with equality included
at each threshold, so $A*B$ is again a finite decreasing left
continuous flag vanishing eventually. An empty sum gives zero.
For a family $(A_v)$ let $D_A$ denote the
function of Lemma~\ref{lem:mixweight} built
from $f_{A_v}$.

A binary test consists of an increasing flag
$0=F_0\subseteq\cdots\subseteq F_b=V$ with
a choice $c_j\in\{0,1\}$ for each interval $F_{j-1}\subseteq F_j$. Let
\[
      T_c(f)=\sum_{j:\,c_j=c}
                      \big(f(F_j)-f(F_{j-1})\big),
                                \qquad c=0,1 .
\]
The supports of the subspaces are those in
Proposition~\ref{prop:fieldlimits}. Fix disjoint
blocks $S,S'$ of size at most $\kappa$.
Assume all cuts of the $A_v$ are supported
on $S$, and those of the $B_v$ and the test
on $S'$.

\begin{proposition}\label{prop:flagproduct}
For every nonnegative weight vector $p$ we have
\begin{align}
        f_{A_v*B_v}(V)&= f_{A_v}(V) f_{B_v}(V),
                                      \label{eq:totalflagproduct}\\
     D_{A*B}(p)&\le
       \sum_{c=0,1}D_A\big((p_v T_c(f_{B_v}))_v\big).
                                      \label{eq:testproduct}
\end{align}
\end{proposition}
\begin{proof}
\proofstep{Refining the test flag}
Delete repeated cuts, whose increments vanish. For a strict
interval $F\subsetneq F'$ and a cut $W$ of any $B_v$, put
$G=F+(W\cap F')$. The image of $W\cap F'$ in $F'/F$ is $G/F$.
If $F\subsetneq G\subsetneq F'$, insert $G$. On the lower
interval the image is full since $W\cap G=W\cap F'$.
On the upper interval it is zero since $W\cap F'\subseteq G$.

Both properties persist on every subinterval
$F\subseteq E\subsetneq E'\subseteq F'$. Indeed if $G=F$ then
$W\cap E'\subseteq F\subseteq E$, while if $G=F'$ then
intersecting $F+(W\cap F')$ with $E'$ gives
$E'=F+(W\cap E')=E+(W\cap E')$ by modularity.
Process each of the finitely many cuts in turn on all current
intervals. Each pass at most doubles their number and preserves
all previous conclusions. Every inserted cut is supported on $S'$
since permutations fixing $S'$ preserve the sums and intersections
used to form it. Giving both new intervals the old choice preserves
each $T_c(f)$ by telescoping.

\proofstep{One interval}
Fix a resulting interval $F\subsetneq F'$. Choose a complement
$C_0$ of $F$ in $F'$ by Lemma~\ref{c06:lem-complements}(1).
For a support $R$ of $C_0$ of size at most $\kappa$, swap
$R\cap S$ with a fresh set of the same size outside
$R\cup S\cup S'$, fixing all other indices. This is possible
since $|\mathcal S|>\kappa$. The permutation fixes $F,F'$,
so the resulting complement $C$ is supported off $S$ and
$dC=dF'-dF$.

For each $v$ the images of $B_v(t)\cap F'$ in $F'/F$ decrease
with $t$ and are either full or zero. The full thresholds form
$(0,b_v]$ if nonempty, since the flag has finitely many steps,
is left continuous and eventually vanishes. Otherwise set $b_v=0$.
The kernel of the map to the quotient is $B_v(t)\cap F$, hence
\[
 d(B_v(t)\cap F')-d(B_v(t)\cap F)=1_{\{0<t\le b_v\}}dC .
\]
Integration gives, including the case $b_v=0$,
\begin{equation}\label{eq:intervalscore}
               f_{B_v}(F')-f_{B_v}(F)=b_v dC .
\end{equation}

\proofstep{Two modular identities}
Let $L$ be supported on $S$ and $X,Y$ off $S$. Then
\begin{align*}
     L\cap(X+Y)&=(L\cap X)+(L\cap Y),\\
     (L+X)\cap Y&=(L\cap Y)+(X\cap Y).
\end{align*}
Indeed $X+Y$ and $X\cap Y$ are supported on the union of the
chosen supports of $X,Y$, still disjoint from $S$. In the single
coordinate $V=H_*$ the row and column conditions defining
$\boxtimes$ give intersection. Thus \eqref{eq:independent}
and modularity give
\[
 d\big((L\cap X)+(L\cap Y)\big)
 =dL\big(dX+dY-d(X\cap Y)\big)=d\big(L\cap(X+Y)\big).
\]
Inclusion and positivity of length on nonzero quotients give
the first identity. By the modular law and that identity,
\[
 (L+X)\cap(X+Y)=X+(L\cap(X+Y))=X+(L\cap Y).
\]
Intersecting with $Y$ and applying modularity again gives the second.

\proofstep{The product on one interval}
Fix $t>0$ and write $P=(A_v*B_v)(t)$, $b=b_v$.
Put $L=A_v(t/b)$ if $b>0$ and $L=0$ otherwise. We claim
\[
 F+(P\cap F')=F+(L\cap F')=F+(L\cap C).
\]
The second equality follows from $F'=F+C$ by the first identity.
For $b>0$ the full image at $b$ gives
$F'=F+(B_v(b)\cap F')$. Intersecting with $L$ gives
\[
 L\cap F'=(L\cap F)+(L\cap B_v(b)\cap F')
                  \subseteq F+(P\cap F'),
\]
since $(t/b,b)$ is an admissible pair. For $b=0$ this inclusion
holds because $L=0$.

For the opposite inclusion let $W$ be the largest cut among
$B_v(u)$ for $u>b$. It exists since the cuts form a finite
chain, and $W\cap F'\subseteq F$ by the zero image above $b$.
If $su\ge t$ and $0<u\le b$, then $b>0$ and $s\ge t/b$,
so $A_v(s)\subseteq L$. All other summands lie in $W$.
Consequently $P\subseteq L+W$ and the second identity gives
\[
 P\cap F'\subseteq (L\cap F')+(W\cap F')\subseteq (L\cap F')+F.
\]
This proves the claim.

Now take any $U\subseteq C$ and put $Z=F+U$. Under the
isomorphism $C\simeq F'/F$, the image of $P\cap F'$ is
$L\cap C$ and $Z/F$ corresponds to $U$. Their intersection
corresponds to $L\cap U$. It is the image of $P\cap Z$, since
$Z\subseteq F'$ and modularity gives
$(F+(P\cap F'))\cap Z=F+(P\cap Z)$. The kernel on $P\cap Z$
is $P\cap F$, so $d(P\cap Z)-d(P\cap F)=d(L\cap U)$.
No support condition on $U$ was used. Integrating over $t>0$,
with $s=t/b$ for $b>0$ and zero integrand for $b=0$, yields
\begin{equation}\label{eq:productpiece}
           f_{A_v*B_v}(Z)-f_{A_v*B_v}(F)
                              =b_v f_{A_v}(U).
\end{equation}

\proofstep{The product formula}
Index the refined intervals by $j$, writing $F_j=F_{j-1}+C_j$
and $b_{jv}$ for their thresholds. For $s>0$ set $P=(A_v*B_v)(s)$.
By the cut calculation preceding \eqref{eq:productpiece} with
$U=C_j$, the increment $d(P\cap F_j)-d(P\cap F_{j-1})$ is zero
if $b_{jv}=0$ and otherwise equals $d(A_v(s/b_{jv})\cap C_j)$.
The latter factors by \eqref{eq:independent} since $C_j$ is off $S$.
Telescoping from $0$ to $V$ therefore gives
\[
    d\big((A_v*B_v)(s)\big)=
       \sum_{j:b_{jv}>0} dC_j\,d\big(A_v(s/b_{jv})\big).
\]
Integrate this finite sum, substituting $u=s/b_{jv}$ in each
nonzero term. By \eqref{eq:intervalscore} we obtain
\[
 f_{A_v*B_v}(V)
 =f_{A_v}(V)\sum_j b_{jv}dC_j
 =f_{A_v}(V)\sum_j\big(f_{B_v}(F_j)-f_{B_v}(F_{j-1})\big).
\]
Since $f_{B_v}(0)=0$, this proves \eqref{eq:totalflagproduct}.

\proofstep{The maximum for a single flag}
Let $p_0>0$, $t\ge0$ and $a=t/p_0$. For every $Z$,
\[
 p_0 f_A(Z)-t\,dZ
 =p_0\int_0^a\big(d(A(s)\cap Z)-dZ\big)\,ds
   +p_0\int_a^\infty d(A(s)\cap Z)\,ds
 \le p_0\int_a^\infty d(A(s))\,ds .
\]
If $a>0$, take $Z=A(a)$. It is contained in every earlier cut
and contains every later cut, so equality holds. If $a=0$, take
$Z=V$, avoiding any need to define $A(0)$. Thus the right side
is $P_{p_0 f_A}(t)$. For $p_0=0$ the maximum is zero, attained at
$Z=0$.

For $p_v>0$ apply this formula to the product flag and insert
the expansion of its cut lengths. For $b_{jv}>0$ the integral
multiplying $dC_j$ becomes
\[
 p_v\int_{t/p_v}^{\infty}d(A_v(s/b_{jv}))\,ds
 =p_v b_{jv}\int_{t/(p_v b_{jv})}^{\infty}d(A_v(u))\,du
 =P_{p_v b_{jv} f_{A_v}}(t).
\]
The omitted terms with $b_{jv}=0$ have zero maximum, and when
$p_v=0$ all maxima vanish. Hence for every $t\ge0$,
\begin{equation}\label{eq:productone}
          P_{p_v f_{A_v*B_v}}(t)=
                    \sum_j dC_j\,P_{p_v b_{jv} f_{A_v}}(t).
\end{equation}

\proofstep{The restricted maximum}
For $a_v\ge0$ put $g=\sum_v a_v f_{A_v}$ and fix $t\ge0$.
Write $J(X)=g(X)-t\,dX$. For each summand $C=C_j$ we claim
\begin{equation}\label{eq:restrictedpeak}
        \max_{U\subseteq C}\{g(U)-t\,dU\}=dC\,P_g(t).
\end{equation}
By Lemma~\ref{c11:lem-Pf}(a) there is a greatest maximizer
$R=M_g(t)$ on $V$. Every permutation fixing $S$ pointwise
fixes all cuts of the $A_v$ and preserves intersections and length.
It therefore preserves $J$ and acts by an order automorphism on
its maximizers. It fixes their greatest member, so $R$ and every
$R\cap A_v(s)$ are supported on $S$.

For any $E$ supported off $S$, equation~\eqref{eq:independent}
gives $d(R\cap E)=dR\,dE$ and
\[
 d(A_v(s)\cap R\cap E)=d(A_v(s)\cap R)\,dE.
\]
Integrating and summing with weights $a_v$ gives
$J(R\cap E)=dE\,J(R)=dE\,P_g(t)$. Taking $E=C$ realizes
the proposed value.

For the upper bound use $D=\sum_{i\ne j}C_i$. Indeed, iterating
$F_i=F_{i-1}\oplus C_i$ gives $V=C\oplus D$, and the finite union
of the chosen supports of the other summands is disjoint from $S$.
For arbitrary $U\subseteq C$ we have $U\cap(R\cap D)=0$.
Since $J$ is supermodular by the proof of
Lemma~\ref{c11:lem-Pf}(a) and $J(0)=0$, we obtain
\[
 P_g(t)\ge J\big(U+(R\cap D)\big)
 \ge J(U)+J(R\cap D)=J(U)+(1-dC)P_g(t).
\]
Here we used $dV=1$. Rearranging proves \eqref{eq:restrictedpeak}
without a support assumption on $U$.

\proofstep{The mixture}
Write $h_v=p_v f_{A_v*B_v}$, $h=\sum_v h_v$ and
$w_{jv}=p_v b_{jv}$, $g_{jv}=w_{jv}f_{A_v}$, $g_j=\sum_v g_{jv}$.
For an arbitrary competitor $Z$ put
\[
 X_j=Z\cap F_j,\qquad Z_j=F_{j-1}+X_j,\qquad U_j=Z_j\cap C_j .
\]
Since $F_{j-1}\subseteq Z_j\subseteq F_j=F_{j-1}\oplus C_j$,
modularity gives $Z_j=F_{j-1}\oplus U_j$. In general $U_j$
need not equal $Z\cap C_j$. As $X_j\cap F_{j-1}=X_{j-1}$,
supermodularity of $h$ and additivity of length give
\[
 \begin{aligned}
 h(X_j)-h(X_{j-1})&\le h(Z_j)-h(F_{j-1})=g_j(U_j),\\
 dX_j-dX_{j-1}&=dZ_j-dF_{j-1}=dU_j .
 \end{aligned}
\]
The first line uses \eqref{eq:productpiece} for each $v$.
Telescoping from $0$ to $Z$ and applying \eqref{eq:restrictedpeak}
with the nonnegative weights $w_{jv}$ yields, for $t\ge0$,
\[
 h(Z)-t\,dZ\le\sum_j\big(g_j(U_j)-t\,dU_j\big)
 \le\sum_j dC_j\,P_{g_j}(t).
\]
Maximize over $Z$ and subtract \eqref{eq:productone} summed over
$v$ to obtain
\[
 P_h(t)-\sum_v P_{h_v}(t)
 \le\sum_j dC_j\left(P_{g_j}(t)-\sum_v P_{g_{jv}}(t)\right).
\]

\proofstep{Integration and grouping}
For $t=e^s$ the left side is $I_h(s)-\sum_v I_{h_v}(s)$ in the
notation of Lemma~\ref{lem:mixweight}, since
$h(V)=\sum_v h_v(V)$ cancels the cutoff in \eqref{eq:gibbs}.
The same cancellation holds separately for each $g_j$.
All these corrected integrands are absolutely integrable by
Lemma~\ref{c11:lem-Pf}(b). Integrating over $s\in\mathbf R$
therefore gives, with $w_j=(w_{jv})_v$,
\[
 D_{A*B}(p)\le\sum_j dC_j\,D_A(w_j).
\]
Let $J_c$ consist of the refined intervals with choice $c$.
Homogeneity and superadditivity in Lemma~\ref{lem:mixweight} give
\[
 \sum_{j\in J_c}dC_j\,D_A(w_j)
 =\sum_{j\in J_c}D_A\big((dC_j)w_j\big)
 \le D_A\left(\sum_{j\in J_c}(dC_j)w_j\right).
\]
For an empty group both sides vanish since $D_A(0)=0$.
By \eqref{eq:intervalscore} the $v$-th coordinate of the last
weight vector is
\[
 p_v\sum_{j\in J_c}\big(f_{B_v}(F_j)-f_{B_v}(F_{j-1})\big)
 =p_v T_c(f_{B_v}),
\]
where refinement preserved the test values. Summing over $c=0,1$
proves \eqref{eq:testproduct}.
\end{proof}

\section{From logarithmic tests to the measured action}
\label{sec:logtests}

\sectionopening{In this section, we formulate the quantitative
hypothesis $\mathrm{LT}$ (Subsection~\ref{c11:LT}) and prove that it gives
the data \eqref{eq:psigain}, \eqref{eq:psimove} of
Theorem~\ref{thm:gluestage}, hence the three hypotheses of
Theorem~\ref{thm:rankstate} (Theorem~\ref{thm:logtests}). The number $n$
of tests must be large compared with $\log|U|$, see \eqref{eq:loggrowth};
the auxiliary partition $Q$ and the block length $r$ are fixed before
this ratio is made large. The proof approximates the cuts
(Subsection~\ref{c11:cuts}), finds a common initial segment with small
defect by Section~\ref{sec:mixflags} (Subsection~\ref{c11:common}), and
constructs the cell maps (Subsection~\ref{c11:cellmaps}).}

\subsection{Densities and the hypothesis}\label{c11:LT}

\sectionopening{In this subsection, we define densities, the
pseudometric $d_1$ and the hypothesis $\mathrm{LT}$, and state
Theorem~\ref{thm:logtests}.}

A density on $H_*$ is a decreasing family of
subspaces $X(t)$, $t>0$, satisfying
\[
        f_X(H_*)=1,\qquad
        f_X(Z)=\int_0^\infty d(X(t)\cap Z)\,dt .
\]
Here and below decreasing allows equality. The integrand is
nonincreasing, hence measurable, and bounded by $d(X(t))$, which
has integral one. No continuity at a jump is required. Changing
values on a null set of thresholds leaves the integrals unchanged.

For two subspaces write
\[
 \rho(A,B)=d(A+B)-d(A\cap B)=dA+dB-2d(A\cap B).
\]
This is symmetric and nonnegative, and vanishes exactly when
$A=B$ by positivity of length on nonzero quotients. For the triangle
inequality, modularity gives
\[
 d(A\cap B)+d(B\cap C)
 =d\big((A\cap B)+(B\cap C)\big)+d(A\cap B\cap C)
 \le dB+d(A\cap C).
\]
Substitution yields $\rho(A,C)\le\rho(A,B)+\rho(B,C)$.
We use the pseudometric
\[
 d_1(X,Y)=\int_0^\infty \rho(X(t),Y(t))\,dt
 =2-2\int_0^\infty d(X(t)\cap Y(t))\,dt .
\]
Indeed the three lengths in the expansion of $\rho$ are
nonincreasing and integrable, the last being bounded by $d(X(t))$.
The triangle inequality integrates, and distance zero means
equality almost everywhere in the threshold variable.

For a binary test as in Section~\ref{c11:products} put
$m_j(A)=d(A\cap F_j)-d(A\cap F_{j-1})$.
These numbers are nonnegative and sum to $dA$, and
\[
 T_c(f_X)=\int_0^\infty\sum_{j:\,c_j=c}m_j(X(t))\,dt ,
\]
so $T_0(f_X),T_1(f_X)\in[0,1]$ and $T_0(f_X)+T_1(f_X)=1$. We call
$T_1(f_X)$ the chance of a positive outcome. For $c=0,1$,
\[
 \big|T_c(f_X)-T_c(f_Y)\big|\le \tfrac12 d_1(X,Y).
\]
Indeed $m_j(A)$ is the length of the image of $A\cap F_j$
in $F_j/F_{j-1}$, hence increases under inclusion of $A$.
For $A=X(t)$ and $B=Y(t)$ we have
\[
 \sum_{j:\,c_j=c}\big(m_j(A)-m_j(B)\big)
 \le\sum_j\big(m_j(A)-m_j(A\cap B)\big)=dA-d(A\cap B).
\]
Here replacing $B$ by $A\cap B$ makes all differences nonnegative,
so the sum can be extended to all intervals. The right side
integrates to $d_1(X,Y)/2$ by normalization. Interchanging
$X,Y$ gives the asserted bound.

Let $G$ act by measurable measure-preserving
bijections on the probability space $(\Omega,\mu)$.
Suppose the group and the space satisfy
the countability hypotheses of
Section~\ref{sec:stage}. Use a measurable
cocycle with values in a countable group $D$,
\begin{equation}\label{eq:colourcocycle}
     b:G\times\Omega\to D,\qquad
     b(\gamma\eta,z)=b(\gamma,\eta z)b(\eta,z).
\end{equation}
We use a left action. Taking $\gamma=\eta=1$ gives
$b(1,z)=b(1,z)^2$, hence $b(1,z)=1$. If the cocycle identity
holds almost everywhere for each pair, intersect its validity
sets over the countably many pairs and then take the intersection
of all $G$-translates. This is an invariant conull measurable set
by measure preservation. Setting $b(\gamma,z)=1$ off it gives
a measurable representative satisfying \eqref{eq:colourcocycle}
everywhere. We may intersect the good set below with this conull
set without changing its measure. Here $D,b$ are local notation
for the group and the cocycle.

Use the following hypothesis, denoted by
$\mathrm{LT}$. For each finite $S\subset D$
containing the identity, finite measurable
partition $P$ and $0<\epsilon<1$, there are
a measurable $\Omega_0$ of measure at least
$1-\epsilon$, a finite auxiliary measurable
partition $Q$ refining $P$, and a positive
integer $r$ with the property below. These three choices
$\Omega_0,Q,r$ are fixed before $C$ is prescribed. For
every $C>0$ there are a positive integer $n$, nonempty
finite sets $Y,U$, a measurable map
$u:\Omega\to U$ and permutations $\pi_g$ of
$Y$ for $g\in S$, with
\begin{equation}\label{eq:loggrowth}
        n\ge C(1+\log |U|),\qquad
        \pi_{gh}=\pi_g\pi_h
                              \quad(g,h,gh\in S).
\end{equation}
Here $\pi_g\pi_h$ applies $\pi_h$ first, so that the action
on $y$ follows the order of the cocycle factors in
\eqref{eq:colourcocycle}. In particular $\pi_1$ is the identity,
since it is an idempotent permutation. No product condition is
imposed when $gh\notin S$. All data starting with $n$ may depend
on $C$, but the same family must serve for all the comparisons below.

There are densities $X_{y,u,i}$ for $0\le i<n$
and $L_{y,u,j}$ for $0\le j\le n$ indexed
also by $y\in Y$, $u\in U$. We require the
following properties.
\begin{enumerate}
\item There are pairwise disjoint blocks
$S_i$ of size at most $\kappa$, with the cuts
of each $X_{y,u,i}$ supported on $S_i$. We have
\begin{equation}\label{eq:prefixprod}
 L_{y,u,0}(1)=H_* ,\qquad
 L_{y,u,i}(s)\cap X_{y,u,i}(t)\subseteq
                      L_{y,u,i+1}(st)\quad(s,t>0).
\end{equation}
\item For $z,\gamma z\in\Omega_0$, $g=b(\gamma,z)\in S$,
$y\in Y$ and every $j\le n$, we have
\begin{equation}\label{eq:prefixmove}
        d_1(L_{y,u(z),j},L_{\pi_g y,u(\gamma z),j})
                                               \le\epsilon .
\end{equation}
\item Fix any ordered pair of cells $A,B$ of
$Q$ meeting $\Omega_0$ that belong to different
cells of $P$. For each $y$ and each block of
$r$ consecutive indices in $0,\ldots,n-1$
there is an index $i$ in the block and a
binary test supported on $S_i$ such that
\begin{equation}\label{eq:testgap}
  \begin{aligned}
        T_1(f_{X_{y,u(z),i}})&\ge2/3
                               &&(z\in\Omega_0\cap A),\\
        T_1(f_{X_{y,u(z),i}})&\le1/3
                               &&(z\in\Omega_0\cap B).
  \end{aligned}
\end{equation}
The block is $\{j,\ldots,j+r-1\}$ for any $0\le j\le n-r$.
The index and test may depend on $y$, the ordered pair and $j$,
but must work simultaneously for all indicated points of the
two cells. There is no exceptional set depending on these choices.
\end{enumerate}

\paragraph{Partition conventions.}
Suppose instead we have an auxiliary partition $Q_0$ and, for
every two points of $\Omega_0$ in distinct $P$-cells, the tests
in \eqref{eq:testgap} on their entire respective $Q_0$-cells
intersected with $\Omega_0$. Take $Q$ to consist of the nonempty
intersections of $Q_0$-cells with $P$-cells. For each required
ordered pair in $Q$ choose one good point in each cell. The tests
for these representatives work on the two smaller cells by
inclusion. This refinement does not depend on $C$ and
does not change $U$ in \eqref{eq:loggrowth}. Conversely, with
$Q$ refining $P$, any two good points in different $P$-cells
give a pair of the required kind. If a block length of zero were
allowed, such a pair would require an index in the empty block
starting at zero. Thus zero could occur only when there are no
such pairs, in which case one may take $r=1$.

\begin{theorem}\label{thm:logtests}
Use the action, countability assumptions and common category of
Section~\ref{sec:stage}, with the cocycle of \eqref{eq:colourcocycle}.
Assume $\mathrm{LT}$ in this category. For every $F,\mathcal P$
as in Section~\ref{sec:stage} and $\delta>0$ there exist the data
of \eqref{eq:psigain} and \eqref{eq:psimove} on a partition
refining $\mathcal P$. Consequently the three action hypotheses
of Subsection~\ref{c11:actiondata} hold in an allowed enlargement.
If in addition the geometry of Section~\ref{sec:uniformrows}
and \eqref{eq:nearformal} hold for this action as required in
Theorem~\ref{thm:rankstate}, one obtains the conclusion of
Theorem~\ref{thm:coefficientobjects}.
\end{theorem}

\subsection{Finite approximation of the cuts}\label{c11:cuts}

\sectionopening{In this subsection, we replace the densities $X_{y,u,i}$
by finite flags $B_{y,u,i}$ and form the products $A^j_{y,u}$ of
Subsection~\ref{c11:products}, which satisfy \eqref{eq:prefixcut} and
\eqref{eq:prefixexc}.}

Fix one family in $\mathrm{LT}$ and set $\eta=\epsilon/n$.
Choose a single positive integer $m$ with $1/m\le\eta/2$ and
\[
 \int_m^\infty d(X(t))\,dt\le\eta/2
 \qquad\text{for every }X=X_{y,u,i}.
\]
This is possible by integrability and finiteness of the family.
For each $X$ define $B=B_{y,u,i}$ by
\[
 B(t)=X(k/m)\quad ((k-1)/m<t\le k/m,\ 1\le k\le m^2),
 \qquad B(t)=0\quad(t>m).
\]
The flag is decreasing and left continuous, is supported on $S_i$,
and satisfies $B(t)\subseteq X(t)$ even at a jump. Set
$a_0=1$ and $a_k=d(X(k/m))$ for $1\le k\le m^2$.
On interval $k$ the loss of length lies between zero and
$a_{k-1}-a_k$, using $dH_*=1$ on the first interval.
Consequently
\[
 0\le 1-f_B(H_*)\le
 \frac1m\sum_{k=1}^{m^2}(a_{k-1}-a_k)+\eta/2\le\eta .
\]
For any binary test, $0\le T_c(f_X)-T_c(f_B)\le\eta$ for $c=0,1$,
since each quotient image in Section~\ref{c11:LT}
can only shrink and the two differences sum to $1-f_B(H_*)$.

Fix $y,u$ and let $A^0(t)=H_*$ for $0<t\le1$ and zero for $t>1$.
Recursively put $A^{i+1}=A^i*B_{y,u,i}$. We claim for $0\le j\le n$
and $t>0$ that
\begin{equation}\label{eq:prefixcut}
          1-\epsilon\le f_{A^j}(H_*)\le1,\qquad
                     A^j(t)\subseteq L_{y,u,j}(t).
\end{equation}
Every cut of $A^j$ is supported on $\bigcup_{i<j} S_i$ by the
finite sums and intersections defining the product. The union
has size at most $\kappa$ and is disjoint from $S_j$ when $j<n$.
Also each positive step endpoint belongs to $m^{-j}\mathbf N$
by the endpoint product rule, starting with $1$.
Thus \eqref{eq:totalflagproduct} applies at each step and gives
\[
 1\ge f_{A^j}(H_*)=\prod_{i<j}f_{B_{y,u,i}}(H_*)
 \ge(1-\eta)^j\ge1-j\eta\ge1-\epsilon,
\]
where the empty product is one and the penultimate bound is
Bernoulli's inequality.

The inclusion at $j=0$ follows from $L_{y,u,0}(1)=H_*$ and
monotonicity. Given it at $j<n$, each summand with $s,r>0$
and $sr\ge t$ satisfies
\[
 A^j(s)\cap B_{y,u,j}(r)
 \subseteq L_{y,u,j}(s)\cap X_{y,u,j}(r)
 \subseteq L_{y,u,j+1}(sr)\subseteq L_{y,u,j+1}(t)
\]
by \eqref{eq:prefixprod}. Taking the sum proves the induction
step. Write $A^j_{y,u}$ when restoring the indices.

Fix $z,\gamma z\in\Omega_0$ with $g=b(\gamma,z)\in S$,
$y\in Y$ and $0\le j\le n$. We obtain the one-sided estimate
\begin{equation}\label{eq:prefixexc}
   \int_0^\infty \operatorname{exc}
         \big(A^j_{y,u(z)}(t),A^j_{\pi_g y,u(\gamma z)}(t)\big)\,dt
   \le \frac{\epsilon}{2}+j\eta\le\frac{3\epsilon}{2}.
\end{equation}
Indeed, write $A,B$ for the two flags in this order and $X,Y'$
for their respective densities $L_{y,u(z),j}$ and
$L_{\pi_g y,u(\gamma z),j}$. At each threshold, suppressing $t$,
modularity and \eqref{eq:prefixcut} give
\[
 \operatorname{exc}(A,B)=dA-d(A\cap B)=d(A+B)-dB
 \le d(X+Y')-dY'+dY'-dB .
\]
Only the loss in the second flag occurs. All lengths here are
integrable, since sums of cuts have length at most the sum of
the two lengths. The integral of $d(X+Y')-dY'$ is
\[
 \int_0^\infty\big(d(X(t))-d(X(t)\cap Y'(t))\big)\,dt
 =\tfrac12 d_1(X,Y')\le\tfrac12\epsilon
\]
by the unit masses and \eqref{eq:prefixmove}. The remaining
integral is $1-f_B(H_*)\le j\eta$ by the product estimate above.
This proves \eqref{eq:prefixexc}, since $\eta=\epsilon/n$.

\subsection{A common initial segment with small defect}\label{c11:common}

\sectionopening{In this subsection, we bound the mixing defects
$D_{y,j}$ and $J_{y,j}$ (\eqref{eq:prefixbound}, \eqref{eq:splitprefix}),
show that the separating tests of $\mathrm{LT}$ decrease $J_{y,j}$ over
$Kr$ steps (\eqref{eq:blockprefix}), and find one $j$ with
\eqref{eq:smallprefix}, using Lemma~\ref{lem:mixweight} and
Proposition~\ref{prop:flagproduct}.}

Let $I$ be the range of $(u,Q)$ on $\Omega_0$, using $Q$ also
for the cell map. Since $\mu(\Omega_0)\ge1-\epsilon>0$, we have
$1\le |I|\le |U|\,|Q|$. For $v=(u_v,Q_v)\in I$ let $P_v$ be the
unique cell of $P$ containing $Q_v$. The weights used for the
measured action are
\[
 p_v=\mu\{z\in\Omega_0:(u(z),Q(z))=v\},\qquad
 \sum_v p_v=\mu(\Omega_0).
\]
We retain indices of measure zero. We also use arbitrary
nonnegative vectors $p$ with $M=\sum_v p_v\le1$, since splitting
a weight vector may decrease its total mass. For $A\subseteq I$
put $p^A_v=1_{\{v\in A\}}p_v$ and $p(A)=\sum_{v\in A}p_v$.
A cell of $P$ or $Q$ denotes its set of indices when used as $A$.
Cells missing $\Omega_0$ have empty index sets and contribute zero.

For $y\in Y$ and $0\le j\le n$ define
\[
       D_{y,j}(p)=D_{(A^j_{y,u_v})_v}(p),\qquad
       J_{y,j}(p)=D_{y,j}(p)-\sum_{A\in P} D_{y,j}(p^A).
\]
Then
\begin{equation}\label{eq:prefixbound}
     0\le D_{y,j}(p)\le\log |I|,\qquad
     0\le J_{y,j}(p)\le
           \sum_{A\in P:\,p(A)>0}p(A)\log\frac{M}{p(A)}.
\end{equation}
If $M=0$ both defects vanish by $\mathcal G(0)=0$ and the
sum is empty. Otherwise put $h_v=p_v f_{A^j_{y,u_v}}$ and
$h_A=\sum_{v\in A}h_v$. By \eqref{eq:prefixcut},
$h_v(H_*)\le p_v$, so \eqref{eq:mixentropy} gives
\[
 0\le D_{y,j}(p)\le\sum_{v:p_v>0}p_v\log(M/p_v).
\]
With $I_+=\{v:p_v>0\}$ and $\lambda_v=p_v/M$ on $I_+$,
concavity of $\log$ bounds this sum by
\[
 M\log\left(\sum_{v\in I_+}\lambda_v/\lambda_v\right)
 =M\log |I_+|\le\log |I|.
\]
For the grouped estimate, $D_{y,j}(p^A)$ equals
$\mathcal G(h_A)-\sum_{v\in A}\mathcal G(h_v)$, since the omitted
indices have zero weight. Each index occurs in exactly one
$P$-cell, so cancellation gives
\[
 J_{y,j}(p)=\mathcal G\left(\sum_{A\in P}h_A\right)
                         -\sum_{A\in P}\mathcal G(h_A).
\]
Now apply \eqref{eq:mixentropy} to the $h_A$ using
$h_A(H_*)\le p(A)$ and $\sum_{A\in P}p(A)=M$.

\paragraph{Splitting at a test.}
Fix $y$, $0\le i<n$ and a binary test supported on $S_i$.
Put $q_v=T_1(f_{X_{y,u_v,i}})$. For every nonnegative $p$ we have
\begin{equation}\label{eq:splitprefix}
       D_{y,i+1}(p)\le
               D_{y,i}(q p)+D_{y,i}((1-q)p)
                         \le D_{y,i}(p),
\end{equation}
where products of vectors are coordinatewise.
Indeed, write $b_{cv}=T_c(f_{B_{y,u_v,i}})$ for $c=0,1$.
The quotient image comparison in Section~\ref{c11:cuts}
and the unit mass of the density give
\[
 0\le b_{1v}\le q_v,\qquad 0\le b_{0v}\le1-q_v .
\]
The rounded flag may have mass less than one, so both inequalities
are needed. The prefix flags are supported on $\bigcup_{k<i}S_k$,
disjoint from $S_i$, which supports both the new factors and the
test. Thus \eqref{eq:testproduct} bounds $D_{y,i+1}(p)$ by
$\sum_{c=0,1} D_{y,i}((p_v b_{cv})_v)$. Coordinate monotonicity
in Lemma~\ref{lem:mixweight} gives the first inequality in
\eqref{eq:splitprefix}. Superadditivity gives the second since
$qp+(1-q)p=p$.

Taking the one-interval test $0\subset H_*$ with choice one
gives $q_v=1$ for all $v$ and proves that $D_{y,i}(p)$ is
nonincreasing in $i$ for each fixed $p$. Hence if
$j\le i<j+r\le n$, any test at $i$ as in
\eqref{eq:splitprefix} gives
\[
 \begin{aligned}
 D_{y,j+r}(p)&\le D_{y,i+1}(p)\\
 &\le D_{y,i}(qp)+D_{y,i}((1-q)p)\\
 &\le D_{y,j}(qp)+D_{y,j}((1-q)p).
 \end{aligned}
\]
The last line uses index monotonicity separately on the two
new vectors. The test determines $q$ independently of $p$,
so this estimate holds simultaneously for all weights produced
by later splits.

\paragraph{Contraction of the affinity.}
For distinct cells $A,B$ of $Q$ put $H_{AB}(p)=\sqrt{p(A)p(B)}$.
Write $a_1=(qp)(A)$, $a_0=((1-q)p)(A)$ and define $b_1,b_0$
likewise on $B$. For any $c>0$, Cauchy--Schwarz gives
\[
 \begin{aligned}
 \big(H_{AB}(qp)+H_{AB}((1-q)p)\big)^2
 &=(\sqrt{a_1b_1}+\sqrt{a_0b_0})^2\\
 &\le (c^{-1}a_1+c a_0)(c b_1+c^{-1}b_0).
 \end{aligned}
\]
Taking $c=1$ bounds the sum of the two affinities by $H_{AB}(p)$.
For a test separating the ordered pair $(A,B)$ in
\eqref{eq:testgap}, every index in $A$ has $q_v\ge2/3$ and
every index in $B$ has $q_v\le1/3$, since each is represented
on $\Omega_0$. With $c=\sqrt2$ the two factors are
\[
 \frac{2p(A)-a_1}{\sqrt2}\le\theta p(A),\qquad
 \frac{p(B)+b_1}{\sqrt2}\le\theta p(B),\qquad
 \theta=\frac{2\sqrt2}{3}<1.
\]
Thus the sum is at most $\theta H_{AB}(p)$, also when either
mass is zero.

\paragraph{Entropy and ordered pairs.}
Write $P(A)$ for the coarse cell containing the refined cell $A$.
We claim
\begin{equation}\label{eq:refineaff}
 J_{y,j}(p)\le
 \sum_{\substack{A,B\in Q\\ P(A)\ne P(B)}} H_{AB}(p).
\end{equation}
Indeed $\log(1+u^2)\le u$ for $u\ge0$, since the difference
$u-\log(1+u^2)$ vanishes at zero and has derivative
$(u-1)^2/(1+u^2)$. For a coarse cell $E$ of mass $x>0$, take
$u=\sqrt{(M-x)/x}$ to get
\[
 x\log(M/x)\le\sqrt{x(M-x)}
 =\left(\sum_{\substack{A,B\in Q\\ P(A)=E,\ P(B)\ne E}}
                 p(A)p(B)\right)^{1/2}
 \le\sum_{\substack{A,B\in Q\\ P(A)=E,\ P(B)\ne E}} H_{AB}(p).
\]
The last inequality follows by squaring the nonnegative sum.
A zero-mass cell contributes zero on both sides with the convention
in \eqref{eq:prefixbound}. On summing over $E$, each ordered
pair in \eqref{eq:refineaff} occurs once, for $E=P(A)$.
This proves the claim by \eqref{eq:prefixbound}.

\paragraph{Iteration over consecutive blocks.}
Choose a positive integer $L$ such that
$(|Q|-1)\theta^L\le\epsilon/2$ and put $K=L|Q|^2$.
These choices use only $Q,\epsilon$ and the absolute constant
$\theta$, so they can be made before prescribing $C$ in
\eqref{eq:loggrowth}. For every resulting family, $y\in Y$,
$0\le j\le n-Kr$ and nonnegative $p$ of mass at most one, we claim
\begin{equation}\label{eq:blockprefix}
       J_{y,j}(p)
          \le D_{y,j}(p)-D_{y,j+Kr}(p)+\epsilon/2 .
\end{equation}
Set $s_k=j+kr$ for $0\le k\le K$. Assign the ordered pairs in
$Q\times Q$ once each, in any fixed order, to the first $|Q|^2$
blocks $[s_k,s_{k+1})$ of integer indices, then repeat the order
for a total of $L$ cycles. For a pair in different coarse cells
with both cells meeting $\Omega_0$, choose a separating test
in its assigned block by \eqref{eq:testgap}. Otherwise use the
constant test with choice one. Fix all these tests for this $y,j$
and let $q_k$ be the vector of chances in block $k$.
The block form of \eqref{eq:splitprefix} holds for these choices
independently of the weights.

Start with the list $\mathcal W_K=(p)$. For $k=K-1,\ldots,0$,
replace each occurrence of $w$ in $\mathcal W_{k+1}$ by
$q_k w$ and $(1-q_k)w$ to form $\mathcal W_k$, retaining
multiplicities. At each step the weights are nonnegative and
sum coordinatewise to $p$, so each has mass at most one.
Summing the block inequality over the parent list gives
\[
 \sum_{w\in\mathcal W_{k+1}}D_{y,s_{k+1}}(w)
 \le\sum_{w\in\mathcal W_k}D_{y,s_k}(w).
\]
For each pair in \eqref{eq:refineaff}, the sum of its affinities
over the list cannot increase in this replacement. In its own
block it is at most $\theta$ times the previous sum, by applying
the contraction to every parent. If a cell misses $\Omega_0$,
all its affinities vanish throughout. Thus each pair contributes
at most $\theta^L H_{AB}(p)$ at the end. By Cauchy--Schwarz,
\[
 \sum_{\substack{A,B\in Q\\ A\ne B}}H_{AB}(p)
 =\left(\sum_{A\in Q}\sqrt{p(A)}\right)^2-M
 \le (|Q|-1)M .
\]
Here $M=\sum_v p_v$, and summing over all distinct ordered pairs
only enlarges the sum in \eqref{eq:refineaff}. Consequently
$\sum_{w\in\mathcal W_0}J_{y,j}(w)\le\epsilon/2$, also for $|Q|=1$.

For each $E\in P$ the restrictions $w^E$ sum to $p^E$.
Superadditivity in Lemma~\ref{lem:mixweight} therefore yields
\[
 \begin{aligned}
 D_{y,j+Kr}(p)&\le\sum_{w\in\mathcal W_0}D_{y,j}(w)\\
 &\le\epsilon/2+\sum_{E\in P}D_{y,j}(p^E)
 =\epsilon/2+D_{y,j}(p)-J_{y,j}(p).
 \end{aligned}
\]
Rearranging proves \eqref{eq:blockprefix}.

\paragraph{A common prefix.}
With $Q,r,K$ fixed, prescribe in $\mathrm{LT}$ a constant
\[
 C\ge (2/\epsilon+1)(1+\log |Q|)Kr .
\]
Only after obtaining the family, including $U$ and the map $u$,
form $I$ and take $N_0=\lceil 2(1+\log |I|)/\epsilon\rceil$.
All three cardinalities are positive and $|I|\le |Q|\,|U|$.
Since the logarithms are nonnegative,
\[
 1+\log |I|\le 1+\log |Q|+\log |U|
 \le (1+\log |Q|)(1+\log |U|).
\]
Rounding up adds at most one, so
\[
 1\le N_0\le (2/\epsilon+1)(1+\log |I|),\qquad
 N_0Kr\le C(1+\log |U|)\le n
\]
by \eqref{eq:loggrowth}. In particular the choice of $C$ requires
no advance bound on $|U|$.

Take the weights $p$ given by the measures on $\Omega_0$ and put
$R_l=\sum_{y\in Y}D_{y,lKr}(p)$ for $0\le l\le N_0$.
By \eqref{eq:prefixbound},
\[
 \sum_{l=0}^{N_0-1}(R_l-R_{l+1})=R_0-R_{N_0}\le |Y|\log |I|.
\]
Hence some $0\le l<N_0$ satisfies
$R_l-R_{l+1}\le |Y|\log |I|/N_0\le |Y|\epsilon/2$.
Set $j=lKr$. Since $j+Kr\le n$, we may sum
\eqref{eq:blockprefix} over $y$ at this one index to obtain
\begin{equation}\label{eq:smallprefix}
 \sum_{y\in Y} J_{y,j}(p)
 \le R_l-R_{l+1}+|Y|\epsilon/2\le |Y|\epsilon .
\end{equation}
The index is selected from the aggregate decreases before choosing
the separating tests for this block. Those tests may vary with
$y$.

\subsection{The cell maps}\label{c11:cellmaps}

\sectionopening{In this subsection, we prove Theorem~\ref{thm:logtests}:
the flags $A^j_{y,u}$ at the index $j$ of \eqref{eq:smallprefix} give
families $\psi,\psi'$ and maps $g_{\gamma,A}$ satisfying
\eqref{eq:psigain} and \eqref{eq:psimove}, and
Theorems~\ref{thm:gluestage}, \ref{thm:stage} and~\ref{thm:rankstate}
apply.}

\begin{proof}[Proof of Theorem~\ref{thm:logtests}]
\proofstep{The partition and the maps $g_{\gamma,A}$}
Fix finite $F\subseteq G$ containing $1$ and a finite family
$\mathcal P$ of measurable sets. Choose $0<\epsilon<1$ with
$(1+4|F|)\epsilon\le\delta$. Exhaust $D$ by increasing finite
sets containing $1$. The corresponding sets
\[
 E_S=\bigcap_{\gamma\in F}\{z:b(\gamma,z)\in S\}
\]
are measurable by \eqref{eq:colourcocycle} and measurability of $b$.
They increase to $\Omega$ since for each $z$ only finitely many
values are needed. By continuity from below choose $S$ with
$\mu(E_S)\ge1-\epsilon$ and write $E=E_S$.

Let $P$ be the partition into nonempty atoms generated by
$\mathcal P$, $E$ and the finitely many sets
$E\cap\{z:b(\gamma,z)=s\}$ for $\gamma\in F$, $s\in S$.
This finite measurable partition refines every set of $\mathcal P$.
For each cell $A\subseteq E$ and each $\gamma\in F$ there is
a unique $s_{\gamma,A}\in S$ with $b(\gamma,z)=s_{\gamma,A}$
throughout $A$. Apply $\mathrm{LT}$ and
Subsections~\ref{c11:cuts} and~\ref{c11:common} with these
$S,P,\epsilon$.

Put $V=\bigoplus_{y\in Y}H_*$ and write $\iota_y:H_*\to V$
for the summand inclusions. For a permutation $\sigma$ of $Y$
let $T_\sigma$ be the morphism specified by
$T_\sigma\iota_y=\iota_{\sigma y}$. The direct sum property
gives $T_\sigma T_\tau=T_{\sigma\tau}$ by evaluation on each
summand, and $T_{\sigma^{-1}}$ is its inverse.
For $\gamma\in F$ set
\[
 g_{\gamma,A}=
 \begin{cases}
 T_{\pi_{s_{\gamma,A}}},& A\subseteq E,\\
 1_V,& A\subseteq\Omega\setminus E .
 \end{cases}
\]
All these maps are injective and $g_{1,A}=1_V$ by
$b(1,z)=1$ and $\pi_1=1$. If $\gamma,\eta,\gamma\eta\in F$
and $z,\eta z\in E$, then $a=b(\gamma,\eta z)$,
$c=b(\eta,z)$ and $ac=b(\gamma\eta,z)$ all belong to $S$.
Thus \eqref{eq:loggrowth} gives on all of $V$
\[
 g_{\gamma,P(\eta z)}g_{\eta,Pz}
 =T_{\pi_a\pi_c}=T_{\pi_{ac}}=g_{\gamma\eta,Pz}.
\]
This calculation uses the cell of $\eta z$ for the left factor.
It requires no invariance of $E$.

\proofstep{The families $\psi_{zk}$}
Fix the common $j$ of \eqref{eq:smallprefix}. Denote the integer
used for the mesh in Section~\ref{c11:cuts} by $m_0$, reserving
$m$ for the mass in \eqref{eq:psigain}. Set
\[
 N=m_0^j,\qquad h=N^2,\qquad J=\{1,\ldots,h\}.
\]
Every factor $B_{y,u,i}$ vanishes above $m_0$ and has positive
step endpoints in $m_0^{-1}\mathbf N$. Starting with the endpoint
$1$ of $A^0$, each product takes its endpoints among products
of previous endpoints. Thus every $A=A^j_{y,u}$ vanishes above
$N$ and has positive endpoints in $N^{-1}\mathbf N$.
In particular $h/N=N$ covers the entire range. For $j=0$
this gives $N=h=1$ and the single cut $A^0(1)=H_*$.

By left continuity $A$ is constant with value $A(k/N)$ on
$((k-1)/N,k/N]$. Hence for every $W\subseteq H_*$,
\[
 \sum_{k\in J}d\big(A(k/N)\cap W\big)=N f_A(W).
\]
The same grid works for
every $y,u$, so it also integrates the excess between any two
such flags by summing the endpoint values and dividing by $N$.

For $k\in J$ put
\[
 \psi_{zk}=
 \begin{cases}
 \displaystyle\bigoplus_{y\in Y} A^j_{y,u(z)}(k/N),&z\in\Omega_0,\\
 0,&z\notin\Omega_0 .
 \end{cases}
\]
These families are simple since $\Omega_0$ and the finitely many
fibres of $u$ are measurable. Set $m=N|Y|>0$. On $\Omega_0$,
additivity of length, the identity with $W=H_*$ and
\eqref{eq:prefixcut} give
\[
 (1-\epsilon)m\le
 N\sum_{y\in Y} f_{A^j_{y,u(z)}}(H_*)
 =\sum_{k\in J}d\psi_{zk}\le m .
\]
The upper bound holds everywhere by the zero extension.

\proofstep{The bound on $\mathcal G$}
Order $Y$ and put
$V_{\le y}=\sum_{y'\le y}\iota_{y'}H_*$ and $V_{<y}=\sum_{y'<y}\iota_{y'}H_*$.
For any $Z\subseteq V$ let $Z_y$ be the image of $Z\cap V_{\le y}$
under projection to coordinate $y$. The kernel is $Z\cap V_{<y}$,
so summing the successive differences of lengths gives
$dZ=\sum_y dZ_y$. If $W=\bigoplus_y W_y$, the corresponding
image of $(Z\cap W)\cap V_{\le y}$ is contained in both $Z_y$
and $W_y$. Hence
\[
 d(Z\cap W)\le\sum_y d(Z_y\cap W_y).
\]
Equality holds for a direct sum $Z=\bigoplus_y Z_y$, since the
intersection then splits coordinatewise.

For $E=\Omega$ or a cell of $P$, let $f_E$ be the integral in
Section~\ref{c11:families} over $E$, so $f_\Omega=f$.
Write $I_\Omega=I$ and $I_E=\{v\in I:P_v=E\}$ for a cell.
On $H_*$ put
\[
 h_{y,E}=\sum_{v\in I_E}p_v f_{A^j_{y,u_v}}.
\]
Apply the intersection inequality to $W=\psi_{zk}$, sum over $k$
and integrate over $E$. The zero extension removes $E\setminus
\Omega_0$. Each remaining fibre indexed by $v$ has measure $p_v$,
and the endpoint sum in coordinate $y$ is $N f_{A^j_{y,u_v}}(Z_y)$.
Thus for $t\ge0$,
\[
 f_E(Z)-t\,dZ
 \le\sum_y\big(Nh_{y,E}(Z_y)-t\,dZ_y\big)
 \le\sum_y P_{Nh_{y,E}}(t).
\]
For each fixed $t$, choose coordinate maximizers by
Lemma~\ref{c11:lem-Pf}(a) and take their direct sum. Both inequalities
become equalities. In particular $P_{f_E}(t)=\sum_y P_{Nh_{y,E}}(t)$.
Taking $Z=V$ in the first equality case also gives
$f_E(V)=\sum_y Nh_{y,E}(H_*)$. The cutoff terms in \eqref{eq:gibbs}
therefore add at every $s$, and integrating the absolutely integrable
differences by Lemma~\ref{c11:lem-Pf}(b) yields
$\mathcal G(f_E)=\sum_y\mathcal G(Nh_{y,E})$.

For each $y$, $h_{y,\Omega}=\sum_{E\in P}h_{y,E}$. Thus the
$N\log N$ terms in \eqref{eq:mixscale} cancel, giving
\[
 \begin{aligned}
 \mathcal G(f)-\sum_{E\in P}\mathcal G(f_E)
 &=N\sum_y\left(\mathcal G(h_{y,\Omega})
                   -\sum_{E\in P}\mathcal G(h_{y,E})\right)\\
 &=N\sum_y J_{y,j}(p)\le N|Y|\epsilon=\epsilon m .
 \end{aligned}
\]
The second equality is the grouped cancellation proved for
\eqref{eq:prefixbound}, and the inequality uses \eqref{eq:smallprefix}.

\proofstep{The families $\psi'_{zk}$}
Set $\Omega_1=\bigcap_{\eta\in F}\eta^{-1}(\Omega_0\cap E)$.
It is measurable, and invariance of $\mu$ gives
\[
 \mu(\Omega_1^c)\le\sum_{\eta\in F}\mu\big(\eta^{-1}
                  (\Omega_0^c\cup E^c)\big)\le 2|F|\epsilon .
\]
On $\Omega_1$ put
\[
 \psi'_{zk}=\bigcap_{\eta\in F}g_{\eta,Pz}^{-1}\psi_{\eta z,k},
\]
and take zero elsewhere. These subspaces are constant on the
finite measurable partition recording membership in $\Omega_1$,
the cell $Pz$ and the values of all $\psi_{\eta z,k}$ for
$\eta\in F$, $k\in J$. Indeed the latter are simple by measurability
of the action and simplicity of the original families.
Since $1\in F$ and $g_{1,Pz}=1_V$, the intersection lies in
$\psi_{zk}$. Its $\gamma$-term gives
$g_{\gamma,Pz}\psi'_{zk}\subseteq\psi_{\gamma z,k}$.
For $z\in\Omega_1$ and $\eta\in F$, both $z$ and $\eta z$
belong to $E$, so the composition calculation above applies on
$V$. Off $\Omega_1$ both conditions of \eqref{eq:psimove}
hold on the zero subspace.

\proofstep{The bound on $f'(V)$}
Fix $z\in\Omega_1$ and $k\in J$. Write $X=\psi_{zk}$ and
$W_\eta=g_{\eta,Pz}^{-1}\psi_{\eta z,k}$. The map
\[
 X\longrightarrow\bigoplus_{\eta\in F}X/(X\cap W_\eta)
\]
with the quotient maps as components has kernel $\psi'_{zk}$.
Bounding the length of its image by that of its target and
using the isomorphisms $g_{\eta,Pz}$ gives
\[
 d\psi_{zk}-d\psi'_{zk}
 \le\sum_{\eta\in F}\operatorname{exc}
           (g_{\eta,Pz}\psi_{zk},\psi_{\eta z,k}).
\]
For a fixed $\eta$ put $s=b(\eta,z)\in S$. The source summand
$y$ moves to $\pi_s y$, and $z,\eta z\in\Omega_0$. Intersections
of the two direct sums split in these coordinates. Thus by the
common endpoint grid and \eqref{eq:prefixexc},
\[
 \begin{aligned}
 &\sum_{k\in J}\operatorname{exc}
           (g_{\eta,Pz}\psi_{zk},\psi_{\eta z,k})\\
 &\quad=N\sum_{y\in Y}\int_0^\infty
 \operatorname{exc}\big(A^j_{y,u(z)}(t),
                  A^j_{\pi_s y,u(\eta z)}(t)\big)\,dt
 \le \tfrac32\epsilon m .
 \end{aligned}
\]
Combining this with the original lower bound on $\Omega_0$
gives, for all $z\in\Omega$,
\[
 \sum_{k\in J}d\psi'_{zk}
 \ge m\left(1-\epsilon-\tfrac32|F|\epsilon
                        -1_{\Omega_1^c}(z)\right).
\]
Indeed outside $\Omega_1$ the right side is nonpositive.
Integration gives
\[
 f'(V)\ge m\big(1-(1+\tfrac72|F|)\epsilon\big)
       \ge (1-\delta)m
\]
by the choice of $\epsilon$. Together with the pointwise upper
bound and the estimate for $\mathcal G$, this proves
\eqref{eq:psigain}.

\proofstep{Passage to the action hypotheses}
Fix any desired approximation error $\xi>0$ and take an integer
$R\ge\max\{6,6/\xi\}$. Put
\[
 a=1/R,\qquad \delta=\min\{a,a\log(1+a)/3\}.
\]
Then $0<a\le1/6$, $0<\delta\le a$ and
$3\delta\le a\log(1+a)$. For each prescribed $F,\mathcal P$
use the construction above with this $\delta$ and, for instance,
$\epsilon=\delta/(1+4|F|)$. Theorem~\ref{thm:gluestage} applies
to the resulting partition and families in the common category
and gives error $6a\le\xi$. The same choices satisfy
\eqref{eq:stageerror} and \eqref{eq:spreadrank} with the larger
tolerance $\xi$, while the exact algebraic requirements are unchanged.

Thus the approximations exist for every $F,\mathcal P,\xi$.
The countability of $G$ and the countable dense family of measurable
sets modulo the measure distance are precisely the assumptions
used for the exhaustion in Theorem~\ref{thm:stage}. It supplies
the three action hypotheses in the allowed enlargement.
Only now, under the additional geometric assumptions including
\eqref{eq:nearformal}, do we apply Theorem~\ref{thm:rankstate}
to obtain the stated conclusion. The construction of the common
category by Proposition~\ref{prop:fieldlimits} uses Theorem~\textup{(X)} at $p$.
\end{proof}

The block length $r$ may depend on $\epsilon$ and $P$, but
$Q$ and $r$ are fixed before $C$ in \eqref{eq:loggrowth}:
if they grew with $C$, the comparison $N_0Kr\le n$ would be
unjustified.

\section{Finite flags and entropy of partitions}
\label{sec:entropic}

\sectionopening{In this section, we construct, for a finite uniform
probability space $X$, finite flags $Y_P$ indexed by the partitions $P$
of $X$ whose distances are controlled by entropies
(Theorem~\ref{thm:entropic}). They are used in the tests of
Section~\ref{sec:interpolatetests}, which verify $\mathrm{LT}$ for
actions with linear coordinates in Section~\ref{sec:adeltests}. Only
finite tests occur: we use distances and an ordering of pairs of jump
points, and no joint law for all the partitions. We keep the family of
Proposition~\ref{prop:fieldlimits}, constructed in
Theorem~\ref{thm:hardflag}; its existence uses
Theorem~\textup{(X)} of Section~\ref{sec:shortwords}.
Subsection~\ref{c12:defect} introduces the defects $p_s(a)$,
Subsection~\ref{c12:rate} proves their logarithmic rate, and
Subsection~\ref{c12:uniform} proves Theorem~\ref{thm:entropic}.}

\subsection{Entropy conventions}\label{c12:entropy}

\sectionopening{In this subsection, we fix the entropy notation, record
the elementary inequalities (Lemma~\ref{c12:lem-entropy}) used in
Sections~\ref{sec:entropic}--\ref{sec:adeltests}, and state
Theorem~\ref{thm:entropic}.}

Use finite probability spaces. Write $P\le Q$ when
$P$ is determined by $Q$, and $P\vee Q$ for the
common refinement. We identify a variable with its
partition into fibres. Put
\[
 H(P)=-\sum_{A\in P}\Pr(A)\log_2\Pr(A),\qquad
 H(P\mid Q)=H(P\vee Q)-H(Q),
\]
taking zero terms at probability zero.
Here $H(P)$ is the entropy with logarithms to base $2$, while $H$
without a partition is the object of length one.
Write $\bot,\top$ for the one-cell and singleton
partitions respectively. Products $P^M$ record the
$M$ outcomes separately on independent copies.

\begin{lemma}\label{c12:lem-entropy}
Let $P,Q,R$ be partitions of a finite probability space, and write
$H_B(P)$ for the entropy of the vector
$(\Pr(A\cap B)/\Pr(B))_{A\in P}$ when $\Pr(B)>0$.
In weighted sums of conditional entropies we omit cells of mass zero.
\begin{enumerate}[label=(\alph*)]
\item $H(P\mid Q)=\sum_{B\in Q}\Pr(B)H_B(P)\ge0$ and
$H(P\mid Q\vee R)\le H(P\mid Q)$.
\item We have
\begin{equation}\label{eq:partitioncost}
 \begin{aligned}
 H(P\vee Q\mid R)&=H(Q\mid R)+H(P\mid Q\vee R),\\
 H(P\mid R)&\le H(Q\mid R)+H(P\mid Q).
 \end{aligned}
\end{equation}
\item $H(P\vee Q)\le H(P)+H(Q)$, with equality if $P,Q$ are
independent.
\item For probabilities $p_j$ and probabilities $q_j>0$ on the same
finite set,
\[
               -\sum p_j\log_2 p_j\le-\sum p_j\log_2 q_j .
\]
In particular $H(P)\le\log_2 d$ if $P$ has at most $d$ cells.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Write $b=\Pr(B)$ and $u_B(A)=\Pr(A\cap B)/b$ for $b>0$.
The contribution of the cells inside $B$ to $H(P\vee Q)$ is
\[
 -\sum_{A:\,u_B(A)>0} b u_B(A)\log_2(bu_B(A))
 =-b\log_2 b+bH_B(P).
\]
A null cell contributes zero. Summing and subtracting $H(Q)$ gives
the formula, whose terms are nonnegative since $u_B(A)\le1$.
For fixed $B$ of positive mass, let $D$ run over the positive-mass
cells of $Q\vee R$ inside $B$. Then
$u_B=\sum_D(\Pr(D)/b)u_D$ by additivity, and the weights sum to one.
The function $h(x)=-x\log_2 x$ has second derivative
$-1/(x\log 2)$ on $(0,1)$ and extends continuously by $h(0)=0$.
Thus concavity applied in each coordinate and summed over $A$ gives
$bH_B(P)\ge\sum_D\Pr(D)H_D(P)$. Summing over $B$ proves the claim.

(b) Insert and subtract $H(Q\vee R)$ in $H(P\vee Q\vee R)-H(R)$
to obtain the first identity in \eqref{eq:partitioncost}. Exchanging
$P$ and $Q$ shows that its left side exceeds $H(P\mid R)$ by
$H(Q\mid P\vee R)\ge0$. Bound $H(P\mid Q\vee R)$ by $H(P\mid Q)$
in the original identity to get the second assertion.

(c) Take $R=\bot$ in the identity and use
$H(P\mid Q)\le H(P\mid\bot)=H(P)$. Under independence each
$u_B$ equals the unconditional vector, giving equality by (a).

(d) For $S=\{j:p_j>0\}$, concavity of the logarithm gives
\[
 \sum_{j\in S}p_j\log_2(q_j/p_j)
 \le \log_2\Bigl(\sum_{j\in S}q_j\Bigr)\le0.
\]
Rearranging gives the bound. Pad the cell probabilities by zeros to
length $d$ and use $q_j=1/d$ throughout.
\end{proof}

\begin{theorem}\label{thm:entropic}
Assume a family as in Proposition~\ref{prop:fieldlimits}.
For each nonempty finite uniform
probability space $X$ and $\epsilon>0$ there are
mean zero finite flags $Y_P$ on $H$ for all partitions
of $X$, such that
\begin{equation}\label{eq:entropic}
 \begin{aligned}
 d(Y_P,Y_Q)^2&\ge 2H(P\vee Q)-H(P)-H(Q)-\epsilon,\\
 d(Y_P,Y_Q)^2&\le H(Q)-H(P)+\epsilon\qquad(P\le Q).
 \end{aligned}
\end{equation}
We use the normalized distance of
Lemma~\ref{lem:flagmetric}, also at intermediate
steps on $H^I$.
\end{theorem}

\subsection{The defect of a splitting}\label{c12:defect}

\sectionopening{In this subsection, we attach to a triple $s$ the
defects $p_s(a)$ of the splittings by $x\circ\pi_i$, and prove the
inequalities of Lemma~\ref{c12:lem-defect} and the bound of
Lemma~\ref{lem:pricegrowth}; both are used in
Subsections~\ref{c12:rate} and~\ref{c12:uniform}.}

In the family of Proposition~\ref{prop:fieldlimits} call a positive
integer $n$ admissible if it has data as in \eqref{eq:hardflag}
with the fixed constant $K$ of that family. The admissible integers
are unbounded. Fix such data, with
$\Sigma,n$ and the signs $y_{jl}$ fixed. A \emph{triple} is
$s=(I,\pi,F)$, where $F$ is a flag with index set $I$ and
$\pi=(\pi_i)_{i\in I}$ are permutations of $\Sigma$; we start with
$I=\alpha$, and $I$ may increase in successive steps. For a map $f$ on
an index set let $P_f$ be the nearest projection onto flags split by
$f$, as above, and call $d(J,P_fJ)$ the \emph{defect} of $f$ at a flag
$J$. Then
\[
 d(J,P_{f'}J)\le d(J,P_fJ)\ \ (f'\text{ determined by }f),\qquad
 d(J,P_{(f,g)}J)\le d(J,P_fJ)+d(J,P_gJ).
\]
For the first assertion each fibre projection for $f'$ is a sum
of fibre projections for $f$, so the admissible class enlarges.
For the second, $P_gP_fJ$ splits for both maps by
Lemma~\ref{c06b:lem-splitproj}(b), hence for the pair by (d).
Using it as a competitor and applying (c) gives
\[
 d(J,P_{(f,g)}J)\le d(J,P_fJ)+d(P_fJ,P_gP_fJ)
 \le d(J,P_fJ)+d(J,P_gJ).
\]
The Pythagorean inequality for these splitting projections follows
from Lemma~\ref{c06:lem-sublattice} applied to the closed sublattice
of subspaces stable under the fibre projections.

For a finite set $A$ with $|A|=a\ge1$ use the index set
$A^\Sigma\times I$, repeat $F$ over $x\in A^\Sigma$, and project to
splitting by
\[
                         (x,i)\longmapsto x\circ\pi_i.
\]
Write $p_s(a)$ for this defect and $s[a]$ for the new triple, with the
projected flag and the permutations inherited from $i$. Relabelling $A$ permutes
the copies isometrically and relabels the fibres, leaving the
minimum unchanged. If $q:A\to B$ is onto with equal fibre sizes,
choose bijections from a fixed set $C$ to the individual fibres.
This identifies $A^\Sigma$ with $B^\Sigma\times C^\Sigma$ so that
$(q\circ x)\circ\pi_i$ depends only on the $B^\Sigma$ coordinate
and $i$. Both flag and map are therefore repetitions over
$C^\Sigma$. By Lemma~\ref{c06b:lem-splitproj}(e) the defect is
$p_s(|B|)$, and the minimizing flag itself repeats by the proof
of that lemma. More generally we split by maps
$(x,i)\mapsto L(x)\circ\pi_i$ with $L(x)$ a tuple indexed by $\Sigma$.

\begin{lemma}\label{c12:lem-defect}
For $a,b\ge1$,
\begin{align}
    p_{s[a]}(b)&\le p_s(b),&
    p_s(ab)^2&\ge p_s(a)^2+p_{s[a]}(b)^2,
                                            \label{eq:nextprice}\\
    p_s(a)&\le p_s(b)+2p_s(2) &&(a\le b).
                                            \label{eq:compareprice}
\end{align}
For every nonempty finite set $E$ and every
$L:E\to\{0,1\}^\Sigma$, the map $(x,i)\mapsto L(x)\circ\pi_i$
has defect at most $2p_s(2)$ at the repetition of $F$ over $x\in E$.
\end{lemma}
\begin{proof}
\proofstep{Proof of \eqref{eq:nextprice}}
Take $|A|=a$, $|B|=b$ and repeat $F$ to a flag $J$ on copies
indexed by $(A\times B)^\Sigma\simeq A^\Sigma\times B^\Sigma$.
Write $f(x,y,i)=x\circ\pi_i$ and $g(x,y,i)=y\circ\pi_i$.
The splitting map for $A\times B$ is $(f,g)$ up to relabelling. Thus for
$J_1=P_fJ$ and $J'=P_{(f,g)}J$ we have
\[
 d(J,J_1)=p_s(a),\qquad d(J,P_gJ)=p_s(b),\qquad
 d(J,J')=p_s(ab).
\]
As $J_1$ repeats the flag of $s[a]$ over $B^\Sigma$ and the
permutation attached to $(x,i)$ remains $\pi_i$, we obtain by
Lemma~\ref{c06b:lem-splitproj}(c)
\[
 p_{s[a]}(b)=d(J_1,P_gJ_1)\le d(J,P_gJ)=p_s(b).
\]
Now $J'$ splits for $f$, so the Pythagorean inequality applies
with competitor $J'$. It also splits for $g$, so
$d(J_1,J')\ge d(J_1,P_gJ_1)$. Consequently
\[
 p_s(ab)^2\ge d(J,J_1)^2+d(J_1,J')^2
          \ge p_s(a)^2+p_{s[a]}(b)^2 .
\]
This argument requires no commutation of the nearest projections.

\proofstep{Binary maps}
Repeat once more over $z\in\{0,1\}^\Sigma$. The enlarged flag is
a copy of $F$ at each $(x,z)$. Consider the two maps
\[
 f(x,z,i)=z\circ\pi_i,\qquad
 g(x,z,i)=(z+L(x))\circ\pi_i
\]
with addition modulo two. The first has defect $p_s(2)$ by
repetition over $E$. The involution $(x,z)\mapsto(x,z+L(x))$
permutes whole copies independently of $i$. It fixes the enlarged
flag and carries the first map to the second, so their defects
agree. Their sum is $L(x)\circ\pi_i$, whose defect is thus bounded
by that of the pair, at most $2p_s(2)$. Removing the repetitions
over $z$ preserves this defect by Lemma~\ref{c06b:lem-splitproj}(e).

\proofstep{Proof of \eqref{eq:compareprice}}
Suppose $1\le a\le b$. On $A=\{0,\ldots,ab-1\}$ put
$r(u)=\lfloor u/b\rfloor$ and $t(u)=\lfloor u/a\rfloor$.
The fibres of $r$ are $a$ intervals of length $b$, and those of
$t$ are $b$ intervals of length $a$. Thus the maps
$r\circ x\circ\pi_i$ and $t\circ x\circ\pi_i$ on copies
$x\in A^\Sigma$ have defects $p_s(a)$ and $p_s(b)$ respectively.
If $t(u)=t(v)$ then $|u-v|\le a-1<b$, so
$|r(u)-r(v)|\le1$. Equal parity now forces $r(u)=r(v)$.
This includes $a=1$ and $a=b$. Applying this implication separately
at each coordinate $j\in\Sigma$ shows that $t\circ x\circ\pi_i$ together
with $L(x)\circ\pi_i$, where $L(x)(j)=r(x(j))\bmod 2$, determines
$r\circ x\circ\pi_i$ even across different copies and indices.
The joint defect bound and the binary estimate with $E=A^\Sigma$
give $p_s(a)\le p_s(b)+2p_s(2)$.
\end{proof}

\begin{lemma}\label{lem:pricegrowth}
For the initial triple and all its successors,
\[
       \sqrt n\,p_s(a)\le 2K\sqrt k
                \qquad (a\le 2^k,\ k\in\Z_{\ge0}).
\]
\end{lemma}
\begin{proof}
The first inequality of \eqref{eq:nextprice} propagates the
bound to every finite succession of splittings. For the initial
triple we prove more generally that on copies indexed by any
nonempty finite set $E$, the defect of
$(x,i)\mapsto L(x)\circ\pi_i$ is at most $2K\sqrt{k/n}$
for every $L:E\to A^\Sigma$ with $1\le |A|\le 2^k$.
Taking $E=A^\Sigma$ and $L$ the identity then suffices.
For $k=0$ the map is constant and the defect vanishes.

\proofstep{Moving the flag}
Choose an injection $A\hookrightarrow\{0,1\}^k$ and let
$x_h\in\{0,1\}^\Sigma$ be the $h$-th coordinate of the image of $L(x)$
in $(\{0,1\}^k)^\Sigma$.
Use addition modulo two. Write $J$ for the repetition of $F$ over
$(x,u)$ with $x\in E$ and $u=(u_1,\ldots,u_k)$ ranging over all
$k$-tuples of binary vectors on $\Sigma$. For each $h$ use the
coordinate permutations
\[
 Q_h:\ u_h\longmapsto u_h\circ\pi_i,\qquad
 T_h:\ u_h\longmapsto u_h+x_h,
\]
fixing $x,i$ and all other $u_j$. We act by sending a coordinate
to its indicated destination. The permutation $T_h$ preserves $J$
since it permutes whole copies. For fixed $x$ and $(u_j)_{j\ne h}$
the action of $Q_h$ is exactly that in \eqref{eq:hardflag}.
Averaging the squared distances over identical blocks by
\eqref{eq:flaglaw} gives $d(J,Q_hJ)\le K/\sqrt n$.
The conjugate $\tau_h=Q_hT_hQ_h^{-1}$ sends $u_h$ to
$(u_h\circ\pi_i^{-1}+x_h)\circ\pi_i=u_h+x_h\circ\pi_i$.
It fixes $Q_hJ$, so by isometry
\[
 d(J,\tau_hJ)\le d(J,Q_hJ)+d(\tau_hQ_hJ,\tau_hJ)
 \le 2K/\sqrt n .
\]
These translations are involutions and commute since their increments
depend only on the unchanged $x,i$. Thus $\tau=\prod_h\tau_h$
is an involution and \eqref{eq:involutions} gives
\[
 d(J,\tau J)^2\le\sum_h d(J,\tau_hJ)^2\le 4K^2 k/n .
\]

\proofstep{Projection}
Put $U(x,u,i)=u$ and $V=U\circ\tau^{-1}=(u_h+x_h\circ\pi_i)_h$.
Since $J$ splits for $U$, transporting its fibre projections by
$\tau$ shows that $\tau J$ splits for $V$. Hence
$d(J,P_VJ)\le d(J,\tau J)$. By Lemma~\ref{c06b:lem-splitproj}(b,d),
$P_VJ$ still splits for $U$ and therefore for $(U,V)$.
Adding the two maps recovers the coordinates of the image of $L(x)\circ\pi_i$,
so $P_VJ$ is a competitor for that splitting as well.
The latter map ignores $u$, and part (e) of the same lemma
removes the extra copies without changing its defect. This proves
the asserted bound.
\end{proof}

\subsection{Stabilization and the logarithmic rate}\label{c12:rate}

\sectionopening{In this subsection, we compare the defects with the
width of Theorem~\ref{thm:hardflag} (Lemma~\ref{c12:lem-width}),
choose triples on which the normalized defects $D_s(a)$ are almost
stable (Lemma~\ref{c12:lem-stable}), and prove that their limits grow
like $\rho\log_2 a$ (Lemma~\ref{c12:lem-rate}). These are the
ingredients of the proof of Theorem~\ref{thm:entropic} in
Subsection~\ref{c12:uniform}.}

Let $\mathcal W(s)$ denote the expected width in the second line of
\eqref{eq:hardflag}, using the current permutations and flag. Here we
consider triples with jump points in $[-1,1]$. Repetition and
Lemma~\ref{c06:lem-sublattice} preserve this condition at every step.

\begin{lemma}\label{c12:lem-width}
For every such triple $s$ and $a\ge1$,
\begin{equation}\label{eq:widthprice}
 \mathcal W(s)\le4n p_s(2),\qquad
 \mathcal W(s)-\mathcal W(s[a])\le2\sqrt n\,p_s(a).
\end{equation}
\end{lemma}
\begin{proof}
For flags $F,G$ on the same index set $I$ and a real function $f$
on $I$, put $\|f\|_2^2=|I|^{-1}\sum_i f(i)^2$.
Apply \eqref{eq:metriccs} with $J=[f]$, $O=0$ and both orders of
$F,G$ in the first two slots. Expanding squared distances cancels
the norm terms and gives
\[
 |\langle F,[f]\rangle-\langle G,[f]\rangle|
 \le d(F,G)d([f],0)=d(F,G)\|f\|_2 .
\]
The last equality follows from the coordinate jump distribution.
Adding the estimate for $-f$ gives
$|W_F(f)-W_G(f)|\le 2d(F,G)\|f\|_2$.

For $T\subseteq\{1,\ldots,n\}$ and $m=|\Sigma|$ write
\[
 f_T(i)=m^{-1/2}\sum_{j\in\Sigma}\sum_{l\in T}
                   \xi_{jl} y_{\pi_i(j),l}.
\]
For each fixed $i$ the mixed terms in the expected square vanish
by independence and centering of the signs. The $m|T|$ diagonal
terms each contribute $1/m$, since $y_{\pi_i(j),l}^2=1$.
Thus $\mathbb E_\xi\|f_T\|_2^2=|T|$, with no independence
required across $i$. By Cauchy--Schwarz,
\[
 \left|\mathbb E_\xi W_F(f_T)-\mathbb E_\xi W_G(f_T)\right|
 \le 2\sqrt{|T|}\,d(F,G).
\]
For the full set of columns repeat $F$ and $f_T$ over $A^\Sigma$,
where $|A|=a$. Their width is unchanged since the intersection
dimensions and the denominator in \eqref{eq:flaglaw} scale by
the same factor for each of the two pairings. The projected flag
of $s[a]$ is at distance $p_s(a)$ from the repeated flag, and
the inherited permutations give precisely the repeated test.
The estimate therefore proves the second inequality.

For a single column $l$ put
$b_l(j)=(1+y_{j,l})/2\in\{0,1\}$ and put $r_l(i)=b_l\circ\pi_i$.
Lemma~\ref{c12:lem-defect} with a singleton copy set gives
$d(F,P_{r_l}F)\le2p_s(2)$. For fixed $\xi$, the function
$f_{\{l\}}$ is determined by $r_l$. Each of its upper level sets
is a union of fibres, so every cut of $P_{r_l}F$ splits across
that set and its complement. The dimension deficit in
\eqref{eq:width} is therefore zero and $W_{P_{r_l}F}(f_{\{l\}})=0$.
The estimate with $|T|=1$ gives $\mathbb E_\xi W_F(f_{\{l\}})\le
4p_s(2)$. Summing over $l$ and using the subadditivity of
Lemma~\ref{lem:width} proves the first inequality.
\end{proof}

Put $D_s(a)=n p_s(a)^2$.

\begin{lemma}\label{c12:lem-stable}
For every integer $N\ge2$ and every sufficiently large admissible
$n$ there is a triple $s$ obtained from the initial triple
by finitely many splittings such that
\begin{equation}\label{eq:pricestable}
 \begin{aligned}
 D_s(2)&\ge(8K)^{-2},\\
 D_{s[a]}(b)&\ge D_s(b)-1/N
                                      &&(1\le a,b\le N).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
We can replace $1/N$ in the second inequality by any prescribed
$\eta>0$, allowing the threshold for $n$ to depend on $N,\eta$.
Before choosing $n$, set
\[
 k=\lceil\log_2 N\rceil,\qquad B=2K\sqrt k,\qquad
 J=\lfloor NB^2/\eta\rfloor+1 .
\]
Take any admissible $n$ with $\sqrt n\ge4K B J$.
Keep this $n$ and the initial sign array fixed throughout.
For the initial triple and every successor $t$,
Lemma~\ref{lem:pricegrowth} gives $\sqrt n\,p_t(j)\le B$
for $1\le j\le N$. Thus
\[
 0\le \Phi(t):=\sum_{j=1}^N D_t(j)\le NB^2<J\eta .
\]
Whenever some $1\le a,b\le N$ satisfy
$D_{t[a]}(b)<D_t(b)-\eta$, replace $t$ by $t[a]$.
By \eqref{eq:nextprice} every summand is nonincreasing, and
the summand at $b$ drops by more than $\eta$. Consequently
$J$ replacements would make $\Phi$ negative. At the stopping
triple $s$ the required inequality holds simultaneously for all
pairs with tolerance $\eta$.

Each replacement decreases the expected width by at most $2\sqrt n\,p_t(a)\le2B$ by \eqref{eq:widthprice}. The initial lower
bound in \eqref{eq:hardflag} and the choice of $n$ now yield
\[
 4n p_s(2)\ge\mathcal W(s)
 \ge \frac{\sqrt n}{K}-2BJ\ge\frac{\sqrt n}{2K},
\]
where the first inequality is again \eqref{eq:widthprice}.
Dividing by $4\sqrt n$ and squaring gives
$D_s(2)\ge(8K)^{-2}$. Taking $\eta=1/N$ proves the lemma.
\end{proof}

\begin{lemma}\label{c12:lem-rate}
Along a diagonal subsequence of the triples of
Lemma~\ref{c12:lem-stable} as $N\to\infty$, the limits
$D(a)=\lim D_s(a)$ exist for all $a\in\Z_{\ge1}$, the number
$\rho=\sup_{a\ge2}D(a)/\log_2 a$ satisfies $0<\rho<\infty$, and
\begin{equation}\label{eq:pricerate}
                  \lim_{m\to\infty}D(m)/\log_2 m=\rho .
\end{equation}
\end{lemma}
\begin{proof}
For each $N\ge2$ choose a triple $s_N$ as in
Lemma~\ref{c12:lem-stable}, with the same $K$ throughout.
Write $D_N=D_{s_N}$. For every $a\ge1$, Lemma~\ref{lem:pricegrowth}
gives
\[
 0\le D_N(a)\le4K^2\lceil\log_2 a\rceil .
\]
Successively extract infinite subsequences on which the coordinates
$a=1,2,\ldots$ converge, each time retaining the previous limits.
Taking the $j$-th index of the $j$-th subsequence gives a strictly
increasing sequence along which every fixed coordinate converges.
Write $D(a)$ for its limit. In particular $D(1)=0$, and
\eqref{eq:pricestable} gives $D(2)\ge(8K)^{-2}$.

Fix positive integers $a,b$. For $N\ge\max(a,b)$,
\eqref{eq:nextprice} and \eqref{eq:pricestable} give
\[
 D_N(ab)\ge D_N(a)+D_{s_N[a]}(b)
           \ge D_N(a)+D_N(b)-1/N .
\]
The successor uses the same $n$ as $s_N$. Passing to the limit
at the three fixed arguments and using \eqref{eq:compareprice}
after multiplication by $\sqrt n$ gives
\[
 D(ab)\ge D(a)+D(b),\qquad
 \sqrt{D(a)}\le\sqrt{D(b)}+C\quad(a\le b),
 \qquad C=2\sqrt{D(2)} .
\]
Since $\lceil\log_2 a\rceil\le2\log_2 a$ for $a\ge2$,
we have $0<D(2)\le\rho\le8K^2$.

For $\eta>0$ choose $a\ge2$ with
$D(a)/\log_2 a>\rho-\eta/2$. For any integer $m\ge1$ put
$j=\lfloor\log_a m\rfloor$. Iterating the product inequality
from $D(1)=0$ and using $a^j\le m$ yields
\[
 (\rho-\eta/2)\log_2 m-D(a)
 \le jD(a)\le D(a^j)\le(\sqrt{D(m)}+C)^2 .
\]
Set $\delta=\eta/(2\rho)$. The cross term satisfies
$2C\sqrt{D(m)}\le\delta D(m)+C^2/\delta$, and
$D(m)\le\rho\log_2 m$ also holds for $m=1$. Hence
\[
 0\le\rho\log_2 m-D(m)
 \le\eta\log_2 m+D(a)+(1+\delta^{-1})C^2 .
\]
Divide by $\log_2 m$ for $m>1$, let $m$ tend to infinity and then
let $\eta$ decrease to zero. This proves \eqref{eq:pricerate}.
The estimate also gives an error $o(M)$ uniformly for
$1\le m\le 2^{cM}$ for each fixed $c>0$, by dividing instead
by $M$. This uniform estimate concerns $D$ alone. To approximate
$D$ by $D_N$ on such a range, first fix $M$ and then use convergence
on the resulting finite set along the chosen subsequence.
\end{proof}

\subsection{Making all the partitions uniform}\label{c12:uniform}

\sectionopening{In this subsection, we prove Theorem~\ref{thm:entropic}
by symmetrizing the partitions of $X$ over orderings of $M$ copies and
applying Lemmas~\ref{c12:lem-defect}, \ref{c12:lem-stable}
and~\ref{c12:lem-rate} of Subsections~\ref{c12:defect}
and~\ref{c12:rate}.}

\begin{proof}[Proof of Theorem~\ref{thm:entropic}]
\proofstep{Symmetrized partitions}
For an integer $t\ge1$ put $M=t|X|$ and let $\Lambda$ consist of all
orderings of the $M$ distinct objects in $X\times\{1,\ldots,t\}$.
For each partition $P$ of $X$ replace every object in an ordering
by the $P$-cell of its first coordinate. Write $\widetilde P$ for
the partition of $\Lambda$ by the resulting tuple. A coarser tuple
is obtained by coarsening each entry. The pair of tuples for $P,Q$
determines the tuple for $P\vee Q$ by intersecting corresponding
entries, and conversely each nonempty intersection identifies both
entries. Thus this construction preserves order and joins.

Each cell $B\in P$ occurs $m_B=t|B|$ times. For every tuple with
these counts the $m_B$ distinct objects of type $B$ may be assigned
bijectively to its $B$-positions in $m_B!$ ways, independently for
each $B$. Thus every fibre has size $c_P=\prod_{B\in P}m_B!$ and
there are $a_P=M!/c_P$ tuples. If $P\le R$, every fibre for $P$
is partitioned into fibres for $R$, all of size $c_R$. Exactly
$c_P/c_R=a_R/a_P$ tuples for $R$ therefore lie over each tuple for $P$.

For the entropy estimate use natural logarithms temporarily. For
$u\ge1$ integral, bounding $\int_1^u\log x\,dx$ by the left and
right endpoint sums gives
\[
 1\le e(u):=\log(u!)-u\log u+u\le1+\log u .
\]
Since $m_B/M=|B|/|X|$ and $\sum_Bm_B=M$, we obtain
\[
 (\log 2)(\log_2 a_P-MH(P))=e(M)-\sum_{B\in P}e(m_B).
\]
Both terms on the right are nonnegative and at most
$|P|(1+\log M)$. In particular
\[
 |\log_2 a_P-MH(P)|\le |X|(1+\log M)/\log 2 .
\]
This includes $M=1$ and the one-cell partition, for which $a_P=1$.
Also $a_P\le |X|^M$ by counting unrestricted tuples, so all the
integers $a_P$ and $a_R/a_P$ for $P\le R$ have logarithms
$O_X(M)$.

\proofstep{The flags $Z_P$}
Fix $M$ and take a triple $s=(I,\pi,F)$ satisfying
\eqref{eq:pricestable} with $N\ge\max(2,|\Lambda|)$.
Repeat $F$ over $x\in\Lambda^\Sigma$ to obtain $J$. Using
$\widetilde P$ also for the tuple map, put
\[
 f_P(x,i)=(\widetilde P(x_{\pi_i(j)}))_{j\in\Sigma},
 \qquad Z_P=P_{f_P}J .
\]
The equal fibre calculation of Subsection~\ref{c12:defect}
gives $d(J,Z_P)=p_s(a_P)$.

Fix $P\le R$. Let $A$ be the set of $P$-tuples and choose sets
$B,C$ of sizes $b=a_R/a_P$ and $c_R$, respectively.
For each $P$-tuple index the $R$-tuples over it bijectively by $B$,
then index the orderings over each $R$-tuple bijectively by $C$.
This identifies $\Lambda$ with $A\times B\times C$.
The identification may depend on the pair $P,R$ and only
reindexes the copies in the distance calculation. Writing
$x=(u,v,w)$ in the resulting product of tuple spaces, we have,
up to bijections of values,
\[
 f_P=u\circ\pi_i,\qquad g=v\circ\pi_i,\qquad f_R=(f_P,g).
\]
By Lemma~\ref{c06b:lem-splitproj}(e) and its proof, $Z_P$ is
the flag of $s[a_P]$ repeated over $(v,w)$. The index $(u,i)$
retains the permutation $\pi_i$, so removing the unused $w$ copies
gives $d(Z_P,P_gZ_P)=p_{s[a_P]}(b)$. In fact
\[
 d(Z_P,P_{f_R}Z_P)=d(Z_P,P_gZ_P).
\]
Indeed every flag split for $f_R$ splits for $g$, while $P_gZ_P$
retains the splitting for $f_P$ and hence splits for $f_R$ by
Lemma~\ref{c06b:lem-splitproj}(b,d). Thus the two minima agree.
As $1\le a_P,b\le|\Lambda|$, every flag $Y$ split for $f_R$ satisfies
\[
 n d(Z_P,Y)^2\ge D_{s[a_P]}(b)\ge D_s(b)-1/N
\]
by \eqref{eq:pricestable}.

\proofstep{Distances}
For arbitrary $P,Q$ let $R=P\vee Q$ and $Z=P_{f_Q}Z_P$.
The flag $Z$ retains the splitting for $f_P$, so it splits for
$(f_P,f_Q)$ and therefore for $f_R$ by preservation of joins.
Apply Lemma~\ref{c06:lem-sublattice} to the projection of $Z_P$
onto flags split for $f_Q$, with competitor $Z_Q$. Using the
preceding estimate for $Y=Z$ with both $P\le R$ and $Q\le R$ gives
\[
\begin{aligned}
 n d(Z_P,Z_Q)^2
   &\ge n d(Z_P,Z)^2+n d(Z,Z_Q)^2\\
   &\ge D_s(a_R/a_P)+D_s(a_R/a_Q)-2/N .
\end{aligned}
\]
If $P\le Q$, then $Z_Q$ splits for $f_P$. Applying the same
lemma to the projection of $J$ onto flags split for $f_P$ gives
\[
 n d(Z_P,Z_Q)^2\le n d(J,Z_Q)^2-n d(J,Z_P)^2
                 =D_s(a_Q)-D_s(a_P).
\]

\proofstep{Scaling and transfer}
Put $I'=\Lambda^\Sigma\times I$ and $r=|I'|>0$. We use one
map on subobjects for all the flags. By Lemma~\ref{c06:lem-scale}
choose an exact functor $T$ of scale $1/r$. Since
$\delta(T(H^{I'}))=1$, Lemma~\ref{lem:rankcomparison} gives an
isomorphism $T(H^{I'})\simeq H$. Via this fixed isomorphism,
write $\Phi(U)\subseteq H$ for the subobject obtained by applying
$T$ to $U\hookrightarrow H^{I'}$. It preserves inclusions, zero
and the full object. For subobjects $U,V$ we have
\[
 \Phi(U\cap V)=\Phi(U)\cap\Phi(V),\qquad
 \delta(\Phi(U)\cap\Phi(V))=\delta(U\cap V)/r .
\]
Indeed the intersection is the kernel of the difference map
$U\oplus V\to H^{I'}$, identified with its image in the ambient
object via the first coordinate. Exactness preserves this kernel
and image, and the scale gives the length formula.

For a bounded flag $A$ define $(\Phi A)(t)=\Phi(A(t))$.
Left continuity persists since the length differences of nested
cuts are divided by $r$. For finite flags the displayed formula
preserves every normalized upper quadrant probability in
\eqref{eq:flaglaw}, hence the joint law and distance. For bounded
flags the same quadrant identity holds cut by cut. Moreover
$\Phi$ commutes with rounding, since rounding simply evaluates
the cuts at mesh points. Passing to the limit of finite roundings
therefore preserves distances and normalized means as well.

By Lemma~\ref{c06:lem-sublattice} each $Z_P$ has the normalized
mean $\mu$ of $J$. Set $\lambda=\sqrt{n/(\rho M)}$ and define
$Y_P^*(t)=(\Phi Z_P)(\mu+t/\lambda)$. This applies the same
increasing affine map $u\mapsto\lambda(u-\mu)$ to both jump
variables of every pair. Thus each $Y_P^*$ has mean zero and
\[
 d(Y_P^*,Y_Q^*)^2=\frac{n}{\rho M}\,d(Z_P,Z_Q)^2 .
\]

\proofstep{Simultaneous choice of parameters}
Set $\tau=\epsilon/10$. First choose $M=t|X|$ so large that
\[
 \left|\frac{\log_2 a_P}{M}-H(P)\right|\le\tau
 \quad\text{for all }P,\qquad
 \left|\frac{D(m)}{\rho M}-\frac{\log_2 m}{M}\right|\le\tau
 \quad(1\le m\le |X|^M).
\]
The first bound follows from the factorial estimate. For the second
use the uniform estimate at the end of Lemma~\ref{c12:lem-rate}
with $c=\max(1,\log_2|X|)$ and recall that $\rho>0$.
With $M$ now fixed, take $N\ge\max(2,|\Lambda|)$ so late in the
diagonal subsequence that $2/(N\rho M)\le\tau$ and
\[
 \frac{|D_{s_N}(m)-D(m)|}{\rho M}\le\tau
                  \qquad(1\le m\le |X|^M).
\]
Only finitely many arguments occur here. Use $s=s_N$ in the
construction above and put $E(m)=D_s(m)/(\rho M)$. Then
\[
 |E(a_P)-H(P)|\le3\tau,\qquad
 |E(a_R/a_P)-(H(R)-H(P))|\le4\tau\quad(P\le R),
\]
since the logarithm of a ratio is the difference of the two
logarithms. For $R=P\vee Q$ the scaled lower bound involves the
two ratios and the loss $2/(N\rho M)$. The upper bound for
$P\le Q$ involves only the difference $E(a_Q)-E(a_P)$. Thus
\[
 \begin{aligned}
 d(Y_P^*,Y_Q^*)^2&\ge 2H(R)-H(P)-H(Q)-9\tau,\\
 d(Y_P^*,Y_Q^*)^2&\le H(Q)-H(P)+6\tau\qquad(P\le Q).
 \end{aligned}
\]

\proofstep{Finite flags}
Let $L=\max_{P,Q}d(Y_P^*,Y_Q^*)$, finite since there are finitely
many bounded flags in this list. Choose a mesh $\eta>0$ with
$4\eta(2L+4\eta)\le\tau$. Round each jump variable $u$ down to
$\eta\lfloor u/\eta\rfloor$. This gives a finite flag at distance
at most $\eta$ from the original by the joint law of $u$ and
its rounding. Its mean has absolute value at most $\eta$ since
the original mean was zero. Subtracting the rounded mean from
every jump gives a finite flag $Y_P$ of mean zero with
$d(Y_P,Y_P^*)\le2\eta$. The triangle inequality bounds the change
of each pairwise distance by $4\eta$, so the change of its square
is at most $4\eta(2L+4\eta)$. Adding this last error gives
\eqref{eq:entropic} for all pairs at once.
\end{proof}

\section{Interpolation and tests from pairs of jump points}
\label{sec:interpolatetests}

\sectionopening{In this section, we turn the flags of
Theorem~\ref{thm:entropic} (Section~\ref{sec:entropic}) into binary
tests on a fixed finite space (Proposition~\ref{prop:weaktest}); these
tests are used in Section~\ref{sec:adeltests}. The mean response to a
small change of density is a pairing; we recover the pairing of a
signed difference by differentiating along an interpolation of two
flags (Subsections~\ref{c12:box}--\ref{c12:statistic}), and repeat
the test on disjoint blocks (Subsections~\ref{c12:positive}
and~\ref{c12:weak}).}

\subsection{Interpolation of the vertices of a box}\label{c12:box}

\sectionopening{In this subsection, we show that interpolation of
finite flags parametrizes segments at constant speed
(Lemma~\ref{c12:lem-segment}) and that Euclidean distances on the
vertices of a box persist under interpolation
(Lemma~\ref{lem:boxsegments}); both are used in
Subsection~\ref{c12:chains}.}

Write $[x,y]_t$ for the interpolation of finite
flags with coefficients $1-t,t$ in
Lemma~\ref{lem:flagmetric}.

\begin{lemma}\label{c12:lem-segment}
For finite flags $x,y$ and $s,t\in[0,1]$,
\[
 d(x,[x,y]_t)=t\,d(x,y),\qquad d([x,y]_t,y)=(1-t)\,d(x,y),\qquad
 d([x,y]_t,[x,y]_s)=|s-t|\,d(x,y).
\]
A point with the first two distances to $x,y$ is unique, and
interpolation between points of the segment stays on it with the
linearly interpolated parameter.
\end{lemma}
\begin{proof}
Write $D=d(x,y)$ and $z_t=[x,y]_t$. Taking the third flag
in \eqref{eq:interpolation} to be $x$ and then $y$ bounds
$d(x,z_t)^2$ by $t^2D^2$ and $d(z_t,y)^2$ by $(1-t)^2D^2$.
The two upper bounds on distances sum to $D$, so both are
attained by the triangle inequality. Now
\[
 d(z_t,z_s)^2\le
 \big((1-t)s^2+t(1-s)^2-t(1-t)\big)D^2=(s-t)^2D^2 .
\]
The reverse triangle inequality at $x$ gives the matching lower
bound. If $w$ has the prescribed endpoint distances for $t$, then
\[
 d(z_t,w)^2\le\big((1-t)t^2+t(1-t)^2-t(1-t)\big)D^2=0 .
\]
Finally, for $0\le u\le1$ the point $z_{(1-u)s+ut}$ has
distances $u|s-t|D$ and $(1-u)|s-t|D$ to $z_s,z_t$ respectively.
Uniqueness for that pair gives $[z_s,z_t]_u=z_{(1-u)s+ut}$.
These arguments include $D=0$ and $s=t$.
\end{proof}

\begin{lemma}\label{lem:boxsegments}
Consider a sequence of finite configurations of
flags indexed by the vertices of a fixed rectangular
box, allowing side lengths zero. Suppose all distances
between corresponding vertices converge to their
Euclidean values. For any fixed finite sequence of
operations of adjoining a point $[x,y]_t$ between
two points already present, distances in the enlarged
configuration converge to the corresponding Euclidean
distances.
\end{lemma}
\begin{proof}
\proofstep{Reduction to exact limits}
Let $K$ be the subfield of $\R$ generated over $\mathbb Q$ by the
finitely many prescribed parameters. It is countable since every
element is a quotient of polynomial evaluations with rational
coefficients. Form all finite expressions from the vertex indices
using interpolation with parameters in $K\cap[0,1]$. Each expression
has a value in every configuration and a Euclidean value obtained
by affine interpolation. There are countably many expressions.
Their distances from a fixed vertex are bounded uniformly in the
sequence by the largest vertex distance from it, by induction
using \eqref{eq:interpolation} and dropping the negative term.

From any subsequence extract a further subsequence along which
the distance for each pair of expressions converges, by successive
extraction and diagonalization. The limits form a pseudometric
by the triangle inequality. Pass to its metric quotient by zero
distance. The endpoint identities and \eqref{eq:interpolation}
pass to the limit for each expression. In particular replacing
either endpoint by a representative at distance zero leaves the
interpolated point unchanged in the quotient, by the uniqueness
calculation in Lemma~\ref{c12:lem-segment}. This covers coincident
vertices. Keep the Euclidean vectors attached to expressions
throughout the comparison.

In the following argument segments use parameters in $K\cap[0,1]$.
This set contains the midpoint parameter and arbitrarily small
positive rationals. It is closed under affine interpolation with
such parameters, and the parameter of a point relative to a
nondegenerate subinterval with endpoints in $K$ again belongs
to $K$ when the point has parameter in $K$. Thus the segment
identities apply also on subsegments. It suffices to prove exact
distances for the prescribed expressions in this quotient. Otherwise
some pair in the original sequence would have a subsequence staying
a positive distance from its predicted value, contradicting the
further extraction just described.

\proofstep{Three points}
Call a distance exact if it equals the distance between the corresponding
Euclidean vectors, denoted by vertical bars. Suppose $a,b,c$ have exact
mutual distances and $c$ has exact distances to all of $[a,b]$.
We show that $b$ has exact distances to all of $[a,c]$.
Fix $p=[a,c]_s$ and put $A=|a-c|$. If $sA=0$ then $p=a$ in both
configurations and we are done. Otherwise
$\Delta=|b-p|^2-d(b,p)^2\ge0$ by \eqref{eq:interpolation} at $p$
and the corresponding Euclidean equality. For $q=[a,b]_r$ put
$B=|c-q|=d(c,q)$. The triangle inequality and
\eqref{eq:interpolation} at $q$ give
\[
 B-(1-s)A\le d(p,q),\qquad
 d(p,q)^2\le(1-r)d(p,a)^2+r d(p,b)^2-r(1-r)d(a,b)^2
           =|p-q|^2-r\Delta .
\]
For sufficiently small positive rational $r$ the first left side
is positive since $B\ge A-r|a-b|$. Squaring and using the Euclidean
identity $|p-q|^2=(1-s)|a-q|^2+sB^2-s(1-s)A^2$ yields
\[
 0\le r\Delta\le |p-q|^2-(B-(1-s)A)^2
  =(1-s)\bigl(r^2|a-b|^2-(B-A)^2\bigr)
  \le (1-s)r^2|a-b|^2 .
\]
Divide by $r$ and let it decrease to zero. Thus $\Delta=0$.

\proofstep{The center}
Center the Euclidean box at zero and let $R$ be its radius.
Choose opposite vertices $v,-v$ and put $o=[v,-v]_{1/2}$.
For every vertex $w$, \eqref{eq:interpolation} gives
\[
 d(w,o)^2\le \tfrac12(|w-v|^2+|w+v|^2)-|v|^2=R^2 .
\]
Since $d(w,-w)=2R$, both distances to $o$ must equal $R$.
Thus $o$ is the common midpoint by Lemma~\ref{c12:lem-segment}.
This also holds for $R=0$.

\proofstep{Propagation of exact distances}
Suppose the expressions $\pm a,\pm b,c,o$ have exact pairwise distances,
where $o$ represents zero. Opposite signs here refer to Euclidean
vectors, with no assumed negation operation on flags. We claim that
$c$ has exact distances to $[a,b]$.
For $z_t=[-a,a]_t$ let $h(t)=|c-z_t|^2-d(c,z_t)^2$.
Apply \eqref{eq:interpolation} on any subsegment and subtract it
from the Euclidean equality. The endpoint distances of the
subsegment agree in the two configurations by constant speed,
so the quadratic terms cancel and $h$ is concave on the allowed
parameters. Hence $h\ge0$ since $h(0)=h(1)=0$. Also $z_{1/2}=o$
by uniqueness, so $h(1/2)=0$. For $t<1/2$ write $1/2$ as a strict
convex combination of $t$ and $1$, and for $t>1/2$ use $0$ and $t$.
The weights lie in $K$ and concavity forces $h(t)=0$.

In particular $c$ has exact distances to $[a,o]$. The three-point
argument gives exact distances from $o$ to $[a,c]$. For $p\in[a,c]$
use \eqref{eq:interpolation} at the midpoint $o$ of $b,-b$, then
at $p$ with third points $b$ and $-b$, to obtain
\[
 2d(p,o)^2+2|b|^2\le d(p,b)^2+d(p,-b)^2
                          \le |p-b|^2+|p+b|^2 .
\]
The extremes agree by the Euclidean parallelogram identity since
$d(p,o)=|p|$. Each individual upper bound is therefore attained.
Now $b$ has exact distances to $[a,c]$, so the three-point argument
with $b,c$ interchanged proves the claim.

\proofstep{Induction}
Start with the vertices and $o$. Given a symmetric list with exact
distances, adjoin $x=[a,b]_t$ using the claim for every old $c$.
Then adjoin $[-a,-b]_t$ using the claim for the endpoints $-a,-b$
and every old $c$ as well as $c=x$. This last application needs
only the opposites of the endpoints. Thus the enlarged list is
again symmetric with exact distances, even if some vectors coincide.
Induction and the subsequence argument prove the lemma.
\end{proof}

\subsection{Simultaneous chains on one finite space}\label{c12:chains}

\sectionopening{In this subsection, we realize the joins of initial
segments of independent chains of partitions by flags whose distances
are asymptotically Euclidean (Proposition~\ref{prop:chainbox}), using
Theorem~\ref{thm:entropic} and Lemma~\ref{lem:boxsegments}, and define
the running averages $J_{\mathcal P}$ used in
Subsections~\ref{c12:moving}--\ref{c12:weak}.}

Fix a nonempty finite uniform set $X$. Consider
increasing chains
\[
       \bot=P_{\nu,0}\le\cdots\le P_{\nu,l_\nu}
\]
in a finite list, with
\begin{equation}\label{eq:chainsindep}
     H\left(\bigvee_\nu P_{\nu,l_\nu}\right)
                               =\sum_\nu H(P_{\nu,l_\nu}).
\end{equation}
Use one coordinate for each step $e=(\nu,j)$,
$0\le j<l_\nu$, with
\[
              h_e=H(P_{\nu,j+1})-H(P_{\nu,j}).
\]
Represent a join of initial segments $\bigvee_\nu P_{\nu,k_\nu}$
by the vector in $\R^{\{e\}}$ with entries $\sqrt{h_e}$
on the steps $e=(\nu,j)$, $j<k_\nu$, and $0$ elsewhere. In a
computation, a partition may be represented by any such presentation
as a join. A single chain is a list with one member.

\begin{proposition}\label{prop:chainbox}
There are sequences of mean zero finite flags
$F_P^{(M)}$ on $H$, one for each partition of $X$,
such that within every list of chains satisfying
\eqref{eq:chainsindep}, distances of the flags
attached to joins of initial segments, including any fixed
finite list of interpolations among them, tend to
the distances in this Euclidean representation.
\end{proposition}
\begin{proof}
\proofstep{An index for a refinement}
Let $P\le Q$ on a uniform space of size $L\ge1$. In each $P$-cell
list the contained $Q$-cells in nonincreasing order of probability,
breaking ties by a fixed ordering of the $Q$-cells. Let $R(x)$ be
the position of the cell $Q(x)$ in the list for $P(x)$, starting
at one. The index is constant on each $Q$-cell and together with
$P(x)$ identifies that cell uniquely. Thus $P\vee R=Q$, giving
$H(Q)-H(P)\le H(R)$ by Lemma~\ref{c12:lem-entropy}(c).
The first $R(x)$ cells in the list have mass at least $\Pr(Q(x))$
each and lie in $P(x)$. Hence
\[
 \mathbb E\log_2 R
 \le \mathbb E\log_2\frac{\Pr(P(x))}{\Pr(Q(x))}
 =H(Q)-H(P).
\]
Put $S_L=\sum_{j=1}^L1/j$. Since $1\le R\le L$, apply
Lemma~\ref{c12:lem-entropy}(d) to its law, allowing unused indices,
with comparison probabilities $1/(jS_L)$. We obtain
\[
 H(R)\le\mathbb E\log_2 R+\log_2 S_L
 \le H(Q)-H(P)+\log_2(1+\log L),
\]
where $\sum_{j=2}^L1/j\le\int_1^Ldu/u$. For $L=1$ the sum is
empty and the error vanishes. When $P=Q$ the index is identically one.

\proofstep{Entropies of joins}
For each integer $M\ge1$ apply Theorem~\ref{thm:entropic} once on
$X^M$ with error one. For every partition $R$ of $X^M$ let $Z_R$
be the resulting flag with jump points divided by $\sqrt M$.
This preserves mean zero and divides squared distances by $M$.
Take $F_P^{(M)}=Z_{P^M}$, independently of the chains.

For a fixed list append a step from the join of the terminal
partitions to $\top$, with $h_e$ again the entropy difference.
For each step $e$ from $P$ to $Q$, including the appended step,
take the above index $R_e$ for $P^M\le Q^M$. Each product cell has
probability the product of the probabilities of its factors.
Taking the expected negative binary logarithm gives $H(P^M)=MH(P)$
and likewise for $Q$. Substituting $L=|X|^M$ gives
\[
 P^M\vee R_e=Q^M,\qquad
 0\le H(R_e)-Mh_e\le\log_2(1+M\log |X|)=O_X(\log(M+1)).
\]
The bound is common to all steps and requires no independence
between the indices.

Let $E$ index the steps including the appended one, retaining
distinct indices for repeated steps. For $A\subseteq E$ put
$Q_A=\bigvee_{e\in A}R_e$ and $h(A)=\sum_{e\in A}h_e$,
with $Q_\varnothing=\bot$. On each chain the join of the first
$j$ indices is $P_{\nu,j}^M$, by induction from $\bot$ using
$P^M\vee R_e=Q^M$ at each step. Products preserve joins because
they record each coordinate separately. Thus for any union of
initial segments before the appended step, $Q_A$ is exactly
the $M$-fold power of the corresponding join. Including all
steps gives $Q_E=\top$ on $X^M$. Telescoping on the chains
and applying \eqref{eq:chainsindep} before adding the final
entropy difference gives $h(E)=H(\top)$ on $X$.

Write $H_A=H(Q_A)$ and $b_M=\log_2(1+M\log |X|)$.
Subadditivity gives $H_A\le Mh(A)+|A|b_M$.
Since $Q_A\vee Q_{E\setminus A}=Q_E$, we also have
$H_A+H_{E\setminus A}\ge Mh(E)$. Applying the upper bound to
the complement yields
\[
 -|E\setminus A|b_M\le H_A-Mh(A)\le |A|b_M .
\]
In particular $H_A/M\to h(A)$ simultaneously for all subsets
of the fixed list.

\proofstep{Distances}
Write $d_{AB}=d(Z_{Q_A},Z_{Q_B})$, $C=A\cap B$ and $U=A\cup B$.
Since $Q_A\vee Q_B=Q_U$, the lower bound of \eqref{eq:entropic}
gives $M d_{AB}^2\ge 2H_U-H_A-H_B-1$. For $A\subseteq B$
the upper bound gives $M d_{AB}^2\le H_B-H_A+1$.
Apply \eqref{eq:quadflag} to $C,A,U,B$ in that order.
All four sides are nested, so
\[
 \begin{aligned}
 M(d_{CU}^2+d_{AB}^2)
 &\le (H_A-H_C)+(H_U-H_A)+(H_U-H_B)+(H_B-H_C)+4\\
 &=2(H_U-H_C)+4 .
 \end{aligned}
\]
Subtracting $M d_{CU}^2\ge H_U-H_C-1$ gives
\[
 2H_U-H_A-H_B-1\le M d_{AB}^2\le H_U-H_C+5 .
\]
After division by $M$ both ends tend to $h(A\triangle B)$
by additivity of the step weights. This is the squared Euclidean
distance of the corresponding vertices of the box with side
lengths $\sqrt{h_e}$, including zero lengths.

By Lemma~\ref{lem:boxsegments} the convergence persists through
any fixed finite list of interpolations. The vertices for joins
of initial segments have appended coordinate zero, as do their
interpolations. On this face the flags at these vertices are
precisely the previously chosen $F_P^{(M)}$. Two presentations
of the same partition within the list give identical flags for
every $M$, hence Euclidean distance zero. The construction of
$F_P^{(M)}$ preceded the choice of list, so this proves the
assertion for every fixed list with the same sequence of flags.
\end{proof}

For a nonempty list $\mathcal P=(P_i)_{0\le i<w}$
let $J_{\mathcal P}=J_{w-1}$ be the running average
\[
 J_0=F^{(M)}_{P_0},\qquad
 J_i=\big[J_{i-1},F^{(M)}_{P_i}\big]_{1/(i+1)}\quad(1\le i<w).
\]
The interpolation formula in the proof of Lemma~\ref{lem:flagmetric}
gives the same affine combination of the two means, so each $J_i$
has mean zero. A constant list gives its single flag by
Lemma~\ref{c12:lem-segment}. We often suppress $M$ and write $F_D$
for the flag of a partition $D$. For a list of joins of initial
segments with vectors $v_i$, Proposition~\ref{prop:chainbox}
represents $J_i$ in the limit by $(v_0+\cdots+v_i)/(i+1)$.
Indeed the interpolation multiplies the previous average by
$i/(i+1)$ and adds $v_i/(i+1)$.

\subsection{Moving a list through a refinement}\label{c12:moving}

\sectionopening{In this subsection, we bound the distance between the
running averages of two lists of partitions by conditional entropies
(Lemma~\ref{c12:lem-ramp}), using Proposition~\ref{prop:chainbox}; the
bounds are applied in the proof of Theorem~\ref{thm:adeltests} in
Subsection~\ref{c12:choice}.}

All limits below are for fixed lists on fixed finite spaces, as
$M\to\infty$; we prepend $\bot$ to chains when needed. For two
increasing lists, $\mathcal P\vee\mathcal Q$ is the pointwise join.

\begin{lemma}\label{c12:lem-ramp}
Fix an integer $w\ge1$. In (a) and (b) let
$\mathcal P=(P_i)_{0\le i<w}$ and $\mathcal Q=(Q_i)_{0\le i<w}$
be increasing lists on the same finite uniform space.
\begin{enumerate}[label=(\alph*)]
\item If $P_i\le Q_i$ and $Q_i\le P_{i+1}$ whenever defined, then
\begin{equation}\label{eq:interleave}
     \lim_M d(J_{\mathcal P},J_{\mathcal Q})^2
             =\frac1{w^2}\sum_i (H(Q_i)-H(P_i)).
\end{equation}
\item If $H(Q_i\mid P_i)\le\eta$ for all $i$, then
\begin{equation}\label{eq:joinramp}
       \limsup_M d(J_{\mathcal P},J_{\mathcal P\vee\mathcal Q})
                                                    \le\sqrt\eta ;
\end{equation}
if moreover $H(P_i\mid Q_i)\le\eta$ for all $i$, then
$\limsup_M d(J_{\mathcal P},J_{\mathcal Q})\le2\sqrt\eta$.
\item Let $(P_i),(Q_i)$ be increasing lists with $0\le i\le2w$ and
\[
 H(Q_{2w})-H(Q_0)\le\Theta,\qquad
 H(Q_i\mid P_{i+1}),\,H(P_i\mid Q_{i+1})\le\eta\quad(i<2w).
\]
Write $\mathcal P_o,\mathcal Q_o$ for the odd lists
and $\mathcal Q_-,\mathcal Q_+$ for the even lists
omitting the last and first term respectively. Then
\begin{equation}\label{eq:weaveramp}
  \limsup_M d(J_{\mathcal P_o},J_{\mathcal Q_o})
                 \le 2\sqrt\eta+2\sqrt\Theta/w .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Use the single chain
\[
 \bot\le P_0\le Q_0\le P_1\le Q_1\le\cdots\le P_{w-1}\le Q_{w-1},
\]
understood as just $\bot\le P_0\le Q_0$ when $w=1$.
Write $v(P_i),v(Q_i)$ for the vectors at these positions.
The difference $v(Q_i)-v(P_i)$ is supported on the single step
from $P_i$ to $Q_i$ and has squared norm $H(Q_i)-H(P_i)$.
Different positions use different coordinates, including when
some increments vanish. Proposition~\ref{prop:chainbox} applied
to the two running averages therefore gives the limiting square
\[
 \left\|\frac1w\sum_{i=0}^{w-1}\big(v(Q_i)-v(P_i)\big)\right\|^2
 =\frac1{w^2}\sum_{i=0}^{w-1}\big(H(Q_i)-H(P_i)\big).
\]

(b) Put $S_i=P_i\vee Q_i$. For $0\le k\le w$ define
$\mathcal R^k$ by $R_i^k=P_i$ for $i<k$ and $R_i^k=S_i$
for $i\ge k$. These lists are increasing since both constituent
lists are increasing and $P_i\le S_i$. For $0\le k<w$ we have
$R_i^{k+1}\le R_i^k$ for all $i$, with equality off $k$.
Also $R_i^k\le R_{i+1}^{k+1}$ whenever $i+1<w$. Indeed for
$i<k$ this is $P_i\le P_{i+1}$, and for $i\ge k$ it is
$S_i\le S_{i+1}$. Thus (a) gives
\[
 \lim_M d(J_{\mathcal R^{k+1}},J_{\mathcal R^k})
 =\frac{\sqrt{H(S_k)-H(P_k)}}w
 =\frac{\sqrt{H(Q_k\mid P_k)}}w .
\]
The chain used in (a) can vary with $k$. The flags at the shared
lists agree for each $M$ because Proposition~\ref{prop:chainbox}
chooses the flags before the chains. Apply the triangle inequality
from $\mathcal R^w=\mathcal P$ to
$\mathcal R^0=\mathcal P\vee\mathcal Q$ and then take the upper
limit. The resulting bound is
$w^{-1}\sum_{k=0}^{w-1}\sqrt{H(Q_k\mid P_k)}\le\sqrt\eta$.
Under the reverse hypothesis the same argument from $\mathcal Q$
to the identical join gives the second bound by another triangle
inequality.

(c) For $0\le i<w$ put
\[
 A_i=P_{2i+1}\vee Q_{2i},\qquad
 B_i=P_{2i+1}\vee Q_{2i+2},\qquad
 t_i=H(Q_{2i+2})-H(Q_{2i}).
\]
The lists $\mathcal A=(A_i)$ and $\mathcal B=(B_i)$ are increasing.
The $t_i$ are nonnegative and sum to $H(Q_{2w})-H(Q_0)\le\Theta$.
Use the triangle inequality along the running averages of
\[
 \mathcal P_o,\quad \mathcal A,\quad \mathcal B,\quad
 \mathcal Q_+,\quad \mathcal Q_o .
\]
For the first transition apply (b) to $\mathcal P_o,\mathcal Q_-$
using $H(Q_{2i}\mid P_{2i+1})\le\eta$. For the third apply (b)
from $\mathcal Q_+$ to its join with $\mathcal P_o$, using
$H(P_{2i+1}\mid Q_{2i+2})\le\eta$, and use symmetry of distance.
The largest indices in these two hypotheses are $2w-2$ and $2w-1$
respectively, so both apply throughout. Each upper limit is at most
$\sqrt\eta$.

For the second transition $A_i\le B_i$, and $B_i\le A_{i+1}$
for $i+1<w$ since both use $Q_{2i+2}$ and $P_{2i+1}\le P_{2i+3}$.
By Lemma~\ref{c12:lem-entropy}(a),
\[
 H(B_i)-H(A_i)=H(Q_{2i+2}\mid A_i)
 \le H(Q_{2i+2}\mid Q_{2i})=t_i .
\]
For the last transition use the reverse order
$\mathcal Q_o,\mathcal Q_+$. The inequalities
$Q_{2i+1}\le Q_{2i+2}$ and, when $i+1<w$,
$Q_{2i+2}\le Q_{2i+3}$ give interleaving. Here
$H(Q_{2i+2})-H(Q_{2i+1})\le t_i$ as well.
By (a) each of these two distances has limiting square at most
$\sum_i t_i/w^2\le\Theta/w^2$. Adding the four bounds on distances
gives \eqref{eq:weaveramp}, also for $w=1$ when no comparison
with the next position is required.
\end{proof}

\subsection{One statistic for several possible partitions}\label{c12:statistic}

\sectionopening{In this subsection, we construct one marked flag,
depending only on two lists of partitions, whose pairing with the
flags $F_D$ detects a value $b\in\{0,1\}$ (Lemma~\ref{lem:response});
it is the statistic of the test in Proposition~\ref{prop:weaktest}.}

For a fixed $m\ge1$ and $V>0$ consider two lists
$\mathcal A=(A_i)_{0\le i<m},\mathcal B=(B_i)_{0\le i<m}$
of partitions of $X$. We say that they \emph{detect}
the value $b\in\{0,1\}$ at a partition $D$ with size
$V$ if there are chains of length $m$ satisfying
\eqref{eq:chainsindep} and indices $o,e$ of chains
with
\begin{equation}\label{eq:readbit}
 \begin{gathered}
    H(P_{o,m})=V,\qquad D=P_{e,m},\qquad b=1_{\{e=o\}},\\
    A_i=\bigvee_\nu P_{\nu,i},\qquad
    B_i=A_i\vee P_{o,i+1}\qquad(0\le i<m).
 \end{gathered}
\end{equation}
The chains can depend on $D$. We use an ordered
flag with a real mark on each successive interval,
depending only on the two lists. With any finite
flag $F$ this gives a joint law of a mark $R$ and
the jump point $u$ of $F$: assign strictly
decreasing jump points to the successive intervals of
the increasing flag, use \eqref{eq:flaglaw},
and replace these jump points by the marks.
Equivalently the mass of each interval on
$\{u\ge a\}$ is the increment across the interval
of the length intersected with $F(a)$. Write
$\mathbb E_F$ when using this joint law. The mark
law alone is independent of $F$.

\begin{lemma}\label{lem:response}
For each $M$ there is such a marked flag, common
to all $D$ in \eqref{eq:readbit}, such that,
if \eqref{eq:readbit} holds for at least one system of chains,
\begin{align}
   \mathbb E R&=0,\qquad \mathbb E R^2\longrightarrow V,
                                                      \label{eq:responsevar}\\
   \mathbb E_{F_D}(Ru)-\mathbb E_{F_\bot}(Ru)&\longrightarrow b V
                            \quad\text{for each such system}. \label{eq:responsemean}
\end{align}
\end{lemma}
\begin{proof}
\proofstep{The marked flag}
Fix $M$ and put $A=J_{\mathcal A}$, $B=J_{\mathcal B}$ and
$M_s=[A,B]_s$. Consider the finite set of all pairs $(a,a')$
of jump points of $A$ and $B$, including pairs of zero joint mass.
The affine functions $l_{a,a'}(s)=(1-s)a+sa'$ have distinct
endpoint data, so each two agree for at most one $s$. Choose
$t\in(1/3,2/3)$ outside this finite exceptional set, for example
the first permissible rational in a fixed enumeration. The order
of the values is then strict and constant on a neighborhood of $t$.
The choice may vary with $M$ but uses neither $D$ nor the chains.

Starting from zero, add $A(a)\cap B(a')$ to the current subspace
in decreasing order of $l_{a,a'}(t)$. These successive sums
give the cuts of $M_t$ by the interpolation formula in the proof
of Lemma~\ref{lem:flagmetric}. The increase in length at each pair
is its mass in the joint law of $A,B$, since the interpolated
jump law is the image under $l_{a,a'}(t)$ and $\delta(H)=1$.
A zero increase leaves the subspace unchanged by strict increase
of length under proper inclusion. Omit these repetitions and mark
each remaining interval by $R=m(a'-a)$. The marks need not be
distinct or ordered. Their law is the image of the joint law
under this difference, irrespective of the flag used to test them.
As $A$ and $B$ both have mean zero,
\[
 \mathbb E R=m(\mathbb E a'-\mathbb E a)=0,\qquad
 \mathbb E R^2=m^2\mathbb E(a'-a)^2=m^2d(A,B)^2 .
\]

Fix any representation in \eqref{eq:readbit} and write
$\mathbf a,\mathbf b,\mathbf d$ for the Euclidean representatives
of $A,B,F_D$ from Proposition~\ref{prop:chainbox}. If $v(P)$ is
the vector of a join in this representation and $\mathbf e_{\nu,i}$
is the unit vector at step $(\nu,i)$, then
\[
 m(\mathbf b-\mathbf a)
 =\sum_{i=0}^{m-1}\big(v(B_i)-v(A_i)\big)
 =\sum_{i=0}^{m-1}\sqrt{h_{(o,i)}}\,\mathbf e_{o,i}.
\]
Indeed $B_i$ advances only chain $o$ by one step from $A_i$.
The squared norm is $\sum_i h_{(o,i)}=H(P_{o,m})-H(\bot)=V$.
The vector $\mathbf d$ has the same description with $e$ in
place of $o$, so $m(\mathbf b-\mathbf a)\cdot\mathbf d=bV$,
including zero increments. Proposition~\ref{prop:chainbox}
now gives \eqref{eq:responsevar}. Only the distance between the
two fixed running averages enters this limit, so no convergence
uniform in the chosen interpolation parameter $t$ is needed.

\proofstep{Derivative of the pairing}
Fix $M$ and a finite flag $F$ and set $f(s)=\langle M_s,F\rangle$.
Near $t$ the successive sums defining $M_s$ are unchanged, since
the order of the pairs is fixed. For each pair and each jump $u$
of $F$, the joint mass $p_F(a,a',u)$ of that interval and jump
is obtained by differencing the intersection lengths with $F(u)$
and $F(u+)$ across the interval. Thus these masses are constant
on that neighborhood, even if the neighborhood shrinks with $M$.
Consequently
\[
 f(s)=\sum_{a,a',u}p_F(a,a',u)\,l_{a,a'}(s)u,\qquad
 m f'(t)=\sum_{a,a',u}p_F(a,a',u)\,m(a'-a)u=\mathbb E_F(Ru).
\]
Here the pairs $(a,a')$ index intervals of one ordered flag.
No joint law of three flags is required.

Put $g_F(s)=f(s)-(1-s)f(0)-sf(1)$. The second moment of
$(1-s)a+sa'$ is
$(1-s)\|A\|^2+s\|B\|^2-s(1-s)d(A,B)^2$.
Expanding the squared distances therefore gives
\[
 2g_F(s)=(1-s)d(A,F)^2+s d(B,F)^2
                -s(1-s)d(A,B)^2-d(M_s,F)^2 .
\]
By Lemma~\ref{c12:lem-segment}, interpolation on a subsegment
agrees with the original parametrization. The pairing inequality
in the proof of Lemma~\ref{lem:flagmetric} on every such subsegment
shows that $f$ is concave. Hence $g_F$ is concave and, since both
endpoint values vanish, nonnegative. Expressing $1/2$ as a convex
combination of $t$ and the endpoint opposite $t$ gives weight at
least $1/2$ to $t$ (with weight one if $t=1/2$). The endpoint
secants then give
\[
 -\frac{g_F(t)}{1-t}\le g_F'(t)\le\frac{g_F(t)}t,\qquad
 |g_F'(t)|\le3g_F(t)\le6g_F(1/2).
\]
For $F=F_D$ or $F_\bot$, Proposition~\ref{prop:chainbox}
applies to the two running averages and their fixed midpoint.
The Euclidean squared-distance identity makes the limit of
$2g_F(1/2)$ zero. This controls the derivative at the varying
$t$ without interchanging differentiation and passage to the limit.

\proofstep{Proof of \eqref{eq:responsemean}}
Writing $f'(t)=f(1)-f(0)+g_F'(t)$ and expanding the endpoint
pairings gives
\[
 \mathbb E_F(Ru)
 =\frac m2\big(\|B\|^2-\|A\|^2+d(A,F)^2-d(B,F)^2\big)
    +m g_F'(t).
\]
Subtract the identity for $F_\bot$ from that for $F_D$ before
taking limits. The first two norm terms cancel exactly. The
remaining derivative error is bounded in absolute value by
$6m(g_{F_D}(1/2)+g_{F_\bot}(1/2))$, which tends to zero since
$m$ is fixed. The zero vector represents $\bot$, so the limit is
\[
 \frac m2\bigl(|\mathbf a-\mathbf d|^2-|\mathbf b-\mathbf d|^2
               -|\mathbf a|^2+|\mathbf b|^2\bigr)
 =m(\mathbf b-\mathbf a)\cdot\mathbf d=bV .
\]
The left side of \eqref{eq:responsemean} depends on $D$ and the
two lists alone. In particular two choices for the same $D$
must give the same value $b$ since $V>0$. There are only finitely many
partitions of $X$, so the errors tend to zero simultaneously for
all the eligible $D$.
\end{proof}

\subsection{Positive jump points on disjoint blocks}\label{c12:positive}

\sectionopening{In this subsection, we bound binary tests by the
Hellinger distance (Lemma~\ref{c12:lem-hell}) and prove that pair laws
and Hellinger affinities multiply over disjoint supports
(Lemma~\ref{c12:lem-product}); these are used in
Subsection~\ref{c12:weak} and in the proof of
Theorem~\ref{thm:adeltests}.}

Here we write $d_2$ for the flag distance $d$ to
distinguish it from length. A flag $X$ on $H$ with
jump points $>0$ of mean one is a density
by restriction to positive thresholds. With the
pair law \eqref{eq:flaglaw} for two such flags set
\[
        h(X,Y)^2=\mathbb E(\sqrt u-\sqrt v)^2,\qquad
        \alpha(X,Y)=\mathbb E\sqrt{uv}=1-h(X,Y)^2/2.
\]
The affinity $\alpha$ lies in $[0,1]$ by
Cauchy--Schwarz.

\begin{lemma}\label{c12:lem-hell}
For either outcome $c$ of any binary test on $H$,
\begin{equation}\label{eq:responsecontinuity}
 \begin{aligned}
 |T_c(f_X)-T_c(f_Y)|&\le \tfrac12 d_1(X,Y),\\
 d_1(X,Y)&=\mathbb E|u-v|
 \le h(X,Y)\sqrt{4-h(X,Y)^2}\le2h(X,Y).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Use the test flag $0=F_0\subseteq\cdots\subseteq F_b=H$ of
Subsection~\ref{c11:products}. At a threshold $t>0$ put
$A=X(t)$ and $B=Y(t)$. The increment
$m_j(A)=d(A\cap F_j)-d(A\cap F_{j-1})$ is the length of the image
of $A\cap F_j$ in $F_j/F_{j-1}$. It is therefore monotone in $A$.
For the set $S_c$ of intervals assigned outcome $c$,
\[
 \sum_{j\in S_c}(m_j(A)-m_j(B))
 \le\sum_{j=1}^b(m_j(A)-m_j(A\cap B))
 =dA-d(A\cap B).
\]
Indeed replacing $B$ by $A\cap B$ enlarges every summand and
makes it nonnegative. Integrating the left side gives
$T_c(f_X)-T_c(f_Y)$. By \eqref{eq:flaglaw} the right side is
$\Pr(u\ge t)-\Pr(u\ge t,v\ge t)$, whose integral is
$\mathbb E(u-\min(u,v))$. Interchanging $X,Y$ gives the opposite
bound with $v$ in place of $u$. The two integrals agree because
$\mathbb E u=\mathbb E v=1$. Their sum is $\mathbb E|u-v|$,
which is exactly $d_1(X,Y)$ by the definition in
Section~\ref{sec:logtests}. This proves the factor $1/2$.

Finally factor $|u-v|=|\sqrt u-\sqrt v|(\sqrt u+\sqrt v)$ and
use Cauchy--Schwarz. The first factor has second moment $h(X,Y)^2$
and the second has second moment
$2+2\alpha(X,Y)=4-h(X,Y)^2$. This proves the remaining bounds.
\end{proof}

\begin{lemma}\label{c12:lem-product}
Consider finitely many indices $i$ with pairwise disjoint supports of
size at most $\kappa$, and at each $i$ two finite flags $F_i,G_i$
supported there. Then, in a common decomposition, the pair of tuples
of jump points of $(F_i)_i$ and $(G_i)_i$ has the product of the pair
laws of the $(F_i,G_i)$. For flags $X_i,Y_i$ with
jump points $>0$ of mean one,
\begin{equation}\label{eq:responseproduct}
       h\left(\mathop{*}_i X_i,\mathop{*}_i Y_i\right)^2
                              \le\sum_i h(X_i,Y_i)^2 .
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{A common decomposition} For either flag order its levels of
jump points from highest to lowest. For any pair of jump points $(a,b)$
choose a complement of
\[
      (F_i(a+)\cap G_i(b))+(F_i(a)\cap G_i(b+))
            \quad\text{in } F_i(a)\cap G_i(b).
\]
The chosen summands give a common decomposition
for that pair of flags. Indeed the proof of
Lemma~\ref{lem:flagmetric} shows that adding them
in decreasing order, respecting both jump points, is a
direct sum, and realizes the required intersection
cuts by using just the corresponding upper rectangles.
Extra supports for the complements can be taken
disjoint across $i$ as in Section~\ref{sec:rado}.
For each $i$ fix its own prescribed support and
move all extra positions off the union of the prescribed
supports and the extras already chosen.

\proofstep{Products} Intersect one summand from each decomposition. The
resulting spaces have product lengths by
\eqref{eq:independent}. They form a direct sum by
grouping a relation according to the summand at
one index at a time. They exhaust $H$, since the
product lengths sum to one. The same argument with
a prescribed selection of summands at each index
computes intersections of the corresponding partial
sums. Thus the two tuples of jump points have the product of
the individual pair laws. For positive
jump points the product flags made by $*$ in
Section~\ref{sec:mixflags} have the two products as
jump points in this decomposition, by the defining sums
of intersection cuts. For mean one factors this gives
$\alpha(\mathop{*}_iX_i,\mathop{*}_iY_i)=\prod_i\alpha(X_i,Y_i)$,
and \eqref{eq:responseproduct} follows.
\end{proof}

The first flag of each pair can instead be an ordered
flag with marks. On the product use lexicographic
order of its interval tuples, with any desired marks
on those tuples. Its successive subspaces are the sums
of the intersections of the corresponding increasing
cuts for tuples up to the given one. Indeed an initial
segment is closed under decreasing all the indices.
This description uses only the ordered flags, so works
even if the second flags are allowed to vary. The
joint calculation shows that testing the second
product density has exactly the probabilities computed
by weighting each tuple with the product of its second
jump points in the product law.

\subsection{Weak changes of density}\label{c12:weak}

\sectionopening{In this subsection, we replace a mean zero flag $F$ by
the product $\mathcal L_l(F)$ of $l$ weak densities, bound the
Hellinger distance of these products (Lemma~\ref{c12:lem-weak}), and
obtain the binary tests of Proposition~\ref{prop:weaktest}, using
Lemma~\ref{lem:response} and Subsection~\ref{c12:positive}.}

Fix $\beta>0$. For fixed $X,M$ take a finite list
of mean zero flags $F$ on $H$, allowing also marked
test flags to be specified separately. For $l$ large
enough the values
\[
                          1+\beta u/\sqrt l
\]
are positive for every jump point $u$ of every selected
$F$. They give densities in the same order as the
old jump points. Use $l$ disjointly supported copies of
all the data, putting
$\mathcal L_l(F)$ equal to the $*$-product of these
$l$ densities. Such copies exist by moving the
joint support by permutations. Always use the
same permutations for the different choices of $F$.

\begin{lemma}\label{c12:lem-weak}
For flags $F,G$ in the list,
\begin{equation}\label{eq:weakshift}
   \limsup_{l\to\infty} h(\mathcal L_l(F),\mathcal L_l(G))
                                          \le \frac\beta2 d_2(F,G).
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:responseproduct} the square is at most
\[
    \beta^2\mathbb E\frac{(u-v)^2}
      {(\sqrt{1+\beta u/\sqrt l}+\sqrt{1+\beta v/\sqrt l})^2}
       \ \longrightarrow\ \tfrac14\beta^2 d_2(F,G)^2 .
\]
\end{proof}

The finite jump points here may depend on $M$, so the order of the
limits ($l\to\infty$ first) is essential.

\begin{proposition}\label{prop:weaktest}
For any fixed finite collection of cases of
\eqref{eq:readbit} satisfying $\beta^2 V\ge80$,
all sufficiently large $M$ and then all sufficiently
large $l$, the following holds. For each pair of lists
and size $V$ there is a common binary test for
$\mathcal L_l(F_D)$ giving a positive outcome
with probability at least $9/10$ when $b=1$
and at most $1/10$ when $b=0$. It is supported
on the union of the positions used for the copies.
\end{proposition}
\begin{proof}
Include among the copied data the marked flag of
Lemma~\ref{lem:response}. On the lexicographically
ordered intervals just described select the positive
outcome if
\[
    \frac{R_1+\cdots+R_l}{\sqrt l}
                \ge\beta\mathbb E_{F_\bot}(Ru)+\beta V/2.
\]
For a fixed $D$, the probability is computed with
independent copies of the joint mark and jump point
weighted by $1+\beta u/\sqrt l$ in each copy.
The quantity on the left has mean
$\beta\mathbb E_{F_D}(Ru)$ since $\mathbb E R=0$.
Its variance equals that of one mark under the
changed density, which tends to $\mathbb E R^2$
as $l\to\infty$ for fixed $M$. By
\eqref{eq:responsemean} the mean is on the required
side of the threshold with separation tending
to $\beta V/2$ as $M\to\infty$.
Chebyshev's inequality gives for the probability
of error an iterated
upper limit at most $4/(\beta^2 V)\le1/20$ by
\eqref{eq:responsevar}. The strict margin proves
the assertion simultaneously for the finite list.
\end{proof}

Thus the test uses one ordered filtration for each pair of lists, and
only pair laws of jump points, even when different partitions $D$ are
detected by different systems of independent chains.

\section{Logarithmic tests for actions with adelic coordinates}
\label{sec:adeltests}

\sectionopening{In this section, we prove $\mathrm{LT}$ for actions
with linear coordinates over real and $\ell$-adic fields
(Theorem~\ref{thm:adeltests}), so that Theorem~\ref{thm:logtests}
applies to them. The tests come from Proposition~\ref{prop:weaktest}
of Section~\ref{sec:interpolatetests}, applied to partitions defined
by digit expansions of the coordinates. After a compactness reduction
(Subsection~\ref{c12:cells}) we fix base-$B$ digits and cuts
(Subsection~\ref{c12:digits}), the constants and finite spaces
(Subsection~\ref{c12:constants}), control carries under the action
(Subsection~\ref{c12:carries}), detect the digits at one place
(Subsection~\ref{c12:reading}), and choose the tests
(Subsection~\ref{c12:choice}). The result is used in
Corollary~\ref{cor:latstate}.}

Let the group $G$, probability space $(\Omega,\mu)$
and cocycle $b$ be as in Section~\ref{sec:logtests}.
Write $\mathcal D$ for the countable group of values
of $b$. By a standard Borel space we mean a measurable
space isomorphic to a Borel subset of a complete
separable metric space.

\begin{theorem}\label{thm:adeltests}
Use a family as in Proposition~\ref{prop:fieldlimits},
whose existence uses
Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$. Suppose $\Omega$ is
standard Borel, allowing completion for the given
measure. Suppose there is a nonempty countable list
of real or $\ell$-adic fields $F_v=\R$ or $\Q_\ell$,
with the ordinary absolute value or $|\ell|_v=\ell^{-1}$.
For each $v$ suppose we have a measurable column
$c_v:\Omega\to F_v^{d_v}$ and a homomorphism
$\rho_v:\mathcal D\to\GL_{d_v}(\Q)$ with
\begin{equation}\label{eq:linearcoordinates}
            c_v(\gamma z)=\rho_v(b(\gamma,z))c_v(z).
\end{equation}
Assume the columns jointly separate points.
The identities and separation need hold only on
an invariant set of full measure. Then $\mathrm{LT}$
holds. In particular Theorem~\ref{thm:logtests}
applies to this action.
\end{theorem}

For each fixed partition and accuracy a finite list of places
suffices; the integer bases of the digits can be very large, but are
fixed before the length of the list of tests is chosen.

\subsection{Separating the cells on a large set}\label{c12:cells}

\sectionopening{In this subsection, we restrict to a compact set
$\Omega_0$ on which the coordinates are continuous
(Lemma~\ref{c12:lem-compact}), and separate the cells of $P$ there by
finitely many places (Lemma~\ref{c12:lem-apart}).}

Fix $\epsilon,S,P$ as in $\mathrm{LT}$.

\begin{lemma}\label{c12:lem-compact}
There is a set $\Omega_0$ with $\mu(\Omega_0)\ge1-\epsilon$ on which
the assumptions hold and all the $c_v$ and the cell map of $P$ are
continuous for some compact metric topology on $\Omega_0$.
\end{lemma}
\begin{proof}
\proofstep{Inner and outer approximation} Represent the space in a complete
separable metric space, extending the measure by
zero off the Borel subset. In this ambient space
each Borel set can be approximated from inside by
a closed set and outside by an open set with
arbitrarily small difference of measures. Indeed
open sets are increasing unions of closed sets by
distance to their complements. The class having the
two approximations is closed under complements and
countable unions, by adding summably small errors
and using a finite partial union on the inside.
This extends also to completed sets by sandwiching
between Borel sets of equal measure.

\proofstep{Tightness} For each $j$ cover all but a summably small part by
finitely many closed balls of radius $2^{-j}$, using
separability. The intersection over $j$ of the finite
unions is closed and totally bounded, hence compact.

\proofstep{Continuity} Intersect such a compact set with an inner closed
approximation to the specified set of full measure.
For the inverse images of all basic open sets of
the coordinate targets and all cells of $P$, remove
the differences between the outer open and inner
closed approximations. Use countable bases and
total loss less than $\epsilon$ throughout. The
remaining compact subset has the claimed continuity.
\end{proof}

The analogous countable generating family for
$\Omega$ gives the density assumption in
Section~\ref{sec:stage}.

\begin{lemma}\label{c12:lem-apart}
There are $r\ge1$ places and $\delta>0$ such that, with maximum norms,
\begin{equation}\label{eq:apartcoords}
  P(z)\ne P(z')\quad\Longrightarrow\quad
  \max_{1\le v\le r}\|c_v(z)-c_v(z')\|_v>\delta
                                 \qquad(z,z'\in\Omega_0).
\end{equation}
\end{lemma}
\begin{proof}
The set $\{(z,z')\in\Omega_0^2:P(z)\ne P(z')\}$ is compact. It is
covered by the open sets where some fixed coordinate difference
exceeds a positive rational bound, and a finite subcover gives $r$ and
$\delta$. If the set is empty take any one place and any $\delta>0$.
\end{proof}

Zero
coordinates with trivial action may be appended
to ensure $d_v\ge1$. At each of the $r$ places
fix $K\ge1$ bounding its column on this set.

\subsection{Digits and cuts}\label{c12:digits}

\sectionopening{In this subsection, we define the base-$B$ cuts $C_j$
and digits $d_j$ at a real or $\ell$-adic place and record their
properties (Lemma~\ref{c12:lem-cuts}), used in
Subsections~\ref{c12:constants}--\ref{c12:reading}.}

Fix one place, omitting $v$ and writing $d=d_v$.
For the real field take any integer base $B\ge2$,
and in the $\ell$-adic field take any positive
power $B=\ell^a$ with $a\ge1$. Use cuts $C_j$ and
digits $d_j$ for $j\ge0$ as follows. Over $\R$ put
\[
    C_j(t)=B^{-j}\lfloor B^jt\rfloor,\qquad
    d_j(t)=\lfloor B^{j+1}t\rfloor\bmod B .
\]
Over $\Q_\ell$ choose a representative $r(t)$ of
each coset $t+\Z_\ell$, the same on a coset, and
put
\[
   C_j(t)=r(t)+[t-r(t)]_{B^j},\qquad
   d_j(t)=\left\lfloor [t-r(t)]_{B^{j+1}}/B^j\right\rfloor
\]
with least nonnegative integer residues. We use
the description of $\Z_\ell$ as the inverse limit
of $\Z/\ell^j\Z$, so these residues are defined
for every integral $\ell$-adic number. The cosets
of $\Z_\ell$ are countably many, since
$\Q_\ell=\bigcup_{a\ge0}\ell^{-a}\Z_\ell$ and each
such ball has $\ell^a$ cosets. All the cuts are
measurable, with half-open interval or open ball
fibres.

\begin{lemma}\label{c12:lem-cuts}
At either kind of place, $|t-C_j(t)|_v\le B^{-j}$, $C_{j+1}$
determines $C_j$ and $d_j$, and
\[
    C_{j+1}(t)=C_j(t)+d_j(t)e_j,\qquad
    d_j(t+n e_j)=d_j(t)+n\pmod B\quad(n\in\Z),
\]
where $e_j=B^{-j-1}$ at the real place and
$e_j=B^j$ at the finite place. A ball of radius $L B^{-j}$, $L\ge1$,
meets at most $4L$ values of $C_j$; hence a variable with values in
such a ball has cut entropy at most $\log_2(4L)$, also conditionally
when the ball depends on the conditioning value.
\end{lemma}
\begin{proof}
The identities follow by integer division or reduction of residues.
For the ball bound, a real
interval of length $2L B^{-j}$ meets at most
$2L+2$ half-open intervals. In the $\ell$-adic case
the cuts correspond to cosets modulo $B^j\Z_\ell$,
and a ball of this radius contains at most
$\ell^{\lfloor\log_\ell L\rfloor}$ such cosets. The entropy bound
follows by Lemma~\ref{c12:lem-entropy}(d).
\end{proof}

\subsection{Choice of constants and finite spaces}\label{c12:constants}

\sectionopening{In this subsection, we choose the constants, the
coarse and fine markings given by cuts, the finite boxes $X_v$ with
the permutations $\sigma_g$, and the increasing lists of partitions
$P_{u,i}$, with the size bounds of Lemma~\ref{c12:lem-short}.}

At each of our places choose constants
\[
    K'\ge\max(K+1,4/\delta),\qquad
    L\ge\max(2(K')^2,1+dK').
\]
Choose \emph{one} positive $p_0$ large enough at all
these places that
\begin{equation}\label{eq:digitcost}
       p_0\ge\log_2(4(2d+3)L)+(d+2)\log_2(4L).
\end{equation}
At each place now take a permitted base satisfying
$\log_2 B\ge23040p_0$.
Choose $j_0$ so that $2B^{-j_0}\le\delta/2$
and $2B^{-j_0}<1/B$. The coarse marking $Q_v$ is
$C_{j_0}(c_v(z))$ taken entrywise on $\Omega_0$, and an
arbitrary constant outside $\Omega_0$; it has finite range by
Lemma~\ref{c12:lem-cuts}. Take $Q$ in $\mathrm{LT}$ to be the common
refinement of $P$ and these $r$ markings.

Let $N$ be a large integer, $m=N^4$, $w=N^2$.
For $z\in\Omega_0$ the fine marking at the given
place is
\[
                     u(z)=C_{2m}(c_v(z))
\]
entrywise. Write $U_v$ for its nonempty range,
extending the marking outside $\Omega_0$ by some
member. We have
\begin{equation}\label{eq:digitlabels}
   \|u(z)\|_v\le K',\qquad
   \log |U_v|\le d(\log(4K)+2m\log B).
\end{equation}
Choose a positive integer $k$ such that for all
$g\in S\cup S^{-1}$ the ordinary absolute values
of entries of $\rho_v(g)$ are at most $k$ and
$1+\sum_j|(\rho_v(g))_{ij}|_v\le k$ on each row.
Fix an integer $s\ge2$ divisible by $B$ which clears
the denominators of all those matrices. Put
\[
    M_0=s^{2m},\qquad X_v=\{0,\ldots,M_0-1\}^{d+1}
\]
with the uniform probability measure. We write points
of $X_v$ as $(x_0,x)$ with $x$ a row vector of length $d$.
For $g\in S\cup S^{-1}$, on the row vectors with entries
less than $M_0-1$ act by
\[
              \sigma_g x=x\rho_v(g^{-1})\pmod{M_0-1},
\]
taking least residues, fixing every remaining row vector and
fixing $x_0$. Reduction is defined on $\Z[1/s]$ since
$s\in(\Z/(M_0-1))^\times$. Thus $\sigma_g$ is a permutation,
$\sigma_{g^{-1}}=\sigma_g^{-1}$ and
$\sigma_g\sigma_h=\sigma_{gh}$ when $g,h,gh\in S$; the inverse in the
formula accounts for the right multiplication on row vectors.

Set $\lambda=1/M_0$ over $\R$ and $\lambda=1$
over $\Q_\ell$. For columns $u\in U_v$ define
$\zeta_u(x_0,x)=\lambda(x_0+xu)$. For $0\le i\le 2w$
use the increasing list of partitions given by
\begin{equation}\label{eq:digitpartition}
 P_{u,i}=
 \left(
     \left(x_j\bmod s^R,\left\lfloor x_j/s^{2m-R}\right\rfloor
                 \right)_{1\le j\le d},
        C_{m+R}(\zeta_u)
 \right),\qquad R=iN .
\end{equation}
The first entries are constant at $i=0$.

\begin{lemma}\label{c12:lem-short}
There is a constant $A>0$, independent of $N$, such that at each of
the $r$ places
\begin{equation}\label{eq:digitshort}
        \log |U_v|\le A N^4,\qquad
        H(P_{u,2w})-H(P_{u,0})\le A N^3 .
\end{equation}
\end{lemma}
\begin{proof}
The first bound follows from \eqref{eq:digitlabels}, as $m=N^4$. There are at most
$s^{2dR}$ choices of end blocks and at most $8B^R$ refined cuts over
each initial cut, by Lemma~\ref{c12:lem-cuts}. Hence the entropy
difference at $i$ is at most $R(2d\log_2 s+\log_2 B)+3$, and
$R\le2N^3$.
\end{proof}

\subsection{Controlling carries}\label{c12:carries}

\sectionopening{In this subsection, we show that the permutations
$\sigma_g$ move the partitions $P_{u,i}$ into $P_{u',i\pm1}$ up to
small conditional entropy (Lemma~\ref{c12:lem-carries}); this gives
\eqref{eq:prefixmove} in Subsection~\ref{c12:choice}.}

Take $z,\gamma z\in\Omega_0$ with
$g=b(\gamma,z)\in S\cup S^{-1}$.
Write $u=u(z)$, $u'=u(\gamma z)$ and $T=\rho_v(g^{-1})$.
The rounding and \eqref{eq:linearcoordinates} give
$\|Tu'-u\|_v\le k B^{-2m}$.

\begin{lemma}\label{c12:lem-carries}
For every $\eta>0$, for all sufficiently large $N$, uniformly in these
choices and in $i<2w$,
\begin{equation}\label{eq:digitmove}
 \begin{aligned}
  H(P_{u',i}\circ\sigma_g\mid P_{u,i+1})&\le\eta,\\
  H(P_{u,i}\mid P_{u',i+1}\circ\sigma_g)&\le\eta .
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Excluded points} Put $h=N$, $R=iN$, $t=2m-R-h$, $D_0=dk+3$,
$q=M_0/B^{m+R+h}$. We have $R+h\le m$ for $N\ge2$
and $q$ is a positive integer. Exclude row vectors for which
some component of $x$ or $\sigma_g x$ is within
$D_0s^t$ of a multiple of $s^{h+t}$. At a real place
exclude also points for which
\[
                 x_0+\lfloor(\sigma_g x)u'\rfloor
\]
is within $D_0q$ of a multiple of $B^h q$.
The excluded probability is at most
\[
                        e_N=(2d+1)(2D_0+1)2^{-N}.
\]
Indeed each component of $x$ and of $\sigma_g x$ is
uniform modulo $s^{h+t}$, which divides $M_0$.
There are at most $2D_0s^t+1$ forbidden residues.
For the last condition fix $x$ and use uniformity
of $x_0$ modulo $B^h q$, also a divisor of $M_0$.

\proofstep{The end blocks} Take two remaining points $(x_0,x)$ and
$(y_0,y)$ in the same cell at $i+1$ for $u$. Each component
of $y-x$ is divisible by $s^{R+h}$ and has ordinary
absolute value less than $s^t$. Both row vectors are in the
region where the modular formula applies since
$M_0-1$ lies next to a multiple of $s^{h+t}$.
The row vector $(y-x)T$ is integral and divisible componentwise
by $s^R$ since $s$ clears the denominators. Its entries
have ordinary absolute value at most $dk s^t$.
Adding it to $\sigma_g x$ stays in the same blocks
of length $s^{h+t}=s^{2m-R}$ by the exclusion.
It also stays in $[0,M_0-2]^d$ since both zero
and $M_0$ are block endpoints and there is a
margin of at least $3s^t$ at those endpoints.
The modular formula therefore gives
\[
                 \sigma_g y-\sigma_g x=(y-x)T
\]
as rational row vectors. Hence $\sigma_gx$ and $\sigma_gy$ have the
same end blocks.

\proofstep{The cuts} The difference of the two transformed $\zeta_{u'}$
values equals
\[
     \zeta_u(y_0,y)-\zeta_u(x_0,x)+\lambda(y-x)(Tu'-u).
\]
The first term has absolute value at most
$2B^{-m-R-h}$ by the common cut $C_{m+R+h}(\zeta_u)$. Each entry
of $\lambda(y-x)$ has local norm at most one, so
the whole expression has norm at most
$(2+dk)B^{-m-R-h}$. At the finite place this
forces equal cuts at $m+R$ once $B^h\ge 2+dk$.
At the real place multiply the two values by
$M_0$. The displacement is at most $(2+dk)q$,
and the first scaled value is within one of the
integer used in the last exclusion. The two scaled
values thus belong to the same block between
successive multiples of $B^h q=M_0/B^{m+R}$.
This is exactly equality of the desired real cuts.

\proofstep{Conclusion} Outside the excluded set the cell of
$(x_0,x)$ at $i+1$ for $u$ therefore determines the cell of
$\sigma_g(x_0,x)$ at $i$ for $u'$. Let $e\le e_N$ be the excluded
probability. Adding its indicator and, on that set, the whole point,
adds at most
\[
       -e\log_2 e-(1-e)\log_2(1-e)
                   +2em(d+1)\log_2 s=o(1)
\]
to the entropy, by \eqref{eq:partitioncost}. This proves the
first inequality in \eqref{eq:digitmove}. Apply
the same proof to the reverse pair with $g^{-1}$
and pull back by the uniform permutation $\sigma_g$.
This gives the second inequality.
\end{proof}

\subsection{Detecting the digits at a given place}\label{c12:reading}

\sectionopening{In this subsection, we show that two fixed lists of
partitions detect, in the sense of \eqref{eq:readbit}, whether a column
$u$ is close to a reference column $u_0$, at partitions $D$ close to
$P_{u,0}$ (Lemma~\ref{c12:lem-read}); this supplies the tests for
\eqref{eq:testgap} in Subsection~\ref{c12:choice}.}

Fix a reference column $u_0=c_v(z_0)$ for
$z_0\in\Omega_0$.

\begin{lemma}\label{c12:lem-read}
There are two fixed lists of length $m$ which detect the following
values $b_*$ for all columns $u\in U_v$ in the indicated ranges:
\begin{align}
      b_*&=1\qquad &&\text{if }\|u-u_0\|_v\le1/B,
          \nonumber\\
      b_*&=0       &&\text{if }\|u-u_0\|_v\ge1/K'.
                                      \label{eq:digitbits}
\end{align}
More precisely, for each such $u$ and value $b_*$ there
is a partition $D$ at which the lists detect $b_*$
as in \eqref{eq:readbit} with
\begin{equation}\label{eq:digitsizes}
   V=m\log_2 B,\qquad
   H(D\mid P_{u,0}),\, H(P_{u,0}\mid D)\le p_0m .
\end{equation}
\end{lemma}
The two ranges are disjoint since $B>K'$ by
\eqref{eq:digitcost} and the choice of $B$.
\begin{proof}
\proofstep{Uniform digits} Use the $d+1$ variables
\[
          \xi_0=\zeta_{u_0},\qquad
          \xi_j=\lambda x_j\quad(1\le j\le d).
\]
Their tuples of first $m$ digits are independent and uniform in
$\{0,\ldots,B-1\}^m$. Indeed write $M_0=q'B^m$.
In the real case supplement each tuple by
$x_j\bmod q'$, including $j=0$. For fixed residue
the $B^m$ candidates for $x_j/M_0$ differ by
steps of $B^{-m}$, so their first $m$ digits run
once through all tuples even after any fixed real
translation. In the finite case supplement by
$\lfloor x_j/B^m\rfloor$. The possible integers
in such a block give distinct residues modulo $B^m$,
also after addition of a fixed element of $\Q_\ell$
and subtraction of its fixed representative modulo
$\Z_\ell$. Thus the tuples and supplements recover
$x$ first, then $x_0$ with its translation known.
The count of all possible data is exactly $M_0^{d+1}$,
proving uniformity.

\proofstep{The two lists} For $0\le i<m$ let $A_i$ be the partition by
the first $i$ digits of all the variables, and $B_i$ its refinement
by digit $i$ of $\xi_0$. Write
$c=(1,u-u_0)$ with the last $d$ components given
by the column difference. If $b_*=1$ choose $e=0$.
Otherwise choose $e\ne0$ with $|c_e|_v\ge1/K'$.
Set $a_\nu=c_\nu/c_e$. We have
\[
 a_e=1,\quad |a_\nu|_v\le L,\quad
 \sum_{\nu=0}^d a_\nu\xi_\nu=\zeta_u/c_e,\quad
 |\xi_\nu|_v,\,|\zeta_u|_v\le L
\]
by $|\lambda x_j|_v\le1$ and the choice of $L$.
If $e=0$, all $|a_\nu|_v$ for $\nu\ne0$ are at
most $1/B$.

Modify only the digit tuple of $\xi_e$, replacing
its $i$-th digit by $d_i(S_i)$ where
\[
 S_i=\sum_{\nu=0}^d a_\nu
       \big(C_{l_\nu}(\xi_\nu)-C_0(\xi_\nu)\big),\qquad
 l_\nu=
 \begin{cases}
     i & e=0,\ \nu\ne0,\\
     i+1 &\text{otherwise}.
 \end{cases}
\]
These expressions use only the relevant initial segments of digits,
since $C_j-C_0$ is the sum of the first
$j$ digits times their units. At each step, given
the previous digits and the unchanged current
digits, the new digit is the old one translated
modulo $B$ by a fixed value, since $a_e=1$.
The change is therefore bijective on tuples of
digit tuples and on tuples of initial segments of any
common length. It preserves $A_i$. It also preserves
$B_i$, since either the extra digit is unchanged
or its translation uses only previous digits.
Take $P_{\nu,i}$ to be the partition by the first $i$ entries of the
resulting digit tuple of $\xi_\nu$. They satisfy
\eqref{eq:chainsindep} by uniformity. With $o=0$
and $D=P_{e,m}$ this proves \eqref{eq:readbit},
and $H(D)=H(P_{o,m})=V$.

\proofstep{Comparison with the initial cut} It remains to compare $D$
with $P_{u,0}=C_m(\zeta_u)$. Record in addition all
$C_0(\xi_\nu)$, which adds at most $(d+1)\log_2(4L)$ to the entropy.
On the cells of these data the diameter of
$\zeta_u/c_e$ is at most $2K'B^{-m}\le L B^{-m}$.
Each truncation error
$a_\nu(\xi_\nu-C_{l_\nu}(\xi_\nu))$ has norm
at most $L B^{-i-1}$, including the shorter
truncations by the $1/B$ bound above. Thus on
each cell $S_i$ varies within diameter at most
$(2d+3)L B^{-i-1}$. Its cut at $i+1$ and hence its
digit at $i$ have conditional entropy at most
$\log_2(4(2d+3)L)$. By subadditivity
\[
 H(D\mid P_{u,0})
   \le (d+1)\log_2(4L)+m\log_2(4(2d+3)L).
\]
For $H(P_{u,0}\mid D)$ add $H(P_{u,0})-H(D)$,
at most $\log_2(4L)$ by the bound for the number of
cuts at level $m$ in the ball of radius $L$.
This proves \eqref{eq:digitsizes} by \eqref{eq:digitcost}.

\end{proof}

\subsection{The simultaneous choice of the tests}\label{c12:choice}

\sectionopening{In this subsection, we choose the parameters, build
the densities from the running averages of
Subsection~\ref{c12:chains}, and verify \eqref{eq:prefixprod},
\eqref{eq:prefixmove} and \eqref{eq:testgap}, using
Lemmas~\ref{c12:lem-ramp}, \ref{c12:lem-carries}
and~\ref{c12:lem-read} and Proposition~\ref{prop:weaktest}.}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:adeltests}]
\proofstep{Parameters} The set $\Omega_0$, partition $Q$, integer $r$
and constants in \eqref{eq:digitshort} have been
chosen before the prescribed growth factor $C>0$
of \eqref{eq:loggrowth}. Now take an integer
$k_1>C(1+rA)$. Choose $\eta>0$ small and then
$N$ sufficiently large for \eqref{eq:digitmove}
and
\begin{equation}\label{eq:chooseN}
        A\le p_0N,\qquad
        2\sqrt{\frac{k_1}{288p_0}}\,
              (\sqrt\eta+\sqrt{A/N})<\epsilon/2 .
\end{equation}
Put
\[
      n=k_1 N^4,\qquad \beta=(288p_0 N^4)^{-1/2},\qquad
      Y=\prod_{v=1}^r\Sym(X_v),\qquad U=\prod_{v=1}^r U_v .
\]
Here $\Sym(X_v)$ is the group of permutations of
the finite box at $v$. Use the tuple of fine markings
for $u(z)$. Act on $Y$ by left multiplication by
the tuple of $\sigma_g$ at the different places.
The resulting permutations $\pi_g$ satisfy the
multiplication condition. Since
$\log |U|\le r A N^4$, the other condition in
\eqref{eq:loggrowth} holds as well.

\proofstep{The densities} For $i=0,\ldots,n-1$ use $v=1+(i\bmod r)$.
At this index, for $y\in Y$ and $u\in U$, take
the list of odd partitions
\[
          \mathcal P(y,u,i)
               =(P_{u_v,2j+1}\circ y_v)_{0\le j<w}.
\]
Use the construction of
Section~\ref{sec:interpolatetests} on each finite
box, with its power parameter $M$ chosen after
$N$. Take the density
\[
                X_{y,u,i}=\mathcal L_l(J_{\mathcal P(y,u,i)})
\]
with $l$ chosen after $M$, using a separate set of
positions for each $i$. At fixed $i$ make all the
copies by the same permutations of positions, including
the supports of the tests to be specified below.
Their joint support is of size at most $\kappa$.
Define $L_{y,u,j}$ by multiplying the first $j$
factors by $*$, starting with the constant jump point
one. These are densities satisfying
\eqref{eq:prefixprod} by construction.

\proofstep{Proof of \eqref{eq:prefixmove}} Take the two full lists
at index $i$, for $(y,u(z))$ and
$(\pi_g y,u(\gamma z))$, including the even terms.
They are obtained from the two lists in
\eqref{eq:digitmove} by the same pullback by $y_v$.
Thus the conditional bounds are unchanged, and
we can apply \eqref{eq:weaveramp} with
$\Theta=A N^3$. By \eqref{eq:responsecontinuity},
\eqref{eq:responseproduct} and \eqref{eq:weakshift},
for every $j\le n$ the distance in \eqref{eq:prefixmove}
has upper limit, first in $l$ and then in $M$, at most
\[
         2\beta\sqrt j\,(\sqrt\eta+\sqrt{A N^3}/w)
                     <\epsilon/2
\]
by \eqref{eq:chooseN}. This uses only pair laws for
the different densities.

\proofstep{Proof of \eqref{eq:testgap}} Choose representatives
$z_0,z_1$ in $\Omega_0$ of the first and second
cells of $Q$ in the specified pair. Choose $v$
at which \eqref{eq:apartcoords} holds for these
representatives. Every block of $r$ successive
indices includes this place. At it put $u_0=c_v(z_0)$.
On the first cell in $\Omega_0$ the fine column
is within $2B^{-j_0}+B^{-2m}$ of $u_0$ since
the coarse marking is fixed. On the second cell
the distance is at least $\delta-2B^{-j_0}-B^{-2m}$.
For large enough $N$ these give exactly the ranges
in \eqref{eq:digitbits}. This lower bound on $N$
can be imposed at the time of \eqref{eq:chooseN}.
The same two lists therefore detect the required
values at partitions $D$ as in \eqref{eq:digitsizes}.
Choose one such $D$ per relevant fine marking and value
for this ordered pair. Pull back those lists and $D$ by $y_v$. This
preserves all the chain and entropy requirements.
We have $\beta^2 V\ge80$, so
Proposition~\ref{prop:weaktest} supplies one binary
test for these pulled back partitions, with error
at most $1/10$.

Compare the odd list with the constant list
$D\circ y_v$. At each entry the conditional entropy
in either direction is at most
$p_0m+A N^3\le2p_0m$ by \eqref{eq:digitsizes},
\eqref{eq:digitshort} and \eqref{eq:partitioncost}.
Thus by \eqref{eq:joinramp} in both directions,
\eqref{eq:weakshift} and \eqref{eq:responsecontinuity},
the change in the probability of a positive outcome
has iterated upper limit at most
\[
                         2\beta\sqrt{2p_0m}=1/6 .
\]
Since $1/10+1/6<1/3$, this proves the required
separation.

\proofstep{Uniformity} Although the action is on a possibly
infinite set, the boxes, permutations, marking
values, lists, possible $D$, representatives,
ordered pairs and indices used here form finite
lists after $N$ has been fixed. Thus we can fix one
large $M$ and then one large $l$ for all the strict
bounds needed above. All copied test flags at a
given index are supported on its chosen positions.
This completes the proof of $\mathrm{LT}$.
\end{proof}

\paperpart{Lattice models}\label{part:lattice}
\section{Algebraizing a system of formal neighborhoods}
\label{sec:algebraize}

\sectionopening{In this section, we give geometric conditions on a
system of formal neighborhoods which imply \eqref{eq:nearformal} and
\eqref{eq:rowconormal} (Theorem~\ref{thm:algebraize}), and reduce them
to conditions on the reduced support
(Proposition~\ref{prop:reducedmodel}). There is no projective ambient
variety at the start, so we first construct enough global formal
sections, using the Cartier operator $\mathcal C$ on top differential
forms (Subsection~\ref{c12:cartier}). The local facts are in
Subsection~\ref{c12:local}, the jet estimates in
Subsections~\ref{c12:jets} and~\ref{c12:amplify}, and the projective
model in Subsections~\ref{c12:finite} and~\ref{c12:projective}. The
results are applied in Corollary~\ref{cor:latstate} of
Section~\ref{sec:latlabels}.}

\subsection{Hypotheses and conclusion}\label{c12:hyp}

\sectionopening{In this subsection, we state the hypotheses on the
system $\mathfrak X$ and Theorem~\ref{thm:algebraize}, proved in
Subsections~\ref{c12:local}--\ref{c12:projective}.}

Work over an algebraically closed field $k$ of
characteristic $p>0$. Use a system $\mathfrak X$
of thickenings $Z_j$, $j\ge1$, of the same nonempty
connected space, given locally by
\[
                Z_j=\operatorname{Spec}(R/I^j).
\]
Here $R$ is a Noetherian $k$-algebra, complete
and separated for $I$, and $R/I$ is of finite type
over $k$. Restrictions and gluing are over $k$
and compatible at every order. In particular on a principal open the ring of
formal functions is the $I$-adic completion of the
localization. An invertible sheaf $\mathcal L$ on
this system means compatible invertible sheaves with
local generators on such charts, including all orders.
Use the following assumptions.
\begin{enumerate}
\item $Z_1$ is a projective scheme of pure dimension
$r\ge2$, with $H=\mathcal L|_{Z_1}$ ample. Here and
throughout this section $H$ is a line bundle.
Assume $Z_1$ is a local complete intersection in
a projective embedding by a power of $H$.
\item $I$ is locally generated by a regular sequence
of length $c$. The conormal bundle on $Z_1$ has a
filtration by subbundles with quotients $H^{-w_i}$,
$1\le i\le c$, with $w_i>0$.
\item Put $d=r+c$. On the given charts there is
a $p$-basis $x_1,\ldots,x_d$ of $R$, meaning that
each $f$ has a unique expansion
\begin{equation}\label{eq:chartbasis}
             f=\sum_{0\le\alpha_i<p} f_\alpha^p x^\alpha,
                           \qquad f_\alpha\in R.
\end{equation}
The top differential line on the charts is identified
compatibly with $\mathcal L^\tau$ for one integer
$\tau$. Equivalently use a compatible alternating
$k$-multilinear $d$-fold derivation into $\mathcal L^\tau$ nonzero
on some tuple at each closed point.
\end{enumerate}
This equivalence is Lemma~\ref{c12:lem-local}(f). In these hypotheses
one can use equations whose changes on overlaps are
triangular, as described after \eqref{eq:rowconormal}.

\begin{theorem}\label{thm:algebraize}
Under these conditions there is an integral projective
$k$-scheme $X$ of dimension $d$ with a closed immersion
$Z_1\to X$. It is smooth along $Z_1$. Its successive
thickenings there by powers of the defining ideal
$\mathcal I$ are the given $Z_j$, compatibly with their
maps. For some $a>0$ the projective twist $\cO_X(1)$
induces $\mathcal L^a$ on this system. The ideal and
the twists satisfy \eqref{eq:rowconormal} and
\eqref{eq:nearformal}. The proof also gives all
finite jets of formal functions at any fixed finite
set of closed points by sections of $\mathcal L^n$
for all sufficiently large $n$, in local trivializations.
\end{theorem}

\subsection{Local coordinates and Taylor series}\label{c12:local}

\sectionopening{In this subsection, we prove the local facts on the
chart rings (Lemma~\ref{c12:lem-local}): completed local rings, Taylor
series, reducedness and the $p$-basis of differentials. They are used
throughout Subsections~\ref{c12:cartier}--\ref{c12:projective}.}

Write $R_n=H^0(\mathfrak X,\mathcal L^n)$ for
the inverse limit of global sections at the
successive orders, for every $n\in\Z$.

\begin{lemma}\label{c12:lem-local}
\begin{enumerate}[label=(\alph*)]
\item Every maximal ideal $\mathfrak m$ of $R$ contains $I$, and
$R/\mathfrak m=k$.
\item With $t_i=x_i-x_i(\mathfrak m)$ and $q=p^e$,
$R/\mathfrak m^{[q]}\simeq k[T_1,\ldots,T_d]/(T_1^q,\ldots,T_d^q)$,
$T_i\mapsto t_i$, and $\widehat R_{\mathfrak m}=k[[t_1,\ldots,t_d]]$;
this completion is intrinsic to the system.
\item $R$ is reduced with finitely many disjoint irreducible
components.
\item Sections on an open set with equal Taylor series at all closed
points are equal; a global section is determined by its Taylor series
at one closed point, and products of nonzero homogeneous sections are
nonzero.
\item The $p$-basis property \eqref{eq:chartbasis} holds on completed
localizations $\widehat{R_f}$.
\item The $dx_i$ form a basis of $\Omega_{R/k}$, and the two
formulations of the differential hypothesis are equivalent.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Maximal ideals} The ideal $I$ is in
every maximal ideal of $R$, since
$(1-ab)^{-1}=\sum_{m\ge0}(ab)^m$ for $b\in I$.
Consequently all maximal ideals correspond to
closed points and have residue field $k$ by
\cite[Theorem 10.34.1]{Stacks}.

\proofstep{Completed local rings} Let $\mathfrak m$ be such an ideal.
Translation
of the $p$-basis by constants preserves
\eqref{eq:chartbasis} by triangular expansion.
Translate to $t_i=x_i-x_i(\mathfrak m)$. For
$q=p^e$ iteration gives unique expansions in
$t^\alpha$, $0\le\alpha_i<q$, with $q$-th
power coefficients. For $f=\sum_\alpha c_\alpha^qt^\alpha$
one has $f\in\mathfrak m^{[q]}=(u^q:u\in\mathfrak m)$
if and only if all $c_\alpha\in\mathfrak m$. This follows by expanding the
multipliers of $u^q$ and using additivity of the
$q$-th power. We have proved
\[
 R/\mathfrak m^{[q]}
       \simeq k[T_1,\ldots,T_d]/(T_1^q,\ldots,T_d^q),
                             \qquad T_i\longmapsto t_i .
\]
If $\mathfrak m$ has $l$ generators, then
\[
 \mathfrak m^{l(q-1)+1}\subseteq\mathfrak m^{[q]}\subseteq\mathfrak m^q ,
\]
so these ideals are cofinal with powers of $\mathfrak m$.
The quotients are local. Thus the completed local
ring is $k[[t_1,\ldots,t_d]]$. This completion can
also be computed from the given thickenings, since
$I^j\subset\mathfrak m^j$. In particular it is
intrinsic to the system. We call the expansion in it
of a function, or of a section in a chosen local
trivialization, its Taylor series.

\proofstep{Reducedness} Since the local rings inject into these completions
by \cite[Lemma 10.51.4]{Stacks}, they are domains.
Hence $R$ is reduced and its finitely many
irreducible components are disjoint. Indeed a prime
in two components would specialize to a maximal ideal
in both, whose localization would have two minimal
primes. We may work on separate open and closed
components, on each of which the chart ring injects
into the completed local ring at every closed point
of its support. These assertions apply also to
\eqref{eq:chartbasis} on components by the product
decomposition.

\proofstep{Taylor series} On any open set equality of Taylor series
at all closed points gives equality of the sections. This
can be checked at every finite order by Krull
intersection at the closed stalks, which suffice
since the thickenings are of finite type. Indeed
$R/I^j$ is generated by lifts of algebra generators
modulo $I$ and finitely many generators of $I$,
by expanding successively in the nilpotent ideal.
For global sections, Taylor expansion at any
\emph{one} closed point is injective. A vanishing
series gives vanishing on its whole domain chart,
and this propagates to each overlapping domain
chart using a closed point in the overlap. There
are closed points on every nonempty open of
$Z_1$ by the Nullstellensatz. Connectedness
finishes the argument. In particular products
of nonzero homogeneous sections are nonzero.

\proofstep{Completed localization} In $B=R_f$ one clears denominators to $p$-th
powers in \eqref{eq:chartbasis}. For each $n$ the
additive expansion bijection takes tuples with
all entries in $I^n B$ onto $(I^n B)^{[p]}$,
by the same expansion of multipliers as above.
These ideals are cofinal with powers of $I B$,
by the monomial argument applied to generators
of each $I^n B$. Thus completing the bijection
retains exactly the $p$-basis formula.

\proofstep{Differentials} The ring $R$ is free as a module over $R^p$ on
the indicated monomials, with algebra presentation
by adjoining $X_i$ subject to $X_i^p=x_i^p$.
These equations impose no relations on differentials
over $R^p$, and every derivation over $k$ kills
$R^p$. This proves the basis assertion, also
for formal power series with their translated
parameters. It proves the claimed equivalence of
the two formulations of the differential hypothesis
since a multiplier nonzero at every maximal ideal is
a unit. Taylor expansion takes the top differential
basis to $dt_1\wedge\cdots\wedge dt_d$. On a common
open all coordinate changes on differentials can
be checked by these expansions. Indeed the maps
to the completed local rings are compatible with
derivations by the $p$-power expansion. More
explicitly a compatible alternating derivation
evaluated on any tuple has Taylor series given
by its value on the coordinate tuple times the
determinant of partial derivatives. This follows
by expanding each entry by \eqref{eq:chartbasis}
and using the product rule.
\end{proof}

\subsection{The coefficient operator on top differentials}\label{c12:cartier}

\sectionopening{In this subsection, we prove that the coefficient
operator $\mathcal C$ on top differentials does not depend on the
$p$-basis (Proposition~\ref{c12:prop-cartier}), and obtain the maps
$T_q$ of \eqref{eq:cartiertrace}, used in
Subsections~\ref{c12:amplify} and~\ref{c12:finite}.}

For a $p$-basis $x$ write $\omega_x=dx_1\wedge
\cdots\wedge dx_d$, and $\mathbf 1=(1,\ldots,1)$.
Define
\[
   \mathcal C(f\omega_x)=f_{(p-1)\mathbf1}\omega_x
\]
in \eqref{eq:chartbasis}. It is additive and
$\mathcal C(g^p\omega)=g\mathcal C(\omega)$.

\begin{proposition}\label{c12:prop-cartier}
The operator $\mathcal C$ does not depend on the $p$-basis $x$. It
glues on overlaps, and for $q=p^e$ its iterates give additive maps
$T_q$ as in \eqref{eq:cartiertrace} below.
\end{proposition}
\begin{proof}
\proofstep{Fields} Pass to the fraction field $K$ of a domain chart or
of a completed local ring. The same basis works,
since a denominator can be replaced by a $p$-th
power denominator. In this field a tuple of length
$d$ with independent differentials is a $p$-basis.
Indeed each successive entry is outside the field
generated over $K^p$ by the preceding ones and
has $p$-th power in $K^p$. Its degree is $p$,
since a proper monic factor of $T^p-a$ of degree
$0<j<p$ would exhibit the unique root by the
coefficient of $T^{j-1}$. The total degree is
$p^d=[K:K^p]$. By ordinary basis exchange on
differentials we can pass between $p$-bases by
permutations and changes of one entry. A permutation
respects $\mathcal C$ because its sign is its own
$p$-th root.

\proofstep{Change of one entry} For the last entry $t$ keep
$x_1,\ldots,x_{d-1}$ fixed and put $E=K^p(x_1,\ldots,x_{d-1})$.
Write the new entry as $u=U(t)$ with $U\in E[T]$
of degree less than $p$, and $u'=U'(t)\ne0$.
We have $\omega_{(x_{<d},u)}=u'\omega_{(x_{<d},t)}$.
Denote by $\lambda$ the coefficient at $t^{p-1}$
over $E$. Then
\[
        \lambda(u^j u')=
        \begin{cases}
             0&0\le j<p-1,\\
             (u')^p&j=p-1.
        \end{cases}
\]
The first case follows by differentiating
$u^{j+1}/(j+1)$ with respect to $t$. For the
second write $U(T)=\sum_i a_iT^i$. In the universal
polynomial ring with integer coefficients,
differentiating $U^p$ and cancelling $p$ gives
\[
      [T^{hp-1}]\,U^{p-1}U'=h[T^{hp}]\,U^p
                                                \qquad(h\ge1).
\]
Reducing modulo $p$ gives $h a_h^p$. Reduce powers
of $t$ using $t^p\in E$. The desired coefficient
is $\sum_{h\ge1}h a_h^p(t^p)^{h-1}=(u')^p$.
Since $(u')^p\in K^p$, extracting the other top
coefficients and taking a $p$-th root proves
invariance on the new basis monomials times the
new volume form. Additivity and the rule for
$p$-th powers prove it in general.

\proofstep{Gluing and the maps $T_q$} The formula on a chart agrees
with that on the completed local ring by the same monomial basis.
Hence on overlaps the results have identical Taylor
series and glue. The $p$-power rule allows a twist
by the $p$-th power of a line bundle in the source,
with one copy in the target. Thus, using the given
identification of the top differential line, for
$q=p^e$ iteration gives additive maps
\begin{equation}\label{eq:cartiertrace}
   T_q:R_{\tau+q(n-\tau)}\longrightarrow R_n,\qquad
   f\longmapsto J\,C_q(f/J)
\end{equation}
where the formula on the right is in a completed
local ring in the chosen trivialization. Here $J$ is the
unit corresponding to $dt_1\wedge\cdots\wedge dt_d$,
and
\[
        C_q\left(\sum_\alpha b_\alpha t^\alpha\right)
              =\sum_\beta b_{q\beta+(q-1)\mathbf1}^{1/q}t^\beta.
\]
Indeed a change of local generator of $\mathcal L^{n-\tau}$
acts in the source by its $q$-th power. The units
$J$ in intermediate steps cancel.
\end{proof}

\subsection{The number of missing jets}\label{c12:jets}

\sectionopening{In this subsection, we prove that the spaces $R_n$ are
finite dimensional and that their jets at finitely many points have
codimension $O((1+n)^u)$ (Proposition~\ref{c12:prop-jets}), used in
Subsection~\ref{c12:amplify}.}

For finitely many distinct closed points $S$ and
$N\ge1$ write
\[
   U_N(S)=\bigoplus_{x\in S}
             k[[t_1,\ldots,t_d]]/(t_1^N,\ldots,t_d^N),
\]
using separate parameters and a fixed local generator of
$\mathcal L$ at each point, with the induced generators of all tensor
powers. Write $U_N(S,n)$ for the image of $R_n$, and set
$u=\max(c-1,0)$.

\begin{proposition}\label{c12:prop-jets}
$\dim_kR_n<\infty$ for all $n\in\Z$, and for a suitable constant
$A_S$,
\begin{equation}\label{eq:missingjets}
       \operatorname{codim}_{U_N(S)} U_N(S,n)
                =O_S((1+n)^u)\qquad(n\ge A_S N).
\end{equation}
\end{proposition}
\begin{proof}
\proofstep{Layers and finiteness} The layer from order $j$ to $j+1$ of $\mathcal L^n$
has on $Z_1$ a filtration with quotients
\begin{equation}\label{eq:modellayer}
     H^{n-\sum_i w_i\alpha_i},\qquad
                 \alpha_i\ge0,\quad \sum_i\alpha_i=j .
\end{equation}
For $j=0$ take the first order itself. This follows
exactly as for \eqref{eq:rowgraded}, using the regular
sequence on each chart. The argument of
Lemma~\ref{lem:rowvanish} applies to $Z_1$ alone
by the assumed projective local complete intersection
embedding. In the negative vanishing argument one
uses its regular equations in that projective space
directly. In particular $H^0$ and $H^1$ of the layers
vanish for fixed $n$ and large $j$, since all weights
are positive and $r\ge2$. If $c=0$, the layers for
$j>0$ are zero. The sections at finite order are
finite dimensional by the filtration and the long
exact sequences, and eventually stabilize. This
proves finiteness of $R_n$.

\proofstep{The $H^1$ bound} For $n>0$ the sum of all the $H^1$
dimensions
of the layers is $O((1+n)^u)$. Indeed each
contributing exponent in \eqref{eq:modellayer}
lies in a fixed bounded interval by positive and
negative vanishing. For $c>0$ this leaves
$O(1+n)$ choices for each of the first $c-1$
entries and boundedly many choices for the last.
The cohomology sequence bounds the codimension
lost at each restriction by the $H^1$ dimension of
its layer. This proves the desired bound once
we have surjectivity on the indicated jets at
order $b=dN$ along $Z_1$.

\proofstep{Filtration of the jets} A projective embedding of the
ambient space is not yet available for jet interpolation, so we argue
directly. Each target quotient kills the
$b$-th power of the maximal ideal, hence $I^b$.
Filter the target by the images of $I^j$, $0\le j\le b$.
Its $j$-th quotient is a quotient of the layer
at $j$ restricted to the ordinary $b$-jets on $Z_1$
at $S$. In fact $I^j/I^{j+1}$ maps onto this
quotient, and it suffices to use coefficients
modulo the $b$-th power of the maximal ideal of
$Z_1$. Passing to completed local rings preserves
the ideal quotients by
\cite[Lemma 10.97.1]{Stacks}.

\proofstep{Jets on $Z_1$} Choose a very ample $H^v$ on $Z_1$ and let
$s_0=\max(1,|S|)$. Ordinary $b$-jets at these
points of $(H^v)^{s_0 b}$ are realized by homogeneous
polynomials in the embedding coordinates. For one
point multiply by the $b$-th powers of linear forms
vanishing respectively at the other points and
nonzero at the specified point. This product
is invertible as a local multiplier at that point.
After dividing the desired jet by it, interpolate
in affine coordinate differences of degree at most
$b-1$ and homogenize, multiplying by powers of a coordinate
nonzero there. The coordinate differences generate
the local maximal ideal, so their monomials suffice.
Adding these sections realizes simultaneous jets.

\proofstep{Lifting} For $j<b$ the $j$-th layer tensored by
$H^{-v s_0 b}$
is generated by global sections and has vanishing
$H^1$ if $n\ge A_S N$ for $A_S$ sufficiently large.
Indeed the resulting exponents are bounded below by
$n-b(vs_0+\max(\{0\}\cup\{w_i\}))$.
Use the filtration and lift generators of successive
quotients by the vanishing on the preceding subbundles.
Multiplying these generators by the polynomials above
gives all the jets of the layer, since one can first
express each desired jet in the generators on its
local quotient. Also $H^1$ vanishes for the original
layers with $j<b$ by the same estimate. Hence the
corrections in layer $j$ lift from order $j+1$ through
order $b$. Adding these corrections for $j=0,\ldots,b-1$
proves the surjectivity and \eqref{eq:missingjets}.
\end{proof}

\subsection{Amplifying a missing linear functional}\label{c12:amplify}

\sectionopening{In this subsection, we show that the sections $R_n$
realize all jets at finitely many points for $n$ large
(Lemma~\ref{c12:lem-alljets}), by amplifying a missing linear
functional with the maps $T_q$ of Subsection~\ref{c12:cartier} and
Proposition~\ref{c12:prop-jets}.}

\begin{lemma}\label{c12:lem-alljets}
For fixed $S,N$ and all sufficiently large $n$, $U_N(S,n)=U_N(S)$.
\end{lemma}
\begin{proof}
\proofstep{A bilinear form} Suppose to the contrary that
a nonzero linear functional $\lambda$ on $U_N(S)$
kills $U_N(S,n)$. For $q=p^e$ take
\[
           a_q+b_q=\tau+q(n-\tau)
\]
with the two integers as equal as possible. We can
assume $n>2A_S N+2|\tau|+2$ so that each is at least
$A_S qN$. Use the bilinear form on two copies of
$U_{qN}(S)$ given by
\[
   (f,g)\longmapsto \lambda\big((J_x C_q(f_xg_x/J_x))_x\big)^q.
\]
It is well-defined since a multiple of $t_i^{qN}$
contributes a multiple of $t_i^N$ to the extracted
coefficient. It is bilinear by additivity and the
$q$-th root rule. By \eqref{eq:cartiertrace} it
vanishes on $U_{qN}(S,a_q)\times U_{qN}(S,b_q)$.
Since the restriction to the first subspace has
image in the annihilator of the second, its rank is
at most
\[
 \operatorname{codim}U_{qN}(S,a_q)+\operatorname{codim}U_{qN}(S,b_q)
      =O_{S,n}(q^u)
\]
by \eqref{eq:missingjets}.

\proofstep{Its rank} Choose $x$ where the component $\lambda_x$ is
nonzero. If $f_x$ is nonzero modulo $(t_i^q)_i$,
expand a lift as $\sum_{\alpha_i<q} c_\alpha^q t^\alpha$.
Some $c_\alpha$ is a unit. Choose a series $v$
with $\lambda_x(J_x v)\ne0$. Take $g$ supported
at this point, with
\[
         g_x=J_x t^{(q-1)\mathbf1-\alpha}(v/c_\alpha)^q .
\]
Only the indicated term of the expansion survives
the coefficient extraction and the pairing is
nonzero. Hence the left radical maps to zero in
the quotient by $(t_i^q)_i$ at $x$. The rank is
at least $q^d$, impossible as $q\to\infty$ since
$u<d$. This proves the assertion, and ordinary
jets follow by taking a further quotient.
\end{proof}

\subsection{A finite algebra on a principal open}\label{c12:finite}

\sectionopening{In this subsection, we construct, near a given closed
point, a finitely generated domain $A_s$ of fractions of formal
sections with an explicit $p$-basis (Lemma~\ref{c12:lem-As}); these
algebras are the affine charts of the projective model in
Subsection~\ref{c12:projective}.}

At a given closed point choose $n$ sufficiently
large, $h\in R_n$ nonzero there and $Y_i\in R_{pn}$
with linear jets $t_i$ there. These choices are
possible by Lemma~\ref{c12:lem-alljets}. The determinant
of the differentials of the $Y_i$ is a section
\[
        D\in R_b,\qquad b=\tau+pdn>0 .
\]
In local trivializations take the wedge of the differentials
of the representing functions and apply the given
identification. A change of local generator in the $Y_i$
multiplies their representatives by $p$-th powers,
with zero differential, giving precisely the stated
twist. The section $D$ is nonzero at the given
point. Put
\[
        s=D h^p,\qquad e=b+pn,\qquad
        y_i=Y_i/h^p,\qquad
        V_j=\{f/s^j:f\in R_{ej}\}\quad (j\ge0).
\]
Use fractions in the
graded domain of global formal sections, or their
Taylor expansions at the chosen point. The $V_j$
increase, their union $A_s$ is a domain, and
$y_i=Y_iD/s$ belongs to $V_1$.

\begin{lemma}\label{c12:lem-As}
The $y_i$ form a $p$-basis of $A_s$, $A_s=k[V_4]$, and $A_s$ is a
finitely generated $k$-algebra.
\end{lemma}
\begin{proof}
\proofstep{Independence} At any closed point with $s$
nonvanishing, the differentials of $y_i$ are a
basis in the cotangent space since
\[
         dy_1\wedge\cdots\wedge dy_d=D/h^{pd}
\]
in the identification of the differential line.
Thus the $y_i$ are a $p$-basis in the fraction field
of the completed local ring by the field argument
above. In particular their monomials with exponents
less than $p$ are independent over $A_s^p$.
\proofstep{The expansion} For $f\in R_{pje}$, put
$\gamma=(p-1)\mathbf1-\alpha$ and
\[
      g_\alpha=h^{p+|\alpha|}
                  T_p(fD Y^\gamma)
                   \in R_{(j+1)e}.
\]
Indeed $T_p$ has image in degree
$\tau+je+(d+|\gamma|)n=b+je-|\alpha|n$.
We have
\begin{equation}\label{eq:frobeniusaffine}
             \frac{f}{s^{pj}}=\sum_{\alpha_i<p}
                   \left(\frac{g_\alpha}{s^{j+1}}\right)^p y^\alpha .
\end{equation}

To check the formula, write $\psi=f/s^{pj}$
and use the $p$-basis $y$ in the completed fraction
field. The coefficient root of $y^\alpha$ is
$\mathcal C(\psi y^\gamma\omega_y)/\omega_y$ since
the other powers have a wrong residue in some
coordinate. Substituting the formulas for $y,\omega_y$
and extracting the $p$-th powers gives
\[
   \frac{T_p(fD Y^\gamma)}
        {s^j h^{d+|\gamma|}}\cdot\frac{h^{pd}}D
          =\frac{g_\alpha}{s^{j+1}},
\]
as claimed. Thus $V_{pj}\subseteq\sum_\alpha
V_{j+1}^p y^\alpha$. For $t>4$ take
$j=\lceil t/p\rceil$. Then $j+1<t$ and
$V_t\subseteq V_{pj}$. This proves by induction
that $V_4$ generates $A_s$, and at the same time
that the expansion in \eqref{eq:chartbasis} is
available throughout this algebra. In particular
$A_s$ is finitely generated since $\dim_kR_{4e}<\infty$.
\end{proof}

\subsection{Projective realization and its completed local rings}\label{c12:projective}

\sectionopening{In this subsection, we glue the algebras $A_s$ of
Subsection~\ref{c12:finite} into a projective scheme $X$, show that it
is smooth of dimension $d$ along the image of $Z_1$ and that the maps
$Z_j\to X$ are closed immersions (Lemma~\ref{c12:lem-X}), and complete
the proof of Theorem~\ref{thm:algebraize}.}

Take finitely many such sections $s$ covering
$Z_1$ by their nonvanishing opens. Indeed the
union of the opens obtained at all closed points
misses no closed subset, and $Z_1$ is quasi-compact.
Take a common multiple $a$ of their degrees $e$
with $a/e\ge4$ for each. Use the graded subalgebra
of formal sections generated over $k$ by $R_a$,
giving these generators degree one. This is a
finitely generated graded domain. Define $X$ as
its projective scheme. For each chosen $s$ let
$v_s=s^{a/e}$.

\begin{lemma}\label{c12:lem-X}
The coordinate ring of $D_+(v_s)$ is $A_s$, compatibly with
restriction at every order. The charts $D_+(v_s)$ are smooth of
dimension $d$, and $X$ is integral of dimension $d$. The compatible
maps $Z_j\to X$ are closed immersions, and at every closed point $x$
of $Z_1$ they induce an isomorphism of $\widehat\cO_{X,x}$ with the
Taylor series ring of $\mathfrak X$ at $x$.
\end{lemma}
\begin{proof}
\proofstep{Charts} The coordinate ring of $D_+(v_s)$
is exactly $A_s$. It is contained in $A_s$ by
taking ratios and contains $V_{a/e}$, which already
generates it. This identification is compatible
with restriction at every order. Indeed if
$f/s^l=F/v_s^j$ are the two representatives,
then $fv_s^j=F s^l$ in formal sections. Restrict
this identity and divide by the respective units.

\proofstep{Dimension and smoothness} The chart has dimension $d$.
Indeed its fraction
field $K$ satisfies $[K:K^p]=p^d$ by the $p$-basis.
For a transcendence basis of size $d'$ the rational
function field $K_0$ over $k$ has
$[K_0:K_0^p]=p^{d'}$ by monomials. The finite
degree $[K:K_0]=[K^p:K_0^p]$ cancels, so $d'=d$.
Apply \cite[Lemma 10.116.1]{Stacks}. The differential
module is free of rank $d$ by the $p$-basis calculation,
so the whole chart is smooth by
\cite[Lemma 10.140.3]{Stacks}, using irreducibility.
The same dimension holds on $X$ since it is integral
and has that function field.

\proofstep{Points and tangent spaces} The sections from $R_a$ generate
the given twist
on each $Z_j$, since the $v_s$ cover. They define
compatible maps $Z_j\to X$ since every relation in
the graded subalgebra restricts to zero. On closed
points these maps are injective. Indeed if $x,x'$
lie over the same point then choose $s$ nonvanishing
at both by the cover. For any positive $l$ and
$f\in R_l$, the function $f^e/s^l$ lies in $A_s$.
Its values at the two points would agree, whereas
for $l$ sufficiently large we may prescribe zero
and one for the values of $f$ in local trivializations.
At each such $x$, subtracting the values of $y_i$
gives local parameters on the completed chart ring
of $X$, by the argument for \eqref{eq:chartbasis}.
Its map to the Taylor series ring of $\mathfrak X$
at $x$ is an isomorphism, because these functions
have independent linear parts there. Indeed in
power series rings an invertible linear term gives
an inverse by solving successively in each total
degree, where the substitution on the homogeneous
quotient is the corresponding symmetric power of
the invertible linear substitution. Consequently
at every order $j$ the map induces a surjection
of completed local rings and is injective on
tangent spaces.

\proofstep{Closed immersions} Each $Z_j$ is proper over $k$.
It is of finite type as seen above on a finite
cover. It is universally closed since after every
base change the closed immersion from the base
change of $Z_1$ induces a homeomorphism, and
$Z_1$ is proper by \cite[Lemma 29.44.5]{Stacks}.
Its diagonal has closed image by the same argument
on the product using separatedness of $Z_1$. On
products of each affine open with itself the
diagonal is a closed immersion, and these cover
its image. Together with its open complement
this proves separatedness.
Thus \cite[Lemma 33.23.1]{Stacks} on $Z_j$
applies to the image of $R_a$ in the sections
of its twist. In fact separation of points by the
map to projective space means the two evaluation
lines are distinct, and tangent injectivity means
some ratio of coordinates has nonzero differential
on each nonzero tangent vector. Subtracting its
value times the denominator gives the required
vanishing section with nonzero derivative.
These are exactly the two conditions of that lemma.
It follows that $Z_j\to X$ is a closed immersion,
since the projective space of the image of $R_a$
embeds linearly in that of $R_a$, and the map
factors through $X$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:algebraize}]
\proofstep{The ideals} Let $\mathcal J_j$ be the ideal of the image of
$Z_j$ and $\mathcal I=\mathcal J_1$. At every
closed point of the support, the isomorphism of
completed local rings of Lemma~\ref{c12:lem-X} identifies the
completed ideals of $Z_j$ with $I^j$ extended
to the Taylor series ring, by exactness of completion.
Thus $\mathcal J_j=\mathcal I^j$ by
\cite[Lemmas 10.97.1 and 10.97.3]{Stacks}, using
faithful flatness on the local rings and coherence.
The conormal bundle is therefore the original
one by order two. It is locally free of rank $c$.

\proofstep{Regularity} In the local ring of $X$ at a closed point on
the support take $c$ generators lifting a basis
of the conormal. They generate the ideal by
Nakayama. In the completion they are related to
the original regular generators by an invertible
matrix since both give bases modulo the maximal
ideal times the ideal. The original sequence
remains regular by flatness of completion on the
formal chart. Thus the Koszul complex of the new
generators is exact in positive degrees after
completion and hence before completion. This implies
regularity in the local ring. Indeed removing the
last generator, the long exact sequence of the
Koszul complexes shows multiplication by it is
surjective on positive homology of the shorter
complex, hence that homology vanishes by Nakayama.
The same sequence gives injectivity on degree zero,
proving the assertion by induction. These statements
hold locally along the whole support by coherence.
This proves the required regular immersion, and
$\cO_X(1)$ restricts to $\mathcal L^a$ by the
defining linear system, as required in
\eqref{eq:rowconormal}.

\proofstep{Formal sections} The formal sections of $\cO_X(j)$ are
exactly $R_{aj}$ for every integer $j$. They
are finite dimensional. For $f\in R_{aj}$ the
ratio $f/v_s^j$ belongs to $A_s$ for every chosen
chart. For $j<0$ it is a product of total degree
zero, which belongs to $V_0$. Write the ratio
as $F_s/v_s^{m_s}$ with $m_s\ge\max(0,j)$ by
increasing the denominator if needed. Then
$F_s/v_s^{m_s-j}$ gives a section of $\cO_X(j)$
on that chart, restricting to $f$ in every order. They
agree on overlaps since the equalities after
clearing denominators are identities in the
graded domain of formal sections. This proves
surjectivity in \eqref{eq:nearformal}. Injectivity
follows at any closed point of the nonempty support
by Krull intersection and integrality as in
Lemma~\ref{lem:formaltransfer}.
\end{proof}

\subsection{Checking the hypotheses on the reduced support}\label{c12:reduced}

\sectionopening{In this subsection, we replace the projectivity and
regular sequence hypotheses of Theorem~\ref{thm:algebraize} by
conditions on the reduced support
(Proposition~\ref{prop:reducedmodel}); these conditions are checked
for the lattice models in Proposition~\ref{prop:comparelat}.}

We remove the projectivity and regular sequence
hypotheses from the data of Subsection~\ref{c12:hyp}. Keep the local description of the system,
including the Noetherian complete chart rings, the line
$\mathcal L$, the full $p$-basis condition \eqref{eq:chartbasis}
and the compatible top differential line, with $d=r+c$,
$r\ge2$. Assume the support is nonempty, connected and
quasi-compact. Put
$Y=(Z_1)_{\rm red}$, $H=\mathcal L|_{Z_1}$,
$H_0=H|_Y$. Suppose $I$ is generated on the charts
by $c$ ordered equations valued in the powers
$\mathcal L^{w_i}$ with $w_i>0$ and the triangular
transformation law of Section~\ref{sec:uniformrows}. Their regularity
is not assumed. In particular no independence of
their differentials is required.

\begin{proposition}\label{prop:reducedmodel}
It suffices to assume that there are $r+1$ sections
$x_0,\ldots,x_r$ of $H_0^e$, $e>0$, defining a
finite morphism $Y\to\mathbf P^r$ without base points.
In particular the following three conditions suffice
to obtain the conclusion of Theorem~\ref{thm:algebraize}.
\begin{enumerate}
\item Finitely many sections $b_j$ of positive powers
of $H_0$ have affine nonvanishing opens covering $Y$.
\item For some $x_0,\ldots,x_r\in H^0(Y,H_0^e)$
with $e>0$, all positive
homogeneous sections on $Y$ are integral over the
subalgebra generated by the $x_i$ in the nonnegative
section ring.
\item For any sections $b_j$ of a common positive
degree with no common zero, some power of each
$x_i$ belongs to their homogeneous ideal.
\end{enumerate}
\end{proposition}

\begin{proof}
The charts of $Z_1$ are of finite type over $k$.
Quasi-compactness thus gives Noetherianity and a uniform
nilpotence exponent for the nilradical of $Z_1$.

\proofstep{The morphism from the three conditions} A monic equation of integral dependence
for a homogeneous element of positive degree can
be taken homogeneous by selecting the component
of the degree of its leading power. At a common
zero of the $x_i$ it would force every $b_j$
to vanish. Thus the $x_i$ give a morphism. Raise
the sections in the first condition to powers so
they have common degree $Me$. On $Y_{x_i}$ the
functions $b_j/x_i^M$ generate the unit ideal by
the third condition. Indeed write
$x_i^l=\sum_j h_j b_j$, increasing $l$ to at least
$M$ if needed, and use the coefficients $h_j/x_i^{l-M}$. Their principal opens are affine,
being also principal opens of $x_i^M/b_j$ in
the corresponding $Y_{b_j}$. Hence $Y_{x_i}$ is
affine by \cite[Lemma 28.28.3]{Stacks}.

\proofstep{Finiteness} Every regular function on $Y_{x_i}$ is
$f/x_i^l$ for some section $f$ of $H_0^{el}$. In fact on
a finite affine trivializing cover multiplying by
a sufficient power gives sections on the affines,
and the differences on their overlaps are killed
by a further common power since they vanish after
localization. The overlaps are quasi-compact since
our schemes are Noetherian. This argument also works
on nilpotent thickenings. Take $l>0$. A homogeneous
monic equation for $f$, divided by the appropriate
power of $x_i$, now gives a monic equation for the
function over the ring generated by $x_j/x_i$.
The affine algebra is of finite type over $k$.
Reducing powers of a finite set of generators by
these monic equations proves finiteness over the
polynomial algebra in the affine chart coordinates.
This gives the stated finite morphism.

\proofstep{Lifting to $Z_1$} Starting with this morphism, some common
$p$-power
of the $x_i$ lifts to sections $s_i$ of $H^b$
on $Z_1$, with $b$ the corresponding multiple of
$e$. To see this, lift on a finite trivializing
affine cover and take a $p$-power at least the
nilpotence index of the nilradical, so differences
on overlaps disappear. The nonvanishing opens
$(Z_1)_{s_i}$ are affine by \cite[Lemma 37.2.3]{Stacks}.
Their reduced algebras are finite over the polynomial
algebra mapping the affine variables to the ratios
$s_j/s_i$ on the reduction. Indeed the previous ratios
$x_j/x_i$ are integral over their $p$-powers. The
same finiteness holds on the full affines by the
nilpotent filtration, whose successive quotients
are finite modules over the reduced algebras.
Consequently the map $Z_1\to\mathbf P^r$ defined by
the $s_i$ is finite.

\proofstep{Projectivity} This implies that $Z_1$ is proper:
a finite morphism is separated by the surjection
from the tensor square to the affine algebra on
each chart, and universally closed because after
any affine base change a closed subset has as
image the support of its quotient algebra as a
finite module. Indeed the fibres are nonzero
exactly on this support by Nakayama. Apply this
to the map to the proper projective space,
using \cite[Lemmas 29.42.4 and 29.44.5]{Stacks}.
A positive power of $H$ gives a projective embedding
directly. Use the denominator argument above on
$(Z_1)_{s_i}$ to write finitely many algebra
generators there as $f_{ij}/s_i^l$ with a common
$l>0$. The $s_i^l,f_{ij}$ give a morphism to
projective space which is a closed immersion on
each target coordinate open for $s_i^l$ by this
generation. Its image is closed by properness
\cite[Lemma 29.42.7]{Stacks}, so these opens
and the complement of the image prove that it is
a closed immersion.

\proofstep{Regularity at closed points} At each closed point the
completed chart ring
is $k[[t_1,\ldots,t_d]]$ by \eqref{eq:chartbasis},
a fact proved before using projectivity or the
regular sequence condition. This ring is regular
of dimension $d$ by \cite[Remark 10.160.9]{Stacks}.
Append to the $c$ local equations lifts of the $r$
affine coordinates of the finite map on $Z_1$,
translated by their values. The quotient is
zero-dimensional, since the fibre of a finite
map has finite coordinate ring as a $k$-vector
space, and completion preserves the quotient by
\cite[Lemma 10.97.1]{Stacks}. Thus the $d$ elements
are a regular sequence by
\cite[Lemmas 10.106.3 and 10.104.2]{Stacks}, and
so are the first $c$. By faithful flatness of
local completion \cite[Lemma 10.97.3]{Stacks}
the original $c$ equations are regular
at the closed stalk of the chart ring.
The local ring before completion has dimension $d$ as well. Its maximal ideal is
generated by the translated $p$-basis by the
cotangent calculation and Nakayama, so the dimension
is at most $d$ by \cite[Lemma 10.60.12]{Stacks}.
The primes generated by the first $i$ parameters
in the power series ring contract to a strictly
increasing chain of length $d$ because the
parameters themselves come from that local ring.
Thus the local ring is regular and its quotient
by the equations has dimension $r$ by the same
Cohen--Macaulay criterion.

\proofstep{Regularity along the support} The equations are
consequently regular along the support, since vanishing of the successive kernels
of multiplication on the chart quotients can be
checked at maximal ideals. The completed local rings
of $Z_1$ at closed points are complete intersections.
In the embedding just constructed this gives regular
equations locally by \cite[Lemma 23.8.3]{Stacks}
applied to each ambient polynomial chart.
All components have dimension $r$, since a closed
point on a component away from the other components
has local dimension $r$ and we may use
\cite[Lemma 10.116.1]{Stacks} on that reduced
component. The triangular changes of the local
equations now give the required conormal filtration
as in \eqref{eq:rowconormal}. This establishes
all the geometric hypotheses.
\end{proof}

\section{Lattice pairs and compatible markings}
\label{sec:latlabels}

\sectionopening{In this section, we construct the transport
\eqref{eq:sheet} from a description of the closed points and of
certain closed sets by pairs of lattices
(Proposition~\ref{prop:latsheets}), and combine it with
Sections~\ref{sec:adeltests} and~\ref{sec:algebraize} in
Corollary~\ref{cor:latstate}. This separates the transport at
arbitrary scheme points from the equations of their neighborhoods,
which are constructed in Section~\ref{sec:latquotient}.}

\subsection{Bounds for a Frobenius orbit}\label{c12:orbit}

\sectionopening{In this subsection, we introduce the set $\mathcal T$
of lattice pairs, its intervals $[A,B]$ and pieces $C_B$, characterize
rational lattices as the $\sigma$-fixed ones
(Lemma~\ref{c12:lem-rational}), and bound a Frobenius orbit
(Lemma~\ref{lem:lattight}).}

Let $F$ be a nonarchimedean local field with uniformizer
$\pi$ and residue field $\mathbf F_q$, and let
$k=\overline{\mathbf F}_q$. Use a complete discretely
valued extension $E$ with uniformizer $\pi$, residue
field $k$, and an automorphism $\sigma$ over $F$ inducing
$t\mapsto t^q$ on $k$. For example, take the completion
of an increasing union of finite unramified extensions
whose residue fields exhaust $k$: adjoin at each step a root of a monic lift of
a monic irreducible residue polynomial. In the power
basis the minimum valuation of the coefficients adds
under products, by reducing two primitive elements in
the residue field extension. Thus the resulting finite
algebra over the field is a field, and is complete with
the asserted uniformizer. The preceding automorphism,
starting with the identity on $F$, extends by sending
the generator to the root of the transformed polynomial
with prescribed $q$-th power residue. This root exists
uniquely by correcting one digit at a time with the
nonvanishing residue derivative. The map preserves
the valuation and is surjective by successive
approximation on residues. These maps therefore
extend to the completion with the required properties.

Use full lattices in $E^n$, $n\ge3$, and call a lattice
\emph{rational} if it is extended from $F^n$. We use
the same notation for a rational lattice over either
ring of integers. In a basis over $F$ its intersection
with $F^n$ recovers the original lattice. Sums and
intersections commute with extension, as can be seen
by diagonalizing one lattice in a basis of the other.
Indeed one may scale to an integral matrix and move
an entry of smallest valuation to the upper left,
clear its row and column and continue inductively.
We write $\lambda(A)$ for the level of a lattice $A$,
the negative valuation of the determinant of a basis.
Then $\lambda(\pi A)=\lambda(A)-n$, and
$\lambda(B)=\lambda(A)+\operatorname{length}_{\cO_E}(B/A)$ for $A\subseteq B$.

\begin{lemma}\label{c12:lem-rational}
A lattice $A\subset E^n$ is rational if and only if $\sigma A=A$.
\end{lemma}
\begin{proof}
Rational lattices are $\sigma$-fixed. Conversely, project a fixed
lattice to the last coordinate. The kernel in $E^{n-1}$
is rational by induction, and the image has generator
$\pi^a$ for some $a\in\Z$. Lift it to $(v,\pi^a)$.
In an $F$-basis for the kernel lattice every coordinate
$t$ of $v$ has $\sigma t-t$ integral. Such a $t$ is
congruent to an element of $F$ modulo the integers
of $E$. Indeed if its valuation is negative its leading
residue is fixed by $q$-th power. Subtract an element
of $F$ of the same valuation and leading residue and
repeat until the difference is integral. Thus the
lift may be taken rational, proving the assertion,
including the case of zero kernel.
\end{proof}

Consider the set $\mathcal T$ of pairs
\begin{equation}\label{eq:latpair}
 z=(L,U),\qquad L,\sigma L\subseteq U,\qquad
                 \lambda(L)=0,\quad\lambda(U)=1 .
\end{equation}
For rational $A,B$ with $\pi B\subseteq A$ set
\[
  [A,B]=\{z\in\mathcal T:A\subseteq L,\ U\subseteq B\},
       \qquad C_B=[\pi B,B].
\]
Empty intervals are allowed. We call the $C_B$ pieces
without presupposing any irreducibility.

\begin{lemma}\label{lem:lattight}
For each $z$ there is a least rational lattice $B_z$
containing $U$ and a greatest rational lattice $A_z$
contained in $L$. They satisfy $\pi B_z\subseteq A_z$.
The pieces containing $z$ are indexed by
\[
                      B_z\subseteq B\subseteq\pi^{-1} A_z.
\]
There are finitely many of them, and their intersection
is $[A_z,B_z]$.
\end{lemma}

\begin{proof}
\proofstep{Frobenius orbit} We prove
\[
                        \pi\sigma^i U\subseteq L\qquad (i\ge0).
\]
The first inclusion follows from length one. Given
the inclusion for $i$, put $T=\pi\sigma^{i+1}$.
Then $TU\subseteq\sigma L\subseteq U$, and
$TL\subseteq\pi\sigma^i U\subseteq L$. If $TU$
were not contained in $L$, length one would imply
$U=L+TU$. Iterating gives $U=L+T^j U$ for every
$j\ge1$. Choose a rational lattice $D$ containing
$U$. Then $T^j U\subseteq\pi^j D\subseteq L$ for
large $j$, a contradiction.

\proofstep{The lattices $A_z,B_z$} Consequently
$B_z=\sum_{i\ge0}\sigma^i U$ is a
lattice between $U$ and $\pi^{-1}L$. It is
$\sigma$-stable since $\sigma B_z\subseteq B_z$
and their levels agree. It is rational by
Lemma~\ref{c12:lem-rational}, necessarily
least, and $\pi B_z$ is a rational lattice in $L$.
The sum of all rational lattices in $L$ is likewise
a lattice, giving $A_z$. The displayed description
of $B$ follows. Finiteness holds because
$\pi^{-1}A_z/B_z$, taken over $F$, is finite.
Taking the two extremes gives the intersection asserted.
\end{proof}

\subsection{Transport from closed points}\label{c12:transport}

\sectionopening{In this subsection, we show that a group $\Gamma$
satisfying \eqref{eq:latsmall} acts freely on $\mathcal T$ with
finitely many intervals up to translation
(Lemma~\ref{c12:lem-free}), build the transport from closed points
(Proposition~\ref{prop:latsheets}), and state the resulting
Corollary~\ref{cor:latstate}.}

Let $\Gamma\subseteq\SL_n(F)$ be a subgroup with finitely many
orbits of rational lattices at each level. Assume
that for every rational lattice $A$ and $\eta\in\Gamma$
\begin{equation}\label{eq:latsmall}
                      \pi^4 A\subseteq\eta A
                           \quad\Longrightarrow\quad \eta=1 .
\end{equation}
The action on pairs is well defined since $\sigma$
commutes with the action of $\Gamma$.

\begin{lemma}\label{c12:lem-free}
For rational lattices $A,B$ and $\eta\in\Gamma$,
\begin{equation}\label{eq:latunique}
 C_A\cap C_B\ne\varnothing,\quad
 C_{\eta A}\cap C_B\ne\varnothing\quad
             \Longrightarrow\quad\pi^2 A\subseteq\eta A
             \quad\Longrightarrow\quad \eta=1.
\end{equation}
In particular each piece contains at most one translate of a given
pair, with a unique translating element, and $\Gamma$ acts freely on
$\mathcal T$. Moreover $\Gamma$ is countable, and there are finitely
many nonempty intervals up to translation.
\end{lemma}
\begin{proof}
If a pair belongs to $C_A\cap C_B$, then $\pi A\subseteq B$ and
$\pi B\subseteq A$; this gives \eqref{eq:latunique} by
\eqref{eq:latsmall}. Rational lattices are countable by bounding above and below
by powers of $\pi$ times one fixed lattice, so
$\Gamma$ is countable. The nonempty pieces have
$1\le\lambda(B)\le n$, and each $B$ admits only
finitely many $A$ with $\pi B\subseteq A\subseteq B$.
Hence there are just finitely many nonempty intervals
up to translation.
\end{proof}

\begin{proposition}\label{prop:latsheets}
Let $Z$ be a scheme of finite type over $k$ with
a bijection
\[
                 \Gamma\backslash\mathcal T\simeq Z(k)
\]
under which images of intervals are closed in $Z(k)$
for the induced Zariski topology. There is a transport
$m_{xy}$ with $G=\Gamma$ satisfying \eqref{eq:sheet}.
Every interval gives a sheet on the closure of its
image. With markings retained, intersection of sheets
for two intervals is the sheet for
\begin{equation}\label{eq:latmeet}
                 [A+A',B\cap B'] .
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{Closed specializations} Denote the indicated closure for
$[A,B]$ by $S(A,B)$. For each $x\in Z$ take a closed
specialization avoiding all such closed sets
which miss $x$. Indeed their union is finite,
and a nonempty open in the closure of $x$ contains
a closed point by \cite[Theorem 10.34.1]{Stacks}
on affine opens. Here a point with residue field
$k$ is closed, as is seen in every affine open
containing it. Choose a pair $z_x$ over this
specialization. Then
\[
       x\in S(A,B)\quad\Longleftrightarrow\quad
                 \eta z_x\in[A,B]\ \text{ for some }\eta\in\Gamma
\]
by closedness on $k$-points. There is at most one
such $\eta$ by \eqref{eq:latunique}.

\proofstep{The transport} Write $J(z)=[A_z,B_z]$, the least interval
containing $z$ (Lemma~\ref{lem:lattight}). For $x\preceq y$ the closure
of the image of $J(z_x)$ contains $y$. Define
$m_{xy}$ by $m_{xy}z_y\in J(z_x)$. Since
$J(\eta z)=\eta J(z)$,
\[
                         m_{xy}J(z_y)\subseteq J(z_x).
\]
Thus $m_{xy}m_{yt}=m_{xt}$ for $x\preceq y\preceq t$
by uniqueness. The marking $\eta$ at $x\in S(A,B)$
transports to $\eta m_{xy}$ at $y$, since
$\eta J(z_x)\subseteq[A,B]$. This proves the sheet
assertion, and \eqref{eq:latmeet} follows from the
criterion for membership with a specified marking.

\proofstep{Proof of \eqref{eq:sheet}} Fix $y,\gamma$. Take the union of the finitely
many sheets for $C_B$ with $\gamma z_y\in C_B$.
If two of these, for $A,B$, have markings $\alpha,\beta$
at $x$, the pieces $C_{\beta\alpha^{-1}A}$ and $C_B$
meet at $\beta z_x$. Since $C_A,C_B$
meet at $\gamma z_y$, \eqref{eq:latunique} gives $\alpha=\beta$. The
union is therefore a sheet. If $x\preceq y$, choose
any piece containing $\gamma m_{xy}^{-1}z_x$.
It contains $\gamma m_{xy}^{-1}J(z_x)$, hence
$\gamma z_y$, and it supplies the required marking
at $x$. This proves \eqref{eq:sheet}.
\end{proof}

\begin{corollary}\label{cor:latstate}
Let $\mathfrak X,\mathcal L$ be as in the hypotheses
of Proposition~\ref{prop:reducedmodel}, over
$k=\overline{\mathbf F}_q$, and assume its finite
morphism condition or its three sufficient conditions.
Suppose the reduced support has the closed points and
closed interval images of Proposition~\ref{prop:latsheets}.
Let $\Gamma$ act on a probability space as in
Theorem~\ref{thm:adeltests}, with its hypotheses on
the family, cocycle and separating columns. Then the
algebraized model with the transport just constructed
admits the functor, operators and projection formulas
of Theorem~\ref{thm:coefficientobjects}. The existence
of the family here uses Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:reducedmodel} and
Theorem~\ref{thm:algebraize} give \eqref{eq:nearformal},
\eqref{eq:rowconormal} and the regularity along the
specified support. The transport is topological and
uses precisely that support, independently of any
nilpotents on $Z_1$. This supplies all the geometric
data of Section~\ref{sec:uniformrows}. Take
$G=\Gamma$ for the markings. For the separate
abelian grading group in Section~\ref{sec:wordop}
use $\Z$, with $h=1$ and $\mathcal L_j=\cO_X(j)$.
Theorems
\ref{thm:adeltests} and~\ref{thm:logtests} give the
three hypotheses on the action in the requisite enlargement.
Apply Theorem~\ref{thm:rankstate}.
\end{proof}

\section{The projective quotient of the lattice pieces}
\label{sec:latquotient}

\sectionopening{In this section, we construct a projective model $Q$ of
the orbit set $\Gamma\backslash\mathcal T$ of
Proposition~\ref{prop:latsheets} (Theorem~\ref{thm:latquotient}), and
give conditions for passing from it to the reduced scheme of
Proposition~\ref{prop:reducedmodel}
(Proposition~\ref{prop:comparelat}). The construction uses neither the
formal charts nor their algebraization of
Section~\ref{sec:algebraize}. Subsection~\ref{c12:interval} describes
one interval, Subsection~\ref{c12:weight} the line $\mathcal H$ and
gluing, and Subsections~\ref{c12:separate} and~\ref{c12:compare} the
model and the comparison.}

\subsection{Geometry of an interval}\label{c12:interval}

\sectionopening{In this subsection, we identify an interval with the
$k$-points of the projective scheme \eqref{eq:frobflag}, prove that it
is smooth and irreducible (Lemma~\ref{lem:latflag}), and describe
smaller intervals as closed subschemes
(Lemma~\ref{c12:lem-subint}).}

For a nonempty interval $[A,B]$ set
\[
    D=(B/A)\otimes_{\mathbf F_q} k,\qquad
           N=\dim_k D,\qquad i=-\lambda(A),
\]
taking the quotient of the lattices over $F$.
Thus $0\le i<N$. The inverse image operation
on subspaces identifies the interval with the
$k$-points of the projective scheme
\begin{equation}\label{eq:frobflag}
 \mathcal F_i(D)=\{W\subset V\subseteq D:
       \dim W=i,\ \dim V=i+1,\ W^{[q]}\subseteq V\}.
\end{equation}
The brackets denote the $q$-power operation in
rational coordinates. Indeed $L,U$ are respectively
the preimages of $W,V$ after extension, and $\sigma$
on the quotient acts by this power. Conversely
$\pi B\subseteq A\subseteq B$ and $0\le i<N$ suffice
for nonemptiness by taking rational flags.

We recall the elementary projective coordinates.
A $j$-plane is represented by the line of exterior
products of a basis in $\bigwedge^j D$. In the open
where a fixed minor is nonzero use the basis in
which this block is the identity. The remaining
entries are then signed ratios of minors. Requiring
the other normalized coordinates to be the
corresponding determinants cuts out a closed locus
in this chart. The charts cover the ambient projective
space, proving the closed embedding and identifying
the hyperplane line with the dual determinant.
The two incidence conditions are closed by vanishing
of the induced maps to $D/V$. The product of positive
powers of the two hyperplane lines gives a projective
embedding by the monomials of that bidegree. Indeed
in the chart where a product of pure powers is
nonzero we recover all coordinate ratios by changing
one factor at a time, with the other normalized
coordinates forced to be their monomials. There
are no extra points in the closure since a power
of every monomial coordinate is a product of
pure-power coordinates.

\begin{lemma}\label{lem:latflag}
The scheme \eqref{eq:frobflag} is smooth and
irreducible of dimension $N-1$.
\end{lemma}

\begin{proof}
\proofstep{Smoothness and dimension} The ordinary flag variety is
covered by affine
charts of dimension $(i+1)(N-i-1)+i$, by writing
$V$ as a graph and choosing a hyperplane in its
displayed basis. The extra equation takes values
in $\operatorname{Hom}(W^{[q]},D/V)$. At each
closed solution its derivative is, up to sign,
restriction from $\operatorname{Hom}(V,D/V)$
because the $q$-power has derivative zero and
all motions of $V$ lift in these charts. This
restriction is onto. In particular the $i(N-i-1)$
entries give independent linear terms. In the
completed polynomial chart they extend to formal
coordinates by adjoining complementary linear
forms and inverting degree by degree. The completed
local ring of the locus is thus a power series
ring in $N-1$ variables.
The complementary forms lie in the original local
ring, so the chain of primes from their successive
vanishing contracts strictly. Together with the
cotangent bound \cite[Lemma 10.60.12]{Stacks}
this gives local dimension $N-1$. The local ring
is a domain by faithful flatness of completion,
\cite[Lemma 10.97.3]{Stacks}. Hence each closed
point lies on a unique irreducible component,
necessarily of dimension $N-1$ by
\cite[Lemma 10.116.1]{Stacks}. The differential
dimension is $N-1$ there, giving smoothness by
\cite[Lemma 10.140.3]{Stacks}. The assertions
hold throughout since every nonempty closed subset
contains a closed point.

\proofstep{Irreducibility} For $i=0$ this is projective space.
Suppose $i>0$ and write $\phi$ for the semilinear $q$-power on
$D$. For fixed $W$ put $W_0=W$ and
$W_{l+1}=W_l\cap\phi^{-1}W_l$. Then
$\dim W_l-\dim W_{l+1}\le1$: for $l=0$
since $W,\phi W\subseteq V$, and for $l\ge1$
since $W_l\subseteq\phi^{-1}W_{l-1}$ bounds
the loss by the preceding one. On stabilization
we obtain a rational subspace $T$, since the
unique reduced echelon matrix is fixed under
$q$-power. There are only finitely many choices
of $T$.

Set $t=\dim T$ and $j=i-t$. If $j=0$, the choices
of $V$ over this $T$ have dimension $N-i-1<N-1$.
Otherwise take $0\ne v\in W_{j-1}/T$.
Then $v,\phi v,\ldots,\phi^{j-1}v$ lie in $W/T$
and $\phi^j v$ lies outside it by $W_j=T$.
These $j+1$ vectors are independent, since a
first dependence would give a $\phi$-stable span
in $W/T$. They recover $W/T,V/T$ by taking the
first $j$ and the full list respectively. Conversely
these formulas give flags on the open of
$\mathbf P(D/T)$ where the list is independent,
and are morphisms there by minors. The closure
of each nonempty image is irreducible of dimension
at most $N-t-1$ by inclusion of function fields
and \cite[Lemma 10.116.1]{Stacks}. Thus only the
image for $T=0$ can account for any component.
There are finitely many images covering all closed
points, so its closure must be the whole scheme.
\end{proof}

\begin{lemma}\label{c12:lem-subint}
Let $\pi B\subseteq A\subseteq A'\subseteq B'\subseteq B$ with
$[A',B']\ne\varnothing$. Then $[A',B']$ is the closed flag locus of
\eqref{eq:frobflag} for $[A,B]$ given by
$W\supseteq A'/A$, $V\subseteq B'/A$ (after extension of scalars),
with its reduced structure, and it is identified with
\eqref{eq:frobflag} for $[A',B']$. In particular the two maps from a
nonempty intersection \eqref{eq:latmeet} to its parent intervals are
closed immersions.
\end{lemma}
\begin{proof}
Take quotients by the rational subspace $A'/A$.
\end{proof}

\subsection{The weight and gluing by powers}\label{c12:weight}

\sectionopening{In this subsection, we define the very ample line
$\mathcal H$ on the pieces from markings of weight $(a,b)$, glue the
pieces along their overlaps, and extend compatible sections after
$p$-powers (Lemma~\ref{lem:latglue}); this is used in
Subsection~\ref{c12:separate}.}

For a pair $(L,U)$ a marking consists of two
nonzero vectors $x\in U/L$ and $y\in U/\sigma L$.
Choose integers $a,b$ with $0<a<b<qa$. We use
values on markings transforming by
\begin{equation}\label{eq:markweight}
          s(ux,vy)=u^b v^{-a}s(x,y),\qquad u,v\in k^* .
\end{equation}
Over \eqref{eq:frobflag} the line whose sections
give such values by evaluation against
$x^b\otimes y^{-a}$ is
\begin{align*}
       \mathcal H&=(V/W)^{-b}(V/W^{[q]})^a\\
              &=(\det W^\vee)^{qa-b}(\det V^\vee)^{b-a}.
\end{align*}
Here we use the tautological subbundles, and the
second identity follows because the transition
determinants of $W^{[q]}$ are $q$-th powers.
Thus $\mathcal H$ is very ample by the preceding
coordinates. Its two quotient lines restrict
canonically to their counterparts on smaller
intervals, compatibly with intersections and with
rational lattice changes.

Use one index $B$ for each $\Gamma$-orbit of
nonempty $C_B$. They have $N=n$, $i=n-\lambda(B)$.
For distinct representatives $B,B'$ there is
at most one $\eta\in\Gamma$ with
$C_B\cap C_{\eta B'}\ne\varnothing$ by
\eqref{eq:latunique}. Whenever it exists we
identify this reduced closed subset with the
corresponding subset of $C_{B'}$ by $\eta^{-1}$.
There are no further identifications within a
piece. On multiple intersections the identifications
agree by the uniqueness of translation and the
description on subquotients. In particular they
give compatible identifications of the lines.

By a compatible section of degree $j$ we mean
sections of the $\mathcal H^j$ on the representatives
agreeing on these overlaps. Equivalently, on closed
points these are $\Gamma$-invariant functions on marked
pairs with weight $(ja,jb)$ as in \eqref{eq:markweight}
which give regular sections on each piece.
Equality on closed points suffices by reducedness
and \cite[Theorem 10.34.1]{Stacks}.

\begin{lemma}\label{lem:latglue}
A compatible section of positive degree on any
subcollection extends to a compatible section on
all pieces after raising it to a $p$-power. Any
finite list permits a common exponent.
\end{lemma}

\begin{proof}
\proofstep{Gluing on a reduced union} We use the following gluing
observation. On finitely
many reduced closed subschemes of a finite type
$k$-scheme suppose sections of a fixed line agree
at every common closed point. After a $p$-power
the sections glue on the reduced union, in the
corresponding power of the line. On two closed
sets in a trivializing affine with ring $R$ and
defining ideals $I,J$, lift to $f,g\in R$.
We have $f-g\in\sqrt{I+J}$ by the Nullstellensatz,
so $f^{p^e}-g^{p^e}\in I+J$ for $e$ large.
The natural map
\[
       R/(I\cap J)\longrightarrow
          R/I\times_{R/(I+J)}R/J
\]
is an isomorphism, since the two lifts can be
made equal by subtracting members of the respective
ideals. Take the same exponent on a finite cover,
and glue by uniqueness on the reduced union.
Induction gives the observation.

\proofstep{Extension} Add one piece at a time. Its overlaps with the
previous pieces are closed subschemes, and their
prescribed sections agree on common points by
compatibility. After the indicated power we have
one section on their union. Raise to a further
$p$-power so that the first cohomology of the ideal
of the reduced union tensored with the new line
vanishes. This is possible by
\cite[Lemma 30.16.1(4)]{Stacks} for the projective
piece over $k$, its ample $\mathcal H$ and the
coherent ideal. The restriction sequence gives the
desired extension. At each step we take matching
powers on the old pieces and can still take any
further $p$-power, proving both statements.
\end{proof}

\subsection{Separating coordinates}\label{c12:separate}

\sectionopening{In this subsection, we construct the projective model
$Q$ of $\Gamma\backslash\mathcal T$ from compatible sections given by
Lemma~\ref{lem:latglue} (Theorem~\ref{thm:latquotient}).}

\begin{theorem}\label{thm:latquotient}
There are a $p$-power $d_0$ and finitely many
compatible sections of degree $d_0$ giving a bijection
\[
                     \Gamma\backslash\mathcal T
                            \longrightarrow Q(k)
\]
for a connected reduced projective scheme $Q$ of
pure dimension $n-1$. Its irreducible components
are the distinct images of the pieces indexed by
the representatives. The interval images are closed.
Write $A$ for the homogeneous coordinate ring in
this embedding, defined by the saturated ideal of
the reduced image. We require no scheme-theoretic
embedding of the individual pieces by these maps.
\begin{enumerate}
\item There are $n$ degree-one elements of $A$
without common projective zero, and $A$ is a finite
module over the algebra they generate.
\item Any compatible section $s$ of degree $j>0$
satisfies
\begin{equation}\label{eq:latpower}
                        s^{d_0 p^e}=f
                \qquad\text{for some } e\ge0,\quad f\in A_{j p^e},
\end{equation}
where the right side is evaluated on the chosen
coordinates in the same markings.
\item On any open of $Q$ a function of closed
points has a $p$-power regular there if this holds
after pullback to the corresponding open of every
piece.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{The sections} First include for each piece extensions, after a
$p$-power, of all its embedding coordinates for
$\mathcal H$ by Lemma~\ref{lem:latglue}. To see
which points lie on a given piece, take each ordered
pair of distinct pieces and use finitely many
homogeneous equations on the first cutting out its
overlap with the second. If the overlap is empty,
use all the embedding coordinates on the first.
Such equations can be taken of one common $p$-power
degree, by multiplying each by all monomials of
the complementary degree in the embedding coordinates.
Use zero on the second piece and apply the same
extension lemma. Taking further powers arranges
one common $d_0$ for all the sections.

\proofstep{Bijectivity and closed images} The resulting projective maps
have no base points
because each piece has its own block of coordinates.
If two points have the same image, the extra equations
force the first into the overlap with the piece
of the second when the pieces differ. After identifying
it there, the embedding block on that piece separates
the two unless they coincide, since raising coordinates
to a $p$-power is injective on projective $k$-points.
Conversely all the required identifications hold
by compatibility. Every map here takes closed sets
to closed sets by \cite[Lemmas 29.44.5 and 29.42.7]{Stacks},
as the sources are projective and the target is
separated over $k$. Take $Q$ to be the reduced union
of the images. Every closed point of each such
image has a closed preimage by the Nullstellensatz,
so the interval images are closed also on $k$-points.

\proofstep{Components} Each piece is irreducible. Its image has
dimension
$n-1$, since the $d_0$-th powers of the ratios of
its embedding coordinates occur among ratios on the
image, so the two function fields have equal
transcendence degree. Overlaps of distinct
representatives have smaller dimension by
Lemma~\ref{lem:latflag}. Indeed for $C_B,C_D$
the quotient for the intersection is
$(B\cap D)/\pi(B+D)$, of dimension strictly below
$n$ unless $B=D$. As intersections of images on
closed points are exactly the images of these
overlaps, no image contains another. This proves
the component assertion.

\proofstep{Connectedness} Each $C_B$ meets a piece $C_D$
with $\lambda(D)=1$. Take rational lattices
$\pi B\subseteq L\subset D\subseteq B$ with levels
$0,1$ for $L,D$. Then $(L,D)$ is on both pieces.
Any two level-one lattices are connected by steps
changing two exponents by $1,-1$ in a common diagonal
basis, since the total change of exponents is zero.
For successive $B,D$ one has $\lambda(B\cap D)=0$,
$\lambda(B+D)=2$ and $\pi(B+D)\subseteq B\cap D$.
The pairs $(B\cap D,B)$ and $(B\cap D,D)$ thus
connect the two pieces through $C_{B+D}$. This proves
connectedness, also after passage to the finite
list modulo $\Gamma$.

\proofstep{The forms $u_i$} Successively take hyperplanes not
containing any
of the finitely many irreducible components of the
remaining intersection. They exist by infinitude
of $k$. Dimension drops at each step, so $n$ suffice.
Denote their forms by $u_i$. The common affine cone
zero is only the origin, hence each homogeneous
coordinate has a power in $(u_i)$ by
\cite[Theorem 10.34.1]{Stacks}. Thus $A_l=\sum_i u_i
A_{l-1}$ for all sufficiently large $l$. Finitely
many low degree pieces of $A$ generate the required
module.

\proofstep{Powers of compatible sections} On each piece a high power $s^{p^e}$ is a
polynomial
in its original $\mathcal H$-coordinates, homogeneous
of degree $jp^e$. This follows by
\cite[Lemma 30.16.1(4)]{Stacks} for the coherent
ideal of the piece in its projective embedding
with the hyperplane line, using the restriction
sequence. Raise to $d_0$ to obtain the polynomial
in the block for that piece. The resulting homogeneous
polynomials agree at every common point of the affine
cones over the images. At zero this uses $j>0$.
Elsewhere one can use the same marking after
translation and then homogeneity to handle any
scale of the coordinates. Apply the gluing observation
to these reduced cones with the trivial line. After
a further common $p$-power the polynomials glue to
an element of $A$. Keeping its component of the
required degree gives \eqref{eq:latpower}.

\proofstep{Regular functions} Cover the given open by finitely many
homogeneous principal opens $Q_h$. On the preimage
of $Q_h$ in a piece, after an initial $p$-power
a given function is regular. It is of the form
$s/h^l$ with $s$ a regular section of
$\mathcal H^{d_0 l\deg h}$ on the piece, by clearing
denominators in a finite affine trivializing cover
as in the proof of Proposition~\ref{prop:reducedmodel}.
Take $l>0$ and $\deg h>0$. The same polynomial
argument on that single piece gives a $p$-power
of the function as a homogeneous fraction in the
new coordinates of equal numerator and denominator
degrees. It is therefore regular on the open of
the reduced image. These functions with common
exponent agree on the intersections at closed
points, so a further power glues by the observation.
A common exponent works on all the opens, proving
the last assertion.
\end{proof}

\subsection{Comparing the reduced support}\label{c12:compare}

\sectionopening{In this subsection, we give two criteria for a reduced
scheme $Y$ with $Y(k)\simeq Q(k)$ to satisfy the finite morphism
condition of Proposition~\ref{prop:reducedmodel}
(Proposition~\ref{prop:comparelat}), using
Theorem~\ref{thm:latquotient}; the second criterion works entirely on
affine charts.}

\begin{proposition}\label{prop:comparelat}
Let $Y$ be reduced of finite type over $k$, with
a line $H_0$ and a bijection $Y(k)\simeq Q(k)$.
Use nonzero fibre coordinates at the closed points
for $H_0$ and the hyperplane line of $Q$. Let
$w>0$ and assume that the degree-one coordinates
of $Q$, evaluated as functions on $Y(k)$ and
raised to some common $p$-power $P$, give sections
of $H_0^{wP}$. Suppose also that either of the
following conditions holds.
\begin{enumerate}
\item There is a finite cover of $Y$ by affine
nonvanishing opens of sections of positive powers
of $H_0$. For each section $b$ of $H_0^j$, $j>0$,
there are $l>0$ and $f\in A_{jl}$ with $b^{wl}=f$
in the given coordinates on closed points.
\item There is a finite open cover by affines on
$Y$ corresponding on closed points to open sets
on $Q$. Every regular function on each of these
affines gives, after some $p$-power, a regular
function on the corresponding open of $Q$.
For the latter it suffices to check regularity
after powers on the preimages in the pieces.
\end{enumerate}
Then $Y$ has a finite map to $\mathbf P^{n-1}$
given by $n$ sections of $H_0^{wP}$. The closed
point bijection is a homeomorphism, in particular
$Y$ is connected and its interval images are closed.
\end{proposition}

\begin{proof}
\proofstep{The morphism $h$} The chosen sections have no common zero.
They give a morphism $h:Y\to Q^{(P)}$ where the target
has the same equations with coefficients raised
to $P$. Indeed the equations vanish at all closed
points of the reduced source. On closed points
coordinatewise $P$-th power from $Q$ to $Q^{(P)}$
is a homeomorphism, since it is bijective and
transforms equations in both directions by a field
automorphism on coefficients. In particular $h$
is bijective on closed points.

\proofstep{The first case} Write $\theta$ for the induced map of
homogeneous polynomials to sections, sending degree $j$ into
degree $wPj$ and scalars to their $P$-th powers.
It factors through $A$ by reducedness. Put
$x_i=\theta(u_i)$ with $u_i$ as in
Theorem~\ref{thm:latquotient}. In the first case
$\theta(A)$ is finite over $k[x_i]$, using
perfectness of $k$. For $b$ as in that case,
$b^{wlP}=\theta(f)$, so $b$ is integral over
$k[x_i]$. For a finite list of such $b$ without
common zero their corresponding $f$ have no common
projective zero on $Q$. Hence some power of each
$u_i$ is in the ideal generated by those $f$ by
the Nullstellensatz on the cone. Applying $\theta$
gives the third condition of
Proposition~\ref{prop:reducedmodel}. Its proof of
finiteness applies directly to $Y$. Thus $Y$
is proper, since a finite morphism is locally
projective as seen below, and $h$ is closed by
\cite[Lemmas 29.44.5, 29.42.4 and 29.42.7]{Stacks}.
It maps closed points of each closed set onto
those of its image by the Nullstellensatz.

\proofstep{The second case} Apply the final part of
Theorem~\ref{thm:latquotient} if needed. On
an affine of the cover, the principal opens
correspond to open sets of $Q$ by the power
condition on functions. Thus the bijection of
closed points is a homeomorphism in this case
as well. Inside the matched open of $Q^{(P)}$
choose a principal open of a standard affine
chart, shrinking if needed so that it is defined
by nonvanishing of a homogeneous form $g$
divisible by that chart coordinate. We may cover
the target by such opens. Its inverse image under
$h$ lies in the matched affine of $Y$ by the
closed point criterion. To ensure directly that
this inverse image is affine, first shrink the
affine of $Y$ by a principal open around the
point in question so that it maps into the
standard chart. Explicitly shrinking the affine
to the principal open of $f$ corresponds on the
matched open of $Q$ to nonvanishing of the regular
function representing $f^{p^a}$ for some $a$. The
power assertion persists after localization by
using common powers on numerator and denominator.
Then choose $g$ inside the corresponding smaller
open. The inverse image is now principal in the
smaller affine, by dividing by a power of the chart
coordinate.
Each generator of the inverse image ring over
$k$ has a $p$-power in the image of the target
ring. Indeed powers of fractions on this open
are fractions of the corresponding powers.
An additional $P$-th power sends any such regular
function on $Q$ to the pullback of one on $Q^{(P)}$
by transforming the coefficients. Equality holds
on the reduced affine by evaluation at closed points.
Thus $h$ is finite by integrality of finitely many
generators on each of these opens. The forms $u_i$
with transformed coefficients give a finite map
$Q^{(P)}\to\mathbf P^{n-1}$ by the graded module
finiteness proved above. Explicitly on the chart
$u_i\ne0$, divide each homogeneous module generator
by the matching power of $u_i$ to obtain module
generators over the coordinate ratios. This proves
finiteness for the $x_i$ in the second case.

\proofstep{Local projectivity and connectedness} On each
base affine write a finite algebra with finitely
many integral generators. The resulting closed
subscheme of affine space has projective closure
missing infinity, since the homogenized monic
equations of the generators force every coordinate
at infinity to vanish. Finally connectedness of
$Y$ follows from that of $Q$ by the homeomorphism
on closed points, as disjoint clopen decompositions
are detected on closed points of finite type schemes
over $k$.
\end{proof}

For the weights $a=n$, $b=np$ this construction
requires $q>p$. If a change of trivialization identifies
one copy of $\mathcal H$ in \eqref{eq:markweight}
with degree $q$ on the reduced support, the correct
factor in Proposition~\ref{prop:comparelat} is
$w=q d_0$, since the projective coordinates have
degree $d_0$ on the pieces. The proposition does
not infer this identification, or the regularity
of those values, from a bijection of points.

\section{Lattice bases over finite covers}
\label{sec:latbases}

\sectionopening{In this section, we work over the quotient $Q$ of
Theorem~\ref{thm:latquotient} (Section~\ref{sec:latquotient}), before
constructing any thickening. Near each orbit we construct bases of both
lattices at once, also when the orbit lies on several pieces
(Proposition~\ref{prop:latbases}), and we show conversely that evaluating
the projective coordinates on varying lattice bases gives regular functions
after taking powers (Lemma~\ref{lem:markeval}). These bases give the
displays of Section~\ref{sec:latwitt}.}

\subsection{Multiplicative representatives and digits}\label{c13:digits}

\sectionopening{In this subsection, we introduce the ring
$\cO^{\rm perf}(S)$ (Lemma~\ref{c13:lem-perf}), the $\pi$-adic digits of
elements of $E$ (Lemma~\ref{c13:lem-teich}) and the digit condition
\eqref{eq:latdigits} (Lemma~\ref{lem:latdigits}), and we prove that
evaluation on markings satisfying it lies in $\cO^{\rm perf}(S)$
(Lemmas~\ref{c13:lem-bounds} and~\ref{lem:markeval}).}

For a reduced scheme $S$ of finite type over $k$ put
\[
  \cO^{\rm perf}(S)=\{f\colon S(k)\to k:\ f^{p^e}\in\cO(S)
                     \text{ for some } e\ge0\}.
\]

\begin{lemma}\label{c13:lem-perf}
$\cO^{\rm perf}$ is a sheaf on the opens of $S$, and
$\cO^{\rm perf}(S)=\bigcup_{e\ge0}\cO(S)^{1/p^e}$ for $S$ affine.
Functions on the members of a finite closed cover of $S$ that agree at the
common closed points glue. If $S$ is affine and $S'\subseteq S$ is a reduced
closed subscheme, then $\cO^{\rm perf}(S)\to\cO^{\rm perf}(S')$ is
surjective.
\end{lemma}

\begin{proof}
For the sheaf property use common exponents on finite covers; gluing on
finite closed covers follows from Lemma~\ref{lem:latglue} and its proof.
For surjectivity lift the relevant power $f^{p^e}$ and take the unique
$p^e$-th root on closed points.
\end{proof}

Use multiplicative representatives $[t]\in\cO_E$ of $t\in k$.

\begin{lemma}\label{c13:lem-teich}
If $a_j\in\cO_E$ lifts $t^{1/q^j}$, then $[t]=\lim_j a_j^{q^j}$; the limit
exists, is independent of the lifts and multiplicative, and
$\sigma[t]=[t^q]$. Every $x\in E$ has a unique expansion
\[
  x=\sum_{i\ge-M}\pi^i[t_i],\qquad t_i\in k,
\]
with leading zeroes allowed.
\end{lemma}

\begin{proof}
By the binomial expansion,
$a\equiv b\pmod{\pi^l}$, $l\ge1$, implies $a^q\equiv b^q\pmod{\pi^{l+1}}$.
This gives convergence, independence, multiplicativity and
$\sigma[t]=[t^q]$. The expansion follows by successive reduction and
completeness.
\end{proof}

We call the $t_i$ the digits of $x$. For functions $S(k)\to E$ impose the
digit condition
\begin{equation}\label{eq:latdigits}
  \text{one common } M\ge0,\qquad
                 t_i\in\cO^{\rm perf}(S)\quad(i\ge-M),
\end{equation}
where the exponent $e$ with $t_i^{p^e}\in\cO(S)$ may depend on $i$.

\begin{lemma}\label{lem:latdigits}
The functions $S(k)\to E$ with \eqref{eq:latdigits} form an $E$-algebra
stable under $\sigma^{\pm1}$. If such an $x$ has constant finite valuation,
then $x^{-1}$ satisfies \eqref{eq:latdigits}. For $c\in\Z$ the set
$\{s\in S(k):v(x(s))\ge c\}$ is closed. The condition \eqref{eq:latdigits}
glues across finite closed covers and is preserved by discarding all terms
$\pi^i[t_i]$ with $i<0$.
\end{lemma}

\begin{proof}
\proofstep{Sums and products}
After clearing fixed powers of $\pi$, it suffices to compute any fixed
number of digits of $P([x_1],\ldots,[x_l])$, $P\in\cO_F[X]$; one first
truncates the series to the required precision. The first digit is
$\bar P(x)$. For $h\ge1$ put $y_i=x_i^{1/q^h}$. Then
\[
       [\bar P(x)]\equiv P([y])^{q^h}\pmod{\pi^{h+1}},
       \qquad
       \frac{P(Y^{q^h})-P(Y)^{q^h}}{\pi}
                                 \in\cO_F[Y].
\]
The first congruence follows from the representative formula and
$\bar P\in\mathbf F_q[X]$, the second by reducing coefficients modulo $\pi$.
After removing the first term and dividing by $\pi$, the remaining digits
to the required precision are again polynomials in representatives, now of
roots. Induction proves the claim.

\proofstep{Inverses and the remaining assertions}
For inversion reduce to units, divide by the representative of the leading
coefficient, and apply the geometric series, finite at each precision. If
$f\in\cO^{\rm perf}(S)$ has no zero, then $f^{-1}\in\cO^{\rm perf}(S)$, by
the same assertion for a regular power of $f$. The maps $\sigma^{\pm1}$ act
on the digits. The remaining assertions follow from vanishing of finitely
many initial digits and gluing of each digit.
\end{proof}

\begin{lemma}\label{c13:lem-bounds}
Let $z_s=(L_s,U_s)$, $s\in S(k)$, be as in \eqref{eq:latpair}, with basis
matrices $G_s,T_s$ of $L_s,U_s$ satisfying \eqref{eq:latdigits} entrywise.
Then $G_s^{-1},T_s^{-1}$ satisfy \eqref{eq:latdigits}, the set
$\{s:z_s\in[A,B]\}$ is closed for every interval $[A,B]$, and only finitely
many $C_B$ occur.
\end{lemma}

\begin{proof}
For the inverses use the determinant formula and constant level. For
rational basis matrices $a,b$, membership in $[A,B]$ is integrality of
$G_s^{-1}a$ and $b^{-1}T_s$. By $G_s$ and $G_s^{-1}$ there is a common $M$
with
\[
  \pi^M\cO_E^n\subseteq L_s\subseteq\pi^{-M}\cO_E^n ,
  \qquad\text{hence}\qquad
  \pi^M\cO_E^n\subseteq B\subseteq\pi^{-M-1}\cO_E^n ,
\]
and rationality gives finiteness.
\end{proof}

\begin{lemma}\label{lem:markeval}
If the markings are represented by vectors with
\eqref{eq:latdigits}, evaluation of any compatible
section belongs to $\cO^{\rm perf}(S)$.
\end{lemma}

\begin{proof}
Work on one of the finitely many closed loci for
$C_B$ with reduced structure. Reduce the two bases
in a rational basis of $B$ modulo $\pi$. This gives
spanning matrices for $W,V$ of the required ranks,
with entries in $\cO^{\rm perf}$. On minor opens
we obtain the graph coordinates of the two subspaces
by division. Thus every regular function on the
corresponding affine flag chart pulls back to
$\cO^{\rm perf}$. The two reduced marking vectors
have entries in this ring as well. In local trivializations
of $V/W,V/W^{[q]}$ they have nowhere zero coefficients
computed by the same minor divisions, after shrinking
the charts if necessary. Evaluation uses the corresponding
powers and inverse powers by \eqref{eq:markweight}.
This proves the result on each locus and hence on $S$
by gluing on closed covers (Lemma~\ref{c13:lem-perf}).
\end{proof}

\subsection{Choosing a lift and bases simultaneously}\label{c13:lift}

\sectionopening{In this subsection, we choose, on a homogeneous principal
neighborhood of $x_0$, a unique lift $z_x$ of each point and bases of both
lattices of $z_x$ with entries \eqref{eq:digitbasis}
(Proposition~\ref{prop:latbases}), using Lemmas~\ref{lem:latdigits}
and~\ref{c13:lem-bounds}.}

\begin{proposition}\label{prop:latbases}
For $z_0\in\mathcal T$ and any neighborhood of its
image $x_0$ in $Q$ there is a homogeneous principal
neighborhood $U=\operatorname{Spec}R$ inside it
with the following properties.
\begin{enumerate}
\item For each $x\in U(k)$ there is a unique lift
$z_x$ such that $z_0\in J(z_x)$, with
$J(z)=[A_z,B_z]$ as above. For each interval,
membership of this lift is closed on $U(k)$.
\item For some $e\ge0$, both lattices of $z_x$
have bases whose entries are finite sums
\begin{equation}\label{eq:digitbasis}
                 \sum_{i=-M}^{M'}\pi^i[t_i(x)],
                  \qquad t_i\in R^{1/p^e}.
\end{equation}
In particular one finite cover suffices for all
the coefficients and both bases.
\end{enumerate}
\end{proposition}

\begin{proof}
\proofstep{The lift $z_x$}
Remove all interval images missing $x_0$, a finite
union, and work in a homogeneous principal
neighborhood inside the remainder and the given
open. Given a lift $w$ of $x$, the image of $J(w)$
contains $x_0$, so some translate of $z_0$ lies
in $J(w)$. Translating back gives the required
$z_x$. It is unique since two choices would give
two translates of $z_0$ in one interval. In
particular the lift of $x_0$ is $z_0$. Every
interval containing $z_x$ contains $z_0$.
Conversely if an interval contains $z_0$ and
its image contains $x$, then some translate of
$z_x$ is in the interval. The same translate
of $z_0$ is in it, so the translating element
is the identity. This proves the closedness.

\proofstep{Coordinates of the flags}
Take the finite list of $C_B$ through $z_0$.
Their reduced images restricted to $U$ form a
closed cover by affines containing $x_0$. On
each of these affines, the associated flag has
coordinates in $\cO^{\rm perf}$ near $x_0$.
In detail, translate to the representative of
$B$ and use the block of $d_0$-th powers constructed
in the proof of Theorem~\ref{thm:latquotient}. On a chart
where a product of chosen lower and upper
minors is nonzero, replace one minor at a time.
The resulting ratios give the $d_0$-th powers
of the individual minor ratios, since both
exponents $qa-b,b-a$ are positive. The ratios
recover the graph coordinates by taking roots.
We can use fixed nonvanishing minors on each
piece by shrinking $U$ about $x_0$ finitely
many times, always to homogeneous principal
opens.

\proofstep{Bases on one piece}
Choose graph bases for the two subspaces on each
piece and complete each to an invertible matrix
by the complementary coordinate vectors. Lift the
entries by multiplicative representatives, multiply
the complementary columns by $\pi$, and use the
rational basis of $B$ to return to $E^n$. This
gives the desired bases on a single piece with
\eqref{eq:latdigits}.

\proofstep{Gluing the bases}
For either lattice suppose a basis $G$ has been
obtained on a reduced union of some of the pieces,
and $H$ is the basis on the next piece. On their
reduced intersection the transition $H^{-1}G$
is integral with unit determinant. Its entries
satisfy \eqref{eq:latdigits} by Lemma~\ref{lem:latdigits}.
Lift their digits of nonnegative index separately
to functions in $\cO^{\rm perf}$ on the next
piece, which is affine. These digits give an
integral matrix $P$ whose residue determinant
is nonzero at $x_0$, since all pieces contain
$x_0$. Shrink $U$ to ensure that it is nonzero
everywhere on that piece. Then $HP$ is a basis
on the piece agreeing with $G$ on the intersection,
so the matrices glue digit by digit. Induct
and do this for both lattices.

\proofstep{Truncation and the root cover}
Choose $h\ge1$ with
$\pi^h\cO_E^n\subseteq\pi L_x$ for all $x\in U(k)$, where
$z_x=(L_x,U_x)$. This is possible since we
have only the listed pieces and each gives
$\pi B\subseteq L_x$. In each basis discard the
terms of degree at least $h$. The resulting change
in each column lies in $\pi$ times the respective
lattice, so the change of basis matrix reduces to
the identity. Thus truncation preserves the lattice.
Only finitely many digits now occur, so a common
$e$ in \eqref{eq:digitbasis} exists.
The ring $R^{1/p^e}$ is reduced and finite over
$R$ since the roots of a finite set of $k$-algebra
generators generate it, and $k$ is perfect. The
induced map of spectra is a homeomorphism: the unique prime over
$\mathfrak p$ is
\[
  \{b\in R^{1/p^e}:b^{p^e}\in\mathfrak p\},
\]
and $b(x)\ne0$ if and only if $b^{p^e}(x)\ne0$.
\end{proof}

\section{Coordinates for the ramified coefficient rings}
\label{sec:latwitt}

\sectionopening{In this section, we write $q=p^f$, assume $f\ge2$, and
construct coordinates on the integer ring of $E$ adapted to two successive
Frobenius maps with exponents $p$ and $p^{f-1}$. The ring laws are
polynomial and are defined over algebras with nilpotents
(Proposition~\ref{prop:lawpindex}, Lemmas~\ref{c13:lem-filt},
\ref{c13:lem-phi} and~\ref{c13:lem-sqzero}). We then define displays and
their gauge action (Definition~\ref{c13:def-display},
Lemma~\ref{c13:lem-gauge}) and realize the representatives of
Proposition~\ref{prop:latbases} by displays
(Theorem~\ref{thm:latdisplays}); these are used in
Sections~\ref{sec:latmove}--\ref{sec:latembed}. The distinction between
powers of $p$ and powers of $q$ matters throughout.}

\subsection{Polynomial laws}\label{c13:laws}

\sectionopening{In this subsection, we define $W_\iota(S)$ and prove that
its ring laws are polynomial (Proposition~\ref{prop:lawpindex}); we record
the filtration $(I_j)$ and the identities \eqref{eq:digshift}
(Lemma~\ref{c13:lem-filt}) and describe $W_0(S)$ for reduced $S$
(Lemma~\ref{c13:lem-W0}).}

In this construction use commutative rings with
unit and unital maps. For $S$ with
$\iota:\mathbf F_q\to S$, let
$W_\iota(S)$ have underlying set $S^{\mathbf N}$
with indices starting at zero. Write $x_i$ for
its coordinates. Our normalization at $S=k$ with
the given inclusion is the bijection
\begin{equation}\label{eq:pindex}
       x\longmapsto\sum_{i\ge0}\pi^i[x_i^{1/p^i}]
                       \quad\text{onto }\cO_E .
\end{equation}
For other $\iota$ we evaluate coefficient polynomials
using that map.

\begin{proposition}\label{prop:lawpindex}
The ring laws and the $\cO_F$-algebra structure
in \eqref{eq:pindex} are given in each coordinate
$i$ by polynomials over $\mathbf F_q$ in the
coordinates of index $\le i$ of the arguments. They define functorial
$\cO_F$-algebras $W_\iota(S)$ for all such $S$.
\end{proposition}

\begin{proof}
\proofstep{The subring $C_h$}
Fix a precision $h\ge1$ and write $N=fh$. In a
polynomial ring $C=\cO_F[X]$ in finitely many
variables use the subring
\[
       C_h=\pi^h C+
            \sum_{j=0}^{h-1}\pi^j\cO_F[X^{p^{N-j}}] .
\]
It is closed under products since the powers of
the variables required at level $j+j'$ divide
those required at $j$ and $j'$ if $j+j'<h$.

\proofstep{Powers}
For every $P\in C$ one has
\[
             P^{p^l}\in
            \sum_{t=0}^l\pi^t\cO_F[X^{p^{l-t}}].
\]
Induct by raising a sum on the right to $p$.
A pure $p$-th power from summand $t$ has, after
its factor $\pi^{pt}$, the stronger variable
divisibility modulo $\pi$ by Frobenius, with the
error allowed at $t+1$. Each mixed term has at
least one extra factor of $\pi$ from its multinomial
coefficient, so belongs to the next summand after
the largest index involved. In particular
$\pi^j P^{p^{N-j}}\in C_h$ for $j<h$.

\proofstep{The presentation \eqref{eq:dighost}}
Every $H\in C_h$ has a presentation
\begin{equation}\label{eq:dighost}
             H\equiv \sum_{j<h}\pi^j P_j^{p^{N-j}}
                            \pmod{\pi^h C},\qquad P_j\in C .
\end{equation}
Indeed if the current remainder belongs to
$C_h\cap\pi^j C$, its quotient by $\pi^j$ reduced
modulo $\pi$ lies in $\mathbf F_q[X^{p^{N-j}}]$.
This follows coefficientwise, since a monomial
outside the prescribed exponents can occur only
at higher levels. By perfectness this reduction
is a $p^{N-j}$-th power. Lift its root to $P_j$,
subtract the corresponding term, and continue.

\proofstep{Coordinates of a polynomial operation}
For each argument $x$ use the polynomial
\[
              \sum_{j<h}\pi^j X_j^{p^{N-j}}
\]
and take for $H$ the result of any polynomial
operation over $\cO_F$ on these polynomials. By the
subring property \eqref{eq:dighost} applies. We
claim that the coordinates $0,\ldots,h-1$ of the result
are the reductions $\bar P_j$. To check
this, evaluate variables at $[x_j]$ in $\cO_E$.
The polynomial of each argument evaluates modulo $\pi^h$
to $\sigma^h$ of \eqref{eq:pindex}. Moreover,
for any $a\in\cO_E$,
\[
             a^{p^{N-j}}\equiv [\bar a]^{p^{N-j}}
                                     \pmod{\pi^{h-j}},
\]
since each $p$-th power improves a positive
congruence by at least one and $N\ge h$. Thus
the right side of \eqref{eq:dighost} evaluates
modulo $\pi^h$ to $\sigma^h$ of the digit expression
with coordinates $\bar P_j(x)$. The polynomial
operation commutes with $\sigma^h$, proving the
claim.

\proofstep{Independence of $h$ and functoriality}
Since $k$ is infinite, these polynomials over
$\mathbf F_q$ are determined by their values on
$k$. Thus varying $h$ gives consistent polynomials,
each involving only the coordinates of index $\le i$.
The algebra identities are polynomial identities
checked over $k$, hence hold after any evaluation
using $\iota$, including in nonreduced rings.
This proves functoriality as well.
\end{proof}

Write $\bar x=x_0$ for reduction, $[a]=(a,0,\ldots)$
for the multiplicative lift, and
\[
  I_j=\{x\in W_\iota(S):x_0=\cdots=x_{j-1}=0\}.
\]

\begin{lemma}\label{c13:lem-filt}
The $I_j$ are ideals, $x\equiv y\pmod{I_j}$ if and only if $x_i=y_i$ for
$i<j$, $W_\iota(S)/I_1=S$, and $W_\iota(S)$ is complete and separated for
$(I_j)_j$. Moreover
\begin{equation}\label{eq:digshift}
 I_i I_j\subseteq I_{i+j},\qquad
 (\pi x)_0=0,\quad (\pi x)_{i+1}=x_i^p,\qquad
                  ([a]x)_i=a^{p^i}x_i .
\end{equation}
An element $x$ is a unit if and only if $\bar x$ is, and a square matrix $g$
is invertible if and only if $\bar g$ is. If $S$ is reduced, multiplication
by $\pi$ is injective.
\end{lemma}

\begin{proof}
The first assertions follow by truncation. The identities
\eqref{eq:digshift} are polynomial identities seen over $k$, setting the
indicated initial coordinates to zero in the first one. For units use the
geometric series for $1+I_1$, and for matrices determinants. If $S$ is
reduced and $\pi x=0$, then $x_i^p=0$, so $x_i=0$, by \eqref{eq:digshift}.
\end{proof}

The inclusion $\pi W_\iota(S)\subseteq I_1$ need not be an equality for
imperfect $S$. For a reduced finite type $k$-algebra $S$ use $\iota_0$
induced by the inclusion in $k$ and write $W_0(S)=W_{\iota_0}(S)$.

\begin{lemma}\label{c13:lem-W0}
Let $S$ be a reduced finite type $k$-algebra. Evaluation identifies
$W_0(S)$ with the functions $S(k)\to\cO_E$ whose digits satisfy
$t_i^{p^i}\in S$ for all $i\ge0$. If $x\in W_0(S)$ and $v(x(s))\ge j$ for
all $s\in S(k)$, then $x\in I_j$ and $x/\pi^j$ exists over $S^{1/p^j}$.
\end{lemma}

\begin{proof}
The identification follows from \eqref{eq:pindex} and reducedness, and the
last assertion from \eqref{eq:digshift}.
\end{proof}

\subsection{The two Frobenius maps}\label{c13:frob}

\sectionopening{In this subsection, we define the maps $\phi_r$ and their
divided versions $\delta_r$ (Lemma~\ref{c13:lem-phi}), and compute the ring
laws on square-zero kernels (Lemma~\ref{c13:lem-sqzero}); these are used in
Subsection~\ref{c13:basis} and Section~\ref{sec:latmove}.}

Let $S$ be any $k$-algebra. Put $\iota_1(c)=\iota_0(c)^p$,
$W_1(S)=W_{\iota_1}(S)$, $e_0=1$, $e_1=f-1$, and for $r=0,1$
\[
 \phi_r: W_r(S)\longrightarrow W_{1-r}(S),
           \qquad (\phi_r x)_i=x_i^{p^{e_r}},
 \qquad\qquad
           (\delta_r x)_i=x_{i+1}^{p^{e_r-1}} .
\]

\begin{lemma}\label{c13:lem-phi}
The maps $\phi_r$ are $\cO_F$-algebra maps, the composites
$\phi_{1-r}\phi_r$ are the coordinatewise $q$-power $\sigma$, consistently
with \eqref{eq:pindex}, and over $k$ both $\phi_r$ are isomorphisms. The
maps $\delta_r$, defined without division by $\pi$ in a ring with
nilpotents, satisfy
\begin{equation}\label{eq:digdivide}
 \begin{gathered}
 \delta_r(x)=\delta_r(x-[\bar x]),\qquad
       \pi\delta_r(y)=\phi_r(y)\quad(\bar y=0),\\
 \delta_r(y+z)=\delta_r(y)+\delta_r(z)
                        \quad(\bar y=\bar z=0),\qquad
 \delta_r(xy)=\phi_r(x)\delta_r(y)\quad(\bar y=0).
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
The powers $x\mapsto x^{p^{e_r}}$ send $\iota_r$ to $\iota_{1-r}$. In
\eqref{eq:digdivide}, subtraction of $[\bar x]$ leaves the coordinates of
index $\ge1$ unchanged by \eqref{eq:pindex} and polynomiality; the second
identity follows from \eqref{eq:digshift}; for the last two cancel $\pi$
over $k$ and use polynomiality with the zero coordinates imposed.
\end{proof}

Via $\phi_1$ we transport $W_1(k)$, with its twisted coefficient embedding,
to $W_0(k)$. Let $\mathfrak a\subseteq S$ be an ideal with
$\mathfrak a^2=0$, and put $K_r=\ker\big(W_r(S)\to W_r(S/\mathfrak a)\big)$.

\begin{lemma}\label{c13:lem-sqzero}
$K_r=\{x:x_i\in\mathfrak a\text{ for all }i\}$, addition on $K_r$ is
coordinatewise, $K_r^2=0$, and
\begin{equation}\label{eq:digsmall}
        (xy)_i=\bar x^{p^i}y_i\qquad (y\in K_r).
\end{equation}
In particular $\phi_r(K_r)=0$, and $\delta_r\colon K_r\to K_{1-r}$ is
additive with $\delta_r(xy)=\phi_r(x)\delta_r(y)$ for all $y\in K_r$, also
if $\bar y\ne0$.
\end{lemma}

\begin{proof}
Let $E_i(a)$ be the vector with $a$ at index $i$ and $0$ elsewhere. Then,
for distinct indices $i$,
\[
  \sum_i E_i(a_i)=(a_0,a_1,\ldots),\qquad
         E_i(a)E_j(b)=E_{i+j}(a^{p^j}b^{p^i}),
\]
first for finite sums by polynomiality and then by completeness. In
$E_i(a)+E_i(b)$ the $i$-th coordinate is $a+b$ by reduction of the leading
digit in \eqref{eq:pindex}; the higher coordinates are polynomials divisible
by $ab$, since they vanish if $a=0$ or $b=0$. These facts give all the
assertions, the last one by \eqref{eq:digsmall}.
\end{proof}

\subsection{Changes of basis}\label{c13:basis}

\sectionopening{In this subsection, we define the maps $\Phi_0,\Phi_1$
(Lemma~\ref{c13:lem-Phi}), displays (Definition~\ref{c13:def-display}) and
their gauge action (Lemma~\ref{c13:lem-gauge}), and prove that over $k$ the
gauge orbits are the pairs \eqref{eq:latpair} and that the representatives
of Proposition~\ref{prop:latbases} come from a display
(Theorem~\ref{thm:latdisplays}).}

Write $m=n-1$ and split matrices into blocks of
sizes $1,m$. Use the diagonal matrices
\[
        D=\operatorname{diag}(\pi,1,\ldots,1),
             \qquad D'=\operatorname{diag}(1,\pi,\ldots,\pi).
\]
Take $P_0(S)\subseteq\GL_n(W_0(S))$ reducing to
block upper triangular matrices, and $P_1(S)$
over $W_1(S)$ reducing to block lower triangular
matrices. On these groups define
\begin{align*}
  \Phi_0\begin{pmatrix}a&b\\ c&E\end{pmatrix}
      &=\begin{pmatrix}\phi_0(a)&\pi\phi_0(b)\\
                       \delta_0(c)&\phi_0(E)\end{pmatrix},\\
  \Phi_1\begin{pmatrix}a&b\\ c&E\end{pmatrix}
      &=\begin{pmatrix}\phi_1(a)&\delta_1(b)\\
                       \pi\phi_1(c)&\phi_1(E)\end{pmatrix}.
\end{align*}

\begin{lemma}\label{c13:lem-Phi}
Each $\Phi_r$ is a unital $\cO_F$-algebra map on the corresponding matrix
subalgebra and a homomorphism $P_r(S)\to\GL_n(W_{1-r}(S))$. Over arbitrary
$S$,
\[
            \Phi_0(h_0)D=D\phi_0(h_0),\qquad
            \Phi_1(h_1)D'=D'\phi_1(h_1).
\]
\end{lemma}

\begin{proof}
It suffices to check over $k$ with the indicated zero residues imposed.
There $\Phi_0,\Phi_1$ are $\phi_0,\phi_1$ followed by conjugation by
$D,D'$ in the fraction field. The same polynomial check gives the displayed
identities.
\end{proof}

\begin{definition}\label{c13:def-display}
For a finite type $k$-algebra $S$, a \emph{display} is a triple $(P,R,G)$
with
\[
      P\in\GL_n(W_1(S)),\qquad R\in\GL_n(W_0(S)),
                  \qquad G(s)\in\GL_n(E)
\]
for each closed point $s$ of $\operatorname{Spec}S$, such that $\pi^NG$ is
the evaluation of one matrix over $W_0(S)$ for some $N\ge0$,
$v(\det G(s))=0$, and at all closed points
\begin{equation}\label{eq:latslope}
        \pi\sigma(G)=G\Delta(P,R),\qquad
                  \Delta(P,R)=R D'\phi_1(P)D.
\end{equation}
\end{definition}

Here and below matrix equations involving $G$ are evaluated at the points
indicated; in particular \eqref{eq:latslope} imposes no lift of a pointwise
relation over a nilpotent base. Displays pull back along maps of finite
type $k$-algebras.

\begin{lemma}\label{c13:lem-gauge}
The gauge group $P_0(S)\times P_1(S)$ acts on displays over $S$ on the left
by
\begin{equation}\label{eq:latgauge}
 (P,R,G)\longmapsto
       (h_1P\Phi_0(h_0)^{-1},\
        h_0R\Phi_1(h_1)^{-1},\
        G h_0^{-1}),
\end{equation}
with $\Delta\mapsto h_0\Delta\,\sigma(h_0)^{-1}$. Left multiplication of
$G$ by $\Gamma$ commutes with this action and preserves displays.
\end{lemma}

\begin{proof}
Lemma~\ref{c13:lem-Phi} gives the action law and the transformation of
$\Delta$, and the integral lift of $\pi^NG$ can be multiplied by
$h_0^{-1}$. For $\Gamma$ use rationality and determinant one, clearing an
additional fixed denominator when necessary.
\end{proof}

\begin{theorem}\label{thm:latdisplays}
Over $k$ the gauge orbits are exactly the pairs
\eqref{eq:latpair}, via the lower and upper bases
\[
                       G,\qquad T=G R D^{-1}.
\]
The gauge carrying one display to another with
the same pair is unique. Moreover the local
representatives $z_x$ of Proposition~\ref{prop:latbases}
are given by a display over a finite cover
$R_U^{1/p^l}$ of a homogeneous principal neighborhood
$U=\operatorname{Spec}R_U$ of $x_0$, after shrinking
that neighborhood if needed.
\end{theorem}

\begin{proof}
\proofstep{The two bases and uniqueness of the gauge}
At closed points one has
\[
                    GR=T D,\qquad
                    \sigma(G)=T\phi_1(P)D .
\]
Thus the two lattices have the required levels and
inclusions. Under \eqref{eq:latgauge} their bases
change on the right by $h_0^{-1},\phi_1(h_1)^{-1}$.
Over $k$ compare two displays with the same lattices,
using tildes on the second one. There are unique
integral invertibles $h_0,h_1$ such that
$\widetilde G=G h_0^{-1}$ and
$\widetilde T=T\phi_1(h_1)^{-1}$ since $\phi_1$
is an isomorphism. Then
\begin{align*}
    \widetilde R&=h_0R D^{-1}\phi_1(h_1)^{-1}D,\\
    \phi_1(\widetilde P)&=\phi_1(h_1 P)
                              D\sigma(h_0)^{-1}D^{-1}.
\end{align*}
The conjugates on the right must be integral,
forcing the upper right block of $h_1^{-1}$ and
the lower left block of $h_0^{-1}$ to have zero
residue. Thus $h_r\in P_r(k)$, and these identities
are exactly the gauge law.

\proofstep{Integral ratios}
We prove existence directly on the indicated
neighborhood, which suffices also over $k$ since
$z_0$ is arbitrary. Start with bases $G_*,T_*$
from \eqref{eq:digitbasis}. After clearing a
common $\pi^N$, $N\ge1$, both are evaluations of
matrices over $W_0(R_U^{1/p^e})$ by \eqref{eq:pindex}.
In fact $\pi^{N+i}[t_i]$ contributes coordinate
$t_i^{p^{N+i}}$ in position $N+i$.
We first realize
\[
                       T_*^{-1}G_*,
                   \qquad T_*^{-1}\sigma(G_*)
\]
over $W_0$ of a possibly larger finite root
extension. Indeed the determinant of $\pi^N T_*$
has constant valuation $l_0=nN-1\ge0$. Both
ratios are integral pointwise by the two inclusions.
Thus the two adjugate numerators computed with
the cleared matrices also have valuation at least
$l_0$ entrywise. By \eqref{eq:digshift} we can
divide numerators and determinant by $\pi^{l_0}$
after adjoining $p^{l_0}$-th roots. The normalized
determinant has nowhere vanishing residue, hence
is a unit by the Nullstellensatz and the unit
criterion. These operations realize the indicated
ratios.

\proofstep{Elementary divisors}
Each ratio has determinant valuation one at every
closed point. At $x_0$ each therefore has a unit
minor of size $n-1$ by elementary divisors. Shrink
to make these two minors units. A principal shrinking
on the root extension is induced by one downstairs
by taking powers, so we may again take a homogeneous
principal neighborhood. After row and column
permutations, invert the lower square block and
clear its row and column to reduce each ratio to
the identity in that block and one scalar of
valuation one in the first position. This scalar
is $\pi$ times a unit after one more $p$-root
extension, by the same division argument. Absorbing
the unit in the row operations, we obtain
\[
             T_*^{-1}G_*=A D B^{-1},\qquad
             T_*^{-1}\sigma(G_*)=A' D (B')^{-1}
\]
with all four factors $A,B,A',B'$ invertible
over $W_0$ of the enlarged ring.

\proofstep{The display}
One further extension by $q$-th roots gives
invertible $H,P$ over $W_0,W_1$ respectively
such that $\sigma(H)=B'$ and
$\phi_1(P)=A^{-1}A'$. Indeed these equations
are solved coordinatewise and the residue determinants
are units. Put
\[
       G=G_* H,\qquad T=T_* A,\qquad R=H^{-1}B .
\]
Then $GR=TD$ and $\sigma(G)=T\phi_1(P)D$. These
give \eqref{eq:latslope} and the desired display
since the cleared basis for $G$ is obtained by
multiplication by $H$. In total $l=e+nN+f$
suffices by adding the root exponents.
Only the initial bases were truncated, so these
relations hold exactly at closed points.
\end{proof}

\section{Infinitesimal changes of displays}
\label{sec:latmove}

\sectionopening{In this section, we use the displays of
Section~\ref{sec:latwitt} to identify the line of the projective
construction and all infinitesimal coordinates modulo changes of basis: the
character $\chi$ governs the markings (Proposition~\ref{prop:latweight}),
and square-zero deformations of displays are the shifts $X[\xi]$ modulo
gauges (Theorem~\ref{thm:latmove}). Both are used in
Sections~\ref{sec:latrigid}--\ref{sec:latcharts} and~\ref{sec:latembed}.}

\subsection{The character on markings}\label{c13:character}

\sectionopening{In this subsection, we define the representation $\rho$
and the character $\chi$ \eqref{eq:lattangent} and the normalized values
$s^\natural$, and prove the transformation law \eqref{eq:latweight}
(Proposition~\ref{prop:latweight}).}

Use the notation
\[
     \bar h_0=\begin{pmatrix}\alpha_0&*\\0&C_0\end{pmatrix},
     \quad
     \bar h_1=\begin{pmatrix}\alpha_1&0\\ *&C_1\end{pmatrix},
     \qquad D_i=\alpha_i\det C_i .
\]
On the direct sum of columns of height $m$ and
rows of length $m$ consider
\begin{equation}\label{eq:lattangent}
      \rho(h)(v,w)=(C_0v\alpha_0^{-1},
                        \alpha_1 w C_1^{-1}),\qquad
      \chi(h)=(\det\rho(h))^{-1}
          =\frac{D_1}{D_0}\left(\frac{\alpha_0}{\alpha_1}\right)^n .
\end{equation}
By the block triangular laws, $\rho$ is a representation and $\chi$ a
character.

For a display $X$ over $k$ put
\[
   \lambda_X=\overline{\det G},\qquad
   c_X=\frac{\lambda_X^q}{(\lambda_X\det\bar R)^p},\qquad
    x_X=T e_0\bmod L,\qquad y_X=T\phi_1(P)e_0\bmod\sigma L,
\]
where $e_0$ is the first standard column. They
give markings since $TD$ and $T\phi_1(P)D$ are
bases for $L,\sigma L$. Use $a=n$, $b=np$.
For a compatible section $s$ of degree $j$ put
\[
                   s^\natural(X)=c_X^j s(x_X,y_X).
\]

\begin{proposition}\label{prop:latweight}
The values $s^\natural$ are invariant under
$\Gamma$ and satisfy
\begin{equation}\label{eq:latweight}
             s^\natural(hX)=\chi(h)^{qj}s^\natural(X).
\end{equation}
For any display over a finite type $k$-algebra
the pointwise values belong to $\cO^{\rm perf}$
on the reduction.
\end{proposition}

\begin{proof}
\proofstep{The transformation law}
The transformations of $G,T$ give
$\lambda_{hX}=\lambda_X/D_0$ and
$x_{hX}=\alpha_1^{-q/p}x_X$, since the other
columns of $T$ belong to $L$. The change in
$T\phi_1(P)$ is right multiplication by
$\phi_1(\Phi_0(h_0)^{-1})$. Its first corner
reduces to $\alpha_0^{-q}$, so
$y_{hX}=\alpha_0^{-q}y_X$. As the determinant
of $\Phi_1(h_1)$ equals $\phi_1(\det h_1)$
by conjugation over the field, the new determinant
of $\bar R$ is $D_0 D_1^{-q/p}\det\bar R$.
Consequently $c_{hX}=(D_1/D_0)^q c_X$.
The mark factor from \eqref{eq:markweight}
is $(\alpha_0/\alpha_1)^{nqj}$, giving
\eqref{eq:latweight}. Rational left multiplication
of determinant one preserves the correction
and translates both marks, proving invariance.

\proofstep{Families}
For a family the pointwise matrices $G,T$ and
the two marking columns satisfy \eqref{eq:latdigits}
by the definition of display, \eqref{eq:pindex}
and Lemma~\ref{lem:latdigits}. Apply
Lemma~\ref{lem:markeval}. The remaining factor
belongs to the same ring by the determinant
calculation, since both residues in its denominator
are nowhere zero.
\end{proof}

In particular the factor $w=q d_0$ of Proposition~\ref{prop:comparelat},
with $d_0$ now the coordinate degree, follows once the degree-one line on
the display charts has the transformation law $\chi$; it remains to descend
from functions on varying displays to sections on those charts
(Section~\ref{sec:latcharts}).

\subsection{A vanishing needed for square-zero lifting}\label{c13:vanish}

\sectionopening{In this subsection, we prove that $\bar b_X$ is nilpotent
(Lemma~\ref{c13:lem-nil}) and deduce that square-zero deformations of a
display are, uniquely up to gauge, the shifts $X[\xi]$
(Theorem~\ref{thm:latmove}).}

For the block of indices other than $0$ write $*$ as an index, and put
\begin{equation}\label{eq:latloop}
                 b_X=P_{0*}\phi_0(R_{*0})\in W_1(S).
\end{equation}

\begin{lemma}\label{c13:lem-nil}
$\bar b_X$ lies in the nilradical of $S$.
\end{lemma}

\begin{proof}
Fix a closed point and put $\nu_0=Re_0$,
$\nu_{i+1}=\Delta(P,R)\sigma(\nu_i)$, integral columns. By the two
diagonal matrices in \eqref{eq:latslope},
\[
  \bar\nu_i=t\bar R e_0\ \Longrightarrow\
                \bar\nu_{i+1}=
                  t^q(\bar b_X)^{q/p}\bar R e_0 .
\]
If $\bar b_X\ne0$ at the point, every $\nu_i$ is therefore primitive. But
by induction
\[
               \nu_i=G^{-1}\pi^i\sigma^i(G\nu_0)\longrightarrow0,
\]
since $\sigma$ preserves valuations. Hence $\bar b_X=0$ at every closed
point, and the Nullstellensatz gives the assertion.
\end{proof}

Let $\mathfrak n$ be the nilradical of $S$.
For $\xi=(v,w)$ with entries in $\mathfrak n$,
one column and one row, put
\[
   M_0(v)=\begin{pmatrix}0&0\\ [v]&0\end{pmatrix},
   \qquad M_1(w)=\begin{pmatrix}0&[w]\\0&0\end{pmatrix},
   \quad
   X[\xi]=\big((1+M_1(w))P,(1+M_0(v))R,G\big).
\]
Brackets on vectors mean entrywise multiplicative
lifts. These triples remain displays because the
changes disappear at closed points. The two
multipliers are invertible by triangularity.

\begin{theorem}\label{thm:latmove}
Let $X,Y$ be displays over $S$ and let $J\subseteq
\mathfrak n$ be an ideal. Given a gauge carrying
$X$ to $Y$ modulo $J$, there is exactly one
$\xi$ with entries in $J$ and one gauge $h$
lifting the specified gauge such that
\[
                            Y=h\cdot X[\xi].
\]
In particular the action of the gauge group
on displays over $S$ is free. If $\mathfrak a$
is any square-zero ideal and $\xi$ has entries
in $\mathfrak a$, then $h\cdot X[\xi]$ is gauge
equivalent to
$(h\cdot X)[\rho(h)\xi]$ by a gauge reducing to
the identity modulo $\mathfrak a$.
\end{theorem}

\begin{proof}
\proofstep{The case $\mathfrak nJ=0$: reduction to the identity gauge}
First suppose $\mathfrak n J=0$, so $J^2=0$.
A gauge modulo any nilpotent ideal lifts, by
lifting all entries coordinatewise with the
required zero residues. This preserves invertibility
since the residue determinant is a unit modulo
a nilpotent ideal. We may therefore take the
given gauge to be the identity by acting on
$Y$ with the inverse of one such lift.

\proofstep{The operators $T_0,T_1$}
Use $K_r$ of Lemma~\ref{c13:lem-sqzero} for $\mathfrak a=J$. On
matrices $A,B$ with entries in $K_0,K_1$ define
\[
  N_0(A)=\begin{pmatrix}0&0\\\delta_0(A_{*0})&0\end{pmatrix},
       \qquad N_1(B)=\begin{pmatrix}0&\delta_1(B_{0*})\\0&0\end{pmatrix}.
\]
Set
\[
        T_0(A)=P N_0(A)P^{-1},\qquad
        T_1(B)=R N_1(B)R^{-1}.
\]
These maps are additive by the square-zero calculation.
We claim that
\begin{equation}\label{eq:lattriple}
                            T_1T_0T_1=0 .
\end{equation}
Indeed $T_1(B)_{*0}=R_{*0}c$ for some $c\in K_0$,
by the shape of $N_1$. The first row of
$P N_0(T_1(B))$ has at most its first entry
nonzero, and that entry is
\[
            P_{0*}\phi_0(R_{*0})\delta_0(c)
                          = b_X\delta_0(c)=0.
\]
The last equality uses \eqref{eq:latloop}, Lemma~\ref{c13:lem-nil},
$\mathfrak n J=0$ and \eqref{eq:digsmall}.
Right multiplication by $P^{-1}$ preserves this
zero row, giving \eqref{eq:lattriple}.

\proofstep{The additive system}
Writing $P_Y,R_Y$ for the corresponding matrices
of $Y$, solve the additive system
\begin{equation}\label{eq:latlinear}
     A=(R_Y-R)R^{-1}+T_1(B),\qquad
     B=(P_Y-P)P^{-1}+T_0(A).
\end{equation}
The constant terms have entries in $K_0,K_1$
respectively. Substitution gives a unique solution
because $1-T_1T_0$ has inverse $1+T_1T_0$.

\proofstep{Existence and uniqueness}
Set
\[
   v=\bar A_{*0},\quad w=\bar B_{0*},\qquad
   h_0=1+A-M_0(v),\quad h_1=1+B-M_1(w).
\]
These are allowed gauges because the forbidden
residue blocks vanish and the corrections square
to zero. Their $\Phi_r$-images are $1+N_0(A)$
and $1+N_1(B)$ respectively, since $\phi_r$
kills $K_r$ and $\delta_r$ kills the multiplicative
lifts. Expanding \eqref{eq:latgauge} for
$h\cdot X[(v,w)]$ gives the two matrices
\[
          P+B P-PN_0(A),\qquad R+A R-RN_1(B),
\]
which equal $P_Y,R_Y$ by \eqref{eq:latlinear}.
The pointwise $G$ agrees already since we reduced
to the identity gauge modulo $J$. Conversely any
such decomposition gives the same additive system
by putting $A=h_0-1+M_0(v)$ and
$B=h_1-1+M_1(w)$. Hence both gauge and shift
are unique.

\proofstep{General $J$}
For general $J$ use the finite sequence of quotients
by $\mathfrak n^i J$, starting with $S/J$.
It terminates at $S$ since the nilradical is
finitely generated by nilpotents. From one step
to the next lift the previously determined gauge
and shift arbitrarily, with the shift still in
the image of $J$. Undo the lifted gauge on $Y$,
and compare with $X$ shifted by the lifted
parameters. The new kernel is killed by the
nilradical, so the preceding result applies
and supplies a unique further gauge reducing to
one and a unique shift in that kernel.
The two shifts add. Indeed $[a]+[b]=[a+b]$
if $ab=0$ by the mixed term argument for
\eqref{eq:digsmall}, and products of two
strictly lower blocks of the indicated shape
are zero, as are products of two strictly
upper blocks. With the arbitrary lifts fixed,
any proposed lift of the final decomposition
has to give this same correction. This proves
uniqueness and existence by induction.

\proofstep{Freeness}
First reduce a stabilizer modulo
$\mathfrak n$. It is the identity by checking
coordinates at closed points and using
Theorem~\ref{thm:latdisplays}. Apply uniqueness
with $J=\mathfrak n$ and $Y=X$.

\proofstep{Shifts under gauges}
Finally compare $h\cdot X[\xi]$ with $h\cdot X$
for $\mathfrak a^2=0$. In the matrices $R,P$
the respective left multipliers are
$1+h_0 M_0(v)h_0^{-1}$ and
$1+h_1 M_1(w)h_1^{-1}$. Each correction has
entries with only zeroth coordinates by
\eqref{eq:digsmall}, and the two forbidden
residue blocks are precisely the components of
$\rho(h)\xi$ by triangularity. Subtract the
corresponding $M_0,M_1$ from these corrections
to get two matrices with the required zero
blocks. Adding the identity gives a gauge whose
$\Phi_r$-images are the identity. Multiplying
out proves the last assertion.
\end{proof}

\section{A uniform exponent and local representatives}
\label{sec:latrigid}

\sectionopening{In this section, we fix an affine open $U$ of the quotient
$Q$ and a display $X$ over $B=\cO(U)^{1/p^l}$ as in
Theorem~\ref{thm:latdisplays}, using the representatives of
Proposition~\ref{prop:latbases}. We prove an exponent $Q_0$ for gauge
equivalent pullbacks which is uniform as the nilpotence exponent of the
test algebra grows (Proposition~\ref{prop:latradicial}), introduce formal
coordinates and the displays $X_a$ (Lemma~\ref{lem:latleaf}), and present
every display over $U$ locally by them (Proposition~\ref{prop:latpresent}).
These results feed Sections~\ref{sec:latinv} and~\ref{sec:latcharts}.}

A \emph{test algebra} is a commutative $k$-algebra of finite type. For a
test algebra $S$ and $a\colon B\to S$ write $X(a)$ for the pullback.

\subsection{Rigidity of the denominator}\label{c13:rigid}

\sectionopening{In this subsection, we show that a gauge between displays
is determined by $G$ (Lemma~\ref{c13:lem-second}), that solutions of the
exact slope equation vanishing at closed points are killed by $\sigma$
(Lemma~\ref{lem:latrigid}), and deduce the uniform exponent $Q_0$
(Proposition~\ref{prop:latradicial}).}

\begin{lemma}\label{c13:lem-second}
Let $Y,Z$ be displays over $k$ with $h_0=G_Z^{-1}G_Y\in P_0(k)$. Then
$Z=h\cdot Y$ for a unique gauge $h$, with
\begin{equation}\label{eq:latsecond}
                       h_1=P_Z\Phi_0(h_0)P_Y^{-1}.
\end{equation}
If $S$ is reduced and one $h_0\in P_0(S)$ realizes $G_Z^{-1}G_Y$ at all
closed points of displays $Y,Z$ over $S$, then \eqref{eq:latsecond} gives
the gauge over $S$.
\end{lemma}

\begin{proof}
The lower lattices of $Y,Z$ coincide. Substituting $G_Z=G_Y h_0^{-1}$ into
$G_Z R_ZD^{-1}\phi_1(P_Z)D=\sigma(G_Z)$ and using
$\phi_1(\Phi_0(h_0))=D\sigma(h_0)D^{-1}$ gives
\[
             R_Z=h_0 R_Y D^{-1}\phi_1(h_1)^{-1}D .
\]
Integrality of the conjugate forces the upper right residue block of
$h_1^{-1}$ to vanish, and \eqref{eq:latgauge} gives the claim. Over reduced
$S$ use equality of coordinates at closed points.
\end{proof}

\begin{lemma}\label{lem:latrigid}
Let a matrix $H$ over $W_0(S)$ vanish at all
closed points and satisfy the exact identity
\[
                      \pi\sigma(H)=H\Delta(P,R)
\]
over $W_0(S)$. Then $\sigma(H)=0$.
\end{lemma}

\begin{proof}
The coordinates of $H$ are nilpotent in $S$, so a common $p^r$-th power
kills them, by nilpotence of the nilradical; by \eqref{eq:digshift} this
says $\pi^rH=0$. If $r\le f$ we are done. Otherwise
$\pi^{r-f}\sigma(H)=0$. With
\[
             C=D'\phi_1(P^{-1})D R^{-1},\qquad
             \Delta C=\pi^2\operatorname{Id},\qquad
             \pi^2 H=\pi\sigma(H) C,
\]
we get
$\pi^{r-f+1}H=\pi^{r-f-1}\pi^2H=\pi^{r-f}\sigma(H)C=0$, and $r-f+1<r$
since $f\ge2$. Induction on $r$ proves the assertion.
\end{proof}

\begin{proposition}\label{prop:latradicial}
There is a $p$-power $Q_0$ depending only on the
chosen display over $B$ such that for all test
algebras $S$ and $a,b:B\to S$,
\[
          X(a)\ \text{gauge equivalent to }X(b)
               \quad\Longrightarrow\quad
          a(t)^{Q_0}=b(t)^{Q_0}\qquad(t\in B).
\]
\end{proposition}

\begin{proof}
\proofstep{The ideal $J_0$}
Choose a matrix $H$ over $W_0(B)$ realizing
$\pi^N G_X$. It satisfies
$\pi\sigma(H)=H\Delta_X$ exactly by reducedness
of $B$. Also $\det H\in I_{nN}$, since this
holds at every closed point. Over $B\otimes_k B$
take the two pullbacks $H_1,H_2$ and put
\[
       M=\operatorname{adj}(H_2)H_1,\qquad u=\det H_2,
                              \qquad e=nN .
\]
On any specialization given by $a,b$ with
$X(b)=h\cdot X(a)$, the difference $H_1-H_2h_0$
vanishes on closed points. It satisfies the
exact equation of Lemma~\ref{lem:latrigid} for
the first slope, by its transformation rule. Thus
$\sigma(M)=\sigma(u h_0)$ after specialization.
Consequently the $q$-th powers of the first $e$
coordinates of every entry of $M$ and the $q$-th
powers of coordinate $e$ on the lower left block
all vanish there, by $I_e I_1\subseteq I_{e+1}$.
Let $J_0$ be the ideal generated by these elements
in $B\otimes_k B$.

\proofstep{Zeros of $J_0$}
Conversely at a common $k$-zero of $J_0$ the
determinant $u$ has valuation exactly $e$.
Thus $M/u=G_2^{-1}G_1$ is integral with unit
determinant, and its lower left residue block
vanishes. By Lemma~\ref{c13:lem-second} the two displays
are gauge equivalent, so the points of
$\operatorname{Spec} B$ are equal by construction.
The diagonal ideal generated by $t\otimes1-1\otimes t$
therefore lies in $\sqrt{J_0}$ by the Nullstellensatz.
It is finitely generated. One common $p$-power
therefore takes its elements into $J_0$, proving
the assertion by specialization.
\end{proof}

\subsection{Introducing formal coordinates}\label{c13:formal}

\sectionopening{In this subsection, we introduce the formal coordinates
$(t,z)$ \eqref{eq:latthick} and the displays $X_a$, prove that equivalence
classes of test points are parametrized by shifts of $t$
(Lemma~\ref{lem:latleaf}), and present every display over $U$ locally as
$\gamma\cdot h\cdot X_a$ (Proposition~\ref{prop:latpresent}).}

Choose generators $\tau_1,\ldots,\tau_e$ of $B$
over $k$, and use $d=2m$. Take the rings
\begin{equation}\label{eq:latthick}
 \begin{gathered}
      A_0=k[t_1,\ldots,t_e,z_1,\ldots,z_d],\qquad
      I=\ker(A_0\to B),\\
      t_i\mapsto\tau_i,\quad z_j\mapsto0,\qquad
                  A=\varprojlim_l A_0/I^l .
 \end{gathered}
\end{equation}
A test point $a\colon A_0\to S$ is \emph{near $B$} if
$a(I)\subseteq\operatorname{nil}(S)$, equivalently $a(I^r)=0$ for some
$r$; it gives a continuous point of $A$, with $S$ discrete.

Lift all coordinates of $P_X,R_X$ to polynomials
in the $t_i$. For $a$ near $B$ evaluate them
at $a(t)$ and use the original pointwise $G_X$
via the induced map to $\operatorname{Spec} B$
on closed points. This gives a display $X_*(a(t))$.
In fact the residue determinants are units since
they do not vanish at closed points, the slope
relation is required only at those points, and lifting
the coordinates of $H$ used above gives the
required integral matrix. Finally put
\[
                     X_a=X_*(a(t))[a(z)] .
\]
This construction is compatible with change
of test algebra. Define $a\sim b$ by gauge
equivalence of $X_a,X_b$.

\begin{lemma}\label{lem:latleaf}
If $a\sim b$, then $a\equiv b$ modulo $\operatorname{nil}(S)$. For every
$a$ near $B$ and $v\in\operatorname{nil}(S)^e$ there is a unique $b\sim a$
with $b(t)=a(t)+v$, compatibly with change of test algebra. If $a\sim b$
factor through $B$, then $a(t_i)^{Q_0}=b(t_i)^{Q_0}$ for all $i$.
\end{lemma}

\begin{proof}
On closed points the lifts in the chosen family
are injective modulo $\Gamma$, so equality of the
lattices implies equality of the parameters there.
Use the Nullstellensatz. With the indicated new $t$
the display $X_*(a(t)+v)$ reduces to the same
display as $X_a$ modulo the nilradical. By
Theorem~\ref{thm:latmove} the shift $b(z)$ and
gauge are unique, since over the reduction the
identity is the only possible gauge. This proves
also the change of algebra assertion. The last
statement is Proposition~\ref{prop:latradicial}.
\end{proof}

Say that a display $Y$ lies over $U$
if every closed point gives a lattice orbit in $U$.
A local presentation of $Y$ consists of $a$
near $B$, a locally constant $\gamma\in\Gamma$
and a gauge $h$ with
\begin{equation}\label{eq:latpresent}
                              Y=\gamma\cdot h\cdot X_a .
\end{equation}
Locally constant group elements act separately on
the clopen pieces.

\begin{proposition}\label{prop:latpresent}
Each display over $U$ with test algebra $S$ has
such a presentation after a finite free faithfully
flat extension of $S$ which is bijective on closed
points. Any two presentations of the same display,
over a common test algebra, have the same $\gamma$
and their parameters are equivalent.
\end{proposition}

\begin{proof}
\proofstep{Regularity on closed points}
First the map from the closed points of $S$ to
$U(k)$ pulls regular functions back into
$\cO^{\rm perf}$ on the reduction. Indeed on
a standard chart of $Q$, the coordinate ratios
are ratios of $s^\natural$ by the common correction
and weight. Their denominator is nonzero on the
corresponding open, by Proposition~\ref{prop:latweight}.
The same argument works on principal subopens by
division and then on the whole open by gluing.
This also proves continuity on closed points.
The same power assertion holds for the coordinates
$\tau_i$ on the finite root cover.

\proofstep{Adjoining roots}
If a $p^j$-th root of each of finitely
many elements $s_i\in S$ is needed we use
\[
                S[u_1,\ldots,u_l]/(u_i^{p^j}-s_i:1\le i\le l) .
\]
Here the polynomial ring has one variable for
each index, and the monomials with all exponents
below $p^j$ give a free basis containing $1$.
The map is therefore faithfully flat and induces
a bijection on closed points by perfectness of $k$.
Using lifts from the reduction and a common power,
we may now choose $a(t_i)$ with the prescribed
closed values of $\tau_i$. Set $a(z)=0$. This
gives a point near $B$ by the Nullstellensatz.

\proofstep{The element $\gamma$}
At every closed point exactly one $\gamma$ carries
the pair of $X_a$ to the pair of $Y$. There are
only finitely many possibilities. Each family
meets finitely many pieces by
Lemma~\ref{c13:lem-bounds}. If $C_{\gamma D}$ meets
$C_E$ for lattices in those two lists, then
$\pi E\subseteq\gamma D\subseteq\pi^{-1}E$,
which gives finitely many possibilities for
$\gamma D$ and hence for $\gamma$ by \eqref{eq:latsmall}.
For each fixed $\gamma$ equality of the lattices
is closed on closed points, by integrality of
the two transition matrices for bases of equal
levels and Lemma~\ref{lem:latdigits}. Thus the
choice is locally constant. This finite clopen
partition extends to the spectrum, by taking
closures and using the Nullstellensatz to detect
disjointness and covering. Work on each part and
replace $Y$ by $\gamma^{-1}Y$.

\proofstep{The gauge over the reduction}
Write $H_Y,H_a$ for integral matrices representing
$\pi^N G_Y,\pi^N G_{X_a}$ with the same $N$.
Over the reduction we must realize
\[
         h_0=G_Y^{-1}G_{X_a}
             =\frac{\operatorname{adj}(H_Y)H_a}{\det H_Y}.
\]
At each point this belongs to $P_0(k)$ by the
closed classification, so the numerator and
denominator have valuation at least $nN$, with
equality for the denominator. As in the proof
of Theorem~\ref{thm:latdisplays} we can divide
both by $\pi^{nN}$ after adjoining $p^{nN}$-th
roots.
For this step adjoin roots of a finite list
of algebra generators of the current test algebra,
using the free construction above, and only then
pass to the reduction. All its old elements have
roots there, so this handles every coordinate at once.
The normalized denominator and the determinant
of $h_0$ are units by their closed point residues.
The resulting $h_0$ is parahoric on this reduction
by checking its forbidden block on closed points. Use
Lemma~\ref{c13:lem-second} to obtain the gauge there.

\proofstep{Lifting and uniqueness}
Now Theorem~\ref{thm:latmove} lifts that gauge
allowing a shift with nilpotent entries, which
gives precisely the free choice of $a(z)$.
One can choose the same exponent and number of
adjoined variables on all the clopen parts by
increasing them or appending roots of zero.
This proves existence. For two presentations the
two points of $\operatorname{Spec}B$ agree at all
closed points by injectivity on orbits, so the
lifts are equal there. The group elements agree by
freeness on pairs. Cancelling them gives the claimed
equivalence.
\end{proof}

\section{The formal ring of invariant functions}
\label{sec:latinv}

\sectionopening{In this section, we construct the ring $C$ of functions
invariant under the equivalence of Lemma~\ref{lem:latleaf} and prove the
needed assertions about the quotient: invariant parameters
$\rho_i\equiv t_i^l$ exist (Lemma~\ref{c13:lem-rho}), $C$ is Noetherian and
complete with $B^l\subseteq C/J\subseteq B$ (Theorem~\ref{thm:latinv}),
and $C$ has a $p$-basis near each closed point
(Proposition~\ref{prop:latpbasis}). The proof works for any equivalence
relation with the properties of Lemma~\ref{lem:latleaf}; its uniform
exponent is used only for pairs of maps factoring through $B$, while the
target test algebra may have arbitrarily deep nilpotents. The rings $C$
are the charts of Section~\ref{sec:latcharts}.}

Use \eqref{eq:latthick}, identify $I$ with $IA$, and write $a*v$ for the
point equivalent to $a$ with $t$ shifted by $v$, as in
Lemma~\ref{lem:latleaf}.

Put
\[
       C=\{g\in A: a(g)=b(g)\text{ whenever }a\sim b\},
                        \qquad J=I\cap C .
\]
All test points in this section are near $B$.
No finite generation for $C$ is assumed.
We record the completion facts used below.
For a Noetherian ring and an ideal, the completion
is Noetherian and complete, has the original
quotients by ideal powers, and finite modules over
the complete ring are themselves complete, by
\cite[Lemmas 10.97.1, 10.97.4 and 10.97.5]{Stacks}.
This applies to polynomial rings over $k$ and
finite type algebras by \cite[Lemma 10.31.1]{Stacks}.
In particular every ideal in the complete ring
is closed by applying the module statement to
the quotient.

\begin{lemma}\label{c13:lem-detect}
Every rule assigning to each test point $a$ an element of its test
algebra, natural under maps of test algebras, is $a\mapsto a(g)$ for a
unique $g\in A$. The same holds with additional nilpotent parameters $v$
and $A[[v]]$ in place of $A$. In particular
\[
                a\longmapsto a*v,\qquad
                (a*v)*w=a*(v+w)
\]
is given by formal power series.
\end{lemma}

\begin{proof}
Evaluate on the projections $A\to A_0/I^r$, and use compatibility and
factorization of each test point through one of them. For $A[[v]]$ use
also truncations in $v$. The identity follows by uniqueness.
\end{proof}

\subsection{Extending functions along the equivalence classes}\label{c13:extend}

\sectionopening{In this subsection, we prove that $p$-powers descend along
a finite map with nilpotent diagonal differences
(Lemma~\ref{lem:latpowerext}), and apply this to the move $\theta$ of the
universal point of $B$ to obtain $g_i\in A$ with $\theta(g_i)=\tau_i^l$
(Lemma~\ref{c13:lem-theta}).}

\begin{lemma}\label{lem:latpowerext}
Let $R\to D$ be a finite map of Noetherian rings
of characteristic $p$ such that
$x\otimes1-1\otimes x$ is nilpotent in
$D\otimes_R D$ for every $x\in D$. Then some
common $p$-power of all elements of $D$ belongs
to the image of $R$.
\end{lemma}

\begin{proof}
\proofstep{Reductions}
We use Noetherian induction, proving the assertion
for all such finite algebras over each quotient
of $R$ assuming it over all its proper quotients.
Write $R$ again for the current quotient. The zero
case is immediate. We can work with $D_{\rm red}$
since its kernel of reduction in $D$ has bounded
nilpotence exponent. If $R$ does not inject into
$D_{\rm red}$ apply induction to its image. Thus
assume $R\subset D$ both reduced.

\proofstep{A minimal prime}
Choose a minimal prime $\mathfrak p$ of $R$.
The localization $R_{\mathfrak p}$ is a field,
being reduced with a single prime. Over this
field some common $p$-power $l$ of a finite list
of generators of $D$ has equal images in the
two factors of the tensor square, by nilpotence
of the differences. Such elements of $D_{\mathfrak p}$
lie in $R_{\mathfrak p}$, by applying to one
tensor factor a linear functional taking $1$
to $1$. Set $D'=R[D^l]$, the algebra generated
by the $l$-th powers. It is a finite $R$-module
and $D'/R$ vanishes at $\mathfrak p$. The ideal
\[
                     K=\{r\in R:rD'\subseteq R\}
\]
therefore contains some element outside $\mathfrak p$.
It is also an ideal of $D'$.

\proofstep{Induction}
The difference condition holds for $D'$ over
$R$. Indeed the map
$D\otimes_R D\to D'\otimes_R D'$ sending
$x\otimes y$ to $x^l\otimes y^l$ is well defined,
so it holds for the generators, hence for their
algebra by reducing the tensor square modulo
its nilradical. It passes to $D'/K$ over $R/K$.
By induction some common $p$-power of $D'$ lies
in $R+K=R$. This proves the assertion for $D$.
\end{proof}

Moving the universal point of $B$ by $u=(u_1,\ldots,u_e)$, using
truncations in $u$, gives
\[
             \theta:A\longrightarrow D=B[[u]],
                 \qquad \theta(t_i)=\tau_i+u_i.
\]

\begin{lemma}\label{c13:lem-theta}
$u_i^{Q_0}\in\theta(I)D\subseteq(u)$, so $\theta(I)D$ and $(u)$ define the
same topology. The map $\theta$ is finite: the monomials $u^\nu$,
$0\le\nu_i<Q_0$, generate $D$ as an $A$-module. There are a $p$-power $l$
and elements $g_i\in A$ with
\begin{equation}\label{eq:latprotolift}
                         \theta(g_i)=\tau_i^l .
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{The topology}
In $D/(\theta(I)D+(u)^r)$ the original and moved points are equivalent and
factor through $B$, so $u_i^{Q_0}=0$ there by Lemma~\ref{lem:latleaf}.
Letting $r\to\infty$ gives $u_i^{Q_0}\in\theta(I)D$, since $D$ is a
Noetherian completion. The inclusion $\theta(I)D\subseteq(u)$ is immediate.

\proofstep{Finiteness}
Modulo $\theta(I)D$ the monomials $u^\nu$, $\nu_i<Q_0$, suffice, since
$\tau_i=\theta(t_i)-u_i$. They suffice without reduction. After lifting
a linear combination from the quotient, the error
lies in $\theta(I)D$. Apply the same step
to its coefficients in an expression using
generators of $I$, and iterate. The corrections
to the coefficients of the fixed list of monomials
lie successively in $I^j$, so they converge in $A$,
and the errors tend to zero in $D$.

\proofstep{The elements $g_i$}
The ring $(D\otimes_A D)/I^r(D\otimes_A D)$ is a test algebra by
finiteness, and both copies of $u_i$ are nilpotent in it since
$u_i^{Q_0}\in\theta(I)D$. The two original points of $B$ are equivalent
since their moves coincide. Hence their $\tau_i$, and by
$\tau_i+u_i=\theta(t_i)$ also the $u_i$, differ by elements killed by
$Q_0$-th powering. This holds in $D\otimes_AD$ itself by separatedness of
the finite module. Since the $u_i$ generate $D$ as an $A$-algebra,
Lemma~\ref{lem:latpowerext} gives $l$ and the $g_i$.
\end{proof}

Hereafter $l$ denotes this fixed power.

\subsection{Obtaining exact invariants}\label{c13:exact}

\sectionopening{In this subsection, we construct invariant elements
$\rho_i\in C$ with $\rho_i\equiv t_i^l\pmod I$ by a contraction argument
(Lemma~\ref{c13:lem-rho}), using the elements $g_i$ of
Lemma~\ref{c13:lem-theta}.}

For $a\colon A\to S$ put $v=a(t)$ and $N=a(I)S$, a nilpotent ideal. For an
$e$-tuple $c\equiv v^l$ modulo the nilradical (tuples are powered
entrywise) form the free algebra
\[
                     S_c=S[Y]/(Y_i^l-c_i)_i ,
\]
in which $Y-v$ is nilpotent entrywise. Let $F_i(a,c)$ be the constant
coefficient, in the basis $Y^\alpha$, $0\le\alpha_j<l$, of the value of
$g_i$ at the point $a*(Y-v)$, which moves the parameter to $Y$. It depends
only on the class of $a$ and on $c$, since the equivalent point with
prescribed $t=Y$ is unique, and it commutes with all changes of test
algebra.

\begin{lemma}\label{c13:lem-rho}
The equation $c=F(a,c)$ has a unique solution. It is natural in $a$ and
invariant under equivalence, and it defines elements $\rho_i\in C$ with
\[
                        \rho_i\equiv t_i^l\pmod I .
\]
\end{lemma}

\begin{proof}
Expand
\[
               (a*u)(g_i)=\sum_\nu b_{i,\nu}u^\nu
                                \quad\text{in }S[[u]].
\]
Modulo $N$ this equals $v_i^l$ by
\eqref{eq:latprotolift}. Since $(Y-v)^l=c-v^l$,
we have the finite expression
\begin{equation}\label{eq:latcontract}
 F_i(a,c)=
    \sum_{\beta\ge0,\ 0\le\alpha_j<l}
       b_{i,l\beta+\alpha}\,(c-v^l)^\beta(-v)^\alpha ,
\end{equation}
since $(Y-v)^\alpha$ has degree $<l$ in each variable. All terms with
$\beta\ne0$ have coefficient in $N$. Thus $F(a,c)\equiv v^l$ modulo $N$,
and if $c-c'$ has entries in an ideal $K$, then $F(a,c)-F(a,c')$ has
entries in $NK$. Since $N$ is nilpotent, iteration starting at $v^l$
reaches a fixed point after finitely many steps, and the case $K=S$ gives
uniqueness. By uniqueness the fixed point is natural and invariant under
equivalence, so by Lemma~\ref{c13:lem-detect} it defines elements
$\rho_i\in C$, and $\rho_i\equiv t_i^l\pmod I$.
\end{proof}

\subsection{A finite free algebra over the invariant ring}\label{c13:free}

\sectionopening{In this subsection, we construct a surjection $\Phi$ from
$A$ onto the finite free $C$-algebra $C'$ with kernel \eqref{eq:latker}
(Lemma~\ref{c13:lem-slice}), and deduce the structure of $C$
(Theorem~\ref{thm:latinv}) and its compatibility with completed
localization (Lemma~\ref{c13:lem-loc}).}

Put $L=pl$ and
\begin{equation}\label{eq:latslice}
             C'=C[Y]/(Y_i^L-\rho_i^p)_i ;
\end{equation}
the extra factor $p$ preserves first-order variations of the $z$
coordinates.

\begin{lemma}\label{c13:lem-slice}
There is a surjection $\Phi\colon A\to C'$ with $\Phi(t_i)=Y_i$ and
$\Phi|_C$ the inclusion, and
\begin{equation}\label{eq:latker}
                \ker\Phi=(t_i^L-\rho_i^p)_i=:K_0.
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{Construction}
For each test point $a$, move to $t=Y$ over
$S[Y]/(Y_i^L-a(\rho_i)^p)_i$. This is allowed
because each $Y_i-a(t_i)$ is nilpotent there.
For $g\in A$ the coefficients of its value at
the moved point in the free monomial basis are
natural invariant functions of $a$, since both
the prescribed powers and the moved point are
unchanged under equivalence. Take these as the
coefficients of $\Phi(g)$. The ring identities
hold since they hold after each evaluation, and
evaluations detect the coefficients separately.
The assertions on $t_i$ and $C$ follow immediately,
so $\Phi$ is onto.

\proofstep{The kernel}
$\Phi(K_0)=0$, and modulo $K_0+I^j$ we may specialize $Y$ to $t$, where
the move is the identity. Hence
$\ker\Phi\subseteq\bigcap_j(K_0+I^j)=K_0$ by closedness.
\end{proof}

\begin{theorem}\label{thm:latinv}
The ring $C$ is Noetherian, complete and separated
for $J$, and $C/J$ is a reduced finite type
$k$-algebra contained in $B$ and containing $B^l$.
Every map $C\to S$ to a test algebra carrying
$J$ into the nilradical is induced by a test
point of $A$ after a finite free extension.
Two test points induce the same map on $C$
if and only if they are equivalent.
\end{theorem}

\begin{proof}
\proofstep{Noetherian and complete}
By \eqref{eq:latker}, $C'$ is Noetherian and
complete for $\Phi(I)$. Since it is finite free
over $C$ with a basis including $1$, contraction
of any extended ideal recovers that ideal. This
gives the ascending chain condition in $C$.
We have $K_0\subseteq I$, so $\Phi(I)\cap C=J$.
Now every $L$-th power in $C'$ belongs to $C$
by \eqref{eq:latslice}. Thus
\[
                      JC'\subseteq\Phi(I)
                                \subseteq\sqrt{JC'} .
\]
The topologies are equivalent by finite generation,
and $C$ is $J$-adically complete and separated
by taking the summand indexed by $1$.

\proofstep{The quotient $C/J$}
Reduction of $\rho_i$ shows $B^l\subseteq C/J\subseteq B$.
The ring $B$ is finite over the Noetherian finite
type algebra $B^l$, since $k$ is perfect and
monomials in the generators of exponents below
$l$ suffice. Thus $C/J$ is finite over $B^l$ as
well. The same inclusions show that
$\operatorname{Spec}B\to\operatorname{Spec}(C/J)$
is a homeomorphism, by the prime description
after \eqref{eq:digitbasis}.

\proofstep{Maps to test algebras}
Given $\psi:C\to S$ as stated, take the finite
free extension $S'=S\otimes_C C'$ using $\psi$,
and compose $\Phi$ with the map to $S'$. The
inclusion $\Phi(I)\subseteq\sqrt{JC'}$ ensures
this is a test point and it induces $\psi$ after
base change. If $a,b$ induce the same $\psi$,
then $b(t)-a(t)$ consists of nilpotents by the
congruences for $\rho$. Over $S'$ both points
move to this one composition with $\Phi$, by
the definition of its coefficients.
The point $a*(b(t)-a(t))$ therefore equals
$b$ over $S'$ by uniqueness with the prescribed
$t$. The equality descends by injectivity of
$S\to S'$. This proves equivalence, and the
converse is the definition of $C$.
\end{proof}

The construction commutes with completion after a principal localization.

\begin{lemma}\label{c13:lem-loc}
Let $s\in C$, and let $A_s^\wedge,C_s^\wedge$ be the completions of
$A_s,C_s$ in $I,J$. Then $C_s^\wedge\to A_s^\wedge$ is injective, and its
image consists of the $g\in A_s^\wedge$ invariant on the principal open
$\{s\ne0\}$.
\end{lemma}

\begin{proof}
The continuous map
$C_s^\wedge\to A_s^\wedge$ is injective since the
composite with the induced map
\[
            A_s^\wedge\longrightarrow
                   C_s^\wedge[Y]/(Y_i^L-\rho_i^p)_i
\]
is the free inclusion. Here the target is the
completion of $C'_s$ for either of the equivalent
topologies. For $g\in A_s^\wedge$ the image still
computes the same moved values by continuity,
since evaluations in a fixed test algebra kill
a power of $I$. If $g$ is invariant on this
principal open, the constant coefficient of its
image evaluates to $a(g)$ at every test point
there. Indeed the moved point is equivalent to
the original one, and the condition that $s$
be a unit is preserved. Evaluating on all truncated
localized rings proves that $g$ comes from
$C_s^\wedge$. Conversely that subring consists
of invariants by continuity.
\end{proof}

\subsection{Invariant differentials and a basis for Frobenius}\label{c13:diff}

\sectionopening{In this subsection, we construct invariant elements $g_i$
with prescribed $z$-derivatives and prove that $(t,g)$ gives a $p$-basis
\eqref{eq:chartbasis} of the completed localized invariant ring
(Proposition~\ref{prop:latpbasis}), as required by the derivation criterion
of Section~\ref{sec:algebraize}.}

At a closed point of $\operatorname{Spec} B$,
differentiate in the $z$ directions with $t$
fixed. For $g\in A$ denote this row by $\partial_z g$.
This is evaluation on the dual numbers in the
indicated directions.

\begin{proposition}\label{prop:latpbasis}
At every closed point there are $g_1,\ldots,g_d\in C$ with
$\partial_zg_i=e_i^{\mathsf T}$ at that point. On any principal
open in $C/J$ where their $z$-Jacobian has no
zeros over $B$, these elements give a $p$-basis
as in \eqref{eq:chartbasis} of the completed
localized invariant ring.
\end{proposition}

\begin{proof}
\proofstep{The elements $g_i$}
Write $\Phi(z_i)=\sum_\alpha c_{i,\alpha} Y^\alpha$
and let $t^0$ be the value of $t$ at the chosen
point. Put
\[
                     g_i=\sum_\alpha c_{i,\alpha}(t^0)^\alpha .
\]
On the specified dual number points we may set
$Y=t^0$, since $t$ is fixed and the right sides
$\rho_i^p$ in the root equations have no
infinitesimal part. The move is then the identity.
Thus $g_i$ has the same value and indicated
derivatives as $z_i$ there.

\proofstep{The $p$-basis $(t,z)$}
Work on a principal open as stated and keep
the notation $A,C$ for the completed localized
rings. The condition that the determinant be
nonzero is open in $\operatorname{Spec}(C/J)$
by the homeomorphism in Theorem~\ref{thm:latinv},
since reduction of each formal derivative on
$B$ is regular. The variables $t,z$ form a
$p$-basis for $A$. Indeed they do so for the
polynomial algebra by perfectness of $k$.
Localization keeps the assertion by clearing
denominators by $p$-th powers, and the localization
element may be replaced by a polynomial congruent
to it modulo $I$ before completion, since these
give the same localizations modulo each $I^j$.
On the direct sum of the monomial summands,
completion of the coefficient rings gives exactly
the $I$-adic completion of the full ring.
Indeed the expansion bijection takes tuples in
$(I^j)^{\oplus p^{e+d}}$ onto $(I^j)^{[p]}=(I^{[p]})^j$,
where the brackets indicate the ideal generated
by the $p$-th powers. These ideals are cofinal
with the $I$-adic filtration. This proves the
assertion by cofinality, including uniqueness
of the coefficients before powering.

\proofstep{The $p$-basis $(t,g)$}
The $p$-monomials in $(t,g)$ likewise form a
basis over $A^p$. To check the change of basis
matrix it suffices to reduce modulo each maximal
ideal of $A^p$. Frobenius identifies $A$ with
$A^p$ by the uniqueness just proved. All maximal
ideals of $A$ contain $I$ by the geometric series,
so correspond to closed points on the chosen
open, with residue $k$. At such a point,
extending the corresponding maximal ideal of
$A^p$ gives the quotient of $A$ in which the
translated variables $t-t^0,z$ have vanishing
$p$-th powers. More precisely this quotient is
the truncated polynomial ring on those variables
modulo their $p$-th powers. The variables generate
there by the old basis, and the dimensions agree,
both $p^{e+d}$. The translated $t,g$ have
invertible linear part by the Jacobian assumption.
They generate this truncated algebra by induction
on powers of its nilpotent maximal ideal, so the
new monomials give a basis by the same dimension
count.

\proofstep{Coefficients of invariants}
If $x\in C$, expand in $A$ as
\[
                  x=\sum_{\alpha,\beta}a_{\alpha\beta}^p
                                         t^\alpha g^\beta
\]
with exponents below $p$. Move the universal point
by formal parameters $u$. Under the resulting map
$A\to A[[u]]$ each $g_i$ and $x$ stay fixed and
$t$ goes to $t+u$. Comparing coefficients of $u_j$
shows that
\[
         \sum_{\alpha_j>0,\,\beta}
                \alpha_j a_{\alpha\beta}^p
                            t^{\alpha-e_j} g^\beta=0.
\]
Here $e_j$ is the $j$-th coordinate vector.
The new basis forces all terms with
$\alpha\ne0$ to vanish. Comparing the remaining
expression before and after the formal move
shows that every $a_{0\beta}$ is invariant.
Indeed in each coefficient of $u^{p\nu}$ we
use independence of the $g^\beta$ over $A^p$
and injectivity of Frobenius on $A$.
Every equivalent point $b$ is a move of $a$
by $b(t)-a(t)$ by Lemma~\ref{lem:latleaf}.
Thus all $a_{0\beta}$ belong to $C$ by
Lemma~\ref{c13:lem-loc}. This gives precisely \eqref{eq:chartbasis}
and proves uniqueness as well.
\end{proof}

\section{The formal charts and their differential line}
\label{sec:latcharts}

\sectionopening{In this section, we pass from the affine presentations of
Sections~\ref{sec:latrigid} and~\ref{sec:latinv} to an intrinsic system of
rings $\mathcal C_j$ on the space of the projective quotient $Q$, before
choosing the thickening by the ordered equations: the formal neighborhood
with the ideal of its reduced support (Lemmas~\ref{lem:latdesc}
and~\ref{c13:lem-schemes}), the line $\mathcal L=\mathcal C_1$ and its
differential identification (Lemma~\ref{c13:lem-jac}), and a finite
morphism $Y\to\mathbf P^m$ (Theorem~\ref{thm:latcharts}). The ordered
equations follow in Sections~\ref{sec:latrecurrence}
and~\ref{sec:latideal}.}

\subsection{Functions on displays}\label{c13:functions}

\sectionopening{In this subsection, we define the graded sheaf of rules
$\mathcal C_j$ on displays (Lemma~\ref{c13:lem-sheaf}), identify it on $U$
with the invariant rings of Section~\ref{sec:latinv}
(Lemma~\ref{lem:latdesc}), and obtain the schemes
$(Q,\mathcal C_0/\mathcal J^i)$ (Lemma~\ref{c13:lem-schemes}).}

On an open $V\subseteq Q$ let $\mathcal C_j(V)$,
$j\in\Z$, consist of the following rules. Assign
to each display $Y$ over a test algebra $S$ lying
over $V$ a value $g(Y)\in S$, naturally for maps
of test algebras, with the transformation laws
\begin{equation}\label{eq:dislaw}
        g(\gamma Y)=g(Y),\qquad g(h\cdot Y)=\chi(h)^j g(Y)
                    \quad(\gamma\in\Gamma).
\end{equation}
Addition and multiplication are defined by evaluation.

\begin{lemma}\label{c13:lem-sheaf}
$\bigoplus_{j\in\Z}\mathcal C_j$ is a graded sheaf of algebras on $Q$, and
\eqref{eq:dislaw} holds also for locally constant $\gamma$.
\end{lemma}

\begin{proof}
The map on closed points of any
display is continuous by the coordinate ratio
argument of Proposition~\ref{prop:latpresent}. The
inverse images of an open cover therefore correspond
to opens covering $\operatorname{Spec} S$. Here
opens of a finite type $k$-scheme are detected by
their closed points by the Nullstellensatz, since
each nonempty locally closed set contains such
a point. Cover the spectrum by principal opens
inside these inverse images. Evaluations there
agree on common localizations by naturality and
glue as regular functions. Uniqueness gives
naturality and the laws on the glued values.
It also allows locally constant $\gamma$ in
\eqref{eq:dislaw}.
\end{proof}

\begin{lemma}\label{lem:latdesc}
On $U$ as in Section~\ref{sec:latrigid},
$\mathcal C_0(U)=C$, and the ideal of rules
vanishing on closed points is $J$. For $s\in C$,
on the open where it is nonzero the ring is
$C_s^\wedge$, with vanishing ideal $JC_s^\wedge$.
\end{lemma}

\begin{proof}
\proofstep{The ring $\mathcal C_0(U)$}
Evaluation on $X_a$ gives a natural rule on
the points of $A$, invariant under $\sim$,
hence an element of $C$. Conversely for $g\in C$
and any display $Y$ over $U$ take a presentation
\eqref{eq:latpresent} after a finite free extension
$S\to T$ as in Proposition~\ref{prop:latpresent}.
The proposed value $a(g)\in T$ has equal images
in $T\otimes_S T$ by comparing the two presentations
there. It comes from a unique element of $S$. In
fact the extension has an $S$-linear map $T\to S$
taking $1$ to $1$, by its displayed free basis,
and applying this map on one factor proves the
assertion. Comparing over tensor products gives
independence of the presentation. The same argument
under base change gives naturality and invariance.
Closed point vanishing is membership in $J$, since $B$
is reduced and evaluations on it give all the
representatives.

\proofstep{Principal opens}
On the open indicated by $s$, use the same
presentations with $a(s)$ a unit. This is exactly
the condition on the closed points of the displayed
family. These parameters are precisely the test
points for the completed localization, and the
same argument identifies the rules with the
invariants there, which are $C_s^\wedge$ by
Lemma~\ref{c13:lem-loc}. Its quotient by $J$ is the
localization of $C/J$, hence reduced, identifying
the vanishing ideal as stated.
\end{proof}

Let $\mathcal J\subseteq\mathcal C_0$ be the ideal of rules vanishing at
closed points.

\begin{lemma}\label{c13:lem-schemes}
The ringed spaces $(Q,\mathcal C_0/\mathcal J^i)$ are compatible schemes,
equal to $\operatorname{Spec}(C/J^i)$ on each $U$, and the reduced scheme
$Y=(Q,\mathcal C_0/\mathcal J)$ is of finite type over $k$.
\end{lemma}

\begin{proof}
On each $U$ the space is identified
with $\operatorname{Spec}(C/J)$ via the two
homeomorphisms from $\operatorname{Spec}B$.
These identifications agree with closed point
evaluation. On the principal basis the rings are
completed localizations, and on a principal
localization $(C_s^\wedge)/J^i=(C/J^i)_s$. Its kernel
is generated by products of $i$ elements of $J$.
Thus after sheafification these are precisely the
asserted sheaf quotients, giving $\operatorname{Spec}
(C/J^i)$ on $U$. The scheme $Y$ is of finite type over $k$ by
Theorem~\ref{thm:latinv} and the finite cover.
\end{proof}

\subsection{Jacobian}\label{c13:jac}

\sectionopening{In this subsection, we define the Jacobian
\eqref{eq:displayjac} of $d$ rules and prove that $\mathcal L=\mathcal C_1$
is a line with $\mathcal C_j=\mathcal L^j$, identified with the top
differentials (Lemma~\ref{c13:lem-jac}); this gives the differential
hypothesis of Section~\ref{sec:algebraize} with $\tau=1$.}

For $g\in\mathcal C_0(V)$ and display $X$ over
$S$ define the row $\nabla_X g$ by the rule
\[
       g\big(X[\epsilon\xi]\big)=g(X)+
                   \epsilon(\nabla_X g)\xi
                \qquad\text{over } S[\epsilon]/(\epsilon^2).
\]
Here $\xi$ lists the $d$ entries of a column and
a row in a fixed order. Linearity follows by
using $d$ variables $\epsilon_i$ with all products
zero, then mapping $\epsilon_i\mapsto \epsilon\xi_i$.

\begin{lemma}\label{c13:lem-jac}
\textup{(a)} The row $\nabla_Xg$ commutes with base change, satisfies the
product rule, is unchanged by $\Gamma$, and
\[
                      (\nabla_{h\cdot X}g)\rho(h)=\nabla_X g.
\]
Consequently
\begin{equation}\label{eq:displayjac}
      \mathcal D(g_1,\ldots,g_d)(X)=
        \det\begin{pmatrix}
            \nabla_Xg_1\\[-2pt]\vdots\\[-2pt]\nabla_Xg_d
            \end{pmatrix}
                   \qquad\text{belongs to }\mathcal C_1(V),
\end{equation}
and $\mathcal D$ is a compatible alternating $d$-fold derivation; at a closed point
represented by $X_a$ its values are the Jacobians of
Proposition~\ref{prop:latpbasis}.

\textup{(b)} $\mathcal L=\mathcal C_1$ is a line over the formal rings,
$\mathcal C_j=\mathcal L^j$ for all $j\in\Z$, the chart rings have a
$p$-basis of length $d$, and \eqref{eq:displayjac} identifies the top
differential line with $\mathcal L$; the exponent in
Section~\ref{sec:algebraize} is $\tau=1$.
\end{lemma}

\begin{proof}
\proofstep{Part (a)}
The transformation law under gauges is Theorem~\ref{thm:latmove}. For a
closed point represented by $X_a$, the shift in \eqref{eq:displayjac} is
the dual-number variation of $z$ with $t$ fixed, since $a(z)=0$.

\proofstep{Part (b)}
Choose the $g_i$ of Proposition~\ref{prop:latpbasis} and shrink
to a principal neighborhood on which the determinant
does not vanish on closed points. Then
$\mathcal D(g_1,\ldots,g_d)$ has unit value on
every display there, by evaluation at all closed
points and \eqref{eq:dislaw}. Its reciprocal
belongs to $\mathcal C_{-1}$. Multiplication and
division by it show that $\mathcal L=\mathcal C_1$
is a line over the formal rings and
$\mathcal C_j=\mathcal L^j$ for $j\in\Z$. By the same proposition
the chart rings have a $p$-basis of length $d$
on this cover. The top differential line is
identified with $\mathcal L$ via
\eqref{eq:displayjac}, by the derivation criterion
of Section~\ref{sec:algebraize}, with exponent $\tau=1$.
\end{proof}

A local section $\omega=\mathcal D(g_1,\ldots,g_d)$ of $\mathcal L$ with
unit values is called a \emph{Jacobian generator} of $\mathcal L$.

\subsection{The finite morphism on the reduced scheme}\label{c13:finite}

\sectionopening{In this subsection, we collect the properties of the
charts and construct the finite morphism $Y\to\mathbf P^m$ by
Proposition~\ref{prop:comparelat} (Theorem~\ref{thm:latcharts}).}

\begin{theorem}\label{thm:latcharts}
For $n=m+1$, $m\ge2$, $q=p^f$, $f\ge2$, and
$\Gamma$ as in Section~\ref{sec:latlabels},
the schemes just constructed give a compatible
system with reduced support $Y$, whose closed
points are the lattice orbits and whose interval
images are closed. For $H_0=\mathcal L|_Y$ there
are $m+1$ sections of a common positive power
defining a finite morphism $Y\to\mathbf P^m$.
The completed charts are Noetherian, have a
$p$-basis of length $2m$ on the indicated cover,
and have the differential identification with
$\mathcal L$.
\end{theorem}

\begin{proof}
\proofstep{The second criterion}
By Lemmas~\ref{c13:lem-schemes} and~\ref{c13:lem-jac} it remains to check
the morphism. Use
Proposition~\ref{prop:comparelat} with its second
criterion and $w=q d_0$, where $d_0$ is the degree
in Theorem~\ref{thm:latquotient}. The reduced
chart rings $C/J$ between $B^l$ and
$B=\cO(U)^{1/p^b}$, for the chart exponents
$l,b$, immediately give the second condition
on functions by taking $p^b$-th powers. The same
holds on the smaller principal affines, since
a denominator also has such a power.

\proofstep{Fibre coordinates}
At each closed point choose a display representing
it. Use evaluation at that display for the fibre
coordinate of $H_0$, which is a trivialization
by the nonvanishing Jacobian on a neighborhood.
For the coordinates on $Q$ use the values
$s^\natural$ for its chosen homogeneous coordinate
sections $s$. These differ from their values in
the display markings by the same nonzero factor,
so give the required fibre coordinates of its
hyperplane line.

\proofstep{The forward condition}
On a chart with a Jacobian generator $\omega$ of
$\mathcal L$, consider
\[
                           s^\natural(X)/\omega(X)^w .
\]
It is independent of the representing display
at a closed point by Proposition~\ref{prop:latweight}
and the classification of closed displays.
Evaluating on the displayed family over $B$
shows that some $p$-power belongs to $B$ on
this chart by the same proposition and
invertibility of $\omega$. After a further
$l$-th power this belongs to the reduced chart
ring $C/J$, again allowing localization.
Thus for a common $p$-power $P$ for finitely
many generators and coordinates we obtain sections
in the respective trivializations $\omega^{wP}$ on $Y$.
On overlaps they agree at closed points since
in the chosen fibre coordinates their values
are $(s^\natural)^P$. They agree as sections
by reducedness. This is the forward condition
of Proposition~\ref{prop:comparelat}, which
proves the theorem.
\end{proof}

It remains to give $m$ triangular equations of
positive weights with radical $\mathcal J$ (Sections~\ref{sec:latrecurrence}
and~\ref{sec:latideal}).
The ideal of closed point vanishing alone does
not supply the regular sequence hypothesis of
Section~\ref{sec:algebraize}.

\section{Equations from two semilinear recurrences}
\label{sec:latrecurrence}

\sectionopening{In this section, we construct the ordered equations $t_j$
on the charts of Theorem~\ref{thm:latcharts}
(Proposition~\ref{prop:lattriangular}) from two semilinear recurrences
$\ell_a,h_b$ \eqref{eq:latrec}. The products $\ell_ah_b$ have the character
required for positive weights (Lemma~\ref{lem:latreturns}), and vanishing
of the $h_b$ alone gives, in Section~\ref{sec:latideal}, a bounded integral
matrix satisfying the slope equation (Lemma~\ref{lem:latfixed}).}

\subsection{The two sequences}\label{c13:seq}

\sectionopening{In this subsection, we define the returns $\ell_a,h_b$
\eqref{eq:latrec} of a display and their transformation under gauges
(Lemma~\ref{lem:latreturns}).}

Write $\lambda_0(x)=x^p$, $\lambda_1(x)=x^{q/p}$
and $\sigma(x)=x^q$ on the test algebra $S$,
and use the same notation entrywise. For a matrix
$N$ over $S$ let
\[
            F_N(v)=N\sigma(v),\qquad
            r_a(N)=(F_N^{a+1}e_0)_0\quad(a\ge0).
\]
Write $O=\operatorname{diag}(0,1,\ldots,1)$ and
$M^{-\mathsf T}=(M^{-1})^{\mathsf T}$. Associate
to a display $X=(P,R,G)$ the data
\begin{equation}\label{eq:latrec}
 \begin{aligned}
       N&=\bar P O\lambda_0(\bar R),&
       \ell_a&=r_a(N),\\
       N'&=\bar R^{-\mathsf T}O\lambda_1(\bar P^{-\mathsf T}),&
       h_b&=r_b(N').
 \end{aligned}
\end{equation}
The scalars $\ell_a,h_b\in S$ are the returns of $X$.
Use $g=(g_0,g_1)$ for gauge elements in this section,
with corner entries $\alpha_i$ and residue determinants
$D_i$ as in \eqref{eq:lattangent}.

\begin{lemma}\label{lem:latreturns}
Writing $d_i=q^{i+1}-1$, one has
\begin{align*}
       \ell_a(gX)&\equiv\alpha_1^{-d_a}\ell_a(X)
                              &&\pmod{(\ell_i(X):i<a)},\\
          h_b(gX)&\equiv\alpha_0^{d_b}h_b(X)
                              &&\pmod{(h_i(X):i<b)} .
\end{align*}
Both sequences commute with change of test algebra
and are unchanged by rational translations of $G$.
\end{lemma}

\begin{proof}
\proofstep{A conjugation formula}
Consider $N\mapsto L N J$ where the first row of
$L$ is $\alpha e_0^{\mathsf T}$, $J e_0=\beta e_0$
and $J\sigma(L)$ acts as the identity on the
hyperplane with zeroth coordinate zero after
projection by $O$. Assume the first $a$ returns
of $N$ vanish, working modulo their ideal.
Put $x_i=F_N^i e_0$. For $1\le i\le a+1$ one has
\[
        F_{L N J}^i e_0=
                  L\left(\sigma^{i-1}(\beta)x_i+
                              \sum_{1\le t<i}c_t x_t\right)
\]
with coefficients depending on $i$. This is clear
for $i=1$. For each further step all the $x_t$
already present, including $x_i$, have first
coordinate zero. Thus $J\sigma(L)$ changes the
Frobenius transform of the expression inside the
parentheses by a multiple of $e_0$, contributing
only a multiple of $x_1$ after applying $N$.
Taking zeroth coordinates
gives the factor $\alpha\sigma^a(\beta)$.

\proofstep{The outside factors}
By the block formulas for $\Phi_0,\Phi_1$ we have
\[
 \overline{\Phi_0(g_0)}^{-1} O\lambda_0(\bar g_0)=O,\qquad
 \overline{\Phi_1(g_1)}^{\mathsf T}
                         O\lambda_1(\bar g_1^{-\mathsf T})=O .
\]
Thus for $N$ the two outside factors are
$L=\bar g_1$ and
$J=\lambda_0(\overline{\Phi_1(g_1)}^{-1})$.
These are respectively block lower and block
upper triangular, with diagonal blocks of $J$
inverse to those of $\sigma(L)$. Hence the
conditions hold with $\alpha=\alpha_1$ and
$\beta=\alpha_1^{-q}$. For $N'$ they are
$L=\bar g_0^{-\mathsf T}$ and
$J=\lambda_1(\overline{\Phi_0(g_0)}^{\mathsf T})$,
with the same block conditions and
$\alpha=\alpha_0^{-1}$, $\beta=\alpha_0^q$.
The stated factors follow. The two functoriality
assertions follow directly from \eqref{eq:latrec}.
\end{proof}

\subsection{An orthogonality bound}\label{c13:orth}

\sectionopening{In this subsection, we prove that the first nonzero return
of one sequence and the number of vanishing initial returns of the other
have sum $<m$ (Lemma~\ref{lem:latorthogonal}), and deduce a uniform
nilpotence of the $h_b$ (Corollary~\ref{c13:cor-uniform}).}

\begin{lemma}\label{lem:latorthogonal}
Over $k$, for any invertible residue matrices in
\eqref{eq:latrec}, suppose $\ell_a$ is the first
nonzero return and $h_j=0$ for $0\le j<b$.
Then $a+b<m$. The same assertion holds with the
two sequences interchanged.
\end{lemma}

\begin{proof}
\proofstep{Independence of the $x_i$}
Use the semilinear maps
\[
     A=\bar P\lambda_0,\qquad B=\bar R\lambda_1,\qquad
     A^\vee=\bar P^{-\mathsf T}\lambda_0,\qquad
     B^\vee=\bar R^{-\mathsf T}\lambda_1.
\]
These maps are bijective, and
$(A^\vee v)\cdot(Aw)=\lambda_0(v\cdot w)$ for
the ordinary bilinear pairing, with the analogous
identity for $B$. Write
\[
       x_i=(A O B)^i e_0,\qquad
       y_j=(B^\vee O A^\vee)^j e_0,\qquad
       v_j=A^\vee y_j.
\]
Then $x_1,\ldots,x_{a+1}$ are independent.
Given a relation with last nonzero coefficient
at $x_i$, apply $(A O B)^{a+1-i}$ and take
zeroth coordinates. Only the last term survives
since all earlier returns vanish.

\proofstep{Orthogonality}
For $0\le i\le a$ and $0\le j\le b$ we have
$v_j\cdot x_{i+1}=0$. Indeed
\[
          v_j\cdot x_{i+1}
                     =\lambda_0(y_j\cdot O B x_i).
\]
This vanishes for $j=0$. Otherwise $O y_j=y_j$
and substitution for $y_j$ gives
$\sigma(v_{j-1}\cdot O x_i)$. This is zero for
$i=0$, and otherwise $O x_i=x_i$, so induction
proves the assertion.

\proofstep{Independence of the $v_j$}
The vectors $v_0,\ldots,v_b$ are independent.
If not, take a relation ending at the least
possible index $r$. Since $v_0\ne0$ one has
$r>0$. Applying $(A^\vee)^{-1}$ and taking the
zeroth coordinate shows that the coefficient
at $v_0$ vanishes. Apply $(B^\vee)^{-1}$ to the
remaining relation on the $y_j$, $j\ge1$. It
gives a combination of $v_0,\ldots,v_{r-1}$
with last coefficient nonzero lying in $\ker O$.
This combination pairs to zero with $x_{a+1}$,
whose zeroth coordinate is nonzero. As $\ker O=k e_0$
the combination vanishes, contradicting minimality.
The orthogonal spaces thus have dimensions at
least $a+1,b+1$, so $a+b+2\le n=m+1$.
Interchange $A,B$ with $B^\vee,A^\vee$ and
$\lambda_0$ with $\lambda_1$ for the other assertion.
\end{proof}

\begin{corollary}\label{c13:cor-uniform}
There is a $p$-power $Q$ depending only on $m,p,q$ such that, for every
$k$-algebra $S$ and invertible residue matrices in \eqref{eq:latrec} over
$S$,
\[
  \ell_ah_b=0\ \ (a+b<m)\quad\Longrightarrow\quad h_b^{Q}=0\ \ (b\ge0).
\]
\end{corollary}

\begin{proof}
Over $k$ a first nonzero return
in one sequence would force a return in the other
with sum of indices $<m$ by the lemma. For example
if $h_b$ is the first nonzero return, the vanishing
products give $\ell_i=0$ for $i<\max(0,m-b)$,
so the lemma would force $b+\max(0,m-b)<m$,
which is impossible. Apply this over
$k$ to the universal pair of invertible matrices
with the product relations imposed. In this
finite type coordinate ring every $h_b$ belongs
to the nilradical by the Nullstellensatz, and
the nilradical is nilpotent. Specialization gives
the uniform assertion for all $b$, without a
bound on the index.
\end{proof}

\subsection{Closed points and the inverse slope}\label{c13:closed}

\sectionopening{In this subsection, we define the move $w\mapsto w^+$ on
rows and its effect on returns (Lemma~\ref{c13:lem-next}), and prove that
all $h_i$ vanish at closed points (Lemma~\ref{lem:latclosedh}).}

Define
\[
                   B_*=\phi_1(P^{-1})D R^{-1},
                   \qquad B_*\,\Delta=\pi D.
\]
For a row $w$ over $W_0(S)$ with $\bar w_0=0$ put
\begin{equation}\label{eq:latnext}
       w^+=\big(\phi_1\delta_0(w_0),\
                              \sigma(w_*)\big) B_* ,
\end{equation}
and $r_i(w)=(F_{N'}^i\bar w^{\mathsf T})_0$, so $r_0(w)=\bar w_0$.

\begin{lemma}\label{c13:lem-next}
$w^+\Delta=\pi\sigma(w)$, and
\begin{equation}\label{eq:latnextrec}
             r_i(w^+)=r_{i+1}(w)
                    +\overline{\phi_1\delta_0(w_0)}^{\,q^i}h_i .
\end{equation}
\end{lemma}

\begin{proof}
The first identity follows from \eqref{eq:digdivide}. For the second,
$\bar B_*^{\mathsf T}=N'$, and the reduction of the row multiplying $B_*$
is $\sigma(\bar w)$ plus the correction in position $0$; use
semilinearity.
\end{proof}

\begin{lemma}\label{lem:latclosedh}
At every closed point of a display, all $h_i$
vanish.
\end{lemma}

\begin{proof}
Work over $k$. For an integral row $w$ with
$\bar w_0=0$, \eqref{eq:latslope} gives
\[
                          w^+ G^{-1}=\sigma(w G^{-1}).
\]
For nonzero $w$ let $\nu(w)$ be the minimum valuation of the entries of
$wG^{-1}$. Then
\[
  \nu(w^+)=\nu(w),\qquad \nu(\pi w)=\nu(w)+1,\qquad
  \sup\{\nu(w):\bar w_0\ne0\}<\infty,
\]
the last by writing $w=(wG^{-1})G$ with $G$ fixed.

Suppose $h_b$ is the first nonzero return.
Starting at any integral row with $\bar w_0\ne0$,
for instance $e_0^{\mathsf T}$, form $(\pi w)^+$.
By \eqref{eq:latnextrec} its $r_b$ is nonzero,
since $\phi_1\delta_0(\pi w_0)=\sigma(w_0)$ over
$k$. While the zeroth residue is zero we may
apply the move again, reducing the positive
index of a known nonzero $r_i$ by one since
$h_{i-1}=0$ for $i\le b$. After at most $b$ moves
we reach a row $w'$ with $\bar w'_0\ne0$ and
$\nu(w')=\nu(w)+1$. Repetition contradicts the
upper bound.
\end{proof}

\subsection{Positive weights and triangular changes}\label{c13:weights}

\sectionopening{In this subsection, we define the equations $t_j$ and
weights $w_{j+1}$ \eqref{eq:lathasse}, and prove their triangular
transformation law \eqref{eq:lattriangle} and that their vanishing makes
all $h_b$ nilpotent of bounded order (Proposition~\ref{prop:lattriangular}).}

Choose
\begin{equation}\label{eq:latweights}
 \begin{gathered}
      c=(q^m)!,\qquad \kappa=(q-1)c,\qquad \eta=n\kappa,\qquad
      s_i=\eta/(q^{i+1}-1)\quad(0\le i<m),\\
      u_X=(\det\bar P)^{q/p-1}(\det\bar R)^{1-p}.
 \end{gathered}
\end{equation}
Each $s_i$ is a positive integer, since $q^{i+1}-1\le q^m$ divides
$(q^m)!$. The block formulas, taking residue determinants, give
$u_{gX}=(D_1/D_0)^{q-1}u_X$ since
\[
   \det\bar P\mapsto D_1 D_0^{-p}\det\bar P,\qquad
   \det\bar R\mapsto D_0 D_1^{-q/p}\det\bar R .
\]
For $0\le j<m$ put
\begin{equation}\label{eq:lathasse}
 \begin{gathered}
       M_j(X)=u_X^c
                  \sum_{a+b=j}\ell_a^{s_a}h_b^{s_b},
       \qquad Q_j=p^{\eta j},\\
       t_j(X)=M_j(X)^{Q_j},\qquad
                     w_{j+1}=\kappa Q_j .
 \end{gathered}
\end{equation}
Use $Q_m=p^{\eta m}$ as well.

\begin{proposition}\label{prop:lattriangular}
All $t_j$ vanish at closed points. They are natural
in the test algebra and invariant under the rational
translations. For every gauge,
\begin{equation}\label{eq:lattriangle}
        t_j(gX)-\chi(g)^{w_{j+1}}t_j(X)
                              \in (t_i(X):i<j) .
\end{equation}
If all $t_j$ vanish in $S$, then for a single
$p$-power $Q_*$ depending only on $m,p,q$ we
have $h_b^{Q_*}=0$ for every $b\ge0$.
\end{proposition}

\begin{proof}
\proofstep{Transformation of $M_j$}
The first assertions follow from
Lemmas~\ref{lem:latclosedh} and~\ref{lem:latreturns}.
Let $K_j$ be the ideal generated
by all $\ell_a h_b$ with $a+b<j$. For $a+b=j$
Lemma~\ref{lem:latreturns} gives
\[
     \ell_a(gX)^{s_a}h_b(gX)^{s_b}
            \equiv(\alpha_0/\alpha_1)^\eta
                      \ell_a^{s_a}h_b^{s_b}\pmod{K_j}.
\]
Indeed in every error term at least one index
has decreased and neither has increased, with
both types of factors present. Including the
unit $u_X^c$ gives
\[
                  M_j(gX)\equiv\chi(g)^\kappa M_j(X)
                                                        \pmod{K_j}.
\]
\proofstep{Powers of $\ell_ah_b$}
For the same indices we have
\[
               \ell_a h_b M_j(X)
                   \equiv u_X^c \ell_a^{s_a+1}h_b^{s_b+1}
                                                         \pmod{K_j}.
\]
Each other summand has a lower index on one
side, giving a generator of $K_j$ when paired
with the opposite outside factor. Since
$s_a+1,s_b+1\le\eta+1\le p^\eta$ and $u_X$
is a unit, this proves
\[
                     (\ell_a h_b)^{p^\eta}\in K_j+(M_j(X)).
\]
Thus by induction $K_j^{[Q_j]}\subseteq(t_i(X):i<j)$
for $0\le j\le m$, where the brackets mean the
ideal generated by the indicated powers.
\proofstep{Conclusion}
Raising the congruence for $M_j$ to $Q_j$
gives \eqref{eq:lattriangle}. If all $t_j$ vanish,
pass to $S/\ker(x\mapsto x^{Q_m})$. There $K_m=0$,
so Corollary~\ref{c13:cor-uniform} applies. Multiplying
its exponent by $Q_m$ proves the last claim.
\end{proof}

\section{The ideal of definition}
\label{sec:latideal}

\sectionopening{In this section, we descend the equations
\eqref{eq:lathasse} to a sheaf of ideals $\mathcal I$ with
$\sqrt{\mathcal I}=\mathcal J$ (Propositions~\ref{c13:prop-descend}
and~\ref{c13:prop-radical}) and deduce the projective model by the
algebraization of Section~\ref{sec:algebraize}
(Theorem~\ref{thm:latgeometry}). Vanishing of \eqref{eq:lathasse} at closed
points gives only $\sqrt{\mathcal I}\subseteq\mathcal J$; the reverse
inclusion needs a uniform estimate on test algebras
(Corollary~\ref{cor:latuniform}). An exact matrix identity in the
determinant calculation keeps the loss in the power of $\pi$ to one
(Lemma~\ref{lem:latfixed}).}

\subsection{An exact slope equation}\label{c13:exactslope}

\sectionopening{In this subsection, we define integral and exact
representatives \eqref{eq:latexact} and show that if all $h_i$ vanish, an
integral representative at height $N$ gives an exact one at height $N+1$
(Lemma~\ref{lem:latfixed}), using Lemma~\ref{c13:lem-next}.}

Say that a display over $S$ has an integral
representative at height $N\ge0$ if $\pi^N G$
on closed points is the evaluation of a matrix
$H$ over $W_0(S)$. Call the representative exact
if, in addition, one has over $W_0(S)$
\begin{equation}\label{eq:latexact}
            \pi\sigma(H)=H\Delta(P,R),\qquad
            \det H=\pi^{nN}u,\quad u\in W_0(S)^* .
\end{equation}
Conversely invertible $P,R$ and any $H$ with
\eqref{eq:latexact} define a display, by using
$\pi^{-N}H$ at closed points. The gauge action
takes $H$ to $H g_0^{-1}$, preserving exactness
by the slope transformation.

\begin{lemma}\label{lem:latfixed}
If $h_i=0$ in $S$ for every $i\ge0$, an integral
representative at height $N$ yields an exact
representative at height $N+1$.
\end{lemma}

\begin{proof}
\proofstep{Stable rows}
Call a row stable when all the $r_i(w)$ of
\eqref{eq:latnextrec} are zero. The move
\eqref{eq:latnext} is defined on stable rows
and preserves them by that recurrence. Start
with $K=\pi H$, whose rows are stable, and iterate
the move on its rows. At every step the matrix
still represents $\pi^{N+1}G$ at closed points,
by $w^+G^{-1}=\sigma(wG^{-1})$ there.

\proofstep{Stationarity}
These matrices become stationary. The first two
agree coordinatewise after a common $p^r$-th
power since all differences vanish on closed points
and the nilradical of $S$ is nilpotent. If two
consecutive matrices agree after $p^r$-th powering
of their coordinates, $r\ge1$, the corresponding
next pair agrees after $p^{r-1}$-th powering.
Indeed every coordinate of the row before
multiplication by $B_*$ enters raised at least to
$p^{f-1}$ by \eqref{eq:latnext}. For the first
position the coordinate $j$ there is the old
coordinate $j+1$ raised to $p^{f-1}$, and in the
other positions the power is $q$. Multiplication
by the fixed matrix uses polynomial operations
on coordinates. This proves the claim since
$f\ge2$.

\proofstep{The determinant}
Again denote the stationary matrix by $K$, and
write $A$ for its rows after the first operation
in \eqref{eq:latnext}, before multiplying by
$B_*$. Then
\[
               K=A B_*,\qquad \sigma(K)=A D .
\]
Thus $K\Delta=\pi\sigma(K)$ and
\[
             \det K=\det(\phi_1(P^{-1}))\det(R^{-1})
                                                \sigma(\det K).
\]
In particular $\det K$ is associated to
$\sigma^j(\det K)$ for every $j$, by a unit
factor obtained without cancelling $\pi$.
Its valuation on closed points is $c=n(N+1)$.
For $j$ large, the first $c$ coordinates of
$\sigma^j(\det K)$ vanish, since the original
ones are nilpotent. Taking $fj\ge c$ also,
the remaining coordinates are all $p^c$-th
powers. Thus the determinant is $\pi^c$ times
a unit by \eqref{eq:digshift}, checking the leading
residue of the quotient at closed points.
This proves exactness.
\end{proof}

\subsection{Uniform reduction at a fixed height}\label{c13:uniform}

\sectionopening{In this subsection, we show by a finite type construction,
which avoids an unbounded choice of Frobenius exponents as the test algebra
varies, that a display with an exact representative of height $N$ becomes
gauge equivalent to a pullback from a reduced algebra after a map whose
kernel is killed by a $p$-power $L_N$ (Proposition~\ref{prop:latfinite}),
and deduce the uniform bound of Corollary~\ref{cor:latuniform}.}

For $r\ge0$ denote by
$S_{[r]}$ the same ring with $k$ acting through
the $p^r$-power map on $k$. Then
$F_r:S\to S_{[r]}$, $x\mapsto x^{p^r}$, is a
$k$-map, the target is again of finite type, and
the induced maps on both coefficient rings raise
every coordinate to $p^r$.

\begin{proposition}\label{prop:latfinite}
Fix $N$. For each display $X$ over $S$ with an
exact representative of height $N$ there are test
algebras and maps
\[
                    S\xrightarrow{\ a\ }S'
                               \xleftarrow{\ b\ } T
\]
such that $T$ is reduced and the display over
$S'$ induced from $X$ is gauge equivalent to a
pullback from $T$. There is one $p$-power $L_N$
independent of $X,S$ such that $x^{L_N}=0$ for
every $x\in\ker a$.
\end{proposition}

\begin{proof}
\proofstep{Truncation of $H$}
Put $c=nN$ in \eqref{eq:latexact}. Truncate the
matrix $H$ to $H_0$ with only the coordinates
of indices $0,\ldots,c$ retained. Adjoin
$p^c$-th roots of algebra generators of $S$ by
the finite free construction of
Proposition~\ref{prop:latpresent}, retaining
nilpotents. In this extension, which we now
use in place of $S$, one has
\[
                            H-H_0=\pi^c M,\qquad \bar M=0 .
\]
Indeed the difference has first $c+1$ coordinates
zero, so \eqref{eq:digshift} allows the choice
$M_0=0$ entrywise for its zeroth coordinate and
successive roots for the higher coordinates.
Here every element of the original algebra
is a polynomial in the chosen generators, and
the coefficients in $k$ have $p^c$-th roots.

\proofstep{Normalization}
With $u$ as in \eqref{eq:latexact}, the matrix
\[
          A=1-u^{-1}\operatorname{adj}(H)M
\]
reduces to the identity and satisfies $HA=H_0$.
Apply the gauge with
\[
       g_0=A^{-1},\qquad V=P\Phi_0(A),\qquad
                           g_1=[\bar V]V^{-1},
\]
where the brackets here mean entrywise multiplicative
lifts. Both gauges reduce to the identity. This
replaces $H$ by $H_0$ and $P$ by a matrix of
multiplicative lifts. Henceforth
use $H,P,R,u$ for the new data, with $u$ adjusted
by the unit determinant of $A$.

\proofstep{Recovering $u$ and $R$}
Put $r=c+2$. Using only $H,P$, form
\begin{equation}\label{eq:latrecover}
    V_*=\operatorname{adj}(H)\big(\pi\sigma(H)\big)
                                D'\phi_1(P)^{-1}D
                        =\pi^{c+2}uR.
\end{equation}
The equality follows by \eqref{eq:latexact}
and $DD'=D'D=\pi\operatorname{Id}$. In the ring
with the new coefficient field action we can
recover the transported $u,R$ without any division
by $\pi$ via
\begin{equation}\label{eq:latrecoverdig}
       (u')_i=\big((\det H)_{c+i}\big)^{p^2},\qquad
       (V')_i=(V_*)_{r+i},\qquad
                      R'=(u')^{-1} V' .
\end{equation}
Here subscripts indicate coordinates, entrywise
for matrices. These are exactly $F_r(u),F_r(uR)$
and $F_r(R)$ by \eqref{eq:digshift}.

\proofstep{A universal algebra}
Start with independent variables
over $k$ for the $c+1$ coordinates of each entry
of $H$ and the residue entries of $P$, invert
$\det\bar P$ and form the left side of
\eqref{eq:latrecover} over this ring. Invert
also $(\det H)_c$ and the determinant of the
matrix $(V_*)_r$. This localization is allowed
for all normalized data by the right sides
of \eqref{eq:latexact} and \eqref{eq:latrecover}.
Call the resulting ring $A_*$.
In $(A_*)_{[r]}$ take $H'=F_r(H), P'=F_r(P)$
and the sequences of \eqref{eq:latrecoverdig}.
All required inverses exist by the unit criterion.
Impose every coordinate of the two identities
\eqref{eq:latexact} for $H',P',R',u'$ at height
$N$. Even though there are infinitely many
identities, their quotient ring $A'$ is a
finite type $k$-algebra. The residue determinants
ensure these data define a display over $A'$.
For normalized data the map $A_*\to S$
induces a map on the twisted rings factoring
through $A'$ by the coordinate computation. Its
display is exactly the one induced by $F_r$,
including the pointwise marking by $G=\pi^{-N}H$
on closed points, with the new $H$.

\proofstep{The reduced algebra $T$}
Take $e$ such that the $p^e$-power map kills
the nilradical of $A'$. Composing any specialization
$A'\to S_{[r]}$ with $F_e$ then factors through
$T=A'_{\rm red}$. Use $S'=S_{[r+e]}$ in the
notation after the free extension. The map from
the original test algebra is the composite of
the injective free extension and $F_{r+e}$.
Thus $L_N=p^{r+e}$ works, where $e$ depends
only on the fixed universal algebra. The initial
gauge also pulls back, as required.
\end{proof}

\begin{corollary}\label{cor:latuniform}
Fix a chart as in Section~\ref{sec:latrigid}.
For test parameters $a$ near $B$ suppose all
the $t_j(X_a)$ vanish in $S$. Then there is a
$p$-power $L_*$, independent of $S,a$, with
$g(X_a)^{L_*}=0$ for all $g\in J$ and all such $a$.
\end{corollary}

\begin{proof}
All $X_a$ have integral representatives of one
fixed height $N$ by the construction after
\eqref{eq:latthick}, because the shifts do not
change $G$. Pass to the quotient by
$\ker(x\mapsto x^{Q_*})$ using
Proposition~\ref{prop:lattriangular}. Now $h_b=0$
for all $b\ge0$, so
Lemma~\ref{lem:latfixed} and
Proposition~\ref{prop:latfinite} give a map to
a test algebra $S'$ over which the display is
gauge equivalent to the pullback of a display
over a reduced algebra $T$. The kernel of the
map from $S$ is killed by powering with
$L_*=Q_* L_{N+1}$. The same holds on a principal
open of this chart.

To evaluate $g\in J$ over $S'$, the reduced
family over $T$ need only be used on the open
where its points lie over the chart. Indeed every
closed point of $S'$ maps into this open by the
gauge equality, and its preimage is the full
spectrum by the Nullstellensatz. Work on principal
affines there. The value of $g$ on the reduced
display is zero since it vanishes on closed
points and the localized rings are reduced.
The value after pullback therefore vanishes over
$S'$ by naturality and gauge invariance. The
kernel bound gives the assertion.
\end{proof}

\subsection{Descending the equations}\label{c13:descend}

\sectionopening{In this subsection, we descend the equations $t_j$ to
elements $f_j\in J$ (Proposition~\ref{c13:prop-descend}), glue them to a
sheaf of ideals $\mathcal I$, and prove \eqref{eq:latdefining}
(Proposition~\ref{c13:prop-radical}), using Theorem~\ref{thm:latinv} and
Corollary~\ref{cor:latuniform}.}

Work in one of the affine charts on which $\mathcal L$ has a Jacobian
generator $\omega$. Write $C,J$ also for the completed ring and its ideal
on a smaller principal open.

\begin{proposition}\label{c13:prop-descend}
There are $f_0,\ldots,f_{m-1}\in J$ such that for every display $X$ over
the chart
\begin{equation}\label{eq:latdescendeq}
       t_j(X)\equiv\omega(X)^{w_{j+1}} f_j(X)
                                \pmod{(t_i(X):i<j)} ,
\end{equation}
where $f_j(X)$ is the evaluation of Lemma~\ref{lem:latdesc}.
\end{proposition}

The formulation with all test algebras is needed for the descent of the
radical.

\begin{proof}
\proofstep{The rule on test maps}
Assume $f_i$, $i<j$, have been obtained and write
$K=(f_i:i<j)\subseteq J$. On every display their values generate the same
ideal as the $t_i$, $i<j$, since $\omega$ has unit values, by induction.
Consider first only
test maps $\psi:C\to S$ with $\psi(K)=0$ and
$\psi(J)$ nilpotent. Over the finite free extension
$S'=S\otimes_C C'$ of Theorem~\ref{thm:latinv}
choose the indicated point $a$ of $A$ above
$\psi$, using completed localizations if required.
On a principal localization the same construction
applies by completing $\Phi$ and its finite free
target, or by restricting the construction on
the original chart to points where the denominator
is a unit. We have $t_i(X_a)=0$ for $i<j$.
Consequently
\[
                    t_j(X_a)\,\omega(X_a)^{-w_{j+1}}
\]
is independent of the point over the given map
to $S'$ by \eqref{eq:lattriangle} and the
equivalence assertion of Theorem~\ref{thm:latinv}.
Its two images in $S'\otimes_S S'$ agree for
the same reason. The free basis argument in
Lemma~\ref{lem:latdesc} gives a unique element
of $S$ natural in $\psi$. By another comparison
it agrees with the indicated expression when
the display already has the form $X_a$ over
$S$. Hence it gives the same expression on
every display inducing $\psi$, by
Proposition~\ref{prop:latpresent} and invariance
under translation.

\proofstep{The element $f_j$}
Apply this rule to the projections to
$C/(K+J^r)$ for $r\ge1$. These are test algebras,
since $C/J$ is of finite type and the successive
quotients of $J$-powers are finite over $C/J$.
Indeed one can lift algebra generators and append
a finite list of generators for the nilpotent
ideal, expanding coefficients recursively until
the ideal power is zero. By completeness the
compatible values give an element of $C/K$,
and evaluation on every $\psi$ recovers the
rule by factorization. It vanishes modulo $J$
by closed point vanishing of $t_j$ and reducedness.
Take a lift $f_j\in J$. For an arbitrary display
reduce its test algebra modulo the earlier values.
We have just proved equality there, giving
\eqref{eq:latdescendeq}. This proves the induction.
\end{proof}

\begin{proposition}\label{c13:prop-radical}
On overlaps, the sections $f_j\omega^{w_{j+1}}$ of $\mathcal L^{w_{j+1}}$
obtained with different generators $\omega$ differ by members of the ideal
of the earlier equations. The resulting sheaf of ideals $\mathcal I$,
locally generated by the $m$ equations, satisfies
\begin{equation}\label{eq:latdefining}
                           \sqrt{\mathcal I}=\mathcal J .
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{Overlaps}
On any smaller principal affine of the first chart in the overlap, divide
by the same local generator. On test displays killing the earlier
equations the two functions agree by
\eqref{eq:latdescendeq}. Every test map killing
the previous ideal is realized after a free
extension as above. Evaluation on the truncated
quotients and using closedness of the ideal
proves the assertion there. Induction shows
that the earlier ideals themselves agree on
overlaps.

\proofstep{The radical}
On a chart use $K=(f_0,\ldots,f_{m-1})$. Apply
Corollary~\ref{cor:latuniform} to the parameter
over the free extension of $C/(K+J^r)$, whose
equations all vanish by \eqref{eq:latdescendeq}.
It follows by injectivity into the extension that
\[
                   g^{L_*}\in K+J^r
                             \qquad(g\in J,\ r\ge1).
\]
The exponent is the same for every $r$. Hence
$g^{L_*}\in K$, since $K$ is closed. As $K\subseteq J$
and $J$ is radical, this proves \eqref{eq:latdefining}.
\end{proof}

Thus the two ideals define the same topology
locally by Noetherianity. In particular we may
take the successive quotients by $\mathcal I^j$
as the defining system of schemes, with the same
completion on the charts. These quotients are
locally of finite type by the same argument as
for $C/(K+J^r)$.

\subsection{Application of algebraization}\label{c13:alg}

\sectionopening{In this subsection, we apply
Proposition~\ref{prop:reducedmodel} and Theorem~\ref{thm:algebraize} to the
charts of Theorem~\ref{thm:latcharts} and the ideal $\mathcal I$ of
Proposition~\ref{c13:prop-radical}, obtaining the projective model $X$
(Theorem~\ref{thm:latgeometry}) used in Section~\ref{sec:latembed}.}

\begin{theorem}\label{thm:latgeometry}
Let $m\ge2$, $n=m+1$, and take a nonarchimedean
local field $F$ with residue field of size $q=p^f$,
$f\ge2$. Let $\Gamma$ be a subgroup of $\SL_n(F)$
with finitely many orbits of rational lattices at each level
and with \eqref{eq:latsmall}. Over
$k=\overline{\mathbf F}_q$ there is an integral
projective scheme $X$ of dimension $2m$ with
a nonempty connected closed subscheme $Z_1$
of pure dimension $m$, smooth ambient scheme
along $Z_1$, and the following properties.
\begin{enumerate}
\item The closed points of the support $Z$ are
the orbits of the pairs \eqref{eq:latpair}.
Its irreducible components correspond to
$\Gamma$-orbits of the nonempty $C_B$.
There are compatible markings \eqref{eq:sheet},
and intersections of marked supports are
given by \eqref{eq:latmeet}.
\item The formal neighborhood is the system
of display charts above with its powers of
$\mathcal I$. A projective twist restricts
to a positive power of $\mathcal L$ on it.
The conormal flag \eqref{eq:rowconormal} has
the weights of \eqref{eq:lathasse}, and
\eqref{eq:nearformal} holds.
\item At any closed point represented by a
display, the infinitesimal shifts identify
$k^{2m}$ with the tangent space of $X$ there,
and changes of display act as in
\eqref{eq:lattangent}.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{The model}
Theorem~\ref{thm:latcharts} gives the hypotheses
on the charts, the differential and the reduced
finite morphism in Proposition~\ref{prop:reducedmodel}.
The support is nonempty, connected and quasi-compact
by the chart homeomorphisms and
Theorem~\ref{thm:latquotient}.
By Propositions~\ref{c13:prop-descend} and~\ref{c13:prop-radical}
the ordered equations have positive weights and
the required triangular changes, with completion
along their ideal. Its radical defines the
reduced support. The two ideals give the same
adic topology since locally a power of the
finitely generated radical lies in the ideal.
The specified thickenings use powers of the
ideal of the ordered equations. Apply that proposition with
$r=c=m$ and $\tau=1$, and then
Theorem~\ref{thm:algebraize}. The topological
claims follow by the homeomorphisms on the charts
and Theorem~\ref{thm:latquotient}, and the marking
assertions follow from Proposition~\ref{prop:latsheets}.
In particular components here refer to their
supports. A homeomorphism does not determine
orders of intersection.

\proofstep{Tangent spaces}
An infinitesimal shift evaluates the formal ring
on the dual numbers at the given closed point.
It therefore factors through the second thickening
and gives a tangent vector of $X$. The resulting
linear map on the $2m$ shift parameters is
injective by \eqref{eq:displayjac} at an invertible
Jacobian. It is an isomorphism by smoothness and
dimension of $X$, and the gauge assertion follows
from Theorem~\ref{thm:latmove}.
\end{proof}

In particular the formal system required in
Corollary~\ref{cor:latstate} is now available
for these lattice groups. For an action of
such a group satisfying the hypotheses of
Theorem~\ref{thm:adeltests}, that corollary
gives the indicated coefficient and projection
formulas, with the stated dependence on
Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$. The remaining
intersection and charge calculations require
more than the existence of this model.

\section{The embedded components and their intersections}
\label{sec:latembed}

\sectionopening{In this section, we continue under
Theorem~\ref{thm:latgeometry} and determine the scheme intersection of two
components $Y_B,Y_{B'}$, including the case $B=B'$: each $Y_B$ is an
incidence scheme $H_{a,b}$ (Lemma~\ref{lem:latbiflag},
Proposition~\ref{prop:latdirections}), the intersection is again of this
form with excess bundle \eqref{eq:latexcess} (Theorem~\ref{thm:latexcess}),
and $\mathcal L$ restricts as in \eqref{eq:latline}
(Corollary~\ref{cor:latline}). We use the tangent coordinates of the
ambient $X$, since an inseparable change of the coordinates of
Section~\ref{sec:latquotient} would affect this calculation.}

Denote by $Y_B$ the component with support $C_B$, with its reduced
structure.

\subsection{The two incidence conditions}\label{c13:incidence}

\sectionopening{In this subsection, we define the incidence scheme
$H_{a,b}$ \eqref{eq:latbiflag} of an interval and prove that it is smooth
and irreducible of dimension $N-1$ with tangent bundle \eqref{eq:latbitan}
(Lemma~\ref{lem:latbiflag}), using Lemma~\ref{lem:latflag}.}

To avoid conflict with the diagonal matrix $D$ in
\eqref{eq:latslope}, for a nonempty interval $[A,B]$
write
\[
    V=(B/A)\otimes_{\mathbf F_q} k,\quad
    a=-\lambda(A),\quad b=\lambda(B)-1,\quad
    N=\dim V=a+b+1,\qquad s=q/p .
\]
Separate $V$ from its twist $V^{[p]}$ by raising
rational transition matrices to $p$-th powers.
The $s$-power twist of the latter is canonically
$V$, since the initial transition matrices are
over $\mathbf F_q$. Use the closed subscheme
\begin{equation}\label{eq:latbiflag}
 \begin{split}
 H_{a,b}=\{(U,W)&\in\operatorname{Gr}_{a+1}(V)
                 \times\operatorname{Gr}_a(V^{[p]}) :\\
             & W^{[s]}\subseteq U,\qquad W\subseteq U^{[p]}\}.
 \end{split}
\end{equation}
Here and below we take entrywise powers in
compatible bases. The same symbols $U,W$ denote
the tautological bundles. Put
\[
                L_0=U/W^{[s]},\qquad L_1=U^{[p]}/W .
\]

\begin{lemma}\label{lem:latbiflag}
The projective scheme $H_{a,b}$ is smooth and
irreducible of dimension $N-1$, with
\begin{equation}\label{eq:latbitan}
 T_{H_{a,b}}=\operatorname{Hom}(L_0,V/U)
               \oplus\operatorname{Hom}(W,L_1).
\end{equation}
Its closed points parametrize the interval via
the lower and upper subspaces $W^{[s]},U^{[q]}$.
\end{lemma}

\begin{proof}
\proofstep{Points and irreducibility}
The indicated map to \eqref{eq:frobflag} is a
morphism, since $W^{[s]}\subseteq U^{[q]}$
follows from the second incidence and the first
can be raised to the $q$-th power. In the other
direction send a flag $D_1\subset D_2$ to
$(D_2,D_1^{[p]})$, using the two incidences on
that flag. The composites raise the displayed
coordinates to the $q$-th power. Thus both maps
are bijective on closed points. They are closed
by projectivity and separatedness
\cite[Lemmas 29.44.5 and 29.42.7]{Stacks}.
This gives the assertion on points and
irreducibility by Lemma~\ref{lem:latflag}.

\proofstep{Smoothness}
On graph charts the two equations are the
vanishings of the maps from $W^{[s]}$ to $V/U$
and from $W$ to $V^{[p]}/U^{[p]}$.
As $p,s$ are positive powers of $p$, the two
differentials on the product of Grassmannians
are minus restriction of the motion of $U$ to
$W^{[s]}$, and projection of the motion of $W$
modulo $U^{[p]}$, respectively. They are jointly
onto, with kernel \eqref{eq:latbitan}. These
$2ab$ independent linear terms give smoothness
of dimension $(a+1)b+a(b+1)-2ab=a+b$, by the
completed coordinate argument of
Lemma~\ref{lem:latflag}.
\end{proof}

\subsection{Evaluation and integral matrices}\label{c13:eval}

\sectionopening{In this subsection, we show that displays give morphisms
to $X$ (Lemma~\ref{c13:lem-evalmap}) and construct displays $\Xi$ on the
charts of $H_{a,b}$ which glue to a morphism $H_{a,b}\to X$
(Proposition~\ref{c13:prop-Hmap}).}

\begin{lemma}\label{c13:lem-evalmap}
Every display over a test algebra $S$ determines a morphism
$\operatorname{Spec}S\to X$, natural in $S$ and invariant under gauges and
$\Gamma$. At a closed point its derivative on shifts is the identification
of Theorem~\ref{thm:latgeometry}, and over $S$ the $2m$ coordinate shifts
give a basis of sections of the pullback of $T_X$.
\end{lemma}

\begin{proof}
Take the homogeneous coordinates of a closed
embedding of $X$ by the twist in
Theorem~\ref{thm:latgeometry}. Each restricts to a
section of the same power of $\mathcal L$, hence
a rule \eqref{eq:dislaw}. Their evaluations have no
common zero since this is true at all closed points.
All homogeneous relations of $X$ vanish on these
values by restriction of the zero section and
multiplicativity of evaluation, including over
nonreduced test rings. This gives the morphism
$\operatorname{Spec}S\to X$. At a closed point the resulting derivative on
shifts is exactly the identification of
Theorem~\ref{thm:latgeometry}, since on any
coordinate open the same ratios give the
restricted functions. In a family the $2m$
coordinate shifts give regular sections of the
pullback of $T_X$ by evaluating over
$S[\epsilon]/(\epsilon^2)$. They form a basis
by the closed point assertion.
\end{proof}

First take $A=\pi B$, so $N=n$. Fix a basis $g$
of $B$ over $\cO_F$, and index its columns by
$0,1,\ldots,m$. Take a subset $I$ of the nonzero
indices with $|I|=a$, and put $J=I\cup\{0\}$.
On an affine open of \eqref{eq:latbiflag}
choose invertible basis matrices $M,N'$ with the given
column spans
\[
 \begin{array}{c|cc}
          & I&J\\ \hline
     M   & W^{[s]}&U\\
     N'  & W&U^{[p]} .
 \end{array}
\]
These matrices exist locally by completing bases
of the successive subbundles. Use $H_K$ for
the diagonal matrix equal to $1$ on $K$ and
$\pi$ on the other indices. In particular
$H_J D=H_I$, $H_I D'=\pi H_J$.

With brackets for entrywise multiplicative lifts,
put
\begin{equation}\label{eq:latfit}
 \begin{array}{ll}
    C=(N')^{-1}M^{[p]},   & E_1=M^{-1}(N')^{[s]},\\
    u=\phi_1([N'])[E_1]^{-1},&
    t=\phi_0([M])[C]^{-1}.
 \end{array}
\end{equation}
Then $C$ preserves the $J$-subspace, $E_1$ the
$I$-subspace, and $\bar u=M$, $\bar t=N'$.
The required display has the closed point formulas
\begin{equation}\label{eq:lateval}
  G=g u H_I,\qquad
  P=H_J^{-1}t^{-1}\phi_0(u)H_J,\qquad
  R=H_I^{-1}u^{-1}\phi_1(t)H_I .
\end{equation}
For the integral interpretation on the chart: for a matrix $C_*$
preserving the $K$-subspace,
let $B_K(C_*)$ be $[C_*]$ with its $K\times K^c$
block multiplied by $\pi$. Its $K^c\times K$
block is zero. For $F_*$ reducing to the identity,
let $\Psi_{r,K}(F_*)$ be $\phi_r(F_*)$ with
$K\times K^c$ block multiplied by $\pi$ and
$K^c\times K$ block given by $\delta_r$ applied
to the corresponding block of $F_*$. Use
\begin{equation}\label{eq:latlegs}
 \begin{aligned}
   P&=B_J(C)\,\Psi_{0,J}([M]^{-1}u),\\
   R&=B_I(E_1)\,\Psi_{1,I}([N']^{-1}t).
 \end{aligned}
\end{equation}

\begin{proposition}\label{c13:prop-Hmap}
On each affine chart of $H_{a,b}$, \eqref{eq:latlegs} and
$G=guH_I$ define a display $\Xi$, compatible with base change, with closed
point formulas \eqref{eq:lateval}. The induced morphisms to $X$ glue,
independently of all choices, to a morphism $H_{a,b}\to X$.
\end{proposition}

\begin{proof}
\proofstep{Integrality}
The two products reduce to block lower triangular
matrices in the respective splittings $K,K^c$,
with diagonal blocks those of $C,E_1$ respectively.
Thus they are invertible. Furthermore their entire
$K\times K^c$ blocks are multiples of $\pi$.
Over $k$, $B_K$ and $\Psi_{r,K}$ are conjugation
by $H_K^{-1}$ after lifting and applying $\phi_r$,
respectively, giving \eqref{eq:lateval}. In
particular all operations in \eqref{eq:latlegs}
commute with base change, without requiring
division by $\pi$ on the chart.

\proofstep{The slope equation and gluing}
At a closed point
\[
        G R=g\phi_1(t) H_J D,\qquad
        g\phi_1(t) H_J\phi_1(P)D=\sigma(G).
\]
This gives \eqref{eq:latslope}. The two bases
$G,g\phi_1(t)H_J$ describe the preimages of
the subspaces in Lemma~\ref{lem:latbiflag},
so $G$ has determinant valuation zero.
Clearing the fixed denominator of $g$ gives the
integrality condition on $G$. Evaluation gives a
morphism to $X$ on each chart, agreeing at closed
points on overlaps. As the charts are reduced and
$X$ separated these morphisms glue, independently
of all choices, to a morphism $H_{a,b}\to X$
(Lemma~\ref{c13:lem-evalmap}).
\end{proof}

\subsection{The ambient tangent directions}\label{c13:ambient}

\sectionopening{In this subsection, we compute the shifts of $\Xi$ in the
tangent directions of $H_{a,b}$ and prove that $H_{a,b}\to X$ is a closed
immersion onto $Y_B$ (Proposition~\ref{prop:latdirections}), using
Theorem~\ref{thm:latmove}.}

Write $\Xi$ for a display from \eqref{eq:latlegs}.
For its motion over $k[\epsilon]/(\epsilon^2)$
induced by varying $M,N'$, set
\[
       M_\epsilon=M(1+\epsilon H),\qquad
       N'_\epsilon=N'(1+\epsilon K').
\]
Since Frobenius kills $\epsilon$, $H$ preserves
the $I$-subspace and $K'$ the $J$-subspace.
In \eqref{eq:latbitan} the independent parameters
are $H_{i0}$ for $i\notin J$, and $K'_{0i}$ for
$i\in I$.

\begin{proposition}\label{prop:latdirections}
The morphism constructed above identifies
$H_{a,b}$ with $Y_B$ by a closed immersion into $X$.
Write $\epsilon(v,w)$ for the shift of $\Xi$
giving the derivative in a tangent direction. Then
\begin{equation}\label{eq:latdirections}
   v_i=-H_{i0}\ (i\notin J),\qquad
   w_i=-K'_{0i}\ (i\in I),
\end{equation}
with all other entries zero.
\end{proposition}

\begin{proof}
\proofstep{Vanishing blocks}
Denote the new matrices by $R_\epsilon,P_\epsilon$.
Over the dual numbers the blocks
\[
      (R_\epsilon-R)_{I,I^c},
                    \qquad (P_\epsilon-P)_{J,J^c}
\]
vanish in all coordinates. Indeed each is $\pi$
times a matrix in the kernel of reduction modulo
$\epsilon$ by the explicit products
\eqref{eq:latlegs}. Such a matrix is killed by
$\pi$ by \eqref{eq:digsmall}. This argument only
uses those blocks and imposes no condition on
the higher coordinates of a general varying lift.

\proofstep{The solution of \eqref{eq:latlinear}}
Apply \eqref{eq:latlinear}, writing $A_*,B_*$
for its solution in the two square-zero kernels.
Then
\[
                    (A_*)_{I,I^c}=0,\qquad
                    (B_*)_{J,J^c}=0 .
\]
For the first constant term this follows by
multiplication by $R^{-1}$, whose residue is block
lower triangular for $I,I^c$, using
\eqref{eq:digsmall}. The term $T_1(B_*)$ has the
same zero block because $N_1(B_*)$ is supported
in row $0\notin I$, and conjugation by $R$ preserves
this block condition on the kernel. The second
assertion follows in the same way from $P^{-1},P$
and support of $N_0(A_*)$ in column $0\in J$.

In fact $T_1(B_*)$ has zero column $0$.
The entries in row $0$ of $N_1(B_*)$ are
supported on $I$, whereas column $0$ of
$\bar R^{-1}$ is zero there. Similarly $T_0(A_*)$
has zero row $0$ because column $0$ of $N_0(A_*)$
is supported outside $J$ and row $0$ of $\bar P$
vanishes there. Here again multiplication on
the kernels uses only residues.

\proofstep{The shifts}
It follows that the two shifts can be read off
from the indicated column of $\bar R_\epsilon\bar R^{-1}$
and row of $\bar P_\epsilon\bar P^{-1}$, away from
the diagonal. By \eqref{eq:latlegs} their respective
$I^c$ and $J$ diagonal blocks are those of
\[
         (E_1)_\epsilon E_1^{-1}=1-\epsilon H,
                    \qquad C_\epsilon C^{-1}=1-\epsilon K' .
\]
The other entries of the column and row vanish
by block triangularity, proving \eqref{eq:latdirections}
by Theorem~\ref{thm:latmove}.

\proofstep{Closed immersion}
Thus the morphism separates tangent vectors. It
separates closed points by \eqref{eq:latunique}
and Lemma~\ref{lem:latbiflag}. After composing
with the projective embedding of $X$, the pullbacks
of the homogeneous coordinates generate the
pullback line, separate pairs of points, and have
a linear combination vanishing at the point with
nonzero derivative in any given nonzero direction.
For the last assertion take a coordinate ratio
with nonzero derivative in that direction and
subtract its value at the point times
the denominator from the numerator. Apply
\cite[Lemma 33.23.1]{Stacks} on the projective
$H_{a,b}$ over the algebraically closed $k$.
The closed immersion has reduced image with the
indicated support, giving $Y_B$.
\end{proof}

\subsection{Simultaneous bases}\label{c13:simul}

\sectionopening{In this subsection, we prove that two meeting components
intersect in $H_{a,b}$ for the interval $[A_*,B_*]$, with excess normal
bundle \eqref{eq:latexcess} (Theorem~\ref{thm:latexcess}), and compute the
restriction of $\mathcal L$ (Corollary~\ref{cor:latline}), using
Proposition~\ref{prop:latdirections} for both components in one system of
shifts.}

Now let $Y_B,Y_{B'}$ meet. Translate $B'$ by
the unique element of $\Gamma$ for which
$C_B,C_{B'}$ meet, using \eqref{eq:latunique}.
For this choice the closed points of the
intersection all come from the one interval
\[
             [A_*,B_*]=[\pi(B+B'),B\cap B'] .
\]
Use $a,b,N,V$ for this interval. Define the excess
normal bundle, once smoothness and constant rank
are established, to be
\[
         \mathcal E=T_X|_{Y_B\cap Y_{B'}}/
                         (T_{Y_B}+T_{Y_{B'}}),
\]
with restrictions understood and with the sum
taken inside the restricted tangent bundle.

\begin{theorem}\label{thm:latexcess}
The scheme intersection $Y_B\cap Y_{B'}$ is
$H_{a,b}$ for $[A_*,B_*]$. On this scheme the
excess normal bundle has the description
\begin{equation}\label{eq:latexcess}
        \mathcal E\simeq
           \operatorname{Hom}(L_0,W^{[s]})
             \oplus\operatorname{Hom}(V^{[p]}/U^{[p]},L_1).
\end{equation}
Its rank equals $a+b$. This includes the normal
bundle in the self-intersection case.
\end{theorem}

\begin{proof}
\proofstep{Diagonalization}
Diagonalize $B'$ in a basis $g$ of $B$, so its
basis is $g'=g\operatorname{diag}(\pi^{\mu_i})$.
The two inclusions $\pi B\subseteq B'$ and
$\pi B'\subseteq B$ give $\mu_i=-1,0,1$.
Write $D_-,D_0,D_+$ for the three sets of indices.
Only $D_0$ survives in $B_*/A_*$, so $|D_0|=N$
and we may place index $0$ there.

\proofstep{Common flags}
The common flags of \eqref{eq:latbiflag} embed
in those for $B$ upon adjoining the fixed subspace
on $D_-$ to both $U,W$, with zero coordinates
on $D_+$. For $B'$ interchange $D_-$ and $D_+$.
Indeed in either ambient pair of Grassmannians
these conditions amount to containing the first
fixed subspace and being contained in the sum
of that space with the common coordinates. This
is a closed subscheme isomorphic by quotient to
the smaller product, on which the incidence maps
have just the indicated smaller equations.
These two embeddings in $X$ agree on closed points
by the lattice description, hence as morphisms.

\proofstep{Common displays}
Choose $I\subseteq D_0\setminus\{0\}$
of size $a$ and basis matrices $M,N'$ for $H_{a,b}$ on these
common coordinates. Extend them by identity
matrices on all other indices. For $B$ take
$I_B=I\cup D_-$, for $B'$ take $I_{B'}=I\cup D_+$.
The displays \eqref{eq:latlegs} now agree. Indeed
$P,R$ are identical on the common block and the
identity elsewhere, and
\[
              g H_{I_B}=g' H_{I_{B'}}
\]
since the exponents are $0$ on $D_-$ and $1$
on $D_+$ on both sides. The same equality holds
with $u$ inserted before the diagonal factors
since it only varies on the common block.

\proofstep{Tangent spaces and smoothness}
In this one system of shifts,
Proposition~\ref{prop:latdirections} gives
both tangent spaces. On $D_0$ they use the same
directions \eqref{eq:latdirections}. On each
other index they use opposite choices of $v_i,w_i$.
Their intersection therefore has dimension $a+b$.
A tangent vector of the scheme intersection is
precisely a simultaneous tangent vector, by the
description in dual numbers. The closed immersion
from $H_{a,b}$ has already identified the reduction,
since the closed points coincide. Thus the local
dimension of the scheme intersection at every
closed point is $a+b$, equal to the tangent
dimension. By \cite[Lemma 10.140.3]{Stacks}
the intersection is smooth, proving the first
claim. The sum of tangent spaces has constant
rank, hence is a subbundle. Indeed on an open
minor of full rank the remaining entries after
elimination vanish by reducedness.

\proofstep{Transition functions}
In the quotient the surviving coordinates are the
column on $I$ and the row on $D_0\setminus J$,
where $J=I\cup\{0\}$. It remains to identify
their changes of basis. Fix $g,g'$ and the index
sets, change the common basis matrices from $M,N'$ to
$\widehat M,\widehat N'$, and put hats on the
resulting matrices. At any closed point compare
the two displays by the gauge taking the hatted
one to the original one. By the two bases of
Theorem~\ref{thm:latdisplays} and the isomorphism
$\phi_1$ over $k$ its entries on the common block
are
\[
     h_0=H_I^{-1}u^{-1}\widehat u H_I,\qquad
     h_1=H_J^{-1}t^{-1}\widehat t H_J ,
\]
and it is the identity off that block.
The reductions are block lower triangular
for $I,I^c$ and $J,J^c$ within $D_0$, with the
respective diagonal blocks of
$M^{-1}\widehat M,(N')^{-1}\widehat N'$. Indeed
the upper right blocks acquire a factor of $\pi$,
and the diagonal blocks are unchanged.

Consequently in \eqref{eq:lattangent}
the scalars $\alpha_0,\alpha_1$ are the transition
functions of $L_0,L_1$ from hatted to original
coordinates. The $I$ rows of the first surviving
column transform by the transition matrix of $W^{[s]}$
times $\alpha_0^{-1}$. The second surviving row
transforms on the right by the inverse transition
matrix of $V^{[p]}/U^{[p]}$, multiplied by
$\alpha_1$. No discarded coordinate contributes
to these entries, by the lower triangular shapes.
These rules hold on the overlaps since both sets
of bundle transitions are regular and the overlaps
are reduced. This proves \eqref{eq:latexcess}.
\end{proof}

\begin{corollary}\label{cor:latline}
In the setting of Theorem~\ref{thm:latexcess}
the restriction of the formal line to the intersection is
\begin{equation}\label{eq:latline}
  \mathcal L|_{H_{a,b}}\simeq
     (L_0\otimes L_1^\vee)^n
       \simeq (\det U^\vee)^{n(p-1)}
               \otimes(\det W^\vee)^{n(s-1)} .
\end{equation}
The exponent here uses the ambient $n$ even when
$N<n$.
\end{corollary}

\begin{proof}
On each chart of $H_{a,b}$ with basis matrices $M,N'$ evaluate a local
section of $\mathcal L$ on the display there and multiply
by $\nu=\det N'/\det M$. This trivializes the
restricted line. Indeed a local generator of $\mathcal L$ evaluates to
a unit, and degree-zero evaluations are pullbacks
of functions on the reduced support by agreement
on closed points of the reduced chart. In the
preceding change of basis matrices we have
$\widehat\nu/\nu=D_1/D_0$, with $D_i$ as in
\eqref{eq:lattangent}. The hatted evaluation
itself acquires the factor $\chi(h)^{-1}$.
Thus the new coordinate of the section is the
old one multiplied by $(\alpha_1/\alpha_0)^n$.
This gives the first isomorphism. Taking determinants
in the two incidences gives the second.
\end{proof}

\paperpart{The intersection matrix and the sign}\label{part:intersection}
\section{The numerical intersection matrix}
\label{sec:latnumbers}

\sectionopening{In this section, we compute the
intersection numbers \eqref{eq:lattor} of the
components of Section~\ref{sec:latembed}.
Lemma~\ref{lem:lattor} identifies \eqref{eq:lattor}
with the degree of the refined intersection,
Subsections~\ref{c14:zeros} and~\ref{c14:chern}
compute the Chern classes involved, and
Theorem~\ref{thm:latnumbers} gives the closed
formula used in Sections~\ref{sec:lathecke}
and~\ref{sec:latinterval}.}

For components $Y,Y'$ of
Section~\ref{sec:latembed} put
\begin{equation}\label{eq:lattor}
  g(Y,Y')=\sum_{j\ge0}(-1)^j
       \chi\big(X,\mathcal{T}or^{\cO_X}_j(\cO_Y,\cO_{Y'})\big).
\end{equation}
For two component sheets the entry of the
intersection matrix is $g(Y,Y')$ if the sheets
meet with the specified markings, and $0$ otherwise.
One can have $g(Y,Y')\ne0$ even if the chosen
lifts are disjoint.

\subsection{The two interpretations of the number}
\label{c14:interp}

\sectionopening{In this subsection, we prove that
\eqref{eq:lattor} and the degree of the refined
intersection both equal $\int_Hc_d(\mathcal E)$,
with $\mathcal E$ the excess bundle of
Theorem~\ref{thm:latexcess}.}

Suppose $Y,Y'$ meet and use the notation of
Theorem~\ref{thm:latexcess}. Set $H=Y\cap Y'=H_{a,b}$,
$d=a+b$. Write $\int_H$ for degree on zero-cycles
or evaluation of a class of codimension $d$ on
$[H]$ followed by degree. All Chow calculations
use rational coefficients.

\begin{lemma}\label{lem:lattor}
Both the degree of the refined intersection
and \eqref{eq:lattor} equal
$\int_H c_d(\mathcal E)$.
\end{lemma}

\begin{proof}
\proofstep{The refined intersection}
The ambient scheme need only be smooth on an open
neighborhood of the two components. The refined
intersection is taken there, and the resulting
cycle has support on the projective $H$. The
embeddings of $Y$ in the open and $H$ in $Y'$
are regular of codimensions $m,m-d$, respectively,
by smoothness and \cite[Lemmas 10.106.3--4]{Stacks}.
The cokernel of $N_{H/Y'}\to N_{Y/X}|_H$ is
$\mathcal E$ by the tangent computation. Thus the
first assertion is the excess intersection formula
\cite[III, Corollary 5.8, p.~96]{KrInt}.

\proofstep{A local Koszul resolution}
Resolve $\cO_Y$ locally along $H$ by the Koszul
complex of a regular system of $m$ equations.
It is exact in positive degrees by induction,
each new equation being injective on the previous
quotient. On $Y'$ the equations generate the ideal
of $H$. At a closed point one can change basis
so that the first $m-d$ form a regular set of
generators there and the remaining $d$ vanish.
In fact choose a basis of the ideal
modulo the maximal ideal times the ideal from
the displayed generators. They generate by Nakayama
and are related to the regular generators by a
matrix invertible at the point. Subtract their
linear combinations from the remaining equations.

\proofstep{The Tor sheaves}
The resulting homology sheaves are
$\mathcal{T}or^{\cO_X}_j(\cO_Y,\cO_{Y'})\simeq
\bigwedge^j\mathcal E^\vee$ on $H$. To see the
identification intrinsically, restrict cycles
to $H$, where the differential is zero and the
degree-one generators identify with $N_{Y/X}^\vee|_H$.
The above local form shows that the images are
the exterior powers of the kernel of the surjection
to $N_{H/Y'}^\vee$, and that restriction is
injective on homology. Any change of the original
regular generators induces on this restriction
exactly the corresponding conormal change, so the
identifications glue. This also proves vanishing
for $j>d$ and outside $H$.

\proofstep{Riemann--Roch}
Cohomology of a sheaf pushed forward under this
closed immersion is its cohomology on $H$, as
one sees on an affine cover. Apply the
Grothendieck--Riemann--Roch theorem for $H$ over
a point \cite[\S\S6--7, especially p.~113]{BSRR}.
Here $H$ is smooth, irreducible and projective,
and we use the Chow formulation valid in positive
characteristic. If $e_1,\ldots,e_d$ are the
Chern roots of $\mathcal E$, then
\[
   \operatorname{ch}\Big(\sum_{j\ge0}(-1)^j
        \big[\textstyle\bigwedge^j\mathcal E^\vee\big]\Big)
                  =\prod_{i=1}^d(1-\exp(-e_i)).
\]
Indeed a filtration with line quotients gives
on each exterior power the filtration by products
of distinct quotients, as is seen in an adapted
basis. For the use of such filtrations after an
injective pullback, and the Chern class formulas
below, see \cite[II, Proposition 5.5, Theorem 5.6
and Corollary 5.7]{KrInt}. Thus
\[
   \prod_{i=1}^d(1-\exp(-e_i))=\prod_{i=1}^de_i
          +(\text{terms of degree}>d),
\]
and the Todd class has constant term $1$.
This proves the assertion, also when $d=0$.
\end{proof}

\subsection{A bundle whose zeros are rational flags}
\label{c14:zeros}

\sectionopening{In this subsection, we construct a
bundle $\mathcal D$ of rank $d$ on $H$ whose
section vanishes simply at the rational flags,
and compute $\int_Hc_d(\mathcal D)$ by counting
them (Lemma~\ref{c14:lem-count}). This is compared
with $c_d(\mathcal E)$ in
Subsection~\ref{c14:formula}.}

Use $T=V/U$ and set
\[
      \mathcal D=\operatorname{Hom}(W^{[q]},L_1)
                  \oplus\operatorname{Hom}(L_0,T^{[q]}) ,
        \qquad \operatorname{rk}\mathcal D=d.
\]
Let $\sigma$ be the section of $\mathcal D$ given
by the maps
\[
        W^{[q]}\hookrightarrow U^{[p]}\to U^{[p]}/W,
               \qquad U/W^{[s]}\longrightarrow V/U^{[q]} ;
\]
the first uses $W^{[s]}\subseteq U$, the second
$W\subseteq U^{[p]}$.

\newcommand{\latbin}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_q}
For $0\le j\le N$ put
\[
        \latbin{N}{j}=
                 \prod_{i=1}^j\frac{1-q^{N-j+i}}{1-q^i},
         \qquad [i]_q=\frac{1-q^i}{1-q}.
\]

\begin{lemma}\label{c14:lem-count}
\textup{(a)} $\sigma=0$ exactly at the points of
$H$ with $W=W^{[q]}$ and $U=U^{[q]}$, and every
zero of $\sigma$ is simple.

\textup{(b)} One has
\begin{equation}\label{eq:latcount}
              \int_H c_d(\mathcal D)
                    =\latbin{N}{a} [b+1]_q ;
\end{equation}
for $d=0$ both sides equal $1$.
\end{lemma}

\begin{proof}
\proofstep{The zeros}
At any
such point the two derivatives in the coordinates
\eqref{eq:latbitan} are minus the motion of $W$
and the motion of $U$, respectively. Indeed all
other spaces entering the displayed maps are fixed
to first order. These derivatives are isomorphisms
on their respective summands. Thus the zeros are
simple, and give regular systems of parameters by
Nakayama and \cite[Lemma 10.106.3]{Stacks}.

\proofstep{The count}
One has
\[
  \latbin{N}{j}=\big|\{j\text{-dimensional subspaces
        of }\mathbf F_q^N\}\big|,
\]
by counting ordered independent
$j$-tuples and dividing by the number of ordered
bases of one such subspace. A $q$-fixed subspace
is rational since a reduced matrix representing
it is fixed entrywise. On rational flags the two
incidences reduce to $W\subseteq U^{[p]}$, and
$U\mapsto U^{[p]}$ is bijective. For each $W$
we have $[b+1]_q$ choices of the larger space,
corresponding to lines in the quotient by $W$.
Hence $\sigma$ has $\latbin{N}{a}[b+1]_q$ zeros,
and \eqref{eq:latcount} follows
by \cite[Lemma 42.44.1]{Stacks} with the identity
on the smooth $d$-fold $H$, since the zero locus
is finite, reduced and cut out regularly in rank
$d$.
\end{proof}

\subsection{Chern polynomials of the two flags}
\label{c14:chern}

\sectionopening{In this subsection, we express the
Chern classes of the two flags on $H$ through
the polynomials \eqref{eq:latfalls}, and derive
the formulas \eqref{eq:latAB} for $c_d(\mathcal E)$
and $c_d(\mathcal D)$ (Lemma~\ref{c14:lem-chern}).}

In the Chow ring of $H$ put
\[
      x=c_1(L_1)/p,\qquad y=c_1(L_0),\qquad
      P(t)=c_t(W^\vee),\qquad Q(t)=c_t(T),
\]
and define homogeneous polynomials
\begin{equation}\label{eq:latfalls}
     F_i(X,Y)=\prod_{j=0}^{i-1}
                 \frac{X-q^j Y}{1-q^{j+1}},\qquad
     U_i(X,Y,Z)=\sum_{j=0}^i F_j(X,Y)Z^{i-j},
\end{equation}
so that $F_0=U_0=1$. With $U_{-1}=0$ they satisfy
\begin{equation}\label{eq:lattwistid}
 U_i(qX,qY,Z)=F_i(X,qY)+(Z-X)U_{i-1}(X,qY,Z).
\end{equation}
Indeed for $1\le j\le i$ the coefficient of
$Z^{i-j}$ on the right is
$F_j(X,qY)-X F_{j-1}(X,qY)=q^j F_j(X,Y)$,
and the leading coefficient is $1$.

\begin{lemma}\label{c14:lem-chern}
\textup{(a)} For a power $h$ of $p$ and a vector
bundle $B$, $c_t(B^{[h]})=c_{ht}(B)$.

\textup{(b)} For all $i\ge0$,
\[
       c_i(W^\vee)=p^i F_i(x,y),\qquad
       c_i(T)=(-1)^i F_i(y,qx);
\]
in particular
\begin{equation}\label{eq:latfallszero}
          F_{a+1}(x,y)=0,\qquad F_{b+1}(y,qx)=0 .
\end{equation}

\textup{(c)} One has
\begin{equation}\label{eq:latAB}
 \begin{aligned}
 c_d(\mathcal E)&=(-1)^a p^b A_{a,b}(x,y),&
 A_{a,b}(x,y)&=U_a(qx,qy,y)U_b(y,qx,x),\\
 c_d(\mathcal D)&=(-1)^b p^a B_{a,b}(x,y),&
 B_{a,b}(x,y)&=F_a(x,qy)F_b(y,q^2x).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{Frobenius twists}
In a filtration with line quotients the
transition functions of those lines become
their $h$-th powers. Pullback of such a filtration
is exact since the quotients are locally free.
The splitting principle cited in Lemma~\ref{lem:lattor}
therefore gives (a) on the original scheme.

\proofstep{The two flags}
Compare $U^{[p]}$ first as an extension of $L_1$
by $W$, then as an extension of $L_0^{[p]}$ by
$W^{[q]}$. Similarly compare $V/W^{[s]}$ via
$U$ and via $U^{[q]}$; these two descriptions
have bottom and top quotients $(L_0,T)$ and
$(L_1^{[s]},T^{[q]})$. By (a),
\[
       P(qt)(1-pyt)=P(t)(1-pxt),\qquad
       Q(qt)(1+qxt)=Q(t)(1+yt).
\]
Comparison of coefficients, starting at $1$,
gives (b).

\proofstep{Top Chern classes}
For a bundle $B$ of rank $h$ and a line bundle
$\mathcal N$ with $c_1(\mathcal N)=z$,
\[
  c_h(B\otimes\mathcal N)=\sum_{i=0}^h c_i(B)z^{h-i},
\]
by expansion of the product on the line quotients.
Apply this to each summand of $\mathcal E$ and
$\mathcal D$. For $\mathcal E$ the first summand
contributes $(-1)^a U_a(qx,qy,y)$ since $sp=q$,
and the second contributes $p^b U_b(y,qx,x)$.
For $\mathcal D$ the two factors after extracting
the displayed constants are $U_a(qx,qy,x)$ and
$U_b(qy,q^2x,y)$; they simplify by
\eqref{eq:lattwistid}. This gives (c).
\end{proof}

\subsection{The intersection formula}
\label{c14:formula}

\sectionopening{In this subsection, we combine
Lemmas~\ref{lem:lattor}, \ref{c14:lem-count}
and~\ref{c14:lem-chern} into the closed formula
\eqref{eq:latnumbers} for $g(Y,Y')$.}

\begin{theorem}\label{thm:latnumbers}
For two meeting components with interval
parameters $a,b$ and $N=a+b+1$,
\begin{equation}\label{eq:latnumbers}
 \begin{aligned}
     g(Y,Y')&=(-p)^{b-a} M_{a,b},\\
     M_{a,b}&=\sum_{j=0}^a
           (N-2j)q^{(a-j)(b+1-j)}\latbin{N}{j}.
 \end{aligned}
\end{equation}
The sign of $g(Y,Y')$ is $(-1)^{a+b}$, and
\[
  g(Y,Y')=(-p)^b(b+1)\ \ (a=0),\qquad
  g(Y,Y')=(-s)^a(a+1)\ \ (b=0).
\]
\end{theorem}

\begin{proof}
\proofstep{The polynomial identity}
We prove, in the
quotient of $\Q[x,y]$ by the two relations
\eqref{eq:latfallszero},
\begin{equation}\label{eq:latfactor}
        A_{a,b}=c_{a,b} B_{a,b},\qquad
        c_{a,b}=\frac{M_{a,b}}{\latbin{N}{a}[b+1]_q}.
\end{equation}
We do not need that these relations generate all
relations in the Chow ring.

\proofstep{The case $a=0$}
Write $F=F_a(x,qy)$ and $G=F_{b+1}(y,qx)$.
The ideal is $((x-y)F,G)$. On a factor multiplying
$F$ one can therefore set $x=y$, which gives
\[
                     B_{a,b}=[b+1]_q y^b F .
\]
Here $F_i(y,qy)=y^i$ and
$F_i(y,q^2y)=[i+1]_q y^i$ by cancellation in
the product. For $a=0$ we have $x=y$, hence
$A_{0,b}=(b+1)y^b$, which is \eqref{eq:latfactor}
for $a=0$.

\proofstep{Induction on $a$}
For $a>0$ write $A'=A_{a-1,b+1}(x,qy)$ and
$B'=B_{a-1,b+1}(x,qy)$. From
\eqref{eq:lattwistid},
\[
 \begin{aligned}
    U_a(qx,qy,y)&=F+(y-x)U_{a-1}(x,qy,y),\\
    U_{b+1}(qy,qx,x)&=G+(x-y)U_b(y,qx,x).
 \end{aligned}
\]
Use the first equality in $A_{a,b}$. Its $F$ term
is $(b+1)y^bF$. In the remaining term use the
second equality and homogeneity in the first
factor of $A'$. This gives in the quotient
\[
                  A_{a,b}=(b+1)y^b F-q^{1-a}A'.
\]

The induction hypothesis at $(a-1,b+1)$ with
arguments $(x,qy)$ is modulo the ideal
$(F,(y-x)G)$, since $F_{b+2}(qy,qx)$ is a
nonzero scalar multiple of $(y-x)G$.
Consequently in the polynomial ring
\[
    A'-c_{a-1,b+1}B'=F R+(y-x)G S
\]
for some $R,S$. Since $B'=q^{b+1}F_{a-1}(x,q^2y)G$,
we have $A'=FR(y,y)$ in the original quotient.
To determine $R(y,y)$, put $x=y$ in the polynomial
identity before taking that quotient. There
$A'$ becomes $a q^{a-1}y^{a+b}$, $B'$ becomes
$q^{b+1}[a]_q y^{a+b}$, and $F$ becomes $y^a$.
Thus
\[
 R(y,y)=
       (a q^{a-1}-c_{a-1,b+1}q^{b+1}[a]_q)y^b .
\]
It follows that
\[
     A_{a,b}
        =(b+1-a+q^{b+2-a}[a]_q c_{a-1,b+1})y^b F .
\]
Now $\latbin{N}{a}[a]_q=\latbin{N}{a-1}[b+2]_q$
by cancellation, and
\[
    M_{a,b}=(N-2a)\latbin{N}{a}+q^{b+2-a}M_{a-1,b+1}
\]
by separating the last summand and subtracting
the exponents of $q$ on the others. These two
identities give \eqref{eq:latfactor}.

\proofstep{Conclusion}
Apply \eqref{eq:latfactor} in the Chow ring, then
use \eqref{eq:latAB}, \eqref{eq:latcount} and
Lemma~\ref{lem:lattor}. The result is
\eqref{eq:latnumbers}. When $a>b$, terms with
$b<j\le a$ cancel under $j\leftrightarrow N-j$
by the symmetry of the binomial coefficients
and of the exponent. Thus with $r=\min(a,b)$
we can also write
\begin{equation}\label{eq:latpositive}
  g(Y,Y')=(-1)^{a+b}p^{b-r}s^{a-r}
     \sum_{j=0}^r (N-2j)
         q^{(r-j)(N-r-j)}\latbin{N}{j}.
\end{equation}
All summands here are positive integers, including
at the endpoints. This proves the remaining claims.
\end{proof}

\section{The intersection matrix on Hecke eigenfunctions}
\label{sec:lathecke}

\sectionopening{In this section, we compute the
action of the matrix \eqref{eq:latnumbers} of
Section~\ref{sec:latnumbers} on equivariant Hecke
eigenfunctions (Proposition~\ref{prop:lathecke}),
and the compatibility of the norms \eqref{eq:latnorm}
with Theorem~\ref{thm:sign}
(Lemma~\ref{c14:lem-norms}). Both are used in
Sections~\ref{sec:latprimitive}
and~\ref{sec:latinterval}.}

The entries of \eqref{eq:latnumbers} depend on
the relative position of two lattices. We work
in rank $n$ in Theorem~\ref{thm:latgeometry};
the $m$ of \eqref{eq:H} is replaced by $n$,
and $m=n-1$ is the component dimension.

\subsection{Lifts of the coefficients}
\label{c14:lifts}

\sectionopening{In this subsection, we attach
equivariant coefficients to the components, form
the cycles $Z_x(f)$, and express their degrees of
restriction through $g(A,B)$
(Lemma~\ref{c14:lem-row}).}

Take a representation $\rho$ of $\Gamma$ on a
complex vector space $M$; in the application
$M=\mathcal M$ of Section~\ref{sec:bloch}.
Give each integral subvariety in the support
the coefficient space of functions $u$ on the
markings $\eta$ at its generic point with
$u(\gamma\eta)=\rho(\gamma)u(\eta)$. For generic
points $x\preceq y$, transport $u$ to the function
$u'$ with $u'(\eta m_{xy})=u(\eta)$. This gives
exactly the transitivity in \eqref{eq:weighted}. We can use
a fixed lift of an interval as a trivialization
on its image, by Proposition~\ref{prop:latsheets}.
Writing cycles in this trivialization gives the rule
\begin{equation}\label{eq:lattrans}
              [Y_{\gamma A},\rho(\gamma)v]=[Y_A,v].
\end{equation}
The same rule holds on any subinterval, and
compatible lifts give identical coefficient
coordinates at an intersection.

For rational lattices put $\mathcal R_i$ equal to
a set of representatives of the $\Gamma$-orbits at
level $i$. Stabilizers are trivial by
\eqref{eq:latsmall}. For $0\le x<n$ and any
$f$ on lattices with $f(\gamma A)=\rho(\gamma)f(A)$
put
\[
             Z_x(f)=\sum_{B\in\mathcal R_{x+1}}
                                     [Y_B,f(B)].
\]
These are independent of the choices. Let $d_A$
be degree of restriction to the component with
lift $A$, in that trivialization, taken inside
the smooth open containing the
support as in Lemma~\ref{lem:lattor}. Define
$g(A,B)$ by \eqref{eq:latnumbers} for the actual
interval $[\pi(A+B),A\cap B]$, and $g(A,B)=0$ for
the empty interval; thus $g(A,B)$
retains the lifts.

\begin{lemma}\label{c14:lem-row}
For $0\le x<n$, every rational lattice $A$
and every $f$ as above,
\begin{equation}\label{eq:latrow}
      d_A Z_x(f)=\sum_{\lambda(B)=x+1} g(A,B) f(B),
\end{equation}
and $g(A,B)\ne0$ only if
$\pi A\subseteq B\subseteq\pi^{-1}A$.
\end{lemma}

\begin{proof}
By \eqref{eq:latunique} every orbit contributes
via at most one translate meeting $C_A$.
When that translate is $\gamma B$, the coefficient
there is $\rho(\gamma)f(B)=f(\gamma B)$ by
\eqref{eq:lattrans}, and its multiplier is given
by Lemma~\ref{lem:lattor}.
\end{proof}

\subsection{Summation through an intermediate lattice}
\label{c14:summation}

\sectionopening{In this subsection, we evaluate
\eqref{eq:latrow} on Hecke eigenfunctions by
summing over intermediate lattices, which gives
the matrix \eqref{eq:H}
(Proposition~\ref{prop:lathecke}).}

Use the operators
\[
    U_j f(A)=\sum_{\substack{A\subseteq B\subseteq\pi^{-1}A\\ \lambda(B)=\lambda(A)+j}} f(B),\qquad
    D_j f(A)=\sum_{\substack{\pi A\subseteq B\subseteq A\\ \lambda(B)=\lambda(A)-j}} f(B)
\]
for $0\le j\le n$. For a tuple
$\alpha\in(\C^\times)^n$ let $e_j,e'_j$ have the
meaning in \eqref{eq:H}. We assume the relations
\begin{equation}\label{eq:lateigen}
         U_j f=q^{j(n-j)/2}e_j f,\qquad
         D_j f=q^{j(n-j)/2}e'_j f .
\end{equation}
These use upward parameters, the convention of
Proposition~\ref{prop:primitive}. In particular
$f(\pi^{-1}A)=e_n f(A)$. Thus $D_j f=e_n^{-1}U_{n-j}f$
by $B\mapsto\pi^{-1}B$, consistently with
$e'_j=e_{n-j}/e_n$. The parameters for the
sublattice convention of \eqref{eq:hecke} are
the inverses of those in \eqref{eq:lateigen}.

\begin{proposition}\label{prop:lathecke}
Write
\[
       h_i=(-p)^i q^{(i+1)(n-i-1)/2}
                     \qquad(0\le i<n).
\]
For $A$ of level $y+1$, $0\le y<n$, one has
\begin{equation}\label{eq:lathecke}
    d_A Z_x(f)=
       \frac{h_y h_x}{(-p)^m} H_{yx} f(A).
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{The numbers $g(A,B)$}
Fix $B$ of level $x+1$, and put
\[
        L=\pi(A+B),\qquad P=A\cap B,\qquad
        t=x+y+2-n=\lambda(L)+\lambda(P).
\]
The last equality follows by diagonalizing the
two lattices, since the minimum and maximum
exponents in each position sum to the original
sum. Count intermediate lattices $D$ with
$L\subseteq D\subseteq P$ by their levels $r$.
If $L\subseteq P$, their numbers are symmetric
under $r\mapsto t-r$, by the subspace counts in
$P/L$, which is killed by $\pi$. Give each such
$D$ weight $(t-2r)q^{r(r-t)}$. By the symmetry,
\[
   \sum_{L\subseteq D\subseteq P}(t-2r)q^{r(r-t)}=0 .
\]
When
$\lambda(L)\le0<\lambda(P)$, the weight sum for
$r\le0$ equals $M_{a,b}$ by putting
$r=j-a$, $a=-\lambda(L)$, $b=\lambda(P)-1$.
When all levels are on one side of this cut,
the sum on either side vanishes, and this holds
also if there are no intermediate lattices.
Since $b-a=t-1$ in the meeting case, we obtain
for all $B$
\[
        g(A,B)=(-p)^{t-1}
         \sum_{\substack{L\subseteq D\subseteq P\\ r=\lambda(D)>0}}
                       (2r-t)q^{r(r-t)} .
\]

\proofstep{Summation over $D$}
Sum first over $D$ in \eqref{eq:latrow}.
At $r=\ell+1$ we have $0\le\ell\le\min(x,y)$.
The conditions are precisely
$\pi A\subseteq D\subseteq A$ and
$D\subseteq B\subseteq\pi^{-1}D$. Thus the sum of
$f(B)$ for this $r$, counting the choices of $D$,
is $D_{y-\ell}U_{x-\ell}f(A)$. By
\eqref{eq:lateigen} the factor of $q$ after
multiplication by $q^{r(r-t)}$ has exponent
\[
 \begin{aligned}
  r(r-t)&+\tfrac12(x-\ell)(n-x+\ell)
                    +\tfrac12(y-\ell)(n-y+\ell)\\
     &=\tfrac12(x+1)(n-x-1)+\tfrac12(y+1)(n-y-1).
 \end{aligned}
\]
Moreover $2r-t=n-x-y+2\ell$ and $t-1=x+y-m$.
The remaining sum is \eqref{eq:H}. This proves
\eqref{eq:lathecke}.
\end{proof}

\subsection{The norms in the matrix test}
\label{c14:norms}

\sectionopening{In this subsection, we show that
the norms \eqref{eq:latnorm} of an eigenfunction
satisfy $e_jN_i=\overline{e'_j}N_{i+j}$
(Lemma~\ref{c14:lem-norms}), so that
Theorem~\ref{thm:sign} applies, and fix the set
$I$ of levels used in Section~\ref{sec:latinterval}.}

Let $M=\mathcal M$ with pairing
$\langle v,w\rangle=\mathfrak m(v\bar w)$,
linear in the first entry. Put
\begin{equation}\label{eq:latnorm}
             N_i=\sum_{A\in\mathcal R_i}\langle f(A),f(A)\rangle .
\end{equation}
The same computation works with any invariant
positive semidefinite Hermitian pairing.

\begin{lemma}\label{c14:lem-norms}
For every level $i$ and $0\le j\le n$,
\[
     \sum_{A\in\mathcal R_i}\langle U_jf(A),f(A)\rangle
         =\sum_{B\in\mathcal R_{i+j}}\langle f(B),D_jf(B)\rangle ,
\qquad
  e_j N_i=\overline{e'_j}N_{i+j}.
\]
\end{lemma}

\begin{proof}
Each side of the first identity sums once over
the orbits of pairs $A\subseteq B$ in question,
by freeness on lattices and invariance. The
second follows by \eqref{eq:lateigen}.
\end{proof}

In particular if $|e_n|=1$ and some $N_i>0$,
Theorem~\ref{thm:sign} applies in degree $n$,
including its conclusion that $e'_j=\bar e_j$.

Let $I=\{0\le i<n:N_{i+1}>0\}$. A zero value
of $N_i$ need not imply that the coefficients
on that level vanish in $\mathcal M$. We will
use the eigenvalue equations in \eqref{eq:geigen}
only for the components on the levels $x+1$,
$x\in I$. This is allowed because that equation
involves only the finite list used for the class,
and primitivity is proved separately for
each $Z_x(f)$ (Theorem~\ref{thm:latprimitive}).

\section{Primitivity from the boundary divisors}
\label{sec:latprimitive}

\sectionopening{In this section, we prove that
the cycles $Z_x(f)$ of Subsection~\ref{c14:lifts}
are primitive (Theorem~\ref{thm:latprimitive}).
The ingredients are the two types of boundary
divisors on a component
(Subsection~\ref{c14:divisors}), their linear
relations (Lemma~\ref{lem:latplucker},
Corollary~\ref{cor:latboundary}) and the cyclic
sublattice sums (Lemma~\ref{lem:latcyclic}). The
result is used in Section~\ref{sec:latinterval}.}

Let $H_X$ denote the hyperplane class of the chosen
embedding in Theorem~\ref{thm:latgeometry}. We prove
\begin{equation}\label{eq:latprimitive}
           H_X Z_x(f)=0\quad(0\le x<n)
               \qquad\text{if }\alpha_i/\alpha_j\ne q
                             \text{ for all }i,j
\end{equation}
in the group \eqref{eq:weighted} with support and
transported coefficients.
The proof keeps the lifts of all boundary
divisors, and uses \eqref{eq:lateigen} also
outside the levels $1,\ldots,n$.

\subsection{Two types of divisors}
\label{c14:divisors}

\sectionopening{In this subsection, we introduce
the boundary divisors $D^-_J$, $D^+_l$ of a
component $Y_A$ (Lemma~\ref{c14:lem-divisors}),
compute the divisors of two determinants in terms
of them (Lemma~\ref{lem:latplucker}), and deduce
the class of $\mathcal L|_{Y_A}$
(Corollary~\ref{cor:latboundary}).}

Fix a rational lattice $A$ with $\lambda(A)=i+1$,
$0\le i<n$. Identify $Y_A$ with \eqref{eq:latbiflag}
for $V=(A/\pi A)\otimes k$, $b=i$, $a=n-i-1$.
Below, subspaces called rational are defined over
$\mathbf F_q$ in the indicated coordinates.
For a rational hyperplane $J$ and a rational
line $l$ in $V$ put
\[
      D^-_J=\{U\subseteq J\},\qquad
      D^+_l=\{l^{[p]}\subseteq W\}.
\]
For $B\subset A$ of colength one put $J=B/\pi A$,
and for $A\subset A'$ of colength one put
$l=\pi A'/\pi A$, extending scalars in both cases.

\begin{lemma}\label{c14:lem-divisors}
\textup{(a)} Every nonempty $D^-_J$, $D^+_l$ is a
smooth irreducible divisor on $Y_A$; $D^-_J=\emptyset$
if $b=0$, and $D^+_l=\emptyset$ if $a=0$.

\textup{(b)} Two distinct nonempty members of
these families meet in dimension $\le m-2$.

\textup{(c)} When the other levels are in range,
$D^-_J=Y_A\cap Y_B$ and $D^+_l=Y_A\cap Y_{A'}$,
with the specified lifts.
\end{lemma}

\begin{proof}
\proofstep{Smoothness}
One has $U\subseteq J\Rightarrow W\subseteq J^{[p]}$
and $l^{[p]}\subseteq W\Rightarrow l\subseteq U$.
Thus $D^-_J$, $D^+_l$
are the same incidence schemes on $J$ and $V/l$,
with dimensions of the subspaces adjusted by
taking the quotient in the second case.
Part (a) follows by Lemma~\ref{lem:latbiflag}.

\proofstep{Intersections}
For (b): for two hyperplanes use
their intersection, for two lines use the quotient
by their sum, and for a line in a hyperplane use
the quotient of that hyperplane by the line.
For a line outside a hyperplane the two conditions
are incompatible.

\proofstep{Identification}
On closed points $U^{[q]}\subseteq J$ if and
only if $U\subseteq J$, and $l\subseteq W^{[s]}$
if and only if $l^{[p]}\subseteq W$. Part (c)
follows by reducedness from
Theorem~\ref{thm:latexcess}.
\end{proof}

\begin{lemma}\label{lem:latplucker}
For a rational $b$-plane $P$ in $V$ the
determinant of the projection $U\to V/P$
has divisor
\begin{equation}\label{eq:latplucker}
         \sum_{J\supseteq P} D^-_J
                    +s\sum_{l\subseteq P}D^+_l ,
\end{equation}
where all indexing spaces are rational.
Dually for a rational $(b+1)$-plane $P'$ the
projection $W\to V^{[p]}/(P')^{[p]}$ has determinant
with divisor
\begin{equation}\label{eq:latdual}
          p\sum_{J\supseteq P'}D^-_J+
                       \sum_{l\subseteq P'} D^+_l .
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{Supports}
The first determinant, taking values in
$\det U^\vee\otimes\det(V/P)$, is nonzero at
a rational complement $U$ with any rational
$W$ of the indicated dimension inside $U^{[p]}$.
Write $S=W^{[s]}$. The incidence equations give
$S\subseteq U\cap U^{[q]}$. At a zero put
$R=U\cap P\ne0$. If $R\subseteq S$, then
$R\subseteq U^{[q]}\cap P=R^{[q]}$, so $R$ is
rational and contains a rational line $l\subseteq P$
with the indicated condition on $W$. If
$R\not\subseteq S$, then $U=S+R$ and
$U+P\subseteq U^{[q]}+P$. Equality follows by
dimension. Thus $U+P$ is proper and rational,
hence lies in a rational hyperplane $J$ containing
$P$. The converse inclusions of the displayed
sets in the zero locus follow from the projection.
This proves the assertion on supports.

\proofstep{Multiplicity along $D^-_J$}
Take a closed point on one of the listed divisors
and on no other boundary divisor of either type.
Such points exist by the dimension calculation.
On $D^-_J$ we must have $R\not\subseteq S$ and
$U+P=J$, since a smaller rational space is contained
in two different rational hyperplanes. Thus the
kernel and cokernel of the projection are lines.
By \eqref{eq:latbitan} a first-order motion of $U$
can take a generator of $R$ outside $J$ modulo $U$.
It induces a nonzero map from the kernel to the
cokernel, hence a nonzero derivative of the
determinant, as is seen in bases with the other
diagonal entries one. The multiplicity is one.

\proofstep{Multiplicity along $D^+_l$}
At the chosen point on $D^+_l$ we must have
$R\subseteq S$, whence $R=l$ by rationality and
the absence of other boundary divisors. The
hyperplane $U+P$ is not rational. In particular
$U^{[q]}\not\subseteq U+P$, since the opposite
would force $U^{[q]}+P=U+P$. Take a rational
generator $e$ of $l$ and a local equation $z$ of
the smooth divisor $D^+_l$. Locally lift $e^{[p]}$
from the restriction of $W$ to that divisor to a
member $w$ of a local basis of $W$. In ambient coordinates
\[
                  w=e^{[p]}+z h,\qquad
                  w^{[s]}=e+z^s h^{[s]}.
\]
By \eqref{eq:latbitan} there is a tangent vector
moving $e^{[p]}$ modulo $W$ nontrivially into
$U^{[p]}/W$. The first equation shows that $h$
at the point represents a generator of that
quotient, since the derivative modulo $W$ is the
derivative of $z$ times $h$ modulo $W$. Thus
$h^{[s]}$ represents a generator of $U^{[q]}/S$
and is outside $U+P$. Complete $w^{[s]}$ to a
local basis of $U$. The determinant modulo $P$ has
factor $z^s$, and after division the first column
is $h^{[s]}$ modulo $P$. The other columns span
$(U+P)/P$ at the point since $R=l$. The remaining
determinant is therefore a unit. This proves
multiplicity $s$.

\proofstep{The dual determinant}
Finally pass to $(V^{[p]})^\vee$ with subspaces
$(W^\perp,U^\perp)$, interchanging $p,s$ and
$a,b$. Indeed $U^{[p]\perp}\subseteq W^\perp$
and $U^\perp\subseteq W^{[s]\perp}$. The two
types of divisor are interchanged. Use the
$a$-plane $((P')^{[p]})^\perp$ for the projection
in the new coordinates. Its determinant agrees
with that for $W$ up to a change of bases of the
determinant lines, since the two are complementary minors. More
explicitly, both test the direct sum of $W$
and $(P')^{[p]}$ by taking its top exterior
power in $V^{[p]}$, after identifying the
determinants of the annihilators by duality
and a fixed volume form. This gives
\eqref{eq:latdual}.
\end{proof}

\begin{corollary}\label{cor:latboundary}
Put $\Sigma_-=\sum_J D^-_J$,
$\Sigma_+=\sum_l D^+_l$. In the rational divisor
class group of $Y_A$ we have
\begin{equation}\label{eq:latpol}
 c_1(\mathcal L|_{Y_A})
     =\frac{n}{[n]_q}
       \left((p q^a-1)\Sigma_-+(s q^b-1)\Sigma_+\right).
\end{equation}
Moreover the class
\begin{equation}\label{eq:latoutside}
         D^-_J-c_i\sum_{l\not\subseteq J}D^+_l,
                        \qquad c_i=s q^{-a},
\end{equation}
is independent of $J$.
\end{corollary}

\begin{proof}
\proofstep{The class of $\mathcal L$}
Average \eqref{eq:latplucker} over $P$.
A fixed $P$ is contained in $[a+1]_q$ hyperplanes
and contains $[b]_q$ lines. By symmetry the
average is
$([a+1]_q\Sigma_-+s[b]_q\Sigma_+)/[n]_q$, giving
$c_1(\det U^\vee)$. The analogous average for
\eqref{eq:latdual} gives
$(p[a]_q\Sigma_-+[b+1]_q\Sigma_+)/[n]_q$
for $c_1(\det W^\vee)$. Combine these by
\eqref{eq:latline} and use
$[j+1]_q=q^j+[j]_q$ and $ps=q$. This yields
\eqref{eq:latpol}.

\proofstep{Independence of $J$}
For $b>0$ sum \eqref{eq:latplucker} over
$b$-planes $P\subseteq J$. The contribution
of a different hyperplane has multiplicity
$\latbin{n-2}{b}$, understood to be zero if
$b>n-2$. The additional multiplicity for $J$ is
$q^a\latbin{n-2}{b-1}$. Indeed a $b$-plane in
$J$ outside a given hyperplane of $J$ is specified
by its $(b-1)$-dimensional intersection and a
lift of a fixed complementary vector modulo that
intersection, with $q^a$ choices. A line in $J$
contributes with multiplicity
$s\latbin{n-2}{b-1}$. The sum represents a fixed
multiple of $c_1(\det U^\vee)$, so division by
the nonzero additional multiplicity shows
$D^-_J+c_i\sum_{l\subseteq J}D^+_l$ is independent
of $J$. Subtract $c_i\Sigma_+$.
When $b=0$ all $D^-_J$ are empty and the
$D^+_l$ are linearly equivalent by
\eqref{eq:latdual} with $P'=l$. The number
of lines outside a hyperplane is $q^{n-1}$,
giving the same conclusion.
\end{proof}

\subsection{The cyclic sublattice sums}
\label{c14:cyclic}

\sectionopening{In this subsection, we compute the
eigenvalues of the operators $C_h$ summing over
cyclic sublattices on functions satisfying
\eqref{eq:lateigen} (Lemma~\ref{lem:latcyclic}).
They enter the recurrence \eqref{eq:latE} in
Subsection~\ref{c14:vanishing}.}

For $h\ge1$ let $C_h f(A)$ sum $f(B)$ over
sublattices $B\subset A$ of colength $h$ such
that $A/B$ is cyclic as an $\cO_F$-module. Use
all rational lattices, at all levels. Put
\[
       P(z)=\prod_{j=1}^n(1-q^{(n-1)/2}\alpha_j^{-1}z).
\]

\begin{lemma}\label{lem:latcyclic}
For $f$ satisfying \eqref{eq:lateigen},
$C_h f=\kappa_h f$, where
\begin{equation}\label{eq:latcyclic}
       1+(1-q^{-1})\sum_{h\ge1}\kappa_h z^h
                              =\frac{P(z/q)}{P(z)}.
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{Inverting $D(z)$}
Let $L(z)$ count all sublattices by colength, with
weight $z^h$ and constant coefficient the identity.
The coefficients are finite sums at each lattice,
since a sublattice of colength $h$ contains
$\pi^h A$. Put
\[
       D(z)=\sum_{j=0}^n(-z)^j q^{j(j-1)/2}D_j.
\]
In $D(uz)L(z)$ the weight of $B\subseteq A$,
apart from the power of $z$, is
\[
       \sum_{j=0}^{r}(-u)^j q^{j(j-1)/2}\latbin{r}{j}
                  =\prod_{j=0}^{r-1}(1-q^j u),
        \qquad r=\dim_{\mathbf F_q}A/(B+\pi A).
\]
Indeed the intermediate lattice is a codimension
$j$ subspace in this quotient. The identity follows
by multiplying the product for $r-1$ by its last
factor and using the count of subspaces contained
and not contained in a fixed hyperplane from the
previous proof. At $u=1$ only $B=A$ survives by
Nakayama. Thus $D(z)L(z)=1$, and $L(z)=D(z)^{-1}$
as formal operator series since $D(z)$ has
identity constant coefficient. By \eqref{eq:lateigen}
$D(z)f=P(z)f$, whence $L(z)f=P(z)^{-1}f$.

\proofstep{Specialization at $u=q^{-1}$}
At $u=q^{-1}$ the positive lengths that survive
are exactly the cyclic quotients, by $r=1$ and
Nakayama, each with multiplier $1-q^{-1}$.
This proves \eqref{eq:latcyclic}.
\end{proof}

\subsection{Vanishing at each level}
\label{c14:vanishing}

\sectionopening{In this subsection, we write the
boundary cycles through the relation
\eqref{eq:latsrec} deduced from
Corollary~\ref{cor:latboundary}
(Lemma~\ref{c14:lem-srec}), and combine it with
Lemma~\ref{lem:latcyclic} to prove
Theorem~\ref{thm:latprimitive}.}

For $B\subset A$ of colength one write
$\Delta_{B,A}(v)$ for the boundary cycle with
coefficient $v\in M$, in the common coordinates
of these lifts. Set it equal to zero when either
level is outside $1,\ldots,n$. In the range it
can be taken on either component by the description
preceding Lemma~\ref{lem:latplucker} and the
relations in \eqref{eq:weighted}. In particular
$\Delta_{\gamma B,\gamma A}(\rho(\gamma)v)
=\Delta_{B,A}(v)$.

\begin{lemma}\label{c14:lem-srec}
For $A$ of level $i+1$ there is a linear map
$\tau_A$, independent of $B$, such that for every
$B\subset A$ of colength one
\begin{equation}\label{eq:latsrec}
 \Delta_{B,A}=\tau_A+c_i
      \sum_{\substack{A'\supset A,\ \lambda(A')=\lambda(A)+1\\
                         \pi A'\not\subseteq B}}
                                         \Delta_{A,A'} .
\end{equation}
The maps $\tau_A$ are covariant.
\end{lemma}

\begin{proof}
This is \eqref{eq:latoutside}. The equality holds
for each coefficient since the divisor relation
holds in the Chow group of $Y_A$ before passage
to \eqref{eq:weighted}. This also proves the
covariance of $\tau_A$.
\end{proof}

\begin{theorem}\label{thm:latprimitive}
For any equivariant $f$ satisfying \eqref{eq:lateigen}
and $\alpha_i/\alpha_j\ne q$ for every $i,j$,
the cycles $Z_x(f)$ satisfy \eqref{eq:latprimitive}.
\end{theorem}

\begin{proof}
\proofstep{The sums $S_i$ and $E_{i,h}$}
For $0\le i<n$ set
\[
       S_i=\sum_{A\in\mathcal R_{i+1}}\tau_A f(A),
\qquad
       E_{i,h}=\sum_{A\in\mathcal R_{i+1}}
          \ \sum_{\substack{B\subset A\\ A/B\simeq\cO_F/(\pi^h)}}
                        \Delta_{B+\pi A,A} f(B)
                 \quad(h\ge1).
\]
Here $B+\pi A$ has colength one in $A$. We have
$E_{0,h}=0$ since incoming maps vanish at level
one, and set $E_{n,h}=0$ by the same definition
at level $n+1$.

\proofstep{A recurrence}
For $0\le i<n$,
\begin{equation}\label{eq:latE}
                    E_{i,h}=\kappa_h S_i+c_i E_{i+1,h+1}.
\end{equation}
Indeed, in \eqref{eq:latsrec} the term with
$\tau_A$ sums as in Lemma~\ref{lem:latcyclic}.
For the remaining terms, extending $A$ by colength
one to $A'$ gives a cyclic $A'/B$ if and only if
$\pi A'\not\subseteq B+\pi A$. In fact
$A'/(B+\pi A)$ has length two and its quotient
by the image of $\pi A'$ must have dimension
one for cyclicity. That image has length at most
one since $\pi A'/\pi A$ does. In the cyclic case
$A=B+\pi A'$ is the unique intermediate lattice
of colength one in $A'$. Conversely each cyclic
$A'/B$ of length $h+1$ gives such a triple by
this choice of $A$. Reindexing the orbits of
triples by representatives for $A'$ proves
\eqref{eq:latE}, since the actions on $A$ and
on $A'$ are free and the summands invariant.

\proofstep{Vanishing of the $S_i$}
Iterate \eqref{eq:latE} from $i=0$. With
$\beta_i=\prod_{0\le j<i}c_j\ne0$ it gives
\[
                    \sum_{i=0}^{n-1}\kappa_{h+i}\beta_i S_i=0
                                      \qquad(h\ge1).
\]
Thus for $Q(z)=\sum_{i=0}^{n-1}\beta_i S_i z^{n-1-i}$
the formal series $Q(z)P(z/q)/P(z)$ is a polynomial
of degree $<n$, since the displayed sums times
$1-q^{-1}$ are its coefficients in degrees
$n-1+h$. By the ratio hypothesis
$\gcd(P(z),P(z/q))=1$, also when parameters repeat. Indeed the two
lists of roots are $q^{-(n-1)/2}\alpha_i$ and
$q^{1-(n-1)/2}\alpha_j$. For the spherical parameters
of a unitary cuspidal representation the exclusion
also follows directly from \eqref{eq:strict}, since
$|\alpha_i|/|\alpha_j|<q$ for all $i,j$.
It follows that $P$ divides $Q$, working coordinatewise in
a basis of the finite span of the $S_i$. Since
$\deg P=n$ this forces every $S_i=0$.

\proofstep{Conclusion}
Backward substitution from $E_{n,h}=0$ now gives
all $E_{i,h}=0$. In particular the sum of all
outgoing maps at level $i+1$ with coefficient
$f(A)$ at the lower end $A$ is $E_{i+1,1}=0$
by orbit reversal. The sum of the incoming maps
with coefficient $f(A)$ at the upper end is
$[n]_q S_i+c_i q^{n-1} E_{i+1,1}=0$ by
\eqref{eq:latsrec}, because exactly $q^{n-1}$
hyperplanes miss a fixed line. By \eqref{eq:latpol}
the hyperplane product $H_X Z_i(f)$ is a linear
combination of these two sums. Indeed $H_X$
restricts to a fixed positive multiple of
$c_1(\mathcal L)$ on the support. This proves
the theorem.
\end{proof}

\section{An interval on a fourfold and the remaining sign test}
\label{sec:latinterval}

\sectionopening{In this section, we construct the
auxiliary fourfold of Section~\ref{sec:divisors}
by blowing up the two extreme levels of a rank-three
lattice model (Proposition~\ref{prop:latinterval}),
and combine it with the primitive eigenclasses of
Section~\ref{sec:latprimitive} to reduce the sign
test to the averaging hypothesis on explicit
incidences (Theorem~\ref{thm:latsign}). These
incidences are studied in
Sections~\ref{sec:latparams}--\ref{sec:latpairing}.}

The construction of the open interval does not
use an averaging hypothesis; its use to decide
the sign requires that hypothesis for explicit
products of geometries.

\subsection{Blowing up the two extreme levels}
\label{c14:blowup}

\sectionopening{In this subsection, we blow up the
extreme levels of the lattice model of rank $3$
over the unramified quadratic extension of $\Q_p$,
and obtain a fourfold on which \eqref{eq:geigen}
holds along an open interval of values $\mu$
(Proposition~\ref{prop:latinterval}).}

\begin{proposition}\label{prop:latinterval}
For every prime $p$ there is a fixed integral projective
fourfold over $\overline{\mathbf F}_p$, smooth along
its specified support, on which \eqref{eq:geigen}
holds for $j=1$, $a=2$ and common $\mu$ ranging
over a nonempty open real interval. A single polarization,
list of smooth integral divisors and probability action
suffice throughout this interval.
\end{proposition}

\begin{proof}
\proofstep{The rank-three model}
Take $n=3$, the unramified quadratic extension
of $\Q_p$, and the group of Lemma~\ref{lem:smalllattice}.
Theorem~\ref{thm:latgeometry} applies with $q=p^2$.
On its fourfold the two extreme levels $1,3$ have
components $H_{2,0},H_{0,2}$, respectively, both
projective planes by \eqref{eq:latbiflag}.
At either one of the extreme levels different
lattices give disjoint pieces, since at level one
the upper lattice of a pair is forced and at level
three its lower lattice is forced. Between the two
levels the condition for a meeting is
$pN\subset L\subset N$ for $L$ of level one and
$N$ of level three. By the reindexing of the
vertices preceding
Lemma~\ref{lem:cycle} this is the adjacency
relation there. The common interval has $a=b=0$
in the notation of Theorem~\ref{thm:latexcess}.
Thus each meeting of distinct components in this
list is one transverse reduced point, taking account
also of \eqref{eq:latunique} in the quotient.

\proofstep{The blowup}
Blow up the disjoint level-one components, then
the strict transforms of the level-three components.
The result $\widetilde X$ is integral and projective.
Indeed the local Rees algebras are domains,
and after twisting the center ideal by a sufficiently
large power of a very ample line it is generated by
finitely many global sections by
\cite[Proposition 28.27.13(7)]{Stacks}. Using those
generators the blowup embeds in a product with
projective space by the graded surjection onto
the algebra of powers of the twisted ideal.
Twisting the graded pieces does not change the
relative projective scheme, as is seen by
trivializing the line on the base.

\proofstep{Local charts}
At a meeting use local equations
$u_1,u_2$ and $v_1,v_2$ of the two centers.
They are regular parameters by transversality,
\cite[Lemmas 10.106.3--4]{Stacks} and Nakayama.
One chart of the first blowup has equation
$u_2=t u_1$ by \cite[Lemma 31.33.2]{Stacks}.
There are no extra relations since $u_1$ is
a nonzerodivisor modulo $u_2-t u_1$. To see this
reduce a proposed multiple of $u_2-t u_1$ divisible
by $u_1$ modulo $u_1$ and use regularity of $u_2$
there. The other chart interchanges the indices.
The strict transform of the second center has
equations $v_1=v_2=0$ in these charts. Setting
them to zero gives exactly the charts of a blowup
of that surface at the meeting point, by the same
regularity argument. In particular the inverse
image off that point is dense.

\proofstep{Smoothness along the support}
The second blowup similarly replaces $v_2$ by
$t'v_1$ in one chart, interchanging indices in
the other. These charts are smooth near the
two exceptional loci, since at the common fibre
the equations have independent linear parts
$du_2-t\,du_1,dv_2-t'\,dv_1$.
Away from such points the single-center charts
give the same conclusion. The inverse image of
each original surface is now a smooth integral
Cartier divisor. For the first family it is the
original exceptional divisor blown up along its
intersections with the second centers, as seen
by setting $u_1=0$ in the second charts. For
the other family it is the projective normal
bundle of the transformed surface. In particular
the two corresponding divisors intersect
transversely in $\mathbf P^1\times\mathbf P^1$
over each meeting, with the two direction
coordinates independent. No new meetings occur.
Use the full inverse image of the original support
on $\widetilde X$ with the pulled-back markings.
This fourfold is smooth there.

\proofstep{The weights}
Fix a very ample class $H$ on $\widetilde X$.
Write $E_z$ for the divisor corresponding to
a vertex $z$ of the lifted graph. Define the
symmetric weights
\[
 m(z,z')=
 \begin{cases}
   \int_{E_z}H^2 c_1(N_{E_z/\widetilde X}) & z=z',\\
   \int_{E_z\cap E_{z'}}H^2 & z,z'\text{ adjacent},\\
   0 & \text{otherwise}.
 \end{cases}
\]
They are invariant under common translation,
and $m(z,z')>0$ for adjacent $z,z'$, by
the degree of a projective surface in a projective
embedding. A divisor is trivialized by its vertex
lift, using the pullback of the original component
sheet. The diagonal and adjacent weights compute
degree of restriction of $H^2$ times the indicated
divisor class by self-intersection and transversality,
respectively. As in \eqref{eq:latrow}, for a
specified target lift we sum over translates of
the source lift, with coefficient $\rho(\delta)u$
for the translate by $\delta$.

\proofstep{The cycle of divisors}
Take the vertices $z_i$ of Lemma~\ref{lem:cycle}
and the probability action of Lemma~\ref{lem:waves}.
The first $b$ vertices give distinct orbits and
exactly the operator \eqref{eq:cycleop} on the
list of $b$ divisors. Write $P_i u$ for the class
of a point on $E_{z_i}$ with its lift coefficient
$u$, in the supported group of the fourfold.
It is independent of the point by
Lemma~\ref{lem:point}. Consecutive lifts give
equal maps, since at a common point the two markings
agree. The change after one period is
$P_b=P_0\rho(\gamma^{-1})$ by \eqref{eq:lattrans}.
This proves \eqref{eq:pointloop}.

\proofstep{The classes}
For every $\mu$ in the interval of
Proposition~\ref{prop:interval}, take the corresponding
coefficients $u_i$. For $t=\sum_{0\le i<b}[E_{z_i},u_i]$
we have $H^3t=0$, since each summand gives
$(\int_{E_{z_i}}H^3)P_i u_i=0$. The degree of
restriction of $H^2 t$ to $E_{z_i}$ is $\mu u_i$, giving the
required classes on the divisors by
Lemma~\ref{lem:point}. Take the conjugate of a
coefficient of positive squared mean as the test.
This proves the proposition.
\end{proof}

The action in this construction satisfies the
coordinate assumption of Theorem~\ref{thm:adeltests}.
Take $b(\gamma,z)=\gamma$ for the cocycle, and
the twelve columns of $z\in\GL_{12}(\Z_r)$
concatenated into one $\Q_r$-column, with the
diagonal action of twelve copies of the rational
matrix in Lemma~\ref{lem:waves}. This gives the
hypothesis on the action in Corollary~\ref{cor:latstate}
on the original fourfold, conditionally on the
family there. That corollary by itself does not
give \eqref{eq:vanish} on any incidence above
the blowups.

\subsection{A conditional local conclusion in arbitrary rank}
\label{c14:conditional}

\sectionopening{In this subsection, we show in
every rank that a negative eigenvalue of the
matrix \eqref{eq:H} yields, through
Proposition~\ref{prop:lathecke},
Theorem~\ref{thm:latprimitive} and
Proposition~\ref{prop:latinterval}, explicit
incidence classes violating \eqref{eq:vanish}
(Theorem~\ref{thm:latsign}).}

\begin{theorem}\label{thm:latsign}
Let $X,\Gamma,F,p,n$ be as in
Theorem~\ref{thm:latgeometry}. Take a probability
action of $\Gamma$ and associated $\mathcal M$
as in Section~\ref{sec:bloch}. Suppose an
equivariant $\mathcal M$-valued function $f$ on
all rational lattices satisfies \eqref{eq:lateigen}
with some $N_i>0$ in \eqref{eq:latnorm},
$|e_n|=1$, and $\alpha_i/\alpha_j\ne q$ for all
$i,j$. Consider the two systems given by
\begin{enumerate}
 \item the components on the levels $x+1$ with
 $x\in I$, with the hyperplane class of
 Theorem~\ref{thm:latprimitive} and their specified
 lifts,
 \item the fourfold and the divisors of
 Proposition~\ref{prop:latinterval} for the same $p$.
\end{enumerate}
Use the same free ultrafilter and the pullbacks
of the respective full supports. Assume
\eqref{eq:vanish} for the incidences of
Lemma~\ref{lem:incidence} from these data and
their finite products, with the geometric choices
of Proposition~\ref{prop:conversion}. It suffices
to require the vanishing for the particular
incidence classes obtained from a hypothetical
negative eigenvector as described below. Then every
$|\alpha_i|=1$.
\end{theorem}

\begin{proof}
\proofstep{A negative eigenvector}
By Lemma~\ref{c14:lem-norms}, $H$ of \eqref{eq:H} in
degree $n$ is Hermitian. On $I$ set
$D=\operatorname{diag}(h_i)$ from
Proposition~\ref{prop:lathecke}, and write $H_I$
for the principal submatrix. If $H_I$ is not
positive semidefinite, $D H_I D$ has a negative
eigenvalue $\nu$ with eigenvector $v$, since
$D$ is invertible real diagonal. In fact one
can take $v$ supported on a single progression
by Corollary~\ref{cor:latsignature}. Put
\[
                        t=\sum_{x\in I}v_x Z_x(f).
\]
By Theorem~\ref{thm:latprimitive} we have $H_X t=0$.
For a component at level $y+1$, $y\in I$, we
have by \eqref{eq:lathecke}
\[
          d_A t=\frac{\nu}{(-p)^m}\,v_y f(A).
\]
\proofstep{The contradiction}
This is the required restriction as a class
by Lemma~\ref{lem:point}. Some $v_y\ne0$ has
$N_{y+1}>0$, hence some corresponding $v_y f(A)$
pairs nontrivially with its conjugate.
Thus \eqref{eq:geigen} holds with $j=m$, $a=0$,
$\mu=\nu/(-p)^m$ and $(-1)^m\mu<0$. By
Proposition~\ref{prop:latinterval} we have the
required open interval in this same collection.
Theorem~\ref{thm:conditionalgeom} rules out the
negative sign under the full hypothesis. Under
the restricted hypothesis the same contradiction
is obtained by the construction in the next
paragraph, using only the classes specified there.
This proves $H_I\ge0$ and hence
the conclusion by Theorem~\ref{thm:sign}.
\end{proof}

For a fixed $f$ this argument also identifies the
precise obstruction if a modulus is different from
one. A negative eigenvalue then exists by
Theorem~\ref{thm:sign}. Use its $t$ as above.
Its parameter $l$ in Proposition~\ref{prop:conversion}
is positive. The auxiliary interval, together
with addition, supplies a positive even integer as
in the proof of Theorem~\ref{thm:conditionalgeom}.
Indeed if the open interval only has negative
values, translating it by a sufficiently large
multiple of $l$ gives a positive open interval.
Take a positive rational there and a multiple
which is a positive even integer. The resulting
incidence carries the explicit class
$\widetilde v$ of \eqref{eq:challenge} violating
\eqref{eq:vanish}. Consequently it would suffice
to establish \eqref{eq:vanish} for these particular
classes with the relations displayed for them.
To use this to prove Ramanujan would require doing
so independently of the local moduli and producing
the relevant equivariant eigenfunctions. In
particular a coefficient action cannot be chosen
solely because it makes \eqref{eq:lateigen} easy
to realize.

\section{The incidence over its parameter space}
\label{sec:latparams}

\sectionopening{In this section, we study the
incidences of Theorem~\ref{thm:latsign} over their
parameter space: the base coordinates give regular
equations along the central fibre and along
$\widehat P$ (Proposition~\ref{prop:latregular}),
and the coefficient construction of
Section~\ref{sec:rankstate} pulls back to the
incidence (Theorem~\ref{thm:latproduct},
Lemmas~\ref{lem:latbranch} and~\ref{lem:latdensity}).
Both are used in
Sections~\ref{sec:latcoherent}--\ref{sec:latpairing}.}

Take the incidences of Theorem~\ref{thm:latsign},
with $I,C,W,B,\widehat P,\alpha$ as in
Lemma~\ref{lem:incidence}. Let $X_0$ be the
product of the original lattice models, using
for each auxiliary fourfold the model before
the two blowups of extreme surfaces. Write
$Z_0$ for the product of their supports.
All supports here are full inverse images of
$Z_0$. The construction supplies a morphism
$f:I\to X_0$. Denote the parameter space by
$B'=B\times\mathbf P^r$, its distinguished
point by $o=(b_0,[1:0:\cdots:0])$, and put
$u=\dim B'$.

\begin{proposition}\label{prop:latregular}
The joint map $(f,\alpha):I\to X_0\times B'$
is surjective. The standard affine parameters
of $B'$ at $o$ pull back to a regular sequence
along the entire fibre $I_o$. At all points of
$\widehat P$ they extend to regular equations
defining $\widehat P$ in $I$.
\end{proposition}

\begin{proof}
\proofstep{Surjectivity}
The map $W\to X_0\times B$ is surjective. In
each factor, before adjoining the parameters of
the universal divisor, the map to the original
lattice model is a composition of projections
and blowups onto the preceding spaces. For a
blowup here the image is closed and contains
the dense complement of the centers. After
adjoining the parameters we have a product
with their parameter space. The joint assertion
now follows from the surjection
$I\to W\times\mathbf P^r$ of
Lemma~\ref{lem:incidence}.

\proofstep{Flatness}
We first check that $C\to W$ is flat. Begin
with the product by $\mathbf P^1$. At a step
near the current section, the chart over the
base ring $R$ is a line with coordinate $z$,
the center having ideal $(z,t)$ with $t$ a
Cartier equation on the base. After blowing
up we have the two charts
\[
             R[z/t],\qquad R[z,v]/(zv-t).
\]
The first is a polynomial algebra and carries
the new section, so this description iterates.
The second is free over $R$ on
$1,z^i,v^j$ for $i,j\ge1$, since the relation
reduces to their span and the images under
$v\mapsto t/z$ in $R[z,z^{-1}]$ are independent.
This substitution also checks the chart equation.
Off the current center flatness persists.
Thus $C$ is flat over $W$, and $I\to C$ is flat
as a projective bundle. Since $W$ is a product
with $B$, its base coordinates form a regular
sequence after pullback to $I$ along the fibre
over $b_0$.

\proofstep{The fibre over $b_0$}
The fibre $C_{b_0}$ is integral. Indeed $W_{b_0}$
is integral, and every $D_e$ restricts to a
Cartier divisor there, possibly empty. For the
universal divisor the restricted section is
$s_0\ne0$ by construction. For an exceptional
divisor this follows from the product description.
Hence the same two charts over $W_{b_0}$ describe
the successive blowups after specialization, as
the restricted $t$ remains a nonzerodivisor.
These charts are domains with the inverse image
of the complement of the divisor dense. They
give the claimed integrality by induction.

\proofstep{Regularity along $I_o$}
Over $C_{b_0}$ the remaining equation for $I$
in the affine parameter chart is locally
\[
              w_0+t_1 w_1+\cdots+t_r w_r=0 .
\]
Here $w_0$ is nonzero on the integral scheme
$C_{b_0}$ as a section, since its relative
derivative is nonzero along $P$. Thus $t_1$
is a nonzerodivisor modulo this equation. In
fact, if $t_1$ divides a multiple of the displayed
polynomial, reducing modulo $t_1$ in a domain
shows that $t_1$ divides the other factor. The
same reasoning after setting $t_1=0$, and then
successively the other variables to zero, proves
regularity along $I_o$. This proof works on the
whole fibre, including any points away from the
smooth locus of $I$.

\proofstep{Equations of $\widehat P$}
Finally $I_o$ is smooth along $\widehat P$ by
Lemma~\ref{lem:incidence}, and $\widehat P$ is
smooth. Use \cite[Lemmas 10.106.3--4]{Stacks}
in the fibre local ring to generate the ideal
of $\widehat P$ by part of a regular parameter
system. Lifting these generators to $I$ and
appending them to the base equations gives the
assertion. One can use homogeneous equations
for the added generators. On an embedding chart
represent each by a fraction with denominator a
unit at the point, with numerator in the ideal
of $\widehat P$ on the chart. Homogenize the
numerator, multiplying by a further power of the
chart coordinate if necessary for vanishing on
$\widehat P$ globally. Indeed the restriction of
the homogeneous form vanishes after localizing at
this coordinate, so such a power exists on each
of a finite affine cover and one takes the
largest. This changes the local equations only
by unit factors.
\end{proof}

In particular, write $x_i$ for the $u$ base
coordinates translated to vanish at $o$. In
any affine chart of $I$ over their coordinate
open, the ideal of $I_o$ is generated by their
pullbacks. They satisfy no polynomial relation
with coefficients in the function field of
$X_0$, by joint dominance. The same applies
after extension of the ground field to an
algebraically closed overfield, since surjectivity
is preserved by base change and the varieties
are integral over an algebraically closed ground
field. For the latter assertion, on affine
coordinate domains any proposed zero product of
two nonzero sums after scalar extension already
uses a finitely generated coefficient subalgebra
which is a domain. Express each sum in a ground
field basis and specialize this algebra back to
the ground field keeping one nonzero coefficient
of each sum nonzero, by the Nullstellensatz.
This contradicts integrality. Nonempty overlaps
remain nonempty, giving the global assertion.

\subsection{Pulling the coefficient construction to the incidence}
\label{c14:pullback}

\sectionopening{In this subsection, we transfer
the coefficient objects of
Theorem~\ref{thm:coefficientobjects} from the
individual lattice models to the incidence $I$
(Theorem~\ref{thm:latproduct}), and check the
partition hypothesis and the density variant for
the product action (Lemmas~\ref{lem:latbranch}
and~\ref{lem:latdensity}).}

Now assume the probability action in
Theorem~\ref{thm:latsign} satisfies the hypotheses
of Theorem~\ref{thm:adeltests}. Use the full
Boolean algebra of measurable sets on each
factor, choosing $\kappa$ large enough to include
all those sets even after completion. For the
product use finite unions of rectangles with
their product probabilities. The corresponding
bounded functions are the uniform closure of
step functions on this algebra. These suffice
for all the finite exterior products in the
proof of Theorem~\ref{thm:latsign}, since the
functions in each product can be approximated
uniformly in their respective factor and there
are only finitely many factors. For sequences,
at each index choose such approximations with
error tending to zero and uniformly bounded
suprema.

\begin{theorem}\label{thm:latproduct}
Assume the family and allowed enlargements of
Proposition~\ref{prop:fieldlimits}, using Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$. On the incidence
$I$ of Proposition~\ref{prop:latregular}, with
support $f^{-1}Z_0$, the coefficient objects and
operator conclusions of
Theorem~\ref{thm:coefficientobjects} hold for
this product action. The line bundles in the
grading can include the pullbacks from the
individual lattice models, the parameter factors,
and an embedding of $I$.
\end{theorem}

\begin{proof}
\proofstep{The geometric hypotheses}
The support is nonempty by surjectivity, and the
ambient scheme is smooth there by the construction
of Section~\ref{sec:divisors}. For each lattice
model we have \eqref{eq:nearformal} by
Theorem~\ref{thm:latgeometry}. Apply
Proposition~\ref{prop:formalproduct} on $X_0$,
then Lemma~\ref{lem:formaltransfer} along the
dominant $f$. This gives \eqref{eq:nearformal} for
$I$ and the common denominator assertion for each
fixed line bundle there. Use a free abelian grading
on the indicated list and tensor powers including
dual powers. For the markings take the product of
the groups and the pullbacks of the transports.
The inverse images of the factor sheets through
a point intersect in a sheet through it with
the whole required set of generizations. This
gives \eqref{eq:sheet}.

\proofstep{The coefficient field}
We may work in a family with coefficient field
$K$ and a chosen embedding $\iota:k_0\to K$.
In this case use $K$-linear incoming categories
with a $K$-linear realization of scale one.
Indeed the $K$-scalars in
Proposition~\ref{prop:fieldlimits} have empty
support. They commute with every map in the
enlargements, and are preserved by all injections
of supports, constant embeddings and matrix
amplifications. Restrict to $k_0$ by $\iota$ in
the formal data and send the section coefficient
$\lambda$ to $\iota(\lambda^{1/Q_e})$ at level
$e$. The morphisms of the incoming categories retain their
$K$-linear action, since their matrices on
sections are direct sums of the original maps.

\proofstep{Functors of scale one}
We give the argument before the final passage
to the modules of Theorem~\ref{thm:seedaction}.
In each factor use the construction in
Theorem~\ref{thm:rankstate}, justified there by
the separate action and geometric hypotheses
as in Corollary~\ref{cor:latstate}. Stop just
after Lemma~\ref{lem:combineletters}, with
the data of Proposition~\ref{prop:letters}.
At this point one may use a precomposition of scale one
in place of the precomposition of scale $Q_e^{-d}$
in that proof. Indeed the scale is used only to
normalize the length in Theorem~\ref{thm:seedaction}.
The proportions \eqref{eq:proportion} hold
relative to the actual length of each object.

\proofstep{Successive factors}
Use these scale-one functors in succession.
This is possible in the common family by
Proposition~\ref{prop:fieldlimits}. More explicitly,
construct the action rings for successive
factors by Theorems~\ref{thm:adeltests}
and~\ref{thm:logtests} in the current enlargement,
taking the constant embedding of the preceding
data at every new step. The hypotheses on the
family persist, and constant objects and their
ranks are preserved. One may therefore start
the matrix construction in the resulting common
enlargement. After performing it for one factor
use the new enlargement as the starting point for the next.
The natural actions used in
Theorem~\ref{thm:rankstate} are available at
each step by \eqref{eq:externalaction} applied
to the constant operator rings. The enlargement
at each step
is fixed independently of $e$.

\proofstep{Commuting actions}
For two successive functors $S,T$, natural
endomorphisms $a$ of $S$ and $b$ of $T$ act on
$TS$ by $T(a_V)$ and $b_{SV}$. They commute by
naturality of $b$. Their scalar structures both
send $\lambda$ to $\lambda^{1/Q_e}$ times the
identity by linearity of the functors. If $a,b$
are projections of the respective sets $E,F$, then
by exactness and naturality for the inclusion,
and by the two rank formulas,
\[
  \operatorname{im}(T(a_V)\,b_{SV})
     =\operatorname{im}\big(b|_{T(\operatorname{im}a_V)}\big),
  \qquad
  \ell\big(\operatorname{im}(T(a_V)\,b_{SV})\big)
     =\mu_2(F)\mu_1(E)\ell(V).
\] This proves the corresponding properties
for any finite list by induction. Precompose the
whole list just once with the functor of scale
$Q_e^{-\dim I}$ of Section~\ref{sec:state},
using the scale-one realization of the incoming
category. The proportions remain unchanged.

\proofstep{Formal sections}
Pull back the formal sections from each factor.
The pullback is defined on the full inverse
image support, since the ideal defining the
product may be taken as the sum of the
pulled-back ideals. Thus at any finite order
each factor maps to the same order on $I$.
The marked sections retain the compatibility
of Section~\ref{sec:formalop}. In the natural
endomorphism algebra of the composite take the
products of the commuting images of the respective
formal sections $\mathsf A_e,\mathsf H_e$, of the
translations $U_e(\eta)$, and on rectangles
of the projections $E_e(B)$. Use products of
the pulled-back scalar forms $c_0,c_2$, nonzero
by dominance and integrality.

\proofstep{The data of Proposition~\ref{prop:letters}}
Take the tensor product of the coefficient spaces $U$
over $k_0$, and the external products of the
sections $\phi_B$ on rectangles. Define
$\lambda_e$ on pure tensors by multiplying the
factor images, then extend linearly. On each
rectangle \eqref{eq:linearsymbol}, the two
identities for $\mathsf A_e,\mathsf H_e$ and the translation laws follow
by multiplication, using commutation across
factors. For a finite disjoint union of rectangles
use sums for $\phi_B,E_e(B)$. These are independent
of the decomposition by passing to the common
partitions in the individual factors. All the
identities follow by finite additivity and
orthogonality. This gives the data of
Proposition~\ref{prop:letters} with the required
single scalar denominator, and
Theorems~\ref{thm:seedaction} and~\ref{thm:compactcolour}
give the claimed conclusion, including
\eqref{eq:rootscale} with $d=\dim I$.
\end{proof}

This transfer uses the formal sections on the
original factors. The pullbacks of their ample
lines need not be ample on $I$, so the negative
conormal filtration used to produce those sections
is not asserted on the incidence.

\begin{lemma}\label{lem:latbranch}
Assume in addition to Theorem~\ref{thm:adeltests}
that the list has only finitely many real entries,
and for every $h\in\mathcal D$, at all but finitely
many nonarchimedean entries the matrix $\rho_v(h)$
has integral entries in $\Q_\ell$. Then the
partition hypothesis of Section~\ref{sec:colours}
holds for the full Boolean algebra, and for finite
products with the rectangle algebra above.
\end{lemma}

\begin{proof}
\proofstep{Choices before the test sets}
Fix $\Delta,\epsilon$ in that hypothesis. Since
the cocycle is countably valued, there is a finite
nonempty set $H\subseteq\mathcal D$ such that on a
set of measure at least $1-\epsilon/2$,
$b(\gamma,z)\in H$ simultaneously for
$\gamma\in\Delta$. Discard any exceptional null
set of the coordinate identities. Fix a finite
list $V$ containing the real entries and all
entries exceptional for some $h\in H$.
For $v\in V$ let $L_v\ge1$ bound the operator
norms of the corresponding matrices in the
maximum norm. These choices precede the
specification of any test sets.

\proofstep{Cells}
Now take any finite list of test sets and the
partition $P$ they generate. Use the compact
restriction argument of \eqref{eq:apartcoords}
on the retained set with additional loss at
most $\epsilon/2$. This gives a compact $U$,
a finite list $V'$ of coordinates and a positive
lower bound for the separation of distinct
$P$-values on $U$ in these coordinates. Partition
$U$ by the simultaneous cuts $C_j$ in
$V\cup V'$ of sufficiently small mesh in each
coordinate. Compactness and the ball count of
Section~\ref{sec:adeltests} give finitely many
cells. The separation implies every test is
exactly a union of cells on $U$.

\proofstep{Branching}
For a fixed source cell and $\gamma$, consider
its points with $b(\gamma,z)=h$ whose images
lie in $U$. At an entry outside $V$, any two
such points have difference in
$(B^j\Z_\ell)^{d_v}$ in that column. Integrality
preserves this condition, so there is only one
possible target cut there. At $v\in V$ the
image differences are bounded by $L_vB^{-j}$,
using the diameter of a source cell in that
column. The ball count gives at most
$\lceil 4L_v\rceil^{d_v}$ possible target cuts.
Consequently the branching is bounded by
\[
                   |H|\prod_{v\in V}\lceil 4L_v\rceil^{d_v},
\]
independently of the test sets.

\proofstep{Products}
In a product,
write the tests as finite unions of rectangles.
Apply the assertion to their respective factors
using projected translation lists and dividing
the allowed loss by the number of factors. Take
products of the cells. The losses add and the
branching bounds multiply.
\end{proof}

\begin{lemma}\label{lem:latdensity}
For this product and pullback, the linear section
data $\lambda^0,p_B,m_\eta$ used before
Lemma~\ref{lem:combineletters} can also be used
with arbitrary systems of projections satisfying
\eqref{eq:density}, with a separate finite bound
for each object. One still obtains the maps
$\alpha_Y$, the indicator identity and
\eqref{eq:movelinear} on a scale-one functor.
\end{lemma}

\begin{proof}
\proofstep{One factor}
For one factor replace the equality of ranks in
the simple function argument of
Theorem~\ref{thm:rankstate} by
\[
      \operatorname{rk}Z_Y(b)
             =\sum_j\operatorname{rk}(a_j)
                          \operatorname{rk}P_Y(B_j)
             \le c_Y\int_\Omega\operatorname{rk} b(z)\,d\mu(z).
\]
This still kills every sequence of vanishing
integrated rank for the action of $D_0$.
The ensuing matrix construction works unchanged
since it uses the bound \eqref{eq:universalmatrix}
for this action and the finite length of $Y$.
Translation of partitions and the naturality
calculation require no equality of ranks.

\proofstep{Two factors}
For two factors use the projections
$P_Y(B\times\Omega_2)$ on $Y$ and
$J_1(P_Y(\Omega_1\times B'))$ on $J_1Y$.
Both satisfy \eqref{eq:density} for their
respective marginals. Use $J=J_2J_1$ and on
the tensor product of the two coefficient spaces put
\[
   \alpha_Y(l_1\otimes l_2)=
      \alpha^{(2)}_{J_1Y}(l_2)\,
                          J_2(\alpha^{(1)}_Y(l_1)).
\]
This is balanced and semilinear since both maps
use the same scalar embedding. The first factor
action commutes with the second marginal projections
by \eqref{eq:movelinear} applied to the original
second marginal projections, which preserve all
first marginal projections. Hence after $J_2$ it
also commutes with the second action. Indicators
of rectangles give $J(P_Y(B\times B'))$.
Take products of the section maps and of the
translation maps, using the tensor product on
coefficients. Translation on a rectangle is
componentwise, and \eqref{eq:movelinear} twice
gives the desired identity. To see that the
indicator elements themselves extend by finite
additivity, the single-factor elements $p_B$
are the images of indicator functions, so they
are additive before applying any $\alpha_Y$.
Common refinements give the same assertion on
rectangles. The section identity for rectangles
extends by the same additivity. Iterate and
pull back the formal sections as in the theorem.
\end{proof}

\section{A coherent-sheaf form of the averaging obstruction}
\label{sec:latcoherent}

\sectionopening{In this section, we restate the
obstruction \eqref{eq:challenge} of
Theorem~\ref{thm:latsign} on a Grothendieck group
of coherent sheaves with coefficients. Frobenius
eigenspaces lift cycle classes
(Proposition~\ref{prop:latlift}), derived
restriction to the test variety computes the
relevant degree (Theorem~\ref{thm:latprobe}), and
the averaging hypothesis may be replaced by
\eqref{eq:latcoherent}
(Corollary~\ref{cor:latcoherent}), which is
reduced further in Section~\ref{sec:latcancel}.}

For the classes \eqref{eq:challenge} we obtain a
vanishing relation for differences of twists
on a Grothendieck group, with an Euler
characteristic that still detects the prescribed
test. We need neither a comparison theorem for the
Chow groups of arbitrary singular supports nor a
moving lemma respecting all markings.

\subsection{A lift using the Frobenius grading}
\label{c14:frobenius}

\sectionopening{In this subsection, we lift cycle
classes with coefficients to Frobenius eigenspaces
of $\mathcal G_Z(X)$ and show that the lift turns
intersection with $c_1(L)$ into the logarithm of
twisting by $L$ (Proposition~\ref{prop:latlift},
Corollary~\ref{cor:latdifference}).}

Temporarily let $X$ be an integral projective
scheme of dimension $D$ over $k=\overline{\mathbf F}_p$,
smooth along a closed subset $Z$. Use coefficients
$M$ with the transports of \eqref{eq:weighted}.
For each integral closed $Y\subseteq Z$ use the
group $G_Y(X)$ of coherent sheaves on $X$ supported
set-theoretically on $Y$, with the exact sequence
relations. Define
\[
 \mathcal G_Z(X)=
   \left(\bigoplus_{Y\subseteq Z}G_Y(X)\otimes_{\Z}M_Y\right)
       \Big/\left\langle
   [\mathcal V,v]_Y-
       [\mathcal V,t_{Y,Y'}v]_{Y'}:
          Y'\subseteq Y,\ \operatorname{Supp}\mathcal V\subseteq Y'
                              \right\rangle .
\]
Here $[\mathcal V,v]_Y=[\mathcal V]\otimes v\in G_Y(X)\otimes_{\Z}M_Y$. Filter by
$D^j$ generated by tensors with sheaf support of
codimension at least $j$ in $X$. Write $\Phi$
for absolute Frobenius pullback on the sheaf
variable, and $T_L$ for tensoring by a line $L$,
so $T_L^{-1}=T_{L^\vee}$. Both act on the quotient since
they preserve all indicated supports, and
Frobenius is flat along $Z$ by regularity
\cite[Lemma 51.17.6]{Stacks}.

\begin{proposition}\label{prop:latlift}
Put
\[
       E_j(T)=\prod_{\substack{0\le i\le D\\i\ne j}}
                      \frac{T-p^i}{p^j-p^i},
       \qquad
       \partial_L=-\log T_{L^\vee}
               =\sum_{r=1}^{D}\frac{(1-T_{L^\vee})^r}{r}.
\]
The $E_j(\Phi)$ are complementary projections,
and on the codimension-$j$ part of
\eqref{eq:weighted} the assignment
\begin{equation}\label{eq:latlift}
       [Y,v]\longmapsto
             \mathfrak c_j[Y,v]=E_j(\Phi)[\cO_Y,v]_Y
\end{equation}
is well defined, with image in the $p^j$ eigenspace.
For any such cycle class $z$ one has
\begin{equation}\label{eq:latchern}
         \mathfrak c_{j+1}(c_1(L)z)=
                                \partial_L\mathfrak c_j(z).
\end{equation}
The left side is understood to be zero beyond
codimension $D$.
\end{proposition}

\begin{proof}
\proofstep{The projections}
The proof of Proposition~\ref{prop:eulerlimit}
gives on each summand
$(\Phi-p^j)D^j\subseteq D^{j+1}$. All sheaves
used in its generic length computation remain
supported on the same $Y$. The same computation
gives $(1-T_{L^\vee})D^j\subseteq D^{j+1}$,
since tensoring preserves the lengths. Indeed the expansion into generic
lengths, followed by the coefficient relation
for each smaller integral support, holds in
$\mathcal G_Z(X)$. Thus the logarithm terminates,
and $\prod_{i=0}^D(\Phi-p^i)=0$ proves the claims
on projections by interpolation. In particular
$E_j(\Phi)D^{j+1}=0$, and $E_j(\Phi)$ induces the
identity on $D^j/D^{j+1}$.

\proofstep{Well-definedness}
Modulo $D^{j+1}$ the map on codimension-$j$
cycles given by $[\cO_Y,v]_Y$ kills the divisor
of a rational function with a transported
coefficient on an integral variety $Y'$ of
codimension $j-1$. Write the function as a ratio
of two nonzero sections of the same line bundle
on $Y'$ by homogenizing numerator and denominator
in an affine coordinate chart. For either section
the structure sheaf of its zero divisor represents
$[\cO_{Y'}]-[L'^\vee]$ with $L'$ this line bundle,
by injectivity on the integral variety. These
two classes are equal in $G_{Y'}(X)$ by extension
along the closed immersion. Their generic length
expansions modulo $D^{j+1}$ are exactly the
multiplicities of the two effective Cartier
divisors, with the same transported coefficient.
Their difference is the divisor of the ratio.
This gives well-definedness after applying $E_j(\Phi)$.

\proofstep{First Chern classes}
On cycles of codimension $j$, $1-T_{L^\vee}$
induces $c_1(L)$ in the next graded piece.
This follows by the same zero divisor calculation
for a generated line, using a section nonzero at
the generic point. For an arbitrary line write
it as the difference in the Picard group of
two generated lines by twisting high enough.
The product of two differences of twists raises
the filtration index by two, so the calculation
is additive on this graded piece.
The logarithm gives the same graded action.

\proofstep{Weights}
One has
\[
             \Phi T_{L^\vee}=T_{L^\vee}^{\,p}\Phi,\qquad
             \Phi\partial_L=p\partial_L\Phi .
\]
The first equality follows by pullback of the
transition functions and the second by the
finite logarithm identity on unipotent operators.
Thus the two sides of \eqref{eq:latchern} both
have weight $p^{j+1}$ and coincide modulo
$D^{j+2}$. Their difference is zero, since
$E_{j+1}(\Phi)$ kills that subgroup.
\end{proof}

\begin{corollary}\label{cor:latdifference}
If $z$ has codimension $j$ and
$\prod_{i=1}^u c_1(L_i)z=0$, then for
$\zeta=\mathfrak c_j(z)$,
\[
                 \prod_{i=1}^u(1-T_{L_i})\zeta=0 .
\]
In particular this holds with $X=I$ for
$\widetilde v$ in \eqref{eq:challenge}, where the
$L_i$ are pullbacks under $\alpha$ of the parameter
hyperplane lines, each repeated according to the
dimension of the corresponding projective space.
\end{corollary}
\begin{proof}
The logarithms commute, and $1-T_L$ is
$\partial_L$ times an invertible polynomial in
$\partial_L$ with constant coefficient $-1$,
by the finite expansion of $1-\exp(\partial_L)$.
Apply \eqref{eq:latchern} repeatedly.
\end{proof}

\subsection{A test by derived restriction}
\label{c14:restriction}

\sectionopening{In this subsection, we define the
derived restriction $i^!$ to a smooth test variety
$J$, show that $P_J=\chi(J,-)\,i^!$ computes
degrees on the Frobenius eigenspace
(Lemma~\ref{c14:lem-PJ}), and apply it to the
class of \eqref{eq:challenge}
(Theorem~\ref{thm:latprobe},
Corollary~\ref{cor:latcoherent}).}

Let $J$ be a smooth integral projective $d$-fold
contained in $Z$ with a chosen marking at its
generic point, so we have a trivialization over
$J$. Write $i:J\hookrightarrow X$. There is a map
\[
       i^!:\mathcal G_Z(X)\longrightarrow
                      G_0(J)\otimes_{\Z} M
\]
defined by taking the alternating sum of the
coherent sheaves
$\mathcal{T}or^{\cO_X}_r(\mathcal V,\cO_J)$ on
$J$ and expressing the coefficient in the
trivialization of $J$. For a symbol on $Y$ the
support lies in $Y\cap J$.
The two coefficient coordinates differ by a
constant transport on each connected component
of this intersection. Indeed the comparison is
constant from the generic point of any irreducible
component by transitivity and these constants
agree at any meeting. A coherent sheaf supported
on a finite disjoint union of closed sets splits
canonically into its parts there by restriction
to the complements of the other sets and gluing
with zero off the support. Thus the prescription
makes sense even with different transports on
different connected components.

These Tor groups vanish in degrees above $D-d$
by the local Koszul resolution for the regular
embedding. The Tor exact sequence makes the
prescription additive. It respects the relations
for nested supports by transitivity, commutes
with twisting by restriction of lines, and
commutes with Frobenius on both sides. For the
last assertion use locally a free resolution of
$\mathcal V$ and restrict to $J$. Pullback by
Frobenius on $J$ preserves the homology computation
by flatness. The terms are the same as if one
first pulled the resolution back by Frobenius
on the smooth neighborhood in $X$, where the
result still resolves the pulled-back sheaf by
flatness. These identifications are natural
under comparison of resolutions, and Frobenius
fixes the underlying points.

Write $P_J=\chi(J,-)\,i^!$, extended linearly in
the coefficient.

\begin{lemma}\label{c14:lem-PJ}
For every $w\in\mathcal G_Z(X)$,
\begin{equation}\label{eq:latprobe}
       P_J(E_d(\Phi) w)
                      =\int_J\operatorname{ch}_d(i^! w).
\end{equation}
\end{lemma}

\begin{proof}
On the smooth projective $J$ the Chern
character in degree $r$ after Frobenius pullback
is $p^r$ times the original one by the splitting
calculation of Section~\ref{sec:latnumbers} and
additivity. Here coherent classes admit finite
vector bundle resolutions. Resolve successively
using generated high twists, and stop after $d$
steps, since the remaining kernel is locally free
by \cite[Proposition 10.110.1]{Stacks} on the regular
local rings and dimension shifting in a free
resolution. Thus $E_d$ kills all Chern character
terms of lower degree and fixes degree $d$.
Apply \cite[\S7, p.~113]{BSRR}, using the constant
term one of the Todd class. The polynomial $E_d$
here uses all the indices through $D$, which
suffices since $d\le D$.
\end{proof}

\begin{theorem}\label{thm:latprobe}
On the incidence of \eqref{eq:challenge} in
Theorem~\ref{thm:latsign} let $J=\widehat P$
and $\zeta=\mathfrak c_d(\widetilde v)$.
Then
\begin{equation}\label{eq:latprobevalue}
                  P_J(\zeta)=\deg(\widetilde v|_J).
\end{equation}
In particular, for the same test $g'$,
\[
      \prod_{i=1}^u(1-T_{L_i})\zeta=0,\qquad
                    \mathfrak m(g'P_J(\zeta))\ne0 .
\]
These identities concern the class that would
arise from a negative sign in the construction
of Section~\ref{sec:latinterval}.
\end{theorem}

\begin{proof}
\proofstep{Reduction to a neighborhood of $J$}
By Corollary~\ref{cor:latdifference} it suffices
to prove \eqref{eq:latprobevalue}. In the computation
we may omit any cycle supported away from $J$.
Its restriction vanishes, and the sheaves defining
its lift and all the Frobenius pullbacks have the
same disjointness, hence give zero under $i^!$.
More generally it suffices to write the cycle on
an open neighborhood of $J$ and take closures
of representatives there. On an integral subvariety
of the open take the coordinate of its closure,
which has the same generic point. For markings
pulled back along a proper morphism the image
of that closure is the closure of the image,
by continuity and closedness. Rational functions
on integral subvarieties in the open are rational
functions on their closures. The divisor relations
lift up to components outside the open and use the
same coefficient at the generic point. Thus equality
on the open gives equality modulo cycles outside
it, also with the transported coefficients.

\proofstep{The factors}
Index the factors in Corollary~\ref{cor:productsign}
by $k$. In each use $X_k$ for the variety at
the start of the proof of
Proposition~\ref{prop:conversion} after the possible
multiplication by $\mathbf P^1$ for $a=0$.
Thus the adjusted parameters satisfy $a_k\ge1$,
$d_k=j_k+a_k$, the components $Z_{ki}$ have
dimension $d_k$, and $t_k$ is a linear combination
of them with coefficients. The original test
variety in this factor is $Z_{ki_k}$. Write
$U_k,V_k$ for the classes $U,V$ of that construction.
We have $d=\sum_k d_k$ and
$J\simeq\prod_k Z_{ki_k}$.

\proofstep{The neighborhood and the representatives}
First remove all exceptional divisors in the
successive section blowups on $C$, which miss
$R$. On a neighborhood of $R$ the map to
$W\times\mathbf P^1$ is the original product
chart, and $y$ of \eqref{eq:conic} is supported
away from it. Restrict also to the open avoiding
the blowup centers in the point slices of
Proposition~\ref{prop:conversion}. This open
contains the test since its slices were unused.
On the whole inverse image in the incidence, a
projective bundle over the remaining chart, the map to
$\prod_k X_k$ is smooth near $J$, being given
by products with projective factors, open
restrictions and a projective bundle projection.
The class $\widetilde v$ there is the pullback
of the external product of the expressions
\[
                   \sum_{r=0}^{a_k}
                   (-1)^r U_k^r V_k^{a_k-r} t_k
\]
on the corresponding products. In particular
each term before the divisor operations is the
flat pullback of $\prod_k Z_{ki}$ for a tuple
of indices, with the given coefficient. Such
a pullback is integral when nonempty, by the
same product and projective bundle description.
Its closure is supported over the specified
product of components, with their pulled-back
sheet. The divisor lines in this expression
extend on $I$ by pullback along the original
maps. We can therefore take these closure cycles
and apply the divisor operations on them before
lifting, by the open restriction observation
and \eqref{eq:latchern}.

\proofstep{One term}
For one such term use $w$ for its structure
sheaf class with the indicated coefficient and
the divisor operations replaced by $\partial$.
By \eqref{eq:latchern} its lift is $E_d(\Phi)w$.
Indeed each $\partial$ raises the weight index
by one, killing the last eigenspace, so for
a product of $r$ of them the projection to
index $d$ keeps precisely the component of index
$d-r$ of the argument.
After restriction to $J$ and taking Chern
character, $\partial_L$ acts as multiplication by
$c_1(L|_J)$, by the finite logarithm of the
exponential of that class. In particular every
term with a positive power of $V_k$ gives zero
since the new projective coordinate is fixed on
the test. It remains to compute the contribution
of the product of $(-U_k)^{a_k}$.

\proofstep{Derived restriction of a product}
By flatness on the chosen open, the derived
restriction of the structure sheaf before these
operations is the exterior product of the derived
restrictions of $\cO_{Z_{ki}}$ to $Z_{ki_k}$
inside $X_k$. Indeed locally pull back the
Koszul resolutions by flatness and then tensor
with $\cO_J$. The resulting complexes are the
external tensor products of the corresponding
restricted complexes, with their homology
decomposition by tensoring over a field. The
description is compatible on overlaps by the
conormal description in Lemma~\ref{lem:lattor}.
The coefficients transform on the intersections
by the same markings in both descriptions.

\proofstep{The excess bundles}
For each $k$ a nonempty such intersection $D_k$
is smooth, with the common tangent intersection
equal to its tangent bundle. This follows from
Theorem~\ref{thm:latexcess} and remains true
after taking products with $\mathbf P^1$. In the
auxiliary fourfold it follows from the transverse
divisors or the self-intersection in
Proposition~\ref{prop:latinterval}. Write
$\mathcal E_k$ for the excess normal bundle,
of rank $e_k=\dim D_k-a_k$. The restricted
alternating class on the test factor is
\[
              (j_k')_*\sum_h(-1)^h
                          [\bigwedge^h\mathcal E_k^\vee],
               \qquad j_k':D_k\hookrightarrow Z_{ki_k},
\]
by the local argument of Lemma~\ref{lem:lattor}.
If necessary use this formula on each connected
component with its own transport. An empty
intersection contributes zero.

\proofstep{Chern characters}
The Chern character of this pushed-forward
class has no terms below codimension
$\operatorname{codim}(D_k,Z_{ki_k})+e_k=j_k$.
Its term in that codimension is
$(j_k')_* c_{e_k}(\mathcal E_k)$, interpreted
on the fundamental class of $D_k$. In fact apply
\cite[\S7, p.~113]{BSRR} to this closed immersion
between smooth projective varieties. The source
character starts in degree $e_k$ with the top
Chern class by the exterior power computation in
Lemma~\ref{lem:lattor}, and both Todd classes
start with one. Thus after multiplication by
$(-U_k|_{Z_{ki_k}})^{a_k}$ the degree-$d_k$
term has integral precisely the degree of the
Chow restriction with that multiplier, by the
excess formula \cite[III, Corollary 5.8]{KrInt}.
The same is true after exterior product since
the Chern character is multiplicative and degrees
of products of zero-cycles multiply. For the
first property resolve by vector bundles and
use the splitting calculation on their tensor
products. The second follows by counting points
over the algebraically closed field. This computes
\eqref{eq:latprobe} term by term, and proves
\eqref{eq:latprobevalue} by addition.
\end{proof}

\begin{corollary}\label{cor:latcoherent}
In Theorem~\ref{thm:latsign} it is sufficient
to replace the averaging assumption by the
following implication on the indicated incidences
and their specified tests
\begin{equation}\label{eq:latcoherent}
      \prod_{i=1}^u (1-T_{L_i})\zeta=0
        \quad\Longrightarrow\quad
      \mathfrak m(g P_J(\zeta))=0
                        \quad\text{for every }g\in\mathcal M ,
\end{equation}
for $\zeta$ in the $p^d$ eigenspace of
$\mathcal G_{f^{-1}Z_0}(I)$.
\end{corollary}

\begin{proof}
A failure of the sign gives the specific
\eqref{eq:challenge} by the argument after
Theorem~\ref{thm:latsign}. Theorem~\ref{thm:latprobe}
then contradicts \eqref{eq:latcoherent}. This
argument does not require \eqref{eq:latprobevalue}
for other Chow classes.
\end{proof}

\section{Cancellation of the common charge}
\label{sec:latcancel}

\sectionopening{In this section, we reduce
\eqref{eq:latcoherent} of Section~\ref{sec:latcoherent}
to estimates on finite lists of coherent symbols.
The charges $M_{E,N}$ isolate the pairing with the
test variety (Lemma~\ref{lem:latpure}), and
Proposition~\ref{prop:latcriterion} gives the
resulting criterion, whose hypotheses are verified
in Section~\ref{sec:latpairing}.}

The Frobenius projection of Theorem~\ref{thm:latprobe}
allows us to cancel two normalizations of the
pairing exactly.

\subsection{Separating the translations}
\label{c14:translations}

\sectionopening{In this subsection, we split the
derived restriction of a symbol according to the
translations $\eta$, define the charges
\eqref{eq:latmixed}, and show that on projected
symbols they compute $P_J$ exactly
(Lemma~\ref{lem:latpure}).}

Use $X,Z,D,i:J\hookrightarrow X$ as in
Section~\ref{sec:latcoherent}, now with the
translation action on the coefficient spaces of
Section~\ref{sec:bloch}. Take a symbol
$S=(Y,\mathcal V)$ of $\mathcal G_Z(X)$, fixing
the coordinate at the generic point of $Y$ once
for each $Y$. Group the summands of the alternating
Tor class on $J$ by the group element $\eta$
taking the transported generic marking to the fixed
marking on $J$. This uses the markings even
if the action has a kernel. In coefficient
coordinates the transport is $\rho(\eta)$. Denote the resulting
classes in $G_0(J)$ by $R_\eta(S)$. By the connected
component argument preceding \eqref{eq:latprobe},
$R_\eta(S)\ne0$ for only finitely many $\eta$. The
definition is additive on the sheaf variable
for each fixed $Y$. On its formal rational
linear combinations it satisfies
\[
                R_\eta(\Phi S)=\Phi_J R_\eta(S)
\]
by the same resolution argument. If $S$ is
changed by tensoring with a coherent sheaf $N$
locally free around $Z$, the result is
$R_\eta(S)\otimes i^*N$ by local freeness.
Write $\Pi S=E_d(\Phi)S$, using the polynomial
of Proposition~\ref{prop:latlift} on the sheaf
variable while retaining $Y$ in every term.

Use $\chi_\infty$ of Proposition~\ref{prop:eulerlimit}
with twist zero, extended to rational classes.
For such $N$ of constant positive rank $r$ near
$Z$ put
\[
 b_{\eta,N}(S)=
        r^{-1}\chi_\infty\big(i_*(R_\eta(S)\otimes i^*N),0\big).
\]
With $\mathcal E$ denoting the probability
Boolean algebra, define a charge for every
$E\in\mathcal E$ by
\begin{equation}\label{eq:latmixed}
           M_{E,N}(S,A)=
              \sum_\eta \mu(E\cap\eta A)b_{\eta,N}(S),
                    \qquad A\in\mathcal E .
\end{equation}
A charge here is a real finitely additive set
function of bounded total variation. We also
allow finite rational linear combinations in $S$.

\begin{lemma}\label{lem:latpure}
For every symbol and every such $N$,
\[
      b_{\eta,N}(\Pi S)=\chi(J,R_\eta(\Pi S)).
\]
In particular for $u$ a step function,
\begin{equation}\label{eq:latpairtest}
     \int u\,d M_{E,N}(\Pi S,-)
       =\int_E P_J([\Pi S,u])\,d\mu .
\end{equation}
Here the expression on the right uses the same
construction with ordinary functions as coefficients.
\end{lemma}

\begin{proof}
On the $d$-fold $J$ let $D^j$ now denote its own
support filtration. The operator $E_d(\Phi_J)$
maps $G_0(J)_{\Q}$ into $D^d$. Indeed its factors
$\Phi_J-p^j$ for $j=0,\ldots,d-1$ successively
raise the filtration by Proposition~\ref{prop:eulerlimit}.
The remaining factors preserve it. Consequently
$R_\eta(\Pi S)$ is a rational linear combination
of classes of sheaves supported at closed points.
For any such class $x$ one has $x\otimes i^*N=r\,x$,
by a composition series. Pushing it
to $X$ gives a class in $D^D$ there, on which
$\chi_\infty(-,0)=\chi(X,-)$ by \eqref{eq:projectiond}.
Euler characteristics agree on $J$ and upon
pushforward. This proves the first equality.
For $u=1_A$ the second assertion is the definition
of the transport, since $\rho(\eta)1_A=1_{\eta A}$.
Extend by linearity.
\end{proof}

This lemma applies before taking any limit in a
sequence $N_n$ of increasing rank. In particular,
suppose one takes two families of charges on
unprojected symbols
\begin{equation}\label{eq:latboth}
     \sigma_{0,n}(S,A),\qquad
     \sigma_{E,n}(S,A)=
                \sigma_{0,n}(S,A)+M_{E,N_n}(S,A)
\end{equation}
and for each fixed $S,A$ takes both limits along
a common filter, when they exist. On projected
symbols the difference is already independent of
$n$. Thus the limiting difference gives the right
side of \eqref{eq:latpairtest} exactly. It suffices
even to know existence of limits after the finite
combinations $\Pi S$. No uniform rate over the
sets $A$ or the translates is needed.

\subsection{Finite lists of coherent symbols}
\label{c14:lists}

\sectionopening{In this subsection, we apply
Theorem~\ref{thm:finitetest} to finite lists of
coherent symbols, and state the resulting
sufficient criterion for \eqref{eq:latcoherent}
(Proposition~\ref{prop:latcriterion}).}

Use a finite list $\mathcal I$ of symbols $S$
as above, as a list of sources with the convention
that the actual source class is $[\Pi S,u]$.
Every $\zeta$ in \eqref{eq:latcoherent} is represented
on some such list, by applying the projector to any
representative. For target relations take a finite
list $\mathcal J$ from the defining presentation
of $\mathcal G_Z(X)$. The columns are given by
exact sequences of coherent sheaves on $X$
supported set-theoretically on $Y$, and transports
to smaller supports with their respective group
elements.
Use
\[
        D_{\mathcal I}(S)=
           \prod_{i=1}^u (1-T_{L_i})\Pi S
\]
expanded as a formal sum, and $Q_{\mathcal J}$
for the relation columns. Let $\mathcal K$ be
the finite set of symbols occurring in these two
matrices. The coefficient entries of the matrices
are finite rational combinations of translations.
Write $P_{\mathcal I}$ for the row vector with the
$S$ entry $\sum_\eta\chi(J,R_\eta(\Pi S))\rho(\eta)$.
Thus $P_{\mathcal I}$ also has this property.
Theorem~\ref{thm:finitetest} and its proof apply
verbatim to these matrices. In particular these
finite estimates for every pair of lists imply
\eqref{eq:latcoherent} for arbitrary coefficients
in $\mathcal M$.

For an additive map $q$ on $K_0(\mathcal D)$ write
$q(w;S,A)$ for its value on a symbol and set, and
extend to formal rational sums of symbols by
linearity. When stating its requirements we need
the symbols in $\mathcal K$ and the intermediate
symbols
\[
              T_{\sum_{i\in F} L_i}\Pi S
          \qquad(F\subseteq\{1,\ldots,u\},\ S\in\mathcal I)
\]
expanded, using additive notation for tensor
products of lines. Here $q$ is real valued and
for each $w,S$ gives a charge in the set variable.
For an inclusion $Y'\subseteq Y$ denote by
$\eta_{Y,Y'}$ the translation from the chosen
coordinates for $Y$ to those for $Y'$.

\begin{proposition}\label{prop:latcriterion}
Fix the two lists. Use the cube hypotheses of
Corollary~\ref{cor:finitecube} with $s=u$, grouped
into blocks by the projective factors of the
parameter space. For every sufficiently small
$\delta$ suppose there are such cubes and maps
$q$ for two choices, the first common and the
second for each $E\in\mathcal E$. Assume the
following properties.
\begin{enumerate}
\item For every $w$ the charges are additive in
the exact sequences of $\mathcal J$ and obey
\[
  q(w;(Y,\mathcal V),A)=
    q(w;(Y',\mathcal V),\eta_{Y,Y'}A)
\]
for the indicated inclusions in $\mathcal J$.
\item On the intermediate symbols, twisting $w$
by the product of the cube twists in the block
of $i$ gives the same charge as twisting the
symbol by $L_i$, whenever this adds index $i$
to the subset $F$.
\item At the distinguished corner the first and
second charges on projected sources are the two
limits in \eqref{eq:latboth} respectively. It
suffices that their difference, second minus
first, be $M_{E,N}(\Pi S,-)$ for any allowed $N$.
\item The mass bounds of Corollary~\ref{cor:finitecube}
hold for the projected sources and the targets
in $\mathcal K$, uniformly in $E$ and in the two
choices.
\end{enumerate}
Then \eqref{eq:finiteestimate} holds for the
two lists.
\end{proposition}

\begin{proof}
Use $q_{\mathcal I}(w)_S=q(w;\Pi S,-)$ and
$q_{\mathcal K}(w)_S=q(w;S,-)$. The first
condition gives $Q_{\mathcal J}^*q_{\mathcal K}=0$
by evaluation on indicators. In fact translating
$1_A$ by $\eta_{Y,Y'}$ gives $1_{\eta_{Y,Y'}A}$,
which is the direction needed for the dual
relation. The second condition gives the last
identity of \eqref{eq:classcharges} by expanding
the alternating sum over subsets. By
Lemma~\ref{lem:latpure} the third condition gives
exactly $L_E-L_0=\int_E P_{\mathcal I}$ on step
functions. This proves the corner identity of
\eqref{eq:classcharges}. Apply
Corollary~\ref{cor:finitecube} with the indicated
bounds.
\end{proof}

The criterion is unchanged if the first choice of
cube depends on $E$, provided the difference
condition and both bounds remain uniform.
Indeed the proof of Corollary~\ref{cor:finitecube}
subtracts the two estimates separately at each
$E$. It is also sufficient to bound all the finitely
many expanded source symbols, since the coefficients
of $\Pi$ are fixed independently of $\delta$.

In particular the normalizations in
\eqref{eq:latboth} cannot change the desired
test. The substantial remaining requirements are
to produce the cubes with their maps $q$, and
to realize the two corner charges for the same
tolerances. A construction which gives only the
first charge would give no term involving the
intersection with $J$.

\section{A pairing for arbitrary complexes of operators}
\label{sec:latpairing}

\sectionopening{In this section, we construct the
additive maps $q$ and the bounds required in
Proposition~\ref{prop:latcriterion}. A supremum
over filtrations gives a charge on cohomology
(Lemma~\ref{lem:latrank}); a bar complex with the
formal operators of Theorem~\ref{thm:latproduct}
gives the cohomology objects
(Lemma~\ref{c14:lem-bar}); a finite complex of
negative twists gives a bound uniform in the object
tested (Lemmas~\ref{lem:latretract}
and~\ref{c14:lem-pairbound}); and
Theorem~\ref{thm:latpairing} and
Proposition~\ref{prop:latdiscard} give the
pairing and its passage to the finite corner.
Section~\ref{sec:latuncut} uses these results.}

We do not yet impose a value at the distinguished
corner. In particular the maps must be defined
even on complexes where the operators associated
with sets satisfy no projection relations.

\subsection{A rank for systems of endomorphisms}
\label{c14:rank}

\sectionopening{In this subsection, we define the
rank $r(U,A)$ of a system of endomorphisms as a
supremum over filtrations, and show that it is a
charge, additive in exact sequences
(Lemma~\ref{lem:latrank}).}

Work in any abelian category with a nonnegative
additive length, using objects of finite real
length. Take a universe in which the subobjects
of a fixed object form a set up to isomorphism.
Let $\mathcal E$ be a Boolean algebra,
and equip $U$ with arbitrary endomorphisms
$T_A$, $A\in\mathcal E$. Maps of such objects
are required to commute with each of the specified
endomorphisms. Kernels and cokernels then inherit
endomorphisms, and the category is abelian by
computing images and coimages on the underlying
objects. Say the system on an object is a
\emph{system of projections} if
\[
   T_1=1,\qquad T_A T_B=T_{A\cap B},\qquad
   T_{A\cup B}=T_A+T_B\quad(A\cap B=0).
\]
These conditions pass to stable subobjects and
quotients.

For a finite filtration $\mathcal F$ by stable
subobjects from zero to $U$, put
\[
    r_{\mathcal F}(A)=
      \sum_{V}\ell(\operatorname{im} T_A|_V),
       \qquad
    r(U,A)=\sup_{\mathcal F} r_{\mathcal F}(A),
\]
where $V$ ranges only over those successive
factors on which the system is a system of
projections. We use $T_A|_V$ for the induced
endomorphism on a subquotient.

\begin{lemma}\label{lem:latrank}
The function $r(U,-)$ is a nonnegative charge.
It is additive in exact sequences of systems
and compatible with reindexing of $\mathcal E$ by
Boolean isomorphisms.
It satisfies
\[
            r(U,A)\le\ell(\operatorname{im} T_A)
                      \le\ell(U),
\]
with equality in the first bound for a system
of projections.
\end{lemma}
\begin{proof}
\proofstep{The bound}
For a short exact sequence $0\to U'\to U\to U''\to0$
of systems, $\operatorname{im}T_A|_U$ maps onto
$\operatorname{im}T_A|_{U''}$, with kernel
containing $\operatorname{im}T_A|_{U'}$. Thus
\[
  \ell(\operatorname{im}T_A|_{U'})
   +\ell(\operatorname{im}T_A|_{U''})
      \le\ell(\operatorname{im}T_A|_U).
\]
For an idempotent this is an equality,
since the sequence splits into its image and
complementary image sequences. Induct along a
filtration to obtain the bound, and use the
one-step filtration in the case of projections.

\proofstep{Additivity in $A$}
For each filtration the sum is finitely additive
on sets by orthogonality on the counted factors.
Refining a filtration can only increase the sum,
by the idempotent equality on a counted factor.
Two filtrations $U_i,V_j$ have refinements with
isomorphic factors as systems. Indeed insert
$U_{i-1}+(U_i\cap V_j)$ at step $i$ and make
the symmetric insertions at step $j$. Both
corresponding factors are
\[
 \frac{U_i\cap V_j}{
     (U_{i-1}\cap V_j)+(U_i\cap V_{j-1})}
\]
by the subobject isomorphism theorems. Thus the
sums are upward directed in the pointwise order.
Their bounded supremum is finitely additive,
by approximating the two values on disjoint
sets from below on a common refinement.

\proofstep{Exact sequences}
For a stable subobject $W$ intersect a filtration
with $W$ and project it to $U/W$. Each counted
factor contributes the sum of its two induced
ranks to these filtrations. The other factors
give nonnegative contributions there. This shows
$r(U,A)\le r(W,A)+r(U/W,A)$. Conversely concatenate
a filtration of $W$ with the inverse image of a
filtration of $U/W$ and take suprema. Reindexing
preserves all the filtrations and counted factors.
\end{proof}

\subsection{The complex on a test support}
\label{c14:complex}

\sectionopening{In this subsection, we attach to a
symbol $S=(Y,\mathcal V)$ of
Section~\ref{sec:latcancel} and a complex $M$ in
$\mathcal B$ the complex \eqref{eq:latbar}, built
from a bar resolution, on which the formal
operators of Theorem~\ref{thm:latproduct} act
(Lemma~\ref{c14:lem-bar}).}

Keep $X,Z$ and the marked formal operators of
Theorem~\ref{thm:latproduct}. Use a flat projective
change of space $f:T\to X$ as in
Proposition~\ref{prop:operatorpull}, with the full
algebra $B=\mathfrak B$ of \eqref{eq:operatorpull};
in particular no quotient by any
equations of a graph is taken. On $T$ we have
\[
   \widetilde B=f^*\widetilde{\mathcal W},
\]
which is flat at all points above $Z$ by
Theorem~\ref{thm:wordsregular} and base change.
Use the ray $H$ with $r+1$ sections of
Proposition~\ref{prop:operatorpull}. Write
$\mathcal B$ for the large category of graded
complexes for $B$ of Section~\ref{sec:symadj}
with right coefficients in $R$ as there,
and $\mathcal B_{\rm fin}$ for its finite part.
Measurable sets are denoted $A,E\in\mathcal E$.

Consider $S=(Y,\mathcal V)$ from
Section~\ref{sec:latcancel}. The chosen marking
$\gamma_x$ at the generic point $x$ of $Y$ gives
a sheet on $Y$ by assigning $\gamma_xm_{xy}$ to
each $y\in Y$. Write $\mathcal J$ for the ideal
of $Y$. We have $\mathcal J^a\mathcal V=0$ for
some $a$, by finite generation and the radical
criterion on a finite affine cover.

Given a complex $M$ representing $w$ in $\mathcal B$,
form a complex $P(M)$ from its ordinary bar
resolution over $\mathbf F_p$: in resolution degree
$-j$, $j\ge0$, put
\[
                 B^{\otimes(j+1)}\otimes M
\]
with the total grading, left action on the first
factor and right action on $M$. The horizontal
differential is the alternating sum of consecutive
multiplications ending in the action on $M$,
with first sign positive; the other differential
is $(-1)^j d_M$. The terms in the square cancel
by associativity and this sign. Take direct
sums along diagonals. Use the associated sheaf
complex and set
\begin{equation}\label{eq:latbar}
  C(M,\mathcal V)=
         \widetilde{P(M)}\otimes_{\cO_T} f^*\mathcal V ,
 \qquad
  H^i(M,\mathcal V)=
        H^i\big(\check C_T C(M,\mathcal V)\big),
\end{equation}
where $\check C_T$ is the total affine chart
complex for the $r+1$ sections of $H$ and the
cohomology is taken in the length quotient of
right $R$-modules.

\begin{lemma}\label{c14:lem-bar}
\textup{(a)} For every $a$ with
$\mathcal J^a\mathcal V=0$ and every $A$, the
operator for $A$ gives a section
\[
        b_A\in\Gamma\big(X,\widetilde{\mathcal W}/
                           \mathcal J^a\widetilde{\mathcal W}\big),
\]
compatible with reducing the exponent $a$.

\textup{(b)} The map $P(M)\to M$ given by the
action in bar degree zero is a quasi-isomorphism.
The construction $P$ preserves homotopies and
mapping-cone triangles. After forgetting $R$,
each term of $P(M)$ is a sum of graded free
$B$-modules with shifts.

\textup{(c)} The pulled-back $b_A$ act on
$C(M,\mathcal V)$ by the left action, as
$\cO_T$-linear, right $R$-linear cochain maps,
natural in $M$ and independent of $a$.

\textup{(d)} A short exact sequence of test
sheaves supported on $Y$ gives termwise exact
sequences of the complexes \eqref{eq:latbar},
compatible with all the operators. Hence there
are long exact sequences of the
$H^i(M,\mathcal V)$ with operators in the test
variable, and also in $M$ for mapping-cone
triangles.
\end{lemma}

\begin{proof}
\proofstep{The sections $b_A$}
Use the simultaneous representatives of
Theorem~\ref{thm:formaloperator} with $\mathcal J^a$
on this sheet. Take the forms $s$ there to be
large common powers of embedding coordinates.
On the respective opens the fractions $z(s,v)/s$
represent the operator modulo $\mathcal J^a$
at all points by \eqref{eq:universalformal},
since $\mathcal I^n\subseteq\mathcal J^a$ for
$n\gg0$. They agree in every stalk
on overlaps and define the required section. The
same description gives compatibility under
reducing the exponent.

\proofstep{The bar resolution}
In the augmented resolution insertion of the unit
as a new first factor contracts the horizontal
complex and anticommutes with the signed vertical
differential. This contraction on the underlying
graded groups suffices for the claimed exactness,
even when $M$ is unbounded. For mapping cones
use the sign $(-1)^j$ on a shifted vertical
complex to identify the shift of the total
complex. The last assertion of (b) follows by
taking homogeneous vector space bases.

\proofstep{The operators}
The chart functor is exact on
short exact sequences of quasi-coherent sheaves
term by term, and the finite chart width makes it
preserve quasi-isomorphisms even on unbounded
complexes. The pulled-back $b_A$ act on
$C(M,\mathcal V)$ by the left action since the
test is killed by $\mathcal J^a$; this gives (c).
We require no commutation with other elements of $B$.

\proofstep{Exact sequences}
For a short exact sequence of test sheaves supported
on $Y$ the complexes \eqref{eq:latbar} are termwise
exact, by flatness of $f$ and flatness of all terms
of $\widetilde{P(M)}$ over $f^{-1}Z$. The exact
sequence is compatible with all the operators by
choosing a common exponent. This proves (d).
\end{proof}

\subsection{A fixed list of twists suffices}
\label{c14:twists}

\sectionopening{In this subsection, we bound the
cohomology of the complexes \eqref{eq:latbar} by
that of finitely many twists of $\widetilde M$
(Lemma~\ref{lem:latretract}), and deduce the bound
\eqref{eq:latpairbound} in terms of the mass of
Theorem~\ref{thm:sourcecuts}
(Lemma~\ref{c14:lem-pairbound}).}

For a sheaf complex $K$ on $T$ with commuting
right $R$-action write
\[
              h(K)=\sum_i\ell H^i(\check C_T K),
\]
allowing infinity. We always also track bounded
cohomological support in the quotient. In a
triangle each of the three values is bounded by
the sum of the other two by the long exact
sequence, and bounded support for two gives
bounded support for the third.

\begin{lemma}\label{lem:latretract}
For each $\mathcal V$ as above there is a finite
list $\Lambda_{\mathcal V}$ of integers, with
repetitions allowed, such that for every $M$
\begin{equation}\label{eq:latretract}
 h(C(M,\mathcal V))\le
   \sum_{n\in\Lambda_{\mathcal V}}
                  h(\widetilde M\otimes\mathcal M_{nH}).
\end{equation}
Bounded cohomological support on the right implies
bounded support on the left.
\end{lemma}
\begin{proof}
\proofstep{A resolution by twists}
At every point of $X$ the local projective
dimension of $\mathcal V$ is at most $D=\dim X$,
by \cite[Proposition 10.110.1]{Stacks} on its
support and vanishing elsewhere. Hence the same
bound holds for $f^*\mathcal V$ by flatness.
Take successive covers by finite sums of large
negative multiples of the ray bundle, using a
very ample multiple and generation by twisting.
After $D$ steps the kernel is a vector bundle
$W$. Indeed at each stalk, extension groups
in degree one from this kernel vanish by shifting
$D$ times along the free terms. A free
surjection therefore splits. The finite
projective kernel is free over the local ring
by lifting a residue basis and applying Nakayama
to the complementary summand. A basis persists
on an open neighborhood by coherence. If $D=0$
take $W=f^*\mathcal V$.

\proofstep{Two quasi-isomorphisms}
Let $L^\bullet$ be the resulting bounded resolution
ending on the left in $W$. There are
quasi-isomorphisms of right module complexes on
forgetting the marked operators, which are only
needed on the actual test complex,
\[
 C(M,\mathcal V)\longleftarrow
 \widetilde{P(M)}\otimes L^\bullet
             \longrightarrow \widetilde M\otimes L^\bullet.
\]
For the first, tensoring the augmented resolution
with any term on the left preserves exactness by
flatness along the support, and off it the
resolution is locally split exact. For the
second use the bar augmentation and local
freeness. The finite width of the resolution
justifies totalization for both maps. Filtering
by that width bounds the left side of
\eqref{eq:latretract} by the contributions of
the twists and $h(\widetilde M\otimes W)$.

\proofstep{A split surjection}
Continue the covers for $l>r$ steps starting
from $W$, and put the resulting sums of lines
in a complex $F^\bullet$ in degrees $1-l$ to
$0$. We claim that its augmentation to $W$ gives
a split surjection on cohomology after tensoring
with $\widetilde M$. Write $K$ for
the left kernel. The cone of the augmentation
is quasi-isomorphic to $K[l]$, by the inclusion
of the left kernel with the cone sign. Apply
$\check C_T(W^\vee\otimes-)$ to this cone.
Its degree-zero cohomology vanishes since the
chart width is $r<l$. Hence the identity on
$W$ lifts to a degree-zero cocycle of
$\check C_T(W^\vee\otimes F^\bullet)$. Its image
is the actual identity cocycle, since the chart
complex for $W^\vee\otimes W$ has no negative
terms.

\proofstep{The cup product}
Cup with this cocycle, followed by evaluation,
gives a section of the augmentation on the
total chart complexes after tensoring with
$\widetilde M$. For chart
degrees $a,b$ take the restriction of the
first cochain to an intersection using its
first $a+1$ indices and of the second using
its last $b+1$ indices, with the common middle
index. Use the sign $(-1)^{ib}$ for first
internal degree $i$, putting chart factors
first. With the cocycle first and the cochain
in $W\otimes\widetilde M$ second this gives
values in $F^\bullet\otimes\widetilde M$.
The chart differential obeys the product rule
by cancellation of the two middle terms, and
the sign moves the internal differential across
the second chart degree. Thus multiplication
by a total degree-zero cocycle is a chain map.
Augmentation gives multiplication by the
identity in chart degree zero. The resulting
splitting is right $R$-linear. This proves
\[
       h(\widetilde M\otimes W)\le
                    h(F^\bullet\otimes\widetilde M).
\]
Filter once again by the terms of $F^\bullet$.
The twists encountered form $\Lambda_{\mathcal V}$. Each step also preserves the claimed
boundedness in cohomological degree.
\end{proof}

By \eqref{eq:chartseveral}, each term of the sum
in \eqref{eq:latretract} is precisely
$\sum_i\ell H^i_n(DM)$ in the notation of
Lemma~\ref{lem:raydetection}, using $D$ here for
restriction to the ray. Thus the functors in
\eqref{eq:latbar} with their systems of operators
factor through $\mathcal B$. Indeed a null cone
has zero right side in \eqref{eq:latretract}.
A denominator induces isomorphisms on cohomology
which intertwine the systems, so the inverses
intertwine them as well. Write $H^i(w,\mathcal V)$
for the resulting objects with operators where
$Y$ and the chosen generic marking are understood.

Let
$c_{\mathbf z}>0$ be a lower mass comparison
constant for $T(-)$ in
Theorem~\ref{thm:lineslicing}.

\begin{lemma}\label{c14:lem-pairbound}
For $w\in\mathcal B_{\rm fin}$, $H^i(w,\mathcal V)=0$
for all but finitely many $i$, and
\begin{align}
 \sum_i\ell H^i(w,\mathcal V)
   &\le \sum_{n\in\Lambda_{\mathcal V}}
                          3^{r|n|}T(Uw)
     \le b_{\mathcal V}m_\sigma(w), \notag\\
 b_{\mathcal V}
   &=\frac{\sum_{n\in\Lambda_{\mathcal V}}3^{r|n|}}
                {c_{\mathbf z}\cos(\varepsilon/16)} ,
                               \label{eq:latpairbound}
\end{align}
where $U=QD$ and $m_\sigma$ is the mass of
Theorem~\ref{thm:sourcecuts}.
\end{lemma}

\begin{proof}
By the zero-shift
summand of \eqref{eq:Qformula} at the zero vertex,
$H^i_n(DM)$ is a summand of
$G^i_{n\mathbf 1}(Uw)$, where $U=QD$. To reach
this vertex translate the box $B_r$ by $|n|$
steps in each of $r$ directions. At each step
the maximum of the sums of cohomology lengths
over the individual vertices increases by a
factor at most three, by the long exact sequence
of \eqref{eq:adjacenttriangle}, using two copies
at one old vertex and one at its neighbor.
This also gives bounded degree support at each
vertex by induction, and the first inequality of
\eqref{eq:latpairbound}. The second uses
\eqref{eq:raymass}.
\end{proof}

The list $\Lambda_{\mathcal V}$ and the bound
$b_{\mathcal V}$ are independent
of the right coefficient ring with length, of all
the measurable sets and of the eventual choice
of cube for the fixed geometric and slicing data.

\subsection{The charge and its compatibilities}
\label{c14:charge}

\sectionopening{In this subsection, we define the
charge \eqref{eq:latpairing} as an alternating sum
of the ranks of Lemma~\ref{lem:latrank}, and prove
its bound, additivity and compatibilities with
transports and twists (Theorem~\ref{thm:latpairing}),
as required in Proposition~\ref{prop:latcriterion}.}

For an object $w\in\mathcal B$ call the pair
$(w,\mathcal V)$ finite if $H^i(w,\mathcal V)$
has finite length for every $i$ and vanishes in
the quotient for all but finitely many $i$.
For each such pair define
\begin{equation}\label{eq:latpairing}
       q(w;S,A)=\sum_i(-1)^i r(H^i(w,\mathcal V),A).
\end{equation}
We have used the length quotient first, so the
identities in Lemma~\ref{lem:latrank} need only
hold in that quotient for a factor to count.

\begin{theorem}\label{thm:latpairing}
For $w$ in the finite part, \eqref{eq:latpairing}
gives a homomorphism on $K_0(\mathcal B_{\rm fin})$
to charges for each $S$, with
\[
                |q(w;S,A)|\le b_{\mathcal V}m_\sigma(w).
\]
It is additive for exact sequences with fixed
support marking and is compatible with all transport
relations of Proposition~\ref{prop:latcriterion}.
For any of the lines $L$ in the grading on $X$,
\begin{equation}\label{eq:latpairtwist}
       q(w(f^*L);S,A)=q(w;T_LS,A),
\end{equation}
where $w(f^*L)$ denotes twist by the degree on
$T$ induced from $L$. The additivities and
identities extend to the large category whenever
the indicated pairs are finite. In an exact
sequence or triangle it suffices to have
finiteness for two of the pairs.
\end{theorem}

\begin{proof}
\proofstep{Bound and additivity}
Apply Lemma~\ref{lem:latrank} to the cohomology
objects. The absolute bound follows from
\eqref{eq:latpairbound} and each alternating
sum is a charge. In a long exact sequence with
operators, each image inherits the operators and
the alternating sum of ranks defined by that
lemma is zero by cancellation in short exact
sequences. Finiteness for two pairs implies it
for the third by the same long exact sequence.
This proves both additivities, including for
triangles since every distinguished triangle is
isomorphic to the image of a mapping-cone
triangle in the quotient.

\proofstep{Transport}
If $Y'\subseteq Y$ with generic points $y,x$
respectively, the chosen marking at $y$ has the
form
\[
              \gamma_y=\eta_{Y,Y'}\gamma_xm_{xy}.
\]
At every specialization in $Y'$ the two
markings therefore differ by the same left
translation $\eta_{Y,Y'}$. In the convention
of \eqref{eq:lattrans} this is exactly the
transport of coefficients. For a sheaf
supported on $Y'$ choose a power of its
ideal annihilating it. The same exponent works
for the ideal of $Y$, and the reduction from
$Y$ to the smaller thickening over $Y'$ is
defined by the inclusion of ideals. By
equivariance of the formal operators the $A$
action from the first sheet and the
$\eta_{Y,Y'}A$ action from the second agree
after this reduction. Thus the systems differ
only by reindexing, which proves compatibility.
This also explains the use of ideal powers
when $\mathcal V$ is a Frobenius pullback.

\proofstep{Twists}
Finally the bar construction commutes with grading
shift, and sheafification changes this shift
into tensor product with $f^*L$. Moving the line
across the tensor sign in \eqref{eq:latbar}
preserves the operators. This gives
\eqref{eq:latpairtwist}.
\end{proof}

On $T$ in \eqref{eq:rootpolar}, with $P=X$,
the sum of the degrees $l_i$ in a block is the
degree of $f^*L_i$ by \eqref{eq:rootweight}.
Thus \eqref{eq:latpairtwist} is exactly the block
identity of Proposition~\ref{prop:latcriterion}.
The constants for a projected symbol can be taken
as the absolute coefficient sum of its individual
bounds in \eqref{eq:latpairbound}. With the
geometric choices and slicing fixed before $\delta$,
this verifies the required decay after multiplying
by $\delta$ on every finite source list.

\subsection{Passing from the large corner to the finite one}
\label{c14:corner}

\sectionopening{In this subsection, we show that
the charges \eqref{eq:latpairing} do not change
when an object of $\mathcal B$ is replaced by a
finite one up to a cone that vanishes after
inverting suitable sections
(Proposition~\ref{prop:latdiscard}), using the
local vanishing of Lemma~\ref{c14:lem-null}.}

\begin{lemma}\label{c14:lem-null}
Let $M$ represent an object of $\mathcal B$.

\textup{(a)} If $M$ is null, then on every
distinguished affine chart for the chosen sections
of $H$ the cohomology of $\widetilde M$ on the
chart has length zero in every cochain degree.

\textup{(b)} The same holds for $M[s^{-1}]$, where
$s$ is a central section of degree $nH$, $n>0$,
whenever this localization is null; on a chart with
$x_i$ nonvanishing the restriction is the further
localization at $s/x_i^n$.

\textup{(c)} The conclusions of (a) and (b) persist
on further principal opens, and remain true for
$C(M,\mathcal V)$ in place of $\widetilde M$ on
the same opens.
\end{lemma}

\begin{proof}
Localizing the augmentation $M\to C_x M$ there
is a quasi-isomorphism by the chart contraction.
Cohomology after localization uses direct limits of
graded components, and length-zero modules are
closed under these limits. This proves (a), and
the same argument gives (b) and the first
assertion of (c). For $C(M,\mathcal V)$ use the two
quasi-isomorphisms of Lemma~\ref{lem:latretract}.
A finite locally free sheaf on an affine is a
summand of a finite free one, so tensor with it
preserves cohomology of length zero. Filter by
the bounded resolution.
\end{proof}

\begin{proposition}\label{prop:latdiscard}
Use the ordered space $f:T\to X$ of
Section~\ref{sec:rootspace}, with $\mathcal T$
the points of $Z$ over the generic parameter
as in Proposition~\ref{prop:genfield}. Consider
a triangle
\[
                  A_0\longrightarrow M_0\longrightarrow W
                        \longrightarrow A_0[1]
\]
in $\mathcal B$ with $A_0$ finite. Assume that
\begin{enumerate}
\item finitely many forms $s_j$ of positive ray
degrees have nonvanishing opens covering
$f^{-1}\mathcal T$, and $W[s_j^{-1}]=0$ for
each $j$,
\item every nonzero multihomogeneous polynomial over
$k$ in the parameter blocks acts invertibly on $W$
into the corresponding twist.
\end{enumerate}
Then for every supported $\mathcal V$ the objects
$H^i(W,\mathcal V)$ vanish. The large pairs
$(M_0,\mathcal V)$ are finite and
\[
                q(A_0;S,A)=q(M_0;S,A)
\]
for every symbol and every measurable set.
\end{proposition}
\begin{proof}
\proofstep{A polynomial vanishing on the base locus}
The closed subset
\[
                f^{-1}Z\cap\bigcap_j V(s_j)
\]
has only finitely many irreducible components.
The image of the generic point of each in the
parameter product is nongeneric by the first
hypothesis. Choose a nonzero multihomogeneous
parameter polynomial vanishing at that image.
Indeed on an affine product chart one can choose
a nonzero element of the prime ideal there and
homogenize separately in the blocks. Multiply
these polynomials, with empty product one, to
obtain a nonzero $g$ vanishing on the closed
subset. Denote its pullback also by $g$.

\proofstep{Multiplication by $g$}
Choose a complex $M$ representing $W$ and use it
in \eqref{eq:latbar}. On a principal affine
subopen $U$ of a chart trivializing the line of
$g$, multiplication by its local equation on
each cohomology module of $C(W,\mathcal V)(U)$
is an isomorphism modulo length zero. Indeed
the cone of the multiplication on $W$ is null
by the second assumption. Apply
Lemma~\ref{c14:lem-null} to this cone and use compatibility
of the bar construction with grading shifts
and the multiplication. For this last point,
the bar map induced from multiplication on $M$
acts on the last factor. Its comparison with
multiplication on the sheaf complex can be
made after using the two natural maps in
Lemma~\ref{lem:latretract}, since after the
augmentation both give multiplication on
$\widetilde M\otimes L^\bullet$.

\proofstep{After inverting $g$}
After inverting $g$ these cohomology modules
have length zero. In fact $U\cap D(g)$ is
covered by the $D(s_j)$ and the complement of
$f^{-1}Z$. On the former use the first hypothesis
and Lemma~\ref{c14:lem-null}. On the latter
$f^*\mathcal V$ vanishes. Take a finite principal
refinement. Since cohomology of a quasi-coherent
complex on an affine commutes with restriction
to principal opens, each cohomology module there
injects into the finite direct sum of its
restrictions to the cover. Hence it has length
zero.

\proofstep{Before inverting $g$}
A right module $N$ with an endomorphism $g$
invertible modulo length zero maps to its direct
limit under $g$ with length-zero kernel. The
kernel is the union of the kernels of $g^j$, all
of length zero. Thus vanishing modulo length zero
after inverting $g$ implies the same before
inverting it. Apply this on $U$ and use another
finite principal cover to return to each chart
and chart intersection. The finite chart
filtration now gives $H^i(W,\mathcal V)=0$.
The result follows by Theorem~\ref{thm:latpairing}.
\end{proof}

For the common cut in Corollary~\ref{cor:commonlow},
Corollary~\ref{cor:rootdiscard} gives the first
hypothesis with its stated conditions on $M_0$.
For the second it suffices that all the first
sections $u_i$ and every nonzero multihomogeneous
parameter polynomial act invertibly on $M_0$.
Indeed the pullback of such a polynomial has the
same twist as the monomial in the $u_i$ obtained
by repeating the block degree on every factor
of that block. Apply the invertibility argument
following Corollary~\ref{cor:commonlow}. In
particular it suffices to check invertibility
at the large corner, where actual scalar actions
may be available. At an individual point on the
zero locus of $g$, invertibility of $g$ on an
arbitrary module need not force its vanishing.
The finite open cover in the proof is essential.

The calculation left by this reduction is to
produce the large diagrams and compute their
corner values in \eqref{eq:latpairing}. The
bounds just proved are bounds on the finite
objects after taking the cut. Bounds on the
original large diagrams in the required range
of section degrees are a separate requirement.

\section{A criterion on the uncut diagrams}
\label{sec:latuncut}

\sectionopening{In this section, we combine the
results of Sections~\ref{sec:latparams},
\ref{sec:rootspace} and~\ref{sec:latpairing} into
a criterion, Theorem~\ref{thm:latuncut}, stated on
the original diagrams and the original large
corner, before the phase cut. In
Subsection~\ref{c15:reduced} we reduce its
condition~(4) to limits on high twists of reduced
supports. Conditions~(4) and~(3) are treated in
Sections~\ref{sec:latarc} and~\ref{sec:latspread}.}

Fix an incidence as in Section~\ref{sec:latparams}
and the ordered space over it of
Section~\ref{sec:rootspace}.

\begin{theorem}\label{thm:latuncut}
Use the coefficient and formal hypotheses of
Theorem~\ref{thm:latproduct}, including the family
of Proposition~\ref{prop:fieldlimits}, whose
construction uses
Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$. Fix the geometric,
pole and slicing choices in the order in
Corollary~\ref{cor:rootdiscard}, with the full
algebra $B$ of Section~\ref{sec:latpairing}, and
the interval $[b_0,b_1]$ of
Theorem~\ref{thm:sourcecuts}. Put $s=u$, the
number of ordered roots. Fix lists
$\mathcal I,\mathcal J$ as in
Proposition~\ref{prop:latcriterion}, and suppose
the following construction is available.

There is $M_0\in[0,\infty)$ such that for all
positive tolerances $\theta_i(R_1,\ldots,R_{i-1})$
there are positive integers $R_i$ with the
following property. For each $E\in\mathcal E$
there are two cubes $M$ of graded $B$-modules
with right coefficients as in
Section~\ref{sec:latpairing}. For each cube a
field $L$ of scalars may act centrally on both
categories, with $L$-linear inclusion and twists
compatible with translation and the two natural
sections as in Corollary~\ref{cor:commonlow}; a
fixed embedding into the center of $R$ acting on
the right suffices. The polynomials in the
parameter blocks below have coefficients in
$k=\overline{\mathbf F}_p$, independently of $L$.
Require:
\begin{enumerate}
\item At every face the module on the ray is
saturated on $[b_0,b_1]$ in the sense of
\eqref{eq:polesaturation}, with finite lengths;
at the all-positive corner these lengths are
$\le M_0$; for every selected arrow $a$ in
direction $i$ of Theorem~\ref{thm:classdescent},
\[
              \max_{b_0\le b\le b_1}
                  I\big(M(a)_{bH}\big)\le
                   \theta_i(R_1,\ldots,R_{i-1}),
\]
where $I(u)=\ell(\ker u)+\ell(\operatorname{coker}u)$.
\item In every signed direction of each face
the pair $u_i,v_i$ satisfies
\eqref{eq:rootcondition}, with disjoint root sets
of combined size $\le R_i$. It suffices to have
this in the large category. The sets for a fixed
direction and sign are common to the faces of the
cube.
\item The all-positive corner satisfies the module
hypotheses of Corollary~\ref{cor:rootdiscard}, and
each nonzero multihomogeneous polynomial in the
parameter blocks acts invertibly there into its
twist.
\item Let $M_0^+,M_E^+$ be the two large
corners. For $S\in\mathcal I$, the difference of
\eqref{eq:latpairing} at $M_E^+$ and at $M_0^+$
on $\Pi S$ is $M_{E,\cO_X}(\Pi S,-)$.
\end{enumerate}
Then \eqref{eq:finiteestimate} holds for
$(\mathcal I,\mathcal J)$. If this construction
exists for every pair of lists, then
\eqref{eq:latcoherent} holds.
\end{theorem}

\begin{proof}
\proofstep{Geometric choices}
Proposition~\ref{prop:latregular} supplies the
joint dominance in Proposition~\ref{prop:genfield};
the scalar extension assertion there uses
Proposition~\ref{prop:formalproduct} for the
original product; smoothness at the indicated
points follows from smoothness along the full
inverse image support. Hence the specified order
of geometric choices is available. The algebra
bounds are Proposition~\ref{prop:operatorpull}.
The pairs $u_i,v_i$ generate their individual
lines and give \eqref{eq:sectioncone} by the
argument after Corollary~\ref{cor:alltwists},
which gives the twist bounds with a fixed $c$ for
$v$ sufficiently large. We take all categories in
a larger universe as in Section~\ref{sec:symadj}.
Equivalently, for the finite-category argument,
close a set of objects containing the diagrams
under twists and inverses, shifts, phase cuts,
finite sums and one choice of cone for every map,
iterating countably often. Each step adds a set
of objects, and the resulting full triangulated
subcategory has all operations used in
Theorem~\ref{thm:classdescent}.

\proofstep{Constants}
Let $C_1\ge1$ be the constant of
Proposition~\ref{prop:window}, increased if necessary. For $\delta>0$ take the functions
$\tau_i$ of Theorem~\ref{thm:classdescent} with
mass bound $2C_1 M_0$, and put
\[
          \theta_i=
       \frac{\tau_i}{2\cdot 3^{i-1}\,2(30(3^s-1)+1)C_1}.
\]
These depend only on the earlier root bounds.
The given cubes are diagrams in the large category
concentrated in cochain degree $0$ before
saturation. Their chart complexes have no negative
cohomology, and their degree-zero cohomology on
$[b_0,b_1]$ is the given module pieces, naturally
in the maps. Theorem~\ref{thm:sourcecuts} and
Corollary~\ref{cor:commonlow} give finite cubes
with the same root conditions. By
\eqref{eq:windowobject} and \eqref{eq:masscorner},
the mass at the new corner is $\le2C_1M_0$, since
the last truncation does not increase mass. By
\eqref{eq:windowmap} and \eqref{eq:uniformlow},
each selected cone is bounded by
$\tau_i/(2\cdot3^{i-1})$, and their sum in
direction $i$ is $\le\tau_i$.

\proofstep{Conclusion}
By the root conditions the first sections are
invertible on the large positive corner, so
Proposition~\ref{prop:latdiscard} with
Corollary~\ref{cor:rootdiscard} applies to its
cut triangle. In particular finiteness of the
pairs in~(4) follows from~(1)--(3), and the same
difference holds on the two finite corners.
Theorem~\ref{thm:latpairing} gives the additive
maps, twist identities and bounds. The constants
are fixed before $\delta$ for every member of
the lists, including every term of the projected
symbols. Proposition~\ref{prop:latcriterion}
completes the proof.
\end{proof}

\subsection{Reduction to high twists of reduced supports}\label{c15:reduced}

\sectionopening{In this subsection, we reduce
condition~(4) of Theorem~\ref{thm:latuncut} to the
limits \eqref{eq:lathighcharge} on cyclic tests
(Proposition~\ref{prop:latcyclic}), and we compute
their right side by \eqref{eq:latread}
(Lemma~\ref{c15:lem-read}). These limits are
computed on arcs in Section~\ref{sec:latarc}.}

Fix a very ample line $\mathcal H$ on $X$ and
a common proper filter for the limits below.
Assume conditions~(1)--(3) of
Theorem~\ref{thm:latuncut}, and put
\[
             Q_E(S,A)=q(M_E^+;S,A)-q(M_0^+;S,A),
\]
both terms being defined by
Proposition~\ref{prop:latdiscard}. Let $(N_n)_n$
be coherent sheaves, each of constant positive
rank and locally free near $Z$; the ranks may
vary with $n$.

\begin{proposition}\label{prop:latcyclic}
Condition~\textup{(4)} of
Theorem~\textup{\ref{thm:latuncut}} follows if,
for each integral $Y\subseteq Z$, every
$A\in\mathcal E$ and all $j\gg0$, with
$S_j=(Y,\cO_Y\otimes\mathcal H^j)$,
\begin{equation}\label{eq:lathighcharge}
               M_{E,N_n}(S_j,A)
                     \longrightarrow Q_E(S_j,A).
\end{equation}
It suffices to check this on the supports in
$\mathcal I$ and their integral closed
subvarieties. Only pointwise convergence is
required.
\end{proposition}
\begin{proof}
\proofstep{Additivity}
Both sides are additive for exact sequences at
fixed support and compatible with the translation
of sets under passage to smaller supports. For
the left side this follows from the Tor sequences
and the composition rule for markings: if $\eta'$
is the displacement from the smaller support to
$J$, the displacement from the larger one is
$\eta'\eta_{Y,Y'}$, so the partition of the Tor
sheaves used for the latter is the former with
the sets re-indexed. The right side has these
properties by Theorem~\ref{thm:latpairing}.

\proofstep{All twists}
Take $l$ sections of $\mathcal H$ generating
it. On any coherent sheaf the Koszul complex
of these sections, with terms twisted down by
the exterior degrees, is exact, since at every
point one of the sections is a unit in a
trivialization. Hence each side $P(j)$ of
\eqref{eq:lathighcharge} satisfies
\[
                \sum_{i=0}^l(-1)^i
                         \binom li P(j-i)=0.
\]
The last coefficient is a unit, so descending
induction gives \eqref{eq:lathighcharge} for all
$j\in\mathbf Z$.

\proofstep{Generation}
Filter $\mathcal V$ by powers of the ideal of
$Y$; each factor is a coherent sheaf on $Y$. For
such a factor choose, after a sufficiently large
twist, global sections giving a basis at the
generic point. The corresponding map from a sum
of inverse twists of $\cO_Y$ is injective, the
domain being torsion free, and its cokernel has
strictly smaller support. A sheaf on such a
support has a filtration by sheaves on its
reduced irreducible components: a power of the
product of their ideals annihilates it, so
multiply successively by these ideals, repeating
each factor that many times. Use the transport
relation for each quotient and induct on
dimension. This writes the desired equality of
limits by finite sums and differences for each
test, so it holds also on $\Pi S$. Apply
Lemma~\ref{lem:latpure} to the left side there.
\end{proof}

For either large corner $M$, a module in degree
zero, let $\mathcal P$ be its associated sheaf on
$T$.

\begin{lemma}\label{c15:lem-read}
Assume the invertibility in condition~\textup{(3)}
of Theorem~\textup{\ref{thm:latuncut}}, and that
$\mathcal P_y$ is flat over $\cO_{X,f(y)}$ for
every $y\in T$ above $\mathcal T$.
\begin{enumerate}
\item After applying $\check C_T$, the bar
augmentation
\begin{equation}\label{eq:latread}
       C(M,\mathcal V)\longrightarrow
                            \mathcal P\otimes f^*\mathcal V
\end{equation}
induces a cohomology isomorphism in the length
quotient.
\item Suppose that at $S_j$, $j\gg0$, the target
of \eqref{eq:latread} has no higher cohomology
modulo length zero, and on its section space the
$b_A$ give a system of projections in the
quotient. Then $q(M;S_j,A)$ is the ordinary rank
of that projection.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Tor sheaves}
Choose a bounded locally free resolution of
$\mathcal V$ on $X$ as for
Lemma~\ref{lem:latretract}. Its pullback is exact
up to the final sheaf by flatness of $f$. The two
comparison maps identify the possible obstructions
to \eqref{eq:latread} with its higher Tor sheaves.
In stalks at $y$ over $x$ the pulled-back
resolution gives
\[
 \operatorname{Tor}^{\cO_{T,y}}_i
    (\mathcal P_y,(f^*\mathcal V)_y)
      =\operatorname{Tor}^{\cO_{X,x}}_i
    (\mathcal P_y,\mathcal V_x).
\]

\proofstep{Vanishing in the length quotient}
On a principal subopen of a chart mapping to
a standard parameter chart, consider the module
of sections of such a Tor sheaf. Every nonzero
polynomial over $k$ in the affine parameters acts
on it invertibly modulo length zero: homogenize
the polynomial and apply the local null-cone
observation before
Proposition~\ref{prop:latdiscard}, tensoring the
cone of multiplication with the bounded locally
free resolution; the cohomology sequence gives
the assertion, since the leading coordinates
trivialize the twists here. After localizing at
all these polynomials the module is zero even
before the length quotient: the surviving primes
map to the generic parameter, and at each of them
either $\mathcal V$ vanishes or the flatness
holds. The kernel of the map to this localization
is the directed union of the kernels of the
individual polynomials, each of length zero, so
it has length zero. Finite principal covers of
the charts and chart intersections and the chart
filtration prove~(a).

\proofstep{Proof of (b)}
The bar augmentation is $B$-linear, so
\eqref{eq:latread} intertwines all $b_A$. Apply~(a).
\end{proof}

No uniformity in the large twist over all
supports is needed in~(b).

For comparison, the same argument applies with
$f=\mathrm{id}$ to the object $M(W)$ of
Theorem~\ref{thm:coefficientobjects}, which is
locally projective on $Z$. By
Theorem~\ref{thm:compactcohom} its tested
cohomology has finite length and bounded degree
support, and by Theorem~\ref{thm:compactcolour}
the operator is a projection on the test. The
projection splits the complex into its image and
complementary image, so \eqref{eq:colouredeuler}
gives for every $S=(Y,\mathcal V)$
\[
             q(M(W);S,A)=
                     \mu(A)\ell(W)\chi_\infty(\mathcal V,0).
\]
This formula alone gives only a multiple of the
common charge.

\section{Specialization of the test and the intersection term}
\label{sec:latarc}

\sectionopening{In this section, we compute the
numerical data in \eqref{eq:lathighcharge} on
generic fibres of arcs, using the regularity along
the whole distinguished fibre in
Proposition~\ref{prop:latregular}. In
Subsection~\ref{c15:grids} we choose the arcs, in
Subsection~\ref{c15:special} we prove the
specialization equalities
(Theorem~\ref{thm:latspecialize}), and in
Subsection~\ref{c15:values} we deduce the criterion
Corollary~\ref{cor:latcandidate} for condition~(4)
of Theorem~\ref{thm:latuncut}. The calculation
takes place in supported coherent groups, before
any numerical limit.}

\subsection{Independent choices on grids}\label{c15:grids}

\sectionopening{In this subsection, we choose arcs
through the origin of the parameter space whose
generic points are generic
(Lemma~\ref{c15:lem-arc}); they are used in
Subsections~\ref{c15:special}, \ref{c15:values}
and~\ref{c15:sheaf}.}

Write $\alpha:X\to B'$ for the incidence map,
$B'=\prod_j\mathbf P^{r_j}$, with the chosen
point $o$ the origin on the standard affine
product chart. Put $s=\sum_j r_j$, and let
$x_{jv}$ be the nonconstant coefficients in each
block divided by the leading coordinate $b_j$, so
that the chosen polynomial is
$1+\sum_{v=1}^{r_j}x_{jv}T^v$. Take
\[
         k=\overline{\mathbf F}_p,\qquad
         \mathcal R=k[[t]],\qquad K=k((t)).
\]
Choose $\lambda_{ia}\in t\mathcal R$, $1\le i\le s$,
$a\ge1$, algebraically independent over $k$. This
is possible by successive choices: $t\mathcal R$
is uncountable (binary coefficient sequences), and
the algebraic closure in $K$ of a countably
generated extension of the countable $k$ is
countable.

For a tuple of indices $a=(a_i)$ define an arc
through $o$ by
\begin{equation}\label{eq:latarc}
          x_{jv}\longmapsto
                 e_v\big((\lambda_{i,a_i})_{i\in J_j}\big)
                                      \in t\mathcal R.
\end{equation}

\begin{lemma}\label{c15:lem-arc}
The $s$ images in \eqref{eq:latarc} are
algebraically independent over $k$. Hence the
generic point of the arc maps to the generic point
of $B'$, and every nonzero multihomogeneous
parameter form over $k$ evaluates to a unit in
$K$ in these trivializations.
\end{lemma}
\begin{proof}
Each selected $\lambda_{i,a_i}$ is a root of the
monic polynomial whose coefficients are the
corresponding elementary symmetric functions, so
it is algebraic over the field of the images.
The field of the selected entries has
transcendence degree $s$, hence so does the field
of the images, in every characteristic.
Dehomogenization is injective on each fixed
multidegree.
\end{proof}

On the ordered lines above this point one
can use $[1:\lambda_{i,a_i}]$ by the product
identity of Proposition~\ref{prop:rootflat}.
For each $i$, distinct $a_i$ give distinct values.
These choices are simultaneous on every finite
subgrid.

\subsection{The specialization equality with support}\label{c15:special}

\sectionopening{In this subsection, we prove that
specialization of the flat part of a test along an
arc computes the alternating Tor restriction
(Theorem~\ref{thm:latspecialize}), and we deduce
the marked identity \eqref{eq:latcrossmarked} used
in Subsection~\ref{c15:values}.}

More generally let $x_1,\ldots,x_s$ map to any
algebraically independent
$a_1,\ldots,a_s\in t\mathcal R$. Use the diagram
\[
     X_{\mathcal R}=X\times_{B'}\operatorname{Spec}\mathcal R
                \xrightarrow{\ \beta\ }X,\qquad
     X_o\xrightarrow{\ j_0\ }X_{\mathcal R},\qquad
     i_o=\beta j_0,\qquad i=i_o j,\quad
     j:J\hookrightarrow X_o.
\]
The two special fibres are canonically the same
$k$-scheme. The projection $X_K\to X$ is flat: on
an affine above the parameter chart its ring map
inverts all nonzero parameter polynomials and
then extends the rational function field to $K$,
and both operations are flat.

\begin{lemma}\label{lem:latarcflat}
The scheme $X_{\mathcal R}$ is flat over
$\mathcal R$, and $X_o$ in it has the single
regular equation $t=0$.
\end{lemma}
\begin{proof}
\proofstep{Regularity}
On $X\times_k\operatorname{Spec}\mathcal R$,
multiplication by $t$ is injective by tensoring
over $k$. At a point of the special fibre the
sequence
\[
                    t,\ x_1-a_1,\ldots,x_s-a_s
\]
is regular by reduction modulo $t$ and
Proposition~\ref{prop:latregular}. In a
Noetherian local ring two adjacent terms $b,c$
of a regular sequence may be exchanged. Work
modulo the preceding terms. If $cz=0$ then
$z=bz'$ by reduction modulo $b$, and $cz'=0$
by injectivity of $b$; hence
$\operatorname{Ann}(c)=b\operatorname{Ann}(c)=0$
by Nakayama. If $bz=cw$ then $w=bw'$ by reduction
modulo $b$, so $z=cw'$. The remaining quotient
is unchanged. Moving $t$ to the last position
proves injectivity of $t$ modulo the equations
of $X_{\mathcal R}$. Away from the special
fibre $t$ is a unit.

\proofstep{Flatness}
A torsion-free $\mathcal R$-module is flat.
Indeed each finitely generated submodule is free:
lift a basis modulo $t$ to generators by
Nakayama; a nonzero relation could be divided by
the largest common power of $t$, by torsion
freeness, contradicting independence modulo $t$.
Take the directed union, using commutation of
tensor product with directed limits and exactness
of such limits.
\end{proof}

For a test $S=(Y,\mathcal V)$ put
\[
  \mathcal V^{\rm fl}=
       \beta^*\mathcal V\big/
          \{v:\ t^m v=0\ \text{locally for some }m\},\qquad
  \mathcal V_0^{\rm fl}=j_0^*\mathcal V^{\rm fl}.
\]

\begin{lemma}\label{c15:lem-fl}
$\mathcal V^{\rm fl}$ is a coherent quotient of
$\beta^*\mathcal V$, flat over $\mathcal R$, with
generic fibre the pullback of $\mathcal V$; it is
the unique quotient with these two properties. For
a cyclic test it is the structure sheaf of the
schematic closure of the generic subscheme.
\end{lemma}
\begin{proof}
Coherence holds by Noetherianity and flatness by
torsion freeness. The kernel of any such quotient
consists of torsion, and no torsion survives in a
flat quotient. On an affine, the ideal of the
closure is the contraction of the ideal after
inverting $t$, which is the saturation in the
definition.
\end{proof}

\begin{theorem}\label{thm:latspecialize}
In the coherent group on $X_o$ with support in
$Y\cap X_o$ we have
\begin{equation}\label{eq:latspecialize}
             [\mathcal V_0^{\rm fl}]=i_o^![\mathcal V].
\end{equation}
In the coherent group on $J$ with support in
$Y\cap J$ we have
\begin{equation}\label{eq:latcross}
             j^![\mathcal V_0^{\rm fl}]=i^![\mathcal V].
\end{equation}
Here $i_o^!,j^!,i^!$ denote alternating Tor
restriction. Both equalities commute with twists
pulled back from $X$, including tensoring with a
coherent sheaf locally free near $Z$.
\end{theorem}

\begin{proof}
\proofstep{Finite Tor dimension}
The map $i_o$ has finite Tor dimension by the
Koszul complex of the parameter equations
of Proposition~\ref{prop:latregular}, and so does
$j$ by the remaining regular equations there; the
Koszul complexes resolve their quotients by
induction, using injectivity of the next equation
on the preceding quotient. Similarly $j_0$ uses
the single equation $t$. Hence the three
restrictions are additive on coherent classes by
the finite Tor sequences, and preserve the
indicated supports.

\proofstep{Torsion}
Choose a bounded vector bundle resolution
$L^\bullet$ of $\mathcal V$ on $X$ as in
Lemma~\ref{lem:latretract}. The cohomology of
$\beta^*L^\bullet$ is supported in $\beta^{-1}Y$,
the resolution being locally split off $Y$, and
$\mathcal H^0(\beta^*L^\bullet)=\beta^*\mathcal V$.
All other cohomology sheaves vanish over $K$ by
the flatness of $X_K\to X$, hence are killed by a
power of $t$, by coherence on a finite affine
cover. The same holds for the kernel defining
$\mathcal V^{\rm fl}$. If $\mathcal F$ is coherent
with $t\mathcal F=0$, then $j_0^![\mathcal F]=0$
with support: the Tor sheaves are $\mathcal F$ in
degrees $0$ and $1$, by the resolution using $t$,
with the same $\cO_{X_o}$-action. Filtering by
powers of $t$ gives the same vanishing on all the
$t$-power torsion above. On $\mathcal V^{\rm fl}$
only degree zero survives.

\proofstep{Restriction of complexes}
Alternating Tor restriction of the alternating
cohomology class of a bounded complex of bundles
equals the alternating cohomology class of its
ordinary restriction, also with support. Use the
exact derived pullback of ringed spaces in
\cite[Lemma 20.27.1]{Stacks}. Any sheaf has a
bounded-above flat resolution, by successively
taking sums of extensions by zero of the
structure sheaves of opens: each summand is flat
by its stalks, and a summand for each local
section gives a surjection. A bounded-above
complex of flats is K-flat: its tensor product
with an acyclic complex is the directed union of
the tensor products with its finite brutal
truncations from below, which are acyclic by
finite width. Hence for a single sheaf the
derived pullback computes the Tor sheaves by the
stalk calculation, and a bounded complex of
bundles can be restricted directly.

The alternating cohomology class of the derived
restriction is additive in triangles by the long
exact sequence. It has bounded coherent
cohomology, by truncating the complex one degree
at a time; for a single sheaf this is the finite
Tor assertion. At each truncation the quotient in
the derived category is the last cohomology sheaf
in its degree, by taking the kernel at the
truncation point. Induction proves the formula.
All modules in these cohomology sequences are
supported on the required inverse images, so the
argument computes classes with support.

\proofstep{Conclusion}
Apply the formula to $\beta^*L^\bullet$ and
$j_0$. The torsion contributions cancel, and
$j_0^*\beta^*L^\bullet=i_o^*L^\bullet$. This proves
\eqref{eq:latspecialize}. Apply $j^!$ to it and
the same formula to $i_o^*L^\bullet$; since
$j^*i_o^*L^\bullet=i^*L^\bullet$, this proves
\eqref{eq:latcross}. By local freeness, tensoring
by the stated sheaves commutes with all
calculations on a neighborhood of the supports,
in particular with removing torsion.
\end{proof}

We use the markings of Section~\ref{sec:latcancel}.
Split the left side of \eqref{eq:latcross} over
the connected components of $Y\cap J$, retaining
the terms with displacement $\eta$, and let
$C_{\eta,a}(\mathcal V)$ be the resulting class
after forgetting supports, $a$ indicating the
arc. This decomposition is exact on sheaves with
that support: for one component work on the
complement of the others and extend by zero
across them, which is coherent since on the
overlap with the complement of the chosen
component the sheaf is already zero. Thus
\eqref{eq:latcross} gives
\begin{equation}\label{eq:latcrossmarked}
                 C_{\eta,a}(\mathcal V)=R_\eta(S)
                 \qquad\text{in }G_0(J).
\end{equation}
In particular this class is independent of the
arc. If the image of $Y$ in the parameter space
is not dense, the generic test is zero, so
$\mathcal V^{\rm fl}=0$ and all marked classes
vanish. This gives no vanishing for a test
dominating the parameter space.

\subsection{The two numerical values on each fibre}\label{c15:values}

\sectionopening{In this subsection, we define two
arc-independent values from the classes of
Subsection~\ref{c15:special} and deduce a
criterion (Corollary~\ref{cor:latcandidate}) for
condition~(4) of Theorem~\ref{thm:latuncut}
through Proposition~\ref{prop:latcyclic}.}

Fix finitely many integers $j$ with real
coefficients $z_j$, and a line $\mathcal H$ on
$X$. For an arc and a test put
\[
 \begin{split}
    B_a(\mathcal V)&=
      \sum_j z_j\,\chi_\infty\big(
         i_{o*}(\mathcal V_0^{\rm fl}\otimes i_o^*\mathcal H^j),0\big),\\
    D_a(S,A;E)&=
       \sum_\eta\mu(E\cap\eta A)
                \chi_\infty(i_* C_{\eta,a}(\mathcal V),0).
 \end{split}
\]
Both functionals are normalized on the ambient
$X$. For $N$ as in Lemma~\ref{lem:latpure} write
$S\otimes N=(Y,\mathcal V\otimes N)$, and let
$r_N$ be the rank of $N$ near $Z$. Then
Theorem~\ref{thm:latspecialize} and
\eqref{eq:latcrossmarked} give
\begin{equation}\label{eq:latvalues}
 \begin{split}
   B_a(\mathcal V)&=\sum_j z_j\,\chi_\infty\big(
                      i_{o*}i_o^![\mathcal V\otimes\mathcal H^j],0\big),\\
   r_N^{-1}D_a(S\otimes N,A;E)&=M_{E,N}(S,A).
 \end{split}
\end{equation}
These identities hold before any mean over the
grid, and keep the marked support data even when
the arc has several branches in its fibre above
$Y$. In particular the two candidate values
\begin{equation}\label{eq:latcandidate}
     \mu(A)B_a(\mathcal V),\qquad
     \mu(A)B_a(\mathcal V)+D_a(S,A;E)
\end{equation}
are independent of $a$, and since
$\mu(E\cap\eta A)\le\mu(A)$ both are bounded in
absolute value by
\[
  \left(|B_a(\mathcal V)|+
       \sum_\eta\left|\chi_\infty(i_*R_\eta(S),0)\right|\right)
         \mu(A),
\]
uniformly in $E$ and the arc. No positivity of
these signed values is used.

\begin{corollary}\label{cor:latcandidate}
Assume conditions~\textup{(1)--(3)} of
Theorem~\textup{\ref{thm:latuncut}}. Suppose that,
for the cyclic tests of
Proposition~\textup{\ref{prop:latcyclic}} and for
either choice in \eqref{eq:latcandidate}, the
corresponding large corner value is the limit of a
probability average over the grid of that choice
evaluated on $S_j\otimes N_n$ and divided by
$r_{N_n}$, the two choices using the same
$\mathcal H,z_j,N_n$ and proper limit filter but
possibly different probability weights. Then
condition~\textup{(4)} holds.
\end{corollary}
\begin{proof}
By \eqref{eq:latvalues}, the average of each
candidate at fixed $n$ is its value on any single
arc. The difference of the two is
$M_{E,N_n}(S_j,A)$, so the limit is
\eqref{eq:lathighcharge}. Apply
Proposition~\ref{prop:latcyclic}.
\end{proof}

The calculation does not lift $\cO_J$ to the
generic fibre: for $s>0$ that sheaf has zero
generic restriction. It is the \emph{test} that
is specialized, and the second candidate
measures its intersection with $J$ after
specialization. Producing modules whose
projection ranks realize the two candidates
with common bounds is a separate problem.

\paperpart{The word action and the large corner}\label{part:corner}
\section{Uniform presentations for Frobenius and its dual}
\label{sec:latframe}

\sectionopening{In this section, we construct the
functor $\Theta$ on graded modules used before the
cut in Theorem~\ref{thm:latuncut}; it lets the word
algebra act when projections are defined only on
restrictions of the modules
(Section~\ref{sec:latatlas}). Two estimates are
needed: section spaces and errors are bounded by
a fixed list of degrees of the module
(Proposition~\ref{prop:latframebounds},
Subsection~\ref{c15:lengths}), and every fixed
nonzero denominator in \eqref{eq:wordfraction}
becomes invertible in the limit, including
denominators meeting the support
(Theorem~\ref{thm:latdivision},
Subsection~\ref{c15:division}).}

\subsection{Presentations of bounded degree}\label{c15:presentations}

\sectionopening{In this subsection, we present the
Frobenius direct images $P_{e,g}$ near $Z$ by free
sheaves up to fixed forms $s_i$
(Theorem~\ref{thm:latframes}); these presentations
are used in Subsections~\ref{c15:equations}
to~\ref{c15:scaleone} and in
Section~\ref{sec:latatlas}.}

Return to the integral projective $X$ over
$k=\overline{\mathbf F}_p$, of dimension $D$ and
smooth along $Z$. Use the multigrading by
$\Gamma$ on a finite list of line bundles as in
Section~\ref{sec:wordop}, including the very ample
$\mathcal H$ of degree $h$. Let $F_e$ be the
$e$-th iterate of absolute Frobenius, $Q=p^e$, and
\[
            P_{e,g}=(F_e)_*\mathcal L_{-g}.
\]

\begin{lemma}\label{c15:lem-frob}
$P_{e,g}$ is coherent, and for $z\in\Gamma$
\begin{equation}\label{eq:latadjoint}
         H^0(X,P_{e,g}\otimes\mathcal L_z)
                        =A_{Qz-g}
\end{equation}
as additive groups, scalars and multiplication by
sections on the left acting by $Q$-th powers on
the right.
\end{lemma}
\begin{proof}
On a finitely generated affine $k$-algebra the
monomials in generators with exponents $<Q$
generate over the subring of $Q$-th powers, $k$
being perfect; so Frobenius is finite, and a
finite module stays finite on restriction of
scalars. For \eqref{eq:latadjoint}, trivialize the
lines and compare transition functions.
\end{proof}

\begin{theorem}\label{thm:latframes}
There are a positive multiple $a$ of $h$ and
a finite list of forms $s_i\in A_{2a}$ whose
nonvanishing opens cover $Z$, with the following
property for $g=0$ and every $e$, and for each
fixed $g$ and all sufficiently large $e$.
There are maps of coherent sheaves
\begin{equation}\label{eq:latframes}
  \mathcal L_{-a}^{\,\oplus Q^D}
     \xrightarrow{V_i}P_{e,g}
     \xrightarrow{U_i}\mathcal L_a^{\,\oplus Q^D},
       \qquad U_iV_i=s_i\,1,\qquad V_iU_i=s_i\,1 .
\end{equation}
In the products take the unique compensating
twists, as for matrices of homogeneous maps.
In particular $P_{e,g}$ and its dual $N_{e,g}$
are locally free of rank $Q^D$ near $Z$.
\end{theorem}

\begin{proof}
\proofstep{A local basis}
At a closed point $x\in Z$ take local parameters
$z_1,\ldots,z_D$, viewed as rational functions
regular near $x$; the residue field is $k$.
The monomials $z^\alpha$, $0\le\alpha_j<p$,
generate $(F_1)_*\cO_{X,x}$ over the local
ring. Indeed the residue space is the quotient
of the original functions by
$(z_1^p,\ldots,z_D^p)$; its maximal ideal is
nilpotent, and successive approximation in its
powers gives spanning by the monomials over $k$.
Use perfection of $k$ and Nakayama. They form a
basis since the generic rank is $p^D$.

\proofstep{The generic rank}
Take a transcendence basis of $k(X)$ over $k$,
and let $L$ be the rational function field it
generates. Then
\[
    [k(X):L]=[k(X)^p:L^p],\qquad [L:L^p]=p^D,
\]
the latter by collecting the exponent residues
of polynomials and clearing denominators. The
two tower formulas give the rank, and the kernel
of the surjection from the free module is torsion
inside a free module over a domain, hence zero.

\proofstep{A finite cover}
By coherence these bases remain bases on
neighborhoods. Shrink to opens $D(t_i)$ of
embedding forms on which the chosen line bundles
are trivial and the $z_j$ are regular; the
parameters may depend on $i$. Finitely many of
these opens cover $Z$, since otherwise the closed
complement of their union, before passing to a
finite subcover, would contain a closed point.
Taking powers, we may assume
$\deg t_i=d_0h$ for a fixed $d_0>0$. On each open
the monomials with exponents $<Q$ form a basis of
$(F_e)_*\cO_X$, by iteration using the base-$p$
digits of the exponents.

\proofstep{Pole bounds}
Fix one open, write $t=t_i$, and measure poles
along its complement by powers of $t$: a bound
$b$ for a rational section means that
multiplication by $t^b$ gives a regular section
with the indicated twist. A finite bound exists
for any section of a coherent torsion-free sheaf
regular on $D(t)$, by clearing denominators on
a finite affine cover. Let $b_0$ be a common
bound for all the parameters, and $b_1$ a common
bound for the inverse coordinate functionals of
the first Frobenius basis, using the coherent
dual of $(F_1)_*\cO_X$; both can be chosen
simultaneously on the finite list of opens. For
fixed $g$ choose a generator $w$ of
$\mathcal L_{-g}$ on each open, and let $b_g'$
bound the poles of the generators and their duals,
with $w=1$ and $b_0'=0$ for $g=0$.

\proofstep{Extension}
The rational basis $z^\alpha w$ of $P_{e,g}$ on
the open extends after multiplication on the
target by $t^C$ whenever
\[
                   CQ\ge D(Q-1)b_0+b_g',
\]
since this is multiplication by $t^{CQ}$ on the
underlying sections. For the inverse coordinate
maps first divide by $w$, with pole bound $b'_g$.
A first Frobenius coordinate map sends a local
rational function of pole bound $b$ to one of
pole bound $\le b_1+\lceil b/p\rceil$: in a local
trivialization move $t^{p\lceil b/p\rceil}$
across the map as $t^{\lceil b/p\rceil}$.
Iterating in the order of the digits extracts the
coordinates of $z^\alpha w$, with pole bound
\[
                       b_g'/Q+\frac{p(b_1+1)}{p-1}.
\]
These estimates hold on arbitrary regular local
sections, so they extend the homomorphisms of
sheaves: the local maps are given at the generic
point and take each local generator into the
indicated local module after clearing, and the
relations between generators hold there by
torsion freeness.

\proofstep{Choice of $C$}
Take an integer
$C>\max\{Db_0+1,\ 1+p(b_1+1)/(p-1)\}$. Both
extensions hold for $g=0$ and all $e$, and for
each $g$ once $Q\ge b_g'$. Put $a=Cd_0h$ and
$s_i=t_i^{2C}$. Both composites are the indicated
scalars on $D(t_i)$, hence everywhere by torsion
freeness. This proves \eqref{eq:latframes}.
\end{proof}

\subsection{The finite equations}\label{c15:equations}

\sectionopening{In this subsection, we define the
kernel $K_{e,g}(M)$ by the equations
\eqref{eq:latframekernel}, identify it with
families of functionals
(Proposition~\ref{prop:latfunctionals}), and
describe its sheaf near $f^{-1}Z$
(Lemma~\ref{c15:lem-local}). The limit $\Theta$
is formed in Subsection~\ref{c15:lengths}.}

Write $m$ for the number of charts in
Theorem~\ref{thm:latframes}. Denote the columns
of $V_i$ by $v_{i\alpha}$ and the rows of
$U_i$ by $\theta_{i\alpha}$. In the convention
of \eqref{eq:latadjoint},
\[
 v_{i\alpha}\in A_{Qa-g},\qquad
 \theta_{i\alpha}:A_{Qz-g}\longrightarrow A_{z+a},
 \qquad
 \theta_{i\alpha}(y^Q x)=y\theta_{i\alpha}(x)
\]
for homogeneous $y$ with the appropriate shift
of $z$. The maps are additive. For $x\in A_{Qz-g}$
we have in particular
\begin{equation}\label{eq:latframeidentity}
       \sum_{\alpha}\theta_{i\alpha}(x)^Q
                                v_{i\alpha}=s_i^Qx .
\end{equation}

Use a space $f:T\to X$ with grading map $\iota$
as in Section~\ref{sec:wordop}, and write $f^*y$
for the pullback of a form $y$. Let $M$ be an
$A_T$-module in a $K$-linear abelian category
with length, with an embedding $k\to K$ for the
scalars in the action, and assume a linear exact
scale-one realization as in
Section~\ref{sec:latparams}. We may then compute
in right modules via the fully faithful
realization of the target family by finite
projectives of Section~\ref{sec:largelength}: all
constructions by finite diagrams and kernels are
made in the category, and equalities and
exactness are checked in the module realization
by faithfulness and exactness. Degreewise elements
below refer to that realization.

Let $K_{e,g}(M)_b$ consist of the tuples
\[
             m_{j\beta}\in M_{b+\iota a}
\]
satisfying
\begin{equation}\label{eq:latframekernel}
 f^*s_i\,m_{j\beta}
     =\sum_\alpha f^*\theta_{i\alpha}(v_{j\beta})
                                      m_{i\alpha}
                     \qquad(i,j,\beta).
\end{equation}
This is the kernel of a map
$M_{b+\iota a}^{\oplus mQ^D}\to
M_{b+3\iota a}^{\oplus m^2Q^D}$. Multiplication in
$M$ preserves the equations with the appropriate
degree shifts. The construction is functorial and
preserves kernels, by taking the ordinary kernels
of the induced maps of tuples.

\begin{proposition}\label{prop:latfunctionals}
Suppose $M$ is saturated in the sense of
Section~\ref{sec:graphframe} for a set of points
over $Z$. Then so is $K_{e,g}(M)$. An element of
$K_{e,g}(M)_b$ is equivalently a family of
additive functions
\[
    \psi_z:A_{Qz-g}\longrightarrow M_{b+\iota z},
    \qquad
    \psi_{z+d}(y^Qx)=f^*y\,\psi_z(x)
                              \quad(y\in A_d).
\]
The corresponding tuple is given by evaluation
at the $v_{j\beta}$. These identifications commute
with maps and the $A_T$-action. Evaluation at
each fixed $x$ is a morphism in the category.
\end{proposition}
\begin{proof}
\proofstep{Saturation}
Finite direct sums and shifts of saturated
modules are saturated. For the kernel of a map
of saturated modules glue in the domain; the
image in the target vanishes by separation there.

\proofstep{Functionals}
Suppress degree subscripts on $\psi$. Applying
$\psi$ to \eqref{eq:latframeidentity} gives
\begin{equation}\label{eq:latframeexpand}
          f^*s_i\,\psi(x)=
            \sum_\alpha f^*\theta_{i\alpha}(x)m_{i\alpha}.
\end{equation}
Hence the tuple solves \eqref{eq:latframekernel},
and separation for the $f^*s_i$ makes $\psi$
unique. Conversely, let $w_i$ be the right side
of \eqref{eq:latframeexpand}. Multiply $w_i$ by
$f^*s_j$ and apply \eqref{eq:latframekernel} to
each $m_{i\alpha}$; the coefficient of
$m_{j\beta}$ is the pullback of
\[
  \sum_\alpha
       \theta_{i\alpha}(x)\theta_{j\beta}(v_{i\alpha})
     =\theta_{j\beta}\left(\sum_\alpha
                       \theta_{i\alpha}(x)^Q v_{i\alpha}\right)
     =s_i\theta_{j\beta}(x).
\]
So $f^*s_j\,w_i=f^*s_i\,w_j$, and saturation
supplies $\psi(x)$. It has the correct degree and
is a morphism in the tuple variable, because the
gluing is the inverse of the map from that degree
of $M$ to the kernel of the compatibility matrix
on the finite covering list; this map is an
isomorphism since its image under a faithful
exact functor is one. Additivity, the rule for
$y^Q$ and the naturality follow by uniqueness. The
tuple recovered by evaluation is the given tuple
by \eqref{eq:latframekernel} and separation.
\end{proof}

\begin{lemma}\label{c15:lem-local}
On a neighborhood of $f^{-1}Z$,
\begin{equation}\label{eq:latframelocal}
           \widetilde{K_{e,g}(M)}
                   \simeq f^*N_{e,g}\otimes\widetilde M .
\end{equation}
\end{lemma}
\begin{proof}
Where $f^*s_i$ is a unit in local trivializations,
by \eqref{eq:latframekernel} a solution is
determined by its block $(m_{i\alpha})_\alpha$,
and every block $(m_{i\alpha})_\alpha$ occurs:
solving for the other blocks is the change of
coordinates from the basis $V_i$, with inverse
$U_i/s_i$, and the other equations hold by
$V_jU_j=s_j$. A linear map
$f^*P_{e,g}\to\widetilde M$ gives its values on
the columns of every $V_j$, and this is the
identification \eqref{eq:latframelocal}, since
$P_{e,g}$ is locally free there. Localization and
degree zero are exact, so the argument applies to
the sheaf of the kernel.
\end{proof}

\subsection{Length bounds in a fixed degree}\label{c15:lengths}

\sectionopening{In this subsection, we pass to the
limit $\Theta_g$ over the levels $e$ and bound its
lengths and errors by those of $M$ in two fixed
degrees (Proposition~\ref{prop:latframebounds}).
These bounds are used in
Subsections~\ref{c15:division}
and~\ref{c15:scaleone} and in
Theorem~\ref{thm:latcorner}.}

Let $T_e$ be exact $K$-linear functors of scale
$Q^{-D}$ into categories with a common exact
realization as in Lemma~\ref{lem:boundeddiagrams},
with $K$ as the coefficient field there, as
justified in Section~\ref{sec:latparams}. Define
\[
  M_e(g,b)=K_{e,g}(T_e M)_b,\qquad
  \Theta_g(M)_b=\lim_{\mathcal U} M_e(g,b),
       \qquad \Theta=\Theta_0 ,
\]
$T_e$ being applied degreewise. For fixed $g$ the
presentations \eqref{eq:latframes} exist for all
$e\gg0$; values at smaller $e$ may be taken to be
zero, since every finite list of identities is
used only on a cofinite set. The same convention
applies to maps of the systems depending on fixed
shifts.

\begin{proposition}\label{prop:latframebounds}
For every $b$ and module map $u:M\to M'$ one has
\begin{align}
 \ell(\Theta_g(M)_b)&\le m\,\ell(M_{b+\iota a}),\notag\\
 I(\Theta_g(u)_b)&\le
     m\, I(u_{b+\iota a})+
                   m^2 I(u_{b+3\iota a}).
                                          \label{eq:latframebounds}
\end{align}
The functors preserve kernels and finite sums,
and saturation for each set of points on which
$M$ is saturated.
\end{proposition}
\begin{proof}
\proofstep{Lengths}
Before the limit, bound by the length of the
ambient space of tuples. The factor $Q^D$
cancels the scale, giving the first inequality
and existence of the limit object.

\proofstep{Errors}
In a commutative square with horizontal arrows
$d,d'$ and vertical arrows $v,w$, let $u'$ be the
induced map of kernels. Then
$\ell(\ker u')\le\ell(\ker v)$. The inclusion of
$\ker d'$ into the target of $v$ maps
$\operatorname{coker}u'$ into
$\operatorname{coker}v$, with kernel
\[
         (\ker d'\cap\operatorname{im}v)/
                               v(\ker d),
\]
a quotient of $\ker w\cap\operatorname{im}d$: a
lift to the source of $v$ has $d$-image in
$\ker w$, and changing the lift in a fixed fibre
of $d$ changes its $v$-image by $v(\ker d)$.
Hence $I(u')\le I(v)+I(w)$. Apply this to the
matrices of \eqref{eq:latframekernel} and cancel
$Q^D$. The rank formulas pass both estimates to
the limit.

\proofstep{Kernels, sums and saturation}
Kernel and sum preservation follow from the finite
diagrams. For saturation, each covering list and
each degree use a finite exactness assertion for
the gluing equations in
Proposition~\ref{prop:latfunctionals}, which passes
through $T_e$, the kernel construction and the
limit.
\end{proof}

\subsection{A bound for both errors of division}\label{c15:division}

\sectionopening{In this subsection, we show that
division by a fixed form $c$ has error
$O(Q^{-1})$ on the kernels
(Theorem~\ref{thm:latdivision}); this supplies the
denominator hypothesis in
Proposition~\ref{prop:latchartaction} and
Theorem~\ref{thm:latatlas}.}

Throughout the rest of the section $M$ is
saturated on a set of points over $Z$. For
$0\ne c\in A_l$, Proposition~\ref{prop:latfunctionals}
gives
\[
         R_e(c):M_e(g,b)\longrightarrow M_e(g+l,b),
                      \qquad \psi\longmapsto\psi(c\,\cdot),
\]
a morphism by evaluation on the target columns.
It is defined even if $c$ vanishes identically on
a component of $Z$.

\begin{theorem}\label{thm:latdivision}
For fixed $b,g,c$ as above one has
\[
             I(R_e(c))=O_{M,b,g,c}(Q^{-1}).
\]
In particular \eqref{eq:levelroot} holds.
\end{theorem}
\begin{proof}
\proofstep{The complement $W$}
Take $e$ so large that the presentations exist
for both indices, and a $k$-linear complement $W$
with
\[
              A_{Qa-g}=cA_{Qa-g-l}\oplus W .
\]
By Lemma~\ref{lem:degreeestimate},
$\dim_k W=O(Q^{D-1})$ if $D\ge1$, and $W=0$
if $D=0$. Put
\[
  V=\left\{x\in A_{3Qa-g-l}:
        cx\in\operatorname{span}_k
            \{y^Q w:y\in A_{2a},\ w\in W\}\right\}.
\]
Expansion in bases and injectivity of
multiplication by $c$ give
$\dim_k V\le\dim_k A_{2a}\dim_k W$.

\proofstep{The kernel}
Evaluation on a basis of $W$ embeds the kernel
into $(T_eM)_{b+\iota a}^{\oplus\dim_kW}$: a
functional in the kernel also vanishes on
$cA_{Qa-g-l}$, hence on $A_{Qa-g}$, in particular
on all columns. Here vanishing on a basis implies
vanishing on its span, by perfection of $k$ and
the rule for $Q$-th powers.

\proofstep{The cokernel}
We claim that every target functional $\psi'$
with $\psi'|_V=0$ is in the image. Define an
additive $p_0$ on $A_{Qa-g}$ by
\[
                     p_0(cz+w)=\psi'(z),\qquad w\in W .
\]
For $y=cz+w$ in this space write
$v_{i\alpha}=cz_{i\alpha}+w_{i\alpha}$ in the same
decomposition. Then
\[
     d_i=\sum_\alpha \theta_{i\alpha}(y)^Q
                               z_{i\alpha}-s_i^Qz
                              \in V,
\]
since by \eqref{eq:latframeidentity}
$cd_i=s_i^Q w-\sum_\alpha\theta_{i\alpha}(y)^Qw_{i\alpha}$.
From $\psi'(d_i)=0$,
\[
         f^*s_i\,p_0(y)=
            \sum_\alpha f^*\theta_{i\alpha}(y)p_0(v_{i\alpha}).
\]
Taking $y$ to be the columns proves
\eqref{eq:latframekernel} for the tuple of
$p_0$-values. The resulting source functional
$\psi$ agrees with $p_0$ on $A_{Qa-g}$
by \eqref{eq:latframeexpand} and separation.
Hence $\psi(c\,\cdot)=\psi'$ on $A_{Qa-g-l}$, so on
the target columns.

\proofstep{Conclusion}
Thus the cokernel is a quotient of the image of
evaluation on a basis of $V$, and the two bounds
give
\[
 I(R_e(c))\le \frac{\dim_k W}{Q^D}
       \big(\ell(M_{b+\iota a})+
                    \dim_k A_{2a}\,\ell(M_{b+3\iota a})\big).
 \qedhere
\]
\end{proof}

\subsection{Factoring through a scale-one functor}\label{c15:scaleone}

\sectionopening{In this subsection, we compare
$\Theta$ with the scale-one functor $J$ up to the
forms $f^*s_i$ (Lemma~\ref{c15:lem-similar}); this
gives \eqref{eq:retractframe} in
Theorem~\ref{thm:latcorner}.}

Put
\[
        J(W)=\lim_{\mathcal U}(T_e W)^{\oplus Q^D},
\]
exact of scale one by
Lemma~\ref{lem:boundeddiagrams}.

\begin{lemma}\label{c15:lem-similar}
For each $i$ there are natural module maps
\begin{equation}\label{eq:latsimilar}
 \Theta(M)\xrightarrow{p_i} J(M)(\iota a),\qquad
 J(M)\xrightarrow{q_i}\Theta(M)(\iota a)
\end{equation}
whose two composites, with shifts understood, are
multiplication by $f^*s_i$. Over
$\{f^*s_i\ne0\}$ they give, after sheafification,
an isomorphism with the corresponding shift of
$J(M)$. The same holds for each fixed $\Theta_g$.
\end{lemma}
\begin{proof}
Before the limit, $p_i$ is the projection to the block
$(m_{i\alpha})_\alpha$, and $q_i$ sends
$(n_\alpha)_\alpha$ to the tuple with entries
\[
               \sum_\alpha f^*\theta_{i\alpha}
                                (v_{j\beta}) n_\alpha .
\]
This tuple satisfies \eqref{eq:latframekernel}, by
applying the coordinate functionals of chart $i$
to the expansion of $v_{j\beta}$ in each of the
other bases $V_{j'}$. The two composites follow
from \eqref{eq:latframekernel} and
$U_iV_i=s_i\,1$ respectively. By
Proposition~\ref{prop:latframebounds} these are
morphisms of bounded families in each fixed
degree. For $\Theta_g$ ignore finitely many
indices.
\end{proof}

These factorizations also apply to the degrees
pulled back from $X$. As $a$ is a multiple of $h$,
they have the form of \eqref{eq:retractframe}
whenever the restriction of $J(M)$ to the
embedding degrees satisfies the hypotheses on
$W^j$ there; this is proved for the module at the
large corner in Theorem~\ref{thm:latcorner}.

\section{Extending the word action from supported restrictions}
\label{sec:latatlas}

\sectionopening{In this section, we use the linear
symbol data on the incidence
(Section~\ref{sec:letters}). The presentations of
Section~\ref{sec:latframe} give an action on each
restriction by composition of maps of sheaves
(Proposition~\ref{prop:latchartaction}), and
Theorem~\ref{thm:latatlas} gives the compatibility
and lifting condition \eqref{eq:latatlas} under
which these actions define an action on the whole
graded module. The condition is verified in
Section~\ref{sec:latrecover}.}

\subsection{Choice of the symbols}\label{c15:symbols}

\sectionopening{In this subsection, we fix the
symbols $\phi_A$, $\lambda^0$, $c$ and the maps
$\alpha_{e,V}$ of \eqref{eq:latalpha}, used in
Subsections~\ref{c15:sheet} and~\ref{c15:glue}.}

Use Lemma~\ref{lem:latdensity} and its notation from
Section~\ref{sec:letters}, writing $k$ for the original
$k_0$. Thus there are a $k$-vector space $U$, formal
sections $\phi_A$ with markings, with values in $U$
and of degree $d_*$, and a linear map
\[
    u\longmapsto\lambda^0(u)
\]
from $U$ to formal sections with markings of degree
$\delta$ with coefficients in a $k$-vector space
$L$, such that for some $0\ne c\in A_{d_*+\delta}$
\begin{equation}\label{eq:latletters}
   \lambda^0(\phi_A)=c\,p_A,\qquad
   \lambda^0(u)(x,n,\eta\gamma)
                  =m_\eta\lambda^0(u)(x,n,\gamma)
\end{equation}
with $p_A\in L$ and $m_\eta:L\to L$ as in that
lemma. The first expression means coefficientwise
substitution and multiplication of the scalar
sections. Use the algebra $\mathcal W$ of
\eqref{eq:wordfraction} with generator degree
$\delta$ and denominator $c$ for
$\Psi_c(\phi_A)$. Here $c=c_0$ of the linear symbol
data, before the combination in
Lemma~\ref{lem:combineletters}. The arguments of
Sections~\ref{sec:latpairing} and~\ref{sec:latuncut},
up to the example of $M(W)$, require only the
equivariant formal operators of
Theorem~\ref{thm:formaloperator}; they apply with
this choice, as do the algebra bounds of
Proposition~\ref{prop:operatorpull}. The example
of $M(W)$ uses its own denominator.

Use the exact functor of Lemma~\ref{lem:latdensity}
at the embedding $z\mapsto z^{1/Q}$ of $k$ into
$K$, followed by a $K$-linear functor of scale
$Q^{-D}$. Thus $T_e$ in
Section~\ref{sec:latframe} is exact of that
scale. Such scales exist on the target family by
the construction preceding
\eqref{eq:externalaction}, and a further exact
scale-one realization may be included before the
limit. For an object $V$ of the source category
with Boolean projections $P_V(A)$ satisfying
\eqref{eq:density}, there are additive maps
\[
  \alpha_{e,V}:L\longrightarrow
                      \operatorname{End}(T_eV)
\]
with
\begin{align}
 \alpha_{e,V}(a l)&=a^{1/Q}\alpha_{e,V}(l)
                                  &&(a\in k),\notag\\
 \alpha_{e,V}(p_A)&=T_e(P_V(A)),\notag\\
 T_e(v)\alpha_{e,V}(l)&=
         \alpha_{e,V'}(m_\eta l)T_e(v)
                                    \label{eq:latalpha}
\end{align}
whenever $vP_V(A)=P_{V'}(\eta A)v$ for all $A$.
For $\eta=1$ one may replace $m_1 l$ by $l$, by
first using the identity map; so the maps $\alpha$
commute with projection-preserving maps.

\subsection{Modules on a sheet}\label{c15:sheet}

\sectionopening{In this subsection, we define
charts, identify the kernels of
Section~\ref{sec:latframe} on a chart with sheaves
of homomorphisms (Lemma~\ref{c15:lem-functional}),
and let the generators act by
\eqref{eq:latletteraction}. This gives the action
on a chart, Proposition~\ref{prop:latchartaction}.}

A chart consists of:
\begin{enumerate}
\item a coherent ideal $\mathcal J$ on $X$ with
$V(\mathcal J)\subseteq Z$, and a sheet on
$V(\mathcal J)$;
\item an $A_T$-module $C$ in the source category,
saturated on all of $T$, with
$f^*\mathcal J\cdot\widetilde C=0$;
\item Boolean projections on each $C_b$
satisfying \eqref{eq:density} with a finite
constant for that piece, intertwined by all
multiplications, so that we have graded
projections $P_C(A)$.
\end{enumerate}
Here $f^*\mathcal J$ acting on sheaves means the
image ideal. A map of charts $v:C\to C'$ is a
graded module map with
$\mathcal J\subseteq\mathcal J'$ and a single
$\eta$ such that the markings on the target are
$\eta$ times the restricted source markings and
$vP_C(A)=P_{C'}(\eta A)v$. A fixed twist on the
target is allowed, by applying these conditions to
the twisted chart.

\begin{lemma}\label{c15:lem-saturated}
If $C$ is saturated on all of $T$, its graded
pieces are the sections of $\widetilde C$ in all
twists; conversely a global section module is
saturated. Both hold after $T_e$, and
$f^*\mathcal J\cdot\widetilde{T_e C}=0$ for a
chart.
\end{lemma}
\begin{proof}
On embedding charts write a global section by
fractions of homogeneous elements with common
denominator exponents. On each overlap the
cross difference vanishes after multiplying by
a sufficiently high power of the two coordinates.
Increase all exponents simultaneously, multiplying
each numerator by the same power of its own
coordinate; then the cross differences vanish
before localization. Saturation glues the
numerators to a single element, unique by
separation using coordinate powers. Conversely
a global section module is saturated by gluing on
the opens of any covering list. These
verifications in the right module realization
apply also after $T_e$. A large twist of
$\mathcal J$ is generated by finitely many global
forms; they kill $C$ by the section
identification, and their actions remain zero
after $T_e$.
\end{proof}

Put $X_{\mathcal J}=V(\mathcal J)$ with its
scheme structure, $T_{\mathcal J}=f^{-1}X_{\mathcal J}$,
and $\mathcal C_e=\widetilde{T_e C}$ on
$T_{\mathcal J}$.

\begin{lemma}\label{c15:lem-functional}
$K_{e,g}(T_e C)_b$ is the space of sections on
$T_{\mathcal J}$ of
\begin{equation}\label{eq:latfunctional}
       \mathcal Hom(f^*P_{e,g},\mathcal C_e
                                    \otimes\mathcal M_b),
\end{equation}
the source being restricted to $T_{\mathcal J}$.
\end{lemma}
\begin{proof}
Use \eqref{eq:latframelocal} and saturation. The
kernel argument in
Proposition~\ref{prop:latfunctionals} works for
every covering list on $T$, whereas the functional
description uses only the list $f^*s_i$, which
covers the support but possibly not $T$; it also
gives unique gluing on a global section module
with this support, by adjoining the zero section
on its complement. Hence both descriptions apply.
\end{proof}

Let $\xi$ be a section of $\mathcal L_\delta$
on the thickening $V(\mathcal J^{[Q]})$.
Multiplication by $\xi$ induces an
$\cO_{X_{\mathcal J}}$-linear map
\begin{equation}\label{eq:latmult}
 P_{e,g+\delta}|_{X_{\mathcal J}}
               \longrightarrow P_{e,g}|_{X_{\mathcal J}} ,
\end{equation}
since before $(F_e)_*$ the module is reduced
modulo the ideal generated by $Q$-th powers of
local elements of $\mathcal J$, by the scalar
action of Frobenius. For the same reason
$\xi\mapsto a\xi$, $a\in k$, multiplies
\eqref{eq:latmult} by $a^{1/Q}$. For $l\in L$
the $\alpha_{e,C_b}(l)$ define a single
degree-preserving endomorphism $\alpha_e(l)$ of
$T_e C$, by \eqref{eq:latalpha} applied to each
action map; write $\alpha_e(l)$ also for the
induced sheaf endomorphism.

For a generator $u\in U$, restrict $\lambda^0(u)$
on the sheet to $V(\mathcal J^{[Q]})$
by Lemma~\ref{lem:sheetrestriction}, and write the
result as $\sum_j\xi_j\otimes l_j$; the sum is
finite even for infinite-dimensional $L$, since a
finite affine cover suffices and each restriction
there uses finitely many basis vectors. For a
section $\psi$ of \eqref{eq:latfunctional} put
\begin{equation}\label{eq:latletteraction}
       u\cdot\psi=\sum_j\alpha_e(l_j)
                             \circ\psi\circ f^*(\times\xi_j).
\end{equation}
It has auxiliary index $g+\delta$ and the same $b$,
and is independent of the expression of the
restricted section, since \eqref{eq:latmult} and
\eqref{eq:latalpha} use the same inverse Frobenius
on scalars. It is a right module homomorphism on
the section spaces in the realization, hence a
morphism between the corresponding finite
projectives in the target family; the level
operators are formed in that family.

For a scalar form $z\in A_{Qd+l}$, precompose
with multiplication $P_{e,g+l}\to
P_{e,g}\otimes\mathcal L_d$ and twist the
functional by $f^*\mathcal L_d$. This is
$\psi\mapsto\psi(z\,\cdot)$ of
Proposition~\ref{prop:latfunctionals}, with $b$
changed to $b+\iota d$. Scalar operations commute
with the generators, with indices shifted, since
the precompositions use commutative products of
sections and the postcompositions commute with
scalar multiplication. The auxiliary scalar
$a\in k$ acts by $a^{1/Q}$, as required by the
dependence on $u$ in \eqref{eq:latletteraction},
and $y^Q$ with the shift $(d,0)$, $y\in A_d$, acts
by $f^*y$.

Therefore the polynomials of \eqref{eq:levelP}
can be evaluated, acting on a word by composition
in the given order. The maps commute with the
$A_T$-action and are natural for maps of charts.
Indeed, after restricting the source system to
$X_{\mathcal J'}$, the coefficients of the target
generator section on the new thickening are
obtained by applying $m_\eta$ to the restricted
coefficients, by \eqref{eq:latletters}; here
$\mathcal J^{[Q]}\subseteq(\mathcal J')^{[Q]}$.
Postcomposition by $T_e(v)$ intertwines the two
sums in \eqref{eq:latletteraction} by
\eqref{eq:latalpha}, and the scalar case is
immediate. Fixed twists are respected, because
the projections on a twisted chart are the same
projections in the shifted degrees.

At a single level the intermediate auxiliary
indices of a long word might not be covered by
the chosen presentations at that level. At these
indices use \eqref{eq:latfunctional}, which is
always defined and locally a Hom from a vector
bundle on the test support, since $F_e$ is finite
locally free there by the monomial basis in
Theorem~\ref{thm:latframes}, with any fixed line
trivialized locally. Only the initial and final
indices require the fixed presentations.
Equivalently, for each exceptional $e,g$ use larger
degrees for that presentation by increasing $C$
in the proof of Theorem~\ref{thm:latframes}. We
use this convention for all indices for the full
system of products; it leaves the limits and
\eqref{eq:latframebounds} unchanged.

\begin{proposition}\label{prop:latchartaction}
For a chart $C$, $\Theta(C)$ carries a natural
graded $B$-action. On its sheaf, supported on
$T_{\mathcal J}$, the formal operator
$\Psi_c(\phi_A)$ for that sheet acts by the
projection $\Theta(P_C(A))$.
\end{proposition}
\begin{proof}
\proofstep{The action}
Apply Proposition~\ref{prop:levelaction} with the
operations just described and
Theorem~\ref{thm:latdivision}, which applies since
the $s_i$ give gluing over the support. The ideal
of $T_{\mathcal J}$ still kills the sheaf of the
limit: its finitely many twisted generators kill
every term by the kernel presentation.

\proofstep{The projections}
Take $s\in A_{dh}$ in a sufficiently large
embedding degree. For every $e$ lift
$s^Q\phi_A$ on the sheet modulo
$\mathcal J^{[Q]}$ to $v_e$ by
Theorem~\ref{thm:formaloperator}. Substituting
the linear generator data in $v_e$ gives
$s^Qc\,p_A$ on this thickening by
\eqref{eq:latletters}. By \eqref{eq:latletteraction}
and the scalar rule the resulting linear
polynomial acts by
\[
               R_e(c)\,D_e(f^*s)\,
                            K_{e,0}(T_eP_C(A)),
\]
where $D_e$ is the ordinary action on the $b$
grading: precomposition uses multiplication by
$s^Qc$, and postcomposition is $T_eP_C(A)$ on the
values of the functional. In the limit, cancelling
$R(c)$ by Theorem~\ref{thm:latdivision}, the
operator $z(s,v)$ acts by
$f^*s\cdot\Theta(P_C(A))$. By
\eqref{eq:universalformal} its action on this
sheaf is also that of $s\,\Psi_c(\phi_A)$ pulled
back, the sheaf being killed by the pulled-back
ideal. Choose $s$ nonvanishing at the point in
question. Functoriality preserves all Boolean
identities, so these are projections.
\end{proof}

\subsection{Gluing the operators}\label{c15:glue}

\sectionopening{In this subsection, we glue the
actions on charts along an atlas
\eqref{eq:latatlas} (Theorem~\ref{thm:latatlas})
and extend actions to the full scalar ring
(Lemma~\ref{c15:lem-fullring}). Atlases are
produced in Section~\ref{sec:latrecover} and used
in Theorem~\ref{thm:latcorner}.}

Let $M$ be a graded module saturated on a set over
$Z$, with maps $j_i:M\to C_i$ to charts and
comparisons $v:C_i\to C_j$ which are chart maps
with $v j_i=j_j$. This is an atlas for the
functors $T_e$ if for every degree $b$ and every
$e$, in the right module realization,
\begin{equation}\label{eq:latatlas}
  (T_eM)_b\longrightarrow
   \left\{(w_i)\in\prod_i(T_e C_i)_b:
           (T_e v)w_i=w_j\text{ for all comparisons}\right\},
     \qquad w\longmapsto\big((T_e j_i)w\big)_i ,
\end{equation}
is bijective. The product is an ordinary product
of modules; $T_e$ is not applied to an infinite
product.

\begin{theorem}\label{thm:latatlas}
An atlas as in \eqref{eq:latatlas} gives a
graded $B$-action on $\Theta(M)$ with the
following naturality. Every $j_i$ gives a
$B$-linear map after $\Theta$. The same is true
for finite sums of composites of such maps
with chart maps to a common chart. If $N$ is
also equipped with an atlas, a map $M\to N$
gives a $B$-linear map provided its composite
with each target chart map is a sum of this
kind. These assertions hold also with a
grading shift on the target.
\end{theorem}
\begin{proof}
\proofstep{Kernels on an atlas}
At each level and each $g,b$, the kernel
\eqref{eq:latframekernel} commutes with
\eqref{eq:latatlas}: apply the bijection
componentwise; the equations on the tuples hold if and
only if they hold in every chart, by injectivity
of the comparison map out of the target degree.
So the same bijection holds for
$K_{e,g}(T_e M)_b$ and the kernels on charts.

\proofstep{The action}
Apply the generator and scalar operations
componentwise in this bijection. The results are
compatible by naturality on charts, and the map
on the source is a right module map, hence a
morphism between finite projectives in the target
family. The relations of \eqref{eq:levelP} and
\eqref{eq:levelcentral} hold since they hold in
every chart. On a scalar the result is
precomposition by multiplication on the argument
of the functional, by the evaluations of
Proposition~\ref{prop:latfunctionals}, so
Theorem~\ref{thm:latdivision} provides the
denominator hypothesis. Proposition~\ref{prop:levelaction}
gives the action.

\proofstep{Naturality}
The maps to charts intertwine every level
operation by construction, also after composition
and finite sums. The same holds for a map to $N$,
by testing before the limit on every component of
the bijection for $N$. Hence the induced maps
intertwine the limiting divided actions by
Proposition~\ref{prop:levelaction}. Shifts only
reindex the formulas. Only joint injectivity
before the limit is used, not joint injectivity
of an infinite family after it.
\end{proof}

\begin{lemma}\label{c15:lem-fullring}
The actions of the alternative scalar ring of
Proposition~\textup{\ref{prop:operatorpull}} on a
module saturated on all of $T$ extend naturally
to the full scalar ring. The same holds for
modules saturated on a subset of points if the
covering lists are taken from the smaller ring,
and saturation persists. Hence the preceding
arguments hold verbatim with that ring under the
chart-localization hypotheses there.
\end{lemma}
\begin{proof}
To act by a new section, on each chart write it
as a fraction whose denominator is a power of the
chart coordinate, clear the finitely many cross
differences by increasing powers, and glue the
results of applying the numerators, as in
Lemma~\ref{c15:lem-saturated}. Two expressions
agree by separation on a common refinement. The
module laws hold after multiplication by large
powers of each chart coordinate, and denominators
one recover the old actions; this also proves
naturality. For a new covering list on the
subset, refine it by the scalar charts and clear
each new member on each chart: the products of
the new members with large powers of the chart
coordinates lie in the smaller ring and still
cover the subset. Apply the old gluing property to
the data multiplied by the same powers; the
required equalities follow by separation on the
scalar charts.
\end{proof}

In particular the ordered polynomial presentation
of Section~\ref{sec:rootspace} can be used to
describe the modules.

\section{Recovering the atlas from formal sections}
\label{sec:latrecover}

\sectionopening{In this section, we produce the
atlas \eqref{eq:latatlas} from formal sections.
Inverse limits enter in two ways: restrictions to
all orders of thickening, treated by
Lemma~\ref{lem:latlimit} and
Proposition~\ref{prop:latbundleformal}, and the
many choices of sheet at a fixed order, where
finitely many comparisons suffice
(Theorem~\ref{thm:latrecover}). The result is used
in Section~\ref{sec:latspread}.}

\subsection{A countable system with a detecting term}\label{c15:countable}

\sectionopening{In this subsection, we show that
an inverse limit description with one injective
term survives exact functors of finite scale
(Lemma~\ref{lem:latlimit}); it is applied in
Theorem~\ref{thm:latrecover} and
Proposition~\ref{prop:latfinitepieces}.}

Use the coefficient categories of
Section~\ref{sec:largelength}, allowing different
coefficient rings on source and target. In an
abelian category with an exact scale-one
realization into such a family consider a system
\[
               W\longrightarrow H_n,\qquad
               H_{n+1}\longrightarrow H_n
                            \qquad(n\ge1)
\]
with compatible maps $j_n$ and $p_{ln}$, $l\ge n$,
and right module realizations as before. A
compatible family is $(w_n)_n$ with
$p_{ln}w_l=w_n$ for all $l\ge n$.

\begin{lemma}\label{lem:latlimit}
Suppose that on the source right modules $W$
maps bijectively to the compatible families, and
$j_N$ is injective for some $N$. Then the same
holds after any exact functor of finite scale
$\ge0$ to a category with such a realization. It
suffices that the source realization have
positive scale.
\end{lemma}
\begin{proof}
\proofstep{Stable images}
For a system of finite projective right modules
put
\[
              D_n=\bigcap_{l\ge n}
                                 \operatorname{im}p_{ln}.
\]
This decreasing intersection is a finite
projective, with length the limit of the lengths,
by Section~\ref{sec:largelength}. We claim
$p_{n+1,n} D_{n+1}=D_n$. The inclusion $\subseteq$
holds by compatibility. For $l\ge n+1$, passing to
the corresponding quotient,
\[
 \ell(\operatorname{im}p_{ln})-\ell(p_{n+1,n}D_{n+1})
   \le\ell(\operatorname{im}p_{l,n+1})-\ell(D_{n+1})
   \longrightarrow0 .
\]
The image of $D_{n+1}$ is a finite projective
summand of $D_n$, so faithfulness of length gives
equality. Hence every element of $D_n$ has
compatible lifts to the whole system by successive
choices, and every compatible family has $n$-th
entry in $D_n$.

\proofstep{Transfer}
On the source modules this gives
\[
                 \ell(\operatorname{im}j_n)
                    =\lim_{l\to\infty}
                               \ell(\operatorname{im}p_{ln}).
\]
Only images of individual maps of the original
diagram occur, so the same equalities hold after
the exact functor and realization, by scaling.
There $\operatorname{im}j_n$ lies in the new $D_n$
and has its full length, so they coincide. Also
$j_N$ is still injective, being monic in the
original category by faithfulness of its
realization. For a compatible family, lift the
term at $N$ to $W$; at each $l\ge N$ a lift to
$W$ exists by the image equality, and the lift is
unique already at $N$. This proves existence and
uniqueness after the functor.
\end{proof}

In particular no splitting of a map from a high
thickening valid in every realization is needed.
The proof uses actual equality of the source
compatible families and one detection statement;
neither follows from exactness of a functor
alone.

\subsection{Extension from scalar sections}\label{c15:scalar}

\sectionopening{In this subsection, we extend the
formal function theorem \eqref{eq:latscalariso}
from scalar sections to sheaves split by free
sheaves up to forms covering the support
(Proposition~\ref{prop:latbundleformal}); it is
used in Subsection~\ref{c15:finite} and
Proposition~\ref{prop:latfinitepieces}.}

Let $Y$ be integral projective over a field $K$,
$Z'\ne\emptyset$ a closed subset cut out by
$\mathcal I'$, and $Z'_n=V((\mathcal I')^n)$.
Assume that for all $j\in\mathbf Z$
\begin{equation}\label{eq:latscalariso}
 \Gamma_{\rm near}(Z',\cO_Y(j))\xrightarrow{\ \sim\ }
          \varprojlim_n H^0(Z'_n,\cO_Y(j)|_{Z'_n}),
\end{equation}
with finite-dimensional spaces over $K$.
Here $\Gamma_{\rm near}$ denotes sections on some
open neighborhood modulo agreement on a smaller
one, with twists in a fixed projective embedding.
This hypothesis holds for the generic fibre
in Proposition~\ref{prop:genfield} by
Theorem~\ref{thm:relativeformal}. Any ideal
defining the same closed set may be used, since
the powers of two such ideals are cofinal on a
Noetherian scheme.

Let $\mathcal F$ be a quasi-coherent sheaf
on $Y$ with nonzero forms
$d_i\in H^0(Y,\cO_Y(b_i))$, finitely many, whose
nonvanishing opens cover $Z'$, and maps
\begin{equation}\label{eq:latsplitmaps}
       \mathcal F\xrightarrow{u_i}
                   \cO_Y(c_i)^{(J_i)}
                \xrightarrow{v_i}\mathcal F(b_i),
             \qquad v_i u_i=d_i\,1_{\mathcal F},
\end{equation}
where the $J_i$ are arbitrary sets and
$(J_i)$ denotes a direct sum. No finite generation
is assumed on $\mathcal F$.

\begin{proposition}\label{prop:latbundleformal}
Under \eqref{eq:latsplitmaps} the map
\[
   \Gamma_{\rm near}(Z',\mathcal F)\longrightarrow
                \varprojlim_n H^0(Z'_n,\mathcal F|_{Z'_n})
\]
is an isomorphism. For some $N$ depending only
on the scalar data and the finite list $c_i$,
the map to the single term at $N$ is injective.
\end{proposition}
\begin{proof}
\proofstep{A detecting order}
For each of the finitely many $c_i$, the kernels of
restriction of the scalar space in
\eqref{eq:latscalariso} to order $n$ form a
decreasing sequence with zero intersection; hence
for one $N$ all these kernels are zero. This works
for the direct sums as well: at a single order a
section of a direct sum uses finitely many indices,
by a finite affine cover, so a compatible family
of sections of the sum uses only the finitely many
indices occurring at order $N$, a component zero at
this order being the zero scalar family by the
choice of $N$. Thus every such family extends to a
section of the direct sum near $Z'$.

\proofstep{Injectivity}
If a section of $\mathcal F$ near $Z'$ vanishes at
order $N$, then all $u_i$ of it vanish near $Z'$,
so it vanishes, the $d_i$ covering $Z'$.

\proofstep{Surjectivity}
Let $w$ be a formal family for $\mathcal F$.
Extend each $u_i w$ to a section $w_i$ of the
direct sum near $Z'$, and on a common neighborhood
put
\[
                       y_i=v_i w_i .
\]
On every $Z'_n$, $y_i=d_i w$. We claim
$d_j y_i-d_i y_j=0$ near $Z'$. At each point of
$Z'$ this difference lies in every power of
$\mathcal I'$ times the stalk of the corresponding
twist of $\mathcal F$. Choose $d_l$ invertible in
local coordinates; the stalk embeds by $u_l$ into
a sum of free modules, so the intersection is zero
by Krull intersection on each coordinate
\cite[Lemma 10.51.4]{Stacks}. Vanishing of the
germs gives vanishing on a neighborhood, common to
the finitely many differences. The $y_i/d_i$ glue,
and their restrictions are the given family.
\end{proof}

In particular, for a fixed line bundle
$\mathcal L$ and a sheaf $\mathcal V$ with the
depth conditions of \eqref{eq:twisteddepth},
take $\mathcal F=\mathcal V\otimes\mathcal L$
on the generic fibre in
Proposition~\ref{prop:nearframe}. In that
proof the graded splitting of
Theorem~\ref{thm:unitsplit} sheafifies to
\eqref{eq:latsplitmaps}: the intermediate graded
module before shifting the first arrow is
$B(-b)^{(J_i)}$, and a splitting of degree $b_i$
gives $c_i=b_i-b$. The bound on $N$ is uniform in
the family of sheaves with the fixed depth data
for this $\mathcal L$. This applies over the
rational function field of the parameters. If
$\mathcal F$ also has a commuting action of a
larger field, one may keep that action on the
sheaf while arguing on the original generic fibre;
no commutation of a change of field with the
inverse limit is needed.

\subsection{Finitely many restrictions at each order}\label{c15:finite}

\sectionopening{In this subsection, we show that
at each order of thickening finitely many patches
detect all compatible families, and deduce the
atlas property (Theorem~\ref{thm:latrecover}) from
Lemma~\ref{lem:latlimit} and
Proposition~\ref{prop:latbundleformal}. It is
applied in Theorem~\ref{thm:latcorner}.}

We use the notation of
Proposition~\ref{prop:genfield}: $X$ is the total
space, $Y$ the generic fibre, $\beta:Y\to X$ the
projection, $Z$ the support on $X$, $Z'$ its
inverse image, and $\mathcal I'=\mathcal I\cO_Y$.
The field in \eqref{eq:latscalariso} is the field
of rational functions of the parameters. A patch
is a closed subscheme $D_1\subset X$ with
underlying set in $Z$ and a sheet on that set; all
such patches are allowed. A restriction goes to a
closed subscheme of the patch, and the new markings
may be a single left translate of the old ones.
Put $D_1'=D_1\times_X Y$.

For $\mathcal F$ as above consider
\[
  W=\Gamma_{\rm near}(Z',\mathcal F),\qquad
  H_n=H^0(Z'_n,\mathcal F|_{Z'_n}),\qquad
  C(D_1)=H^0(D_1',\mathcal F|_{D_1'}).
\]
Assume these are right module realizations of
objects in one source category, with all
restriction maps induced by morphisms there. The
restriction to a translated sheet is the ordinary
restriction on the underlying modules. Copies of
the same object with different markings may be
used, with specified identifications.

\begin{theorem}\label{thm:latrecover}
Assume \eqref{eq:latscalariso} and
\eqref{eq:latsplitmaps}. For any exact functor
of finite scale followed by a right module
realization, the image of $W$ maps bijectively
to the families of elements of the images of
the $C(D_1)$ compatible with every patch
restriction.
\end{theorem}

\begin{proof}
\proofstep{A finite detecting list}
Fix $n$ and use all patches contained
scheme-theoretically in $Z_n=V(\mathcal I^n)$.
At each point of $Z$ take
\eqref{eq:sheetsupported}; by coherence the
equality of ideals at this point holds on an
open neighborhood. So there are finitely many
patches $D_i\subset Z_n$ and opens $U_i$ covering
$Z$ with $D_i=Z_n$ on $U_i$. On the intersection
of two patches the displacement of the two sheets
is locally constant, and by the translation law of
the markings it is the same at a point and at a
generization within the intersection. So it is
constant on each irreducible component, with equal
constants on meeting components; as the scheme is
Noetherian this gives a finite decomposition into
open and closed parts with constant displacements.
Give each part of the scheme-theoretic intersection
the marking of the first patch; it is a patch
admitting restrictions from both, using the
appropriate displacement on the second.

\proofstep{Equalizers}
On the source modules the equalizer of sections on
the $D_i'$ for the two restrictions to every such
part is $H_n$: compatible sections restrict on
$\beta^{-1}U_i$ to sections on $Z'_n$ there, they
glue on opens, and their restrictions to each
$D_i'$ are the given ones by comparison with every
$D_j'$ over $\beta^{-1}U_j$. The same holds if
finitely many further patches inside $Z_n$ are
adjoined with their comparisons. These are
statements of exactness at the first two terms of
finite diagrams, so they hold after the functor by
exactness and faithfulness of the source
realization.

\proofstep{Conclusion}
Hence after the functor a compatible family
determines a unique element of the image of
$H_n$, using the finite list alone; its value on a
further patch inside $Z_n$ is correct, by adjoining
that patch to the list. These elements are
compatible in $n$, as is checked on the detecting
list for the smaller order. Conversely a
compatible family for the orders determines one on
all patches, each patch lying in some $Z_n$ by the
radical criterion. Apply
Proposition~\ref{prop:latbundleformal} and
Lemma~\ref{lem:latlimit}.
\end{proof}

The statement is unchanged for a finite sum of
systems, to each of which a possibly different
exact functor of finite scale is applied before a
common exact functor: apply the theorem to the
composites and check the compatibility equations
summand by summand. This includes probability
means on finite grids, and in each grading degree
allows a different line twist for each system.

In the application the maps to the $C(D_i)$
must be maps to graded charts, and the
restrictions in the equalizers must intertwine
the translated projections. Then the theorem in
each degree is \eqref{eq:latatlas}, with the
functor there taken to be $T_e$. The proof does
not pass the functor through the product of all
patches; it uses only finite equalizers and limits
of real lengths of images. The existence of the
compatible actions and the hypotheses on the
sheaves are separate from this argument.

\section{The large corner from a generic sheaf}
\label{sec:latspread}

\sectionopening{In this section, we start from a
generic sheaf with fixed depth bounds and actions
on its restrictions, construct the corner module
(Theorem~\ref{thm:latcorner}), prove the local
flatness needed in Lemma~\ref{c15:lem-read}
(Lemma~\ref{lem:latjet}), and verify the geometric
conditions of Corollary~\ref{cor:rootdiscard}. The
graph variables need no new geometric lifting
hypothesis. We use Sections~\ref{sec:latframe},
\ref{sec:latatlas} and~\ref{sec:latrecover}; the
result gives condition~(3) of
Theorem~\ref{thm:latuncut}.}

\subsection{Passing to the coefficient category}\label{c15:coeff}

\sectionopening{In this subsection, we extend exact
functors between categories of finite projectives
to all right modules
(Lemma~\ref{lem:latextend}), to compare stalks and
cohomology in Subsections~\ref{c15:sheaf}
to~\ref{c15:markings}.}

Let $\mathcal A$ be a coefficient category realized
as the finite projectives of
Section~\ref{sec:largelength}, with a central field
action.

\begin{lemma}\label{lem:latextend}
Let $J$ be an additive exact functor between
two such categories of finite projectives,
linear over a common central field. It extends
to an exact functor on all right modules
commuting with direct limits. It therefore
commutes with the following operations on
a graded module carrying a commuting action
of a scalar section ring over that field, or
over a subfield.
\begin{enumerate}
\item homogeneous localization, passage to a
fixed degree on charts, and passage to stalks,
\item tensor with a fixed coherent scalar sheaf,
and cohomology of a finite affine chart complex,
\item sections near a closed subset of a
Noetherian projective scheme.
\end{enumerate}
The scalar action maps after the extension of $J$
are the images under it of the original scalar
action maps.
\end{lemma}

\begin{proof}
\proofstep{The extension}
If $R$ is the source ring, the right module
$J(R)$ over the target ring has a left
$R$-action by applying $J$ to left multiplication.
Put $V\mapsto V\otimes_R J(R)$. It agrees with $J$
on finite free modules by the matrix description,
hence naturally on their summands. Directed limits
commute with this tensor product, by its
presentation by bilinear generators and relations.

\proofstep{Exactness}
Write a module $V$ as a directed limit of finitely
presented modules $V_i$: in a free presentation
keep a finite list of generators and finitely many
relations supported on them, ordered by enlarging
both lists; this gives $V$, since every relation
is a finite expression. Each $V_i$ is finite
projective by the splitting of the image of a
matrix in Section~\ref{sec:largelength}. For
$U\subseteq V$ let $U_i$ be the inverse image in
$V_i$; it is a directed union of finite projective
summands of $V_i$, by its finitely generated
submodules. Hence $U_i\otimes_RJ(R)\to
V_i\otimes_RJ(R)$ is injective. In the directed
limit the left side before tensoring is $U$, since
equality in a directed limit is detected at a
later index. Right exactness of tensor product
gives exactness.

\proofstep{Sheaf operations}
For sections on a chart use the directed limits of
graded pieces as in \eqref{eq:chartseveral};
further principal localization and stalks are
again directed limits. The local tensor with a
scalar sheaf commutes by associativity, the scalar
ring and $R$ acting on opposite sides, compatibly
on overlaps. Finite affine chart cohomology then
commutes by exactness. Sections on any open are
the equalizer for a finite affine cover refining
the charts by principal opens, which exists by
the Noetherian hypothesis, the intersections being
treated by the same finite refinements. For~(c)
take the direct limit over open neighborhoods.
\end{proof}

For an exact functor defined only on a smaller
source category the extension in this lemma is not
automatic. We use it after realizing the objects
in a single $\mathcal A$, with the subsequent
scaling functors defined on that family; in
particular the scale-one functor $J$ of
\eqref{eq:latsimilar} can be used this way when
the $T_e$ are defined on the whole family. These
extensions of a fixed exact functor are distinct
from limits of different objects indexed by $e$.

\subsection{The generic sheaf}\label{c15:sheaf}

\sectionopening{In this subsection, we fix the
generic sheaf $\mathcal F$ and prove finiteness,
vanishing and flatness for its section modules
(Proposition~\ref{prop:latfinitepieces}), using
Subsections~\ref{c15:countable}
and~\ref{c15:scalar}.}

Let $\kappa=k(B')$ be the parameter function
field, $Y=X\times_{B'}\operatorname{Spec}\kappa$,
$\beta:Y\to X$ and $Z'=\beta^{-1}Z$ as in
Theorem~\ref{thm:latrecover}, with $\Gamma$ and
$\mathcal L_g$ as in \eqref{eq:latadjoint}. Fix one
tuple of roots in \eqref{eq:latarc}, giving an
embedding $\kappa\hookrightarrow K=k((t))$. Assume
that the coefficient ring $R$ has a central
$K$-action. Let $\mathcal F$ be a quasi-coherent
$\cO_Y$-module with a commuting right $R$-action
whose $\kappa$-action is the one through $K$, and
require:
\begin{enumerate}
\item the fixed bounds \eqref{eq:twisteddepth}
with respect to the embedding on $Y$;
\item $H^0(Y,\mathcal F(n))$ is finite projective
over $R$ for all $n\gg0$.
\end{enumerate}
The projections are imposed in
Subsection~\ref{c15:markings}.
For $g\in\Gamma$ write
$\mathcal F_g=\mathcal F\otimes\beta^*\mathcal L_g$.
For a coherent test $\mathcal V$ on $X$ supported
on $Z$ put
\[
    C_g(\mathcal V)=H^0(Y,\mathcal F_g\otimes\beta^*\mathcal V),
      \qquad W_g=\Gamma_{\rm near}(Z',\mathcal F_g).
\]

\begin{proposition}\label{prop:latfinitepieces}
The modules $C_g(\mathcal V)$ and $W_g$ are
finite projectives over $R$. For each fixed
$\mathcal V,g$ we have
\begin{equation}\label{eq:latgood}
     H^i(Y,\mathcal F_g(n)\otimes\beta^*\mathcal V)=0
                    \qquad(i>0,\ n\gg0)
\end{equation}
with threshold uniform for fixed depth bounds.
The sheaf $\mathcal F$ is flat along $Z'$.
\end{proposition}
\begin{proof}
\proofstep{Flatness}
By Lemma~\ref{lem:changebound} the positive and
negative cohomology bounds hold for any fixed line
twist, so the splitting \eqref{eq:latsplitmaps}
makes $\mathcal F$ locally a summand of a free
sheaf along $Z'$; this proves flatness. Pullback
by $\beta$ is flat by localization. Hence a finite
partial resolution of a supported test by negative
embedding twists on $X$, exact except possibly at
the last term, remains exact to the same extent
after pullback and tensoring with $\mathcal F_g$;
off the test support use local split exactness.
Such partial resolutions exist to any depth by
repeated generation after twists.

\proofstep{High twists}
Take more terms than the affine chart width plus
three. At high twists each of the fixed terms is
acyclic in positive degrees, so the positive
cohomology of the successive images shifts through
the exact sequences beyond that width; this gives
\eqref{eq:latgood}. The same argument shows that
the high sections of the test are the cokernel of
the map on sections of the first two twisted
terms. To see that these terms have finite
projective sections, resolve $\beta^*\mathcal L_g$
by finite sums of embedding twists to this finite
depth; the resolution is locally split up to the
required term, the sheaf being invertible. So the
high sections of $\mathcal F_g$ are cokernels of
maps between finite projectives, by hypothesis~(2),
and these cokernels are finite projective by
Section~\ref{sec:largelength}.

\proofstep{Smaller twists}
For one smaller twist, choose generating sections
$y_i$ of a large positive power of the embedding
line. By division and gluing, a section $u$ is
the same as a tuple $(u_i)$ with $y_iu_j=y_ju_i$,
via $u_i=y_iu$; this is a kernel on the high
sections in the two shifted degrees. Hence
$C_g(\mathcal V)$ is finite projective at the
original twist too.

\proofstep{The module $W_g$}
In particular the modules $H_n$ of
Theorem~\ref{thm:latrecover} for $\mathcal F_g$
are finite projective, taking
$\mathcal V=\cO_X/\mathcal I^n$. The proof of
Proposition~\ref{prop:latbundleformal} identifies
$W_g$ with the compatible families and gives a
detecting term $H_N$. By the first step of the
proof of Lemma~\ref{lem:latlimit}, the image of
$W_g$ in $H_N$ is
\[
                     \bigcap_{l\ge N}
                        \operatorname{im}(H_l\to H_N),
\]
which is finite projective.
\end{proof}

All natural maps between these modules are
morphisms of the coefficient category, by full
faithfulness on finite projectives. An exact
$K$-linear functor of finite scale on this
category gives the corresponding constructions for
the image sheaf by Lemma~\ref{lem:latextend}, and
the depth bounds persist. On $Y$ the scalar
structure in the lemma is through the embedding
$\kappa\to K$.

\subsection{Evaluation on the graph}\label{c15:graph}

\sectionopening{In this subsection, we map the
generic fibre over $K$ to the graph $T$, define the
corner module $M$ and the modules $C(D_1)$ by
\eqref{eq:latspread}, and prove saturation
(Lemma~\ref{lem:latspread}) and flatness
(Lemma~\ref{lem:latjet}).}

Take $T$ and $f:T\to X$ as in
Corollary~\ref{cor:rootdiscard}. Let $h_X$ be the
embedding degree on $X$, so that $h$ denotes the
integer used for the graph. Write $\iota$ for
inclusion of gradings, $\mathcal M_b$ for the
lines on $T$, and $\delta_T$ for the retraction of
the grading described before that corollary,
\[
       \delta_T(g,\mathbf e,r)=g+rLh\,h_X ,
\]
which sends the degrees $l_i$ of
\eqref{eq:rootweight} on the ordered factors to
the degrees of $p_i$ there.

The commuting $K$-action gives a quasi-coherent
sheaf $\mathcal F^K$ on
$Y_K=Y\times_\kappa\operatorname{Spec}K$
with affine direct image $\mathcal F$ on $Y$:
on $\operatorname{Spec}D\subset Y$ the module
already has a $D\otimes_\kappa K$-action,
compatible with localization in $D$. This is
restriction of scalars on direct image, not a
second tensor product with $K$.

There is a morphism $\psi$ over $X$ to $T$ from the
inverse image in $Y_K$ of a neighborhood of $Z'$
in $Y$, given by the ordered roots
$[1:\lambda_i]$ of the chosen tuple and the
projective coordinates $[x_1:\cdots:x_{n_*}]$ of
the graph: the elementary symmetric functions give
the base parameters by \eqref{eq:latarc}, and the
$x_i$ are sections of $\cO_Y(Lh)$ regular near
$Z'$ by \eqref{eq:nearH}, without common zero
there by Proposition~\ref{prop:fixedcoords}. We
use the identifications
\begin{equation}\label{eq:latevaluate}
  \psi^*\mathcal M_b\simeq(\beta^*\mathcal L_{\delta_T b})_K,
    \qquad
  u_i\mapsto p_i,\quad v_i\mapsto\lambda_i p_i,
                 \qquad Y_j\mapsto x_j .
\end{equation}
The $p_i$ are units in local trivializations on the
whole generic fibre, and their product in each
block is the leading section $b_j$, so these
identifications respect the product isomorphisms
of lines, also for inverse twists.

For a patch $D_1$ of ideal $\mathcal J$ put
\begin{equation}\label{eq:latspread}
       M_b=W_{\delta_T b},\qquad
       C(D_1)_b=C_{\delta_T b}(\cO_{D_1}),
           \qquad j_{D_1}:M\longrightarrow C(D_1)
\end{equation}
with $j_{D_1}$ the restriction. Pullback by $\psi$
defines actions of the full section ring $A_T$ on
these modules and makes the maps graded module
maps; for $M$ use the direct limit over
neighborhoods in $Y$ of sections on their inverse
images in $Y_K$, while for $C(D_1)$ the whole
scheme $D'_{1,K}$ is in the domain. Every
multiplication commutes with the right action, so
it is a morphism of the coefficient category.

\begin{lemma}\label{lem:latspread}
The module $M$ is saturated along
$f^{-1}(\mathcal T)$, and $C(D_1)$ is saturated
on $T$. Both are annihilated by the graph
equations. Every nonzero multihomogeneous
polynomial in the parameter blocks over $k$
acts invertibly into its twist on both, as
does $u_i$, with $u_i^{-1}v_i=\lambda_i$.
The sheaf associated to $C(D_1)$ is
\[
  (\psi|_{D'_{1,K}})_*
                 (\mathcal F^K|_{D'_{1,K}}).
\]
It is killed by $f^*\mathcal J$ and its
cohomology in twist $b$ is
\begin{equation}\label{eq:latspreadH}
        H^i(Y,\mathcal F_{\delta_T b}\otimes
                                      \beta^*\cO_{D_1}).
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{Saturation of $M$}
Take a covering list as in the definition
preceding \eqref{eq:retractframe}. Its common zero
set maps to a closed subset of $X$ disjoint from
$\mathcal T$, since $T$ is closed in a product of
$X$ with projective spaces. For closedness of the
image, pass to one projective space by Segre and
work over an affine chart of $X$: a homogeneous
quotient defining the closed set has empty
projective fibre exactly when its fibre vanishes
in some positive degree, by checking nilpotence of
each coordinate on that fibre, and vanishing of a
given degree is an open condition by finite
generation and Nakayama's lemma. Hence on a
neighborhood of $Z'$ in $Y$ the pulled-back
sections cover the whole inverse image in $Y_K$.
Representatives of the finitely many numerators
and their compatibility relations hold after a
further common shrinking; divide there on the
nonvanishing opens and glue. Uniqueness holds by
the same cover. This proves saturation in the
direct limit.

\proofstep{Saturation of $C(D_1)$ and the parameters}
For $C(D_1)$ the gluing takes place on $D'_{1,K}$
itself. The graph equations vanish by
substitution. The assertions on the parameters
follow from \eqref{eq:latevaluate}, since every
nonzero polynomial as in the statement is a
nonzero scalar in $\kappa$ after trivializing by
the leading sections.

\proofstep{The associated sheaf}
The morphism $D'_{1,K}\to X$ is affine, being a
closed immersion followed by the base change of
$\operatorname{Spec}K\to B'$, which is affine, as
one checks on the standard opens. Its map to $T$
factors through the graph
$D'_{1,K}\to D'_{1,K}\times_X T$, closed since $T$
is separated over $X$, followed by an affine map.
So the direct image in the statement is
quasi-coherent, by restriction of scalars on
affine opens. Its sections in every twist give
\eqref{eq:latspread}, by trivializing the lines
and \eqref{eq:latevaluate}; hence it is the
associated sheaf, by the localization argument in
Lemma~\ref{lem:changebound}. The annihilation is
immediate. The affine cohomology formula
\cite[Lemma 30.2.4]{Stacks} for the maps to $T$
and to $Y$, with the affine tensor formula along
the closed subscheme, gives
\eqref{eq:latspreadH}.
\end{proof}

\begin{lemma}\label{lem:latjet}
At every $y\in T$ over $x\in\mathcal T$ the
stalk $\widetilde M_y$ is flat over $\cO_{X,x}$,
and $\widetilde j_{D_1}$ induces an isomorphism
there
\begin{equation}\label{eq:latjetreduction}
       \widetilde M\otimes f^*\cO_{D_1}
                        \longrightarrow \widetilde{C(D_1)}.
\end{equation}
In fact \eqref{eq:latjetreduction} is an
isomorphism everywhere.
\end{lemma}

\begin{proof}
\proofstep{Localization of $M$}
First invert the homogeneous embedding forms
of $X$ not vanishing at $x$. In fixed degree $b$
this gives on $M$
\[
 \varinjlim_{d(x)\ne0}
     W_{\delta_T b+(\deg d)h_X}
       \ \simeq\ (\mathcal F_{\delta_T b})_{x'},
                \qquad w\longmapsto w/d ,
\]
where $\deg d$ is the integer embedding degree,
transition is by further multiplication, and
$x'\in Z'$ corresponds to $x$. For surjectivity
use global sections in the numerator: a
coordinate $z$ of the embedding with $z(x)\ne0$
gives the affine chart on $Y$ of
Proposition~\ref{prop:genfield}, whose sections
are fractions by powers of $z$ by
Lemma~\ref{lem:changebound}; a germ may be further
divided by a function on that chart which is a
unit at $x'$. The chart algebra is generated over
$\kappa$ by the coordinate ratios, so by
Proposition~\ref{prop:genfield} its functions are
ratios of homogeneous embedding forms over $k$ of
equal degrees with denominator not vanishing at
$x$, by clearing denominators of the finitely many
coefficients; for a unit the numerator does not
vanish at $x$ either. Injectivity: a section near
$Z'$ with zero germ at $x'$ is zero at the generic
point, hence zero near $Z'$, as proved in
Proposition~\ref{prop:nearframe}.

\proofstep{Localization of $C(D_1)$}
For $C(D_1)$ localization gives the stalk of
$\mathcal F_{\delta_T b}\otimes\beta^*\cO_{D_1}$
by the same chart formula, now with injectivity by
clearing denominators on the affine chart: if a
numerator has zero germ, its expression on the
chart is killed by a chart function not vanishing
at $x'$; clear the denominator of this function as
above and multiply by a further power of $z$ to
kill the numerator globally. Under these
identifications the restriction is the quotient by
$\mathcal J_x$. The base ring is
$\cO_{X,x}=\cO_{Y,x'}$, over which the first module
is flat by Proposition~\ref{prop:latfinitepieces}.

\proofstep{Stalks on $T$}
Now invert homogeneous sections on $T$ not
vanishing at $y$ and take degree zero; this
computes the stalks. All homogeneous denominators
may be used, since one not vanishing at $y$ can be
multiplied into a high embedding degree by a
section of the complementary twist not vanishing
at $y$, by generation; then the usual embedding
formula for stalks applies. The two localizations
together invert the same denominators as the
latter alone, the base denominators already not
vanishing at $y$. The last step is a filtered
limit of the modules in the degrees just computed;
flatness over the base and the quotient
description survive, by exactness of directed
limits and commutation with tensor product.

\proofstep{The isomorphism everywhere}
Both sides of \eqref{eq:latjetreduction} are
supported over $Z$. On an affine open mapping to a
standard parameter chart, every nonzero polynomial
over $k$ in the affine parameters acts invertibly
on sections of both sides, by
Lemma~\ref{lem:latspread} after homogenization,
and the map commutes with these actions and their
inverses. So its kernel and cokernel are unchanged
by localization at these polynomials. Every
remaining prime lies over the generic parameter,
where the stalk assertion or vanishing off $Z$
applies.
\end{proof}

\subsection{Markings and finite means}\label{c15:markings}

\sectionopening{In this subsection, we add the
projections on marked tests, show that the
$C(D_1)$ are charts (Lemma~\ref{lem:latmarked}),
take finite means, and construct the large corner
$M^+$ (Theorem~\ref{thm:latcorner}) from
Sections~\ref{sec:latframe}--\ref{sec:latrecover}.}

A marked test is a coherent sheaf $\mathcal V$
supported in $Z$ with a sheet on its support,
possibly obtained by restriction. The additional
data on $\mathcal F$ are Boolean projections on
$C_0(\mathcal V)$ for each such test,
\begin{equation}\label{eq:latcolour}
      P_{\mathcal V}(A),\qquad A\in\mathcal E,
       \qquad
      \operatorname{rk}P_{\mathcal V}(A)
                   \le c(\mathcal V)\,\mu(A),
\end{equation}
with finite constants $c(\mathcal V)$. Require that
a morphism of tests intertwine the projections
with translation by $\eta$ if on the common support
the target markings are $\eta$ times the source
markings. For the arguments below it suffices to
require this for restrictions, fixed-support maps,
and inclusions and quotients with restricted
markings. On $C_g(\mathcal V)$ use the projections
of the test $\mathcal V\otimes\mathcal L_g$ with
the same markings; these commute with all
multiplications from $X$. Changing a sheet by a
single translation uses the identity map on the
test. No projections on $W_g$ are assumed.

\begin{lemma}\label{lem:latmarked}
Under \eqref{eq:latcolour}, $C(D_1)$ with
its projections is a chart in the sense of
Section~\ref{sec:latatlas}. Every restriction
of patches in Theorem~\ref{thm:latrecover}
is a map of charts.
\end{lemma}
\begin{proof}
It remains to check commutation with the
multiplications in \eqref{eq:latevaluate}.
For $u_i,v_i$ use the assertion on base maps and
the central action of $K$. For $x_j$ take finitely
many expressions as fractions of embedding forms
with denominators covering $\mathcal T$: at each
such point the rational section lies in the local
ring after a local trivialization by a coordinate
power, by Proposition~\ref{prop:genfield}; use
quasi-compactness in the Noetherian topology.
After multiplication by each denominator the
commutation holds by the base case, and the
denominators cover $D_1'$, so separation gives it.
This proves commutation with the smaller section
ring of Section~\ref{sec:rootspace}. Every section
of the full ring is a fraction from that ring on
each embedding chart; clear a power of the
coordinate on each chart and apply separation, or
use Lemma~\ref{c15:lem-fullring}. The assertion on
restrictions follows from the translation law.
\end{proof}

Take finitely many systems indexed by $\nu$, with
the same depth bounds and possibly different
tuples in \eqref{eq:latarc}, and exact $K$-linear
functors $U_\nu$ of scales $w_\nu\ge0$,
$\sum_\nu w_\nu=1$, into one realization, used on
whole coefficient categories as in
Lemma~\ref{lem:latextend}. Put
\[
    M^{\rm av}=\bigoplus_\nu U_\nu M^\nu,
    \qquad
    C^{\rm av}(D_1)=\bigoplus_\nu U_\nu C^\nu(D_1),
\]
degree by degree. The full section ring actions
and the projections use the same functors as the
objects. In direction $i$ let $\Lambda_i$ contain
all roots $\lambda_i^\nu$ in that direction for the
nonzero summands.

\begin{theorem}\label{thm:latcorner}
Under these hypotheses and those of
Theorem~\ref{thm:latproduct}, take $T_e$ as
in Section~\ref{sec:latatlas} and set
\[
       M^+=\Theta(M^{\rm av}),\qquad
       C^+(D_1)=\Theta(C^{\rm av}(D_1)).
\]
These modules carry actions of $B$ and the
induced maps to $C^+(D_1)$ are $B$-linear.
They satisfy \eqref{eq:rootcondition} with
the sets $\Lambda_i$, and every nonzero
multihomogeneous parameter polynomial over $k$
acts invertibly into its twist. The module
$M^+$ satisfies the module hypotheses of
Corollary~\ref{cor:rootdiscard} with fixed
bounds, independently of the finite system
and the weights. Its associated sheaf is flat
over $X$ at all points over $\mathcal T$.
Moreover
\begin{equation}\label{eq:latcornerreduce}
  \widetilde{M^+}\otimes f^*\cO_{D_1}
                \ \xrightarrow{\ \sim\ }\ \widetilde{C^+(D_1)}
\end{equation}
as sheaves with the action of the pulled-back
word algebra. On the right the marked operator
$\Psi_c(\phi_A)$ acts by the image under
$\Theta$ of the mean projection.
\end{theorem}

\begin{proof}
\proofstep{Actions}
The constructions and restriction maps of
Lemma~\ref{lem:latspread} pass to each finite mean
by exactness; in particular saturation is
exactness of finite diagrams. The mean projections
satisfy \eqref{eq:latcolour} with the weighted sum
of the constants, so they give charts by
Lemma~\ref{lem:latmarked}. For the maps from
$M^{\rm av}$, Theorem~\ref{thm:latrecover}, applied
with the line twist in each degree and the
composite functors $T_e U_\nu$, gives
\eqref{eq:latatlas}. Hence the $B$-actions and the
compatibility, including the projection formula on
charts, follow from Theorem~\ref{thm:latatlas} and
Proposition~\ref{prop:latchartaction}.

\proofstep{Polynomial and root conditions}
These hold before $\Theta$ by
Lemma~\ref{lem:latspread}, with the product over
$\Lambda_i$ for the mean. They survive $\Theta$,
since multiplication by a section acts componentwise on
the kernel presentation and the functors are
$K$-linear; the same applies to the graph ideal.
Saturation and finite lengths in each degree
follow from Proposition~\ref{prop:latframebounds}.
This also gives \eqref{eq:polesaturation} on the
ray: a global section in the chart equalizer is a
fraction in the ray degrees on each chart; clear
powers on all pairwise overlaps as in
Lemma~\ref{c15:lem-saturated}; the resulting powers
cover $T$, hence the prescribed subset, and the
saturation equations give a unique element.

\proofstep{The geometric requirement}
On the degrees of the embedding of $X$,
$J(M^{\rm av})$ of \eqref{eq:latsimilar} is the
module of sections near $Z'$ of the finite sum of
the sheaves $JU_\nu\mathcal F^\nu$, by
Lemma~\ref{lem:latextend} on each summand. The sum
is a sheaf on $Y$ with the bounds
\eqref{eq:twisteddepth}; the $\kappa$-action on
each summand is the one through its own embedding
in $K$, and no common extension of one
$\kappa$-action to the central $K$ of the sum is
needed. So Proposition~\ref{prop:nearframe}
applies, and the maps \eqref{eq:latsimilar} on
these degrees are \eqref{eq:retractframe}, with the
fixed multipliers $s_i$ and equal shifts.

\proofstep{Flatness and \eqref{eq:latcornerreduce}}
The conclusions of Lemma~\ref{lem:latjet} pass to
$J(M^{\rm av})$ and the corresponding charts by
Lemma~\ref{lem:latextend}. For flatness, tensor an
injection of $\cO_{X,x}$-modules with the original
stalk; this gives an injection of right modules,
which the extended functor preserves, commuting
with the scalar tensor product. On
$\{f^*s_i\ne0\}$ the maps \eqref{eq:latsimilar}
identify the desired restriction map with this one
up to the same line twist on both sides, by
naturality. This gives flatness at the required
points, and \eqref{eq:latcornerreduce} everywhere,
since these opens cover $f^{-1}Z$ and both sides
vanish outside it. The map is the factorization of
a $B$-linear map through the quotient by the
central ideal, so its inverse also respects the
algebra action.
\end{proof}

This verifies condition~(3) of
Theorem~\ref{thm:latuncut} for a corner built from
such data. Condition~(1) also requires uniform
lengths before the cut, beyond degreewise
finiteness; these and the difference of the two
pairings are obtained in the next section from an
explicit numerical hypothesis.

\section{Euler characteristics of the large corner}
\label{sec:latrankformula}

\sectionopening{In this section, we compute the large-corner pairing from
ordinary sections of the sheaves of Section~\ref{sec:latspread}
(Theorem~\ref{thm:latrankformula}). Two uniformity questions arise: the
test grows with the Frobenius degree, while the twist at which its Euler
characteristic is evaluated must be fixed; and the bounds on the interval of
degrees must be chosen before the size of the grid. Both are settled by
fixed finite lists of twists (Subsections~\ref{c16:char}--\ref{c16:ranks}).
Subsection~\ref{c16:fibrehyp} states the fibre hypothesis used in
Sections~\ref{sec:latfinitejet} and~\ref{sec:latassemble}.}

\subsection{An additive characteristic}
\label{c16:char}

\sectionopening{In this subsection, we attach to a marked test an additive
Euler characteristic $\chi_A$ (Lemma~\ref{lem:latcoloureuler}); it is used
in Subsection~\ref{c16:ranks} and in Corollary~\ref{cor:latrankuniform}.}

Suppose for now that the projections exist with the naturality
\eqref{eq:latcolour}, and omit the density bound. For a fixed marked test
put
\[
        r_{\mathcal V,A}(j)
          =\operatorname{rk}\big(P_{\mathcal V(j)}(A)
                                   \text{ on }C_0(\mathcal V(j))\big),
\]
where $(j)$ is the twist by the embedding line $\mathcal H$ on $X$. Then
$r_{\mathcal V,A}(j)<\infty$ by Proposition~\ref{prop:latfinitepieces}.
Fix $l$ generating sections of $\mathcal H$.

\begin{lemma}\label{lem:latcoloureuler}
There is a unique $P\in\mathbf R[j]$ with $\deg P<l$ and
$P(j)=r_{\mathcal V,A}(j)$ for $j\gg0$. Put
\[
                 \chi_A(\mathcal V)=P(0).
\]
Then $\chi_A(\mathcal V(j))=P(j)$ for all $j\in\mathbf Z$. The $\chi_A$
are additive on exact sequences with restricted markings, and changing
the markings by $\eta$ replaces $A$ by $\eta^{-1}A$. If
\[
   H^i(Y,\mathcal F\otimes\beta^*\mathcal V(j))=0
                              \quad(i>0,\ j\ge n),
\]
then $r_{\mathcal V,A}(j)=\chi_A(\mathcal V(j))$ for all $j\ge n$.
\end{lemma}

\begin{proof}
\proofstep{The recurrence}
Tensor the Koszul complex of the generating list with $\mathcal V(j+l)$;
its terms lie in the twists $j,\dots,j+l$. It is locally split exact (by
a unit section), hence stays exact after pullback and $\otimes\mathcal F$.
Let $n$ be as in the assertion; such $n$ exists by \eqref{eq:latgood}.
For $j\ge n$ the complex is exact on sections: from the left, each
successive image has vanishing positive cohomology by the long exact
sequence, so the sections surject onto the next image. By naturality this
complex of sections is the direct sum of the image and complementary
complexes of the projections. Hence
\[
         \sum_{a=0}^l(-1)^a\binom la
                   r_{\mathcal V,A}(j+a)=0
                                \qquad(j\ge n).
\]

\proofstep{The polynomial}
Let $P$, $\deg P<l$, interpolate $r_{\mathcal V,A}$ at the first $l$
consecutive values $j\ge n$. Forward differences lower the degree, so $P$
satisfies the same recurrence and $P(j)=r_{\mathcal V,A}(j)$ for all
$j\ge n$. Uniqueness follows from agreement on an infinite set. This also
gives compatibility with twisting and independence of the generating
list.

\proofstep{Additivity}
For an exact sequence of marked tests, pullback and $\otimes\mathcal F$
preserve exactness, by flatness along $Z'$ and vanishing of the tests
elsewhere. For $j\gg0$ the sequences of sections and of images are exact
by \eqref{eq:latgood}, and equality of polynomials gives additivity at
$j=0$. The translation rule follows from the identity map.
\end{proof}

If the marked test carries an integral support marking $Y_1$ as in
Section~\ref{sec:latcoherent}, we use the sheet induced by $Y_1$, write
$S=(Y_1,\mathcal V)$ and $\chi_A(S)$. Restriction to an integral closed
subset, with the corresponding change of marking, gives exactly the
transport rule of Proposition~\ref{prop:latcyclic}.

\subsection{Uniform vanishing from factorizations}
\label{c16:uniform}

\sectionopening{In this subsection, we separate the vanishing on the fibre
from that on the limiting chart by a general Koszul argument
(Lemma~\ref{lem:latkoszul}), and deduce the uniform vanishing
\eqref{eq:latuniformH}, \eqref{eq:latuniformchart}
(Proposition~\ref{prop:latuniformH}) used in Subsection~\ref{c16:ranks}.}

\begin{lemma}\label{lem:latkoszul}
Let a separated scheme admit a fixed finite affine cover, let
$\mathcal D$ be an invertible sheaf, $a_0\ge1$, and
$s_1,\dots,s_m\in\Gamma(\mathcal D^{2a_0})$. Let $\mathcal G$ run through
a family of quasi-coherent sheaves with
$\operatorname{supp}\mathcal G\subseteq\bigcup_v\{s_v\ne0\}$. If for all
members $\mathcal G$ of the family
\[
 H^i(\mathcal G\otimes\mathcal D^{j-2a_0})
  \xrightarrow{s_v} H^i(\mathcal G\otimes\mathcal D^j)
  \ \text{ is zero}\qquad(i>0,\ j\ge t,\ 1\le v\le m),
\]
then there is $t_0$, independent of $\mathcal G$, with
$H^i(\mathcal G\otimes\mathcal D^j)=0$ for $i>0$, $j\ge t_0$.
\end{lemma}
\begin{proof}
In degrees above the length of the \v{C}ech complex of the fixed cover
the cohomology vanishes by \cite[Lemma 30.2.6]{Stacks}; we descend on
$i$. Suppose $H^{i'}(\mathcal G\otimes\mathcal D^j)=0$ for $i'>i$,
$j\ge t'$, and let $j\ge\max(t,t'+2ma_0)$. The Koszul complex on the
$s_v$ tensored with $\mathcal G\otimes\mathcal D^j$ is exact, since at
each stalk some $s_v$ is a unit or the stalk is zero. Its last arrow onto
$\mathcal G\otimes\mathcal D^j$ is surjective on $H^i$: its kernel has
vanishing $H^{i+1}$ by successive injections into higher cohomology of
the preceding kernels, using the bounds in the twists $j-2ba_0$,
$1\le b\le m$. For $i>0$ this surjection is zero by hypothesis, so
$H^i(\mathcal G\otimes\mathcal D^j)=0$.
\end{proof}

Write $a=a_0h_X$ in Theorem~\ref{thm:latframes}
and take
\[
          N_e=N_{e,0}=((F_e)_*\cO_X)^\vee,
               \qquad r_e=Q^D,\qquad Q=p^e .
\]

\begin{proposition}\label{prop:latuniformH}
For each fixed test $\mathcal V$ we have
\begin{equation}\label{eq:latuniformH}
     H^i(Y,\mathcal F\otimes
             \beta^*(\mathcal V(j)\otimes N_e))=0
                         \qquad(i>0,\ j\gg0),
\end{equation}
uniformly in $e$ and the sheaves of the fixed
depth bounds. For any fixed patch $D_1$ and
the systems of Theorem~\ref{thm:latcorner}
we also have
\begin{equation}\label{eq:latuniformchart}
     H^i(T,\widetilde{C^+(D_1)}\otimes
                        f^*\mathcal H^j)=0
                        \qquad(i>0,\ j\gg0)
\end{equation}
uniformly in those systems.
\end{proposition}
\begin{proof}
\proofstep{Proof of \eqref{eq:latuniformH}}
Apply Lemma~\ref{lem:latkoszul} with $\mathcal D=\beta^*\mathcal H$ and
the pulled-back $s_v$. By the dual of \eqref{eq:latframes}, multiplication
by $s_v$ on each sheaf of the lemma factors through
\[
         (\mathcal F\otimes
                       \beta^*\mathcal V(j-a_0))^{\oplus r_e},
\]
hence is zero on $H^i$, $i>0$, for $j\gg0$ by \eqref{eq:latgood}.

\proofstep{Proof of \eqref{eq:latuniformchart}}
Apply Lemma~\ref{lem:latkoszul} with $\mathcal D=f^*\mathcal H$ on $T$.
By \eqref{eq:latspreadH} and \eqref{eq:latgood} the original charts have
vanishing higher cohomology in these twists for $j\gg0$, and this
persists under the means and the fixed functor $J$ by
Lemma~\ref{lem:latextend}. By \eqref{eq:latsimilar} multiplication by
each $f^*s_v$ on the limiting chart factors through this sheaf in twist
$j-a_0$, and the support lies in $f^{-1}Z$. Neither ampleness of
$f^*\mathcal H$ on $T$ nor commutation of the varying Frobenius limit with
cohomology is used.
\end{proof}

\subsection{Computing the ranks}
\label{c16:ranks}

\sectionopening{In this subsection, we prove the rank formula
\eqref{eq:latrankformula} for the pairing
(Theorem~\ref{thm:latrankformula}), using
Lemma~\ref{lem:latcoloureuler} and Proposition~\ref{prop:latuniformH}.}

We use the finite means of Section~\ref{sec:latspread}; $\chi^\nu_A$
denotes the corresponding additive characteristic before the functors
are applied, with $A$ in the Boolean algebra and $\nu$ one of the chosen
arcs.

\begin{theorem}\label{thm:latrankformula}
Under the hypotheses of Theorem~\ref{thm:latcorner}
all pairs of $M^+$ with supported coherent tests
are finite for \eqref{eq:latpairing}. For any
symbol $S$ there one has
\begin{equation}\label{eq:latrankformula}
    q(M^+;S,A)
       =\lim_{\mathcal U}
               \frac{1}{r_e}\sum_\nu w_\nu
                              \chi_A^\nu(S\otimes N_e).
\end{equation}
The expressions in the limit are bounded
for each fixed test and finite system.
\end{theorem}

\begin{proof}
\proofstep{Cyclic tests in large twists}
Let $S_j=(D_1,\cO_{D_1}(j))$, $D_1$ integral and reduced, with the
corresponding sheet. For $j\gg0$, \eqref{eq:latread},
\eqref{eq:latcornerreduce} and \eqref{eq:latuniformchart} identify the
only possibly nonzero cohomology, modulo length zero, with the
degree-zero sections of the twisted limiting chart; here the chart
reduction commutes with $\otimes f^*\mathcal H^j$. By saturation on $T$
these sections are the degree $\iota(jh_X)$ term of $C^+(D_1)$, of
finite length. The operators are projections by
Theorem~\ref{thm:latcorner}, so Lemma~\ref{lem:latrank} gives $q$ as the
rank of the projection on this object. Ranks in the quotient agree with
ordinary ranks on this object, since length passes to the quotient.

\proofstep{The kernel}
Put $\mathcal V=\cO_{D_1}(j)$ and work on one summand, before the mean or
scaling. In degree $\iota(jh_X)$ the equations \eqref{eq:latframekernel}
with $g=0$ have kernel naturally
\begin{equation}\label{eq:latkerneltest}
    C^\nu_0(\mathcal V\otimes N_e)
       \lhook\joinrel\longrightarrow
         C^\nu_0(\mathcal V(a_0))^{\oplus m r_e},
\end{equation}
where $m$ is the number of trivializations $(U_i,V_i)$ in
\eqref{eq:latframes}. The injection evaluates a functional on the columns
of all the $V_i$, after tensoring with the test and the coefficient sheaf.
On $\{s_i\ne0\}$ a functional is determined by its $i$-th row, every row
occurs (use $U_i/s_i$), and its other rows are those determined by
\eqref{eq:latframekernel}; so \eqref{eq:latkerneltest} is a kernel of
sheaves there. These opens cover the support, outside which the sheaves
vanish, and taking sections preserves kernels. This proves
\eqref{eq:latkerneltest}; the equations agree with those on the spread
chart since the multipliers are pulled back from $X$.

\proofstep{The rank}
The maps in \eqref{eq:latkerneltest} are induced by morphisms of marked
tests, so by naturality the projection on the kernel is
$P^\nu_{\mathcal V\otimes N_e}(A)$. The exact mean functors and $T_e$,
applied to the finite matrix describing the kernel and its endomorphism,
preserve the equations and the images. Hence the rank in the $e$-th
kernel is
\[
         \frac1{r_e}\sum_\nu w_\nu
              \operatorname{rk}P^\nu_{\mathcal V\otimes N_e}(A)
       \ \le\ m\sum_\nu w_\nu\,
                         \ell(C^\nu_0(\mathcal V(a_0))).
\]
By \eqref{eq:latuniformH} and Lemma~\ref{lem:latcoloureuler} there is
$j_0$, independent of $e$, with
$\operatorname{rk}P^\nu_{\mathcal V\otimes N_e}(A)
=\chi_A^\nu(\mathcal V\otimes N_e)$ for $j\ge j_0$.
Lemma~\ref{lem:boundeddiagrams} gives the limiting rank. This proves
\eqref{eq:latrankformula} and the boundedness for $j\ge j_0$.

\proofstep{All tests}
The exact Koszul sequence of the generating list in the twists
$j,\dots,j+l$ shows that finiteness for the last $l$ pairs implies
finiteness for the first (start at the right and use the short exact
sequences of successive kernels and Theorem~\ref{thm:latpairing}), and
that the alternating sum of the pairings vanishes. By
Lemma~\ref{lem:latcoloureuler} each expression on the right of
\eqref{eq:latrankformula} before the limit satisfies the same recurrence.
Descending in $j$ gives finiteness, boundedness and
\eqref{eq:latrankformula} in all twists. Finally use the finite
filtrations and the maps from sums of inverse twists on integral supports
in the proof of Proposition~\ref{prop:latcyclic}: in each short exact
sequence finiteness passes from two terms to the third, $\otimes N_e$ is
exact along the supports, and the transport rules agree. All sums and
differences for a given test are finite, with indices independent of $e$.
\end{proof}

\subsection{The fibre hypothesis}
\label{c16:fibrehyp}

\sectionopening{In this subsection, we state the fibre hypothesis, which
concerns only reduced integral cyclic tests, and show that it gives the
uniform bounds and the difference of pairings required in
Theorem~\ref{thm:latuncut} (Corollary~\ref{cor:latrankuniform}). It is
assumed in Sections~\ref{sec:latfinitejet} and~\ref{sec:latassemble}, and
studied from Section~\ref{sec:lattorsion} on.}

In the two numerical candidates \eqref{eq:latcandidate} fix the data of
the common term once and for all; $\mathcal H_0$ denotes the line used in
that term if it differs from the embedding line. The choice $0$ means
omission of the correction; for the other choice fix $E\in\mathcal E$.

\begin{quote}
\emph{Fibre hypothesis.}
For every finite grid of the given arcs and
each of the two choices there are sheaves as
in Section~\ref{sec:latspread}, with common
depth bounds independent of the grid, $E$
and the choice. For each grid and choice
the sheaves are realized in a common coefficient
family to which the indicated means and
enlargements apply. There are projections
with the naturality of \eqref{eq:latcolour}.
For every integral $Y_1\subseteq Z$, every
$A\in\mathcal E$ and all sufficiently large
integers $j$, require the rank of the projection
on $C_0(\cO_{Y_1}(j))$ with its prescribed
marking to equal the corresponding value of
\eqref{eq:latcandidate} for the arc and
$S_j=(Y_1,\cO_{Y_1}(j))$.
\end{quote}
No uniformity of this last threshold is required. The hypothesis also
makes sense for a family of arcs as in \eqref{eq:latarc} containing
rectangular grids with all prescribed lower bounds on their side lengths
simultaneously, the root in direction $i$ depending only on the index in
direction $i$; we then impose it only on that family, with the same order
in which the constants are chosen for the common data. The coefficient
families used on the grids must allow the same linear symbol data of
\eqref{eq:latletters} for the outer construction; for the realizations
below this is proved in Section~\ref{sec:latclose}.

\begin{corollary}\label{cor:latrankuniform}
Under the fibre hypothesis the following hold.
\begin{enumerate}
\item The projections satisfy \eqref{eq:latcolour} with constants, for
each fixed marked test, uniform in the grid, arc, $E$ and choice. For
each fixed $g$ the lengths of $W_g$ are bounded uniformly. Hence the
lengths of $M^+$ are bounded uniformly in every fixed finite interval of
degrees.
\item For any means in the two choices, with the same trivializations
\eqref{eq:latframes} and limiting filter, the conclusion of the fourth
condition of Theorem~\ref{thm:latuncut} holds on all projected symbols.
\end{enumerate}
\end{corollary}

\begin{proof}
\proofstep{The identity \eqref{eq:latfibreidentity}}
At fixed integral support the two candidates are additive in the sheaf
and satisfy the transport rule, by \eqref{eq:latvalues} and the Tor
sequences; by the Koszul argument of Lemma~\ref{lem:latcoloureuler} they
are polynomial in the twist. That lemma and equality for $j\gg0$ give,
for each fixed $A$,
\begin{equation}\label{eq:latfibreidentity}
  \chi^\nu_A(S)=
      \mu(A)B_\nu(\mathcal V)
        +\epsilon D_\nu(S,A;E),\qquad \epsilon=0,1 ,
\end{equation}
first on the cyclic tests in all twists and then for all symbols by the
finite filtrations above.

\proofstep{A bound for a fixed test}
Hence for each fixed marked test, uniformly,
\[
                   |\chi_A^\nu(\mathcal V)|
                              \le c_1(\mathcal V)\,\mu(A).
\]
For an integral support marking this is the bound after
\eqref{eq:latcandidate}. In general filter the support by successive
multiplication by the ideals of its reduced irreducible components. Each
restricted sheet on an integral component differs from its prescribed
marking by a single translation, as is seen at its generic point and then
by specialization. Sum the bounds, using invariance of $\mu$.

\proofstep{Uniform density}
Fix $j>0$ such that \eqref{eq:latgood} holds in all twists $\ge j$,
uniformly by the common depth data. Multiplication by the $j$-th powers
of the generating sections gives
$C_0(\mathcal V)\hookrightarrow C_0(\mathcal V(j))^{\oplus l}$ (check on
the covering opens) and intertwines the projections. By
Lemma~\ref{lem:latcoloureuler} their ranks are therefore at most
$l\,c_1(\mathcal V(j))\mu(A)$. This is the uniform density, also after
fixed twists by the other lines.

\proofstep{The modules $W_g$}
Let $N$ be the order of Proposition~\ref{prop:latbundleformal} for
$\mathcal F_g$, uniform as explained after that proposition. Then $W_g$
injects into the sections at order $N$, and these inject into a fixed
finite sum of the $C_g(\cO_{D_i})$ by the finite patch argument of
Theorem~\ref{thm:latrecover}. The bound just proved, with $A=\Omega$ on
these tests, bounds the lengths of $W_g$ uniformly. This passes to means,
the weights summing to one, and to the required interval for $\Theta$ by
\eqref{eq:latframebounds}.

\proofstep{The difference of pairings}
Apply \eqref{eq:latrankformula} to both choices, with
\eqref{eq:latfibreidentity} on $S\otimes N_e$. For each $e$ the common
term is independent of the arc and cancels, both sets of weights having
sum one; the difference before the limit is $M_{E,N_e}(S,A)$ by
\eqref{eq:latvalues}. For $\Pi S$ in place of $S$ it equals
$M_{E,\cO_X}(\Pi S,A)$ for every $e$ by Lemma~\ref{lem:latpure}. Pass to
the limit.
\end{proof}

Thus the ranks in the fibre hypothesis suffice even when the twists
needed to recognize them depend on the individual arcs; the uniform
ingredients are the positive and negative cohomological bounds. The
hypothesis itself does not follow from specialization.

\section{Uniform finite restrictions at one closed point}
\label{sec:latfinitejet}

\sectionopening{In this section, we construct the finite diagrams for
Theorem~\ref{thm:linked} (Proposition~\ref{prop:latjetdiagram}) under the
fibre hypothesis of Subsection~\ref{c16:fibrehyp}; they are used in
Sections~\ref{sec:latedge} and~\ref{sec:latassemble}. All orders in this
section are chosen before the grid. A first order $m$ detects near
sections by their jets at one point (Lemma~\ref{lem:latpointjet}); a
higher order $l$ recognizes which jets occur by finitely many linear
comparisons on patches (Lemma~\ref{lem:latjetimage}).}

Fix a nonempty finite list of grading degrees $b$ on $T$. Choose a closed
point $z'\in Z'\subset Y$ and put $z=\beta(z')$; it exists since $Z'$ is
nonempty and of finite type over $\kappa$, and
$[\kappa(z'):\kappa]<\infty$ by \cite[Theorem 10.34.1]{Stacks}. Let
$\mathfrak p$ be the ideal of the reduced closure of $z$ in $X$, and for
$m\ge1$ put
\[
      D_m=V(\mathfrak p^m),\qquad
      D'_m=Y\times_X D_m .
\]
Give $D_m$ the sheet obtained by choosing a marking at $z$ and
transporting it to every specialization. Since localization takes the
prime of $z$ to that of $z'$, the generic fibre $D'_m$ is the order-$m$
thickening of $z'$ by its maximal ideal. It is finite over $\kappa$: it
lies in any affine chart containing $z'$, and the successive quotients by
the maximal ideal are finite dimensional over $\kappa(z')$. In particular
$\mathcal I^m\subseteq\mathfrak p^m$ for the ideal $\mathcal I$ defining
$Z$.

\begin{lemma}\label{lem:latpointjet}
There is a common $m$ such that
\[
                 M_b\longrightarrow C(D_m)_b
\]
is injective for every listed $b$ and all
the sheaves of the given depth bounds.
\end{lemma}
\begin{proof}
For each $\mathcal F_{\delta_T b}$ use \eqref{eq:latsplitmaps}. For each
scalar twist $c_i$ there, the finite-dimensional space of near sections
injects into the germ at $z'$ by integrality, and its kernels on
restriction to $D'_m$ decrease to $0$ by Krull's intersection theorem
\cite[Lemma 10.51.4]{Stacks} for the Noetherian local ring at $z'$. Hence
one $m$ detects all these scalar spaces, and their direct sums by
projection to each coordinate. A near section with zero jet therefore
has zero image under every $u_i$ of \eqref{eq:latsplitmaps}, hence is
killed by every $d_i$; since the $d_i$ cover $Z'$, it is zero.
\end{proof}

\begin{lemma}\label{lem:latjetimage}
For each integer $m\ge1$ there is $l\ge m$
uniform for the same list and family, such
that the images in the sections of
$\mathcal F_{\delta_T b}$ on $Z'_m$ from
$Z'_l$ and from a neighborhood of $Z'$ agree.
\end{lemma}
\begin{proof}
\proofstep{The order $r$}
We may fix one twist, with sheaf $\mathcal G$, and use
\eqref{eq:latsplitmaps} again. Let $b_i$ be the degrees of the multipliers
$d_i$. By Proposition~\ref{prop:latbundleformal} for the twists
$\mathcal G(b_i+b_j)$ there is $r\ge m$, uniformly, such that order $r$
detects near sections of all $\mathcal G(b_i+b_j)$.

\proofstep{The order $l$}
For each scalar twist $c_i$ and order $n$, the images at $n$ from all
sufficiently large orders stabilize, by finite dimension. The stabilized
image is exactly the set of restrictions of near sections: the map from
the stabilized image at $n+1$ to that at $n$ is onto (choose a common
later order giving both), so one lifts successively and uses
\eqref{eq:latscalariso}. Take $l\ge r$ giving this image at $r$ for the
finitely many $c_i$. This also works for their direct sums, since at a
fixed order a section involves only finitely many summands.

\proofstep{Gluing}
For a section $w$ on $Z'_l$ choose near sections $w_i$ in the scalar sums
extending $u_iw|_{Z'_r}$. Then $y_i=v_iw_i$ restricts to $d_iw$ at order
$r$, so $d_jy_i-d_iy_j=0$ near $Z'$ by the choice of $r$. The $y_i/d_i$
glue to a near section equal to $w$ on $Z'_r$, hence on $Z'_m$. The
reverse inclusion follows by restriction. Enlarging $l$ preserves the
equality, so one order serves all the listed twists.
\end{proof}

\begin{proposition}\label{prop:latjetdiagram}
Use the fibre hypothesis of
Section~\ref{sec:latrankformula}. There are
a single patch $D_m$, a finite set $\Delta$
of translations and a density bound $c$
with the following property simultaneously
for all the listed degrees. For each sheaf
and degree put
\[
            W=M_b,\qquad J_b=C(D_m)_b,
                        \qquad j_b:W\to J_b .
\]
Then $j_b$ is monic. There are objects $U,V$
with projections, a map $d:U\to V$ local
for $\Delta$, an epimorphism $q:\ker d\to W$
and a projection-preserving $r:U\to J_b$
such that
\[
                  j_bq=r|_{\ker d}.
\]
All $U,V,J_b$ and $J_0$ have density at most
$c$. In particular for any list of
projection-preserving maps $a_{i,x}:J_b\to J_0$
such that at least one for each $i$ is an
isomorphism, the maps $a_{i,x}j_b$ satisfy
the diagram hypotheses of
Theorem~\ref{thm:linked}, with common target
$J_0$ for all degrees.
\end{proposition}
\begin{proof}
\proofstep{The objects $U,V$ and the map $d$}
Take $m$ from Lemma~\ref{lem:latpointjet} and then $l$ from
Lemma~\ref{lem:latjetimage}. For order $l$ use the finite patch equalizer
of the proof of Theorem~\ref{thm:latrecover}, with $D_m$ among its
patches; this is possible since $\mathcal I^l\subseteq\mathfrak p^m$. Let
$U$ be the sum of these patch sections in degree $b$, $V$ the sum over
the parts of their pairwise intersections, and $d$ the difference of
restrictions; give each intersection part the sheet of one of its two
patches. Each component map intertwines a single translation. With the
diagonal projections on the sums, grouping components by translation
gives locality for a finite list $\Delta\ni\mathrm{id}$. The common
density bound holds by Corollary~\ref{cor:latrankuniform} and finiteness
of all the lists.

\proofstep{The map $q$}
The coordinate $r$ at $D_m$ satisfies $r(\ker d)=\operatorname{im}j_b$:
$\ker d$ is the module of sections at order $l$, and one may restrict
first to order $m$ and then to $D'_m$; apply
Lemma~\ref{lem:latjetimage}. As $j_b$ is monic this defines the
epimorphism $q$. All maps so obtained between finite projective modules
are morphisms by full faithfulness. For the last assertion take
$r_{i,x}=a_{i,x}r$; the indicated isomorphisms give joint injectivity.
\end{proof}

The map $q$ is needed only before taking means in a fixed degree. It is
obtained by factoring through the image of the point restriction, which
avoids choosing extension maps for infinitely many orders or making them
graded module maps.

\section{Extending an edge comparison on a curve}
\label{sec:latedge}

\sectionopening{In this section, we extend the comparisons of
Theorem~\ref{thm:linked}, which are maps on a single degree of a jet
(Proposition~\ref{prop:latjetdiagram}), to graded module maps inducing
exactly the required conditions in the chosen finite interval of degrees
(Theorem~\ref{thm:latedge}); this is used to build the faces in
Section~\ref{sec:latassemble}. In the varying direction the endpoint root
sets are disjoint, so an intertwiner of the whole section ring between
the endpoints would vanish: the two polynomials in $v_i/u_i$ are coprime,
so one is invertible on the module killed by the other. Instead we
construct a third graded module with maps to both endpoints, using a
curve over the function field of the other root coordinates
(Subsections~\ref{c16:generic}--\ref{c16:extra}).}

\subsection{The ordered generic fibre}
\label{c16:generic}

\sectionopening{In this subsection, we place the patch $D_m$ of
Proposition~\ref{prop:latjetdiagram} in the generic fibre of
$T\to(\mathbf P^1)^s$ and let sections of the lines on it act on the jet
modules (Lemma~\ref{c16:lem-mult}).}

Let $s\ge1$ be the number of roots and put
\[
       \kappa_* = k(t_1,\ldots,t_s),\qquad
       L_i=k(t_j:j\ne i)
\]
with independent variables $t_j$; embed $\kappa\subset\kappa_*$ by the
blockwise elementary symmetric functions as in \eqref{eq:latarc}. By
independence of the ordered entries, every tuple of the grid gives an
embedding $\kappa_*\hookrightarrow K$ extending its embedding of
$\kappa$.

By the fibre product defining the ordered cover, the fibre of
$T\to(\mathbf P^1)^s$ over the generic point is
\[
    (Y\times_\kappa\operatorname{Spec}\kappa_*)
                      \times_{\kappa_*}\mathbf P^{n_*-1}_{\kappa_*} .
\]
In it let $\mathcal D$ be the graph of $[x_1:\dots:x_{n_*}]$ over
$D'_m\times_\kappa\operatorname{Spec}\kappa_*$, for the patch of
Proposition~\ref{prop:latjetdiagram}. It is a closed subscheme finite over
$\kappa_*$ and keeps the full infinitesimal structure of the patch.

\begin{lemma}\label{c16:lem-mult}
For every $c\in H^0(\mathcal D,\mathcal M_a)$, \eqref{eq:latevaluate} on
the base change of $\mathcal D$ by the tuple $\nu$ gives multiplication
maps
\[
        J_b^\nu=C^\nu(D_m)_b\longrightarrow
                                  J_{b+a}^\nu .
\]
They are right linear and intertwine the projections. If $c$ generates
its line at every point of $\mathcal D$, the map is invertible.
\end{lemma}
\begin{proof}
We check that the maps intertwine the projections. Choose a linear form
$w$ such that $D(w)$ is an embedding chart of $T$ over $k$ containing the
finitely many points under $\mathcal D$; this is possible since $k$ is
infinite, by avoiding finitely many proper $k$-subspaces. $\mathcal D$ is
closed in $D(w)_{\kappa_*}$, since the generic fibre is cut out by the
specified root values in $T_{\kappa_*}$. On this affine chart sections of
the line restrict onto the sections on $\mathcal D$ (tensor with the
quotient ring). Hence, by affine base extension and
Lemma~\ref{lem:changebound},
\[
    c=\sum_k\lambda_k\,v_k/w^{n_k},\qquad \lambda_k\in\kappa_*,
\]
with $v_k$ sections on $T$ of the appropriate degrees. Conclude by
Lemma~\ref{lem:latmarked}, invertibility of $w$ and centrality of the
scalars.
\end{proof}

These multiplications and all their laws pass to each finite mean $J_b$,
on which $t_j$ acts diagonally by the values $\lambda_{j,\nu_j}$ on the
summands. Thus the action of $\kappa_*$ need not factor through the
central $K$ by one embedding; it commutes with the right module and
projection actions.

\subsection{A curve for the varying coordinate}
\label{c16:curve}

\sectionopening{In this subsection, we fix a direction $i$, construct a
projective curve $C$ over $L_i$ whose generic fibre is $\mathcal D$
(Lemma~\ref{c16:lem-curve}), and choose on it the fractions
\eqref{eq:latedgefractions} used in Subsection~\ref{c16:extra} and in
Section~\ref{sec:latassemble}.}

Fix a direction $i$, put $L=L_i$ and
\[
        T_i=T\times_{(\mathbf P^1)^{s-1}}
                              \operatorname{Spec} L
\]
over the generic point in all other coordinates. It is projective over
$L$, being closed in $T_L$ by the equations for those coordinates, and
the generic fibre of its morphism to the remaining line contains
$\mathcal D$. Let $C\subseteq T_i$ be the schematic closure of
$\mathcal D$: on each affine chart over the finite part of the remaining
line take the inverse image of the defining ideal localized at the
nonzero polynomials in $t_i$, and use $1/t_i$ on the other chart.

\begin{lemma}\label{c16:lem-curve}
\begin{enumerate}
\item These ideals glue to a coherent ideal. The generic fibre of $C$ is
$\mathcal D$, and every closed subscheme of $T_i$ whose generic fibre
contains $\mathcal D$ contains $C$. In particular $f^*\mathfrak p^m$ kills
$\cO_C$.
\item The irreducible components of $C$ are the closures of the points
of $\mathcal D$; they have dimension one.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The ideals agree on overlaps, since contraction here is the kernel of
restriction to the given generic subscheme and commutes with further
localization; they are coherent by Noetherianity. The other assertions
follow from the construction.

(2) The radical of a contracted ideal is the contraction of its radical,
and the latter on the generic fibre is the finite intersection of the
corresponding primes. Their residue fields are finite over $L(t_i)$, so
the components have dimension one by \cite[Lemma 10.116.1]{Stacks},
applied to each affine integral coordinate ring over $L$.
\end{proof}

The scheme $C$ may be nonreduced or reducible. Let $U,V$ be two affine
opens covering $C$, each containing $\mathcal D$ in the sense that the
map from $\mathcal D$ factors through it. To find them take a hyperplane
of a projective embedding missing the generic points of all components;
it meets the curve in finitely many points. Take a second hyperplane
avoiding these points and the generic points, again since the field is
infinite. The two complements work, and $U\cap V$ is affine. Write
$\mathcal M_b$ also for the lines on $C$. Choose $e$, a large positive
multiple of an embedding degree of $T$, such that for all the listed $b$
\begin{equation}\label{eq:latedgetwist}
        H^1(C,\mathcal M_{e-b})=0,\qquad
           \mathcal M_{e-b}\ \text{is generated by sections}.
\end{equation}
This follows from \cite[Lemma 30.16.1(2)--(4)]{Stacks} for the projective
curve over $L$ with its restricted very ample line; for generation, twist
the fixed surjection of part (2) until all the source powers are
nonnegative. The same choice gives generation of $\mathcal M_e$. Choose
$d\in H^0(C,\mathcal M_e)$ generating $\mathcal M_e$ along $\mathcal D$,
and for every listed $b$ a list $f_{i,b,x}$ spanning
$H^0(C,\mathcal M_{e-b})$ over $L$ whose first member generates the line
along $\mathcal D$; this uses finite dimension and avoidance of the same
finite union of proper subspaces. Define
\begin{equation}\label{eq:latedgefractions}
       a_{i,b,x}=(f_{i,b,x}/d)|_{\mathcal D}
                          \in H^0(\mathcal D,\mathcal M_{-b}).
\end{equation}
By Lemma~\ref{c16:lem-mult} these act from $J_b$ to $J_0$, the first one
invertibly. The choices for all directions and degrees are independent of
the grid. Repeating the first term gives one common finite nonempty index
set for $x$.

\subsection{The extra module}
\label{c16:extra}

\sectionopening{In this subsection, we construct, for a comparison
$\varphi$ of endpoint jet modules, a chart $W$ mapping to both endpoints
whose degree-$b$ part is cut out by \eqref{eq:latedgecondition}
(Theorem~\ref{thm:latedge}); it gives the edge entries of the faces in
Section~\ref{sec:latassemble}.}

Let $J,J'$ be two endpoint means of the jet modules for one grid and one
of the two choices, and let
\[
                         \varphi:J_0\to J'_0
\]
be a morphism in the common $K$-linear coefficient category intertwining
the Boolean projections and $t_j$ for $j\ne i$. Then $\varphi$
intertwines $L$, since it intertwines the generators, $k$ and the inverses
of all nonzero polynomials in the generators.

\begin{theorem}\label{thm:latedge}
There are a chart $W$ for $D_m$ with its
chosen sheet, and projection-preserving
maps of graded charts
\[
                   J\xleftarrow{p} W
                              \xrightarrow{p'} J',
\]
such that for every listed $b$ their joint
map in degree $b$ identifies $W_b$ with the
subobject of $J_b\oplus J'_b$ given by
\begin{equation}\label{eq:latedgecondition}
         \varphi(a_{i,b,x} y)=a_{i,b,x} y'
                                 \qquad\text{for all }x .
\end{equation}
For $j\ne i$ the section $u_j$ acts invertibly on $W$, and for
$g\in K[x]$
\[
   g(v_j/u_j)=0\ \text{on }J\text{ and on }J'
     \ \Longrightarrow\ g(v_j/u_j)=0\ \text{on }W .
\]
\end{theorem}

\begin{proof}
\proofstep{The module $W_b$}
For a degree $b$ and $D\in\{U,V,U\cap V\}$ put
$P_b(D)=\Gamma(D,\mathcal M_{e-b})$. For $f\in P_b(U)$ and
$(y,y')\in J_b\oplus J'_b$ define
\[
        \rho_b(f;y,y')=\varphi((f/d)y)-(f/d)y',
\]
with fractions evaluated on $\mathcal D$; $\rho_b$ is $L$-linear in $f$
and right linear in $(y,y')$. Let $W_b$ be the right module of triples
$(y,y',h)$ with
\begin{align}
 &h:P_b(U\cap V)\longrightarrow J'_0
                           \quad L\text{-linear},\notag\\
 &h(f|_{U\cap V})=\rho_b(f;y,y')\quad(f\in P_b(U)),
       \qquad
   h(g|_{U\cap V})=0\quad(g\in P_b(V)).
                                            \label{eq:latedgeh}
\end{align}
The right action, the central $K$-action and the Boolean projections act
on $h$ by postcomposition and on $(y,y')$ by the endpoint actions; the
equations are preserved by the intertwining assumptions.

\proofstep{Finiteness}
Although the affine section spaces may be infinite dimensional, $W_b$ is
finite projective. By \cite[Lemma 30.2.6]{Stacks} the sequence
\[
  0\to H^0(C,\mathcal M_{e-b})\to P_b(U)\oplus P_b(V)
     \xrightarrow{\ \partial\ }P_b(U\cap V)
     \to H^1(C,\mathcal M_{e-b})\to0
\]
is exact with $\partial(f,g)=f|_{U\cap V}-g|_{U\cap V}$. Both cohomology groups are finite dimensional over $L$ by
\cite[Lemma 30.16.1(3)]{Stacks}. A functional as in \eqref{eq:latedgeh}
exists on $\operatorname{im}\partial$ if and only if
$\rho_b|_{H^0(C,\mathcal M_{e-b})}=0$, and is then unique there; on a
complement its values on lifts of an $L$-basis of $H^1$ are free. Hence,
as a right module with projections, $W_b$ is the kernel of finitely many
equations on $J_b\oplus J'_b$ plus finitely many copies of $J'_0$. In
particular $W_b$ is finite projective with a finite density bound. For a
listed $b$ the complement is zero by \eqref{eq:latedgetwist}, and the
equations are exactly \eqref{eq:latedgecondition}.

\proofstep{The graded module}
For a homogeneous section $a$ on $T$ of degree $g$ put
\[
       (y,y',h)\longmapsto(ay,ay',h_a),
                 \qquad h_a(f)=h(af)
                       \quad(f\in P_{b+g}(U\cap V)).
\]
It respects \eqref{eq:latedgeh} by substitution, and gives a graded
$A_T$-module, since composition is multiplication and $k$ acts on the
values as through $L$. The maps $p,p'$ are the projections to $y$ and
$y'$. A section pulled back from $\mathfrak p^m$ kills all entries, as it
vanishes on the endpoints and on $C$; with finitely many generators in
high twists this gives annihilation of the sheaf by $f^*\mathfrak p^m$.

\proofstep{Saturation on $T$}
Let $(a_l)$ be a covering list of sections and $(y_l,y'_l,h_l)$
compatible numerators. Saturation of the endpoint charts gives unique
$y,y'$ with $a_ly=y_l$ and $a_ly'=y'_l$. On $U\cap V$ choose sections
$c_l$ of the inverse lines with
\[
   \sum_l a_lc_l=1;
\]
they exist since the opens cover and the scheme is affine, so the
surjection from the sum of inverse lines onto $\cO$ is surjective on
sections. The unique functional with $h(a_jf)=h_j(f)$ for all $j,f$ of
the appropriate degrees is
\[
                         h(f)=\sum_l h_l(c_l f):
\]
the equations determine $h$ by the sum identity, and conversely
\[
      h(a_j f)=\sum_l h_l(a_j c_l f)
                     =\sum_l h_j(a_l c_l f)=h_j(f)
\]
by compatibility. So $h$ is independent of the $c_l$. On sections from
$U$ use coefficients chosen on $U$ and restricted to $U\cap V$ (by the
same affine argument); \eqref{eq:latedgeh} for each $h_l$, additivity and
the sum identity give
\[
        \sum_l\rho_{b+\deg a_l}(c_l f;a_l y,a_l y')
                  =\rho_b(f;y,y') .
\]
On sections from $V$ coefficients on $V$ give $0$. Thus $h$ satisfies
\eqref{eq:latedgeh}, the glued triple exists and is unique, and $W$ is a
chart.

\proofstep{The directions $j\ne i$}
On $C$ we have $v_j=t_ju_j$, and $u_j$ generates its line since the pair
$u_j,v_j$ has no common zero. Multiplication by $u_j$ on the triples is
invertible, by the same formula with $u_j^{-1}$ on the curve and the
inverses on the endpoints. On the functional $v_j/u_j$ acts by
$f\mapsto h(t_jf)=t_jh(f)$, with $t_j$ acting on $J'_0$ on the right. The
polynomial assertion follows on all three entries.
\end{proof}

Outside the listed degrees the map $W\to J\oplus J'$ may have a kernel:
the freedom given by $H^1$ in \eqref{eq:latedgeh} allows saturation in
every degree while keeping the exact equations in the listed ones.

\section{Gluing the faces and reducing the sign to the fibre hypothesis}
\label{sec:latassemble}

\sectionopening{In this section, we glue the jet modules of
Section~\ref{sec:latfinitejet} and the edge charts of
Section~\ref{sec:latedge} into faces, verify the four conditions of
Theorem~\ref{thm:latuncut}, and obtain the implication
\eqref{eq:latcoherent} under the fibre hypothesis
(Theorem~\ref{thm:latassemble}); Corollary~\ref{cor:latfibre} deduces
$|\alpha_i|=1$.}

We assume the coefficient and formal hypotheses of
Theorem~\ref{thm:latproduct} throughout, and the partition hypothesis of
Section~\ref{sec:colours} for the chosen action; the latter follows under
the additional coordinate conditions of Lemma~\ref{lem:latbranch}. In the construction
of the coefficient family we apply Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$.
We use the family with field $K=k((t))$, with a cardinal bound large
enough for $K$ in Proposition~\ref{prop:fieldlimits}, and we assume the
fibre hypothesis of Subsection~\ref{c16:fibrehyp}.

\begin{theorem}\label{thm:latassemble}
For an incidence of Section~\ref{sec:latparams}
with these hypotheses, the implication
\eqref{eq:latcoherent} holds.
\end{theorem}
\begin{proof}
We use the notation of Theorem~\ref{thm:latuncut} and verify its four
conditions, choosing the constants in the order required there. The
number of directions is $s=\dim B'$. If $s=0$ the antecedent of
\eqref{eq:latcoherent} is $\zeta=0$ and there is nothing to prove; let
$s\ge1$.

\proofstep{Fixed choices}
First fix the ordered space, graph, pole and slicing data, including the
ray degree $H$ and the interval $[b_0,b_1]$, using the depth bounds of
the fibre hypothesis and the multipliers and shift $a$ in
\eqref{eq:latframes} for the retraction of Theorem~\ref{thm:latcorner}.
The list of trivializations in \eqref{eq:latframes} is available from
$X,Z$ before the slope and the interval are fixed, and the number of
graph variables is independent of the slope. Let $m_f$ be the number of
these trivializations. For the finite list of degrees on $T$ use
\[
 \mathcal S=
    \{bH+\iota a,\ bH+3\iota a:b_0\le b\le b_1\}.
\]
By Corollary~\ref{cor:latrankuniform} choose $M_0$ bounding the lengths
at the distinguished corner after $\Theta$ on the original interval, for
either choice, every grid, $E$ and means; this uses only the fixed shifts
and the common bounds on the fibres.

Fix the patch, the objects to be tested, the finite translation list and
the density bound of Proposition~\ref{prop:latjetdiagram} for
$\mathcal S$; the objects to be tested specify a finite diagram of
patches and maps to use with each sheaf. Fix also the common index set
and the fractions \eqref{eq:latedgefractions} for this list. They give
the maps $a_{i,b,x}:J_b\to J_0$ in that proposition.

\proofstep{Choice of the grid}
Given the functions $\theta_i$ of Theorem~\ref{thm:latuncut}, apply
Theorem~\ref{thm:linked} with
\[
       \eta_i(R_1,\ldots,R_{i-1})=
        \frac{\theta_i(R_1,\ldots,R_{i-1})}
                         {m_f+m_f^2}.
\]
This fixes the integers $R_i$ and the rectangular grid. If the fibre data
are given on larger grids, restrict to the first $R_i$ entries in
direction $i$; the same argument works for common bounds on grids with
all side lengths arbitrarily large.

For any $E$ take the two systems of the fibre hypothesis and treat each
separately. In degree $b\in\mathcal S$ use the maps $a_{i,b,x}j_b$ of
Proposition~\ref{prop:latjetdiagram} at the grid points, with common
target $J_0$. Theorem~\ref{thm:linked} gives means indexed by corners
$u$, disjoint subsets $A_i^\pm\subseteq[R_i]$ and comparison maps
$\Phi_{vu}:J_{u,0}\to J_{v,0}$ for edges $u\to v$ in direction $i$. Write
$M_u,J_u$ for the mean modules: $J_u$ is the mean chart for the fixed
patch and $j_u:M_u\to J_u$ the mean jet map. Whole families may be used
in the construction of the means, taking the family itself as the source
category in Theorem~\ref{thm:colourmatch} and in each later enlargement;
its scale-one realization is then the identity. Thus the functors used
on the sheaves have the extensions of Lemma~\ref{lem:latextend}.

The comparisons intertwine the projections and all diagonal
endomorphisms independent of the varying entry, in particular $t_j$ for
$j\ne i$, whose diagonal value is $\lambda_{j,\nu_j}$. Thus
Theorem~\ref{thm:latedge} gives a chart $W_e$ for each edge $e:u\to v$,
with maps $p_e:W_e\to J_u$ and $p'_e:W_e\to J_v$.

\proofstep{The face modules}
For a face $F$ let $N(F)$ be the kernel, in the category of graded
$A_T$-modules, of the conditions
\begin{equation}\label{eq:latface}
           p_e w_e=j_u z_u,\qquad
           p'_e w_e=j_v z_v\qquad(e:u\to v)
\end{equation}
on $\bigoplus_{u\in F}M_u\oplus\bigoplus_eW_e$, the second sum over the
internal edges. Thus the target of the defining map contains a separate
copy of the endpoint jets for each incidence with an edge. Projection to
the entries of a subface defines its restriction; restrictions compose,
and at a corner $u$ this gives $M_u$.

The saturation needed depends on the face. For every list covering
\emph{all of $T$}, every summand and the target of \eqref{eq:latface} are
saturated by Lemma~\ref{lem:latspread} and Theorem~\ref{thm:latedge};
glue separately in each source summand, and separation on the target
gives the equations for the glued elements. So $N(F)$ is saturated for
all lists covering $T$, which suffices at every face. The stronger
saturation for lists covering only $f^{-1}(\mathcal T)$ is needed only at
the distinguished corner, by Theorem~\ref{thm:latcorner}.

In each $b\in\mathcal S$ the edge entries are uniquely determined by the
corner entries when they exist, and by Theorem~\ref{thm:latedge} they
exist if and only if
\[
     \Phi_{vu}(a_{i,b,x}j_u z_u)
                          =a_{i,b,x}j_v z_v
                                \quad\text{for all }x .
\]
On each endpoint multiplication by these fractions is the mean of the
individual multiplications, so projection to the corner entries
identifies the system of the $N(F)_b$ and their restrictions with
\eqref{eq:faceedges}. For an arrow selecting the largest free direction
$i$ the error in these degrees is at most $\eta_i$ by
\eqref{eq:faceloss}.

\proofstep{Root conditions}
For a fixed signed coordinate $j$ of $F$ put
\[
             \Lambda_j^\sigma=
                 \{\lambda_{j,x}: x\in A_j^\sigma\}.
\]
All the corner modules and their endpoint jets in the diagram satisfy
\eqref{eq:rootcondition} for $\Lambda_j^\sigma$ by the support of the
means, and so do the edge entries by Theorem~\ref{thm:latedge}, since the
internal edges vary only free coordinates. Invertibility of $u_j$ passes
to the kernel, because the diagram maps commute with the actions into the
twists and hence with their inverses; the polynomial equation then
passes by restriction. Moreover $\Lambda_j^+\cap\Lambda_j^-=\emptyset$,
the entries being distinct, and $|\Lambda_j^+|+|\Lambda_j^-|\le R_j$.

\proofstep{Passage to the word algebra}
Apply $\Theta$ to the whole diagram, with the same exact functors at all
faces. All entries have finite length in each fixed degree, so by
Proposition~\ref{prop:latframebounds} $\Theta$ preserves the kernels
\eqref{eq:latface}. Each corner acquires the action of
Theorem~\ref{thm:latcorner}, and every jet and edge chart that of
Proposition~\ref{prop:latchartaction}. The arrows defining the kernels are
$B$-linear by Theorem~\ref{thm:latatlas} and its naturality for chart
maps, so the kernels and the restrictions acquire the required actions.
Root conditions persist by the componentwise action on the kernels defining
$\Theta$ and $K$-linearity. The final right module realization has $K$
central, as Theorem~\ref{thm:latuncut} requires of the large categories.

\proofstep{Conclusion}
The modules $\Theta N(F)$ remain saturated for lists covering $T$, hence
satisfy \eqref{eq:polesaturation} by the ray argument of
Theorem~\ref{thm:latcorner}. Every arrow selected for
Theorem~\ref{thm:classdescent} fixes the largest free index of its
source, so by \eqref{eq:latframebounds} its error in direction $i$ on the
original interval is at most
\[
                 m_f\eta_i+m_f^2\eta_i=\theta_i .
\]
The distinguished corner is $M^+$ for the mean at $\mathbf +$; its
length and geometric conditions hold by construction. With the same
trivializations and limiting filter for both choices of the correction,
the pairings have the required difference by
Corollary~\ref{cor:latrankuniform}. Hence Theorem~\ref{thm:latuncut}
applies to every pair of finite lists.
\end{proof}

\begin{corollary}\label{cor:latfibre}
Take the lattice action, eigenfunction,
central modulus, nonvanishing and ratio
hypotheses of Theorem~\ref{thm:latsign}.
In place of the averaging assumption, impose
the hypotheses of Theorem~\ref{thm:latassemble}
for each of the incidences needed there,
including those for the finite products.
Then all $|\alpha_i|=1$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:latassemble}, then
Corollary~\ref{cor:latcoherent} to the tests
constructed from a putative negative direction
of the intersection matrix. Theorem~\ref{thm:latsign}
gives the result.
\end{proof}

The argument proves the implication on coherent classes needed for these
tests; it needs no vanishing assertion for arbitrary Chow classes with
the same support. The following sections construct the sheaves of the
fibre hypothesis. The early choice of its common term and of both
cohomological bounds is essential: if either depended on the final grid,
the restriction order, the curve sections and hence the grid itself might
have to be chosen again.

\paperpart{The fibre hypothesis and spherical places}\label{part:fibre}
\section{Extending an intersection functional to nilpotent objects}
\label{sec:lattorsion}

\sectionopening{In this section, we begin the study of the fibre
hypothesis of Subsection~\ref{c16:fibrehyp}. The proposed correction is
computed on the special fibre, whereas approximation along an arc
involves all finite orders in its ideal. We prove a general extension
result with a mass bound independent of the order
(Theorem~\ref{thm:lattorsion}); it is applied in
Sections~\ref{sec:latfreyd} and~\ref{sec:latwordcut}. Phases are as in
Section~\ref{sec:phasecuts}, so $[1]$ decreases phases by $\pi$.}

\subsection{Hearts of the phase cuts}
\label{c16:hearts}

\sectionopening{In this subsection, we recall the abelian structure of the
hearts $\mathcal H_t$ and describe their kernels and cokernels by phase
cuts (Lemma~\ref{c16:lem-heart}).}

For $t\in\mathbf R$ let $\mathcal H_t$ be the full subcategory of objects
in $(t,t+\pi]$.

\begin{lemma}\label{c16:lem-heart}
$\mathcal H_t$ is abelian, its short exact sequences being the first
three terms of triangles of objects of $\mathcal H_t$. For $f:A\to B$ in
$\mathcal H_t$ with cone $C$,
\[
                  \ker f=\big(C_{\le t}[-1]\to A\big),\qquad
                  \operatorname{coker} f=\big(B\to C_{>t}\big).
\]
Let $X\in\mathcal H_t$. If $X\le b$ with $b\ge t$, every quotient of $X$
in $\mathcal H_t$ is $\le b$; if $X>a$ with $a\le t+\pi$, every subobject
of $X$ in $\mathcal H_t$ is $>a$. In particular for $t\le a\le t+\pi$ the
cut at $a$ of an object of $\mathcal H_t$ is a short exact sequence in
$\mathcal H_t$.
\end{lemma}
\begin{proof}
The cone $C$ lies in $(t-\pi,t+\pi]$ by rotation and extension closure.
For the kernel apply $\operatorname{Hom}(X,-)$, $X\in\mathcal H_t$, to the
triangle beginning with $C[-1]\to A$: maps to $C[-1]$ identify with maps
to $C_{\le t}[-1]$ by the lower universal property at $t+\pi$, and
$\operatorname{Hom}(X,B[-1])=0$. The cokernel is dual. If $f$ is monic
then $C\in\mathcal H_t$ and $f$ is a kernel of $B\to C$ by the same exact
sequences; dually every epimorphism is a cokernel. With uniqueness of
kernels and cokernels this identifies the short exact sequences. The
assertions on quotients and subobjects follow by rotating the triangle
in the two directions.
\end{proof}

\subsection{Nilpotent objects and upper cuts}\label{c16:nilcuts}

\sectionopening{In this subsection, we prove stability under phase cuts
for objects annihilated by central endomorphisms or their powers
(Lemma~\ref{c16:lem-killed}) and compare upper cuts in a triangle
(Lemma~\ref{lem:lathightriangle}).}

Let $\tau_1,\ldots,\tau_s$ be natural endomorphisms of the identity of a
triangulated category $\mathcal D$ with the phase hypotheses; they
commute by naturality. Call $X$ \emph{killed} if $\tau_j=0$ on $X$ for
all $j$, and \emph{nilpotent} if $\tau_j^N=0$ on $X$ for all $j$ and some
$N$.

\begin{lemma}\label{c16:lem-killed}
Killed and nilpotent objects are stable under both cuts. In
$\mathcal H_t$ they are stable under subobjects and quotients, and
nilpotent objects are stable under extensions.
\end{lemma}
\begin{proof}
For the lower piece compose with its map to $X$ and use the lower
universal property; for the upper piece use the dual property. In
$\mathcal H_t$ both properties pass to subobjects and quotients, and
nilpotence passes to extensions, since an endomorphism killing the
quotient factors into the subobject.
\end{proof}

\begin{lemma}\label{lem:lathightriangle}
For a triangle $A\to B\to C$ the equality
\[
          Z(B_{>t})=Z(A_{>t})+Z(C_{>t})
\]
implies that there is a triangle with terms
$A_{>t},B_{>t},C_{>t}$ in that order.
\end{lemma}
\begin{proof}
In the proof of Lemma~\ref{lem:trianglerank}
the difference of the two sides is $Z(I_t)$,
where $t-\pi<I_t\le t$. Thus $I_t=0$ by the
sector property. In \eqref{eq:cutcones} the
first arrow then identifies with the lower
cut map of $C$, so the cone of the upper
map is isomorphic to $C_{>t}$.
\end{proof}

\subsection{The special fibre and phase bounds}
\label{c16:special}

\sectionopening{In this subsection, we formulate the hypotheses on an
exact functor $F:\mathcal D_0\to\mathcal D$ and an operation $L$, verified
in Section~\ref{sec:latwordcut}, and show that $F$ preserves the phase
bounds exactly (Lemma~\ref{lem:latheartrecover},
Proposition~\ref{prop:lattorsionrigid}).}

Let $\mathcal D_0$ be a second category with the phase hypotheses, its
cuts and charge marked by $0$. Let $F:\mathcal D_0\to\mathcal D$ be
exact, detecting zero objects, with image killed by the $\tau_j$, and
assume
\begin{equation}\label{eq:lattorsionturn}
 \begin{split}
       Z(FE)&=Z_0(E),\\
       E\le_0 t&\ \Longrightarrow\ FE\le t+\epsilon,\qquad
       E>_0t\ \Longrightarrow\ FE>t-\epsilon,\qquad
                        0\le\epsilon\le\pi/16 .
 \end{split}
\end{equation}
A map $X\to Y$ is \emph{given by the Koszul construction} if, up to
isomorphism, it is the composite of finitely many second arrows of
triangles
\[
       V\xrightarrow{\tau_j}V\longrightarrow V'
                                            \longrightarrow V[1]
\]
beginning at $X$. Let $L$ be an operation on objects of $\mathcal D$ with
values in $\mathcal D_0$ such that:
\begin{enumerate}
\item the terms of a triangle go to the terms of a triangle, in the same
order;
\item there is a map $X\to FLX$ given by the Koszul construction;
\item for $X=FE$ such a map can be chosen with a retraction $F(c)$,
$c:LFE\to E$.
\end{enumerate}
These assumptions model restriction of scalars from a quotient and
derived tensor with that quotient. No choice of cones functorial in $X$
is needed.

\begin{lemma}\label{lem:latheartrecover}
Under these hypotheses the following hold.
\begin{enumerate}
\item $FE\le t$ implies $E\le_0 t+\epsilon$,
and $FE>t$ implies $E>_0t-\epsilon$.
\item If $X$ is killed, $a<X\le b$ and
$b-\pi+\epsilon\le t\le a-\epsilon$, then
\[
                            F((LX)^0_{>t})\simeq X.
\]
\item If $E>_0 t$ and $FE\le b$ with
$b-\pi+\epsilon\le t$, then
$(LFE)^0_{>t}\simeq E$.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Assertion (1)}
Apply $F$ to the cut of $E$ at $t+\epsilon$. The upper piece goes to an
object $>t$, which is also $\le t$ by rotating the triangle, since
$t+2\epsilon-\pi\le t$. Hence it is zero, and detection gives
$E\le_0t+\epsilon$. For the other implication use the cut at
$t-\epsilon$ and the other rotation.

\proofstep{Koszul maps}
For $\eta:X\to Y$ given by the Koszul construction,
\[
                      X\le b\ \Longrightarrow\
                      Y\le b,\quad C(\eta)\le b-\pi :
\]
the cones of the individual second arrows are the previous terms shifted
by $[1]$; apply extension closure and \eqref{eq:trianglechain}
inductively. If $X$ is killed, $\eta$ has a retraction: given a
retraction $r:V\to X$ of the preceding composite, $r\tau_j=0$ by
naturality, so the Hom sequence extends $r$ across $V\to V'$. Hence in
(2)
\[
   FLX\simeq X\oplus C(\eta),
\]
with projection to $X$ given by the retraction; here a split first arrow
gives the direct sum triangle, by lifting the identity of the cone when
the connecting map is zero and adjusting the lift by the retraction.

\proofstep{Assertion (2)}
Apply $F$ to the cut of $LX$ at $t$, with triangle $A\to FLX\to B$. Then
\[
   A\le t+\epsilon\le a,\qquad B>t-\epsilon\ge b-\pi .
\]
Since $A$ and $A[1]$ have no maps to $X$, the projection onto $X$
factors uniquely through $B$, and the composite of $\eta$ with
$FLX\to B$ is an inverse: both composites are identities, as one checks
on $B$ by precomposition from $FLX$, using that $C(\eta)$ has no maps to
$B$ and, for injectivity of this precomposition, that $A[1]$ has no maps to $B$
since $2\epsilon\le\pi$.

\proofstep{Assertion (3)}
Complete $c$ to a triangle $D\to LFE\to E$. By the splitting above
$FD\simeq C(\eta)$ for $\eta:FE\to FLFE$ retracted by $F(c)$, so
$D\le_0t$ by (1), as $b-\pi+\epsilon\le t$. Uniqueness of the cut gives
$(LFE)^0_{>t}\simeq E$.
\end{proof}

\begin{proposition}\label{prop:lattorsionrigid}
In \eqref{eq:lattorsionturn} one can take
$\epsilon=0$.
\end{proposition}
\begin{proof}
\proofstep{Short intervals}
Fix $\theta$ and let $E\in(\theta-\pi/16,\theta+\pi/16]$ for the source
slicing, so $FE\in(\theta-\pi/8,\theta+\pi/8]$. Let $X_1,X_2,X_3$ be the
lower cut of $FE$ at $\theta$, $FE$ itself, and the upper cut; they are
killed and lie in the latter interval. With $t=\theta-\pi/2$ and
$E_j=(LX_j)^0_{>t}$, Lemma~\ref{lem:latheartrecover} gives
\[
      FE_j\simeq X_j,\qquad E_2\simeq E,\qquad
           \theta-\pi/4<_0 E_j\le_0\theta+\pi/4,
\]
the endpoint losses on returning to the source being at most $\epsilon$.
As $Z_0(E_j)=Z(X_j)$, the charges of the upper cuts add, and
Lemma~\ref{lem:lathightriangle} applied to a triangle on
$LX_1,LX_2,LX_3$ gives a triangle on $E_1,E,E_3$.

If $E\le_0\theta$, rotation gives $E_3\le_0\theta$ since
$E_1[1]\le_0\theta$; but $X_3>\theta$, and equality of charges in the two
disjoint sectors forces $X_3=0$. If $E>_0\theta$, the other rotation
gives $E_1>_0\theta$ since $E_3[-1]>_0\theta$; as $X_1\le\theta$, the
same argument gives $X_1=0$.

\proofstep{General case}
For arbitrary $E\le_0\theta$ subdivide its range up to $\theta$ into
finitely many intervals of width at most $\pi/16$ and use the first bound
at each right endpoint; for $E>_0\theta$ use the second at each left
endpoint. Exactness of $F$ and extension closure finish the proof.
\end{proof}

\subsection{Extension with a uniform bound}
\label{c16:ext}

\sectionopening{In this subsection, we extend a bounded additive function
from the image of $F$ to the nilpotent objects of the heart, with the
bound $2C\,m$ (Theorem~\ref{thm:lattorsion}); this is used in
Theorem~\ref{thm:latsector} and Proposition~\ref{prop:latquotient}.}

\begin{theorem}\label{thm:lattorsion}
Assume \eqref{eq:lattorsionturn} and the
hypotheses on $F,L$ there. Let $\alpha_0$
be a real isomorphism-invariant function on
$\mathcal D_0$ additive on triangles with
\[
                |\alpha_0(E)|\le C\,m(FE)
                                  \qquad(C\ge0).
\]
There is a unique additive function $\alpha$
on the nilpotent objects of the heart
$\mathcal H_t$ agreeing with $\alpha_0(E)$
on $FE$ in this heart. It satisfies
\[
                      |\alpha(X)|\le 2C\,m(X).
\]
\end{theorem}
\begin{proof}
\proofstep{Killed objects}
By Proposition~\ref{prop:lattorsionrigid} we take $\epsilon=0$
throughout. For a killed object $X$ of this heart put
\[
                 \beta(X)=\alpha_0((LX)^0_{>t}).
\]
By Lemma~\ref{lem:latheartrecover}, $F((LX)^0_{>t})\simeq X$, so
$|\beta(X)|\le C\,m(X)$. On a short exact sequence of killed objects the
three upper cuts have additive charges, by their images under $F$, so
Lemma~\ref{lem:lathightriangle} gives a triangle on them and $\beta$ is
additive. This includes invariance under isomorphism, using the zero
object, whose upper cut here is zero by detection. Conversely every
killed $X$ in the heart lies in the essential image of $F$; if
$X\simeq FE$ then $E$ lies in the source heart by
Lemma~\ref{lem:latheartrecover}, and its assertion (3) gives
$\beta(X)=\alpha_0(E)$.

\proofstep{Nilpotent objects}
Let $I^rX$ be the sum of the images of all monomials of degree $r$ in
the $\tau_j$, with $I^0X=X$. Then $I^rX=0$ for $r\gg0$, since the list is
finite and the actions commute, and the factors $I^rX/I^{r+1}X$ are
killed by naturality. Define $\alpha(X)$ as the sum of $\beta$ over the
factors of such a filtration by killed objects. Any two such filtrations
have refinements with isomorphic factors by the intersection and sum
construction in the proof of Lemma~\ref{lem:latrank}; the factors of a
refinement remain killed, so the sum is unchanged. Splicing filtrations
in a short exact sequence gives additivity, and the same formula forces
uniqueness.

\proofstep{The bound}
First let $X\in(t,t+\pi/2]$. Each $I^rX/I^{r+1}X$ is a quotient of a
finite sum of copies of $X$, via the monomial maps, and so lies in the
same half. For a killed $P$ in that interval
\[
             |\beta(P)|\le C\,m(P)
                 \le 2C\,p_{t+\pi/4}(P)
\]
by \eqref{eq:phaseintegration}, since $\cos(\pi/4)\ge1/2$. The projected
charge is additive on these pieces, so
$|\alpha(X)|\le2C\,p_{t+\pi/4}(X)\le2C\,m(X)$. For $X$ in the upper half
use the increasing filtration $X_{\rm ann}(r)$ by the common kernels of
the degree $r$ monomials, with $X_{\rm ann}(0)=0$: the factor from $r$ to
$r+1$ embeds, via all degree $r$ monomials, into a finite sum of copies
of $X$, is killed, and lies in the upper half by the subobject property;
use $p_{t+3\pi/4}$ in the same computation. Finally split a nilpotent
object of the heart at $t+\pi/2$: both pieces are nilpotent and their
masses add to the original mass.
\end{proof}

\section{Realizing a perturbed charge by lengths}
\label{sec:latfreyd}

\sectionopening{In this section, we show that a signed additive function
on a heart, plus a fixed multiple of the real part of the charge, becomes
a length on a prescribed sector, by a functor preserving the required
exact diagrams (Theorem~\ref{thm:latsector}). The construction uses
finitely presented functors (Proposition~\ref{prop:latfreyd}), and is
applied in Section~\ref{sec:latsectionfunctor}. The realization of the
resulting category in an independent family of subspaces is a separate
question.}

\subsection{The positive part of an additive function}
\label{c16:pos}

\sectionopening{In this subsection, we attach to an additive function
$\nu$ its positive part $d$ (Lemma~\ref{c16:lem-d}) and realize $d$ as a
length on finitely presented functors (Proposition~\ref{prop:latfreyd}).}

Let $\mathcal C$ be an essentially small $k$-linear abelian category, and
let $\nu$ be real, invariant under isomorphisms and additive on short
exact sequences, with
\begin{equation}\label{eq:latpositivepart}
             d(X)=\sup_{U\subseteq X}\nu(U)<\infty
\end{equation}
for every $X$.

\begin{lemma}\label{c16:lem-d}
\begin{enumerate}
\item $d\ge0$, and $d(U)\le d(X)$ for $U\hookrightarrow X$.
\item For a short exact sequence $A\to X\to B$,
\[
                         d(X)\le d(A)+d(B),
\]
with equality if $X\cong A\oplus B$.
\item If $\nu(Q)\ge0$ for every quotient $Q$ of $X$, then $d(X)=\nu(X)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Take $U=0$; monotonicity is immediate from \eqref{eq:latpositivepart}.
(2) For $U\subseteq X$, with $\bar U$ the image of $U$ in $B$,
$\nu(U)=\nu(U\cap A)+\nu(\bar U)\le d(A)+d(B)$. For a direct sum take
sums of near maximizers. (3) For $U\subseteq X$,
$\nu(U)=\nu(X)-\nu(X/U)\le\nu(X)$ by additivity.
\end{proof}

\begin{proposition}\label{prop:latfreyd}
Under \eqref{eq:latpositivepart} there are
an essentially small $k$-linear abelian
category with a faithful finite real length
$\ell$ and a $k$-linear additive functor $P$
from $\mathcal C$ satisfying
\begin{equation}\label{eq:latfreyd}
   \ell(PX)=d(X),\qquad
      \operatorname{rk}(Pf)=d(X)-d(\ker f)
                        \qquad(f:X\to Y).
\end{equation}
It preserves kernels, and sends a short
exact sequence on which $d$ adds to a
short exact sequence.
\end{proposition}

\begin{proof}
\proofstep{Finitely presented functors}
Work with a small skeleton, put $h_X=\operatorname{Hom}_{\mathcal C}(-,X)$,
and use the category of contravariant $k$-linear functors to $k$-vector
spaces, with natural transformations; kernels, images and cokernels are
computed pointwise. A map $h_X\to G$ is given by its value at $1_X$, an
element of $G(X)$, since its value at $f$ is obtained from that element
by $G(f)$; so $h_X$ is projective. Let $\mathcal P$ be the full
subcategory of functors with presentations
\[
                     h_A\xrightarrow{h_f}h_B\to G\to0.
\]
It is essentially small, and abelian with the same exact sequences. For
$G'$ presented by $f':A'\to B'$, lift a map $G\to G'$ on $h_B$ to
$h_{B'}$, say by $u:B\to B'$. Its cokernel is presented by
$(u,f'):B\oplus A'\to B'$. For its kernel let
$D=\ker(u,-f')\subseteq B\oplus A'$, with projection $\pi_B:D\to B$.
Then $h_D$ maps onto the kernel pointwise, since a representative in
$h_B$ maps to zero exactly if it can be accompanied by an element of
$h_{A'}$ giving the stated equality; and the kernel of this surjection is
the image of $h_{D\times_B A}\to h_D$, using $\pi_B$ and $f$. So
$\mathcal P$ is closed under kernels.

\proofstep{The length}
Every presentation gives a finite resolution
\[
       0\to h_{\ker f}\to h_A\to h_B\to G\to0.
\]
Put $\ell(G)=d(B)-d(A)+d(\ker f)$. Then $\ell(G)\ge0$ by
Lemma~\ref{c16:lem-d} applied to $\ker f\to A\to\operatorname{im} f$ and
to $\operatorname{im}f\subseteq B$.

\proofstep{Well-definedness and additivity}
Each summand of a representable is representable, since the
corresponding idempotent splits in $\mathcal C$. Hence a finite exact
complex of representables has zero alternating sum of $d$ on its terms:
split off its last nonzero term by projectivity and continue with the
shorter complex. For two finite resolutions of one functor, lift the
identity to a map of resolutions by successive projective lifts onto the
kernels of the preceding differentials; its mapping cone is exact by the
cohomology sequence, or pointwise on vector spaces, so the alternating
sums agree. For a short exact sequence of functors take resolutions of
the two ends, and map the sum of their degree-zero terms onto the middle
by lifting the right map through the epimorphism and composing the left
map with the inclusion. The kernel is an extension of the right kernel by
the left kernel: the projection onto the right kernel is surjective
pointwise, by lifting the discrepancy at the left, and its kernel is the
left one. Repeating on these kernels gives a finite resolution of the
middle by the termwise sums, and additivity of $d$ on direct sums gives
additivity of $\ell$.

\proofstep{The quotient}
The functors of length zero form a Serre subcategory, by nonnegativity
and additivity, so \cite[Lemmas 12.10.2 and 12.10.6]{Stacks} give an
abelian quotient with exact projection. The length descends faithfully
by the fraction argument of Section~\ref{sec:kronecker}, and the scalar
action descends since scalar endomorphisms commute with maps and with
inverses of denominators. Let $P$ be $h$ followed by the projection. It
preserves kernels by the pointwise formula and exactness, which gives
\eqref{eq:latfreyd}. For a short exact sequence $A\to X\to B$ exactness
can fail only at $PB$, where the remaining cokernel has length
$d(B)-d(X)+d(A)$; if this vanishes the image sequence is exact.
\end{proof}

\subsection{Application to a sector}
\label{c16:sector}

\sectionopening{In this subsection, we apply
Proposition~\ref{prop:latfreyd} to $\nu=4C\Re Z+\alpha$ on the nilpotent
objects of the heart $\mathcal H_{-\pi/4}$ (Theorem~\ref{thm:latsector});
this gives the functor of Theorem~\ref{thm:latsectionfunctor}.}

Assume the setting of Theorem~\ref{thm:lattorsion} over $k$. The
nilpotent objects of $\mathcal H_{-\pi/4}$ form an abelian subcategory
with the induced exact structure, by Lemmas~\ref{c16:lem-heart}
and~\ref{c16:lem-killed}. Let $\mathcal C$ be any essentially small full
abelian subcategory of it closed under kernels, cokernels and finite
sums. Any given set of objects can be included in $\mathcal C$, since in
a locally small category closing under these operations requires only
countably many steps of adjoining sets of objects. Put
\[
                    \nu(X)=4C\Re Z(X)+\alpha(X).
\]

\begin{theorem}\label{thm:latsector}
There is an additive $k$-linear functor $P$
as in Proposition~\ref{prop:latfreyd} for
this $\nu$. For $-\pi/4<X\le\pi/4$ it has
\begin{equation}\label{eq:latsectorlength}
                   \ell(PX)=4C\Re Z(X)+\alpha(X).
\end{equation}
It preserves every short exact sequence
whose three terms are in this sector. In
particular if a complex in $\mathcal C$ is
exact at a term and the short exact sequences
expressing the corresponding factorizations
through images and kernels have all terms
in this sector, exactness at that term
persists under $P$.
\end{theorem}

\begin{proof}
\proofstep{The bound \eqref{eq:latpositivepart}}
Let $\varphi=5\pi/24$ and let $k_1$ be the truncated cosine of
\eqref{eq:phaseintegration}. On the phase interval of the heart
\[
        2\cos v+1\le
               \frac{3}{\cos(11\pi/24)}\,k_1(v-\varphi):
\]
for $v\ge2\pi/3$ the left side is $\le0$, and for $v<2\pi/3$ we have
$|v-\varphi|\le11\pi/24$ and the left side is $\le3$. By
Theorem~\ref{thm:lattorsion} and \eqref{eq:phaseintegration}, for every
subobject $A$ of $X$,
\[
 \begin{split}
    \nu(A)&\le 2C\big(2\Re Z(A)+m(A)\big)\\
           &\le\frac{6C}{\cos(11\pi/24)}r_\varphi(A)
           \le\frac{6C}{\cos(11\pi/24)}r_\varphi(X).
 \end{split}
\]
The last inequality is Lemma~\ref{lem:trianglerank} for
$(X/A)[-1]\to A\to X$: the first term is above $3\pi/4>\varphi+\pi/2$,
so its projected rank is zero.

\proofstep{The sector}
Every quotient $Q$ in the heart of an object of the sector lies in the
sector, and $\Re Z(Q)\ge m(Q)\cos(\pi/4)$ by \eqref{eq:phaseintegration},
so
\[
   \nu(Q)\ge(4\cos(\pi/4)-2)C\,m(Q)\ge0 .
\]
Hence $d=\nu$ on the sector by Lemma~\ref{c16:lem-d}, and all assertions
follow from Proposition~\ref{prop:latfreyd}. For the last one compose the
surviving epimorphisms and monomorphisms to recover the two maps at the
given term.
\end{proof}

If $X=FE$ lies in this sector and $Z(X)=\sum_{j=0}^r c_j n_j(X)$ with
fixed $c_j$ and real $n_j(X)$, the length is exactly
\begin{equation}\label{eq:latsectorbox}
      \sum_{j=0}^r z_j n_j(X)+\alpha_0(E),
                        \qquad z_j=4C\Re c_j .
\end{equation}
The $z_j$ need not be nonnegative, and they can be fixed before
$\alpha_0$ if a common bound $C$ is available. To use this formula one
must verify the fibre and phase hypotheses in the actual categories and
the sector conditions on the complexes. Embedding the category with
length so constructed, or a category formed from it, into a family as in
Proposition~\ref{prop:fieldlimits} is a separate problem.

\section{The special parameter fibre in the word algebra}
\label{sec:latwordcut}

\sectionopening{In this section, we verify the categorical hypotheses of
Theorem~\ref{thm:lattorsion} for restriction of scalars from the special
parameter fibre (Lemma~\ref{c16:lem-F}, Lemma~\ref{lem:latchartcuts} and
Proposition~\ref{prop:latquotient}), and bound the functional on that
fibre (Proposition~\ref{prop:latfibrebound}); both are used in
Section~\ref{sec:latsectionfunctor}.}

We work on the incidence $X$ itself, before adjoining ordered roots or the
graph, with the embedding line $\mathcal H$ of degree $h$ with $r+1$
coordinates $x_0,\ldots,x_r$, $r\ge1$, the support $Z$ and the word
algebra $B=\mathcal W$ on $X$. For the later lifting argument the word
algebra may use the full symbol data of Theorem~\ref{thm:latproduct};
throughout we use the operators $\Psi_c(\phi_A)$ of the chosen word
algebra. Let $b_j$ be the leading coordinate in block $j$ of the
parameters and $a_v$ the other coordinates, with $j(v)$ their block index
and $l_j$ the block degree; so $\deg a_v=\deg b_{j(v)}$. Put
\[
          X_o=V((a_v)_v),\qquad
                  B_o=B/\sum_v a_v B .
\]
These elements are central with their given gradings. The sheaf quotient
is distinguished from any question of global saturation of this graded
presentation.

\subsection{The two finite categories}
\label{c16:finite}

\sectionopening{In this subsection, we define the restriction functor
$F:\mathcal D_0\to\mathcal D_{\rm amb}$ and show that it satisfies
\eqref{eq:lattorsionturn} with $\epsilon=\varepsilon/4$
(Lemma~\ref{c16:lem-F}).}

Use the finite categories of Section~\ref{sec:symadj} for $B$ and $B_o$,
with the same right coefficient ring $R$ and length; write
$\mathcal D_{\rm amb}$ for that of $B$ and $\mathcal D_0$ for that of
$B_o$. Restriction of scalars defines
\[
                    F:\mathcal D_0\to\mathcal D_{\rm amb}.
\]
These categories are $k$-linear via the action in degree zero of
$k=\overline{\mathbf F}_p$. The bar and polynomial constructions of
Sections~\ref{sec:symadj} and~\ref{sec:latpairing} use the prime field,
so no central embedding of $k$ in $R$ is needed.

\begin{lemma}\label{c16:lem-F}
\begin{enumerate}
\item $F$ is exact, also on the large categories, detects zero, and
preserves and reflects finiteness.
\item The Koszul complex of the $a_v$ on $B$ resolves $B_o$ on the
charts in every degree, and $\widetilde{B_o}=\widetilde B|_{X_o}$ as
algebra sheaves on $X_o$ (or its direct image, on $X$).
\item With the choices of Theorem~\ref{thm:sourcecuts} made in the
proof, $F$ satisfies \eqref{eq:lattorsionturn} with
$\epsilon=2d=\varepsilon/4<\pi/16$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Restriction of scalars preserves the actual chart complexes after
forgetting part of the scalar structure, so it descends to an exact
functor, also on the large categories. It detects zero and preserves and
reflects finiteness by Lemma~\ref{lem:raydetection}.

(2) By Proposition~\ref{prop:latregular} the special equations form a
regular sequence at all their common zeros on $X$, so
Proposition~\ref{prop:ambientpd} applies to $\widetilde B$ by
Theorem~\ref{thm:wordsregular}. Hence the Koszul complex of these
sections on $B$ resolves $B_o$ on the charts in every degree: localization
is exact, and on an embedding chart the degree modules are obtained from
degree zero by tensoring with the corresponding line bundles by
\eqref{eq:chartseveral}, so the sheaf calculation gives the assertion on
affine charts and all their intersections.

(3) Apply Proposition~\ref{prop:operatorpull} to the identity map on
$X$, using also its quotient clause for the equations $a_v$ to handle
$B_o$. Use Theorem~\ref{thm:sourcecuts} with common choices $b_0=0$,
$\varepsilon=1/10$ and $v$ in the scale formula large enough for both,
and also for Corollary~\ref{cor:alltwists} on the ambient category in the
degrees $l_j$. The functors $U=QD$ into the comparison category of the
product of lines take the same value on $E$ and $FE$. Hence the charges
agree and
\begin{equation}\label{eq:latquotientmass}
       m_0(E)\le m_\tau(UE)
                       \le m(FE)/\cos(\varepsilon/16).
\end{equation}
For either category the two implications \eqref{eq:rayphases} have
converses with the same losses in the reverse direction, by detection of
zero, exactly as in Lemma~\ref{lem:latheartrecover}(1); only the
implications and detection are used. Thus \eqref{eq:lattorsionturn}
holds with $\epsilon=2d=\varepsilon/4<\pi/16$.
\end{proof}

\subsection{The chart of the leading coordinates}
\label{c16:chart}

\sectionopening{In this subsection, we restrict to the subcategory
$\mathcal D$ on which the leading coordinates $b_j$ are invertible, where
the ratios $\tau_v=a_v/b_{j(v)}$ are defined, and show that it contains
the image of $F$ and is closed under cuts
(Lemma~\ref{lem:latchartcuts}).}

For a central homogeneous element $c\in B$ of degree $g$ and a complex
$X$ of graded left $B$-modules with commuting right $R$-action put
\[
          c_X:X\longrightarrow X(g),\qquad x\longmapsto cx .
\]
Since $c$ is central, $c_X$ is left $B$-linear; since the right
$R$-action commutes with the left $B$-action, $c_X$ is right $R$-linear;
it commutes with the differential and raises the grading by $g$. So $c_X$
is a map of complexes in the category of Section~\ref{sec:symadj}, and
$C_x(c_X)=c_{C_xX}$ because localization at the central coordinates
commutes with $c$. For every map of complexes or homotopy $f:X\to Y$,
\[
                        c_Y\,f=f(g)\,c_X ,
\]
as $f$ is left $B$-linear. If the cone of $s$ is null, this gives
$s(g)^{-1}c_Y=c_Xs^{-1}$. Hence $c$ is a natural transformation from the
identity to $(-)(g)$ on the quotient, in particular on
$\mathcal D_{\rm amb}$. Moreover $c_{X[1]}=c_X[1]$, $c_{X(g')}=c_X(g')$,
and $c$ acts on a mapping cone by $c$ on both terms; so for every
distinguished triangle $X\to Y\to Z\to X[1]$ the triple $(c_X,c_Y,c_Z)$ is
a morphism of triangles into the twisted triangle. For a second such
element $c'$ of degree $g'$,
\[
       c'_{X(g)}\,c_X=(cc')_X=c_{X(g')}\,c'_X ,
\]
and we write $(c^N)_X=c_{X((N-1)g)}\cdots c_{X(g)}c_X$.

Let $\mathcal D\subseteq\mathcal D_{\rm amb}$ be the full subcategory of
objects $X$ for which every $b_{j,X}:X\to X(l_j)$ is an isomorphism. It
is closed under isomorphisms and twists by naturality, under shifts since
$b_{X[1]}=b_X[1]$, and under cones: in a triangle the three maps $b_j$
form a morphism of triangles, and if two of them are isomorphisms so is
the third. So $\mathcal D$ is triangulated. Since
$\deg a_v=\deg b_{j(v)}$, on $\mathcal D$ we may define
\[
                  \tau_{v,X}=b_{j(v),X}^{-1}\,a_{v,X}\in\operatorname{End}(X),
\]
written $\tau_v=a_v/b_{j(v)}$; it is natural in $X\in\mathcal D$, as
$a_v$ and $b_{j(v)}^{-1}$ are. With $b=b_{j(v)}$, $a=a_v$ and
$T=(-)(l_{j(v)})$, naturality of $a$ applied to $b_X^{-1}:TX\to X$ gives
$a_Xb_X^{-1}=b_{TX}^{-1}a_{TX}$, and by induction on $N\ge1$
\begin{equation}\label{fix3:eq-taupower}
              \tau_v^N=\big((b^N)_X\big)^{-1}(a^N)_X
                       \qquad(X\in\mathcal D).
\end{equation}

\begin{lemma}\label{lem:latchartcuts}
The image of $F$ lies in $\mathcal D$ and is
killed by all $\tau_v$. More generally, if
$X\in\mathcal D_{\rm amb}$ and for every $v$
there is $N_v\ge1$ with $(a_v^{N_v})_X=0$, then
$X\in\mathcal D$ and $\tau_v^{N_v}=0$ on $X$ for every $v$. The
category $\mathcal D$ is closed under both
ambient cuts.
\end{lemma}
\begin{proof}
\proofstep{An invertibility criterion}
Fix one block, with leading coordinate $b$ and twist $T=(-)(l)$, $l$ its
degree. We claim that $b_X:X\to TX$ is invertible if for every nonleading
coordinate $a$ of the block there are $N_a\ge1$ and
$q_a\in\operatorname{End}(X)$ with
\begin{equation}\label{fix3:eq-criterion}
               (a^{N_a})_X=(b^{N_a})_X\,q_a .
\end{equation}
By naturality of $b^{N_a}$ also $(a^{N_a})_X=T^{N_a}(q_a)(b^{N_a})_X$.
Use the chart cohomology of Section~\ref{sec:symadj}, in every cochain
degree $i$ and all grading degrees together, valued in the Serre quotient
by length zero. It is a cohomological functor on the quotient, and a
central homogeneous $c$ acts on it by the image of $c_X$. Let
$M=H^i(X)$, and let $K$ and $C$ be the kernel and cokernel of
$b:M\to M(l)$. Then $b$ kills $K$ and $C$. By the second factorization
$a^{N_a}$ vanishes on $K$, since $b^{N_a}$ does; by the first it maps
$M$ into the image of $b^{N_a}$, which lies in that of $b$, so it kills
$C$. The central multiplications act on the mapping cone of $b_X$ termwise
and commute with the maps of its long exact sequence, so each cohomology
of the cone is an extension of such a $K$ by such a $C$, compatibly with
these actions. Hence $b^2$ and every $a^{2N_a}$ kill every cohomology of
the cone.

\proofstep{Powers of the coordinates}
For each embedding coordinate $x_n$ some power lies in the ideal
generated by $b^2$ and the $a^{2N_a}$. These sections are powers of the
coordinates of the block, which have no common zero, so on $D(x_n)$ they
have no common zero. The lines can differ: contract each section with
its own dual line on the affine chart $D(x_n)$; the resulting functions
generate the unit ideal there, because the nonvanishing opens cover;
write $1$ as their linear combination and clear powers of $x_n$ by
\eqref{eq:chartseveral}. So for every $n$ a power of $x_n$ is zero on the
cohomology of the cone in the quotient, and the cone is null by the
localization argument of Lemma~\ref{lem:raydetection}: on inverting
$x_n$ every component of cohomology is a directed union of images of
length zero; apply the chart filtration and idempotence. This proves the
claim.

\proofstep{Nilpotent objects and the image of $F$}
Let $X\in\mathcal D_{\rm amb}$ with $(a_v^{N_v})_X=0$ for every $v$. Then
\eqref{fix3:eq-criterion} holds in every block with $N_a=N_v$ for $a=a_v$
and $q_a=0$, so every $b_{j,X}$ is invertible and $X\in\mathcal D$. By
\eqref{fix3:eq-taupower},
\[
        \tau_v^{N_v}=\big((b_{j(v)}^{N_v})_X\big)^{-1}(a_v^{N_v})_X=0 .
\]
Now let $E\in\mathcal D_0$, represented by a complex of graded
$B_o$-modules. Then $FE\in\mathcal D_{\rm amb}$ by
Lemma~\ref{c16:lem-F}(1), and it is the same complex with $B$ acting
through $B\to B_o$. Since $a_v$ maps to zero in $B_o$, the map of
complexes $(a_v)_{FE}$ is zero. So the above applies with $N_v=1$:
$FE\in\mathcal D$ and $\tau_v=0$ on $FE$ for every $v$. As $\mathcal D$
is closed under isomorphisms and $\tau_v$ is natural, the same holds for
every object isomorphic to some $FE$.

\proofstep{Cuts}
For $X$ on the chart let $A\xrightarrow{i}X\to H$ be the cut at $t$.
Since $\operatorname{Hom}(A,H)=0$, the composite of $\tau_vi$ with
$X\to H$ vanishes, so $\tau_vi=iq_a$ for some
$q_a\in\operatorname{End}(A)$, where $a=a_v$ and $b=b_{j(v)}$. As
$a_X=b_X\tau_v$ on $X$, naturality of $a$ and $b$ gives
\[
                  T(i)a_A=a_X i=b_X\tau_v i=b_Xiq_a=T(i)b_A q_a .
\]
Postcomposition with $T(i)$ is injective here, since
$\operatorname{Hom}(A,(TH)[-1])=0$ as $TH>t-\pi/6$ by
Corollary~\ref{cor:alltwists} and $A\le t$. Hence $a_A=b_Aq_a$, which is
\eqref{fix3:eq-criterion} with $N_a=1$, and the claim gives the
invertibility of $b_A$ in each block, so $A\in\mathcal D$. Then
$H\in\mathcal D$, as $\mathcal D$ is closed under cones.
\end{proof}

Thus $\mathcal D$ inherits the slicing and charge by restriction, with the
ambient masses, since all the pieces used to compute them lie in
$\mathcal D$.

\subsection{Restriction by the Koszul complex}
\label{c16:koszul}

\sectionopening{In this subsection, we construct the operation
$L=B_o\otimes_BP(-)$ and verify the three hypotheses on $L$ of
Subsection~\ref{c16:special} (Proposition~\ref{prop:latquotient}).}

\begin{proposition}\label{prop:latquotient}
For $\mathcal D_0,\mathcal D,F$ above the
three hypotheses on $L$ of
Section~\ref{sec:lattorsion} hold. Consequently
$F$ preserves both phase bounds exactly and
every functional as in
Theorem~\ref{thm:lattorsion} extends to the
nilpotent heart with the stated estimate.
\end{proposition}
\begin{proof}
\proofstep{The comparison}
For a graded complex $M$ over $B$ put
\[
                   L(M)=B_o\otimes_B P(M),
\]
with $P$ the bar construction of Section~\ref{sec:latpairing}. Let
$K^\bullet$ be the Koszul complex of the $a_v$ on $B$, with degree-zero
term $B$, a complex of bimodules by centrality of the entries. On the
ambient large category restriction of scalars has the comparison
\begin{equation}\label{eq:latkoszulbar}
   K^\bullet\otimes_B M
       \ \longleftarrow\ K^\bullet\otimes_B P(M)
                       \ \longrightarrow\ F L(M)
\end{equation}
by the two augmentations, and both maps are isomorphisms there. The first
is a quasi-isomorphism since the Koszul terms are finite sums of shifts
of $B$ and the complex is bounded. On each chart the second is a
quasi-isomorphism by Lemma~\ref{c16:lem-F}(2) and termwise graded freeness
of $P(M)$ over $B$ after forgetting the right action. Here the bar
direction may be unbounded, but the augmented Koszul direction is
bounded, so exactness there in each degree of $P(M)$ gives exactness of
the direct sum total complex. Explicitly, start with the component of a
cycle in the last Koszul term, lift it from the preceding term, subtract
the total boundary and continue to the left; at the leftmost term
injectivity forces the last component to vanish. The finite chart
filtration gives the comparison.

\proofstep{Descent of $L$}
$L$ preserves homotopies and cones by the bar signs. For null $M$ the
left side of \eqref{eq:latkoszulbar} is null by its finite filtration by
twists, so $L(M)$ is null by detection under restriction of scalars, and
$L$ descends. For finite $M$ the same filtration and preservation of
finiteness by twists show that $L(M)$ is finite. So $L$ is an operation
from $\mathcal D$ to $\mathcal D_0$.

\proofstep{The Koszul map}
The natural map $M\to K^\bullet\otimes_B M$ is the inclusion of the
Koszul degree-zero term. It is the composite of second maps of triangles
obtained by successively adjoining equations, the first map at each step
being
\[
           T^{-1}V\xrightarrow{a_v}V,\qquad
                         T=(-)(l_{j(v)}).
\]
Starting on the chart, all intervening objects stay on it by closure
under twists and cones, and identifying $T^{-1}V$ with $V$ by $b_{j(v)}$
turns the first map into $\tau_v$. Thus \eqref{eq:latkoszulbar} gives a
Koszul map $\eta:M\to FL(M)$. Since inclusion of Koszul degree zero
commutes with the two comparison arrows, $\eta$ is also
\[
              M\ \longleftarrow\ P(M)
                 \ \longrightarrow\ F(B_o\otimes_B P(M))
\]
by augmentation and reduction.

\proofstep{The retraction}
For $M=FE$ the bar augmentation factors through reduction as a
$B_o$-linear map $c:B_o\otimes_B P(FE)\to E$, and the last description
gives $F(c)\eta=1_{FE}$. The hypotheses are verified; apply
Proposition~\ref{prop:lattorsionrigid} and Theorem~\ref{thm:lattorsion}.
\end{proof}

\subsection{The functional on the special fibre}
\label{c16:functional}

\sectionopening{In this subsection, we bound the functional $q_o$ of the
special fibre by the mass (Proposition~\ref{prop:latfibrebound}), so that
it may serve as $\alpha_0$ in Theorem~\ref{thm:lattorsion} and in
Section~\ref{sec:latsectionfunctor}.}

Let $J=\widehat P\subseteq X_o$ with its marking as in
Section~\ref{sec:latcoherent}. The construction of
Section~\ref{sec:latpairing} on $X_o$, with algebra $B_o$, test $\cO_J$
and its given marking, gives $q_o(V;J,A)$ for $V\in\mathcal D_0$; here
the bar resolution is over $B_o$ and the tensor with $\cO_J$ is taken on
$X_o$.

\begin{proposition}\label{prop:latfibrebound}
This gives additive charges on triangles of
$\mathcal D_0$ with
\begin{equation}\label{eq:latfibrebound}
               |q_o(V;J,A)|\le C\,m(FV),
\end{equation}
where $C$ can be chosen independently of
$R$ and $A$. In particular for each
$E\in\mathcal E$ either of
\[
               \alpha_0(V)=0,\qquad
               \alpha_0(V)=q_o(V;J,E)
\]
is allowed in Proposition~\ref{prop:latquotient}
with the same $C$.
\end{proposition}
\begin{proof}
\proofstep{The ingredients}
The proof on the ambient scheme works here without smoothness of the
whole special fibre. The chart description of $B_o$ and of the twists on
$X_o$ follows from Lemma~\ref{c16:lem-F}(2). The sheaf
$\widetilde B|_{X_o}$ is flat over $X_o$ at every point of $J$, since
$\widetilde B$ is flat along $Z$ by Theorem~\ref{thm:wordsregular}; so
the terms of the sheafified bar resolution have the required flatness.
The operators $b_A$ on $J$ of the proof of Theorem~\ref{thm:latpairing}
descend, since the quotient by the equations already acts there, and
commute with the differentials and induced maps. The local projective
dimensions of $\cO_J$ on $X_o$ are uniformly bounded: at points of $J$
use the Koszul resolution for the remaining regular equations of
Proposition~\ref{prop:latregular}; off $J$ the sheaf is zero.

\proofstep{The estimate}
These facts give the two comparisons of Lemma~\ref{lem:latretract}, with
as many initial steps as this bound on the projective dimension; all
covers by negative twists and the cochain splitting there work on $X_o$,
using the restrictions of the embedding coordinates. So
\eqref{eq:latpairbound} applies with a list $\Lambda$ fixed by $\cO_J$ on
$X_o$. More directly, the bound before the last mass comparison there is
\[
             \left(\sum_{n\in\Lambda}3^{r|n|}\right)
                  T(UV)
       \le   \frac{\sum_{n\in\Lambda}3^{r|n|}}
                       {c_{\mathbf z}\cos(\varepsilon/16)}
                                                     m(FV),
\]
where $UV=U(FV)$ under the identification of the two comparison functors.
This gives \eqref{eq:latfibrebound}. The denominator, finiteness and
additivity arguments of Theorem~\ref{thm:latpairing} use only this bound
and the long exact sequences with operators.
\end{proof}

\section{Preservation of finite exact complexes on the special fibre}
\label{sec:latsectionfunctor}

\sectionopening{In this section, we keep the choices of
Section~\ref{sec:latwordcut} and the two choices of $\alpha_0$ in
Proposition~\ref{prop:latfibrebound}, and construct a functor
$\mathsf S$ on a class of graded modules with nilpotent parameter
sections (Theorem~\ref{thm:latsectionfunctor}), combining
Theorem~\ref{thm:latsector} with Lemma~\ref{lem:latpurewindow}. Its
exactness is tested on one finite list of degrees. We give the argument
in the right module category constructed in this paper;
Section~\ref{sec:latlargering} treats arbitrary small coefficient
categories.}

\subsection{Cohomology in a fixed interval of degrees}
\label{c16:pure}

\sectionopening{In this subsection, we show that purity of the chart
cohomology in the degrees $0\le n\le b_1$ forces finiteness, phases in
$(-\pi/4,\pi/4]$ and a linear formula for the charge
(Lemma~\ref{lem:latpurewindow}).}

Let $H^q_n(V)$ be the chart cohomology of the ray in the Serre quotient,
as in Lemma~\ref{lem:raydetection}. For an object $V$ of the large
ambient category consider the condition
\begin{equation}\label{eq:latpurewindow}
      H^q_n(V)=0\ (q\ne0),\qquad
       \ell H^0_n(V)<\infty
                        \qquad(0\le n\le b_1),
\end{equation}
where $b_1$ is fixed by Section~\ref{sec:transfercuts} with $b_0=0$ and
the common slicing parameters of Section~\ref{sec:latwordcut}.

\begin{lemma}\label{lem:latpurewindow}
Under \eqref{eq:latpurewindow} the object
$V$ is finite and has phases in
$(-\pi/4,\pi/4]$. There are coefficients
$\gamma_n\in\C$ independent of $V,R$ such that
\begin{equation}\label{eq:latpurebox}
                    Z(V)=\sum_{n=0}^r \gamma_n\,\ell H^0_n(V).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Finiteness and the charge}
Apply \eqref{eq:windowformula} on the two boxes with vertices $a$ and
$c_0\mathbf1+a$, $a\in\{0,1\}^r$. All shifts $d_\rho(a)$ in the formula of
Proposition~\ref{prop:orderedbasis} lie in $[0,r]$, so on each box the
cohomology of $UV$ is concentrated in degree zero, of finite length.
Hence $V$ is finite by Lemma~\ref{lem:raydetection}, and by
\eqref{eq:linecharge}
\[
      \gamma_n=\sum_{a\in\{0,1\}^r}
             \#\{\rho:d_\rho(a)=n\}
                          z^{|a|}(1-z)^{r-|a|},
\]
with $z$ as in the common slicing.

\proofstep{Phases}
On the first box $UV\le0$ for the standard slicing, so $UV\le r\arg z<d$
for $\tau$ by \eqref{eq:standardlower}. On the second box
$UV(c_0\mathbf1)>-d$ for the standard slicing, so by
\eqref{eq:standardupper} with parameter $z-c_0$ and
\eqref{eq:linecovariance}
\[
                 UV>_\tau -d+r\arg(1+c_0-z)>-2d,
\]
using \eqref{eq:farangles} at both ends. Returning from $U$ with loss at
most $d$ as in Section~\ref{sec:latwordcut} gives $-3d<V\le2d$, as
required.
\end{proof}

\subsection{The functor}
\label{c16:functor}

\sectionopening{In this subsection, we construct the functor $\mathsf S$
on a category $\mathcal P$ of graded modules subject to two conditions,
and show that it turns complexes exact in the degrees $nh$,
$0\le n\le b_1$, into exact complexes
(Theorem~\ref{thm:latsectionfunctor}).}

Let $\mathcal P$ be any essentially small $k$-linear additive category of
graded $B$-modules with commuting right $R$-action and degree-preserving
maps, with $k$ acting by the central scalars of $B$. Require for each
$M\in\mathcal P$:
\begin{enumerate}
\item for each $v$ there is $N$ with $a_v^N=0$ on $M$ in every degree;
\item the module in cochain degree zero satisfies
\eqref{eq:latpurewindow}, and the chart augmentation
$M_{nh}\to H^0_n(M)$ is an isomorphism in the length quotient for
$0\le n\le b_1$.
\end{enumerate}
The second condition holds if all nonnegative ray pieces are sections of
finite length with vanishing higher chart cohomology.

\begin{theorem}\label{thm:latsectionfunctor}
There are real constants $z_0,\dots,z_r$ and an interval $[0,b_1]$,
independent of $R,\mathcal P$ and the choice of $\alpha_0$, and an
additive $k$-linear functor $\mathsf S$ from $\mathcal P$ into an
essentially small $k$-linear abelian category with faithful finite
length, such that:
\begin{enumerate}
\item for every $M$ killed by all $a_v$, with $M_o$ the same module over
$B_o$,
\begin{equation}\label{eq:latsectionvalue}
       \ell(\mathsf S M)
          =\sum_{n=0}^r z_n\,\ell(M_{nh})+\alpha_0(M_o);
\end{equation}
\item if, for some integer $l\ge0$, a complex
\[
           0\to M^0\xrightarrow{d^0} M^1
                     \to\cdots\to M^{l+1}
\]
in $\mathcal P$ is exact through $M^l_{nh}$ in the length quotient for
every $0\le n\le b_1$, then its image is exact through $\mathsf S M^l$.
In particular a sequence in $\mathcal P$ with zero composites which is
short exact in the degrees $nh$, $0\le n\le b_1$, becomes short exact.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{The functor}
The images of $M\in\mathcal P$ in the ambient category are finite by
Lemma~\ref{lem:latpurewindow}, belong to $\mathcal D$ by
Lemma~\ref{lem:latchartcuts}, and are nilpotent there by definition of
the ratios $\tau_v$; they lie in the sector of
Theorem~\ref{thm:latsector}. Take a full abelian subcategory of the
nilpotent heart as in that theorem containing these objects, and let
$\mathsf S$ be the composite with its functor $P$; all operations on
morphisms here are $k$-linear. For killed $M$ we have $FM_o=M$ in the
ambient category, and $M_o$ is finite by reflection. Now
\eqref{eq:latsectorbox} and \eqref{eq:latpurebox} with
$z_n=4C\Re \gamma_n$, where $C$ is the common bound of
Proposition~\ref{prop:latfibrebound}, give \eqref{eq:latsectionvalue}.

\proofstep{Factorization of the complex}
Regard the complex as a complex in the heart. Put $K^0=M^0$ and
inductively factor $d^j$ through the preceding cokernel to get
$K^j\to M^{j+1}$; for $j=0$ this is $d^0$. This map is injective on
$H^0_n$ for $0\le n\le b_1$: for $j=0$ by hypothesis, and for $j>0$ by
\[
            H^0_n(K^j)
                   =\operatorname{coker}H^0_n(d^{j-1})
\]
and exactness at $M^j_{nh}$. By the long exact sequence the cone of
$K^j\to M^{j+1}$ is then pure in the sense of \eqref{eq:latpurewindow},
with zeroth cohomology the new cokernel; for this identification use that
$H^0_n(M^j)\to H^0_n(K^j)$ is onto. This also gives the induction
assertion at the next step.

\proofstep{The cone}
This cone is in $\mathcal D$ and is nilpotent. Indeed, in a triangle of
objects on the chart, if two terms are nilpotent so is the third: rotate
the unknown term into the middle; a power killing the last term factors
on the middle term through the first, by naturality and the Hom
sequence, and a further power kills the composite. The ratios commute
with shifts, as do the multiplications and their inverses. By
Lemma~\ref{lem:latpurewindow} the cone lies in the same sector, so the
triangle is a short exact sequence in the heart. This proves monicity and
identifies the cone with the cokernel $K^{j+1}$. The next map out of
$K^{j+1}$ is defined since $d^{j+1}d^j=0$ and $M^j\to K^j$ is epic. We
use this for $0\le j\le l$, omitting the last factorization if there is
no further map.

\proofstep{Exactness}
Theorem~\ref{thm:latsector} preserves all these short exact sequences,
and composing their maps gives exactness in the stated range. For the
last assertion append a zero term after the three terms of the sequence.
\end{proof}

A single $\mathsf S$ serves all finite complexes in $\mathcal P$. The
constants depend only on the two graded algebras, the coordinates, the
test and the comparison data, and no bound on the exponent of nilpotence
across $\mathcal P$ is imposed. Extending the construction to the
coefficient categories needed after successive applications of such
functors requires an additional argument (Section~\ref{sec:latlargering}).

\section{Arbitrary small coefficient categories}
\label{sec:latlargering}

\sectionopening{In this section, we show that every essentially small
$k$-linear abelian category with faithful finite length has an exact
faithful length-preserving functor to right modules over a $k$-algebra
(Theorem~\ref{thm:latlargering}), so that
Theorem~\ref{thm:latsectionfunctor} may be applied again to the abelian
category produced by a first application. Faithful real length does not
force exact sequences to split: for the usual length on finite
dimensional $k[t]/t^2$-modules and the submodule $t\,k[t]/t^2$ of the
free module of rank one, a section of reduction modulo $t$ would send
$1$ to a unit killed by $t$. We construct a different module realization,
from a length defined by precomposition (Subsection~\ref{c16:prec}) and a
compatible refinement of countable towers (Subsection~\ref{c16:tower}),
and prove the required convergence directly
(Subsection~\ref{c16:exact}).}

\begin{theorem}\label{thm:latlargering}
For any essentially small $k$-linear abelian category
$\mathcal E$ with faithful finite additive length
$\delta$ there exist a unital $k$-algebra $R$,
a length $\ell$ in $[0,\infty]$ on all right
$R$-modules and an exact faithful $k$-linear functor
\[
                  W:\mathcal E\longrightarrow
                              \mathrm{Mod}\text{-}R,
             \qquad \ell(WX)=\delta(X).
\]
The length is zero at zero and satisfies
Proposition~\ref{prop:largelength} and Lemma~\ref{lem:producterror}.
Faithfulness is asserted for $W$ and for $\delta$, not for $\ell$ on
arbitrary right modules.
\end{theorem}

\subsection{A length from precomposition}
\label{c16:prec}

\sectionopening{In this subsection, we define, on a category $\mathcal Q$
of sequences of test objects, the defect $c$ of an arrow
(Lemma~\ref{c16:lem-cover}) and the length \eqref{eq:latorder} of right
modules over its category algebra (Lemmas~\ref{lem:latorderadd}
and~\ref{c16:lem-H}).}

Let $\mathcal B$ be a locally small $k$-linear abelian category with an
additive length $\lambda$ with values in $[0,\infty]$ and $\lambda(0)=0$.
For an arrow $f$ put $c(f)=\lambda(\operatorname{coker}f)$. Since
$\operatorname{coker}(gf)$ surjects onto $\operatorname{coker}g$ with
kernel a quotient of $\operatorname{coker}f$,
\[
                  c(g)\le c(gf)\le c(g)+c(f).
\]
An arrow $P\to Z$ \emph{covers} $Z$ if its cokernel has length zero. Fix
a set $\{P_a:a\in I\}$ containing $0$, closed under finite direct sums up
to isomorphism, such that every subobject of a member is covered by a
member.

Fix a free ultrafilter $\mathcal U$ on $\mathbb N$, and let $\mathcal Q$
be the $k$-linear category with objects all sequences
$A=(P_{a_i})_{i\ge0}$ and morphisms
\[
         \operatorname{Hom}_{\mathcal Q}(A,B)
             = \prod_i \operatorname{Hom}_{\mathcal B}
                  (A_i,B_i)\big/\!\sim_{\mathcal U},
\]
where $\sim_{\mathcal U}$ is equality on a set in $\mathcal U$.
Composition and addition are indexwise, and
$c(f)=\lim_{\mathcal U} c(f_i)$, which exists in the compact interval
$[0,\infty]$. The inequalities $c(g)\le c(gf)\le c(g)+c(f)$ survive,
since addition is continuous on $[0,\infty]$. No length bound on the
sequences is imposed. We also use the \emph{ordinary version}, in which
the index set is a singleton with its principal ultrafilter.

\begin{lemma}\label{c16:lem-cover}
\begin{enumerate}
\item For $f:A\to B$ and $g:D\to B$ in $\mathcal Q$ there are
$u:E\to A$ and $v:E\to D$ with $fu=gv$ and
\begin{equation}\label{eq:latpreimagecost}
                  c(u)+c([f,g])\le c(g),
       \qquad [f,g]:A\oplus D\longrightarrow B .
\end{equation}
\item For $g:D\to A\oplus B$ in $\mathcal Q$ with components $g_1,g_2$
there is $j:E\to D$ with
\begin{equation}\label{eq:latprojectioncost}
               c(g_1j)+c(g_2)=c(g),\qquad g_2j=0 .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Both constructions are componentwise. (1) Cover the pullback, a
subobject of $A_i\oplus D_i$, and take the two projections. Before
covering, the cokernel of the projection to $A_i$ is the image of $A_i$
in $\operatorname{coker}g_i$, and dividing $\operatorname{coker}g_i$ by
this image gives $\operatorname{coker}[f_i,g_i]$. A preceding cover
leaves cokernel lengths unchanged. (2) Choose $j$ covering the kernel of
$g_2$ at every index. Then $\operatorname{coker}g_i$ surjects onto
$\operatorname{coker}(g_2)_i$ with kernel the cokernel of
$\ker(g_2)_i\to A_i$, the first projection; again a cover suffices.
\end{proof}

Let $S$ be the category algebra of $\mathcal Q$ over $k$ with a unit
adjoined:
\[
   S=k\oplus\bigoplus_{A,B}\operatorname{Hom}_{\mathcal Q}(A,B),
\]
with the evident scalar actions and with product $gf$ the composite when
defined and $0$ otherwise. Let $e_B\in S$ be the idempotent $1_B$; an
arrow $f:A\to B$ maps $Me_B$ to $Me_A$ on any right $S$-module $M$. Set
\begin{equation}\label{eq:latorder}
    o_B(x)=\inf_{\substack{f:A\to B\\xf=0}} c(f)
          \quad(x\in Me_B),\qquad
     \ell(M)=\sup_{B,\ x\in Me_B} o_B(x).
\end{equation}
The zero arrow is always available. The value $o_B(x)$ is unchanged in a
larger module and does not increase under homomorphisms. If $M\to N$ is
onto, so is $Me_B\to Ne_B$, by multiplying any lift by $e_B$. Hence
$\ell$ is monotone on subobjects and quotients, and $\ell(0)=0$ by using
identities.

\begin{lemma}\label{lem:latorderadd}
The length \eqref{eq:latorder} is additive on short
exact sequences and continuous on directed unions.
It is the supremum over cyclic submodules.
For a module map $M\to N$, $x\in Me_B$ with image
$\bar x$ and $f:A\to B$ with $\bar x f=0$ one has
\begin{equation}\label{eq:latorderineq}
                    o_A(xf)+o_B(\bar x)\le o_B(x).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Subadditivity}
Let $L\subseteq M$, $N=M/L$, $x\in Me_B$ with image $\bar x$, and
$f:A\to B$ with $\bar xf=0$. Then $xf\in Le_A$, and $xfu=0$ for every
$u$ annihilating $xf$, so
\[
   o_B(x)\le c(f)+o_A(xf)\le c(f)+\ell(L).
\]
The infimum over $f$ and then the supremum over $B,x$ give
$\ell(M)\le\ell(L)+\ell(N)$.

\proofstep{Superadditivity}
Let $y\in Le_A$ and $z\in Ne_B$, lift $z$ to $x\in Me_B$, and put
$w=y\pi_1+x\pi_2\in Me_{A\oplus B}$, with $\pi_1,\pi_2$ the two
projections. If $wg=0$ then $zg_2=0$ in the quotient, and multiplying by
$j$ of \eqref{eq:latprojectioncost} gives $yg_1j=0$. Hence
$o_A(y)+o_B(z)\le c(g_1j)+c(g_2)=c(g)$. The infimum over $g$ and the
suprema give $\ell(L)+\ell(N)\le\ell(M)$. The statements on unions and
cyclic submodules follow since $\ell$ is computed from individual
elements.

\proofstep{The inequality \eqref{eq:latorderineq}}
For $g$ annihilating $x$ take $u,v$ as in \eqref{eq:latpreimagecost}.
Then $xfu=xgv=0$, and $\bar x[f,g]=0$ by additivity on arrows and the two
projection maps. So the left side of \eqref{eq:latorderineq} is at most
$c(u)+c([f,g])\le c(g)$.
\end{proof}

For an object $Z$ of $\mathcal B$ let $H(Z)$ be the right $S$-module
\[
     H(Z)=\bigoplus_{B\in\mathcal Q}
          \left(\prod_i\operatorname{Hom}_{\mathcal B}
                         (B_i,Z)\big/\!\sim_{\mathcal U}\right),
\]
acting by precomposition, a nonmatching factor acting as zero.

\begin{lemma}\label{c16:lem-H}
Postcomposition makes $H$ a $k$-linear functor preserving kernels. If $Z$
is covered by a member, then
\begin{equation}\label{eq:latHlength}
                        \ell(H(Z))=\lambda(Z).
\end{equation}
The same holds for the ordinary version.
\end{lemma}
\begin{proof}
$H$ preserves kernels, since equality on a set in $\mathcal U$ suffices
to factor through a kernel there, with zero at the other indices, and a
finite direct sum of such factorizations suffices for each element. For
\eqref{eq:latHlength}, an element $x\in H(Z)e_B$ consists of maps
$x_i:B_i\to Z$; covering their kernels gives an annihilator $f$ of $x$
with $c(f)\le\lambda(Z)$, by the length of the images. For the lower
bound take $B,x$ constant at a covering arrow. If $xf=0$ then on a set in
$\mathcal U$
\[
             \lambda(Z)=c(x_i f_i)\le c(x_i)+c(f_i)=c(f_i).
\]
These arguments also hold for the ordinary version.
\end{proof}

\subsection{One compatible refinement of a countable tower}
\label{c16:tower}

\sectionopening{In this subsection, we refine a countable tower of arrows
of bounded defect by a single arrow (Lemma~\ref{c16:lem-tower}) and
deduce the conclusions of Proposition~\ref{prop:largelength} and
Lemma~\ref{lem:producterror} for the length \eqref{eq:latorder}
(Proposition~\ref{prop:latlargediag}).}

\begin{lemma}\label{c16:lem-tower}
In the free ultrafilter version let
\[
        T_n:A_n\to B,\qquad t_n:A_{n+1}\to A_n,
         \qquad T_{n+1}=T_n t_n,\qquad c(T_n)<C
\]
with a fixed finite $C$. Then there are arrows $G:E\to B$ and
$g_n:E\to A_n$ with
\begin{equation}\label{eq:latcommondiag}
            c(G)\le C,\qquad G=T_ng_n,\qquad
                         g_n=t_ng_{n+1}\quad(n\ge0).
\end{equation}
\end{lemma}
\begin{proof}
Take representatives of $T_0,t_0,t_1,\ldots$ and form all $T_n$ by
componentwise composition. At index $i$ take the largest $j(i)\le i$ with
$c(T_{j(i),i})\le C$, using zero when none exists. For each fixed $n$
there is a set in $\mathcal U$ on which $i\ge n$ and $c(T_{n,i})\le C$;
there $j(i)$ exists and $j(i)\ge n$. Put $E_i=A_{j(i),i}$,
$G_i=T_{j(i),i}$, and let $g_{n,i}$ be the transition from level $j(i)$
to level $n$ if defined, zero otherwise. The identities hold for each
fixed $n$ on a set in $\mathcal U$, giving \eqref{eq:latcommondiag}. This
is where arbitrary sequences of test objects are needed.
\end{proof}

\begin{proposition}\label{prop:latlargediag}
For this $S,\ell$ all the conclusions of
Proposition~\ref{prop:largelength} and
Lemma~\ref{lem:producterror} hold.
\end{proposition}
\begin{proof}
\proofstep{The formula \eqref{eq:lengthquot}}
Let $M_n$ decrease in $M$ with $\bigcap_nM_n=0$. It suffices to prove
$\ell(M)\le L=\sup_n\ell(M/M_n)$ when $L<\infty$. Fix $x\in Me_B$, let
$x_n$ be its image in $M/M_n$, put $\gamma_n=o_B(x_n)\le L$, and choose
$\epsilon_n>0$ with $\sum_n\epsilon_n<\epsilon$. Start with $T_0:A_0\to B$
annihilating $x_0$ with $c(T_0)\le\gamma_0+\epsilon_0$. Given $T_n$
annihilating $x_n$, \eqref{eq:latorderineq} for $M/M_{n+1}\to M/M_n$
gives
\[
           o_{A_n}(x_{n+1}T_n)\le\gamma_{n+1}-\gamma_n .
\]
Choose $t_n$ annihilating $x_{n+1}T_n$ with
$c(t_n)\le\gamma_{n+1}-\gamma_n+\epsilon_{n+1}$ and put
$T_{n+1}=T_nt_n$. It annihilates $x_{n+1}$ and
$c(T_{n+1})\le\gamma_{n+1}+\sum_{j=0}^{n+1}\epsilon_j$. By
Lemma~\ref{c16:lem-tower} there is a common refinement $G$ with
$c(G)\le L+\epsilon$. Then $xG\in\bigcap_n M_n=0$, so
$o_B(x)\le L+\epsilon$; let $\epsilon\to0$ and take suprema. Applied to
the kernels of the projections of a countable product onto the products
of its first $n$ factors, \eqref{eq:lengthquot} gives the length of the
product, and directed continuity gives the formula for sums.

\proofstep{Towers}
For a tower of module maps $f_i:M_{i+1}\to M_i$ use the notation
$P,D,D_n$ of Lemma~\ref{lem:producterror}. The kernel estimate uses only
\eqref{eq:lengthquot} and additivity, so its proof there applies. For the
cokernel assume $L=\sum_{i\ge n}\ell(\operatorname{coker}f_i)<\infty$.
Fix an element in the $e_B$ component of the cokernel and lift it to
\[
           (b,a)\in Pe_B\oplus M_n e_B .
\]
Set $A_n=B$, $T_n=1_B$, $y_n=a$. Recursively choose $t_i:A_{i+1}\to A_i$
killing the class of $y_i-b_iT_i$ in $\operatorname{coker}f_i$, with
$c(t_i)\le\ell(\operatorname{coker}f_i)+\epsilon_i$; put
$T_{i+1}=T_it_i$ and lift to $y_{i+1}\in M_{i+1}e_{A_{i+1}}$ with
\[
               f_i(y_{i+1})=(y_i-b_iT_i)t_i .
\]
Again $c(T_i)<L+\epsilon$. Apply Lemma~\ref{c16:lem-tower} to the tower
beginning at $n$. With $x_i=y_i g_i$ for $i\ge n$ one gets $x_n=aG$ and
$x_i-f_i(x_{i+1})=b_i G$; solve backwards by this last relation for
$i<n$. This gives $D_n x=(b,a)G$, so $G$ annihilates the original class
and $c(G)\le L+\epsilon$. The infimum and supremum give the stated bound.
The last assertion of Lemma~\ref{lem:producterror} follows by projection.
\end{proof}

\subsection{Making the realization exact before localization}
\label{c16:exact}

\sectionopening{In this subsection, we prove Theorem~\ref{thm:latlargering}
by applying the construction of Subsection~\ref{c16:prec} twice, the
second time to injective modules without nonzero null submodules
(Lemma~\ref{c16:lem-inj}).}

Let $S$ and $\ell$ be as in Subsection~\ref{c16:prec}, for the ordinary
or the free ultrafilter version. Call a right $S$-module \emph{null} if
its length is zero.

\begin{lemma}\label{c16:lem-inj}
Every right $S$-module $M$ has a largest null submodule $T(M)$, and
$M/T(M)$ has no nonzero null submodule. There is a map $M\to A$ with null
kernel into an injective module $A$ with no nonzero null submodule.
\end{lemma}
\begin{proof}
\proofstep{The null submodule}
$T(M)$ is the sum of all null submodules, which is null by finite
additivity on exact sequences and directed continuity
(Lemma~\ref{lem:latorderadd}). Then $M/T(M)$ has no nonzero null
submodule, by taking inverse images.

\proofstep{An injective module}
Put $V=M/T(M)$ and embed $V$ in $J=\operatorname{Hom}_k(S,V)$ by
$v\mapsto(s\mapsto vs)$, with $(\phi a)(s)=\phi(as)$. Evaluation at the
unit identifies module maps into $J$ with vector space maps into $V$, the
inverse sending $h$ to $x\mapsto(s\mapsto h(xs))$. Thus $J$ is injective
by extension of linear maps. By unions of chains choose a maximal
submodule $A\subseteq J$ with $V\subseteq A$ and $A\cap T(J)=0$, and a
maximal submodule $N$ with $N\cap A=0$. Extend the map on $A\oplus N$
equal to the identity on $A$ and zero on $N$ to an endomorphism $u$ of
$J$. Then $u^{-1}T(J)\supseteq N$ and $u^{-1}T(J)\cap A=0$, hence
$u^{-1}T(J)=N$. So $\operatorname{im}u\cap T(J)=0$ and
$\operatorname{im}u\supseteq A$, hence $\operatorname{im}u=A$ by
maximality. Thus $A$ is a summand of $J$, hence injective, by extending
maps into $J$ and applying $u$. Take $M\to V\to A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:latlargering}]
\proofstep{The first construction}
Choose a small equivalent category. Use the ordinary version with
$\mathcal B=\mathcal E^{\rm op}$ and the family of all its objects, with
ring $S$ and functor $H$. By Lemma~\ref{c16:lem-H}, $H$ preserves kernels
and lengths. So in a short exact sequence in $\mathcal E^{\rm op}$ it
preserves exactness at the first two terms, and the cokernel of the last
map has length zero: subtract the lengths of the first two terms, which
are finite, to compute the length of the image.

\proofstep{The test family}
Use next $\mathcal B=(\mathrm{Mod}\text{-}S)^{\rm op}$ with the length
\eqref{eq:latorder}. Read in the opposite category, the maps of
Lemma~\ref{c16:lem-inj} give covers by the opposites of injectives
without nonzero null submodules. Choose a set of such objects covering
$H(X^{\rm op})^{\rm op}$ for every $X\in\mathcal E$, and close it under
finite direct sums, including zero; finite sums keep injectivity, by
extension coordinatewise, and the condition on null submodules, by
projection. Adjoin covers of representatives of all subobjects of these
objects and again close under finite sums. Iterate and take the union.
This is a set, since a fixed module has a set of quotients up to
isomorphism, and it satisfies the conditions on the family in
Subsection~\ref{c16:prec}.

\proofstep{Exactness and faithfulness}
Apply the sequence construction to this family, with ring $R$, length
$\ell$ and functor $H'$, and put
\[
                      W(X)=H'(H(X^{\rm op})^{\rm op}).
\]
Both constructions are $k$-linear and preserve the given lengths by
\eqref{eq:latHlength}. For an injective $A$ as above,
$\operatorname{Hom}_S(-,A)$ is exact and kills null modules. So it takes
the image under $H$ of a short exact sequence to a short exact sequence
in reverse order: one can end the image sequence at its last image, since
maps from this image to $A$ extend uniquely over the target by
injectivity and vanishing on the null quotient. These Hom spaces are
exactly those used in $H'$. Passing to their quotients by
$\sim_{\mathcal U}$ preserves exactness, by choosing lifts at each index
of a set in $\mathcal U$ and zero elsewhere, and the direct sum is exact.
Hence $W$ is exact before any localization of the module category. It
preserves lengths of images, which are positive for nonzero arrows; so
$W$ is faithful. Proposition~\ref{prop:latlargediag} gives the required
estimates.
\end{proof}

\section{Testing regularity inside the coefficient category}
\label{sec:latregularwindow}

\sectionopening{In this section, we return to the section functor of
Section~\ref{sec:latsectionfunctor} and replace its ring and length by
those of Theorem~\ref{thm:latlargering} (Lemma~\ref{lem:latgeneralring}).
In Subsection~\ref{c17:koszul} we express regularity by finite Koszul
complexes, which any exact faithful functor preserves and reflects
(Proposition~\ref{prop:latboxkoszul}); this gives the section functor in
an arbitrary coefficient category (Corollary~\ref{cor:latsectionarbitrary}),
used in Sections~\ref{sec:latweights} and~\ref{sec:latiteration}.}

\begin{lemma}\label{lem:latgeneralring}
Theorem~\ref{thm:latsectionfunctor} holds with the ring and length of
Theorem~\ref{thm:latlargering} in place of its own, with the same constants
$z_0,\dots,z_r$ and the same interval $[0,b_1]$.
\end{lemma}
\begin{proof}
\proofstep{The coefficient ring}
Use the same universe convention as in
Section~\ref{sec:symadj}, taking the category of
all diagrams under consideration and its localization
in a larger universe. The estimates \eqref{eq:sumerror} use additivity and
directed continuity. The proof of
Proposition~\ref{prop:convergence} and its quotient
version therefore applies by
Proposition~\ref{prop:latlargediag}.

\proofstep{Essential smallness}
Essential smallness of the finite
category at a point persists. In each
cohomology module of finite length choose a
countably generated submodule with quotient of
length zero. This is possible by directed continuity
applied to finitely generated submodules, taking
lengths within $1/j$ of the total length for
$j=1,2,\ldots$. In the complex choose cycles
lifting the generators and form a subcomplex.
At each subsequent step, for every cycle in
the current subcomplex which bounds in the
original complex, adjoin a primitive, closing
under module operations and differentials.
The union over countably many steps has cardinal
at most $\max(\aleph_0,|R|)$. Its inclusion
induces injections on cohomology with null
cokernels, and so is a denominator. Use the
same reduction on the middle complex of any
roof between finite objects. There is a set
of such bounded-size complexes up to isomorphism
and a set of roofs between any two fixed objects
after this reduction. Thus the essential smallness
argument following \eqref{eq:quiverpresentation}
applies starting at this point category.

\proofstep{Slicing at a point}
For the slicing at a point we use the assertion of
Proposition~\ref{prop:pointmodel}. Use ordinary good
truncations in the quotient by complexes of cohomology
of length zero. For a cut $t$ end the lower complex
with the kernel in degree $\lfloor t/\pi\rfloor$ and
begin the upper with the cokernel of the same
differential in the next degree. The cone of the
inclusion maps by a quasi-isomorphism to the latter
complex, as follows by taking cohomology. For
orthogonality, replace a target above the cut by
this upper truncation using a denominator. In a
fraction from a source below the cut use a denominator
on the source. Its intermediate complex has cohomology
of zero length above the cut, so one can precompose
with the lower truncation there by another denominator.
The numerator is now zero degree by degree. The
converse orthogonal descriptions follow by the cut
triangle and closure of the degree conditions under
summands.

\proofstep{Charge and mass}
Translation lowers degrees by one, and a piece concentrated in degree $j$
has charge $(-1)^j\ell H^j$.
Thus the charge and mass are the indicated alternating
and unsigned sums respectively, by refinement at
the finitely many phases of an object. The alternating
sum is additive by the long exact sequence and the
sector assertion uses that a half-open interval of
width $\pi$ contains at most one such phase.
Common phase bounds imply common degree bounds, so
Corollary~\ref{cor:quotconverge} applies. We make
no assertion of a splitting into these pieces.

\proofstep{Diagrams and the remaining argument}
The passage to the diagrams of
Section~\ref{sec:kronecker} uses just this base
slicing and convergence. At each step sums and
products of module complexes are still computed
termwise and the null hypotheses follow from
Proposition~\ref{prop:latlargediag}. All charge
coefficients and turn bounds of
Theorem~\ref{thm:lineslicing} are therefore
unchanged. In Section~\ref{sec:symadj} the ground
field in tensor products is $\mathbf F_p$ and the
right module action commutes with the structural
maps. The proofs use freeness on the graded
algebra side, computed after forgetting the
degree-zero right action, exactness of filtered
unions and the same sum and product properties
for lengths. In particular the bar constructions
and the bounds by finite lists of twists in
Sections~\ref{sec:latpairing} and~\ref{sec:latwordcut}
use no injectivity on the right. The rank in
Lemma~\ref{lem:latrank} uses arbitrary stable
subobjects of the abelian length quotient.
This proves the replacement through
Proposition~\ref{prop:latfibrebound}. The remaining
argument in Section~\ref{sec:latsectionfunctor}
uses only the cuts, charge, cohomology in the
length quotient and the abelian construction of
Theorem~\ref{thm:latsector}.
\end{proof}

\subsection{A finite complex at each twist}\label{c17:koszul}

\sectionopening{In this subsection, we define regularity of a graded
module by the finite complexes \eqref{eq:latboxkoszul}
(Definition~\ref{c17:def-regular}), compare it with the chart complexes
(Proposition~\ref{prop:latboxkoszul}), and obtain the section functor of
Section~\ref{sec:latsectionfunctor} on every coefficient category
(Corollary~\ref{cor:latsectionarbitrary}).}

Let $\mathcal E$ be as in Theorem~\ref{thm:latlargering}.
A graded left $B$-module in $\mathcal E$ has pieces
$M_g$ and arrows $y:M_g\to M_{g+a}$ for homogeneous
$y\in B_a$, $k$-linear in $y$ and satisfying the
unit and multiplication rules. All morphisms
preserve the grading and the actions. These modules
form a $k$-linear abelian category by taking kernels
and cokernels in each degree. As usual one may use
small models and work with a set of degrees and a
set of actions.

\begin{definition}\label{c17:def-regular}
For integers $n\ge0$, $t\ge1$ let $K^\bullet_{n,t}(M;g)$ be the complex
in $\mathcal E$ with
\begin{equation}\label{eq:latboxkoszul}
 K^j_{n,t}(M;g)=
       \bigoplus_{\substack{I\subseteq\{0,\ldots,r\}\\ |I|=j}}
                 M_{g+(n+tj)h},\qquad 0\le j\le r+1,
\end{equation}
$I=\emptyset$ included, whose differential maps the summand $I$ to the
summand $I\cup\{i\}$, $i\notin I$, by $(-1)^{|\{l\in I:l<i\}|}x_i^t$.
Call $M$ \emph{regular from $g$ along $h$} if $K^\bullet_{n,t}(M;g)$ is
exact for all $n\ge0$ and $t\ge1$.
\end{definition}

This is a complex since the $x_i$ commute. Its exactness is preserved by
every exact $k$-linear functor, and reflected if that functor is faithful.

\begin{proposition}\label{prop:latboxkoszul}
In any exact faithful $k$-linear realization in
modules, regularity from $g$ along $h$ is equivalent
to the chart augmentations
\[
         M_{g+nh}[0]\longrightarrow (C_xM)_{g+nh}
                   \qquad(n\ge0)
\]
being quasi-isomorphisms of ordinary complexes in
that realization. Here $[0]$ means placement in
degree zero.
\end{proposition}
\begin{proof}
\proofstep{Regularity gives the chart condition}
The maps from $t$ to $t+1$ on
\eqref{eq:latboxkoszul} multiply on summand $I$
by $\prod_{i\in I}x_i$. They commute with the
differentials. In the limit the empty term remains
unchanged and every other summand becomes the
degree $g+nh$ part after inverting the product,
by representing a fraction with denominator its
$t$-th power. Thus this limit is the augmented
chart complex, starting in degree zero with
$M_{g+nh}$. Exactness passes to the limit, since
each relation in the limit already holds at some finite $t$.

\proofstep{The converse}
Replace every summand in
\eqref{eq:latboxkoszul} by its chart complex.
All new twists are of the form $g+n'h$ with
$n'\ge0$. The map into the total complex is a
quasi-isomorphism by the finite filtration by
Koszul degree, using the usual sign for the
second differential. At each nonempty chart
intersection at least one $x_i$ is invertible.
Deletion of the index $i$ with the incidence
sign and multiplication by $x_i^{-t}$ contracts
the Koszul differential there. The two operations
with another index cancel by opposite signs and
the terms with index $i$ give the identity.
The filtration by chart degree now proves
acyclicity. Faithfulness reflects vanishing
of the cohomology objects of the original finite
complex.
\end{proof}

\begin{corollary}\label{cor:latsectionarbitrary}
Fix the geometry, the symbol data and the interval $[0,b_1]$ of
Theorem~\ref{thm:latsectionfunctor}. In any
$\mathcal E$ as above take the full subcategory
of graded $B$-modules regular from zero along $h$,
with each $a_v$ nilpotent uniformly in the degrees
of the individual module. There is an additive
$k$-linear functor $\mathsf S$ from this subcategory
to an essentially small $k$-linear abelian category
of faithful finite real length. It has the exactness
property of Theorem~\ref{thm:latsectionfunctor} for
complexes exact to the indicated extent in the
degrees $nh$, $0\le n\le b_1$, in $\mathcal E$.
For a killed module its value has length
\[
       \sum_{n=0}^{r} z_n\,\delta(M_{nh})
                           +\alpha_0(WM_o),
\]
using one fixed realization of
Theorem~\ref{thm:latlargering} and the same two
choices of correction as before.
\end{corollary}
\begin{proof}
Apply $W$ degreewise. The module relations and
zero composites are preserved. The chart
hypotheses hold before localization by
Proposition~\ref{prop:latboxkoszul}, and the
terms in the degrees $nh$, $0\le n\le b_1$, have the required lengths by
Theorem~\ref{thm:latlargering}. Apply
Lemma~\ref{lem:latgeneralring}. In the killed
case taking the action through $B_o$ commutes
with applying $W$.
\end{proof}

Thus $\mathsf S$ can be used for successive changes of category with the
same constants $z_n$. A common realization of several of its values in one
split category is constructed in Sections~\ref{sec:latiteration}
and~\ref{sec:latrealize}.

\section{The arc and the flat closure of a test}
\label{sec:latjets}

\sectionopening{In this section, we construct the graded modules to
which Corollary~\ref{cor:latsectionarbitrary} of
Section~\ref{sec:latregularwindow} is applied: one on the whole moving
fibre $D_*$, and for a cyclic test $Y$ one on the flat closure $D_Y$,
whose special fibre is the flat limit of the test
(Theorem~\ref{thm:latjetquot}). The quotient by the original equations
of the test at $t=0$ could have extra components on that fibre. The
lengths of these modules are computed in Section~\ref{sec:latweights}.}

\subsection{Coefficients and nilpotent parameters}\label{c17:coeff}

\sectionopening{In this subsection, we introduce the arc, the subschemes
$D_\xi\subseteq\bar X$, the category $\mathcal T(\mathcal A^-)$ of objects
with a nilpotent endomorphism, and the modules $N_\xi(U)$ of
\eqref{eq:latjetquot}, and we prove their exactness, vanishing and
regularity properties (Theorem~\ref{thm:latjetquot}).}

Use $X,Z,B,h,\mathcal H=\mathcal L_h$ as in
Section~\ref{sec:latwordcut}. Write $D=\dim X$
and let $s$ be the number of nonleading coordinates
$a_v$. Use $\mathcal R=k[[t]]$, $K=k((t))$ and
denote the assigned values of the affine parameter
coordinates by $\lambda_v\in t\mathcal R$,
algebraically independent as in \eqref{eq:latarc}.
The equations of the arc on
$\bar X=X\times_k\operatorname{Spec}\mathcal R$ are
\begin{equation}\label{eq:latgraphforms}
              f_v=a_v-\lambda_v b_{j(v)} .
\end{equation}
Their common zero scheme is the $X_{\mathcal R}$ of
Section~\ref{sec:latarc}: no leading coordinate vanishes
on it, since that would force the whole block to vanish. Use the indices $\xi=*$ and $\xi=Y$ for
the following closed subschemes of $\bar X$.
\begin{enumerate}
\item Take $D_*=X_{\mathcal R}$.
\item For an integral closed $Y\subseteq Z$ with
its sheet, take $D_Y$ to be the schematic closure
in $D_*$ of the generic pullback of $Y$. More
generally this choice is allowed for any closed
subscheme supported on the base of a sheet inside
$Z$, with a fixed such sheet.
\end{enumerate}

By Lemma~\ref{lem:latarcflat} and the construction
preceding Theorem~\ref{thm:latspecialize} the two
structure sheaves are $\mathcal R$-flat. Write
$V_\xi=\cO_{D_\xi}\otimes_{\mathcal R} k$ on $X_o$.
Thus $V_*=\cO_{X_o}$ and $V_Y=(\cO_Y)_0^{\rm fl}$.
In particular $D_Y$ lies on the constant pullback
of $Y$, including at nonreduced points. We use
direct image along closed immersions implicitly
when specifying an ambient space.

Take two split coefficient categories
$\mathcal A^-,\mathcal A^+$ as in
Section~\ref{sec:largelength}, with central field
$k$, and an additive $k$-linear functor
\[
                   W\longmapsto M(W)
\]
on $\mathcal A^-$ with values in graded $B$-modules
in $\mathcal A^+$. Use the functor given by
Theorem~\ref{thm:latproduct} with incoming scale
one, using the whole incoming category. Here and
below the use of that theorem is subject to its
hypotheses. The categories can be taken successively
by its enlargement assertion. Put
$\mathcal M(W)=\widetilde{M(W)}$ in the right module
realization of $\mathcal A^+$.
\begin{enumerate}
\item The functor is exact in every degree.
The modules are saturated. For $\mathcal L_g$
ample, $\mathcal M(W)(g)$ has no higher cohomology
and $\mathcal M(W)(-g)$ has no cohomology in
degrees $0\le i<D$. Here $(g)$ means tensoring by
$\mathcal L_g$. The sections in degree $g$ have
length
\begin{equation}\label{eq:latseedrho}
         \ell(W)\rho(g),\qquad
      \rho(g)=\lim_{\mathcal U} Q_e^{-D}
                      h^0(X,\mathcal L_g^{Q_e}),
\end{equation}
also for general $g$, by \eqref{eq:rootscale}.

\item The sheaves are flat along $Z$ by
Theorem~\ref{thm:seedaction}. For each fixed
coherent test supported there, tensoring with that
test gives the cohomology comparison of
Theorem~\ref{thm:compactcohom} with uniform vanishing
of higher cohomology at high twists. For a marking
the Boolean identities, commutation with word actions,
naturality, change of marking, and rank formulas
of Theorem~\ref{thm:compactcolour} hold. The
normalizing factor $\nu$ in that theorem is $\ell(W)$.
\end{enumerate}

Let $\mathcal T(\mathcal A^-)$ be the category of
objects $U$ of $\mathcal A^-$ endowed with a
nilpotent endomorphism denoted $t_U$. Maps commute
with the endomorphisms. This is an $\mathcal R$-linear
abelian category by polynomial evaluation at $t_U$
and by forming kernels and cokernels on the underlying
objects. It inherits their faithful finite length.
Every object is filtered by the images of powers of
$t_U$, with factors killed by $t$. We use $U$ also
for the underlying object.

Regard $\mathcal M(U)$ as an $\cO_{\bar X}$-module
by letting $t$ act by $\mathcal M(t_U)$. Explicitly
if $t_U^m=0$, this is a sheaf on
$X\times_k\operatorname{Spec} k[t]/t^m$, pushed
forward to $\bar X$. Set
\begin{equation}\label{eq:latjetquot}
  \mathcal N_\xi(U)=\mathcal M(U)
           \otimes_{\cO_{\bar X}}\cO_{D_\xi},\qquad
  N_\xi(U)_g=H^0(X,\mathcal N_\xi(U)(g)).
\end{equation}
Here the tensor product sheaf is viewed back on $X$
by the finite projection on the truncation.
All these operations commute with the right module
action. Twisted word actions descend since they are
linear over scalar functions and natural in $U$.

A statement holds \emph{for high $g$} if for each $g_0$ there is $n_0$
such that it holds for $g=g_0+nh$, $n\ge n_0$. When it holds uniformly in
other parameters, $n_0$ may depend on $g_0$ and the fixed geometric data.

\begin{theorem}\label{thm:latjetquot}
The functors $\mathcal N_\xi$ are exact on
$\mathcal T(\mathcal A^-)$ and are given at $t_U=0$
by $\mathcal M(U)\otimes_{\cO_X}i_{o*}V_\xi$.
The $N_\xi(U)$ are graded $B$-modules in
$\mathcal A^+$, satisfying \eqref{eq:latgraphforms}
with the indicated endomorphism. In particular
each $a_v$ acts nilpotently uniformly in the degrees
of each module. The following estimates hold.
\begin{enumerate}
\item For high $g$, uniformly in $U$, the sections
$N_\xi(-)_g$ are exact functors, and the higher
cohomology at $g$ vanishes. The modules are
regular from these $g$ along $h$.
\item For $\xi=*$ the thresholds are independent of
the arc, and for every $g_0$ one also has
\begin{equation}\label{eq:latjetdepth}
  H^i(X,\mathcal N_*(U)(g_0-nh))=0
                  \qquad (0\le i<D-s,\ n\gg0)
\end{equation}
uniformly in $U$ and the arc.
\item For $\xi=Y$ the Boolean projections on
$\mathcal M(U)\otimes\cO_Y$ descend to $\mathcal N_Y(U)$
and to graded $B$-linear idempotents on $N_Y(U)$.
They commute with changes of $U$ and with restrictions
to smaller tests, with the change of marking on changing sheets.
All conclusions in part~1 hold also for their images,
with the same thresholds for every projection.
\end{enumerate}
\end{theorem}

\begin{proof}
\proofstep{The resolution of $\cO_{D_*}$}
For $D_*$ use the Koszul complex of the $f_v$
with coefficients in $\mathcal M(U)$. Its term in
homological degree $j$ is the sum of the twists
by $-d_I$ for $|I|=j$, where
$d_I=\sum_{v\in I} l_{j(v)}$. At $t_U=0$ this
complex is exact in positive homological degrees
by Proposition~\ref{prop:ambientpd} and the
dimension bound of Proposition~\ref{prop:latregular}.
The two depth hypotheses for $\mathcal M(U)$
come from Theorem~\ref{thm:seedaction}. Degree zero
gives the displayed quotient.

\proofstep{The resolution of $\cO_{D_Y}$}
For $D_Y$ use a resolution of $\cO_{D_Y}$ on
$\bar X$ beginning with $\cO_{\bar X}$, continuing
by finite sums of negative embedding twists. The scheme
$\bar X$ is Noetherian since it is projective
over the power series discrete valuation ring.
For each coherent kernel choose finitely many
generators on every affine chart. A generator on
$x_i\ne0$ extends after multiplication by a large
power of $x_i$ to a global twisted section. On
each of finitely many charts this follows by
clearing a denominator, then on intersections
clear the differences of the extensions, killed
by powers of $x_i$ since they vanish on its open.
The resulting sections give a surjection from a
finite sum of negative twists. Repeat on its
kernel. All kernels are $\mathcal R$-flat, since
they are torsion-free over the discrete valuation
ring as submodules of flat modules on the affine
charts. Thus reduction modulo $t$ is still a
resolution, using also flatness of the last
quotient. Equivalently in each short exact
sequence reduction is exact on the left because
multiplication by $t$ on the quotient is injective.

Tensor this resolution with $\mathcal M(U)$. When
$t_U=0$ this amounts to tensoring the reduced
resolution on $X$ with $\mathcal M(U)$. At points
above the support use flatness of $\mathcal M(U)$
along $Z$. Elsewhere the reduced resolution is
split exact at each stalk by successively splitting
surjections onto free modules or their summands.
Thus again there is no positive homology.

\proofstep{Exactness in $U$}
In both cases the terms of the complexes are exact
functors of $U$. They are sums of twists of the
original exact functor, with all maps natural for
morphisms commuting with $t$. For a short exact
sequence of such objects take a common nilpotence
bound, so all calculations are on the same finite
thickening over $X$. The long exact homology sequence
and the filtration by powers of $t$ now give
vanishing of positive homology for every $U$.
The same sequence in degrees one and zero proves
exactness of $\mathcal N_\xi$. The degree-zero
identifications when $t_U=0$ follow by reduction
and right exactness of tensor product.

\proofstep{High twists}
At high $g$ the terms of either resolution after
tensoring and twisting by $g$ have vanishing higher
cohomology through homological degree $r+2$,
uniformly in $U$. Indeed only finitely many twists
are involved, and adding sufficiently many embedding
twists makes each line ample by the generation
argument of Lemma~\ref{lem:changebound} followed
by one more embedding twist. The assertion follows
from Theorem~\ref{thm:seedaction}. For $D_*$ these
twists are the fixed $g-d_I$, independent of the
arc. It follows that the higher cohomology of
$\mathcal N_\xi(U)(g)$ vanishes and that its
sections have the presentation by sections of
the first two terms. To see this, let $Z_0$ be
the resolved sheaf, $Z_{j+1}$ the kernel of the
surjection of term $j$ onto $Z_j$, using the
twisted resolution. For $i>0$ one has
$H^i(Z_j)=H^{i+1}(Z_{j+1})$ in the indicated
range. For $j=0,1,2$ this gives zero by the chart
width $r$, proving both assertions. Exactness of
sections on short exact sequences of $U$ follows
as well.

\proofstep{The bound \eqref{eq:latjetdepth}}
For $D_*$ and $g=g_0-nh$ with $n$ sufficiently
large every $d_I-g$ is ample. Each term then has
vanishing cohomology in degrees below $D$. Moving
from $Z_0$ to the last term takes at most $s$
steps and proves \eqref{eq:latjetdepth} by the
same sequences, using the injection
$H^0(Z_j)\hookrightarrow H^1(Z_{j+1})$ when
the sections of term $j$ vanish.

\proofstep{Sections and regularity}
The high sections are finite projectives over
the coefficient ring since their presentations
use maps of finite projectives. For any other
$g$ write sections as the kernel in
\[
     \bigoplus_i N_\xi(U)_{g+mh}
                  \longrightarrow
     \bigoplus_{i<j}N_\xi(U)_{g+2mh},\qquad
       (v_i)\longmapsto(x_i^m v_j-x_j^m v_i)_{i<j}
\]
with $m$ large. This identifies a section with
the tuple of its multiples by $x_i^m$, by gluing
on the corresponding opens. Thus these sections
too are finite projectives. All actions and
maps are morphisms in $\mathcal A^+$ by full
faithfulness there. The associated sheaf of
this section module recovers the given sheaf
by the clearing argument of Lemma~\ref{lem:changebound}.
Consequently Proposition~\ref{prop:latboxkoszul}
gives regularity at high degrees. The equations
\eqref{eq:latgraphforms} kill the sheaf and so
kill its sections, and $\lambda_v\in t\mathcal R$
gives the stated nilpotence.

\proofstep{The projections}
For $D_Y$ first quotient by the constant ideal
of $Y$. The projections there commute with $t_U$
by naturality and with all scalar multiplications,
hence with the action of $\cO_{\bar X}$. They
preserve the submodule generated by the ideal
of $D_Y$ and descend. Commutation with twisted
word actions is supplied by
Theorem~\ref{thm:compactcolour} on the constant
quotient and persists on the new quotient. For
$Y'\subset Y$ contraction of ideals from the
generic fibre gives $D_{Y'}\subset D_Y$. The
restriction map is induced by that on constant
quotients, where the change of marking assertion holds
on each part of the common support. This proves
the stated compatibilities. Formation of images
of natural idempotents splits each complex into
two summands, so exactness and vanishing hold
with the same bounds.
\end{proof}

In this construction the ideal sheaf resolution
is used only for its exactness and finite initial
terms. It requires no finite generation assumption
on a multigraded ring of sections of all positive
and negative line bundles.

\section{The two lengths and their marked correction}
\label{sec:latweights}

\sectionopening{In this section, we compute the lengths of the modules of
Section~\ref{sec:latjets} after any exact change of coefficients of fixed
scale: the marked charges by Tor sheaves on $J$
(Proposition~\ref{prop:latweighttor}), and the lengths after the section
functor of Corollary~\ref{cor:latsectionarbitrary} by the weights
\eqref{eq:latweightstar} and \eqref{eq:latweighttest}
(Theorem~\ref{thm:latweights}). This order in which the constants are
chosen is used in Section~\ref{sec:latiteration} to repeat the
construction in several independent variables.}

\subsection{The operators on the Tor sheaves}\label{c17:tor}

\sectionopening{In this subsection, we express the marked charges of the
modules $N_*(U)$ and $N_{Y,A}(U)$ by the Tor sheaves $T_j$ of
\eqref{eq:lattorjet} (Proposition~\ref{prop:latweighttor}).}

Write $N_{Y,A}(U)$ for the image of the projection
of $A$ on $N_Y(U)$ and $N_*(U)$ for the full
object of Theorem~\ref{thm:latjetquot}. We use a
twist $N(g)_l=N_{g+l}$. Let $P$ be an exact
$k$-linear functor of scale $c\ge0$ from all of
$\mathcal A^+$ into any essentially small $k$-linear
abelian category $\mathcal D$ of faithful finite
length, so $\ell(PX)=c\ell(X)$. Denote by $W'$
a choice of realization from
Theorem~\ref{thm:latlargering} on $\mathcal D$.
Use $\mathcal E$ again for the probability Boolean
algebra. For $t_U=0$ the modules in question are
killed by all the $a_v$, so can be used over $B_o$.
Take high $g$ as in Theorem~\ref{thm:latjetquot}.

\begin{proposition}\label{prop:latweighttor}
With $E,A\in\mathcal E$, the marked charge of
Proposition~\ref{prop:latfibrebound} satisfies
\begin{align}
 q_o\big(W'P(N_*(U)(g));J,E\big)
       &=c\ell(U)\mu(E)\chi_\infty(i_*\cO_J,g),
                                             \label{eq:latbaseq}\\
 q_o\big(W'P(N_{Y,A}(U)(g));J,E\big)
       &=c\ell(U)D_a(S_g,A;E),                 \label{eq:latmarkq}
\end{align}
where $t_U=0$, $Y\subseteq Z$ is integral with
its specified sheet, $S_g=(Y,\cO_Y\otimes\mathcal L_g)$
and $a$ denotes the chosen arc.
For any marked closed test $Y$ allowed in
Section~\ref{sec:latjets} the second identity
holds on defining $D_a$ by its flat-limit Tor
formula with the same two markings.
\end{proposition}

\begin{proof}
\proofstep{Change of coefficients}
Let
$R_+$ be the right coefficient ring of $\mathcal A^+$.
The proof of Lemma~\ref{lem:latextend} applies to
$W'P$ with target all right modules over the ring
of $W'$. In fact the extension is
$-\otimes_{R_+}W'P(R_+)$ with left action by
left multiplications. It agrees with $W'P$ on
finite free modules and their summands, and
exactness in that proof uses the splitting property
only for the source ring. Thus the extension is
exact, commutes with sums, scalar localization,
the bar and chart complexes and their cohomology.
Here the bar factors outside the coefficient
module are over the prime field, and the action
maps agree by construction. This also respects
sections on marked supports obtained from fractions
of word actions. A cohomology map between finite
projectives in the original realization has image length
$c\,\ell(\operatorname{im}\phi)$ after this change and passage to the length
quotient, where $\ell(\operatorname{im}\phi)$ is its original image length. This follows
by splitting the image in $\mathcal A^+$ and
using the length identity for $W'$. We need only
apply this comparison to individual terms on a
finite page of the cohomology calculation below.

\proofstep{The Tor sheaves}
Compute first with $N_\xi(U)(g)$ in the original
realization. Write $\mathcal M=\mathcal M(U)$ and
put on $J$
\[
          T_j=\mathcal T\!or^{\cO_{X_o}}_j
                          (\cO_J,V_\xi).
\]
There are only finitely many nonzero terms since
$J$ has the remaining regular equations on $X_o$.
The homology sheaf in degree $-j$ of the bar
calculation on $X_o$ followed by tensor with
$\cO_J$ is
\begin{equation}\label{eq:lattorjet}
                         \mathcal M(g)\otimes_{\cO_X}i_*T_j
\end{equation}
written on $X$. Indeed the sheaf of the given
module before restriction to $J$ is
$i_o^*\mathcal M(g)\otimes V_\xi$ on $X_o$.
The sheafified bar resolution is exact with this
augmentation by localization and is flat in its
terms at every point of $J$ by the proof of
Proposition~\ref{prop:latfibrebound}. Locally take
a finite free resolution of $\cO_J$ and form the
double complex with the bar resolution. Resolving
in either order computes the same homology, by
flatness on one side and freeness on the other,
with the free resolution of bounded width.
Flatness of $i_o^*\mathcal M$ along $J$ then
takes it outside the homology calculation,
proving \eqref{eq:lattorjet}. These identifications
use the natural comparison of the two augmentations.
For independence of the free resolutions, maps
between them over the identity lift successively
by freeness and exactness. Two lifts are homotopic
by successively lifting their difference into the
next term, beginning with the kernel of the
augmentation. Thus the identifications agree
on overlaps.

\proofstep{The two actions}
A projection on the marked test $Y$ is locally
the action on $\mathcal M\otimes i_{o*}V_Y$ of
a word numerator divided by an invertible scalar
section, by Theorem~\ref{thm:compactcolour}.
This operator commutes with homogeneous word
actions on that module, so it gives a map of the
bar resolution by functoriality. On computing
homology with the finite free resolution instead,
the same fraction acts on the $\mathcal M$ factor.
For the operator of $E$ on the marked $J$ the
definition uses left multiplication on the bar
terms modulo the ideal of $J$. Lift its local
fraction to the bar terms before tensoring by
$\cO_J$. Such a lift acts on the comparison double
complex by linearity of the bar differential for
the left action. On passing through the augmentation
of the bar resolution this again gives the action
of the same fraction on $\mathcal M$. There is no
requirement that this lift commute with the full
word algebra.

\proofstep{The marked splitting}
The ideals of both arguments annihilate the Tor
sheaves. For instance multiplication by an element
of the ideal of $J$ on its free resolution lifts
the zero map and is null homotopic, and the other
ideal acts by zero on $V_Y$. Thus on \eqref{eq:lattorjet}
the actions just computed are the formal operators
restricted to $T_j$, independent of the lifts.
In the case $\xi=Y$ split $T_j$ by the connected
components with fixed displacement $\eta$ as in
\eqref{eq:latcrossmarked}, writing $T_{j,\eta}$ for
their sum. Even for nonintegral $Y$ the ratio of
the two sheets is locally constant on their common
domain. Indeed the two markings transform by the
same right multiplication on specialization, so
their left ratio is constant on each irreducible
component and agrees at intersections. There are
only finitely many components.

By the change of marking formula in
Theorem~\ref{thm:compactcolour}, on $i_*T_{j,\eta}$
the first projection has index $\eta A$ in the
coordinates of $J$. Thus the projection of $E$
on its image has image equal to the image of the
projection for $E\cap\eta A$. This holds on
homology because the source
projection splits the graded module and hence
the entire bar calculation, compatibly with the
operators of the test $J$. For $\xi=*$ there is
only $T_0=\cO_J$ and just the projection of the test $J$.

\proofstep{The chart filtration}
Take the filtration by chart
degree on the total complex of the calculation on $J$.
Computing first sheaf homology on affine charts
and then chart cohomology gives the terms
\[
        H^l\big(X,\mathcal M(g)\otimes i_*T_j\big)
                           \qquad\text{in total degree }l-j,
\]
using the indicated summand in the marked case.
These terms are finite projectives by
Theorem~\ref{thm:compactcohom}. The filtration
has finite width, so after finitely many pages
the terms are the associated graded of the total
cohomology. All the systems of endomorphisms
preserve the filtration. The same calculation
applies after extending $W'P$ as above. By
Lemma~\ref{lem:latrank}, passing to the next page
preserves the alternating sum of $r(-,E)$ since
each differential has total degree one and its
image occurs with opposite signs in the two
terms. The final filtration preserves that sum
by the same additivity. On the displayed page
the systems are genuine projections even after
change of coefficients, so the rank is the
ordinary image length there. This avoids any
extension of the Boolean identities from graded
pieces to filtered objects.

\proofstep{Conclusion}
Apply \eqref{eq:colouredeuler} to the alternating
sum over $l$. In the marked case the answer is
\[
     c\ell(U)\sum_{\eta,j}(-1)^j
              \mu(E\cap\eta A)\,\chi_\infty(i_*T_{j,\eta},g).
\]
This is \eqref{eq:latmarkq} by the definition of
$D_a$ and the compatibility of flat limit and Tor
with line twists. For the whole fibre the sole
Tor term gives \eqref{eq:latbaseq}.
\end{proof}

\subsection{Uniform section weights}\label{c17:weights}

\sectionopening{In this subsection, we define the weights
\eqref{eq:latweightstar} and \eqref{eq:latweighttest} and prove that the
section functor of Corollary~\ref{cor:latsectionarbitrary} has these
lengths on the modules of Theorem~\ref{thm:latjetquot}, with thresholds
and bounds uniform in the choices made later
(Theorem~\ref{thm:latweights}).}

Let $\epsilon$ be $0$ or $1$ according as we use
the zero correction or the marked correction
for $E$. Fix the numbers $z_n$ of
Corollary~\ref{cor:latsectionarbitrary} and set
\begin{align}
 w_*(g)&=\sum_{n=0}^r z_n\sum_{I\subseteq\{1,\ldots,s\}}
                  (-1)^{|I|}\rho(g+nh-d_I)
           +\epsilon\mu(E)\chi_\infty(i_*\cO_J,g),
                                             \label{eq:latweightstar}\\
 w_{Y,A}(g)&=\mu(A)\sum_{n=0}^r z_n\,
                       \chi_\infty(i_{o*}V_Y,g+nh)
              +\epsilon D_a(S_g,A;E) .       \label{eq:latweighttest}
\end{align}
Enumerate the equations \eqref{eq:latgraphforms}
by $1,\ldots,s$ in the first line. The second line
uses the convention of Proposition~\ref{prop:latweighttor}.
For integral $Y$ it is exactly the corresponding
candidate of \eqref{eq:latcandidate} on $S_g$,
with $\mathcal H_0=\mathcal H$. The choice
of $E$ and the arc is made after these common
coefficients are fixed.

\begin{theorem}\label{thm:latweights}
Write $N$ for $N_*$ or $N_{Y,A}$, and $w$ for
the corresponding function. For high $g$ and
every $P$ as in Proposition~\ref{prop:latweighttor}
the functor
\[
       U\longmapsto\mathsf S\big(P(N(U)(g))\big)
\]
on $\mathcal T(\mathcal A^-)$ is exact, $k$-linear
and has length $c\,w(g)\ell(U)$ on $U$. Here
$\mathsf S$ is any choice constructed in
Corollary~\ref{cor:latsectionarbitrary} for
$\mathcal D$ with the prescribed correction.
Its use is simultaneous for the whole category
in that corollary.

The thresholds can be chosen independent of
$P,U,A,E,\epsilon$ and, for $N_*$, of the arc.
For fixed $g$ there is $C_g$ with $|w_*(g)|\le C_g$ for all $E,\epsilon$ and
arcs. For fixed integral $Y$ and $g$ there is $C_{Y,g}$ with
\[
  |w_{Y,A}(g)|\le C_{Y,g}\,\mu(A)\qquad\text{for all } A,E,\epsilon
  \text{ and arcs}.
\]
\end{theorem}
\begin{proof}
\proofstep{Exactness}
Take the thresholds in Theorem~\ref{thm:latjetquot}
also for the entire remaining nonnegative ray,
including those ensuring acyclicity of all
the twists in the Koszul calculation there.
Regularity survives $P$ by \eqref{eq:latboxkoszul}.
For a short exact sequence of $U$ the composite
is zero in every degree by functoriality and the
sequence is exact on the entire nonnegative ray.
The finite exactness property of $\mathsf S$
therefore proves the asserted exactness. A
$k$-linear functor on these categories carries the
given nilpotent endomorphisms to nilpotent
endomorphisms, so the result can equally be
regarded as an exact $\mathcal R$-linear functor
to the analogous nilpotent category on the target.

\proofstep{Lengths}
By additivity and the filtration by $t$ it suffices
to calculate the length for $t_U=0$. In this case
the module is killed by every $a_v$. Its correction
is exactly the corresponding term of
Proposition~\ref{prop:latweighttor} times $\epsilon$.
For the whole fibre take sections of the Koszul
resolution at $g+nh$. Its terms are acyclic in
positive degrees and the section complex computes
the quotient in degree zero with no other homology.
This follows also by successively taking sections
in the short exact sequences of the kernels in
Theorem~\ref{thm:latjetquot}, starting at the last
term. The alternating sum of their lengths, using
\eqref{eq:latseedrho} on the terms, gives
\[
           \ell(N_*(U)_{g+nh})=
               \ell(U)\sum_I(-1)^{|I|}\rho(g+nh-d_I).
\]
For the marked quotient, higher cohomology vanishes
by Theorem~\ref{thm:latjetquot}, so
\eqref{eq:colouredeuler} gives
\[
       \ell(N_{Y,A}(U)_{g+nh})=
         \ell(U)\mu(A)\chi_\infty(i_{o*}V_Y,g+nh).
\]
Multiplying by the scale and using the length
formula of Corollary~\ref{cor:latsectionarbitrary}
proves both assertions.

\proofstep{Bounds}
The first bound is immediate
from \eqref{eq:latweightstar} and $0\le\mu(E)\le1$.
The second is the estimate following
\eqref{eq:latcandidate}, using
Theorem~\ref{thm:latspecialize}.
\end{proof}

In particular the two candidates on a cyclic
test are nonnegative on the indicated tail,
by taking a nonzero incoming object and the
identity change of coefficients. Realizing them
simultaneously as ranks on the generic fibre
requires further work.

\section{Iteration before inverting the parameter}
\label{sec:latiteration}

\sectionopening{In this section, we put all objects of a finite grid into
a single coefficient category over $K=k((t))$. We collect them in an
additive category $\mathcal L$ (Subsection~\ref{c17:diagrams}), map
$\mathcal L$ to a category $\mathcal P$ of systems of exact functors
(Proposition~\ref{prop:latoperations}), and construct multilinear functors
on $\mathcal P$ in any number of variables with the exact product formula
\eqref{eq:latmultilinear} (Theorem~\ref{thm:latmultilinear}). The support
and comparison properties used for the cube are obtained in
Sections~\ref{sec:latindependent}--\ref{sec:latrealize}.}

\subsection{The simultaneous diagrams}\label{c17:diagrams}

\sectionopening{In this subsection, we fix a tower of coefficient
categories $\mathcal A_n$ and define the category $\mathcal L$ of the
objects of Theorem~\ref{thm:latjetquot} along it, with the admissible
complexes \eqref{eq:latdesiredprefix}
(Definition~\ref{c17:def-admissible}).}

Fix a grid, $E$ and the choice of $\epsilon$ in
Section~\ref{sec:latweights}. Take a sequence of
split coefficient categories
$\mathcal A_0,\mathcal A_1,\ldots$ using the field
$k=\overline{\mathbf F}_p$ and the successive
choices of Section~\ref{sec:latjets}. Start with the
field $k$ acting by its ordinary scalars. Write
$\mathcal T_n=\mathcal T(\mathcal A_n)$. The given
functor from level $n$ to $n+1$ provides all the
objects of Theorem~\ref{thm:latjetquot} with these
two coefficient categories. Use the same geometric
data, formal symbols, word algebra $B$, and the same
sequence $Q_e$ and ultrafilter in \eqref{eq:latseedrho}
at each step. These choices are possible by
Theorem~\ref{thm:latproduct} and
Proposition~\ref{prop:fieldlimits}, and so, like every result of this section and of Sections~\ref{sec:latcondition}--\ref{sec:latclose}, use Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$. In particular
the list of coordinates and the constants of
Corollary~\ref{cor:latsectionarbitrary} are fixed.
Retain the original operator rings and formal
symbols by constant embeddings through these
successive enlargements, as in the proof of
Theorem~\ref{thm:latproduct}. The thresholds
in Theorem~\ref{thm:latweights} work
simultaneously at all levels. Indeed those
thresholds only used ampleness for a fixed finite
list of line twists at a time, and for marked tests
a fixed initial segment of a resolution on $\bar X$.

Let $\mathcal L$ be the additive $\mathcal R$-linear
category with the following objects and arrows.
Use small models throughout. A basic object $L$
is a choice of arc on the grid, $N_*$ or $N_{Y,A}$
as above, and a sufficiently high $g$, with every
$g+jh$ for $j\ge0$ satisfying the same thresholds.
For a marked test include its marking. The index
$Y$ can be any of the closed tests of
Section~\ref{sec:latjets}. The object specifies at
level $n$ a functor
\[
       L_n:\mathcal T_n\longrightarrow
             \{\text{graded $B$-modules in }\mathcal T_{n+1}\},
           \qquad U\longmapsto N(U)(g),
\]
using $t_U$ to give the endomorphism of the value.
This is $\mathcal R$-linear. In particular on a
morphism multiplied by $t$ the functor gives that
morphism on the value multiplied by its
endomorphism, by functoriality in $U$. The assertion
for a power series follows by truncating at a common
nilpotence order. Each degree $jh$ with $j\ge0$
is an exact functor on $\mathcal T_n$ by
Theorem~\ref{thm:latjetquot}. Allow all finite
direct sums of basic objects. The weight $w(L)$
is given by \eqref{eq:latweightstar}
or \eqref{eq:latweighttest} on basic objects and
by sums thereafter. It is independent of $n$.

Arrows are families of natural transformations of
these functors, one for each $n$. They include
the scalar section maps between twists, all
restrictions between whole closed tests on a
given arc, and inclusions and projections of
all marked summands, whenever the relevant
twists are included. For projected summands
one may always compose the inclusion, the
restriction and the target projection. For a whole cyclic test use the set
$A=1$. Here the Boolean identity holds also on
the jet quotient.

\begin{definition}\label{c17:def-admissible}
A finite complex in $\mathcal L$
\begin{equation}\label{eq:latdesiredprefix}
       0\longrightarrow L^0\longrightarrow L^1
              \longrightarrow\cdots\longrightarrow L^{l+1}
\end{equation}
is \emph{admissible} if its evaluation at every $n,U$ is exact through
$L^l$ in each degree $jh$, $0\le j\le b_1$. The composites vanish as
arrows, hence in all degrees.
\end{definition}

\subsection{Operations on exact functors}\label{c17:ops}

\sectionopening{In this subsection, we define the operations
\eqref{eq:latoperation} of the objects of $\mathcal L$ on exact functors
(Lemma~\ref{lem:latoperation}) and the category $\mathcal P$ of systems
of such operations, and we map $\mathcal L$ to $\mathcal P$
(Proposition~\ref{prop:latoperations}).}

For essentially small $\mathcal R$-linear abelian
categories with faithful finite length write
$\mathcal F(T,C)$ for the category of exact
$\mathcal R$-linear functors $T\to C$ of some
constant length scale $c\ge0$, with natural
transformations. Use pointwise short exact sequences.

\begin{lemma}\label{c17:lem-coker}
Suppose $T$ has an object of positive length. If $F_1\to F_2$ is a
pointwise monomorphism in $\mathcal F(T,C)$ and $F_i$ has scale $c_i$,
then its pointwise cokernel lies in $\mathcal F(T,C)$ and has scale
$c_2-c_1\ge0$.
\end{lemma}

\begin{proof}
Take cokernels pointwise. They are functorial
and linear by the epimorphisms to them. For a short
exact sequence in $T$ take the resulting map
between the two exact three-term complexes in $C$.
It is monic termwise, so its quotient complex is
exact by the homology sequence. Subtracting lengths
proves the assertion about the scale, including
nonnegativity by evaluation at a positive object.
\end{proof}

All the source categories used here have objects of positive length.

Fix $n$ and a target category $C$ over $\mathcal R$.
Use Corollary~\ref{cor:latsectionarbitrary} for the
underlying $k$-linear category of $C$, with the
given correction, with target category $C'$.
For $L\in\mathcal L$ define
\begin{equation}\label{eq:latoperation}
     O_{n,C}(L)(F)(U)
         =\mathsf S_C\big(F(L_n(U))\big),
          \qquad F\in\mathcal F(\mathcal T_{n+1},C),
                    \quad U\in\mathcal T_n.
\end{equation}
Here $F$ acts degreewise. Give the value the
endomorphism induced by $t$, which is nilpotent
since it comes from $t_U$. In this way the
target is $\mathcal T(C')$.

\begin{lemma}\label{lem:latoperation}
The expression \eqref{eq:latoperation} is a functor
of the three variables, additive and $\mathcal R$-linear
in each. It has the following properties.
\begin{enumerate}
\item For fixed $L,F$ it is exact in $U$ with
scale $w(L)c$ if $F$ has scale $c$.
\item It preserves pointwise short exact sequences
in $F$.
\item It sends every admissible complex
\eqref{eq:latdesiredprefix} to one exact through
the same term, for each fixed $F,U$.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Exactness}
Regularity of the graded module $L_n(U)$ holds in
$\mathcal T_{n+1}$ since the finite complexes
of \eqref{eq:latboxkoszul} are exact on forgetting
the endomorphism. Hence it is preserved by $F$.
So is the nilpotence condition. All maps in the
variables commute by functoriality and naturality.
The scalar $t$ acts identically through every
variable by $\mathcal R$-linearity of $F,L_n$
and naturality for the endomorphism $t_U$.
For the last application of $\mathsf S_C$ use
$k$-linearity and the assigned endomorphism.
Truncation again proves linearity for power
series. The needed short exact sequences and
admissible complexes are exact in the degrees $jh$, $0\le j\le b_1$,
before applying $\mathsf S_C$, with zero composites throughout.
Thus all three exactness assertions follow from
Corollary~\ref{cor:latsectionarbitrary}.

\proofstep{The scale}
Take $t_U=0$. The graded
module $L_n(U)$ then takes its values in the
subcategory with endomorphism zero. The composite
of the inclusion $\mathcal A_{n+1}\to\mathcal T_{n+1}$
by zero endomorphisms with $F$ is a $k$-linear exact
functor of scale $c$. Apply
Theorem~\ref{thm:latweights} with this composite
as $P$. For general $U$ filter by $t$ and use
the exactness just proved.
\end{proof}

Set $C_{0,n}=\mathcal T_n$. Recursively, after
$C_{a,n}$ have been fixed for every $n$, choose
$C_{a+1,n}$ to be the target $\mathcal T(C')$
in \eqref{eq:latoperation} for $C=C_{a,n+1}$.
Write
\[
  \mathcal F_{a,n}=\mathcal F(\mathcal T_n,C_{a,n}).
\]
Define an additive category $\mathcal P$ by taking
as objects systems of additive $\mathcal R$-linear
functors
\[
             X_{a,n}:\mathcal F_{a,n+1}
                                 \longrightarrow\mathcal F_{a+1,n}
                                    \qquad (a,n\ge0)
\]
preserving pointwise short exact sequences. Require
one number $v(X)\ge0$ such that every $X_{a,n}$
multiplies scales by $v(X)$. This number is unique
by applying $X_{0,0}$ to the identity of
$\mathcal T_1$. Arrows are systems of natural
transformations. Use as distinguished triples
$\mathfrak S$ all short exact sequences on every
evaluation at $a,n,F,U$. Each such triple is a
complex, since the evaluations jointly detect
equality. The categories here are essentially
small by choosing small models, as there are
only sets of functors and natural transformations
between small categories.

\begin{proposition}\label{prop:latoperations}
There is an additive $\mathcal R$-linear functor
$\mathcal L\to\mathcal P$ preserving weights.
If an additive functor from $\mathcal P$ to an
abelian category takes $\mathfrak S$ to short
exact sequences, its composite takes every
admissible complex to a complex exact through
the prescribed term.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:latoperation} at every $a,n$.
The resulting complexes are exact to the required
extent on every evaluation. For the last assertion
we verify closure under cokernels of morphisms
that are monic on every evaluation.

\proofstep{Cokernels}
For $X\to Y$ such a morphism take the pointwise
cokernels on all $F,U$. They are objects of
$\mathcal F_{a+1,n}$ for fixed $F$ by
Lemma~\ref{c17:lem-coker}, with scale
$(v(Y)-v(X))c$ if $F$ has scale $c$. The difference
is nonnegative by evaluation at the identity
in $(a,n)=(0,0)$. Naturality and linearity in
$F$ follow by passing through the epimorphisms
to cokernels. Exactness in $F$ follows by applying
the same quotient-complex argument to a pointwise
short exact sequence in $F$ at fixed $U$.
This gives an object of $\mathcal P$. The universal
property holds by pointwise uniqueness, which
ensures that all induced maps are natural.

\proofstep{Admissible complexes}
In a complex exact on every evaluation through
term $l$, the first arrow is pointwise monic.
Its cokernel maps into the next term when present,
by the zero composite. This new map is again
pointwise monic by exactness whenever exactness
at its source is required. Continue in this way
through the map into the last term. Each resulting
short exact sequence belongs to $\mathfrak S$.
Their images give exactness through the prescribed term
by composing the successive epimorphisms with
the next monomorphisms.
\end{proof}

\subsection{A multilinear functor at every order}\label{c17:multi}

\sectionopening{In this subsection, we compose the systems in
$\mathcal P$ to functors $B_{r,n}$ of $r$ variables
(Lemma~\ref{c17:lem-Br}) and pass to the generic parameter by an
ultraproduct of lengths (Theorem~\ref{thm:latmultilinear}).}

For each $r,n$ put
\[
    B_{0,n}=\operatorname{id}_{\mathcal T_n},\qquad
    B_{r+1,n}(X_0,\ldots,X_r)
       =(X_0)_{r,n}\big(B_{r,n+1}(X_1,\ldots,X_r)\big).
\]

\begin{lemma}\label{c17:lem-Br}
$B_{r,n}$ is a functor $\mathcal P^r\to\mathcal F_{r,n}$, $\mathcal R$-linear
in each variable, taking $\mathfrak S$ in each variable to pointwise short
exact sequences, of scale $\prod_{j<r}v(X_j)$.
\end{lemma}

\begin{proof}
In the initial position these statements hold by evaluation, and in the
other positions by induction on $r$ and the defining properties of
$(X_0)_{r,n}$. The scale follows from the same recursion.
\end{proof}

\begin{theorem}\label{thm:latmultilinear}
For every $r\ge1$ there is an essentially small
$K$-linear abelian category $\mathcal D_r$ with
faithful finite length and a functor
\[
       \mathcal B_r:\mathcal P^r\times\mathcal A_0
                                      \longrightarrow\mathcal D_r
\]
additive and $\mathcal R$-linear via $\mathcal R\to K$
in each of the first $r$ variables and additive
$k$-linear in the last. It is exact on
$\mathfrak S$ in each of the first $r$ variables,
exact in the last variable and satisfies
\begin{equation}\label{eq:latmultilinear}
       \ell\big(\mathcal B_r(X_1,\ldots,X_r;W)\big)
                     =\ell(W)\prod_{i=1}^r v(X_i).
\end{equation}
\end{theorem}
\begin{proof}
\proofstep{The sequences $U_m(W)$}
In $\mathcal T_0$ use the functor $U_m$ on
$\mathcal A_0$ taking $W$ to $m$ copies of $W$
with $t$ the shift to the next copy and zero on
the last. This functor is exact $k$-linear and
has scale $m$. Both kernel and cokernel of $t$
are $W$ with zero endomorphism.
For $m=1,2,\ldots$ use
\[
                  B_{r,0}(X_1,\ldots,X_r)(U_m(W)).
\]
Put $b=\ell(W)\prod_i v(X_i)$. Since $B_{r,0}(X_1,\ldots,X_r)$ is an
exact $\mathcal R$-linear functor of scale $\prod_iv(X_i)$
(Lemma~\ref{c17:lem-Br}), the $m$-th term has length $mb$, and the kernel
and cokernel of $t$ on it have length $b$.

\proofstep{The ultraproduct category}
Use the category of sequences $V_m$ in $C_{r,0}$
with $\sup_m \ell(V_m)/m<\infty$, arrows taken
termwise. It is abelian by closure under finite
sums, subobjects and quotients. Give it the
additive length
$\lim_{\mathcal U}\ell(V_m)/m$ for a free
ultrafilter on the positive integers and divide
by its Serre subcategory of objects of length
zero. As in Section~\ref{sec:kronecker}, the
quotient is abelian, the functor to it is exact
and length becomes faithful. Its $\mathcal R$-action
is induced by the natural scalar endomorphisms
which still commute with all inverted arrows.
Take the full subcategory on which $t$ is an
isomorphism. It is abelian with the inherited
exactness, since on a map of such objects $t$
and its inverse induce mutually inverse maps
on kernel and cokernel. Scalar action extends
uniquely to $K=\mathcal R[1/t]$ by these inverses.

\proofstep{The functor $\mathcal B_r$}
The displayed sequence maps into this subcategory
because kernel and cokernel of $t$ have normalized length
$b/m$ tending to zero. This gives $\mathcal B_r$.
Linearity, the indicated exactness and
\eqref{eq:latmultilinear} follow from the
corresponding statements before taking the
quotient.
\end{proof}

In particular order one gives a category over
$K$ carrying the diagram and its admissible complexes, exact through the
prescribed terms. The dimension families of
Proposition~\ref{prop:fieldlimits}, needed for the subsequent comparisons,
are supplied by the higher orders in Section~\ref{sec:latindependent}.

\section{Independent tests from exact sequences}
\label{sec:latindependent}

\sectionopening{In this section, we realize the multilinear functors of
Theorem~\ref{thm:latmultilinear} simultaneously on one space. Only rank
tests for idempotents and for one differential attached to each short
exact sequence are needed (Lemma~\ref{c17:lem-tests}). Exactness in
separate variables gives the dimensions of all layers of a finite family
of such tests (Lemmas~\ref{c17:lem-products} and~\ref{lem:latlayers}),
and we obtain a dimension family with tests at arbitrarily many indices
(Proposition~\ref{prop:latnewsites}). These dimensions justify the
conditioning of Section~\ref{sec:latcondition}.}

\subsection{Endomorphisms in a finite sum}\label{c17:endo}

\sectionopening{In this subsection, we attach to finitely many objects of
$\mathcal P$ and triples of $\mathfrak S$ an object $B$ and tests in
$\operatorname{End}_{\mathcal P}(B)$ with prescribed ranks $p_a$
(Lemma~\ref{c17:lem-tests}).}

Take any finite list of objects of $\mathcal P$
and any finite list of triples of $\mathfrak S$.
Make an object $B$ of $\mathcal P$ by taking
the sum of the listed objects and also a separate
copy of
\[
                     D=X\oplus Y\oplus Z
\]
for each triple $X\xrightarrow{f}Y\xrightarrow{g}Z$.
Add one copy of any omitted object in these triples.
Here $B$ denotes this sum, locally replacing the
notation for the word algebra. All the following
tests are in $\mathfrak R=\operatorname{End}_{\mathcal P}(B)$.
Assume for now $v(B)>0$.

Include the projections onto each summand and
their complements. For each triple use the
endomorphism
\[
             d(x,y,z)=(0,fx,gy)
\]
of $D$, interpreting this as a matrix. Take
$a=d\oplus0$ and $a'=d\oplus1$ on $B=D\oplus B'$.
Then $aa'=a'a=0$.

\begin{lemma}\label{c17:lem-tests}
Each test $a$ has a factorization $B\to I_a\to B$ and an accompanying
triple
\begin{equation}\label{eq:latfactortest}
              I_a\lhook\joinrel\longrightarrow B
                            \longrightarrow Q_a
                              \quad\text{in }\mathfrak S
\end{equation}
whose first map is the second factor of $a$; the first factor of $a$ is
the second arrow of a triple in $\mathfrak S$. Consequently
\[
  p_a=\frac{v(I_a)}{v(B)}\in[0,1],\qquad p_{a'}=1-p_a
\]
for each pair, including complementary projections.
\end{lemma}

\begin{proof}
For projections use split triples. For $d$
the factorization and the triple both use
\[
      p:D\to X\oplus Z,\quad (x,y,z)\mapsto(x,gy),
      \qquad
      i:X\oplus Z\to D,\quad (x,z)\mapsto(0,fx,z).
\]
Indeed $ip=d$, and $i,p$ are short exact on
each evaluation by the given short exact sequence
and the two identity maps. Append the evident
zero or identity on $B'$ and the corresponding
split triple. The assertions on $p_a$ follow from additivity of $v$ on
$\mathfrak S$, obtained by evaluating at $a=n=0$, the identity functor and
a length-one object. For $d\oplus0$ the numerator is $v(X)+v(Z)=v(Y)$.
\end{proof}

\subsection{The dimension of every layer}\label{c17:layers}

\sectionopening{In this subsection, we apply $\mathcal B_m$ of
Theorem~\ref{thm:latmultilinear} to $m$ copies of $B$, compute the
dimensions of images of products of tests (Lemma~\ref{c17:lem-products})
and deduce the dimensions of all layers (Lemma~\ref{lem:latlayers}).}

For the length-one object $H$ of $\mathcal A_0$ put
\[
  V=\mathcal B_m(B,\ldots,B;H),\qquad \ell(V)=v(B)^m
\]
by \eqref{eq:latmultilinear}. The $m$ copies of $\mathfrak R$
act by commuting ring homomorphisms, the one in
coordinate $i$ applying the endomorphism there with
identities elsewhere. Each sends the action of
$\lambda\in\mathcal R$ to that scalar in $K$ on
$V$, by multilinearity. Use the length divided by
$v(B)^m$ as dimension.

\begin{lemma}\label{c17:lem-products}
Let $I$ be a set of distinct coordinates and $a_i$ a test at $i\in I$,
also denoting the corresponding operator on $V$. Then
\begin{equation}\label{eq:latproducts}
                 \delta\left(\operatorname{im}
                         \prod_{i\in I} a_i\right)=\prod_{i\in I}p_i,
                      \qquad p_i=p_{a_i}.
\end{equation}
\end{lemma}

\begin{proof}
Apply the factorizations of Lemma~\ref{c17:lem-tests} of all these
endomorphisms, leaving other slots unchanged.
The resulting map to the object with $I_{a_i}$
in the specified slots is an epimorphism, as
one may make the replacements one at a time
using exactness there. The map from that object
to the original one is a monomorphism by the
same argument. Apply \eqref{eq:latmultilinear}.
\end{proof}

\begin{lemma}\label{lem:latlayers}
Suppose more generally that we have commuting
actions at distinct positions $i\in I$ on a dimension family
with \eqref{eq:latproducts} for every set of
distinct positions with one test at each. Include
both members of every pair among the tests,
with the identities $a a'=a'a=0$ and
$p_{a'}=1-p_a$. Write $U_i=\operatorname{im}a_i$
and $X_S=\operatorname{im}\prod_{i\in S}a_i$
for $S\subseteq I$, taking the whole space for
the empty product. Then $X_S=\bigcap_{i\in S}U_i$
and for any upward closed collection $\mathcal J$
of subsets of $I$,
\begin{equation}\label{eq:latlayers}
  \delta\left(\sum_{S\in\mathcal J}X_S\right)
       =\sum_{S\in\mathcal J}\pi(S),\qquad
  \pi(S)=\prod_{i\in S}p_i\prod_{i\notin S}(1-p_i),
\end{equation}
with complements in $I$. The sums of subspaces
on the left take unions of such collections
to sums and intersections to intersections.
\end{lemma}
\begin{proof}
Add the $X_S$ to a running sum in any order putting
all strict supersets before a set. At the step
$S$, apply the operator $\prod_{i\notin S}a_i'$.
It kills every previous $X_T$, since $T$ has a
member outside $S$. Its image on $X_S$ has dimension
$\pi(S)$ by \eqref{eq:latproducts}. Thus the
contribution of $X_S$ is at least $\pi(S)$.
Since the total contribution is one and
$\sum_S\pi(S)=1$, every contribution equals its
bound. One can put the entire upward closed
collection first, proving \eqref{eq:latlayers}.
The assertion for unions is immediate. For
intersections one inclusion follows directly,
and equality follows by the dimension formula
for sums and intersections on the two sides
and strictness of dimension. The collection of
all sets containing $i$ corresponds to $U_i$.
Intersecting these collections proves the assertion
for $X_S$.
\end{proof}

\subsection{Adding the original operators}\label{c17:orig}

\sectionopening{In this subsection, we add commuting copies of
$R_0=\operatorname{End}_{\mathcal A_0}(H)$ at all positions and pass to a
dimension family with tests at the indices of an arbitrary uncountable set
(Proposition~\ref{prop:latnewsites}).}

Let $R_0=\operatorname{End}_{\mathcal A_0}(H)$.
It acts through the last position of the
multilinear functor. We may put one copy of
$R_0$ in each of the $m$ positions, with images
commuting for different positions and commuting
with all the $\mathfrak R$ actions and $K$.
Indeed partition the original index set into
$m$ disjoint subsets each of the cardinality
of the original index set.
The injections into these subsets act on objects
and arrows as in the proof of the rescaling
assertion after Lemma~\ref{lem:rankcomparison},
without the final projection. They give unital
$k$-algebra maps $R_0\to R_0$ with disjoint
supports for images from different positions.
Such images commute by the disjoint support
property. Apply the functor on its last position.
The $k$-scalars in all copies agree with the
scalars from $K$ because this position is
$k$-linear.

By Theorem~\ref{thm:latlargering} we may realize
the target category exactly and faithfully in
modules and then forget to $k$-vector spaces.
For each finite power of the realized $V$ use
the subspaces arising from the categorical
subobjects of the corresponding power, with the
normalized dimension. This gives the properties
of Theorem~\ref{thm:subspace}(1). Indeed images,
inverse images and intersections are preserved by
exactness. Inclusion of the resulting subspaces
is reflected by vanishing of the map from one
subobject to the quotient by the other. Thus
dimensions are well defined, and strict increase
uses faithfulness of length. The graphs of all
the specified operators are among these subspaces.

Fix an arbitrary uncountable set $\mathcal S$ of
new indices. The preceding constructions give the case of finitely many
indices of the following proposition.

\begin{proposition}\label{prop:latnewsites}
There is a complete dimension family on a space
$H'$ over $k$, with $\delta(H')=1$, carrying
\begin{enumerate}
\item a unital action of $K$ extending $k$,
\item at each $s\in\mathcal S$ unital $k$-algebra
actions of $R_0$ and $\mathfrak R$, with the
action of $\mathcal R$ in $\mathfrak R$ given
by its image in $K$,
\item an action by automorphisms $\theta_\sigma$
of the group of finite permutations of $\mathcal S$,
permuting the two lists of actions by conjugation.
\end{enumerate}
All these operators have graphs in the family.
The $K$-action commutes with all of them. The two
ring actions commute with one another, and copies
of either at different indices commute. For every finite
$I\subset\mathcal S$ and tests $a_s$ of $\mathfrak R$ at $s\in I$,
\eqref{eq:latproducts} holds for the images of the specified operators.
\end{proposition}
\begin{proof}
\proofstep{Finite index sets}
For a nonempty finite $I\subset\mathcal S$ use
$m=|I|$ positions indexed by $I$. Take the
direct sum of copies of the preceding realization
indexed by permutations $\pi$ of $I$, dividing
dimension additionally by $m!$. On the $\pi$ copy
use the old position $\pi(i)$ at position $i$
for both rings. Send a copy $\pi$ to
$\pi\sigma^{-1}$ by the identity on its entries
for the action of $\sigma$. This gives exactly
the conjugation law. The field acts diagonally.
As \eqref{eq:latproducts} holds with the same
prescribed numbers on every copy, it holds on
the sum. Give the sum the families obtained by
grouping coordinates of the original powers.

\proofstep{The limit}
Take a limit over finite $I$ along an ultrafilter
containing all tails. Use zero for a missing operator
and the identity for a permutation whose moved
indices are not yet present. Every fixed list of
relations holds on a tail. Graphs remain graphs
of linear maps in Lemma~\ref{lem:limitingfamilies}
since projection onto the source has full image
and zero kernel, and all relations are given by
finite subspace operations. This includes the
images and the formulas \eqref{eq:latproducts}.
Completeness follows by using as a decreasing
sequence of sets the tails containing successive
initial segments of a countably infinite list of
distinct indices.
\end{proof}

\section{Preserving the tests under conditioning}
\label{sec:latcondition}

\sectionopening{In this section, we strengthen
Proposition~\ref{prop:latnewsites} of Section~\ref{sec:latindependent} to
independence of dimensions for arbitrary subspaces defined on disjoint
sets of indices (Proposition~\ref{prop:latcompressed}). The rank
conditions persist in both branches of the conditioning argument of
Theorem~\ref{thm:conditioning} by a concentration estimate
(Lemma~\ref{lem:latconditionbound}); invariance alone does not in general
give exact restriction of an operator image. We then add the families of
Proposition~\ref{prop:fieldlimits} (Lemma~\ref{lem:latoldring}), as used
in Section~\ref{sec:latrealize}.}

\subsection{A concentration argument for restrictions}\label{c17:concentration}

\sectionopening{In this subsection, we prove that a test at an index
outside the index set of an expression restricts exactly to the expression
(Lemma~\ref{lem:latconditionbound}), and deduce
Proposition~\ref{prop:latcompressed}.}

Use any system as in
Proposition~\ref{prop:latnewsites}. An \emph{expression} is a
subspace built from zero and full spaces and the
graphs of the displayed operators by intersections,
images and inverse images under matrices over $k$. Its index set
consists of all $s\in\mathcal S$ used in the expression, including the moved
indices of each finite permutation used.

\begin{lemma}\label{c17:lem-preserve}
Every operator of Proposition~\ref{prop:latnewsites} whose index set is
disjoint from that of an expression preserves the expression, acting simultaneously on
each coordinate. This applies also to the $K$-action, with empty index
set.
\end{lemma}

\begin{proof}
The operator commutes with each operator whose graph occurs in the expression,
and preservation passes to the operations defining expressions.
\end{proof}

\begin{lemma}\label{lem:latconditionbound}
Let $Y\subseteq (H')^b$ be an expression of dimension
$y$, with index set $J$. Let $a$ be a test at
an index $s\notin J$, with image $U$ and prescribed
rank $p$. Acting coordinatewise, it satisfies
\begin{equation}\label{eq:latstrict}
            aY=Y\cap U^b,\qquad
                    \delta(aY)=p y .
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Submodularity}
Use $m$ copies of this test at distinct indices
outside $J$, with images $U_1,\ldots,U_m$.
By the permutation action
$\delta(Y\cap U_i^b)=\delta(Y\cap U^b)$
for every $i$. For two subspaces $V,W\subseteq H'$
one has
\[
   \delta(Y\cap V^b)+\delta(Y\cap W^b)
        \le \delta(Y\cap(V\cap W)^b)
                +\delta(Y\cap(V+W)^b)
\]
by the dimension formula, since the sum on the
left as subspaces lies inside $Y\cap(V+W)^b$.

\proofstep{Sorting}
Sort the $U_i$ in descending order by replacing
each compared pair by sum and intersection.
To be precise, compare successive adjacent pairs
from first to last, and repeat this pass on
the successively shorter initial segments.
By Lemma~\ref{lem:latlayers} all operations
on this list agree with union and intersection
on the corresponding upward closed collections.
On evaluating the membership indicators at
a subset of $\{1,\ldots,m\}$ each comparison
takes maximum and minimum. Each pass puts the
smallest remaining entry last, giving the
sorted list of values in $\{0,1\}$. Thus the $j$-th resulting
subspace corresponds to subsets of cardinality
at least $j$ and has dimension
$\Pr(N\ge j)$ for $N$ binomial with parameters
$m,p$.

\proofstep{The upper bound}
By the displayed inequality the sum of the
intersection dimensions does not decrease. Put
$k_m=\lfloor mp\rfloor$. Bounding the first
$k_m$ terms by $y$ and the others by the
dimension before intersecting with $Y$ gives
\[
 \begin{split}
     m\,\delta(Y\cap U^b)
        &\le k_m y+b\sum_{j>k_m}\Pr(N\ge j)\\
        &\le mp y+b\big(1+\sqrt{mp(1-p)}\big).
 \end{split}
\]
Indeed the sum equals $\mathbb E(N-k_m)_+$,
bounded by $1+\mathbb E|N-mp|$, and
$\operatorname{Var}(N)=mp(1-p)$ for $N$ a sum of $m$ independent Bernoulli
variables with parameter $p$.
Dividing and letting $m\to\infty$ gives
$\delta(Y\cap U^b)\le py$.

\proofstep{The lower bound}
For the partner $a'$ we have
$\operatorname{im}a'=\ker a$, by the zero product
and the dimensions $1-p$. The bound for that test
gives
\[
       \delta(aY)=y-\delta(Y\cap(\ker a)^b)
                                    \ge y-(1-p)y=py.
\]
As $aY\subseteq Y\cap U^b$, this gives both
equalities in \eqref{eq:latstrict}.
\end{proof}

\begin{proposition}\label{prop:latcompressed}
In Proposition~\ref{prop:latnewsites} one can
arrange that all permutations act on the families,
every member has countable support and
\eqref{eq:independent} holds for disjoint supports.
Every specified operator graph is supported on
its listed indices. The approximation assertion
of Theorem~\ref{thm:conditioning} holds.
\end{proposition}
\begin{proof}
\proofstep{Conditioning on an expression}
First consider conditioning on the expression $Y$ of
Lemma~\ref{lem:latconditionbound}. Discard $J$,
and use the remaining operators on $Y$ and on
$(H')^b/Y$, dividing dimensions by $y$ and
$b-y$ respectively and omitting zero branches.
The families on $Y$ are the subspaces of its
finite powers in the original families, and on
the quotient use preimages containing the
corresponding power of $Y$. These satisfy the
dimension axioms and are complete by the interval
argument of Theorem~\ref{thm:conditioning}.
Every operator restricts and descends, preserving
all algebraic identities and the action of finite
permutations of the remaining indices.

\proofstep{Products of tests}
For a product $u$ of tests at distinct remaining
indices, with product of prescribed ranks $p$, we have
\[
         uY=Y\cap(\operatorname{im}u)^b,\qquad
                         \delta(uY)=py.
\]
Indeed apply Lemma~\ref{lem:latconditionbound}
successively, replacing $Y$ each time by the image
already obtained. That image is still an expression
using only $J$ and the indices already employed.
Lemma~\ref{lem:latlayers} identifies the intersection
with the image of the product. In the quotient
the image therefore has dimension $bp-py$ before
normalization. This gives \eqref{eq:latproducts}
in both branches.

\proofstep{The optimization}
Take the vectors of dimensions of all
expressions among systems of Proposition~\ref{prop:latnewsites}.
This set is compact in the product of the closed
intervals bounded by the arities, by
Lemma~\ref{lem:limitingfamilies}. Indeed all identities
and prescribed ranks are given by finite operations
on the graphs, so an ultrafilter limit satisfies
them, with a further constant ultrapower to ensure
completeness if needed. Maximize the dimensions of expressions
in order of number of direct images, then expression
size, then an arbitrary well-order within each pair,
as in Theorem~\ref{thm:conditioning}. At a limit
step the preceding closed maximizing sets have
nonempty intersection by compactness.

\proofstep{Exact restriction}
In a maximizing system condition on $Y$ as above
and re-index the remaining indices by a bijection
$\mathcal S\to\mathcal S\setminus J$.
This preserves the old dimensions of expressions since on a
finite set of indices it is realized by a finite
permutation. The two re-indexed branches satisfy
the full list of constraints, as just proved.
Consequently the proof of exact restriction in
Theorem~\ref{thm:conditioning} applies. Explicitly,
in the specified order both branch dimensions are
at most the original one whenever the preceding
ones agree. For graphs, full and zero spaces the
two branch subspaces are the actual intersection
and projection of the repeated original space.
Thus the weighted average with weights $y/b,1-y/b$
is its old dimension. For an intersection or inverse
image the first subspace is the exact restriction
and the second contains the projection. The average
is at least the old dimension, so equality is
forced for both, including exactness of the second
subspace. For a direct image use the expression of its source and its
intersection with the kernel, both with fewer direct
images. Subtracting their dimensions gives equality
in each branch. Projection commutes with this direct
image, and the inclusion on the restriction side
is then equality by dimension. This proves the
induction, with zero branches automatic.

\proofstep{Closures and supports}
For any expression $X$ with index set disjoint from $J$, choose the
bijection fixing those indices. Exact restriction
gives $\delta(X\boxtimes Y)=\delta(X)y$.
Pass to the metric closures of the spaces of expressions
in each arity. As in the closure argument of
Theorem~\ref{thm:conditioning}, arbitrary permutations
act isometrically by re-indexing finite expressions and
extending by continuity. Each subspace is supported
by the countable union of the indices of approximants.
For disjoint given supports, move the extra indices
of finite approximants off both supports and off
each other, fixing the respective given support.
Then pass to the limit in the product formula.
Finally any permutation fixing a prescribed set
can be implemented on the indices of one approximant
by a finite permutation fixing that set. The graph
of its operator is supported on the moved indices,
and the error is at most twice the approximation
error. This proves the proposition.
\end{proof}

\subsection{Retaining the comparison estimates}\label{c17:retain}

\sectionopening{In this subsection, we enlarge the system of
Proposition~\ref{prop:latcompressed} to one with the families of
Proposition~\ref{prop:fieldlimits}, keeping all matrix ranks and the flag
estimates (Lemma~\ref{lem:latoldring}).}

\begin{lemma}\label{lem:latoldring}
The system of Proposition~\ref{prop:latcompressed}
can be enlarged to one satisfying the assumptions
on the families of Proposition~\ref{prop:fieldlimits}
with field $K$ and any fixed infinite support bound
$\kappa<|\mathcal S|$ at least $|K|$. The prescribed
ranks are retained. The hard flag constant can be
taken the same as for $\mathcal A_0$.
\end{lemma}
\begin{proof}
\proofstep{Supports}
Choose in $R_0$ the homomorphism from
$\prod_{m\ge1}M_{m!}(k)$ at one fixed old index,
as provided in Section~\ref{sec:splitting}.
Compose with the $R_0$ action at each new index.
These homomorphisms identify eventually equal
sequences, commute at different indices and have
the required support and equivariance. We have
proved all three support properties. Apply
Lemma~\ref{lem:complement} to a constant family
to obtain complements and exact implementation
on countable lists. The $K$-action has empty
support. The support enlargement in the proof
of Proposition~\ref{prop:fieldlimits} now applies.

\proofstep{Matrix ranks}
Fix the homomorphism from $R_0$ at a single new
index. It transports matrices of endomorphisms of
the old $H$ to matrices on the new length-one
space. It preserves every matrix rank. An idempotent $e$ on a finite power has
image of some old length $x$. If $a x\le b$ for
integers $a>0$, $b\ge0$, then $a$ copies of that
image are a summand of $b$ copies of $H$ by
Lemma~\ref{lem:rankcomparison}. Writing inclusion
and retraction with the idempotent as projection
gives matrices $U,V$ with
$VU=e^{\oplus a}$ and $U=Ue^{\oplus a}$. These
identities persist in the new family, forcing
$a x'\le b$ for the new image length $x'$.
If $b\le a x$ use a split embedding in the reverse
direction, yielding matrices with product the
identity on $H^b$ and the embedding fixed by
$e^{\oplus a}$. This gives $b\le a x'$. Rational
approximation proves $x'=x$. For any matrix $M$
there is a matrix $L$ with $MLM=M$ by splitting
the kernel and image in the old category. The
image is that of $ML$ before and after transport,
giving the assertion for general matrices.

\proofstep{Subspaces}
Each old subspace is the image of an idempotent.
Its transported subspace is independent of the
choice since the two idempotents fix each other's
images, a pair of matrix identities. Inclusions
and dimensions persist. Sums are preserved using
the matrix with the two idempotents side by side,
and intersections then by inclusion and the
dimension formula. Coordinate maps over $k$
are unchanged, so their images and inverse images
are preserved by taking graphs, intersections
and projections. In particular $d_1$ is preserved,
and also left limits of nested cuts.

\proofstep{Flags}
Transport the old flags of \eqref{eq:hardflag}
by their cuts. The norms, distances to permuted
flags and all widths are unchanged since these
are computed from dimensions of cuts, their
intersections and intersections with coordinate
spaces, by Lemmas~\ref{lem:flagmetric}
and~\ref{lem:width}. This proves the stated uniformity.
All operator graphs and prescribed ranks passed
by constants in the enlargement.
\end{proof}

\section{A common split realization at the generic parameter}
\label{sec:latrealize}

\sectionopening{In this section, we put objects of unrelated sizes in one
split family over $K$ by a limit over finite lists of the systems of
Section~\ref{sec:latcondition} (Theorem~\ref{thm:latrealize}); no upper
bound on the sum of the weights is needed. Composing with
Proposition~\ref{prop:latoperations} realizes all objects of $\mathcal L$
(Corollary~\ref{cor:latwindowreal}), used in
Section~\ref{sec:latbuildfibre}.}

\begin{theorem}\label{thm:latrealize}
Under the hypotheses of Section~\ref{sec:latiteration}, which include the family of Proposition~\ref{prop:fieldlimits} obtained using Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$,
there are a split category $\mathcal A_K$ of
the type used in Proposition~\ref{prop:fieldlimits}
and an additive functor
\[
                  T:\mathcal P\longrightarrow\mathcal A_K
\]
such that
\[
       T(\lambda f)=\lambda\,T(f)\quad(\lambda\in\mathcal R),
       \qquad \ell(T(X))=v(X).
\]
It takes $\mathfrak S$ to short exact sequences.
One may prescribe a lower bound for the cardinal
$\kappa$ allowed for supports and further limits.
\end{theorem}
\begin{proof}
\proofstep{Finite lists}
If all weights vanish take the zero functor and
any family from Proposition~\ref{prop:fieldlimits}.
Otherwise include an object of positive weight
in every finite list. Take a small model of
$\mathcal P$ and index by finite lists of objects
and triples as in Section~\ref{sec:latindependent},
ordered by enlarging the two finite sets. Fix
$\kappa$ at least the cardinality of this directed
set, $|K|$, and the prescribed bound. Fix one
index set $\mathcal S$ of cardinality greater
than $\kappa$. It is available because only
finitely many indices were needed from the
original system at each finite step, in the
form of finitely many copies of $R_0$ obtained
using disjoint injections. The new index set was
arbitrary in Proposition~\ref{prop:latnewsites}.

For each list use its $B$ and the enlargement in
Lemma~\ref{lem:latoldring}. In this system take
the representation $\psi$ of $\mathfrak R$ at
one index. On each listed object $X$ fix a
summand copy in $B$, with inclusion $i_X$ and
projection $p_X$. Assign to $X$ the image of
$\psi(i_Xp_X)$ and to $f:X\to Y$ the map
$\psi(i_Yfp_X)$ restricted between these images.
This is an additive assignment on every Hom
space of the listed objects. It preserves identities,
composition and multiplication by $\mathcal R$
by the ring relations and the scalar compatibility
of Proposition~\ref{prop:latnewsites}. The length
for $X$ is $v(X)/v(B)$ by the tests. Two copies
of the same summand give isomorphic assignments,
by applying $\psi$ to the transition maps given by
inclusion after projection in both directions.

\proofstep{Exactness on a listed triple}
For a listed triple $X\xrightarrow{f}Y\xrightarrow{g}Z$
take the separate copies. On their images in the new system, since $d$
maps the summands $X,Y$ of $D$ to the distinct summands $Y,Z$, the test of
$d\oplus0$ gives
\[
  \frac{v(Y)}{v(B)}=\operatorname{rk}(d\oplus0)
    =\operatorname{rk}f+\operatorname{rk}g
    \le\frac{v(X)}{v(B)}+\frac{v(Z)}{v(B)}=\frac{v(Y)}{v(B)}.
\]
Thus $\operatorname{rk}f=v(X)/v(B)$ and $\operatorname{rk}g=v(Z)/v(B)$, so
the first map is monic and the second epic. As
$gf=0$, equality of the length of the first
image with the length of the second kernel
shows exactness. It holds as well on the chosen
copies by the preceding isomorphisms.

\proofstep{Normalization}
Apply a $K$-linear endofunctor of scale $v(B)$
as constructed after Lemma~\ref{lem:rankcomparison}.
This gives the desired lengths on the list.
For each $X$ choose once and for all an integer
$j(X)\ge\max(1,v(X))$. By
Lemma~\ref{lem:rankcomparison} move the resulting
$X$ isomorphically to a subspace of the $j(X)$-th
power of the length-one space, conjugating the
assigned arrows accordingly. Give a missing object
the zero subspace and arrows incident to it the
zero map.

\proofstep{The limit}
Take the limit of these systems along an ultrafilter
containing all tails, adjoining an auxiliary positive
integer tending to infinity. In this application of
Lemma~\ref{lem:limitingfamilies} the families may vary.
The field $k$
and the new index set are fixed. Permutations act
componentwise, and the union of the supports of
representatives has cardinality at most $\kappa$.
For two members specified by disjoint supports,
the two moves in the proof of
Proposition~\ref{prop:fieldlimits} make the supports
of representatives disjoint at every coordinate
without changing the two limiting members.
Thus independence passes to the limit. Complement
relations and exact implementation of permutations
on countable lists, off a prescribed support, pass
by using the corresponding choices at each coordinate.
The $K$-action with empty support and the factorial
matrix actions at single indices pass by their graphs.
The flags are the transports of the same old flags,
so every joint cut dimension needed in
\eqref{eq:hardflag} agrees at every coordinate.
Their limiting cuts still define flags by preservation
of distances between any two cuts, including left
limits. This proves the required uniform flag property.
All further enlargement operations of
Proposition~\ref{prop:fieldlimits} are therefore
available.

\proofstep{Graphs and identities}
Each assigned object and graph now lies in
a fixed finite arity. On a tail every particular
graph projects isomorphically onto its source.
The dimension and intersection formulas for this
pass to the limit, so it is still a graph. Each
identity for an additive functor respecting
$\mathcal R$-scalars holds on a tail, hence
holds in the limit by the graph operations.
The object lengths, zero composites and ranks
in each listed triple also hold on a tail, giving
the length and exactness assertions.
\end{proof}

\begin{corollary}\label{cor:latwindowreal}
There is an additive $\mathcal R$-linear functor
$\mathcal L\to\mathcal A_K$ sending every object
to one of length $w(L)$ and every admissible complex
\eqref{eq:latdesiredprefix} to a complex exact
through its prescribed term. It is simultaneous
for all arcs of the chosen grid and all the
specified twists and marked tests.
\end{corollary}
\begin{proof}
Compose the functors of
Proposition~\ref{prop:latoperations} and
Theorem~\ref{thm:latrealize}.
\end{proof}

\section{Construction of the sheaf on the generic fibre}
\label{sec:latbuildfibre}

\sectionopening{In this section, we apply the realization $\Phi$ of
Corollary~\ref{cor:latwindowreal} (Section~\ref{sec:latrealize}) to the
objects of Section~\ref{sec:latjets} and sheafify the resulting section
modules on $\bar X_K$. We prove exactness of presentations
(Lemma~\ref{lem:lattail}), the cohomology of the sheaves
$\mathcal G_\xi$ (Proposition~\ref{prop:latbuilddepth}) and that
$\mathcal G_{Y_1}$ is the restriction of $\mathcal G_*$ to $Y_1$
(Proposition~\ref{prop:lattruequot}). These sheaves give the fibre
hypothesis in Section~\ref{sec:latclose}.}

Keep a grid, the two possible corrections and the
common data of Section~\ref{sec:latiteration}.
For each correction use
Corollary~\ref{cor:latwindowreal} for this grid.
Write $\Phi$ for the specific composite from
$\mathcal L$ constructed in its proof.
Use right modules over the resulting coefficient
ring $R$ with central $K$-action. Thus the
objects obtained by $\Phi$ are finite projectives.

\begin{lemma}\label{lem:lattail}
Let $L'\to L\to L''$ be a complex in
$\mathcal L$ which at every $n,U$ and every
degree $jh$, $j\ge0$, is exact at $L$ and
surjective onto $L''$. Then
\[
                \Phi(L')\longrightarrow\Phi(L)
                         \longrightarrow\Phi(L'')\longrightarrow0
\]
is exact.
\end{lemma}
\begin{proof}
\proofstep{Kernels before $\mathsf S_C$}
For the functors of \eqref{eq:latoperation} fix an
evaluation at $a,n,F,U$. Before applying $\mathsf S_C$
we have a complex $M'\to M\to M''$ with the
asserted exactness on the nonnegative ray by
exactness of $F$. Its terms satisfy
Corollary~\ref{cor:latsectionarbitrary}. Let
$N=\ker(M\to M'')$ in the category of all graded
modules in $C$. It is still nilpotent for the
specified sections. It is regular from zero along
$h$, since the three complexes of
\eqref{eq:latboxkoszul} for $N,M,M''$ are short
exact termwise, hence the first is exact if the
other two are. Likewise the kernel of $M'\to N$
is nilpotent and regular, since this map is
surjective on the same ray.

Apply the exactness assertion for $\mathsf S_C$
to both sequences with kernels, obtaining the
required exact end of the complex at every
evaluation in $\mathcal P$. The extra endomorphism
on the value does not change exactness.

\proofstep{Kernels in $\mathcal P$}
The category $\mathcal P$ is closed under kernels
of maps epic at every evaluation. Indeed in the
cokernel argument of Proposition~\ref{prop:latoperations}
take instead the kernels between the two exact
three-term complexes with an epimorphism in every
position. They form an exact complex, and the
difference of scales in the opposite order is
nonnegative at the identity evaluation. This works
in each of the two functor variables. Naturality
follows by the kernel property. Consequently the
factorization through two short exact sequences
with kernels applies again in $\mathcal P$.
Theorem~\ref{thm:latrealize} proves the claim.
\end{proof}

\subsection{Sheafification of the section modules}\label{c17:sheaf}

\sectionopening{In this subsection, we define the modules
$G_{\xi,b}=\Phi(L_\xi(bh))$ and their sheaves $\mathcal G_\xi$ on
$\bar X_K$ (Lemmas~\ref{c17:lem-action} and~\ref{c17:lem-annihilate}) and
compute their cohomology (Proposition~\ref{prop:latbuilddepth}).}

Fix one arc. Use $Y_1$ for any closed subscheme
of $X$ supported in $Z$ with a sheet on its support,
including thickenings, and the subscript $\xi=*$ or $\xi=Y_1$
as in Section~\ref{sec:latjets}. Write
$L_\xi(g)$ for the corresponding object in
$\mathcal L$, using the full projection for
$Y_1$. Set, for sufficiently large integers $b$,
\[
                    G_{\xi,b}=\Phi(L_\xi(bh)).
\]
Use an entire tail $b\ge b_\xi$ on which the
objects exist and all the conclusions of
Theorems~\ref{thm:latjetquot} and~\ref{thm:latweights}
apply, with $b_\xi\ge0$. For $\xi=*$ take the
common threshold independent of arc and grid.
The other thresholds need only be uniform in
the set $A$ for a fixed marked test and arc.

\begin{lemma}\label{c17:lem-action}
The modules $\bigoplus_{b\ge b_\xi}G_{\xi,b}$ carry a graded action of
\[
             K\otimes_k\bigoplus_{d\ge0}
                              H^0(X,\mathcal H^d),
\]
which for sections with $\mathcal R$ coefficients agrees with applying
$\Phi$ directly.
\end{lemma}

\begin{proof}
Multiplication by each section is an arrow
between the indicated twists before applying $\Phi$.
The relations hold on the nose and all maps are
$k$-linear. Extend by the central $K$-action. For
sections with $\mathcal R$ coefficients this agrees
with applying $\Phi$ directly by its scalar
compatibility. On $\bar X$ global sections of
each constant line bundle are obtained by this
extension of scalars from $k$ to $\mathcal R$,
using an affine chart equalizer and flatness
over the field. The same holds for extension to
$K$.
\end{proof}

Put zero in degrees below $b_\xi$. Sheafify on
$\bar X_K=X\times_k\operatorname{Spec}K$
by taking the degree-zero part on inverting
each $x_i$, and denote the sheaf by $\mathcal G_\xi$.
The affine coordinate rings are the corresponding
degree-zero localizations of the displayed scalar
algebra. Indeed apply the clearing calculation
of Lemma~\ref{lem:changebound} to the structure
sheaf and use scalar extension on charts.
Restriction to intersections is further localization
by the ratios $x_j/x_i$. These facts give a
quasi-coherent sheaf with right $R$-action, with
sections on each chart in twist $b$ computed by
degree $b$ after localization. The construction
is unchanged on increasing the threshold.

\begin{lemma}\label{c17:lem-annihilate}
The equations \eqref{eq:latgraphforms} annihilate each $\mathcal G_\xi$.
Hence $\mathcal G_\xi$ is a direct image from $D_{*,K}$.
\end{lemma}

\begin{proof}
For a section of degree
$l_{j(v)}$ multiply first by sections generating
the line of degree $dh-l_{j(v)}$ for $d$ large.
The resulting equations have degree $dh$, so their
actions are already zero by the identities on
$N_\xi(U)$ and $\mathcal R$-linearity of $\Phi$.
Cancel a generating section locally.
\end{proof}

\begin{proposition}\label{prop:latbuilddepth}
For $b\ge b_\xi$ the natural map gives
\[
     G_{\xi,b}=H^0(\bar X_K,\mathcal G_\xi(b)),\qquad
        H^i(\bar X_K,\mathcal G_\xi(b))=0\quad(i>0).
\]
For an integer $c_-$ independent of the grid,
the arc, $E$ and the choice of correction one has
\[
        H^i(\bar X_K,\mathcal G_*(b))=0
                         \qquad(b\le c_-,\ 0\le i<D-s).
\]
Here integer twists are by the embedding line.
\end{proposition}
\begin{proof}
\proofstep{The augmented chart complex}
For any $q\ge1$ form the augmented Koszul
complex of the $x_i^q$ on the twists
$L_\xi((b+qj)h)$ in $\mathcal L$, starting
with $j=0$. At degree $lh$, $0\le l\le b_1$,
in each evaluation it is \eqref{eq:latboxkoszul}
for the regular object starting at $bh$ and
with offset $l$. Thus the whole complex is exact
at these evaluations, including at its last
nonzero term. Append a zero term and apply
Corollary~\ref{cor:latwindowreal}. Pass to the
limit over $q$ with the transitions in the proof
of Proposition~\ref{prop:latboxkoszul}. This
filtered colimit is taken after applying $\Phi$,
in all right $R$-modules. An element $u$ of the term for $I$ at level
$q$ represents $u/(\prod_{i\in I}x_i)^q$.
Thus we obtain exactness of the augmented chart
complex at $b$.

\proofstep{The negative bound}
Take $c_-$ so small
that \eqref{eq:latjetdepth} applies to
$(b+l)h$ for all $b\le c_-$ and $0\le l\le b_1$.
Use $\xi=*$, fix any such $b$ and take $q$
large enough that $b+q\ge b_*$. Use only the
nonempty subsets, starting in degree zero with
the singleton terms, thus using $L_*((b+qj)h)$
only for $j\ge1$. This is a complex in
$\mathcal L$ since the multiplications commute.

In degree $lh$ at $n,U$ its cohomology is
\[
               H^i\big(X,\mathcal N_*(U)((b+l)h)\big).
\]
Indeed the corresponding nonaugmented complex
of sheaves resolves the sheaf at $(b+l)h$
by local contraction, and every term used has
vanishing higher cohomology by the high threshold.
Applying the chart complex and taking cohomology
in the two orders proves the assertion. Thus it
is exact in the cohomological degrees $i<D-s$ in all degrees $lh$,
$0\le l\le b_1$. Apply the assertion of
Corollary~\ref{cor:latwindowreal} on admissible complexes, extending by
zero terms if needed. Again take the direct limit
over $q$. The resulting nonaugmented complex
computes the cohomology of $\mathcal G_*(b)$,
giving the second assertion.
\end{proof}

\subsection{Recovering the actual cyclic quotients}\label{c17:true}

\sectionopening{In this subsection, we prove that the sheaf
$\mathcal G_{Y_1}$ of a closed marked test is the restriction of
$\mathcal G_*$ to $(Y_1)_K$ (Proposition~\ref{prop:lattruequot}), using
Lemma~\ref{lem:lattail}.}

\begin{proposition}\label{prop:lattruequot}
For every closed marked test as above the
restriction on high pieces induces the canonical
quotient
\begin{equation}\label{eq:lattruequot}
              \mathcal G_*\longrightarrow
                   \mathcal G_{Y_1}
                   \simeq\mathcal G_*
                     \otimes_{\cO_{\bar X_K}}\cO_{(Y_1)_K},
\end{equation}
where $(Y_1)_K$ denotes the constant extension
of the closed subscheme to $\bar X_K$.
For smaller tests the maps agree with the
corresponding restrictions on these quotients.
\end{proposition}
\begin{proof}
\proofstep{The presentation}
Use generators $s_i$ of the ideal sheaf of
$D_{Y_1}$ in $\bar X$ from the resolution in
Theorem~\ref{thm:latjetquot}, with degrees $d_i h$,
$d_i\ge0$. For every sufficiently large $b$
there is a complex
\[
        \bigoplus_i L_*((b-d_i)h)
              \xrightarrow{(s_i)} L_*(bh)
                \longrightarrow L_{Y_1}(bh).
\]
The last map is the natural restriction, and the
composite is zero on every degree of each evaluation.

For every $l\ge0$ it is exact at the last two
terms in degree $lh$, uniformly in $n,U$. Indeed
the presentation by the $s_i$ with the original
$\mathcal M(U)$ in the first two terms is exact
to this extent on sections by the high-twist
argument of Theorem~\ref{thm:latjetquot}. At
the same time the maps to $\mathcal N_*(U)$
are surjective on sections at the finitely
many indicated twists and along their tails.
Thus one can replace those first two terms
by their quotients. Explicitly any element
in the new kernel lifts to the old middle term,
where it already lies in the image of the
generating relations. Project those relations
to obtain the required preimage.

\proofstep{Sheafification}
By Lemma~\ref{lem:lattail} we get a presentation
after $\Phi$ in all these high degrees. Truncate
the three terms at a common threshold,
so the source pieces are $\bigoplus_i G_{*,b-d_i}$.
The maps commute with section multiplication.
Sheafify by the exact operation of localization and taking
a homogeneous piece. This gives the quotient of
$\mathcal G_*$ by the ideal sheaf of $D_{Y_1}$
after extension to $K$. That ideal defines
precisely the intersection of $D_{*,K}$ with
$(Y_1)_K$, by the definition of flat closure.
Since $\mathcal G_*$ is already killed by the
ideal of $D_{*,K}$ we obtain \eqref{eq:lattruequot}.
All identifications are by the actual quotient
maps. Compatibility for smaller tests follows
by composing these surjections.
\end{proof}

\section{The fibre hypothesis and the absolute values on lattices}
\label{sec:latclose}

\sectionopening{In this section, we descend the sheaves of
Section~\ref{sec:latbuildfibre} to the generic fibre $Y$ of the incidence
of Section~\ref{sec:latparams} (Proposition~\ref{prop:latallmarks}), verify
the fibre hypothesis of Section~\ref{sec:latrankformula}
(Theorem~\ref{thm:latfibreexist}), and deduce $|\alpha_i|=1$ for the
equivariant functions of Theorem~\ref{thm:latsign}
(Corollary~\ref{cor:latabsolute}), which is applied in
Section~\ref{sec:latglobal}.}

Return to the incidence of Section~\ref{sec:latparams}.
Here $X$ denotes the incidence, $Y$ its generic
fibre over the parameter space $B'$, and $\beta:Y\to X$
the projection. Use $Y_1$ for a closed subscheme
of $X$ with support in the base of a sheet in $Z$.

\begin{proposition}\label{prop:latallmarks}
For each chosen arc and choice of correction
in Section~\ref{sec:latbuildfibre}, there is a
sheaf $\mathcal F$ on $Y$ with the two properties
required of the sheaf in Section~\ref{sec:latspread}.
On $C_0(\mathcal V)$ for every marked coherent
test there are Boolean projections with the
naturality of \eqref{eq:latcolour}. For $\mathcal V=
\cO_{Y_1}(b)$ and $b$ sufficiently large the
image of the projection for $A$ identifies with
\[
                          \Phi(L_{Y_1,A}(bh)).
\]
Here $L_{Y_1,A}(bh)$ uses the marked summand
of $N_{Y_1}$ before applying $\Phi$.
\end{proposition}

\begin{proof}
\proofstep{The sheaf $\mathcal F$}
Since the generic point of the arc maps to the
generic point of $B'$, we have
\[
          D_{*,K}=Y\times_{\operatorname{Spec}\kappa}
                               \operatorname{Spec}K .
\]
Write $u:D_{*,K}\to Y$ for the projection and
$v:D_{*,K}\hookrightarrow\bar X_K$ for the graph
in the constant family. Both maps are affine.
Regard $\mathcal G_*$ as $v_*\mathcal G$ by the
graph equations, and set $\mathcal F=u_*\mathcal G$.
This is a quasi-coherent sheaf with the given
right $R$-action. On affine charts the $\kappa$-action
on the direct image is through the specified
embedding in $K$, whose action is the central one
on the modules used in the localizations.

\proofstep{Cohomology}
For any coherent sheaf $\mathcal V$ on $X$ let
$\mathcal V_K$ denote its constant extension.
For all $i$ there are natural isomorphisms
\begin{equation}\label{eq:latpushmarks}
\begin{aligned}
 H^i(Y,\mathcal F\otimes\beta^*\mathcal V)
 &\simeq H^i(D_{*,K},\mathcal G\otimes u^*\beta^*\mathcal V)\\
 &\simeq H^i(\bar X_K,\mathcal G_*\otimes\mathcal V_K).
\end{aligned}
\end{equation}
Indeed $u^*\beta^*\mathcal V=v^*\mathcal V_K$.
For either affine map the tensor formula on
taking direct images is just associativity of
tensor product on each affine open in the target.
Affine inverse images compute the same chart
complex, or one can apply \cite[Lemma 30.2.4]{Stacks}.
Use $\mathcal V=\mathcal H^b$ in
\eqref{eq:latpushmarks}. The embedding on $Y$
is the restriction of the chosen embedding,
and $\dim Y=D-s$ by dominance and the
transcendence degrees of the function fields.
Proposition~\ref{prop:latbuilddepth} supplies
\eqref{eq:twisteddepth} with both fixed lines
trivial and the required finite projective
section modules.

\proofstep{Projections on cyclic tests}
For the chosen marking on $Y_1$ use the
idempotent on $L_{Y_1}(bh)$ for $A$ supplied
by Theorem~\ref{thm:latjetquot}. It commutes
with the section maps and with scalars, and
its image is the split summand $L_{Y_1,A}(bh)$.
The functor $\Phi$ preserves the splitting and
all the Boolean identities. On localizing we
get an $\cO_{\bar X_K}$-linear, right $R$-linear
idempotent $p_{Y_1}(A)$ on $\mathcal G_{Y_1}$.
For smaller closed tests these maps intertwine
the quotient maps of \eqref{eq:lattruequot},
using the restricted sheet. This is an identity
between maps on a common tail before localization.
On changing the marking by $\eta$ the corresponding
projection has index $\eta A$.

\proofstep{Projections on coherent tests}
Take now a marked coherent $\mathcal V$ and use
$Y_1=V(\operatorname{Ann}\mathcal V)$. Its underlying
set is precisely the support of $\mathcal V$.
By \eqref{eq:lattruequot},
\[
  \mathcal G_*\otimes_{\cO_{\bar X_K}}\mathcal V_K
       \simeq
  \mathcal G_{Y_1}\otimes_{\cO_{(Y_1)_K}}\mathcal V_K .
\]
On the right we use direct image from $(Y_1)_K$.
The maps $p_{Y_1}(A)\otimes 1$ are Boolean
projections. One may use any larger closed test
annihilating $\mathcal V$ with compatible marking,
since the quotient maps intertwine the idempotents.
More explicitly, tensoring such a quotient map with
$\mathcal V_K$ gives an isomorphism as both ideals
kill $\mathcal V_K$.

\proofstep{Maps of tests}
For a map of tests factor the map through its
coherent image. The image is killed by both ideals,
so in the first map we can compute both projections
using the source subscheme and in the second
using the target subscheme. With each of the
respective restricted markings the maps intertwine
by functoriality of tensor product. On the image
the two markings are related by the specified
translation on the common support. Thus the first
projection for $A$ agrees there with the second
for $\eta A$. This proves the desired identity
for the composite, without any injectivity
assumption on the tensor of the inclusion.

\proofstep{Sections}
Take sections and use \eqref{eq:latpushmarks}
at $i=0$. For the cyclic test $\cO_{Y_1}(b)$ the
resulting projection is that on sections of
$\mathcal G_{Y_1}(b)$, induced by $p_{Y_1}(A)$.
The isomorphism of Proposition~\ref{prop:latbuilddepth}
is the natural one to the localizations, so for
$b\ge b_{Y_1}$ it respects these idempotents.
This gives the stated identification of the image.
\end{proof}

\begin{theorem}\label{thm:latfibreexist}
Under the coefficient and formal hypotheses of
Theorem~\ref{thm:latproduct}, including the family of Proposition~\ref{prop:fieldlimits}, whose construction uses Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$, the fibre hypothesis of
Section~\ref{sec:latrankformula} holds, with
$\mathcal H_0=\mathcal H$.
\end{theorem}
\begin{proof}
\proofstep{The common constants}
Fix the geometry and the word algebra for the
construction on the special fibre. By
Proposition~\ref{prop:latfibrebound} the two charges,
for every $E$, have a common mass bound. Thus
Theorem~\ref{thm:latsectionfunctor} and
Corollary~\ref{cor:latsectionarbitrary} fix the
coefficients $z_n$ and the auxiliary interval $[0,b_1]$ before
any arc is chosen; on it exactness is preserved on the special fibre.
Its length does not depend on the interval in the cube construction.
Next fix $b_*$ using the uniform parts of
Theorems~\ref{thm:latjetquot} and~\ref{thm:latweights},
and $c_-$ using \eqref{eq:latjetdepth} with the
finitely many offsets $0\le l\le b_1$.

\proofstep{Ranks on cyclic tests}
Now take any grid and either choice of correction.
Construct the simultaneous category of
Section~\ref{sec:latiteration} and apply
Corollary~\ref{cor:latwindowreal}. Theorem~\ref{thm:latrealize}
allows the support bound for any subsequent
means and enlargements. Apply
Proposition~\ref{prop:latallmarks} on every arc
in the resulting single family. For an integral
$Y_1\subseteq Z$ the rank on the high cyclic
test with twist $b$ is
\[
        \ell(\Phi(L_{Y_1,A}(bh)))=w_{Y_1,A}(bh).
\]
By \eqref{eq:latweighttest} this is
\eqref{eq:latcandidate} with the common data
fixed above. Its threshold can depend on the arc
and on $Y_1$.

\proofstep{The symbol data}
It remains to ensure that the linear symbol data
in \eqref{eq:latletters} can be fixed before the
grids, even though the final coefficient family
can vary. In preparing $\mathcal A_0$ take the
initial support bound at least
$\max(|K|,|\mathcal E|)$ and large enough for
the subsequent operations of
Theorem~\ref{thm:latproduct}. Start the sequence
only after preparing the factor actions as in
that theorem. Thus the distinguished endomorphism
ring $R_0$ contains the factor rings $\mathfrak E$
of the simple function constructions, using
constant embeddings, with their original ranks.
Fix the linear symbols, their scalar denominator
$c_0$ and the word algebra for the outer construction
at this step.

\proofstep{Matrix ranks}
In each realization of Theorem~\ref{thm:latrealize}
we may retain a unital map from $R_0$ to the
endomorphism ring of the new distinguished object,
preserving all matrix ranks. When a weight is
positive, take the copy at one fixed new index
throughout Lemma~\ref{lem:latoldring}. Its graphs
pass to the final limit over finite lists, with
the matrix ranks proved in that lemma. When all
weights are zero, use the zero functor into a
family obtained from $\mathcal A_0$ by adding the
field $K$. In the specialization argument of
Proposition~\ref{prop:fieldlimits} use the finitely
generated $k$-subalgebras of $K$ generated by the
finite lists and the inverses of their nonzero
members. A residue map to $k$ exists by
\cite[Theorem 10.34.1]{Stacks}, fixes $k$, and
preserves nonvanishing of the listed units.
This gives the central $K$-action extending $k$.
Constants preserve the old endomorphism ring
with all matrix ranks.

\proofstep{The simple functions}
Consequently \eqref{eq:externalaction} applies to
the same $\mathfrak E$ in every final family.
The simple function argument in
Lemma~\ref{lem:latdensity} therefore uses the
same simple functions and the same ideal of
sequences of vanishing integrated rank.
Explicitly, on any projected object $V$ of
density bounded by $c_V$, a simple function
$\sum_j a_j1_{B_j}$ on a partition acts with rank
\[
      \sum_j\operatorname{rk}(a_j)
                   \operatorname{rk}P_V(B_j)
       \le c_V\sum_j\mu(B_j)\operatorname{rk}(a_j),
\]
with the ranks on the right computed in the old
ring. Thus this action kills the old ideal.
The subsequent matrix construction uses the
unchanged bound \eqref{eq:universalmatrix}.
The same $U,\lambda^0,\phi_A,c_0$ work on all
grids. This assertion concerns the available
actions on objects with a given density bound.
It requires no density estimate for our sheaves.
This completes the verification of the fibre
hypothesis. Now Corollary~\ref{cor:latrankuniform}
supplies the uniform density in \eqref{eq:latcolour}
for those sheaves.
\end{proof}

\begin{corollary}\label{cor:latabsolute}
Let $p$ be the residue characteristic of the local field $F$ of
Theorem~\ref{thm:latsign}, and apply Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$. Use the
lattice group and probability action in
Theorem~\ref{thm:latsign}. Assume that the action
satisfies the coordinate conditions of
Theorem~\ref{thm:adeltests} and
Lemma~\ref{lem:latbranch}. Let $f$ be equivariant
on all rational lattices, with coefficients in
$\mathcal M$, satisfying \eqref{eq:lateigen}.
If $|e_n|=1$, some $N_i>0$ in
\eqref{eq:latnorm}, and $\alpha_i/\alpha_j\ne q$
for all $i,j$, then
\[
                         |\alpha_i|=1\qquad(1\le i\le n).
\]
\end{corollary}
\begin{proof}
The second action from Proposition~\ref{prop:latinterval}
has one nonarchimedean coordinate vector, as
checked after its proof. This meets also the
additional finiteness and integrality conditions
of Lemma~\ref{lem:latbranch}. Apply that lemma to
the two actions and their finite products.
Use Theorem~\ref{thm:latproduct} on each of the
specified incidences, using the coefficient
families of Proposition~\ref{prop:fieldlimits}.
Theorem~\ref{thm:latfibreexist} now gives the
remaining hypothesis of Theorem~\ref{thm:latassemble}.
Corollary~\ref{cor:latfibre} gives the result.
All coefficient families used here are those of
Proposition~\ref{prop:fieldlimits} over $k=\overline{\mathbf F}_p$,
with $p$ the characteristic of the scheme of
Theorem~\ref{thm:latgeometry}; Proposition~\ref{prop:latinterval}
is used for the same $p$. No other prime enters.
\end{proof}

The proof of the corollary uses the coherent
comparison for the specified geometric tests; the
more general estimate \eqref{eq:finiteestimate}
for arbitrary supported Chow classes is not needed.

\section{Realization by cuspidal Hecke eigenfunctions}
\label{sec:latglobal}

\sectionopening{In this section, we construct the lattice data from a
cuspidal representation $\bpi$ spherical at $v$ and deduce the spherical
Ramanujan bound (Theorem~\ref{thm:latspherical}) from
Corollary~\ref{cor:latabsolute} of Section~\ref{sec:latclose}. The rational
points of $\GL_n$ give the probability space
(Lemma~\ref{lem:latadelic}), on which the group of
Lemma~\ref{lem:smalllattice} acts at $v$; the quotient by the positive
real centre makes all evaluations at lattices have the same positive
squared norm (Proposition~\ref{prop:latglobal}). Subsection~\ref{c17:single}
treats a single bounded function (Corollary~\ref{cor:latbounded}).}

\subsection{Probability space and rational coordinates}\label{c17:prob}

\sectionopening{In this subsection, we define the action of $\Gamma$ on
$\Omega=\Delta\backslash G^1$ and verify the coordinate and cocycle
hypotheses of Theorem~\ref{thm:adeltests} and Lemma~\ref{lem:latbranch}
(Lemma~\ref{lem:latadelic}).}

Let $F$ now denote a number field, $v$ a finite
place, $K=F_v$, $\pi$ a uniformizer and $q$ the
residue cardinality. Put $G=\GL_n$, $n\ge2$,
$\Delta=G(F)$ and
\[
     G^1=\{x\in G(\A):|\det x|_{\A}=1\}.
\]
Use the diagonal embedding for $\Delta$. Write
$z(x)$ for the central adele which at all infinite
places has positive scalar
$|\det x|_{\A}^{1/(n[F:\Q])}$ and at finite places
is the identity. Thus $z$ is a homomorphism onto
the group $Z_{>0}$ of these positive scalars, and
\[
              G(\A)=Z_{>0}\times G^1 .
\]
This uses squared modulus at the complex places.
Write $\iota:G(K)\to G(\A)$ for insertion in the
$v$-factor. Choose $\Gamma\subseteq\SL_n(K)$ by
Lemma~\ref{lem:smalllattice} and put
\[
                   \Omega=\Delta\backslash G^1,\qquad
          \gamma[x]=[x\iota(\gamma)^{-1}]\quad(\gamma\in\Gamma).
\]
The product formula gives $\Delta\subseteq G^1$.

\begin{lemma}\label{lem:latadelic}
This is a probability preserving action on a
standard Borel space with an invariant probability
of full support satisfying the coordinate and
cocycle hypotheses of Theorem~\ref{thm:adeltests}
and Lemma~\ref{lem:latbranch}.
\end{lemma}
\begin{proof}
\proofstep{Haar measure and finite volume}
The measure on $G(\A)$ is bi-invariant. Locally
multiply additive matrix measure by the factor
$|\det x|_w^{-n}$, since left or right translation
by $a$ has Jacobian $|\det a|_w^n$. At finite places
normalize the maximal compacts to volume one.
Thus the measure on the restricted product and
hence that on its direct factor $G^1$ are bi-invariant.
The group $\Delta$ is discrete, as a neighborhood
requiring all entries of $x-1$ integral at finite
places and of modulus less than one at infinity
contains no other rational point by the product
formula. By \cite[\S5, Theorems 5.1--2, pp.~22--23]{GoJ}
the quotient by $\Delta$ has finite volume.

\proofstep{The Borel model}
The group
$G^1$ is second countable since one can use the
countable union of the open products allowing finitely
many unrestricted places. Its Borel structure is
the one inherited from the countable product of
local matrix spaces. Indeed on each of the prescribed
open products the restricted topology is the product
topology. The restricted product is Borel in that
ambient space, and $G^1$ is closed in the restricted
product. Take a countable open cover $U_i$ of $G^1$
with $U_iU_i^{-1}\cap\Delta=\{1\}$ by discreteness.
A Borel transversal is
\[
            D=\bigcup_i\left(U_i\setminus
                         \bigcup_{j<i}\Delta U_j\right).
\]
Each $U_i$ maps homeomorphically onto its image in
$\Omega$ since the quotient map is open. Thus the
section $\sigma:\Omega\to D$ is Borel and identifies
$\Omega$ with a Borel subset of a countable product
of complete separable metric spaces.
Haar measure on the transversal is independent
of the choice of representatives by partitioning
according to the countably many left translations.
Hence it is invariant under the right action of
$G^1$. A nonempty open set has positive measure
since its inverse image is open and is covered by
countably many translates of its representatives.
Normalize to total mass one.

\proofstep{The cocycle}
For $\gamma\in\Gamma$ and $x\in\Omega$ let
$a(\gamma,x)\in\Delta$ be determined by
\[
          \sigma(\gamma x)=a(\gamma,x)
                            \sigma(x)\iota(\gamma)^{-1}.
\]
Its level sets are Borel. Uniqueness gives
$a(\gamma\eta,x)=a(\gamma,\eta x)a(\eta,x)$.
Thus $b(\gamma,x)=(a(\gamma,x),\gamma)$ is a
cocycle with countable target $\Delta\times\Gamma$.

\proofstep{Coordinates}
The algebraic entries of a finite symmetric
generating set of $\Gamma$, together with the
image of $F$ in $K$, generate a number field
$L\subseteq K$. For a place $w$ of $F$, put
$L_w=L$ for $w=v$ and $L_w=F$ otherwise, using
the given embeddings in $F_w$. Write $k_w=\R$
at infinity and $k_w=\Q_\ell$ for $w\mid\ell$
finite. For each $w$ choose a rational basis of
$M_n(L_w)$, using the same basis at all $w\ne v$.
Take the column indexed by the basis elements $B$
with entries
\[
       c_w(x)_B=\operatorname{Tr}_{F_w/k_w}
                             \Tr(B\sigma(x)_w).
\]
Here $\Tr$ denotes matrix trace.
These columns separate points. Indeed for distinct
matrices at $w$ a single elementary matrix times
a local scalar can pair with the difference to give
matrix trace one and hence nonzero field trace.
By density and continuity a matrix over $L_w$ also
gives nonzero field trace, so one of the basis
elements does.

Put $\gamma_w=\gamma$ at $v$ and $\gamma_w=1$
elsewhere. On columns of values of rational linear
functionals $\lambda$ define
\[
              (\rho_w(a,\gamma)\lambda)(B)
                        =\lambda(\gamma_w^{-1}Ba).
\]
The substitutions on $B$ compose in reverse order,
so the resulting rational matrices give a homomorphism.
Cyclicity of matrix trace proves
\eqref{eq:linearcoordinates}. Off $v$ these matrices
are identical for fixed $(a,\gamma)$. They have
only finitely many primes in their denominators,
and there are finitely many places over each prime.
There are also only finitely many real coordinate
fields in the list, including those used at complex
places. This proves the remaining assertions.
\end{proof}

\subsection{A bounded vector and its Hecke translates}\label{c17:bounded}

\sectionopening{In this subsection, we construct a bounded continuous
Hecke eigenfunction from $\bpi$ (Lemma~\ref{lem:latbounded}), derive the
equivariant function for Corollary~\ref{cor:latabsolute}
(Proposition~\ref{prop:latglobal}), and prove
Theorem~\ref{thm:latspherical}.}

\begin{lemma}\label{lem:latbounded}
Let $\bpi\in\cA_n$ be spherical at $v$ with
Satake multiset $\{\beta_i\}$ in the convention of
\eqref{eq:hecke}. There is a nonzero continuous
bounded function $\varphi$ on $\Delta\backslash G(\A)$,
right invariant by $K_v=G(\cO_v)$, transforming on
$Z_{>0}$ by a unitary character and satisfying
the Hecke equations \eqref{eq:hecke} with these
parameters pointwise.
\end{lemma}
\begin{proof}
\proofstep{The twisted cuspidal representation}
Let $\omega$ be the central character and put
$\chi(g)=\omega(z(g))$. This is a unitary
automorphic character of $G(\A)$ since $z$ is
trivial on $\Delta$. The twist $\bpi\otimes\chi^{-1}$
is trivial on $Z_{>0}$ and occurs in
\[
                    L^2_{\rm cusp}(Z_{>0}\Delta\backslash G(\A)).
\]
Indeed use the cuspidal Hilbert realization with
central character and multiply its functions by
$\chi^{-1}$. The additional central variable modulo
$Z_{>0}$ and the rational scalars has finite volume
by compactness of the norm-one idele class group
\cite[Ch.~V, 4.4]{Milne}. The absolute values are
unchanged by the twist, and the constant terms
still vanish since unipotent elements have
determinant one.

\proofstep{A smooth spherical vector}
Choose a nonzero vector in this realization
fixed by $K_v$, using the local spherical line
in the restricted tensor product
\cite[\S4, pp.~19--21]{GoJ}. For each $j$, the
eigenvalue on it is that of \eqref{eq:hecke}
multiplied by $\chi(\iota(g_j))^{-1}$, where
$g_j=\operatorname{diag}(\pi I_j,I_{n-j})$.
This is because $\chi$ is constant on the
corresponding double coset.
Convolve by a smooth compactly supported function
of the form $1_{K_v}\otimes h$, using volume one
at $K_v$. Choose $h$ nonnegative of integral one
supported sufficiently near the identity off $v$.
Such functions are obtained by multiplying smooth
bumps at infinity and normalized indicators of
compact opens at finite places. The resulting
vector is still nonzero, since the integral of
the differences from the original vector has
norm less than half its norm for sufficiently
small support by continuity of the unitary
representation. The $K_v$ average acts as the
identity throughout, and the off-$v$ action
commutes with the Hecke operators.

\proofstep{Boundedness}
By \cite[Theorem 8.3, pp.~38--39]{GoJ} this vector
has a bounded continuous representative. Haar
measure on $\Omega$ has full support, so its
$K_v$-invariance and each Hecke identity hold
everywhere by continuity, using finite coset
sums for the latter. Multiplying by $\chi$
restores the original eigenvalues and gives
the required function.
\end{proof}

\begin{proposition}\label{prop:latglobal}
For this $\bpi$ and $v$ the action in
Lemma~\ref{lem:latadelic} supports an equivariant
function $f$ satisfying both recurrences of
\eqref{eq:lateigen}, the central modulus condition
and the ratio exclusions of
Corollary~\ref{cor:latabsolute} with
\[
                        \alpha_i=\beta_i^{-1}.
\]
In particular all the level norms are positive.
This construction works for every residue degree.
\end{proposition}
\begin{proof}
\proofstep{Equivariance and norms}
For a full lattice $A=h_A\cO_v^n$ and $x\in\Omega$ put
\[
                      f(A)(x)=\varphi(\sigma(x)\iota(h_A)).
\]
It is independent of the chosen lattice basis
by $K_v$-invariance and of the representative of
$x$ by $\Delta$-invariance. Use the actual bounded
Borel functions and regard them as constant
sequences in $\mathcal M$ of Section~\ref{sec:bloch}.
Taking $h_{\gamma A}=\gamma h_A$ shows that
$f(\gamma A)(\gamma x)=f(A)(x)$, which is the
required equivariance. Since $|\varphi|$ is
$Z_{>0}$-invariant, translating by
$z(\iota(h_A))^{-1}\iota(h_A)\in G^1$ gives
\[
           \mathfrak m(f(A)\overline{f(A)})
                     =\int_\Omega|\varphi(\sigma(x))|^2\,d\mu(x)>0 .
\]
The integrand on $\Omega$ is continuous and
nonzero somewhere by the product decomposition
of $G(\A)$, so positivity uses full support.
Each level has a nonempty finite set of orbit
representatives. This proves the norm assertion.

\proofstep{The recurrences}
The cosets calculated in Section~\ref{sec:sphere}
act at $h_A$ by replacing $A$ by the sublattices
between $\pi A$ and $A$ of colength $j$. Thus
\[
                D_j f=q^{j(n-j)/2} e_j(\beta) f.
\]
At $j=n$ this says $f(\pi A)=d_0 f(A)$ with
$d_0=\prod_i\beta_i$. Equality of the positive
squared norms implies $|d_0|=1$. Sending a
superlattice $B$ counted by $U_j$ to $\pi B$
gives
\[
        U_j f=d_0^{-1}D_{n-j}f
                     =q^{j(n-j)/2}e_j(\beta^{-1})f .
\]
These are precisely \eqref{eq:lateigen}. Finally
\eqref{eq:strict} gives $q^{-1/2}<|\beta_i|<q^{1/2}$,
so $\alpha_i/\alpha_j\ne q$. This last use of
generic unitarity only requires strict inequalities.
\end{proof}

\begin{theorem}[Spherical finite places]\label{thm:latspherical}
Let $p$ be a prime. We apply Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$
only through Theorem~\ref{thm:exchange}. Its
consequences used here are the coefficient families of
Proposition~\ref{prop:fieldlimits} and the uniform separation
estimate of Theorem~\ref{thm:separating}, for which no independent
proof is known (see the paragraph after its proof).
For every number field $F$, every $n\ge1$ and
$\bpi\in\cA_n$, at each spherical finite place $v\mid p$ all
the normalized Satake parameters have modulus one.
For $n=2$ the component $\bpi_v$ is tempered at
every finite $v\mid p$, including the ramified ones.
As $p$ varies these conclusions cover all finite places.
\end{theorem}
\begin{proof}
Fix $N\ge3$. For every number field $F$, take
$3\le n\le N$, $\bpi\in\cA_n$ and $v\mid p$ of absolute
residue degree at least two with $\bpi_v$ spherical. Lemma~\ref{lem:smalllattice}
provides the group required by
Theorem~\ref{thm:latgeometry}, with $m=n-1$.
Here $v\mid p$ and $\Gamma\subseteq\SL_n(F_v)$, so the
scheme of Theorem~\ref{thm:latgeometry} lives over
$\overline{\mathbf F}_{q}$ with $q$ a power of $p$, and
Corollary~\ref{cor:latabsolute} is applied at this $p$.
Lemma~\ref{lem:latadelic} and
Proposition~\ref{prop:latglobal} verify all the
other hypotheses of Corollary~\ref{cor:latabsolute}.
Consequently all the $|\beta_i^{-1}|$ are one.
No conclusion in another degree or at another
place enters this proof.

To cover all ranks through $N$, apply Theorem~\ref{thm:replace}
at the same prime $p$. Its
hypothesis concerns only places above $p$: the
quadratic extension in its proof is inert at $v$
and the adjoint lift is taken at $v$ itself, so
every place used lies above $p$, and those of
residue degree $>1$ are covered by the first
paragraph. Its sign hypothesis follows
from the result just obtained by the converse
in Theorem~\ref{thm:sign}, taking constant level
norms. Theorem~\ref{thm:replace} gives the claim,
including the finite ramified assertion in degree
two. In degree one it also follows immediately
from local unitarity.
\end{proof}

This lattice proof of the degree-two conclusion uses
the degree-three sign (obtained above using
Theorem~\textup{(X)} at $p$) and the adjoint lift.
There is no hypothesis on zeros of higher-degree
$L$-functions. The spherical calculation by
itself makes no assertion about a component
without a spherical vector. In particular the
degree-two argument for such components uses
the cancellation of a common character in the
adjoint representation.

\subsection{The formulation for a single bounded function}\label{c17:single}

\sectionopening{In this subsection, we use the determinant Hecke equation
to remove the central-character condition from the spherical formulation
of Subsection~\ref{c17:bounded} (Corollary~\ref{cor:latbounded}).
Discreteness of the cuspidal spectrum is used only after the noncompact
central variable is removed.}

\begin{corollary}\label{cor:latbounded}
Suppose $\phi$ is nonzero, continuous and bounded
on $\Delta\backslash G(\A)$ and has vanishing
constant terms for all standard maximal proper
parabolics. Suppose it is right $K_v$-invariant
and satisfies all $n$ Hecke equations
\eqref{eq:hecke} with the same tuple $\beta$.
Then this tuple occurs for a unitary cuspidal
representation spherical at $v$. In particular
all $|\beta_i|=1$ using Theorem~\textup{(X)} at
the residue characteristic of $v$
(Theorem~\ref{thm:latspherical}).
\end{corollary}

\begin{proof}
\proofstep{The compact group $B$}
Write $c$ for the idele equal to $\pi$ at $v$
and one elsewhere. The last equation gives
$\phi(cg)=\lambda\phi(g)$ with
$\lambda=\prod_i\beta_i$. As $0<\sup|\phi|<\infty$ and
$\sup|\phi|=\sup_g|\phi(cg)|=|\lambda|\sup|\phi|$, we get
$|\lambda|=1$. Choose $t\in\R$ with
$q^{-it}=\lambda$. The quotient
\[
              B=F^\times\backslash\A^\times/\langle c\rangle
\]
is compact Hausdorff. Indeed in the idele class
group the logarithmic norm splits by positive
scalars, the kernel is compact by
\cite[Ch.~V, 4.4]{Milne}, and the cyclic
subgroup projects bijectively onto a nonzero
lattice of the real line. It is closed and
a compact interval times the kernel covers
the quotient. Take normalized Haar measure on $B$.
At a point $g_0$ where $\phi(g_0)\ne0$ consider
the nonzero continuous function
$h(a)=|a|_{\A}^{-it}\phi(ag_0)$ on $B$.

\proofstep{A nonzero Fourier coefficient}
We show that some continuous character of $B$ has nonzero
Fourier coefficient in $h$. On $L^2(B)$
take the operator
\[
                         Tf(x)=\int_B h(x^{-1}y)f(y)\,dy .
\]
It is nonzero, since $(T\bar h)(1)=\int_B|h(y)|^2\,dy>0$
by continuity and full support.
The kernel is uniformly approximable by functions
constant on a finite partition into rectangles,
by continuity and compactness. The corresponding
operators have finite rank and converge in operator
norm by Cauchy--Schwarz. Thus $S=T^*T$ is compact
and maps into continuous functions. It commutes
with left translations. Put $r=\|T\|^2>0$ and
take unit vectors $u_j$ with
$\langle Su_j,u_j\rangle\to r$. Since $\|S\|\le r$,
expansion gives $\|(S-r)u_j\|\to0$. Passing to
a convergent subsequence of $Su_j$ gives a unit
eigenvector of $S$ for $r$. This eigenspace is
finite dimensional since otherwise an orthonormal
sequence there contradicts compactness. The commuting
unitary translations have a common eigenvector $u$
in it, by splitting into eigenspaces of any
nonscalar member and inducting. Since $u=r^{-1}Su$
is continuous the translation laws hold pointwise.
Evaluation at the identity shows $u$ is a nonzero
multiple of a continuous unitary character. Since
$Tu\ne0$, substitution $y=xa$ gives
$\int_B h(a)\overline{\xi(a)}\,da\ne0$
for the character $\xi=\overline{u/u(1)}$.

\proofstep{The central projection}
Put $\omega(a)=|a|_{\A}^{it}\xi([a])$. The function
\[
                   \phi_1(g)=\int_B\overline{\omega(a)}
                                                     \phi(ag)\,da
\]
is well defined since $\omega(c)=\lambda$.
It is nonzero at $g_0$, bounded and continuous,
and transforms by $\omega$ on the centre.
All the Hecke identities and the $K_v$-invariance
persist since central multiplication commutes
with the right action. The maximal constant terms
still vanish by Fubini.

\proofstep{All constant terms}
These vanishings imply all the proper constant
term vanishings. Indeed one may first move a
rational flag to a standard one by an element
of $\Delta$, which preserves the assertion for
every argument. In the unipotent radical of a
block upper triangular parabolic, the rectangular
first block row forms a normal vector subgroup,
the radical of a maximal parabolic. Its quotient
is the upper block unipotent group on the remaining
blocks and has the block diagonal splitting.
Integrate first over the first row modulo rational
points and then over this smaller quotient. This
is the invariant integral since conjugation by the
smaller group acts on that row with determinant
one, and rational elements also preserve the
rational lattice. The quotients are compact by
induction from compactness of $F\backslash\A$,
the upper unipotent case of \cite[\S5, p.~22]{GoJ}
in degree two.
The inner integral vanishes at every argument.

\proofstep{The cuspidal summand}
Use $\chi(g)=\omega(z(g))$ as in
Lemma~\ref{lem:latbounded}. Now $\chi^{-1}\phi_1$
is a nonzero vector in
$L^2_{\rm cusp}(Z_{>0}\Delta\backslash G(\A))$.
Indeed use boundedness and finite volume for the
norm, full support for nonvanishing, and Fubini
again for the constant terms after smooth compact
convolution as required in \cite[\S8, pp.~31--32]{GoJ}.
The discrete decomposition in \cite[\S8, p.~39,
after Theorem 8.3]{GoJ} gives a unitary irreducible
cuspidal summand with nonzero projection of this
vector. The orthogonal projection commutes with all
right translations. Hence this summand has a nonzero
$K_v$-fixed vector with the Hecke eigenvalues
modified by the factor $\chi(\iota(g_j))^{-1}$ in
degree $j$. Twisting the summand by $\chi$ yields
a member of $\cA_n$ with the original eigenvalues.
By \eqref{eq:hecke} these determine all elementary
symmetric functions and hence the multiset $\beta$.
\end{proof}

\begin{remark}\label{rem:route2}
The spherical statement of Theorem~\ref{thm:latspherical} can also be reduced to functorial transfers together with the Ramanujan conjecture over $\Q$ at almost all places; since both ingredients are open and not used here, this reduction is not included.
\end{remark}

\paperpart{Ramified places and local exponents}\label{part:ramified}
\section{What can be recovered at a ramified place}
\label{sec:latramified}

\sectionopening{In this section, we remove the
inertia action by cyclic base changes which keep
the representation cuspidal, allow prescribed local
extensions at finitely many finite places and keep
the sizes of the monodromy blocks. Subsection~\ref{c18:cyclic}
gives one cyclic step (Lemma~\ref{lem:latcyclicstep}),
and Subsection~\ref{c18:inertia} iterates it
(Proposition~\ref{prop:latremove}) and reduces the
finite places to the spherical case of
Theorem~\ref{thm:latspherical} in Section~\ref{sec:latglobal}
(Theorem~\ref{thm:latmonodromy}). The tower is used
again in Sections~\ref{sec:latread}--\ref{sec:latnewton}.}

\subsection{A cyclic step with prescribed local behaviour}
\label{c18:cyclic}

\sectionopening{In this subsection, we construct a
cyclic extension of prime degree with prescribed
local behaviour over which the base change stays
cuspidal (Lemma~\ref{lem:latcyclicstep}).}

\begin{lemma}\label{lem:latcyclicstep}
Let $\bpi\in\cA_n$ over a number field $F$ and
let $\ell$ be prime. At finitely many finite places
$u$ prescribe either splitting or a specified
cyclic extension $D_u/F_u$ of degree $\ell$.
There is a cyclic extension $F'/F$ of degree
$\ell$ meeting these prescriptions for which
the base change of $\bpi$ is in $\cA_n$ over $F'$.
At every finite $w\mid u$ its parameter is given
by restriction of the local Weil--Deligne
parameter to $F'_w$.
\end{lemma}
\begin{proof}
\proofstep{Local characters}
At a prescribed place choose the trivial character
in the split case and otherwise an order-$\ell$
character of $F_u^\times$ with kernel the norm
subgroup for $D_u$, by local reciprocity
\cite[Ch.~I, Theorem 1.1 and Corollary 1.2]{Milne}.

\proofstep{The auxiliary place $z$}
Choose a new finite place $z$ with $\bpi_z$
spherical and $\ell\mid(q_z-1)$. It exists: take
an integer $a>1$ divisible by $\ell$ and by all
rational primes below the finite excluded list.
Each prime $r\mid1+a+\cdots+a^{\ell-1}$ lies
outside this list and $r\ne\ell$. We have
\[
  a^\ell\equiv1\bmod r,\qquad a\not\equiv1\bmod r
\]
(otherwise $r\mid\ell$), so $\ell\mid r-1$, and
one can take $z\mid r$.
Use at $z$ a nontrivial order-$\ell$ character
of the cyclic residue multiplicative group, lifted
to the units and extended trivially on a chosen
uniformizer.

\proofstep{A global character}
By the Grunwald--Wang theorem
\cite[Ch.~VIII, Theorem 2.4, p.~232]{Milne}
the local characters have a simultaneous extension
to an idele class character $\xi$ of order exactly
$\ell$. Indeed their orders have least common
multiple $\ell$, and $\mu_{2^t}\subset F$ for
every $2^t\mid\ell$. Global reciprocity and existence
\cite[Ch.~V, Theorems 5.3 and 5.5]{Milne} give
a cyclic extension $F'/F$ with norm subgroup
$\ker\xi$. The local reciprocity diagrams
\cite[Ch.~V, Proposition 5.2]{Milne} identify the
decomposition groups with the images under the
local characters. Where this image is trivial
there is complete splitting. Otherwise there
is a unique place above $u$ and the prescribed
local norm subgroup determines its extension by
local reciprocity. This argument is insensitive
to inversion of the Artin map.

\proofstep{The stabilizer of $\bpi$}
Every $\xi^k$, $\ell\nmid k$, is ramified at $z$.
Twisting $\bpi_z$ by such
a power composed with the determinant destroys
sphericity. Indeed take an unramified principal
series having $\bpi_z$ as a subquotient as in
Section~\ref{sec:sphere}. In its twist a
compact-fixed inducing section must vanish at
the identity, by evaluating on a diagonal unit
on which the twisting character is nontrivial.
It vanishes everywhere by triangular times
compact decomposition. Exactness of the
compact-invariant functor gives the assertion
on the subquotient. Thus
$\bpi\otimes(\xi^k\circ\det)\not\simeq\bpi$
for $\ell\nmid k$.

\proofstep{Cuspidality and local components}
The extension is cyclic of prime degree $\ell$,
and the group of norm-trivial idele class
characters is generated by $\xi$. Since the
stabilizer is trivial, $\bpi\not\simeq\bpi\otimes\xi$,
so by \cite[Ch.~III, Theorem 4.2(a), p.~202]{AC}
the lift is cuspidal of the same degree, and
unitary, since its central character is that of
$\bpi$ composed with the norm.
By \cite[Ch.~III, Theorem 5.1, p.~212]{AC}
the lift is strong, so its components
are the local cyclic base changes. For the generic
unitary components here this is restriction on
Weil--Deligne parameters, by the compatibility of
local base change with the local correspondence
\cite[\S\S1.11 and 1.13, Theorem 4 and the
following remark, pp.~6--7]{HenBC}. This last compatibility
includes the action of the auxiliary $\SL_2$.
\end{proof}

\subsection{Inertia and monodromy}
\label{c18:inertia}

\sectionopening{In this subsection, we iterate
Lemma~\ref{lem:latcyclicstep} to kill inertia at
all finite places (Proposition~\ref{prop:latremove})
and deduce temperedness from the Jordan type of
the monodromy operator (Theorem~\ref{thm:latmonodromy}).}

At a finite $v$ write the parameter in the form
\begin{equation}\label{eq:latwd}
       \bigoplus_i \sigma_i|\cdot|^{t_i}
                    \boxtimes\operatorname{Sym}^{d_i-1}\C^2 ,
\end{equation}
with $\sigma_i$ irreducible bounded representations
of the Weil group and $t_i$ real.
The $i$-th summand is the parameter of a
block in \eqref{eq:blocks} with
$a_i=d_i\dim\sigma_i$. Write $N_v$ for the nilpotent
operator in the Weil--Deligne description. Its
Jordan partition has a part of size $d_i$ repeated
$\dim\sigma_i$ times from this summand, since the
raising operator on $\operatorname{Sym}^{d_i-1}\C^2$
is a single Jordan block in the monomial basis. The
temperedness and sphericity criteria, in these
conventions, are as follows
\cite[\S\S4.3.3--7, pp.~44--46]{W}.
\begin{enumerate}
\item $\bpi_v$ is tempered $\iff$ $t_i=0$ for all $i$.
\item A nonzero fixed vector under the standard
Iwahori subgroup, the inverse image of the upper
triangular group under reduction of $\GL_n(\cO_v)$,
exists $\iff$ inertia acts trivially.
\item A nonzero $\GL_n(\cO_v)$-fixed vector exists
$\iff$ inertia acts trivially and $N_v=0$.
\end{enumerate}
These statements use the bounded Weil factors in
\eqref{eq:latwd}. In passing to the Weil--Deligne
pair one inserts diagonal powers of $|\cdot|^{1/2}$
in the auxiliary $\SL_2$, which changes neither the
inertia action nor these Jordan sizes.

\begin{proposition}\label{prop:latremove}
Given $\bpi\in\cA_n$ there exists a tower of cyclic
extensions of prime degree with base changes in
$\cA_n$ at each step such that at the top every
finite component has an Iwahori-fixed vector.
For any place $w$ over any finite $v$, the multiset
of pairs $(d_i,t_i)$ with each pair repeated
$\dim\sigma_i$ times is unchanged. One may in
addition prescribe an arbitrarily large lower
bound on the absolute residue degrees above
a finite set of places.
\end{proposition}
\begin{proof}
\proofstep{Local extensions killing inertia}
The image of inertia is finite. For each place
where it is nontrivial choose a finite Galois
extension of $F_v$ killing this image. Indeed
the kernel on inertia is relatively open in that
closed subgroup of the absolute Galois group,
so it contains the intersection with an open
normal subgroup of the absolute Galois group.
The extension fixed by that subgroup works.
The list is finite by sphericity almost everywhere.
The local Galois groups are solvable by
\cite[Corollary 7.59]{ANT}, since the residue
fields are finite. Thus each extension factors
into cyclic extensions of prime degree by taking
a composition series. If a large residue degree
is needed at some place, append enough unramified
quadratic steps there, using a list initially empty
if necessary. Such a step is obtained by lifting
a monic irreducible quadratic over the residue
field, as in the proof of Theorem~\ref{thm:replace}.

\proofstep{The tower}
Process these lists in succession. At each step
impose the required local extension at every
place above the place currently being treated,
and splitting above the other places on the list.
These are finitely many prescriptions for
Lemma~\ref{lem:latcyclicstep}. Above any place
waiting to be treated the completion is still
the original one, possibly at several copies.
Keep the identifications when prescribing the
next step at each copy. This realizes every
specified tower. Trivial inertia remains trivial
under any further restriction. In particular
no new inertia action arises at the auxiliary
places. The Iwahori criterion now applies.

\proofstep{The multiset of pairs}
For a local step of residue degree $f$ we have
$q_w=q_v^f$ and $|\cdot|_v$ restricts to
$|\cdot|_w$ on the Weil group since a Frobenius
at $w$ projects to the $f$-th Frobenius power
modulo inertia. Each restricted $\sigma_i$
is a sum of bounded irreducibles by averaging
a positive definite form over its compact image
closure and taking invariant orthogonal complements.
Their dimensions sum to $\dim\sigma_i$. The
$\SL_2$-factor is unchanged. This proves the
multiset assertion at each step, hence throughout
the tower.
\end{proof}

\begin{theorem}\label{thm:latmonodromy}
Let $\bpi\in\cA_n$ and $v$ be finite.
\begin{enumerate}
\item If the Jordan partition of $N_v$ has no
repeated part, $\bpi_v$ is tempered.
\item Let $p$ be the residue characteristic of $v$ and apply Theorem~\textup{(X)} of Section~\ref{sec:shortwords} at $p$, as in
Theorem~\ref{thm:latspherical}, through which it enters.
If $N_v=0$, then $\bpi_v$ is tempered, with
no assumption on inertia. In particular every
finite component at a place above $p$ in degrees
at most three is tempered.
\end{enumerate}
\end{theorem}
\begin{proof}
\proofstep{Part 1}
The unitary representation $\bpi_v$ is isomorphic
to its Hermitian dual. On Langlands data this
replaces $\delta_i\nu^{t_i}$ by $\delta_i\nu^{-t_i}$.
Indeed the contragredient replaces the inducing
blocks by their duals and negates the exponents.
Complex conjugation restores the original unitary
discrete factors. Thus by uniqueness in
\eqref{eq:blocks}, a nonzero exponent forces the
same discrete factor to occur with the opposite
exponent. This repeats its Jordan sizes, proving
part 1.

\proofstep{Part 2}
Apply Proposition~\ref{prop:latremove}.
At a place above $v$, which lies above the same $p$,
inertia now acts trivially
and all Jordan sizes are still one. Hence the
component is spherical and tempered by
Theorem~\ref{thm:latspherical}. Each original $t_i$ occurs upstairs with total
multiplicity $\dim\sigma_i>0$, so it vanishes downstairs.
For $n\le3$ the only partitions with nonzero monodromy
are $(2)$, $(3)$ and $(2,1)$. Part~1 covers all three.
\end{proof}

For the lattice method alone, the case left beyond the preceding
theorem is as follows. Theorem~B covers it by a separate argument. For any fixed lower
bound on residue degree it suffices to treat
unitary cuspidal representations with Iwahori
invariants at every finite place, at places above that
bound where the partition has both a part $>1$
and a repeated part. One needs to exclude
a pair $t_i=-t_j\ne0$ on identical discrete
factors there. Indeed a putative failure
survives Proposition~\ref{prop:latremove} and must
meet these conditions by Theorem~\ref{thm:latmonodromy}.
Conversely any such failure is a failure of
finite-place temperedness.

Already in degree four the partitions $(2,2)$
and $(2,1,1)$ remain in this case. They explain
a limitation of the lattice argument. The two
successive inducing characters in a Steinberg
block of size two have ratio $|\cdot|$ in one
orientation, so their values on a uniformizer
have ratio $q$ in the other; this happens also
when the block is tempered. Thus applying the
polynomial coprimality in
Theorem~\ref{thm:latprimitive} to the entries
inside a block would be invalid. Moreover
averaging an Iwahori vector over all lattice
chains refining a vertex applies the projection
onto the maximal compact invariants, multiplied
by the number of chains. It vanishes identically
on a nonspherical irreducible. A proof using these
vectors has to keep more of the Iwahori data.

\section{Local exponents from a single incomplete standard product}
\label{sec:latread}

\sectionopening{In this section, we pass to a field
of the tower of Section~\ref{sec:latramified} over
which the zeros in the left half-plane of a single
incomplete standard product detect every infinite
component and a prescribed finite list of finite
components. Subsection~\ref{c18:densities} computes
two densities of these zeros
(Proposition~\ref{prop:latdensities},
Corollary~\ref{cor:latread}),
Subsection~\ref{c18:finite} recovers the Jordan sizes
and real twists at each finite place
(Theorem~\ref{thm:latdecode}),
Subsection~\ref{c18:infinite} separates the infinite
places (Theorem~\ref{thm:latallread}), and
Subsection~\ref{sec:latchoice} removes the dependence
on archimedean bounds (Proposition~\ref{prop:latuniform}).
These are reformulations; they do not prove the
vanishing condition on the zeros.}

\subsection{Two densities}
\label{c18:densities}

\sectionopening{In this subsection, we express the
vertical densities of the zeros of $D$ in $\Re s<0$
through the local exponents (Proposition~\ref{prop:latdensities}).}

Take $\bpi\in\cA_n$ over $F$, $n\ge2$, and a finite
set $V$ of finite places containing every nonspherical
place. Use Proposition~\ref{prop:latremove} to
obtain a tower with top field $E$ and unitary cusp
form $\Psi$ of degree $n$. Further steps as in
Lemma~\ref{lem:latcyclicstep} are allowed.
By \cite[Ch.~III, Theorem 5.1]{AC} the components
at infinity are the local base changes, which by
\cite[Ch.~I, \S7, pp.~71--72]{AC} are given at each
step by restriction of parameters. That formulation
uses the full induced representations, which here give
the components by genericity
\cite[\S4.2.1, p.~19]{BB}. A complex place
splits, and at a real
place the only nonidentity field extension is
$\C/\R$. There a one-dimensional parameter restricts
through $z\mapsto z\bar z$ and a two-dimensional
induction restricts to a character and its conjugate
under $z\mapsto\bar z$. In particular
$|\cdot|_\R^t|_{\C^\times}=|\cdot|_\C^t$, so the
list of $t_i$ repeated $a_i$ times in
\eqref{eq:blocks} is the same at each
place above the original one.

Let $S$ consist of the infinite places of $E$
and all places above $V$; $\Psi_w$ is spherical
for $w\notin S$. Write
\[
       D(s)=\prod_{w\notin S}\prod_{j=1}^n
                  (1-\alpha_{w,j} q_w^{-s})^{-1}
\]
for the incomplete standard product of $\Psi$.
Use the notation of \eqref{eq:blocks} locally
at infinity. At finite $w\in S$ use
\eqref{eq:latwd} for $\Psi_w$, so $\dim\sigma_i=1$,
and put
\[
         x_{w,i}=(d_i-1)/2+t_i .
\]
In sums involving this notation the indices and
the parameters refer to the place being summed over.

\begin{proposition}\label{prop:latdensities}
The function $D$ extends to an entire function.
For $x>0$ its zeros on a vertical line satisfy
\begin{equation}\label{eq:latvertical}
 \lim_{T\to\infty}\frac{\pi}{T}
    \sum_{\substack{\Re z=-x\\|\Im z|\le T}}\ord_z D
   =\sum_{\substack{w\in S\\w\ \mathrm{finite}}}
      (\log q_w)\#\{i:x_{w,i}=x\}.
\end{equation}
For the square on the left put
\[
   A_D(T)=\sum_{\substack{-T<\Re z<0\\|\Im z|\le T}}
               \sin^2(2\pi\Re z)\,\ord_z D .
\]
Then
\begin{equation}\label{eq:latsquare}
\begin{aligned}
 A_D(T)={}&\frac T2\sum_{w\mid\infty}
         [E_w:\R]\sum_i a_i\sin^2(2\pi t_i)\\
   &+\frac{T}{\pi}\sum_{\substack{w\in S\\w\ \mathrm{finite}}}
      (\log q_w)\sum_{i:x_{w,i}>0}\sin^2(2\pi t_i)+O(1).
\end{aligned}
\end{equation}
Here $z$ runs over the zeros of $D$, and the
implied constant depends on $D$ and $S$.
\end{proposition}

\begin{proof}
\proofstep{The full completion}
The full standard completion of $\Psi$ is entire
and has no zeros for $\Re s<0$. Indeed,
\cite[\S3.1, pp.~7--8]{HT} gives absolute
convergence of the Euler product to the right
of one and the functional equation. The
degree is greater than one, so there is no
polar term. Use the purely imaginary norm twist
of Section~\ref{sec:input} if necessary.
Each finite factor on the right is regular
and nonzero by \eqref{eq:strict} and the factor
formula in Lemma~\ref{lem:factor} with the
trivial degree-one partner. The gamma factors
are regular and nonzero there too, for the
representation and its dual. Reflection now
gives the assertion on the left.

\proofstep{Finite places in $S$}
Dividing the full completion by its conductor
power and the local factors at $S$ gives $D$.
The reciprocals of the latter are entire. In
$\Re s<0$ we have exactly the sum of their
zero divisors, with no subtraction even when
some of the lists coincide. At finite $w$ the
reciprocals are products of
\[
       1-\zeta_{w,i} q_w^{-s-x_{w,i}},
       \qquad \zeta_{w,i}=\sigma_i(\Fr),\quad
                       |\zeta_{w,i}|=1 .
\]
Here triviality of inertia is essential. Each
factor has simple zeros on $\Re s=-x_{w,i}$,
spaced by $2\pi/\log q_w$, and the number of them
with $|\Im z|\le T$ is $T\log q_w/\pi+O(1)$.

\proofstep{Infinite places}
At infinity the formulas in the same lemma
give a factor $\Gamma_\R(s+\mu)$ or
$\Gamma_\C(s+\mu)$ for each block, with
$\Re\mu-t_i\in\frac12\Z$. Its poles are
$-\mu-2j$ or $-\mu-j$, $j=0,1,\ldots$
(spacing two for a real character, one for
the real two-dimensional induction and a
complex character). Thus it contributes at
most one zero to any vertical line and
$[E_w:\R]a_iT/2+O(1)$ to the square. All the
terms in each list, finite or infinite,
have weight $\sin^2(2\pi t_i)$. These counts
give both formulas.
\end{proof}

\begin{corollary}\label{cor:latread}
For the given $\bpi,V$ and tower, the
following conditions are equivalent.
\begin{enumerate}
\item The components of $\bpi$ at infinity
and at every $v\in V$ are tempered.
\item Every zero of $D$ in $\Re s<0$ has real
part in $\frac12\Z$.
\item $A_D(T)=o(T)$.
\end{enumerate}
Moreover, $\bpi_v$ is tempered for all $v\mid\infty$
$\iff$ $\Re z\in\frac12\Z$ for all zeros $z$ of $D$
with $\Re z$ sufficiently negative; and $\bpi_v$
is tempered for all $v\in V$ $\iff$ the limit
in \eqref{eq:latvertical} vanishes for all
$x\in(0,n/2)\smallsetminus\frac12\Z$.
\end{corollary}
\begin{proof}
With all twists zero every listed zero has
half-integral real part and the weight vanishes.
Conversely every nonzero twist in \eqref{eq:strict}
has strictly positive weight. At infinity it
gives an infinite tail extending arbitrarily
far to the left. At a finite place any failure
gives a positive twist by \eqref{eq:strict}.
Its $x_{w,i}$ belongs to $(0,n/2)$ and is not
half-integral. All terms of both limiting
formulas are nonnegative and the finite lists
lie on finitely many vertical lines. Finally the
local exponents persist in the tower, as above
and by Proposition~\ref{prop:latremove}.
\end{proof}

The choice of $V$ in Corollary~\ref{cor:latread} matters.
Without independent spherical data,
one may combine the criteria of that corollary
for all sets $V\cup\{u\}$ with $u$ a further finite place,
using the same tower. Applying Theorem~\ref{thm:latspherical} at every prime, the original
set of nonspherical places suffices. In that
case $A_D(T)=o(T)$ for one product as above is
equivalent to temperedness of $\bpi$ everywhere.

\subsection{Recovering the finite blocks separately}
\label{c18:finite}

\sectionopening{In this subsection, we choose the
tower so that \eqref{eq:latvertical} separates the
places of the same residue characteristic and the
pairs $(d,t)$, $(d+1,t-1/2)$, which have the same
$x$ (Theorem~\ref{thm:latdecode}).}

\begin{theorem}\label{thm:latdecode}
For $\bpi$ and $V$ as above one can choose the
tower so that the limits \eqref{eq:latvertical}
for $0<x<n/2$, together with the tower and $n$,
determine at each $v\in V$ the multiset of
$(d_i,t_i)$ in \eqref{eq:latwd} with each
pair repeated $\dim\sigma_i$ times.
No spherical bound is needed.
\end{theorem}
\begin{proof}
\proofstep{The tower}
Denote the field after inertia removal by $E_0$.
Enumerate the places above $V$ there as
$u_0,\ldots,u_h$. If there are none, there is
nothing to prove. Write $q_{u_j}=p_j^{f_j}$
with $p_j$ prime. Choose $B=2^b> n\max_j f_j$.
Make $bh$ successive quadratic steps as in
Lemma~\ref{lem:latcyclicstep}. In the first
$bj$ steps prescribe a totally ramified extension
at every descendant of $u_j$ and in the other
steps prescribe splitting there. A square root of
a uniformizer always gives a totally ramified
quadratic extension, its valuation in
the original scale being $1/2$. Thus there are
$B^{h-j}$ places over $u_j$ at the top, each
with residue cardinality $p_j^{f_j}$. All their
lists of pairs are the same as at $u_j$.

\proofstep{The counts $M_j(x)$}
Let $M_j(x)=\#\{i:x_{u_j,i}=x\}$. The limit in \eqref{eq:latvertical}
is exactly
\[
          \sum_p (\log p)
             \sum_{j:p_j=p} B^{h-j} f_j M_j(x).
\]
The integer coefficients of the logarithms
are unique, by exponentiation and unique
factorization. Since $0\le f_jM_j(x)\le B-1$,
the base-$B$ expansions recover every $M_j(x)$.
This is uniqueness from the exact densities;
no stability under perturbation is asserted.

\proofstep{The pairs $(d_i,t_i)$}
Fix $j$. The counts at $x=(d-1)/2$ for
$2\le d\le n$ give exactly the multiplicities
of $(d,0)$ by the strict bound. For the
nonzero twists work downwards from $d=n$
to $d=1$. For $0<t<1/2$ use the count at
$x=(d-1)/2+t$. The only possibilities are
$(d,t)$ and, when $d<n$, $(d+1,t-1/2)$,
again by the strict bound. The multiplicity of
$(d+1,t-1/2)$ is already known. Subtraction
gives the multiplicity of $(d,t)$ and hence
also of $(d,-t)$ by Hermitian duality as in
Theorem~\ref{thm:latmonodromy}. This also
recovers the negative twists with $d=1$,
invisible in the left half-plane. Finally the
total dimension $n$ determines the remaining
multiplicity of $(1,0)$ by subtracting the sum
of $d$ over all recovered pairs with multiplicity.
Proposition~\ref{prop:latremove} identifies the
lists with those at the places downstairs.
\end{proof}

\subsection{Separating the infinite places in the same product}
\label{c18:infinite}

\sectionopening{In this subsection, we twist by one
unramified character (Lemma~\ref{lem:latseparators})
which separates the gamma factors of the different
infinite places, and recover the real exponents at
each infinite place (Theorem~\ref{thm:latallread}).}

At a complex completion we choose
an identification with $\C$, so that an angular
integer has a fixed sign convention.

\begin{lemma}\label{lem:latseparators}
Let $E$ be totally imaginary, and let $R,H>0$.
There is a unitary idele class character $\chi$
of $E$, unramified at every finite place, with
\[
        \chi_w(z)=(z/|z|)^L |z|_\C^{ib_w}\quad (w\mid\infty),
       \qquad L>R,\quad |b_w-b_{w'}|>H\quad(w\ne w').
\]
Here $L$ is an integer and the $b_w$ are real.
\end{lemma}
\begin{proof}
\proofstep{The character on units}
Choose $L>R$ with $\#\mu(E)\mid L$. The logarithms of the units,
with coordinates $\log|u|_w$, form a full lattice
$\mathcal U$ in the hyperplane of sum zero, with
kernel the roots of unity
\cite[Proposition 5.8 and Theorem 5.9, pp.~87--88]{ANT}.
All coordinates here are twice the ordinary
logarithms in that reference. The product of the
angular characters over the complex places is
trivial on this kernel. Its inverse on units is
therefore a character of $\mathcal U$. Choose
real arguments for its values on a lattice basis.
Solving the corresponding real linear equations
gives a vector $b$ in the hyperplane such that
$u\mapsto\exp(i\sum b_w\log|u|_w)$ is this inverse.
\proofstep{Separation}
One may add any element of $2\pi\mathcal U^*$,
where the dual lattice uses the ordinary scalar
product in the hyperplane. If $E$ has more than one
infinite place, $\mathcal U^*$ has an element with all
coordinates distinct. Indeed the finitely many
pairwise differences are nonzero linear forms
on the hyperplane. On combinations of a lattice
basis with coefficients $1,t,t^2,\ldots$ they
are nonzero polynomials, so one can avoid their
roots with an integer $t$. Add a large multiple
of such an element to obtain the required gaps.
With only one place there is no separation
condition.

\proofstep{Extension to the ideles}
The indicated character at infinity is now
trivial on the units. Its inverse on $E^\times$
defines a character on the principal fractional
ideals. Extend it to the group of fractional
ideals: enumerate that countable
group and adjoin one generator to the current
domain at each step. If a least positive power
of the new generator belongs to the domain,
assign the generator a root of the assigned
value of that power, of the corresponding order.
If no such power exists assign it value one.
The single power relation gives consistency in
the first case. Pull back by the map from finite
ideles given by their valuations. The result is
continuous since the product of the local unit
groups is open. Multiplication with the character
at infinity is trivial on $E^\times$, as required.
\end{proof}

\begin{theorem}\label{thm:latallread}
In Theorem~\ref{thm:latdecode} one may take the
field $E$ totally imaginary and use the incomplete
standard product of $\Psi\otimes\chi$, with a
single character as in Lemma~\ref{lem:latseparators}.
The zeros in $\Re s<0$, counted with multiplicity,
then determine also the real exponents at each
infinite place of $F$, repeated with their
dimensions. The auxiliary data for this recovery
are the tower, $V$, $n$ and the character.
The choice of the twist
may depend on the archimedean parameters.
\end{theorem}
\begin{proof}
\proofstep{A totally imaginary field}
Before numbering the $u_j$ in the proof of
Theorem~\ref{thm:latdecode}, if there is any real
place, make one further quadratic step with complex
extension at every real place. The proof of
Lemma~\ref{lem:latcyclicstep} applies with the
sign characters at those places, by the same
Grunwald--Wang theorem and the norm subgroup
$\R_{>0}$ of $\C^\times$. One can prescribe splitting
over $V$ at this step. Every subsequent field
remains totally imaginary.

\proofstep{The twist}
Write the archimedean characters of $\Psi_w$ as
\[
   (z/|z|)^{k_i}|z|_\C^{t_i+ih_i}.
\]
Let $M$ bound the $|h_i|$ over all these lists.
Apply the lemma with $R>n+2+\max |k_i|$ and
$H>2M$. The twist preserves cuspidality since
the determinant is trivial on the unipotent
radicals. It preserves unitarity and all finite
pairs $(d_i,t_i)$ since its finite characters
are unramified unitary. Thus the vertical
densities still give the same finite recovery.

\proofstep{The gamma factors of the twist}
For a zero write $x=-\Re z$ and $y=-\Im z$.
The local gamma lists for the twist are
\begin{equation}\label{eq:latseparated}
       x=(L+k_i)/2+t_i+j,\qquad
       y=b_w+h_i,\qquad j=0,1,\ldots .
\end{equation}
Here $L+k_i>0$; these points satisfy $x>n/2$,
and all finite lists satisfy $x<n/2$. The disjoint
intervals $[b_w-M,b_w+M]$ separate the places.
One can use the nearest $b_w$ to assign each
ordinate, even without knowing $M$.
For each ordinate $y$ in such an interval, let
$c(x)$ be the multiplicity at $-x-iy$ for $x>n/2$,
extended by zero elsewhere. Then $c(x)-c(x-1)$
is the number of initial points ($j=0$) at $x$ in
\eqref{eq:latseparated}; in particular it has
finite support.

\proofstep{Descent}
Coincidences of initial points cause no ambiguity.
At this fixed $w,y$
the multiplicities for $(m,t)$ and $(m,-t)$,
where $m=L+k_i$ and $h_i=y-b_w$, agree by
Hermitian duality. The initial points at $m/2$
give the multiplicity of $t=0$ at that
integer $m$. If there are initial points, their
largest abscissa $x_*$ gives the upper bound
$m<2x_*+1$ by \eqref{eq:strict}. Descend in
$m$ from this bound. For $0<t<1/2$ the count at
$m/2+t$ consists of the multiplicities at
$(m,t)$ and $(m+1,t-1/2)$. The latter is
already known. Subtraction and the symmetry
therefore recover every $t$. The restriction
calculation at the start of this section now
gives the list of real shifts downstairs, counted
with dimensions. At a real place this recovery
does not distinguish the sign characters, which
are lost upon restriction to $\C^\times$.
\end{proof}

\subsection{A choice independent of archimedean bounds}
\label{sec:latchoice}

\sectionopening{In this subsection, we make the
construction of Subsection~\ref{c18:infinite}
uniform in the archimedean parameters by further
quadratic steps, keep the deleted finite factors
unchanged and recover their Frobenius phases.
Throughout, recovery is from the exact zero divisor,
with multiplicities.}

\begin{proposition}\label{prop:latuniform}
After the totally imaginary step and the additional
quadratic steps of Theorem~\ref{thm:latdecode},
further quadratic base changes and an unramified
finite-place twist can be chosen with no bounds
on the archimedean parameters. The twist can be
taken trivial at every deleted finite place.
The zeros in $\Re s<0$ still determine the real
exponents at every infinite place, with dimensions.
Including also $\Re s=0$, the same product
determines the full triples
$(d_i,t_i,\sigma_i(\Fr))$ at each $u_j$ of
Theorem~\ref{thm:latdecode}, with multiplicity.
These are triples \emph{after} inertia removal.
\end{proposition}
\begin{proof}
\proofstep{The tower}
Let $E_1$ be the totally imaginary field after
the multiplicity construction, with $s$ complex
places. Take a power of two $r>2ns+n+2$. By
Lemma~\ref{lem:latcyclicstep} form a tower of
quadratic steps of total degree $r$ and then a
last quadratic extension $K$ of its top field.
Prescribe total ramification at all descendants
of the deleted finite places at every step.
Thus there is no change of their number, residue
cardinality or unramified Frobenius parameters.
Indeed the possible change of Frobenius by an
inertia element acts trivially.

\proofstep{Coordinates at infinity}
Fix an embedding for each place $w$ at infinity
of $E_1$. For each $w$ there are $r$ extensions
of the embedding to the penultimate field.
Over each, indexed by $a=(w,j)$ with $1\le j\le r$,
choose one extension to $K$ as positive coordinate.
For the other complex place take as negative
coordinate the complex conjugate of the positive
embedding composed with the last involution
$\iota$. In these coordinates $\iota$ interchanges
the two places and conjugates the coordinate.

\proofstep{The character $\chi$}
Choose $L_a\in\#\mu(K)\cdot\Z_{>0}$ with
$|L_a-L_{a'}|>2(n+3)$ for $a\ne a'$. Form a character $\eta$
as in Lemma~\ref{lem:latseparators}, using angular
integers $L_a,0$ at the positive and negative
places respectively. The argument uses only
triviality on the roots of unity, and allows this
choice. Write the imaginary parameters of $\eta$
as $b_{a,+},b_{a,-}$. Then
\[
        \chi=\eta/(\eta\circ\iota)
\]
has angular integers $L_a,L_a$ at these places
and imaginary parameters $c_a,-c_a$, where
$c_a=b_{a,+}-b_{a,-}$. At every deleted finite
place $\iota$ fixes the valuation so that $\chi$
is trivial there.

\proofstep{Choice of the $c_a$}
We can arrange $c_a>0$ all distinct and such
that any nonzero difference of two members of
$\{\pm c_a\}$ occurs at most twice as an ordered
difference. Indeed the linear map of coordinate
differences is onto the whole space of $c$ even
on the hyperplane of sum zero. Avoid the finitely
many proper linear hyperplanes where formally
different signed differences coincide, or
coordinates coincide or vanish. In formal variables
any nonzero signed difference is represented at
most twice, since it is either $\pm2c_a$ or
involves exactly two distinct variables. Choose
a point of the hyperplane of sum zero whose
image is positive and avoids the forbidden
hyperplanes. Approximate large positive multiples
of this point within bounded distance by the
translate of the full dual lattice in the lemma,
using a bounded fundamental parallelepiped.
Eventually all strict conditions hold.

\proofstep{Recovering the pairs $(w,h)$}
Write $(k,t,h)$ for the angular, real and
imaginary parameters at $w$ before making
the copies. With $x=-\Re z$, $y=-\Im z$,
each such triple gives gamma progressions
\[
   y=h\pm c_{(w,j)},\qquad
   x=\tfrac12|L_{(w,j)}\pm k|+t+l,
                      \qquad l=0,1,\ldots ,
\]
using the same signs. Their points with large $x$
are visible even when the initial point lies
outside $\Re z<0$.
Let $\mathcal Y$ be the set of ordinates occurring
for arbitrarily large $x$. It is exactly the union
of these ordinate lists, indexed by the at most
$ns$ distinct pairs $(w,h)$. A proposed pair
$(w,h)$ is genuine if and only if
\[
            h+c_{(w,j)}\in\mathcal Y\qquad(1\le j\le r).
\]
Indeed, for a different pair $(w',h')$, a
coincidence requires a signed difference equal
to $h'-h$. If this is nonzero there are at most
two possibilities, and if zero there are none
for different $w,w'$. Hence a pair that is not
genuine fails one of these $r$ conditions. The same argument for a
genuine pair leaves at least $r-2ns$ positive
copies with no contamination. They are identifiable
from the recovered pairs. Within one pair the
distinct signed shifts ensure no further coincidences
between copies.

\proofstep{Recovering the real exponents}
In any such copy let $C(x)$ be the order at the
corresponding ordinate. For $x>n/2+1$ the difference
$C(x)-C(x-1)$ is the number of initial points at $x$.
The eventual count in a half-open interval of
length one is the total number of progressions in the
copy, since each has spacing one. Thus we can tell
whether all initial points were obtained. For a given $k$,
at most one $j$ has $|L_{(w,j)}+k|\le n+3$ by
the separation of the $L_a$. Every other initial
point is beyond $n/2+1$ by \eqref{eq:strict}. Since
there are at most $n$ angular integers here, at
least two uncontaminated copies give the full list.
The descent in Theorem~\ref{thm:latallread} applies
with $m=|L_{(w,j)}+k|$, since the equality of
multiplicities under $t\mapsto-t$ survives taking
this absolute value. It recovers all $t$ for this
$(w,h)$, and hence proves the first assertion.
We even recover the angular integers at the
complex places of $E_1$ with the chosen embeddings.
For fixed $t$, two complete copies give the counts
of $|L+k|$ and $|L'+k|$ for distinct $L,L'$.
A difference $d(k)$ of two possible multiplicity
functions satisfies
$d(-2L-k)=-d(k)$ and $d(-2L'-k)=-d(k)$, also
at the fixed points since the multiplicities there
are known. Hence $d$ has nonzero period
$2(L-L')$ and finite support, so is zero.

\proofstep{Finite places and phases}
For finite places let $D$ now denote the incomplete
product with this twist. At $\Re z=0$ we still
have exactly the divisor of the deleted factors.
Indeed the full standard function is nonzero at
$\Re s=1$ by \cite[p.~1, before Remark 1.2]{HB}
applied with the trivial degree-one partner and
the norm normalization of Section~\ref{sec:input}.
Unequal degrees exclude a pole. Reflection gives
the assertion at zero. For a deleted rational
prime $p$, $0\le x<n/2$ and $y\in\R$ take
\[
     \lim_{\ell\to\infty}
        \ord_{-x+i(y+2\pi\ell/\log p)}D ,
                 \qquad \ell\in\Z_{>0}.
\]
This sequence is eventually constant. A gamma
list contributes at only one ordinate, and a
progression above any rational prime $p'\ne p$
meets at most one of the points
$-x+i(y+2\pi\ell/\log p)$, since
$\log p'/\log p\notin\Q$. Each progression
above $p$ through one of these points passes
through all of them. The limit is therefore
\[
       \sum_{j:p_j=p} B^{h-j}
               M_j(x,e^{iy\log q_{u_j}}),
\]
where $u_0,\ldots,u_h$ are the places indexed
before the multiplicity construction, and
$M_j(x,\zeta)$ counts the blocks there at $x$
with Frobenius value $\zeta$. There is no residue
degree factor in this formula for individual
orders. Extract the base-$B$ digits as before, and vary
$y$ through a full period for each $u_j$.
Hermitian duality preserves the unit phase
$\zeta$ while negating the twist. Thus the same
descending subtraction applies at each phase,
and $x=0$ gives exactly the blocks $(1,0,\zeta)$.
This proves the remaining assertion.
\end{proof}

\section{A comparison using one list of first traces}\label{sec:latfirst}

\sectionopening{In this section, we replace the data
on zeros used in Section~\ref{sec:latread} by a
different sufficient hypothesis: a reflected auxiliary
product with restricted local data matching the
first traces at rational primes. Subsection~\ref{c18:boundary}
proves a uniqueness theorem (Theorem~\ref{thm:latrigid}),
a form of the multiplicity-one theorem of Farmer,
Pitale, Ryan and Schmidt \cite[arXiv v2, Theorem 2.3, p.~12]{FPRS}
for a quotient with no growth hypothesis and a
general integral at infinity as in \eqref{eq:integral}.
Subsection~\ref{c18:exact} applies it to the tower
of Proposition~\ref{prop:latremove}
(Corollary~\ref{cor:latmodel}); Section~\ref{sec:latnewton}
constructs the local data.}

\subsection{A uniqueness lemma at the boundary}
\label{c18:boundary}

\sectionopening{In this subsection, we prove that a
reflected product whose first traces are small on
average, in the sense of \eqref{eq:latfirst}, is
trivial (Theorem~\ref{thm:latrigid}).}

For $\delta>0$ put
\[
       \mu_\delta(p)=\delta(\log p)p^{-1-\delta},
       \qquad
       \mu_\delta(f)=\sum_p\mu_\delta(p)f(p)
\]
for functions $f$ on the rational primes with
$\sum_p\mu_\delta(p)|f(p)|<\infty$.

\begin{lemma}\label{lem:latphases}
For every real $t$,
$\lim_{\delta\downarrow0}\mu_\delta(p^{it})
=\mathbf1_{t=0}$.
\end{lemma}
\begin{proof}
For $\Re s>1$ the Euler product follows by
absolute convergence and unique factorization.
The identity
\[
     \zeta(s)=\frac{s}{s-1}
                -s\int_1^\infty (x-\lfloor x\rfloor)x^{-s-1}\,dx
\]
obtained by summation continues the function
to $\Re s>0$ with the sole pole simple at one.
Taking real parts of the logarithm of the Euler
product and using
$3+4\cos u+\cos(2u)=2(1+\cos u)^2\ge0$
gives
\[
     \zeta(\sigma)^3
       |\zeta(\sigma+it)|^4|\zeta(\sigma+2it)|\ge1
                      \qquad(\sigma>1).
\]
For $t\ne0$ a zero at $1+it$ would force the
left side to tend to zero. The negative
logarithmic derivative at $1+\delta-it$,
multiplied by $\delta$, therefore tends to
$\mathbf1_{t=0}$. Its terms of index at least
two are bounded in total by
$2\delta\sum_{m\ge2}(\log m)m^{-2}$, as required.
\end{proof}

\begin{theorem}\label{thm:latrigid}
Let $D$ be reflected in the sense of
Section~\ref{sec:quad}, given far to the right by
\[
      D(s)=\exp\left(c+bs+I_g(s)
                    +\sum_{p,j\ge1}\frac{u(p,j)}{j}p^{-js}\right)
\]
where $p$ ranges over primes, $|g(x)|\ll e^{\theta x}$
for some $0\le\theta<1/2$, and $g$ is measurable.
Suppose that outside a finite set of primes
$|u(p,j)|\le C$ for every $j\ge2$, and at
the exceptional primes $|u(p,j)|\ll p^{j\theta}$.
Write $U(p)=\sqrt p\,u(p,1)$. Assume
\begin{equation}\label{eq:latfirst}
 \sup_{0<\delta\le1}\mu_\delta(|U|)<\infty,\qquad
 \liminf_{\delta\downarrow0}\mu_\delta\big((|U|-K)_+\big)<1
                      \quad\text{for some }K\ge0 ,
\end{equation}
where $x_+=\max(x,0)$.
Then all $u(p,j)$ vanish, $g=0$ almost everywhere
and $\Re b=0$.
\end{theorem}

\begin{proof}
\proofstep{The logarithmic derivative}
Set $H=D'/D$. For $\sigma=\Re s>1/2$ we have
\begin{equation}\label{eq:latright}
     H(s)=b+I_g'(s)-\sum_{p,j\ge1}u(p,j)(\log p)p^{-js}.
\end{equation}
Indeed this series converges absolutely and
locally uniformly by the first bound of
\eqref{eq:latfirst} for $j=1$ and direct comparison
for $j\ge2$. Differentiate first sufficiently
far right and continue. Reflection gives
$H(s)=-\overline{H(1-\bar s)}$, so every pole is
on the central line. For $0<\delta=\sigma-1/2\le1$
the first sum in absolute value is $O(1/\delta)$,
as is the second by Lemma~\ref{lem:latphases}.
All higher indices together are bounded even at
$\sigma=1/2$, by the convergent sum
$\sum_{m\ge2}(\log m)m^{-3/2}$ up to a constant
and by geometric series at the exceptional primes.
The estimates extend with constant bounds to
$\delta\ge1$. The integral for $I_g'$ gives
$O(\log(2+|s|))$ on $\sigma\ge1/2$, by splitting
at $(2+|s|)^{-1}$ and one as in \eqref{eq:der},
using exponential decay of rate $1/2-\theta$
in the tail. Hence off the central line,
\begin{equation}\label{eq:lathbound}
    |H(s)|\ll \log(2+|s|)+|\sigma-1/2|^{-1}.
\end{equation}

\proofstep{Finitely many poles}
Write $z_t=1/2+it$ and
$m_t=\ord_{z_t}D\in\Z$.
By multiplying \eqref{eq:latright} by $\delta$
at $s=z_t+\delta$, we obtain
\begin{equation}\label{eq:latbres}
      -m_t=\lim_{\delta\downarrow0}
        \left(\mu_\delta(Up^{-it})
           +\tfrac12\mu_{2\delta}(u(p,2)p^{-2it})\right).
\end{equation}
Choose $\eta>0$ and a sequence $\delta\downarrow0$
with $\mu_\delta((|U|-K)_+)\le1-2\eta$.
Replace $U$ by $U_K$, the radial truncation
at $K$, taking zero to zero. The change in the
expression in parentheses is at most $1-2\eta$.
Consequently, for any finite set $J$ of distinct
$t$ with $m_t\ne0$ and all sufficiently small
$\delta$ in this sequence,
\[
 \Big|\mu_\delta(U_Kp^{-it})
 +\tfrac12\mu_{2\delta}(u(p,2)p^{-2it})\Big|\ge\eta
 \qquad(t\in J).
\]

In $L^2(\mu_\delta)\oplus L^2(\mu_{2\delta})$
these expressions are the inner products of
$(U_K,u(\cdot,2)/2)$ with
$v_t=(p^{it},p^{2it})$. The squared norm of
the first vector stays bounded by a constant
$C_0$ independent of $J$, and the Gram matrix
of the $v_t$ tends entrywise to twice the
identity by Lemma~\ref{lem:latphases}.
Thus for this fixed $J$ and sufficiently small
$\delta$ the map $(a_t)\mapsto\sum_{t\in J}a_t v_t$
has squared norm at most three. Applying its
adjoint gives $|J|\eta^2\le3C_0$, so
$\#\{t:m_t\ne0\}\le3C_0\eta^{-2}$.

\proofstep{The entire part}
The function
$J(s)=H(s)-\sum_{m_t\ne0}m_t/(s-z_t)$ is
entire and obeys \eqref{eq:lathbound} by
finiteness. To bound it across the line, take
$a=\Re s-1/2$, $|a|\le1$. On $|w|=1$ we have
\[
     |1+2aw+w^2|=2|\Re(s+w)-1/2|.
\]
Apply Cauchy's formula at zero to
$(1+2aw+w^2)J(s+w)$. On the circle this function
is $O(\log(2+|s|))$, also at the intersections
with the central line by continuity. It follows
that $J(s)=O(\log(2+|s|))$ everywhere, hence is
constant by Cauchy's derivative estimate on
circles of increasing radius.

\proofstep{Comparison of measures}
Take $H(s+2)-H(s)$. By \eqref{eq:latright}
and \eqref{eq:integral} this is the Laplace
transform of
\[
     g(x)\,dx+
     \sum_{p,j\ge1}u(p,j)(\log p)(1-p^{-2j})
                             \,\delta_{j\log p}.
\]
By the constant plus partial fractions formula
it is also the transform of
\[
             -(1-e^{-2x})\sum_{m_t\ne0}m_te^{z_t x}\,dx .
\]
These measures agree. Indeed, multiply each by
$e^{-2x}$ to obtain a finite complex measure
and push forward to $[0,1]$ by $x\mapsto e^{-x}$.
Their moments of all nonnegative orders agree.
For completeness, continuous functions on $[0,1]$
are uniform limits of polynomials by taking the
expectation of their values at $B_N/N$ for
a binomial variable of parameters $N,y$.
This is a polynomial in $y$, and uniform convergence
follows by uniform continuity and the bound
$1/(4N)$ for the variance of $B_N/N$. Thus the
integrals of all continuous functions agree,
and continuous approximations to interval indicators
give equality of the measures.

\proofstep{Conclusion}
The atoms have pairwise distinct positions, so
$u(p,j)=0$ for every entry. Now $b+I'_g$ is
regular across the central line, hence every $m_t$
is zero. Comparing the two continuous parts gives
$g=0$ almost everywhere. Reflection of the
remaining exponential gives $\Re b=0$.
\end{proof}

For example, \eqref{eq:latfirst} follows if
$\mu_\delta(|U|^2)$ stays bounded for $0<\delta\le1$,
by Cauchy--Schwarz and
$(|U|-K)_+\le |U|^2/K$ for $K>0$. It also follows
from
$\sum_p |u(p,1)|/\sqrt p<\infty$ by dominated
convergence, since $\delta(\log p)p^{-\delta}$
is bounded uniformly and tends to zero at fixed
$p$.

A second option in Theorem~\ref{thm:latrigid}
is to replace \eqref{eq:latfirst} by
\begin{equation}\label{eq:latfirstsq}
   \sum_{k\ge0}\left(
         \sum_{k\le\log p<k+1}
               |u(p,1)|/\sqrt p\right)^2<\infty .
\end{equation}
Indeed the $j=2$ terms in \eqref{eq:block} at
nonexceptional primes have inner sums
$O(1/(k+1))$ by the prime count in
Lemma~\ref{lem:fourth}, and all $j\ge3$ and
the exceptional terms together are absolutely
summable there. Thus Lemma~\ref{lem:intervalrigid}
applies directly.

\subsection{The exact comparison still needed}
\label{c18:exact}

\sectionopening{In this subsection, we show that
temperedness everywhere is equivalent to the existence
of an auxiliary product \eqref{eq:latmodel} matching
the first traces (Corollary~\ref{cor:latmodel}), using
Theorem~\ref{thm:latrigid}.}

Use the tower of Proposition~\ref{prop:latremove}
and denote its top cusp by $\Psi$. No extra twist
is necessary here. Applying Theorem~B to $\Psi$ gives temperedness at every finite place.
Let $A(p,j)$ be \eqref{eq:rationalatoms} for $\Psi$
with no twist, using all $n$ parameters at good
places. We use the actual standard Euler factors
at the other places. Call an auxiliary product
admissible here if it is reflected and, far to
the right, has the form
\begin{equation}\label{eq:latmodel}
 e^{c+bs}\prod_{\nu}\Gamma_\R(s+\mu_\nu)^{e_\nu}
      \prod_{p,l}(1-\beta_{p,l}p^{-s})^{-e_{p,l}},
\end{equation}
where the gamma list is finite, the number of
finite factors above $p$ counted with absolute
multiplicities is bounded independently of $p$,
and all $e$ are integers. Require
\[
     \Re\mu_\nu\in\tfrac12\Z_{\ge0},
      \qquad |\beta_{p,l}|\in
                    \{p^{-k/2}:k\in\Z_{\ge0}\}.
\]
Extra separately reflected polynomials, when
present, are divided out before using this
definition. Put $M(p,j)=\sum_l e_{p,l}\beta_{p,l}^j$.

\begin{corollary}\label{cor:latmodel}
Under the cofinite temperedness just specified,
the following assertions are equivalent.
\begin{enumerate}
\item $\bpi$ is tempered everywhere.
\item An admissible auxiliary product exists
with $M(p,1)=A(p,1)$ for almost all $p$.
\item An admissible auxiliary product exists
for which $u(p,1)=A(p,1)-M(p,1)$ satisfies
either \eqref{eq:latfirst} or \eqref{eq:latfirstsq}.
\end{enumerate}
The same conclusion holds for a tower obtained
by adding further steps of Lemma~\ref{lem:latcyclicstep},
with the same cofinite hypothesis at its top.
\end{corollary}

\begin{proof}
\proofstep{$1\Rightarrow2\Rightarrow3$}
Combine the local factors above a rational
prime $p$ by the polynomial identity
\[
     1-\alpha X^{f_w}
             =\prod_{\beta^{f_w}=\alpha}(1-\beta X)
                  \qquad(\alpha\ne0).
\]
The number of resulting roots with repetitions
is at most $n[E:\Q]$. The resulting sums of
$j$-th powers are $A(p,j)$ by summing roots
of unity. In the notation of
Section~\ref{sec:latread} at a finite place,
\[
                |\beta|=p^{-x_{w,i}} .
\]
At infinity split the complex gamma factors
into real ones as in Section~\ref{sec:quad}.
If $\bpi$ is tempered everywhere, so is $\Psi$,
and the full standard completion itself is
admissible by the local formulas and
\cite[\S3.1, pp.~7--8]{HT}. This proves the
second assertion, which plainly implies the
third.

\proofstep{$3\Rightarrow1$: the logarithmic entries}
In the third assertion divide that same
completion by the given product. This quotient
is reflected. Its logarithmic entries are
$u(p,j)=A(p,j)-M(p,j)$. They are bounded
uniformly off a finite set by the cofinite
hypothesis, and satisfy the exceptional bounds
of Theorem~\ref{thm:latrigid} by \eqref{eq:strict}.
By \eqref{eq:trigamma} the gamma part contributes
$I_g$ up to an affine logarithm, with $g$ the
difference of the two sums of exponentials
of the negative shifts times $x$. It satisfies
the bound of that theorem after increasing
$\theta<1/2$ if necessary. Consequently all
the logarithmic entries agree and $g=0$ almost
everywhere, hence everywhere by continuity.

\proofstep{$3\Rightarrow1$: the local factors}
For each $p$ the finite rational functions
of $X=p^{-s}$ are now identical, by exponentiating
the power series at zero. Every pole of the
actual local product must occur in the model.
Since the actual product has only reciprocal
factors and inertia is trivial everywhere
finite upstairs, this accounts for every
block, even at a nonspherical place. Thus all
$x_{w,i}$ are half-integral. Likewise the
exponential sums at infinity identify the
multisets with signed multiplicity, since
differentiating at zero gives a Vandermonde
system on the distinct shifts. Every actual
gamma shift has half-integral real part.
By \eqref{eq:strict} every $t_i$ vanishes,
and restriction preserved the lists of twists.
This proves the first assertion.
\end{proof}

The comparison involves only the sum of the first
traces at the degree-one primes over $p$; the
individual summands need not match. The existence of the reflected
product with these restrictions is a further
hypothesis of exactly the indicated strength. Merely
bounding its finite roots by one would allow
$x_{w,i}>0$ off the half-integers. For example
the two length-two blocks with real twists
$t,-t$, $0<t<1/2$, have positive
$x_{w,i}=1/2\pm t$. Their standard roots already
have modulus less than one.

\section{A local calculation with a compact rotation group}
\label{sec:latnewton}

\sectionopening{In this section, we obtain both
half-integrality conditions in \eqref{eq:latmodel}
from a scalar normalization of a compact rotation
group, with no classification of its closed
subgroups. Subsection~\ref{c18:scalar} proves the
local statement (Theorem~\ref{thm:latnewton}),
Subsection~\ref{c18:models} checks it on the two
standard groups, Subsection~\ref{c18:rotations}
shows that these are the only images
(Proposition~\ref{prop:latrotations}) and rewrites
Corollary~\ref{cor:latmodel} (Corollary~\ref{cor:latnewton}),
and Subsection~\ref{c18:interval} replaces the global
reflection by identities on an interval
(Proposition~\ref{prop:latintervalcompare}). The
comparison across places is a separate question.}

\subsection{A scalar normalization}
\label{c18:scalar}

\sectionopening{In this subsection, we show that the
scalar condition \eqref{eq:latnewtonone} forces the
local densities \eqref{eq:latnewton} to have the
shape of Euler factors and gamma factors with
half-integral shifts (Theorem~\ref{thm:latnewton}).}

For $u\in\mathrm{SU}(2)$ and $0<r<1$ set
\[
         P_r(u)=\frac1{1-r\Tr(u)+r^2}.
\]
Identifying a unit quaternion with its matrix on
$\C^2$, the denominator is $|1-ru|^2$. The
eigenvalues of $u$ are $z,z^{-1}$ with $|z|=1$.
Thus $P_r>0$ and
\begin{equation}\label{eq:latnewtonseries}
       P_r(u)=\sum_{a\ge0}r^a\Tr(\Sym^a u).
\end{equation}
Indeed the coefficient of $r^a$ in the product of
the two scalar geometric series is
$\sum_{j=0}^a z^{a-2j}$, the trace on the degree-$a$
monomials, and $|\Tr(\Sym^au)|\le a+1$; the
series converges absolutely and uniformly for fixed $r$.

We use two cases of the following data.
Let $P$ be a topological group with a continuous
quotient homomorphism onto $B=\Z$ or $\R$, with
compact kernel $J$ carrying its invariant probability
measure $dj$. We require the indicated topology on
$B$ to be the quotient topology. Suppose $u:P\to\mathrm{SU}(2)$ is a
continuous homomorphism. Write $g_y$ for any lift
of $y\in B$. In the discrete case fix a rational
prime $p$ and set $r_y=p^{-y/2}$ for $y>0$.
In the real case set $r_y=e^{-y/2}$ for $y>0$.
For a continuous finite-dimensional unitary
representation $D$ of $P$ set
\begin{equation}\label{eq:latnewton}
       b_D(y)=\int_J
        \Tr D(g_y j)\, P_{r_y}(u(g_y j))\,dj .
\end{equation}
The integral is independent of the chosen lift by
left invariance. The sole scalar requirement is
\begin{equation}\label{eq:latnewtonone}
      b_{\mathbf1}(y)=
           \begin{cases}
              1 & B=\Z,\\
              (1-e^{-2y})^{-1} & B=\R
           \end{cases}
                   \qquad (y>0).
\end{equation}
It concerns only $D=\mathbf1$ and refers to no
cusp form.

\begin{theorem}\label{thm:latnewton}
Assume \eqref{eq:latnewtonone}. For each $D$ the
following hold, with at most $\dim D$ terms
counting repeated terms in each list.
\begin{enumerate}
\item In the discrete case there are integers
$a_j\ge0$ and $|\lambda_j|=1$ such that
\[
          b_D(k)=\sum_j(p^{-a_j/2}\lambda_j)^k
                         \qquad(k\in\Z_{>0}).
\]
\item In the real case there are integers
$a_j\ge0$ and real $\tau_j$ such that
\[
        (1-e^{-2x}) b_D(x)
                 =\sum_j e^{-(a_j/2+i\tau_j)x}
                         \qquad(x>0).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
\proofstep{Invariants}
Let $W$ be the two-dimensional representation
given by $u$ and set
\[
    V_a(D)=(D\otimes\Sym^a W)^J .
\]
This is a representation of $B$ since $J$ is
normal, and continuity follows from the quotient
topology. Integrating a unitary representation
on $J$ projects onto its fixed space, by left
invariance and the identity on fixed vectors.
Using \eqref{eq:latnewtonseries} and this
projection gives
\begin{equation}\label{eq:latnewtoninvariants}
       b_D(y)=\sum_{a\ge0}r_y^a
                     \Tr(y\mid V_a(D)).
\end{equation}
\proofstep{Characters of $B$}
The traces are sums of unitary characters of $B$,
since commuting unitary matrices decompose
simultaneously into eigenspaces by successive
orthogonal decomposition. For $\Z$ such a
character has the form $k\mapsto\lambda^k$.
For $\R$ it has the form $x\mapsto e^{-i\tau x}$.
Indeed a continuous choice of argument near zero
with value zero at zero is additive on a small
interval by continuity. It is linear there first
on rational multiples of a nonzero point and then
by density, and the group law gives the assertion
globally.

\proofstep{Uniqueness of the coefficients}
A finite complex linear combination of distinct
unitary characters of $B$ tending to zero as
$y\to+\infty$ has every coefficient zero.
The mean square over $1,\ldots,T$ or over $[0,T]$
tends to the sum of squared absolute coefficients
by geometric summation or integration of exponentials.
In \eqref{eq:latnewtoninvariants} this gives uniqueness
of each character coefficient at each $a$ in any
expansion with at most polynomial growth of the
absolute coefficient sums in $a$. In fact divide
by $r_y^a$ at a first difference. The remaining
tail tends to zero since $r_y$ tends to zero
exponentially. Here the sums are at most
$(a+1)\dim D$.

\proofstep{The kernel}
Apply this uniqueness with $D=\mathbf1$ and
\eqref{eq:latnewtonone}; expanding $(1-r_y^4)^{-1}$,
\[
 V_a(\mathbf1)\simeq
 \begin{cases}
 \mathbf1\ (a=0),\quad 0\ (a>0) & B=\Z,\\
 \mathbf1\ (a\in4\Z_{\ge0}),\quad 0\ (\text{otherwise}) & B=\R.
 \end{cases}
\]
Consequently for every $0<r<1$ we have
\begin{equation}\label{eq:latnewtonkernel}
   \int_J P_r(u(j))\,dj=
     \begin{cases}1 & B=\Z,\\ (1-r^4)^{-1}& B=\R .\end{cases}
\end{equation}
Here we used \eqref{eq:latnewtonseries} at the
identity coset, so the traces of the invariant
spaces are their dimensions. In particular this
formula uses a free radius even in the discrete
case.

\proofstep{The discrete case}
We have
\[
       \sum_{a\ge0} r^a\dim V_a(D)
            =\int_J \Tr D(j)\,P_r(u(j))\,dj
            \le \dim D .
\]
Positivity of the kernel gives the bound after
taking absolute values. Letting $r$ increase
to one gives the first assertion from
\eqref{eq:latnewtoninvariants}.

\proofstep{The real case}
Choose a nonzero vector in $V_4(\mathbf1)$. It is fixed by the whole group
$P$, since $B$ acts trivially on this line.
Multiplication by the vector in the symmetric
algebra, a polynomial ring, is injective and
equivariant. Tensor with $D$ and restrict to
fixed spaces. With $V_a(D)=0$ at negative $a$
this gives injections of $B$-representations
\[
      V_{a-4}(D)\longrightarrow V_a(D),
      \qquad Q_a=\operatorname{coker}
                          \big(V_{a-4}(D)\to V_a(D)\big).
\]
They are the reason the factor $1-r^4$ introduces
no negative multiplicities. The $Q_a$ are unitary
using orthogonal complements. By
\eqref{eq:latnewtonkernel},
\[
 \sum_{a\ge0}r^a\dim Q_a
       =(1-r^4)\int_J\Tr D(j)\,P_r(u(j))\,dj
       \le \dim D .
\]
Again let $r$ increase to one. Subtract the shifted
series in \eqref{eq:latnewtoninvariants}, now at
$r=r_x$, to obtain the asserted finite expansion
from the characters on the $Q_a$.
\end{proof}

\subsection{The two familiar groups}
\label{c18:models}

\sectionopening{In this subsection, we verify
\eqref{eq:latnewtonone} and the normalizations of
Theorem~\ref{thm:latnewton} for the groups
$\Z\times\mathrm{SU}(2)$ and $\R\times J_\infty$.}

In the discrete case take
$P=\Z\times\mathrm{SU}(2)$ with rotation the second
projection. For the real case take
$P=\R\times J_\infty$, where
\[
 J_\infty=
  \{\operatorname{diag}(z,\bar z):|z|=1\}
      \ \cup\
  \begin{pmatrix}0&1\\-1&0\end{pmatrix}
            \{\operatorname{diag}(z,\bar z):|z|=1\}.
\]
Use the probability on the three-sphere of unit
quaternions in the first case and equal weights
on the two uniform circles in the second. These
are invariant because quaternion multiplication
by a unit is a real orthogonal map, and in the
second group translations permute the circles
by rotations or reflections.

\emph{The discrete model.} The representation $\Sym^a\C^2$ of $\mathrm{SU}(2)$
is irreducible. The diagonal circle has distinct
weights on its monomials. A nonzero invariant
subspace contains a monomial, by the projections
obtained by circle integration. Differentiating
the real rotations of the two coordinates produces
both adjacent monomials when present, with
nonzero coefficients, so the same projections
give all monomials by induction. The alternating
determinant form identifies the representation
with its dual via symmetric powers, and different
$a$ give different dimensions. Thus the invariant
space in $\Sym^a\C^2\otimes\Sym^b\C^2$ has dimension
$\mathbf1_{a=b}$ by Schur's lemma. Consequently
the discrete model satisfies \eqref{eq:latnewtonone}
and the representation
$(k,U)\mapsto\lambda^k\Sym^a U$ produces
$(p^{-a/2}\lambda)^k$.

\emph{The real model.} On the first circle of $J_\infty$ the kernel
is $(1-rz)^{-1}(1-r\bar z)^{-1}$ and the integral
against $z^a$, $a\ge0$, is $r^a/(1-r^2)$ by the
geometric series. On the other circle the trace
is zero and the kernel is $(1+r^2)^{-1}$. With
the normalizing factor $1-r^4$ their total weights
are $(1+r^2)/2$ and $(1-r^2)/2$ respectively.
Thus we get $1$ for the trivial character and
$r^2$ for the sign of the coset. For $a>0$ take
the two-dimensional representation with weights
$z^a,z^{-a}$ on the first circle, in which the
displayed off-diagonal generator acts by
$\left(\begin{smallmatrix}0&1\\(-1)^a&0\end{smallmatrix}\right)$.
Its square is the value at $-I$ and it inverts
the circle, as required. The trace is zero on
the second circle. It gives $r^a(1+r^2)$ after
normalization. Multiplication by the unitary
character $e^{-i\tau x}$ on $\R$ now gives exactly
the densities for
\[
       \Gamma_\R(s+i\tau),\qquad
       \Gamma_\R(s+1+i\tau),\qquad
       \Gamma_\C(s+a/2+i\tau),
\]
respectively, in the integral \eqref{eq:integral}.
For a complex character of angular integer zero
use the sum of the first two cases. The splitting
of the complex factor into two real factors was
verified in Section~\ref{sec:quad}.

\subsection{What the scalar mean forces about the rotations}
\label{c18:rotations}

\sectionopening{In this subsection, we show that
\eqref{eq:latnewtonone} determines $u(J)$ up to
conjugation, hence the pairing of the two real shifts
in each nontrivial complex gamma factor, and restate
Corollary~\ref{cor:latmodel} with the products of
Subsection~\ref{c18:scalar}.}

\begin{proposition}\label{prop:latrotations}
Under \eqref{eq:latnewtonone}, up to conjugation
in $\mathrm{SU}(2)$,
\[
     u(J)=u(P)=
       \begin{cases}
         \mathrm{SU}(2) & B=\Z,\\
         J_\infty       & B=\R.
       \end{cases}
\]
Writing $K=J\cap\ker u$, the induced map
$P/K\to B\times u(J)$ is a topological isomorphism.
In \eqref{eq:latnewton} only the action on
$D^K$ contributes. In the real case the answer
is a sum of the three types just calculated,
with their stated gamma factors.
\end{proposition}
\begin{proof}
\proofstep{The case $B=\Z$}
For every
$A\in\mathrm{SU}(2)$ we have
\[
         \int_J P_r(Au(j))\,dj=1,\qquad 0<r<1 .
\]
Indeed the averaging matrix on each positive
symmetric power in \eqref{eq:latnewtonseries}
vanishes by the proof of Theorem~\ref{thm:latnewton}.
Differentiate after multiplying by $r$ to obtain
\[
        \int_J (1-r^2) P_r(Au(j))^2\,dj=1 .
\]
Differentiation is valid by uniform boundedness
of the integrand and its derivative for $r$ in a
compact subinterval. If $A^{-1}\notin u(J)$,
the denominators $|1-rAu(j)|^2$ would be bounded
below uniformly in $j$ as $r\uparrow1$, and the last
integral would tend to zero. Thus
$u(J)=\mathrm{SU}(2)$.

\proofstep{The case $B=\R$: normalizer of a torus}
The group $u(J)$ is infinite.
Indeed for a finite image of order $N$ the
left side of \eqref{eq:latnewtonkernel} would
be at least $1/(N(1-r)^2)$ from the identity
alone, impossible as $r$ increases to one.
Choose a nonidentity element arbitrarily near
the identity by taking differences in the compact
group. Diagonalize it with eigenvalues $z,z^{-1}$,
where $z^4\ne1$ by the choice sufficiently near
the identity. The orthonormal eigenbasis may be
adjusted by a scalar on one vector to have
determinant one. On the degree-four monomials
the fixed space is exactly $\C e_1^2e_2^2$.
The fixed quartic in the proof of
Theorem~\ref{thm:latnewton} is therefore a multiple
of this monomial. Since the whole group $P$
fixes it, unique factorization in the symmetric
algebra shows that every $u(g)$ permutes the two
lines spanned by $e_1,e_2$. These unitary matrices
of determinant one are precisely $J_\infty$.

\proofstep{The case $B=\R$: the circle}
The intersection of $u(J)$ with the diagonal
circle has index at most two in $u(J)$, hence is infinite.
An infinite closed subgroup of a circle is the
whole circle, since it contains nonidentity
rotations of arbitrarily small angle, whose
powers approximate every rotation. The diagonal
circle alone would fix $e_1 e_2$ in the second
symmetric power. This contradicts
$V_2(\mathbf1)=0$. Hence $u(J)=J_\infty$,
as claimed.

\proofstep{Openness}
The map to $B\times u(J)$ given by the quotient
and the rotation is surjective, by adjusting the
rotation of a lift by an element of $J$, and
has kernel $K$. It is open. In fact, inside a
given identity neighbourhood take the product of
two copies of a smaller open identity neighbourhood
$V$. The image of $V\cap J$ in $u(J)$ contains
an identity neighbourhood because the map from the
compact group $J$ to its Hausdorff image is a
quotient homomorphism and hence open. Choose
an open identity neighbourhood $W_0$ in $u(J)$ with
$W_0^{-1}W_0\subset u(V\cap J)$. The image in $B$ of
$V\cap u^{-1}(W_0)$ contains a neighbourhood of zero
by the quotient topology. A lift there can be
adjusted by $V\cap J$ to give any rotation in $W_0$.
This proves openness.

\proofstep{The subspace $D^K$}
Note that $K$ acts trivially on every symmetric
power of $W$ in \eqref{eq:latnewtoninvariants}.
Thus every $V_a(D)$ is unchanged on replacing
$D$ by $D^K$. This subspace is $P$-invariant
by normality of $K$.

\proofstep{The three types}
In the real case first diagonalize the
$\R$ factor on $D^K$, which commutes with the
remaining action. Within each resulting space
the circle has integral weights, by the continuous
character calculation for $\R$ and periodicity.
The off-diagonal generator exchanges weights
$a$ and $-a$, and squares to $(-1)^a$ there.
For $a>0$ choose an orthonormal basis of one
weight space and pair it with its images in
the other. Each pair gives the two-dimensional
representation above. On weight zero the
generator squares to one, giving the trivial
and sign characters by diagonalization. This
proves the last assertion.
\end{proof}

\begin{corollary}\label{cor:latnewton}
In Corollary~\ref{cor:latmodel}, the auxiliary
products may instead be required to be reflected
products of the form
\begin{equation}\label{eq:latnproduct}
       \exp\left(c+bs+I_g(s)+
                  \sum_p\sum_{j\ge1}\frac{M(p,j)}j p^{-js}\right),
\end{equation}
where $M(p,j)$ is \eqref{eq:latnewton} in the
discrete case with $y=j$, and $g(x)=(1-e^{-2x})b_D(x)$
in the real case. Require the scalar conditions
\eqref{eq:latnewtonone} and a uniform bound on
the dimensions in the discrete cases. The groups
and representations may vary with $p$. Finite
signed sums are also allowed, with uniform bounds
on the sums of the dimensions counted with absolute
multiplicities.
\end{corollary}
\begin{proof}
\proofstep{Products \eqref{eq:latnproduct} are admissible}
Theorem~\ref{thm:latnewton} gives
exactly the two restrictions of \eqref{eq:latmodel}
after using the Euler logarithms and
\eqref{eq:trigamma}. Constant and linear terms can
be absorbed into $c,b$.

\proofstep{The completion is a product \eqref{eq:latnproduct}}
Under temperedness the finite construction above gives each factor
of the actual completion expressed over the
rational primes. A block of length $d_i$ requires
a representation of dimension $d_i$ for each
of the $f_w$ roots of its rational factor. The
sum of the dimensions above $p$ is at most
$n[E:\Q]$. The real construction gives every
actual infinite factor. Direct sums add the
traces, so the full completion supplies the
required product.
\end{proof}

This calculation precedes the comparison of
the first traces. In particular one would have
to construct the data at all primes and at
infinity with the indicated reflection for
one and the same product. Giving the separate
compact groups and the scalar means alone places
no relation on the choices at different places.

\subsection{An interval in place of a global reflected equation}
\label{c18:interval}

\sectionopening{In this subsection, we replace the
reflection in Corollary~\ref{cor:latnewton} by
identities for certain differences on an interval of
the line of reflection (Lemma~\ref{lem:latintervalcompare},
Proposition~\ref{prop:latintervalcompare}), and
indicate where uniformity in the rational primes is
needed.}

\begin{lemma}\label{lem:latintervalcompare}
Let $|g(x)|\ll e^{\theta x}$ be measurable,
$0\le\theta<1/2$. Let $u(p,j)$ vanish at indices
one and two outside a finite set, and be bounded
for $j\ge3$ outside this set. At exceptional
primes suppose $|u(p,j)|\ll p^{j\theta}$.
Then
\[
     H(s)=b+I_g'(s)-\sum_p\sum_{j\ge1}
                           u(p,j)(\log p)p^{-js}
\]
extends directly by convergence to a neighbourhood
of $\Re s\ge1/2$. If $\Re H(1/2+it)$ is constant
on a nonempty open interval of $t$, then all entries
$u(p,j)$ vanish and $g=0$ almost everywhere.
\end{lemma}
\begin{proof}
There is normal convergence for
$\Re s>\max(1/3,\theta)$ by summing the geometric
majorants. Differentiating the constant real
part along the interval gives
$\Im H'(1/2+it)=0$ there, hence for all $t\in\R$
by real analyticity. But $H'(1/2+it)$ is the
Fourier transform, with kernel $e^{-itx}$, of
the finite complex measure
\[
     \frac{x g(x)e^{-x/2}}{1-e^{-2x}}\,dx
       +\sum_{p,j}j(\log p)^2 u(p,j)
                         p^{-j/2}\delta_{j\log p}
              \qquad (x>0).
\]
It must equal its conjugate reflected across
zero by Fourier uniqueness as in
Lemma~\ref{lem:fourier}. The two measures are
concentrated on disjoint open half-lines, so both
are zero. This proves the assertion.
\end{proof}

For $\Psi$ as in Corollary~\ref{cor:latmodel} use
the trivial twist and the quadratic characters
$\eta_r$ of Section~\ref{sec:quad}, now pulled
back to $E$. For each of these twists $\psi$
write $A_\psi(p,j)$ for the standard logarithmic
entries of $\Psi\otimes\psi$ and $g_\psi$ for
$\sum_\nu e^{-\mu_{\psi,\nu}x}$ for its
$\Gamma_\R$ shifts $\mu_{\psi,\nu}$, which may
be complex.
For each twist take auxiliary data
$M_\psi(p,j),g_\psi^*$ as in
Corollary~\ref{cor:latnewton}, with the scalar
means but with no assumption of reflection
or continuation. Write
\[
      u_\psi=A_\psi-M_\psi,\qquad
      H_\psi(s)= I'_{g_\psi-g_\psi^*}(s)
           -\sum_p\sum_{j\ge1}
                u_\psi(p,j)(\log p)p^{-js}.
\]
Conductor constants are immaterial here.

\begin{proposition}\label{prop:latintervalcompare}
Suppose $\Psi$ is tempered outside finitely
many finite places, and take the quadratic
twists for all sufficiently large $r$.
Assume the following conditions.
\begin{enumerate}
\item For each $\psi$, $u_\psi(p,1)=0$ for all
but finitely many $p$.
\item For each $r$, $u_{\eta_r}(p,2)=u_1(p,2)$
for all but finitely many $p$, and
$u_{\eta_r}(r,2)=0$.
\item For each $r$ the real part of
$H_1-H_{\eta_r}$ on $\Re s=1/2$ is constant
on some nonempty open interval. In addition
for $H_1$ alone there is a nonempty open
interval on which the limit of its real part
from the right exists and is constant.
\end{enumerate}
Then $\bpi$ is tempered everywhere. The intervals
and constants in the third condition may differ
for different $r$ and for $H_1$.
\end{proposition}
\begin{proof}
\proofstep{Convergence}
The functions $H_\psi$ are initially defined by
normal convergence on $\Re s>1/2$ by the first
assumption. The bounds needed at the exceptional
primes follow from \eqref{eq:strict} and the
compact model, allowing a different $\theta<1/2$
for each twist $\psi$. By the first two assumptions
$H_1-H_{\eta_r}$ satisfies the hypotheses on
convergence in Lemma~\ref{lem:latintervalcompare},
so the boundary value of this difference is
unambiguous.

\proofstep{Two applications of Lemma~\ref{lem:latintervalcompare}}
The interval identity gives
$u_1(r,2)=u_{\eta_r}(r,2)=0$. As $r$ runs over
all sufficiently large primes, $H_1$ itself now
satisfies the same convergence hypotheses.
Its stated limit agrees with its value on the
line. A second application of the lemma gives
$u_1=0$ and $g_1=g_1^*$ almost everywhere.
The polynomial and exponential comparisons in
Corollary~\ref{cor:latmodel}, with
Theorem~\ref{thm:latnewton}, conclude the proof.
\end{proof}

For the actual entries in this proposition, at
$p\ne r$ the twist multiplies the index-$j$ entry
by $(\frac pr)^j$ by \eqref{eq:rationalatoms}.
At sufficiently large $r$ the factors above $r$
were unramified, and the new character is ramified
at every place above $r$ by the unit norm calculation
preceding \eqref{eq:vanishr}. There are then no
inertia invariants. This explains the second
condition when the auxiliary construction
satisfies the same rules under twisting. The interval identities
remain independent requirements. For instance
a reflected meromorphic continuation would give
such identities away from zeros and poles, since
its logarithmic derivative is purely imaginary
on the central line, up to omission of the
conductor constant. No such continuation of an
auxiliary product was used in the proposition.

\section{Central functions and a spectral identity for an energy}
\label{sec:latenergy}

\sectionopening{In this section, we isolate a sufficient
geometric hypothesis for the analytic comparisons of
Sections~\ref{sec:latfirst} and~\ref{sec:latnewton},
at the level of central functions on a group with a
compact factor: an energy on positive functions, its
formula for functions with separated supports, and a
lower bound for certain periodic orbits indexed by
primes. We prove the spectral identity of
Theorem~\ref{thm:latcentral} with no hypothesis on
the location of zeros or on the integrality of
spectral multiplicities, and the continuation of
logarithmic derivatives in
Proposition~\ref{prop:latlogaux}. Subsection~\ref{c18:setting}
states the hypotheses, Subsections~\ref{c18:averages}--\ref{c18:seminorm}
prove a spectral lower bound
(Corollary~\ref{c18:cor-bessel}), Subsection~\ref{c18:cutoffs}
proves equality (Proposition~\ref{c18:prop-sharp})
by autocorrelations of long arithmetic progressions
of translates, and
Subsections~\ref{c18:summability}--\ref{c18:derivatives}
complete the proofs. The construction of an energy
and a matching representation for a given cusp form
is a separate problem.
Sections~\ref{sec:latintegral}--\ref{sec:latindexone}
use the same notation: they treat conductors and
integral multiplicities, reduce integrality to rank
calculations on lattices, give geometric conditions
for the energy assumptions, and apply the spectral
identity to comparisons at index one.}

\subsection{The setting}
\label{c18:setting}

\sectionopening{In this subsection, we state the
hypotheses on the energy $Q$ and the measure
$\kappa$, define the spectral coefficients
\eqref{eq:latcoef}, and state
Theorem~\ref{thm:latcentral}.}

Let $Z=\R\times K$ with $K$ a compact metrizable
group with Haar probability measure. Write $z=(x,k)$,
$dz=dx\,dk$, and $x(z)=x$. This includes a group
with a continuous homomorphism onto $\R$ having
compact kernel and a continuous central group
section, by multiplication of the section and
the kernel. Write $f^*(z)=\overline{f(z^{-1})}$,
and $(f*g)(z)=\int f(zy^{-1})g(y)\,dy$.
A central function here is invariant under
conjugation by $K$.

Suppose a cone $\mathcal P$ of bounded compactly
supported nonnegative lower semicontinuous
functions on $Z$ is given, with $Q:\mathcal P
\to\R_{\ge0}$. Set $L=\sqrt Q$ in this section and in
Sections~\ref{sec:latintegral}--\ref{sec:latindexone}.
Let $\mathcal P_c$ denote its continuous members.
We assume the following properties.
\begin{enumerate}
\item $L$ is positively homogeneous and subadditive.
The cone and $L$ are invariant under both
translations and inversion. Each identity
neighbourhood supports a member of $\mathcal P_c$
positive at the identity.
\item Minima of two members belong to $\mathcal P$.
If $A_j\in\mathcal P$ are uniformly bounded with
common compact support and bounded energies, and
converge in $L^1$ to a bounded compactly supported
nonnegative lower semicontinuous $A$, then
$A\in\mathcal P$ and $Q(A)\le\liminf Q(A_j)$.
\item For central $A\in\mathcal P_c$ assume
\begin{equation}\label{eq:latauto}
          A^**A\in\mathcal P_c,\qquad
          L(A^**A)\le L(A)^2 .
\end{equation}
\item Let $\kappa$ be a positive measure on
$x\ne0$, locally finite there. For $A,B\in\mathcal P_c$
with disjoint projections of their supports on
$\R$, suppose
\begin{equation}\label{eq:latenergycross}
 \begin{aligned}
       Q(A+B)-Q(A)-Q(B)&=\int_Z (A^**B)(z)\,dW(z),\\
       dW(z)&=2\cosh(x/2)\,dz-e^{-x/2}\,d\kappa(z).
 \end{aligned}
\end{equation}
Write $\nu$ for the pushforward of $\kappa$ on
$x>0$. Suppose there exists a constant $C_0\ge0$
such that for every sufficiently large prime
$p$ there is a positive integer $k_p$ with
\begin{equation}\label{eq:latperiod}
    \ell_p=\frac{\log p}{k_p},\qquad
    \nu(\{j\ell_p\})\ge\ell_p(1-C_0 e^{-j\ell_p})
                         \qquad(j\ge1).
\end{equation}
\end{enumerate}

The normalization in \eqref{eq:latenergycross} can
also be obtained as follows. If a quadratic
homogeneous energy $E$ transforms under right
translation by $z$ by the factor $e^{x(z)}$,
put $Q(A)=E(e^{-x/2}A)$. This makes translations
isometric for $L$. If $E$ is also
invariant under $f(z)\mapsto e^{-x(z)} f(z^{-1})$,
then $Q$ is invariant under inversion, hence
also under left translations. Convolution commutes with
multiplying by the character $e^{-x/2}$. For
$A_0=e^{-x/2}A,\ B_0=e^{-x/2}B$, put
$m(f)=\int f(z)\,dz$, $m'(f)=\int e^{x(z)}f(z)\,dz$.
The expression
\[
  m(A_0)m'(B_0)+m'(A_0)m(B_0)-
    \int\!\int e^{x(y)} A_0(y)B_0(yz)\,dy\,d\kappa(z)
\]
is precisely the right side of \eqref{eq:latenergycross},
by $x(yz)=x(y)+x(z)$ and translation invariance
of $dz$. The assumptions concern only the indicated
cone. A quadratic form on all signed functions is
not required.

For an irreducible continuous unitary character
$\chi$ of $K$, meaning the trace of a
finite-dimensional irreducible unitary
representation, write $d_\chi=\chi(1)$ and
$e_\chi=d_\chi\bar\chi$. Identify equivalent
representations. For $\lambda=(\chi,t)$, $t\in\R$,
put
\begin{equation}\label{eq:latcoef}
      a_\lambda(A)=\frac1{d_\chi}
         \int A(x,k)\chi(k)e^{itx}\,dx\,dk,\qquad
      \bar\lambda=(\bar\chi,-t).
\end{equation}
These coefficients are multiplicative for
convolutions of central functions and satisfy
$a_\lambda(A^*)=\overline{a_\lambda(A)}$.
Indeed the matrix integral against the
representation in \eqref{eq:latcoef} commutes
with the representation for a central function,
so is the scalar $a_\lambda(A)$. Multiplication
of the matrix integrals gives the convolution
rule. Further,
$\int_K e_\chi\psi=d_\chi\mathbf1_{\chi=\psi}$
for irreducible $\psi$, by averaging on the
intertwining space and applying Schur's lemma.
In particular convolution on $K$ by $e_\chi$
projects the span of the characters onto the
$\bar\chi$ term. We use central functions of
\emph{finite type}, finite sums of functions
of $x$ times characters on $K$. No density
theorem for characters is needed.

\begin{theorem}\label{thm:latcentral}
Under these assumptions, for each $\chi$ there
are numbers $m_{\chi,t}\ge0$, supported on a
locally finite set of $t\in\R$, with
\[
        m_{\chi,t}=m_{\bar\chi,-t},\qquad
        \sum_t\frac{m_{\chi,t}}{1+t^2}<\infty .
\]
Every positive $m_{\chi,t}$ is at least one.
For every smooth compactly supported function
$f$ on $\R$ with support disjoint from zero,
\begin{equation}\label{eq:latformula}
     \int_Z f(x)e_\chi(k)\,dW(x,k)=
              \sum_t m_{\chi,t}\int_\R f(x)e^{itx}\,dx .
\end{equation}
In the scalar case $m_{\mathbf1,t}$ is the
order of $\zeta$ at $1/2+it$, and $\zeta$ has
no zeros for $\Re s>1/2$. In fact
\begin{equation}\label{eq:latmarginal}
        d\nu(x)=\frac{dx}{1-e^{-2x}}+
            \sum_p\sum_{j\ge1}(\log p)\delta_{j\log p}
                         \qquad (x>0).
\end{equation}
\end{theorem}

\subsection{Averages at large translations}
\label{c18:averages}

\sectionopening{In this subsection, we prove two
elementary consequences of the energy assumptions
(Lemma~\ref{c18:lem-smooth}) and define the scalars
$j_\lambda$ by averaging cross terms over large
translations (Lemma~\ref{c18:lem-j}).}

\begin{lemma}\label{c18:lem-smooth}
\begin{enumerate}
\item If $A\in\mathcal P$ and $h\ge0$ is a compactly
supported $L^1$ function, then
\begin{equation}\label{eq:latsmooth}
        A*h\in\mathcal P_c,\qquad
        L(A*h)\le L(A)\|h\|_1,
\end{equation}
and likewise for $h*A$.
\item There are central members of $\mathcal P_c$ of
integral one with arbitrarily small identity supports.
\item For separated $A,B$ as in \eqref{eq:latenergycross},
with $W$ acting by integration,
\begin{equation}\label{eq:latcrossbound}
                |W(A^**B)|\le2L(A)L(B).
\end{equation}
For any $A,B\in\mathcal P_c$ and complex $h\in L^1(Z)$
with compact support sufficiently far to the right in $x$,
$|W(A^**B*h)|\le2L(A)L(B)\|h\|_1$.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Part 1}
The convolution is continuous by translation
continuity in $L^1$ applied to $h$. To check
translation continuity for $L^1$ functions,
approximate them by continuous compactly
supported functions, using regularity of the
measure and continuous cutoffs between compact
sets and open neighbourhoods, then use uniform
continuity. Approximate the integral of translates
of $A$ in $L^1$ by finite sums with nonnegative
weights of sum $\|h\|_1$, using small partitions
of the compact support of $h$ and translation
continuity for $A$. They have a common compact
support and a uniform bound. The second assumption
gives \eqref{eq:latsmooth}.

\proofstep{Part 2}
The same argument
applies to averages over a compact set of
translations or conjugations with a positive
finite measure whenever the average is continuous.
Average the small
positive bumps over conjugations, starting in
a neighbourhood all of whose conjugates lie
in the prescribed one, which exists by compactness.

\proofstep{Part 3}
The upper bound in \eqref{eq:latcrossbound}
follows from subadditivity. The lower bound
follows by applying nonnegativity to $Q(sA+B)$
for all $s\ge0$ and minimizing the quadratic,
also when one energy is zero. For the bound with
$h$, each translate
of $B$ used in this integral has disjoint
support projection from $A$, and the same norm.
All interchanges here take place on compact
sets away from zero.
\end{proof}

For positive integers $R$ tending to infinity
let $w_R(x)$ be the probability density obtained
by restricting $R^{-1}e^{-x/R}$ to $[\sqrt R,R^2]$
and normalizing. The mass lost tends to zero,
and
\[
      \|w_R(\cdot-v)-w_R\|_1\longrightarrow0
\]
uniformly for $v$ in compact sets. For the
untruncated exponential density on $[0,\infty)$
the distance is $2(1-e^{-|v|/R})$.
Write
\[
       h_{R,\lambda}(x,k)
                  =w_R(x)e^{-itx} e_\chi(k).
\]
Fix a free ultrafilter on the positive integers
for simultaneous limits of bounded scalars.
For central $A,B\in\mathcal P_c$ put
\[
     J_\lambda(A,B)=
        \lim_R W(A^**B*h_{R,\lambda})
\]
along this ultrafilter. Only the tail, bounded
by \eqref{eq:latcrossbound}, is relevant.

\begin{lemma}\label{c18:lem-j}
\begin{enumerate}
\item For every compactly supported central $L^1$
function $D$, and then for every central $D\in L^1$,
\begin{equation}\label{eq:latwave}
      \|D*h_{R,\lambda}-a_\lambda(D)h_{R,\lambda}\|_1
                       \longrightarrow0 .
\end{equation}
\item There is a scalar $j_\lambda$ such that for all
central $A,B\in\mathcal P_c$
\begin{equation}\label{eq:latj}
       J_\lambda(A,B)=
          j_\lambda\overline{a_\lambda(A)}a_\lambda(B),
\end{equation}
and $j_{\bar\lambda}=\bar j_\lambda$.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Part 1}
Replace each translated $w_R$ in the convolution
by $w_R$, with an error tending to zero in $L^1$.
The remaining integral acts on $e_\chi$ by
the scalar in \eqref{eq:latcoef}. Truncation gives
the case of central $D\in L^1$.

\proofstep{Part 2}
Choose a small central bump $C$ with
$a_\lambda(C)\ne0$, possible by continuity at
the identity. Insert $C^**C$ beside $A^**B$.
By \eqref{eq:latwave} and the separated bound
the limit is $|a_\lambda(C)|^2J_\lambda(A,B)$.
By commutativity of central convolution it is
also $\overline{a_\lambda(A)}a_\lambda(B)
J_\lambda(C,C)$. This proves \eqref{eq:latj}, and
$j_{\bar\lambda}=\bar j_\lambda$ follows by conjugation.
\end{proof}

Put $m_\lambda=\Re j_\lambda$.

\subsection{What is forced by the periodic orbits}
\label{c18:orbits}

\sectionopening{In this subsection, we compute the
scalars $j_{(\mathbf1,t)}$ of Lemma~\ref{c18:lem-j}
from the periodic orbits \eqref{eq:latperiod}.}

\begin{proposition}\label{c18:prop-zeta}
Under the assumptions of Subsection~\ref{c18:setting},
$\zeta(s)\ne0$ for $\Re s>1/2$,
\begin{equation}\label{eq:latzeta}
      j_{(\mathbf1,t)}=\ord_{1/2+it}\zeta,
                        \qquad j_{(\mathbf1,0)}=0 ,
\end{equation}
and
\begin{equation}\label{eq:latzetasum}
       \sum_t \frac{m_{\mathbf1,t}}{1+t^2}<\infty .
\end{equation}
\end{proposition}

The exclusion of zeros with $\Re s>1/2$ measures
the strength of the geometric construction still
required.

\begin{proof}
\proofstep{Growth of $\nu$}
Choose a central $C\in\mathcal P_c$ of integral
one, and let $D(x)$ be the integral of $C^**C$
over $K$ at $x$. Then $D$ is nonnegative, positive
in a neighbourhood of zero, and
\[
     \int D(x)e^{itx}\,dx=|a_{(\mathbf1,t)}(C)|^2 .
\]
Indeed it is the autocorrelation of the integral
of $C$ over $K$. Write $W_0$ for the pushforward
of $W$ to the positive half-line. For $v\ge v_0$
sufficiently large,
\[
           T(v)=\int D(x-v)\,dW_0(x)
\]
is bounded by \eqref{eq:latcrossbound}, by
averaging over translations in $K$. As
$W_0=2\cosh(x/2)\,dx-e^{-x/2}\nu$, the lower
bound on $D$ near zero gives
$\nu([v-d,v+d])\ll e^v$ for some $d>0$.
In particular for any fixed $c>0$ the integral
$F_\nu(s)=\int_{x>c}e^{-sx}\,d\nu(x)$ converges
absolutely for $\Re s>1$.

\proofstep{A Laplace transform}
Take $c>v_0+\sup_{\operatorname{supp}D}|x|$.
Set $z=s-1/2$, $D_+(z)=\int D(u)e^{zu}\,du$,
and let $\mathcal T(z)$ be the Laplace integral
of $T$ from $v_0$ to infinity. It is holomorphic
for $\Re z>0$. Changing the order of integration
for $\Re s>1$ gives
\begin{equation}\label{eq:latlaplace}
 \mathcal T(z)=D_+(z)
       \left(\frac{e^{-(s-1)c}}{s-1}
             +\frac{e^{-sc}}s-F_\nu(s)\right)+E(z)
\end{equation}
with $E$ entire, since the remaining integrations
take place on compact sets separated from zero.
For real $z$, $D_+(z)>0$. This gives a meromorphic
continuation of $F_\nu$ to $\Re s>1/2$, with sole
possible singularity on the real interval
$(1/2,\infty)$ a simple pole at $1$ of residue one.

\proofstep{The deficits}
Write $\mu=\sum_{p,j\ge1}(\log p)\delta_{j\log p}$,
where $p$ denotes a prime. On $(c,\infty)$ write
$\nu-\mu=\beta_+-\beta_-$ for its positive and
negative parts, and $F_\pm$ for their Laplace
integrals. The negative part consists of the
deficits at the indicated atoms. We first prove
\begin{equation}\label{eq:latdeficit}
                F_-(1/2)<\infty,\qquad
                F_+(\sigma)<\infty\quad(\sigma>1/2).
\end{equation}
For each sufficiently large prime choose one
$k_p$ as in \eqref{eq:latperiod}. The omitted
finitely many primes contribute a finite amount
to $F_-(\sigma)$ for every $\sigma>0$. At primes
with $k_p=1$ each deficit is bounded by
$C_0(\log p)p^{-j}$, giving the same convergence.
For primes with $k=k_p\ge2$ use all integers
$k/4<j\le k/2$. There are at least $k/8$ of
these integers, by taking floors for $k\ge8$
and inspecting $2\le k<8$. With
$\ell=(\log p)/k$, the points $j\ell$ are outside
the atoms of $\mu$ and distinct for the different
choices of $(p,j)$ by unique factorization.
For all sufficiently large $p$ they exceed $c$
and have $\beta_+$-mass at least $\ell/2$, since
$j\ell>(\log p)/4$. Thus for $\sigma>0$,
\begin{equation}\label{eq:latbad}
   \sum_{\substack{p\text{ sufficiently large}\\ k_p\ge2}}
               (\log p)p^{-\sigma}\le16 F_+(2\sigma).
\end{equation}
Here $2j\ell\le\log p$. As $\beta_+\le\nu$, this
first gives convergence for $\sigma>1/2$ of the
left side and hence of $F_-(\sigma)$, by geometric
summation over all powers at these primes.

\proofstep{Continuation of $F_+$}
Now $F_+=F_\nu-F_\mu+F_-$, where
$F_\mu=-\zeta'/\zeta$ up to finitely many entire
terms by the Euler product. The elementary formula
in Lemma~\ref{lem:latphases} gives continuation
of $\zeta$ to $\Re s>0$ with a simple pole at one
and $\zeta(\sigma)<0$ for $0<\sigma<1$.
Consequently the two poles of residue one cancel
and $F_+$ continues holomorphically across the
whole real interval $\sigma>1/2$. Its defining
integral converges there by positivity. Indeed if
its abscissa of convergence were $\alpha>1/2$,
choose a real $a>\alpha$ so close to $\alpha$
that the Taylor series in $a-s$ about $a$ reaches
a point to the left of $\alpha$. All coefficients
are the integrals of $x^l e^{-ax}/l!$ against
$\beta_+$, so monotone convergence gives convergence
there, a contradiction. This proves the second
assertion of \eqref{eq:latdeficit}. Taking
$\sigma=1/2$ in \eqref{eq:latbad} now gives the
first.

\proofstep{Zeros off the line}
By substitution into \eqref{eq:latlaplace},
\begin{equation}\label{eq:latabel}
   \mathcal T(z)=
    D_+(z)\left(\frac{1}{s-1}+
        \frac{\zeta'}{\zeta}(s)-F_+(s)+F_-(s)\right)
                       +E_1(z),
\end{equation}
where $E_1$ is holomorphic for $\Re s>0$.
This identity holds meromorphically for $\Re s>1/2$.
If $\zeta$ had a zero in this open half-plane
one could first take $C$ sufficiently concentrated
that $D_+$ is nonzero at the corresponding point,
then choose the cutoffs as above. The pole on the
right would contradict holomorphy of the left.
Hence $\zeta(s)\ne0$ for $\Re s>1/2$.

\proofstep{$j_{(\mathbf1,0)}\ge0$} Write $U_l=C*(w_{R_l}
e_{\mathbf1})$. Choose $R_l$ inductively so that
the projected supports are successively disjoint
and increasing, and
\[
        |W(U_i^**U_l)-j_{(\mathbf1,0)}|<1/l
                          \qquad(1\le i<l).
\]
Indeed each earlier $U_i$ has integral one, so
\eqref{eq:latj} gives all these conditions on
a set in the ultrafilter. By \eqref{eq:latsmooth},
$Q(U_l)\le Q(C)$. Expanding
$Q(\sum_{l=1}^n U_l)/n^2$ by \eqref{eq:latenergycross}
gives a limit of $j_{(\mathbf1,0)}/2$ since each
pair enters once. This proves $j_{(\mathbf1,0)}\ge0$.

\proofstep{The boundary}
Multiply \eqref{eq:latabel} by $\delta=1/R$ and
take $z=\delta$ along the ultrafilter. Since $T$
is bounded, truncation and normalization of the
exponential density to $w_R$ have error tending
to zero. Thus the left side after multiplication
tends to $J_{(\mathbf1,0)}(C,C)=j_{(\mathbf1,0)}$.
On the right only $-\delta D_+(\delta)
F_+(1/2+\delta)$ can have a nonzero limit,
by \eqref{eq:latdeficit} and $\zeta(1/2)\ne0$.
Its sign forces the limit to be zero. In
particular $\delta F_+(1/2+\delta)\to0$ along
this ultrafilter. This remains true for any
other positive cutoff $c$ since the difference
is over a compact interval away from zero.
For any real $t$ choose $C$ with
$a_{(\mathbf1,t)}(C)\ne0$. Apply the same argument
at $z=\delta+it$, using
$|F_+(1/2+\delta+it)|\le F_+(1/2+\delta)$.
The only surviving term on the right is the
residue of the logarithmic derivative times
$D_+(it)=|a_{(\mathbf1,t)}(C)|^2$. This proves
\eqref{eq:latzeta}.

\proofstep{Summability}
For an integer $l$ consider $(s-1)\zeta(s)$
in the disk of radius $19/10$ about $2+il$.
Its supremum there is $O((2+|l|)^2)$ by the
same integral, and its absolute value at the
centre is bounded below by a positive constant
using $\prod_p(1+p^{-2})^{-1}>0$.
Hence it has $O(\log(2+|l|))$ zeros, with
multiplicities, in the disk of radius $11/6$.
Indeed divide out each zero at relative
coordinate $a$ in this smaller disk by the
factor $R(z-a)/(R^2-\bar a z)$ in the coordinate
$z=s-2-il$, with $R=19/10$. This factor has
absolute value one on the outer circle and
at most $(11/6)/R<1$ at zero. Apply the maximum
principle to the quotient. The smaller disk
contains the part of the central line with
$|t-l|\le1$, giving \eqref{eq:latzetasum}.
\end{proof}

\subsection{Separated positive tests and the lower bound}
\label{c18:tests}

\sectionopening{In this subsection, we average
translates far to the right (Lemma~\ref{c18:lem-aver})
and deduce $m_\lambda\ge0$ and the spectral lower bound
\eqref{eq:latbessel} (Corollary~\ref{c18:cor-bessel}).}

A finite real sum of waves will mean
\[
       F(x,k)=\sum_{\lambda=(\chi,t)}
               c_\lambda e^{-itx}e_\chi(k),
                  \qquad c_{\bar\lambda}=\bar c_\lambda .
\]
We may add a constant to make $F$ nonnegative.
This affects only the term $(\mathbf1,0)$,
whose $j$ vanishes by \eqref{eq:latzeta}.

\begin{lemma}\label{c18:lem-aver}
Let $A,B\in\mathcal P_c$ be central and let
$F\ge0$ be a finite real sum of waves. There exist
strictly increasing positive integers $R_l$ such
that, on putting
\[
       U_l=B*(w_{R_l} F),\qquad
       V_N=N^{-1}\sum_{l=1}^N U_l ,
\]
we have $U_l,V_N\in\mathcal P_c$ and
\begin{equation}\label{eq:lataver}
\begin{aligned}
  a_\lambda(V_N)&\longrightarrow c_\lambda a_\lambda(B),
                       \\
  Q(A+V_N)&\longrightarrow Q(A)+
       \sum_\lambda c_\lambda j_\lambda
                  \overline{a_\lambda(A)}a_\lambda(B)
          +\tfrac12\sum_\lambda m_\lambda
                              |c_\lambda a_\lambda(B)|^2,\\
  Q(V_N)&\longrightarrow\tfrac12\sum_\lambda
                  m_\lambda |c_\lambda a_\lambda(B)|^2 .
\end{aligned}
\end{equation}
Here missing coefficients are zero, and the first
limit holds for each fixed $\lambda$.
\end{lemma}
\begin{proof}
\proofstep{Energies and coefficients}
By \eqref{eq:latsmooth}, $L(U_l)\le L(B)\|F\|_\infty$. Character orthogonality and
$\int w_R(x)e^{ivx}\,dx\to0$ for fixed $v\ne0$
give $a_\lambda(U_l)\to c_\lambda a_\lambda(B)$.
For the last integral use the untruncated
exponential, with transform $(1-ivR)^{-1}$.

\proofstep{Choice of the $R_l$}
Choose $R_l$ successively so that the projected
support of $U_l$ lies strictly to the right of
those of $A,U_1,\dots,U_{l-1}$ and, for each
$P$ in that list,
\[
  \left|W(P^**U_l)-
       \sum_\lambda c_\lambda j_\lambda
                    \overline{a_\lambda(P)}a_\lambda(B)\right|
             <1/l .
\]
The finitely many requirements hold simultaneously
on a set in the chosen ultrafilter by \eqref{eq:latj}
and the support of $w_R$.

\proofstep{Expansion of the energy}
Repeated use of
\eqref{eq:latenergycross} expresses $Q(A+V_N)$ as
\[
   Q(A)+N^{-1}\sum_l W(A^**U_l)+
       N^{-2}\sum_l Q(U_l)+
       N^{-2}\sum_{i<l} W(U_i^**U_l).
\]
The third term tends to zero. In the fourth the
total error is at most $1/N$ and each limiting
value of $\overline{a_\lambda(U_i)}$ gets total
weight tending to $1/2$ in the weighted average,
since $\sum_{i=1}^N(N-i)/N^2\to1/2$ and each
fixed initial segment has vanishing weight.
The imaginary parts of the $j_\lambda$ cancel in
conjugate pairs in this term. This proves
\eqref{eq:lataver}, also with $A=0$.
\end{proof}

\begin{corollary}\label{c18:cor-bessel}
$m_\lambda\ge0$ for every $\lambda\ne(\mathbf1,0)$, and
\begin{equation}\label{eq:latbessel}
       \tfrac12\sum_\lambda m_\lambda |a_\lambda(A)|^2
                   \le Q(A)
                      \qquad(A\in\mathcal P_c\text{ central}),
\end{equation}
where the sum means the supremum of its finite subsums.
\end{corollary}
\begin{proof}
For a fixed $\lambda\ne(\mathbf1,0)$ take $B$
with $a_\lambda(B)\ne0$ and $c_\lambda=c_{\bar\lambda}=1$
on this orbit, with no other terms except a
constant. Nonnegativity of $Q(V_N)$ gives
$m_\lambda\ge0$. Next take $B=A$ and let
$c_\lambda=-1$ on any finite union of orbits,
again allowing a constant. Nonnegativity of
$Q(A+V_N)$ in \eqref{eq:lataver} now gives
\eqref{eq:latbessel}.
\end{proof}

\subsection{A seminorm and the size of a spectral mass}
\label{c18:seminorm}

\sectionopening{In this subsection, we introduce the
seminorm $\mathcal N$, bound the coefficients
$a_\lambda$ by it (Lemma~\ref{c18:lem-contract}) and
deduce that every positive mass $m_\lambda$ is at
least one.}

Let $\mathcal V$ be the complex span of the
central members of $\mathcal P_c$ and put
\[
       \mathcal N(f)=\inf\left\{\sum_i|b_i|L(P_i):
               f=\sum_i b_iP_i,\quad
               P_i\in\mathcal P_c\text{ central}\right\}.
\]
For real $f$ this is the infimum of $L(P)+L(R)$
over $f=P-R$ with $P,R$ central in $\mathcal P_c$.
In fact take real parts and group the positive
and negative terms.

\begin{lemma}\label{c18:lem-semi}
For $f\in\mathcal V$ and compactly supported
central $h\in L^1$,
\begin{equation}\label{eq:latsemi}
      \mathcal N(f*h)\le\sqrt2\,\mathcal N(f)\|h\|_1 .
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{eq:latsmooth} to the four nonnegative
parts of $h$ and use $|\Re h|+|\Im h|\le\sqrt2|h|$.
\end{proof}

Thus for fixed $f\in\mathcal V$, $f*h$ also
defines an element of the completion for $\mathcal N$
after quotienting by the null space, for any
central $h\in L^1$. Associativity for such
expressions follows by $L^1$ approximation by
compactly supported kernels using
\eqref{eq:latsemi}. We use this convention only
in seminorm estimates.

\begin{lemma}\label{c18:lem-contract}
\begin{enumerate}
\item If $m_\lambda>0$, then
\begin{equation}\label{eq:latenergycontract}
           |a_\lambda(f)|\le \mathcal N(f)
           \qquad(f\in\mathcal V).
\end{equation}
\item If $m_\lambda>0$, then $m_\lambda\ge1$, and
$m_\lambda\ge2$ if moreover $\lambda=\bar\lambda$.
\item For fixed $\chi$ and a compact interval $I$,
$\#\{t\in I:m_{\chi,t}>0\}<\infty$.
\item If $m_\lambda=0$, there is a central
$u\in\mathcal P_c$ with
\begin{equation}\label{eq:latmissing}
              |a_\lambda(u)|> L(u).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Part 1}
For $m_\lambda>0$, \eqref{eq:latbessel} and the
triangle inequality give
\[
          |a_\lambda(f)|\le\sqrt{2/m_\lambda}\,\mathcal N(f)
                              \qquad(f\in\mathcal V).
\]
For central $u\in\mathcal P_c$, put $u_0=u$
and $u_{j+1}=u_j^**u_j$. For $j\ge1$ and
$n=2^j$, multiplicativity and \eqref{eq:latauto}
give
\[
     a_\lambda(u_j)=|a_\lambda(u)|^n,\qquad
     \mathcal N(u_j)\le L(u_j)\le L(u)^n .
\]
Apply the preceding coefficient bound to $u_j$,
take $n$th roots, and let $j$ tend to infinity.
Thus $|a_\lambda(u)|\le L(u)$, also if $L(u)=0$.
Apply the triangle inequality to each representation
of $f$ and take the infimum to obtain
\eqref{eq:latenergycontract}.

\proofstep{Parts 2 and 3}
For $B$ and $F$ as in the proof of
$m_\lambda\ge0$ in Corollary~\ref{c18:cor-bessel},
\eqref{eq:latenergycontract} applied to $V_N$, together
with $\mathcal N(V_N)\le L(V_N)$ and \eqref{eq:lataver},
gives
\[
       |a_\lambda(B)|^2\le
          \tfrac12\#\{\lambda,\bar\lambda\}\,
                          m_\lambda |a_\lambda(B)|^2 .
\]
Thus $m_\lambda\ge1$, and $m_\lambda\ge2$ if
$\lambda=\bar\lambda$. For fixed
$\chi$ and a compact interval of $t$, choose
a single normalized small central bump $B$
with $|a_{(\chi,t)}(B)|\ge1/2$ on that interval,
by continuity. It follows from \eqref{eq:latbessel}
that only finitely many masses there are positive.

\proofstep{Part 4}
If $m_\lambda=0$, take $u=V_N$ with $N$ large for the
same $B$ and $F$: $L(V_N)\to0$ by \eqref{eq:lataver} while
$a_\lambda(V_N)\to a_\lambda(B)\ne0$.
For $\lambda=(\mathbf1,0)$ use $F=1$ here.
\end{proof}

\subsection{Recovering equality by frequency cutoffs}
\label{c18:cutoffs}

\sectionopening{In this subsection, we show that
frequencies carrying no mass are invisible to
$\mathcal N$ (Lemma~\ref{c18:lem-kill}) and prove
equality in \eqref{eq:latbessel} on a class
$\mathcal D$ (Proposition~\ref{c18:prop-sharp}).}

Use $\widehat h(t)=\int h(x)e^{itx}\,dx$ on
the real line. We recall the elementary inversion
argument for the estimates below. Multiplication
of the transform by $e^{-a t^2}$, $a>0$, followed
by integration against $e^{-itx}\,dt/(2\pi)$,
gives convolution by
$(4\pi a)^{-1/2}\exp(-x^2/(4a))$ by the Gaussian
integral and Fubini. This kernel has mass one
and tends to the identity on $L^1$ by translation
continuity. This proves uniqueness for $L^1$
and gives inversion when the transform is
integrable. In particular smooth compactly
supported functions of $t$ are transforms of
rapidly decreasing smooth functions, by integration
by parts and the same argument with signs reversed.
For transforms $b$ in a fixed compact set,
two integrations by parts and the trivial bound
give
\begin{equation}\label{eq:latinverse}
      \|\mathcal F^{-1} b\|_1
                     \ll \|b\|_\infty+\|b''\|_\infty .
\end{equation}

\begin{lemma}\label{c18:lem-kill}
Let $P\in\mathcal V$, fix $\chi$, let $\widehat h$
be smooth and compactly supported, and write
$h e_\chi$ for $(x,k)\mapsto h(x)e_\chi(k)$.
\begin{enumerate}
\item We have
\begin{equation}\label{eq:latkill}
     \mathcal N\big(P*(h e_\chi)\big)=0
       \quad\text{if }\widehat h(t)=0
               \text{ whenever }m_{\chi,t}>0 .
\end{equation}
\item If $\widehat h$ is supported in a fixed compact
interval $I$, then
\[
     \mathcal N\big(P*(h e_\chi)\big)\ll
       \max\{|\widehat h(t)|:t\in I,\ m_{\chi,t}>0\},
\]
where the maximum over the empty set is zero.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{No mass on the support}
First suppose the support contains no point
of positive mass. Around each of its points
there is a neighbourhood with a fixed
central $u\in\mathcal P_c$ and a fixed $\rho>0$ satisfying
\[
             |a_{(\chi,t)}(u)|>\rho>L(u)
\]
by \eqref{eq:latmissing}. Split $\widehat h$ into
finitely many smooth pieces supported in such
neighbourhoods, using nonnegative smooth cutoffs
with positive sum on the support and dividing by
the sum there. On one such piece, still denoted
$\widehat h$, put for $n=2^j$, $j\ge1$,
\[
     \widehat l_n(t)=\widehat h(t)|a_{(\chi,t)}(u)|^{-n}
\]
on that neighbourhood and zero outside it.
Since $u$ has compact support the first two
derivatives of the denominator's base are
bounded there. Thus $\|l_n\|_1\ll (1+n)^2\rho^{-n}$
by \eqref{eq:latinverse}. Convolution on $K$
with $e_\chi$ and uniqueness on $\R$ give
$u_j*(l_n e_\chi)=h e_\chi$. By associativity,
put $u_j$ first and regard $P*(l_n e_\chi)$
as the $L^1$ kernel in \eqref{eq:latsemi}.
More explicitly, at fixed $n$ truncate $l_n e_\chi$
in position, commute the compact factors $P,u_j$
and let the truncation grow. The two sides converge
in the completion by \eqref{eq:latsemi}, first
with $P$ fixed and then with $u_j$ fixed.
Thus the seminorm on the left of
\eqref{eq:latkill} is bounded by
\[
   \sqrt2\,L(u)^n\|P\|_1
                        \|l_n\|_1\|e_\chi\|_1 ,
\]
which tends to zero.

\proofstep{The general case}
Delete a small neighbourhood of each
of the finitely many positive masses meeting the
support by subtracting
$\widehat h(t)b((t-t_0)/\delta)$ at each such
$t_0$, for a fixed smooth compact cutoff $b$
equal to one near zero. For small $\delta$ these
cutoffs are disjoint. In the variable
$v=(t-t_0)/\delta$ the subtracted function and
its first two derivatives are $O(\delta)$ by
$\widehat h(t_0)=0$. Its inverse transform has
$L^1$ norm $O(\delta)$ by \eqref{eq:latinverse},
since translating and dilating a transform
preserve the $L^1$ norm of its inverse.
Now \eqref{eq:latsemi} proves \eqref{eq:latkill}.

\proofstep{Part 2}
Subtract the values times
fixed smooth cutoffs that are one at the
indicated point and supported in intervals
containing no other positive mass. Apply
\eqref{eq:latkill} to the difference.
\end{proof}

Write $\mathcal D$ for the class of finite sums
of functions $P*g$ with $P\in\mathcal P_c$
central and $g$ a nonnegative compactly supported
central $L^1$ kernel of finite type. These are
continuous members of the cone by \eqref{eq:latsmooth}.
They have finite type, as is seen by expanding
the characters under convolution and averaging
the matrices against $P$ at each fixed position.
The class is closed under inversion and under
convolution by any nonnegative compactly supported
central $L^1$ kernel. For the latter assertion
convolve the kernel first with $g$.

\begin{proposition}\label{c18:prop-sharp}
For every $A\in\mathcal D$,
\begin{equation}\label{eq:latsharp}
         Q(A)=\mathcal S(A),\qquad
         \mathcal S(A)=\tfrac12\sum_\lambda
                                   m_\lambda |a_\lambda(A)|^2 .
\end{equation}
\end{proposition}
\begin{proof}
Set $\Delta(A)=Q(A)-\mathcal S(A)\ge0$ by
\eqref{eq:latbessel}. In particular
$\mathcal S(A)^{1/2}\le\mathcal N(A)$ by taking
the norm on finite subsets of the spectrum in
each presentation of $A$ and passing to the
supremum. Both $\Delta$ and $\mathcal S$ are
invariant under inversion.

\proofstep{Simultaneous removal of finitely many frequencies}
Given any finite list of $A\in\mathcal D$, we
claim that there exist common nonnegative
compactly supported central $L^1$ kernels $H_T$
such that, for every member of the list,
\begin{equation}\label{eq:latresenergy}
    A_T=A+A*H_T,\quad
    \mathcal N(A_T)\longrightarrow0,\qquad
    Q(A_T)\longrightarrow\Delta(A).
\end{equation}
The seminorm estimate does not give $Q(A_T)\to0$.

Fix a finite set $\Xi$ of irreducible characters
containing the trivial character and all types
of $g$ in the chosen presentations, closed
under conjugation. Put
$e_\Xi=\sum_{\chi\in\Xi}e_\chi$. Let $k_T$ have
transform $b(t/T)$, where $b$ is smooth,
compactly supported, even, real, equal to one
near zero, and $0\le b\le1$. Then
\begin{equation}\label{eq:latcut}
          \mathcal N(A-A*(k_T e_\Xi))\longrightarrow0
                            \quad(T\to\infty).
\end{equation}
Indeed each $g$ is fixed by convolution on $K$
by $e_\Xi$, and $k_T(x)=T k_1(Tx)$ has integral one,
so that $g*(k_T e_\Xi)\to g$ in $L^1$ by translation
continuity. Apply \eqref{eq:latsemi} term by term.

Fix $T$. In \eqref{eq:lataver} use $B=A$ and
the coefficients $c_{(\chi,t)}=-\widehat k_T(t)$
at all positive masses with $\chi\in\Xi$ in the
support of $\widehat k_T$. Include a constant
large enough for positivity and no other terms.
Use the same $R_l$ for all members of the list.
At each step the conditions defining $R_l$
are a finite collection of sets in the same
ultrafilter and their intersection still
belongs to it. Take a smooth compactly supported
transform $\widehat k'$ which is one on that
support and near zero. By \eqref{eq:latwave},
\[
      \|(w_R F)*(k'e_\Xi)-w_R F\|_1\longrightarrow0 ,
\]
because the multiplier is one at every frequency
occurring in $F$. Write $V_N=A*J_N$ with
$J_N=N^{-1}\sum_{l\le N} w_{R_l}F$. We have
$\mathcal N(V_N-A*J_N*(k'e_\Xi))\to0$ by
\eqref{eq:latsemi}. The kernel $J_N*(k'e_\Xi)$
has types in $\Xi$ and smooth transforms supported
in a fixed compact interval, since $J_N$ has
compact support. At each positive mass of type
in $\Xi$ its coefficient tends to $-\widehat k_T(t)$
by the same oscillatory integral as in
\eqref{eq:lataver}. Lemma~\ref{c18:lem-kill}(2),
applied separately to the finitely many types, gives
\[
             \mathcal N(V_N+A*(k_Te_\Xi))
                            \longrightarrow0 .
\]
By \eqref{eq:lataver}, pairing conjugate terms,
\[
 \lim_{N\to\infty}Q(A+V_N)=Q(A)+
     \sum_{\lambda=(\chi,t)}
       m_\lambda |a_\lambda(A)|^2
                 \big(-b(t/T)+b(t/T)^2/2\big).
\]
By \eqref{eq:latbessel} this tends to $\Delta(A)$
as $T\to\infty$. For each integer $T\ge1$
choose $N$ making both errors at most $1/T$
on the entire list. Set $H_T=J_N$ and apply
\eqref{eq:latcut}. This proves \eqref{eq:latresenergy}.

\proofstep{Two successive choices}
For $A,B\in\mathcal D$ we claim there are
$X_i,Y_i\in\mathcal D$ such that, for
$C_i=Y_i^**X_i$,
\begin{equation}\label{eq:latblocks}
 \begin{aligned}
   &Q(X_i)\to\Delta(A),\quad Q(Y_i)\to\Delta(B),
       \quad Q(C_i)\to\Delta(B^**A),\\
   &\mathcal N(X_i)+\mathcal N(Y_i)+\mathcal N(C_i)\to0 .
 \end{aligned}
\end{equation}
First apply \eqref{eq:latresenergy} to $B,A^**B$.
Write $Y_i$ for the corrected $B$. Since the
kernel is common, $Q(A^**Y_i)\to\Delta(A^**B)$.
On the other hand
\[
       \mathcal S(Y_i^**A)
         \le \|A\|_1^2\mathcal S(Y_i)
         \le \|A\|_1^2\mathcal N(Y_i)^2\to0 .
\]
Thus $\Delta(Y_i^**A)\to\Delta(B^**A)$ by
inversion. Now hold $Y_i$ fixed and apply
\eqref{eq:latresenergy} to $A,Y_i^**A$. The
two corrected functions are $X_i,Y_i^**X_i$.
Choose the correction sufficiently late to
make both seminorms and both errors in energy
at most $1/i$. This proves \eqref{eq:latblocks},
without a bound on the $L^1$ norms of the
corrections as $i$ varies.

\proofstep{Autocorrelation of an arithmetic progression of translates}
Write $\tau_h$ for translation by $(h,1)$.
For fixed central $P,R\in\mathcal P_c$,
\begin{equation}\label{eq:latsepcost}
   \limsup_{|h|\to\infty}|W(P^**\tau_h R)|
                         \le 2\mathcal N(P)L(R).
\end{equation}
Indeed expand $P$ in any fixed presentation in
the definition of $\mathcal N$. For sufficiently
large $|h|$ every summand is separated from
$\tau_h R$, so \eqref{eq:latcrossbound} applies.
Take the infimum after the upper limit. The
same bound with the roles exchanged follows by
applying \eqref{eq:latenergycross} in the other
order. Also $\mathcal N(P^*)=\mathcal N(P)$ by
inverting the presentations.

Fix a positive integer $n$ and put
\[
        U_{i,h}=\sum_{r=1}^n \tau_{rh}
                (X_i+\tau_{3nh}Y_i).
\]
By separation, \eqref{eq:latsepcost} and
\eqref{eq:latblocks},
\begin{equation}\label{eq:latlineargrowth}
    \limsup_{i\to\infty}\limsup_{h\to\infty} Q(U_{i,h})
               \le n\big(\Delta(A)+\Delta(B)\big).
\end{equation}
Indeed all $2n$ centres are distinct, and for
each of the finitely many pairs the upper
limit of the absolute cross term tends to
zero with $i$. For the autocorrelation write
$D_i=X_i^**X_i+Y_i^**Y_i$. We have
$L(D_i)\le Q(X_i)+Q(Y_i)$ by \eqref{eq:latauto}.
Direct expansion gives
\[
 U_{i,h}^**U_{i,h}=\sum_{|r|<n}(n-|r|)
     \big(\tau_{rh}D_i+
             \tau_{(r-3n)h} C_i+
             \tau_{(r+3n)h}C_i^*\big).
\]
The three groups of centres are disjoint.
Keep the entire middle group, consisting of
the translates of $D_i$, together as one
nonnegative function. Its energy is nonnegative
and may be dropped in a lower bound. Expand
all remaining cross terms. Each involves a
translate of $C_i$ or $C_i^*$ separated from
another term. In interactions with the middle
group use linearity to expand that group.
The upper limit as $h\to\infty$ of the total
absolute error is therefore bounded by
\[
       O_n\big(\mathcal N(C_i)(L(C_i)+L(D_i))\big),
\]
which tends to zero by \eqref{eq:latblocks}.
The diagonal terms of the two outer groups give
\[
  2\sum_{|r|<n}(n-|r|)^2 Q(C_i)
                    =\frac{2(2n^3+n)}3 Q(C_i).
\]
On the other hand \eqref{eq:latauto} gives
$Q(U_{i,h}^**U_{i,h})\le Q(U_{i,h})^2$.
Taking first $h\to\infty$ in the inequalities
and then $i\to\infty$, \eqref{eq:latlineargrowth}
gives
\[
        \frac{2(2n^3+n)}3 \Delta(B^**A)
             \le n^2\big(\Delta(A)+\Delta(B)\big)^2 .
\]
Letting $n\to\infty$ gives $\Delta(B^**A)=0$.
No estimate in this argument requires a fixed
bound for the supports used in different seminorm
presentations.

\proofstep{Approximation in finitely many types}
Let $\sigma$ be a finite direct sum of unitary
representations of $K$ containing the types of
a given finite sum of matrix entries, including
the trivial representation. Write $d$ for its
dimension. Normalize the nonnegative central
functions
\begin{equation}\label{eq:latkc}
   D_j(x,k)=b_j(x)c_j
          \left(\frac{1+\Re\Tr\sigma(k)/d}{2}\right)^j
\end{equation}
to have integral one, where $b_j$ are nonnegative
smooth functions of integral one supported in
$[-1/j,1/j]$. The angular powers have finite
type by decomposing tensor products of unitary
representations into irreducibles, repeatedly
taking invariant orthogonal complements. The
quantity raised to the $j$th power lies in
$[0,1]$, with equality to one precisely on
$\ker\sigma$ by unitarity. Thus the normalized
angular measures concentrate on every neighbourhood
of that kernel. Indeed the maximum outside such
a neighbourhood is strictly less than the
minimum on a smaller neighbourhood of positive
Haar measure. Every continuous compactly
supported sum of entries of the indicated types
with continuous position coefficients is
unchanged by translation by $\ker\sigma$. Hence
convolution by $D_j$ or $D_j^*$ converges
uniformly to that sum, by uniform continuity
and the concentration just proved.

For $A\in\mathcal D$ take the types occurring
in $A$, and let $B_j=P_j*D_j$ with $P_j$
normalized central bumps in $\mathcal P_c$ with
supports shrinking to the identity. Then
$B_j\in\mathcal D$ and $B_j^**A\to A$ uniformly
with common compact support. Since $|a_\lambda(B_j)|
\le1$, we have proved
\[
       Q(B_j^**A)=\mathcal S(B_j^**A)\le\mathcal S(A).
\]
Lower semicontinuity and \eqref{eq:latbessel}
prove \eqref{eq:latsharp}.
\end{proof}

\subsection{Summability and the identity away from zero}
\label{c18:summability}

\sectionopening{In this subsection, we prove the
summability in Theorem~\ref{thm:latcentral}
(Lemma~\ref{c18:lem-summable}), polarize
\eqref{eq:latsharp} (Lemma~\ref{c18:lem-polar}) and
deduce \eqref{eq:latformula}.}

\begin{lemma}\label{c18:lem-summable}
Let $S(x,k)=e^{x/2}\mathbf1_{(0,1)}(x)$. Then
$S\in\mathcal P$, and
$\sum_t m_{\chi,t}/(1+t^2)<\infty$ for every $\chi$.
\end{lemma}
\begin{proof}
\proofstep{The function $S$}
For $\chi=\mathbf1$ the summability is
\eqref{eq:latzetasum}. Take
central $C_j\in\mathcal P_c$ of mass one with
identity supports shrinking to the identity.
Only the trivial type contributes to
\eqref{eq:latsharp} for $C_j*S$, and
\[
       a_{(\mathbf1,t)}(S)=
               \frac{e^{1/2+it}-1}{1/2+it},
       \qquad |a_{(\mathbf1,t)}(S)|^2\asymp(1+t^2)^{-1}.
\]
The upper bound and \eqref{eq:latzetasum} give a
uniform bound for $Q(C_j*S)$, since
$|a_{(\mathbf1,t)}(C_j)|\le1$. These functions
converge to $S$ in $L^1$ with a common compact
support and uniform bound. As $S$ is lower
semicontinuous it belongs to $\mathcal P$.

\proofstep{Summability for $\chi\ne\mathbf1$}
Fix $\chi\ne\mathbf1$ and choose
$0<\epsilon<1/d_\chi$. Put
\[
       H(x,k)=e^{x/2}\mathbf1_{(-1,2)}(x)
                           (1+\epsilon\Re\chi(k)).
\]
By \eqref{eq:latsmooth}, $C_j*H\in\mathcal P_c$.
On $0<x<1$ for all large $j$ this convolution
is $e^{x/2}D_j(k)$, with $D_j$ converging
uniformly to $1+\epsilon\Re\chi$ by uniform
continuity of the character and the shrinking
supports. Thus one can fix $j$ so that
$\int_K D_j\chi\ne0$, since
$\int_K\Re\chi\,\chi=(1+\mathbf1_{\chi=\bar\chi})/2$.
Taking the minimum with a large multiple of
$S$ gives $S D_j\in\mathcal P$. Convolve it
with $C_l$ and use \eqref{eq:latsmooth} and
\eqref{eq:latbessel}. On each finite set of
frequencies let $l\to\infty$. We obtain
\[
     \sum_t m_{\chi,t}
      \left|\frac1{d_\chi}\int_K D_j\chi\right|^2
             |a_{(\mathbf1,t)}(S)|^2
                   \le 2Q(S D_j).
\]
The lower bound for the last coefficient gives
$\sum_t m_{\chi,t}/(1+t^2)<\infty$.
\end{proof}

\begin{lemma}\label{c18:lem-polar}
For $A,B\in\mathcal D$ with separated projected
supports,
\begin{equation}\label{eq:latpolar}
          W(A^**B)=\sum_\lambda
                       m_\lambda\overline{a_\lambda(A)}
                                            a_\lambda(B),
\end{equation}
the sum being absolutely convergent and real. The
identity extends by sesquilinearity to complex linear
combinations on each side as long as each pair
of generating functions is separated.
\end{lemma}
\begin{proof}
Subtract \eqref{eq:latsharp} for $A$ and $B$ from
\eqref{eq:latsharp} for $A+B$, and use
\eqref{eq:latenergycross}. The sum converges
absolutely by Cauchy--Schwarz and is real by
conjugate pairing.
\end{proof}

\emph{Proof of \eqref{eq:latformula}.} Let $f$ be as in Theorem~\ref{thm:latcentral},
and let $\phi_j$ be smooth nonnegative functions
of integral one supported in shrinking intervals
about zero in $\R$. In \eqref{eq:latpolar} take
\[
           A=C_j*(\phi_j e_\chi),\qquad
           B=C_j*(f e_\chi).
\]
Indeed real and imaginary parts of each kernel
are differences of nonnegative finite type
kernels with the same allowed projected supports,
by adding sufficiently large compactly supported
functions of $x$ on those supports. For large
$j$ the convolved supports are still separated.
As $j\to\infty$, $A^**B\to f e_\chi$ uniformly
with common compact support away from $x=0$,
by uniform continuity and $e_\chi^**e_\chi=e_\chi$
on $K$. In the series only type $\chi$ occurs
and its coefficient product tends to $\widehat f(t)$.
It is bounded by $|\widehat f(t)|\ll(1+t^2)^{-1}$
by two integrations by parts and the normalization
of $C_j,\phi_j$. Passing to the limit proves
\eqref{eq:latformula}.

\subsection{Recovering the whole scalar measure}
\label{c18:scalarmeasure}

\sectionopening{In this subsection, we prove
\eqref{eq:latmarginal} by a contour argument, which
records the normalizations and all the data on zeros
used, and complete the proof of
Theorem~\ref{thm:latcentral}.}

\begin{lemma}\label{c18:lem-theta}
Put $\Lambda(s)=\Gamma_\R(s)\zeta(s)$. Then
\begin{equation}\label{eq:lattheta}
  \Lambda(s)=\frac1{s-1}-\frac1s+
    \frac12\int_1^\infty
      (\Theta(u)-1)(u^{s/2}+u^{(1-s)/2})\,\frac{du}{u},
  \qquad
  \Theta(u)=\sum_{n\in\Z}e^{-\pi u n^2},
\end{equation}
and $\Lambda(s)=\Lambda(1-s)$. Under the hypotheses of
Subsection~\ref{c18:setting}, every zero of $\Lambda$ lies on $\Re s=1/2$.
\end{lemma}
\begin{proof}
The periodization of $e^{-\pi u x^2}$
has Fourier coefficients $u^{-1/2}e^{-\pi n^2/u}$
by the Gaussian integral. Its absolutely
convergent Fourier series recovers the function.
For uniqueness, convolve the difference with
$l^{-1}|\sum_{j=0}^{l-1}e^{2\pi ijx}|^2$ on the
unit circle. Each convolution is zero and they
converge uniformly to the difference, by positivity,
mass one and uniform decay off any neighbourhood
of zero. Evaluating at zero gives
$\Theta(u)=u^{-1/2}\Theta(1/u)$.
Integrate $(\Theta(u)-1)u^{s/2}$ against
$du/(2u)$ for $0<u<\infty$, first with $\Re s>1$.
Termwise integration gives $\Lambda$, and the
substitution $u\mapsto1/u$ below one gives
\eqref{eq:lattheta}. The displayed integral is
entire by exponential decay. This proves reflection
$\Lambda(s)=\Lambda(1-s)$ with only simple poles
at $0,1$. Applying Proposition~\ref{c18:prop-zeta}
and using \cite[(5.8.2)]{DLMF} for the gamma factor
excludes zeros in $\Re s>1/2$. Reflection excludes
them in $\Re s<1/2$.
\end{proof}

\begin{lemma}\label{c18:lem-height}
For each sufficiently large integer $l$ there is
$T_l\in[l,l+1/4]$ such that
\[
   \left|\frac{\Lambda'}{\Lambda}(\sigma\pm iT_l)\right|
                   \ll (\log l)^2
                          \qquad (-1\le\sigma\le2).
\]
\end{lemma}
\begin{proof}
By reflection and conjugation it suffices to
take the positive height and $1/2\le\sigma\le2$.
In the disk used in the proof of
\eqref{eq:latzetasum} divide $(s-1)\zeta(s)$
by the same factors for the zeros in the smaller
disk of radius $11/6$, and denote the quotient
by $D_0$. It is nonzero in the smaller disk,
bounded above in modulus by $O(l^2)$ on the
larger one and bounded below at the centre by
a positive constant. Thus $D_0'/D_0=O(\log l)$
in the disk of radius $8/5$. To see this, the
real part of a holomorphic logarithm of $D_0$
on the circle of radius $7/4$ has positive part
$O(\log l)$ and mean bounded below by its value
at the centre. Its absolute integral is therefore
$O(\log l)$. The positive Fourier coefficients
of this real part are half the corresponding
Taylor coefficients of the logarithm times the
powers of $7/4$. Summing the differentiated
series at radius $8/5$ gives the bound.
Delete intervals of radius $c/\log l$ around
the ordinates of the $O(\log l)$ removed zeros
for a sufficiently small absolute $c>0$. Choose
$T_l$ in the remainder of $[l,l+1/4]$. The
required segment lies inside radius $8/5$,
and each removed factor contributes $O(\log l)$
to the logarithmic derivative. Finally
$\Gamma_\R'/\Gamma_\R(s)=O(\log l)$ there.
Indeed subtract its value at $s=2$ and integrate
\eqref{eq:trigamma} to get the sum of
$1/(2+2n)-1/(s+2n)$ for $n\ge0$, bounding the
terms up to $2l$ by $O((1+n)^{-1})$ and the
rest by $O(l/n^2)$.
\end{proof}

\emph{Proof of \eqref{eq:latmarginal}.} Take $f$ smooth of compact support in $(0,\infty)$
and $B(s)=\int f(x)e^{(s-1/2)x}\,dx$. It decreases
faster than any inverse power of $|\Im s|$ in
each fixed strip by integration by parts. Thus
the difference of the integrals of
$B(s)\Lambda'(s)/\Lambda(s)$ against $ds/(2\pi i)$
on the upward lines $2$ and $-1$ is
\[
          \sum_t m_{\mathbf1,t}B(1/2+it)-B(0)-B(1).
\]
This follows by the residue theorem at heights
$\pm T_l$ of Lemma~\ref{c18:lem-height} and
\eqref{eq:latzeta}--\eqref{eq:latzetasum}.
On the line $2$ the logarithmic derivative is
\[
    b+I_1'(s)-\sum_{p,j\ge1}(\log p)p^{-js}
\]
for a constant $b$, by \eqref{eq:trigamma} and
the Euler product. Fourier inversion shows that
the integral on this line equals
\[
     -\int_0^\infty f(x)e^{-x/2}
                     \left(\frac{dx}{1-e^{-2x}}+d\mu(x)\right).
\]
Indeed the integral of $B(s)e^{-sy}$ is
$f(y)e^{-y/2}$, zero at $y=0$. In $I_1'$ use
the combined numerator $e^{-x}-e^{-sx}$ near
zero before interchanging integrals, bounded
by $O((1+|s|)x)$ there. On the line $-1$ use
reflection to get minus the line-$2$ integral
with $B(1-s)$ in place of $B(s)$. This gives
zero since the corresponding test is $f(-x)$.
Comparing the result with \eqref{eq:latformula}
for the trivial character yields \eqref{eq:latmarginal}
by uniqueness of locally finite measures on the
open half-line. This completes the proof of
Theorem~\ref{thm:latcentral}.

\subsection{Primitivity and uniqueness of the coefficients}
\label{c18:primitive}

\sectionopening{In this subsection, we deduce from
Theorem~\ref{thm:latcentral} that the periodic orbits
in \eqref{eq:latperiod} are primitive and that
$j_\lambda=m_\lambda$.}

\begin{lemma}\label{c18:lem-prim}
\begin{enumerate}
\item $k_p=1$ for every prime $p$ for which
\eqref{eq:latperiod} holds.
\item The limits in \eqref{eq:latj} are ordinary
limits, and $j_\lambda=m_\lambda$.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Part 1}
If $k_p>1$, take $j=n k_p+1$ with $n$
large. There must be an atom of positive mass at
$(n+1/k_p)\log p$, impossible by unique
factorization and the continuity of the integral
part. No primitivity assumption was used.

\proofstep{Part 2}
Fix $\lambda=(\chi,t)$ and take a central bump
$C$ with $a_\lambda(C)\ne0$, smoothed further by
a small positive average of translations in $x$
with a smooth density, which preserves nonvanishing
for sufficiently small supports. Apply
\eqref{eq:latformula} to $C^**C*h_{R,\lambda}$,
which has just the type $e_\chi$, smooth dependence
on $x$ and support away from $x=0$ for large $R$.
The spectral side is
\[
      \sum_u m_{\chi,u}|a_{(\chi,u)}(C)|^2
                                 \widehat w_R(u-t).
\]
By \eqref{eq:latbessel} and dominated convergence
this tends to $m_\lambda|a_\lambda(C)|^2$.
Its ultrafilter limit was $j_\lambda|a_\lambda(C)|^2$.
Repeating the insertion of $C^**C$ used in
\eqref{eq:latj} now gives ordinary convergence
for arbitrary $A,B$ there.
\end{proof}

\subsection{Derivatives of products attached to characters}
\label{c18:derivatives}

\sectionopening{In this subsection, we extend
\eqref{eq:latformula} to tests vanishing at zero,
bound the local number of masses
(Lemma~\ref{c18:lem-unitmass}), and continue the
logarithmic derivatives $G_\rho$
(Proposition~\ref{prop:latlogaux}) used in
Sections~\ref{sec:latintegral}--\ref{sec:latindexone}.}

\begin{lemma}\label{c18:lem-unitmass}
\begin{enumerate}
\item Formula \eqref{eq:latformula} holds for every
smooth compactly supported $f$ with $f(0)=0$, with
support on either side of zero, and for every
continuous compactly supported $f$ with $f(0)=0$
that is smooth on each closed side with bounded
one-sided derivatives of the first two orders.
\item For every $\chi$ and $y\in\R$,
\begin{equation}\label{eq:latunitmass}
           \sum_{|t-y|\le1}m_{\chi,t}
                           \ll_\chi\log(2+|y|).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{The negative side}
Write $\pi(x,k)=x$ and $W_0=\pi_*W$ on the punctured line.
By \eqref{eq:latformula} for the trivial character and
$m_{\mathbf1,t}=m_{\mathbf1,-t}$, $W_0$ is even.
For $0<x<\log 2$ there are no prime-power atoms, so
\eqref{eq:latmarginal} gives $|W_0|\ll dx/x$ there.
Since $\kappa\ge0$, \eqref{eq:latenergycross} gives on both sides of zero
\[
 \pi_*|W|\le 2\cosh(x/2)\,dx+\pi_*(e^{-x/2}\kappa)
           =4\cosh(x/2)\,dx-W_0 .
\]
Thus $\pi_*|W|\ll dx/|x|$ near zero. For each $f$ in part~1,
$f(x)=O(|x|)$ and $e_\chi$ is bounded, so the integral of
$f e_\chi$ over $0<|x|<2\epsilon$ is $O_{f,\chi}(\epsilon)$.

\proofstep{Part 1}
Multiply $f$ by a smooth cutoff zero
on $|x|\le\epsilon$ and one for $|x|\ge2\epsilon$,
obtained by rescaling a fixed cutoff. The second
derivatives of these products have uniformly
bounded $L^1$ norms since $f(x)=O(|x|)$.
Two integrations by parts and the summability in
Theorem~\ref{thm:latcentral} justify the limit on
the spectral side. The same argument applies to
continuous compactly supported $f$ with $f(0)=0$,
smooth on each closed side with bounded one-sided
derivatives of the first two orders.

\proofstep{Part 2}
Choose a compactly supported smooth $\phi$ on
$\R$ with $\widehat\phi\ge0$ everywhere and
$\widehat\phi\ge1$ on $[-1,1]$, by convolving
a suitably normalized small bump with its
involuted conjugate. Apply the extended formula
to $\phi(x)(e^{-iyx}-1)$. The integral is
$O_\chi(\log(2+|y|))$ since near zero
$|e^{-iyx}-1|\le\min(2,|yx|)$. Adding the
constant $\sum_t m_{\chi,t}\widehat\phi(t)$
back to the spectral sum gives
\eqref{eq:latunitmass} by positivity.
\end{proof}

Let $\rho(x,k)$ be a finite integral linear
combination of characters $e^{i\beta x}\chi(k)$,
$\beta\in\R$. This includes every trace of a
finite-dimensional continuous unitary representation
of $Z$. Diagonalize the central $\R$ and decompose
the compact action on the resulting spaces into
irreducibles using invariant orthogonal complements.
Write the pushforward of $\rho\,d\kappa$ on $x>0$
as
\begin{equation}\label{eq:latcharmeas}
       \frac{g_\rho(x)}{1-e^{-2x}}\,dx+
       \sum_{p,j\ge1} M_\rho(p,j)(\log p)\delta_{j\log p}.
\end{equation}
This is possible by \eqref{eq:latmarginal}, with
all entries and $g_\rho$ bounded in modulus by
$\|\rho\|_\infty$. Indeed the total variation on
every set is at most $\|\rho\|_\infty$ times its
$\nu$-measure. Away from the atoms the density
can equivalently be obtained on each compact
subinterval by differentiating the absolutely
continuous cumulative integral of this part.
Put
\begin{equation}\label{eq:latlogaux}
      G_\rho(s)=I'_{g_\rho}(s)-
          \sum_{p,j\ge1}M_\rho(p,j)(\log p)p^{-js}
                                      \quad(\Re s>1).
\end{equation}

\begin{proposition}\label{prop:latlogaux}
$G_\rho$ continues meromorphically to the plane.
All poles are simple with real residues. Off the
lines $\Re s=0,1$ they lie on $\Re s=1/2$, with
$O_\rho(\log(2+|y|))$ poles at heights $[y,y+1]$.
On the central line the real part of $G_\rho$
is constant at regular points.
\end{proposition}
\begin{proof}
\proofstep{The second derivative}
By linearity take $\rho=e^{i\beta x}\chi(k)$
and put $u=s-i\beta$, $a=\mathbf1_{\chi=\mathbf1}$.
Then
\begin{equation}\label{eq:latlogsecond}
 G_\rho'(s)=\frac{a}{(u-1)^2}+\frac{a}{u^2}
         -\frac1{d_\chi}\sum_t
                     \frac{m_{\bar\chi,t}}{(u-1/2-it)^2}.
\end{equation}
In fact use \eqref{eq:latformula} with
$e_{\bar\chi}/d_\chi=\chi$ and the test
$x e^{-(u-1/2)x}\mathbf1_{x>0}$ for $\Re s>1$.
The cutoff at zero is justified as above and the
one at infinity by exponential decay, absolute
convergence on \eqref{eq:latmarginal} and a uniform
$L^1$ bound for the first two derivatives away
from zero. The two Haar terms give the first
two terms on the right. The $\kappa$ term equals
$-G_\rho'(s)$ by \eqref{eq:integral}.
The spectral terms are as displayed by direct
integration.

\proofstep{Continuation}
The series is normally convergent away from its
indicated poles. It has a meromorphic primitive,
since one can integrate each double pole and
subtract the value of that primitive at a fixed
regular base point, giving normal convergence on
compact sets away from the poles by the same
summability. Fixing the constant gives $G_\rho$.
\proofstep{Poles and the central line}
The residues are real. The local count follows
from \eqref{eq:latunitmass} and the mass lower
bound. On the central line $G_\rho'$ is real
where regular since the two scalar terms are
conjugate and each remaining denominator is
real. Thus $\Re G_\rho$ is constant between
poles. A simple pole with real residue contributes
a purely imaginary principal part on the line,
so the constant is the same across each pole.
\end{proof}

The proof does not exponentiate a primitive of
$G_\rho$; that would need integer residues for a
single-valued meromorphic continuation.

\section{Conductors, entire completions and integral multiplicities}\label{sec:latintegral}

\sectionopening{In this section, we continue Section~\ref{sec:latenergy}, with its
notation and the assumptions of Theorem~\ref{thm:latcentral}. Under the
lattice inequality \eqref{eq:latlattice} we prove the conductor formula of
Proposition~\ref{prop:latcontact} and Corollary~\ref{cor:latcontact}; we show
that $\mathcal L_\rho$ has single-valued meromorphic continuation exactly when
the residues $b_\rho(v)$ are integers (Proposition~\ref{prop:latentire}); and
we characterize integrality of the multiplicities by the determinant
inequalities of Theorem~\ref{thm:latquantization}, which
Sections~\ref{sec:latrankdet} and~\ref{sec:latlocalrules} reduce to rank
calculations.}

\subsection{A conductor formula from the lattice inequality}
\label{sec:latcontact}

\sectionopening{In this subsection, we supply the
analytic part of the maximum principle of
Lemma~\ref{lem:maximum} for the energy of
Section~\ref{sec:latenergy} under the lattice
inequality \eqref{eq:latlattice}: the strong
maximum principle of
Lemma~\ref{lem:latstrongmaximum}, the conductor
formula of Proposition~\ref{prop:latcontact} and
its consequence for induced characters,
Corollary~\ref{cor:latcontact}.
Subsection~\ref{c19:entire} treats the
meromorphic continuation assumed there.}

We strengthen one hypothesis. For compactly
supported real functions put
\[
       M_\pm(A)=\int_Z e^{\pm x/2}A(z)\,dz,\qquad
       q(A)=Q(A)-M_+(A)M_-(A)
                      \quad(A\in\mathcal P).
\]
For two nonnegative smooth compactly supported
central functions $A,B$ of finite type assume
that the maximum and minimum belong to the cone
and that
\begin{equation}\label{eq:latlattice}
         q(A\vee B)+q(A\wedge B)\le q(A)+q(B).
\end{equation}
Smoothness here concerns the real variable. The
two functions on the left need not be of finite
type. This is the normalization of
\eqref{eq:lattice} under $A_0=e^{-x/2}A$,
since multiplication by the same positive
function preserves minima and maxima and
$m(A_0)m'(A_0)=M_-(A)M_+(A)$.

\begin{lemma}\label{c19:lem-sharp}
Let $A$ be a nonnegative smooth compactly
supported central function of finite type. Then
$Q(A)$ is defined and \eqref{eq:latsharp} holds:
\[
          Q(A)=S(A),\qquad
          S(A)=\tfrac12\sum_\lambda m_\lambda
                                |a_\lambda(A)|^2<\infty .
\]
\end{lemma}
\begin{proof}
Let $C_j$ be normalized central members of
$\mathcal P_c$ with supports shrinking to the
identity. Then $C_j*A\in\mathcal P_c$ by
\eqref{eq:latsmooth}, and by \eqref{eq:latsharp}
and $|a_\lambda(C_j)|\le1$,
\[
          Q(C_j*A)\le S(A)<\infty,
\]
the sum being finite by rapid decay and the
summability in Theorem~\ref{thm:latcentral}.
As $C_j*A\to A$ uniformly with common compact
support, lower semicontinuity gives membership
and $Q(A)\le S(A)$; \eqref{eq:latbessel} gives
equality.
\end{proof}

For any real smooth compactly supported central
function $F$ of finite type set
\begin{align*}
 H_F(x,k)={}&M_-(F)e^{x/2}+M_+(F)e^{-x/2}\\
  &-\Re\sum_{\lambda=(\chi,t)}
       m_\lambda\overline{a_\lambda(F)}
                            \chi(k)e^{itx}/d_\chi .
\end{align*}
The series converges absolutely and uniformly
by the same summability, so $H_F$ is continuous.

\begin{lemma}\label{lem:latstrongmaximum}
Under \eqref{eq:latlattice}, if $A$ is one of
the nonnegative tests and $A(0,1)=0$, then
$H_A(0,1)\ge0$.
\end{lemma}
\begin{proof}
\proofstep{A variational inequality}
For any nonnegative test $B$ and $\delta>0$,
write $F=A-\delta B$ and $D=(\delta B-A)_+$.
Thus $A\vee\delta B=A+D$ and
$A\wedge\delta B=\delta B-D$. By \eqref{eq:latbessel}
the spectral sums $S$ for both functions are
finite. Subtraction of $A$ in the space of
square summable coefficients with weights
$m_\lambda$ gives $S(D)<\infty$ as well. Use
the spectral lower bounds on the left of
\eqref{eq:latlattice} and equality on the
right. Expanding the two squares, we get
\begin{equation}\label{eq:latmaximumineq}
        \int_Z H_F D\ge 2S(D)-2M_+(D)M_-(D)
                         \ge-2\delta M_+(B)M_-(D).
\end{equation}
In fact the cross term from the spectral sums
is $\Re\sum m_\lambda\overline{a_\lambda(F)}
a_\lambda(D)$ and the mass cross terms have
the opposite sign. This calculation avoids
assuming that $Q$ extends to a quadratic form
on a vector lattice.

\proofstep{Modification of $A$}
Suppose $H_A(0,1)<0$. Let $T$ be the direct
sum of the irreducible representations of $K$
occurring in $A$ and put $J=\ker T$. Add to
$A$ a small positive multiple of
\[
        \eta(x)\big(\dim T-\Re\Tr T(k)\big)
\]
with $\eta$ a smooth compactly supported
nonnegative function equal to one near zero.
The new $A$ still vanishes at $(0,1)$ and
$H_A(0,1)$ is still negative by linearity.
Moreover $H_A(0,k)=H_A(0,1)$ on $J$, since
all types now involved are trivial there.
Choose $c,a>0$ and an open set $V$ containing
$J$ with $H_A<-2c$ on $[-a,a]\times V$,
using compactness. By shrinking $a$, on
$[-a,a]\times(K\setminus V)$ the modified
$A$ is bounded below by a positive constant
if this set is nonempty. Indeed the trace
of a unitary matrix has real part equal to
its size only for the identity.

\proofstep{Contradiction}
Choose $B$ depending only on $x$, supported
in $(-a,a)$ and positive at zero. For small
$\delta$, wherever $D>0$ we have $H_F<-c$,
since $H_B$ is bounded on $[-a,a]\times K$.
Continuity and positivity near $(0,1)$ give
$\int D>0$. As $M_-(D)\le e^{a/2}\int D$,
\eqref{eq:latmaximumineq} is impossible for
small $\delta$.
\end{proof}

Extend \eqref{eq:latcharmeas} and
\eqref{eq:latlogaux} by real linearity to
finite real combinations $\rho$ of characters.
Write $C_\rho$ for the common real part of
$G_\rho$ at regular points of the central line,
as in Proposition~\ref{prop:latlogaux}.
This $G_\rho$ includes the Euler logarithmic
derivative and omits a constant, whereas $G_h$
in \eqref{eq:agamma} is an archimedean logarithm
including a linear term.

\begin{proposition}\label{prop:latcontact}
Assume \eqref{eq:latlattice}. If $\rho\ge0$
and $\rho(0,1)=0$, then $\rho\,d\kappa$ has
finite mass on $0<x<1$. There is a number
$\alpha_\rho\ge0$ such that for all $y>0$
\begin{equation}\label{eq:latcontact}
       -C_\rho+\Re I'_{g_\rho}(y)=
          -\alpha_\rho/2
          -\int_0^\infty
             \frac{e^{-yx}g_\rho(x)}{1-e^{-2x}}\,dx .
\end{equation}
Moreover $\alpha_\rho$ is additive on these
nonnegative combinations.
\end{proposition}
\begin{proof}
\proofstep{The functional $\mathcal T$}
For smooth real compactly supported $f$ on
$\R$ let $\mathcal T(f)=H_{f\rho}(0,1)$.
By Lemma~\ref{lem:latstrongmaximum},
$\mathcal T(f)\ge0$ for $f\ge0$. If
$0\notin\operatorname{supp}f$ then
\begin{equation}\label{eq:latcontactoff}
            \mathcal T(f)=
                 \int_Z f(x)\rho(z)e^{-x/2}\,d\kappa(z).
\end{equation}
Indeed for a single complex summand
$f(x)e^{i\beta x}\chi(k)$ the sum
$\sum_\lambda m_\lambda a_\lambda$ evaluated
on this function equals its integral against
$W$, by \eqref{eq:latformula} with
$e_{\bar\chi}=d_\chi\chi$. Summing and taking
real parts for $f\rho$, the Haar terms cancel.
For these tests integration against the measure
on the right of \eqref{eq:latcontactoff} is
unchanged by $x\mapsto-x$. Indeed, inversion
in \eqref{eq:latformula} replaces $(\chi,t)$ by
$(\bar\chi,-t)$ with the same mass. The Haar
term is invariant and $\rho(z^{-1})=\overline{\rho(z)}=\rho(z)$.

\proofstep{The mass at zero}
Choose a smooth compactly supported cutoff
$\phi\ge0$ equal to one on $[-1,1]$. Multiply
it by smooth functions in $[0,1]$ which vanish
near zero and increase to one off zero. The
values of $\mathcal T$ on these products are
bounded by $\mathcal T(\phi)$. By monotone
convergence the positive measure on the right
of \eqref{eq:latcontactoff} has finite mass on
$0<|x|<1$, and
\[
  \alpha_\rho:=\mathcal T(\phi)
     -\int_Z\phi(x)\rho(z)e^{-x/2}\,d\kappa(z)\ge0 .
\] For arbitrary $f$ subtract
$f(0)\phi$ and apply the same cutoffs to the
difference. The error tends to zero uniformly,
hence also under $\mathcal T$, by bounding
its absolute value by the uniform norm times
a fixed nonnegative test equal to one on the
common compact support. This proves
\begin{equation}\label{eq:latcontactall}
          \mathcal T(f)=\alpha_\rho f(0)
             +\int_Z f(x)\rho(z)e^{-x/2}\,d\kappa(z).
\end{equation}
It also proves additivity.

\proofstep{Exponential tests}
Take $y>1$, $a=y-1/2$ and $f=e^{-a|x|}$.
Formula \eqref{eq:latcontactall} still holds
with the defining expression $H_{f\rho}(0,1)$
on the left. Indeed cut $f$ off smoothly at
$|x|\asymp R$ and convolve it with smooth
nonnegative probability densities supported
on $[-1/R,1/R]$. These tests converge pointwise
and are bounded by a constant times $e^{-a|x|}$.
For the mass terms use $a>1/2$. For the integral
on the right use the finiteness near zero,
the inversion assertion and \eqref{eq:latmarginal}
at infinity. The Fourier transforms of the tests
are bounded by $O_a((1+t^2)^{-1})$, since the
first derivative before smoothing has uniformly
bounded variation, with a jump of size $2a$ at
zero. Equivalently, integrate twice by parts
on each half-line and include this jump.
Thus the spectral sums converge to the required
ones by dominated convergence, also after each
of the finitely many frequency shifts.

\proofstep{Evaluation of $\mathcal T(f)$}
Write $\rho=\sum_{\chi,\beta} c_{\chi,\beta}
 e^{i\beta x}\chi(k)$. Direct integration gives
\begin{align*}
 \tfrac12\mathcal T(f)
 =\Re\sum_{\chi,\beta} c_{\chi,\beta}
  \bigg\{&\mathbf1_{\chi=\mathbf1}
          \left(\frac1{y-1-i\beta}+\frac1{y-i\beta}\right)\\
    &-\frac1{d_\chi}\sum_t m_{\bar\chi,t}
                 \frac{a}{a^2+(t+\beta)^2}\bigg\}
     = C_\rho-\Re G_\rho(y).
\end{align*}
For the last equality integrate
\eqref{eq:latlogsecond} from a point on the
central line regular for all summands. Each
primitive spectral fraction at that point has
zero real part, as does the sum of the two
scalar fractions. Subtracting base values makes
the complex series normally convergent.

On the other hand \eqref{eq:latcontactall}
and inversion give
\[
 \tfrac12\mathcal T(f)=
        \tfrac12\alpha_\rho+
        \int_0^\infty \frac{e^{-yx}g_\rho(x)}{1-e^{-2x}}\,dx
         +\sum_{p,j\ge1}M_\rho(p,j)(\log p)p^{-jy}.
\]
All data here are real and nonnegative. Substitute
\eqref{eq:latlogaux} and cancel the prime sums.
This proves \eqref{eq:latcontact} for $y>1$.
Both sides have the same derivative for $y>0$
by \eqref{eq:integral}, using boundedness at
infinity and the local integrability just proved.
\end{proof}

\begin{corollary}\label{cor:latcontact}
Let $S$ be an open subgroup of finite index
in $Z$, with a continuous homomorphism
$\iota:S\to\mathcal G$. For the data of
\eqref{eq:agamma}--\eqref{eq:alog} and a finite
list $h_i$ of unitary characters of $\mathcal G$,
put
\[
           \rho_h=\operatorname{Ind}_S^Z(h\circ\iota).
\]
For each $h=h_i\bar h_j$ suppose the coefficients
of \eqref{eq:latcharmeas} are
\begin{equation}\label{eq:latcontactmatch}
        M_{\rho_h}(p,j')=m_h(j'\log p)
               \quad(p\text{ prime},\ j'\ge1),\qquad
        g_{\rho_h}=m_h\quad\text{a.e.}
\end{equation}
Use the same energy for the entire list and
assume \eqref{eq:latlattice}. Suppose
$e^{G_h}L_h$ has meromorphic continuation with
the reflected equation. Then \eqref{eq:neg}
holds on the list with $C=0$. More precisely,
for real $c_i$ with $U=\sum_i c_i h_i$ vanishing
at the identity and $\rho=\rho_{|U|^2}$ we have
\begin{equation}\label{eq:latcondexact}
 [U,U]_y=\tfrac12\alpha_\rho+
    \int_0^\infty \frac{e^{-yx}}{1-e^{-2x}}
                  \int_{\mathcal G}|U|^2\,d\mu_x\,dx
                      \qquad(y\ge4).
\end{equation}
\end{corollary}
\begin{proof}
In the finite coset model of induction the
trace is a sum over the cosets $aS$ fixed by
$z$, with summands $h(\iota(a^{-1}za))$. Indeed
the induced space is a direct sum of copies of
the original space indexed by these cosets, and
$z$ permutes the summands with precisely the
indicated action on fixed summands. Hence
$\rho=\sum_{i,j}c_ic_j\rho_{h_i\bar h_j}$
is nonnegative and vanishes at the identity.
By \eqref{eq:latcontactmatch} the logarithmic
derivative of $e^{G_h}L_h$ is
$r_h+G_{\rho_h}$ on $\Re s>1$, hence by continuation
wherever regular. The reflected equation makes
its real part zero on the central line at points
where the product is finite and nonzero, by
logarithmic differentiation. Therefore
$r_h=-C_{\rho_h}$. The finite sum
$\sum c_ic_j K_y(h_i\bar h_j)$ is exactly the
left side of \eqref{eq:latcontact}, proving
the assertion.
\end{proof}

This deduction of the sign uses no integrality
of separate spectral masses. The construction
has to realize the products together, and
\eqref{eq:latcontactmatch} includes the exceptional
prime powers. The meromorphic continuation and
the reflected equation of $e^{G_h}L_h$ are
hypotheses of Corollary~\ref{cor:latcontact};
Subsection~\ref{c19:entire} identifies what is
needed to construct them from the energy.

\subsection{When the energy yields an entire completion}
\label{c19:entire}

\sectionopening{In this subsection, we show that
for an actual unitary character $\rho$ the
function $\mathcal L_\rho$ has single-valued
meromorphic continuation if and only if
$b_\rho(v)\in\Z$ for all $v$
(Proposition~\ref{prop:latentire}), and we relate
this to the hypotheses preceding
Theorem~\ref{thm:structural} and to
Corollary~\ref{cor:latcontact}.
Subsection~\ref{sec:latmatrix} characterizes the
divisibility involved.}

Let $\rho=\sum c_{\chi,\beta} e^{i\beta x}\chi(k)$
be an actual unitary character, so that all
$c_{\chi,\beta}$ are nonnegative integers. Put
\[
 p_\rho(s)=\prod_\beta
         ((s-i\beta)(s-1-i\beta))^{c_{\mathbf1,\beta}},
 \qquad
 b_\rho(v)=\sum_{\chi,\beta}\frac{c_{\chi,\beta}}{d_\chi}
                         m_{\bar\chi,v-\beta}.
\]
With the notation of \eqref{eq:latcharmeas} define
on $\Re s>1$
\begin{equation}\label{eq:latentire}
   \mathcal L_\rho(s)=p_\rho(s)
     \exp\left(-C_\rho s+I_{g_\rho}(s)+
                    \sum_{p,j\ge1}\frac{M_\rho(p,j)}{j}p^{-js}
                    \right).
\end{equation}

\begin{proposition}\label{prop:latentire}
In the setting of Theorem~\ref{thm:latcentral},
$\mathcal L_\rho$ has single-valued meromorphic
continuation to the plane if and only if
$b_\rho(v)\in\Z$ for every $v$. In that case
it is entire of order at most one, has zeros
precisely of orders $b_\rho(v)$ at $1/2+iv$,
and satisfies the reflected functional equation
with a constant of modulus one.
\end{proposition}
\begin{proof}
\proofstep{Necessity}
On $\Re s>1$ the logarithmic derivative equals
$p_\rho'/p_\rho-C_\rho+G_\rho$. By
\eqref{eq:latlogsecond} the scalar poles cancel,
leaving just the residues $b_\rho(v)$ on the
central line. Meromorphic continuation would
give integral residues by the local factorization
at a zero or pole.

\proofstep{A canonical product}
Conversely assume $b_\rho(v)\in\Z$ for all $v$.
Write $w_v=1/2+iv$ and form
\[
  J(s)=\prod_{b_\rho(v)>0}
  \left\{\left(1-\frac{s-2}{w_v-2}\right)
                    \exp\left(\frac{s-2}{w_v-2}\right)
  \right\}^{b_\rho(v)} .
\]
The product converges on compact sets and has
precisely the prescribed zeros, since
$\log(1-z)+z=O(|z|^2)$ on $|z|\le1/2$ and
$\sum b_\rho(v)/(1+v^2)<\infty$. Its growth
on $|s-2|\le R$, $R\ge2$, satisfies
\[
            \log^+|J(s)|\ll_\rho R\log^2(2R).
\]
In fact \eqref{eq:latunitmass} bounds the
multiplicity on each unit interval by
$O_\rho(\log(2+|v|))$. For $|w_v-2|\le 2R$
bound the logarithm of the modulus of each
factor before raising to its power by
$2R/|w_v-2|$, then sum over unit intervals.
For the remaining $v$ sum $O(R^2/|w_v-2|^2)$,
which contributes $O_\rho(R\log(2R))$.

\proofstep{Identification and functional equation}
By \eqref{eq:latlogsecond} the derivative of
$\mathcal L_\rho'/\mathcal L_\rho$ on the initial
half-plane equals
$-\sum_v b_\rho(v)/(s-w_v)^2$, which is also
the derivative of $J'/J$. Thus
$\mathcal L_\rho=e^{a_0+a_1s}J$ there for constants
$a_0,a_1$, proving the extension and order
bound. Its logarithmic derivative has zero real
part at regular points of the central line since
$p_\rho'/p_\rho$ is purely imaginary there. Thus
it agrees on this line with the logarithmic
derivative of $\overline{\mathcal L_\rho(1-\bar s)}$,
which is its negative conjugate there. The
identity theorem gives equality of logarithmic
derivatives, hence a constant ratio, of modulus
one by evaluation at a regular nonzero central
point.
\end{proof}

For example, suppose \eqref{eq:latcontactmatch}
holds for a character $h$, that $\iota(S)$
is dense in $\mathcal G$ and that
$\ell\circ\iota=x$ on $S$. Then
$c_{\mathbf1,\beta}$ in $\rho_h$ is the
multiplicity of $e^{i\beta\ell}$ in $h$. Indeed
an eigenvector in the induced representation
of character $e^{i\beta x}$ is determined by
its component at the identity coset. This
component must transform under $S$ by that
character. Conversely its translate to the
coset $aS$, multiplied by $e^{-i\beta x(a)}$,
is independent of the representative, giving
the eigenvector. By density and continuity this
component condition is precisely the required
one for $\mathcal G$. Thus if the grouped numbers
$b_{\rho_h}(v)$ are integral, the last of the
three numbered hypotheses preceding
Theorem~\ref{thm:structural} follows for $h$
with $r_h=-C_{\rho_h}$. In particular it is
enough that $m_{\bar\chi,t}$ be an integral
multiple of $d_\chi$ on the types involved.
The lower bound one for a positive mass does
not imply this divisibility.

\subsection{Matrix coefficients and integral multiplicities}
\label{sec:latmatrix}

\sectionopening{In this subsection, we give a
positivity condition equivalent to the
divisibility at the end of
Subsection~\ref{c19:entire}. We extend the energy
formula to matrix tests
(Proposition~\ref{prop:latmatrix}, which uses only
the assumptions of Theorem~\ref{thm:latcentral})
and prove in Theorem~\ref{thm:latquantization}
that $n_\lambda=m_{\chi,t}/d_\chi\in\Z$, with a
parity condition, if and only if the determinant
inequalities $D_{k,0}\ge0$ hold.
Section~\ref{sec:latrankdet} reduces these
inequalities to rank calculations.}

Choose one irreducible unitary representation
$\sigma_\chi$ with trace $\chi$ for each type.
For $\lambda=(\chi,t)$ put
\[
        F_\lambda(A)=\int_Z A(x,k)e^{itx}
                       \sigma_\chi(k)\,dx\,dk,\qquad
        n_\lambda=m_{\chi,t}/d_\chi .
\]
These matrices multiply under convolution and
$F_\lambda(A^*)=F_\lambda(A)^*$. On central
functions they are $a_\lambda(A)$ times the
identity. A matrix test is a finite sum of
matrix entries on $K$ times smooth compactly
supported functions of $x$. The matrix versions
of the orthogonality identities follow by
averaging a map $T$ between two representation
spaces under $T\mapsto \sigma_\chi(k)T
\sigma_\psi(k)^{-1}$. The average intertwines,
hence is zero for distinct types, and is
$\Tr(T)/d_\chi$ times the identity for equal
types by taking traces. Applying this to matrix
units gives
\[
 \int_K \sigma_\chi(k)_{ij}\,
             \overline{\sigma_\psi(k)_{ab}}\,dk
    =\mathbf1_{\chi=\psi}\mathbf1_{i=a}
                          \mathbf1_{j=b}/d_\chi
\]
in the chosen bases. In particular only finitely
many types enter the transforms of a matrix test.

\begin{proposition}\label{prop:latmatrix}
Every nonnegative matrix test belongs to
$\mathcal P_c$ and satisfies
\begin{equation}\label{eq:latmatrix}
            Q(A)=\tfrac12\sum_\lambda n_\lambda
                       \Tr(F_\lambda(A)^*F_\lambda(A)).
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{Conjugation invariance of $W$}
The measure $W$ is conjugation invariant off
$x=0$. Indeed simultaneous right translation
of $A,B$ in \eqref{eq:latenergycross} conjugates
the argument of the correlation $A^**B$ and
preserves the left side. Take a continuous
compactly supported nonnegative $h$ supported
off zero in position, and use $A=C_j$,
$B=C_j*h$ with the normalized shrinking central
bumps from above. These belong to the cone by
\eqref{eq:latsmooth} and have separated positions
for large $j$. Their correlations converge
uniformly to $h$ with supports in a common compact
set away from zero, proving the assertion.
Consequently for every matrix test $D$ supported
away from zero,
\begin{equation}\label{eq:latmatrixoff}
              W(D)=\sum_\lambda n_\lambda
                                       \Tr F_\lambda(D).
\end{equation}
In fact conjugation averaging gives a central
test of finite type whose scalar coefficients
are $\Tr F_\lambda(D)/d_\chi$. Now use
\eqref{eq:latformula}.

\proofstep{The lower bound}
Suppose first that $A$ is a nonnegative matrix
test in $\mathcal P_c$. Write
$d_\lambda(A)=\Tr(F_\lambda(A)^*F_\lambda(A))$.
The sum of $n_\lambda d_\lambda(A)$ converges
by rapid decay for each of finitely many types.
Take a nonnegative central wave sum $F$ with
real coefficients $c_\lambda=c_{\bar\lambda}$
as in \eqref{eq:lataver}. Put $H_l=w_{R_l}F$,
$U_l=A*H_l$, $V_N=N^{-1}\sum_{l\le N}U_l$,
choosing $R_l$ increasing so that the positions
of $A,U_1,U_2,\dots$ are successively separated.
Here the $U_l$ are matrix tests since $A$ is
smooth in position and of finite matrix type.
Also $L(U_l)\le L(A)\|F\|_\infty$ by
\eqref{eq:latsmooth}. For $i<l$ equation
\eqref{eq:latmatrixoff} gives
\[
 \begin{aligned}
 W(A^**U_l)&=\sum_\lambda n_\lambda d_\lambda(A)
                                        a_\lambda(H_l),\\
 W(U_i^**U_l)&=\sum_\lambda n_\lambda d_\lambda(A)
                  \overline{a_\lambda(H_i)}a_\lambda(H_l).
 \end{aligned}
\]
The scalar coefficients are uniformly bounded
by $\|F\|_\infty$ and converge to $c_\lambda$
for each $\lambda$. Expanding the energy by
separation and taking limits as in
\eqref{eq:lataver} gives
\begin{align*}
 Q(V_N)&\longrightarrow
      \tfrac12\sum_\lambda n_\lambda d_\lambda(A)c_\lambda^2,\\
 Q(A+V_N)&\longrightarrow Q(A)+
      \sum_\lambda n_\lambda d_\lambda(A)
                                (c_\lambda+c_\lambda^2/2).
\end{align*}
Indeed for fixed $\lambda$ the double sum over
$i<l$ divided by $N^2$ tends to $c_\lambda^2/2$,
and summable domination applies. Taking $c_\lambda=-1$
on any finite conjugation-stable set of positive
masses, with only a compensating constant added,
proves the lower bound in \eqref{eq:latmatrix}
by nonnegativity. Recall $n_{(\mathbf1,0)}=0$.

\proofstep{Equality for $C*g$}
Let $C$ be a nonnegative central matrix test
in $\mathcal D$, and let $g$ be any nonnegative
matrix test. Then $A=C*g$ is a matrix test
in $\mathcal P_c$ by \eqref{eq:latsmooth} and
matrix multiplication. Use the preceding
calculation with the same kernels for $C$ and
$A$, choosing the successive supports separated
for both. Write $H^{[N]}=N^{-1}\sum_{l\le N}H_l$.
Centrality of $H^{[N]}$ gives
\[
        A+A*H^{[N]}=(C+C*H^{[N]})*g.
\]
Take the coefficients $-1$ on a finite
conjugation-stable set $J$ of positive masses
and zero elsewhere apart from the compensating
constant. By \eqref{eq:latsmooth}, letting
$N\to\infty$ gives
\[
 Q(A)-\tfrac12\sum_{\lambda\in J} n_\lambda d_\lambda(A)
 \le \|g\|_1^2
       \left(Q(C)-\tfrac12\sum_{\lambda\in J}
                           m_\lambda|a_\lambda(C)|^2\right).
\]
For fixed $C$ and $g$, exhaust the positive
masses of all types occurring in either $C$
or $A$. The right hand side
tends to zero by \eqref{eq:latsharp}. This
proves equality for $C*g$.

\proofstep{The general case}
Now take $C=P_j*D_j$ as in \eqref{eq:latkc}
using the types of $g$. Each such $C$ is a
matrix test, since convolution differentiates
on the smooth position factor of $D_j$ and
preserves its finite types. We have $C*g\to g$
uniformly with common compact support. The
right hand side of \eqref{eq:latmatrix} at
$C*g$ is at most the finite sum over types
and convergent series over frequencies there
for $g$, since $|a_\lambda(C)|\le1$.
Lower semicontinuity gives $g\in\mathcal P_c$
and the upper bound, and the previously proved
lower bound now applies.
\end{proof}

For a nonnegative matrix test $A$ write
$B=A^**A$ and let $B^{(j)}$ be its $j$-fold
convolution power, with the zeroth power acting
as the identity. Define numbers
\[
       p_{2j}=Q(A*B^{(j)}),\qquad
       p_{2j+1}=Q(B^{(j+1)})\qquad (j\ge0).
\]
These energies are defined by
Proposition~\ref{prop:latmatrix}. In particular
\begin{equation}\label{eq:latmom}
     p_l=\tfrac12\sum_\lambda n_\lambda
            \Tr\big((F_\lambda(A)^*F_\lambda(A))^{l+1}\big).
\end{equation}
Consider the recurrence
\begin{equation}\label{eq:latthetaD}
 D_{0,l}=p_l,\qquad
 D_{k+1,l}=p_l D_{k,0}-(k+1)D_{k,l+1}.
\end{equation}

\begin{theorem}\label{thm:latquantization}
Under the assumptions of Theorem~\ref{thm:latcentral}
the following two conditions are equivalent.
\begin{enumerate}[label=(\arabic*)]
\item $D_{k,0}\ge0$ for every nonnegative matrix
test $A$ and every $k\ge0$.
\item $n_\lambda=m_{\chi,t}/d_\chi\in\Z$ for all
$\lambda$, and $n_{(\chi,0)}\in2\Z$ if
$\sigma_\chi$ admits a real orthonormal model.
\end{enumerate}
For (1)$\Rightarrow$(2) it suffices that
$\liminf_{R\to\infty}D_{k,0}(A_R)\ge0$ for each
fixed $k$, for the families \eqref{eq:latproject}
below.
\end{theorem}
\begin{proof}
\proofstep{Antiunitary structures}
For each self-conjugate type choose an antiunitary
operator $J$ commuting with $\sigma_\chi$. To
obtain it, compose coordinatewise conjugation
with a unitary equivalence from the conjugate
representation, which exists by orthogonality
and unitarity. Indeed an intertwining isomorphism
is unitary after scalar normalization by Schur's
lemma. Also $J^2$ is scalar by that lemma,
and its scalar is real because it commutes with
$J$, hence is $1$ or $-1$. In the first case the
fixed vectors span over $\C$ by writing $v$ as
$(v+Jv)/2+i(v-Jv)/(2i)$. Their pairwise inner
products are real, giving a real orthonormal
model by orthogonalization. Conversely in a real
model we can use ordinary conjugation. In the
second case $v\perp Jv$ for each $v$ since
$\langle Jv,J^2v\rangle=\overline{\langle v,Jv\rangle}$.
Any other such antiunitary differs by a scalar
of modulus one and has the same square.

\proofstep{Proof of (1)$\Rightarrow$(2)}
Assume (1). The mass at
$(\mathbf1,0)$ is zero. Fix any other
$\lambda=(\chi,t)$ and a matrix $P$ in its
space. Put
\[
         h_P(k)=d_\chi\sum_{i,j}P_{ij}
                                \overline{\sigma_\chi(k)_{ij}},
         \qquad C\ge\|h_P\|_\infty .
\]
Choose a smooth compactly supported probability
density $b$ on $\R$. Our tests are
\begin{equation}\label{eq:latproject}
     A_R(x,k)=R^{-1}b(x/R)
            \big(2C+2\Re(e^{-itx}h_P(k))\big),\qquad R\ge1 .
\end{equation}
By orthogonality the term $e^{-itx}h_P$ in
the parentheses, after multiplication by the
density, has transform $\widehat b(R(u-t))P$
at $(\chi,u)$, and zero at other types.
The conjugate term gives the conjugate transform
at the opposite frequency and conjugate type,
up to the fixed unitary change of basis. For a
self-conjugate type its matrix at $u=-t$ is
$JPJ^{-1}$. The constant term has limiting
transform zero except at the zero scalar mode.
For each $l$ we can pass to the limit in
\eqref{eq:latmom}. Indeed on the finitely many
types involved the matrices are bounded by
$O_{\chi,t,P,C,b}((1+u^2)^{-1})$ for $R\ge1$
by integration by parts, and
$\sum_u n_{(\psi,u)}/(1+u^2)<\infty$.

If $\lambda\ne\bar\lambda$ take $P$ to be a
rank-one orthogonal projection. Each $p_l$
tends to $n_\lambda$, the contribution of
two conjugate projections with the factor
$1/2$ in \eqref{eq:latmom}. If
$\lambda=\bar\lambda$ then $t=0$. For $J^2=1$
take $P$ to be half the projection onto a line
spanned by a fixed unit vector of $J$. The sum
$P+JPJ^{-1}$ is that projection, and $p_l$
tends to $n_\lambda/2$. For $J^2=-1$ take
$P$ to be the projection onto any line. Then
$P+JPJ^{-1}$ is a rank-two orthogonal projection
and $p_l$ tends to $n_\lambda$.

Write $g$ for the common limit in each case.
For fixed $k,l$ the recurrence gives
\[
          \lim_{R\to\infty}D_{k,l}(A_R)
                            =\prod_{j=0}^k(g-j)
\]
by induction. If $g\ge0$ is nonintegral, the
product for $k=\lfloor g\rfloor+1$ is negative.
This proves integrality and the asserted parity.

\proofstep{Proof of (2)$\Rightarrow$(1)}
Assume (2). For real
$A$, conjugate modes have the same nonnegative
eigenvalues of $F_\lambda(A)^*F_\lambda(A)$
with multiplicities. For a self-conjugate mode
with $J^2=-1$, this operator commutes with $J$,
so every eigenspace has even complex dimension.
Indeed one can remove orthogonal pairs $v,Jv$
successively since the orthogonal complement
of their span is $J$-stable. Thus on grouping
conjugate pairs, and using the parity assumption
when $J^2=1$, we can list the positive eigenvalues
with repetitions as a finite or countable
sequence $(x_i)$ satisfying
\[
                    p_l=\sum_i x_i^{l+1}.
\]
For two distinct conjugate modes use $n_\lambda$
copies of the eigenvalue list of one mode.
For a single mode use $n_\lambda/2$ times the
multiplicity of each eigenvalue. These numbers
of copies are integers in the indicated cases.
The sum $\sum_i x_i=p_0$ is finite.
For a finite list put $e_k^{(i)}$ equal to the
elementary symmetric polynomial of degree $k$
in the list omitting $i$, with $e_0^{(i)}=1$.
Then
\[
            D_{k,l}=k!\sum_i x_i^{l+1}e_k^{(i)} .
\]
Indeed at $l=0$ the sum before multiplication
by $k!$ is $(k+1)e_{k+1}$ on the full list.
Substitute this into \eqref{eq:latthetaD} and
use $e_{k+1}-x_i e_k^{(i)}=e_{k+1}^{(i)}$ to
obtain the induction step. This proves
nonnegativity. Passage to increasing finite
sublists preserves it since the recurrence
uses only finitely many convergent power sums.
\end{proof}

For comparison, suppose \emph{in addition} that
\eqref{eq:latauto} holds for all nonnegative
matrix tests, including noncentral ones.
This gives the first two inequalities
$D_{0,0}=Q(A)\ge0$ and
$D_{1,0}=Q(A)^2-Q(A^**A)\ge0$.
The same projection limit then gives $n_\lambda\ge1$
at all positive masses and $n_{(\chi,0)}\ge2$
at positive masses of real type. The remaining
inequalities need a further argument. Since all the
inequalities together are equivalent to the integrality
and parity above, imposing them without an independent
construction would be a substantial hypothesis.

\section{Determinant inequalities from ranks of lattices}\label{sec:latrankdet}

\sectionopening{In this section, we reduce the determinant inequalities of
Theorem~\ref{thm:latquantization} (Section~\ref{sec:latintegral}) to rank
calculations on lattices. Proposition~\ref{prop:latlowerwidth} derives them
from large-width and one-coordinate hypotheses,
Proposition~\ref{prop:latmargin} gives the small corrections to the tests used
for strict width inequalities, and Proposition~\ref{prop:latrochelem} and
Subsection~\ref{sec:latmerge} give the degree calculation and the variation
under one added edge. Section~\ref{sec:latlocalrules} completes the
reduction.}

\subsection{Extracting the determinant inequalities from ranks}
\label{sec:latincidence}

\sectionopening{In this subsection, we write the
numbers $D_{k,0}$ of
Theorem~\ref{thm:latquantization} as trace
determinants (Lemma~\ref{c19:lem-detD}), give a
numerical inequality implying $D_{k,0}\ge0$
(Lemma~\ref{lem:latleading}), and give sufficient
geometric conditions for it: a rank calculation
at large widths (Lemma~\ref{lem:latlarge})
followed by lowering the widths one at a time
(Proposition~\ref{prop:latlowerwidth}). The
dependence on the number $N$ of auxiliary
indices is important. The hypotheses are
treated in Subsections~\ref{sec:latmargin}--\ref{sec:latmerge}
and Section~\ref{sec:latlocalrules}.}

Use the real algebra of real-valued matrix tests
with convolution and adjoin a formal identity
$\mathbf e$, so that $(a\mathbf e+A)(b\mathbf e+B)
=ab\mathbf e+aB+bA+A*B$. This algebra of tests
is closed under convolution by expansion of
matrix entries and under the involution $*$ by
unitarity. Give the enlarged algebra the trace
\[
     T(a\mathbf e+A)=a+\tfrac12\sum_\lambda n_\lambda
                                   \Re\Tr F_\lambda(A).
\]
It is real linear and cyclic by absolute
convergence, matrix multiplication and cyclicity
of the ordinary trace. For a matrix $M$ with
rows and columns indexed by a finite set $I$,
define
\[
     \det_T M=\sum_{\sigma\in\mathfrak S_I}
            \operatorname{sgn}(\sigma)
      \prod_{(i_1\ldots i_r)\text{ cycle of }\sigma}
          T(M_{i_1i_2}\cdots M_{i_ri_1}).
\]
The empty determinant is one, and cyclicity
allows any starting point for each cycle.
Scalar entries stand for multiples of $\mathbf e$.

Fix a nonnegative matrix test $A$, put
$B=A^**A$, and let $\Delta_j$ denote the trace
determinant of the $j$ by $j$ matrix all of
whose entries are $B$.

\begin{lemma}\label{c19:lem-detD}
We have
\begin{equation}\label{eq:latdetD}
             \Delta_0=1,\qquad
             \Delta_j=D_{j-1,0}\quad (j\ge1).
\end{equation}
\end{lemma}
\begin{proof}
Replace one distinguished row of the
matrix of size $k+1$ by the constant row of
entries $B^{(l+1)}$. If the corresponding index
is fixed the contribution is $p_l\Delta_k$ by
\eqref{eq:latmom}. Otherwise delete this index
from its cycle, specifying its predecessor,
which can be any of the $k$ remaining indices.
The sign changes and the predecessor is now
the distinguished row, with exponent $l+2$.
For size one the value is $p_l$. This is
exactly \eqref{eq:latthetaD}.
\end{proof}

For fixed $k\ge1$ normalize $k M_-(A)=1$.
We can do this unless $A=0$, and $\Delta_k$
is homogeneous of degree $2k$ in $A$. Set
$\nu_A=M_+(A)$. Take a set $C$ of $k$ indices,
called centres, and a disjoint set $L$ of $N$
additional indices, called leaves. Give the
centres positive widths $w_c$ and all leaves
the same width $1+b$, $b>0$. For $S\subset L$
define a matrix with the following entries.
\begin{itemize}
\item The centre diagonal is $w_c-|S|\nu_A$.
The leaf diagonal is $b$ for $l\in S$ and
$1+b$ for $l\notin S$.
\item For $l\in S$ and $c\in C$ the entries
at $(l,c)$ and $(c,l)$ are $A$ and $A^*$,
respectively. All other entries are zero.
\end{itemize}
Write $\chi_S(w)$ for its trace determinant.
Each diagonal is the width minus the sum of
$M_-$ of the off-diagonal entries in its row,
since $M_-(A^*)=M_+(A)$. The determinant is
affine in each width separately.

\begin{lemma}\label{lem:latleading}
Suppose for each $b>0$ and arbitrarily large
$N$ the common centre width $d_N>0$ can be
chosen with $d_N=o(N)$, at fixed $b$, so that
\begin{equation}\label{eq:latcorank}
      \sum_{S\subset L}(-1)^{|S|}\chi_S(d_N,\dots,d_N)
                                             \ge0 .
\end{equation}
Then $\Delta_k\ge0$. It also suffices to have
a lower bound $-o(N^k)$ in \eqref{eq:latcorank}.
\end{lemma}
\begin{proof}
\proofstep{Expansion of $\chi_S$}
Write $(s)_j=s(s-1)\cdots(s-j+1)$, with
$(s)_0=1$. Put $s=|S|$. The determinant equals
\begin{equation}\label{eq:latdetexpand}
 b^s(1+b)^{N-s}
 \sum_{j=0}^k\binom{k}{j}(s)_j(-b^{-1})^j
                             (d_N-s\nu_A)^{k-j}\Delta_j .
\end{equation}
Indeed each nontrivial cycle alternates centres
and members of $S$. Choose the $j$ moving centres
and assign to them distinct successor leaves.
Deleting these leaves gives a permutation of
the chosen centres, each edge now carrying
$A^**A$. Every permutation occurs once for
each assignment, including permutations with
fixed points, which correspond to two-cycles
before deletion. The sign changes by $(-1)^j$.
All remaining indices contribute their scalar
diagonals since $T(\mathbf e)=1$. This gives
\eqref{eq:latdetexpand}.

\proofstep{The alternating sum}
The linear functional
\[
   P\longmapsto\sum_{s=0}^N\binom Ns
                    (-b)^s(1+b)^{N-s}P(s)
\]
takes $(s)_i$ to $(N)_i(-b)^i$, by cancelling
factorials and using the binomial theorem.
It therefore takes a fixed monic polynomial
of degree $i$ to $(-b)^iN^i+O_{P,b}(N^{i-1})$,
since the falling factorials are monic. Expand
$(d_N-s\nu_A)^{k-j}$ in \eqref{eq:latdetexpand}.
After division by $N^k$ each term involving
$d_N^r$, $r\ge1$, contributes $O_{A,k,b}((d_N/N)^r)$.
It follows that the limit of the left side of
\eqref{eq:latcorank} divided by $N^k$ is
\[
                   \sum_{j=0}^k\binom kj
                         (b\nu_A)^{k-j}\Delta_j\ge0 .
\]
Let $b$ decrease to zero to obtain the assertion.
No uniformity of the widths in $b$ is needed.
\end{proof}

We derive \eqref{eq:latcorank} from rank and
degree data, with a centre width independent
of $N$, even if the starting rank identities
require widths growing arbitrarily fast with $N$.

\paragraph{Data at large widths.}
For an arbitrary edge set $E\subset L\times C$
use the same matrix construction with an entry
$A$ on each edge from a leaf to a centre and
$A^*$ on its reverse. The diagonal is always
the width minus the sum of $M_-$ of off-diagonal
entries in the row. Write $\chi(E)$ for its
trace determinant, so $\chi(S\times C)=\chi_S$.
Set
\[
       X_J(E)=\chi(E)-\sum_{I\subset J}(-1)^{|I|}
                                 \chi(E\cup(I\times C)),
                            \qquad J\subset L .
\]
We write $J+l$ for $J\cup\{l\}$ and use
$E_l=E\cup(\{l\}\times C)$. For $l\notin J$
splitting the sum according to membership of
$l$ gives
\begin{equation}\label{eq:latsecrec}
         X_{J+l}(E)=X_J(E)+\chi(E_l)-X_J(E_l).
\end{equation}

A ranked lattice below has a zero element,
joins denoted by $+$, meets denoted by $\cap$,
and a finite real rank $r$, zero at zero,
strictly increasing on strict inclusions, with
$r(U+V)+r(U\cap V)=r(U)+r(V)$. We allow real
ranks and use the order symbol $\le$ for
inclusion. For the given $A,k,b$, suppose there
is a $d>0$ independent of $N$. For every $N$
and $w_c\ge d$ suppose we have elements
$D_E,N_J$ of a ranked lattice, which may vary
with the widths, and define
\[
 \begin{aligned}
 W&=(1+b)^N\prod_{c\in C}w_c,\qquad
 V(E)=W r(D_E),\\
 R_J(E)&=W r(N_J\cap D_E).
 \end{aligned}
\]
Assume $V(\varnothing)=W$,
$N_\varnothing=0$, $N_J$ increases with $J$,
$D_E$ decreases with $E$, and $D_{E_l}\le N_{J+l}$.

For each fixed $N$ assume that for all sufficiently
large centre widths, simultaneously for all
edge sets,
\begin{enumerate}
\item $V(E)=\chi(E)$.
\item If $E$ has no edge from $J$, $l\notin J$,
$e=(l,c)\notin E$, and $E'=E\cup\{e\}$, then
\begin{equation}\label{eq:latsingleedge}
      R_{J+l}(E)-R_{J+l}(E')\le R_J(E)-R_J(E').
\end{equation}
\end{enumerate}
Hypothesis~(2) is substantive: the reverse of
\eqref{eq:latsingleedge} always holds. Indeed
by rank modularity, for $I=J+l$ and $I=J$,
\[
  W^{-1}\big(R_I(E)-R_I(E')\big)
   =r\big((N_I\cap D_E)+D_{E'}\big)-r(D_{E'}),
\]
and the image of $N_J\cap D_E$ modulo $D_{E'}$
is contained in that of $N_{J+l}\cap D_E$.
Thus (2) asserts equality of these two images.
For the proof, it suffices in
\eqref{eq:latsingleedge} that the right side
be replaced by $X_J(E)-X_J(E')$.

\begin{lemma}\label{lem:latlarge}
For these sufficiently large widths,
$R_J(E)=X_J(E)$ whenever the edges from $J$
are absent.
\end{lemma}
\begin{proof}
The case $J=\varnothing$ is immediate. Suppose
the equality holds for $J$ and all admissible
$E$. Take $l\notin J$ with no incident edge
in $E$. Impose the $k$ edges from $l$ one at
a time. The induction hypothesis applies at
every step to the smaller intersection.
Summing \eqref{eq:latsingleedge} gives
\[
         R_{J+l}(E)-R_{J+l}(E_l)
                    \le X_J(E)-X_J(E_l).
\]
The second term on the left is $V(E_l)=\chi(E_l)$,
giving the upper bound by \eqref{eq:latsecrec}.
For the lower bound
\[
             (N_J\cap D_E)+D_{E_l}\le N_{J+l}\cap D_E ,
       \qquad (N_J\cap D_E)\cap D_{E_l}=N_J\cap D_{E_l}.
\]
Rank modularity bounds $R_{J+l}(E)$ from below
by $R_J(E)+V(E_l)-R_J(E_l)$, which equals
$X_{J+l}(E)$ by induction.
\end{proof}

\paragraph{Data for varying one width.}
Abbreviate $R_{S,J}=R_J(S\times C)$ and
$X_{S,J}=X_J(S\times C)$ for $S,J\subset L$.
In particular $\chi_S,X_{S,J}$ are affine in
each centre width. Hold all but one width fixed
at arbitrary values at least $d$, put $w_c=v$
and $W_c=W/v$. Assume we have another ranked
lattice, independent of $v$, with a finite degree
$\deg$ satisfying
\[
       \deg(U+V)+\deg(U\cap V)\ge\deg U+\deg V .
\]
Set $h_v(U)=\sup_{Y\le U}(\deg Y+v r(Y))$ and
suppose these values are finite for $v\ge d$.
A degree equal to minus a submodular height
has the stated sign. Assume there are elements
$F_S,B_J$ independent of $v$, with $F_S$
decreasing in $S$, $B_J$ increasing in $J$,
$B_\varnothing=0$, $F_{S+l}\le B_{J+l}$.
Writing $A_{S,J}=F_S\cap B_J$, suppose
for $v\ge d$ and $|S|\le k$ that
\begin{equation}\label{eq:latsections}
 \begin{aligned}
      R_{S,J}(v)&= W_c h_v(A_{S,J})
                                      &&(J\cap S=\varnothing),\\
        \chi_S(v)&= W_c(\deg F_S+v r(F_S))
                         = W_c h_v(F_S).
 \end{aligned}
\end{equation}
These are hypotheses on sections in the
chosen coordinate and on the ordinary
degree and slope calculation for $F_S$. The
second line involves only $|S|\le k$, regardless
of $N$. There is no such bound on $|J|$.

\begin{proposition}\label{prop:latlowerwidth}
The large-width and one-coordinate hypotheses
above imply \eqref{eq:latcorank} with $d_N=d$
for every $N$. Consequently if these data exist
for each normalized nonnegative matrix test,
each $k\ge1$ and each $b>0$, the integral
multiplicities and parity of
Theorem~\ref{thm:latquantization} follow.
\end{proposition}
\begin{proof}
\proofstep{Induction on $I$}
Fix $N$ and let $u\ge d$ be a common threshold
in Lemma~\ref{lem:latlarge}. For $I\subset C$
we claim $R_{S,J}=X_{S,J}$ whenever
\[
 w_c\ge d\ (c\in I),\quad w_c\ge u\ (c\notin I),
 \qquad J\cap S=\varnothing,\quad |S|+|I|\le k .
\]
For $I=\varnothing$ this was proved in the
lemma. Suppose the claim holds for $I$ and
take $c\notin I$. For $|S|+|I|+1\le k$ hold
all other widths fixed as in the claim.
By induction and \eqref{eq:latsections},
$W_c h_v(A_{S,J})=X_{S,J}(v)$ for $v\ge u$.
For any subobject $U$ under consideration
\[
  \deg U+v r(U)\le h_v(U)
             \le h_d(U)+(v-d)r(U),\qquad v\ge d .
\]
Hence the coefficient of $v$ in $X_{S,J}$
equals $W_c r(A_{S,J})$. The same conclusion
holds for $S+l$ in place of $S$ when
$l\notin J\cup S$, since the old induction
hypothesis allows one more member of $S$.

\proofstep{The rank identity}
Take the coefficients of $v$ in
\eqref{eq:latsecrec} and apply the second
line of \eqref{eq:latsections}. We obtain
\[
        r(A_{S,J+l})=r(A_{S,J})+
                         r(F_{S+l})-r(A_{S+l,J}).
\]
But $A_{S,J}+F_{S+l}\le A_{S,J+l}$ and
$A_{S,J}\cap F_{S+l}=A_{S+l,J}$. Strict
increase and modularity of rank therefore give
equality in the inclusion. Starting with the
empty set it follows that
\[
                   A_{S,J}=\sum_{l\in J} F_{S+l}.
\]
\proofstep{Affinity in $v$}
For each $v\ge d$ every summand $F$ maximizes
$\Phi_v(Y)=\deg Y+v r(Y)$ over $Y\le F$, by
\eqref{eq:latsections}. For any $Y$ we have
$\Phi_v(Y+F)-\Phi_v(Y)\ge\Phi_v(F)-\Phi_v(Y\cap F)
\ge0$ by supermodularity. Thus starting with
any $Y\le A_{S,J}$ and adjoining the summands
successively shows $h_v(A_{S,J})=\Phi_v(A_{S,J})$.
This also holds for the zero object when
$J=\varnothing$. Both $R_{S,J}(v)$ and
$X_{S,J}(v)$ are now affine throughout $v\ge d$,
and equality for $v\ge u$ gives equality
everywhere on that interval. This proves the
claim for $I\cup\{c\}$.

\proofstep{Conclusion}
Take $I=C$, $S=\varnothing$, $J=L$
and all centre widths $d$. Then
\[
     \sum_{S\subset L}(-1)^{|S|}\chi_S
        =\chi_\varnothing-X_{\varnothing,L}
        =V(\varnothing)-R_L(\varnothing)\ge0 ,
\]
as required by Lemma~\ref{lem:latleading}.
Equation \eqref{eq:latdetD} gives all the
required inequalities, proving the consequence.
\end{proof}

The proof uses the rank and degree formulas
for the individual subobjects and the
single-edge bound \eqref{eq:latsingleedge},
whose reverse follows from modularity alone.
The hypotheses do not supply geometric objects
realizing these formulas.

\subsection{Small corrections to the tests}
\label{sec:latmargin}

\sectionopening{In this subsection, we prove the
approximation property of
Proposition~\ref{prop:latmargin}, with control of
the two masses $M_\pm$ of the corrections and of
their number. It gives the strict width
inequalities in the rank calculations of
Subsections~\ref{sec:latincidence},
\ref{sec:latslope} and~\ref{sec:latsites}. An
example at the end shows that it does not
suffice by itself.}

On real matrix tests use
$\|F\|_T^2=T(F^**F)$, a squared seminorm by
the matrix formula and the triangle inequality
for a weighted sum of squares. For nonnegative
tests this is $Q(F)$.

\begin{proposition}\label{prop:latmargin}
For each real matrix test $F$ and each $\alpha>0$
there exists $\alpha'>0$ with the following
property. For every $\eta>0$ one can fix an
integer $J\ge1$ such that, for every $\epsilon>0$,
there are nonnegative matrix tests $U_1,\dots,U_J$
satisfying
\begin{equation}\label{eq:latmargin}
 \begin{aligned}
  \|F+U_j\|_T^2&\le\epsilon\qquad (1\le j\le J),\\
  M_-\big(\max_j U_j\big)&\le\alpha,\qquad
  M_+\big(\max_j U_j\big)\le\alpha',\\
  M_\pm\big(\min_j U_j\big)&\le\eta .
 \end{aligned}
\end{equation}
These conclusions use only the assumptions of
Theorem~\ref{thm:latcentral}.
\end{proposition}

\begin{proof}
\proofstep{Reduction}
It is enough to treat $F=\phi(x)p(k)$ for
smooth real compactly supported $\phi$ and a
real linear combination $p$ of real and
imaginary parts of matrix entries, with
$|p|\le1$. Indeed every real matrix test is
a finite sum of such terms after rescaling.
For a sum of $q$ terms use $\alpha/q$, $\eta/q$
and $\epsilon/q^2$ in each approximation, and take all sums of
corrections indexed by the product of the
finite index sets. The maxima and minima of
these sums are the respective sums of maxima
and minima, and the energy bound follows by
the triangle inequality.

\proofstep{Interpolation}
Let $\Gamma$ be the symmetric union of the
ordinates of the positive masses for the
finitely many compact types occurring in the
transform of $p$, including their negatives.
Then $\sum_{t\in\Gamma}(1+t^2)^{-1}<\infty$ by
Theorem~\ref{thm:latcentral}. We first construct
for every $\delta>0$ a smooth real function $h$
and a finite $C\ge1$ such that
\begin{equation}\label{eq:latinterpolate}
 \begin{aligned}
  \widehat h(t)&=\widehat\phi(t)\qquad(t\in\Gamma),\\
  |h(x)|+|h'(x)|&\le w(x),\qquad
  w(x)=\min\{\delta e^x,\delta e^{x/4},Ce^{-x}\}.
 \end{aligned}
\end{equation}

\proofstep{A function vanishing on $\Gamma$}
For any $\epsilon_0>0$ there is a bounded
holomorphic function $B$ on $|\Im z|<2$
vanishing on $\Gamma$ and satisfying
\[
       |1-B(z)|\le\epsilon_0(1+(\Re z)^2)
                        \qquad (1/4\le\Im z\le1).
\]
To prove this, for all $t$ outside a finite
symmetric subset use the product of
\[
                 \frac{(z-t)^2}{(z-t)^2+8}.
\]
These factors have modulus at most one, since
$\Re (z-t)^2\ge-4$, and their distances from one
are at most
\[
  \frac8{1+(\Re z-t)^2}
     \le\frac{16(1+(\Re z)^2)}{1+t^2}.
\]
The product converges uniformly on compact
subsets, and telescoping shows that its distance
from one is at most half the desired bound
when the omitted finite set is large enough.
For every omitted $t$ include the factor
$1-e^{iL(z-t)}$ with $L$ a sufficiently large
positive number. This finite product is bounded
on the strip and differs from one by at most
$\epsilon_0/2$ on the indicated upper part,
since $|e^{iL(z-t)}|\le e^{-L/4}$ there.
Symmetry gives $B(-\bar z)=\overline{B(z)}$.

\proofstep{Construction of $h$ and $K_0$}
Take the inverse Fourier transform of
$(1-B)\widehat\phi$ as $h$. It is real by
symmetry. On $|\Im z|\le1$ the transform of
$\phi$ is rapidly decreasing in $\Re z$ by
integration by parts, uniformly in $\Im z$.
The inverse integral and its derivative can
be moved to the horizontal lines at heights
$1,1/4,-1$ by the rectangle theorem with
vanishing vertical integrals. The three
bounds for $|h|+|h'|$ are
$O_\phi(\epsilon_0)e^x$,
$O_\phi(\epsilon_0)e^{x/4}$ and
$O_{\phi,B}(1)e^{-x}$, respectively.
Choose $\epsilon_0$ small enough to obtain
\eqref{eq:latinterpolate}, using Fourier
inversion as above. The same construction
applied once to a fixed smooth compactly
supported function equal to one at zero, with
$\delta<1/2$, gives by subtraction and
normalization a real function $K_0$ such that
\[
              K_0(0)=1,\qquad \widehat K_0|_\Gamma=0,
       \qquad |K_0(x)|+|K_0'(x)|\ll_\Gamma e^{-|x|}.
\]
This $K_0$ can be fixed before choosing the small
$\delta$ for $\phi$.

\proofstep{The corrections $v_y$}
For $y\in\R$ put $v_y(x)=h(y)K_0(x-y)-h(x)$.
It satisfies
\[
 \widehat{\phi+v_y}|_\Gamma=0,\qquad
 |v_y(x)|\le C_1 w(x)\min(1,|x-y|).
\]
In fact $w(u)\le e^{|u-x|}w(x)$ since its
logarithm is the minimum of three affine
functions with slopes of modulus at most one.
This bounds $|v_y|$ and $|v_y'|$ by a constant
times $w$ independently of $\delta,C,y$.
Now use $v_y(y)=0$ and integrate the derivative
over distances at most one.

\proofstep{A nonnegative majorant}
To dominate $v_y$ by a nonnegative function
whose transform vanishes at the scalar
ordinates, define
\[
 c(u)=u(1-u)(2u-1)\mathbf1_{[0,1]}(u),\qquad
 E(x)=e^{-x/2}\sum_{n=1}^\infty c(ne^{-x}).
\]
This is zero for $x<0$. For $u=e^{-x}$ and
$N=\lfloor1/u\rfloor$ the sum equals
\[
       \frac{N(N+1)u}2(1-Nu)((N+1)u-1),
\]
by expanding the cubic and summing the first
three powers. It is nonnegative for $x\ge0$
and at most $u$ since $Nu\le1$, $(N+1)u\le2$
and both final factors are at most $u$.
Thus $0\le E(x)\le e^{-3x/2}$ on that half-line.
For $0\le x\le1/4$ we have $N=1$, giving
$E(x)\asymp x$, with the inequalities at
zero understood by continuity. For $\Re s>1$
substitution gives
\[
   \int_\R E(x)e^{-(s-1/2)x}\,dx=
     \zeta(s)\int_0^1 c(u)u^{s-1}\,du .
\]
Indeed
$\sum_{n\ge1}\int_\R|c(ne^{-x})|e^{-x\Re s}\,dx
\le\zeta(\Re s)\int_0^1 |c(u)|u^{\Re s-1}\,du$.
Both integrals are holomorphic for $\Re s>0$,
and the one on the right is
$(s-1)/((s+1)(s+2)(s+3))$ by direct integration.
This cancels the pole of $\zeta$ at one.
The equality therefore continues to $\Re s>0$. It follows that $\widehat E(t)=0$
whenever $m_{\mathbf1,t}>0$, since
$\zeta(1/2-it)=0$ by conjugation.

\proofstep{The functions $P_y$ and $U_y$}
Put $a=1/8$ and define
\[
  P_y(x)=\sum_{\pm}\sum_{j=0}^\infty
           w(y\pm ja)E(\pm(x-y)-ja).
\]
For fixed $y$ this converges in $L^1$ since
$\sum_{\pm,j}w(y\pm ja)<\infty$. All summands
have transforms vanishing at the scalar
ordinates, using the symmetry of that set.
There are absolute constants such that
\[
      P_y(x)\asymp w(x)\min(1,|x-y|).
\]
For $|x-y|\le a$ use the term $j=0$ with
the correct sign and $E(0)=0$. For
$|x-y|>a$ the term $j=\lfloor|x-y|/a\rfloor-1$
has argument in $[a,2a]$ and weight at least
$e^{-2a}w(x)$, giving the lower bound.
For the upper bound each nonzero term with
argument $z\ge0$ is bounded by $w(x)e^{-z/2}$
and the sum is geometric.
Consequently for a sufficiently large constant
$C_2$ the function
\[
         U_y(x,k)=C_2 P_y(x)+p(k)v_y(x)
\]
is nonnegative, is bounded by
$C_3 w(x)\min(1,|x-y|)$, and satisfies
$F_\lambda(F+U_y)=0$ at every positive mass.
All constants $C_i$ here are independent of
$\delta,C,y$. The functions $U_y$ so far need
only be integrable.

\proofstep{Truncation and smoothing}
Take a dense sequence $y_j$ on the real line.
For an integer $J\ge1$ and $j\le J$, first
truncate $U_{y_j}$ to $|x|\le R$, then convolve
in $x$ with a nonnegative smooth probability
density supported in $[-h_0,h_0]$, $0<h_0\le1/J$.
The resulting functions $U_j$ are nonnegative
matrix tests with
\[
      U_j(x,k)\le e C_3 w(x)
                           \min(1,|x-y_j|+1/J).
\]
Since
$\int e^{-x/2}w(x)\,dx\le 6\delta$
by splitting at zero, choose $\delta$ small
enough to meet the $M_-$ bound for the maximum.
Now $C$ is fixed and
$\int e^{x/2}w(x)\,dx<\infty$, so a finite
$\alpha'$ suffices for the maximum. For both
weights the bound for the minimum tends to
zero in integral as $J\to\infty$ by density
and dominated convergence. Fix $J$ accordingly,
independently of the energy tolerance.

\proofstep{The energy bound}
Choose a family of such smoothing kernels
tending to the identity as $h_0\downarrow0$.
For fixed $h_0$ the transforms of the smoothed
truncations converge as $R\to\infty$ to those
of $U_{y_j}$ multiplied by the scalar transform
of the kernel. This convergence holds in the
weighted sum of squares in \eqref{eq:latmatrix}
since the $L^1$ norms before smoothing are
bounded, only finitely many compact types are
involved and the kernel transform is rapidly
decreasing. At positive masses the limiting
transform is the negative of that of $F$ times
the kernel transform. As $h_0\downarrow0$ the
kernel transform tends pointwise to one and
has modulus at most one. By summability for
$F$ we may first choose $h_0$ small and then
$R$ large enough to achieve \eqref{eq:latmargin}
for the fixed finite list. This proves the
proposition.
\end{proof}

For example, with the normalization
$k M_-(A)=1$ used in Subsection~\ref{sec:latincidence},
take $0<\alpha<b/k$ and put
\[
          m=M_-(A)+\alpha,\qquad
          m'=M_+(A)+\alpha',\qquad d=k m'+1 .
\]
The nonnegative tests $A+U_j$ then have a common
upper bound with $M_-$ at most $m$ and $M_+$ at
most $m'$, their energies can be made arbitrarily
small and their minimum differs from $A$ by
a function with both masses at most $\eta$.
We have $km<1+b$, and $d$ is independent of
the number of leaves. For an edge array each
of the two orientations uses the reversed pair
of bounds, since $*$ exchanges $M_-$ and $M_+$.
Thus the sums of the first bounds over each row
are strictly below the widths for the ordinary
couplings $|S|\le k$ in \eqref{eq:latsections}.
For arbitrary $S$ the same assertion holds at
centre widths exceeding $N m'$.

The following example shows that this
approximation property alone does not suffice.
On the real additive group
consider one frequency and the squared seminorm
\[
            Q_0(F)=g\,|\widehat F(1)|^2,\qquad g=3/2
\]
on smooth real compactly supported functions.
The square root is translation invariant,
invariant under inversion and submultiplicative
for convolution since $g\ge1$. For every $F$
we have \eqref{eq:latmargin} with this squared
seminorm. Indeed take a nonnegative smooth
compactly supported bump $U$ with
$\widehat U(1)\ne0$. If $\widehat F(1)\ne0$,
there is a fixed positive multiple of $U$
whose translates along a progression of step
$2\pi$ have transform $-\widehat F(1)$ at one.
Choose two disjoint such translates sufficiently
far to the right that their summed $M_-$ is at
most $\alpha$. Their summed $M_+$ is then finite,
their minimum is zero and the spectral error
is exactly zero. For $\widehat F(1)=0$ take
zero corrections. But for nonnegative $A$
normalized by $|\widehat A(1)|=1$ all moments
are $g$, so $D_{2,0}=g(g-1)(g-2)<0$.
This example concerns only the correction and
convolution estimates. It does not satisfy
the full scalar spectral law of
Theorem~\ref{thm:latcentral}.

\subsection{The ordinary section and degree calculation}
\label{sec:latslope}

\sectionopening{In this subsection, we reduce the
ordinary formulas in \eqref{eq:latsections} to a
joint rank formula, a degree bound and a local
loss inequality \eqref{eq:latloss}
(Proposition~\ref{prop:latrochelem}); this is
where \eqref{eq:latmargin} of
Subsection~\ref{sec:latmargin} enters the
geometry. The loss inequality is treated in
Subsection~\ref{sec:latmerge} and
Section~\ref{sec:latlocalrules}.}

For a ranked lattice with supermodular finite
degree as in Subsection~\ref{sec:latincidence},
assume $\deg 0=0$ and $h_v<\infty$ for every
$v>0$. Since a supremum need not be attained,
set
\[
    \deg_\infty U=\lim_{v\to\infty}
                            (h_v(U)-v r(U)).
\]

\begin{lemma}\label{c19:lem-regular}
The limit $\deg_\infty U$ exists and is finite,
and for every $v>0$,
\begin{equation}\label{eq:latregular}
       \deg U\le\deg_\infty U\le h_v(U)-v r(U).
\end{equation}
Replacing $\deg$ by $\deg_\infty$ in the
supremum does not change $h_v$; the functions
$h_v$ and $\deg_\infty$ are supermodular; and if
$\deg Y\le-c r(Y)$ for all $Y\le U$, then
$\deg_\infty Y\le-c r(Y)$ for all $Y\le U$.
\end{lemma}
\begin{proof}
The function $v\mapsto h_v(U)-v r(U)$ is monotone
with lower bound $\deg U$, giving the limit and
\eqref{eq:latregular}. Since $h_v(Y)\le h_v(U)$
for $Y\le U$, \eqref{eq:latregular} gives the
same $h_v$. For supermodularity of $h_v$ take
near-maximizers inside $U,V$, use the inequality
on their sum and intersection, and let the
errors decrease to zero. Subtracting $v r$
and taking limits gives supermodularity of
$\deg_\infty$. For the last assertion,
$h_v(Y)\le(v-c)r(Y)$ for $v\ge\max(c,0)$,
$v>0$, by applying the bound to all subobjects
of $Y$.
\end{proof}

We therefore work with $\deg_\infty$ for the
width descent, and write $\deg$ for it in what
follows. No equality of the two degrees on the
original lattice is needed.

For a matrix test $g$ put $\mu(g)=M_-(g)$ and
$\nu(g)=M_+(g)$. We say a nonnegative test $g$
admits bounds $(n,n')$ if
\eqref{eq:latmargin} holds for $F=g$ with
$\alpha=n-\mu(g)$ and $\alpha'=n'-\nu(g)$,
where $\alpha=0$ or $\alpha'=0$ is allowed. In
particular the zero
test admits $(0,0)$, and by
Proposition~\ref{prop:latmargin} for every
$n>\mu(g)$ some finite $n'$ is possible.
Reversing the bounds gives bounds for $g^*$ by
inversion, and sums admit summed bounds by
using products of lists. Increasing bounds is
permitted.

Consider a finite set $I$ of indices and a
symmetric array of nonnegative matrix tests
$\psi_{ij}$, meaning $\psi_{ji}=\psi_{ij}^*$,
with zero diagonal. Let $w_i>0$, and let $M$
have entries $\psi_{ij}$ off the diagonal and
$w_i-\sum_{j\ne i}\mu(\psi_{ij})$ on it.
Set $\chi(w,\psi)=\det_T M$. For a column
$f=(f_i)_{i\in I}$ of nonnegative matrix tests
write
\[
 \begin{gathered}
   W=\prod_{i\in I}w_i,\qquad
   a(f)=\sum_{i\in I}\nu(f_i),\qquad
   M_f=M-\operatorname{diag}(\mu(f_i)),\\
   \partial_M H=\left.\frac{d}{dt}\det_T(M+tH)
                                                    \right|_{t=0},\\
   \mathcal E_f(v)=(v-a(f))\det_T M_f-
                            \partial_{M_f}(f_i*f_j^*)_{ij}.
 \end{gathered}
\]
Here $w,\psi$ are implicit in $\mathcal E_f$.

\begin{lemma}\label{c19:lem-extra}
\begin{enumerate}[label=(\alph*)]
\item $\mathcal E_f(v)$ is the trace determinant
with an extra index of width $v$, column $f$ and
opposite row $f^*$.
\item For fixed $n_i\ge0$ there is $C$ depending
only on $w,\psi,n$ such that for all $f$ with
$\mu(f_i)\le n_i$,
\begin{equation}\label{eq:laterrest}
       |\mathcal E_f(a(f))|
                       \le C\sum_{i\in I}Q(f_i).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The permutations fixing the extra index give
the first term. In all other terms
delete the extra index and record its predecessor.
The cycle shortens by one, reversing the sign
and giving one factor $f_i*f_j^*$ in place
of the edge from $i$ to $j$. This is exactly
the indicated derivative.

(b) In each differentiated term all cycles
except the marked one are bounded by constants,
since the diagonal scalars lie in fixed bounded
intervals. By cyclicity the marked trace has
the form $T(f_i*f_j^* D)$ where $D$ is a
product of fixed tests and bounded scalars,
possibly the identity. Its modulus is at most
$C'\|f_i\|_T\|f_j\|_T$. To see this, rotate
the factors to $T(f_j^* D f_i)$, apply matrix
Cauchy--Schwarz with weights $n_\lambda/2$
and use that multiplication by each fixed test
$g$ has operator norm at most $\|g\|_1$ in
every $F_\lambda$. Summation and $2xy\le x^2+y^2$
give \eqref{eq:laterrest}.
\end{proof}

\begin{proposition}\label{prop:latrochelem}
Fix $w,\psi$ and $n=(n_i)_{i\in I}$ with
$n_i\ge0$. For each column $g$ of nonnegative
bounded compactly supported measurable functions
with $\mu(g_i)\le n_i$, suppose subobjects $X(g)$
of a common ranked lattice are given, with
the following properties.
\begin{enumerate}
\item We have the joint rank formula
\begin{equation}\label{eq:latjoint}
             W r(X(g))=\det_T M_g .
\end{equation}
If $g,g'$ differ in a single coordinate and
$\max(g,g')$ is admissible, then
$X(\max(g,g'))=X(g)\cap X(g')$. It suffices to
allow finite minima and maxima of the test
functions in this hypothesis.
\item The subobjects below $X(0)$ used for
the test columns have a common degree on a
sublattice closed under finite sums and
intersections as above, with $\deg X(0)=0$ and
\begin{equation}\label{eq:latupperdegree}
     \deg Y\le-a(g)r(Y)\qquad (Y\le X(g)).
\end{equation}
\item If a nonnegative test is added at one
coordinate, passing from an admissible test
column $g$ to another $g'$, then as $u\to\infty$
\begin{equation}\label{eq:latloss}
  W\big(h_u(X(g))-h_u(X(g'))\big)
           \le \mathcal E_g(u)-\mathcal E_{g'}(u)+o(1).
\end{equation}
\end{enumerate}
For any column $f$ whose entries admit bounds
$(n_i,n'_i)$ we have
\begin{equation}\label{eq:latrochelem}
 W\deg_\infty X(f)=\mathcal E_f(0),\qquad
 W h_v(X(f))=\mathcal E_f(v)\qquad
                              (v>\textstyle\sum_i n_i').
\end{equation}
\end{proposition}
\begin{proof}
\proofstep{The defect $\delta$}
In this proof use the replacement degree of
Lemma~\ref{c19:lem-regular}. It preserves the zero degree
of $X(0)$ by \eqref{eq:latupperdegree}. Put
\[
    \delta(g)=W\deg_\infty X(g)-\mathcal E_g(0).
\]
By \eqref{eq:latjoint} this is the limit of
$W h_u(X(g))-\mathcal E_g(u)$ as $u\to\infty$.
Thus \eqref{eq:latloss} gives $\delta(g)\le\delta(g')$.
Starting with the zero column gives $\delta(g)\ge0$.
From \eqref{eq:latjoint} and \eqref{eq:latupperdegree},
\[
 \begin{aligned}
 0\le \delta(g)+ W\big(-a(g)r(X(g))-\deg_\infty X(g)\big)
     &=-\mathcal E_g(a(g))\\
     &\le C\sum_i Q(g_i).
 \end{aligned}
\]
Both terms on the left are nonnegative.
Enlarge each $f_i$ by a correction of arbitrarily
small resulting energy keeping $\mu\le n_i$.
Monotonicity now gives $\delta(f)=0$.

\proofstep{Near-maximizers have full rank}
Write $B=X(f)$, $b_0=\sum_i n'_i$ and fix
$v>b_0$. We claim every sequence approaching
the supremum $h_v(B)$ has ranks approaching
$r(B)$. For $\gamma>0$ take $Y\le B$ with
$\Phi_v(Y)=\deg_\infty Y+v r(Y)\ge h_v(B)-\gamma$.
For a column $g\ge f$ within both bounds
$(n_i,n_i')$ put
$A=X(g)\le B$, using the intersection rule.
Supermodularity gives
\[
 \begin{aligned}
 \gamma&\ge\Phi_v(Y+A)-\Phi_v(Y)
                    \ge\Phi_v(A)-\Phi_v(Y\cap A)\\
       &\ge (v-b_0)\big(r(A)-r(Y\cap A)\big)
                         -(C/W)\sum_i Q(g_i).
 \end{aligned}
\]
Here the last inequality uses the preceding
bound on $-\deg_\infty A-a(g)r(A)$ and the
degree bound for $Y\cap A$.

\proofstep{Corrections}
Fix $\eta>0$ and take the numbers $J_i$ of
corrections for each $f_i$ in
\eqref{eq:latmargin} with
$\alpha=n_i-\mu(f_i)$, $\alpha'=n_i'-\nu(f_i)$.
Choose $g_{ij}=f_i+U_{ij}$ of energy at most
$\epsilon$, $1\le j\le J_i$, and put
$p_i=\min_j g_{ij}$. Then
\begin{equation}\label{eq:latfullproduct}
          X(p)=\sum_{(j_i)\in\prod_i\{1,\ldots,J_i\}}
                                      X((g_{ij_i})_i).
\end{equation}
In one coordinate the join for two entries is
contained in the object for their minimum.
Ranks are equal by modularity,
\eqref{eq:latjoint} and affinity in the mass of
that coordinate, since the sum of the masses
of maximum and minimum equals the sum of the
original masses. Strict rank increase gives
equality. Iterate over entries and coordinates.
All intermediate maxima satisfy $\mu\le n_i$,
and the joint formula includes the
possibly nonsmooth minima of other coordinates.
No degree estimate for such minima is required.

\proofstep{The rank estimate}
Now $0\le r(B)-r(X(p))\ll\eta$ by
\eqref{eq:latjoint}, since the determinant is
a polynomial of the masses on a fixed compact
box and $0\le\mu(p_i)-\mu(f_i)\le\eta$.
The function $A\mapsto r(A)-r(A\cap Y)
=r(A+Y)-r(Y)$ is subadditive under joins by
modularity. Since $r(Y)\ge r(X(p)\cap Y)$,
$r(B)-r(Y)$ is bounded by $r(B)-r(X(p))$
plus this excess for $X(p)$. Hence for a
constant $C_0$ independent
of $\eta,\epsilon,\gamma$,
\[
 r(B)-r(Y)\le C_0\eta+
       \left(\prod_i J_i\right)
           \frac{\gamma+C |I|\epsilon/W}{v-b_0}.
\]
First let $\epsilon$ and $\gamma$ tend to zero
at fixed $\eta$, then let $\eta$ tend to zero.
The numbers $J_i$ were fixed before either
of the first limits. This proves the claim.

\proofstep{Conclusion}
For $u>v$, evaluating $\Phi_u$ on such a
maximizing sequence gives $h_u(B)\ge h_v(B)+(u-v)r(B)$, and the
reverse inequality follows since every subobject
has rank at most $r(B)$. Let $u\to\infty$ after
subtracting $u r(B)$ and use $\delta(f)=0$ to
obtain the second assertion of
\eqref{eq:latrochelem}.
\end{proof}

\subsection{Variation under one added edge}
\label{sec:latmerge}

\sectionopening{In this subsection, we prove the
determinant identities of
Lemmas~\ref{c19:lem-double} and~\ref{c19:lem-merge},
which govern both \eqref{eq:latloss} of
Subsection~\ref{sec:latslope} and
\eqref{eq:latsingleedge} of
Subsection~\ref{sec:latincidence}. They are
used in Section~\ref{sec:latlocalrules}.}

Consider two indices
$y,c$ of widths $a,u$. The edge from $y$ to
$c$ has entry $g$. On the remaining indices
$i$ let $P_i$ be the entries from $i$ to $y$
and $F_i$ the entries from $i$ to $c$. Keep all
reverse entries adjoint. Let $M$ be the matrix
on the remaining indices retaining the diagonals
of the full matrix, thus subtracting the masses
of both $P_i$ and $F_i$ as well. Write
\[
    r=\det_T M,\quad D(H)=\partial_M H,\quad
    a_0=a-\sum_i\nu(P_i),\qquad u_0=u-\sum_i\nu(F_i).
\]
For columns use $P F^*=(P_i*F_j^*)_{ij}$ and
$P g F^*=(P_i*g*F_j^*)_{ij}$.

\begin{lemma}\label{c19:lem-double}
If $D_u(g)$ is the trace determinant of the full
matrix, then
\begin{equation}\label{eq:latdoubleexpand}
 \begin{aligned}
 D_u(g)={}&r\big((a_0-\mu(g))(u_0-\nu(g))-Q(g)\big)\\
          &-(a_0-\mu(g))D(FF^*)-(u_0-\nu(g))D(PP^*)\\
          &+D(PgF^*+Fg^*P^*)+C ,
 \end{aligned}
\end{equation}
where $C$ is independent of $g$.
\end{lemma}
\begin{proof}
Two fixed indices and the single
two-cycle on them give the first line, since
$T(g^**g)=Q(g)$. Exactly one fixed index gives
the second line by deleting the moving one.
Two consecutive indices in a longer cycle
give the two ordered terms of the third line.
The two deletions preserve the sign. All
remaining terms are independent of $g$.
\end{proof}

For $z\in Z$ define the translate
\[
  R_z P_i(h)=e^{x(z)/2} P_i(hz^{-1}).
\]
It preserves $\mu$, multiplies $\nu$ by $e^{x(z)}$
and multiplies $Q$ by the same factor. Consequently
if $P_i$ admits bounds $(m_i,m_i')$, $R_z P_i$
admits $(m_i,e^{x(z)}m_i')$, by translating the
corrections and taking smaller tolerances in
\eqref{eq:latmargin}. Delete $y$ and replace
$F$ by $F+R_zP$, keeping width $u$ at $c$.
Denote the resulting determinant by $B_z(u)$.
The matrix on the other indices is still $M$,
so
\[
       B_z(u)=r\left(u_0-e^{x(z)}\sum_i\nu(P_i)\right)
                       -D((F+R_zP)(F+R_zP)^*).
\]
In particular the slope in $u$ is independent
of $z$. The function of $z$ is continuous by
the integral definition and absolute convergence
of the trace series, uniformly on compact sets
of translates. For nonnegative tests $H$ put
\[
               H_a(H)=(a-\mu(H))\nu(H)+Q(H).
\]
For another nonnegative test $\phi$ let
$d\omega_\phi(z)=e^{-x(z)/2}\phi(z)\,dz$.

\begin{lemma}\label{c19:lem-merge}
For nonnegative tests $g,\phi$,
\begin{equation}\label{eq:latmerge}
  D_u(g)-D_u(g+\phi)
     =r\big(H_a(g+\phi)-H_a(g)\big)
                   +\int_Z B_z(u)\,d\omega_\phi(z).
\end{equation}
\end{lemma}
\begin{proof}
We have
\[
 \int (F+R_zP)(F+R_zP)^*\,d\omega_\phi(z)
 =\mu(\phi)FF^*+\nu(\phi)PP^*+P\phi F^*+F\phi^*P^* .
\]
This follows from
$\int R_z P_i\,d\omega_\phi(z)=P_i*\phi$ and
$(R_z P_i)*(R_z P_j)^*=e^{x(z)}P_i*P_j^*$.
The identity passes through $D$ by linearity,
since the convolution factors are smooth of
fixed finite types with uniformly bounded
derivatives and common compact supports as $z$
ranges over the support of $\phi$. Substituting
in \eqref{eq:latdoubleexpand} gives
\eqref{eq:latmerge}.
\end{proof}
The quadratic term
$r(Q(\phi)-\mu(\phi)\nu(\phi))$ of the change is
contained in $r(H_a(g+\phi)-H_a(g))$.

The same identity holds for $X_J$ when $J$ is
disjoint from the added leaf $y$, no edges
from $J$ are present and the centres contain
$c$. Define $X_J$ for more
general arrays by adding $A$ from each leaf in
the summation subset to all centres, with the
opposite adjoint entries and the corresponding
diagonal changes. Take the defining linear
combination of \eqref{eq:latmerge}. None of the
couplings added in this combination changes
$P$ or $g$, so the modified column after
deleting $y$ is the same as first modifying
the column and then inserting the couplings.
Now $B_z(u)$ denotes $X_J$ of the smaller
array, $r$ its slope. In general the latter
array has entries between centres even when
the initial array was bipartite.

\section{Local rules for the rank calculation}\label{sec:latlocalrules}

\sectionopening{In this section, we complete the reduction of
Sections~\ref{sec:latintegral} and~\ref{sec:latrankdet}. We reduce the rank
loss inequality to a local inclusion and an inequality for sections of a layer
(Lemma~\ref{lem:latlayer}), show in Theorem~\ref{thm:latsites} that local
rules imply both conditions of Theorem~\ref{thm:latquantization}, and give in
Proposition~\ref{prop:latflag} sufficient conditions for the first local rule
in terms of maximal slopes.}

\subsection{From small increments to a full edge}
\label{sec:latlayer}

\sectionopening{In this subsection, we reduce the
rank loss inequality \eqref{eq:latloss} to the
local inclusion \eqref{eq:latlayerincl} and the
inequality \eqref{eq:latlayertensor} for sections
of a layer (Lemma~\ref{lem:latlayer}). These
hypotheses involve geometric objects beyond the
energy. Section functions are those of ranked
lattices as in Subsection~\ref{sec:latslope}.
Subsection~\ref{sec:latsites} derives the
hypotheses from local rules.}

Fix $a>0$. For each bounded measurable nonnegative compactly
supported function $h$ with $\mu(h)<a$ let
$d\omega_h=e^{-x/2}h\,dz$ and let
$K_h$ be a subobject satisfying
\[
      a r(K_h)=a-\mu(h),\qquad
      K_{\max(h,h')}=K_h\cap K_{h'}
\]
when the maximum has mass less than $a$.
For the nonnegative matrix tests assume
\begin{equation}\label{eq:latlayerkernel}
       a\deg_\infty K_h=-H_a(h),\qquad
       \deg Y\le-\nu(h)r(Y)\quad(Y\le K_h).
\end{equation}
We work with the replacement degree.

\begin{lemma}\label{c19:lem-singleline}
If $h$ admits bounds $(m,m')$ with $m<a$, then
\begin{equation}\label{eq:latsingleline}
       a h_\tau(K_h)=\tau(a-\mu(h))-H_a(h)
                                    \qquad(\tau>m').
\end{equation}
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:latrochelem}
with a single index of width $a$, $X(h)=K_h$,
and $\psi=0$. The determinant with the extra
index has value $u(a-\mu(h))-H_a(h)$ by the
two-cycle formula. Thus the limiting difference
in \eqref{eq:latloss} is zero by
\eqref{eq:latlayerkernel}, which gives that
hypothesis even before the conclusion of the
proposition. Also $\deg K_0=0$.
\end{proof}

Fix a width $\tau>0$. Call $h$ admissible
here if $\mu(h)<a$, $K_h$ belongs to the
degree lattice and
$h_\tau(K_h)=\deg_\infty K_h+\tau r(K_h)$.
The minimum of two admissible functions is admissible
if the maximum has mass less than $a$.
In fact $K_{\min(h,h')}=K_h+K_{h'}$ by the
same rank calculation as in
\eqref{eq:latfullproduct}, and being a maximizer
at $\tau$ passes to sums as proved in the
width descent.

Let $u=\tau+v$ with $v>0$, let $P>0$ be a
constant and $B$ a fixed subobject. Put
\[
       \Phi(h)=aP h_u(B\cap K_h),\qquad
       e(h)=a h_\tau(K_h).
\]
Take nonnegative tests $g,\phi$ admitting
bounds $(m,m')$ and $(n,n')$ where
$m+n<a$ and $m'+n'<\tau$. Fix a compatible
metric on $Z$. A layer near $z$ of size
$\delta$ consists of $g\le h\le h'\le g+\phi$
with $h'-h\le\delta$ and $h'=h$ off the
closed $\delta$-ball about $z$.

Suppose a continuous function $z\mapsto B_z(v)$
on the support of $\phi$ and a number $r$ are
given. Here $B_z(v)$ is a numerical function,
distinct from the subobject $B$. We impose the
following local condition. For each
$z\in\operatorname{supp}\phi$ and $\epsilon>0$
there are a subobject $Y$ and $\delta>0$ with
\begin{equation}\label{eq:latlocY}
             P h_v(Y)<B_z(v)+\epsilon,\qquad
             P r(Y)<r+\epsilon .
\end{equation}
For every layer near $z$ of size at most
$\delta$ with admissible endpoints, write
$K=K_h$, $K'=K_{h'}$. Require
\begin{align}
  B\cap K&\le K'+Y,\label{eq:latlayerincl}\\
  h_u\big((K'+(K\cap Y))/K'\big)
       &\le (r(K)-r(K'))h_v(Y)
                              +r(Y)h_\tau(K/K').
                              \label{eq:latlayertensor}
\end{align}
In these formulas $r(U)$ denotes rank and
the scalar $r$ in \eqref{eq:latlocY} is a
fixed coefficient. For an interval $U'\le U$
we use
\[
 h_s(U/U')=\sup_{U'\le X\le U}
       \big(\deg_\infty X-\deg_\infty U'
                         +s(r(X)-r(U'))\big).
\]
One sufficient condition for
\eqref{eq:latlayertensor} is that $K/K'$ and
$Y$ have positive slope measures of masses
$r(K)-r(K')$ and $r(Y)$ whose section functions
are $\int (s+t)_+\,d\lambda(t)$, and that for
the interval on the left this formula holds
with the convolution of the two measures.
Indeed integrate
$(\tau+v+t+t')_+\le(\tau+t)_++(v+t')_+$.
The assertion about the convolution of slopes
is itself a geometric hypothesis.

\begin{lemma}\label{lem:latlayer}
Under these hypotheses
\begin{equation}\label{eq:latlayerend}
 \Phi(g)-\Phi(g+\phi)
   \le\int B_z(v)\,d\omega_\phi(z)
      +r\big(\tau\mu(\phi)+H_a(g+\phi)-H_a(g)\big).
\end{equation}
In particular if $B_z(u)=B_z(v)+(u-v)r$,
the right side equals the right side of
\eqref{eq:latmerge} with that $B_z$ and slope.
\end{lemma}
\begin{proof}
\proofstep{One layer}
Fix a layer to which the local condition applies.
For $X\le B\cap K$ we have
$K'+X\le K'+(Y\cap K)$ by
\eqref{eq:latlayerincl} and modularity. To
verify the modular law, the inclusion
$K'+(Y\cap K)\le(K'+Y)\cap K$ for $K'\le K$
is equality by comparing ranks and using
$K'\cap(Y\cap K)=K'\cap Y$. Supermodularity
applied to $X,K'$ at width $u$ and taking
the supremum over $X$ now gives
\[
   h_u(B\cap K)-h_u(B\cap K')
            \le h_u\big((K'+(Y\cap K))/K'\big).
\]
By admissibility $h_\tau(K/K')=h_\tau(K)-h_\tau(K')$.
Combine the two local estimates and multiply
by $aP$. By shrinking the neighbourhood so
that $B_z(v)$ changes by at most $\epsilon$,
we obtain
\begin{equation}\label{eq:latlayerstep}
 \begin{aligned}
 \Phi(h)-\Phi(h')\le{}&
     \int (B_s(v)+2\epsilon)\,d\omega_{h'-h}(s)\\
             &+(r+\epsilon)(e(h)-e(h')).
 \end{aligned}
\end{equation}
The rank term uses $a(r(K)-r(K'))=\mu(h'-h)$
and $e(h)\ge e(h')$ for $h\le h'$.

\proofstep{Comparison functions}
Arbitrary subdivisions of $[g,g+\phi]$ need
not have admissible endpoints. At each $z$ choose a nonnegative matrix test
$q_z$ which is at most $\phi$ in a neighbourhood
of $z$ and at least $2\phi$ outside the allowed
ball. Finite-dimensional
continuous unitary representations separate
points of $K$: given a nonidentity element, choose a continuous function
on $K$ moved by its left translation. Convolve
on the right with a continuous probability bump
of sufficiently small support so the result is
still moved, by uniform convergence. This
convolution operator $C$ on $L^2(K)$ commutes
with all left translations and is compact, since
its continuous kernel is uniformly approximable
by kernels constant on the rectangles of a
finite measurable partition. The closed range
span of $C$ is the orthogonal complement of
$\ker(CC^*)$, and is spanned in closure by
positive eigenspaces of $CC^*$. Indeed if their
orthogonal complement carried a nonzero
restriction $D$ of this compact positive operator,
let $b=\sup_{\|v\|=1}\langle Dv,v\rangle>0$.
Cauchy--Schwarz for the positive form shows
$\|Dv\|^2\le b\langle Dv,v\rangle$. A maximizing
sequence of unit vectors therefore satisfies
$Dv_j-bv_j\to0$, and compactness gives a convergent
subsequence with unit eigenvector limit, a
contradiction. Each positive eigenspace is finite
dimensional by compactness and translation
invariant. Its unitary representation is
continuous by translation continuity in $L^2$,
which follows by approximation by continuous
functions as for $L^1$. Some such representation
is nontrivial on the chosen element.

It follows by compactness that on
$\operatorname{supp}\phi$ a finite sum of squared
absolute values of matrix-entry differences from
their values at $z$, together with the squared
position difference, vanishes at $z$ and has a
positive lower bound on the compact part where
the distance to $z$ is at least the allowed
radius, if this part is nonempty. Multiply by a large
constant and by $\phi$ to get $q_z$. Products
of matrix entries and conjugates are entries
of tensor products of unitary representations,
so this is indeed a matrix test. Choose finitely
many of the neighbourhoods where $q_z\le\phi$
covering the support of $\phi$. For each selected
$q_z$ take any fixed finite pair of bounds by
Proposition~\ref{prop:latmargin}.

\proofstep{Descent in rounds}
Let $h_0=1/M$ with $M$ a sufficiently large
integer, in particular with $2h_0\|\phi\|_\infty$
at most every selected radius. Start with $g+\phi$ and lower the
current function one round at a time. For
$t=(M-2)h_0,(M-3)h_0,\ldots,0$ the current
function at the start of the round is at most
$g+(t+2h_0)\phi$. Take its successive minima
with the functions
\[
                         g+t\phi+h_0 q_z
\]
for the finite list of $z$. Each comparison
function admits strict bounds below $(a,\tau)$,
since $m+n<a$, $m'+n'<\tau$ and scaling by $h_0$
scales the bounds for $q_z$. The maximum of the
current and comparison functions is bounded by
$g+\phi+h_0q_z$, of mass less than $a$. Thus
each minimum is admissible. The change is
supported in the allowed ball, is at most
$2h_0\|\phi\|_\infty$, and is zero wherever
$\phi$ is zero. Consequently
\eqref{eq:latlayerstep} applies to the new
and old functions, in that order. The cover
gives the upper bound $g+(t+h_0)\phi$ at the
end of the round. The final function $h$ lies
between $g$ and $g+h_0\phi$.

\proofstep{Passage to the limit}
Both $e(h)$ and $\Phi(h)$ tend to their values
at $g$ as $h_0\downarrow0$. For $e$ use
monotonicity and \eqref{eq:latsingleline} at
$g$ and $g+h_0\phi$, whose heights are polynomial
in $h_0$ by the matrix formula. For $\Phi$
use the bound
\[
  0\le h_u(B\cap K_g)-h_u(B\cap K_h)
                          \le h_u(K_g)-h_u(K_h).
\]
In fact $h_u$ is supermodular, and
$(B\cap K_g)+K_h\le K_g$. The same argument
as for $e$ applies since $u>\tau$. Summing
\eqref{eq:latlayerstep} telescopes both scalar
differences and replaces the function in the
integral by $g+\phi-h$. Let $M\to\infty$,
using $0\le g+\phi-h\le\phi$ and boundedness
of $B_z(v)$ on the support. Let $\epsilon\to0$
and substitute
$e(g)-e(g+\phi)=\tau\mu(\phi)+H_a(g+\phi)-H_a(g)$.
This proves \eqref{eq:latlayerend}.
\end{proof}

\subsection{Sufficient local rules for the rank calculation}
\label{sec:latsites}

\sectionopening{In this subsection, we state local
rules (1)--(5) for the determinant argument of
Subsections~\ref{sec:latincidence}--\ref{sec:latmerge}
and~\ref{sec:latlayer}, and prove in
Theorem~\ref{thm:latsites} that they imply both
conditions of Theorem~\ref{thm:latquantization};
the single-edge comparison
\eqref{eq:latsingleedge} follows by induction on a
smaller system of indices. The rules are
hypotheses; they contain data on leading terms of
sections and simultaneous specializations absent
from the axioms on $Q$.
Subsection~\ref{sec:latflag} gives sufficient
conditions for rule~(1).}

Work in a ranked lattice with a top object
$\mathbf 1$ of rank one. Use the supermodular
degree of \eqref{eq:latregular}, with degree
zero at zero and nonpositive where defined.
We distinguish the domains of the operations.
The ambient lattice carries rank. In it take a
sublattice $\mathcal B$, containing zero and
$\mathbf1$, with finite degree. All degree
inequalities, competitors in section suprema
and intervals for those suprema are taken in
$\mathcal B$. In particular, use the replacement
degree of \eqref{eq:latregular} also in the
interval hypotheses. Equality of the absolute
section functions before and after replacement
need not imply equality on intervals. A further
sublattice $\mathcal A\subset\mathcal B$ contains
the constants and the kernels for matrix tests.
Only on $\mathcal A$ will we need actual section
objects. The domains are fixed as the section
width varies.

Suppose each object under consideration
can be supported on a specified finite set of
indices. A larger support set is
allowed. Intersections and sums can be supported
on the union, and zero and $\mathbf1$ on the
empty set. Some objects are called constant,
including zero and $\mathbf1$. They have degree
zero and are closed under the finite lattice
operations. Assume arbitrarily many distinct
indices are available, with the following rules.

\begin{enumerate}[label=(\arabic*)]
\item For disjoint supports,
$r(X\cap Y)=r(X)r(Y)$. For $K'\le K$ supported
on one set and $Y$ supported away from that
set, all three in $\mathcal B$, assume
\eqref{eq:latlayertensor} for
$\tau,v\ge0$, $u=\tau+v$, with $h_0$ interpreted
by the same supremum. We require only the
inequality for these layers, including the
case $K'=0$. We also assume for each fixed
object $X$ and width $v>0$, for $X,Y_j$ in
$\mathcal B$, that
\begin{equation}\label{eq:latcontinuitysite}
 \limsup_{j\to\infty}h_v(Y_j)\le h_v(X)
       \quad\text{if } r(Y_j)-r(Y_j\cap X)\to0 .
\end{equation}
\item At the index $i$ of width $w>0$ there are
objects $K_i(w,h)$ supported at $i$ for
all bounded nonnegative compactly supported
measurable functions $h$, including those with
$\mu(h)\ge w$. It suffices here to have finite
maxima and minima of the nonnegative matrix
tests. For these general functions we ask only
for rank and intersection data:
\[
  w r(K_i(w,h))=(w-\mu(h))_+,\qquad
  K_i(w,\max(h,h'))=K_i(w,h)\cap K_i(w,h').
\]
For
nonnegative matrix tests of mass less than $w$,
$w\deg_\infty K_i(w,h)=-H_w(h)$.
\item For $X\in\mathcal A$ supported away from $i$ there
is a constant section object $\Gamma_i(w,X)$
supported on the union of the support of $X$
and $\{i\}$. It preserves intersections, fixes
constant objects supported away from $i$, and
has rank $h_w(X)/w$. For distinct indices and
nonnegative matrix tests we have
\begin{equation}\label{eq:latsym}
     \Gamma_j(v,K_i(w,h))=\Gamma_i(w,K_j(v,h^*)).
\end{equation}
\item Given finitely many indices $i\in I$ with
widths $w_i$, functions $g_i$ with
$\mu(g_i)<w_i$, and a fixed constant object $X$, there
are constant objects $Q_i$ supported at $i$
such that
\begin{align}
 r\left(X\cap\bigcap_{i\in I} K_i(w_i,g_i)\right)
        &=r\left(X\cap\bigcap_{i\in I}Q_i\right),
                                   \label{eq:latfreeze}\\
 w_i r(\Gamma_i(w_i,Y)\cap Q_i)
                &=h_{w_i-\mu(g_i)}(Y)
                                   \label{eq:latfreezeone}
\end{align}
for every $Y\in\mathcal A$ supported away from $i$.
The first equality is simultaneous for the
prescribed $X$. Separate rank equalities at
single indices do not express it.
\item At distinct indices $y,i$ of widths $a,w_i$
let $P_i,F_i$ be nonnegative matrix tests.
For each $z\in Z$ and $\eta>0$ there is a
$Y_i\in\mathcal B$ supported at $i$ with
\begin{equation}\label{eq:latleadingex}
    r(Y_i)-r(Y_i\cap K_i(w_i,F_i+R_zP_i))\le\eta
\end{equation}
such that for every sufficiently thin layer
$h\le h'$ near $z$,
\begin{equation}\label{eq:latleadinginc}
 \Gamma_y(a,K_i(w_i,P_i))\cap K_y(a,h)
                  \cap K_i(w_i,F_i)\le K_y(a,h')+Y_i .
\end{equation}
Here thin means small enough both in the
supremum norm of $h'-h$ and in the radius
of its support about $z$, as in
Subsection~\ref{sec:latlayer}. We need the rule
only for the layers used there.
\end{enumerate}

In Subsection~\ref{sec:latlayer} we take admissibility
to include $K_h\in\mathcal B$. The pairwise
minimum used in the subdivision again has its
kernel there, being a sum when the maximum
has mass below the width. The intermediate
functions of \eqref{eq:latfullproduct} require
only rank. Thus no finite degree on the whole
class of measurable functions is presupposed.

\begin{theorem}\label{thm:latsites}
The preceding local rules and the assumptions
of Theorem~\ref{thm:latcentral} imply both
conditions of Theorem~\ref{thm:latquantization}.
In particular \eqref{eq:latentire} gives an
entire reflected function for every actual
character of $Z$.
\end{theorem}

\begin{proof}
\proofstep{Distributivity}
For $K$ supported at one index and $U,V$ supported
away from it,
\begin{equation}\label{eq:latdistrib}
          (K+U)\cap(K+V)=K+(U\cap V).
\end{equation}
The right side is contained in the left, and
the ranks agree by modularity, since
$r(K+U)=r(K)+(1-r(K))r(U)$ and the same holds
for $V,U+V,U\cap V$. Iterate for finite
intersections.

\proofstep{Sections of sums}
For $X,Y$ with disjoint supports away from $i$,
with $Y$ constant, we have
\begin{equation}\label{eq:latjoinsection}
       \Gamma_i(v,X+Y)=\Gamma_i(v,X)+Y .
\end{equation}
The right side is contained in the left by
monotonicity. We have $h_v(X+Y)\le h_v(Y)+h_v((X+Y)/Y)$
by supermodularity as in the proof of
Lemma~\ref{lem:latlayer}. Use
\eqref{eq:latlayertensor} with $K=\mathbf1$,
$K'=Y$, $\tau=0$ and the independent object $X$.
Since $h_0(\mathbf1/Y)=0$,
\[
       h_v(X+Y)\le v r(Y)+(1-r(Y))h_v(X).
\]
Dividing by $v$ bounds the rank on the left
of \eqref{eq:latjoinsection} by that on the
right, as needed.

\proofstep{Degree bounds for kernels}
For a test $h\ge0$,
\[
  \deg Y\le-\nu(h)r(Y)\qquad(Y\le K_i(w,h)).
\]
This is immediate for $\nu(h)=0$.
Otherwise use a new index $j$ of width $\nu(h)$.
By \eqref{eq:latsym} its section object for
$K_i(w,h)$ is zero since $K_j(\nu(h),h^*)$
has rank zero. Thus $h_{\nu(h)}(K_i(w,h))=0$.
Intersecting kernels at distinct indices adds
these upper bounds on slopes, since
\eqref{eq:latlayertensor} with $K'=0$ implies
$h_{\tau+v}(K\cap Y)=0$ if $h_\tau(K)=h_v(Y)=0$.
This proves \eqref{eq:latupperdegree} for every
subobject of the joint kernel, and
\eqref{eq:latlayerkernel} at one index.

\proofstep{Section and rank formulas}
For a symmetric array $\psi$ on $I$ write
\[
   D_I(w,\psi)=\bigcap_{i\ne j}
             \Gamma_j(w_j,K_i(w_i,\psi_{ij})),\qquad
   V_I(w,\psi)=\left(\prod_{i\in I}w_i\right)
                                       r(D_I(w,\psi)).
\]
Use $\mathbf1$ for an empty intersection.
Write
$X(g)=D_I(w,\psi)\cap\bigcap_{i\in I}K_i(w_i,g_i)$.
On adding one more index $c$ of width $u$ with
incident column $f_i=\psi_{ic}$, the resulting
$D$ is $\Gamma_c(u,X(f))$ by
\eqref{eq:latsym}, preservation of intersections
and invariance of $D_I$ under $\Gamma_c$.
More generally for an object $N$ supported
away from $c$ we have
\begin{equation}\label{eq:latsectionsite}
       u W r(\Gamma_c(u,N)\cap D_{I\cup\{c\}})
                             =W h_u(N\cap X(f)),
          \qquad W=\prod_{i\in I}w_i .
\end{equation}

For admissible masses $\mu(g_i)<w_i$,
the two specialization formulas give
\begin{equation}\label{eq:latjointsite}
       W r(X(g))=V_I\big((w_i-\mu(g_i))_i,\psi\big).
\end{equation}
Use \eqref{eq:latfreeze} with $X=D_I$ and keep
the resulting $Q_i$ fixed. Remove them one by
one. At the step removing $Q_c$ express the
current $D_I$ as $\Gamma_c(w_c,X(f))$ using
the current widths at all other indices.
Intersecting with the other remaining $Q_i$
can be done inside $\Gamma_c$, since they are
constant and supported away from $c$.
Equation \eqref{eq:latfreezeone} therefore
permits deletion of $Q_c$ and replacement
of $w_c$ by $w_c-\mu(g_c)$, with the same
rank multiplied by the product of the current
widths on each side, by \eqref{eq:latsectionsite}.
Iteration proves \eqref{eq:latjointsite}.

\proofstep{The local inclusion in the presence of other equations}
We apply rule~(5) in a form used twice
below. Take the data of
Subsection~\ref{sec:latmerge} on the indices $y,c$
and the remaining set $I$. In this calculation
write $P=\prod_{i\in I}w_i$. Let $N,N'$ be
independent of the width at $c$, both supported
away from $c$, with $N'$ also supported away
from $y$. Require
\begin{equation}\label{eq:latNJ}
                  N\le K_y(a,g+\phi)+N'.
\end{equation}
For $N=N'=\mathbf1$ this is automatic.
Set
\[
 \begin{aligned}
 B={}&N\cap D_{I\cup\{y\}}\cap
                               \bigcap_{i\in I}K_i(w_i,F_i),\\
 X_z={}&N'\cap D_I\cap
                         \bigcap_{i\in I}K_i(w_i,F_i+R_zP_i).
 \end{aligned}
\]
The remaining array on $I$ is unchanged.
Suppose that on the support of $\phi$ the
smaller calculation has given
\begin{equation}\label{eq:latmergedknown}
     P h_{v'}(X_z)=B_z(v')=B_z(v)+(v'-v)r
                                        \qquad(v'\ge v)
\end{equation}
for some $v>0$, with $B_z(v)$ continuous in $z$.
Here $r$ is independent of $z$. Dividing by
$v'$ and taking the limit gives $P r(X_z)=r$.

Fix $z\in\operatorname{supp}\phi$ and use
\eqref{eq:latleadingex}
for all $i$ with the same sufficiently small
$\eta$. Take
$Y=N'\cap D_I\cap\bigcap_i Y_i$, supported
away from $y$. The excess $r(Y)-r(Y\cap X_z)$
is at most $|I|\eta$. Indeed imposing each
$K_i(w_i,F_i+R_zP_i)$ on a subobject of
$Y_i$ lowers the rank by at most the excess in
\eqref{eq:latleadingex}, by rank modularity.
Thus \eqref{eq:latlocY} follows from
\eqref{eq:latcontinuitysite} and
\eqref{eq:latmergedknown} for $\eta$ sufficiently
small. After choosing the $Y_i$, take the
minimum of their finitely many positive size
thresholds, or any positive size if $I$ is
empty. For each allowed layer $h\le h'$ below
this threshold put $K'=K_y(a,h')$. By
\eqref{eq:latleadinginc}, $B\cap K_y(a,h)$
is contained in $K'+Y_i$ for all $i$.
It is contained in $K'+D_I$, and also in
$K'+N'$ by \eqref{eq:latNJ} and $h'\le g+\phi$.
Equation \eqref{eq:latdistrib} combines these
inclusions to give \eqref{eq:latlayerincl}.
The second local inequality
\eqref{eq:latlayertensor} holds by disjoint
support. This proves that Lemma~\ref{lem:latlayer}
applies provided $g,\phi$ have the stated strict
bounds. In particular the numerical loss is at
most the right side of \eqref{eq:latmerge}.
The proof requires \eqref{eq:latmergedknown}
only on the smaller set of indices.

\proofstep{Ordinary volume by induction}
Say an array has sufficient widths if there
are bounds $(m_{ij},m_{ji})$ for each directed
entry, with $\sum_{j\ne i}m_{ij}<w_i$ for every
$i\in I$. We prove
\[
             V_I(w,\psi)=\chi(w,\psi)
\]
in this range, together with
\eqref{eq:latrochelem} for every extra column
with bounds $n_i$ such that
$n_i+\sum_{j\ne i}m_{ij}<w_i$. Induct on
$|I|$. On the empty set the assertion is
$h_v(\mathbf1)=v$ and $r(\mathbf1)=1$, since
the top object is constant.
For a nonempty set first obtain the volume
formula by removing one index $c$. Its incident
column has bounds $m_{ic}$ and reverse bounds
$m_{ci}$ with $\sum_i m_{ci}<w_c$. Apply the
induction hypothesis for that column at $v=w_c$
and \eqref{eq:latsectionsite} with $N=\mathbf1$.
The extra-index determinant identity gives
the desired volume.

For an additional column, the volume just
proved with widths $w_i-\mu(g_i)$ gives
\eqref{eq:latjoint} by \eqref{eq:latjointsite}.
The intersection rule and \eqref{eq:latupperdegree}
hold, and $X(0)=D_I$ is constant. To prove
\eqref{eq:latloss} let $y$ be the coordinate
where an entry $g$ is replaced by $g+\phi$.
Use Subsection~\ref{sec:latmerge} with $c$ the
extra index of variable width $u$, $a=w_y$
and $I\setminus\{y\}$ the remaining set.
The entries to $y$ from there are denoted $P_i$,
and the other entries of the column are $F_i$.
For $i\ne y$ choose bounds for $F_i$ with
first component just above $\mu(F_i)$, so that
adding $m_{iy}$ to it still leaves the strict
width inequality on deleting $y$. This is
possible since $n_i+\sum_{j\ne i}m_{ij}<w_i$.
For the merged entries $F_i+R_zP_i$ the new
first bounds suffice, and their second bounds
are uniformly finite for $z$ in the compact
support of $\phi$, by the translation rule.
The smaller induction hypothesis now gives
\eqref{eq:latmergedknown} for the corresponding
ordinary determinant at every $v'$ above one
fixed positive $v$ chosen strictly larger than
the sum of the second bounds. Here
$N=N'=\mathbf1$.
Also $g,\phi$ admit first bounds with sum less
than $a$ since $\mu(g+\phi)\le n_y<a$. Their
second bounds have sum less than $\tau=u-v$
for all sufficiently large $u$.
The local calculation and \eqref{eq:latmerge}
give \eqref{eq:latloss}, even with zero error
for these $u$. Proposition~\ref{prop:latrochelem}
finishes this induction.

\proofstep{The simultaneous intersections}
Return to $k$ centres and $N$ leaves from
Subsection~\ref{sec:latincidence}. Use $a=1+b$
for the leaf width and fix bounds $(m,m')$
for $A$ with $km<a$, as after
Proposition~\ref{prop:latmargin}. Put
$K_l=K_l(a,A)$ for a leaf $l$. Define
\[
 N_J=\bigcap_{p:J\to C}\ \sum_{i\in C}
           \Gamma_i\left(w_i,\sum_{\substack{l\in J\\p(l)=i}}
                                                K_l\right).
\]
For a centre $c$ let $N_J^{(c)}$ be the same
expression omitting the operator $\Gamma_c$
on its summand, leaving its argument unchanged.
In particular $N_J^{(c)}$ is independent of
$w_c$ and supported away from $c$. For both
versions the empty set gives zero, and adding
a leaf increases the object by restriction of
each assignment. We have
\begin{equation}\label{eq:latsecant}
 N_J=\Gamma_c(w_c,N_J^{(c)}),\qquad
 N_{J+l}^{(c)}\le K_l+N_J^{(c)}
                                    \quad(l\notin J).
\end{equation}
For the first equality apply \eqref{eq:latjoinsection}
inside each assignment, since the other summands
are constant and use indices disjoint from the
leaves assigned to $c$. Then use preservation
of intersections. For the second, take only the
assignments sending $l$ to $c$ and distribute
the sum with $K_l$ over their intersection
using \eqref{eq:latdistrib}.

For $E$ as above take $D_E=D_{C\cup L}(w,\psi)$
for the indicated edge entries. In particular
$V(\varnothing)=W$. An object satisfying all
edges from $l$ to the centres lies in $N_{J+l}$,
since in each assignment the summand for the
centre receiving $l$ contains the corresponding
edge object. In the description with $\Gamma_c$
omitted the analogous assertion holds for the
object with all other edges imposed and the
single kernel $K_l$ at the missing coordinate.
Indeed in the assignment sending $l$ to $c$
that summand contains $K_l$ itself. These are
precisely the inclusions needed in
Subsection~\ref{sec:latincidence}. With $D_E$
for $S\times C$ written as $\Gamma_c(w_c,F_S)$,
the object $F_S$ is the intersection of the
remaining edge objects and the kernels $K_l$
for $l\in S$. Thus $F_S$ decreases with $S$.
The first line of \eqref{eq:latsections} follows
from \eqref{eq:latsectionsite} and
\eqref{eq:latsecant} with $B_J=N_J^{(c)}$.
For $|S|\le k$, centre widths at least
$d=km'+1$ give sufficient widths in the
ordinary calculation. Its column formula
gives the second line of \eqref{eq:latsections},
including the affine expression for the degree.

\proofstep{The comparison at large widths}
Let $\Lambda\ge0$. To allow the smaller
calculations of \eqref{eq:latmergedknown},
permit entries between centres with bounds
$(\Lambda,\Lambda)$, no edges between leaves,
and any entries from leaves to centres admitting
$(m,m')$. Denote an array by $\psi$, and write
$R_J(\psi)$ for the weighted rank of $N_J\cap D$
on this array. When every entry from $J$ is
zero, define $X_J(\psi)$ as after
\eqref{eq:latmerge}, adding the fixed test $A$
from each selected leaf to every centre.
Set
\[
 \begin{aligned}
   L_0&=\max\big(m',\ \max_{z\in\operatorname{supp}A}
                                                   e^{x(z)}m\big),\\
   U_j(N,\Lambda)&=1+j+k(\Lambda+2jL_0)+(N+j)m'.
 \end{aligned}
\]
We claim that for $|J|=j$, no entries from $J$
and centre widths at least $U_j(N,\Lambda)$,
\begin{equation}\label{eq:latlargeexplicit}
                      R_J(\psi)=X_J(\psi).
\end{equation}
Here $N$ in $U_j$ denotes the number of leaves.
The induction on $j$ is simultaneous for
all $N\ge j$ and $\Lambda\ge0$.
Every array in this range has sufficient widths,
so its ordinary weighted rank is its determinant.
The assertion for $j=0$ holds because both
sides vanish.

Suppose the claim known for $j$. Take an
additional leaf $l$ with no incident edges.
As in Lemma~\ref{lem:latlarge}, add the edges
from $l$ one at a time. Consider a step at
centre $c$, with $y=l$, $g=0$ and $\phi=A$
in \eqref{eq:latmerge}. Keep the notation
$\psi$ for the current array, so $l$ may now
be attached to other centres. Its incident
entries $P_i$ are zero unless $i$ is another
centre and then are zero or $A^*$. In the
smaller array after deleting $l$ the entries
between centres admit bounds
$(\Lambda+2L_0,\Lambda+2L_0)$ by the translation
formula. The remaining leaf bounds are unchanged
and all entries from $J$ are still zero.
Use
\[
       v=U_j(N-1,\Lambda+2L_0),\qquad
       \tau=w_c-v .
\]
Since $w_c\ge U_{j+1}(N,\Lambda)$ we have
$\tau\ge1+2m'>m'$. The first bound $m<a$ also
holds. All other centre widths are at least
$v$. Apply the induction hypothesis on the
smaller array at every replacement width
$v'\ge v$ for $c$. By \eqref{eq:latsecant}
and \eqref{eq:latsectionsite} this gives
\eqref{eq:latmergedknown} with the number
$B_z(v')$ equal to the smaller $X_J$ and
with $N'=N_J^{(c)}$. Its affine dependence,
common slope and continuity follow from the
linear combination following \eqref{eq:latmerge}.

For the current larger array use
$N_{J+l}^{(c)}$ as the object $N$ in
\eqref{eq:latNJ}. That inclusion follows from
\eqref{eq:latsecant}. By \eqref{eq:latsectionsite}
the two quantities $\Phi(0),\Phi(A)$ in
Lemma~\ref{lem:latlayer} are exactly the two
weighted ranks for $J+l$ at this step. Hence
the rank decrease is at most the change in
$X_J$ for the same edge, by
\eqref{eq:latlayerend} and \eqref{eq:latmerge}.
This is the sufficient form of
\eqref{eq:latsingleedge}. Telescoping, the
lower bound by modularity and the recursion
\eqref{eq:latsecrec}, exactly as in
Lemma~\ref{lem:latlarge}, give the claim for
$j+1$. This proves \eqref{eq:latlargeexplicit}
with explicit thresholds, in particular for
the original edge sets.

\proofstep{Conclusion}
We now have the starting identities of the
width descent with the common threshold
$u=\max(d,U_N(N,0))$, as well as
\eqref{eq:latsections} for the required ranges.
Apply Proposition~\ref{prop:latlowerwidth},
Theorem~\ref{thm:latquantization} and
Proposition~\ref{prop:latentire}.
\end{proof}

\subsection{A criterion using maximal slopes}
\label{sec:latflag}

\sectionopening{In this subsection, we give
sufficient conditions, in terms of maximal
slopes, for the first local rule of
Subsection~\ref{sec:latsites}:
\eqref{eq:latcontinuitysite} in
Lemma~\ref{lem:latmonotone} and
\eqref{eq:latlayertensor} in
Proposition~\ref{prop:latflag}. This separates
tensor products from the passage to a lattice
with real ranks; the conditions concern the
objects themselves, independently of any
spectrum.}

First suppose that a lattice of rank at most
one with zero and top admits limits of increasing
and decreasing sequences (their joins and meets).
Assume strict increase, modularity and continuity
of rank for these limits. Let $d$ be a supermodular
degree with $d(0)=0$, $-\infty<d\le0$, upper
semicontinuous for the same limits. One may also
allow $d=-\infty$ by requiring the supermodular
inequality in the extended sense and working
with the sublattice of finite degree. Indeed a
sum or intersection of two finite-degree objects
still has finite degree. For $U,X$ put
\[
             e(U,X)=r(U)-r(U\cap X).
\]
This excess is increasing and submodular in
$U$. For the latter assertion use
$(U\cap X)+(V\cap X)\le(U+V)\cap X$ and
modularity. In either argument it varies on
nested pairs by at most their rank difference.

\begin{lemma}\label{lem:latmonotone}
In this setting $\deg_\infty X=d(X)$ for each
finite-degree $X$ and \eqref{eq:latcontinuitysite}
holds. On every interval with both endpoints
of finite degree and for every real $s$, the
function $d-sr$ has a largest maximizer.
\end{lemma}
\begin{proof}
\proofstep{Largest maximizers}
Any supermodular function bounded above, upper
semicontinuous for monotone limits, and finite
somewhere on the interval has a largest maximizer.
Indeed, let $M$ be its supremum. Take a sequence
of objects with errors at most $2^{-j}$ at step
$j$. The error on each finite join is at most
the sum of the errors by supermodularity, using
$M$ on the meet. Taking increasing joins within
each tail preserves the tail error bound. The
decreasing limit of these tail joins is therefore
a maximizer. Take maximizers with ranks tending
to the supremum of their ranks. Their countable
join is again a maximizer, by the same argument,
and has the greatest rank. Joining with any other
maximizer and using strict increase proves that
it is largest. This applies in particular to
$d-sr$.

\proofstep{The degree $\deg_\infty$}
For $t>0$ take the largest maximizer $V_t$ of
$d+t r$ on $[0,X]$. If $u>t$, replace $V_t,V_u$
by $V_t\cap V_u,V_t+V_u$. The total objective
increases by at least $(u-t)e(V_t,V_u)$. Hence
$V_t\le V_u$. Comparison with $X$ gives
$t(r(X)-r(V_t))\le-d(X)$. Thus $V_j$ increases
to $X$ along the positive integers. By upper
semicontinuity,
\[
 d(X)\le\lim_{j\to\infty}(h_j(X)-j r(X))
                   \le\limsup_{j\to\infty}d(V_j)\le d(X).
\]

\proofstep{Proof of \eqref{eq:latcontinuitysite}}
Fix $v>0$ and take the largest maximizer $U_n$
on the full lattice in
\[
 H_n=\sup_U \big(d(U)+v r(U)-n e(U,X)\big).
\]
This time, for $m>n$, replace $U_n,U_m$ by their
join and meet in that order. The first $n$ units
of penalty use submodularity of excess and the
remaining $m-n$ use monotonicity. Both new
objects are still maximizing, so $U_m\le U_n$.
Also $n e(U_n,X)\le v$, by comparison with zero.
The decreasing limit is contained in $X$.
Upper semicontinuity now shows that $H_n$
decreases to $h_v(X)$, since the latter is
always a lower bound. For every $Y$,
\[
                 h_v(Y)\le H_n+n e(Y,X).
\]
Take the upper limit along the sequence in
\eqref{eq:latcontinuitysite} at each fixed $n$,
then let $n$ increase.
\end{proof}

We next work on the finite-degree domain
$\mathcal B$ of Subsection~\ref{sec:latsites},
always with its replacement degree $d$. Say
that the slopes of an interval $A/B$ with
$B\le A$ are at most $s$ if
\[
 d(X)-d(B)\le s\big(r(X)-r(B)\big)
                              \qquad(B\le X\le A).
\]
This formulation includes intervals of rank
zero. Assume the following for two disjoint
sets of indices.
\begin{enumerate}[label=(\arabic*)]
\item Within either set, given an interval with
both endpoints supported there and any real
$s$, there is a maximizer of $d-sr$ supported
there, maximizing among all intermediate
objects. In Lemma~\ref{lem:latmonotone} it would
suffice that the largest maximizer preserve this
support. This last support assertion is additional.
\item For $B\le A$ supported on the first set and
$D\le C$ on the second, assume the disjoint
rank identity and put
\[
                J=(B\cap C)+(A\cap D).
\]
Require the degree formula and equality at this
sum,
\begin{align}
 d(A\cap C)&=r(A)d(C)+r(C)d(A),\nonumber\\
 d(J)&=d(B\cap C)+d(A\cap D)-d(B\cap D).
                                        \label{eq:latcornerd}
\end{align}
If the slopes of $A/B$ and $C/D$ are at most
$s$ and $t$, assume those of $(A\cap C)/J$
are at most $s+t$.
\end{enumerate}
The last assertion, a bound on maximal slopes,
is stronger than the mean-slope formula
obtained by subtracting degrees.

\begin{proposition}\label{prop:latflag}
These assumptions and \eqref{eq:latcontinuitysite}
imply \eqref{eq:latlayertensor} for nonnegative
$\tau,v$.
\end{proposition}
\begin{proof}
\proofstep{Flags and transposition}
For any increasing finite flag, the section
supremum of the full interval is at most the
sum of the section suprema of its successive
intervals. To split at $D$ replace each competitor
$X$ by $X\cap D$ and $X+D$, using supermodularity
and rank modularity. Also, for $B,H$ satisfying
$d(B+H)+d(B\cap H)=d(B)+d(H)$,
\begin{equation}\label{eq:lattranspose}
 h_u((B+H)/B)\le h_u(H/(B\cap H)).
\end{equation}
For $B\le X\le B+H$, supermodularity for $X,H$
and $X+H=B+H$ give
$d(X)-d(B)\le d(X\cap H)-d(B\cap H)$,
with equality for ranks. This proves the claim.
In particular take $B=K'$, $H=K\cap Y$
and use \eqref{eq:latcornerd} with $C=\mathbf1$,
$D=Y$ and $A=K$. It suffices to bound
$h_u((K\cap Y)/(K'\cap Y))$.

\proofstep{A flag on $K/K'$}
Fix an integer $m>0$. First maximize $d-mr$ on this
interval with the prescribed support, obtaining
$A_0$. Then
\[
      r(A_0)-r(K')\le -d(K')/m,
\]
and the slopes of $K/A_0$ are at most $m$.
Choose a decreasing mesh of thresholds
$m=s_0>s_1>\cdots>s_a=-\tau$ with successive
distances at most $1/m$. Given $A_{i-1}$,
maximize $d-s_i r$ in $[A_{i-1},K]$ to obtain
$A_i$, again keeping the support. On
$A_i/A_{i-1}$ the slopes are at most
$\sigma_i=s_{i-1}$, and
\[
 d(A_i)-d(A_{i-1})\ge s_i\Delta_i,\qquad
                     \Delta_i=r(A_i)-r(A_{i-1}).
\]
Append $A_{a+1}=K$ with cap $\sigma_{a+1}=-\tau$.
Adding the displayed inequalities and using
$A_a$ as competitor gives
\begin{equation}\label{eq:latflagmass}
       \sum_{i=1}^{a+1}(\tau+\sigma_i)_+\Delta_i
                       \le h_\tau(K/K')+1/m .
\end{equation}
Here we used $d(A_0)-d(K')\ge m(r(A_0)-r(K'))$
to extend the comparison down to $K'$.
For $Y/0$ use the same construction starting
with the cap zero and $C_0=0$, since degrees
are nonpositive. End at $-v$ and append $Y$,
using only the appended step when $v=0$. This
gives a flag $C_j$ of caps $t_j$ and increments
$\Delta'_j$ with
$\sum_j(v+t_j)_+\Delta'_j\le h_v(Y)+1/m$.

\proofstep{Refinement on intersections}
After the initial step from $K'\cap Y$ to
$A_0\cap Y$, refine the flag on intersections. Namely,
between $A_{i-1}\cap Y$ and $A_i\cap Y$
insert
\[
      H_j=(A_{i-1}\cap Y)+(A_i\cap C_j)
\]
in increasing order of $j$. For $X=A_i\cap C_j$,
\[
 H_{j-1}\cap X=(A_{i-1}\cap C_j)+(A_i\cap C_{j-1})
\]
by modularity. The equality of degrees needed
in \eqref{eq:lattranspose} for $H_{j-1},X$
follows by writing \eqref{eq:latcornerd} for
$H_j,H_{j-1}$ and this intersection and cancelling
the common terms. The transposed interval has
rank $\Delta_i\Delta'_j$ by the disjoint rank
formula. Here we use the maximum slope bound,
which makes its section at $u=\tau+v$ at most
\[
 \Delta_i\Delta'_j(u+\sigma_i+t_j)_+
 \le\Delta_i\Delta'_j
                  \big((\tau+\sigma_i)_++(v+t_j)_+\big).
\]
Summing and using \eqref{eq:latflagmass} gives
the desired right side of \eqref{eq:latlayertensor}
up to at most $2/m$.

\proofstep{The initial step}
Put $B=K'\cap Y$, $H=A_0\cap Y$. For
each fixed $R>u$ the initial step contributes at most
$h_R(H)-d(B)-Rr(B)$, since its competitors
contain $B$. We have $e(H,B)\le-d(K')/m$.
Equation \eqref{eq:latcontinuitysite} bounds
the upper limit of this contribution by
$h_R(B)-d(B)-Rr(B)$. Let $R$ tend to infinity
and use \eqref{eq:latregular} with the replacement
degree. This proves the assertion.
\end{proof}

\section{Volumes of section spaces and the triangle inequality}\label{sec:lattriangle}

\sectionopening{In this section, we give sufficient geometric conditions, in terms of
volumes of individual section spaces, for the energy assumptions of
Section~\ref{sec:latenergy}. Proposition~\ref{prop:latbasicvol} gives the basic
properties of the defect $D_f$ and of $E$, Proposition~\ref{prop:latvolsum}
proves $\sqrt{E(f+g)}\le\sqrt{E(f)}+\sqrt{E(g)}$ under local comparison
hypotheses, and Proposition~\ref{prop:latshiftsections} passes from integer
widths to real widths. Section~\ref{sec:latwidths} compares the residual
widths with the energy.}

\subsection{Volumes from individual section spaces}
\label{sec:latvolumes}

\sectionopening{In this subsection, we state the hypotheses on individual
section spaces (the kernels $K_i(f)$ and the section objects
\eqref{eq:latvolswap}), define the volume $V_f$, the defect $D_f$ and the
energy $E$ in \eqref{eq:latvol}--\eqref{eq:latvoldef}, and prove their basic
properties (Proposition~\ref{prop:latbasicvol}) and an approximation from
below (Lemma~\ref{lem:latvolbelow}). These are used in
Subsections~\ref{sec:latvolcut} and~\ref{sec:latrealsite} and in
Sections~\ref{sec:latwidths} and~\ref{sec:latconv}. No hypothesis compares
the energies of a fixed function and of its sum with a small perturbation;
the construction of such spaces for a given arithmetic problem is a separate
matter.}

Use $Z=\R\times K$ as before. Here a density $f$ is
a nonnegative bounded lower semicontinuous function
of compact support. Use unweighted densities with
the following conventions,
\[
 \begin{aligned}
   \mu_f&=\int_Z f,\qquad \nu_f=\int_Z e^x f,\qquad
   f^\dagger(z)=e^{-x(z)}f(z^{-1}),\\
   T_y f(z)&=f(zy^{-1}),\qquad A(z)=e^{x(z)/2}f(z).
 \end{aligned}
\]
Thus $\mu_{f^\dagger}=\nu_f$, $\nu_{f^\dagger}=\mu_f$,
and $f^\dagger$ corresponds to $A^*$. In the
notation of Section~\ref{sec:latsites} the
argument of a kernel there would be $A$.

Use a lattice as in Lemma~\ref{lem:latmonotone},
allowing degree $-\infty$, with $r(\mathbf1)=1$,
$d(\mathbf1)=0$. For every real $w>0$ assume
arbitrarily many distinct indices $i$ with $w_i=w$,
and:
\begin{enumerate}
\item for each density $f$ there is an object $K_i(f)$ with
\[
       w_i r(K_i(f))=(w_i-\mu_f)_+,\qquad
       K_i(f\vee g)=K_i(f)\cap K_i(g).
\]
where $x_+=\max(x,0)$; hence $K_i(0)=\mathbf1$ and
$f\le g\Rightarrow K_i(g)\le K_i(f)$;
\item for distinct indices $i,j$ there are section
objects with
\begin{equation}\label{eq:latvolswap}
  w_j r(\Gamma_j K_i(f))=h_{w_j}(K_i(f)),
       \qquad
  \Gamma_j K_i(f)=\Gamma_i K_j(f^\dagger),
\end{equation}
where $h_v(X)=\sup_{U\le X}(d(U)+v r(U))$; the
rank identity is required also when $d(K_i(f))=-\infty$.
\end{enumerate}
Then
\begin{equation}\label{eq:latvol}
       V_f(w,v)=w h_v(K_i(f))\qquad (w=w_i>0)
\end{equation}
is independent of $i$: for $v>0$ multiply
\eqref{eq:latvolswap} by $w$ and use the same
index $j$ with $w_j=v$ for both choices; for $v\le0$
it equals $0$. Put $V_f(w,v)=0$ for $w\le0$. Then
\[
               V_f(w,v)=V_{f^\dagger}(v,w).
\]
For $t>0$ assume covariance of the section ranks,
\begin{equation}\label{eq:latvolcov}
    V_{tf}(tw,tv)=t^2 V_f(w,v),\qquad
    V_{T_y f}(w,e^{x(y)}v)=e^{x(y)} V_f(w,v).
\end{equation}
For example, by the supremum formula it suffices to identify the intervals
below the respective kernels, preserving rank and
multiplying degrees by $t$, resp.\ $e^{x(y)}$.

For $a,b\ge0$ put
\begin{align}
   D_f(a,b)&=ab - V_f(\mu_f+a,\nu_f+b),\nonumber\\
   B_f(a)&=\sup_{b\ge0}D_f(a,b),\qquad
   E(f)=\sup_{a\ge0} B_f(a).
                       \label{eq:latvoldef}
\end{align}
Both suprema may be $+\infty$.

\begin{proposition}\label{prop:latbasicvol}
The defect $D_f$ is nonnegative, nondecreasing
and concave in each variable separately. The
functions $D_f(a,b),B_f(a),E(f)$ are lower
semicontinuous in the density for $L^1$ limits
of common compact support. For $w_i=\mu_f+a>0$,
\begin{equation}\label{eq:latwidthheight}
             -w_i d(K_i(f))=a\nu_f+B_f(a).
\end{equation}
Moreover $E$ is invariant under $\dagger$, and
\[
 E(tf)=t^2 E(f),\qquad E(T_y f)=e^{x(y)}E(f)
                                  \qquad(t>0).
\]
The set of finite-energy densities contains zero
and is closed under maxima and minima. On it
$\mathfrak q(f)=E(f)-\mu_f\nu_f$ satisfies
\begin{equation}\label{eq:latvolmeet}
      \mathfrak q(f\vee g)+\mathfrak q(f\wedge g)
                     \le\mathfrak q(f)+\mathfrak q(g).
\end{equation}
\end{proposition}
\begin{proof}
\proofstep{The defect}
As a supremum of affine functions of $v$, $V_f(w,v)$ is
convex in $v$, and
\[
 0\le V_f(w,v')-V_f(w,v)\le(w-\mu_f)_+(v'-v)\qquad(v\le v').
\]
By adjunction the same holds in
$w$ with constant $(v-\nu_f)_+$, and $V_f(w,v)=0$
if $w\le\mu_f$ or $v\le\nu_f$. Subtracting
from the rectangle in \eqref{eq:latvoldef}
proves the assertions on $D$. In particular
$B_f$ is the increasing limit obtained with
$b\to\infty$ and is concave on intervals on
which it is finite.

\proofstep{Semicontinuity}
For $w=w_i>0$,
\[
 w e(K_i(g),K_i(f))=(w-\mu_g)_+
               -(w-\mu_{f\vee g})_+\le\|f-g\|_1.
\]
The penalized supremum proof of
\eqref{eq:latcontinuitysite} applies with
$X=K_i(f)$ even if $d(X)=-\infty$, the competitor
zero giving existence of the maximizers and the bound
on their excess. Thus $V$ is upper semicontinuous in
the density; at a fixed $f$ this
argument needs only $\int(f-g)_+\to0$.
The width increment bounds, locally bounded
by the widths themselves, allow the widths
to vary convergently as well. Both masses
are continuous for $L^1$ limits of common compact
support, giving lower semicontinuity of $D$.
Taking suprema gives the other two assertions.

\proofstep{The height formula}
For any $X$ we have
\[
               h_v(X)-v r(X)\longrightarrow d(X)
                                   \quad(v\to\infty).
\]
Lemma~\ref{lem:latmonotone} gives this for finite
degree. If the nonincreasing left side were bounded
below for $d(X)=-\infty$, the largest maximizers
at positive integer $v$ would increase to $X$,
since their rank deficits would be $O(1/v)$.
Their degrees would be bounded below, contradicting
upper semicontinuity. This proves the limit and
hence \eqref{eq:latwidthheight}. The covariance of
$E$ follows by the corresponding changes of widths,
and $V_0(w,v)=w_+v_+$ since the top has degree zero.

\proofstep{The lattice inequality}
For fixed $w,v>0$, take competitors below $K_i(f)$
and $K_i(g)$ with $w_i=w$. Their intersection
is a competitor for $f\vee g$, their sum one
for $f\wedge g$. By supermodularity and taking
suprema,
\[
              V_f(w,v)+V_g(w,v)\le
                   V_{f\vee g}(w,v)+V_{f\wedge g}(w,v).
\]
Take $w=v=s$. For any density $p$,
\[
   \lim_{s\to\infty}\big(s^2-s(\mu_p+\nu_p)-V_p(s,s)\big)
                          =E(p)-\mu_p\nu_p
\]
by monotonicity of the defect, and
$\mu_{f\vee g}+\mu_{f\wedge g}=\mu_f+\mu_g$,
$\nu_{f\vee g}+\nu_{f\wedge g}=\nu_f+\nu_g$. Thus the two terms on
the left of \eqref{eq:latvolmeet} are bounded
below and their sum is bounded above by the
finite right hand side. This proves finiteness
and the inequality.
\end{proof}

Assume that in each identity neighbourhood there
exists a continuous density $\beta$ supported
there, positive at the identity, and a finite
constant $c_\beta$ such that
\begin{equation}\label{eq:latvolbump}
       -w_i d(K_i(\beta))\le w_i\nu_\beta+c_\beta
\end{equation}
at arbitrarily large widths. By
\eqref{eq:latwidthheight} and monotonicity,
\eqref{eq:latvolbump} gives $E(\beta)\le\mu_\beta\nu_\beta+c_\beta$,
which is the small bump hypothesis. The next lemma uses no
hypothesis on sums of densities.

\begin{lemma}\label{lem:latvolbelow}
For each density $f$ there are continuous
finite-energy densities $f_j$ increasing to $f$
pointwise, with support contained in $\operatorname{supp} f$.
They may be taken strictly below $f$ on their own
supports when $f\ne0$.
\end{lemma}
\begin{proof}
For each point $z$ with $f(z)>s>0$, place a
translate of a continuous bump in $\{f>s\}$
with a point of maximum at $z$, multiplying
by a scalar to make the maximum $s$. This
is possible by first taking the identity
neighbourhood so small that its product with
its inverse translated to $z$ lies in $\{f>s\}$.
For each positive rational $r$, the loci where
such functions with $s>r$ exceed $r$ cover
$\{f>r\}$. Select a countable subcover by
second countability. List the resulting functions
for all $r$, including zero, and take successive
finite maxima using Proposition~\ref{prop:latbasicvol}.
Each finite maximum is strictly smaller than
$f$ on its support. They converge also in
$L^1$ by domination, and uniformly for continuous
$f$ by compactness and monotonicity.
\end{proof}

\subsection{An estimate for sums of vanishing conditions}
\label{sec:latvolcut}

\sectionopening{In this subsection, we state the additional local
hypotheses (independence of indices, sections, specialization and the local
vanishing rule \eqref{eq:latlocalbox}) and prove the triangle inequality
$\sqrt{E(f+g)}\le\sqrt{E(f)}+\sqrt{E(g)}$
(Proposition~\ref{prop:latvolsum}) by a rank argument with the volumes of
Subsection~\ref{sec:latvolumes}; the inequality is not deduced from
symmetry, homogeneity or \eqref{eq:latvolmeet} alone.
Lemma~\ref{lem:latvolvejet} bounds the quotient by a small kernel, and
Lemmas~\ref{c20:lem-excess} and~\ref{c20:lem-onecut} give the rank count for
one cut. Subsection~\ref{sec:latrealsite} and
Sections~\ref{sec:latwidths} and~\ref{sec:latconv} use these results.}

\paragraph{Independent indices and sections.}
Use the support conventions of
Section~\ref{sec:latsites}. Each $K_i(f)$ is
supported on $i$. Allow finite lattice operations
within a set of indices, with $0,\mathbf1$ available
on the empty set. For disjoint supports require
$r(X\cap Y)=r(X)r(Y)$ and
the hypotheses of Proposition~\ref{prop:latflag}
on finite-degree intervals; in particular the
maximizers on such intervals can be taken
with the prescribed support. We use
\begin{equation}\label{eq:latvolsigned}
 h_{\tau+v}\big((B+(X\cap Y))/B\big)
 \le r(Y)h_\tau(X/B)+(r(X)-r(B))h_v(Y)
\end{equation}
for $B\le X$ supported away from $Y$,
$v\ge0$ and \emph{arbitrary real} $\tau$,
for objects of finite degree. Here
$h_u(X/B)=\sup_{B\le T\le X}
(d(T)-d(B)+u(r(T)-r(B)))$.
Indeed the proof of Proposition~\ref{prop:latflag}
works unchanged with $m>|\tau|$, so that the
first mesh goes from $m$ down to $-\tau$.
The initial increment then has
$d(A_0)-d(B)+\tau(r(A_0)-r(B))\ge0$
as needed in \eqref{eq:latflagmass}. The other
mesh goes from $0$ to $-v$ as before. In the
last step take $R>\max(0,\tau+v)$.

Assume $\Gamma_j U$ is available on the objects
used below supported away from $j$, with
\[
        w_j r(\Gamma_j U)=h_{w_j}(U).
\]
The map $U\mapsto\Gamma_jU$ preserves intersections, takes values
in a designated sublattice of constant objects
of degree zero, supported on the old indices together with $j$,
and fixes constant objects supported away from
$j$. (Degree zero alone does not define
a constant.) For
every density $p$ require also the mixed rank
identity
\begin{equation}\label{eq:latmixedrank}
       w_j r(\Gamma_j U\cap K_j(p))
                              =h_{w_j-\mu_p}(U).
\end{equation}
No formula for $d(\Gamma_jU\cap K_j(p))$ is required.

\paragraph{Specialization.}
Use a family of sets of choices closed under
finite intersection, with each set nonempty.
A property holds generically if it holds on
one of these sets. At a generic choice $y$,
a specialization sends $K_i(p)$ to a constant
object $J_i(y,p)$ at the index $i$. It fixes given
constant objects, preserves ranks, intersections
and sums, and sends $\mathbf1$ to itself.
It suffices that these assertions hold generically
for each fixed finite list of expressions. Since
$X\le Y\iff e(X,Y)=0$, order is preserved and reflected.
In particular $J_i(y,0)=
\mathbf1$, and $p\le p'\Rightarrow J_i(y,p')\le J_i(y,p)$
for each prescribed comparison. We require two further properties.
\begin{enumerate}
\item Starting with $X=K_i(f)$ of finite degree
at width $w_i>\mu_f$, successive fresh generic cuts by $J_i(y,p)$
drop the rank by $\mu_p/w_i$ each time, as
long as the total mass cut off is at most
$w_i-\mu_f$. Here and below each new choice is
generic with the previous choices fixed.
\item If $Y$ is the object after finitely many
such cuts at the index $j$, we require for $U=Y$
and for $U$ its intersections with the finitely
many supported maximizing steps on that index
used below, and fixed $p,z$,
\begin{equation}\label{eq:latvolgeneric}
   e(U,J_j(y,T_zp))=e(U,J_j(y',p))
\end{equation}
for generic $y$ and then generic $y'$.
\end{enumerate}
For instance \eqref{eq:latvolgeneric} follows if
$r(U\cap K_j(T_t p))$ has limit $r(U\cap J_j(y,p))$
as $t$ leaves compact sets for generic $y$,
for each fixed $U,p$ in this assertion. Indeed
$T_t T_zp=T_{zt}p$ and left multiplication by
$z$ preserves escape from compact sets.
For the first rule, if the cuts use effective
divisors of degrees $\mu_p$, one can use directly
the rank formula $(w_i-\mu_f-\deg J)_+/w_i$
for a total divisor $J$, provided intersection
with a fresh cut adds its divisor.

\paragraph{A local vanishing rule.}
Assume that for each $0<\lambda<1$ there is
$\eta>0$ with the following property. Let
$f,u,v$ be densities. For every $\sigma,\vartheta\in Z$
for which both numbers
\[
                 u(\sigma\vartheta),\qquad
                 e^{-x(\sigma)}v(\vartheta)
\]
are positive, suppose that
\[
 u(\sigma\vartheta)\le\lambda f(\sigma),\ e^{-x(\sigma)}v(\vartheta)\le\eta f(\sigma)
 \quad\text{or}\quad
 u(\sigma\vartheta)\le\eta f(\sigma),\ e^{-x(\sigma)}v(\vartheta)\le\lambda f(\sigma),
\]
the alternative depending on the point. Then for any density $p$ require generically
\begin{equation}\label{eq:latlocalbox}
 e\big(\Gamma_j K_i(f)\cap J_j(y,p),\
           J_i(y,u)+J_j(y,p+v)\big)=0 .
\end{equation}
It suffices to verify this with $\Gamma_j P$
in place of $\Gamma_j K_i(f)$ for one supported
maximizer $P$ for $h_{w_j}(K_i(f))$ on which
the section rule is valid. Indeed $P\le K_i(f)$
and $h_{w_j}(P)=h_{w_j}(K_i(f))$ give inclusion
and equality of ranks of the section objects;
this version requires the length comparison
below only on a finite-degree object.

One way to verify the rule is to bound
the excess by a nonnegative local length which
vanishes when every local term
\[
        \ell(f(\sigma),u(\sigma\vartheta),
                              e^{-x(\sigma)}v(\vartheta))
\]
vanishes. It suffices that $\ell$ be nonnegative,
symmetric and nondecreasing in its last two
variables, zero if either of those is zero,
homogeneous of positive degree under simultaneous
scaling, and that $\ell(1,\lambda,\eta)=0$ for
some $\eta>0$ for each $0<\lambda<1$. Indeed
divide by $f(\sigma)$ wherever both arguments
are positive and apply monotonicity. Here \eqref{eq:latlocalbox}
is a hypothesis; a length bound of this kind in a geometric
system would be a substantive result.

Let $D_{ij}(f)=\Gamma_j K_i(f)$.
Specialization and reflection of order give
\begin{equation}\label{eq:latfirstbox}
   D_{ij}(f)\cap K_j(p)\le K_i(u)+K_j(p+v).
\end{equation}
There is a second version with background on
the first index,
\begin{equation}\label{eq:latsecondbox}
   D_{ij}(f)\cap K_i(p)\le K_i(p+u)+K_j(v).
\end{equation}
Indeed exchange indices, take $f^\dagger$,
interchange $u,v$ and use \eqref{eq:latvolswap}: in coordinates
$(\sigma^{-1},\sigma\vartheta)$ the two numbers
are interchanged and multiplied by $e^{x(\sigma)}$,
as is $f(\sigma)$. No rule
with nonzero backgrounds on both indices at once is needed.

Write $g\prec f^\dagger$ if $g$ is a continuous
density strictly less than $f^\dagger$ on its
support. A density $\beta$ will be called small
near $z$ at scale $\delta>0$ if it is bounded by
$\delta$ and $\operatorname{supp}\beta\subset
U_\delta z$, where $U_\delta$ are shrinking open
identity neighbourhoods forming a nested basis.

\begin{lemma}\label{c20:lem-thin}
Assume \eqref{eq:latlocalbox}. For each density $f$ and each
$g\prec f^\dagger$ there is $\delta>0$ such that
\eqref{eq:latfirstbox} and \eqref{eq:latsecondbox}
hold with
\begin{equation}\label{eq:latthinbox}
             u=\beta,\qquad v=T_zg
\end{equation}
for every $z\in Z$ and every $\beta$ small near $z$
at scale $\delta$.
\end{lemma}
\begin{proof}
Write $s=\vartheta z^{-1}$
and $t=\sigma\vartheta z^{-1}$, so that
$\sigma=ts^{-1}$. At $t=1$ and on $\operatorname{supp}g$
we have $e^{-x(s^{-1})}g(s)<f(s^{-1})$.
Compactness, continuity of the left side as a
function of $(t,s)$ with $s^{-1}$ replaced by
$ts^{-1}$, and lower semicontinuity of the right
side give $\lambda<1$ positive and $c>0$ with
\[
        e^{-x(ts^{-1})}g(s)\le\lambda f(ts^{-1}),
                 \qquad f(ts^{-1})\ge c
\]
on this compact set of $s$ and a common
neighbourhood of $1$ in $t$. Indeed choose
such bounds locally and take a finite subcover.
Shrink $U_\delta$ into this neighbourhood
and take $\delta\le c\eta$. The case $g=0$ is immediate.
\end{proof}

\paragraph{An alternative hypothesis for the adjunction.}
The adjunction in
\eqref{eq:latvolswap} can be replaced by the following criterion. Suppose that for continuous
$g$ in an approximating class, an eligible
constant $D$ and indices $i,j$,
\[
  D\le K_i(\beta)+K_j(g)\ \text{for all sufficiently
  small $\beta$ near $1$}\quad\Longrightarrow\quad
  D\le\Gamma_i K_j(g).
\]
Here the inclusion on the left is required at
one fixed scale and all smaller ones, and $D_{ij}(f)$ is to be eligible.
Suppose each density is approximated in $L^1$
from strictly inside by members of this class.
For example, if continuous translated and scaled
bumps and their finite maxima are eligible,
the covering argument of Lemma~\ref{lem:latvolbelow}
already gives the approximation, independently of
the energy estimates. Apply \eqref{eq:latfirstbox}
with $p=0$, $z=1$ and $g\prec f^\dagger$.
For this inclusion Lemma~\ref{c20:lem-thin} uses only
\eqref{eq:latlocalbox} and specialization. The criterion gives
$D_{ij}(f)\le\Gamma_i K_j(g)$. The latter
object also contains $\Gamma_i K_j(f^\dagger)$.
Its rank tends to that of $\Gamma_i K_j(f^\dagger)$
as $g$ approaches $f^\dagger$, by the rank
formula and \eqref{eq:latcontinuitysite}, using
the penalized supremum proof for arbitrary
kernels and
$w_j e(K_j(g),K_j(f^\dagger))\le\|g-f^\dagger\|_1$
from the kernel ranks. Thus
$r(D_{ij}(f)+\Gamma_i K_j(f^\dagger))\le r(\Gamma_i K_j(f^\dagger))$, which is
one inclusion in \eqref{eq:latvolswap}; exchanging
the indices gives the other. This
alternative does not use \eqref{eq:latsecondbox}.

\paragraph{The quotient by a small kernel.}
In a symmetric neighbourhood replace the bump
$\beta$ of \eqref{eq:latvolbump} by
$\beta\vee\beta^\dagger$. This is self-adjoint
and still of finite energy by
Proposition~\ref{prop:latbasicvol}. Thus
we can choose continuous densities $\alpha$
along a sequence with
\begin{equation}\label{eq:latthindiag}
 \alpha^\dagger=\alpha,\quad b=\mu_\alpha=\nu_\alpha>0,
 \qquad b\to0,\qquad E(\alpha)=o(b)
\end{equation}
which are small near $1$ at scales tending to zero:
choose the supports first, then multiply
each bump by a sufficiently small positive number
and use $E(t\alpha)=t^2E(\alpha)$. All limits below
are along such a sequence.

\begin{lemma}\label{lem:latvolvejet}
At a fixed index $j$ of width $v>0$, let
$J=K_j(\alpha)$. Then
\[
                    v h_{-v}(\mathbf1/J)=o(b).
\]
\end{lemma}
\begin{proof}
\proofstep{Choices}
Fix $0<\epsilon<v$ and choose a continuous
finite-energy $\psi$ with $v-\epsilon<\nu_\psi<v$
by scaling a bump. By Lemma~\ref{lem:latvolbelow}
take $\chi\prec\psi$ of finite energy with
$c=\nu_\chi>v-\epsilon$. Take $\alpha$ so small
that $b<v-\nu_\psi$ and
Lemma~\ref{c20:lem-thin} applies to
$\psi^\dagger,\chi$ with $\beta=\alpha$. Choose a supported maximizer $X$ for
$h_{-v}(\mathbf1/J)$, which is possible since
$J$ has finite degree by \eqref{eq:latwidthheight}.
Use an independent index $i$ of arbitrarily large
width $u$ and put
\[
            D=\Gamma_j K_i(\psi)=\Gamma_i K_j(\psi^\dagger),
                  \qquad H=K_i(\chi).
\]
\proofstep{A lower bound for $-d(X)$}
We have $D\le J+H\le X+H$ by
\eqref{eq:latfirstbox} in the reversed order of
the indices. The object $D$ has degree zero, so
$d(X+D)\ge d(X)$ by supermodularity. Since
$h_c(H)=0$, \eqref{eq:latvolsigned} gives
\begin{align*}
 c\big(r(X+D)-r(X)\big)
    &\le h_c((X+H)/X)\\
    &\le r(H)h_0(\mathbf1/X)
                         =-r(H)d(X)\le-d(X).
\end{align*}
Here $H$ has finite degree by finite energy.
Moreover \eqref{eq:latmixedrank} gives
\[
 v e(D,J)=\frac{V_\psi(u,v)-V_\psi(u,v-b)}{u}
                \ge b-\frac{b\mu_\psi+E(\psi)}{u}.
\]
For the inequality use the defect upper bound
at $v$ and nonnegativity at $v-b$.
\proofstep{Conclusion}
Since $X\ge J$ and $r(J)=1-b/v$, this gives $r(X+D)\to1$ as $u\to\infty$.
Hence
$d(X)\le-c(1-r(X))$, and
\[
 \begin{aligned}
  v h_{-v}(\mathbf1/J)
      &= v\big(d(X)-d(J)-v(r(X)-r(J))\big)\\
      &\le -v d(J)-cb
       \le (v-b)b+E(\alpha)-cb .
 \end{aligned}
\]
Divide by $b$, take the upper limit and then
let $\epsilon\downarrow0$.
\end{proof}

\paragraph{An upper bound by combining the conditions.}
Fix densities $f,g$ and $a>0$, assuming
$B_f(a),B_g(a)<\infty$. Put $u=\mu_f+a$,
$v=\mu_g+a$, and take three distinct indices
$i,j,k$ of widths $u,v,W$ respectively. Here
$W>0$ is arbitrary but fixed. Put
\[
    X=K_i(f),\quad Y=K_j(g),\quad B=X\cap Y,
     \quad D=D_{ij}(\alpha).
\]
Both $X,Y$ have finite degree by
\eqref{eq:latwidthheight}. Thus $B$ has finite
degree. The support and section hypotheses
are assumed for all the expressions below.
We show
\begin{equation}\label{eq:latvoldiagupper}
       \limsup_{\alpha}
            \frac{uvW}{b}\, e(\Gamma_k B,D)
                         \le V_{f+g}(u+v,W)
\end{equation}
along \eqref{eq:latthindiag}.

Choose $\chi\prec g^\dagger$ so that $\chi^\dagger$
is close to $g$ in $L^1$ and a continuous
finite-energy density $p\le f^\dagger+\chi$
so close to this upper bound that
\[
               V_p(W,u+v)\le V_{f+g}(u+v,W)+\epsilon .
\]
Indeed take two successive approximations from
below as in Lemma~\ref{lem:latvolbelow}, using
upper semicontinuity of $V$ and adjunction;
the order matters since
$f+g$ is not yet known to have finite energy.
Write $J=K_j(\alpha)$ and
\[
                 A=K_k(f^\dagger)\cap\Gamma_k Y.
\]
By the intersection and constant rules,
adjunction and $\alpha=\alpha^\dagger$,
\[
       \Gamma_k B=\Gamma_i A,\qquad D=\Gamma_i J .
\]
The first formula follows by applying $\Gamma_i$
to $K_k(f^\dagger)$ and to the constant $\Gamma_k Y$.
In \eqref{eq:latfirstbox} take the pair $j,k$,
density $g$, background $f^\dagger$, small
condition $\alpha$ near $1$ and second condition
$\chi$. It follows that
\[
           A\le J+K_k(f^\dagger+\chi)\le J+K_k(p).
\]
(the choice of $p$ avoids a degree
hypothesis on $K_k(f^\dagger+\chi)$). Therefore
\begin{align*}
 u e(\Gamma_k B,D)
    &=h_u(A)-h_u(A\cap J)\\
    &\le h_u((K_k(p)+J)/J)\\
    &\le r(K_k(p))h_{-v}(\mathbf1/J)
                        +(b/v)h_{u+v}(K_k(p)).
\end{align*}
The first inequality splits each finite-degree
competitor $U\le A$ at $J$ by supermodularity,
using $U\cap J$ and $U+J$. This is valid even
if $d(A)=-\infty$. The last is
\eqref{eq:latvolsigned} with first parameter
$-v$. Multiply by $vW/b$ and use
Lemma~\ref{lem:latvolvejet}, then let
$\epsilon\downarrow0$. This proves
\eqref{eq:latvoldiagupper} for the fixed densities.

\paragraph{Maximizing flags and excess sums.}
Take a mesh $t=W/M$ with $M$ a positive integer.
At $lt$, $0\le l\le M$, choose maximizers
$A_l,B_l$ below $X,Y$ supported on the respective
indices, and the largest maximizer $P_l$ below $B$.
Each list is increasing: for distinct
parameters the intersection and sum argument in
Lemma~\ref{lem:latmonotone} forces inclusion even
for maximizers not chosen largest. We have
\begin{equation}\label{eq:latvolext}
              A_l\cap B_m\le P_{l+m}\qquad(l+m\le M).
\end{equation}
By \eqref{eq:latvolsigned} with bottom zero,
\[
 h_{(l+m)t}(A_l\cap B_m)
 \le r(B_m)h_{lt}(A_l)+r(A_l)h_{mt}(B_m).
\]
On the right each whole object realizes its own
supremum. By disjoint degree and rank multiplication
this is the value of the whole intersection
on the left. Joining it with $P_{l+m}$ therefore
preserves maximality on $B$, by supermodularity,
giving \eqref{eq:latvolext}.

For $X'\le X$, $Y'\le Y$, put
\[
 \begin{aligned}
 C_X(X')&=\sum_{l<M}e(X',A_l),\qquad
 C_Y(Y')=\sum_{l<M}e(Y',B_l),\\
 N_D(Z')&=\sum_{l<M}e(Z'\cap P_l,D)
                                  \qquad (Z'\le B).
 \end{aligned}
\]
These functions are nonnegative and increasing.
Using $A_l$ as competitor at $lt$ and $(l-1)t$ gives
$h_{lt}(X)-h_{(l-1)t}(X)\le t r(A_l)$ for
$l\ge1$. Since $h_W(X)\ge d(X)+Wr(X)$,
\begin{equation}\label{eq:latvolcost}
  t C_X(X)\le -d(X)+t r(X),\qquad
  t C_Y(Y)\le -d(Y)+t r(Y).
\end{equation}

We bound $N_D(B)$ without
a hypothesis on leading terms of
sections. Put $C=B\cap D$ and take maximizers
$Q_l$ below $C$ at $lt$. By supermodularity
$P_l+Q_l$ also maximizes below $B$ and hence
$Q_l\le P_l$. Thus $e(P_l,D)\le r(P_l)-r(Q_l)$.
Use
\[
 \begin{aligned}
 t r(P_l)&\le h_{(l+1)t}(B)-h_{lt}(B)&& (0\le l<M),\\
 t r(Q_l)&\ge h_{lt}(C)-h_{(l-1)t}(C)&& (1\le l<M).
 \end{aligned}
\]
The last missing increment at $C$ is at most
$t r(C)$. By the constant and intersection rules
$\Gamma_k C=\Gamma_k B\cap D$, so we obtain
\begin{equation}\label{eq:latvolN}
        t N_D(B)\le W e(\Gamma_k B,D)+t r(C).
\end{equation}
We shall send $t$ to zero for each fixed $\alpha$
before dividing out the small mass in a limit.

\paragraph{The rank loss of one cut.}

\begin{lemma}\label{c20:lem-excess}
If $U,U'$ are supported on one index and $V,V'$ on
another, then
\begin{equation}\label{eq:latvolexcess}
            e(U\cap V,U'+V')=e(U,U')e(V,V').
\end{equation}
\end{lemma}
\begin{proof}
We have
\[
 (U\cap V)+U'+V'=((U+U')\cap(V+V'))+U'+V'.
\]
To check the equality, first expand the intersection
on the right as the sum of the four pairwise
intersections. Distribution here follows from
rank multiplication. For example
$(U\cap V)+(U'\cap V)\le(U+U')\cap V$ has
equality of ranks by modularity. Applying
this in the two coordinates proves the expansion.
The excess of $(U+U')\cap(V+V')$ over $U'+V'$
is now obtained by two subtractions. Its
intersection with $U'$ is $U'\cap(V+V')$,
and after adjoining $U'$ the intersection
with $V'$ is $(U+U')\cap V'$ by the modular
law. Subtracting the rank already in $U'+V'$
gives
$(r(U+U')-r(U'))(r(V+V')-r(V'))$.
\end{proof}

\begin{lemma}\label{c20:lem-onecut}
Let $X'\le X$, $Y'\le Y$ be supported on the indices $i$, resp.\ $j$,
let $L_i,L_j$ be further
conditions supported on $i$, resp.\ $j$, and assume
$D\cap X'\le L_i+L_j$. Put
\[
 \begin{aligned}
   p&=e(X',L_i),\quad p_l=e(X'\cap A_l,L_i),\\
   q&=e(Y',L_j),\quad q_l=e(Y'\cap B_l,L_j).
 \end{aligned}
\]
Then
\begin{align}
 &N_D(X'\cap Y')-N_D(X'\cap L_i\cap Y')\nonumber\\
 &\quad\ge M p q
     -q\big(C_X(X')-C_X(X'\cap L_i)\big)
     -p\big(C_Y(Y')-C_Y(Y'\cap L_j)\big).
                                          \label{eq:latvolone}
\end{align}
\end{lemma}
\begin{proof}
Fix $l$ and put $Z_l=X'\cap Y'\cap P_l$.
Since $Z_l\cap D\le L_i+L_j$,
\[
    e(Z_l,D)-e(Z_l\cap L_i,D)\ge e(Z_l,L_i+L_j).
\]
In fact splitting at $L_i+L_j$ gives equality
if $L_i$ in the second term on the left is replaced
by $L_i+L_j$. To estimate the right side, start
at $L_i+L_j$ and successively adjoin $X'\cap A_s$
for $s=0,\ldots,l$. At the $s$th step the drop
in excess of $Z_l$ over the growing sum is
at least
\[
                (p_s-p_{s-1})q_{l-s},\qquad p_{-1}=0 .
\]
Indeed $(X'\cap A_s)\cap(Y'\cap B_{l-s})$
lies in $Z_l$ by \eqref{eq:latvolext}, and in
the new sum. Its excess over the old sum is
the displayed product by \eqref{eq:latvolexcess}
and telescoping the first rank. This proves
a lower bound by the sum of these products.
Replace $q_{l-s}$ by $q$ and sum over $l<M$.
The total loss is at most $p\sum_{m<M}(q-q_m)$,
since all increments are nonnegative and
$\sum_{s<M}(p_s-p_{s-1})\le p$. The resulting
bound is
\[
             q\sum_{l<M}p_l-p\sum_{m<M}(q-q_m).
\]
Finally $\sum_{l<M}(p-p_l)=C_X(X')-C_X(X'\cap L_i)$
by expanding ranks, and likewise for $Y'$.
\end{proof}

\paragraph{Alternating the two indices.}
For each $\alpha$ choose $\chi\prec\alpha$ with
$c=\mu_\chi$ satisfying $b-b^2\le c\le b$.
Refine $\alpha$ as a finite sum
$\sum_{s=1}^r\beta_s$ of densities small near
points $z_s$ at the scale in \eqref{eq:latthinbox}
for $f=\alpha$, $g=\chi$. To do so take a finite
cover of its support by smaller neighbourhoods
whose closures lie in $U_\delta z_s$. Use a
continuous partition on the compact support
subordinate to the cover. Such a partition is
obtained by normalizing the distances to the
complements of the covering sets, adding the
open complement of the compact support to the
cover of the whole group. Multiply by $\alpha$
and split each piece into sufficiently many
equal layers. This preserves continuity.
Write $\alpha_s=\sum_{l\le s}\beta_l$,
$\alpha_0=0$.

Start at $X'=X,Y'=Y$. At a step with
$u r(X')\ge b$ and $v r(Y')\ge b$ let the next choice
$y$ cut $X'$ by $J_i(y,\alpha)$, and let a
fresh choice $y'$ be the parameter for the
following cut of $Y'$ by $J_j(y',\alpha)$.
Only the first cut is performed at this step.
By \eqref{eq:latsecondbox} and specialization,
\[
      D\cap J_i(y,\alpha_{s-1})\le
             J_i(y,\alpha_s)+J_j(y,T_{z_s}\chi)
                                    \qquad(1\le s\le r).
\]
Apply Lemma~\ref{c20:lem-onecut} successively starting
each step at $X'\cap J_i(y,\alpha_{s-1}),Y'$,
with the two conditions on the right of this
inclusion. The conditions on the first index
decrease with $s$, so the decreases of $N_D$
and of $C_X$ telescope. The rank losses at $i$ sum to $b/u$. The
losses $q,q_l$ at $j$ are those for $J_j(y',\chi)$
by \eqref{eq:latvolgeneric} for $Y'$ and
$Y'\cap B_l$; in particular $q=c/v$.
The decrease of $C_Y$ for this
cut is at most that for the full
next cut, since $\chi\le\alpha$ and $C_Y$
is increasing. Write
\[
          X''=X'\cap J_i(y,\alpha),\qquad
          Y''=Y'\cap J_j(y',\alpha).
\]
Multiplying the result by $uv$ gives
\begin{align*}
 uv\big(N_D(X'\cap Y')-N_D(X''\cap Y')\big)
   &\ge Mbc-u c\big(C_X(X')-C_X(X'')\big)\\
   &\qquad -v b\big(C_Y(Y')-C_Y(Y'')\big).
\end{align*}
The same rule with the indices interchanged uses
the identical $D$ by self-adjointness of $\alpha$
and adjunction.

Take $n=\lfloor a/b\rfloor-1$ for $b$ small.
Use $2n$ steps alternately, with an extra
choice for the last comparison; each index
admits $n+1$ cuts. The choices are made
in order: at each choice the statements needed
about the previous comparison and the generic
requirements for the current step form a finite
list, and the comparisons involving
the next choice hold for a generic current
choice and then a generic next choice. Each
decrease of $C_X$ or $C_Y$ is counted at most twice, and $c\le b$.
Since $C_X,C_Y\ge0$ and $N_D\ge0$,
\begin{equation}\label{eq:latvolstairs}
    uv N_D(B)\ge
               b\big(2nMc-2u C_X(X)-2v C_Y(Y)\big).
\end{equation}
The factor $2$ comes from using each cut once as a
comparison and once as a full cut.

\begin{proposition}\label{prop:latvolsum}
Under the stated section and local comparison
hypotheses, for every $a>0$ we have
\[
              B_{f+g}(2a)\le 2B_f(a)+2B_g(a).
\]
In particular the finite-energy domain is closed
under addition and
$\sqrt{E(f+g)}\le\sqrt{E(f)}+\sqrt{E(g)}$ there.
\end{proposition}
\begin{proof}
\proofstep{The limit $M\to\infty$}
We may assume $B_f(a),B_g(a)<\infty$.
Multiply \eqref{eq:latvolstairs} by $t/b$ and
use \eqref{eq:latvolN} and \eqref{eq:latvolcost}.
Let $M\to\infty$ at fixed $\alpha,\chi,W$
(the cut choices may depend on $M$; the resulting
inequality does not involve them):
\[
    \frac{uvW}{b} e(\Gamma_k B,D)
                   \ge 2nWc+2u d(X)+2v d(Y).
\]
Now $nc\to a$ along \eqref{eq:latthindiag}.
Using \eqref{eq:latvoldiagupper} and
\eqref{eq:latwidthheight},
\[
 V_{f+g}(u+v,W)
     \ge 2a(W-\nu_f-\nu_g)-2B_f(a)-2B_g(a).
\]
Letting $W\to\infty$ gives the first
assertion.

\proofstep{Convexity}
Taking the supremum in $a$ gives
$E(f+g)\le 2E(f)+2E(g)$. Thus the unit ball
of $\sqrt E$ is midpoint convex. Dyadic
approximation and lower semicontinuity on the
union of two compact supports give convexity.
For $s>\sqrt{E(f)}$, $t>\sqrt{E(g)}$, apply
this to $f/s,g/t$ with weights $s/(s+t)$ and
$t/(s+t)$. Letting $s,t$ decrease to their
respective endpoints proves the assertion even
if either energy vanishes.
\end{proof}

Consequently, with $\mathcal P$ the functions
$A=e^{x/2}f$ for which $E(f)<\infty$ and
$Q(A)=E(f)$, the first two energy assumptions
of Section~\ref{sec:latenergy} hold. Indeed
right translation of $A$ corresponds to
$e^{-x(y)/2}T_y f$, giving invariance by
\eqref{eq:latvolcov}. Inversion gives left
invariance as well. The bounded character
factors on fixed compact supports preserve
the stated convergence conditions, and
\eqref{eq:latvolmeet} gives the corresponding
lattice inequality whenever the two
functions have finite energy. This deduction
uses no constancy of $B_f(a)$ as $a$ varies.

\subsection{Passing from integer widths to real widths}
\label{sec:latrealsite}

\sectionopening{In this subsection, we replace the indices of all real widths
used in Subsections~\ref{sec:latvolumes} and~\ref{sec:latvolcut} by indices
of integer width with truncated sections, an action $R_y$ on objects and
local evaluation conditions. A construction of indices of real width that
assumed constancy of $B_f$ or the triangle inequality could not be used to
prove them in Proposition~\ref{prop:latvolsum}. We prove a two-interval
version \eqref{eq:latfullflag} of \eqref{eq:latvolsigned}
(Lemma~\ref{lem:latfullflag}) and an estimate for approximate inclusions
(Lemma~\ref{c20:lem-approx}), show that $R_y$ rescales section functions
(Proposition~\ref{prop:latshiftsections}), and recover the real-width data by
rescaling indices of width one (Proposition~\ref{c20:prop-realwidth}). These results are used in
Sections~\ref{sec:latwidths} and~\ref{sec:latconv}.}

\begin{lemma}\label{lem:latfullflag}
Assume the lattice hypotheses of
Lemma~\ref{lem:latmonotone} and the disjoint
support, degree and maximum slope hypotheses
of Proposition~\ref{prop:latflag}. Let $B\le X$,
$D\le Y$ be finite-degree intervals on disjoint
supports. Write
$J=(B\cap Y)+(X\cap D)$,
$p=r(X)-r(B)$, $q=r(Y)-r(D)$. For $s,t\in\R$,
\begin{equation}\label{eq:latfullflag}
   h_{s+t}((X\cap Y)/J)
                     \le q h_s(X/B)+p h_t(Y/D).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Transposed intervals}
The details concern the two ends of the slope
ranges, where finite one-sided bounds on slopes
are not assumed. For a flag $B=X_0\le\cdots
\le X_m=X$, form the flag
$L_i=(X_i\cap Y)+(X\cap D)$. The interval
$L_i/L_{i-1}$ transposes, in the sense of
\eqref{eq:lattranspose}, to
\[
    (X_i\cap Y)/\big((X_{i-1}\cap Y)+(X_i\cap D)\big).
\]
Indeed intersect $L_{i-1}$ with $X_i\cap Y$
and use modularity, since $X_{i-1}\cap Y\le
X_i\cap Y$. The degree identity needed in the
transposition follows by applying
\eqref{eq:latcornerd} to $L_i,L_{i-1}$ and
this intersection. Thus by splitting a section
supremum along the flag we obtain an upper bound
by the sum for the transposed intervals.
The identical rule permits refinement of the
second factor inside each transposed interval.

\proofstep{The first factor}
Apply the mesh construction of
\eqref{eq:latflagmass} on $X/B$ with an integer
$M>|s|$, thresholds decreasing from $M$ to $-s$
and mesh at most $1/M$. After the initial
maximizer of $d-Mr$ we have layers of ranks
$p_i$ and upper slope bounds $\sigma_i$ with
\[
              \sum_i p_i(s+\sigma_i)_+
                              \le h_s(X/B)+1/M .
\]
The first interval ending at that initial
maximizer has rank at most $-d(B)/M$.
Its contribution in the first flag of $L_i$
is $o(1)$ as $M\to\infty$. Indeed its bottom
is $J$, its top $L$ has rank excess at most
$-q d(B)/M$, and for each $R>\max(0,s+t)$
its contribution is at most
$h_R(L)-d(J)-Rr(J)$. Apply
\eqref{eq:latcontinuitysite}, then let $R\to\infty$.

\proofstep{The second factor}
For the remaining finitely many transposed
intervals at fixed $M$, apply the second-factor
rule with parameter $N>|t|$ tending to infinity.
The identical argument for the initial layer
of the second factor has a fixed bottom for
each of these intervals, so the sum of these
initial contributions tends to zero. The other layers
have ranks $q_j$ and upper bounds $\tau_j$
with $\sum_j q_j(t+\tau_j)_+\le h_t(Y/D)+1/N$.
Each remaining rectangle contributes at most
\[
   p_iq_j (s+t+\sigma_i+\tau_j)_+
       \le p_iq_j\big((s+\sigma_i)_++(t+\tau_j)_+\big)
\]
by the maximum slope hypothesis. Sum and let
$N\to\infty$ before $M\to\infty$. This proves
\eqref{eq:latfullflag}.
\end{proof}

\begin{lemma}\label{c20:lem-approx}
Let $J\le T$ be supported on one
set of indices and $Y$ on a disjoint set, all of
finite degree. Put $Z_0=J+(T\cap Y)$,
$\delta=r(T)-r(J)$. For $J\le U\le T$,
$t\in\R$ and $s>0$,
\begin{equation}\label{eq:latapproxincl}
 \begin{aligned}
 h_0(U/J)\le{}&h_{-t}(T/J)
      +\delta\big(h_t(Y)+h_{t-s}(\mathbf1/Y)\big)\\
      &+s\,e(U,Z_0).
 \end{aligned}
\end{equation}
Moreover $h_{t-s}(\mathbf1/Y)\to0$ as $s\to\infty$.
\end{lemma}
\begin{proof}
Split each competitor between $J$ and
$U$ by intersection and sum with $Z_0$. The
first contribution is at most $h_0(Z_0/J)$.
In the second subtract $s$ times the rank
above $Z_0$; this changes it by at most $s\,e(U,Z_0)$.
For $h_0(Z_0/J)$ use \eqref{eq:lattranspose}
and \eqref{eq:latfullflag} at $-t,t$ with
second interval $Y/0$. For $h_{-s}(T/Z_0)$
use \eqref{eq:latfullflag} at $-t,t-s$ with
second interval $\mathbf1/Y$. The two
coefficients of $h_{-t}(T/J)$ sum to one.
For the last assertion
take largest maximizers of $d-(s-t)r$ containing
$Y$ along an increasing sequence $s\to\infty$.
They decrease by the intersection and sum
argument. Their excess over $Y$ is at most
$-d(Y)/(s-t)$ for $s>t$, so their limit is
$Y$ and upper semicontinuity of degree proves
the claim.
\end{proof}

\paragraph{Integer-width data.}
In place of the real-width hypotheses take
arbitrarily many indices of width $W$ for each
positive integer $W$, with the same independent
lattice rules. At such an index $i$ have increasing
constant objects $T_i(w)$ supported at $i$,
with $r(T_i(w))=w/W$ for $0\le w\le W$ and
$T_i(W)=\mathbf1$.
Use the same kernels as in
Section~\ref{sec:latvolumes} at integer widths.
The section and mixed rank formulas are assumed
in the truncated form
\begin{equation}\label{eq:lattruncrank}
 \begin{aligned}
 W r(K_i(f)\cap T_i(w))&=(w-\mu_f)_+,\\
 W r(\Gamma_i U\cap T_i(w)\cap K_i(f))
                               &=h_{w-\mu_f}(U)
 \end{aligned}
\end{equation}
for the indicated objects $U$ supported away
from $i$. Require the intersection, constant,
adjunction and specialization rules at the
indices of integer width, including the two rules on
generic cuts. Use the local rule
\eqref{eq:latlocalbox} at these indices.
The section and action formulas
below need only hold on a class containing
the kernels and constants and closed under finite
intersections and sums. If supported peaks
are used to verify the local rule at integer
indices they require their own section identity. The generic
rank assertion \eqref{eq:latvolgeneric} for
intersections with supported maximizing steps
is also assumed separately, for every prescribed
finite list of thresholds and every preceding
generic history in the cut argument.

Write $r_y=e^{x(y)}$ for $y\in Z$. Require
rank-preserving maps $R_y$ on the class just
specified, closed under their action, fixing
constants, preserving support, intersections
and sums, with
\[
     R_1=1,\qquad R_yR_z=R_{zy},\qquad
               R_y K_i(f)=K_i(T_y f).
\]
No action on degrees is
assumed. We use two further hypotheses.
\begin{enumerate}
\item In each identity neighbourhood choose a
continuous $\beta=\beta^\dagger$ positive at the
identity as in \eqref{eq:latvolbump}, with
\begin{equation}\label{eq:latrawbump}
       -W d(K_i(hT_y\beta))
             \le h r_y(W\mu_\beta+c_\beta h)
                          \qquad (h>0,\ y\in Z).
\end{equation}
Here $c_\beta$ may depend on $\beta$.
\item For $U$ supported away from $i$ as above,
require the estimate on values
\begin{equation}\label{eq:latthinvalues}
      e(\Gamma_i U,K_i(\gamma)+U)=o(\mu_\gamma)
\end{equation}
as the density $\gamma$ with $\mu_\gamma>0$ becomes
small near $1$, for each fixed $i,U$.
\end{enumerate}

Define $V_f(w,v)=W h_v(K_i(f)\cap T_i(w))$
for $0<w\le W$ with $W$ integral. It is independent of the
choices, by exchanging two indices:
take a fresh index $j$ of width $W'\ge v$
for $v>0$ and compute
\[
   WW' r(\Gamma_j K_i(f)\cap T_i(w)\cap T_j(v)).
\]
Using intersection preservation and the constant
rule, this is the proposed formula, while using
adjunction first gives
$W'h_w(K_j(f^\dagger)\cap T_j(v))$.
Thus one can use the proof of
Proposition~\ref{prop:latbasicvol} through the
height formula without using any covariance.
The rank and excess estimates apply at fixed
truncation, with $W$ multiplying ranks. In
particular
\begin{equation}\label{eq:latTrD}
 -W d(K_i(f)\cap T_i(w))
   =(w-\mu_f)\nu_f+B_f(w-\mu_f)\qquad(w\ge\mu_f).
\end{equation}
The lattice inequality follows by intersecting
all kernels with the same truncation. Since the full
integer widths tend to infinity,
\eqref{eq:latrawbump}, applied at full widths,
gives
\[
          E(hT_y\beta)\le h^2r_y(c_\beta+\mu_\beta^2).
\]
In particular Lemma~\ref{lem:latvolbelow} works
with finite maxima of these densities, and any
translate of such a maximum still has finite
energy. None of these deductions uses the
triangle inequality.

\begin{proposition}\label{prop:latshiftsections}
For every finite lattice expression $U$ in
kernels and constants on the indicated class
and every $y\in Z$,
\[
             h_{r_y w}(R_y U)=r_y h_w(U)
                                    \qquad(w\in\R).
\]
\end{proposition}
\begin{proof}
\proofstep{Reductions and choices}
It suffices to prove $h_{r_y w}(R_y U)\ge r_y h_w(U)$ for
$w>0$: $y^{-1}$ gives the other
direction and both sides vanish for $w\le0$.
Choose a fresh index $i$ of integer width $W\ge w$.
Let $T=T_i(w)$, $t=r_y w$, $D=\Gamma_i U\cap T$.
Take $\alpha=hT_y\beta$ with shrinking supports
about $y$, and $h>0$ so small at each step that
\[
     b=\mu_\alpha\to0,\qquad \nu_\alpha=r_y b,
       \qquad E(\alpha)=o(b),\qquad
       \|\alpha\|_\infty\to0.
\]
This uses \eqref{eq:latrawbump} and the
self-adjointness of the individual $\beta$.
Put $J=K_i(\alpha)\cap T$, so $r(T)-r(J)=b/W$
for all sufficiently late choices.

\proofstep{The shifted truncated bound}
We show
\begin{equation}\label{eq:latshiftjet}
                         W h_{-t}(T/J)=o(b);
\end{equation}
the translates are not yet known to act on degrees. Choose
a finite-energy $\psi$ as in the proof of
Lemma~\ref{lem:latvolvejet}, now with
$w-\epsilon<\nu_\psi<w$, and take a finite
maximum $\chi\prec\psi$ of scaled translated
bumps with $\nu_\chi>w-\epsilon$. At an
independent index $l$ of large integer width $L$
put
\[
    D'=\Gamma_i K_l(\psi)\cap T,\qquad
    H=K_l(T_y\chi).
\]
By \eqref{eq:latthinbox} and adjunction,
$D'\le J+(T\cap H)$. Indeed
\[
                (K_i(\alpha)+H)\cap T=J+(T\cap H).
\]
The right side is contained in the left, and
the ranks agree by modularity and independence
of $H$ from the objects at $i$. Take a supported
maximizer $X$ of $h_{-t}(T/J)$. Put
$c=r_y\nu_\chi<t$. Since $H$ has finite
degree and $h_c(H)=0$, the signed bound gives
\[
    c(r(X+D')-r(X))
        \le h_c((X+(T\cap H))/X)
        \le r(H)h_0(T/X)=-r(H)d(X).
\]
Also $W e(D',J)=(V_\psi(L,w)-V_\psi(L,w-b))/L$
by \eqref{eq:lattruncrank}. This tends to $b$
as $L\to\infty$, since $w-b>\nu_\psi$ and
$E(\psi)$ is finite. Thus
$d(X)\le-c(r(T)-r(X))$. We obtain
\[
       W h_{-t}(T/J)\le -W d(J)-cb
                      \le (w-b)r_y b+E(\alpha)-cb
\]
by \eqref{eq:latTrD}. Divide by $b$ and let
first $b$ and then $\epsilon$ tend to zero to
obtain \eqref{eq:latshiftjet}.

\proofstep{Approximation from above}
Write $Y=R_y U$. There exist finite-degree
objects $Y_m\ge Y$ on the same indices such that
$e(Y_m,Y)\to0$. Indeed replace every kernel in
its expression by a kernel for an interior
approximation as above; each replacement is
larger, has finite degree, and its rank error tends to zero. The property persists
under finite sums and intersections because
increasing one argument can increase either
rank by at most that argument's increment, by
modularity. This proves the assertion, also
for $Y$ of infinite negative degree.

\proofstep{Conclusion}
Fix $m$ and put $Z_0=J+(T\cap Y_m)$.
By applying $R_y$ to \eqref{eq:latthinvalues}
for $\gamma=h\beta$ we have
\[
      e(\Gamma_i U,K_i(\alpha)+Y)=o(b).
\]
Since $D\le T$ and
$Z_0=(K_i(\alpha)+Y_m)\cap T$, it follows
that $e(J+D,Z_0)=o(b)$. On the other hand,
$D$ is constant and
$h_{\nu_\alpha}(K_i(\alpha))=0$, so
\[
 \begin{aligned}
     h_0((J+D)/J)
        &\ge d(J+D)-d(J)\ge-d(D\cap J)\\
        &\ge r_y b\, r(D\cap J)
            =\frac{r_y b}{W}h_{w-b}(U)
 \end{aligned}
\]
by \eqref{eq:lattruncrank}. Use
Lemma~\ref{c20:lem-approx} for $J+D$ and $Y_m$,
divide by $b/W$, and let $b\to0$ at fixed
$m,s>0$. The section functions are Lipschitz
in their parameter and \eqref{eq:latshiftjet}
applies. Hence
\[
               r_y h_w(U)\le h_t(Y_m)+h_{t-s}(\mathbf1/Y_m).
\]
First let $s\to\infty$ for this fixed object,
then let $m\to\infty$, using the penalized
supremum argument of Lemma~\ref{lem:latmonotone}
at $Y$. This proves the required lower bound.
\end{proof}

Apply the proposition to truncated kernels, since
$R_y$ fixes the truncation. This proves the
translation formula of \eqref{eq:latvolcov} at all
widths. For a number $a>0$ use subscripts $a$ on
$T$ or $R$ for the central element $(\log a,1)$
in the action on densities or objects, respectively.
On densities $(T_a f)^\dagger=a T_{1/a} f^\dagger$,
so $T_a((T_a f)^\dagger)=a f^\dagger$. Thus
\[
     V_{a f^\dagger}(aw,av)
       =a V_{(T_a f)^\dagger}(aw,v)
       =a V_{T_a f}(v,aw)=a^2 V_{f^\dagger}(w,v).
\]
This is the other covariance formula.

\paragraph{Real widths from indices of width one.}
Choose distinct underlying indices of width one for every
finite collection required. At an index $i$ assigned
width $w>0$, put
\[
        f_w=w^{-1}T_w f,\qquad
        K_i^w(f)=K_i(f_w),\qquad
        \Gamma_i^w U=\Gamma_i(R_{1/w}U),\qquad
        J_i^w(y,p)=J_i(y,p_w).
\]
Use the same $y$ at all indices in any simultaneous
specialization.

\begin{proposition}\label{c20:prop-realwidth}
Assume the integer-width data above, and let $i\ne j$ be indices of width one
assigned widths $w,v>0$. Then for densities $f,p$ and $U$ as in
\eqref{eq:latmixedrank}:
\begin{enumerate}
\item $K_i^w,\Gamma_i^w$ satisfy the intersection, constant and support
rules, and $w\,r(K_i^w(f))=(w-\mu_f)_+$;
\item $w\,r(\Gamma_i^w U\cap K_i^w(p))=h_{w-\mu_p}(U)$ and
$w\,h_v(K_i^w(f))=V_f(w,v)$;
\item $\Gamma_j^v K_i^w(f)=\Gamma_j K_i(w^{-1}T_{w/v}f)=\Gamma_i^w K_j^v(f^\dagger)$;
\item \eqref{eq:latvolbump} holds with $K_i^w$ in place of $K_i$ and $w_i=w$;
\item starting from $K_i^w(f)$ of finite degree with $w>\mu_f$,
each fresh generic cut by $J_i^w(y,p)$ drops the rank by $\mu_p/w$
while the cumulative mass including that cut is at most $w-\mu_f$.
Equation~\eqref{eq:latvolgeneric} holds for $J_j^v$;
\item \eqref{eq:latlocalbox} holds for $K^w,\Gamma^w,J^w$ at $i,j$, with the same
constants $\lambda,\eta$.
\end{enumerate}
\end{proposition}
\begin{proof}
\proofstep{Section identities and volumes}
We have $\mu_{f_w}=\mu_f/w$,
$\nu_{f_w}=\nu_f$. Intersections and the constant
and support rules are preserved. At an index of width one
the full kernel rank formula gives the
required new rank, and
\[
 \begin{aligned}
 w r(\Gamma_i^w U\cap K_i^w(p))
   &=w h_{1-\mu_p/w}(R_{1/w}U)=h_{w-\mu_p}(U),\\
 w h_v(K_i^w(f))
   &=w V_{f_w}(1,v)=V_f(w,v)
 \end{aligned}
\]
by Proposition~\ref{prop:latshiftsections} and
\eqref{eq:latvolcov}. Thus the section identities,
including the mixed one, and the volumes agree
with the real-width formulas. In particular the
height bound for bumps at full real widths follows
from \eqref{eq:latwidthheight} and finite energy.

\proofstep{Adjunction and specialization}
For a second index $j$ of width one, assigned width $v$,
\[
       \Gamma_j^v K_i^w(f)
            =\Gamma_j K_i(w^{-1}T_{w/v}f).
\]
The dagger of the density on the right is
$v^{-1}T_{v/w}f^\dagger$, proving the rescaled
adjunction by the adjunction at width one.
Apply specialization to the transformed finite
list of expressions. Since $\mu_{p_w}=\mu_p/w$, the bound
$\sum_l\mu_{p_l}\le w-\mu_f$ becomes
$\sum_l\mu_{(p_l)_w}\le 1-\mu_{f_w}$ at width one.
Thus the fresh cut rule applies, including at equality.
The generic rank comparison is unchanged since
$(T_zp)_w=T_z p_w$ by centrality. (This is why the assertion about maximizing
steps at indices of width one is required for all
densities and mesh parameters.)

\proofstep{The local rule}
Consider the local rule between $i,j$
for densities $f,u_0,v_0$ with background $p$.
At width one the densities are
\[
        w^{-1}T_{w/v} f,\qquad (u_0)_w,\qquad
                 (v_0)_v,\qquad p_v .
\]
Writing $a^\circ=(\log a,1)$, make the change
of variables
$\sigma'=(w/v)^\circ\sigma$,
$\vartheta'=v^\circ\vartheta$ in the
hypothesis of \eqref{eq:latlocalbox}. At $(\sigma',\vartheta')$ its two
arguments and the comparison value are
\[
    w^{-1}u_0(\sigma\vartheta),\qquad
    w^{-1}e^{-x(\sigma)}v_0(\vartheta),\qquad
    w^{-1}f(\sigma).
\]
Hence both constants $\lambda,\eta$ of the local rule are
unchanged, and \eqref{eq:latlocalbox}, applied directly
to the transformed kernel at the indices of width one, gives the required local
inclusion with a common specialization.
Even if the rule at width one was proved using supported
maximizers, no action on those maximizers is
needed for the change of width.
\end{proof}

In particular the use of real widths in
Proposition~\ref{prop:latvolsum} need not
presuppose that proposition, or that the
one-width heights recover the full energy.

\section{Residual widths and the energy}\label{sec:latwidths}

\sectionopening{In this section, we continue Section~\ref{sec:lattriangle} and give
sufficient geometric conditions under which $B_f(a)=E(f)$ for every $a>0$
(Theorem~\ref{thm:latflat}). The proof compares two independent copies and
then controls the difference between sections of a sum and sums of sections;
Corollary~\ref{cor:latonewidth} shows that finiteness of $B_f(a)$ at one $a>0$
suffices.}

\subsection{Comparing two residual widths using ranks}
\label{sec:latvolflat}

\sectionopening{In this subsection, we prove $B_f(a)=E(f)$ for every $a>0$
(Theorem~\ref{thm:latflat}) and its consequence
Corollary~\ref{cor:latonewidth}, using the integer-width data of
Subsection~\ref{sec:latrealsite}. We first compare two independent copies
(Lemma~\ref{c20:lem-disjoint}, Lemma~\ref{lem:latcopyone},
Proposition~\ref{prop:latcopygap}). We then control the difference between
sections of a sum and sums of sections: finite expressions in sections are
identified with sections of single objects on auxiliary indices
(Lemma~\ref{lem:latlift}), and the loss is counted on a finite flag
(Proposition~\ref{prop:latflagcount}). No decomposition of a global length
into local lengths is needed. Section~\ref{sec:latconv} uses
Theorem~\ref{thm:latflat}.}

Write $\operatorname{ht}(A)=-d(A)$. For
finite-degree $B\le A$ put
\[
        h^1_w(A/B)=
          \sup_{B\le Z\le A}
             \big(d(Z)-d(A)-w(r(A)-r(Z))\big).
\]
Thus
\[
 h_w(A/B)-h^1_w(A/B)
                   =w(r(A)-r(B))+d(A)-d(B).
\]
By the degree and rank identities for a
rectangle, subtracting these linear terms in
\eqref{eq:latfullflag} gives \eqref{eq:latfullflag}
for $h^1$.

\paragraph{Length from a section limit.}
For a constant object $N$ with $A+N=\mathbf1$
and $A$ of finite degree, put
\begin{align}
 \Lambda(A,N)&=d(A\cap N)-d(A)\nonumber\\
     &=\lim_{t\to\infty}t\big(1-r(\Gamma_t A+N)\big).
                                              \label{eq:latNlength}
\end{align}
Here $\Gamma_t$ denotes sections at a fresh index
of width $t$, and the section rules are required
for all objects to which sections are applied
in this argument; integral $t\to\infty$ suffices
in all length limits. Indeed, by
the intersection and constant rules,
\[
 t\big(1-r(\Gamma_tA+N)\big)=t(1-rN)-h_t(A)+h_t(A\cap N);
\]
use $r(A)-r(A\cap N)=1-r(N)$ and let $t\to\infty$.
In particular $\Lambda(A,N)\ge0$.
Below, $rN$ also denotes $r(N)$.

\begin{lemma}\label{c20:lem-disjoint}
Let $X,U$ be complementary
constants, and let $A\le X$, $V\le U$ have finite
degree. Then
\begin{equation}\label{eq:latdisjointheight}
 \begin{aligned}
    d(A+V)&=d(A)+d(V),\\
    h_t(A+V)&=h_t(A)+h_t(V),\\
    \Gamma_t(A+V)&=\Gamma_t A+\Gamma_t V.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
For $P\le A+V$ put
$P_1=P\cap X$, $P_2=(P+X)\cap U$. Then
$P_1\le A$, $P_2\le V$ by modularity, and
\[
    d(P)\le d(P_1)+d(P+X)\le d(P_1)+d(P_2)
\]
by supermodularity twice. Also
$r(P)=r(P_1)+r(P+X)-r(X)=r(P_1)+r(P_2)$.
Taking
$P=A+V$ and using supermodularity in the
opposite direction proves the degree identity.
Taking suprema and using sums of competitors
gives the second identity. The third follows
by containment, the second identity and the
intersection and rank rules for $\Gamma_t$.
\end{proof}

\paragraph{Two disjoint sets of indices and one common section index.}
Take $A,N,X,U$ supported on the first set with
$N,X,U$ constant and $A$ of finite degree,
and suppose
\[
           A\le X,\quad X\cap U=0,\quad X+U=\mathbf1,
              \quad U+N=A+N=\mathbf1.
\]
On the second set suppose that $N'$ is constant,
$A'$ has finite degree and $A'+N'=\mathbf1$.
Put
\[
 \begin{gathered}
 \epsilon=1-rN,\quad \epsilon'=1-rN',\quad
 D=N+N',\quad V=U\cap A',\\
 S=A+V,\quad K=S\cap D,\quad L=(A\cap D)+(V\cap D).
 \end{gathered}
\]
The index for $\Gamma_t$ is taken off
both sets. All independence assertions below
use the supports; e.g.\ $\Gamma_t A'$
is supported on the second set together with
the new index.

By disjoint rank multiplication, for $P$ on
one set and $Q_1,Q_2$ on the other,
$P\cap(Q_1+Q_2)=(P\cap Q_1)+(P\cap Q_2)$. Also
\begin{equation}\label{eq:latrectzero}
   (P\cap P')\cap D=(P\cap N\cap P')
                                +(P\cap P'\cap N')
\end{equation}
for objects on the respective sets, since the
right side is contained in the left and their
ranks agree by Lemma~\ref{c20:lem-excess}. Applying
the first identity with $U+N=\mathbf1$ gives
$V+D=A'+D$ and $\Gamma_t V+D=\Gamma_t A'+D$.
Thus $S+D=\mathbf1$. Put
\begin{equation}\label{eq:latjointlength}
 G(A,A')=\lim_{t\to\infty}
            t\big(1-r(\Gamma_t A+\Gamma_t A'+D)\big)
                   =d(K)-d(S),
\end{equation}
where $N,N'$ are understood; the equality follows from
\eqref{eq:latNlength} and Lemma~\ref{c20:lem-disjoint}. Moreover
\begin{align}
 r(K)-r(L)&=\epsilon\epsilon',\nonumber\\
 d(L)-d(K)&=\epsilon'\Lambda(A,N)+
                 \epsilon\Lambda(A',N')-G(A,A').
                                           \label{eq:latcopyht}
\end{align}
Indeed $r(\mathbf1)-r(D)=\epsilon\epsilon'$ and
$A+D=V+D=\mathbf1$, so $r(A)-r(A\cap D)=r(V)-r(V\cap D)=\epsilon\epsilon'$;
subtracting $r(S)-r(K)=\epsilon\epsilon'$
gives the first equality. For the second use
\eqref{eq:latrectzero} for $A,\mathbf1$ and
for $U,A'$. The corner identity
\eqref{eq:latcornerd} gives
\[
 \begin{aligned}
  d(A\cap D)-d(A)&=\epsilon'\big(d(A\cap N)-d(A)\big),\\
  d(V\cap D)-d(V)&=(rU-r(U\cap N))
                            \big(d(A'\cap N')-d(A')\big).
 \end{aligned}
\]
Here $rU-r(U\cap N)=\epsilon$ and $U,U\cap N$
have degree zero. Add the two identities using
\eqref{eq:latdisjointheight} for both sums.

\begin{lemma}\label{lem:latcopyone}
With these hypotheses
\begin{equation}\label{eq:latcopyone}
 h^1_w(K/L)\le
 \epsilon'h^1_{w/2}(A/(A\cap N))
            +\epsilon h^1_{w/2}(A'/(A'\cap N')) .
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Reduction}
Put
\[
    R_0=A\cap A',\qquad J=R_0\cap D,\qquad
    R=R_0+V=(A+U)\cap A',\qquad Q=R\cap N .
\]
The two terms on the right of
\eqref{eq:latcopyone} bound $h^1_w(R_0/J)$ by
the $h^1$ version of \eqref{eq:latfullflag}
and \eqref{eq:latrectzero}; we compare $K/L$ with $R_0/J$.

\proofstep{The object $Q$}
Write $T=A+U$ and $P=T\cap N$. Since $U\le T$
and $U+N=\mathbf1$, we have $P+U=T$.
The degree inequality for $T,N$ gives
$d(T)\le d(P)$, and that for $P,U$ gives
$d(P)\le d(T)$, since $U\cap N$ is constant.
Intersecting $P,U$ with $A'$ and using the
disjoint rank and degree rules now gives
\[
           Q+V=R,\qquad dQ+dV=dR+d(Q\cap V),
\]
where $dQ=d(Q)$, etc. Explicitly
$r(Q+V)=r(P+U)r(A')$. In the degree
formula the contributions involving $d(A')$
cancel by modularity of rank, and the
remaining identity is that for $P,U$ multiplied
by $r(A')$.

\proofstep{$Q+L=K$}
By \eqref{eq:latrectzero}, $R\cap D=Q+(V\cap D)$.
Indeed $R\cap D=Q+(T\cap A'\cap N')$, and
distributing $T=P+U$ over $A'\cap N'$ puts the
second term in $Q+(V\cap D)$. Since $R=R_0+V$
and $A,V$ lie in complementary constants, we
also have $L\cap R=J+(V\cap D)$ by modularity.
On the other hand
\[
 L\cap R=L\cap(R\cap D)
       =L\cap\big(Q+(V\cap D)\big)
       =(L\cap Q)+(V\cap D).
\]
Thus $(Q\cap L)+V=J+V$. Since $Q\cap V\le L$,
\[
        rQ-r(Q\cap L)=rR-r(J+V)
                       =rR_0-rJ=\epsilon\epsilon'.
\]
Here the last equality uses \eqref{eq:latvolexcess}
and $A+N=A'+N'=\mathbf1$. As $Q\le K$, comparison
with \eqref{eq:latcopyht} gives $Q+L=K$.

\proofstep{Comparison of the suprema}
Now let $L\le Z'\le K$ and put
$B=Z'\cap Q$, $C=(B+V)\cap R_0$.
Then $J\le C\le R_0$ and
\[
       rK-rZ'=rQ-rB=rR-r(B+V)=rR_0-rC.
\]
The corresponding inequalities for degrees are
\[
      dZ'-dK\le dB-dQ
           \le d(B+V)-dR
           =dC-dR_0.
\]
The first uses $Z'+Q=K$, the second uses
$B\cap V=Q\cap V$ and the degree identity for
$Q,V$. The last uses $B+V=C+V$ and
\eqref{eq:latdisjointheight}. Subtracting $w$
times the common rank difference and taking
suprema proves the desired comparison.
\end{proof}

For fixed $w$ consider the two images of sections
modulo $D$. Their common part has rank
\[
    \rho=r\big((\Gamma_w A+D)\cap(\Gamma_w A'+D)\big)-rD,
\]
and
\begin{equation}\label{eq:latcopyimage}
          w\rho=h_w(K)-h_w(L)\le h_w(K/L).
\end{equation}
Indeed in the second image we may use $V$ in
place of $A'$. Modulo $D$, the rank of the common part is
the sum of the two ranks less the
rank of their sum. By
\eqref{eq:latdisjointheight} the section of the
sum is the sum of the sections, and the same
holds for the intersections with $D$ defining
$L$. This gives the equality since sections
preserve intersections with the constant $D$.
For the inequality split each competitor at $L$
using supermodularity.

\begin{proposition}\label{prop:latcopygap}
Suppose $\epsilon=\epsilon'>0$ and $P$
is supported on the common section index of
width $w>0$. Put $u=e(P,\Gamma_w A+N)$,
$u'=e(P,\Gamma_w A'+N')$. Assume for some
$c\ge0$ and $\eta>0$ that
\begin{equation}\label{eq:latamp}
 \begin{aligned}
    w(1-rP)&\le c+\eta,\\
    \Lambda(A,N),\ \Lambda(A',N')&\ge \epsilon c,\\
    wu+h^1_{w/2}(A/(A\cap N))&\le 2\eta\epsilon,\\
    wu'+h^1_{w/2}(A'/(A'\cap N'))&\le 2\eta\epsilon .
 \end{aligned}
\end{equation}
Then
\[
       0\le \epsilon\Lambda(A,N)-G(A,A')
                                   \le5\eta\epsilon^2 .
\]
\end{proposition}
\begin{proof}
\proofstep{The lower bound}
The lower bound follows in the limits by comparing
$\Gamma_t A+D$ with the sum in
\eqref{eq:latjointlength}. Adjoining $N'$ to
$\Gamma_t A+N$ multiplies its corank by
$\epsilon$ by disjointness of supports.
\proofstep{The upper bound}
We have $e(P,D)=rP\,\epsilon^2$.
Adjoining $N'$ to $\Gamma_w A+N$ multiplies
the excess of $P$ over it by $\epsilon$, as
seen by subtracting the two coranks before
and after adjoining $P$. Likewise with primes
exchanged. Consequently
\[
              \rho\ge rP\,\epsilon^2-\epsilon(u+u').
\]
Indeed intersect $P+D$ successively with
the two images containing $D$, each time
losing at most the corresponding excess.
By \eqref{eq:latcopyht} and
\eqref{eq:latcopyimage},
\begin{align*}
  \epsilon\Lambda(A,N)+\epsilon\Lambda(A',N')-G(A,A')
   &= w\epsilon^2-h_w(K/L)+h^1_w(K/L)\\
   &\le w(1-rP)\epsilon^2
                   +w\epsilon(u+u')+h^1_w(K/L).
\end{align*}
Use Lemma~\ref{lem:latcopyone} and
\eqref{eq:latamp} and subtract
$\epsilon\Lambda(A',N')\ge\epsilon^2 c$.
\end{proof}

\paragraph{Two objects on the same indices.}
Suppose $A_1,A_2$ are on the first set, with
the same $N$ and $A_i+N=\mathbf1$. Take
$A=A_1$ in the preceding proposition. Assume
we can take a disjoint simultaneous copy
$A_1',A_2',N'$ and that \eqref{eq:latamp} holds
both for $A'=A_1'$ and for $A'=A_2'$, with
the same $c,\eta$. The copying is to preserve
the ranks of $\Gamma_t A_i+N$ for both $i$
as well as the rank of their sum, after replacing
the first set by its copy, with the fresh
section index fixed. We use one common sequence
of such indices with integral $t\to\infty$.
Define
\begin{equation}\label{eq:latcomblim}
   L_{12}(N)=\liminf_{t\to\infty}
     t\big(1-r(\Gamma_t A_1+\Gamma_t A_2+N)\big).
\end{equation}
For $R=A_1+A_2$,
\begin{equation}\label{eq:latlengthtri}
  \Lambda(R,N)\le L_{12}(N)\le\Lambda(A_1,N)
                          \le L_{12}(N)+10\eta\epsilon.
\end{equation}
The first two inequalities are by inclusion.
For the last put $U=\Gamma_t A_1+D$ and
$V_i=\Gamma_t A_i'+D$. The excess satisfies
$e(V_2,V_1)\le e(V_2,U)+e(U,V_1)$ by intersecting
first with $U$ then with $V_1$. The left side
is $\epsilon\,e(\Gamma_t A_2+N,\Gamma_t A_1+N)$
by the simultaneous copy property and disjoint
supports. Both $U$ and $V_1$ have corank
$\epsilon(1-r(\Gamma_t A_1+N))$. Thus after
multiplication by $t$ the two terms on the
right tend respectively to the gaps for
$A_2'$ and $A_1'$ in Proposition~\ref{prop:latcopygap}.
Take the upper limit and divide by $\epsilon$.
No independence of the two section images in
the common section index is assumed.

\paragraph{Finite expressions in sections.}
In the next argument assume the section rules
on all finite expressions of finite degree used
in it, including those on additional disjoint
indices. Require both equalities in
\eqref{eq:latcornerd} for arbitrary disjoint
unions of the indicated indices. All auxiliary
indices are chosen away from both the original
and copied supports and fixed as $t$ varies.
Take the indices for $\Gamma_t$ off the entire
fixed collection.
On each additional index require three
pairwise complementary constant
objects $C_1,C_2,D$ of rank $1/2$. For example the
successive generic cut rule starting at
$K_i(0)=\mathbf1$ gives such objects. Take
cuts of mass half the width. Choose the second
cut generically both on its own and after the
first. Choose the third to meet each preceding
one in zero, two simultaneous generic conditions.

Consider a fixed finite expression $Y_t$ in
sums and intersections of $\Gamma_t A$ for
finite-degree objects $A$ on a fixed set of
old indices; constants on those indices are allowed,
being their own sections. Write $Y_\infty$
for the expression with each $\Gamma_t A$
replaced by $A$.

\begin{lemma}\label{lem:latlift}
There are a finite set of additional indices,
a constant $L$ of corank $\delta>0$ with
a constant complement on those indices, and a finite-degree object $T$ on
the old and additional indices, with
\begin{equation}\label{eq:latliftframe}
        Y_t+L=\Gamma_t T+L,\qquad
        Y_\infty+L=T+L .
\end{equation}
Consequently
\begin{equation}\label{eq:latliftvalue}
   \delta t r(Y_t)=h_t(T)-h_t(T\cap L),
   \qquad \delta r(Y_\infty)=r(T)-r(T\cap L).
\end{equation}
In particular $t(r(Y_t)-r(Y_\infty))$ has a
finite limit. If $X$ of finite degree is
supported on another disjoint set, with the
additional indices taken off this set, then
\begin{equation}\label{eq:latliftproduct}
 \lim_{t\to\infty} t\big(r(Y_t\cap\Gamma_t X)
                     -r(Y_t)r(X)\big)
                      =r(Y_\infty)d(X).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Two consequences of disjointness}
If $L$ is constant with
a constant complement on indices disjoint from
$F$, then
\begin{equation}\label{eq:latliftjoin}
             \Gamma_t(F+L)=\Gamma_t F+L.
\end{equation}
For such a complement $C$,
decompose $F=(F\cap L)+(F\cap C)$
by rank multiplication. Thus
$(F+L)\cap C=F\cap C$. The left side of
\eqref{eq:latliftjoin} contains $L$ and
intersects $C$ in $\Gamma_t F\cap C$, so
modularity proves the assertion. Below we need
this argument for the sums of the successive
$D$'s on distinct indices, which have complements
given by intersections of their respective
$C_1$'s. Indeed for one more summand $D$ and
an old complementary pair $L,C$, the object
$C\cap C_1$ has the prescribed complementary
rank and meets $L+D$ in zero by
\eqref{eq:latrectzero}.

Secondly, for arbitrary objects $V_1,V_2$
supported off the indices of $L$ we have
\begin{equation}\label{eq:latliftmeet}
      (V_1+L)\cap(V_2+L)=(V_1\cap V_2)+L.
\end{equation}
Indeed $r(V+L)-rL=\delta\,rV$ for every such $V$; apply this to $V_i$,
their sum and intersection and compare ranks.

\proofstep{Construction of $T$ and $L$}
For a single term in the expression take
$L=0$ and $T=A$. Given two expressions with
data $T_i,L_i$, take their additional indices
disjoint, and write $L_0=L_1+L_2$. Its corank
is the product of the two positive coranks.
It has a constant complement by the same
argument as above. For the intersection take
\[
       L=L_0,\qquad
       T=(T_1+L_2)\cap(T_2+L_1).
\]
By \eqref{eq:latliftjoin}, the section of
each term in parentheses equals the sum of the
respective section and constant. For $U_1\ge L_2$,
$U_2\ge L_1$ we have
\[
   (U_1\cap U_2)+L_0=(U_1+L_0)\cap(U_2+L_0)
\]
by modularity twice, first adding $L_1$ then
$L_2$. Apply this identity and then
\eqref{eq:latliftmeet} on the original indices
including the section index; this gives
\eqref{eq:latliftframe} for the intersection, also
without the sections.

For a sum, use one more index with three
complementary pairs as above and take
\[
       L=L_0+D,\qquad
       T=(T_1\cap C_1)+(T_2\cap C_2).
\]
Again $L$ has a constant complement and
positive corank. By \eqref{eq:latdisjointheight}
the section of $T$ is
$(\Gamma_t T_1\cap C_1)+(\Gamma_t T_2\cap C_2)$.
For every $V$ supported off the last index
we have
\[
                  (V\cap C_i)+D=V+D
\]
by decomposing $V$ along $C_i,D$. Adding
$L$ now gives \eqref{eq:latliftframe} for the sum.
This proves the construction by induction.

\proofstep{Ranks and the product formula}
The ranks modulo $L$ on both sides give
\eqref{eq:latliftvalue}, using preservation
of intersections and the constant rule.
The asserted limit follows by expanding
$h_t(F)=t r(F)+d(F)+o(1)$ for fixed $F$.

To prove the last assertion put $B=T\cap L$.
Then
\[
            T\cap(L+X)=B+(T\cap X)=:J.
\]
Indeed, subtracting ranks of sums,
\[
 r\big(T\cap(L+X)\big)=rT+(1-rX)rL+rX-(1-rX)r(T+L)-rX=r(J).
\]
The degree formula \eqref{eq:latcornerd} for
$B\le T$ against $X\le\mathbf1$ gives
\[
 dJ-dB=rX(dT-dB)+(rT-rB)dX.
\]
By \eqref{eq:latliftjoin} the section of
$L+X$ is $L+\Gamma_t X$. Taking the intersection
modulo $L$ by \eqref{eq:latliftmeet} gives
\[
      \delta t r(Y_t\cap\Gamma_t X)
                             =h_t(J)-h_t(B).
\]
Subtract $rX$ times \eqref{eq:latliftvalue},
use $rJ-rB=rX(rT-rB)$, and pass to the limit.
\end{proof}

For any such expression, $Y_t\le\Gamma_t
Y_\infty$ by monotonicity and intersection
preservation. Put
\[
 p_Y=r(Y_\infty),\qquad
 \Delta_Y=\lim_{t\to\infty}t\big(r(\Gamma_t
                Y_\infty)-r(Y_t)\big)\ge0.
\]
For two expressions $Y_t,Z_t$ on disjoint sets
of old indices with the \emph{same} section index,
\begin{equation}\label{eq:latliftboth}
   0\le\lim_{t\to\infty}
      t\big(r(Y_t\cap Z_t)-r(Y_t)r(Z_t)\big)
      \le\min(p_Y\Delta_Z,p_Z\Delta_Y).
\end{equation}
The limit exists by Lemma~\ref{lem:latlift}
for the three expressions, with leading terms
cancelling by disjointness. The upper bounds use
$Z_t\le\Gamma_t Z_\infty$ or the reverse roles
and \eqref{eq:latliftproduct}. For the lower
bound take $T_i,L_i,\delta_i$ as in Lemma~\ref{lem:latlift} with all
additional indices disjoint, and put
\[
       B_i=T_i\cap L_i,\quad L=L_1+L_2,\quad
       J=(B_1\cap T_2)+(T_1\cap B_2).
\]
We have $J=T_1\cap T_2\cap L$ by
\eqref{eq:latrectzero}. Modulo $L$ the image of
$\Gamma_t(T_1\cap T_2)$ is contained in that
of $Y_t\cap Z_t$ by \eqref{eq:latliftmeet}.
Hence
\begin{align*}
 \delta_1\delta_2 t r(Y_t\cap Z_t)
      &\ge h_t(T_1\cap T_2)-h_t(J)\\
      &= t b_1 b_2+b_1 c_2+b_2 c_1+o(1),\\
 b_i&=rT_i-rB_i,\qquad c_i=dT_i-dB_i .
\end{align*}
The expansion uses exactly the two degree
equalities of \eqref{eq:latcornerd}. The same
expansion holds for
$\delta_1\delta_2 t r(Y_t)r(Z_t)$ by
\eqref{eq:latliftvalue}. This proves
\eqref{eq:latliftboth}. In particular the
limit is zero if $\Delta_Y=0$ or $\Delta_Z=0$. When the two expressions are
$\Gamma_t A+N,\Gamma_t A'+N'$ from
\eqref{eq:latjointlength}, the limit is exactly
$G(A,A')$ by rank modularity.

\paragraph{Counting the loss on a finite flag.}
Fix $A_1,A_2$ as in \eqref{eq:latlengthtri}
and write
\[
     R=A_1+A_2,\qquad
     T=\Gamma_t R,\quad M=\Gamma_t A_1+\Gamma_t A_2.
\]
Here $T,M$ depend on $t$.
Put
\[
   h=\lim_{t\to\infty} t(rT-rM)
     =dR+d(A_1\cap A_2)-dA_1-dA_2\ge0.
\]
The equality follows by preserving intersections
and expanding the three section ranks in $rM$;
here $A_1\cap A_2$ may be nonzero.

Take a list $N_1,\ldots,N_b$ of constants of
corank $\epsilon>0$ on the original indices
with $A_i+N_k=\mathbf1$, and a disjoint
simultaneous copy $A_1',N'_1,\ldots,N'_b$
of $A_1$ and the list. Let $p=r(A_1')=r(A_1)>0$,
and take an integer $l\ge1$ such that the
copied cuts for every $l$ distinct indices have
intersection zero. Put
\[
 J_k=L_{12}(N_k)-\Lambda(R,N_k),\qquad
 g_k=\epsilon\Lambda(A_1,N_k)-G_k ,
\]
where $G_k$ is \eqref{eq:latjointlength} with
$A=A_1$, $A'=A_1'$, $N=N_k$, $N'=N_k'$.
Assume the hypotheses for those length formulas,
including the complement $U$, as well as
Lemma~\ref{lem:latlift}. Then \eqref{eq:latcomblim} is a
limit, since its expression without
sections is $\mathbf1$.

\begin{proposition}\label{prop:latflagcount}
Under these conditions
\begin{equation}\label{eq:latflagcount}
      \sum_{k=1}^b J_k
              \le (l-1)h+\frac{l}{p}\sum_{k=1}^b g_k .
\end{equation}
\end{proposition}
\begin{proof}
\proofstep{Notation and limits}
Work inside the interval $[M,T]$ and put
\[
      C=\Gamma_t A_1',\qquad
      Q=M+(T\cap C),\qquad K_k=M+(T\cap N_k).
\]
For any expression $Y$ on the old,
unprimed indices in this interval, write
$\lambda(Y)=\lim_{t\to\infty}t(rY-rM)$.
This exists by Lemma~\ref{lem:latlift}, since
the ranks are squeezed between $rM$ and $rT$.
In particular $r(Y_\infty)=rR$.
For $M\le U\le V\le T$ two such expressions,
modularity gives
\[
      r(Q\cap V)-r(Q\cap U)
              =r(C\cap V)-r(C\cap U).
\]
By \eqref{eq:latliftproduct} we obtain
\begin{equation}\label{eq:latflagshare}
   \lim_{t\to\infty} t\big(r(Q\cap V)-r(Q\cap U)\big)
                        =p(\lambda(V)-\lambda(U)).
\end{equation}
(only $r(U_\infty)=r(V_\infty)$ is needed here).
Also $h-\lambda(K_k)=J_k$, since
$rT-rK_k=r(T+N_k)-r(M+N_k)$
by modularity.

\proofstep{Projections of the copied cuts}
For an object $N'$ on the copied indices and such an
interval $[U,V]$, put
\[
                 P_{U,V}(N')=U+(V\cap N').
\]
This map preserves sums and intersections. Its
increment over $U$ has rank $(rV-rU)rN'$ by
independence from the whole expression including
the section index. Sums are preserved by the
disjoint rank rule for $V$ against the copied
indices, and intersections by inclusion and
equality of ranks. We also use
\begin{equation}\label{eq:latflagdistribute}
 V\cap(K_k+N'_k)=(V\cap K_k)+(V\cap N'_k).
\end{equation}
Indeed, computing the rank on the left by subtracting $r(V+K_k+N'_k)$,
\[
 r\big(V\cap(K_k+N'_k)\big)=r(V\cap K_k)+(rV-r(V\cap K_k))rN'_k .
\]

For $M\le Y\le T$ put
\[
             b_k(Y)=e(Q\cap Y,K_k+N'_k).
\]
Then $b_k$ is increasing and $b_k(M)=0$. Put $D_k=N_k+N'_k$. Then
\[
  b_k(T)\le e(C,\Gamma_t A_1+D_k),\qquad
  \limsup_{t\to\infty}t b_k(T)\le g_k.
\]
In fact $T\cap D_k=(T\cap N_k)+(T\cap N'_k)$
as in \eqref{eq:latflagdistribute}, so
$T\cap(M+D_k)\le K_k+N'_k$. Use
$Q=M+(T\cap C)$ and monotonicity of excess to
obtain the first inequality. For the second,
the excess on the right is the corank of
$\Gamma_t A_1+D_k$ minus the corank after
adjoining $C$. After multiplication by $t$
these tend respectively to
$\epsilon\Lambda(A_1,N_k)$ and $G_k$.

\proofstep{The flag}
Starting with the interval $[M,T]$, insert
$U+(V\cap K_k)$ in each current interval
$[U,V]$, doing this successively for every $k$.
Allow repetitions. This is a finite flag of
old expressions. In each final interval, for
each $k$, either
\[
 V\cap K_k\le U\quad\text{or}\quad U+(V\cap K_k)=V .
\]
Indeed the lower interval has the second
property by modularity and the upper one has
the first, and both properties persist under
subdivision. Record which alternative holds also
on zero intervals, so that the record is
independent of $t$, and let $I$ be the set of
$k$ for which the first alternative is recorded on $[U,V]$. Then
\[
       \sum_{[U,V]} |I|(\lambda(V)-\lambda(U))
                       =\sum_k(h-\lambda(K_k)).
\]
For each $k$, telescope the increments of
$r(Y\cap K_k)$ along the flag: they vanish
on intervals with $k\in I$ and equal the full rank
increments on the others.

\proofstep{Counting}
Let $Q_0=U+(V\cap Q)$. For $k\in I$,
\begin{equation}\label{eq:latflagerr}
 e(Q_0,P_{U,V}(N'_k))\le b_k(V)-b_k(U).
\end{equation}
To see this, let $Z=K_k+N'_k$. Then
$V\cap Z\le P_{U,V}(N'_k)$ by
\eqref{eq:latflagdistribute}. Thus
$Q_0\cap P_{U,V}(N'_k)$ contains
$U+(V\cap Q\cap Z)$. Subtracting ranks yields
\eqref{eq:latflagerr}.
If $|I|\ge l$, intersect the projected
$N'_k$ for any $l$ indices in $I$. Their
intersection is $U$. Consequently the sum of
the corresponding left sides in
\eqref{eq:latflagerr} is at least
$rQ_0-rU$, by intersecting successively starting
at $Q_0$. Averaging over these subsets proves
\[
  |I|\big(r(Q\cap V)-r(Q\cap U)\big)
        \le l\sum_{k=1}^b\big(b_k(V)-b_k(U)\big).
\]
Sum this over those intervals with $|I|\ge l$,
multiply by $t$, and pass to the limit on the
left by \eqref{eq:latflagshare}. On the right
use nonnegativity to include all intervals
and telescope, obtaining the upper bound
$l\sum_k g_k$. After division by $p$, the
omitted intervals on the left contribute at
most $(l-1)h$. This proves
\eqref{eq:latflagcount}.
\end{proof}

\paragraph{The hypotheses for comparing widths.}
Let $f$ be a density of finite energy, $\mu=\mu_f$, $\nu=\nu_f$.
Use the integer-width data in
\eqref{eq:lattruncrank}, including adjunction
and the constant and support rules, and the
disjoint-index, finite-degree and section rules
above. We need the latter on finite lattice
expressions in the kernels and constants used
in the comparison, with the indicated additional
indices. Use arbitrarily many disjoint copies
of indices as needed. A copy of a fixed finite
collection on one index can be made while fixing
other prescribed indices. It preserves degrees,
ranks, constants and section operations in the
expressions involving the copied index together
with the fixed indices. In particular this holds
for the joint ranks in \eqref{eq:latcomblim}.
A permutation action on indices of each width,
preserving the data and fixing objects supported
off the moved indices, suffices.

Use the supported maximizers of
Proposition~\ref{prop:latflag} on
$K_j(f^\dagger)$. Require for these maximizers
$P$ the action, mixed rank, specialization and
thin value rules of
\eqref{eq:lattruncrank}--\eqref{eq:latthinvalues}.
In particular the specialization of $R_z P$
has the same rank as $P$ and is supported on
$j$. We also specify the simultaneity needed
in specialization. For a finite list of
densities $p$ and real $s\in[0,W]$ at index $i$
of width $W$, require at the same choice $y$
\begin{equation}\label{eq:latcutlim}
 W r(\Gamma_i U\cap T_i(s)\cap J_i(y,p))
                           =h_{s-\mu_p}(U)
\end{equation}
for $U=\mathbf1,P$ and for $U=K_j(f^\dagger)$
on one fresh index $j$ at each of a sequence
of integral widths tending to infinity and at
one prescribed integral width; the list
may include the finitely many sums needed
below. The rule follows from
\eqref{eq:lattruncrank} by specializing
$K_i(p)$ and fixing the constants $\Gamma_i U$
and $T_i(s)$ if these countably many generic
conditions and the other finitely many conditions
can be imposed simultaneously; an intersection property
for finite lists alone does not imply this.
Alternatively one may impose directly the same
rank rule for cuts by any effective divisor of
degree $\mu_p$ representing $J_i(y,p)$.

A cut of effective width $b=s-\mu_p$ on $i$
will mean a constant
$X=T_i(s)\cap J_i(y,p)$ in this rule; $r(X)=b_+/W$. By specialization,
$T_i(s)\cap J_i(y,p)\cap T_i(s')\cap J_i(y,p')=T_i(\min(s,s'))\cap J_i(y,p\vee p')$, and
$\mu_{p\vee p'}=\mu_p+\mu_{p'}$ if $p,p'$ have disjoint supports.
Put $A=K_i(f)\cap X$. Then
at each prescribed width $t$ in
\eqref{eq:latcutlim},
\begin{equation}\label{eq:latcutvolume}
    W h_t(A)=W t r(\Gamma_j K_i(f)\cap X)
             =t h_b(K_j(f^\dagger))=V_f(b,t),
                   \qquad w_j=t .
\end{equation}
The second equality uses adjunction and
\eqref{eq:latcutlim}; the last holds also
for $b\le0$, both sides being $0$. Since $K_i(f)$
and $X$ have finite degree, so does $A$.
By the large parameter limit and
\eqref{eq:latvoldef},
\begin{equation}\label{eq:latcutdegree}
      W r(A)=(b-\mu)_+,\qquad
      -W d(A)=(b-\mu)\nu+B_f(b-\mu)\quad(b\ge\mu).
\end{equation}
Indeed for $b\ge\mu$, subtract
$V_f(b,t)$ from $(b-\mu)(t-\nu)$ and let
$t\to\infty$. For $b<\mu$ the volume
vanishes along the sequence, so $A=0$.

\begin{theorem}\label{thm:latflat}
Under these assumptions, for each finite-energy
density $f$,
\[
                  B_f(a)=E(f)\qquad (a>0).
\]
In particular at any integer index $i$ of width
$W>\mu$ we have
\[
             -W d(K_i(f))=(W-\mu)\nu+E(f).
\]
\end{theorem}
\begin{proof}
Fix $a>0$. Put $B=B_f$ and for $0<m<x$
write
\[
    S_m(x)=\frac{B(x)-B(x-m)}m,\qquad
    c=\nu+\inf_{0<m<a/2}S_m(a).
\]
By concavity and monotonicity, $S_m(a)\to c-\nu\ge0$ as $m\downarrow0$.
Fix an integer $W>\mu+2a$ and an index $i$ with $w_i=W$;
they remain fixed as all errors
tend to zero. Set $p_0=a/W$.

\proofstep{One supported maximizer}
Fix $\eta>0$. Choose $0<\tau<a/2$ so that
\[
 \frac{B(a-\tau/2)-B(a-\tau)}{\tau/2}
       =2S_\tau(a)-S_{\tau/2}(a)
                          < c-\nu+\eta/2 .
\]
Choose a sufficiently large even integer $w$
with $w/2>\nu$ such that the same secant of
$D_f(\,\cdot\,,w-\nu)$ is at most
$c-\nu+\eta$, and
\begin{equation}\label{eq:latnearheight}
                 D_f(a,w/2-\nu)>B(a)-a\eta.
\end{equation}
(only convergence at three positive arguments
is used). On a disjoint index $j$ of width $w$
take a supported maximizer $P$ below
$K_j(f^\dagger)$ for $d+(\mu+a-\tau/2)r$.
By adjunction
\[
 w h_{\mu+b}(K_j(f^\dagger))
                  = b(w-\nu)-D_f(b,w-\nu)
                        \qquad (b\ge0).
\]
Taking the secant at $a-\tau,a-\tau/2$ on
the left gives at most $w rP$ by using $P$ as
a competitor also at the lower endpoint. Therefore
\begin{equation}\label{eq:latpeakflat}
 \begin{aligned}
                w(1-rP)&\le c+\eta,\\
   h_{\mu+a}(P)-h_{\mu+a-m}(P)&=m\,rP
                         \qquad(0<m\le\tau/2).
 \end{aligned}
\end{equation}
For the second line: $P$ is a maximizer
among its subobjects at every parameter
$\ge\mu+a-\tau/2$, since it has the largest
rank there.

\proofstep{A family of cuts}
By \eqref{eq:latthinvalues} choose a density
$\alpha$ small near the identity with
\[
   m=\mu_\alpha=a/n<\tau/2,\qquad
   \epsilon=m/W,\qquad
   w e(\Gamma_i P,K_i(\alpha)+P)\le\eta\epsilon
\]
for some positive integer $n$: after
choosing the required small support and size
bound, rescale a nonzero continuous bump in
that support to mass $a/n$ with $n$ large.
We may take the support in $\{|x|<1\}$.
For any finite number $b_0$ of indices let
$z_k=(3k,1)$, $1\le k\le b_0$, so that the
$\alpha_k=T_{z_k}\alpha$ have disjoint supports.
Use two more densities $u,v$ of masses $a,\mu+a$
with supports disjoint from each other and from
all the $\alpha_k$ (translate bumps to the left and scale).
Use one simultaneous specialization $y$ with
\eqref{eq:latcutlim}, including the prescribed
width $w/2$, and the specialization rules for
the indicated finite list of expressions. Put
\[
 \begin{aligned}
 X&=T_i(\mu+2a),& X_1&=T_i(\mu+a),
      & X_2&=X\cap J_i(y,u),\\
 U&=J_i(y,v),& N_k&=J_i(y,\alpha_k),
      & Q_k&=\operatorname{val}_y(R_{z_k}P),
 \end{aligned}
\]
where $\operatorname{val}_y$ denotes the
specialization. For $X,X_1,X_2,U,\mathbf1$ the
effective widths are respectively
\[
              \mu+2a,\quad\mu+a,\quad\mu+a,
                      \quad W-\mu-a,\quad W.
\]
Every intersection with $s$ distinct $N_k$
reduces the effective width by $sm$ before
taking positive parts, by the disjoint
supports and the simultaneous rule for each of
the finitely many sums of densities. In particular
$rN_k=1-\epsilon$, and every
$l=\lceil1/\epsilon\rceil$ such cuts meet in zero.
The effective width of $X_1\cap U$ is zero,
so $X_1,U$ are complementary. Also
$U+N_k=\mathbf1$ since $W-\mu-a>m$.

Set $K=K_i(f)$ and put
\[
          A_1=K\cap X_1,\qquad
          A_2=K\cap X_2,\qquad R=K\cap X.
\]
The effective width of $X_1\cap X_2$ is $\mu$.
By \eqref{eq:latcutdegree},
\[
       A_1\cap A_2=0,\quad rA_1=rA_2=p_0,\quad
       A_1+A_2=R,\qquad rR=2p_0 .
\]
Indeed $A_1,A_2\le R$ and $rA_1+rA_2=rR$. Moreover
$rA_\beta-r(A_\beta\cap N_k)=\epsilon=1-rN_k$, hence $A_\beta+N_k=\mathbf1$.
For $\beta=1,2$ the lengths are
\begin{align}
       \Lambda(A_\beta,N_k)&=\epsilon(\nu+S_m(a)),
                   &\Lambda(R,N_k)&=\epsilon(\nu+S_m(2a)).
                                            \label{eq:latcutlength}
\end{align}
In particular each first length is at least
$\epsilon c$. Also
\begin{equation}\label{eq:latflatloss}
        h=dR-dA_1-dA_2=\frac{2B(a)-B(2a)}{W}
\end{equation}
is independent of all the choices in
the list.

\proofstep{The first error}
$Q_k$ is supported on $j$ with rank
$rP$. Applying $R_{z_k}$ and then specializing
gives
\begin{equation}\label{eq:latvalueflat}
             w e(\Gamma_i P,N_k+Q_k)\le\eta\epsilon.
\end{equation}
Here $\Gamma_i P$ is constant and
fixed by both operations, so no uniform thin estimate over translates is needed.
For $\beta=1,2$ put $H_\beta=\Gamma_i P\cap X_\beta$.
By adjunction and $P\le K_j(f^\dagger)$,
\[
              H_\beta\le\Gamma_j A_\beta .
\]
By \eqref{eq:latcutlim} and
\eqref{eq:latpeakflat},
\[
 W e(H_\beta,N_k)
      =h_{\mu+a}(P)-h_{\mu+a-m}(P)
      =m\,rP=W e(Q_k,N_k),
\]
using disjointness for the last equality.
Consequently
\[
 \begin{aligned}
  e(Q_k,\Gamma_j A_\beta+N_k)
      &\le e(Q_k,H_\beta+N_k)
       =e(H_\beta,Q_k+N_k)\\
      &\le e(\Gamma_i P,N_k+Q_k).
 \end{aligned}
\]
The middle equality subtracts the equal ranks
of $Q_k+N_k$ and $H_\beta+N_k$ from the rank
of their sum. With \eqref{eq:latvalueflat},
$e(Q_k,\Gamma_j A_\beta+N_k)\le\eta\epsilon/w$.

\proofstep{The second error}
For each $\beta$, all but at most
$n-1$ indices satisfy
\begin{equation}\label{eq:lath1flat}
       h^1_{w/2}(A_\beta/(A_\beta\cap N_k))
                                     \le\eta\epsilon.
\end{equation}
Indeed put $A=A_\beta$ and take any $n$
indices. Every subfamily of size $s\le n$
cuts $A$ by rank $s\epsilon$ by
\eqref{eq:latcutdegree}. For these indices
take any $A\cap N_k\le Z_k\le A$. Then
$Z_k+\bigcap_{j<k} Z_j=A$, the intersection
being taken over earlier indices in the
subfamily, initially $A$. It suffices to
verify this when $Z_k=A\cap N_k$ for all $k$,
which follows by subtracting ranks. For
$F(Y)=dY+(w/2)rY$, supermodularity now gives
\[
       \sum_k(F(Z_k)-F(A))
                \le F\Big(\bigcap_k Z_k\Big)-F(A)
                \le h^1_{w/2}(A/0).
\]
Taking suprema independently bounds the sum of
the $n$ left sides of \eqref{eq:lath1flat}.
By \eqref{eq:latcutvolume},
\eqref{eq:latcutdegree} and \eqref{eq:latnearheight},
\[
 W h^1_{w/2}(A/0)=B(a)-D_f(a,w/2-\nu)
                             < a\eta=Wn\eta\epsilon .
\]
This proves the count.

\proofstep{Conclusion}
Take $b_0$ so large that
\[
     b_0>4(n-1)+\frac{(l-1)h}{\eta\epsilon}.
\]
This choice precedes specialization by
\eqref{eq:latflatloss}. Take a simultaneous
disjoint copy of the summands and the entire
list of cuts, fixing $j$ and hence each $Q_k$,
the prescribed index of width $w/2$, and the
common fresh indices in the length limits.
The same counting proof gives
\eqref{eq:lath1flat} off at most $n-1$ indices
for each copied summand, since the ranks of
all the intersections with subfamilies of cuts,
the degrees of the summands and the absolute
section ranks at $w/2$ are preserved (no copy of every competitor in
the interval supremum is needed). Retain the indices
where all four bounds hold, leaving
$b>(l-1)h/(\eta\epsilon)$ indices.
For each retained index we have
\eqref{eq:latamp} with
$A=A_1$, $A'=A_1'$ or $A_2'$ and with $Q_k$
in the role of the object supported on the
common section index in
Proposition~\ref{prop:latcopygap}.
Use \eqref{eq:latpeakflat}, \eqref{eq:latcutlength},
the first excess bound above and
\eqref{eq:lath1flat}. Proposition~\ref{prop:latcopygap}
gives $g_k\le5\eta\epsilon^2$. Apply
Proposition~\ref{prop:latflagcount} with $p=p_0$.
For at least one retained index,
\[
     J_k\le \frac{(l-1)h}b+\frac{5l\eta\epsilon^2}{p_0}
                        \le (1+10/p_0)\eta\epsilon
\]
since $l\epsilon\le 2$. By \eqref{eq:latlengthtri}
and \eqref{eq:latcutlength} we obtain
\[
 \epsilon\big(S_m(a)-S_m(2a)\big)
   =\Lambda(A_1,N_k)-\Lambda(R,N_k)
   \le 10\eta\epsilon+J_k.
\]
By concavity, since $m<a/2$,
\[
 S_m(2a)\le\frac{B(2a)-B(3a/2)}{a/2}\le\frac{B(3a/2)-B(a)}{a/2}\le S_m(a),
\]
and the difference of the two middle terms is at most
$(11+10/p_0)\eta$ for every $\eta>0$, with
$p_0$ fixed. Thus the two slopes agree.
A concave function attaining its chord at
the midpoint agrees with the chord on the
whole interval. Indeed any strictly larger
intermediate value on either half would raise
the midpoint value by joining it to the opposite
endpoint. We conclude that $B$ is affine on
each $[a,2a]$. Overlapping such intervals shows
it is affine on $(0,\infty)$, hence constant
there by monotonicity and $B\le E(f)$.
Its supremum is $E(f)$ since $B(0)=0$. (No
continuity at zero is asserted.)
\end{proof}

\paragraph{One width suffices.}
Here and below we use the convolution
\[
  (f*g)(z)=\int f(zy^{-1})g(y)\,dy
          =\int f(y)g(y^{-1}z)\,dy .
\]
The two integrals agree by invariance of Haar
measure on this unimodular group. If $f,g$ are densities, so is $f*g$, by nonnegativity,
the compact support bound, boundedness and
lower semicontinuity under the integral.

\begin{corollary}\label{cor:latonewidth}
Assume also the covariance, bump and triangle
hypotheses of Proposition~\ref{prop:latvolsum}
and the preceding volume construction. If
$B_f(a)<\infty$ at any one $a>0$, then $f$
has finite energy and $E(f)=B_f(a)$.
\end{corollary}
\begin{proof}
\proofstep{Convexity of $B_\cdot(a)$}
At fixed $a$ the function $f\mapsto B_f(a)\in[0,\infty]$
is convex on densities.
Indeed $B_{t f}(ta)=t^2B_f(a)$ by
\eqref{eq:latvolcov}, so Proposition~\ref{prop:latvolsum}
gives midpoint convexity. Lower semicontinuity
under $L^1$ convergence with fixed compact
support bound then gives convexity by dyadic
approximation. Also $B_{T_y f}(a)=e^{x(y)}B_f(a)$.

\proofstep{Finite energy of $f*\chi$}
Choose continuous nonnegative bumps $\chi$
of finite energy, of mass one and supported
in neighbourhoods shrinking to $1$, by scaling
the bumps of \eqref{eq:latvolbump}. For each
fixed $\chi$, the second expression for $f*\chi$
is a weighted average of left translates of
$\chi$ times $\mu_f$. These translates have
energy $e^{x(y)}E(\chi)$, by the left invariance
for the weighted densities $e^{x/2}\chi$.
Hence $f*\chi$ has finite energy. Explicitly,
for $\mu_f>0$, partition the support of $f$
into finitely many Borel pieces of diameter
at most $\delta$, taking one representative
$y$ in each nonempty piece and weight equal to
the integral of $f$ there. The corresponding
sums converge in $L^1$ with common compact
support bound as $\delta\downarrow0$, by
uniform continuity on compact sets. Their
square root energies are bounded by
$\mu_f\max_{y\in\operatorname{supp}f}e^{x(y)/2}
\sqrt{E(\chi)}$ by the triangle inequality.
Use lower semicontinuity. The zero mass case
is immediate.

\proofstep{The bound}
Apply the same approximation to the first
expression for $f*\chi$, now using the convexity
at fixed $a$ and the probability weights from
$\chi$. The needed $L^1$ continuity of
$y\mapsto T_y f$ follows by approximating $f$
in $L^1$ by continuous densities on one compact
set as in Lemma~\ref{lem:latvolbelow}, then
using right invariance of Haar measure. Hence
\[
    E(f*\chi)=B_{f*\chi}(a)
                  \le B_f(a)\int e^{x(y)}\chi(y)\,dy .
\]
Here Theorem~\ref{thm:latflat} is used only
after proving finite energy of the convolution.
By the same translation continuity, $f*\chi$
tends to $f$ in $L^1$ with common compact
support bound. The integral on the right tends
to one. Lower semicontinuity now gives
$E(f)\le B_f(a)$, and the reverse inequality
is part of the definition.
\end{proof}

\section{The energy of a convolution}\label{sec:latconv}

\sectionopening{In this section, we continue with the indices of integer width of
Sections~\ref{sec:lattriangle} and~\ref{sec:latwidths}. Using in addition an
estimate comparing orders of vanishing at different widths, we prove
Proposition~\ref{prop:latcompvolume} and Theorem~\ref{thm:latcompfull}, which
give \eqref{eq:latcomposition}; in particular $E(f*g)\le E(f)E(g)$.}

\subsection{A volume comparison for convolution}
\label{sec:latcomposition}

\sectionopening{In this subsection, we prove
\begin{equation}\label{eq:latcomposition}
               E(f^\dagger*g)\le E(f)E(g)
\end{equation}
for finite-energy densities $f,g$ (Theorem~\ref{thm:latcompfull}), in
particular for a function and its adjoint. We use the indices of integer
width of Subsection~\ref{sec:latrealsite}, the hypotheses of
Proposition~\ref{prop:latvolsum} and Theorem~\ref{thm:latflat}, and the
compatibility \eqref{eq:latcomptransfer} of vanishing at different widths.
The argument uses repeated independent copies, with one section index common
to all copies on each of the two sides: products of intervals
(Lemma~\ref{c20:lem-prod}, Lemma~\ref{lem:latprodmean}), a quotient estimate
and an independent sum (Lemmas~\ref{c20:lem-trunc} and~\ref{c20:lem-sum}),
families of pairs and the adjunction of one pair
(Lemma~\ref{lem:latcompadd}), the estimate after the last factor
(Lemma~\ref{c20:lem-terminal}), and a rank computed in two directions
(Proposition~\ref{prop:latcompvolume}).}

\paragraph{Two forms of a product of intervals.}
Write $I=X/B$, $J=Y/D$ for intervals of finite
degree on disjoint sets of indices. Use the
notation
\[
       p(I)=rX-rB,\qquad d(I)=dX-dB,\qquad
       m(I)=d(I)/p(I)\quad(p(I)>0)
\]
and abbreviate $h_t(X/B)$ by $h_t(I)$, with the
same convention for $h^1$. Set
\[
 \begin{aligned}
    F&=X\cap Y, & C&=B+D, &
    J_0&=(B\cap Y)+(X\cap D),\\
    L&=F+C, & I\otimes J&=F/J_0, &
                       I\diamond J&=L/C .
 \end{aligned}
\]
\begin{lemma}\label{c20:lem-prod}
We have
\begin{equation}\label{eq:latprodcorners}
    J_0=F\cap C,\qquad L=(X+D)\cap(B+Y).
\end{equation}
Both $I\otimes J$ and $I\diamond J$ have rank $p(I)p(J)$ and
degree $p(I)d(J)+p(J)d(I)$, and
\begin{equation}\label{eq:latprodsection}
 h_{u+v}(I\diamond J)\le h_{u+v}(I\otimes J)
                 \le p(J)h_u(I)+p(I)h_v(J)
                         \qquad(u,v\in\R);
\end{equation}
the same holds for $h^1$.
\end{lemma}
\begin{proof}
\proofstep{The corners}
By modularity: intersect $B+D$ first with $X$,
then with $Y$, using $B\le X$ and $X\cap D\le Y$.
The other equality follows by using
$X\cap(B+Y)=B+(X\cap Y)$ and then
adding $D\le B+Y$.

\proofstep{Rank and degree}
For
$\otimes$ the rank and degree formulas are the corner calculation
\eqref{eq:latcornerd}. For $\diamond$,
the rank formula follows by modularity. We claim
\begin{equation}\label{eq:latprodexact}
            dL+dJ_0=dF+dC .
\end{equation}
Supermodularity gives the lower bound. For
the upper bound,
\[
       dL+dX\le d(X+D)+d(B+F).
\]
Indeed $L+X=X+D$ and $L\cap X=B+F$.
Write $x=rX$, $b=rB$, $y=rY$, $a=rD$.
By \eqref{eq:latcornerd} the right side is
\[
       (1-a)dX+(1-x)dD
               +dF+(1-y)dB-b\,dY .
\]
Subtracting $dX$ gives $dF+dC-dJ_0$, as is
also seen by expanding $dC=(1-a)dB+(1-b)dD$
and $dJ_0=d(B\cap Y)+d(X\cap D)-d(B\cap D)$.
This proves \eqref{eq:latprodexact}, hence the degree formula for $\diamond$.

\proofstep{Section functions}
Now \eqref{eq:lattranspose} and
Lemma~\ref{lem:latfullflag} give \eqref{eq:latprodsection};
subtracting the linear terms gives it for $h^1$.
\end{proof}

\paragraph{Control at the mean degree.}
Use copies preserving $h_t$ on the individual
intervals being copied; this holds, for example, if copies are restrictions
of rank- and degree-preserving lattice
automorphisms. In the following
lemma it suffices that the two limits in \eqref{eq:latprodtail}
be uniform among the copies with the same
rank and degree.

\begin{lemma}\label{lem:latprodmean}
Take a fixed finite list of intervals of
positive rank, and products $I$ of at most
$n$ independent copies drawn from the list,
starting with $\mathbf1/0$ and adjoining
one interval at a time by either product.
Then, uniformly over all such choices,
\[
            \frac{h_{-m(I)}(I)}{p(I)}=o(n)
                                    \qquad(n\to\infty).
\]
\end{lemma}
\begin{proof}
\proofstep{The two ends}
Write $H_J(t)=h_t(J)/p(J)$ for any interval $J$ with $p(J)>0$.
For each interval $J$ of the list,
\begin{equation}\label{eq:latprodtail}
        H_J(-M)\to0,\qquad H_J(M)-M-m(J)\to0
                                      \qquad(M\to\infty).
\end{equation}
Indeed the first is the limit at the lower
endpoint as in the proof of
Lemma~\ref{lem:latfullflag}, the second is
$h^1_M(J)/p(J)$ at the upper endpoint.
Explicitly, for $J=Y/D$ take largest
maximizers of $d\mp Mr$ on the interval as
positive integer $M$ increases. They decrease
to $D$ or increase to $Y$ respectively, by
the comparison of maximizers and the rank
bounds $-dD/M$ or $-dY/M$ on the distance to
the corresponding endpoint. Upper
semicontinuity of degree gives the limits
by discarding the nonpositive rank penalties.

\proofstep{One factor}
For $\xi>0$ choose $M$ such that both quantities
in \eqref{eq:latprodtail} are at most $\xi$
for all intervals of the list. For each such
$J$ we construct a random variable $S_J$ with finitely many values in $[-M,M]$
such that
\begin{equation}\label{eq:latprodwalk}
  \begin{aligned}
    \mathbb E S_J&\le m(J)+2\xi,\\
    H_{I\diamond J}(t),\ H_{I\otimes J}(t)
       &\le \xi+\mathbb E H_I(t+S_J).
  \end{aligned}
\end{equation}
Take the supported flag of maximizers from
the proof of Proposition~\ref{prop:latflag}
on $J$ with decreasing thresholds
$M=s_0>\dots>s_k=-M$ at spacing at most $\xi$.
Assign the value $M$ to its initial interval, the
preceding threshold to the
interval between two successive maximizers, and $-M$ to the final
interval ending at $Y$.
Let $S_J$ take each value with probability the rank
of its interval divided by $p(J)$, adding
probabilities if values coincide. Denote the
successive intervals and values by $J_i,S_i$.
The initial interval has $d(J_0)\ge M\,p(J_0)$. On each intermediate interval
the degree is at least $(S_i-\xi)p(J_i)$.
On the final interval the discrepancy
$-M p(J_i)-d(J_i)$ is at most $h^1_M(J)$
by taking its bottom as a competitor. Summing proves the first
line. Moreover
\[
              \sum_i h_{-S_i}(J_i)\le h_{-M}(J)
\]
since all but the initial interval have slopes
at most their assigned value. Split the product
$I\otimes J$ along this flag, as in the proof
of Lemma~\ref{lem:latfullflag}, and use
\eqref{eq:latprodsection} on each resulting
product with parameters $t+S_i,-S_i$. Divide
by $p(I)p(J)$ and use the first comparison
in \eqref{eq:latprodsection} also for the
$\diamond$ product. This proves the second
line.

\proofstep{Iteration}
Iterate \eqref{eq:latprodwalk}, drawing an
independent $S_J$ for each successive factor.
The degree ratios $m(J)$ sum to $m(I)$ by
the degree formula. For the initial $\mathbf1/0$ we have
$H(t)=t_+$. The final estimate for
$H_I(-m(I))$ is at most
\[
       n\xi+\mathbb E\Big(\sum_J(S_J-m(J))\Big)_+
                            \le3n\xi+M\sqrt n .
\]
Indeed the expectation of the sum inside
the positive part is at most $2n\xi$, and its
variance is at most $nM^2$ by independence.
With $M$ fixed for this $\xi$, divide by $n$,
take the uniform upper limit as $n\to\infty$,
then let $\xi$ tend to zero.
\end{proof}

\paragraph{A quotient estimate and an independent sum.}

\begin{lemma}\label{c20:lem-trunc}
Let $N$ be a constant, $A$ of finite degree,
$B=A\cap N$, and $i$ a section index
off both, of integer width $W$. Let $0\le u\le W$ and assume
the truncated section rules also on
a supported maximizer $Z$ of $d+ur$ on $A/B$
and on $Z+N$. Then
\begin{equation}\label{eq:latcomptrunc}
 h_u(A/B)\le
 W e\big((\Gamma_i A+N)\cap(T_i(u)+N),N\big)
                              +h^1_W(B/0).
\end{equation}
\end{lemma}
\begin{proof}
We have $Z\cap N=B$ and
$W e(\Gamma_i Z,N)=h_W(Z)-h_W(B)$.
On intersecting $\Gamma_i Z+N$ with $T_i(u)+N$
the rank loss is at most that incurred by
$\Gamma_i(Z+N)$, which contains $\Gamma_i Z+N$.
The intersection of $\Gamma_i(Z+N)$
with $T_i(u)+N$ contains
$(\Gamma_i(Z+N)\cap T_i(u))+N$. Thus $W$
times this loss is at most
\begin{align*}
  h_W(Z+N)-h_u(Z+N)-(W-u)rN
                         &\le (W-u)(rZ-rB).
\end{align*}
Here $W r(T_i(u)\cap N)=u\,rN$ and we used
the rank bound on increments of the section
supremum. Subtracting this loss from
$h_W(Z)-h_W(B)$ leaves at least
$h_u(A/B)-h^1_W(B/0)$ by taking $Z$ itself as
a competitor below $Z$. Use $Z\le A$ to conclude.
\end{proof}

\begin{lemma}\label{c20:lem-sum}
Let $F_1,\ldots,F_n$ be finite-degree
objects on disjoint indices with
\[
 1-rF_i=q>0,\qquad -d(F_i)=d_0,\qquad h^1_x(F_i/0)\le\eta
\]
for a common $x>0$.
Put $S_j=\sum_{i\le j} F_i$. Then
\begin{align}
 1-rS_n&=q^n,\qquad -dS_n=n q^{n-1}d_0,\nonumber\\
 h^1_x(S_n/0)&\le n(q+d_0/x)^{n-1}\eta .
                                        \label{eq:latcompsum}
\end{align}
\end{lemma}
\begin{proof}
The first two formulas follow by iterating the
$\diamond$ product with top $\mathbf1$.
For the last, choose a supported maximizer
$F_i'$ for $d+xr$ below $F_i$. Then
$h^1_x(F_i'/0)=0$, and comparison with $F_i$
gives $1-rF_i'\le q+d_0/x$. Put
$S_j'=\sum_{i\le j}F_i'$. We have
$h^1_x(S_j'/0)=0$. Indeed if $X,Y$ have this
property and $U\le X+Y$, write $F=d+xr$.
Then
\[
 F(U)\le F(U\cap X)+F(U+X)-F(X)\le F(U+X)\le F(X+Y)+F((U+X)\cap Y)-F(Y)
\le F(X+Y),
\]
and induction proves the assertion.

Write $H_j=h^1_x(S_j/S_j')$ and take both
initial sums to be zero. Split the interval
$S_{j+1}/S_{j+1}'$ at $S_j+F_{j+1}'$, using
subadditivity along flags for $h^1$ obtained
by subtraction of the additive linear terms.
For the lower piece use \eqref{eq:latprodsection}
for $S_j/S_j'$ and $\mathbf1/F_{j+1}'$,
in its $h^1$ form at $x,0$. For the upper
piece use $F_{j+1}/F_{j+1}'$ and
$\mathbf1/S_j$ at $x,0$. Since
$h^1_0(\mathbf1/Y)=0$ and
$h^1_x(F_{j+1}/F_{j+1}')\le\eta$, this gives
\[
           H_{j+1}\le(q+d_0/x)H_j+q^j\eta.
\]
Iteration and $h^1_x(S_n/0)\le H_n$ prove
\eqref{eq:latcompsum}.
\end{proof}

\paragraph{Compatibility of vanishing at different widths.}
For the following comparison require the
specialization and support rules on the finite
lattice expressions of kernels and constants
in use, fixing the prescribed constants.
At a fixed specialization point $z$ write
$D_i(P)=J_i(z,P)$ for the constant cut on
index $i$. We need a common choice for the
finitely many fixed quantities $L_i(P,R;H,N)$
below under consideration and for the
corresponding $L_{j_k}(0,R;H,N)$ at one
sequence of fresh integral widths tending to
infinity. A family of nonempty generic sets
closed under countable intersections suffices
for this simultaneity.
For a finite-degree $H$ and a constant $N$
on the old indices, put
\[
   L_i(P,R;H,N)=w_i\,e\big(\Gamma_i H\cap D_i(P),
                                      N+D_i(P+R)\big).
\]
We require $D_i(0)=\mathbf1$ and the implication
\begin{equation}\label{eq:latcomptransfer}
   \liminf_{k\to\infty}L_{j_k}(0,R;H,N)=0
           \quad\Longrightarrow\quad L_i(P,R;H,N)=0
\end{equation}
on the indicated common choices, where $i$
and the $j_k$ are off the old indices and
$w_{j_k}\to\infty$. The pair $H,N$ may depend
on $z$ but stays fixed along the sequence.
For each such quantity we require this implication at
the fixed index and also at every index of the
sequence with its remaining tail, at the same
$z$. It is used for $P=0$ on finite expressions,
and for arbitrary $P$ only on one elementary
pair at a time; the latter use could instead
be replaced by the elementary rule below with
a background on both indices.

Two sufficient conditions for \eqref{eq:latcomptransfer}:
\begin{enumerate}
\item It suffices to have a nonnegative number
$\ell_R(H,N)$ independent of width with
\[
 \begin{aligned}
    L_i(P,R;H,N)&\le \ell_R(H,N),\\
    \ell_R(H,N)&\le L_j(0,R;H,N)
                         +h^1_{w_j-\mu_R}(H/0).
 \end{aligned}
\]
Indeed $h^1_{w_j-\mu_R}(H/0)\to0$ as
$w_j\to\infty$; the second bound is needed
only in the limit.
\item For an ordinary linear realization there
is a direct criterion. Use vector dimensions
normalized so that the dimensions on the two
widths in question represent $w_i r$ and
$w_j r$ with the same factor. Suppose for
each sufficiently large $j$ in the sequence
there are at most $b$ linear maps, with $b$
independent of $j$, from
$\Gamma_i H\cap D_i(P)$ into $\Gamma_j H$
such that if all images lie in $N+D_j(R)$
then the original element lies in $N+D_i(P+R)$.
Here each $N$ is extended in the corresponding
space. Write $S=\Gamma_i H\cap D_i(P)$,
$A=S\cap(N+D_i(P+R))$, and let $K$ be the
common kernel after projection to the target
quotients. Then $K\le A$, so $\dim(S/A)\le\dim(S/K)$, which is at most the
sum of the ranks of the projected maps. Hence
$L_i(P,R;H,N)\le b L_j(0,R;H,N)$. The
same conclusion with a vanishing error holds
if the normalized dimension of $K/(K\cap A)$
tends to zero.

For example take a field $k$, $k^d$-valued
polynomials in $u$ of degree below the width,
and a fixed subspace $N_0\subset k^d$ giving
$N$ coefficientwise. Use fixed monic polynomials
$p,r$ for $P,R$, and $pr$ for $P+R$, with
each cut imposing componentwise divisibility.
If at every width the sections of $H$ are the
polynomials of that degree bound lying in one
fixed $k(u)$-linear subspace of $k(u)^d$, the single
map $a\mapsto a/p$ suffices. Indeed the image
is a polynomial belonging to the required
subspace. Modulo $N_0$ its divisibility by $r$
is equivalent to divisibility of the original
element by $pr$, also if $p,r$
have common factors (extend a basis of $N_0$ to a basis of $k^d$).
These conditions give only
\eqref{eq:latcomptransfer}.
\end{enumerate}

Separate rank identities at the individual
widths do not imply \eqref{eq:latcomptransfer}. Over $\R$
take the lattice of $0,\mathbf1$ and three
distinct lines $N,M,H$ in a plane, with ranks
given by half the dimensions, the coordinate
lines constant and $dH=-1/2$, all other
degrees zero. This is a supermodular degree.
At integer width $t$ take pairs of polynomials
of degree less than $t$ with rank equal to
dimension divided by $2t$. Extend $N,M$
coefficientwise and put
\[
       \Gamma_t H=\{((1+u)a,ua):\deg a<t-1\},
\]
including zero. This preserves intersections
of the displayed old objects, since neither
projection on $\Gamma_t H$ has a kernel.
Truncate the degrees at $s$ with $0\le s\le t$
integral and use divisibility by
$(u-b_t)^m$ for the cut of integral mass $m$.
The dimension after both operations on
$\Gamma_t H$ is $(s-m-1)_+$ since $1+u,u$
are coprime. Thus $t$ times the rank equals
$h_{s-m}(H)$, independently of $b_t$, and similarly for constants. Set $b_3=1$ and $b_t=0$ for $t>3$.
Take $N$ the first coordinate line, $P=0$,
$R$ of mass one. At $t=3$ the choice $a=1$
gives second coordinate nonzero at $1$, so
the scaled excess is $1/2$. At every $t>3$ the
second coordinate always vanishes at $0$.
Thus \eqref{eq:latcomptransfer} fails. The
example concerns only the separate integral
truncation and mixed rank identities, not the other geometric
hypotheses.

\paragraph{Families of pairs.}
Here and in the rest of the comparison the
objects in the families and intervals
are finite expressions in kernels and constants
in the stated specialization domain. Supported
maximizers used in \eqref{eq:latcomptrunc} have
their own section requirements as specified
there. Use finite families $\mathcal G$ of pairs
$(U,V)$ of finite-degree objects on old indices,
with disjoint supports for the two entries
of each pair; different pairs may involve
the same indices. On fresh distinct indices $i,j$
of widths $x,y$ form
\[
 \begin{aligned}
  L_i(\mathcal G)&=\bigcap_{(U,V)\in\mathcal G}
                               (\Gamma_i U+V),\\
  M_j(\mathcal G)&=\bigcap_{(U,V)\in\mathcal G}
                               (U+\Gamma_j V),\\
  Z_{ij}(\mathcal G)&=\bigcap_{(U,V)\in\mathcal G}
                               (\Gamma_i U+\Gamma_j V).
 \end{aligned}
\]
Here $L_i(\mathcal G)$ denotes an object, distinct
from the number $L_i(P,R;H,N)$.
The empty intersection is $\mathbf1$. We use the
section rules on all of these expressions and on
the finite sums and intersections below, each
time taking sections off the stated support.
Then
\begin{equation}\label{eq:latcompswitch}
  \Gamma_j L_i(\mathcal G)=Z_{ij}(\mathcal G)
                                =\Gamma_i M_j(\mathcal G).
\end{equation}
Indeed for a constant $C$ supported away from
$V$ and $j$ we have
$\Gamma_j(C+V)=C+\Gamma_j V$ by
\eqref{eq:latjoinsection}. The proof works at
indices of integer width directly by the rank bound for
$h_y(C+V)$, using \eqref{eq:latprodsection}
on $(\mathbf1/C)\diamond(V/0)$ at $0,y$.
Take $C=\Gamma_i U$ and intersect. This proves
the first equality, and the second follows in
the same way.

At a common specialization point $z$ put
\[
       H_z(\mathcal G)=\bigcap_{(U,V)\in\mathcal G}
                         \big(U+\operatorname{val}_z V\big).
\]
Specializing $L_i(\mathcal G)$ fixes
$\Gamma_i U$ and gives
\begin{equation}\label{eq:latcompfreeze}
  \operatorname{val}_z L_i(\mathcal G)
                   =\Gamma_i H_z(\mathcal G)
\end{equation}
by \eqref{eq:latjoinsection}, since
$\operatorname{val}_z V$ is constant and its
support can be kept in that of $V$. This
specializes only the second entries on the
right.

For two families on disjoint sets of indices
put
\[
 \mathcal G\star\mathcal H=\{(U+U',V+V'):(U,V)\in\mathcal G,\ (U',V')\in\mathcal H\};
\]
the disjointness
condition within each pair persists, and $\star$
is associative and commutative, with
identity $\{(0,0)\}$, and distributes over unions.
We have
\begin{equation}\label{eq:latcompstar}
     H_z(\mathcal G\star\mathcal H)
                 =H_z(\mathcal G)+H_z(\mathcal H),
\end{equation}
since specialization respects sums and the
two families of specialized terms use disjoint
sets of indices; apply \eqref{eq:latdistrib}
twice. (Here and below \eqref{eq:latdistrib} applies to two disjoint sets of
indices of arbitrary finite size, since its proof
uses only the disjoint rank rule for the
objects, their sum and their intersection.)
We also use
\[
     \mathcal T(A,K)=\{(A,0),(0,K)\}.
\]
Here $A,K$ may be on the same index.

\paragraph{Adjoining one pair of conditions.}
Suppose $\mathcal G$, a finite-degree interval
$B'/B$ on its indices and a finite-energy density
$R$ satisfy at every fresh integer index $i$
\begin{equation}\label{eq:latcompcell}
      L_i(\mathcal G)\le B',\qquad
      L_i(\mathcal G)\le B+K_i(R).
\end{equation}
Initially take the empty family, $B=0$,
$B'=\mathbf1$, $R=0$. At a disjoint index take
finite-degree $A,K_0,K,K'$ with $K_0\le K\le K'$,
and a finite-energy $R'$ satisfying
\begin{equation}\label{eq:latcompleaf}
              \Gamma_i A\cap K'\le K+K_i(R')
\end{equation}
at every fresh index. In particular
$\mathcal T(A,K')$ satisfies
\eqref{eq:latcompcell} with $K'/K,R'$.

\begin{lemma}\label{lem:latcompadd}
Under \eqref{eq:latcomptransfer}, the data
\begin{align*}
 \mathcal G_1&=(\mathcal G\star\mathcal T(A,K_0))
        \ \cup\ \big(\{(0,B)\}\star\mathcal T(A,K')\big),\\
  B_1'/B_1&=(B'/B)\diamond(K'/K),\qquad R_1=R+R'
\end{align*}
satisfy \eqref{eq:latcompcell}.
\end{lemma}
\begin{proof}
\proofstep{The first inclusion}
First $L_i(\mathcal G_1)$ lies in
$L_i(\mathcal G)+K_0$ by using the pairs
obtained with $(0,K_0)$ and distributing the
independent $K_0$ across the intersection.
It also lies in $B+K'$. Hence it lies in
$(B'+K)\cap(B+K')=B_1'$ by
\eqref{eq:latprodcorners}. The density $R_1$
has finite energy by Proposition~\ref{prop:latvolsum}.

\proofstep{Specialization}
For the second inclusion, fix the index $i$ at
which it is to be proved and choose one specialization $z$
as in \eqref{eq:latcomptransfer} for it and the
sequence of fresh large indices. Set
\[
 \begin{aligned}
     H&=H_z(\mathcal G),& N&=\operatorname{val}_z B,
                  & Y&=\operatorname{val}_z K,\\
     C&=A\cap\operatorname{val}_z K',
                  & C_0&=A\cap\operatorname{val}_z K_0 .
 \end{aligned}
\]
Then $C_0\le C$ and $C_0\le Y$. The specialized
second inclusion in \eqref{eq:latcompcell} and
\eqref{eq:latcompleaf} give, at every index $j$
in the sequence,
\[
         \Gamma_j H\le N+D_j(R),\qquad
         \Gamma_j C\le Y+D_j(R').
\]
Use \eqref{eq:latcompfreeze} in both cases.
By \eqref{eq:latcomptransfer} applied to the
second inclusion with background $R$, we have
\[
          \Gamma_j C\cap D_j(R)\le Y+D_j(R+R').
\]
Here for each fixed $j$ we use the tail
of the same sequence; this is the only
application with nonzero background.

\proofstep{Decomposition of $H_z(\mathcal G_1)$}
Using \eqref{eq:latcompstar} we obtain
\begin{align*}
 H_z(\mathcal G_1)
    &=(H+C_0)\cap(N+C)\\
    &=(H+C_0)\cap((H\cap N)+C)
       =(H\cap C)+\big((H\cap N)+C_0\big).
\end{align*}
Indeed the first intersection lies in $H+C$.
Intersect $N+C$ with $H+C$ by disjointness,
then use \eqref{eq:latprodcorners}. Put
$U=H\cap C$, $V=(H\cap N)+C_0$. The two
summands satisfy
\[
   \Gamma_j U\le N+Y+D_j(R+R'),\qquad
   \Gamma_j V\le N+Y .
\]
For $U$ use
\[
 \Gamma_j H\cap\Gamma_j C
     \le (N+D_j(R))\cap(N+\Gamma_j C)
       =N+(D_j(R)\cap\Gamma_j C)
\]
since $N$ is supported away from the new index
and $j$. For $V$ use $V\le N+Y$ constant on
the right. By \eqref{eq:latprodexact} on
$H/(H\cap N)$ and $C/C_0$,
$d(U+V)+d(U\cap V)=dU+dV$. Therefore
\[
 \begin{aligned}
 w_j\, e(\Gamma_j(U+V),\Gamma_j U+\Gamma_j V)
  &=h_{w_j}(U+V)+h_{w_j}(U\cap V)\\
  &\qquad -h_{w_j}(U)-h_{w_j}(V)
                  \longrightarrow0 .
 \end{aligned}
\]
by the large parameter limit for the
\emph{fixed} objects at $z$. Thus
$L_j(0,R+R';U+V,N+Y)\to0$. Apply \eqref{eq:latcomptransfer}
at $i$ to conclude
\[
  \Gamma_i H_z(\mathcal G_1)
       \le \operatorname{val}_z B_1+D_i(R+R').
\]
Reflect order under the specialization in
\eqref{eq:latcompfreeze}; this gives the
second inclusion. (No section operator is applied to an
error known only to be small in rank.)
\end{proof}

\paragraph{The estimate after the last factor.}
Fix data $\mathcal G,B'/B,R$ as in \eqref{eq:latcompcell} and
distinct fresh indices $i,j$ of positive integer
widths $x,y$. Let $A_*$ be a finite-degree
object in the same class of expressions
supported away from these indices and from
the data. Use
$\mathcal A_*=\{(A_*,0)\}$ and
$\mathcal B=\{(0,B)\}$. Put
\[
         I=\mathbf1/A_*,\qquad J=B'/B,\qquad
         p=p(I),\quad p'=p(J).
\]
For $a,b\ge0$ write $u=x+a$, $v=y+b$.

\begin{lemma}\label{c20:lem-terminal}
Assume the supported section rules
of Lemma~\ref{c20:lem-trunc} on the intervals
specified in the proof. Then
\begin{align}
 &xy\, e\big(Z_{ij}(\mathcal G\star\mathcal A_*),
                  Z_{ij}(\mathcal B\star\mathcal A_*)\big)
                                                       \nonumber\\
 &\qquad \le pp' V_R(u,v)+p u\,h_{-b}(J)
                     +\big(p'v+h_{-b}(J)\big)h_{-a}(I).
                                               \label{eq:latcompterminal}
\end{align}
\end{lemma}
\begin{proof}
\proofstep{The rank of $M/D$}
Set
\[
        M=M_j(\mathcal G),\qquad N=\Gamma_j B,
                    \qquad D=M\cap N .
\]
For any fresh index $k$ of width $W$ off both
$j$ and the old indices,
\[
         \Gamma_k M=\Gamma_j L_k(\mathcal G)
                         \le\Gamma_j B'
\]
by \eqref{eq:latcompswitch} and
\eqref{eq:latcompcell}. Therefore
$h_W(M)-h_W(D)\le W(r(\Gamma_j B')-rN)$.
Divide by $W$ and let $W$ tend to infinity.
This proves
\begin{equation}\label{eq:latcomprank}
        y(rM-rD)\le h_y(B')-h_y(B)\le h_y(J)
                              \le p'v+h_{-b}(J).
\end{equation}

\proofstep{The section function of $M/D$}
For $W\ge u$ put $T=T_k(u)$ and $F=K_k(R)\cap T$.
We have
\begin{equation}\label{eq:latcompinc}
    (\Gamma_k M+N)\cap(T+N)
                       \le\Gamma_j\big(B+(B'\cap F)\big).
\end{equation}
Indeed $\Gamma_k M+N$ lies in
$\Gamma_j\big(B+(B'\cap K_k(R))\big)$ by
\eqref{eq:latcompcell}, \eqref{eq:latcompswitch}
and modularity. Also $T+N=\Gamma_j(T+B)$
by \eqref{eq:latjoinsection}. Intersecting the
two objects inside $\Gamma_j$ gives
$B+(B'\cap F)$, since
\[
    (B+K_k(R))\cap(B+T)=B+F
\]
by independence. Apply Lemma~\ref{c20:lem-trunc}
to $M/D$ with constant $N$ and bound the
resulting rank by \eqref{eq:latcompinc}. We find
\begin{align*}
 y h_u(M/D)-y h^1_W(D/0)
   &\le W\big(h_y(B+(B'\cap F))-h_y(B)\big)\\
   &\le W h_y\big(J\diamond(F/0)\big)\\
   &\le W\big(p'h_v(F)+rF\, h_{-b}(J)\big)\\
   &\le p' V_R(u,v)+u\,h_{-b}(J).
\end{align*}
In the third line use \eqref{eq:latprodsection}
at $-b,v$. In the last use the truncated
definition of volume and $W rF\le u$. Letting
$W\to\infty$ removes the $h^1$ term (the
index $k$ varies, but $M,D$ are fixed).

\proofstep{Adjoining $A_*$}
By \eqref{eq:latcompswitch} and disjointness of
$A_*$,
\[
    Z_{ij}(\mathcal G\star\mathcal A_*)=\Gamma_i(M+A_*),
    \qquad
    Z_{ij}(\mathcal B\star\mathcal A_*)=\Gamma_i(N+A_*).
\]
In fact the sums with $A_*$ distribute over the
intersection defining $M$ by \eqref{eq:latdistrib}.
Since $\Gamma_i(D+A_*)$ lies in both, $x$ times
the excess is at most
\[
       h_x\big((M+A_*)/(D+A_*)\big)
                 \le p\,h_u(M/D)+(rM-rD)h_{-a}(I)
\]
by \eqref{eq:latprodsection} for
$(M/D)\diamond I$. Multiply by $y$ and use
the preceding estimates to get
\eqref{eq:latcompterminal}.
\end{proof}

\paragraph{The elementary conditions.}
Take nonzero finite-energy densities $f,g$ with
\[
                   0<q=\mu_f+\mu_g<1.
\]
For each $\epsilon>0$ choose a continuous
finite-energy $\rho\prec f^\dagger$ with
$\mu_\rho\ge\nu_f-\epsilon$, using
Lemma~\ref{lem:latvolbelow}. Choose a scale
as in \eqref{eq:latthinbox} for $f,\rho$.
Decrease the scale so that
\begin{equation}\label{eq:latcompnear}
          \rho(s)\le f^\dagger(su^{-1})
                  \qquad(s\in Z,\ u\in U_\delta).
\end{equation}
by lower semicontinuity and
strict inequality on the compact support of
$\rho$ (elsewhere $\rho=0$).

There are densities
$0=g_0\le g_1\le\cdots\le g_k=g$ of finite
energy and points $z_h$ for $0\le h<k$ such
that $g_{h+1}-g_h$ is a density small near
$z_h$ at this scale. Indeed, take a continuous
finite-energy bump $\beta$ positive at $1$ and
small near $1$ at the chosen scale. By a finite
cover of $\operatorname{supp}g$ and repetition
of translates we obtain
$S_k=\sum_{h<k}T_{z_h}\beta\ge g$ (a positive
continuous sum on this compact set has positive
minimum, and $g$ is bounded). Take the partial
sums $S_h$ with terms of index less than $h$ and
set $g_h=g\wedge S_h$. Use the lattice and
triangle inequalities for finite energy. The
difference $g_{h+1}-g_h=\min((g-S_h)_+,T_{z_h}\beta)$ is
lower semicontinuous. Write
\[
    \delta_h=\mu_{g_{h+1}}-\mu_{g_h},\quad
    R_h=T_{z_h}\rho,\quad
    \overline R=\sum_{h<k}\delta_h R_h,\quad
    \chi=f^\dagger*g .
\]
Discard the increments with $\delta_h=0$; they vanish
identically by lower semicontinuity and full
support of Haar measure. Then
\begin{equation}\label{eq:latcompmean}
     \overline R\le\chi,\qquad
     \|\chi-\overline R\|_1\le\epsilon\mu_g .
\end{equation}
Indeed, if $(g_{h+1}-g_h)(y)>0$, write
$y=u z_h$ with $u\in U_\delta$. Then
$\sigma y^{-1}=\sigma z_h^{-1}u^{-1}$, so by
\eqref{eq:latcompnear},
$R_h(\sigma)\le f^\dagger(\sigma y^{-1})$.
Multiply by the increment, integrate and sum.
By invariance of Haar measure,
$\mu_{\overline R}=\mu_\rho\mu_g$ and $\mu_\chi=\nu_f\mu_g$, and
$\nu_\chi=\mu_f\nu_g$
since $x$ is additive on products.

On each of $n$ disjoint indices $s$ of width one
put
\[
              A_s=K_s(f),\qquad K_{s,h}=K_s(g_h)
                                \quad(0\le h\le k).
\]
By \eqref{eq:latsecondbox} and
\eqref{eq:latthinbox} we have at every fresh
integer index $i$
\begin{equation}\label{eq:latcompincrement}
        \Gamma_i A_s\cap K_{s,h}
                            \le K_{s,h+1}+K_i(R_h).
\end{equation}
Here the background is $g_h$ at the index $s$,
the small density is $g_{h+1}-g_h$ and the
opposite density is $R_h$. Thus we have
\eqref{eq:latcompleaf} with $K_0$ there taken
to be $K_{s,k}$, $K=K_{s,h+1}$ and $K'=K_{s,h}$.

\paragraph{One rank computed in two ways.}
Take the product family
\[
     \mathcal H_n=\mathop{\star}_{s=1}^n\mathcal T(A_s,K_{s,k}),
      \qquad
     \Delta_n=xy\big(1-r(Z_{ij}(\mathcal H_n))\big)
\]
with fresh $i,j$ of integral widths $x,y$
off these indices. Fix $v,w>0$, and for each
$n\ge1$ take
\[
        \lambda_n=n/q,\qquad x=\lceil\lambda_n v\rceil,
                       \quad y=\lceil\lambda_n w\rceil .
\]
The lower bound is
\begin{equation}\label{eq:latcomplower}
    \liminf_{n\to\infty}\frac{\Delta_n}{q^n\lambda_n^2}
               \ge w\big(v+(1-q)\nu_f+E(f)\big).
\end{equation}
Indeed by \eqref{eq:latcompswitch},
$r(Z_{ij}(\mathcal H_n))\le r(L_i(\mathcal H_n))$
since $h_y(U)\le y\,rU$ for every $U$.
By \eqref{eq:latcompfreeze} and
\eqref{eq:latcompstar} the last rank equals
$r(\Gamma_i\sum_s F_s)$ at a common
specialization $z$, with
\[
             F_s=K_s(f)\cap J_s(z,g).
\]
Require \eqref{eq:latcutlim} at these finitely
many indices with prescribed width $x$, jointly
with this specialization. By
\eqref{eq:latcutvolume} and \eqref{eq:latcutdegree}
with effective width $1-\mu_g$, and by
Theorem~\ref{thm:latflat}, we have
\[
    rF_s=1-q,\qquad -dF_s=d_0=(1-q)\nu_f+E(f).
\]
For $x>\nu_f$ this also gives
\[
     h^1_x(F_s/0)=E(f)-D_f(1-q,x-\nu_f)=:\eta_n
                       \longrightarrow0 .
\]
In particular the same bounds hold if $z$
varies with $n$. By Lemma~\ref{c20:lem-sum},
\begin{align*}
     \frac{\Delta_n}{y}
       &\ge x-h_x\Big(\sum_s F_s\Big)\\
       &\ge x q^n+nq^{n-1} d_0
                       -n(q+d_0/x)^{n-1}\eta_n .
\end{align*}
The ratio $(1+d_0/(qx))^{n-1}$ is at most
$\exp(d_0/v)$, which proves
\eqref{eq:latcomplower}.

For the upper bound we successively remove indices
from $\mathcal H_n$. At an intermediate step
take data satisfying \eqref{eq:latcompcell}, an
independent $A_*$ as in \eqref{eq:latcompterminal},
and the product of the families on the remaining
indices; the processed indices supporting $\mathcal G$,
$B,B'$ are disjoint from those supporting $A_*$.
Compute $xy$ times the excess in
\eqref{eq:latcompterminal} after multiplying
\emph{both} families there by the remaining
product using $\star$. Initially $\mathcal G$
is empty, $B=0$, $B'=\mathbf1$, $R=0$ and
$A_*=0$. Thus the first family is empty, the
second is $\mathcal H_n$, and the result is
$\Delta_n$.

This quantity is at most the
sum of the quantities obtained by removing one
index $s$ by each of the following choices.
\begin{enumerate}
\item Replace $A_*$ by $A_*+A_s$ and leave
the data unchanged. Then $I=\mathbf1/A_*$
is replaced by $I\diamond(\mathbf1/A_s)$.
\item For each $h<k$ use Lemma~\ref{lem:latcompadd}
with the data of \eqref{eq:latcompincrement}
and leave $A_*$ unchanged. Then $J=B'/B$
is replaced by $J\diamond(K_{s,h}/K_{s,h+1})$,
and $R$ is replaced by $R+R_h$.
\end{enumerate}
To prove this, fix the product $\mathcal H$
on the indices remaining after $s$ is removed.
Abbreviate
\[
  U(\mathcal F)=Z_{ij}
       (\mathcal F\star\mathcal A_*\star\mathcal H),
   \quad \mathcal L=\{(A_s,0)\},
   \quad\mathcal K_h=\{(0,K_{s,h})\}.
\]
Write $X=U(\mathcal G\star(\mathcal L\cup\mathcal K_k))$,
$Y=U(\mathcal B\star\mathcal L)$ and
$Y_h=U(\mathcal B\star\mathcal K_h)$.
The required excess before the factor $xy$ is
$e(X,Y\cap Y_k)$, since $U$ takes unions to
intersections. We have $Y_0=\mathbf1$ and
$Y_h\ge Y_{h+1}$ by monotonicity. Successive
rank drops give
\[
  e(X,Y\cap Y_k)
     =e(X,Y)+\sum_{h<k} e(X\cap Y\cap Y_h,Y_{h+1}).
\]
The first term is at most
$e(U(\mathcal G\star\mathcal L),Y)$, exactly
the first choice. In each summand $X\cap Y\cap
Y_h=U(\mathcal G_1)$ for the family of the
second choice, and $Y_{h+1}$ is the corresponding
denominator because $B_1=B+K_{s,h+1}$.
This proves the claimed bound.

After $n$ steps apply Lemma~\ref{c20:lem-terminal}
to every resulting sequence of choices. At each
first choice the product $p(I)p(J)$ is multiplied
by $\mu_f$ and at each choice indexed by $h$
it is multiplied by $\delta_h$, by the ranks at indices of width one, since $\mu_f,\mu_g<1$;
the multipliers sum to $q$. The respective
increments in $(R,m(I),m(J))$ are
\[
    (0,m(\mathbf1/A_s),0),\qquad
    (R_h,0,m(K_{s,h}/K_{s,h+1})).
\]
They are independent of $s$ by the volume
and degree formulas. We take the indices of width one
to be copies with the interval control of
Lemma~\ref{lem:latprodmean}. The weighted sum
of these increments, using the multipliers
themselves, is
\begin{equation}\label{eq:latcompincrements}
 \begin{aligned}
       (\overline R,d_f,d_g),\qquad
       d_f&=(1-\mu_f)\nu_f+E(f),\\
       d_g&=(1-\mu_g)\nu_g+E(g).
 \end{aligned}
\end{equation}
Indeed the second coordinate is $-d(A_s)$
and the third telescopes to $-d(K_{s,k})$,
by $K_{s,0}=\mathbf1$. Use Theorem~\ref{thm:latflat}
at width one for both.

For each sequence of choices take $a=|m(I)|$, $b=|m(J)|$
in \eqref{eq:latcompterminal}. These are $O(n)$
uniformly with this chain fixed, and
\[
        h_{-a}(I)\le p(I)o(n),\qquad
        h_{-b}(J)\le p(J)o(n)
\]
uniformly by Lemma~\ref{lem:latprodmean} and
monotonicity. Thus after division by
$p(I)p(J)\lambda_n^2$ the two error terms
in \eqref{eq:latcompterminal} are $o(1)$
uniformly. Normalize the multipliers to
probabilities by dividing by $q$, and draw
the choices independently. Summing the
resulting bounds over all sequences, with
\eqref{eq:latvolcov}, gives
\begin{equation}\label{eq:latcompwalk}
 \frac{\Delta_n}{q^n\lambda_n^2}
  \le
 \mathbb E V_{R/\lambda_n}\left(
       \frac{x+|m(I)|}{\lambda_n},
       \frac{y+|m(J)|}{\lambda_n}\right)+o(1).
\end{equation}
Here $R,I,J$ on the right are the final data
of the sequence, whose probability is
$p(I)p(J)/q^n$.

For each of the finitely many choices, the number $\kappa$ of times it is made satisfies
$\mathbb E(\kappa/\lambda_n)=$ its multiplier and $\operatorname{Var}(\kappa/\lambda_n)\le q^2/(4n)$
(a sum of independent indicators), so $\kappa/\lambda_n$ tends in probability to the
multiplier. Thus the
scaled density in \eqref{eq:latcompwalk}
converges in probability in $L^1$ on a common
compact set to $\overline R$, and by
\eqref{eq:latcompincrements} the scaled widths
converge in probability to $v+d_f,w+d_g$.
The means $d_f,d_g$ are nonnegative (individual increments need not be).

The volume is jointly upper semicontinuous in
these variables as proved in
Proposition~\ref{prop:latbasicvol} and bounded
above by the product of the widths. Those
widths are uniformly bounded after scaling.
For any positive tolerance, the volume is at
most its limiting value plus the tolerance on
a neighbourhood of the limiting data. The
complement has probability tending to zero,
so the upper limit of the expectation is at
most $V_{\overline R}(v+d_f,w+d_g)$.
Together with \eqref{eq:latcomplower}, this
gives a bound at each fixed chain. As
$\epsilon\downarrow0$, \eqref{eq:latcompmean}
gives $L^1$ convergence of $\overline R$ to
$\chi$ with supports in the fixed support of
$\chi$. Another use of upper semicontinuity
proves the following comparison.

\begin{proposition}\label{prop:latcompvolume}
Under the stated hypotheses, for $v,w>0$
and $0<\mu_f+\mu_g=q<1$ with both densities
nonzero and of finite energy,
\begin{equation}\label{eq:latcompvolume}
    w\big(v+(1-q)\nu_f+E(f)\big)
                 \le V_{f^\dagger*g}(v+d_f,w+d_g)
\end{equation}
with $d_f,d_g$ given by
\eqref{eq:latcompincrements}.
\end{proposition}

\paragraph{Unequal rescaling.}
The full product bound follows from
Proposition~\ref{prop:latcompvolume} without a
finiteness hypothesis on $f^\dagger*g$.

\begin{theorem}\label{thm:latcompfull}
Assume the hypotheses of
Proposition~\ref{prop:latcompvolume} for all
positive multiples of finite-energy densities.
Then \eqref{eq:latcomposition} holds. In
particular $E(f*g)\le E(f)E(g)$ and the
convolution has finite energy.
\end{theorem}
\begin{proof}
Suppose $f,g\ne0$, so $\mu_f,\mu_g>0$. Write $\chi=f^\dagger*g$
and for $r>0$ sufficiently small take
\[
        z=r^2,\qquad s=(1-z-r\mu_g)/\mu_f,
                           \qquad q=1-z.
\]
Thus $s>0$ and $\mu_{sf}+\mu_{rg}=q$. Put
\[
       U=zs\nu_f+s^2E(f),\qquad V=zr\nu_g+r^2E(g).
\]
For $sf,rg$ the two shifts in
\eqref{eq:latcompvolume} are exactly
\[
            d_{sf}=sr\mu_\chi+U,\qquad
            d_{rg}=sr\nu_\chi+V
\]
by $\mu_\chi=\nu_f\mu_g$ and $\nu_\chi=\mu_f\nu_g$.
Since $(sf)^\dagger*(rg)=sr\chi$, \eqref{eq:latcompvolume} with $w=1$ gives
$V_{sr\chi}(v+d_{sf},1+d_{rg})\ge v+U$. Subtract from
the rectangle $(v+U)(1+V)$ and divide by
$s^2r^2$. By covariance we obtain
\[
 D_\chi\left(\frac{v+U}{sr},\frac{1+V}{sr}\right)
 \le\left(\frac v{s^2}+\frac z s\nu_f+E(f)\right)
                     \left(\frac z r\nu_g+E(g)\right).
\]
At fixed $v>0$ both arguments on the left
tend to infinity as $r\downarrow0$, since
$s\to1/\mu_f$, also for vanishing
energies. Hence, by monotonicity of $D_\chi$, any fixed $D_\chi(a,b)$ is
at most the right side for small $r$. Take $r\downarrow0$, then
$v\downarrow0$, then the supremum over
$a,b\ge0$. This proves \eqref{eq:latcomposition}.
If $f=0$ or $g=0$ the assertion is immediate.
Replacing $f$ by $f^\dagger$ gives the stated
ordinary convolution bound by invariance
under $\dagger$.
\end{proof}

Multiplication by $e^{x/2}$ intertwines these
convolutions with those of the weighted
densities since $x$ is additive under products,
and carries $\dagger$ to the adjoint. Thus
Theorem~\ref{thm:latcompfull} gives in particular the
autocorrelation inequality for the weighted
energy. Theorem~\ref{thm:latflat} was used for $f,g$ in
\eqref{eq:latcomplower} and
\eqref{eq:latcompincrements}, not for $f^\dagger*g$, and
Corollary~\ref{cor:latonewidth} was not used. Its
use in \eqref{eq:latcompincrements}
can be avoided. Without that identification the
two mean shifts have $B_f(1-\mu_f)$ and
$B_g(1-\mu_g)$ in place of $E(f)$ and $E(g)$
by \eqref{eq:latwidthheight}. These shifts are
nonnegative and bounded above by $d_f,d_g$,
so monotonicity of the volume in each width
still gives \eqref{eq:latcompvolume}. The
lower bound uses Theorem~\ref{thm:latflat} for $f$
at residual width $1-q$.

\section{Crossing terms and the measure of the energy}\label{sec:latcross}

\sectionopening{In this section, we study the crossing term $I_A(f,g)$ of
finite-energy functions in the setting of
Sections~\ref{sec:lattriangle}--\ref{sec:latconv}. Theorem~\ref{thm:latmoving}
gives sufficient geometric conditions for the comparison
\eqref{eq:latcrossbackground}, and Proposition~\ref{prop:latcrossmeasure} shows
that \eqref{eq:latcrossbackground} is equivalent to a representation of $I_0$
by a positive measure $\kappa$, which gives exactly the energy formula
\eqref{eq:latenergycross} of Section~\ref{sec:latenergy}.}

\subsection{Crossing lengths at a fixed width}
\label{sec:latcrossmeasure}

\sectionopening{In this subsection, we express the
crossing term $I_A(f,g)$ through degrees at large
widths (Lemma~\ref{c21:lem-crosslength}) and state
the comparison \eqref{eq:latcrossbackground}.
Subsection~\ref{sec:latmoving} proves it under
geometric hypotheses, and
Subsection~\ref{sec:latmeasurebuild} turns it into
a measure.}

Write $\mathcal F$ for the continuous functions
of finite energy. For $A,f,g\in\mathcal F$ put
\[
     I_A(f,g)=\mathfrak q(A+f)+\mathfrak q(A+g)
                 -\mathfrak q(A+f+g)-\mathfrak q(A).
\]

\begin{lemma}\label{c21:lem-crosslength}
Let $A,f,g\in\mathcal F$ with $f\wedge g=0$. Then
$I_A(f,g)\ge0$. At an index $i$ of width
$w>\mu_{A+f+g}$ put
\[
        X=K_i(A+f),\qquad Y=K_i(A+g).
\]
Then $X\cap Y=K_i(A+f+g)$, $X+Y=K_i(A)$, and
\begin{align}
 I_A(f,g)&=\lim_{w\to\infty} w\,\ell(X,Y),
                                                \label{eq:latcrosslength}\\
 \ell(X,Y)&=d(X+Y)+d(X\cap Y)-d(X)-d(Y).
 \nonumber
\end{align}
If $B_p(a)=E(p)$ for all $a>0$ and
$p\in\{A,A+f,A+g,A+f+g\}$, then
$I_A(f,g)=w\,\ell(X,Y)$ for every such $w$.
\end{lemma}
\begin{proof}
$I_A(f,g)\ge0$ by \eqref{eq:latvolmeet}. The
identity $X+Y=K_i(A)$ follows from $X+Y\le K_i(A)$
and equality of ranks by modularity. By
\eqref{eq:latwidthheight},
\[
  -w\,d(K_i(p))=w\nu_p-\mu_p\nu_p+B_p(w-\mu_p).
\]
In $w\,\ell(X,Y)$ the terms linear in $w$
cancel and the remaining limits give
\eqref{eq:latcrosslength}. If $B_p(a)=E(p)$ for
the four $p$, no limit is needed.
\end{proof}

In particular the last assertion of
Lemma~\ref{c21:lem-crosslength} applies at every
integer width $w>\mu_{A+f+g}$ under the hypotheses
of Theorem~\ref{thm:latflat}.

Call $f,g$ separated if
$x(\operatorname{supp}f)\cap x(\operatorname{supp}g)
=\varnothing$. The existence of the measure
(Subsection~\ref{sec:latmeasurebuild}) requires the
comparison
\begin{equation}\label{eq:latcrossbackground}
 \begin{gathered}
         I_A(f,g)=I_0(f,g)\\
 \text{if $f$ is separated from $A+g$,
                         for $A,f,g\in\mathcal F$.}
 \end{gathered}
\end{equation}
In particular $A$ and $g$ are allowed to overlap.

\subsection{Removing the background by moving the cuts}
\label{sec:latmoving}

\sectionopening{In this subsection, we prove
Theorem~\ref{thm:latmoving}, a sufficient geometric
condition for \eqref{eq:latcrossbackground}, under
the hypotheses of
Sections~\ref{sec:lattriangle}--\ref{sec:latconv}
through Theorem~\ref{thm:latflat}. The proof
compares two sums of sections of the same total
rank. Preservation of intersections alone need
not identify them with the sections of the
underlying sums, so we keep the first-order loss
\eqref{eq:latmovesingle} throughout, at cuts chosen
by Lemma~\ref{lem:latmovegenerate}.
Subsection~\ref{sec:latmeasurebuild} and
Subsection~\ref{sec:latorbittower} use the result.}

\begin{theorem}\label{thm:latmoving}
Assume the integer-index, volume, local box,
triangle and width hypotheses through
Theorem~\ref{thm:latflat}. Use the section rules
on finite expressions in the kernels and
constants occurring below, with auxiliary indices
as in Lemma~\ref{lem:latlift}, and the rank
action $R_z$ fixing constants. Require the
support and specialization rules on this class
with a common generic choice for each prescribed
countable list. More precisely, countably many
cases imposed on the same choice have
nonempty intersection, and the rule remains
available for a subsequent choice with earlier
data fixed. All indices used for a new section
are fresh relative to its arguments. Then
\begin{equation}\label{eq:latmoveclaim}
     I_A(f,g)=I_{A'}(f,g)
\end{equation}
for $A,A',f,g\in\mathcal F$ with
$\operatorname{supp}f\cap\operatorname{supp}g
=\varnothing$.
\end{theorem}

The proof occupies the rest of this subsection
and uses neither \eqref{eq:latcomptransfer} nor
the convolution inequality. The simultaneity in
the hypotheses is used as follows: a cut of given
effective width is chosen by countably many
conditions at a single specialization and then
used along a sequence of growing section widths.
This gives the generation estimates for the
chosen cuts; no generation for every preassigned
truncation is needed.

\paragraph{First-order rank calculations.}
Take a sequence of fresh indices of integral
width $t\to\infty$. For a finite expression
$Y_t$ as in Lemma~\ref{lem:latlift} write
$Y_\infty$ for its underlying expression. For
$Y_\infty\le Z_\infty$ set
\[
             \mathcal L(Y\mid Z)
                       =\lim_{t\to\infty} t\,e(Y_t,Z_t).
\]
The limit exists by the lemma for $Y+Z$ and
$Z$, whose underlying ranks agree. We also
denote a sequence $Y_t$ by $Y$ in lattice expressions
on which $\mathcal L$ acts. Write
$[X]_t=\Gamma_t X$ for a single section. A
fixed constant is identified with its sequence
of sections. An error of rank $o(1/t)$ between
nested objects has no effect on any of these
limits, by the rank valuation. In particular
we can substitute one for the other inside
finite sums and intersections.

If $C=[X]$ with $X$ supported off the fixed
indices of $Y,Z$, we have
\begin{align}
 \mathcal L(Y\mid Z+C)&=(1-rX)\mathcal L(Y\mid Z),
                                                       \nonumber\\
 \mathcal L(Y\cap C\mid Z)&=rX\,\mathcal L(Y\mid Z).
                                                  \label{eq:latmovesingle}
\end{align}
Indeed compare the ranks of $Y+Z$ and $Z$
after adding $C$, or those of $Y$ and $Y\cap Z$
after intersecting with $C$. The correction
terms of \eqref{eq:latliftproduct} cancel in
each difference since the underlying ranks
agree. Also for arbitrary such $Y,Z$,
\begin{equation}\label{eq:latmovedistribute}
 C\cap(Y+Z)=(C\cap Y)+(C\cap Z)
                   \quad\text{up to rank }o(1/t).
\end{equation}
There is inclusion in one direction. Subtract
ranks using \eqref{eq:latliftproduct} with the
four arguments $Y,Z,Y+Z,Y\cap Z$. Both the
leading contributions and the coefficients
of $dX$ cancel by modularity. These calculations
allow $C,Y,Z$ to use the same new index $t$.

\paragraph{The ranks at a chosen cut.}
Use $F$ for an index of integer width $W$, and
$0<s\le W$ for an effective width. In addition
to $T_F(s)$ consider the constant
\[
        C=J_F(y,p),\qquad \mu_p=W-s,\qquad
        C(b)=C\cap T_F(W-s+b)\quad (0\le b\le s).
\]
Thus $C(s)=C$. We will use the full case
$C=\mathbf1$ when $s=W$. Conditions on the
specialization $y$ will be stated on a
countable list. For each prescribed $U$
off $F$ and $b$ we have
\[
          W r(\Gamma_F U\cap C(b))=h_b(U)
\]
by fixing $\Gamma_F U$ in
\eqref{eq:lattruncrank}. We can require on the
same list also
\begin{equation}\label{eq:latmovecut}
       W r(\Gamma_F U\cap C(b)\cap K_F(\alpha))
                           =h_{b-\mu_\alpha}(U)
\end{equation}
for finite-energy $\alpha$ and finite-degree
$U$ prescribed independently of $y$.
Here $K_F(\alpha)$ need not be constant.

Indeed take another sequence of fresh indices
of integral widths $l\to\infty$. Put
$V_l=U\cap K_l(\alpha^\dagger)$. Applying
$\Gamma_l$ to the intersection in
\eqref{eq:latmovecut} gives
$\Gamma_F V_l\cap C(b)$ by the constant,
intersection and adjunction rules. Require
the preceding rank formula also for $V_l$,
which is prescribed before choosing $y$. The
rank after applying $\Gamma_l$ is then the
same as for the intersection with $T_F(b)$
in place of $C(b)$. Pass to the limit in
$l$ using finite degree and apply
\eqref{eq:lattruncrank} for $T_F(b)$. This
proves \eqref{eq:latmovecut}.

In particular \eqref{eq:latcutvolume} and
\eqref{eq:latcutdegree} hold for the listed
functions at these cuts, by using dual kernels
as $U$ and including the required widths.
For a prescribed real parameter $t>0$ in the
cut volume formula one can also take
$U=K_j(p^\dagger)\cap T_j(t)$ at an integer
width $l\ge t$. Then
\[
 W h_t(K_F(p)\cap C)=Wl\,r(C\cap\Gamma_F U)
                              =l h_s(U)=V_p(s,t)
\]
by the same adjunction. It suffices to impose
countably many such rank conditions. For $s>\mu_p$ define
\[
         G_p(s,t)=E(p)-D_p(s-\mu_p,t-\nu_p)
                                         \quad(t>\nu_p).
\]
Here $p$ can denote any finite-energy
function, independently of the function used
for the cut. By Theorem~\ref{thm:latflat},
\begin{equation}\label{eq:latmovegap}
       W h^1_t\big((K_F(p)\cap C)/0\big)=G_p(s,t).
\end{equation}
Indeed insert the rank, degree and volume
formulas. For $s>\mu_p$ fixed, this tends to
zero as $t\to\infty$, and by adjunction the
same holds with the roles of the two widths
reversed at $t>\nu_p$ fixed.

\paragraph{Generation by two sets of sections.}
Suppose $X,Y$ off $F$ are each an intersection
of a constant and finitely many kernels of
finite-energy functions on other indices. A missing constant is $\mathbf1$.
Let $\widetilde X,\widetilde Y$ be obtained
by replacing every kernel function by a continuous
finite-energy function strictly below it on
the new support. Zero is permitted with empty
support. Suppose
\[
              r(\widetilde X\cap\widetilde Y)
                          \le r(X\cap Y)+\delta .
\]
For example this follows if the sum of all
mass losses divided individually by their
index widths is at most $\delta$. Indeed each
replacement enlarges the object, and the
increase in the rank of an intersection is at
most the sum of the rank increases. We may
make the losses arbitrarily small by
Lemma~\ref{lem:latvolbelow}.

\begin{lemma}\label{lem:latmovegenerate}
Write $S=X+Y$ and $P=\Gamma_F X$, $Q=\Gamma_F Y$.
A cut $C$ of effective width $s$ can be chosen
so that
\begin{equation}\label{eq:latmovegenerate}
 W e\big(\Gamma_F S,C+P+Q\big)
         \le h^1_s(X/0)+h^1_s(Y/0)+(W-s)\delta .
\end{equation}
The cut can meet the preceding countable rank
requirements at the same time. The estimate
can be imposed simultaneously, with $F,s$
fixed, for countably many pairs using the
same finite list of functions and replacements, even if their
indices vary. The value of $\delta$ may vary
with the pair.
\end{lemma}
\begin{proof}
\proofstep{Translated boxes}
If $s=W$ take $C=\mathbf1$. Otherwise choose
a common small scale in \eqref{eq:latthinbox}
for the adjoints of the original functions
and the corresponding interior approximants.
Choose a continuous finite-energy bump $\gamma$
small near $1$ with mass $m=(W-s)/n$ for some sufficiently
large integer $n$, by scaling. Take $n$
translates $\gamma_k=T_{z_k}\gamma$ with
disjoint supports, using sufficiently spaced
real coordinates. Then
\begin{equation}\label{eq:latmoveboxes}
     P\le K_F(\gamma_k)+R_{z_k}\widetilde X,
   \qquad
     Q\le K_F(\gamma_k)+R_{z_k}\widetilde Y .
\end{equation}
Indeed for a single kernel $K_i(p)$,
$\Gamma_F K_i(p)=\Gamma_i K_F(p^\dagger)$.
Apply the thin comparison with zero background,
small function $\gamma_k$ at $F$ and translated
interior approximant at $i$. Intersect over
the kernels and any constant, using
\eqref{eq:latdistrib} for the independent
summand $K_F(\gamma_k)$. This proves
\eqref{eq:latmoveboxes} with a scale independent
of the other index widths.

\proofstep{The cut}
Specialize at one $y$ retaining all prescribed
ranks. In particular put $N_k=J_F(y,\gamma_k)$
and let $U_k,V_k$ be the specializations of
$R_{z_k}\widetilde X,R_{z_k}\widetilde Y$.
These are supported off $F$ and satisfy
\[
    r(U_k\cap V_k)=r(\widetilde X\cap\widetilde Y),
         \qquad P\le N_k+U_k,\quad Q\le N_k+V_k.
\]
Here $P,Q$ are fixed by specialization.
Take $C=\bigcap_k N_k=J_F(y,\sum_k\gamma_k)$,
using disjointness of the function supports.
Each $N_k$ has corank $m/W$.
For $Z=(P+C)\cap(Q+C)$ we get
\[
   rZ-rC\le\sum_k e(Z,N_k)
       \le\sum_k \frac mW r(U_k\cap V_k)
       \le\frac{W-s}{W}\big(r(X\cap Y)+\delta\big).
\]
For the first inequality intersect $Z$
successively with the $N_k$. For the second,
$Z\le(N_k+U_k)\cap(N_k+V_k)=N_k+(U_k\cap V_k)$
by independence. Thus the common part of
the two images modulo $C$ is bounded even
though $P,Q$ use the same section index.

\proofstep{Conclusion}
Imposing the cut rank rules on
$X,Y,S$ gives
\[
    W e(P,C)=h_W(X)-h_s(X)\ge(W-s)rX-h^1_s(X/0)
\]
and similarly for $Q$, whereas
$W e(\Gamma_F S,C)\le(W-s)rS$. By modularity
$e(P+Q,C)=e(P,C)+e(Q,C)-(rZ-rC)$. Since
$P+Q\le\Gamma_F S$, subtraction proves
\eqref{eq:latmovegenerate}.
\end{proof}

\paragraph{The loss before and after the cut.}
Fix $A,f,g$ as in Theorem~\ref{thm:latmoving}
and put $f_1=f$, $f_2=g$, $a_i=A+f_i$.
Use an index $F$ of width $W$ and take
\[
           \mu_{A+f+g}<s\le W,\qquad w=s-\mu_A.
\]
Write
\[
 \begin{aligned}
      T&=[K_F(A)\cap C],
       & M&=[K_F(a_1)\cap C]+[K_F(a_2)\cap C],\\
      \bar T&=[K_F(A)],
       & \bar M&=[K_F(a_1)]+[K_F(a_2)] .
 \end{aligned}
\]
Here $C$ is a chosen cut of effective width $s$
satisfying the stated rank requirements. Then
$M\le T$, $M_\infty=T_\infty$ and
$W r(T_\infty)=w$, and analogously without the
cut. For the equality of underlying objects
use the rank of the intersection, which is
that of $K_F(A+f+g)\cap C$. In particular
\begin{equation}\label{eq:latmovebasic}
         W\mathcal L(T\mid M)
           =W\mathcal L(\bar T\mid\bar M)=I_A(f,g).
\end{equation}
Indeed $t$ times the excess is a sum of four
ordinary section functions by preservation of
intersections. The coefficients of $t$ cancel
in the limit by rank modularity, leaving the
four-degree difference in \eqref{eq:latcrosslength}.
After multiplication by $W$, use
\eqref{eq:latcutdegree} and flatness to obtain
the same result at effective widths $s,W$.

Given $\epsilon>0$ we can also require
\begin{equation}\label{eq:latmoveonto}
           W\mathcal L(\bar T\mid T+\bar M)
                                          \le\epsilon .
\end{equation}
Apply Lemma~\ref{lem:latmovegenerate} at $F$
to $X=K_t(a_1^\dagger)$, $Y=K_t(a_2^\dagger)$
for all sufficiently large integers $t$ on
fresh indices. Then $X+Y=K_t(A^\dagger)$ by
the same rank calculation before sections.
Choose fixed interior functions losing at most
$\epsilon/(1+W)$ in total mass. This gives
$\delta=\epsilon/((1+W)t)$ in the lemma.
By adjunction the three sections at $F$
are the two summands of $\bar M_t$ and
$\bar T_t$. Also $\bar T_t\cap C=T_t$, so
the excess modulo $C+\bar M_t$ is precisely
the excess modulo $T_t+\bar M_t$. Multiply
\eqref{eq:latmovegenerate} by $t$ and let
$t\to\infty$. By \eqref{eq:latmovegap} the
other two terms become
$G_{a_i^\dagger}(t,s)$ and tend to zero.
The remaining term is at most $\epsilon$.
This proves \eqref{eq:latmoveonto} at the
fixed chosen cut. In particular the cut need
not be changed during the limit.

\paragraph{Auxiliary functions.}
We may assume $f,g\ne0$; otherwise
\eqref{eq:latmoveclaim} is immediate.
There exist continuous finite-energy functions
$B_0,P_0,P_1$ such that $\mu_{B_0}>0$,
$\operatorname{supp}B_0$ is disjoint from
$\operatorname{supp}P_0$, and we can use the
local rule \eqref{eq:latlocalbox} for
\begin{equation}\label{eq:latmoveaux}
 \begin{array}{c|cc}
   \text{reference function}&
        \text{first argument}&\text{second argument}\\ \hline
      P_1 & B_0 & f\\
      P_0 & P_1 & g^\dagger
 \end{array}
\end{equation}
with any background in the second argument.
Indeed let $S_1,S_2$ be the two disjoint
supports of $f,g$. Since $1\notin S_2^{-1}S_1$,
choose a compact identity neighbourhood $U$
such that $U\cap US_2^{-1}S_1=\varnothing$.
This follows by taking $U^{-1}U$ disjoint from
the compact set $S_2^{-1}S_1$. Take a bump
$B_0$ positive at $1$ supported inside $U$.
The compact set $(\operatorname{supp}B_0)S_1^{-1}$
avoids $US_2^{-1}$. Choose $P_1$ supported
off $US_2^{-1}$ and sufficiently large on
the former set. Then $(\operatorname{supp}P_1)S_2$
avoids $U$, so choose $P_0$ supported off $U$
and sufficiently large on this last product.
For each choice use finitely many translated
and scaled continuous bumps, combined by
taking their maximum. To check the size in
each line of \eqref{eq:latmoveaux} use $\lambda=1/2$ and the corresponding
$\eta>0$ from \eqref{eq:latlocalbox}. Where
both $u(\sigma\vartheta)$ and
$e^{-x(\sigma)}v(\vartheta)$ are positive, with
$u,v$ the first and second arguments, $\sigma$
lies in the displayed compact product of
supports. These two numbers are bounded there,
including the factor $e^{-x(\sigma)}$. Take the reference
function at least the larger bound divided
by $\min(1/2,\eta)$.

Fix an index $H$ of integer width $V>\mu_{B_0+P_0}$
independent of the other indices and write
\[
    B=[K_H(B_0)],\qquad P=[K_H(P_0)],\qquad
    I=B+P,\qquad h=\mathcal L(\mathbf1\mid I),\qquad
    \beta=1-r(B_\infty)=\mu_{B_0}/V .
\]
The underlying sum $I_\infty$ is the top by
disjointness of the two supports and the
kernel rank formulas. Thus $h$ is finite and
nonnegative, and $\beta>0$.

\paragraph{Passage to a large width.}
Keep $A,s,H$ fixed. For every $\epsilon>0$,
all sufficiently large even $W$ admit cuts
as above with \eqref{eq:latmoveonto} and
\begin{equation}\label{eq:latmovemove}
          W\mathcal L(T\cap P\mid \bar M+B)
                                         \le\epsilon.
\end{equation}
The cuts may satisfy the additional countable
list of rank conditions used later, prescribed
independently of the specialization defining
$C$.

\begin{lemma}\label{c21:lem-movetwo}
Let $X,Y$ be independent of finite degree and let
$F$ be a fresh index of width $W$. Then
\begin{equation}\label{eq:latmovetwo}
     W e(\Gamma_F(X+Y),\Gamma_F X+\Gamma_F Y)
                                      \le h^1_W((X\cap Y)/0).
\end{equation}
\end{lemma}
\begin{proof}
The left side equals
$h_W(X+Y)+h_W(X\cap Y)-h_W(X)-h_W(Y)$.
The linear terms cancel by independence and
the corner degree rule. For $L=d+Wr$, every
$Z\le X+Y$ satisfies
\[
  L(Z)-L(X+Y)
   \le L(Z\cap X)-L(X)+L((Z+X)\cap Y)-L(Y)
\]
by supermodularity twice. Thus
$h^1_W((X+Y)/0)\le h^1_W(X/0)+h^1_W(Y/0)$,
proving \eqref{eq:latmovetwo}.
\end{proof}

Choose a large even integer $v$ with
$v/2>\max_i\nu_{a_i}$. The choice will precede
that of $W$. Then choose a large even $W>s$
and $C$ of effective width $s$ as in
\eqref{eq:latmoveonto}, including
\eqref{eq:latmovegap} for $a_i$ at $v/2$.
Put
\[
     X_i=K_H(P_0)\cap K_F(a_i)\cap C,\qquad
     X=X_1+X_2=K_H(P_0)\cap K_F(A)\cap C.
\]
The last equality uses the underlying rank
calculation in \eqref{eq:latmovebasic} and
disjointness of the indices. Apply
Lemma~\ref{lem:latmovegenerate} at each fresh
index of large width $t$ to $X_1,X_2$, with a
cut $J_t$ of effective width $v$. Now the
interior functions and the cut can depend on
$t$. Choose the mass errors so that
$W(t-v)\delta\le 1/t$. Include the rank
formulas for $K_t(a_2^\dagger)\cap J_t$, in
particular \eqref{eq:latmovegap} at $W/2$.
Taking $W$ large ensures $W/2>\mu_{a_2}$.
With
\[
           Z_t=\Gamma_t X=T_t\cap P_t,\qquad
           E_i=\Gamma_t X_i
\]
we obtain
\begin{align}
 &Wt\, e(Z_t,(Z_t\cap J_t)+E_1+E_2)\nonumber\\
 &\qquad\le
    \sum_{i=1}^2 \big(s\,h^1_{v/2}(K_H(P_0)/0)
                              +G_{a_i}(s,v/2)\big)+1/t .
                                                  \label{eq:latmovecost}
\end{align}
Here $E_1+E_2\le Z_t$ permits the intersection
with $J_t$ by modularity. For the other terms
use the $h^1$ version of \eqref{eq:latfullflag}
on $X_i$ at $v/2,v/2$, the rank bound $s/W$
on the cut factor, and \eqref{eq:latmovegap}.

For the part inside $J_t$ set
\[
 \begin{aligned}
     D&=\Gamma_F K_H(P_1),&
     Y_1&=\Gamma_t(K_H(B_0)+K_F(a_1)),&
     Y_2&=\Gamma_t K_F(a_2),\\
     U_t&=\Gamma_t(K_H(P_0)\cap K_F(A)),&
     K&=\Gamma_t K_F(A).
 \end{aligned}
\]
We have $Z_t\le U_t\le K$, $E_i\le Y_i$ and
$Y_2\le K$. The first line of
\eqref{eq:latmoveaux} gives $D\cap K\le Y_1$.
Indeed \eqref{eq:latfirstbox} with background
$A$ gives
\[
       D\cap K_F(A)\le K_H(B_0)+K_F(a_1),
\]
and $\Gamma_t$ fixes $D$. Thus
\[
 e(Z_t,Y_1+Y_2)
    \le e(Z_t,(Z_t\cap J_t)+E_1+E_2)
                           +e(U_t\cap J_t,D+Y_2).
\]
To see this, first adjoin $Y_1+Y_2$ to
$Z_t\cap J_t$ and split the rank loss there.
Inside $K$, $(D+Y_2)\cap K=(D\cap K)+Y_2\le
Y_1+Y_2$.

To estimate the last term, put $L=K_H(P_1)$
and $L'=K_t(a_2^\dagger)\cap J_t$. We claim
\[
           U_t\cap J_t\le\Gamma_F(L+L'),\qquad
           D+Y_2\ge\Gamma_F L+\Gamma_F L'.
\]
For the first inclusion use adjunction and
the constant rule to write the left side as
\[
       \Gamma_F\big(\Gamma_t K_H(P_0)
                      \cap K_t(A^\dagger)\cap J_t\big).
\]
The second line of \eqref{eq:latmoveaux} in
\eqref{eq:latfirstbox} with background
$A^\dagger$ puts the expression inside the
sections in
$(L+K_t(a_2^\dagger))\cap J_t\le L+L'$
by disjointness of $L$ from index $t$.
The second inclusion follows from adjunction
and monotonicity. By \eqref{eq:latmovetwo}
for $L,L'$ and then \eqref{eq:latfullflag}
for $h^1$,
\begin{align*}
     Wt\, e(U_t\cap J_t,D+Y_2)
       &\le t\,h^1_W((L\cap L')/0)\\
       &\le v\,h^1_{W/2}(K_H(P_1)/0)
                          +G_{a_2^\dagger}(v,W/2).
\end{align*}
The right side is independent of $t$ even
though $J_t$ varies.

Finally we may replace $Y_1$ by
$B_t+\Gamma_t K_F(a_1)$ with an error $o(1/t)$
in rank, by Lemma~\ref{c21:lem-movetwo} at the
fresh index of width $t$ in place of $F$; the two
summands are independent and fixed.
Consequently $W\mathcal L(T\cap P\mid\bar M+B)$
is bounded above by the sum on the right of
\eqref{eq:latmovecost} without $1/t$, plus
the last displayed bound. The first sum tends
to zero with $v$ independently of $W$.
At fixed such $v$, the last bound tends to zero
with $W$. Choose these parameters in that order,
fix the cut $C$, then take the section limit in
$t$ in the resulting inequalities. This proves
\eqref{eq:latmovemove}.

\paragraph{A comparison modulo an independent sum.}
For any fixed finite expression $Z$ as in
Lemma~\ref{lem:latlift}, using the common
fresh section index $t$,
put
\[
       b(Z)=\mathcal L(Z\mid I),\qquad
       c_D(Z)=\mathcal L(Z\mid I+D),\qquad
       \delta_D(Z)=b(Z)-c_D(Z)
\]
where $D$ is a fixed finite-degree constant on
indices disjoint from $H$ and from the fresh
section indices. Then $b(Z),c_D(Z),\delta_D(Z)\ge0$,
and $\delta_D$ increases under inclusion since, by
modularity,
\[
        \delta_D(Z)=\mathcal L(Z\cap(I+D)\mid I).
\]
If $X$ is on indices disjoint from $H$, then
$b([X])=h\,rX$ by \eqref{eq:latmovesingle}
with $Y=\mathbf1$. For two such objects $X,Y$
\begin{equation}\label{eq:latmovequot}
    c_D([X]+[Y])\le h\,e(X+Y,D).
\end{equation}
Indeed $c_D(Z)=b(Z+D)-b(D)$ and
$[X]+[Y]+D\le[X+Y+D]$. No independence of
$D$ from $X,Y$ is needed.

Suppose $X_1,X_2\le U'$ and $Y_1,Y_2\le U$,
all supported off $H$. Then
\begin{align}
 b([X_1]+[X_2])-b([Y_1]+[Y_2])
    &\le \delta_D([U'])+2\delta_D([U])\nonumber\\
    &\quad+h\sum_{i=1}^2\big(e(X_i+Y_i,D)-rY_i\big).
                                                   \label{eq:latmovetwist}
\end{align}
To prove it put $Y=[Y_1]+[Y_2]$ and
$X=[X_1]+[X_2]$. Then
\[
  b(X)-b(Y)\le c_D(X)-c_D(Y)+\delta_D([U'])
           \le c_D(X+Y)-c_D(Y)+\delta_D([U']),
\]
and, by modularity,
\[
  c_D(X+Y)-c_D(Y)
   =\lim_{t\to\infty}t\,e(X_t,Y_t+I_t+D)
   \le\lim_{t\to\infty}\sum_{i=1}^2
        t\,e([X_i]_t,[Y_i]_t+I_t+D).
\]
Use \eqref{eq:latmovequot} and
$c_D([Y_i])\ge h\,rY_i-\delta_D([U])$.

\paragraph{Embedding a small interval.}
Take two indices $F,F'$ of widths $W,W'$ disjoint
from each other and $H$. On one index $F$ take
an effective cut $C$ as above. We may also use
$F'$ with its own cut and interchange the indices
in this argument. Use a small self-adjoint
function $\alpha$ of mass $m>0$ as in
\eqref{eq:latthindiag}, and put
\[
          D=\Gamma_{F'} K_F(\alpha)
                            =\Gamma_F K_{F'}(\alpha).
\]
Given a finite-energy function $\psi$ and
$\eta>0$, we claim that for all sufficiently
small such $\alpha$, and at any of the prescribed
effective widths $\mu_\psi+m<q\le s$,
\begin{equation}\label{eq:latmoveembed}
      W c_D([K_F(\psi)\cap C(q)])\ge m(h-\eta).
\end{equation}
Only the size and support bound on $\alpha$
will be chosen uniformly in $q$. All mixed
rank rules are imposed at the widths actually
used.

First, for any fixed function $\theta$,
\begin{equation}\label{eq:latmovejets}
       t\big(1-r(K_t(\theta)+I_t)\big)\longrightarrow0 .
\end{equation}
Take any $n$ translates of $\theta$ with
pairwise disjoint supports. Their kernels
$J_1,\ldots,J_n$ intersect with additive
coranks when $t>n\mu_\theta$. In particular
$J_k+\bigcap_{l<k}J_l=\mathbf1$. This remains
true on replacing every $J_k$ by $J_k+I_t$.
By induction the latter also have additive
coranks, so the sum of those coranks is at most
$1-rI_t$. The terms are equal because the
rank action realizes the translations and
fixes the constant $I_t$. Multiply by $t$,
use $t(1-rI_t)\to h$ and take $n$ arbitrarily
large.

Choose $\rho\prec\psi$ continuous of finite
energy with $\nu_\rho\ge\nu_\psi-\eta$ by
Lemma~\ref{lem:latvolbelow}. For the proof of
\eqref{eq:latmoveembed} write
\[
 E_t=\Gamma_t(K_F(\psi)\cap C(q)),\qquad
       J=K_F(\alpha),\qquad R_t=K_t(\rho^\dagger).
\]
By \eqref{eq:latthinbox} on $F,t$, taking
the interior function $\rho^\dagger\prec\psi^\dagger$,
we have $E_t\le J+R_t$. We compare the two
excesses
\begin{equation}\label{eq:latmoveembedding}
 e(E_t,I_t+D)\ge e(E_t,I_t+J)
                 \ge e(E_t,J)-\frac mW r(R_t\cap I_t).
\end{equation}
For the first inequality apply $\Gamma_{F'}$
to $E_t\cap(I_t+J)$. Its rank can only
decrease, and the result is $E_t\cap(I_t+D)$
by the constant and independent sum rules.
For the second, the part lost on adding $I_t$
to $J$ is bounded by the rank of
$(J+R_t)\cap(J+I_t)$ modulo $J$. This
intersection equals $J+(R_t\cap I_t)$ by
disjointness from $F$.

On the one hand \eqref{eq:latmovecut} and
adjunction give
\begin{align*}
       Wt\,e(E_t,J)
         &= V_\psi(q,t)-V_\psi(q-m,t)\\
         &=m(t-\nu_\psi)+o(1)
                                        \qquad(t\to\infty).
\end{align*}
The two limiting defects cancel by flatness
at the two positive residual widths. On the
other hand, \eqref{eq:latmovejets} gives
\[
          t\,r(R_t\cap I_t)=t-\nu_\rho-h+o(1)
\]
by modularity. Multiplying \eqref{eq:latmoveembedding}
by $Wt$ and taking limits now proves
\eqref{eq:latmoveembed}.

\paragraph{Two decompositions of the same function.}
Now take $F$ at full width $W$ and $F'$ with a
chosen cut $C'$ of effective width $s'$.
Let $\psi_i,\phi_i$ be continuous finite-energy
functions with
\[
      \psi_1+\phi_1=\psi_2+\phi_2,\qquad
      a=\mu_{\psi_1}+\mu_{\phi_1}\le W+s'.
\]
Set $Z_i=(K_{F'}(\psi_i)\cap C')\cap K_F(\phi_i)$.
For $\eta>0$ and sufficiently small $\alpha$
from the same sequence we have
\begin{equation}\label{eq:latmoveclose}
             WW' e(Z_1+Z_2,D)
                     \le m(W+s'-a+3\eta).
\end{equation}
We prove this with the full-width index in the last
factor so that the estimate for small kernels
is used only at that index.

Choose $\chi_i\prec\phi_i$ continuous of finite
energy with $\mu_{\phi_i}-\mu_{\chi_i}<\eta$.
Set
$\chi=(\psi_1+\chi_1)\wedge(\psi_2+\chi_2)$.
It has finite energy and
$a-2\eta\le\mu_\chi\le a$, since the loss
from the common total is the maximum of
the two nonnegative losses. At the fresh index
of width $t$ set
\[
            J=K_F(\alpha),\qquad
            Q_t=J+K_t(\chi^\dagger).
\]
Then
\begin{equation}\label{eq:latcloseinc}
               [Z_i]_t\le \Gamma_{F'} Q_t\cap C'.
\end{equation}
Indeed
$\Gamma_t K_{F'}(\psi_i)=\Gamma_{F'} K_t(\psi_i^\dagger)$.
The constant $\Gamma_t K_F(\phi_i)$ is supported
off $F'$, so it is fixed by $\Gamma_{F'}$.
Keep $C'$ outside and write
\[
 [Z_i]_t=
   C'\cap\Gamma_{F'}\big(K_t(\psi_i^\dagger)
                              \cap\Gamma_t K_F(\phi_i)\big).
\]
The intersection inside the parentheses lies
in $J+K_t((\psi_i+\chi_i)^\dagger)$ by
\eqref{eq:latfirstbox} and \eqref{eq:latthinbox}
with background $\psi_i^\dagger$ and interior
function $\chi_i^\dagger\prec\phi_i^\dagger$.
The latter sum is in $Q_t$ by order reversal.

Since $D=\Gamma_{F'}J$, we have
$D\cap C'\le\Gamma_{F'} Q_t\cap C'$. Subtract
the rank of $D\cap C'$ from the rank of the
latter object. The cut ranks for $Q_t,J$ and
\eqref{eq:latcloseinc} give
\begin{align*}
    W'e([Z_1]_t+[Z_2]_t,D)
       &\le h_{s'}(Q_t)-h_{s'}(J)\\
       &\le h_{s'}(Q_t/J)
        \le h_{s'-\mu_\chi}(\mathbf1/J).
\end{align*}
For the last step use \eqref{eq:latprodsection}
on $(\mathbf1/J)\diamond(K_t(\chi^\dagger)/0)$
at $s'-\mu_\chi,\mu_\chi$, since
$h_{\mu_\chi}(K_t(\chi^\dagger))=0$. By
Lemma~\ref{lem:latvolvejet},
$W h_{-W}(\mathbf1/J)\le\eta m$ for all sufficiently
late $\alpha$ in the sequence. Since
$s'-\mu_\chi\ge-W$ and $1-rJ=m/W$, the last
upper bound times $W$ is at most
$m(\eta+W+s'-\mu_\chi)$. Let $t\to\infty$.
The unscaled ranks converge to those of the
underlying expressions by Lemma~\ref{lem:latlift}.
This proves \eqref{eq:latmoveclose}.

\paragraph{Matching the residual widths.}
Fix $A,A'$ and take
\[
  w>\mu_f+\mu_g,\qquad W=\mu_A+w,\qquad s'=\mu_{A'}+w\le W'
\]
where $W,W'$ are integers. We can indeed start
by taking any integer $W>\mu_{A+f+g}$ and then
defining $w$. Use $F$ at full width and $F'$
with a cut $C'$ of effective width $s'$.
Write $T,M$ for the corresponding expressions
at $F$ for $A$, and $T',M'$ and their barred
versions at $F'$ for $A'$. We prove
\begin{equation}\label{eq:latmovematch}
                    W b(M)\le W' b(M').
\end{equation}
Only a countable list of rank conditions,
prescribed before choosing $C'$, is needed for
this claim.

For $0<\eta<w$ choose a continuous finite-energy
function $V_0$ of mass $w-\eta$ by scaling a
bump. Take $\alpha$ as in the two preceding
estimates, with $m(1+\eta)\le\eta$. Use
\eqref{eq:latmoveembed} for $A+V_0,A'+V_0$ on
their respective indices, and
\eqref{eq:latmoveclose} for the following two
decompositions for each $f_i$,
\[
        (A'+V_0)+(A+f_i)=(A'+f_i)+(A+V_0).
\]
The mass of each total is
$\mu_{A'}+\mu_A+w-\eta+\mu_{f_i}\le W+s'$.
On $F$ let $U$ be $K_F(A+V_0)$ cut at effective
width $\mu_{A+V_0}+m(1+\eta)$ by the ordinary
truncation. On $F'$ similarly cut
$K_{F'}(A'+V_0)$ using $C'(q)$ at
$q=\mu_{A'+V_0}+m(1+\eta)$ to obtain $U'$.
They lie within the chosen cuts because
$m(1+\eta)\le\eta$. Then
\begin{align*}
        W rU&=m(1+\eta),&
                W' rU'&=m(1+\eta),\\
        W\delta_D([U])&\le m\eta(h+1),&
                W'\delta_D([U'])&\le m\eta(h+1).
\end{align*}
The second line uses $b([U])=h\,rU$ and
\eqref{eq:latmoveembed}, and similarly at $F'$.
The effective widths exceed $\mu_{A+V_0}+m$
and $\mu_{A'+V_0}+m$ by $m\eta>0$, as
\eqref{eq:latmoveembed} requires.

Set
\[
     X_i=K_F(A+f_i)\cap U',\qquad
     Y_i=(K_{F'}(A'+f_i)\cap C')\cap U
                         \qquad(i=1,2).
\]
These are contained respectively in the two
rectangles of \eqref{eq:latmoveclose} for the
decompositions above. Hence
\begin{align*}
          WW'e(X_i+Y_i,D)&\le m(w-\mu_{f_i}+4\eta),\\
          WW'rY_i&=m(1+\eta)(w-\mu_{f_i}).
\end{align*}
The second formula uses disjoint support of the
indices. Thus the difference of these two
quantities is at most $4m\eta$.

We also have
\[
 b([X_1]+[X_2])=rU'\,b(M),\qquad
 b([Y_1]+[Y_2])=rU\,b(M').
\]
For the first, distribute $[U']$ across the
sum $M$ up to rank $o(1/t)$ by
\eqref{eq:latmovedistribute}, then use the
second formula in \eqref{eq:latmovesingle}
for $M,I,[U']$. This is legitimate since
$U'$ is supported off both $F$ and $H$. The
same proof with $U$ gives the second formula.
Multiply \eqref{eq:latmovetwist} by
$WW'/(m(1+\eta))$. We have proved
\[
 W b(M)-W' b(M')
       \le\frac{\eta}{1+\eta}
                  \big((W+2W')(h+1)+8h\big).
\]
Choose $\eta\downarrow0$ along a sequence at
fixed $W,W'$. All the functions $V_0$, the
interior functions in the two estimates, the
bumps $\alpha$ and the nested widths may be
chosen before $C'$. Indeed the sizes required
in \eqref{eq:latmoveembed} depend only on the
interior functions and the box rule. In
\eqref{eq:latmoveclose} the only additional
smallness comes from the full-width index $F$.
The rank conditions at $F'$ involve $K_t(\psi^\dagger)$
and its intersections with auxiliary kernels
in \eqref{eq:latmovecut}, and the objects
$J,Q_t$ of the proximity estimate, all prescribed
off $F'$ before the choice. Thus impose them
for the countably many parameters, simultaneously
with the generation conditions for $C'$. The
section limits are taken first at each fixed
parameter, then $\eta$ tends to zero. This
proves \eqref{eq:latmovematch} without varying
the chosen cut in that limit.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:latmoving}]
\proofstep{Comparison of $D_A$ and $D_{A'}$}
For either index, put
\[
          D_A=W\mathcal L(T\mid M+I)
\]
using primes for the second index. By $M\le T$
and modularity,
\begin{equation}\label{eq:latmovelast}
       D_A=W(b(T)-b(M))=w h-W b(M).
\end{equation}
Here $T$ is a single section, with underlying
rank $w/W$. The same calculation at $F'$ uses
the same residual width $w$. Consequently
$D_A\ge D_{A'}$ by \eqref{eq:latmovematch}.
At the full-width index,
\[
      \beta I_A(f,g)=W\mathcal L(T\mid M+B)
                    \ge D_A
\]
by \eqref{eq:latmovesingle} and
\eqref{eq:latmovebasic}.

\proofstep{The upper bound at $F'$}
For fixed $\epsilon>0$ take $F'$ of sufficiently
large even width and $C'$ satisfying \eqref{eq:latmoveonto}
and \eqref{eq:latmovemove} for $A'$ together
with the countably many prescribed rank
conditions. Then
\begin{align*}
       \beta I_{A'}(f,g)
          &=W'\mathcal L(\bar T'\mid\bar M'+B)\\
          &\le \epsilon+
                       W'\mathcal L(T'\mid\bar M'+B).
\end{align*}
For the inequality split the rank drop at
$T'+\bar M'+B$ and use \eqref{eq:latmoveonto}.
Further,
\[
     T'\cap(M'+I)=M'+(T'\cap B)+(T'\cap P)
                        \quad\text{up to rank }o(1/t).
\]
This follows by modularity since $M'\le T'$,
and by \eqref{eq:latmovedistribute} with the
single section $T'$ independent of $H$ in its
old indices. Split the excess of $T'$ over
$\bar M'+B$ by first intersecting $T'$ with
$M'+I$. Of the three summands in this
intersection only the last can contribute to
the remaining excess. Hence
\[
       W'\mathcal L(T'\mid\bar M'+B)
          \le D_{A'}+W'\mathcal L(T'\cap P\mid\bar M'+B)
          \le D_{A'}+\epsilon .
\]
Together these inequalities give
$\beta I_{A'}(f,g)\le\beta I_A(f,g)+2\epsilon$.
The same index $H$ and $\beta>0$ work as
$\epsilon$ decreases. Let $\epsilon\downarrow0$
and exchange $A,A'$ to prove equality.
\end{proof}

Taking $A'=0$ in Theorem~\ref{thm:latmoving} proves
\eqref{eq:latcrossbackground} under its hypotheses.
The construction allows $A$ to overlap either
increment. The passage to the measure below
only needs separation in the real coordinate.

\subsection{The measure determined by separated functions}
\label{sec:latmeasurebuild}

\sectionopening{In this subsection, we show that
\eqref{eq:latcrossbackground}, proved in
Subsection~\ref{sec:latmoving} under geometric
hypotheses, is equivalent to the representation
\eqref{eq:latcrossrep} of $I_0$ by a positive
measure $\kappa$
(Proposition~\ref{prop:latcrossmeasure}). This
gives the energy formula \eqref{eq:latenergycross}
of Section~\ref{sec:latenergy}; the measure is used
in Sections~\ref{sec:latindexone}
and~\ref{sec:latperiodic}.}

\begin{proposition}\label{prop:latcrossmeasure}
Under the volume and triangle hypotheses,
\eqref{eq:latcrossbackground} is equivalent to
the existence of a positive locally finite Borel
measure $\kappa$ on $\{z\in Z:x(z)\ne0\}$
satisfying
\begin{equation}\label{eq:latcrossrep}
       I_0(f,g)=\int_Z\int_Z e^{x(y)} f(y)g(yz)\,dy\,d\kappa(z)
\end{equation}
for separated $f,g\in\mathcal F$. It is unique,
and $\kappa(S^{-1})=\int_S e^{-x}\,d\kappa$ for
Borel sets $S$. The representation
\eqref{eq:latcrossrep} gives exactly
\eqref{eq:latenergycross}.
\end{proposition}
\begin{proof}
\proofstep{Additivity and monotonicity}
Put $I=I_0$. Direct cancellation of the four
terms gives
\[
             I(f,A+g)=I(f,A)+I_A(f,g).
\]
This proves necessity. Under
\eqref{eq:latcrossbackground} it gives separate
additivity for separated supports, using also
symmetry. We record the continuity argument
since a positive difference of two members of
$\mathcal F$ need not a priori belong to
$\mathcal F$. If $f_1\le f_2$, with $f_2$ separated
from $g$, apply \eqref{eq:latvolmeet} to
$f_1+g,f_2$. Their maximum and minimum are
$f_2+g,f_1$, respectively. This gives
$I(f_1,g)\le I(f_2,g)$. Additivity gives
homogeneity at rational scalars and monotonicity
extends it to all nonnegative scalars.

\proofstep{Continuity}
For compact sets of separated positions one can
choose $P,R\in\mathcal F$ majorizing one on
the respective sets with their supports still
separated. Indeed translate continuous bumps
in the prescribed neighbourhoods, rescale
and take finite maxima. Thus when $f,f'$ and
$g,g'$ are supported in the corresponding sets,
\[
 |I(f,g)-I(f',g')|\le
  I(P,R)\big(\|f-f'\|_\infty\|g\|_\infty
                    +\|g-g'\|_\infty\|f'\|_\infty\big).
\]
Use $f\le f'+\|f-f'\|_\infty P$ and its reverse
and argue likewise in the second argument.
This justifies separate integrations by positive
finite sums even when a difference of functions
is outside the cone.

\proofstep{Approximating measures}
Write $L_y f(z)=f(y^{-1}z)$. The two translation
rules for $Q$ and the corresponding mass rules
give
\[
      I(L_y f,L_y g)=e^{x(y)}I(f,g).
\]
Choose $\beta_j\in\mathcal F$ of integral one
with supports shrinking to the identity,
contained in $|x|<\epsilon_j$ with $\epsilon_j\to0$.
Define measures $\kappa_j$ of density
$I(\beta_j,L_z\beta_j)$ for $|x(z)|>2\epsilon_j$
and zero elsewhere, relative to $dz$. The density
is continuous on the indicated open set by
the preceding continuity argument. It is bounded
on compact sets, including up to the indicated
boundary. Indeed
\[
       0\le I(f,g)\le \mu_f\nu_g+\nu_f\mu_g+E(f)+E(g)
\]
for separated functions. The inversion relation
for $\kappa_j$ follows from symmetry of $I$
and the displayed translation rule.

\proofstep{Convolution}
For fixed separated $f,g$ and $j$ sufficiently
large, approximate the convolutions
$f*\beta_j,g*\beta_j$ by positive finite sums
of left translates using the integrals of $f,g$
as weights on small pieces. The supports are
still separated and the approximations converge
uniformly by uniform continuity of translation
on compact sets. The convolutions themselves
are in $\mathcal F$ by \eqref{eq:latsmooth}
after the change of weight. Thus
\begin{align*}
 I(f*\beta_j,g*\beta_j)
   &=\int\!\!\int f(y)g(t)e^{x(y)}
                       I(\beta_j,L_{y^{-1}t}\beta_j)\,dt\,dy\\
   &=\int H_{f,g}(z)\,d\kappa_j(z),\\
 H_{f,g}(z)&=\int e^{x(y)}f(y)g(yz)\,dy .
\end{align*}
Here the double integral is over the respective
supports. The left hand side tends to $I(f,g)$
by uniform convergence with still separated
supports.

\proofstep{Local bounds}
For each $z$ with $x(z)\ne0$, choose small
continuous bumps $f,g$ positive at $1,z$
respectively, with separated supports. Then
$H_{f,g}$ is continuous, positive at $z$ and
compactly supported away from $x=0$. The last
limit and finite coverings therefore give
uniform bounds on $\kappa_j$ on each compact
set off position zero.

\proofstep{A limit measure}
These bounds suffice to extract a subsequence converging on continuous
compactly supported functions there. Partition
the open set into half-open strips
$2^l\le |x|<2^{l+1}$, $l\in\Z$. On each strip
take nested finite Borel partitions of mesh
tending to zero, by refining with finite covers
of its compact closure. Pass to a common
subsequence on which all cell masses converge.
The limiting masses of the subcells of a cell sum
to the limiting mass of that cell. For each strip
subdivide a real interval of length its limiting
mass into intervals of the limiting cell masses,
recursively within each cell. Apart from countably many
endpoints each parameter determines a nested
sequence of cells with diameters tending to
zero. Representatives of the cells converge
in the compact closure of the strip and the
limit map is measurable, as the pointwise
limit of finite-valued measurable maps. Push
forward length by this map, ignoring endpoints.
For a continuous test on that compact closure,
uniform continuity bounds the errors of
replacement by cell representatives, both
before and after passage to the limit, by the
modulus of continuity at the mesh times the
bounded total mass. Thus the strip measures
converge on these tests, allowing boundary
mass in the limit. The sum of the resulting
measures is locally finite since the closures
are locally finite. Denote it by $\kappa$.
This proves the required convergence off
$x=0$. Applying it to $H_{f,g}$ proves
\eqref{eq:latcrossrep} and applying it to
reflected tests gives the inversion rule.

\proofstep{Uniqueness and the energy formula}
For uniqueness take $f=\beta_j$ and any
$g\in\mathcal F$ supported away from $x=0$.
Then $H_{\beta_j,g}\to g$ uniformly with
common compact support away from zero. This
determines the integral of $g$. Continuous
nonnegative compactly supported tests off
$x=0$ follow by Lemma~\ref{lem:latvolbelow}.
They determine locally finite Borel measures
here. Indeed approximate indicators of open
sets increasingly by continuous compactly
supported functions using distance from the
complement and compact exhaustions, then use
uniqueness of finite measures on each relatively
compact open part. Finally for $A=e^{x/2}f$
and $B=e^{x/2}g$ we have
$H_{f,g}(z)=e^{-x(z)/2}(A^**B)(z)$.
Substitution into the definition of $I$ gives
\eqref{eq:latenergycross}.
\end{proof}

\section{Comparisons at index one and the local measures}\label{sec:latindexone}

\sectionopening{In this section, we apply Theorem~\ref{thm:latcentral} of
Section~\ref{sec:latenergy} with the uniqueness argument of
Section~\ref{sec:latfirst}. Lemma~\ref{lem:latatom} gives the boundary
comparison allowing real residues, Theorem~\ref{thm:latenergycomparison} gives
conditions under which a comparison at index one forces $\bpi$ to be tempered
at every place, Proposition~\ref{prop:latnarrow} treats tests supported near
zero, and Proposition~\ref{prop:latdomination} shows that one-sided bounds
identify the local measures. Section~\ref{sec:latperiodic} turns to the lower
bound \eqref{eq:latperiod}.}

\subsection{A boundary comparison allowing real residues}
\label{c21:boundary}

\sectionopening{In this subsection, we prove
Lemma~\ref{lem:latatom}, the uniqueness argument of
Section~\ref{sec:latfirst} for boundary values with
real residues, under the moment condition
\eqref{eq:latsoft}. It is applied in
Subsection~\ref{c21:application}.}

Let $\mu_\delta$ and $U$ be as in
Section~\ref{sec:latfirst}. On the first entries we
allow the condition
\begin{equation}\label{eq:latsoft}
  \sup_{0<\delta\le1}\mu_\delta(|U|)<\infty,\qquad
  \lim_{K\to\infty}(\log K)
       \liminf_{\delta\downarrow0}\mu_\delta((|U|-K)_+)=0.
\end{equation}
In particular it suffices that
$\sup_{0<\delta\le1}\mu_\delta(|U|^{1+\epsilon})<\infty$
for some $\epsilon>0$, by the inequality
$(v-K)_+\le v^{1+\epsilon}/K^\epsilon$ for $v\ge0$,
and $\mu_\delta(1)=O(1)$. Cofinite equality of
the first entries, $U(p)=0$ for all but finitely
many $p$, also suffices.

\begin{lemma}\label{lem:latatom}
Let $g$ be measurable with $|g(x)|\ll e^{\theta x}$
for some $0\le\theta<1/2$. For some finite set
$\mathcal D$ of integers at least two suppose
\begin{equation}\label{eq:latsoftpowers}
 \begin{aligned}
     U_j(p)&=p^{1-j/2}u(p,j)=O(1)\qquad(j\in\mathcal D),\\
     &\sum_p\sum_{\substack{j\ge2\\j\notin\mathcal D}}
                  |u(p,j)|(\log p)p^{-j/2}<\infty .
 \end{aligned}
\end{equation}
Assume \eqref{eq:latsoft}, and suppose
\begin{equation}\label{eq:latboundH}
      H(s)=b+I_g'(s)-
         \sum_{p,j\ge1} u(p,j)(\log p)p^{-js},
                                  \qquad \Re s>1/2,
\end{equation}
extends meromorphically across the central line,
with constant real part at its regular points
there and only simple poles with real residues.
If
\[
  \#\big\{t\in[-T,T]:\ \tfrac12+it
     \text{ is a pole of }H,\
     |\operatorname{res}_{1/2+it}H|<1\big\}
     =O(T\log(2+T)),
\]
then $u(p,j)=0$ for all $p,j$ and $g=0$ almost
everywhere.
\end{lemma}

\begin{proof}
\proofstep{The residues}
Let $r_t$ be the residue at $1/2+it$, set to
zero at regular points. By the same limit as
in \eqref{eq:latbres},
\[
      -r_t=\lim_{\delta\downarrow0}
        \left(\mu_\delta(Up^{-it})+
             \sum_{j\in\mathcal D}\tfrac1j
                    \mu_{j\delta}(U_j p^{-jit})\right).
\]
Indeed the first bound in \eqref{eq:latsoft}
gives normal convergence in the open half-plane,
and the remaining indices in the second line of
\eqref{eq:latsoftpowers} stay bounded in the limit. For any finite set $J$ of
distinct $t$, write
$L_K=\liminf_{\delta\downarrow0}\mu_\delta((|U|-K)_+)$.
We claim
\begin{equation}\label{eq:latresestimate}
       \sum_{t\in J}|r_t|
           \ll \sqrt{(1+K)|J|}+|J|L_K\qquad(K\ge1),
\end{equation}
where the second term on the right may be taken
with coefficient one. Truncate $U$ radially at
$K$ and choose a sequence realizing $L_K$.
The truncation has squared $L^2(\mu_\delta)$
norm at most $K\mu_\delta(|U|)$. All entries $U_j/j$
with $j\in\mathcal D$ are bounded on all primes.
In the direct sum of $L^2(\mu_{j\delta})$ for
$j\in\{1\}\cup\mathcal D$, the Gram matrix of
the vectors $(p^{jit})_j$, $t\in J$, tends to
$(1+|\mathcal D|)$ times the identity by
Lemma~\ref{lem:latphases}. Thus the sum
of squares of the truncated expressions is
$O(1+K)$ for sufficiently small $\delta$ depending
on $J$. Apply Cauchy--Schwarz and then restore
the discarded part along the chosen sequence.

\proofstep{Large residues}
Take $K$ fixed so large that $L_K<1/2$. Applying
\eqref{eq:latresestimate} to finite subsets of
the poles with $|r_t|\ge1$ shows that there are
only finitely many such poles. For all poles
with $|t|\le T$ the count is now $O(T\log(2+T))$
by hypothesis. Taking $K=T^{1/2}$ in
\eqref{eq:latresestimate} gives
\begin{equation}\label{eq:latressmall}
                \sum_{|t|\le T}|r_t|=o(T).
\end{equation}

\proofstep{A shifted difference}
A vertical displacement cancels both the
singularity at the origin of the measure below
and the constant real boundary value. Choose $a\in\R$ such that $a j\log p\notin2\pi\Z$
for every $p,j\ge1$, possible by countability.
Put
\[
        B(z)=H(1/2+z+ia)-H(1/2+z).
\]
For $\Re z>0$ this is the Laplace transform of
the measure on the positive half-line
\[
  d\lambda(x)=(1-e^{-iax})\left(
       \frac{e^{-x/2}g(x)}{1-e^{-2x}}\,dx+
       \sum_{p,j\ge1} u(p,j)(\log p)p^{-j/2}
                                       \delta_{j\log p}\right).
\]
Its continuous part is integrable, including
near zero. Its total variation on $(0,R]$ is
$O(1+R)$, by the estimates for
\eqref{eq:latboundH} at $\delta=1/R$ for $R\ge1$,
since $e^{-x/R}\ge e^{-1}$ there. Let
$\omega=\lambda+\overline{\check\lambda}$,
where the check denotes reflection in zero.
For $\delta>0$ we have
\[
  2\Re B(\delta+iv)
          =\int_\R e^{-\delta|x|-ivx}\,d\omega(x).
\]
As $\delta\downarrow0$, the left side, integrated
against any smooth compactly supported function
of $v$, tends to the integral against
$2\pi\sum_t (r_{t+a}-r_t)\delta_t$. To check this,
subtract the principal parts at the finitely many
poles meeting a compact interval slightly larger
than the support. The regular remainder has real
part zero on the line by the constant real-part
assumption. Each pole of real residue $r$ gives
$2r\delta/(\delta^2+(v-t)^2)$, of integral $2\pi r$
and with absolute integral tending to zero outside
any fixed neighbourhood of $t$.

\proofstep{Vanishing of the atoms}
Consequently for every rapidly decreasing smooth
function $\phi$ with smooth compactly supported
Fourier transform in our convention,
\begin{equation}\label{eq:latdist}
          \int_\R\phi(x)\,d\omega(x)=
                    \sum_t (r_{t+a}-r_t)\widehat\phi(t).
\end{equation}
Indeed integrate against $\widehat\phi(v)/(2\pi)$,
use inversion and let $\delta\downarrow0$ using
the variation bound. Take one such $\phi$ with
$\phi(0)=1$, and apply the identity to
$\phi(T(x-x_0))$ for fixed $x_0>0$. Its transform
is $T^{-1}e^{itx_0}\widehat\phi(t/T)$, so the
right side tends to zero by \eqref{eq:latressmall}.
The left side tends to $\lambda(\{x_0\})$ by
dominated convergence using rapid decay.
All atoms therefore vanish, and the choice of
$a$ and unique factorization give $u=0$.

\proofstep{Vanishing of $g$}
Now \eqref{eq:latboundH} is holomorphic across
the line. The constant real part forces $g=0$
by Lemma~\ref{lem:latintervalcompare}. This proves
the assertion.
\end{proof}

\subsection{Application with no auxiliary zero hypothesis}
\label{c21:application}

\sectionopening{In this subsection, we apply
Lemma~\ref{lem:latatom} to comparisons at index one
and prove Theorem~\ref{thm:latenergycomparison}:
under either of two further conditions such a
comparison forces $\bpi$ to be tempered at every
place. The proof uses the descent of
Section~\ref{sec:descent} and
Proposition~\ref{prop:latlogaux}.}

Let $\Psi$ over $E$ be obtained from $\bpi$ by
Proposition~\ref{prop:latremove}. For a cusp form
$\Xi$ over any number field, by a comparison at
index one we mean a group, energy and measure as
in Theorem~\ref{thm:latcentral} and a character
combination $\rho$ as in \eqref{eq:latcharmeas}
with
\[
         M_\rho(p,1)=A_\Xi(p,1)
                     \quad\text{for all sufficiently large }p .
\]
Here $A_\Xi$ uses all places above each rational
prime as in \eqref{eq:rationalatoms}. One may
weaken this equality to \eqref{eq:latsoft} with
$U=\sqrt p\,(A_\Xi(p,1)-M_\rho(p,1))$.
We say that the local integrals have the specified
form if the coefficients $M_\rho,g_\rho$ of
\eqref{eq:latcharmeas} are given by the local
means of Corollary~\ref{cor:latnewton}, including
the dimension and scalar conditions. Equality
almost everywhere suffices for $g_\rho$.

\begin{theorem}\label{thm:latenergycomparison}
Assume a comparison at index one for $\Psi$ with
local integrals of the specified form. Each of
the following further conditions suffices for
$\bpi$ to be tempered at every place.
\begin{enumerate}
\item $\Psi$ is tempered at all but finitely many
finite places.
\item Take $J,M$ as in Section~\ref{sec:descent}
with $N\ge\max(2,n)$ and put $K'=E(\mu_M)$.
Form a weak base change to $K'$ by successive
cyclic steps as in Theorem~\ref{thm:kudescent}.
For each of its unitary cuspidal summands $\Xi$
and every sufficiently large prime $p$ use the
characters $\chi_\ell$ of Lemma~\ref{lem:kummer}
over $K'$. Suppose each $\Xi\otimes\chi_T$,
including the empty subset, has a comparison
at index one. These additional comparisons need
no local integral conditions. In the weakened
version require \eqref{eq:latsoft} for the
alternating sum of the first discrepancies for
each fixed $\Xi,p$.
\end{enumerate}
In either case, the entries of the original
comparison for $\Psi$ agree at every index and
its archimedean density agrees almost everywhere
with the sum for the gamma factors of $\Psi$.
\end{theorem}
\begin{proof}
\proofstep{A common comparison}
Take a finite sum, with integer signs, of differences
\begin{equation}\label{eq:latcompared}
        \frac{\Lambda'}{\Lambda}(s,\Xi)-G_\rho(s)
\end{equation}
for the indicated cuspidal representations and
their respective data. The standard completions
are meromorphic and reflected by
\cite[\S3.1, pp.~7--8]{HT} in unitary normalization.
Their logarithmic derivatives thus have simple
poles with integer residues and zero real part
at regular points of the central line. For the
auxiliary terms Proposition~\ref{prop:latlogaux}
gives simple poles with real residues and constant
real part there. A pole with noninteger residue
in the signed sum must be among the auxiliary
poles, of which there are $O(T\log(2+T))$ up to
height $T$. Thus the pole count hypothesis of
Lemma~\ref{lem:latatom} holds, even if poles
cancel partially. No count of automorphic zeros
is required.

\proofstep{Application of Lemma~\ref{lem:latatom}}
Far to the right the sum has the form
\eqref{eq:latboundH}, with $u$ the signed sum of
the entry differences and $g$ the signed sum of
the differences between the actual exponential
sums of gamma shifts and the auxiliary densities,
by \eqref{eq:trigamma}. The actual shifts have
real parts greater than $-1/2$ by
\eqref{eq:strict} and the local formulas.
There are finitely many and the auxiliary
densities are bounded. Thus $g$ satisfies the
required bound. Once \eqref{eq:latsoft} and
\eqref{eq:latsoftpowers} hold the expression
converges normally on the open right half of the
critical strip and agrees there by continuation.
Lemma~\ref{lem:latatom} then gives equality of
all the signed entries and the two signed gamma
densities.

\proofstep{Condition 1}
Under condition 1 take just the difference for
$\Psi$. Outside a finite set all entries of
index at least two are bounded by cofinite
temperedness and the auxiliary bound. At the
exceptional primes the actual entries are
$O(p^{j\theta})$ with $\theta<1/2$ by the strict
bounds. This gives \eqref{eq:latsoftpowers}
with $\mathcal D=\{2\}$ by geometric summation.
The first comparison therefore gives equality of
all entries and equality of the densities.
Theorem~\ref{thm:latnewton} gives the required
half-integral exponents in both local lists.
As at the end of Corollary~\ref{cor:latmodel},
the equality of finite rational functions and of
the exponential sums shows that every actual
block upstairs has half-integral real shift,
including the contribution of its discrete
parameter. Each real twist therefore vanishes
by \eqref{eq:strict}. The tower preserved the
twists, proving the assertion.

\proofstep{Condition 2 implies condition 1}
Fix $\Xi$ and a sufficiently large $p$, unramified
in $K'$ and with $\Xi$ spherical above $p$.
Form the alternating sum of \eqref{eq:latcompared}
for $\Xi\otimes\chi_T$, with signs $(-1)^{|T|}$.
For every other sufficiently large prime $r$ at
which $\Xi$ is everywhere spherical over $r$,
all actual entries of the alternating sum with
$2\le j\le J$ vanish. Indeed for each $w\mid r$
with $f_w\mid j$ the factor is
\[
         \prod_{\ell\in\mathcal P_J}
                   (1-\chi_\ell(w)^{j/f_w}),
\]
zero by \eqref{eq:kureduce} for a prime divisor
of $j$. The auxiliary entries are bounded for
the fixed sum. Put $\mathcal D=\{2,\ldots,J+1\}$.
For $j=J+1$ the actual entries are $O(r^{j\theta})$
with $(J+1)(1/2-\theta)\ge1$ by the choice of $J$.
Thus $U_{J+1}$ is bounded. For $j\ge J+2$ we have
strict inequality and the absolute sum required
in \eqref{eq:latsoftpowers} converges. The finitely
many remaining primes cause no difficulty by the
strict bound $\theta<1/2$. These estimates are the
ones for Theorem~\ref{thm:kustandard}, now with a
logarithmic weight included.

\proofstep{The parameters at $p$}
We obtain equality of the alternating sums of
entries at every index. At $p$ itself every
nonempty twist removes all inertia invariants
because the original components are spherical
and each such twist is ramified at every place
above $p$. Thus $A_\Xi(p,j)$ equals the alternating
sum of the auxiliary entries for all $j\ge1$.
This sum is bounded in $j$. As in
\eqref{eq:kurecover}, the local product over $p$
has no pole in $\Re s>0$, so each local parameter
has modulus at most one. At each place their
product has modulus one by the unitary central
character. Thus every parameter has modulus one.
This conclusion holds for every summand and all
sufficiently large $p$. In weak base change, away
from finitely many places the original parameters
are raised to positive integral powers determined
by the relative residue degrees. Hence $\Psi$
satisfies condition 1.
\end{proof}

There is no uniformity requirement on the
different auxiliary groups or energies in
condition 2. In particular, cofinite first-entry
agreement for each of the twists gives cofinite
agreement for the finite alternating sum with
$p$ fixed. A uniform bound for a moment of order
$1+\epsilon$ in $\delta$ for each individual
first discrepancy also passes to that sum by
the triangle inequality, after decreasing
$\epsilon>0$ if necessary. The two-step argument
uses no agreement at the target prime before
the alternating comparison.

The unresolved step is to produce the comparisons
for the given cusp forms. The existence of the
energy is a strong additional assertion, as
\eqref{eq:latabel} shows already for the trivial
character. Even when a common energy is available,
a construction of the appropriate characters with
the stated first entries is required. The spectral
argument cannot infer that construction from a
bound on the size of the actual local parameters.

\subsection{Tests supported near zero}
\label{c21:narrow}

\sectionopening{In this subsection, we evaluate,
with its leading constant, the sum of
$|\widehat b_r(t)|^2$ over the zeros for tests
$b_r$ concentrating at zero
(Proposition~\ref{prop:latnarrow} and
Corollary~\ref{c21:cor-narrow}), using
\eqref{eq:latformula} and
Proposition~\ref{prop:latcontact}. Such estimates
are needed when a scalar zero theorem enters a
geometric calculation. We also show that
exceptional orbits have prime length
(Lemma~\ref{c21:lem-orbitlength}).}

\begin{proposition}\label{prop:latnarrow}
Assume the hypotheses of Theorem~\ref{thm:latcentral}.
For a smooth compactly supported $\psi$ on $\R$
put $b_r(x)=e^{x/2}\psi(x/r)$. As $r\downarrow0$,
\begin{equation}\label{eq:latnarrow}
     \sum_t \ord_{1/2+it}\zeta\,
                 |\widehat b_r(t)|^2
       =r\log(1/r)\int_\R |\psi|^2+O_\psi(r).
\end{equation}
More generally suppose that on $0<|x|<1$,
$\kappa$ has finite mass outside every identity
neighbourhood of $Z$. For fixed $\chi$ the sum
with $m_{\chi,t}$ in place of the order is then
\[
       d_\chi^2 r\log(1/r)\int_\R|\psi|^2
                                +o_{\chi,\psi}(r\log(1/r)).
\]
\end{proposition}
\begin{proof}
\proofstep{The scalar character}
Put $f_r=b_r^**b_r$ on $\R$. Its support lies
in $[-Ar,Ar]$ for fixed $A>0$, its derivative
is uniformly bounded, and
$f_r(0)=r\int|\psi|^2+O(r^2)$ by substitution.
Take a fixed smooth compactly supported $\phi$
equal to one near zero and supported in
$(-c,c)$, $0<c<\log 2$. Apply the extension of
\eqref{eq:latformula} to $f_r-f_r(0)\phi$.
The contribution $f_r(0)\sum_t m_{\chi,t}
\widehat\phi(t)$ is $O_{\chi,\psi}(r)$.
For $|x|\le Ar$ the difference is $O(|x|)$, so
its integral against $e_\chi W$ is $O_{\chi,\psi}(r)$
by the variation bound used for
\eqref{eq:latunitmass}. On $Ar<|x|<c$ only
$-f_r(0)\phi$ contributes. For the scalar
character the pushforward of $W$ there is
\[
              \left(-\frac1{2|x|}+O(1)\right)dx
\]
by \eqref{eq:latmarginal} and inversion.
Thus the remaining integral is
$f_r(0)\log(1/r)+O_\psi(r)$ as claimed.

\proofstep{General $\chi$}
We have $e_\chi(1)=d_\chi^2$. For any
$\epsilon>0$ choose an identity neighbourhood
where $|e_\chi-d_\chi^2|<\epsilon$. On the
complement the error from replacing $e_\chi$
by $d_\chi^2$ is $O_{\chi,\psi,\epsilon}(r)$
by the extra finiteness assumption. Inside,
the absolute error is at most
$O_{\chi,\psi}(\epsilon r\log(1/r))$.
Let $\epsilon$ decrease to zero.
\end{proof}

\begin{corollary}\label{c21:cor-narrow}
Assume \eqref{eq:latlattice}. Then the second
assertion of Proposition~\ref{prop:latnarrow}
holds without its extra finiteness assumption on
$\kappa$, with error $O_{\chi,\psi}(r)$.
\end{corollary}
\begin{proof}
Choose the fixed cutoff $\phi$ in the proof of
Proposition~\ref{prop:latnarrow} even. In the part
$Ar<|x|<c$, inversion allows replacement of
$e_\chi$ by $\Re e_\chi$ under the integral of
$\phi$ against $W$. The nonnegative character
combination $d_\chi^2-\Re e_\chi$ vanishes at
the identity. Proposition~\ref{prop:latcontact}
bounds its integral against $e^{-x/2}\,d\kappa$
near zero on the positive side, and inversion
gives the same bound on the negative side. Thus
the error in replacing $\Re e_\chi$ by $d_\chi^2$
is $O_\chi(|f_r(0)|)=O_{\chi,\psi}(r)$.
All other estimates were already of the
required size.
\end{proof}

A second use of the scalar identity concerns
the finitely many exceptional orbits.

\begin{lemma}\label{c21:lem-orbitlength}
Let $\nu$ be given by \eqref{eq:latmarginal}.
Suppose an orbit of length $\ell>0$ gives
\[
  \nu(\{j\ell\})\ge\ell(1-Ce^{-j\ell})
  \qquad(j\ge1).
\]
Then $\ell=\log p$ for a prime $p$. If independent
orbits give additive lower bounds of this form,
there is at most one orbit of each length.
\end{lemma}
\begin{proof}
For large $j$ the lower bound is positive, so
$e^{j\ell}=p^a$ and $e^{(j+1)\ell}=q^b$ for primes
$p,q$ and positive integers $a,b$. Since
$p^{a(j+1)}=q^{bj}$, we have $p=q$ and
$\ell=d\log p$ with $d=b-a\ge1$. Letting $j\to\infty$ in the
inequality and using $\nu(\{jd\log p\})=\log p$
gives $d\le1$. The last assertion follows from
the same limit.
\end{proof}

\subsection{When one-sided bounds identify the local measures}
\label{c21:onesided}

\sectionopening{In this subsection, we weaken the
local integral hypothesis of
Theorem~\ref{thm:latenergycomparison} to one-sided
bounds on the local measures of
Section~\ref{sec:latnewton}, and show in
Proposition~\ref{prop:latdomination} that these
bounds are then equalities.}

In each of the local settings of
Section~\ref{sec:latnewton} take, in addition,
a continuous homomorphism $P\to Z$ denoted by
$\iota$, with $x(\iota(g_y))=y\log p$ for
$B=\Z$, or $x(\iota(g_y))=y$ for $B=\R$, for
every choice of the lift. One may use a closed
subgroup of a product of a group with
$\mathrm{SU}(2)$ and take the two projections
for $\iota,u$. In particular one need not choose
a rotation multiplicatively on the image in $Z$.
Consider the positive measure on the compact
coordinate given on a continuous class function
$h$ by
\[
       L_y(h)=
          \int_J h\big(\operatorname{pr}_K
                           \iota(g_y j)\big)
                    P_{r_y}\big(u(g_y j)\big)\,dj .
\]
This depends continuously on $y>0$ in the real
case, by compactness and the quotient topology.

\begin{proposition}\label{prop:latdomination}
Assume \eqref{eq:latmarginal}. At every $p$ and
positive $j$ suppose the compact-coordinate
measure from $\kappa$ at $j\log p$ dominates
$(\log p)L_j$ on nonnegative continuous class
functions. Suppose also that the part of
$\kappa$ over the complement in $(0,\infty)$
of all the prime-power logarithms dominates
$L_x\,dx$ in the real case, on nonnegative
continuous class functions with compact
position support in $(0,\infty)$. If the real
$L_x(1)$ is not identically one, then both
dominations are equalities on class functions.
Thus the local integrals in
Theorem~\ref{thm:latenergycomparison} have the
specified form for any fixed finite signed sum
of unitary characters of $Z$.
\end{proposition}
\begin{proof}
\proofstep{The discrete case}
Write $V_a=(\Sym^a W)^J$ as in
Theorem~\ref{thm:latnewton}. In the discrete
case $L_j(1)\le1$. If $a>0$ is least with
$V_a\ne0$, then
\[
      p^{ja/2}(L_j(1)-1)
                =\Tr(U_a^j)+O_a(p^{-j/2}),
\]
where $U_a$ is the action of $1\in\Z$ on $V_a$.
This follows by summing the tail of
\eqref{eq:latnewtoninvariants} with dimensions
at most $l+1$ at degree $l$. There are arbitrarily
large $j$ along which $U_a^j$ tends to the identity.
Take a convergent subsequence of positive powers
with increasing gaps, and take quotients of
successive terms. Taking real parts now contradicts
the inequality. Hence $L_j(1)=1$ for every $j$.
The same scalar argument works with just the
upper bound for all sufficiently large $j$.

\proofstep{The group $u(J)$ is infinite}
In the real case continuity gives
$L_x(1)\le(1-e^{-2x})^{-1}$ everywhere. First,
$u(J)$ cannot be finite. Indeed let $D=u(J)$
and consider the homomorphism from $\R$ into
the compact quotient $N_{\mathrm{SU}(2)}(D)/D$
induced by $u$, with $N$ the normalizer. It is
continuous by the quotient topology on $P/J$.
If $D$ were finite, on a small interval about
zero this map would have a continuous lift
$A(x)$ with $A(0)=1$. To see this, take a small
open neighbourhood in the normalizer disjoint
from its other translates by $D$ and use that
the quotient homomorphism is open. On a still
smaller interval the products satisfy
$A(x)A(y)=A(x+y)$ whenever $x,y,x+y$ lie in
the interval, by local uniqueness of the lift.
In particular on half this interval the matrices
commute and diagonalize simultaneously. Their
eigencharacters are locally $e^{\pm i\tau x}$
by the additive argument of
Theorem~\ref{thm:latnewton}. Thus
\[
      1-r_x\Tr A(x)+r_x^2
                =(1-r_x)^2+2r_x(1-\cos(\tau x))=O(x^2).
\]
The coset average has a contribution at least
a positive constant times $|D|^{-1}x^{-2}$,
contradicting the upper bound near zero.

\proofstep{$u(J)=J_\infty$}
The assumption $L_x(1)\not\equiv1$ gives some
$a>0$ with $V_a\ne0$ by
\eqref{eq:latnewtoninvariants}. Since $u(J)$ is
infinite there is a nonidentity element so close
to one that its eigenvalue $z$ of positive
argument has $z^l\ne1$ for $1\le l\le a$.
In a determinant-one eigenbasis any $J$-invariant
of degree $a$ is therefore proportional to
$e_1^{a/2}e_2^{a/2}$, with $a$ necessarily even.
The line is stable under all of $P$ by normality.
Factorization of the monomial forces $u(P)$
to preserve the unordered pair of coordinate
lines. Thus $u(J)\subset u(P)\subset J_\infty$.
Its intersection with the diagonal circle is
infinite, hence the full circle by closedness.
If $u(J)$ were just the circle, the connected
quotient $\R$ could not map onto the two cosets,
so $u(P)$ would be the circle as well. Then
$L_x(1)=1/(1-e^{-x})$ by circle integration,
too large. This proves $u(J)=J_\infty$, giving
$L_x(1)=(1-e^{-2x})^{-1}$.

\proofstep{Equality of the measures}
The positive differences of measures under
consideration now have zero total on every
fibre in the discrete case and zero against
every scalar position test in the real case.
They vanish on all the stated tests, by bounding
absolute values by a constant times such a
scalar test. For each unitary representation
of $Z$ pull back along $\iota$ to obtain the
representation of $P$ in \eqref{eq:latnewton}.
The dimensions are unchanged. This proves the
claim for all finite signed sums by linearity.
\end{proof}

The last scalar hypothesis at infinity is
essential for this sufficient condition. For
$P=\R\times\mathrm{SU}(2)$ with rotation the
second projection the same scalar average is
one for all $x$. It leaves room for a positive
remainder in the scalar measure. In particular
if the remainder has finite mass near zero,
the last hypothesis follows automatically.

\section{Periodic orbits and the mass at a prime}
\label{sec:latperiodic}

\sectionopening{In this section, we separate the
lower bound \eqref{eq:latperiod} from the analytic
argument. Subsection~\ref{c21:return} passes from
approximate returns to a period dividing $\log p$
(Lemma~\ref{lem:latreturn}),
Subsection~\ref{c21:rankcrit} gives a rank
criterion for the mass at that period and its
multiples (Proposition~\ref{prop:latorbit}), and
Subsections~\ref{sec:latorbitgeo}
and~\ref{sec:latorbittower} derive the rank
hypotheses from separation after specialization at
a fixed point (Theorems~\ref{thm:latfibresep}
and~\ref{thm:latorbitgeo}). None of these steps
assumes the conclusion of
Theorem~\ref{thm:latcentral}. We keep the notation
$Z=\R\times K$.
Sections~\ref{sec:latcongruence}--\ref{sec:latonesided}
use the same notation: they give arithmetic
conditions for the return and separation
hypotheses, construct rank models from chosen data
and abstract rank models, and, in
Section~\ref{sec:lattraces}, use
Theorem~\ref{thm:latcentral} to quantify the first
trace comparison.}

\subsection{An exact period from uniform approximate returns}
\label{c21:return}

\sectionopening{In this subsection, we show that
uniform approximate returns of $P(z_p)$ to random
closed subgroups $H_v$ force an exact period $\ell$
with $\log p\in\ell\Z$
(Lemma~\ref{lem:latreturn}). The period enters the
rank criterion of Subsection~\ref{c21:rankcrit}.}

Fix a continuous homomorphism $R:Z\to U(d)$.
It may be the direct sum of the representations
appearing in a signed sum of characters. Put
\[
          P(z)=(x(z),R(z)),\qquad
          \Delta((x,A),(y,B))=\max(|x-y|,\|A-B\|)
\]
on $\R\times U(d)$, with the operator norm.
Then $\Delta(gah,gbh)=\Delta(a,b)$ for all
$g,h,a,b\in\R\times U(d)$. The image under $P$ of any closed
subgroup $H$ of $Z$ is closed. Indeed a convergent
sequence in the image lifts to a sequence in
a compact slab of $Z$, which has a convergent
subsequence in $H$.

For each sufficiently large prime $p$, suppose
a probability space of closed subgroups $H_v$
of $Z$ is given, together with $z_p\in Z$ of
position $\log p$. We assume measurability of
the events below. We use these two hypotheses,
with fixed $0<r<1/2$ and $M\ge3r$.
\begin{enumerate}
 \item With probability tending to one as $p\to\infty$,
 every $h\in P(H_v)$ of position of absolute value
 at most $M$ satisfies $\Delta(h,1)<r$.
 \item With probability measure denoted by $\Pr_p$,
 \begin{equation}\label{eq:latorbitnear}
       \epsilon_p:=\liminf_{N\to\infty}
       \inf_{a\in\Z_{\ge0}}\frac1N\sum_{j=a+1}^{a+N}
       \Pr_p\{\operatorname{dist}_\Delta(P(z_p)^j,P(H_v))
                                      \ge r/2\}=o(1).
 \end{equation}
 The block limit is taken at fixed $p$.
 In particular a uniform $o(1)$ bound over
 $j\ge1$ for the individual probabilities suffices.
\end{enumerate}
The first condition follows if, for every
nonidentity point in the image group, there is
a neighbourhood whose probability of meeting
$P(H_v)$ tends to zero. Cover the compact part
of the slab outside the open radius-$r$ ball
by finitely many such neighbourhoods.

\begin{lemma}\label{lem:latreturn}
With probability tending to one, $P(H_v)$ is
infinite cyclic with a generator $(\ell,h)$
of positive position $\ell>M$. Moreover
$\log p=k\ell$ for some positive integer $k$
and $h^k$ is unitarily conjugate to $R(z_p)$.
\end{lemma}
\begin{proof}
\proofstep{Discreteness}
Suppose first that the first condition holds at
$v$. An element $u$ of $P(H_v)$ of position
of absolute value at most $M$ then has every
positive power at distance less than $r$ from
the identity. Indeed, if $\Delta(u^n,1)<r$, then the position of $u^{n+1}$ has
absolute value less than $2r\le M$, so $\Delta(u^{n+1},1)<r$.
The position of $u$ is
therefore zero, and each eigenvalue $\lambda$ of
its unitary part satisfies $|\lambda^n-1|<r$
for every positive $n$. A nontrivial unit complex
number has powers of mean zero by geometric
summation. This is impossible, so $u=1$.
Thus projection onto $\R$ is injective on
$P(H_v)$ and its distinct values are separated
by more than $M$.

\proofstep{All differences occur}
Call $j$ good if the distance in
\eqref{eq:latorbitnear} is less than $r/2$.
For each integer $B\ge1$ consider failure
to realize some $1\le k\le B$ as a difference
of two good indices anywhere in the sequence.
On this event every consecutive block of length
$N>B$ has at least $(N-B)/2$ bad indices.
Indeed each of the $N-k$ pairs $(j,j+k)$ in
the block has a bad index, and each index
occurs in at most two pairs. Take expectations,
divide by $N$, then take the infimum over the
starting index and the lower limit in $N$.
The failure probability is at most $2\epsilon_p$.
Let $B\to\infty$ at fixed $p$, using increasing
failure events. Outside an event of probability
$o(1)$ every positive $k$ occurs.

\proofstep{The generator}
By taking quotients for each such pair we now
have $u_k\in P(H_v)$ within distance $r$ of
$P(z_p)^k$ for every $k\ge1$. The element
$u_{k+1}^{-1}u_ku_1$ has position of absolute
value less than $3r$, hence is the identity.
Thus $u_k=u_1^k$. Comparing positions and
dividing by $k$ gives $x(u_1)=\log p$, where
$x$ also denotes the first coordinate on the
image group. The projected subgroup is nonzero.
Its least positive element $\ell$ exists by
separation and generates it by division with
remainder. This gives the generator $(\ell,h)$
and $\log p=k\ell$ for a positive integer $k$.

\proofstep{Conjugacy}
Write $U=R(z_p)$ and $V=h^k$. We have
$\|U^j-V^j\|<r$ for every $j\ge1$.
The averages $B_N=N^{-1}\sum_{j=0}^{N-1} U^j V^{-j}$
stay within distance $r$ of the identity.
A convergent subsequence has invertible limit
$B$, and $UB=BV$ by telescoping. Since the two
matrices are unitary, $B^*B$ commutes with $V$.
Hence $B(B^*B)^{-1/2}$ is a unitary intertwiner.
\end{proof}

This proof needs no commutativity of $K$ and
makes no assertion of conjugacy inside $K$.
For a finite list of representations take their
block diagonal sum for $R$. The averages in the
last paragraph are block diagonal, so conjugacy
holds in each block separately. The kernel of
$P$ in $H_v$ may be nontrivial. It is enough
that its elements act trivially in the tests.

\subsection{A rank criterion for the orbital lower bound}
\label{c21:rankcrit}

\sectionopening{In this subsection, we give rank
and volume hypotheses implying the orbital lower
bound \eqref{eq:latorbitmass}
(Lemma~\ref{lem:latorbitpiece} and
Proposition~\ref{prop:latorbit}). The hypotheses
concern two subspaces at a time, with errors
tending to zero for fixed functions, and do not
include the bound itself.
Subsection~\ref{sec:latorbittower} verifies them.}

Consider a closed subgroup $H$ of $Z$ with
$x(H)=\ell\Z$, $\ell>0$. For $t=j\ell$,
$j\ge1$, choose $\theta\in H$ with $x(\theta)=t$.
Set $N=e^t$ and
\[
   \mathcal C_y(H)=\{gug^{-1}:g\in Z,\ u\in H,\ x(u)=y\}.
\]
These sets are compact since the conjugators
can be taken in $K$ and each indicated slice
of $H$ is compact. We give sufficient rank and
volume hypotheses for
\begin{equation}\label{eq:latorbitmass}
       \kappa(\mathcal C_t(H))
             \ \ge\ \ell\big(1-(C+1)e^{-t}\big),
\end{equation}
where $C\ge0$ is independent of the orbit and
the multiple.

Assume the energy hypotheses preceding
\eqref{eq:latperiod}, omitting both \eqref{eq:latauto}
and \eqref{eq:latperiod}. For a compactly supported function
$\alpha\ge0$ put $m(\alpha)=\int_Z\alpha\,dz$.
In this subsection use the original, unweighted
function convention. Thus in the notation of
Section~\ref{sec:latenergy} our continuous
functions are $\mathcal B=\{e^{-x/2}A:A\in\mathcal P_c\}$.
For functions $\alpha,B$ of separated projected
supports write
\begin{equation}\label{eq:latorbitI}
       I(\alpha,B)=\int_Z\int_Z e^{x(s)}
                   \alpha(s)B(sz)\,ds\,d\kappa(z).
\end{equation}
If $\alpha$ has positive mass and its support
shrinks to the identity, then
$I(\alpha,B)/m(\alpha)\to\int B\,d\kappa$ for
each $B$ with projected support away from zero.
This follows by uniform continuity on a common
compact set away from zero.

We specify the hypotheses. Write $\mathfrak b(a,b)$
for a nonnegative local dimension depending on
two nonnegative real depths, and suppose
\begin{equation}\label{eq:latsmallbox}
     \mathfrak b(a,b)=0\qquad
              (a<1,\quad Cb<(1-a)^2).
\end{equation}
Write $w=1-(C+1)/N$. For $a,b\ge0$ we have
\begin{equation}\label{eq:latboxweight}
             a+Nb\le w\quad\Longrightarrow\quad
                              \mathfrak b(a,b)=0.
\end{equation}
Indeed $1-a\ge Nb+(C+1)/N$ implies $1-a>0$
and $(1-a)^2>Cb$.

Fix a central $B\in\mathcal B$ of projected
support away from zero and greater than one
on $\mathcal C_{-t}(H)$. Let $0<c<q<w$,
$m$ a positive integer with $c(1+1/m)<q$,
and $u=c/(Nm)$. Consider any finite family
of pairs $\phi_i,\phi'_i\in\mathcal B$ with
$0\le\phi_i\le\phi'_i\le1$,
$\phi_i<\phi'_i$ on $\operatorname{supp}\phi_i$,
and $\operatorname{supp}\phi'_i\subset\{0<x<\ell\}$.
Require the latter supports to be disjoint modulo
right multiplication by $H$. For $s,s'$ in
the same such support suppose
\begin{equation}\label{eq:latorbittests}
    B(s\theta^{-1}(s')^{-1})\ge1,\qquad
    q e^{x(s')}\le w e^{x(s)}.
\end{equation}
Write $b_i=(c/N)m(\phi_i)$.

The following are the additional rank hypotheses
for each fixed choice of these data. In each
identity neighbourhood there is an $\alpha\in\mathcal B$
supported there, with positive mass, for which one can choose
a width $h\ge m(\alpha)$ and models at unbounded
widths $W$. All limits or errors in $W$ refer
to a common sequence with $\alpha,h$ and the
whole finite family fixed. Put $\eta=m(\alpha)/h$.
In each model use a bounded modular lattice
with nondecreasing rank $r$ from zero to one,
normalized by $r(0)=0$, $r(1)=1$ and satisfying
\[
           r(U+V)+r(U\cap V)=r(U)+r(V).
\]
Here $+$ and $\cap$ are join and meet. Subspaces
with rank equal to dimension divided by ambient
dimension are an example. Write
$d(U)=1-r(U)$, $e(U,V)=r(U+V)-r(V)$.
Assume there are elements $E,D,T_i$ and families
$X_{i,k},Y_{i,k}$, $0\le k\le m$, such that
\begin{enumerate}
\item The limiting intersection is given by
\begin{equation}\label{eq:lathlimit}
         r(E)=1-\eta+o(1),\qquad
         Wd(E+D)\longrightarrow I(\alpha,B)/h.
\end{equation}
\item For each $i$, $X_{i,k}$ decreases with $k$
from $1$, and $Y_{i,k}$ increases to $1$.
For $0\le k<m$ suppose the following implication
holds. If for every $s,s'$ in
$\operatorname{supp}\phi'_i$ and
$\sigma=s\theta^{-1}(s')^{-1}$ we have $B(\sigma)\ge1$
and
\[
       \mathfrak b\big(e^{-x(\sigma)}(k+1)u,(m-k)u\big)=0 ,
\]
then $D\le X_{i,k+1}+Y_{i,k}$.
\item With $X_i=X_{i,m}$ we have
\begin{equation}\label{eq:lattowerpieces}
 \begin{aligned}
       E+X_i&\le T_i,\qquad Wd(X_i)=b_i,\\
       r(T_i)&\le r(E)+r(X_i)-(1-b_i/W)r(E)+o(1/W),\\
       W e(X_{i,k}\cap Y_{i,k},T_i)&=o(1)\qquad(0\le k\le m).
 \end{aligned}
\end{equation}
\item In some ordering of the pieces, for $i>1$
there is $P_i\le\bigcap_{a<i}X_a$ satisfying
\begin{equation}\label{eq:latpairpieces}
                          Wd(P_i+X_i)=o(1).
\end{equation}
\end{enumerate}

For example the rank bound on $T_i$ follows if
it is the specialization, preserving rank, of
a sum of two objects of ranks $r(E),r(X_i)$
whose intersection before specialization has
rank at least $(1-b_i/W)r(E)-o(1/W)$.
Only containment of the sum of the specializations
is required. For example, suppose there is a
function $h^0(A,y)=(1-\eta)y-h_A+o(1)$ for a
fixed $A$ as $y\to\infty$, with constant $h_A$.
The rank formulas
\[
        r(E)=\frac{h^0(A,W)}{W},\qquad
   r(\text{intersection before specialization})
                       =\frac{h^0(A,W-b_i)}{W}
\]
give exactly this lower bound because $b_i$ is
fixed. An error of order $1/W$ in $r(E)$ is
allowed, but the error in the difference of
the two ranks must be $o(1/W)$. The last bound in
\eqref{eq:lattowerpieces} measures a different
intersection. In \eqref{eq:latpairpieces} one
can take the kernel for the sum of the preceding
functions when kernels decrease with the functions.
Bounds $Wd(X_a+X_i)=o(1)$ for pairs of
individual pieces would not suffice. For example three distinct
lines in dimension two have pairwise sums equal
to the whole space but their three codimensions
sum to three.

\begin{lemma}\label{lem:latorbitpiece}
These hypotheses imply
\[
              I(\alpha,B)\ge m(\alpha)\sum_i b_i .
\]
\end{lemma}
\begin{proof}
\proofstep{The staircase}
For $\sigma$ as in the second hypothesis,
\eqref{eq:latorbittests} gives
$e^{-x(\sigma)}\le Nw/q$. Thus
\[
 e^{-x(\sigma)}(k+1)u+N(m-k)u
       \le N(w/q)(m+1)u
       = (w/q)c(1+1/m)<w .
\]
By \eqref{eq:latboxweight} the required vanishing
holds. For a fixed $i$ suppress that index.
The inclusions $D\le X_{k+1}+Y_k$ imply
\begin{equation}\label{eq:latstair}
             D\le\sum_{k=0}^m (X_k\cap Y_k).
\end{equation}
Indeed inductively $D\le X_k+S_k$ with
$S_k=\sum_{l<k}(X_l\cap Y_l)$. The base case is
$X_0=1$. Intersect $X_k+S_k$ with $X_{k+1}+Y_k$.
Since $S_k\le Y_k$ and $X_{k+1}\le X_k$, the
modular identity twice gives the intersection
as $S_k+X_{k+1}+(X_k\cap Y_k)$.
Finish with $Y_m=1$.

\proofstep{One piece}
By the rank identity, $e(U,V)=r(U)-r(U\cap V)$
decreases with $V$, so $e(\sum U_k,V)\le\sum e(U_k,V)$
by telescoping. It follows from \eqref{eq:latstair}
and \eqref{eq:lattowerpieces} that $We(D,T_i)=o(1)$.
The rank bound there gives $Wd(T_i)\ge\eta b_i-o(1)$.
Consequently
\[
                 Wd(E+D+X_i)\ge\eta b_i-o(1).
\]

\proofstep{Summation over the pieces}
To sum these inequalities, apply modularity
successively to the intersections of the $X_i$.
The sum of the codimensions minus the codimension
of their intersection equals
$\sum_{i>1}d(X_i+\bigcap_{a<i}X_a)$, at most
$\sum_{i>1}d(X_i+P_i)=o(1/W)$.
For an arbitrary element $G$ we also have
\[
   \sum_i d(G+X_i)
      \le d(G)+\sum_i d(X_i)-d\left(\bigcap_i X_i\right).
\]
Indeed $d(G+X_i)=d(X_i)-e(G,X_i)$, and
$e(G,\bigcap_i X_i)\le\sum_i e(G,X_i)$.
For the latter apply the preceding join inequality
in the dual lattice with rank $1-r$ and use
$e(G,X_i)=r(G)-r(G\cap X_i)$, or simply bound
the successive rank losses in intersecting $G$
by the losses for $G$ itself. Finally
$d(G+\bigcap_i X_i)\le d(G)$.
Take $G=E+D$, multiply by $W$ and use
\eqref{eq:lathlimit} to get the assertion.
\end{proof}

\begin{proposition}\label{prop:latorbit}
Under \eqref{eq:latsmallbox} and the stated
rank hypotheses, \eqref{eq:latorbitmass} holds.
\end{proposition}
\begin{proof}
\proofstep{The quotient of the slab}
It suffices to consider $w>0$. Fix $B,c,q,m$
as above. On $\{0\le x\le\ell\}$ consider the
quotient by right multiplication by
$I=H\cap(\{0\}\times K)$. This is a compact
metrizable space. For example first replace a
compatible metric on $K$ by the maximum over
all simultaneous left and right translates.
Compactness gives the same topology, and
taking the minimum distance to a right coset
then gives a quotient metric.

\proofstep{A partition}
Cover the quotient by finitely many open sets
so small that the inverse images satisfy
\eqref{eq:latorbittests}. Indeed on each single
coset, if $s=g v,\ s'=g v'$ with $v,v'\in I$,
then $s\theta^{-1}(s')^{-1}\in\mathcal C_{-t}(H)$
and the positions are equal. Both desired
inequalities are strict there. Compactness and
continuity give a neighbourhood on which they
hold for all pairs. Use a measurable partition
subordinate to the cover and shrink its members
to disjoint compact subsets inside $0<x<\ell$
losing arbitrarily little volume. Here the
measure on the quotient is the image of Haar
measure restricted to the slab, of mass $\ell$,
and the two endpoints have measure zero.
Take disjoint open neighbourhoods of these
compact sets still inside the chosen cover
sets and the open slab. Their inverse images
$U_i$ are disjoint modulo $H$, since two points
in the open slab differing by an element of $H$
have equal positions.

\proofstep{The test functions}
The functions required in \eqref{eq:latorbittests}
can be chosen with supports inside these $U_i$
and $\sum_i m(\phi_i)$ arbitrarily close to $\ell$.
In detail, the cone $\mathcal B$ contains
nonnegative continuous cutoffs bounded by one
and equal to one on any prescribed compact subset
of a relatively compact open set with support
inside that open set. Take a continuous cutoff
equal to one on a neighbourhood of the compact
set, multiply by $e^{x/2}$, convolve with a small
nonnegative identity bump $C_0\in\mathcal P_c$
and multiply by $e^{-x/2}$. This is allowed by
\eqref{eq:latsmooth}. Normalize $C_0$ so that
$\int C_0 e^{-x/2}=1$. The result is the original
cutoff convolved with a positive kernel of
integral one. Taking sufficiently small support
preserves the required plateau and support.
Use a factor slightly less than one for $\phi_i$
and a second such cutoff equal to one on its
support for $\phi'_i$.

\proofstep{The negative slice}
For each fixed family apply
Lemma~\ref{lem:latorbitpiece}, divide by the
positive mass of $\alpha$ and shrink its support.
The limiting formula after \eqref{eq:latorbitI}
gives
\[
           \int B\,d\kappa\ \ge\
                (c/N)\sum_i m(\phi_i) .
\]
Approximating the whole slab and then letting
$c\uparrow w$ gives a lower bound $\ell w/N$.

A compact conjugation-invariant set away from
$x=0$ admits central cutoffs in $\mathcal B$
of this kind in arbitrarily small neighbourhoods,
by first shrinking to an invariant neighbourhood
and then averaging the cutoff over conjugates.
For the latter one can use a central $C_0$ in
the convolution construction and start with a
central continuous cutoff. Apply this with
$\mathcal C_{-t}(H)$, multiplying the cutoffs by
constants tending to one from above. Local
finiteness gives
$\kappa(\mathcal C_{-t}(H))\ge\ell w/N$.

\proofstep{Transport by inversion}
We show $\kappa(\mathcal C_t(H))=N\kappa(\mathcal C_{-t}(H))$. This
follows already from \eqref{eq:latenergycross}
on central functions. For every real continuous
compactly supported central test $f$ with
projected support away from zero, take a central
identity bump $A\in\mathcal P_c$ of integral one.
Apply the symmetry of $W(A^**B)$ in $A,B$ to
$B=A*f$, separating the positive and negative
parts of $f$ by \eqref{eq:latsmooth}. For small
supports they satisfy the required separation
from $A$. Let the supports of $A$ shrink. By
uniform convergence of $A^**A*f$ to $f$, $W$
agrees with its inverse on these tests. The
Haar term is already invariant under inversion.
Hence the measure $e^{-x/2}\kappa$ is invariant
on central tests. Apply this to shrinking
neighbourhoods of the two inverse sets
$\mathcal C_{\pm t}(H)$ to obtain
\[
      e^{-t/2}\kappa(\mathcal C_t(H))
           =e^{t/2}\kappa(\mathcal C_{-t}(H)).
\]
This proves the proposition.
\end{proof}

The scalar conclusion requires only central tests
$B$ depending on $x$ alone. With these tests one
can omit the subdivision in $K$ and take disjoint
intervals in $(0,\ell)$ times all of $K$. This
gives the same lower bound for the entire slice
instead of a conjugacy-invariant subset.

\subsection{Separation after specialization at a fixed point}
\label{sec:latorbitgeo}

\sectionopening{In this subsection, we derive the
rank hypotheses of Proposition~\ref{prop:latorbit}
from the geometry of the indices and a
specialization $\xi$, with the stabilizer $H_\xi$
of \eqref{eq:latfibrestab} defined by the kernels
themselves. The separation
(Theorem~\ref{thm:latfibresep}) uses only the local
comparisons \eqref{eq:latfirstbox} and
\eqref{eq:latsecondbox}. It rests on a uniform
estimate for sections meeting a cut in the
specialized lattice (Lemmas~\ref{c21:lem-fibrelower}
and~\ref{c21:lem-fibreloss}), proved by a decreasing
rearrangement of independent copies of a single
object, since a generic equality of ranks may fail
at the specified point.
Subsection~\ref{sec:latorbittower} applies the
result.}

Use the integer-index hypotheses of
Theorem~\ref{thm:latmoving}. Write $d$ for
degree again, and write $c_W(N)=W(1-rN)$
for scaled corank. Let $\mathcal F$ be the
continuous functions of finite energy. Assume
that a specialization $\xi$ is given with
the following properties.
\begin{enumerate}
\item It takes the indicated finite expressions
in kernels, translates and constant objects
to a strictly ranked modular lattice with
bottom and top of ranks zero and one. It is
order and rank preserving. On constants it
preserves joins and meets.
\item The images of two objects on disjoint
indices have intersection rank equal to the
product of the two ranks. We use this also
for finite lattice expressions formed
\emph{after} specialization, using disjoint
sets of original indices for the two expressions.
\item We may permute indices of equal width,
keeping all other indices fixed. These
permutations preserve rank, degree, the
kernels, the section rules and the rank action,
with the indices permuted accordingly.
They induce rank-preserving lattice
automorphisms after specialization, acting
equivariantly on the images. We need only
finite permutations and arbitrarily many
fresh copies of any fixed finite set of indices.
\end{enumerate}
The first two requirements imply
\begin{equation}\label{eq:latfibrecontract}
 \begin{aligned}
    e(\xi U,\xi V)&\le e(U,V),\\
    \xi(U\cap V)&=\xi U\cap\xi V,\qquad
    \xi(U+V)=\xi U+\xi V\qquad
       \text{on disjoint indices}.
 \end{aligned}
\end{equation}
Indeed $\xi U+\xi V\le\xi(U+V)$ and
$\xi(U\cap V)\le \xi U\cap\xi V$, and on
disjoint indices the ranks agree in each
inclusion. The excess inequality is valid
for every pair in the domain. In particular
we do not assume equality in the latter two
formulas for a constant and a kernel on
overlapping indices.

Define
\begin{equation}\label{eq:latfibrestab}
 H_\xi=\{z\in Z:\xi R_z K_i(a)=\xi K_i(a)
        \text{ for all integer indices }i,\ a\in\mathcal F\}.
\end{equation}
For each $a$ translation is continuous in
$L^1$. The rank formula for the intersection
of two kernels shows
\[
  w_i\, e(K_i(a),K_i(b))\le\int_Z(b-a)_+ .
\]
Thus the maps defining $H_\xi$ are continuous
in the distance $e(U,V)+e(V,U)$ after
specialization as well. This distance is a
metric since rank increases strictly, and
$e(U,V)\le e(U,L)+e(L,V)$ follows by
intersecting $U$ first with $L$ and then
with $V$. By the right action law and stability
of $\mathcal F$ under translations, $H_\xi$
is a closed subgroup. In particular
\begin{equation}\label{eq:latfibreagree}
  \xi R_s K_i(a)=\xi R_{s'}K_i(a)\quad
  \text{for all such }i,a
      \quad\Longleftrightarrow\quad s^{-1}s'\in H_\xi .
\end{equation}
Indeed insert the translated tests
$R_{s^{-1}}K_i(a)$ on the left to see the
forward implication. We will use exactly
this equivalence, even if further tests would
give a smaller stabilizer.

\paragraph{Decreasing rearrangement of independent copies.}
Let $F$ be a fresh index of positive integer
width $W$. Call $N$ a cut at $F$ if it lies
in the lattice generated by $\xi K_F(a)$,
$a\in\mathcal F$. Such a cut is fixed by
permutations that fix $F$.
Let $U$ be a fixed finite lattice expression
in finite-degree kernels and constants on
finitely many other indices. We use the rules
for sections and \eqref{eq:latcornerd} on
such expressions, including disjoint copies
of finite blocks of indices. Put
$G=\xi\Gamma_F U$, $b=rU$ and $h=-d(U)$.

\begin{lemma}\label{c21:lem-fibrelower}
For every fixed $M<\infty$, uniformly in cuts $N$
at $F$, as $W\to\infty$,
\begin{equation}\label{eq:latfibrelower}
   W e(G,N)\ge b c_W(N)-o(1)
                  \qquad(c_W(N)\le M).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Decreasing rearrangement}
All the copies below may be taken off $F$.
For a fixed number of copies they can be
chosen independently of the growing width.

Form thresholds $S_{m,j}$ from independent
copies $U_1,\ldots,U_m$ of $U$ by setting
$S_{m,0}=\mathbf1$, $S_{m,j}=0$ for $j>m$,
and, for $1\le j\le m$,
\[
       S_{m,j}=B+(A\cap U_m),\qquad
       A=S_{m-1,j-1},\qquad B=S_{m-1,j}.
\]
They decrease in $j$: $(S_{m,j})_j$ arises from
$(S_{m-1,j})_j$ by inserting $U_m$, each pair
being replaced successively by its join and meet,
and the meet carried into position $j$ is
$A\cap U_m$. The same construction works in the
specialized lattice and preserves the sum of
ranks. If
$D_m$ has the binomial distribution with $m$
trials of probability $b$, then
\begin{equation}\label{eq:latfibresort}
  rS_{m,j}=\Pr(D_m\ge j),\qquad
  -d(S_{m,j})=m h\,\Pr(D_{m-1}=j-1)
                      \qquad(1\le j\le m).
\end{equation}
For rank this follows by the recursion
$(1-b)rB+b rA$. By \eqref{eq:latcornerd}
with second interval $\mathbf1/U_m$, the
heights satisfy the same recursion with
additional term $(rA-rB)h$. Since
$rA-rB=\Pr(D_{m-1}=j-1)$, conditioning on
the last trial proves the second formula
by induction, starting with $m=1$.

\proofstep{A rough bound}
For each fixed $W$ and every cut $N$ one has
\begin{equation}\label{eq:latfibrerough}
          W e(G,N)\ge b c_W(N)-h.
\end{equation}
Indeed rearrange the objects
$(\xi\Gamma_F U_i)\cap N$ in the same way. The
$j$-th term is contained in $(\xi\Gamma_F S_{m,j})\cap N$.
This follows inductively by monotonicity of
both operations and of $\xi\Gamma_F$, since
the join of images is contained in the image
of the join, and sections preserve meets with
constant images specialized as above. By
equivariance all the objects rearranged have rank
$r(G\cap N)$.
Also $r(\xi\Gamma_F S)\le rS$ since $d\le0$.
Consequently
\[
  m r(G\cap N)
       \le\sum_{j=1}^m\min\{rN,\Pr(D_m\ge j)\}
       \le mb\,rN+O(\sqrt m).
\]
For the last inequality replace the tail
probabilities by $\mathbf 1_{j\le\lfloor mb\rfloor}$.
The sum of the absolute errors is
$\mathbb E|D_m-\lfloor mb\rfloor|$, bounded
by $1+\sqrt{mb(1-b)}$ by the variance formula
for a sum of independent indicators. Let
$m\to\infty$ at fixed $W$ to get
$r(G\cap N)\le b rN$. Now $WrG=h_W(U)\ge Wb-h$
gives \eqref{eq:latfibrerough}.

\proofstep{Removal of the height error}
Rearrange the $\xi\Gamma_F U_i$ themselves into a
decreasing sequence $G_j'$. Again $G_j'\le\xi\Gamma_F S_{m,j}$.
For each \emph{fixed} $m$ we have
\begin{align*}
 W\sum_j\big(r(\xi\Gamma_F S_{m,j})-rG_j'\big)
         &=\sum_{j=1}^m h_W(S_{m,j})-m h_W(U)
                         =o(1)\qquad (W\to\infty).
\end{align*}
Indeed the total ranks and degrees on the right
agree by \eqref{eq:latfibresort}, so the
expansion in Lemma~\ref{lem:latmonotone}
gives the assertion. Each rank loss is
nonnegative, so each excess relative to $N$
changes by $o(1/W)$ uniformly in $N$.
Submodularity of excess in the first variable
implies that the rearrangement
does not increase the total excess. Apply
\eqref{eq:latfibrerough} also to the fixed
object $S_{m,j}$, using copies of its entire
block. We find
\begin{align*}
 m W e(G,N)
   &\ge j W e(G_j',N)\\
   &\ge j\big(rS_{m,j}\,c_W(N)+d(S_{m,j})-o(1)\big).
\end{align*}
There is nothing to show if $b=0$.
Fix $0<\delta<b$ and take $j=\lceil m(b-\delta)\rceil$.
As $m$ grows the rank in \eqref{eq:latfibresort}
tends to one and the height to zero. For an
elementary bound, choose $v>0$ small enough
that $e^{v(b-\delta/2)}(1-b+be^{-v})<1$,
using the derivative at zero. Applying
Markov's inequality to $e^{-vD_n}$ bounds
$\Pr(D_n\le n(b-\delta/2))$ by the $n$-th
power of this number, for $n=m$ or $m-1$.
This absorbs the factor $m$ in the height.
Choose $\delta$ small, then $m$ large and
fixed, then $W$ large. Since $c_W(N)\le M$,
this proves \eqref{eq:latfibrelower} with an
error independent of $N$.
\end{proof}

\paragraph{The loss through specialization.}
For a fixed test $U$ off $F$ as above let
\[
       \Delta(N)= W e(G,N)-b c_W(N).
\]

\begin{lemma}\label{c21:lem-fibreloss}
If $N$ is a fixed finite lattice expression in
cuts $\xi K_F(f)$, $f\in\mathcal F$, then
$\Delta(N)=o(1)$ as $W\to\infty$. For
$N=\xi K_F(f)$, moreover, \eqref{eq:latfibreloss}
holds.
\end{lemma}
\begin{proof}
\proofstep{A single kernel}
Let $N=\xi K_F(f)$ with $f\in\mathcal F$ fixed.
Then
\begin{align}
  W e(G,N)
    &\le W e(\Gamma_F U,K_F(f))
      =h_W(U)-h_{W-\mu_f}(U)\le b\mu_f .
                                        \label{eq:latfibreprefix}
\end{align}
Here we used the mixed rank formula
\eqref{eq:lattruncrank} at full width,
and the slope bound $b$ for the supremum
defining $h$. For large $W$, $c_W(N)=\mu_f$,
so \eqref{eq:latfibrelower} gives the other
direction. In particular
\begin{equation}\label{eq:latfibreloss}
    W\big(r(G\cap N)-r(\xi(\Gamma_F U\cap K_F(f)))\big)
                       =o(1).
\end{equation}
The two objects compared here are nested and the left
side is the difference in the first inequality
of \eqref{eq:latfibreprefix}.

\proofstep{Lattice expressions}
Let $N$ be a fixed finite lattice expression in
such cuts. Its scaled corank is at most the sum of
$\mu_f$ over the occurrences of the kernels
$\xi K_F(f)$ in $N$. The
function $\Delta$ is submodular, since
$r(G\cap N)$ is supermodular in $N$. Thus
if the assertion holds for $P,Q$, then
$\Delta(P+Q)+\Delta(P\cap Q)\le o(1)$ and
each of the two terms is bounded below by
$-o(1)$. This proves the assertion by induction.
\end{proof}

The following theorem gives the simultaneous rank
estimate needed in \eqref{eq:latpairpieces}.

\begin{theorem}\label{thm:latfibresep}
Under the hypotheses of
Subsection~\ref{sec:latorbitgeo}, let $f,g\in\mathcal F$
have supports $S,T$ such that
$s^{-1}t\notin H_\xi$ for all $(s,t)\in S\times T$.
Then
\begin{equation}\label{eq:latfibresep}
       c_W\big(\xi K_F(f)+\xi K_F(g)\big)\longrightarrow 0
                                    \qquad(W\to\infty).
\end{equation}
\end{theorem}
\begin{proof}
\proofstep{A uniform gap}
An empty support is immediate. Otherwise,
by \eqref{eq:latfibreagree} and compactness
there are finitely many tests $U_l=K_{H_l}(p_l)$,
$p_l\in\mathcal F$, and a $\delta>0$ with
\begin{equation}\label{eq:latfibregap}
    \sum_l e(\xi R_s U_l,\xi R_t U_l)\ge\delta
                      \qquad(s\in S,\ t\in T).
\end{equation}
Indeed a distinction gives strictly positive
directed excess since the images have the
same rank. Each such excess is continuous by
the metric bound above. We can take $W$ large
enough that $F$ is off the supports of all the
tests.

\proofstep{Chains of cuts}
Choose $\eta>0$. We construct a chain
$0=f_0\le f_1\le\cdots\le f_n=f$ in $\mathcal F$
and points $s_i\in S$ for $0\le i<n$, all
independent of $W$, such that writing
\[
    C_i=\xi K_F(f_i),\quad G_l=\xi\Gamma_F U_l,\quad
                 X_{li}=\xi R_{s_i}U_l
\]
gives, for each $l$,
\begin{equation}\label{eq:latfibrelayer}
  \sum_{i<n} W e(G_l\cap C_i,C_{i+1}+X_{li})
                                 \le\eta\mu_f+o(1).
\end{equation}
By Lemma~\ref{lem:latvolbelow} choose
$\rho_l\prec p_l$ with
$\mu_{p_l}-\mu_{\rho_l}<\eta w_{H_l}$.
Here $\prec$ means strict inequality on the
support of the smaller function. Use the thin
comparison \eqref{eq:latthinbox} with
reference $p_l^\dagger$, with one scale
sufficiently small for all the tests.
Take a continuous finite-energy bump
$\beta$ positive at the identity and small
there at this scale. Finitely many translates
$T_{s_i}\beta$ with $s_i\in S$ suffice to
dominate $f$ by their sum. Indeed cover $S$
by the positive loci and repeat this finite
cover sufficiently often, using the positive
minimum of the sum on $S$. Put
\[
       f_i=\min\left(f,\sum_{a<i}T_{s_a}\beta\right).
\]
These are in $\mathcal F$ by its closure
under translation, sum and minimum. Each
$f_{i+1}-f_i$ is small near $s_i$ at the
chosen scale.

\proofstep{The layer estimate}
By adjunction and \eqref{eq:latsecondbox}
with background $f_i$ we have
\[
   \Gamma_F U_l\cap K_F(f_i)
         \le K_F(f_{i+1})+R_{s_i} K_{H_l}(\rho_l).
\]
Apply $\xi$, using preservation of sums
on disjoint indices. By \eqref{eq:latfibreloss}
we may enlarge the specialized left side to
$G_l\cap C_i$ with loss $o(1)$ in scaled rank.
Inside $C_i$, replacing the last summand on the
right by $X_{li}$ changes the scaled rank by at
most
\[
     W(rC_i-rC_{i+1})\,
        \big(rK_{H_l}(\rho_l)-rU_l\big)
       \le (\mu_{f_{i+1}}-\mu_{f_i})\eta .
\] Indeed for an
independent object $X$ the rank of
$C_i\cap(C_{i+1}+X)$ is
$rC_{i+1}+(rC_i-rC_{i+1})rX$ by modularity.
This proves \eqref{eq:latfibrelayer}. Make
the corresponding choice for $g$, with
decreasing cuts $D_j$ for $0\le j\le m$,
points $t_j\in T$ and $Y_{lj}=\xi R_{t_j}U_l$
for $j<m$.

\proofstep{A single cell}
Fix $l$, put $G=G_l$, $b=rU_l$,
$X_i=X_{li}$, $Y_j=Y_{lj}$ and $M_A=G\cap A$.
For a pair of indices $i<n$, $j<m$, set
\[
 \begin{aligned}
     A&=C_i\cap D_j,& P&=C_{i+1}\cap D_j,\\
     Q&=C_i\cap D_{j+1},& L&=P+Q,\qquad o=rA-rL .
 \end{aligned}
\]
The formula for $\Delta$ gives
\[
     W(rM_A-rM_L)= bWo-\Delta(A)+\Delta(L).
\]
Intersect $M_A$ with $L+X_i$ and $L+Y_j$.
The result has rank above $M_L$ at most
$o\,r(X_i\cap Y_j)$. Indeed by independence
\[
     (L+X_i)\cap(L+Y_j)=L+(X_i\cap Y_j)
\]
as seen by computing ranks. Intersecting
the right side with $A$ gives rank $rL+
o\,r(X_i\cap Y_j)$, and the intersection of
$M_A$ with $L$ is exactly $M_L$. Thus
\begin{align}
    W o\, e(X_i,Y_j)
         &\le W e(M_A,L+X_i)+W e(M_A,L+Y_j)
                 +\Delta(A)-\Delta(L).       \label{eq:latfibrecell}
\end{align}
The two $\Delta$ terms tend to zero since
$A,L$ are fixed lattice expressions in the
two chains of specialized kernels.

\proofstep{Summation of the errors}
The first two errors in \eqref{eq:latfibrecell}
sum without a factor depending on the number of
layers. For fixed $i$ put $Z_i=C_{i+1}+X_i$. Then
\[
       L+X_i=(Z_i+Q)\cap(D_j+X_i).
\]
Indeed $Q\le D_j$, and
$Z_i\cap(D_j+X_i)=P+X_i$ by the disjoint-index
rank identity. Since $M_A\le D_j$, we get
\begin{align*}
 e(M_A,L+X_i)&=e(M_A,Z_i+Q)\\
             &\le e(M_A,Z_i)-e(M_Q,Z_i).
\end{align*}
For the inequality use
$M_Q\le M_A\cap(Z_i+Q)$. The difference of the
first excess on the right and the excess on
the left is $e(M_A\cap(Z_i+Q),Z_i)$, hence is
at least $e(M_Q,Z_i)$.
Summing in $j$ telescopes, leaving at most
$e(G\cap C_i,C_{i+1}+X_i)$. Interchanging
the chains gives the corresponding bound
for the second error summed in $i$.

\proofstep{Conclusion}
The quantity $o=rA-rP-rQ+r(P\cap Q)$ telescopes
in both indices. Since $C_0=D_0=\mathbf1$,
its total is $1-r(C_n+D_m)$. Sum
\eqref{eq:latfibrecell} over the finitely
many tests and all the cells. By
\eqref{eq:latfibregap} and \eqref{eq:latfibrelayer}
we obtain
\[
   \delta\, c_W(C_n+D_m)
      \le \#\{l\}\,\eta(\mu_f+\mu_g)+o(1).
\]
The left side does not depend on the
subdivisions. Let $W\to\infty$ first and
then $\eta\downarrow0$. This proves
\eqref{eq:latfibresep}.
\end{proof}

\subsection{Obtaining the orbital bound from sections}
\label{sec:latorbittower}

\sectionopening{In this subsection, we prove
Theorem~\ref{thm:latorbitgeo}: under the
quantitative local rule \eqref{eq:latquadrule}, the
rank hypotheses of Subsection~\ref{c21:rankcrit}
hold for $H=H_\xi$, with
Theorem~\ref{thm:latfibresep} giving
\eqref{eq:latpairpieces}, and
Proposition~\ref{prop:latorbit} gives the orbital
lower bound for the measure of
Proposition~\ref{prop:latcrossmeasure}.}

We use the following extra hypothesis at zero
background, which keeps the rate in the local
comparison explicit. In
\eqref{eq:latfirstbox} with $p=0$ permit
the two positive depths in the condition of
\eqref{eq:latlocalbox} to be bounded, in
either order, by
\begin{equation}\label{eq:latquadrule}
      \lambda f(\sigma),\qquad
             C^{-1}(1-\lambda)^2 f(\sigma)
                          \qquad(0<\lambda<1)
\end{equation}
for some fixed $C>0$. The same $\lambda$
must work for all pairs of points in one
application. A smaller constant in the
second bound can be accommodated by
increasing $C$. The qualitative existence
of some $\eta>0$ at each $\lambda$ would
not control the decay rate at large $t$.

\begin{theorem}\label{thm:latorbitgeo}
Use the index and specialization hypotheses
of Subsection~\ref{sec:latorbitgeo} and
\eqref{eq:latquadrule}. Take the measure of
Proposition~\ref{prop:latcrossmeasure}.
If $x(H_\xi)=\ell\Z$ with $\ell>0$, then for
$H=H_\xi$ and all $j\ge1$,
\[
  \kappa(\mathcal C_{j\ell}(H))
           \ge\ell\big(1-(C+1)e^{-j\ell}\big).
\]
This deduction uses no estimate for the
energy of an autocorrelation.
\end{theorem}
\begin{proof}
\proofstep{Setup}
Use the functions and data of
\eqref{eq:latorbittests}, suppressing any
empty pieces. We are in the case
$w=1-(C+1)/N>0$ of that argument.
Here $\mathcal B=\mathcal F$, $m=\mu$ as
a mass functional, and the positive integer
$m$ in the subdivision will occur only as
an index or a scalar. We may take $\mathfrak b=0$
on the region in \eqref{eq:latsmallbox} and
$\mathfrak b=1$ off it. We verify the
staircase inclusions themselves below.
Fix an index $G$ of integer width $h>\mu_B+1$.
Choose a continuous finite-energy function
$\alpha$ of positive mass less than one
supported sufficiently near $1$ and of
sufficiently small maximum. The precise
smallness requirements below are finite
in number and can be imposed within any
given identity neighbourhood. In particular
its support and that of $B$ have disjoint
projections.

\proofstep{The limiting intersection}
Use a fresh index $F$ of large even integer
width $W$ and set
\[
     L=K_G(\alpha),\quad E_0=\Gamma_F L,\quad
     D_0=\Gamma_F K_G(B),\qquad
     E=\xi E_0,\quad D=\xi D_0 .
\]
Then $rE=h_W(L)/W=1-\mu_\alpha/h+O(1/W)$.
Since $\xi$ preserves sums on constants,
\eqref{eq:latmovebasic} at zero background,
with the original index of width $h$ and
section width $W$, gives
\[
     c_W(E+D)=c_W(E_0+D_0)
             \longrightarrow I_0(\alpha,B)/h
                         =I(\alpha,B)/h.
\]
The last equality uses \eqref{eq:latcrossrep}.
This is \eqref{eq:lathlimit}.

\proofstep{The pieces}
For each $i,k$ put
\[
   a=ku\phi_i,\qquad a'=mu\phi_i,\qquad
                 P=(m-k)u\phi'_i .
\]
Thus $\mu_{a'}=b_i$. Take
\[
   X_{i,k}=\xi K_F(a),\qquad Y_{i,k}=\xi K_G(P),
            \qquad T_i=\xi(E_0+K_F(a')) .
\]
It is important to specialize the indicated
sum before using its rank. We have
$E+X_i\le T_i$ and $c_W(X_i)=b_i$. The full
mixed rank formula gives
\[
  c_W(T_i)= b_i-h_W(L)+h_{W-b_i}(L)
                \ge b_i(1-rL)=b_i\mu_\alpha/h.
\]
This proves the rank bound of
\eqref{eq:lattowerpieces} since $rE-rL=O(1/W)$.

\proofstep{The staircase inclusions}
For $k<m$ apply the strengthened comparison
with ordered indices $G,F$, reference $B$ and
arguments $T_{\theta^{-1}}P,(k+1)u\phi_i$. At
any pair with both depths positive put
$s=\sigma\vartheta\theta$, $s'=\vartheta$.
Both belong to $\operatorname{supp}\phi'_i$,
and $\sigma=s\theta^{-1}(s')^{-1}$. Thus
$B(\sigma)\ge1$ and the two depths are bounded
respectively by
\[
     (m-k)u,\qquad
         e^{-x(\sigma)}(k+1)u
              \le \lambda_k:= N(w/q)(k+1)u.
\]
Since $\lambda_k+N(m-k)u<w$, we have
$0<\lambda_k<1$ and
$C(m-k)u<(1-\lambda_k)^2$ by
\eqref{eq:latboxweight} and its proof.
Consequently
\[
       D_0\le K_G(T_{\theta^{-1}}P)+K_F((k+1)u\phi_i).
\]
Specialize, preserving this sum by independence.
Since $\theta\in H_\xi$, the first term after
specialization is $Y_{i,k}$. This proves
$D\le X_{i,k+1}+Y_{i,k}$. The required order
and endpoint properties follow directly from
the kernels.

\proofstep{The last bound in \eqref{eq:lattowerpieces}}
We next show that for these fixed data
\begin{equation}\label{eq:latfibretower}
 W e(X_{i,k}\cap Y_{i,k},T_i)
                    \le h^1_{W/2}(L/0)
                    \quad\text{for all sufficiently large even }W .
\end{equation}
For $k=m$ this is immediate. For $k<m$
the function $(a'-a)^\dagger$ is strictly
below $P^\dagger$ on its support by the
choice of $\phi_i,\phi_i'$. At a third
index $J$ of width $v$ the thin comparison
\eqref{eq:latfirstbox}, \eqref{eq:latthinbox}
at the identity with background $a^\dagger$
therefore gives
\[
   \Gamma_J K_G(P)\cap K_J(a^\dagger)
                \le L+K_J((a')^\dagger)
\]
as soon as $\alpha$ is small enough, with
a common choice for the finite list of
$i,k$. Put $S=K_G(P)\cap K_F(a)$ and
$L'=K_J((a')^\dagger)$. By preservation of
intersections, adjunction and the constant
rule,
\begin{align*}
  \Gamma_J S
   &=\Gamma_J K_G(P)\cap\Gamma_F K_J(a^\dagger)\\
   &=\Gamma_F\big(\Gamma_J K_G(P)\cap K_J(a^\dagger)\big)
                 \le \Gamma_F(L+L').
\end{align*}
Here $\Gamma_J K_G(P)$ is a constant off
$F$. Now apply Lemma~\ref{c21:lem-movetwo} to
$L,L'$ and the $h^1$ version of
\eqref{eq:latfullflag} to their intersection.
Using $\Gamma_F L'=\Gamma_J K_F(a')$, we get
\begin{align*}
 W e(\Gamma_J S,E_0+\Gamma_J K_F(a'))
    &\le h^1_W((L\cap L')/0)\\
    &\le h^1_{W/2}(L/0)+h^1_{W/2}(L'/0).
\end{align*}
Fix $W>2b_i$. By \eqref{eq:latmovegap} at
full width $v>\nu_{a'}$ the last term is
$G_{(a')^\dagger}(v,W/2)/v\le E(a')/v$.
Let $v\to\infty$ through fresh indices.
The left side converges to
$W e(S,E_0+K_F(a'))$ by Lemma~\ref{lem:latlift},
since $E_0$ is constant and $W$ is fixed.
Apply \eqref{eq:latfibrecontract} to this
last excess using the disjoint indices of the
two factors of $S$. This proves
\eqref{eq:latfibretower}. Its right side
tends to zero as $W\to\infty$ by
Lemma~\ref{lem:latmonotone}, since $L$ is
fixed and has finite degree. This gives the
remaining assertion of \eqref{eq:lattowerpieces}.

\proofstep{Separation of the pieces}
Take
\[
          P_i=\xi K_F\left(\sum_{l<i}(c/N)\phi_l\right).
\]
Order gives $P_i\le\bigcap_{l<i} X_l$.
The entire preceding support is separated
from $\operatorname{supp}\phi_i$ modulo
$H_\xi$. Theorem~\ref{thm:latfibresep}
applied to these two functions gives
\eqref{eq:latpairpieces}. We have verified
all the rank hypotheses along the same
widths, with the test family and $\alpha$
fixed. Proposition~\ref{prop:latorbit}
now proves the assertion.
\end{proof}

\section{Congruences at a moving depth and a uniform separating test}\label{sec:latcongruence}

\sectionopening{In this section, we give sufficient arithmetic conditions for the
return hypotheses of Lemma~\ref{lem:latreturn} of
Section~\ref{sec:latperiodic}. Proposition~\ref{prop:latredreturn} propagates
a congruence from a family of generators to fixed tests,
Proposition~\ref{prop:latdivuniform} reduces the choice of a uniform
separating width to the estimate \eqref{eq:latdivlead}, and
Proposition~\ref{prop:latwordwidth} proves that estimate from two blocks of
independent tests. Section~\ref{sec:lattaylorres} treats the generator
congruence \eqref{eq:latredcong}.}

\subsection{Congruence at a moving depth}
\label{sec:latreturnarith}

\sectionopening{In this subsection, we give sufficient arithmetic
conditions for the return hypotheses of Lemma~\ref{lem:latreturn}.
Lemma~\ref{lem:latredprop} propagates the congruence
\eqref{eq:latredcong} from a family of generators to every finite
expression, Lemma~\ref{c22:lem-redclosure} passes to the rank closure,
and Proposition~\ref{prop:latredreturn} reduces the return hypotheses to
the separating condition \eqref{eq:latredsep}. That condition is treated
in Subsections~\ref{sec:latfixedtest} and~\ref{sec:latdivwords}, and the
congruence \eqref{eq:latredcong} in Section~\ref{sec:lattaylorres}. The
argument precedes the construction of any energy or measure.}

We describe the linear operations and the
normalization used here. Allow finite powers
of an object of rank one, with ambient rank
$n$ for $n$ coordinates. Use modular rank,
order, intersection, sum, products on disjoint
lists of coordinates and images and inverse
images by constant linear maps. We require
the usual linear identities, in particular
\[
 \begin{aligned}
 r(LU)&=rU-r(U\cap\ker L),\\
 r(L^{-1}V)&=r(\ker L)+r(V\cap\operatorname{im}L).
 \end{aligned}
\]
Here $L^{-1}$ denotes inverse image, and rank
adds on products. With $e$ as before, put
\[
  d_0(U,V)=e(U,V)+e(V,U)=2r(U+V)-rU-rV .
\]
Images and inverse images contract directed
excess:
\[
  e(LU,LV)\le e(U,V),\qquad e(L^{-1}U,L^{-1}V)\le e(U,V).
\]
For images use $L(U\cap V)\le LU\cap LV$
and subtract ranks. For inverse images the
difference is the rank loss on intersecting
$U\cap\operatorname{im}L$ with $V$. These
arguments apply in every rank space used in
this subsection.

Let $R_z$ act by rank isometries with
$R_y R_z=R_{zy}$, preserving these operations
and commuting with permutations of blocks.
The constant maps used include coordinate
projections, addition, diagonals, differences
and compositions. Permutations preserve ranks
in the original and reduced spaces.
Form a class of finite expressions from
constant objects and translates of prescribed
generators by the operations above and
permutations of blocks. Constants include all ambient
objects and the kernels and images of constant
maps, and are fixed by translation. Write
$H(U)\ge0$ for height, additive on products,
zero on constants and preserved by
permutations of blocks. Only finite heights are used
on finite expressions.

For each large prime $p$ use the probability
law $\Pr_p$ on specializations $\xi_v$. They
preserve rank and order, commute with products
and thus contract $d_0$. For each real $t>0$
assume a reduction $U\mapsto\bar U$ at depth
$t$ above $p$, into a rank space with the
same ambient ranks and constant maps. Require
that it preserve rank, order, products and
constant objects, commute with
permutations of blocks, and satisfy
\[
   L\bar U\le\overline{LU},\qquad
              \overline{L^{-1}U}\le L^{-1}\bar U .
\]
These are one-sided requirements. Kernels
and images of the fixed maps in both rank
spaces are identified via reduction and have
the same ranks. Write
$d_{p,t}(U,V)=d_0(\bar U,\bar V)$, using
the distance on the reduced space.

We use the following local length hypotheses.
For each constant map $L$ and finite expression
$U$ assume a measurable function $a(v,s)$
on the probability space times $s\ge0$, with
values in $[0,r(LU)]$, nondecreasing and
right continuous at zero in $s$. The function
may depend on $p,U,L$ and must work for
all $t>0$. Require
\begin{align}
 a(v,0)&=r(L(\xi_v U)),\qquad
 t\,r(L\bar U)=\mathbb E_p\int_0^t a(v,s)\,ds,
                                             \nonumber\\
 \mathbb E_p\int_0^\infty (r(LU)-a(v,s))\,ds
   &\le H(U)-H(U\cap\ker L)-H(LU).
                                       \label{eq:latredtail}
\end{align}
All functions being integrated are assumed
measurable, with the pointwise conditions
holding almost everywhere. The normalization
can equally be described using a measure $dv$
and a nonnegative weight $J_p(v)$ of integral
one. In this case $d\Pr_p(v)=J_p(v)\,dv$.
For a distribution of orders with distribution
function $A_v(u)$ giving the rank at depth $u$,
one uses $a(v,s)=A_v(sJ_p(v))$ where $J_p(v)>0$.
The change of variable $u=sJ_p(v)$ gives
the integral up to $tJ_p(v)$ against $dv$.
A total defect bound over all places and depths
then gives \eqref{eq:latredtail} by restriction.
Such a bound comparing a length with global
heights is a substantive hypothesis.

Only the following consequences are used.
For every constant map $L$,
\[
   H(LU)\le H(U),\qquad H(L^{-1}U)\le H(U).
\]
For images this follows immediately from
\eqref{eq:latredtail}.
For inverse images apply that inequality to
the map $(u,y)\mapsto u-Ly$ on $U$ times the
full domain of $L$. Its kernel there has height
at most $H(U)$ and projects to $L^{-1}U$.
Also
\begin{equation}\label{eq:latredimage}
     0\le r(LU)-r(L\bar U)\le H(U)/t.
\end{equation}
This is the bound for the integral in
\eqref{eq:latredtail} truncated at $t$.
Using the addition map on $U\times V$ gives
\begin{align}
 0\le d_0(U,V)-d_{p,t}(U,V)
       &\le 2\big(H(U)+H(V)\big)/t,             \label{eq:latredglobal}\\
 \mathbb E_p d_0(\xi_v U,\xi_v V)
       &\le d_{p,t}(U,V)
       \longrightarrow \mathbb E_p d_0(\xi_v U,\xi_v V)
                                      \quad(t\downarrow0). \label{eq:latredzero}
\end{align}
For the last line the average of $a(v,s)$ on
$[0,t]$ dominates $a(v,0)$ and tends to it
boundedly. Subtract the unchanged individual
ranks after doubling the rank of the sum.

For $z_p$ of position $\log p$ assume for
each generator $U$ that there are finite
constants $B_U,C_U\ge0$ satisfying
\begin{align}
 H(R_z U)&\le B_U e^{x(z)} &&(z\in Z),\nonumber\\
 d_{p,t}(R_{z z_p^j} U,R_z U)&\le C_U h,\qquad
             t=h e^{x(z)}\log p .           \label{eq:latredcong}
\end{align}
The second estimate is required for every
$h>0$, for all sufficiently large primes
depending on $U,h$, simultaneously for all
$z$ and all integers $j\ge1$. In particular
the translate in the depth is the starting
translate. No estimate on the heights at
the far end, relative to that same depth,
would hold from the first bound alone.

\begin{lemma}\label{lem:latredprop}
The estimates \eqref{eq:latredcong} hold
for every fixed finite expression.
\end{lemma}
\begin{proof}
\proofstep{Constants, translates and products}
They hold on constants with zero bounds.
For a translate $R_g U$, replace $z$ by
$gz$ and $h$ by $h e^{-x(g)}$. Thus we
may use $B_U e^{x(g)},C_U e^{-x(g)}$.
On products both bounds add, and
permutations of blocks preserve them.

\proofstep{Constant maps} Put
$X=R_z U$ and $Y=R_{z z_p^j}U$. They have
equal ranks, and so do the corresponding
images or inverse images, by the translation
rules. At the required depth
\[
          H(X)/t\le B_U/(h\log p)\le h
\]
for all sufficiently large $p$. We have
\[
 \begin{aligned}
 e(\overline{LX},\overline{LY})
   &\le e(\overline{LX},L\bar X)+e(L\bar X,L\bar Y)\\
   &\le h+e(\bar X,\bar Y)
 \end{aligned}
\]
by \eqref{eq:latredimage}. For inverse images
use the opposite direction. Indeed
\[
   r(L^{-1}\bar X)-r(\overline{L^{-1}X})
       = r(X+\operatorname{im}L)-r(\bar X+\operatorname{im}L)
       \le H(X)/t
\]
by \eqref{eq:latredglobal}, since $\operatorname{im}L$
is constant of height zero. Hence
\[
   e(\overline{L^{-1}Y},\overline{L^{-1}X})
       \le e(L^{-1}\bar Y,L^{-1}\bar X)+h
       \le e(\bar Y,\bar X)+h .
\]
If $rX'=rY'$, then
$d_0(X',Y')=2e(X',Y')=2e(Y',X')$. We may
therefore take
$C_U+2$ in both cases and leave $B_U$
unchanged. Sums are images of products by
addition, intersections are inverse images
of products by the diagonal map. This proves
the lemma.
\end{proof}

Extend the distance, the isometric action
and the contractive specializations to any
further tests in the rank closure of finite
expressions, assuming measurability. We do
not require a height bound on a limit test.

\begin{lemma}\label{c22:lem-redclosure}
For each fixed test $X$ and each fixed pair
$X,Y$ in this closure,
\begin{align}
 \sup_{j\ge1}\mathbb E_p
       d_0(\xi_v R_{z_p^j} X,\xi_v X)&\longrightarrow0,
                                               \label{eq:latredmean}\\
 \mathbb E_p\big[d_0(X,Y)-d_0(\xi_v X,\xi_v Y)\big]
                    &\longrightarrow0.         \label{eq:latredshort}
\end{align}
\end{lemma}
\begin{proof}
For finite expressions the first estimate
follows from \eqref{eq:latredzero} and
\eqref{eq:latredcong} at $z=1$, then letting
$h\downarrow0$. For the second fix $h>0$
and a sufficiently large prime. Translate
\emph{both} objects by $z=z_p^{-j}$ and
use $t=h p^{-j}\log p$. The global distance
is unchanged, so by \eqref{eq:latredglobal}
and the triangle inequality in the reduction,
\[
 d_0(X,Y)-d_{p,t}(X,Y)
       \le \frac{2(B_X+B_Y)}{h\log p}
                          +(C_X+C_Y)h .
\]
First send $j\to\infty$ with $p$ fixed,
using the limit in \eqref{eq:latredzero}.
Now take the upper limit over primes and
let $h\downarrow0$. The left side after the
first limit is nonnegative by contraction.
Finally replacing $X$ by an expression at
distance $\epsilon$ changes either assertion's
left side by at most $2\epsilon$, uniformly
in $j,p$. The analogous estimate for $Y$
proves both assertions on the closure.
\end{proof}

\begin{proposition}\label{prop:latredreturn}
Take $P,r,M$ as in Lemma~\ref{lem:latreturn}
and closed subgroups $H_v\le Z$ with the
same measurability assumptions. Suppose
the following conditions hold for the same
law of specializations as above.
\begin{enumerate}
\item For each $z$ in the compact set
\[
    \{z\in Z:|x(z)|\le M,\ \Delta(P(z),1)\ge r\}
\]
there is a fixed test $X$ in the rank closure
such that $d_0(R_z X,X)>0$, the translates
of $X$ are continuous in rank at $z$, and
$\xi_v R_u X=\xi_v X$ for $u\in H_v$.
\item There are finitely many fixed tests
$D_a$ in the rank closure and $\delta>0$
such that, for all large $p$ and almost
all $v$, for $z=z_p^j$, $j\ge1$,
\begin{equation}\label{eq:latredsep}
   \max_a d_0(\xi_v R_z D_a,\xi_v D_a)<\delta
       \quad\Longrightarrow\quad
        \operatorname{dist}_\Delta(P(z),P(H_v))<r/2.
\end{equation}
\end{enumerate}
Then the conclusions of Lemma~\ref{lem:latreturn}
hold with probability tending to one.
\end{proposition}
\begin{proof}
For each point of the compact set choose the
test in the first hypothesis and write $a>0$
for its distance there. In a neighbourhood
the translates are within $a/3$ of the
translate at the centre. If this neighbourhood
meets $H_v$, contraction implies that the
specialized distance at the centre is at most
$a/3$. The probability tends to zero by
\eqref{eq:latredshort} of
Lemma~\ref{c22:lem-redclosure} and Markov's inequality.
A finite cover gives the required short-period
exclusion. By \eqref{eq:latredmean}, Markov's
inequality and the finite union bound, failure
of the antecedent in \eqref{eq:latredsep} has
probability $o(1)$ uniformly in $j$. This
gives \eqref{eq:latorbitnear}.
\end{proof}

When $H_v=H_{\xi_v}$ as in \eqref{eq:latfibrestab}
the first condition follows if the defining
kernels lie in the rank closure. Indeed for
$z\ne1$ choose a continuous finite-energy
bump $f$ with positive mass and with support
disjoint from that of $T_z f$. At integer
width $W>2\mu_f$ the two kernels have distance
$2\mu_f/W$ by the intersection rank formula.
For $u\in H_{\xi_v}$ we have
$\xi_vR_uK_i(a)=\xi_vK_i(a)$ by definition. No assertion that a
specialization preserving the images of a
set of generators must also preserve their
joins and meets is used here.

The second condition demands uniformity.
For example on $\R$ the stabilizer
$(\log p+J(p)^{-2})\Z$, with $J(p)\to\infty$
an integer, has no nonzero short period,
and $j\log p$ is within $1/J(p)$ of it
for $1\le j\le J(p)$. Yet $\log p$ is not
a period. This explains the block limit at
fixed $p$ in \eqref{eq:latorbitnear}.

\subsection{From small divisors to a fixed separating test}
\label{sec:latfixedtest}

\sectionopening{In this subsection, we choose the width in
\eqref{eq:latredsep} independently of the translating element, the prime
and the point, using one positive divisor of small support.
Lemma~\ref{lem:latdivsep} proves separation at a fixed translate,
Lemma~\ref{c22:lem-widen} bounds the increase of corank in the width, and
Proposition~\ref{prop:latdivuniform} reduces the uniform choice to the
estimate \eqref{eq:latdivlead}, which is proved in
Subsection~\ref{sec:latdivwords}. We use the rank calculus of
Section~\ref{sec:latorbitgeo}.}

The argument is independent of the construction of graph kernels:
kernels constructed from a family of translates already known to be
isolated cannot be used to prove that isolation.

\paragraph{The data for fixed tests.}
Use the rank, degree and section calculus of
Section~\ref{sec:latorbitgeo} only for fixed
test objects off the section tensor factor, their
copies and the finite expressions in them
used in \eqref{eq:latfibrelower}. In particular
we need \eqref{eq:latcornerd} and
$W r(\Gamma_F U)=h_W(U)$ with
$h_W(U)=W rU+d(U)+o(1)$ on these expressions.
No volume formula for the kernels attached
to functions is used in this subsection. Let $\mathcal T$ be a
translation-stable family of such test
objects, continuous in the translation
parameter in rank, with finite degree and
rank at most one. Assume the sections
$\Gamma_F U$, $U\in\mathcal T$, are constant
and fixed by translations.
Use the specialization properties there
for each $\xi=\xi_v$. In addition to the
tests we will have cuts supported at $F$.
Assume that translations preserve support
and the lattice operations before
specialization, and that each permutation
fixing the section tensor factor fixes its cuts and
their translates. In the target lattice the
post-specialization independence requirement
includes expressions in these cuts on one
side and expressions off $F$ on the other.
The proof of \eqref{eq:latfibrelower} then
applies to every cut made from their translated
images, since the only property of the cut
used in sorting was invariance under the
permutations of the copied tensor factors.
Put
\[
    J_\xi=\{z:\xi R_z U=\xi U\text{ for all }U\in\mathcal T\}.
\]
We require $J_{\xi_v}\subset H_v$ for the
subgroups under consideration. This follows,
for example, if $H_v$ is the stabilizer of
tests which are rank limits of members of
$\mathcal T$ or of their copies identified
by equivariant permutations.
Specializations and translations are then
continuous in the objects being tested.
Agreement only on generators need not imply
agreement on joins of these generators.

Use a nonnegative integrable function $D$
on a measure space $(\Omega,d\omega)$, of
mass $m_D=\int D>0$, and a measurable offset
$s(\omega)$ on $\{D>0\}$ lying in a compact
set $S\subset Z$. Assume
\[
           \max_{s,t\in S}\Delta(P(s),P(t))<r/2 .
\]
Here $r$ in a distance threshold denotes the
radius of Lemma~\ref{lem:latreturn}. A divisor
in this argument means an admissible
nonnegative integrable function. For those
$0\le E\le D$ used below there are
order-reversing cuts $K_W(E)$ at the section
tensor factor of width $W$, with
\[
 c_W(K_W(E))=\min(W,\textstyle\int E),
           \qquad K_W(0)=\mathbf1.
\]
Require two upper bounds before the given
specialization. For $U\in\mathcal T$ of
rank $b$, the first is
\begin{equation}\label{eq:latdivtop}
            W e(\Gamma_F U,K_W(E))\le b\int E .
\end{equation}
For the second let $0\le E\le E'\le D$,
$u=E'-E$, and take $s\in S$. Require
\begin{align}
    & W e(\Gamma_F U\cap K_W(E), K_W(E')+R_s U)
                                             \nonumber\\
    &\hspace{15mm}\le
           \int_\Omega u(\omega)
             a_{U,s}(\omega,u(\omega))\,d\omega .       \label{eq:latdivstep}
\end{align}
Here the functions $0\le a_{U,s}(\omega,t)\le1$
are measurable, nondecreasing in $t$ and
right continuous at zero. At depth zero
require
\begin{equation}\label{eq:latdivpure}
  a_{U,s}(\omega,0)\le
                  d_0(R_s U,R_{s(\omega)}U)
               \qquad\text{almost everywhere on }\{D>0\}.
\end{equation}
One interpretation of \eqref{eq:latdivstep}
is a truncated local length bound. If the
length contributed by another test above
one of rank $b$ is bounded by
$\int_0^u (1-b-\tau(\omega,t))\,dt$ with
$\tau$ a decreasing tail, one can take
$a=1-b-\tau$ when these quantities are
nonnegative. The estimate at zero follows
if the excess on the fibre there is the
excess between the two translated tests.
The scalar bounds above are used here as
hypotheses.

We specify which subdivisions of $D$ are
needed. For arbitrarily fine finite
covers by neighbourhoods centred at points
$s_i\in S$, allow repeated additions, capped
at $D$, of finitely many functions $M_{n,i}$
for each $n\ge1$. Keep the chosen cover and
centres fixed as $n$ varies, with $M_{n,i}$
zero off $\{D>0\}$. Require admissibility of
all capped partial sums and a final step
to $D$. Use the following two properties.
\begin{enumerate}
\item On $\{D>0\}$, $M_{n,i}$ is nonnegative,
supported where the offset belongs to the
$i$-th neighbourhood, and for each $n$ the
sum over $i$ is positive almost everywhere
there.
\item For each $i$, $M_{n,i}\to0$ almost
everywhere as $n\to\infty$. For example
$\sum_n\int M_{n,i}<\infty$ suffices by
integrating the sum.
\end{enumerate}
Only a common realization of the stated
bounds for the prescribed finite tests and
these countably many possible additions at
all the widths is necessary. The auxiliary
realization may depend on the tests, keeping
the original cuts and masses fixed. For
selection of tests after fixing $v$, require
the specialization rules simultaneously
for the whole testing family on one set of
full measure, or use a countable separating
family there. The section tensor factor must
eventually be fresh for each fixed finite
family. There is no requirement that the
divisor system be closed under division by
integers.

\begin{lemma}\label{lem:latdivsep}
Fix $v$ with $\xi=\xi_v$ and a translate $z$
with $\operatorname{dist}_\Delta(P(z),P(H_v))\ge r/2$.
Then
\[
       c_W(\xi K_W(D)+\xi R_z K_W(D))\longrightarrow0 .
\]
\end{lemma}
\begin{proof}
\proofstep{A separating family}
For $s,t\in S$ one has $s^{-1}tz\notin J_\xi$.
Otherwise $P(s^{-1}tz)\in P(H_v)$ is within
$r/2$ of $P(z)$ by invariance of $\Delta$.
As in \eqref{eq:latfibreagree} and
\eqref{eq:latfibregap}, the compact set
$S\times S$ admits finitely many tests $U_l$
with
\[
     \sum_l e(\xi R_s U_l,\xi R_{tz} U_l)\ge\delta_0>0
                       \qquad(s,t\in S).
\]
There is no uniformity in this choice.

\proofstep{A fine chain}
For a fixed $\eta>0$ choose the cover of $S$
so fine that
$d_0(R_{s_i}U_l,R_s U_l)\le\eta$ throughout
each corresponding neighbourhood in $S$,
simultaneously for these tests. For fixed $n$
add the $M_{n,i}$ successively, repeating the
finite list and capping at $D$ after each
addition. On a step indexed by $s_i$ the
increment $u$ is bounded by $M_{n,i}$.
By \eqref{eq:latdivpure} the factor in
\eqref{eq:latdivstep} on $\{u>0\}$ is bounded by
\[
       \eta+\max_{l,i}
           \left(a_{U_l,s_i}(\omega,M_{n,i}(\omega))
                       -a_{U_l,s_i}(\omega,0)\right).
\]
The maximum tends to zero almost everywhere
and is bounded by one. Since the sum of all
increments is at most $D$, dominated
convergence allows a fixed $n$ for which
the sum of the bounds in \eqref{eq:latdivstep}
over any initial segment is at most
$2\eta m_D$ for each test. For this $n$
repetition exhausts $D$ pointwise almost
everywhere on its support. Stop after a
finite number of steps when the residual
has integral less than $\eta m_D$, and add
that residual in one step with any index in
$S$. Thus the sum for the whole finite
chain $0=E_0\le\cdots\le E_a=D$ is at most
$3\eta m_D$ for each test.

\proofstep{The two chains}
Now use the two decreasing chains
$\xi K_W(E_i)$ and $\xi R_z K_W(E_i)$.
For the first, \eqref{eq:latdivtop} and
\eqref{eq:latfibrelower} give
\eqref{eq:latfibreloss} with $K_W(E_i)$
in place of the kernel used there. For the
second apply the same argument after
translation, since $\Gamma_F U_l$ is
constant and the source ranks are preserved.
Thus \eqref{eq:latdivstep} gives the two
bounds of the form \eqref{eq:latfibrelayer},
with right side $3\eta m_D+o(1)$, by
\eqref{eq:latfibrecontract}. For a step
indexed by $s$ the tests are $\xi R_s U_l$
and $\xi R_{sz} U_l$, respectively. This
uses exactly $R_zR_s=R_{sz}$. The
submodularity argument after
\eqref{eq:latfibreloss} applies to all
expressions in both chains. The sum of
\eqref{eq:latfibrecell} therefore yields
\[
   \delta_0\, c_W(\xi K_W(D)+\xi R_z K_W(D))
                    \le 6\#\{l\}\eta m_D+o(1).
\]
Take the width limit first, and then let
$\eta\downarrow0$.
\end{proof}

\paragraph{A uniform bound for the increase in corank.}
For this paragraph use ranks multiplied by
$W$ at width $W$, denoting them by $r_W$.
They have ambient rank $W$. Write
\[
   A_W=\xi K_W(D),\qquad B_W=\xi R_z K_W(D),
         \qquad N_W=A_W\cap B_W .
\]

\begin{lemma}\label{c22:lem-widen}
Assume compatible injections from width
$W-1$ to width $W$, with image $T_W$ of
rank $W-1$, preserving ranks and intersections
in this normalization. Require that the
injection sends $A_{W-1}, B_{W-1}$ into
$A_W,B_W$, respectively. Then
\begin{equation}\label{eq:latdivwiden}
  c_W(N_W)\le c_{W-1}(N_{W-1})+c_W(T_W+N_W).
\end{equation}
\end{lemma}
\begin{proof}
We have $r_W(T_W\cap N_W)\ge r_{W-1}(N_{W-1})$.
Use the rank formula for the sum with $T_W$.
\end{proof}

\begin{proposition}\label{prop:latdivuniform}
In the setting above suppose that
$K_W(D)$ at every fixed width is a test in
the rank closure of Lemma~\ref{c22:lem-redclosure}.
Suppose that for all sufficiently large $W$
we have the uniform estimate
\begin{equation}\label{eq:latdivlead}
         c_W(T_W+N_W)\le a_W,\qquad
                  \sum_W a_W<\infty .
\end{equation}
It suffices that this hold for the countably
many translates needed in \eqref{eq:latredsep}
almost everywhere for the relevant prime laws.
Then \eqref{eq:latredsep} holds with a single
test.
\end{proposition}
\begin{proof}
Choose a fixed $w>m_D$ beyond the initial
widths with $\sum_{W>w}a_W<m_D/4$.
If $\operatorname{dist}_\Delta(P(z),P(H_v))\ge r/2$,
Lemma~\ref{lem:latdivsep} and modularity give
\[
      c_W(N_W)=2m_D-c_W(A_W+B_W)\longrightarrow2m_D .
\]
But if $d_0(A_w,B_w)<m_D/(2w)$ in the
original rank convention, equal ranks
give $c_w(N_w)<5m_D/4$.
By Lemma~\ref{c22:lem-widen},
$c_W(N_W)<3m_D/2$ for all $W>w$.
This contradiction proves the implication
with $D_1=K_w(D)$ and threshold $m_D/(2w)$.
When working almost everywhere, intersect
the countably many sets of full measure
for each prime.
\end{proof}

\subsection{Uniform width from two blocks of independent tests}
\label{sec:latdivwords}

\sectionopening{In this subsection, we prove the estimate
\eqref{eq:latdivlead} of Subsection~\ref{sec:latfixedtest} with
$a_W=C_1e^{-c_1W}$ (Proposition~\ref{prop:latwordwidth}). We compare
reductions of a sum of subspaces in two ways: at small offsets a product
of many independent conditions has a large local order
\eqref{eq:latwordnear}, and at the tests detecting corank a large sum of
such products generates nearly the whole leading coefficient
\eqref{eq:latwordfar}. The rank ingredients are
Lemmas~\ref{c22:lem-partialsum}, \ref{c22:lem-wordsfull},
\ref{c22:lem-wordloss} and~\ref{c22:lem-detect}.}

Use normalized rank one at every tensor factor unless we explicitly
multiply by the width.

\paragraph{Generation in one new coefficient.}
Let $F$ have positive integer width $W$,
$s=W-1$, and let
$T=T_F(s)$ be the constant truncation of rank
$s/W$. Its specialization is the object
$T_W$ of \eqref{eq:latdivwiden}. On the
finite-degree objects off $F$ in use assume
\[
    W r(\Gamma_F B)=h_W(B),\qquad
              W r(\Gamma_F B\cap T)=h_s(B).
\]
Suppose there is a partial section operation
$P_s$ preserving intersections on these
objects, with
\begin{equation}\label{eq:latpartial}
 \Gamma_F B\le P_s B,\qquad N+T\le P_s N
       \ \text{for constants }N,\qquad
                W e(P_s B,T)\le rB .
\end{equation}
In particular $P_s$ is monotone. The last
bound is on only one coefficient. It has
the following elementary verification in a
graded setting. Suppose its left side is
the normalized dimension of the image
under extraction of the coefficient of
$X^{W-1}$ from a vector space of polynomials
of degree below $W$, with dimension scale
$D_0>0$ (actual dimension divided by $D_0$).
Suppose multiplying this family by
$1,X,\ldots,X^j$ gives a sum contained in
a space of dimension at most
$D_0((W+j)rB+o(j))$ for fixed $W$. Choose
lifts of a basis of the leading coefficients.
Their $j+1$ lists of monomial multiples are
independent by considering the largest
degrees successively. Divide the resulting
bound by $D_0(j+1)$ and let $j\to\infty$.
This proves the last inequality in such
a realization. Preservation of intersections
for the partial conditions is a separate
requirement.

\begin{lemma}\label{c22:lem-partialsum}
Let $N$ be a constant off $F$ and
$B_1,\ldots,B_m$ a finite family off $F$.
Suppose the rules above hold on the finite
expressions generated by these objects under
sums and intersections. Then
\begin{equation}\label{eq:latpartialsum}
 W e\left(\sum_i\Gamma_F B_i,T+N\right)
     \ \ge\ e\left(\sum_i B_i,N\right)
                          -\sum_i h^1_s(B_i/0).
\end{equation}
\end{lemma}
\begin{proof}
Put
$U_i=N+\sum_{a\le i}B_a$ and
$V_i=T+N+\sum_{a\le i}\Gamma_F B_a$.
Then $V_{i-1}\le P_s U_{i-1}$, so for
$G_i=\Gamma_F B_i$,
\[
       G_i\cap V_{i-1}\le P_s(B_i\cap U_{i-1}).
\]
Since $T\le V_{i-1}$, we have
\begin{align*}
 W e(G_i,V_{i-1})
   &=W e(G_i,T)-W e(G_i\cap V_{i-1},T)\\
   &\ge h_W(B_i)-h_s(B_i)-r(B_i\cap U_{i-1})\\
   &\ge e(B_i,U_{i-1})-h^1_s(B_i/0).
\end{align*}
For the last line use $W-s=1$ and
$h^1_W\ge0$. Summing the increments of
rank proves \eqref{eq:latpartialsum}.
\end{proof}

\paragraph{A sum of products with a threshold.}
Let the indices form two blocks $I_1,I_2$
of size $j$, with separate tensor factors for
all $2j$ indices. Write $A_i$ for one object
at each tensor factor and $A_S=\bigcap_{i\in S}A_i$.
Use the convention $A_\varnothing=\mathbf1$.
Call a pair $(S,L)$ admissible at level $k$
if it is disjoint and $S\cup L$ meets each
block in at least $k$ indices. For a family
$X_L$ supported off all index tensor factors
outside $L$ put
\[
      \mathcal W_k(A,X)=
         \sum_{(S,L)\ {\rm admissible\ at}\ k} A_S\cap X_L.
\]
The $X_L$ may also involve a common auxiliary
tensor factor. All operations in this definition are
in the rank lattice.

\begin{lemma}\label{c22:lem-wordsfull}
Let $X_L=B_L=\bigcap_{i\in L}B_i$, with
$B_\varnothing=\mathbf1$ and $B_i$ at the same
tensor factor as $A_i$, and let $0\le b\le1$.
If $r(A_i+B_i)\ge b$ for all $i$, then
\begin{equation}\label{eq:latwordsfull}
      1-r\mathcal W_k(A,B)
                  \le 2\Pr(\operatorname{Bin}(j,b)<k).
\end{equation}
\end{lemma}
\begin{proof}
The sum equals the intersection
of the two block thresholds of order $k$
of the objects $A_i+B_i$. In fact, on
disjoint sets of tensor factors intersection
with one factor distributes over a sum on
the others. Indeed, if $K$ is independent of
the tensor factors of $U,V$, then
\[
 r((K\cap U)+(K\cap V))=rK (rU+rV-r(U\cap V))
                            =r(K\cap(U+V)).
\]
Containment and strict rank give equality.
By separating subsets that contain the last
index, one sees inductively that the threshold
is the sum of all products of $k$ distinct
factors in the block. Thus each
product using $k$ indices from each block
expands into the indicated choices of
$A_i$ or $B_i$, and products using additional
indices are contained in such products.
The threshold in a single block has rank
equal to the probability of at least $k$
successes for independent trials of probabilities
$r(A_i+B_i)$, by the insertion recursion
of \eqref{eq:latfibresort}. This probability
is increasing in each argument, as is seen
by conditioning on the other trials. Add the
two failure probabilities.
\end{proof}

Next allow general $X_L$ with the prescribed
support.

\begin{lemma}\label{c22:lem-wordloss}
Let $A'_i\le A_i$ at the same tensor factors,
with $\rho_i=rA_i-rA'_i$, let $N$ be off all
index tensor factors, and let $n\ge0$ be an
integer. Then
\begin{align}
 e(\mathcal W_{k+n}(A,X),\mathcal W_k(A',X)+N)
   &\le (1-rN)\sum_{|U|>n}\prod_{i\in U}\rho_i \nonumber\\
   &\le (1-rN)2^{-n}\prod_i(1+2\rho_i).
                                              \label{eq:latwordloss}
\end{align}
\end{lemma}
\begin{proof}
For an index subset $U$ put
\[
     R_U=\sum_{\substack{(S,L)\ {\rm admissible\ at}\ k+n\\U\subseteq S}}
                  A'_{S\setminus U}\cap X_L,\qquad V_U=A_U\cap R_U .
\]
Then $R_U$ is supported off $U$. The $V_U$
cover $\mathcal W_{k+n}(A,X)$, as seen by
taking $U=S$ in each summand. Adjoin them
to $\mathcal W_k(A',X)+N$ in increasing
cardinality. If $|U|\le n$ we already have
$R_U\le\mathcal W_k(A',X)$. Otherwise put
\[
              C_U=\sum_{i\in U}(A'_i\cap A_U).
\]
The previously adjoined subspaces contain
$C_U\cap R_U$. Indeed distribute intersection
with $R_U$ across this sum and then intersection
with $A'_i\cap A_U$ across the expression for
$R_U$, using disjoint tensor factors each time.
Each resulting term lies in
$V_{U\setminus\{i\}}$. Also
\[
               rA_U-rC_U=\prod_{i\in U}\rho_i .
\]
For induction on adding an index $i$ to $U'$
use
$C_{U'\cup\{i\}}=(C_{U'}\cap A_i)+(A_{U'}\cap A'_i)$.
The intersection of the two terms is
$C_{U'}\cap A'_i$, giving multiplication
of the rank difference by $\rho_i$.
Finally by independent rank multiplication,
\begin{align*}
   e(V_U,(C_U\cap R_U)+N)
       &=(rA_U-rC_U)e(R_U,N)\\
       &\le (1-rN)\prod_{i\in U}\rho_i .
\end{align*}
Indeed intersect the second argument with
$V_U$ to get $(C_U\cap R_U)+(A_U\cap R_U\cap N)$.
Sum these bounds and weight each product by
$2^{|U|-n}\ge1$ to obtain \eqref{eq:latwordloss}.
This proof uses no distribution across sums
on overlapping index sets.
\end{proof}

\paragraph{Length and sections.}
We make explicit the extra local data used
in the width argument. For a finite list
$\mathcal Y=(Y_i)$ in an ambient space of
rank one, use a measurable nondecreasing
function $b_{\mathcal Y}(v,u)\in[0,1]$ of
depth $u\ge0$, right continuous at zero,
and write
\[
     \ell_J(\mathcal Y)=\int\!\int_0^{J(v)}
                           b_{\mathcal Y}(v,u)\,du\,dv .
\]
Here $J$ ranges over a class of nonnegative
integrable functions, called regular divisors
in this argument, with $d_J=\int J$. The
initial value is almost everywhere the rank
of the sum of the specialized members of
the list. Thus
$\ell_J$ concerns the list before passage
to the saturated sum, which could have a
larger image at depth zero. At a fresh tensor
factor of width $a$ let $N_a(J)$ be a constant cut
with $a(1-rN_a(J))=\min(a,d_J)$.
Require
\begin{equation}\label{eq:latwordlength}
 a\,e\left(\sum_i\Gamma_a Y_i,N_a(J)\right)
          \le\ell_J(\mathcal Y),\qquad
 a\,e\left(\sum_i\Gamma_a Y_i,N_a(J)\right)
            \longrightarrow\ell_J(\mathcal Y)
              \quad(a\to\infty).
\end{equation}
The subscript of $\Gamma$ here denotes
the fresh tensor factor by its width. The limit is at
a fixed list and divisor. The inequality
will also be used for a list depending on
the width. We spell out sufficient individual
section properties for this distinction.

Suppose a space of sections for the actual
image of the summation map is given,
before saturation, containing
the sum of their section spaces. Use ranks
multiplied by $a$ for sections in this
paragraph. Suppose imposing $J$ by intersection
with $N_a(J)$ lowers the rank of the full
space by at most $\ell_J(\mathcal Y)$, and the full and restricted
spaces have ranks
\[
          a b+d+o(1),\qquad
          a b+d-\ell_J(\mathcal Y)+o(1)
\]
for fixed data. Suppose also that the
direct sum of the individual section spaces
maps by summation with kernel the space of
sections of the relations. If their ranks,
respectively for that direct sum and kernel,
are $a b_0+d_0'+o(1)$ and $a b_1+d_1'+o(1)$
where $b_0-b_1=b$, $d_0'-d_1'=d$, the
sum of sections has loss $o(1)$ in the
full space by subtraction. Since excess
changes by at most this loss, these conditions
give both assertions of \eqref{eq:latwordlength}.
This argument requires the degree identity
for the actual image of the summation map.

We use the following detection rule.

\begin{lemma}\label{c22:lem-detect}
Let $\mathcal Y$ be a list with
$b_{\mathcal Y}(v,u)\le b_\infty$ for a
constant $b_\infty$. Suppose there is a
regular divisor of positive mass, and that
for $0<q<b_\infty$ the functions
\[
      J_q(v)=\inf\{u\ge0:b_{\mathcal Y}(v,u)\ge q\}
\]
are finite almost everywhere, integrable
and regular. If
$\ell_J(\mathcal Y)\ge c\, d_J$
for all regular $J$, then
$b_{\mathcal Y}(v,0)\ge c$ almost everywhere.
\end{lemma}
\begin{proof}
We may suppose $c>0$. For a regular $J$ of positive mass,
$c\,d_J\le\ell_J(\mathcal Y)\le b_\infty d_J$ gives $c\le b_\infty$.
For $0<q<c$, integration up to $J_q$ gives
$\ell_{J_q}\le q d_{J_q}$, so $J_q=0$ almost
everywhere. Right continuity gives
$b_{\mathcal Y}(v,0)\ge q$ there. Take a
countable sequence increasing to $c$.
\end{proof}

Integrability of $J_q$ follows, for
example, if $\int\!\int_0^\infty
(b_\infty-b_{\mathcal Y}(v,u))\,du\,dv<\infty$,
since the inner integral is at least
$(b_\infty-q)J_q(v)$. Regularity
is an additional condition.
Lemma~\ref{c22:lem-detect} holds everywhere if the
rank of the actual specialized list is
continuous and the measure
has full support. For the prime laws absolute
continuity relative to $dv$ suffices when
the lists are countable and fixed independently
of $v$.

\paragraph{Two local comparisons for the independent tests.}
Fix $A$ of finite degree, rank $p$, and a
number $0<\gamma\le1-p$. Throughout this comparison
$p$ denotes a rank. Take independent copies
$A_i$ as above and put
$B_i=R_{z_b} A_i$ for $i\in I_b$, with
$z_1=1,z_2=z$. Use the support, independence
and section rules for all the finite expressions
below, including copies of the partial conditions
of \eqref{eq:latpartial}. Assume the $A_i$ have
supported truncations $A'_i\le A_i$ with
$h^1_h(A'_i/0)=0$ and $\rho_h=rA_i-rA'_i\to0$
as $h\to\infty$, with the same loss in each
copy. Indeed one may take a supported maximizer
of $d+hr$ inside $A_i$ by
Lemma~\ref{lem:latmonotone} and the support
hypothesis. Its rank loss is at most $-d(A_i)/h$.
We use the independent product estimate for
$h^1$ following \eqref{eq:latfullflag}, also
for these truncations and independent constants.
No regularity of the untruncated slopes at
a fixed endpoint is required.

Here are the local assumptions. They distinguish
the chosen small divisor $D$ from regular
divisors used to test generation. All lists
below are finite at each application. Use the same $K_W(D)$
and $T_W$ as in Subsection~\ref{sec:latfixedtest}.
\begin{enumerate}
\item For a single block $I$ put
\[
      M=\sum_{\substack{S,L\subseteq I,\ S\cap L=\varnothing\\
                                     |S\cup L|\ge k}}
                        \Gamma_F A_S\cap A_L .
\]
At $D$ assume we can compute
$e(M,K_W(D))$ by replacing the second copy
of each $A_i$ by a constant $\widehat A_i$
at its own tensor factor, and $K_W(D)$ by a constant
$N_W(\widehat D)$ with $d_{\widehat D}=m_D$.
It suffices that the replacement can only
increase this excess.
For example a common rank specialization
preserving these finite lattice operations,
fixing the sections and sending the divisor
cut to the indicated constant cut suffices.
The resulting list in \eqref{eq:latwordlength}
is $(A_S\cap \widehat A_L)_{S,L}$, since
$\Gamma_F$ preserves intersections and fixes
constants off $F$. Use the upper bound in
\eqref{eq:latwordlength} for this realization.

At almost every point with $\widehat D(v)>0$
assume a local comparison by independent
orders $q_i\in[0,\infty]$ for the two
choices at each index. Require
\begin{equation}\label{eq:latwordnear}
   \Pr(q_i<\widehat D(v))\le p+\gamma/16 .
\end{equation}
For $0\le u<\widehat D(v)$ the rank function
of the list at $u$ is bounded by the
probability that some subset of at least
$k$ indices has order sum $\le u$.
This last rule holds, for instance, in a
tensor basis in which the sum of the two
local modules at each index has diagonal
orders $q_i$ with the basis proportions as
law. Each allowed product is then contained
in the product of the corresponding sums.
Along a basis direction orders add in that
product, and the sum over subsets has
order the minimum of these sums. The same
argument works with weights that are products
of the individual basis weights. We only
assume the stated inequality.
\item For each regular divisor $J$ used for
detection we require a comparison at a
fresh auxiliary tensor factor of width $a$
disjoint from $F$ and all the index tensor
factors. Use the same $N_a(J)$ supported on
this tensor factor in
both length comparisons along a common
unbounded sequence of auxiliary widths.
Here one can replace the \emph{first} copy of
$A_i$ by a constant $\widetilde A_i$ at
that index in the excess
\[
       e\left(\mathcal W_l(A,(\Gamma_a B_L)_L),N_a(J)\right)
\]
without changing its value, for arbitrarily
large $a$. The list
$(\widetilde A_S\cap B_L)_{S,L}$ is fixed
for this limit and satisfies the convergence
in \eqref{eq:latwordlength}. At almost every
point of $\{J>0\}$ its initial rank is given
by the corresponding sum of products of the
specialized factors, independent across
different index tensor factors. Require
\begin{equation}\label{eq:latwordfar}
             r(\xi_v\widetilde A_i+\xi_v B_i)
                                     \ge p+\gamma/4 .
\end{equation}
A distance at least $\gamma/2$ between
these two rank-$p$ factors suffices.
The replacements in the two comparisons
need not agree. In particular the assertion
at the regular divisors $J$ concerns the specified
choice of constants $\widetilde A_i$ for each such $J$.
\end{enumerate}

\begin{proposition}\label{prop:latwordwidth}
Under these hypotheses use the regular
length and detection rules on the list
\[
        \mathcal Y=\big(T,\ 
                (\Gamma_F A_S\cap B_L)_{(S,L)\ {\rm admissible\ at}\ k}\big).
\]
Assume the prime laws are absolutely continuous
with respect to the measure $dv$ in
this rule, or the pointwise version of the
rule holds. Suppose the two blocks may be
formed for all sufficiently large $W$, with
arbitrarily many indices using the same $p,\gamma$
and the same truncation losses. For each $W,z$
fix the list and the data realizing these
hypotheses independently of the detected point, with auxiliary choices
allowed to depend on the regular divisor. In
the almost-everywhere version take only the
countably many required translates and widths. Then one
can use $a_W=C_1 e^{-c_1 W}$ for some
$C_1,c_1>0$ in \eqref{eq:latdivlead}.
\end{proposition}
\begin{proof}
\proofstep{The small side}
For a single block, a subset with order sum
$\le u<\widehat D(v)$ in the first comparison
must have all its orders strictly below
$\widehat D(v)$. By \eqref{eq:latwordnear},
independence and the length upper bound,
\begin{equation}\label{eq:latwordsmall}
         W e(M,K_W(D))
              \le m_D \Pr(\operatorname{Bin}(j,p+\gamma/16)\ge k).
\end{equation}
Set
\[
       G=\sum_{(S,L)\ {\rm admissible\ at}\ k}
                            \Gamma_F A_S\cap B_L .
\]
Each summand is contained in the translate
$R_{z_b}M$ for each block $b$. Indeed discard
the other block's indices in both factors,
using monotonicity of sections and the
fact that translations fix sections.
Since translations preserve excess before
specialization, \eqref{eq:latfibrecontract}
and subadditivity for an intersection in
the second argument give
\begin{equation}\label{eq:latwordshift}
     W e(\xi G,N_W)\le
                 2m_D\Pr(\operatorname{Bin}(j,p+\gamma/16)\ge k).
\end{equation}

\proofstep{The large side}
Fix $n\ge1$ and set
\[
    \theta=2\Pr(\operatorname{Bin}(j,p+\gamma/4)<k+n),
     \qquad \theta'=2^{-n}(1+2\rho_h)^{2j}.
\]
Choose $2jh\le s=W-1$. We claim
\begin{equation}\label{eq:latwordbig}
                 c_W(\xi T+\xi G)\le\theta+\theta'
\end{equation}
at the points given by detection.
Fix a regular $J$ and use the auxiliary
tensor factor in the second comparison. Write
$X_L=\Gamma_a B_L$ and $N=N_a(J)$, using
$a>d_J$. By Lemma~\ref{c22:lem-wordsfull} and
\eqref{eq:latwordfar} the rank of the
specialized sum of products at level $k+n$
is at least $1-\theta$ at almost every
point of $\{J>0\}$. Its length is therefore
at least $(1-\theta)d_J$ by monotonicity
in depth. By \eqref{eq:latwordlength} and
the specified replacement,
\[
        a e(\mathcal W_{k+n}(A,X),N)
                           \ge (1-\theta)d_J-o(1).
\]
Here and through this comparison only the
auxiliary width tends to infinity. The
support of $X_L$ is off the indices outside
$L$, and $N$ is off all the indices.
By Lemma~\ref{c22:lem-wordloss} and the
triangle inequality for excess,
\[
        a e(\mathcal W_k(A',X),N)
                           \ge (1-\theta-\theta')d_J-o(1).
\]
For each summand $A'_S\cap X_L$ at level $k$
the first factor is a product of at most
$2j$ independent truncated objects. The
second is an independent constant with
$h^1_0(X_L/0)=0$. Thus repeated use of the
independent $h^1$ inequality gives
$h^1_s((A'_S\cap X_L)/0)=0$, by monotonicity
from $|S|h$ to $s$.

\proofstep{Sections}
Apply Lemma~\ref{c22:lem-partialsum} to these
summands and the constant $N$. If
\[
       G'=\sum_{(S,L)\ {\rm admissible\ at}\ k}
                              \Gamma_F A'_S\cap\Gamma_a B_L ,
\]
then
\[
           aW e(G',T+N)\ge(1-\theta-\theta')d_J-o(1).
\]
In this step the sections at $F$ fix $X_L$.
In the other direction $G'$ is contained in
the sum of sections at the auxiliary tensor
factor of the nontrivial entries of $\mathcal Y$,
since those sections fix $\Gamma_F A_S$.
Also $\Gamma_a T=T$, and independence gives
$aW e(T,N)=(W-1)d_J$. Consequently
\begin{align*}
 W\ell_J(\mathcal Y)
       &\ge aW e(T+G',N)\\
       &=aW e(T,N)+aW e(G',T+N)\\
       &\ge (W-\theta-\theta')d_J-o(1).
\end{align*}
Let $a\to\infty$. Lemma~\ref{c22:lem-detect}
gives initial rank at least
$1-(\theta+\theta')/W$ for the list. The sum of the individual images
is contained in $\xi T+\xi G$ by order,
proving \eqref{eq:latwordbig}.

\proofstep{Choice of the parameters}
We have
\[
    c_W(T_W+N_W)\le
        c_W(\xi T+\xi G)+W e(\xi G,N_W),
\]
by inserting $\xi G$ into $T_W+N_W$.
It remains to choose the parameters.
Take an integer $q$ with $q\gamma\ge32$,
let $b=\lceil q(p+\gamma/8)\rceil$, and
fix $h\ge1$ so large that
$(1+2\rho_h)^{2q}/2<1$. Use
\[
       n=\left\lfloor\frac{W-1}{2qh}\right\rfloor,
       \qquad j=qn,\qquad k=bn .
\]
For large $W$ this gives $n\ge1$,
$2jh\le W-1$ and
\[
       p+\gamma/16 < b/q,\qquad
        (b+1)/q\le p+3\gamma/16<p+\gamma/4 .
\]
Both binomial tails in \eqref{eq:latwordshift}
and \eqref{eq:latwordbig} thus decrease
exponentially in $j$, by the elementary
exponential-moment argument after
\eqref{eq:latfibrerough}, applied also to
the complementary indicators. The term
$\theta'$ decreases geometrically in $n$.
All constants are independent of the prime
and translate. This proves the proposition.
\end{proof}

\section{Taylor conditions and comparison across residue classes}\label{sec:lattaylorres}

\sectionopening{In this section, we turn to the generator congruence
\eqref{eq:latredcong} of Section~\ref{sec:latcongruence} and prove finite
estimates over a number field $E$. We bound the reduction of subspaces in
terms of heights, study Taylor conditions on a finite marked set, and compare
them across residue classes in Theorem~\ref{thm:latjetdist};
Section~\ref{sec:latbox} averages these estimates over an adelic box.}

\subsection{Reduction of subspaces and a finite height bound}
\label{sec:latredfinite}

\sectionopening{In this subsection, we prove finite estimates over a
number field $E$ for the reduction of subspaces: the elementary divisor
formula \eqref{eq:latfiniteorders} and the height bounds of
Lemma~\ref{lem:latfiniteorders}, which give \eqref{eq:latredimage} of
Subsection~\ref{sec:latreturnarith} in a limit. The estimates keep track
of the size of a block of Taylor coefficients and of the auxiliary
dimension; they are used in Subsections~\ref{sec:latresidue}
and~\ref{sec:latlowvalue}.}

The limiting convention in which constant maps contribute no error
term cannot be used directly at a finite step.

Let $E$ be a number field of degree $d$
over $\Q$. At a finite prime $\mathfrak p$
write $q=N\mathfrak p$, $\mathcal O$ for
the local discrete valuation ring and
$\pi$ for its uniformizer. Use
$\ord_{\mathfrak p}\pi=1$ and
$|\pi|_{\mathfrak p}=q^{-1}$. At infinity
use all $d$ embeddings $\sigma:E\to\C$,
including each of a conjugate pair, with
ordinary complex modulus. This is the
normalization of the product formula
\cite[Theorems 7.14--7.15, pp.~111--112, and Theorem 8.8]{ANT}.
For an $E$-subspace $U$ of a coordinate
space define $\mathcal H(U)$ as the sum
of the log norms of an exterior product
of a basis, with the maximum of the
absolute values of the coordinates at
each finite prime and Euclidean norm at
each embedding. The empty product has norm
one. The product formula makes this
independent of the basis and nonnegative,
by comparison with any nonzero coordinate.
It is additive on direct products in
separate coordinates.

Write $\Lambda_U$ for the intersection of
the local span of $U$ with the ambient
free $\mathcal O$-module. At an integer
depth $t\ge1$ write $\bar U$ for the
image of $\Lambda_U$ modulo $\pi^t$.
On submodules modulo $\pi^t$ use rank
$\log_q |M|/t$, before any common dimension
scaling. This is modular by the addition
map and is additive in exact sequences.
In particular the same formulas for
distance and excess apply. By the elementary
divisor theorem over the valuation ring, a
matrix over the local field, after clearing a
common denominator, is brought to diagonal
form by invertible integral row and column
operations. After discarding the powers of $\pi$
on the nonzero diagonals one obtains a
basis of the intersection with the ambient
module extending to an ambient basis. Thus
$\bar U$ has rank $\dim U$ and local exterior
norm one for such a saturated basis. For an
integral matrix $L$ this argument also gives
\begin{equation}\label{eq:latfiniteorders}
 \dim(LU)-r(L\bar U)
       =t^{-1}\sum_i\min(t,e_{\mathfrak p,i}),
\end{equation}
where $\pi^{e_{\mathfrak p,i}}$ are the
elementary divisors of
$L\Lambda_U\subset\Lambda_{LU}$. This follows
by counting on the nonzero diagonal entries.

\begin{lemma}\label{lem:latfiniteorders}
For a matrix $L$ over the integers of $E$,
$V=LU$, $K=U\cap\ker L$, we have
\begin{align}
 \sum_{\mathfrak p,i} e_{\mathfrak p,i}\log N\mathfrak p
   &\le \mathcal H(U)-\mathcal H(K)-\mathcal H(V)
       +\dim(V)\sum_\sigma\log^+\|\sigma L\| . \label{eq:latfinitecost}
\end{align}
Here the last term uses the Euclidean
operator norm and $\log^+a=\log\max(1,a)$.
For the particular map of addition
$U_1\times U_2\to U_1+U_2$ one has the
sharper estimate
\begin{equation}\label{eq:latfiniteadd}
 \sum_{\mathfrak p,i} e_{\mathfrak p,i}\log N\mathfrak p
 \le \mathcal H(U_1)+\mathcal H(U_2)
     -\mathcal H(U_1\cap U_2)-\mathcal H(U_1+U_2).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{The general bound}
Take a basis $u$ of $K$ and extend it by
a list $v$ to a basis of $U$. At each place
consider the ratio of the exterior norms
\[
           \frac{\|u\|\cdot\|Lv\|}{\|u\wedge v\|},
\]
where lists in norms denote their exterior
products. This ratio is unchanged under an
adapted change of basis by cancellation
of determinants. At a finite prime choose
a basis of $\Lambda_K$ extended to one of
$\Lambda_U$, possible by saturation. The
ratio is $q^{-\sum_i e_{\mathfrak p,i}}$.
At infinity make the adapted basis
orthonormal. The ratio is at most
$\|\sigma L\|^{\dim V}$ by orthogonalizing
the image vectors. Summing logarithms
gives \eqref{eq:latfinitecost}.

\proofstep{Addition}
Let $u$ be a basis of
$U_1\cap U_2$ and extend by $v,w$ to bases
of $U_1,U_2$ respectively. Use the ratio
\[
      \frac{\|u\|\cdot\|u\wedge v\wedge w\|}
               {\|u\wedge v\|\cdot\|u\wedge w\|}.
\]
At a finite prime adapted saturated bases
give the same local power of $q$ as before,
because $u,v,w$ generate $\Lambda_{U_1}+
\Lambda_{U_2}$. At infinity choose both
extended bases orthonormal. The numerator
is at most one by successive orthogonal
projections. This gives \eqref{eq:latfiniteadd}.
\end{proof}

For example, on the rational line generated
by $(1,p-1)$, addition of the coordinates
has image $p\Z$ on the integral lattice.
Its local contribution $\log p$ is strictly greater
than $\log\sqrt{1+(p-1)^2}$, the height of
the line. Thus deleting the last term of
\eqref{eq:latfinitecost} for arbitrary
domains would be incorrect.

For ranks divided by a common scale $B$
and heights divided by $B c$, a fixed matrix
repeated on disjoint blocks contributes an
additional $O_L(1/c)$ to \eqref{eq:latfinitecost}
if the dimensions divided by $B$ are bounded.
The corresponding depth parameter is
$t\log q/c$. For a fixed field and prime, and fixed
positive limiting depth $\delta$ one can take
$t=\lceil c\delta/\log q\rceil$. By
\eqref{eq:latfiniteorders} the normalized
image rank loss is then bounded by the
normalized height and matrix terms divided
by $t\log q/c$. Consequently if the ranks,
heights and reduced ranks have compatible
limits with $c\to\infty$, this proves the
inequality \eqref{eq:latredimage} in that
limit. The additive matrix term must be
removed before any passage to decreasing
depths as in \eqref{eq:latredshort}. The
assertion at zero depth \eqref{eq:latredzero}
still needs identification of the limiting
fibre measure.

\subsection{Taylor conditions on a finite marked set}
\label{sec:lattaylor}

\sectionopening{In this subsection, we study polynomials with Taylor
conditions at a finite set of points: the Cauchy map
\eqref{eq:latcauchyjet}, the dimension count of
Lemma~\ref{c22:lem-jetcount}, the interpolation
Lemma~\ref{lem:latjetop}, and the comparison of
Lemma~\ref{lem:latjetwindow} between projected solution spaces and
products of the jet spaces $V_X(a,i)$. These are compared across residue
classes in Subsection~\ref{sec:latresidue}.}

Let $X\subset E$ be a finite set of $N>0$
points, with a subspace $M_a\subset E^b$
at each $a\in X$, where $b\ge1$.
Write $U_X$ for the
unmarked points, where $M_a=E^b$, and put
$\lambda_X=|U_X|/N$. Use positive integers
$m,D$ and normalize all ranks in this
subsection by dividing by $bD$, both
before and after reduction. The integer $D$
is the size of one block of Taylor coefficients.
Let $\mathcal S_X(R)$ consist of the $E^b$-valued
polynomials $P$ of degree $<RD$ such that
the first $mD$ coefficients of $P(a+T)$
belong to $M_a$ for every $a\in X$.
Set this space equal to zero for $R\le0$.
For $a\in U_X$ and an integer $i\ge0$ let
$V_X(a,i)$ be the space of the first $D$
Taylor coefficients at $a$ of members of
$\mathcal S_X(iN+1)$. Then $rV_X(a,i)\le1$,
these spaces increase in $i$, and they are
full if $i N\ge m(N-|U_X|)$. Indeed impose
zeros of order $mD$ at all marked points
by a product of linear factors. Its Taylor
series at $a$ is a unit, so the remaining
factor of degree $<D$ can give any prescribed
first block.

For integers $0\le\alpha,l\le m$ put
$A=\alpha D$, $M=mD$ and $L=lD$.
Take a nonzero $\rho\in E$ and set
$Q_a(X_0)=\prod_{b'\in X\setminus\{a\}}(X_0-b')^A$.
Let $\mathcal C_{\alpha}$ be the image of
all vector polynomials of degree $<AN$ under
\begin{equation}\label{eq:latcauchyjet}
       P\longmapsto
       \left(\frac{P(a+\rho T)}{Q_a(a+\rho T)}
                              \bmod T^M\right)_{a\in X}.
\end{equation}
The division is over $E$, since the denominator
has nonzero constant term. Each polynomial
has a unique expression
\[
        P(X_0)=\sum_{a\in X}Q_a(X_0)
                               P_a((X_0-a)/\rho),\qquad
                               \deg P_a<A .
\]
For $A>0$ reduce at each point modulo
$(X_0-a)^A$ to determine $P_a$. The resulting
difference is divisible by the product of
all these powers, hence zero by degree. The
case $A=0$ has zero domain. Thus in the
coordinates $P_a$ the diagonal blocks of
the map are inclusions on the first $A$
coefficients. A column $T^u$ at point
$b'\ne a$ contributes the expansion of
$T^A(T+(a-b')/\rho)^{u-A}$. In particular
the off-diagonal rows before $A$ are zero.
For $0\le j<M-A$ and $0\le s<A$ its entry
in row $A+j$, column $u=A-1-s$ is
\begin{equation}\label{eq:latcauchyentry}
          (-1)^j\binom{j+s}{j}
                     \left(\frac{\rho}{a-b'}\right)^{j+s+1}.
\end{equation}
This follows by expanding the negative
power, or multiplying $s+1$ copies of the
geometric series. The matrix acts identically
on the $b$ vector coordinates. Its first
$A$ rows at each point give a left inverse.

Let $\mathcal O_l$ require all $M$ coefficients
at marked points to be in their respective
marks and the first $L$ coefficients at
unmarked points to be zero. Put
$S_{\alpha,l}=\mathcal C_\alpha\cap\mathcal O_l$.

\begin{lemma}\label{c22:lem-jetcount}
For $0\le\alpha,l\le m$,
\begin{equation}\label{eq:latjetcount}
           r S_{\alpha,l}=r\mathcal S_X(\alpha N-l|U_X|).
\end{equation}
\end{lemma}
\begin{proof}
The conditions at unmarked points
require division of $P$ by
$\prod_{a\in U_X}(X_0-a)^L$. The factor
removed is a unit at the marked points,
where multiplication by a scalar unit and
the variable change $T\mapsto\rho T$ preserve
the constraints in either direction. The
degree bound after division is exactly
$(\alpha N-l|U_X|)D$. A nonpositive bound
allows only zero.
\end{proof}

Let $k\ge1$ with $l+k\le m$. Denote by
$\mathcal P_l$ the projection at unmarked
points onto the $k$ blocks beginning at
coefficient $L$. The kernel on $S_{\alpha,l}$
is $S_{\alpha,l+k}$. To control the image
we need a simultaneous interpolation fact.

\begin{lemma}\label{lem:latjetop}
Let $H=kD$ and $a\in U_X$. On the first
$H$ Taylor coefficients at $a$ prescribe
a scalar linear operation preserving each
subspace divisible by $T^i$, acting in the
same way on each vector coordinate. Given
a marked solution $F$ of degree $<B$, with
$B>0$, there is a marked solution of degree
$<B+HN$ whose first $H$ Taylor coefficients
at $a$ are the prescribed transform of
those of $F$, with zeros of order $H$ at
every other point of $X$.
\end{lemma}
\begin{proof}
Multiply at the end by
$G(X_0)=\prod_{c\ne a}(X_0-c)^H$, with
$c$ ranging over $X$. Incorporate the
inverse of $G(a+T)$ modulo $T^H$ into the
prescribed value. Write $\mathcal A$ for
this modified operation. It still preserves
the divisibility filtration. Let
$\partial^{[v]}P(T)$ be the coefficient of
$Y^v$ in $P(T+Y)$. Before multiplying by
$G$, use the polynomial in $T=X_0-a$
\[
   \sum_{u,v=0}^{H-1}
   [\,\mathcal A(T^u)(-T)^v\,]_{<H}
               \,\partial^{[v]}\partial^{[u]}F(a+T),
\]
where brackets retain degrees below $H$.
Indeed $\sum_{v=0}^{H-1}(-T)^v\partial^{[v]}P(T)$
is $P(0)$ modulo $T^H$, by Taylor expansion
at $-T$. Applying this to the inner
derivatives gives exactly the transformed
jet. The multiplier in a summand vanishes
if $u+v\ge H$. Therefore the total order
of differentiation is at most $H-1$.
At every marked point the original polynomial
modulo its mark vanishes to order $M$.
The differentiated polynomial modulo the
same mark vanishes to order at least
$M-H$, which the final multiplication
restores to at least $M$. The remaining
unmarked points acquire the required zeros.
The truncated multipliers have degree below
$H$ and $G$ has degree $H(N-1)$, giving
the claimed bound.
\end{proof}

\begin{lemma}\label{lem:latjetwindow}
Take integers $i\ge0$, $q_0$ with
\[
                 l\lambda_X+k<q_0\le l\lambda_X+4k .
\]
If $\alpha=i+q_0\le m$, then
\[
      \prod_{a\in U_X}V_X(a,i)^k
       \ \le\ \mathcal P_l S_{\alpha,l}
       \ \le\ \prod_{a\in U_X}V_X(a,i+5k)^k .
\]
If $i+q_0\ge m$, the spaces $V_X(a,i+5k)$
are full.
\end{lemma}
\begin{proof}
\proofstep{The lower inclusion}
After the division in \eqref{eq:latjetcount}
the $\mathcal P_l$-component at $a$ is an invertible filtered
linear transform of the first $kD$ coefficients
of the quotient polynomial $F$ at $a$.
Indeed this involves multiplication by a
unit, including $\rho^L$ and the factors at
the other unmarked points, and the invertible
scaling of the local variable. Write
$B=(\alpha N-l|U_X|)D$ for the available
degree bound. The strict lower bound on
$q_0$ implies $B\ge(iN+1)D+kDN$, by
integrality. Given any member of $V_X(a,i)$,
take a polynomial realizing it. Extract its
first block and place this in any one of
the $k$ blocks with zeros elsewhere, then
apply the inverse of this component transform.
All these operations preserve divisibility
by each $T^j$. Lemma~\ref{lem:latjetop}
produces the required solution of degree
$<B$, giving a single prescribed block and
zero in every other coordinate of $\mathcal P_l$.
Sum these solutions.

\proofstep{The upper inclusion}
Take a solution of degree $<B$.
Apply the component transform at a fixed $a$
and retain a single block, say the one in
positions $jD,\ldots,(j+1)D-1$ with $0\le j<k$.
The projection leaving this block in place
is filtration preserving. Apply the lemma
and divide the resulting polynomial by
$(X_0-a)^{jD}$. This is an exact division
and preserves all marked conditions since
$a$ is unmarked. The required block has
become the first one, and the degree is
less than $B+kDN\le(i+5k)ND$. This proves
the upper inclusion. Finally if $i+q_0\ge m$,
then $i+5k\ge m-l\lambda_X+k\ge m(1-\lambda_X)$,
proving the last assertion.
\end{proof}

\subsection{Comparison across residue classes}
\label{sec:latresidue}

\sectionopening{In this subsection, we compare the Taylor conditions of
Subsection~\ref{sec:lattaylor} on $X$ with those computed separately on
the residue classes of $X$ at a prime $\mathfrak p$.
Lemma~\ref{lem:latmultipole} compares the Cauchy images,
Lemmas~\ref{c22:lem-taycost} and~\ref{c22:lem-jetbounds} bound the
reduction defects by Subsection~\ref{sec:latredfinite}, and
Theorem~\ref{thm:latjetdist} compares the jet spaces. The result is
averaged in Section~\ref{sec:latbox}.}

Partition $X$ into classes $\mathcal D$ by
$\operatorname{ord}_{\mathfrak p}(a-b')\ge e_0$,
where $e_0\in\Z$ is fixed. Marks restrict to
each class. Suppose $\operatorname{ord}_{\mathfrak p}\rho
\ge e_0$ and $\rho/(a-b')$ is integral at
$\mathfrak p$ for distinct points. Denote
by $\mathcal C_\alpha^{\rm sep}$ the direct
product of the Cauchy images computed
separately on the classes using the same
$\rho$. Use the normalized ranks at integer
depth $t$ above $\mathfrak p$ as in the last
subsection. Write $\operatorname{dist}$ for
the distance $2r(U+V)-rU-rV$ there.

\begin{lemma}\label{lem:latmultipole}
At depth $t$ we have
\[
   \operatorname{dist}(\overline{\mathcal C_\alpha},
                   \overline{\mathcal C_\alpha^{\rm sep}})
        \le \frac{2(t-1)}{D}\,\#\mathcal D .
\]
\end{lemma}
\begin{proof}
\proofstep{The off-class entries}
Both matrices are integral at this prime
and have identity projections, so the
reductions of their images are the images
of their reductions. In each source class
choose a centre $c$ belonging to the class.
For a target point $a$ outside this class
consider the rows of \eqref{eq:latcauchyentry}.
Put $x=(b'-c)/(a-c)$ for $b'$ in the
class. Both $\rho/(a-c)$ and $x$ have
valuation at least one. Modulo $\pi^t$
the off-class entry of row $A+j$ and
column $A-1-s$ is given by the sum over
$0\le l<t-1$ of
\begin{equation}\label{eq:latmoments}
   \left[(-1)^j\binom{j+l}{j}
          \left(\frac{\rho}{a-c}\right)^{j+l+1}\right]
   \left[\binom ls\left(\frac{b'-c}{\rho}\right)^{l-s}\right],
\end{equation}
with the second factor zero if $l<s$.
Indeed the term with $l=s+v$ equals
\[
  (-1)^j\binom{j+s}{j}
    \left(\frac{\rho}{a-c}\right)^{j+s+1}
                    \binom{j+s+v}{v} x^v .
\]
Summing gives the expansion of $(1-x)^{-j-s-1}$
times the first three factors independent of
$v$. Every omitted term has valuation at least
$j+s+1+\max(t-1-s,0)\ge t$. This computation
also works by formal expansion truncated
modulo $x^t$.

\proofstep{Moment conditions}
The second bracket in \eqref{eq:latmoments}
need not be integral. For source columns
$w_{b',A-1-s}$ the moments on the class
$B$ centred at $c$ are
\[
  \sum_{b'\in B}\ \sum_{\substack{0\le s<A\\ s\le l}}
   \binom ls\left(\frac{b'-c}{\rho}\right)^{l-s}
                       w_{b',A-1-s}\qquad(0\le l<t-1).
\]
Take the kernel of
these $t-1$ moment maps for each class on
each vector coordinate over $E$ before
reduction. The simultaneous kernel has
codimension at most $b(t-1)\#\mathcal D$.
On its integral vectors the two matrices
agree modulo $\pi^t$ by the calculation of
the error. The reduction of this kernel
retains its rank and both matrices are
injective there by the identity projection.
The intersection of the two reduced images
thus has rank at least their common rank
minus $(t-1)\#\mathcal D/D$ after normalization.
This proves the inequality.
\end{proof}

\paragraph{The defect of a reduced intersection.}
Use a bar for reduction at the prime and
depth under discussion. Put
\[
  Z_{\alpha,l}=\overline{\mathcal C_\alpha}
                             \cap\overline{\mathcal O_l},\qquad
          \delta_{\alpha,l}=rZ_{\alpha,l}-r S_{\alpha,l}\ge0 .
\]
The inequality holds since $\overline{S_{\alpha,l}}
\le Z_{\alpha,l}$. If $\rho$ is replaced by
$\rho'$ of the same valuation at the prime,
the change of variable $T\mapsto(\rho'/\rho)T$
induces integral automorphisms on the reduced
coefficients and preserves the constraint
space. Thus the defect does not change.
It is nonincreasing as the integer depth $t$
increases. Indeed it equals the loss of
rank of the sum upon separate reduction, hence
by \eqref{eq:latfiniteorders} for addition
it equals
\[
        \frac{1}{bDt}\sum_i\min(t,e_{\mathfrak p,i}).
\]

For $R\ge0$ call $\rho$ a radius of size $R$
on $X$ if each $\rho/(a-b')$ for distinct
points is integral at all finite primes
and has modulus at most $e^R/2$ at each
archimedean embedding.

\begin{lemma}\label{c22:lem-taycost}
Let $\rho$ be a radius of size $R$ on $X$.
For positive depths
$\Delta_{\mathfrak p}$ at finitely many primes
take $t_{\mathfrak p}=\lceil D\Delta_{\mathfrak p}/
\log N\mathfrak p\rceil$. Then
\begin{align}
 \sum_{\mathfrak p}\Delta_{\mathfrak p}
                \delta_{\alpha,l}(\mathfrak p,t_{\mathfrak p})
  &\le d R m^2 N
       +\frac{d N m}{2D}\log(NmD)
       +\frac{m}{bD}\sum_{a\in X}\mathcal H(M_a).
                                          \label{eq:lattaycost}
\end{align}
\end{lemma}
\begin{proof}
By \eqref{eq:latfiniteadd}, the left side is at most
$(\mathcal H(\mathcal C_\alpha)+\mathcal H(\mathcal O_l))/(bD^2)$.
The latter constraint space has height at most
$mD\sum_a\mathcal H(M_a)$ by additivity
of heights on direct products. In the
matrix \eqref{eq:latcauchyentry} every
archimedean entry has modulus at most $e^{RmD}$
since $\binom{j+s}{j}\le 2^{j+s}$ and
$j+s+1\le mD$. At every finite prime the
entries are integral and the identity minor
has norm one. At each embedding each scalar
column has Euclidean norm at most
$\sqrt{NmD}\,e^{RmD}$. Multiplying these
bounds on column lengths bounds the exterior
norm by orthogonalization. Use $N\alpha D$
columns and then take $b$ disjoint copies.
This proves \eqref{eq:lattaycost} with no
dependence on $\log b$.
\end{proof}

Use the superscript $\mathrm{sep}$ throughout
for the spaces or ranks computed on separate
classes and combined by direct product or
addition. In particular
$\delta^{\rm sep}_{\alpha,l}=\sum_{B\in\mathcal D}\delta^B_{\alpha,l}$.
Write
\[
 \begin{aligned}
  F_{\alpha,l}(t)&=\operatorname{dist}(Z_{\alpha,l},
                                            Z^{\rm sep}_{\alpha,l}),\\
  L_{\alpha,l}&=r S^{\rm sep}_{\alpha,l}-r S_{\alpha,l},\\
  D_{\alpha,l}(t)&=\delta_{\alpha,l}(t)+\delta^{\rm sep}_{\alpha,l}(t).
 \end{aligned}
\]
Here $L_{\alpha,l}$ is a signed
difference before reduction. Suppose each
class has at least $s_0>0$ points and has
a radius of size at most $h_0^2 s_0\log q$
with the valuation of $\rho$ at $\mathfrak p$.
For $h'\ge h_0>0$ put
$t'=\lceil D h' m s_0\rceil$,
$t_0=\lceil D h_0 m s_0\rceil$.
Assume
\begin{equation}\label{eq:latneutralmarks}
        \sum_{a\in X}\mathcal H(M_a)=o(bD)
                       \qquad(D\to\infty).
\end{equation}
Here $X,m,\mathfrak p,s_0,h_0$ are fixed.
The marks may vary with $D$, with the set
of unmarked points fixed.

\begin{lemma}\label{c22:lem-jetbounds}
Under these assumptions,
\begin{align}
 F_{\alpha,l}(t')&\le 2h'm N,                  \label{eq:latjetfar}\\
 |\delta_{\alpha,l}(t_0)-L_{\alpha,l}|
             &\le(d+2)h_0mN+o(1),            \label{eq:latjetloss}\\
 D_{\alpha,l}(t')&\le L_{\alpha,l}
                            +(2d+2)h_0mN+o(1).  \label{eq:latjetdef}
\end{align}
\end{lemma}
\begin{proof}
For the first line, intersection with the
same constraint space contracts distance
by restricting both directed excesses to
that space. Apply Lemma~\ref{lem:latmultipole}
and $\#\mathcal D\le N/s_0$. For the second
line use the single-prime estimate
of Lemma~\ref{c22:lem-taycost} on each class with
$\Delta_{\mathfrak p}=h_0ms_0\log q$ and
its own radius. The sum of the defects at
$t_0$ on the classes is at most
$d h_0mN+o(1)$. We may use the common
$\rho$ by the invariance under a unit.
Now
\[
      \delta_{\alpha,l}-L_{\alpha,l}
        =\delta^{\rm sep}_{\alpha,l}
                       +r Z_{\alpha,l}-r Z^{\rm sep}_{\alpha,l}.
\]
Apply the first line at $h'=h_0$. For the
third line add the class defects at $t_0$
and then use monotonicity for the larger
depth.
\end{proof}

\paragraph{A telescoping comparison of projections.}
Let $m=gk$ with $g,k\ge1$. Suppose
\begin{equation}\label{eq:latjetshare}
       |\lambda_B-\lambda_X|\le 1/g\qquad(B\in\mathcal D).
\end{equation}
Define the normalized count and its change
by
\[
 \begin{aligned}
 C_X&=\frac{1}{m^2(g+1)N}
                 \sum_{\alpha=0}^{m-1}\sum_{a=0}^g rS_{\alpha,ak},\\
 \mathcal D_X&=\sum_{B\in\mathcal D}\frac{|B|}{N}C_B-C_X
      =\frac{\sum_{\alpha<m}\sum_{a=0}^g L_{\alpha,ak}}
                   {m^2(g+1)N}.
 \end{aligned}
\]
Here $\alpha<m$ means $0\le\alpha<m$. The count lies in
$[0,1]$ since each normalized rank is at
most $mN$. In particular \eqref{eq:latjetloss}
and nonnegativity of defect imply
$\mathcal D_X\ge-(d+2)h_0-o(1)$ without
using \eqref{eq:latjetshare}.

\begin{theorem}\label{thm:latjetdist}
Under the assumptions of this subsection,
write $B(a)$ for the class of $a$. Then
at depth $t'$ we have
\begin{align}
  &\frac1{Nm}\sum_{a\in U_X}\sum_{i=0}^{m-1}
         \operatorname{dist}
             (\overline{V_X(a,i)},\overline{V_{B(a)}(a,i)})
                                                       \nonumber\\
  &\qquad\le
        \frac{10}{g}+2h'
              +2(g+1)\big(\mathcal D_X+(2d+2)h_0\big)+o(1).
                                                 \label{eq:latjetdist}
\end{align}
Here $o(1)$ is as $D\to\infty$ with $m,g$ fixed.
\end{theorem}
\begin{proof}
\proofstep{Projections}
For a projection $P$ on a set of coordinates
in the reduced space and submodules $Y,Z$,
\[
 \operatorname{dist}(PY,PZ)
   \le\operatorname{dist}(Y,Z)
         -\operatorname{dist}(Y\cap\ker P,Z\cap\ker P).
\]
Indeed, $PY+PZ=P(Y+Z)$, and the kernel on
the sum contains the sum of the kernels.
Use rank-nullity in the distance formula.
On $Z_{\alpha,l}$ the kernel of
$\mathcal P_l$ is exactly $Z_{\alpha,l+k}$,
by the explicit coordinate constraints.
This holds also on the separate classes.
Thus the distance between the two projected
reduced solution spaces is at most
$F_{\alpha,l}-F_{\alpha,l+k}$, a nonnegative
quantity.

\proofstep{Reduction defects}
There is an additional error in passing from
$\mathcal P_l Z_{\alpha,l}$ to
$\overline{\mathcal P_l S_{\alpha,l}}$.
The directed excess of the former over the
latter is at most $\delta_{\alpha,l}$, since
$\mathcal P_l\overline{S_{\alpha,l}}\le
\overline{\mathcal P_l S_{\alpha,l}}$.
Their rank difference in the same order
is $\delta_{\alpha,l}-\delta_{\alpha,l+k}$
by rank-nullity before and after reduction.
The distance is twice the directed excess
minus this rank difference. It is therefore
at most $\delta_{\alpha,l}+\delta_{\alpha,l+k}$.
Applying the same reasoning on the separate
classes gives
\begin{align}
 \operatorname{dist}\big(\overline{\mathcal P_l S_{\alpha,l}},
                    \overline{\mathcal P_l S^{\rm sep}_{\alpha,l}}\big)
 \le F_{\alpha,l}-F_{\alpha,l+k}
                     +D_{\alpha,l}+D_{\alpha,l+k}.
                                               \label{eq:latjetproj}
\end{align}

\proofstep{The inclusions of Lemma~\ref{lem:latjetwindow}}
Fix $l=ak$ with $0\le a<g$ and put
$q_0=\lfloor l\lambda_X\rfloor+2k+1$.
Then both inequalities on $q_0$ in
Lemma~\ref{lem:latjetwindow} hold for the
whole set and for every class. Indeed
$l|\lambda_X-\lambda_B|\le k$ and
$3k+1\le4k$. At each $i$ with
$\alpha=i+q_0<m$, use the lemma on both
sides of \eqref{eq:latjetproj}. The distance
between $\overline{\mathcal P_l S_{\alpha,l}}$ and the product
of the reduced lower spaces is at most the
rank difference of the two bounding products,
since reduction preserves ranks and inclusions.
On the whole set this difference is
\[
     k\sum_{x\in U_X}
                   \big(rV_X(x,i+5k)-rV_X(x,i)\big)
\]
and there is the analogous expression with
$B(x)$ in place of $X$. For $i+q_0\ge m$
the upper products are both full, so these
same two rank differences suffice without
the term from \eqref{eq:latjetproj}.
For each point the sum of the parenthesized
differences over $0\le i<m$ is at most
$5k$, by cancellation and the unit rank
bound. The distance for a product is the
sum of the distances, so a repeated block
contributes $k$ times its distance.

\proofstep{Summation}
Let $\mathcal S$ be the double sum on the
left of \eqref{eq:latjetdist} before division
by $Nm$. Summing over $i$ gives
\[
 k\mathcal S\le
  \sum_{\alpha<m}
   (F_{\alpha,l}-F_{\alpha,l+k}+D_{\alpha,l}+D_{\alpha,l+k})
                      +10Nk^2 .
\]
The first sum may use all $\alpha$ since
every term is nonnegative. Now sum over
$0\le a<g$. For each $\alpha$ the terms
in $F$ telescope to at most $2h'mN$,
by \eqref{eq:latjetfar}, and each term
in $D$ occurs at most twice. Apply
\eqref{eq:latjetdef}, use the formula for
$\mathcal D_X$ and divide by $Nm^2$.
Since $gk^2/m^2=1/g$ this gives
\eqref{eq:latjetdist}. More precisely, one
may take the last error there to be
\[
 \frac{4(g+1)}{mNh_0s_0\log q}
   \left(\frac{dN}{2D}\log(NmD)+
                    \frac{1}{bD}\sum_{a\in X}\mathcal H(M_a)\right).
\]
Indeed the parentheses divided by
$h_0s_0\log q$ bound the excess error in
the sum of class defects in
\eqref{eq:latjetloss}. It occurs twice in
\eqref{eq:latjetdef}.
\end{proof}

\section{Averaging over an adelic box and two obstructions}\label{sec:latbox}

\sectionopening{In this section, we prove the uniform estimates at the primes used in
the construction, continuing Section~\ref{sec:lattaylorres}. We average over
an adelic box, prove the prime comparison uniform in the power
(Proposition~\ref{prop:latboxcomp} and Theorem~\ref{thm:latboxfine}), and
bound the height of Taylor values after replacement (Lemma~\ref{lem:latboxheight}).
Theorems~\ref{thm:latwronskian} and~\ref{thm:latcarry} give two obstructions
to nonconstant tests by finite-dimensional marks.}

\subsection{Averaging over an adelic box}
\label{sec:latboxaver}

\sectionopening{In this subsection, we set up the average over an adelic
box: the lattice point count of Lemma~\ref{c22:lem-boxcount}, the
recentring identity of Lemma~\ref{c22:lem-recenter}, a common radius for
all the sets $X_y(z)$ (Lemma~\ref{lem:latboxradius}), the two observables
$C_{g,k}$ and $W_{m,D}$ built from Subsection~\ref{sec:latresidue}, and
their continuity in $y$ (Lemma~\ref{lem:latboxnear}). These are used in
Subsections~\ref{sec:latuniformprime} and~\ref{sec:latlowvalue}.}

We work with one number field $E$ at a time, with ordinary vector spaces
over $E$ and reductions of their lattices.

Use additive Haar measure on $\A_E$ for which
$\A_E/E$ has volume one. The diagonal copy is
discrete and cocompact by
\cite[Theorem 25.12]{Sut25}. Write $|y|$ for
the module of multiplication by an idèle
$y$, the product of the absolute values used
in Subsection~\ref{sec:latredfinite}, and write
\[
  C_E=\A_E^\times/E^\times,\qquad
  x(y)=-\log|y|.
\]
The section of $x$ given by the common positive
archimedean factor $e^{-x/d}$ and finite
entries one gives $C_E=\R\times C_E^1$.
Here $C_E^1$ is compact
\cite[Lemma 26.7 and Theorem 26.8]{Sut26}.
In additive coordinates put
\[
  Q=\{z:\|z_\infty\|\le1,\ z_f\in\widehat{\cO}_E\},
  \qquad X_y(z)=\{a\in E:z+ya\in Q\},
  \qquad \rho_0=\tfrac12\operatorname{vol}Q ,
\]
where the norm is the maximum modulus.
Write $\mathbb E_Q$ for expectation under
normalized Haar restriction to $Q$. For
fixed $y$ and $z\in Q$ the set $X_y(z)$
contains zero and is contained in the finite
set $E\cap y^{-1}(Q-Q)$.

Here and below a variable in a set such as
$\{a:z+ya\in B\}$ runs over $E$.

\begin{lemma}\label{c22:lem-boxcount}
For a fixed relatively compact Borel set $B$
with Haar-null boundary,
\begin{equation}\label{eq:latboxcount}
 |y|\#\{a:z+ya\in B\}\ \longrightarrow\
                  \operatorname{vol}B\quad (|y|\to0)
\end{equation}
uniformly in $z$.
\end{lemma}
\begin{proof}
Choose a relatively compact measurable
fundamental domain $F$ for $E$. Take the
inverse images of pieces of a finite Borel
partition on the compact quotient in
relatively compact open sets on which the
projection is injective. Such a partition
exists by discreteness, openness of the
projection and a finite subcover. Similarly
the norm-one classes admit representatives
in a fixed compact set of idèles. We can
therefore multiply $y$ by an element of
$E^\times$ so its norm-one factor belongs
to this set. This leaves $yE$ unchanged.
For any fixed neighborhood of zero the
domain $yLF$ for $yE$ lies in it once
a positive integer $L$ is chosen sufficiently
divisible and then $|y|$ sufficiently small.
Indeed the finite parts of all products of
the compact representatives with $\overline F$
form a compact set of finite adèles, taken
into any prescribed open subgroup by a
single $L$. To see this, use an open subgroup
of the form $n\widehat{\cO}_E$ inside it
and cover the compact set by finitely many
sets $j^{-1}\widehat{\cO}_E$ with positive
integers $j$. At infinity the remaining
factor is $|y|^{1/d}$. Each translated
cell has volume $|y|$ by the product formula.
Taking the union of cells at points of
$B$ sandwiches the left side of
\eqref{eq:latboxcount} between the volumes
of an inner and an outer neighborhood.
For a decreasing countable symmetric
neighborhood basis with compact closures
these volumes converge to the volumes of
the interior and closure, which agree.
\end{proof}

\begin{lemma}\label{c22:lem-recenter}
For bounded measurable $f$,
\begin{equation}\label{eq:latrecenter}
  \mathbb E_Q\frac1{|X_y(z)|}\sum_{a\in X_y(z)}
        f(z+ya)=\mathbb E_Q f(z).
\end{equation}
\end{lemma}
\begin{proof}
On each overlap translate $z$ by $ya$. This sends
the index $a$ to $-a$ for the reverse move,
and $X_y(z+ya)=X_y(z)-a$. The denominators
are thus unchanged and the sums are finite.
\end{proof}

\begin{lemma}\label{lem:latboxradius}
For every $y$ with $\delta=|y|\le1$ there is
one radius $\rho(y)\in E^\times$ of size
$R_E/\delta$ for all the sets $X_y(z)$,
with $R_E\ge1$ depending only on the field.
For all primes of sufficiently large norm
$q$, uniformly in $y$ and $j\ge0$,
\[
 \ord_{\mathfrak p}\rho(y\pi_{\mathfrak p}^j)
  =\ord_{\mathfrak p}\rho(y)
  =\lfloor\log_q(2^d/\delta)\rfloor
     -\ord_{\mathfrak p}y_{\mathfrak p}.
\]
Here $\pi_{\mathfrak p}$ denotes the idèle
of a local uniformizer at that prime and
ones elsewhere.
\end{lemma}
\begin{proof}
\proofstep{A bound for $P$}
Put $T=2^d/\delta$ and
\[
 L_v=\lfloor\log_{q_v}T\rfloor,\qquad
 P=\prod_{v\text{ finite}} q_v^{L_v}
 \qquad (q_v=N\mathfrak p_v).
\]
For every rational prime $p$ there are at
most $d$ places over $p$, with
$q_v=p^{f_v}$ and $f_v L_v\le\lfloor\log_p T\rfloor$
\cite[Theorem 3.34]{ANT}. Hence
$\log P\le d\psi(T)$ with
$\psi(T)=\sum_{p^a\le T,\ a\ge1}\log p$.
For integral $n\ge1$ each power in $(n,2n]$
contributes one to the corresponding prime
valuation of $\binom{2n}{n}$ by the factorial
formula, all other contributions being
nonnegative. Thus $\psi(2n)-\psi(n)\le
2n\log 2$. Summing to the next power of
two gives $\psi(T)\le4T\log2$.

\proofstep{Choice of $\rho$}
Choose $A\ge1$ depending only on $E$.
Seek a nonzero $\rho\in E$ with
\[
 \ord_v(y_v\rho)\ge L_v\quad(v\text{ finite}),
 \qquad |y_\sigma\sigma(\rho)|\le
            (A\delta P)^{1/d}\quad(\sigma:E\hookrightarrow\C).
\]
The product of bounds in the adelic
absolute values for $\rho$ is $A$, counting
the pair of conjugate embeddings separately.
Thus taking $A$ above the constant in
\cite[Lemma 25.14]{Sut25} gives such a $\rho$.
By the product formula the integer
$\prod_{v\text{ finite}}q_v^{\ord_v(y_v\rho)-L_v}$
is at most $A$. Consequently equality holds
in every finite order condition with $q_v>A$.
Multiplication of $y$ by $\pi_{\mathfrak p}^j$
replaces $T$ by $Tq^j$ and adds $j$ to
both $L_{\mathfrak p}$ and $\ord_{\mathfrak p}y_{\mathfrak p}$.

\proofstep{Integrality}
For any nonzero difference $u$ in $X_y(z)-X_y(z)$,
$yu$ is finite integral with all archimedean
moduli at most two. Its module is $\delta$.
Thus $\ord_v(y_vu)\le L_v$ at every finite
place and $|y_\sigma\sigma(u)|\ge\delta/2^{d-1}$
at each embedding. It follows that $\rho/u$
is integral with
\[
    2|\sigma(\rho/u)|\le T(A\delta P)^{1/d}.
\]
The bound on $\log P$ proves the claim
after increasing $R_E$.
\end{proof}

\paragraph{Markings and the two observables.}
Give $Q$ a finite Borel partition
$Q=\bigsqcup_{l\in\mathcal L}Q_l$, called
a marking, depending only on $z_\infty$
and $z_f\bmod J\widehat{\cO}_E$ for a fixed
positive integer $J$. Require that at
each residue the archimedean boundaries have
measure zero. To each $l\in\mathcal L$
associate a subspace $M_l\subseteq E^b$
depending on $D$, where $b=b_D\ge1$, with
$M_l=E^b$ for exactly one index $l_\infty$,
and require
$Q_{l_\infty}=\{z\in Q:\|z_\infty\|>1/2\}$.
Assume $\mathcal H(M_l)=o(bD)$ for every $l$.
The mark at $a\in X_y(z)$ is $M_l$ for
$z+ya\in Q_l$. This satisfies
\eqref{eq:latneutralmarks} for fixed $y$
uniformly in $z\in Q$. By \eqref{eq:latboxcount}
\begin{equation}\label{eq:latboxshare}
  |X_y(z)|\ge\rho_0/|y|\quad\text{eventually},
  \qquad \lambda_{X_y(z)}\longrightarrow1-2^{-d}
\end{equation}
uniformly in $z$ as $|y|\to0$.

For $g,k\ge1$, $m=gk$, use the count $C_X$
of Subsection~\ref{sec:latresidue}. Pass once
to a common subsequence in $D$ on which all
these counts for all finite nonempty marked
subsets of $E$ converge. This is possible
by boundedness and countability, including
all $g,k$. Write
\[
  C_{g,k}(y)=\lim_D\mathbb E_Q C_{X_y(z)} .
\]
For fixed $y$ the expectation is a finite
sum, since only finitely many marked sets
can occur. The counts are unchanged under
a common affine change of the points, with
the marks transported. Indeed by
\eqref{eq:latjetcount} they use only
section dimensions, and affine substitution
preserves the degree bound and transforms
the jets by invertible scalar operations.
In particular $C_{g,k}$ descends to $C_E$.

For the second observable take $m\ge1$
and set
\[
 W_{m,D}(y,z)=
 \begin{cases}
  \displaystyle\bigoplus_{0\le i<m}V_{X_y(z)}(0,i)
                    &\text{if }\|z_\infty\|>1/2,\\
  0                  &\text{otherwise}.
 \end{cases}
\]
Here and below the summands use the same
ordering at all arguments. Divide ranks
for $W$ by $mbD$. Hence the distance of two
such sums is the mean of the distances in
the individual blocks. This holds also
for their saturated reductions at any prime
and integer depth, since intersection with
the ambient lattice commutes with disjoint
direct sums. Write $d_*$ for any of these
normalized distances, including the original
one. Reduction contracts the original distance
by preservation of ranks and inclusions.

\begin{lemma}\label{lem:latboxnear}
For every $\eps>0$ there is a neighborhood
$V$ of one in $C_E$, containing the image
of the finite units congruent to one modulo
$J$ with trivial infinite component, and
a number $\beta>0$, such that if $|y|\le\beta$
and $y'/y$ has class in $V$, then
\[
 \begin{aligned}
  |C_{g,k}(y')-C_{g,k}(y)|&\le\eps,\\
  d_*(W_{m,D}(y',z), W_{m,D}(y,z))&\le\eps+4/m .
 \end{aligned}
\]
The choices are independent of $g,k,m,D$,
the reduction and the centre $z\in Q$.
\end{lemma}
\begin{proof}
\proofstep{Principal rescaling}
Replace $y$ by $cy$, with $c\in E^\times$.
Then $X$ is replaced by $c^{-1}X$. At the
point $0$, substitution multiplies
the Taylor coefficients at zero by
$1,c,\ldots,c^{D-1}$. This need not preserve
the local lattice. Nevertheless the new space
at $i$ is contained in the old one at $i+1$
by Lemma~\ref{lem:latjetop} with $H=D$ and
degree bound $(iN+1)D$ applied to the
diagonal operation. Interchanging the two
spaces gives the reverse inclusion with
the same shift. Both hold after reduction.
Each directed excess is bounded by the
corresponding rank increment. The sum over
$i$ is at most two before averaging.

\proofstep{Counts for two marked sets}
Compare two marked sets $X,X'$ of sizes
$N\ge N'>0$. Let $H$ be the number of points
with different membership or index, and
extend missing marks by the full space.
Write
\[
 \Delta=\frac1b\sum_{a\in X\cup X'}
     \big(2\dim(M_a+M'_a)-\dim M_a-\dim M'_a\big)
       \le H .
\]
In \eqref{eq:latjetcount} the two degree
parameters, measured in units of $D$ and
truncated below at zero, differ by at most
$2mH$ since $|N-N'|,\big||U_X|-|U_{X'}|\big|
\le H$. With fixed degree parameter the
normalized rank changes by at most $m\Delta$.
Indeed, imposing the other conditions lowers
the rank of a solution space by at most the
sum of the directed codimensions in the marks
repeated $mD$ times, divided by $bD$. Increasing the degree parameter
by one changes rank by at most one. Finally
the change of normalization changes the count
by at most $(N-N')/N$ since $r S'_{\alpha,l}\le mN'$.
Thus the counts differ by at most $4H/N$.

\proofstep{Jets for two marked sets}
At a common unmarked point $a$ let $A_j,B_j$
be the two jet spaces of the first $D$
coefficients for degree $<(j+1)D$. Write
$I_j$ for the image obtained by imposing
both sets of marked conditions. The kernel
of this jet evaluation on each solution
space is exactly the preceding solution
space multiplied by $(X_0-a)^D$, since the
multiplier is a unit at every marked point.
This includes $j=0$ with zero kernel.
Consequently for any integer $R>0$
\[
 \sum_{0\le j<R}d_*(A_j,B_j)
 \le \sum_{0\le j<R}(r A_j+r B_j-2r I_j)\le m\Delta .
\]
The last sum telescopes to the two losses
of section ranks at degree $<RD$ just
estimated, one in each direction.

For $iN\le j<(i+1)N$ the triangle inequality
bounds $d_*(A_{iN},B_{iN'})$ by $d_*(A_j,B_j)$
plus
$r A_j-r A_{iN}+r B_j-r B_{iN'}$.
In summing over $0\le j<mN$, any rank
increment of $A$ at $u$ occurs at most
$N-1$ times, since $iN<u\le j$ implies
$0\le j-u<N-1$. An increment of $B$
occurs at most $N-1+(m-1)(N-N')$ times
by the same argument using $iN'<u\le j$.
The total increase of either flag is at most
one. Dividing by $mN$ gives
\begin{equation}\label{eq:latboxlabel}
  \frac1m\sum_{i<m}d_*(A_{iN},B_{iN'})
     \le \frac{\Delta}{N}
        +\frac{2(N-1)+(m-1)(N-N')}{mN}.
\end{equation}
Here the ranks and distances of single
blocks have denominator $bD$.

\proofstep{The number $H$}
It remains to control $H$. Modulo principal
rescaling we can require $y'=uy$, with
$u_f$ integral units congruent to one
modulo $J$ and $u_\infty$ arbitrarily
close to one. These conditions project
to a neighborhood as in the assertion.
For $z\in Q$ the conditions $z+ya\in Q$ and
$z+y'a\in Q$ have the same finite part and,
when satisfied at the finite places, the
same residue. Indeed $y_f a$ must be
integral. If either point lies in $Q$, then
$\|y_\infty a\|\le 3$ for $u_\infty$
sufficiently close to one, and the two
archimedean points differ by at most
$3\|u_\infty-1\|$. Hence an exception
requires $z+ya$ to belong to a fixed
neighborhood of the union of the boundaries
of all the $Q_l$, including the box boundary,
with integral finite coordinates.
By compactness and boundary nullity
this neighborhood can be taken to be a
finite union of boxes times
$\widehat{\cO}_E$, with null boundary
and volume as small as desired, by first
choosing an open cover of small volume
and then shrinking the allowed displacement.
Equation~\eqref{eq:latboxcount} now gives
$H/N\le\eps/4$ for all sufficiently small
$|y|$, uniformly in $z$ and such $u$. Both
sides use the point $0$, and both vanish
if $\|z_\infty\|\le1/2$.
Apply the count bound and
\eqref{eq:latboxlabel}, together with the
error $2/m$ of the principal rescaling.
\end{proof}

\subsection{A prime comparison uniform in the power}
\label{sec:latuniformprime}

\sectionopening{In this subsection, we prove the equidistribution of
primes of degree one in $\R\times C_E^1$ (Lemma~\ref{lem:latboxprimes}) and
combine it with Theorem~\ref{thm:latjetdist} and
Subsection~\ref{sec:latboxaver} to compare the observables at $y$ and at
$y\pi_{\mathfrak p}^j$ uniformly in $j$ (Proposition~\ref{prop:latboxcomp}
and Theorem~\ref{thm:latboxfine}). The result is used in
Subsection~\ref{sec:latlowvalue}.}

Fix the field, and let $\kappa_{\mathfrak p}$
be the compact component of the class
of $\pi_{\mathfrak p}$ in $\R\times C_E^1$,
whose first component is $\log q$.
For the next lemma primes at finitely
many places may be omitted.

\begin{lemma}\label{lem:latboxprimes}
For every continuous compactly supported
function $f$ on $\R$ and continuous $w$
on $C_E^1$ we have
\begin{equation}\label{eq:latboxprimes}
 \sum_{f_{\mathfrak p}=1}\frac{\log q}{q}
   f(\log q-L)\,w(k^{-1}\kappa_{\mathfrak p})
 \ \longrightarrow\
   \int_{\R}f\,\int_{C_E^1}w
\end{equation}
as $L\to\infty$, uniformly in $k\in C_E^1$.
Here $f_{\mathfrak p}$ denotes absolute
residue degree, and the measures are
Lebesgue measure and Haar probability.
Consequently every translate $(L,k)V$ of
a fixed open neighborhood of one contains
a class of such a prime for all sufficiently
large $L$, uniformly in $k$.
\end{lemma}
\begin{proof}
\proofstep{Hecke characters}
First take a continuous unitary character
$\chi$ on $C_E^1$, extended trivially in
the real variable. This is a Hecke character
in the normalization with the norm twist
removed. Its finite components are unramified
outside a finite set. Indeed the unit circle
has a neighborhood of one containing no
nontrivial subgroup, and the preimage
contains all local units outside a finite set.
At each exceptional prime continuity likewise
kills a sufficiently deep principal unit
subgroup. This conductor need have no relation
to the level $J$. The compact component for
the section $\sigma$ of $x$ is
$\kappa_{\mathfrak p}=[\pi_{\mathfrak p}]
 \sigma(\log q)^{-1}$.
The Euler factor at an unramified place is
$(1-\chi(\kappa_{\mathfrak p})q^{-s})^{-1}$
in the local character convention evaluating
at a uniformizer. Replacing the character by
its inverse throughout accommodates the
inverse convention. Apply the rank-one pair
$\chi\times1$ in \cite[\S3.2, p.~8, (3.8)]{HT}
and \cite[p.~1, before Remark 1.2]{HB}.
The only possible pole on $\Re s=1$ is a
simple one at one for $\chi=1$, and there
are no zeros there. Indeed no nontrivial
norm twist is trivial on our real section.
It follows that the function
\[
 \sum_{f_{\mathfrak p}=1}
  \frac{\log q}{q^{1+s}}\chi(\kappa_{\mathfrak p})
                 -\frac{\mathbf1_{\chi=1}}s
\]
initially defined for $\Re s>0$ is holomorphic
across the imaginary axis. To see this, use
the negative logarithmic derivative at $1+s$.
The removed powers and primes of higher
degree converge normally for
$\Re(1+s)>1/2$, by comparison on smaller
closed half planes with
$\sum_p d^2(\log p)p^{-1-\delta}$ for some
$\delta>0$. The finitely many local changes
are holomorphic there by unitarity.

\proofstep{One character}
Apply the proof of \eqref{eq:testmeasure}
with $\mu=\sum_{f_{\mathfrak p}=1}
 q^{-1}\log q\,\chi(\kappa_{\mathfrak p})
 \delta_{\log q}$ and $b=\mathbf1_{\chi=1}$.
First take the trivial character, so the
estimate of the masses of unit intervals
there applies. For all characters the
variation is dominated by that same positive
measure. This gives both the growth bound
for the Fourier argument and the extension
to continuous compactly supported functions.
The character of $k^{-1}$ has modulus one,
so convergence is uniform in $k$.

\proofstep{Density of characters}
Finite linear combinations of
characters are uniformly dense in the
continuous functions here. Indeed all
irreducibles of the compact abelian group
are characters by simultaneous unitary
diagonalization, and the $L^2$ density
follows from \cite[Theorem 19.7]{Teleman}.
Convolve a continuous function with the
indicator of a small open neighborhood
divided by its positive measure. This
approximates the function uniformly by
uniform continuity. Approximate the
indicator with this normalization in
$L^2$ by finite character sums. The error
after convolution is uniformly small by
Cauchy--Schwarz. The uniform bound for
unit intervals then proves \eqref{eq:latboxprimes}.
For the last conclusion take nonnegative
continuous factors with positive integrals
supported in a product neighborhood inside
$V$.
\end{proof}

Write
$C=C_{g,k}$, $m=gk$, and
\[
   \Delta_{\mathfrak p}(y)
     = C(y/\pi_{\mathfrak p})-C(y).
\]

\begin{proposition}\label{prop:latboxcomp}
There is $\beta_E\in(0,1]$, depending only
on $E$, such that the following assertions
hold. For $h_0>0$ take $\mathfrak p\nmid J$
with $q$ sufficiently large in terms of
$E,h_0$ alone.
\begin{enumerate}
\item For $|x_0|\le\beta_E$, $j\ge0$,
\begin{equation}\label{eq:latonesided}
  C(x_0\pi_{\mathfrak p}^j)
              \le C(x_0)+(d+2)h_0 .
\end{equation}
\item For any finite set $S$ of such primes
and $y$ with $q|y|\le\beta_E$ for each,
\begin{equation}\label{eq:latweighted}
 h_0\rho_0\sum_{\mathfrak p\in S}
         \frac{\log q}{q}
           \big(\Delta_{\mathfrak p}(y)-(d+2)h_0\big)
       \le d R_E .
\end{equation}
\item Given $g\ge1$, by decreasing $\beta_E$
to a number $\beta_{E,g}>0$ independent
of the marking, for $|x_0|\le\beta_{E,g}$,
$y=x_0\pi_{\mathfrak p}^j$ and any $h'\ge h_0$,
put $t'=\lceil D h'm\rho_0/|x_0|\rceil$.
Then with $d_{\mathfrak p,t'}$ the normalized
reduced distance of the direct sums,
\begin{align}
  &\limsup_D\mathbb E_Q\,
      d_{\mathfrak p,t'}(W_{m,D}(y,z),W_{m,D}(x_0,z))
                                                    \nonumber\\
  &\hspace{4mm}\le 10/g+2h'
      +2(g+1)\big(C(x_0)-C(y)+(2d+2)h_0\big).
                                          \label{eq:latboxcomp}
\end{align}
All limits in $D$ are on the chosen subsequence
at fixed values of the remaining data.
\end{enumerate}
\end{proposition}
\begin{proof}
\proofstep{The classes}
Use \eqref{eq:latboxshare} to choose $\beta_E$
for the cardinality bound and $\beta_{E,g}$
for share error at most $1/(2g)$.
Set $y=x_0\pi_{\mathfrak p}^j$. On $X_y(z)$
use the partition of Subsection~\ref{sec:latresidue}
with $e_0=-\ord_{\mathfrak p}(x_0)_{\mathfrak p}$.
For $a\in X_y(z)$ put $z'=z+ya$.
The class containing $a$ is exactly
\begin{equation}\label{eq:latboxclass}
             B(a)=a+X_{x_0}(z')
\end{equation}
as marked sets. Indeed for $a+u$ the extra
condition is integrality of
$(x_0)_{\mathfrak p} u$ at $\mathfrak p$.
It implies integrality of $y_{\mathfrak p}u$
there and all other coordinates of $yu$
and $x_0u$ coincide. Their difference at
$\mathfrak p$ does not change the piece $Q_l$
containing the point, since $\mathfrak p\nmid J$.
Use $\rho(y)$ globally, and $\rho(x_0)$
on each class. Their orders at $\mathfrak p$
agree by Lemma~\ref{lem:latboxradius} and
are at least $e_0$. The class size is at
least $s_0=\rho_0/|x_0|$ and the class
radius has size at most $h_0^2s_0\log q$
on taking $h_0^2\rho_0\log q\ge R_E$.

\proofstep{The comparison}
By \eqref{eq:latrecenter}, applied with
$f(z')=C_{X_{x_0}(z')}$, the expected
weighted count of the classes at finite
$D$ is $\mathbb E_Q C_{X_{x_0}(z)}$.
Thus $\lim_D\mathbb E_Q\mathcal D_{X_y(z)}
=C(x_0)-C(y)$. The lower bound for the drop
preceding Theorem~\ref{thm:latjetdist}
gives \eqref{eq:latonesided}. Moreover, at
an unmarked point $a$ both jets in that
theorem are the respective jets at zero
at centre $z'$ by translation of the polynomial
variable. Translation does not scale any
Taylor coordinate. At a marked point both
observables at $z'$ are zero. Apply
\eqref{eq:latrecenter} to their distance
and use \eqref{eq:latjetdist}, since the
two share errors sum to at most $1/g$.
This proves \eqref{eq:latboxcomp}.

\proofstep{The weighted sum}
For \eqref{eq:latweighted} take the same
$y$ at every prime and $x_0=y/\pi_{\mathfrak p}$.
The empty sum is harmless, so suppose $S$
nonempty. The global radius has size
$R_E/|y|$ and is the same for all primes.
In \eqref{eq:lattaycost} use
$\Delta_{\mathfrak p}=h_0m\rho_0\log q/(q|y|)$
as depth parameter, distinct from the
count difference $\Delta_{\mathfrak p}(y)$.
Thus $t_{\mathfrak p}$ is exactly $t_0$ of
\eqref{eq:latjetloss} on the corresponding
classes. Divide \eqref{eq:lattaycost} by
$m^2N/|y|$ and average over $\alpha<m$
and $l=ak$, $0\le a\le g$. By
\eqref{eq:latjetloss} the resulting mean
of $\delta_{\alpha,l}(\mathfrak p,t_0)/(mN)$
is at least the drop for this prime minus
$(d+2)h_0+o(1)$. Take expectation over $Q$,
then let $D$ tend to infinity. The errors
vanish for these finitely many marked sets
and primes. This proves \eqref{eq:latweighted}.
\end{proof}

\begin{theorem}\label{thm:latboxfine}
For each fixed $g,k$ the count $C_{g,k}(y)$
has a limit as $|y|\to0$, independent of
the compact component. Moreover there is
a constant $A_E$ such that for each $g\ge1$
one can discard finitely many primes
\emph{before} prescribing the multiple
$m=gk$. For each such multiple there is
$\beta_m>0$ such that for all remaining
$\mathfrak p$, all $|x_0|\le\beta_m$,
$j\ge0$ and $h\ge1/g$,
\begin{align}
 \limsup_D\mathbb E_Q\,d_{\mathfrak p,t}
    (W_{m,D}(x_0\pi_{\mathfrak p}^j,z),
               W_{m,D}(x_0,z))
   &\le A_E h,\qquad
 t=\left\lceil Dhm/|x_0|\right\rceil .
                                         \label{eq:latboxfine}
\end{align}
The norm threshold may depend on the
marking and the sequence of marks.
\end{theorem}
\begin{proof}
\proofstep{Existence of the limit}
Fix $\eps>0$. In \eqref{eq:latonesided}
take $(d+2)h_0\le\eps/3$. Apply
Lemma~\ref{lem:latboxnear} with $\eps/3$,
shrinking its neighborhood $V$ to be open
with $|x(v)|<1$ on it, and its threshold
$\beta$ to be at most $\beta_E/e$.
Choose $x_*$ with $|x_*|\le\beta$ and
$C(x_*)$ within $\eps/3$ of the infimum
on this tail. For all sufficiently small
$|y|$, Lemma~\ref{lem:latboxprimes}
supplies an allowed prime whose class
belongs to $(y/x_*)V^{-1}$, since
$x(y/x_*)\to\infty$. Thus $x_0=y/\pi_{\mathfrak p}$
has class in $x_*V$ and norm at most
$e|x_*|\le\beta_E$. Applying
\eqref{eq:latonesided} with $j=1$ gives
\[
 C(y)\le C(x_0)+\eps/3
       \le C(x_*)+2\eps/3
       \le \inf_{|v|\le\beta}C(v)+\eps .
\]
This bounds the oscillation by $\eps$ on
a sufficiently small tail.

\proofstep{The estimate}
Fix $g$ and take $h_0=\min(g^{-2},1/(g\rho_0))$.
Choose the allowed primes of
Proposition~\ref{prop:latboxcomp} for this
$h_0$. Given $m=gk$, take $\beta_m\le\beta_{E,g}$
so that the count has oscillation at most
$g^{-2}$ on that tail. Since
$|x_0\pi_{\mathfrak p}^j|\le|x_0|$,
\eqref{eq:latboxcomp} with $h'=h/\rho_0$
proves \eqref{eq:latboxfine} with
$A_E=10+2/\rho_0+4(2d+3)$. The thresholds
in this argument concern the limiting
counts. No uniform convergence in $D$ over
primes or powers was used.
\end{proof}

\subsection{Height of approximating values and separation}
\label{sec:latlowvalue}

\sectionopening{In this subsection, we bound the height of a Taylor value
after a small change in rank distance (Lemma~\ref{lem:latboxheight}),
deduce the comparison of Lemma~\ref{c22:lem-liouville} between ordinary
and reduced distances, and combine it with
Subsection~\ref{sec:latuniformprime} to propagate separation to small
$|y|$ (Proposition~\ref{prop:latboxpropagate}). The height of a Taylor
value plays a role different from that of the Cauchy image height of
Subsection~\ref{sec:latresidue}.}

On sums of $m$
blocks put
\[
  H_{m,D}(W)=\frac{\mathcal H(W)}{mbD^2}.
\]

\begin{lemma}\label{lem:latboxheight}
For $|y|\le1$ there is a finite-valued
measurable replacement $Y_{m,D}(y,z)$
for $W_{m,D}(y,z)$ with ordinary normalized
distance at most $5/m$ at every $z$ and
\begin{equation}\label{eq:latboxheight}
 \limsup_D\mathbb E_Q H_{m,D}(Y_{m,D}(y,z))
                 \le B_E\,m/|y|,\qquad B_E=dR_E+1.
\end{equation}
The choices can be made by a rule depending
only on the given $W$ at fixed $m,b,D$.
\end{lemma}
\begin{proof}
\proofstep{Choice of the replacement}
For each possible $W$ take a space at
distance at most $5/m$ with $H_{m,D}$
within one of its infimum under this
constraint, and take $0$ for $W=0$. This is
a step function for fixed $y$. To estimate
its mean we construct competitors simultaneously
at all points of a given $X=X_y(z)$.
Use $\rho(y)$, put $R=R_E/|y|$, and use
$H=\mathcal H/(bD^2)$ on the spaces of
Subsection~\ref{sec:lattaylor}. By the proof
of \eqref{eq:lattaycost} and
\eqref{eq:latfiniteadd},
\[
    H(S_{\alpha,0})\le d Rm^2 N+o(1)
\]
uniformly in $\alpha<m$ and the finitely many
marked sets at this $y$.

\proofstep{Projections}
For every coordinate projection $P$ and
subspace $S$,
\[
   H(PS)+H(S\cap\ker P)\le H(S)
\]
by \eqref{eq:latfinitecost}, since all operator
norms are at most one and the local terms
$e_{\mathfrak p,i}\log N\mathfrak p$ are nonnegative. Use $k=1$ and $P=\mathcal P_l$
on $S_{\alpha,l}$. Its kernel there is
$S_{\alpha,l+1}$. Sum the inequality first
in $l<m$ and then in $\alpha<m$, and average
in $l$. For some $0\le l<m$,
\[
    \sum_{\alpha<m}H(\mathcal P_l S_{\alpha,l})
                        \le d Rm^2N+o(1).
\]
Put $q_0=\lfloor l\lambda_X\rfloor+3$.
When $\alpha=i+q_0<m$, the projected space
contains the product over $a\in U_X$ of
$V_X(a,i)$ and is contained in the product
of $V_X(a,i+5)$ by Lemma~\ref{lem:latjetwindow}.
Project successively to each unmarked
coordinate block in any fixed order, at
each step continuing on the kernel of that
projection. The resulting spaces $Y_{a,i}$
satisfy
\[
 V_X(a,i)\subseteq Y_{a,i}\subseteq V_X(a,i+5),
 \qquad \sum_{a\in U_X}H(Y_{a,i})
             \le H(\mathcal P_l S_{\alpha,l}).
\]
The lower spaces survive because each
has a copy supported just on its own block.
For $\alpha\ge m$ take the full space
at every such point. Its height is zero
and the sandwich holds by the same lemma.

\proofstep{Competitors}
Sum the rank differences of the bounding
spaces in $i$ to get at most five per
unmarked point. Therefore the direct sum
of the $Y_{a,i}$ over $i<m$ is an allowed
competitor for the value at $z+ya$ by the
exact translation of Taylor coefficients.
At a marked point take zero. The sum of
$H_{m,D}$ over these competitors is at
most $d RmN+o(1)$. Since the chosen spaces
exceed the infimum of $H_{m,D}$ by at most one
at each point, divide by
$N$, integrate and apply \eqref{eq:latrecenter}
to the chosen height. This proves
\eqref{eq:latboxheight}.
\end{proof}

Write $d_0$ for ordinary distance and, at
fixed $m,D$,
\[
  M_*(y,y')=\mathbb E_Q\,
     d_*\big(W_{m,D}(y,z),W_{m,D}(y',z)\big),
  \qquad *=0\ \text{or}\ *=(\mathfrak p,t).
\]

\begin{lemma}\label{c22:lem-liouville}
If $|y|=|y'|\le1$, $\lambda>0$ and
$t=t(D)\ge D\lambda/\log q$, then
\begin{equation}\label{eq:latboxliouville}
 \limsup_D\big(M_0(y,y')-M_{\mathfrak p,t}(y,y')\big)
 \le \frac{20}m+\frac{4 B_E m}{|y|\lambda}.
\end{equation}
\end{lemma}
\begin{proof}
Each replacement changes either
distance by at most $5/m$ per argument,
by contraction of reduction. For two
replacements $Y,Y'$ the distance loss
is twice the normalized loss of rank of
the sum under addition. Apply
\eqref{eq:latfiniteorders} and
\eqref{eq:latfiniteadd} to bound it by
$2(H_{m,D}(Y)+H_{m,D}(Y'))/\lambda$,
then integrate and use
\eqref{eq:latboxheight}.
\end{proof}

\begin{proposition}\label{prop:latboxpropagate}
Fix a norm-one idèle $u$. Suppose there
are $c>0$ and $\beta_*>0$ with the following
property. For every $0<a<\beta_*$ there
is a marking and a sequence of marks as
above for which, for all sufficiently
large $m$ and all $a\le|v|\le\beta_*$,
\begin{equation}\label{eq:latboxapart}
         \liminf_D M_0(v,uv)\ge5c .
\end{equation}
Then there is a single such test and an
integer $g\ge1$ such that for all sufficiently
large multiples $m$ of $g$ and all sufficiently
small $|y|$ depending on $m$,
\[
               \liminf_D M_0(y,uy)\ge c.
\]
The conclusion allows taking a common
subsequence for all the section counts.
\end{proposition}
\begin{proof}
\proofstep{Choice of the constants}
Choose $g$ so large that $A_E/g<c$ and put
\[
   h_0=\min\left(\frac{1}{(3d+7)g^2},\frac{1}{g\rho_0}\right).
\]
For this choice
\[
  10/g+2/(g\rho_0)
    +2(g+1)(g^{-2}+(2d+2)h_0)\le A_E/g.
\]
Fix $t_*>0$ with $e^{-t_*}<\min(\beta_*,\beta_{E,g})$,
then $w>0$ so large that
\[
                 w>2dR_E/(\rho_0 h_0^2).
\]
Now choose the test of \eqref{eq:latboxapart}
for $a=e^{-t_*-w}$. Pass to the count
subsequence and fix a sufficiently large
$m=gk$ with $20/m\le c$.

\proofstep{A common prime}
For small $|y|$ use the primes of degree one
with $a\le q|y|\le e^{-t_*}$. Their total
weight $\sum(\log q)/q$ is eventually
strictly greater than $2dR_E/(\rho_0 h_0^2)$
by \eqref{eq:latboxprimes} with $w$ there
replaced by the constant function one and
a continuous minorant of the interval
indicator of integral sufficiently close
to its length. All these primes have large
enough norm and avoid $J$, since the interval
is now fixed and its lower endpoint is
positive. Apply \eqref{eq:latweighted}
to $y,uy$ and add. For some common prime,
\[
 \Delta_{\mathfrak p}(y)+\Delta_{\mathfrak p}(uy)
                   \le (2d+5)h_0 .
\]
Both summands are at least $-(d+2)h_0$
by \eqref{eq:latonesided}, so each is at
most $(3d+7)h_0\le g^{-2}$.

\proofstep{Conclusion}
Set $v=y/\pi_{\mathfrak p}$ and
$t=\lceil Dm/(g|v|)\rceil$.
Apply \eqref{eq:latboxcomp} with
$h'=1/(g\rho_0)$ at $v$ and $uv$.
Each of $M_{\mathfrak p,t}(y,v)$ and
$M_{\mathfrak p,t}(uy,uv)$ has upper
limit at most $A_E/g$. By
Lemma~\ref{c22:lem-liouville} at $v,uv$ with
$\lambda=m\log q/(g|v|)$, the loss has
upper limit at most $20/m+4B_Eg/\log q
\le2c$ for small enough $|y|$.
Use contraction and the triangle inequality
at the same prime and depth to obtain
\[
  \liminf_D M_0(y,uy)
        \ge 5c-2c-2A_E/g\ge c .
\]
For each $y$ the prime has been chosen
using the limiting counts before applying
the distance estimates along that same
subsequence. This avoids interchanging the
limit with the choice of a prime from growing
sets of primes.
\end{proof}

\subsection{An obstruction to separation in small dimension}
\label{sec:latboxwronsk}

\sectionopening{In this subsection, we show that the hypothesis
\eqref{eq:latboxapart} of Proposition~\ref{prop:latboxpropagate} fails
for marks of dimension $b_D$ with $\liminf_D b_D/D<\infty$, for instance
for a fixed configuration of subspaces of a fixed vector space, even if
the positions of the subspaces change with $D$
(Theorem~\ref{thm:latwronskian}). The argument uses only polynomials in
characteristic zero. Subsection~\ref{sec:latcarry} gives an obstruction
independent of the dimension.}

\begin{theorem}\label{thm:latwronskian}
Consider two nonempty finite sets
$X_1,X_2$ of sizes $N_1,N_2$ whose points
carry indices $l$ in one finite set, with
marks $M_l\subseteq E^b$ given by the same
assignment $l\mapsto M_l$ on both sets, and
with an unmarked evaluation point $a_j$ in
each. Let $P_j$ be the empirical probability
distribution of the indices in $X_j$ and let
$\eta=\tfrac12\sum_l|P_1(l)-P_2(l)|$.
With the normalizations of
Subsection~\ref{sec:lattaylor},
\begin{equation}\label{eq:latwronskian}
 \frac1m\sum_{i<m}d_*\big(V_{X_1}(a_1,i),V_{X_2}(a_2,i)\big)
       \le \eta+\frac4m+\frac{2(b-1)}{mD}.
\end{equation}
In particular \eqref{eq:latboxapart} cannot
hold for tests of the indicated kind if
each has $\liminf_D b_D/D<\infty$ along
its defining sequence.
\end{theorem}
\begin{proof}
\proofstep{A filtration by maximizers}
It suffices to work before reduction.
Put $P=(P_1+P_2)/2$, $V=E^b$, and for a
probability measure $\nu$ on the indices let
\[
   c_\nu(U)=\sum_l\nu(l)
      \big(\dim U-\dim(U\cap M_l)\big)
                  \qquad(U\subseteq V).
\]
This is submodular. Indeed, the dimension
of the image in $V/M_l$ is submodular
since taking the image commutes with the
sum and sends an intersection into the
intersection of images. For each real $t$
let $F_t$ be the largest subspace attaining
\[
         f(t)=\max_U\{t\dim U-c_P(U)\}.
\]
The maximum exists since
$(\dim U,c_P(U))$ takes only finitely many
values. Sums and
intersections of maximizers maximize by
submodularity, giving the largest one by
finite dimension. If $s<t$, compare $F_s$
with $F_s\cap F_t$ at $s$, and $F_t$ with
$F_s+F_t$ at $t$. Adding the two maximality
inequalities gives
$(t-s)(\dim F_s-\dim(F_s\cap F_t))\le0$.
Thus $F_s\subseteq F_t$. In particular
$f$ is continuous piecewise linear with
derivative $\dim F_t$ except at finitely
many points. As $f(0)=0$ and $f(1)=b-c_P(V)$
(the latter maximum is attained at $V$),
\begin{equation}\label{eq:latwronmass}
              \int_0^1\dim F_t\,dt=b-c_P(V).
\end{equation}

\proofstep{Vanishing modulo $F_{t_i}$}
Write
\[
   M=mD,\qquad
   \gamma=\eta/2+1/m+(b-1)/M,\qquad
   t_i=i/m+\gamma.
\]
We claim $V_{X_j}(a_j,i)\subseteq F_{t_i}^{\,D}$
for $j=1,2$. In fact every coefficient of
every realizing polynomial belongs to
$F=F_{t_i}$. Suppose its projection modulo
$F$ were nonzero, and let $W\subseteq V/F$
be the span of the projected coefficients,
of dimension $r\ge1$. With
$\overline M_l=(M_l+F)/F$, put
\[
  e_l=\dim W-\dim(W\cap\overline M_l).
\]
Applying maximality to the inverse image
of $W$ gives $\sum_l P(l)e_l>t_i r$.
Indeed the change in each codimension
when enlarging $F$ is exactly $e_l$, and
equality would contradict the choice of
the largest maximizer.

\proofstep{The Wronskian}
In any basis of $W$ the $r$ scalar component
polynomials are linearly independent, or
the coefficient span would be smaller.
Their Wronskian is nonzero. By constant row
operations one can choose distinct leading
degrees, and the determinant of the leading
terms is a product of leading coefficients
times the Vandermonde in those degrees,
since the falling factorials are monic in
successive degrees. This is nonzero in
characteristic zero. Its degree is less
than $r(iN_j+1)D$. At a point of index $l$
we may change basis so that $e_l$ of the
components vanish there to order at least
$M$, by the marked conditions. This
multiplies the Wronskian by a nonzero
constant. As the derivatives run from order
zero to $r-1$, its order there is at least
$e_l(M-r+1)$, a valid bound also if the
right side is negative. Summing all orders
and using $e_l\le r$ gives
\[
   M\sum_l P_j(l)e_l
       < r(i+1/N_j)D+r(r-1).
\]
Replacing $P_j$ by $P$ changes
$\sum_l P(l)e_l$ by at most $r\eta/2$,
because $0\le e_l\le r$. Dividing by $M$ now
contradicts $\sum_l P(l)e_l>t_ir$.
This proves the claim.

\proofstep{Ranks}
By monotonicity and \eqref{eq:latwronmass}
the mean normalized rank of $F_{t_i}^{\,D}$
is at most
\[
     \frac1b\int_\gamma^{1+\gamma}\dim F_t\,dt
                  \le 1-c_P(V)/b+\gamma .
\]
For a lower estimate on the actual ranks,
write $A_s$ for the first block at $a_j$
of sections of degree $<(s+1)D$. As in
the proof of Lemma~\ref{lem:latboxnear},
the sum of its normalized ranks for
$0\le s<mN_j$ equals the normalized section
rank at degree $<mN_jD$. By the polynomial
Chinese remainder identity the map to the
first $M$ coefficients at all the points
is bijective at this degree bound. Its kernel
is divisible by the product of the $N_j$
distinct linear factors to power $M$, and
the two dimensions agree. Thus
\[
  \frac1{mN_j}\sum_{s<mN_j}rA_s=1-c_{P_j}(V)/b.
\]
Restricting to $s=iN_j$ decreases this average
by at most $1/m$, since on each interval
of length $N_j$ the increase is bounded by
the difference of the endpoint ranks, whose
sum is at most one. The distance in a common
upper space is bounded by twice its rank
minus the two ranks. Combining these bounds
and using $2c_P=c_{P_1}+c_{P_2}$ proves
\eqref{eq:latwronskian}.

\proofstep{Application to \eqref{eq:latboxapart}}
For a fixed test the empirical distributions
of the indices in $X_y(z)$ and $X_{uy}(z)$
approach the same distribution uniformly in
$z$ by \eqref{eq:latboxcount}, since the
boundaries of all the $Q_l$ have measure zero. Take
$a_j=0$ if $\|z_\infty\|>1/2$; otherwise both
observables are zero. Thus for any
sequence with $b_D/D$ bounded, the limiting
upper bound for the distance as $|y|\to0$
after $D\to\infty$ is $O(1/m)$. If each
test admits such a subsequence, first
restrict each to that subsequence, preserving
\eqref{eq:latboxapart}, and then apply
Proposition~\ref{prop:latboxpropagate}.
The positive lower bound for one fixed
test and arbitrarily large $m$ is impossible.
\end{proof}

The same obstruction holds if, after one
common change of basis of the coefficient
space, all the marks split as direct sums
over the same decomposition with largest
summand dimension $b_*$ and
$\liminf_D b_*/D<\infty$. Indeed change
basis before reduction, which preserves
ordinary ranks and distances. On each
summand the interpolation constraints and
evaluation split. The estimate
\eqref{eq:latwronskian} holds on that
summand with its own dimension, using the
original indices even if some marks become
full. Take the dimension-weighted average
and use contraction for reduction in the
original coordinates. In particular the
obstruction applies to many identical copies
of a small configuration. Nor does height neutrality
alone rule out this obstruction. Coordinate
subspaces have height zero in every dimension.
The argument places no such restriction
on genuinely larger indecomposable
configurations.

\subsection{A dimension-independent obstruction for marks indexed by a finite abelian group}
\label{sec:latcarry}

\sectionopening{In this subsection, we give a stronger obstruction for
marks indexed by $\mathcal F=G^\Omega$, with $G$ a finite abelian group
and $\Omega$ a nonempty finite set (Theorem~\ref{thm:latcarry}). Unlike
Theorem~\ref{thm:latwronskian} of Subsection~\ref{sec:latboxwronsk}, it
uses neither a height bound nor a comparison of the dimension with a jet
order; it concerns the simultaneous realization of the distances among
the marks themselves.}

Let $G$ be a finite abelian group, $\Omega$ a nonempty finite set and
$\mathcal F=G^\Omega$. The mark should change little under an increment
$a\in\mathcal F$ with $|\operatorname{im}a|\le2$, and substantially under
an increment whose entries have the uniform empirical distribution on
$G$. Theorem~\ref{thm:latcarry} restricts these two requirements in
characteristic zero.

\begin{theorem}\label{thm:latcarry}
Let $Y_f$ for $f\in\mathcal F$ be subspaces
of one vector space of finite positive
dimension $b$ over a field of characteristic
zero. Use
\[
    d(U,V)=\frac{\dim U+\dim V-2\dim(U\cap V)}{b}.
\]
Suppose
\begin{equation}\label{eq:latcarry}
   d(Y_{f+a},Y_f)\le 2\delta
      \qquad(f\in\mathcal F,\ |\operatorname{im}a|\le2).
\end{equation}
Then for every $a\in\mathcal F$ we have
\[
        \frac1{|\mathcal F|}\sum_{f\in\mathcal F}
                   d(Y_{f+a},Y_f)\le8\delta .
\]
In particular if $|G|$ divides $|\Omega|$
and the two estimates
\begin{equation}\label{eq:latcarrypair}
 \begin{aligned}
 d(Y_{f+a},Y_f)&\le\delta\,|\operatorname{im}a|
                                      &&(f,a\in\mathcal F),\\
 d(Y_{f+a},Y_f)&\ge6c &&(f\in\mathcal F,\ a\text{ uniform})
 \end{aligned}
\end{equation}
hold simultaneously, then $6c\le8\delta$.
The same necessary condition applies to
pointwise limits of distance tables of
such subspaces for fixed $G,\Omega$,
allowing unbounded dimension.
\end{theorem}

\begin{proof}
\proofstep{Reduction to $\C$}
It suffices to work over $\C$. Indeed the
finitely many basis entries generate a
finitely generated field over $\Q$.
Map a finite transcendence basis to
algebraically independent complex numbers
and extend the embedding through the
remaining finite algebraic extension.
Such a list in $\C$ can be chosen one at
a time by countability of the algebraic
closure of a countable subfield. The
ranks of all concatenated bases are
unchanged by the embedding.

\proofstep{A spectral gap}
Use uniform expectation in $f$. Choose a
random increment $a$ by drawing $u,v$
independently uniformly in $G$ and then
tossing independent fair coins at the
coordinates to select between $u$ and $v$.
It is independent of $f$. For any function
$P$ from $\mathcal F$ to a finite-dimensional
Hilbert space we claim
\begin{equation}\label{eq:latcarrygap}
   \mathbb E_f\|P_f-\mathbb E P\|^2
            \le\mathbb E_{f,a}\|P_f-P_{f+a}\|^2 .
\end{equation}
Indeed the translations on scalar functions
are commuting unitaries. A simultaneous
eigenfunction is a multiple of a character,
as seen by evaluation at zero. A character
is a product of coordinate characters.
Its expected value on the increment equals
the probability that both products of
characters assigned to the respective coins
are trivial, by averaging first over $u,v$.
For a nontrivial character this probability
is at most $1/2$. Fix all coins except at
one coordinate with a nontrivial character.
At most one of the two choices can make
both products trivial. In the orthogonal
expansion of $P$ each nonconstant squared
coefficient is therefore multiplied on
the right by at least $2(1-1/2)=1$,
giving \eqref{eq:latcarrygap}.

\proofstep{Projections}
For $g\in\GL_b(\C)$ write $P_f$ for the
orthogonal projection onto $gY_f$ and put
$M=\mathbb E_fP_f$, $s=\mathbb E_f\dim Y_f/b$.
Use squared Hilbert--Schmidt norm divided
by $b$ in \eqref{eq:latcarrygap}. The
squared distance of projections is bounded
by the normalized rank distance, since
$\Tr(P_fP_{f'})\ge\dim(Y_f\cap Y_{f'})$
by computing the trace in an orthonormal
basis adapted to the intersection and
$gY_f$. Hence, for \emph{every} $g$,
\begin{equation}\label{eq:latprojvariance}
      0\le M\le I,\qquad
      \Tr M=bs,\qquad
      b^{-1}\Tr(M-M^2)\le2\delta .
\end{equation}

\proofstep{Decrease of volumes}
We convert the estimate on projections
to one on intersections by changing $g$
repeatedly. For a subspace $U$ write
$F_U(g)$ for the log volume of the image
under $g$ of an orthonormal basis of $U$,
with $F_0=0$. Fix $0<t<1$, start with $g_0=I$,
and define
\[
                g_{n+1}=\exp(-t M_n)g_n
\]
where $M_n$ is the preceding mean for $g_n$.
With $V$ a matrix whose columns form an
orthonormal basis of $g_nY_f$,
the increment of $F_{Y_f}$ is
\[
 \tfrac12\log\det(V^*e^{-2tM_n}V)
        \le -(t-t^2)\Tr(M_n P_f).
\]
Indeed the change of basis to this orthonormal
basis cancels in the volume ratio. Apply
$\log v\le v-1$ to the positive eigenvalues
of the compression and
$e^{-2tx}\le1-2tx+2t^2x^2\le1-2(t-t^2)x$
for $0\le x\le1$ to the eigenvalues of $M_n$.
Averaging and summing, by
\eqref{eq:latprojvariance} we obtain
\begin{equation}\label{eq:latcarrydecay}
       \mathbb E_f F_{Y_f}(g_n)
           \le -n(t-t^2)b(s-2\delta).
\end{equation}

\proofstep{Intersections}
On the other hand, for any two fixed
subspaces $U,V$,
\[
 F_U(g)+F_V(g)
   \ge F_{U+V}(g)+F_{U\cap V}(g)-C_{U,V}
\]
with a finite constant independent of $g$.
Indeed extend an orthonormal basis of
$U\cap V$ separately to orthonormal bases
of $U,V$. The volume of their concatenation
with the common part included only once
is some $\omega>0$. After application of
$g$, projecting the extra vectors for $V$
off $gU$ decreases their volume at least
as much as projecting off $g(U\cap V)$.
Thus the inequality holds with
$C_{U,V}=-\log\omega$.

\proofstep{Conclusion}
Every step defining $g_n$ contracts lengths
by a factor between $e^{-t}$ and one,
and $\log|\det g_n|=-ntbs$. Hence
$F_{U\cap V}(g_n)\ge-nt\dim(U\cap V)$ and
$F_{U+V}(g_n)\ge-ntbs$. The latter follows
by extending an orthonormal basis of
$U+V$ to one of the whole space. The extra
image vectors have norms at most one.
Fix now any $a\in\mathcal F$. Take $U=Y_f$,
$V=Y_{f+a}$ and average over $f$. Both
log volumes on the left have the upper
bound \eqref{eq:latcarrydecay} in mean.
Dividing by $ntb$ and letting $n\to\infty$
therefore gives
\[
 2(1-t)(s-2\delta)\le s+
      b^{-1}\mathbb E_f\dim(Y_f\cap Y_{f+a}).
\]
Let $t\downarrow0$ and rearrange to obtain
the asserted bound on mean distance.
The last conclusion follows by choosing
$a\in\mathcal F$ with uniform empirical
distribution on $G$, which exists since
$|G|$ divides $|\Omega|$.
For limiting tables apply the finite result
with the maximum of the finitely many
two-value errors divided by two in place
of $\delta$ and pass to the limit.
\end{proof}

In particular a simultaneous construction
of \eqref{eq:latcarrypair} for fixed $c>0$
and arbitrarily small $\delta$ cannot proceed
by taking limits of ordinary characteristic-zero
subspaces, even if their dimensions grow
faster than the jet order. This conclusion
concerns the full family $(Y_f)_{f\in\mathcal F}$
and the conditions \eqref{eq:latcarrypair}. It does not preclude
other markings or imply the same
inequality for a modular rank with no
complex realization.

\section{The limit model: ranks, translations and tensor products}\label{sec:latsampled}

\sectionopening{In this section, we construct from the tests of
Section~\ref{sec:latbox} one family of finite spaces for all the depths
(Proposition~\ref{prop:latboxsample}, Subsection~\ref{sec:latboxsample}) and
study its limit model.
Theorem~\ref{thm:latordersample} (Subsection~\ref{sec:latsamplerank}) gives
limit ranks and orders,
Theorem~\ref{thm:latrankaction} and Corollary~\ref{cor:latsampleperiod}
(Subsection~\ref{sec:latanchor}) give
the rank action by translations, Corollary~\ref{cor:latsmithprod}
(Subsection~\ref{sec:latsmithsites}) gives the
product rule at zero depth, and Theorem~\ref{thm:latsamplecorner}
(Subsection~\ref{sec:latsampletensor}) supplies the
interval conditions preceding Proposition~\ref{prop:latflag} for tensor
products under the growth condition \eqref{eq:latsamplegrowth}.}

\subsection{One family of finite spaces for all the depths}
\label{sec:latboxsample}

\sectionopening{In this subsection, we realize the height and congruence
bounds of Section~\ref{sec:latboxaver} on one sequence of finite spaces
(Proposition~\ref{prop:latboxsample}). This sequence is the starting point
of Subsections~\ref{sec:latsamplerank} and~\ref{sec:latanchor}.}

Write $Z=C_E$. The construction need
not give a nonconstant map without a separate
hypothesis such as \eqref{eq:latboxapart}.

\begin{proposition}\label{prop:latboxsample}
Fix one test as in Section~\ref{sec:latboxaver},
including its subsequence for the counts.
There are integers $B_n\ge1$, real numbers
$L_n\to\infty$ with $L_n>0$, and maps
$A_n:Z\to\{\text{subspaces of }E^{B_n}\}$
of finite range with the following properties.
Use normalized ranks with denominator $B_n$,
and write $d_{\mathfrak p,\tau;n}$ for distance
after reduction at depth
$\lceil L_n\tau/\log q\rceil$, $\tau>0$.
\begin{enumerate}
\item For each $z\in Z$,
\[
  \limsup_n\frac{\mathcal H(A_n(z))}{B_n L_n}
                       \le B_E e^{x(z)} .
\]
\item For each $\eps>0$ there is an open
neighborhood $V$ of one containing the
level subgroup of Lemma~\ref{lem:latboxnear}
such that for each $z'/z\in V$,
\[
       \limsup_n d_0(A_n(z'),A_n(z))\le\eps .
\]
In particular translations by that subgroup
give zero limiting distance.
\item For each $h>0$ outside finitely many
primes depending on $h$ and the test,
simultaneously for every $z\in Z$ and
$j\ge1$,
\begin{equation}\label{eq:latsamplecong}
 \limsup_n d_{\mathfrak p,\tau;n}
     (A_n(z\pi_{\mathfrak p}^j),A_n(z))
       \le A_E h,\qquad \tau=h e^{x(z)}\log q .
\end{equation}
\end{enumerate}
If the test satisfies the conclusion of
Proposition~\ref{prop:latboxpropagate} for
$u,c$, then we can also arrange
\[
        \liminf_n d_0(A_n(u),A_n(1))\ge c .
\]
\end{proposition}
\begin{proof}
\proofstep{A countable dense subgroup}
Use $m=n!$. Fix a countable dense subgroup
$\Gamma$ containing all the chosen prime
classes and the class of $u$ when needed.
Indeed the group has a countable base,
by the description as a quotient of a
restricted product over countably many
places, each with a countable base. Take
one point of each nonempty basic open set
before generating the subgroup. Choose
finite increasing subsets $\Gamma_n$
exhausting it and maps $r_n:Z\to\Gamma_n$
fixing $\Gamma_n$ such that $r_n(z)/z\to1$
for each $z$. To do this take decreasing
open symmetric neighborhoods forming a
basis at one. Cover the compact slab
$|x(z)|\le n$ by finitely many translates
of the $n$th neighborhood by elements of
$\Gamma$ and include the centres in
$\Gamma_n$. Map each point of the slab
to the first such centre in a fixed
ordering unless fixed already, and choose
any available point elsewhere, using
one fixed choice off the slab except on
$\Gamma_n$. The maps are then Borel.
Here $|x(z)|$ denotes real absolute value.

\proofstep{Representatives and depths}
Choose once and for all representatives
$\tilde z$ for elements of $\Gamma$.
Select $c_n\ge n$ and a positive real
section element $s_n$ of module $m/c_n$.
Choose $c_n$ sufficiently large for
every $y_z=\tilde z s_n$, $z\in\Gamma_n$,
to have module at most $1/n$ and to meet
the thresholds of Theorem~\ref{thm:latboxfine}
for $1\le g\le n$. Each such $g$ divides $m=n!$.
Include the separation threshold for the
representative of one as soon as that
assertion applies. The representatives of
$u$ and one may differ from the prescribed
pair by a principal multiple, which changes
distances by at most $2/m$.

For fixed $n$, all $z,z\pi_{\mathfrak p}^j$
in $\Gamma_n$, the first $n$ primes in some
enumeration, $1\le j\le n$, and each of
the first $n$ positive rationals $h$ in
another enumeration, consider the applicable
estimates of Theorem~\ref{thm:latboxfine}
for $g\le n$, imposing each only when
$h\ge1/g$ and the prime is allowed for $g$.
The representative of the second class
again changes distances by at most $2/m$,
by Lemma~\ref{lem:latboxnear} and its proof.
The depth on the original boxes is
\[
       \lceil Dhm/|y_z|\rceil
                =\lceil Dc_n h e^{x(z)}\rceil .
\]
Choose $D=D_n\ge n$ on the chosen subsequence
large enough for all these upper limits
to hold as inequalities with an extra
$1/n$. Also impose the lower bound with
the same tolerance in the separated case.
Take the replacements of
Lemma~\ref{lem:latboxheight} for the whole
finite list. Choose $D_n$ large enough
also for the mean heights divided by $c_n$
to be at most $B_E e^{x(z)}+1/n$.
The replacements change each of the
distances, including ordinary distance,
by at most $10/m$.

\proofstep{Rational weights}
Partition $Q$ by the joint values of
\emph{all} these replacements. Replace the
probabilities of the finitely many pieces
by nonnegative rational weights summing
to one with error in $\ell^1$ so small that
all the mean normalized heights change by
at most $1/n$ and all mean distances also
change by at most $1/n$.
This is possible by rounding down counts
with a large common denominator and
distributing the deficit over the pieces,
using the finite maximum of the normalized
heights and the distance bound one. Choose
the same list of pieces, with repetitions
according to these frequencies, for all
$z\in\Gamma_n$. Take direct sums of the
listed replacements. For any $z\in Z$
let $A_n(z)$ be this sum for $r_n(z)$.
Use $B_n$ equal to the list length times
$mbD_n$ and $L_n=c_nD_n$. Heights with the
stated normalization, and all distances,
are exactly the empirical means by the
direct product identities.

\proofstep{Height, continuity and separation}
Since $x(r_n(z))\to x(z)$, the height
bound follows. For the ordinary continuity
bound take the neighborhood in
Lemma~\ref{lem:latboxnear}. For each fixed
pair in the assertion the ratio of the
representatives eventually has class in
that neighborhood, and the norm thresholds
are met. The replacement errors and rounding
errors tend to zero. The separation assertion
also follows with vanishing errors.

\proofstep{Congruences}
Fix $g$. For rational $h\ge1/g$, an allowed
prime and $z\in\Gamma$, the estimate
\eqref{eq:latsamplecong} holds for each
$j$ since the corresponding estimate of
Theorem~\ref{thm:latboxfine} is imposed for
all large $n$. For fixed spaces
the reduced distance is nondecreasing in
integer depth, by
\eqref{eq:latfiniteorders} for addition.
Consequently we may increase any real
$h\ge1/g$ to arbitrarily close rationals.
For $z\in Z$ approximate it by $w\in\Gamma$
so that the second assertion above applies
with error $\eps$ to both pairs $z,w$
and $z\pi_{\mathfrak p}^j,w\pi_{\mathfrak p}^j$.
Using contraction and the triangle inequality,
the desired upper limit is bounded by
\[
        2\eps+A_E h\max(1,e^{x(z)-x(w)}).
\]
Indeed the latter parameter of the distance
at $w$ is at least the required depth at
$z$. Let $w\to z$ and $\eps\downarrow0$.
Finally choose $g$ with $1/g\le h$. Its
prime exceptions depend on neither $j$ nor
$z$, as claimed.
\end{proof}

\subsection{Limit ranks and orders in the limit model}
\label{sec:latsamplerank}

\sectionopening{In this subsection, we give a common rank space for the
spaces of Proposition~\ref{prop:latboxsample} and verify the reduction and
length rules of Section~\ref{sec:latreturnarith} that concern ranks alone
(Theorem~\ref{thm:latordersample}). These rules are used in
Subsections~\ref{sec:latanchor}--\ref{sec:latsampletensor}.}

The construction works for any finite
families with common scales $B_n,L_n$,
$L_n\to\infty$. One must keep
track of the lattice even when the operator
has coefficients in $E$.

Fix a free ultrafilter $\mathcal U$ on the
positive integers. One can take a maximal
proper filter containing all cofinite sets
by Zorn's lemma, since the union of a chain
is a proper filter. Maximality decides each
subset or its complement, by adjoining a set
when it meets every filter member. For
sequences in a compact Hausdorff space the
closures of the images of filter members have
a common point by compactness. Every open
neighborhood of it has preimage in the
filter by the complement property. Thus
the limit exists and is unique. Use this
also for extended nonnegative real heights.

For $k$ coordinates take sequences
$U_n\subseteq(E^{B_n})^k$ modulo ordinary
rank distance tending to zero along
$\mathcal U$, always dividing dimension
by $B_n$. Denote their class by $U$,
with rank the limit of the ranks. The
distance, order given by zero directed
excess, sums, intersections and products
are well defined. Indeed the excess
$r(X)-r(X\cap Y)$ contracts when intersecting
both arguments with a fixed space or adding
one to them, by the intersection inclusion
and modularity. Thus each operation is
Lipschitz in each argument. The same holds
for images and inverse images by the rank
identities in Section~\ref{sec:latreturnarith}.

For every finite prime $\mathfrak p$ and
$\tau>0$ take the same rank quotient of
submodules in the corresponding free
modules modulo $\pi^{t_n}$,
\[
                 t_n=\lceil L_n\tau/\log q\rceil,
\]
using $\log_q$ of cardinality divided by
$t_n B_n$. The modular identities and
contractions still hold by additivity of
length. All these rank spaces are complete.
Indeed for a Cauchy sequence take a
subsequence with successive distances
less than $2^{-j}$ at step $j$. Choose
decreasing filter members on which all
successive distances through step $j$ of
the chosen representatives are below the
stated bounds, intersecting also with
$\{n\ge j\}$. At coordinate $n$ use the
representative at the last available step,
or any fixed value if none. Summation of
the geometric tail shows that this
represents a limit.

Saturated reduction $U\mapsto\bar U_\tau$
passes to these quotients by contraction.
It preserves ranks, order and products.
In discussing reduced spaces we take
constant matrices over $E$ on the outer
coordinates. These act as linear relations
which are single valued and everywhere
defined up to zero rank. More explicitly,
for $L=T/a$ with $T$ integral and
$0\ne a\in\cO_E$, take the submodule
defined by the full graph equation $ay=Tx$. The rank of the kernel of scalar
multiplication by $a$, and the rank of
its cokernel, are at most
$r\ord_{\mathfrak p}(a)/t_n$ in $r$
coordinates. Indeed on one scalar
coordinate each length is
$\min(t_n,\ord_{\mathfrak p}(a))$.
Thus the inverse relation of multiplication
by $a$ is an actual inverse in the quotient.
Here composition of relations is intersection
in common coordinates followed by deleting
the middle coordinates. These operations
are Lipschitz, so identities pass to the
quotient. For example composing the inverse
scalar relation with the scalar graph gives
the diagonal on the image in one order and
pairs differing by a kernel vector in the
other, both at distance tending to zero
from the diagonal. Integral matrix graphs
satisfy the usual sum and product relations
exactly, and scalar graphs commute with
them between the appropriate powers. Hence
clearing common denominators proves those
same relations and independence of choices
over $E$. The image and inverse image of a
submodule under such a graph are defined
by restriction and projection. The scalar
graph and its inverse preserve each
submodule up to zero rank, since scalar
multiplication sends it into itself with
a loss bounded by the ambient kernel rank.
Thus for computing images and inverse
images alone $T$ suffices. The identities
for these operations follow from those
for integral maps. By intersection with
the ambient lattice before reducing, we have
\[
   L\bar U_\tau\subseteq\overline{LU}_\tau,\qquad
   \overline{L^{-1}U}_\tau\subseteq L^{-1}\bar U_\tau.
\]
Indeed these hold for $T$ for each $n$,
and multiplication by $a$ does not alter a
subspace over $E$. Fixed constant spaces,
repeated on the $B_n$ coordinates, have
the expected reductions. In particular a
fixed matrix has only fixed elementary
divisors repeated $B_n$ times, so the loss
on the full domain tends to zero. This
identifies images, and then kernels by
rank-nullity, on constant spaces.

\paragraph{Choice of height.}
Use the height
\begin{equation}\label{eq:latminheight}
  H(U)=\inf_{[U_n]=U}\lim_{\mathcal U}
                \frac{\mathcal H(U_n)}{B_nL_n}
\end{equation}
and allow $+\infty$. If it is finite, a
representative attains this value. For
each $j$ choose a representative with
limiting height below $H(U)+1/j$. On a
filter member its distance to a fixed
representative is below $1/j$ and its
height below $H(U)+2/j$. Make these
members decreasing and contained in
$\{n\ge j\}$ and again use the last
available choice. This also proves lower
semicontinuity. Indeed, if $U^{(j)}\to U$
and the heights tend to a finite $a$,
pass to distances $<1/j$ and heights
$<a+1/j$ on a subsequence. The same
construction, with $2/j$ for the distance
allowance, gives $H(U)\le a$.

Constant spaces have $H=0$, since then
$\mathcal H(U_n)/B_n$ is constant.
Heights add on products. One
inequality is obtained by taking product
representatives. For the reverse apply
\eqref{eq:latfinitecost} to projection
onto the first factor of any representative
of the product. Its image and kernel
represent the two factors, using the
coordinate identification for the kernel,
and their heights sum to at most the
height of the representative. The same
estimate with $T$ a fixed integral matrix
on the outer coordinates gives
\[
       H(LU)+H(U\cap\ker L)\le H(U).
\]
Indeed the Euclidean operator norm of the
repeated $T$ at each embedding is unchanged
by repetition, so its additional contribution
after division is $O_T(1/L_n)$.

\begin{theorem}\label{thm:latordersample}
For each $\mathfrak p$ there is a
rank-preserving contractive specialization
$\xi_{\mathfrak p}$ commuting with products.
For each finite-height $U$ and each constant
matrix $L$ there are nondecreasing
right-continuous functions
$a_{\mathfrak p}:[0,\infty)\to[0,r(LU)]$
such that
\begin{gather}
 a_{\mathfrak p}(0)=r(L\xi_{\mathfrak p}U),\qquad
 \tau r(L\bar U_\tau)=\int_0^\tau a_{\mathfrak p}(s)\,ds,
                                                 \label{eq:latzerorder}\\
 \sum_{\mathfrak p}\int_0^\infty
       (r(LU)-a_{\mathfrak p}(s))\,ds
   \le H(U)-H(U\cap\ker L)-H(LU).
                   \nonumber
\end{gather}
In particular for any finite subset of
primes with assigned positive depths
$\tau_{\mathfrak p}$, and $U,V$ of finite
height, the weighted increase of incidence
rank satisfies
\begin{align}
 0&\le\sum_{\mathfrak p}\tau_{\mathfrak p}
      \big(r(\bar U_{\tau_{\mathfrak p}}\cap
                   \bar V_{\tau_{\mathfrak p}})
                 -r(U\cap V)\big)\le H(U)+H(V).
                                         \label{eq:latincidenceloss}
\end{align}
The prime is implicit in each reduction.
\end{theorem}
\begin{proof}
\proofstep{The functions $a_{\mathfrak p}$}
Use the notation $L=T/a$ above. For a
representative of $U$ write $e_{n,i}$
for the elementary divisor exponents of
$T$ on the saturated lattice at the given
prime as in \eqref{eq:latfiniteorders}.
Define $F_{\mathfrak p}(0)=0$ and for
$\tau>0$ put
\[
 F_{\mathfrak p}(\tau)=\tau r(L\bar U_\tau)
   =\lim_{\mathcal U}\frac1{B_n}\sum_i
         \left(\tau-\frac{e_{n,i}\log q}{L_n}\right)_+ .
\]
Indeed substituting $t_n\log q/L_n$ in
place of $\tau$ on both sides before
taking limits introduces an error
$O(\log q/L_n)$ for fixed ambient powers. The right side is
convex and nondecreasing with all difference
quotients between zero and $r(LU)$. Define
$a_{\mathfrak p}$ to be its right derivative.
This derivative exists by
monotonicity of the right secants as the
interval grows. It is nondecreasing and
right-continuous. For the latter, bound
derivatives just to the right of $s$ by
secants to a fixed endpoint $s+h$, let
the starting point tend to $s$, then let
$h\downarrow0$. Lower and upper sums of
this bounded monotone derivative on each
compact interval sandwich the increment
of $F_{\mathfrak p}$, proving the integral
formula.

\proofstep{The integral bound}
The function $\tau r(LU)-F_{\mathfrak p}(\tau)$
is the limit of sums of
$\min(\tau,e_{n,i}\log q/L_n)$ divided
by $B_n$. Take a finite set of primes and
sum these losses at arbitrary positive
depths. Apply \eqref{eq:latfinitecost}
before taking limits, with a representative
minimizing \eqref{eq:latminheight}. The
kernel and image heights are bounded below
in the limit by their respective infima,
and the matrix term tends to zero. This
bounds the sum by
$H(U)-H(U\cap\ker L)-H(LU)$. Taking
suprema over depths and finite sets gives
the asserted integral bound.

\proofstep{The specialization $\xi_{\mathfrak p}$}
For each prime form a second rank quotient
of the reduced spaces at depths $1/j$
along a free ultrafilter in $j$. Take
$\xi_{\mathfrak p}U$ to be the class of
these reductions. Use the same two filters
for every object and matrix. Rank, order,
products and the contractivity assertion
pass to the quotient. Since
$j F_{\mathfrak p}(1/j)\to a_{\mathfrak p}(0)$
in the ordinary sense, this proves the
remaining identity in \eqref{eq:latzerorder}.
Finally the increase in the intersection
rank equals the loss in the image rank
for addition on $U\times V$. Apply the
finite sum bound for that map, using product
additivity and nonnegativity of heights.
\end{proof}

This proves \eqref{eq:latredtail} in the
limit model for a single point of mass
one above each chosen prime. It recovers
one aggregate local rank law. There is no
identification here with a prescribed
probability distribution of geometric
fibres. Even over $\Q$, the line spanned by
$(1,p^{\lfloor\sqrt{L_n}\rfloor})$ on each
copy maps onto the second coordinate with
limiting rank one in \eqref{eq:latzerorder},
since the exponent divided by $L_n$ tends
to zero. Reducing instead modulo $p$ for
every $n$ gives rank zero for that image.
Also an aggregate first moment alone cannot
determine products in the same fibre. A
constant rank $1/2$ and ranks zero and one
with equal probabilities have the same
mean and different mean squares.

\subsection{Translation invariance for mixed incidences}
\label{sec:latanchor}

\sectionopening{In this subsection, we deduce the rank action on the
generated families (Theorem~\ref{thm:latrankaction}) from
Lemma~\ref{lem:latanchor}, without assuming it as part of the congruence
hypothesis, and we bound the periods
(Corollary~\ref{cor:latsampleperiod}). Of
Subsection~\ref{sec:latsamplerank} we use only
\eqref{eq:latincidenceloss}, for ordinary incidence with one of the two
spaces neutral.}

Retain $Z=C_E$. An object $U$ is called
\emph{neutral} if $H(U)=0$.

\begin{lemma}\label{lem:latanchor}
Suppose $B$ takes $Z$ into a fixed
ambient power and is uniformly continuous
in rank distance, $H(B(z))\le C e^{x(z)}$,
and for every $h>0$ outside finitely many
primes the estimate
\begin{equation}\label{eq:latanchorhyp}
  d_{\mathfrak p,\tau}(B(z),B(z\pi_{\mathfrak p}))
        \le C' h,\qquad \tau=h e^{x(z)}\log q
\end{equation}
holds for all $z$. Here the notation for
reduced distance is as in
Section~\ref{sec:latreturnarith}.
Assume \eqref{eq:latincidenceloss}.
Then for every fixed neutral $K$ in this
power, $r(B(z)\cap K)$ is independent of $z$.
\end{lemma}
\begin{proof}
\proofstep{Choice of parameters}
Fix $z,z'$ and $\eps>0$. Take $h>0$ such
that $C'h\le\eps$, and an open symmetric
identity neighborhood $V$ on which all
translation errors of $B$ are at most
$\eps$. Shrink it so $|x(v)|<1$ on $V$.
By Lemma~\ref{lem:latboxprimes} and a
nonnegative continuous product minorant
of the indicator of $V$ with positive
integral, every translate $wV$ for $x(w)$
sufficiently large contains allowed primes
of degree one with total weight
$\sum(\log q)/q\ge b$ for some $b>0$.
Use positive real section elements
$u_1,\ldots,u_L$ with positions as large as
needed for both $z,z'$ and separated by more
than two. Require also $e^{-x(u_j)}\le\eta$,
for a small $\eta>0$. Write $I(a)=r(B(a)\cap K)$.

\proofstep{Comparison on the sets $u_jaV$}
For $a\in\{z,z'\}$ the sets $u_jaV$,
$1\le j\le L$, are pairwise disjoint.
If the class of $\pi_{\mathfrak p}$ belongs
to $u_jaV$, then
$(a/\pi_{\mathfrak p})u_j\in V$. Use
\eqref{eq:latanchorhyp} at $a/\pi_{\mathfrak p}$
and contraction for the other comparison.
At the depth $\tau_{\mathfrak p}
=h e^{x(a)}(\log q)/q$ this gives
\[
     d_{\mathfrak p,\tau_{\mathfrak p}}
          (B(a),B(u_j^{-1}))\le2\eps .
\]
Let $\ell_{\mathfrak p}(v)$ be the increase
in $I(v)$ after reducing both arguments at
this depth. Intersection rank with a fixed
object is $1$-Lipschitz, so
\[
  |I(a)-I(u_j^{-1})|
       \le 2\eps+\ell_{\mathfrak p}(a)
                        +\ell_{\mathfrak p}(u_j^{-1}).
\]
Multiply the positive part of the error
above $2\eps$ by the depths and sum over the
primes in each $u_jaV$. The losses for $a$
can be bounded once over all $j$ by
\eqref{eq:latincidenceloss}, and the losses
for $u_j^{-1}$ separately for each $j$.
The result is
\[
 \frac1L\sum_{j=1}^L|I(a)-I(u_j^{-1})|
 \le 2\eps+
          \frac{C e^{x(a)}+LC\eta}{Lhb e^{x(a)}}.
\]
The $K$ terms vanish by neutrality. The
two estimates use the same $u_j$.
Consequently $|I(z)-I(z')|\le4\eps$
by taking $L$ arbitrarily large and $\eta$
arbitrarily small at fixed $h,b$. Now let
$\eps\downarrow0$.
\end{proof}

\begin{theorem}\label{thm:latrankaction}
In the limit model take any family of
subspace-valued maps $A$ on $Z$
satisfying the hypotheses of
Lemma~\ref{lem:latanchor}, allowing constants
that depend on the map. In particular one
can take the map $A(z)=[A_n(z)]$ of
Proposition~\ref{prop:latboxsample}. Consider
finite expressions in their values, arbitrary
fixed neutral objects, products, sums,
intersections and constant linear maps
acting by images and inverse images.
The simultaneous change
\[
       A(z)\longmapsto A(zy)
\]
extends to a well-defined rank-preserving
isometry $R_y$ on this class and its rank
closure. It fixes the neutral objects and
commutes with all these operations. The
action is continuous and satisfies
$R_yR_z=R_{zy}$. If the generator estimates
hold for all prime powers as in
\eqref{eq:latsamplecong}, then in the case
$E=\Q$ the conclusions
\eqref{eq:latredmean} and
\eqref{eq:latredshort} hold on the rank
closure for the specializations of
Theorem~\ref{thm:latordersample}.
\end{theorem}
\begin{proof}
\proofstep{Neutral objects}
First recall that the neutral objects are
closed under the specified operations.
Product additivity and the height inequality
for a fixed map give this for products and
images. For inverse images use the kernel of
$(x,v)\mapsto Lx-v$ on the full domain times
the given object, and project to $x$.
Sums and intersections follow. All arguments
can be made on representatives and pass to
the quotient, as taking the kernel on a
given space is intersection with a fixed
kernel.

\proofstep{A normal form}
Each expression with the change indicated
can be written as
\begin{equation}\label{eq:latneutralinc}
    P\big(B(y)\cap K\big),\qquad
           B(y)=\prod_i A_i(z_i y)\times T ,
\end{equation}
where $T$ is full on additional coordinates,
$P$ is coordinate projection, and $K$ is a
fixed neutral subspace. Here the $A_i$ may
have repetitions. Indeed introduce variables
for the arguments and one for the result of
each operation. Use separate variables
for distinct occurrences, including repeated
uses of the same expression. Require equality to a
specified linear combination for a sum or
linear image, equality of the two entries
for intersection, and the relation $v=Lx$
for inverse image, with $v$ required to
belong to the given space. Require membership
in a fixed subspace for each neutral argument.
These are intersections of inverse images
of neutral subspaces by constant maps.
The projection $P$ eliminates all variables
except the result. This
description is valid for each finite
representative and hence in the quotient.

\proofstep{Invariance}
The rank of \eqref{eq:latneutralinc} is
\[
     r(B(y)\cap K)-r(B(y)\cap(K\cap\ker P)).
\]
The two incidences satisfy
Lemma~\ref{lem:latanchor}. Indeed products
add the height bounds and the distances.
For the translated factor $A_i(z_i y)$
use $h e^{-x(z_i)}$ as parameter, taking
the finite union of the prime exceptions.
The height bound changes by $e^{x(z_i)}$.
The same reasoning applies to the sum of
any two expressions. Their distances are
thus invariant, and the change is independent
of the chosen descriptions. On each expression
the change depends continuously on $y$ by
the Lipschitz rules. The group law and inverse
are immediate on generators, and passage
to the closure follows by isometry and
completeness. In particular the action is
jointly continuous, by bounding the effect
of changing the argument by its original rank
distance. Finally \eqref{eq:latredcong}
and \eqref{eq:latredtail} are now verified
for $E=\Q$, taking $z_p$ to be the class
of $\pi_p$. Apply Lemma~\ref{lem:latredprop}
and the following proof of
\eqref{eq:latredmean}--\eqref{eq:latredshort}.
\end{proof}

\begin{corollary}\label{cor:latsampleperiod}
If $A$ is nonconstant, every period $y$ of $A$
has position $x(y)=0$. If $A$ is the map of
Proposition~\ref{prop:latboxsample}, its
group of periods contains the finite level
subgroup. For $E=\Q$ and $A$ nonconstant,
the quotient of the norm-one group by
that period group is finite.
\end{corollary}
\begin{proof}
If a period has nonzero position, replace
it by its inverse if necessary to make
the position negative. Translating each
value by arbitrarily large positive powers
of this period and using the height bound
shows that the value is neutral. The action
fixes every such value, contrary to
nonconstancy. The level claim follows from
Proposition~\ref{prop:latboxsample}.
Over $\Q$ every norm-one class has a unique
representative with positive real component
and finite units. Indeed cancel the finite
valuations by rational prime powers and
choose the sign. Such a representative has
real component one. The quotient by units
congruent to one modulo $J$ embeds into
$(\Z/J\Z)^\times$, proving finiteness.
\end{proof}

\paragraph{Copies on distinct tensor factors.}
For countably many indexed copies one can
replace $E^{B_n}$ by its $n$-fold tensor
power, with dimension denominator $B_n^n$
and unchanged height scale $L_n$. Use the
same sequence of spaces on each factor.
An object on factor $i$ is tensored with all
the other full factors for $n\ge i$.
This repeats the space in disjoint blocks
up to coordinate permutation, preserving
normalized rank, height before taking the
infimum, and distances after every reduction.
Products of generators on disjoint lists of
coordinates and images under fixed finite
permutations of the factors therefore meet
the same hypotheses. A finite permutation
is represented eventually by the integral
permutation of the tensor basis, with
$P_\sigma(\bigotimes v_i)=\bigotimes
v_{\sigma^{-1}i}$. Its graph is neutral
since the normalized height is
$d\log2/(2L_n)$, by orthogonality and the
identity minor. Such permutations and their
graphs can be included in
\eqref{eq:latneutralinc}. This proves the
commutation of the rank action with them.

Before reduction, the intersection of
two lifted subspaces on disjoint tensor
factors is their tensor product with full
space on the unused factors. Extend bases
of the subspaces to bases on the respective
factors and check the assertion on simple
tensors of basis elements. Thus normalized
ranks multiply there. The same proof works
for their separate saturated reductions by
extending the saturated bases over the
valuation ring. It does not yield a product
law for arbitrary intersections formed
\emph{after} reduction.
For example, modulo $\pi^2$ the two lines
generated by $(1,0)$ and $(1,\pi)$ intersect
in a submodule of length one. Their two
tensor squares, inside the tensor square of
the ambient free module, also intersect
in length one, since the generator
$(1,\pi,\pi,0)$ of the second line there
must be multiplied by a multiple of $\pi$.
Dividing length by two gives $1/2$ both
times, whereas the square of $1/2$ is $1/4$.
Here the ambient ranks are two and four.

Consequently the common construction of
Proposition~\ref{prop:latboxsample}, and the
translation and zero-depth calculations,
supply a rank action and local averages
conditional only on the stated test data.
They leave separate the questions of
nonconstant tests, a geometric disintegration
with the required independence, covariance
of the graph kernels and the passage from
approximate returns to actual periods.

\subsection{Products at zero depth in the limit model}
\label{sec:latsmithsites}

\sectionopening{In this subsection, we prove that the product rule on
disjoint sets of tensor factors, which fails at finite depth by the example
at the end of Subsection~\ref{sec:latanchor}, holds at the iterated zero
depth for expressions formed from fixed subspaces
(Lemma~\ref{lem:latsmithlift} and Corollary~\ref{cor:latsmithprod}). This
supplies the rank part of the specialization conditions in
Section~\ref{sec:latorbitgeo} for the limit model of
Subsection~\ref{sec:latsamplerank}.}

Fix $\mathfrak p$. In the diagonal reductions
we can work over the subring
\[
       R=\{a\in E:\ord_{\mathfrak p}a\ge0\}.
\]
It is a discrete valuation ring with fraction
field $E$ by \cite[Example 3.26(c) and
Proposition 3.27]{ANT}. Indeed a nonzero
ideal is generated by any element of least
order in it. The quotients modulo $\pi^t$
are unchanged by completion by density and
agreement of orders. Diagonalizing an
$E$-basis matrix after clearing denominators
as in Section~\ref{sec:latredfinite} gives
saturated lattice bases over $R$ extending
to ambient bases. These bases stay saturated
on completion. Conversely the $E$-span of
a subset of a basis over $R$ has that subset
as a basis of its saturated lattice. This
allows us to make the following lifts over
the original field.

\begin{lemma}\label{lem:latsmithlift}
In the rank quotient of
Section~\ref{sec:latsamplerank} write
$\xi=\xi_{\mathfrak p}$. For any two
objects $W,U$ in the same ambient power
there is $J\subseteq W$ with
\[
               \xi J=\xi W\cap\xi U .
\]
Also there is $W'$ with
$\xi W'=\xi U$ and
$d_0(W,W')=d_0(\xi W,\xi U)$. No finite-height
condition is imposed on the lifts.
\end{lemma}
\begin{proof}
\proofstep{Diagonalization}
Use representatives $W_n,U_n$ and the
map from the saturated lattice of $W_n$
to the ambient free lattice modulo the
saturated lattice of $U_n$. The latter
quotient is free. Diagonalize the map
over $R$, and include an exponent $+\infty$
for each zero column in the resulting
domain basis. Write
\[
       u_{n,i}=\frac{e_{n,i}\log q}{L_n},
       \qquad F(a)=\lim_{\mathcal U}
           \frac{\#\{i:u_{n,i}\le a\}}{B_n}
                         \quad(a>0).
\]
Choose $a_n>0$ tending to zero along
$\mathcal U$ such that the normalized
count for $u_{n,i}\le a_n$ tends to $F(0+)$.
Indeed for $a=1/j$ take a filter member
on which the count is within $1/j$ of $F(a)$,
and use decreasing members and the last
available index as before.

\proofstep{The lift $J$}
Let $J_n$ be the $E$-span of the basis
columns with $u_{n,i}>a_n$. At depth
$t_n=\lceil L_n\tau/\log q\rceil$ the
intersection of the two reductions is
the kernel of the reduced map, by the
saturated choices. On the $i$th domain
coordinate the proportion of length in
the kernel is $\min(1,e_{n,i}/t_n)$.
The discarded coordinates therefore change
the normalized rank distance by at most
$k a_n/\tau$ for ambient power $k$. On retained
coordinates the deficit is at most
\[
          \#\{i:a_n<u_{n,i}\le2\tau\}/B_n
\]
for all sufficiently large $n$ at this
fixed $\tau$, by the ceiling convention.
After the first limit the total error is
at most $F(2\tau)-F(0+)$. This goes to
zero in the second limit, proving the
assertion for $J$.

\proofstep{The lift $W'$}
Interchange $W,U$ to obtain $J'\subseteq U$
with $\xi J'=\xi J$. Choose a complement $C$
of $J'$ inside $U$ by using the remaining
members of the corresponding lattice basis
at each $n$. Its reductions are complements
at every depth. Hence $\xi C\cap\xi W=0$
and $\xi C+\xi J=\xi U$. Put $W'=J+C$.
Then $W\cap C=0$ by order and rank
preservation. Thus $W\cap W'=J$ and
$\xi W'=\xi U$ by inclusion and equality
of ranks. The formula for distance follows.
\end{proof}

\begin{corollary}\label{cor:latsmithprod}
At a fixed prime the image of the full
ordinary rank space under $\xi$ is closed
under sums, intersections and rank limits.
The same holds for the image with prescribed
tensor support. In a rank-one tensor ambient
space with no shared auxiliary coordinate
factor, for expressions in these images
formed after specialization on disjoint
sets of tensor factors, intersection has
rank the product of the two ranks.
\end{corollary}
\begin{proof}
Intersections follow from
Lemma~\ref{lem:latsmithlift}, and in its
proof $\xi W+\xi U=\xi(W+C)$ by inclusion
and the direct-sum ranks. From a Cauchy
sequence in the image take a subsequence
with summable successive distances. Lift
the first member and then lift the next
ones successively at exactly their pairwise
successive distances. The lifts converge by
completeness and their limit has the required
image. For prescribed support apply this
argument to the factors on that support,
then tensor with the remaining full space.
Such repetition preserves all distances
in the two limits and commutes with the
lattice operations. Finally choose lifts
on the two disjoint supports. Their separate
reductions have intersection rank equal
to the product for every $n$, as
proved above. Passing to the two limits
gives the assertion.
\end{proof}

For comparison, the exact positive-depth
law for arbitrary submodules on two disjoint
factors of dimensions $b,b'$ can be given
explicitly. Work modulo $\pi^t$ in bases
diagonalizing their inverse images in the
free modules over $R$. Include zero components
with exponent $t$ and let the lists of
fractions of occupied length be
$a_i=1-e_i/t$ and $a'_j=1-e'_j/t$.
The lifts to the ambient tensor space with
full complementary factors have intersection
rank
\begin{equation}\label{eq:latminprofile}
 \frac1{bb'}\sum_{i,j}\min(a_i,a'_j)
    =\int_0^1
        \frac{\#\{i:a_i>s\}}b
        \frac{\#\{j:a'_j>s\}}{b'}\,ds .
\end{equation}
Indeed the larger exponent is required
in coordinate $(i,j)$, and the length of
the intersection of two intervals starting
at zero is their smaller length. This
identity passes to limits of the
distribution functions $s\mapsto\#\{i:a_i>s\}/b$
at continuity points. To justify this even
for the filter limits, take limits at rational
thresholds first and extend monotonically.
Sandwich the bounded products by step sums
on grids of mesh $1/k$. Their integrals
differ by at most $1/k$ by monotonicity.
The resulting formula applies successively
to both limits. Submodules depending on the
depth can have a nontrivial intermediate
distribution function even in the second limit. For
example $\pi^{\lfloor t/2\rfloor}$ times
the whole module gives limiting fractional
length $1/2$ in every coordinate. This
explains the restriction to the closed image
of $\xi$ in Corollary~\ref{cor:latsmithprod}.

\subsection{Supported extrema and degrees of tensor products}
\label{sec:latsampletensor}

\sectionopening{In this subsection, we supply the abstract interval
conditions preceding Proposition~\ref{prop:latflag} for the rational limit
model of Subsection~\ref{sec:latsamplerank} on two sets of tensor factors
under the growth condition \eqref{eq:latsamplegrowth}
(Lemma~\ref{lem:latsamplesupport} and Theorem~\ref{thm:latsamplecorner}),
and we compute the section suprema \eqref{eq:latsampleh}.}

Use
$\,\deg=-H$ and rank-one ambient spaces in
the normalization of \eqref{eq:latminheight}.
The finite-height sublattice plays the role
of $\mathcal B$. Indeed applying
\eqref{eq:latfiniteadd} to minimizing
representatives gives
\[
 H(U\cap V)+H(U+V)\le H(U)+H(V).
\]
The rank completion has increasing joins
and decreasing meets, since a nested sequence
is Cauchy with distances equal to differences
of ranks and the order is closed. Thus
Lemma~\ref{lem:latmonotone} applies to the
extended degree. In particular the replacement
degree of \eqref{eq:latregular} is the degree
used here. By support on a set of tensor
factors we mean that the object is obtained
from that subproduct by adjoining the
remaining full space. This is a closed
condition by completeness and isometry.

\begin{lemma}\label{lem:latsamplesupport}
Adjoining a full tensor factor preserves $H$.
For finite-height endpoints $B\subseteq A$
supported on one set of factors, and any
real $s$, the largest maximizer of
$\deg X-srX$ in $[B,A]$ has the same
support restriction.
\end{lemma}
\begin{proof}
\proofstep{Slices}
For fixed $n$ write the space as
$V^m$ with the complementary factor of
dimension $m$. For $W\subseteq V^m$ let
$W_j$ be the projection on coordinate
$j$ of its intersection with the subspace
supported on the first $j$ coordinates.
By projection and passage to the kernel,
\[
     \dim W=\sum_j\dim W_j,\qquad
     \mathcal H(W)\ge\sum_j\mathcal H(W_j).
\]
The projection has norm one at each
embedding. For two such spaces the slices
of their intersection lie in the intersections
of the slices. Hence both directed excesses
and distance dominate the corresponding
sum over slices. A repeated space has all
its slices equal to the factor. In normalized
variables the sums become averages, since
the dimension denominator is multiplied
by $m$, while $L_n$ is unchanged.

\proofstep{Invariance of $H$}
Repetition preserves finite normalized
height, giving one inequality for $H$. If
the enlarged object has finite height,
slice a minimizing representative. Mean
distance to a fixed representative of the
factor tends to zero along $\mathcal U$.
If these mean errors are $\eta_n$, use
penalties $\lambda_n=(\eta_n+1/n)^{-1/2}$,
so $\lambda_n\to\infty$ and
$\lambda_n\eta_n\to0$ along $\mathcal U$.
Choose a slice minimizing normalized height
plus $\lambda_n$ times distance to the
factor. By comparison with the mean its
distance tends to zero and its limiting
height is at most the enlarged height.
This proves the reverse inequality.

\proofstep{Supported maximizers}
Now let $X$ be any finite-height competitor
between the repeated endpoints. For each
slice $Y$ of its minimizing representative,
use the objective
\[
   \frac{\mathcal H(Y)}{\dim(V)L_n}+s r(Y)
         +\lambda_n\big(e(B_n',Y)+e(Y,A_n')\big)
\]
with $A_n',B_n'$ the representatives of
the two factor endpoints, and rank and
excess normalized on $V$. Again the mean
of the excesses tends to zero. Choose
$\lambda_n$ as before and minimize over
the slices. Nonnegativity of height and
boundedness of $s r(Y)$ show that the chosen
excesses tend to zero. Thus the chosen
slices give a factor competitor with
$\deg-sr$ at least that of $X$.
By Lemma~\ref{lem:latmonotone} the maximum
on the factor is attained. Our comparison
proves there is a supported maximizer in
the enlarged space. In fact take supported
maximizers at $s-1/j$. They decrease with
$j$, and contain every ambient maximizer at
$s$, by the comparison with intersection
and sum in that lemma. Their limit is
supported and is a maximizer at $s$ by
upper semicontinuity. Hence it is the
largest such maximizer.
\end{proof}

\begin{theorem}\label{thm:latsamplecorner}
Work over $\Q$ and take disjoint sets of
tensor factors of dimensions $b_n,b'_n$
for each $n$. Suppose
\begin{equation}\label{eq:latsamplegrowth}
         \lim_{\mathcal U}\frac{\log(b_n b'_n)}{L_n}=0 .
\end{equation}
Then both degree identities in
\eqref{eq:latcornerd} and the upper slope
inequality following them hold for the
rank spaces of the limit model with
finite-height endpoints. In particular
Proposition~\ref{prop:latflag} applies
on these two sets of tensor factors.
\end{theorem}
\begin{proof}
\proofstep{Slope polygons}
We give the finite slope estimates first
and then address changes of representative.
For a Euclidean lattice $M$ use unscaled
degree $d(M)=-\log\operatorname{covol}M$
and write $n_M$ for its rank. Use the
induced metric on sublattices, the quotient
metric by orthogonal projection on quotients,
and the tensor metric with products of
orthonormal bases orthonormal. Take
saturated sublattices, equivalently the
intersections of $M$ with rational subspaces.
An integral basis of such a sublattice extends
to one of $M$. This follows by the Euclidean
algorithm on a primitive vector to make it
the first basis vector, then induction in
the quotient, where the remaining sublattice
is still saturated. In particular degrees
add on the resulting exact sequences, by
taking the volumes in this order. On
saturated sublattices of $\Z^b$ with the
ordinary Euclidean metric, $d=-\mathcal H$
because the primitive exterior coordinate
vector has finite norms one.

For $s\in\R$ put
\[
                P_s(M)=\max_{U\subseteq M}
                         (d(U)-s n_U),
\]
including zero of degree zero. Maxima
exist since, for a fixed rank, a bound on
covolume leaves finitely many possible
integral exterior vectors in the exterior
power lattice. The vector determines its
rational span by wedging with one further
vector. When $M\ne0$ let $\mu_{\max}(M)$ be
the largest $d(U)/n_U$ for nonzero $U$.
The lattice is semistable if its own slope
$d(M)/n_M$ is this maximum.

For a saturated $N\subseteq M$ we have
\begin{equation}\label{eq:latPs}
          P_s(M)\le P_s(N)+P_s(M/N).
\end{equation}
Indeed for each $U$ take $U\cap N$ and
the saturation of the image $(U+N)/N$
of $U$ in $M/N$. Projection from
$U/(U\cap N)$ into $M/N$ contracts lengths
and saturation can only decrease covolume,
so the two degrees sum to at least $d(U)$.
This also gives supermodularity of $d$,
with sums taken saturated. Take a nonzero
subspace of maximum slope and of largest
rank among them. It is semistable, and in
the quotient every nonzero subspace has
strictly lower slope by considering its
inverse image. Repeating gives a finite
filtration with semistable grades $M_i$ of
strictly decreasing slopes $\mu_i$.
Equation~\eqref{eq:latPs} and taking the
initial segment of grades of slope greater
than $s$ show
\[
              P_s(M)=\sum_i n_{M_i}(\mu_i-s)_+ .
\]

\proofstep{The tensor bound}
We require the following bound for
positive-rank $M,N$,
\begin{align}
  P_{s+t+\omega}(M\otimes N)
        &\le n_N P_s(M)+n_M P_t(N),
                                                  \label{eq:latPtensor}\\
  \omega&=\tfrac12\log(n_M n_N) .
                                                  \nonumber
\end{align}
First we prove the maximal slope bound. Let $w$ be a
nonzero lattice tensor. Expand in a basis of
the saturated image in $M$ of the contraction
$N^\vee\to M$. Thus $w=\sum_{j=1}^l x_j\otimes y_j$
with the $x_j$ an integral basis of that
saturated image, the $y_j$ integral by basis
extension and independent by the definition
of $l$. For their Gram matrices $G,G'$,
\[
 \|w\|^2=\Tr(GG')\ge l(\det G\det G')^{1/l}
       \ge l\exp\big(-2\mu_{\max}(M)-2\mu_{\max}(N)\big).
\]
Use the arithmetic-geometric mean inequality
on $G^{1/2}G'G^{1/2}$, then the covolumes
of the two spans, allowing saturation.
In any rank-$k$ lattice the shortest nonzero
length is at most $\sqrt k$ times the
$k$th root of the covolume. Indeed open
cubes of side the shortest length divided
by $\sqrt k$ at the lattice points are
disjoint. The volume of one cube is at most
the covolume by cutting along a fundamental
parallelepiped and translating its pieces
back. Applying this in every nonzero
sublattice proves
\[
  \mu_{\max}(M\otimes N)
       \le\mu_{\max}(M)+\mu_{\max}(N)+\omega
\]
for this $\omega$. For a sharper
published estimate see
\cite[Theorem A, p.~452]{BostChen}.

To deduce \eqref{eq:latPtensor}, apply the
maximal slope bound to each pair of
semistable grades, whose ranks are at most
$n_M$ and $n_N$. The tensor product
has a filtration with grades $M_i\otimes N_j$.
For instance use lexicographic order of
the pairs in bases adapted to the two
filtrations. Each initial span is saturated
since it is spanned by a subset of a tensor
basis. For each factor project each basis block
orthogonally off the span of the strictly
earlier blocks, leaving its internal quotient
Gram matrix intact. Tensoring the projected
blocks changes each product vector only by
terms from strictly earlier pairs of grades.
The resulting blocks are mutually orthogonal.
This proves that the indicated quotient
metric is the tensor metric of the grades. Using \eqref{eq:latPs} along
this filtration gives \eqref{eq:latPtensor}
because
\[
         (\mu_i+\nu_j-s-t)_+
                    \le(\mu_i-s)_++(\nu_j-t)_+
\]
where $\nu_j$ are the slopes for $N$. We
use zero for $P$ of a zero lattice and
omit such grades.

\proofstep{Recognizing minimizing representatives}
For a rational space $X_n\subseteq\Q^{b_n}$
let $M_n=\Z^{b_n}$ and let $U_n$ denote
its saturated lattice. Assume the limit of
$\mathcal H(X_n)/(b_n L_n)$ is finite here
and take all limits in $n$ along $\mathcal U$.
The representatives $X_n$ minimize height
in \eqref{eq:latminheight} if and only if
\begin{equation}\label{eq:lattailslope}
 \lim_{a\to\infty}\lim_{\mathcal U}
     \frac{P_{aL_n}(M_n/U_n)+P_{aL_n}(U_n^\vee)}
           {b_nL_n}=0 .
\end{equation}
To prove the criterion suppress the subscript
$n$ on lattices. A saturated sublattice of
$M/U$ comes from an enlargement $U\subseteq Z$
and has degree $d(Z)-d(U)$. A saturated
sublattice of $U^\vee$ is $(U/I)^\vee$
for a saturated $I\subseteq U$ and has
degree $d(I)-d(U)$. For the latter take
the common kernel in $U$, use saturated
basis extension to identify the dual of
the quotient and note that the dual metric
is the induced one on the annihilator.
Dual covolumes are reciprocal. In both
cases the improvement is at most $-d(U)$
since $d$ is nonpositive in $M$.

If \eqref{eq:lattailslope} fails, one of
the two nonincreasing limits of normalized
terms stays above a fixed positive number
for arbitrarily large integers $a$. Use a
maximizing sublattice of that type. Its
rank divided by $b_n$ is at most
$-d(U)/(a b_nL_n)$ by comparison with zero.
It gives a strict improvement of normalized
height by a fixed positive amount on a
filter member. Restrict to a filter member
where $-d(U)/(b_nL_n)$ stays bounded, and
choose $a$ tending to infinity by the
decreasing-member diagonal construction
of \eqref{eq:latminheight}. The changes
in rank distance tend to zero and the
improvement persists, contradicting
minimality.

Conversely for any competing lattice $Y$
in $M$, with $I=U\cap Y$ and $Z$ the
saturation of $U+Y$, supermodularity gives
\begin{align*}
 d(Y)-d(U)
 &\le d(Z)-d(U)+d(I)-d(U)\\
 &\le P_{aL_n}(M/U)+P_{aL_n}(U^\vee)
                     +aL_n(n_Z-n_I).
\end{align*}
Divide by $b_nL_n$. For representatives
of the same rank class the last term
vanishes in the first limit for fixed $a$.
The criterion follows by letting $a$ grow.

\proofstep{Passing to tensor corners}
Choose minimizing factor representatives
of $B\subseteq A$ and $D\subseteq C$ in
the statement of \eqref{eq:latcornerd}.
They can be taken nested. For example
replace the first pair by its intersection
and sum. The rank classes do not change,
the sum of the heights cannot increase by
\eqref{eq:latfiniteadd}, and neither limiting
height can be less than its infimum.
These choices are made on the supporting
factors by Lemma~\ref{lem:latsamplesupport}.

Consider the three successive grades on
each side, for the flags
$0\subseteq B\subseteq A\subseteq\mathbf1$
and $0\subseteq D\subseteq C\subseteq\mathbf1$
for each $n$. For each such grade
$G=U'/U$, both $P_{aL_n}(G)$ and
$P_{aL_n}(G^\vee)$ divided by the respective
ambient dimension and by $L_n$ have
vanishing iterated limits as in
\eqref{eq:lattailslope}. Indeed $G$ embeds
isometrically as a saturated sublattice
of $M/U$ and $G^\vee$ in $(U')^\vee$,
where $M$ is the corresponding full
ambient lattice. The endpoint criterion
applies also to zero and the full space.

For any pair of these grades their tensor
product and its dual have the same vanishing
property with denominator $b_n b_n' L_n$.
Use \eqref{eq:latPtensor} at $s=t=aL_n$.
The extra $\omega$ is at most $L_n$ on
a filter member by \eqref{eq:latsamplegrowth},
so the
estimate applies at $(2a+1)L_n$ by monotonicity.
The dual of the tensor product has the
tensor metric of the duals, by dual bases.

Every lower set of pairs of grades in
the product order defines a saturated
subspace of the tensor lattice by taking
the associated basis vectors. It has a
filtration by the included grades and its
quotient one by the remaining grades.
Indeed start a linear extension of the
product order with that lower set. The
block projection argument above works
unchanged because every correction term
has weakly smaller indices with at least
one strict inequality. Dualizing a filtration
reverses the order and dualizes each grade
by the annihilator description. Apply
\eqref{eq:latPs} to the dual of the subspace
and the quotient. Equation~\eqref{eq:lattailslope}
now shows that every one of these lower sets
gives minimizing representatives. Here the
normalized heights are bounded beforehand.
For a rectangular initial set this follows
from the tensor determinant identity
\[
 d(M\otimes N)=n_M d(N)+n_N d(M),
\]
obtained by orthogonalizing the two bases.
For a union of initial rectangles use
\eqref{eq:latfiniteadd} and nonnegativity
of height.

In particular all four rectangles associated
to the two pairs of endpoints and the
union giving $J$ are minimizing. Degrees
are sums of the degrees of the included
tensor grades. Inclusion-exclusion and the
tensor determinant identity give precisely
\eqref{eq:latcornerd} upon division and
passage to the limit, including in any
larger ambient product by
Lemma~\ref{lem:latsamplesupport}.

\proofstep{The upper slope bound}
For nested minimizing representatives
$U_n\subseteq U'_n$ of $U\subseteq U'$
the limiting upper slope bound $s$ on
$U'/U$ is equivalent to
\begin{equation}\label{eq:latPscriterion}
        \lim_{\mathcal U}
          \frac{P_{sL_n}(U'_n/U_n)}{b_n L_n}=0 .
\end{equation}
Here we denote the saturated lattice by
the same symbol as the representative.
Indeed the normalized quantities are
bounded by the normalized height of $U_n$
plus $|s|$. A positive limiting maximum
would give a violating intermediate space
by taking inverse images of the finite
maximizers. Its limiting degree is at
least the limit of their representative
degrees in the ambient space. Conversely
each finite-height intermediate space
admits minimizing representatives between
the two given representatives. Intersect
a minimizing sequence with $U'_n$, then
take the saturated sum with $U_n$. Both
operations retain minimality by the nested
pair argument. Thus \eqref{eq:latPscriterion}
bounds every competitor as required.

The quotient for $(A\cap C)/J$ is exactly
the tensor of the two middle grades with
the induced tensor metric, by the lower
set argument. Use \eqref{eq:latPtensor}
at $sL_n,tL_n$ on these two grades, and
apply \eqref{eq:latPscriterion} to both
factors. Decreasing the threshold on the
tensor product by $\omega$ changes $P$ by at
most $b_nb'_n\omega$ before normalization, since
$P$ is a maximum of affine functions with
absolute slopes at most the dimension.
This error vanishes after normalization
by \eqref{eq:latsamplegrowth}. This proves the upper bound
$s+t$ on the supporting product and hence
on the whole ambient lattice by
Lemma~\ref{lem:latsamplesupport}.
\end{proof}

In fact, if $\log(b_nb'_n)/L_n$ has a
finite filter limit $\ell$, the two degree
identities still hold unconditionally.
In the tail argument replace $(2a+1)L_n$
by $(2a+\ell+1)L_n$, which absorbs the
logarithmic error on a filter member.
For the last slope comparison take
$(s+t+\ell/2+\eps)L_n$ as threshold,
then let $\eps\downarrow0$. This gives
the unconditional upper bound $s+t+\ell/2$.

\paragraph{Growth in the construction of Proposition~\ref{prop:latboxsample}.}
Suppose the inner dimensions in
Section~\ref{sec:latboxaver} satisfy
$\log b_D=O(D)$ along the chosen sequence.
In Proposition~\ref{prop:latboxsample}
we can arrange
\begin{equation}\label{eq:latfastsample}
                   n\log B_n=o(L_n)
\end{equation}
so that \eqref{eq:latsamplegrowth} holds
even for the full product of $n$ tensor factors.
Indeed first impose $c_n\ge n^3$. Once
$c_n$ has been chosen, the finitely many
idèles and hence the joint partition by
marked point sets are independent of $D$.
The replacement is a function of those
data at each $D$. The heights of the
individual replacements divided by $c_n$
in the normalization of
\eqref{eq:latboxheight} are bounded uniformly
for sufficiently large $D$ at this fixed
$n$. To see this, use the proof of
Lemma~\ref{lem:latboxheight} on each marked
point set. Its sum bound controls each
nonnegative summand, including the one for
the centre itself. Thus the length $J_n$ of
the list needed in the rounding can be fixed
before choosing $D_n$. More explicitly, for
$M_n$ pieces and an eventual common bound
$H_n\ge1$ for the normalized heights, use
a denominator larger than $2nM_nH_n$.
The error in total absolute weight is at
most $2M_n/J_n$. Now increase $D_n$ until
\[
     \frac{n\log(J_n\, n!\,D_n)}{c_nD_n}\le1/n.
\]
As $B_n=J_n\, n!\,D_n b_{D_n}$, the remaining
term in $n\log B_n/L_n$ is $O(n/c_n)$.
The same argument applies if the dimension
bound holds on a further infinite subsequence
which retains the required count and
separation estimates.

\paragraph{Numerical values of the section suprema.}
In the rational limit model write $b_n$
for the ambient dimension and assume
$\log b_n=o(L_n)$. For finite-height
$B\subseteq A$ take nested minimizing
representatives and let $M_n$ be the
associated Euclidean quotient lattices.
For $v>0$ we claim
\begin{equation}\label{eq:latsampleh}
 h_v(A/B)=\lim_{\mathcal U}
       \frac{1}{b_nL_n}\sum_{i=1}^{n_{M_n}}
                       (vL_n-\log\lambda_i(M_n))_+ ,
\end{equation}
where $\lambda_i$ are the successive minima
for the Euclidean ball. Indeed the same
two arguments as in \eqref{eq:latPscriterion}
show that the supremum
\[
 \sup_{B\subseteq X\subseteq A}
       \big(\deg X-\deg B+v(rX-rB)\big)
\]
is the limit of $P_{-vL_n}(M_n)/(b_nL_n)$.
For one inequality lift finite maximizers
and for the other clip minimizing
representatives to the interval.

For a Euclidean lattice $M$ of rank $k>0$
we have
\[
    \log\operatorname{covol}(M)
       \le\sum_i\log\lambda_i(M)
       \le\log\operatorname{covol}(M)+\tfrac k2\log k .
\]
Choose successively shortest vectors outside
the span of the preceding ones. Their lengths
are the successive minima, since among any
$i$ independent vectors at least one is
outside the span of the first $i-1$ chosen
vectors.
They span a sublattice of full rank, giving
the lower bound by the volume inequality
for a parallelepiped. In an orthonormal
basis adapted to this flag divide coordinate
$i$ by $\lambda_i$.
A nonzero vector with
last nonzero coordinate $j$ had original
length at least $\lambda_j$ and thus now
has length at least one. The disjoint cube
argument above gives covolume at least
$k^{-k/2}$ after scaling, proving the
other bound.

For a sublattice its $i$th minimum is at
least the $i$th minimum of $M$. Thus
$P_w(M)$ is at most
$\sum_i(-w-\log\lambda_i(M))_++(k/2)\log k$.
It is at least this sum without the error
term by taking the saturated span of the
initial vectors whose contributions are
positive. The error disappears on division
by $b_nL_n$, proving \eqref{eq:latsampleh}.

The formula does not construct a section
operation preserving intersections. For
example, in $\Z^3$ put $q_n=\lfloor e^{aL_n}\rfloor$
for fixed $a>0$ and take the rational planes
\[
       U_n:\ z=q_n y,\qquad
       V_n:\ z=(q_n+1)x .
\]
Each has a spanning pair of integral vectors
of lengths at most $q_n+2$, while their
intersection has primitive generator
$(q_n,q_n+1,q_n(q_n+1))$. At every fixed
$t\in(a,2a)$ the spans of vectors of
length at most $e^{tL_n}$ in the two planes
are eventually the full planes. Their
intersection is a line, whereas the span
at this bound in the intersection is
zero. The discrepancy persists on compact
subintervals of positive length and under
repetition. Thus passing to short-vector
spans on each level and averaging ranks
would still leave the required intersection
identity unproved.

\section{An abstract marked-line argument and a rational annulus}\label{sec:latabstract}

\sectionopening{In this section, we separate the use of number-field matrices from the
realization of an entire family of marks, which matters by
Theorem~\ref{thm:latcarry} of Section~\ref{sec:latbox}.
Theorem~\ref{thm:latabsbox} and Corollary~\ref{cor:latabsaction}
(Subsection~\ref{sec:latabsjet}) give the
comparison in an abstract rank space; Propositions~\ref{prop:latabsbits}
and~\ref{prop:latabsline} (Subsections~\ref{sec:latabsbits}
and~\ref{sec:latabsline}) lead to the annular estimate over $\Q$ of
Theorem~\ref{thm:latabsannulus} (Subsection~\ref{sec:latabsannulus}); and
Theorem~\ref{thm:latabsmove} (Subsection~\ref{sec:latabsflat}) removes the
product law from the generator test.}

\subsection{An abstract version of the marked-line argument}
\label{sec:latabsjet}

\sectionopening{In this subsection, we state algebraic and metric
hypotheses on one model, before any passage to small adelic boxes, and
prove that the comparisons of Section~\ref{sec:latbox} hold in it without
inner limits (Theorem~\ref{thm:latabsbox}). Corollary~\ref{cor:latabsaction}
then gives the rank action of Subsection~\ref{sec:latanchor}. The
distinction between number-field matrices and a realization of the marks
matters by Theorem~\ref{thm:latcarry}.}

\paragraph{Matrix action.}
Let $D$ run through factorials tending to
infinity. For fixed $r,s$ use sequences of
scalar matrices over $E$ of size $sD$ by
$rD$. Call a sequence admissible if for
some fixed finite set of finite places and
a constant $C$ the entries are integral
off this set and have absolute values at
most $e^{CD}$ at this set and at all
embeddings. We ignore finitely many initial
indices. This class is closed under addition,
matrix products and assembly from a fixed
number of blocks. For products use the
ultrametric inequality at the finite places
and absorb $O(D)$ summands in the exponential
bound at infinity. Identify sequences that
are eventually equal. We do not require a
faithful action. For example a projection
onto a single scalar coordinate acts as
zero for any such action with the rank
rules below. For every fixed $k$ we can
pack $k$ disjoint conjugates into one
block using permutation matrices. Their
images have equal rank and form a direct
sum by the orthogonal idempotent identities.
Thus each has rank at most $1/k$. Strict
rank now gives the assertion.

Suppose a vector space $\mathcal V$ over $E$
has a collection of specified subspaces of
each finite power. Suppose the admissible
matrices act by linear maps
$\mathcal V^r\to\mathcal V^s$, a unital
additive action respecting composition,
coordinate operations and the scalar action
of $E$. Use the following conditions.
\begin{enumerate}
\item The specified subspaces contain zero
and full space, are closed under products,
sums, intersections, images and inverse
images for the stated maps, and carry a
strict modular rank additive on products,
normalized by $r(\mathcal V)=1$, satisfying
rank-nullity. Use the same distance and
excess as before. In particular dimensions
in this setting always mean these ranks.
\item Height $H$ is nonnegative, submodular,
additive on products, zero at zero and top.
For a coordinate projection $P$ assume
\[
        H(PS)+H(S\cap\ker P)\le H(S),
\]
identifying the kernel with its remaining
coordinates. For an everywhere finite-integral
matrix on $r$ blocks with archimedean
entry bound $e^{CD}$, $C\ge0$, suppose the
graph has height at most $rdC$, where
$d=[E:\Q]$. In particular this bounds the
height of the image, by projection. An admissible
coordinate permutation hence preserves
height. Indeed intersect the product of
the given space and the full target space
with its graph and project, and use the inverse
permutation for the reverse inequality.
We allow
infinite heights outside the indicated
finite-height spaces and their consequences.
\item At each finite prime $\mathfrak p$ and
real depth $\Delta>0$ assume reduction to a
system of distinguished submodules with
strict modular rank, preserving order, rank,
zero, top and products. Matrices integral
at $\mathfrak p$ act on the reduced spaces
with the same sum, composition, coordinate
and rank-nullity rules. Assume the same
closure properties for the distinguished
submodules, including the kernels of
these maps. Require
$L\bar S\subseteq\overline{LS}$ for these
matrices. Assume a matrix acts as zero
after reduction if its entries have
\begin{equation}\label{eq:latabszero}
   \liminf_D D^{-1}\min_{i,j}
           \ord_{\mathfrak p} L_{ij}>\Delta/\log q,
               \qquad q=N\mathfrak p .
\end{equation}
This condition only concerns matrices
from the admissible class.
\item For each fixed pair the reduced
distance is nondecreasing in depth, and
\eqref{eq:latincidenceloss} holds for the
same pair at every finite list of distinct
primes with arbitrary positive depths.
\item Each mark is neutral (has height zero)
and is invariant
under all the admissible one-block
endomorphisms, so that a rectangular matrix
carries powers of the mark into powers of
the same mark. A point is unmarked in the
terminology above precisely if its mark is
the whole space.
\end{enumerate}

For $E=\Q$ one may begin with an abelian
group and specified subgroups. The action
of the constant rational scalar matrices
gives the group its rational vector space
structure. If $n$ is a positive integer,
$nU\subseteq U$ has the same rank as $U$
by the inverse scalar map, so $nU=U$.
Thus the specified subgroups are subspaces.

For invariance in (5) it suffices to have
the intersection identity
\[
      r\big(\operatorname{graph}(L)
                  \cap (Y\times Y)\big)=rY
\]
for every one-block matrix and every mark
$Y$. Indeed projection onto the first
coordinate is injective there, and its
image lies in $Y$ and has the same rank.
This identity is a disjoint-support rank
identity when $Y$ is on tensor factors
disjoint from those of the matrix action
and the joint
restriction of a two-coordinate graph
to $Y$ on both coordinates multiplies
its rank by $rY$.

For a finite set $X$ with such marks
define sections and jets using the
\emph{matrices} of the operations in
Section~\ref{sec:lattaylor}. For example
write $J_{a,l}^{R}$ for the sequence taking
a scalar polynomial of degree $<RD$ to its
first $lD$ Taylor coefficients at $a$.
Then in $\mathcal V^R$, for $R>0$,
\[
 \mathcal S_X(R)=
       \bigcap_{a\in X}(J_{a,m}^{R})^{-1}(M_a^m),
 \qquad V_X(a,i)=J_{a,1}^{iN+1}\mathcal S_X(iN+1).
\]
For $R\le0$ use zero as before. The count
uses $r\mathcal S_X(\alpha N-l|U_X|)$ in
\eqref{eq:latjetcount} and the same
normalizing factor $m^2(g+1)N$.
For each box use the same finite marking,
with one mark per index in the stated
space. Use the direct product of the $m$
jets at an unmarked origin and zero when
$\|z_\infty\|\le1/2$, in place of $W_{m,D}$. Divide its rank and
height by $m$ to make the ambient rank one.
Denote this value by $W_m$. All statements
at a single block now use unscaled rank on
$\mathcal V$. In particular $D$ is internal
to the matrix sequences and is absent from
the rank expressions.

\begin{theorem}\label{thm:latabsbox}
Under the stated hypotheses the following
conclusions hold in this rank space.
\begin{enumerate}
\item Equations \eqref{eq:latjetcount},
\eqref{eq:latjetloss}--\eqref{eq:latjetdist}
hold with the same rank conventions and
zero errors. In place of $t_0,t'$ use
depths $h_0 m s_0\log q$ and $h'm s_0\log q$.
\item Lemma~\ref{lem:latboxnear},
Proposition~\ref{prop:latboxcomp} and
Theorem~\ref{thm:latboxfine} hold without
any inner limits. In particular the depth
in \eqref{eq:latboxfine} is
$hm\log q/|x_0|$.
\item Lemma~\ref{lem:latboxheight} and
Proposition~\ref{prop:latboxpropagate} hold
with $W_m$ and without the inner limits.
\end{enumerate}
\end{theorem}
\begin{proof}
\proofstep{Polynomial identities}
All polynomial degrees and
truncation sizes needed here are bounded
by fixed multiples of $D$ for fixed
$X,m,\rho$. Translation, scaling, coefficient
selection, multiplication by fixed linear
factors to such powers and truncated division
by scalar units of this same form are
admissible. For division the coefficients
of $(u+vT)^{-l}$ for fixed $u\ne0,v$ and
$l>0$ are
\[
            u^{-l}(-v/u)^j\binom{l+j-1}j .
\]
The binomial coefficients are bounded at
infinity by $2^{l+j}$ and integral at
every finite place. Other factors have
bounded exponential size and fixed possible
denominator support. This argument also
bounds products of a fixed number of such
series and sums with polynomially many
terms.
For ordinary polynomial division by a product
of powers of fixed monic linear factors,
reverse the coefficients, divide the reversed
polynomial by the corresponding product
of units $(1-cT)^l$, and reverse the quotient
back. These bounds apply to the particular
inverses needed below. In general an admissible
matrix need not have an admissible inverse.

\proofstep{The jet count}
In particular \eqref{eq:latcauchyjet} and
the change of coordinates by the polynomials
$P_a$ there have admissible matrices in
both directions on the domain, with an
admissible projection recovering the
$P_a$ from the image. The identities are
identities of scalar matrices at every $D$
and so also of the given actions. Division
by the product of the unmarked linear
factors to power $lD$ identifies the kernel
of the required jets at the unmarked points
with the smaller polynomial space. To see
exactness after applying the action, at
each $D$ the kernel is the image of
multiplication by the product, with left
inverse given by polynomial division.
The remainder is an admissible linear function
of the vanishing jets by the same interpolation
formula on the unmarked subset. Thus the
factorization through the jet map persists
under the action. If the product exceeds
the available degree, extend by zeros in
the interpolation domain to see injectivity
instead. On marked coordinates all the
resulting changes of jets are invertible
admissible matrices, hence preserve each
power of the mark in both directions.
This proves \eqref{eq:latjetcount} including
the cases of no constraints or zero domain.
The same argument justifies the kernel
division by $(X_0-a)^D$ in the proof of
\eqref{eq:latboxlabel}. It also shows that
if $iN\ge m(N-|U_X|)$ the $i$th value
is full, by the explicitly prescribed
solution in Section~\ref{sec:lattaylor}.

\proofstep{The transforms of Lemma~\ref{lem:latjetwindow}}
For the argument of
Lemma~\ref{lem:latjetwindow} use
Lemma~\ref{lem:latjetop} with the degree
bound a fixed multiple of $D$ and with
an admissible filtration-preserving
operation. Its construction defines one
admissible matrix. In fact the divided
derivatives have binomial entries, and the
double sum with its multipliers uses only
polynomially many summands of the sizes
just checked. The required identity
holds as a matrix identity on scalar
polynomials. At any marked point $c$, the
first $mD$ coefficients of the image factor
through the first $mD$ coefficients of the
argument at $c$.
To verify this, replace the polynomial by
its truncated Taylor expansion there,
converted back to polynomial coordinates.
The discarded part vanishes to order $mD$,
differentiation loses at most $kD-1$ orders
and the factor $(X_0-c)^{kD}$ restores
them. The formula for the transformation
is the same for every degree bound on the
argument, so the factorization uses the same
admissible construction on the truncated
polynomial. This
is precisely what ensures the marked
condition after the action. All
operations in Lemma~\ref{lem:latjetwindow}
are admissible, including the inverse
transformation there, by the special unit
formula above. Both inclusions therefore
hold for the abstract values.

\proofstep{The off-class bound}
There is one change in the proof of
Lemma~\ref{lem:latmultipole}, because depth
is now a real number. Choose a positive
rational $\theta>\Delta/\log q$. Retain
$\lfloor\theta D\rfloor$ moments per class
instead of $t-1$ and extend their values by
zeros to a fixed integral number of blocks.
The two matrices in \eqref{eq:latmoments}
are admissible, including the possibly
nonintegral factors of the moment map.
Subtract their product off the corresponding
off-class entries, using zeros on the other
entries. As in that proof the remainder has
order at least $\lfloor\theta D\rfloor+1$,
and is therefore zero after reduction by
\eqref{eq:latabszero}. The rank of the
projection of the image of the moment
map onto the active coordinates is at
most $\theta$ per class. Indeed
for $\theta=a/b$ the direct sum of $b$
copies of the active coordinates embeds
by coordinate selections and permutations
into $a$ blocks, with a left inverse on
the active subspace. The identities of
these matrices act on the abstract spaces.

Let $K$ be the kernel of the full moment
map \emph{before} reduction. Its codimension
is at most $\theta\#\mathcal D$. On it the
difference of the two Cauchy matrices
equals the integral remainder. Hence on
$\bar K$ the two reduced matrices agree,
by applying the image inclusion to their
difference minus the remainder, which is
integral at the given prime. Each reduced
matrix is injective by its coordinate left
inverse, and its image is the reduction of
the image by inclusion and equality of
ranks. The two images therefore have
distance at most $2\theta\#\mathcal D$.
Letting $\theta\downarrow\Delta/\log q$
gives the exact estimate required for
\eqref{eq:latjetfar}.

\proofstep{The height and defect terms}
The Cauchy image has height at most
$dRm^2N$ by the entry bounds in the proof
of \eqref{eq:lattaycost}, since the domain
has $\alpha N$ blocks. The constraint
space has height zero. Thus the weighted
incidence hypothesis gives the same
inequality \eqref{eq:lattaycost} with only
the first term on the right. A change of
radius by a ratio of order zero gives
admissible integral coordinate isomorphisms
at this prime with integral inverses.
The image inclusion in both directions
therefore identifies the reductions,
including the constraints. Defect is
nonincreasing in depth because it is half
the distance loss. The proofs of
\eqref{eq:latjetloss} and \eqref{eq:latjetdef}
now use precisely these estimates and no
limiting errors. In \eqref{eq:latjetproj}
the projection is a block coordinate map.
Its reduced kernel on the constrained
space is given by the extra zero blocks
since the constraints are coordinate
products. Thus the same modular and
rank-nullity argument proves that inequality
and the rest of the telescope is unchanged.

\proofstep{Averaging and separation}
For \eqref{eq:latboxlabel}, the error from
imposing the second set of marks is at most
the sum of the directed excesses of the
constraints, as before. In detail, inverse
images under the jet matrices contract
excess, and the error from intersecting
finitely many conditions is at most the sum
of their excesses by modularity. The principal change uses
the admissible diagonal operation with
entries $c^i$ for $i<D$. The counts are
intrinsic and all averages of them involve
only finitely many marked sets at a fixed
idèle. The rest of the argument in
Sections~\ref{sec:latboxaver}
and~\ref{sec:latuniformprime} uses only
these counts, rank distances and adelic
boxes. It applies with the stated depths.

Finally, the proof of
Lemma~\ref{lem:latboxheight} uses coordinate
projection and passage to the kernel, and
the initial height bound here has no error.
One may take competitors in the same
ambient power, since all the constructed
products and projections are specified.
Inequality \eqref{eq:latboxliouville}
follows from the incidence hypothesis at
one prime by taking twice the incidence
loss and using the replacement bounds.
The simultaneous weighted inequality
\eqref{eq:latweighted} and the resulting
argument for separation therefore also
apply without any inner limits.
\end{proof}

\begin{corollary}\label{cor:latabsaction}
One test satisfying the annular hypothesis
of Proposition~\ref{prop:latboxpropagate}
in this setting, or a family as in that
hypothesis on a common model, gives a
nonconstant continuous map on $C_E$ in
a limit rank space. It has the height
bound and congruences in
\eqref{eq:latredcong} with prime elements
$\pi_{\mathfrak p}$ of position $\log q$.
It gives the rank action, neutral incidence
invariance and period assertion of
Theorem~\ref{thm:latrankaction} and
Corollary~\ref{cor:latsampleperiod}.
For $E=\Q$ it also gives
\eqref{eq:latredmean} and
\eqref{eq:latredshort} for aggregate
specializations.
\end{corollary}
\begin{proof}
\proofstep{The construction}
Choose the separating test by
Theorem~\ref{thm:latabsbox}. Repeat the
construction of
Proposition~\ref{prop:latboxsample} with
$m=n!$ and $J_n$ chosen centres. Take the rank
quotient of the powers
$\mathcal V^{mJ_n}$ with rank divided by
$mJ_n$, height divided by $mJ_nc_n$, and
old depth $c_n\tau$ for new depth $\tau$.
Indeed for $y_z=\tilde z s_n$ the depth
$hm\log q/|y_z|$ is exactly
$c_n h e^{x(z)}\log q$. No $D_n$ needs
choosing, and the proof of
Proposition~\ref{prop:latboxsample}
otherwise applies literally by the direct
product identities. The level and lower
distance estimates persist in the rank
quotient.

\proofstep{Heights and neutral graphs}
Use the infimum of limiting normalized
heights as in \eqref{eq:latminheight}.
The same projection proof gives product
additivity. The finite sum inequality
\eqref{eq:latincidenceloss} scales with
these three normalizations. Indeed the
old weighted sum is divided by $mJ_nc_n$.
Pass to the limit on minimizing representatives
of the two arguments. Admissible constant
integral matrices repeated on the $mJ_n$
coordinates have neutral graphs, since the
archimedean bound holds with arbitrarily
small positive exponent. All fixed scalar
denominators can be cleared. To justify
this also after reduction, a nonzero
integral scalar has a graph projecting
bijectively to both coordinates. Its
reduction is the graph of the reduced map
by the image inclusion for the graph
parametrization and the coordinate left
inverse. It has trivial intersection with
both axes by \eqref{eq:latincidenceloss}
and neutrality, so its two projections
remain bijective by rank-nullity and strict
rank. It preserves each reduced submodule
$\bar U$ from an original subspace $U$,
since $a\bar U\subseteq\overline{aU}=\bar U$
for such a scalar $a$ and the two sides
have the same rank. Its inverse, with
graph given by the transposed graph
relation, therefore also preserves each
$\bar U$. The ordinary graph of any
constant matrix is neutral by clearing
denominators in its graph equations,
using intersections of neutral objects
and coordinate projections.

\proofstep{Reduced images}
In particular $H(LS)\le H(S)$ for fixed
linear maps, by intersecting $S$ times
full space with the neutral graph and
projecting. The analogous assertion for
inverse images follows by reversing
coordinates. Both reduced image inclusions
of Section~\ref{sec:latreturnarith} hold,
the one for inverse images by applying the
one for images to $L^{-1}U$. For the rank
loss in an image use the increase of
intersection with $\ker L$. This fixed
kernel reduces to the reduced kernel by
neutrality of the graph and the coordinate
axes. Thus \eqref{eq:latredimage} follows
from \eqref{eq:latincidenceloss}.
The arguments for Lemma~\ref{lem:latanchor}
and the rank and period assertions require
only these rules. The estimates for
ordinary continuity and nonconstancy have
already been supplied by the construction.

\proofstep{Specializations}
For the two final assertions the full
derivative formula \eqref{eq:latzerorder}
is unnecessary. Nondecreasing reduced
distances have limits as depth decreases to
zero, and the second rank quotient along
$1/j$ realizes them simultaneously. This
gives \eqref{eq:latredzero} with a point mass
and \eqref{eq:latredglobal} follows from
\eqref{eq:latincidenceloss}. Apply
Lemma~\ref{lem:latredprop} and its sequel.
This argument gives no simultaneous
finite-dimensional realization of the
original marks, and makes no such use of
the limit model of
Subsection~\ref{sec:latsampletensor}.
\end{proof}

\subsection{Charges on binary cubes and their cuts}
\label{sec:latabsbits}

\sectionopening{In this subsection, we introduce the hypothesis on
charges, a single additional hypothesis on the model of
Subsection~\ref{sec:latabsjet}, and construct from it the marks and flags
of Proposition~\ref{prop:latabsbits}. With
Subsection~\ref{sec:latabsline} they give the annular estimate over $\Q$
of Theorem~\ref{thm:latabsannulus}. The method uses permutations of the
cube $\{0,1\}^\beta$; the permutations $x\mapsto x\circ\sigma$ induced by
permutations $\sigma$ of the index set $\beta$ are only one special kind.}

\paragraph{Flag calculus in rank one.}
Use $r$ for rank and $d_0$ for subspace
distance. Consider decreasing flags $F(t)$,
$t\in\R$, of specified subspaces in
$\mathcal V$, left continuous in $d_0$,
with limiting ranks one and zero at the
two ends. For the flags below require
finite second moments. Use
\eqref{eq:flaglaw} with rank $r$ to assign
joint jump points $(u,v)$ to any two such flags
$F,G$. To justify this in the unbounded
case, partition each coordinate line by nested
finite sets of dyadic thresholds, exhausting
all dyadic numbers, using half-open intervals
closed on the left. Include the two unbounded
end intervals. The alternating quadrant
differences are nonnegative by the same
modularity calculation as for finite flags,
sum to one, and subdivide consistently. Thus
one can recursively partition $[0,1)$ into
intervals of those lengths, each inside its
parent. Outside a null set each coordinate
of the resulting nested cells has a finite
limit, by the end ranks. For a dyadic $t$
the probability of tending to $t$ from
strictly below is at most
\[
        \lim_{h\downarrow0}
          \big(rF(t-h)-rF(t)\big)=0
\]
using dyadic $h$, and likewise for $G$.
Thus the law of the limits satisfies the
quadrant formula at dyadic arguments.
Approximation from below and continuity
of intersections in rank distance prove
it everywhere.

For $i=1,2$ write
$D_i(F,G)=(\mathbb E|u-v|^i)^{1/i}$,
$\|F\|=D_2(F,0)$ and
$\langle F,G\rangle=\mathbb E(uv)$.
For any specified $U$ put
\[
 w_F(U)=\int_{\R}\!
       \left(r(F(t)\cap U)
          -\mathbf1_{t\le0}\,rU\right)dt
    =\langle F,\mathbf1_U\rangle ,
\]
where $\mathbf1_U$ denotes the flag with
jump point one on $U$ and zero on the quotient.
The integral identity follows by integrating
the joint indicator formula separately on
the two half-lines. Both integrals converge
absolutely by the first moment. For the
whole space write $\mu(F)=w_F(\mathcal V)$.
We have
\begin{align}
 \int_{\R}d_0(F(t),G(t))\,dt
       &=D_1(F,G)\le D_2(F,G),                   \label{eq:latabsd1}\\
 |w_F(U)-w_F(V)|
       &\le \|F\|\sqrt{d_0(U,V)},                 \label{eq:latabsweight}\\
 w_F(U)&\le w_F(F(t))+t(rU-rF(t)).                \label{eq:latabstangent}
\end{align}
Indeed
$d_0(F(t),G(t))=\Pr(\min(u,v)<t\le\max(u,v))$.
For the second estimate use
\eqref{eq:metriccs} on $F,0$ and the two
indicator flags. The distance of those two
flags is $\sqrt{d_0(U,V)}$ by the quadrant
formula. For the third, maximize
$w_F(U)-t rU$. Below $t$ the integrand
with the subtraction moved to $t$ is at
most zero. Above $t$ it is at most $rF(v)$
at the variable $v$. Both bounds are
attained by $U=F(t)$.

Here and below the finite flag proofs
of Lemma~\ref{lem:flagmetric} and
\eqref{eq:metriccs} apply, as they use
only sums, intersections and modular rank.
To pass to the present flags, clip the
jump points at $\pm n$ and round down to the
nearest multiple of $1/n$. The flag uses
only the original cuts, zero and top.
The joint law of any two such changes
is given by changing the jump points in the
old law, by inspection of the upper cuts.
Their errors in $D_2$ tend to zero by the
second moments, and all the pairings
converge by Cauchy--Schwarz. This proves
the asserted metric inequalities by passage
to the limit. Zero distance gives equality
of all cuts by \eqref{eq:latabsd1} and
left continuity.

Suppose flags $q_\xi$ are indexed by
$\xi\in\R^\beta$ for a finite set $\beta$,
with
\begin{equation}\label{eq:latabsflat}
  \langle q_\xi,q_\eta\rangle=\xi\cdot\eta .
\end{equation}
Hence $D_2(q_\xi,q_\eta)=|\xi-\eta|$ and
$q_0=0$. For $\lambda>0$ the jump points of
$q_{\lambda\xi}$ are $\lambda$ times those
of $q_\xi$. Indeed the new flag
and the rescaled old flag have zero
$D_2$ distance by expanding the square.
For finite flags $F,G$ write $M(F,G)$ for
the interpolating flag at the midpoint in
Lemma~\ref{lem:flagmetric}. Its distances
to $F,G$ equal $D_2(F,G)/2$ by
\eqref{eq:interpolation} and the triangle
inequality. Also
\[
  D_2(M(F,H),M(G,H))\le\tfrac12D_2(F,G).
\]
In fact apply \eqref{eq:interpolation}
first to $G,H$ with $M(F,H)$ as third flag,
then to $F,H$ with $G$ as third flag. The
terms in $D_2(G,H)^2$ and $D_2(F,H)^2$
cancel. The inequality also holds with the
arguments in each midpoint reversed.

Approximate $q_\xi,q_\eta$ and
$q_{(\xi+\eta)/2}$ by the finite flags
above. Their first two approximants have
midpoint tending to the third flag by
\eqref{eq:interpolation}, since its limiting
right side is zero by the Euclidean
midpoint identity. The same holds after
a common rank-preserving automorphism of
the lattice. Consequently
\begin{align}
 w_{q_\xi}(U)+w_{q_\eta}(U)
     &\le w_{q_{\xi+\eta}}(U),                    \label{eq:latabssuper}\\
 D_2(q_{\xi+\eta},g q_{\xi+\eta})
     &\le D_2(q_\xi,gq_\xi)
                     \quad\text{if }gq_\eta=q_\eta,
                                                   \label{eq:latabscontract}
\end{align}
where $g$ is such an automorphism. Indeed
for the first inequality, use the finite
midpoint inequality for the weight of $U$
in the proof of Lemma~\ref{lem:flagmetric}
and double it. The second follows by
doubling the midpoint contraction with a
common argument, since the approximation
of the fixed flag can be taken fixed.
Finally the distribution of $q_{\xi+\eta}$
is the law of $u+v$ for the joint jump points
$(u,v)$ of $q_\xi,q_\eta$. This follows from the
finite midpoint distribution proved there.
In detail, on the original joint probability
space the two rounded jump points converge in
mean square. The doubled midpoints also
converge in $D_2$ to $q_{\xi+\eta}$.
Thus the expectations of each bounded
Lipschitz function agree in the limit,
which gives equality of distributions by
approximating half-line indicators by
piecewise linear functions.

\paragraph{Hypothesis on charges.}
For every finite set $\beta$ suppose we have
a family as in \eqref{eq:latabsflat} with
$\mu(q_\xi)=0$, and an action on the
specified subspaces of $\mathcal V$ by
rank-preserving lattice automorphisms of
the permutation group of $\{0,1\}^\beta$.
Use the following rules.
\begin{enumerate}
\item Every cut of every $q_\xi$ and its
image under any such permutation is
neutral and invariant under the one-block
matrices of Section~\ref{sec:latabsjet}.
\item If $\xi,\eta$ have disjoint supports,
require
\begin{equation}\label{eq:latabscond}
             w_{q_\eta}(q_\xi(t))=0
                 \qquad\text{for every }t .
\end{equation}
For example this follows from a product
law of the two jump points by the zero mean.
\item A permutation of $\{0,1\}^\beta$ acting
on the coordinates in a subset $I\subseteq\beta$,
independently of the remaining coordinates
and fixing them, is
called a gate on $I$. It fixes $q_\xi$
cut by cut if $\xi$ is constant on $I$.
For a permutation $\sigma$ of $\beta$, the
permutation $x\mapsto x\circ\sigma$ of
$\{0,1\}^\beta$ carries $q_\xi$ to $q_{\xi\circ\sigma}$.
\item There is a common $C\ge1$ for which
the fourth moment of $q_\xi$ is at most
$C|\xi|^4$, with $|\cdot|$ the Euclidean
norm. Alternatively, assume just that
the squares of the jump points of $q_{e_i}$
are uniformly integrable over all systems
and unit coordinate vectors $e_i$.
\end{enumerate}
These hypotheses concern the simultaneous
actions; they do not follow from the
existence of individual flags.

\begin{lemma}\label{lem:latabsui}
For any unit $\xi$ and permutation $g$,
\[
 D_2(q_\xi,gq_\xi)\ge\sqrt2/3
     \quad\Longrightarrow\quad
 D_1(q_\xi,gq_\xi)\ge a_0
\]
for a common $0<a_0\le1$.
\end{lemma}
\begin{proof}
\proofstep{The fourth moment case}
One may use
$a_0=(\sqrt2/3)^3/(4\sqrt C)$.
Indeed the absolute difference $A$ of the
jump points has fourth moment at most
$16C$, and
$(\mathbb E A^2)^3\le
(\mathbb E A)^2\mathbb E A^4$ by
Hölder's inequality.

\proofstep{Orthogonality}
For the alternative hypothesis, let
$\xi,\eta$ have disjoint supports and let
$(X,Y)$ have the joint law of the jump
points of $q_\xi,q_\eta$. Then
\eqref{eq:latabscond} gives
\begin{equation}\label{eq:latabscross}
             \mathbb E[Y\,b(X)]=0
\end{equation}
whenever the product is integrable for the
continuous function $b$. Indeed this holds
for upper half-line indicators by the
definition of the weight. Subtract such
indicators to get half-open intervals and
approximate $b$ on $[-n,n)$ uniformly by
step functions. Let $n$ tend to infinity
and use integrability.

\proofstep{Uniform integrability}
For a unit vector $\xi$, add its coordinates
one at a time, starting with the zero vector.
At a given step let $X,Y$ be the joint jump points
for the preceding partial vector and the
new summand $a e_i$, with $a=\xi_i$.
The next jump point has the law of $X+Y$.
We have $\mathbb E X^2\le1$, and $Y$ has
the law of $aZ_i$ with $Z_i$ the singleton
jump point. For $a<0$ this follows because the
opposite jump points sum to zero almost surely
by \eqref{eq:latabsflat}. By hypothesis
\[
   \epsilon_K=\sup\mathbb E
           (Z_i^2\mathbf1_{|Z_i|>K})\longrightarrow0
\]
where the supremum ranges over all
singletons in the systems.

For $L>K>0$ put $b_L(u)=(|u|-L)_+^2$.
Its derivative is continuous, piecewise
linear with slopes zero or two. Therefore
\[
 b_L(X+Y)\le b_L(X)+Yb'_L(X)
           +Y^2\mathbf1_{|X|+|Y|>L}.
\]
Indeed integration of the derivative
bounds the remainder by $Y^2$, and the
whole expression vanishes on the
complement of the indicated event.
The linear term has mean zero by
\eqref{eq:latabscross} and Cauchy--Schwarz.
On $|Y|>|a|K$ the expected contribution of
the last term is at most $a^2\epsilon_K$.
Otherwise it is at most
$a^2K^2/(L-K)^2$ by the second moment
of $X$, since $|a|\le1$. Summing these
bounds over the steps and using
$\sum a^2=1$, for a jump point $Z$ of $q_\xi$
we have
\[
 \mathbb E(Z^2\mathbf1_{|Z|>2L})
    \le4\,\mathbb E b_L(Z)
    \le4\left(\epsilon_K+\frac{K^2}{(L-K)^2}\right).
\]
First take $K$ large and then $L$ large.
Thus these squares are uniformly integrable.
For any coupling $(Z,Z')$ of two jump
points of this law,
$A^2=(Z-Z')^2\le4\max(Z^2,Z'^2)$, so the
same uniform integrability holds for $A^2$.
Choose $L_0\ge1$ with
$\mathbb E A^2\mathbf1_{A>L_0}\le 1/9$.
Then $\mathbb E A^2\ge2/9$ implies
$\mathbb E A\ge1/(9L_0)$ as claimed.
\end{proof}

\begin{proposition}\label{prop:latabsbits}
Assume the charge hypothesis. There exist
$c,\varepsilon>0$ with the following property.
Given any $\delta>0$, take any sufficiently
large integer $T$ and set $G=\Z/2^T\Z$.
Let $\Omega$ be any set of size $2^P$ with
$P\ge2T$, with its uniform probability.
There are marks $Y_f$ indexed by
$f:\Omega\to G$, all of the same rank
$s<1$, satisfying
\begin{align}
 d_0(Y_f,Y_{f'})&\le\delta\,\#\operatorname{im}(f-f'),
                                             \label{eq:latabscarry}\\
 d_0(Y_f,Y_{f+g})&\ge6c
              \qquad\text{if $g$ is uniform on $G$}.
                                             \label{eq:latabsfar}
\end{align}
Moreover for each $f$ and pair of
independent uniform $g_1,g_2:\Omega\to G$
there are flags $F_1,F_2$ with the same
neutrality and matrix invariance of cuts,
of mean zero and squared norm at most two,
and real $\Phi,t$ with $|\Phi|\le1$,
such that for every $h:G\to G$
\begin{equation}\label{eq:latabswitness}
 w_{F_1}(Y_{f+h\circ g_1})\ge\Phi,\qquad
 w_{F_2}(Y_{f+h\circ g_2})=0 .
\end{equation}
For every specified $U\subseteq\mathcal V$
we have both bounds
\begin{align}
 w_{F_1}(U)+w_{F_2}(U)
   &\le \Phi+t(rU-s),                        \label{eq:latabsweak}\\
 w_{F_1}(U)+w_{F_2}(U)
   &\le \Phi+t(rU-s)+\varepsilon(rU-s+c).
                                             \label{eq:latabsstrict}
\end{align}
\end{proposition}
\begin{proof}
Identify $\{0,1\}^T$ with $G$ by any bijection.
Take a block $x$ of $T$ coordinates, then $P$
coordinates $\omega$ including two disjoint
blocks $y,y'$ of $T$ coordinates, then one
further coordinate $b$. Use the charge
hypothesis on the index set $\beta$ of these
$T+P+1$ coordinates. The set $\{0,1\}^P$ of
values of $\omega$ is identified with $\Omega$.

\proofstep{A large displacement}
Write $X$ and $Y$ for the indicator vectors
of the coordinates in $x$ and $y$. Let $S$ swap
these blocks and let
\[
 J(x,y)=(-x-y,y),\qquad K=SJS .
\]
They leave the other coordinates unchanged.
Then $JKJ=S$ since the successive pairs
are $(-x-y,y)$, $(-x-y,x)$ and $(y,x)$.
For $a=\pm1/\sqrt T$ put $F_a=q_{aX}$.
The gate $K$ fixes $q_{a(X+Y)}$. Apply
\eqref{eq:latabscontract} with
$\xi=-aY,\eta=a(X+Y)$ to obtain
\[
 D_2(F_a,KF_a)\le D_2(q_{-aY},Kq_{-aY})
                       =D_2(F_{-a},JF_{-a}).
\]
On the other hand the permutation of $\beta$
interchanging the blocks $x,y$ and
\eqref{eq:latabsflat} give
$D_2(F_a,SF_a)=\sqrt2$. The triangle
inequality along the product $JKJ$ bounds
this by twice $D_2(F_a,JF_a)$ plus
$D_2(F_{-a},JF_{-a})$. For at least one
sign we therefore have $D_2(F_a,JF_a)
\ge\sqrt2/3$. Fix that sign and write $F=F_a$.

\proofstep{One cut with three bounds}
Put $F'=q_{a(X+e_b)}$. We have
$D_2(F,F')=1/\sqrt T$. Let $a_0$ be as in
Lemma~\ref{lem:latabsui} and choose
\[
 L_0=8/a_0,\qquad c=a_0/(48L_0),
       \qquad \varepsilon=a_0 c/8 .
\]
By \eqref{eq:latabsd1} the integral of
$d_0(F(t),JF(t))$ is at least $a_0$.
The part on $|t|>L_0$ is at most $2/L_0$,
since a difference of the two indicators
there requires a tail of at least one
jump point. Integrating both tails for one
jump point $u$ contributes at most
$\mathbb E(|u|-L_0)_+\le \mathbb E u^2/L_0$.
As $0\le d_0\le1$ and
$2/L_0=12cL_0=a_0/4$, the set of
$t\in[-L_0,L_0]$ with
$d_0(F(t),JF(t))\ge6c$ has measure at least
$a_0-2/L_0-12cL_0=a_0/2$.
Integrating the difference of indicators
of each jump point gives
$\int_\R(rF(t)-rF(t+\varepsilon))\,dt=\varepsilon$;
also $\int_\R d_0(F(t),F'(t))\,dt\le1/\sqrt T$.
Take $8/(\delta\sqrt T)<a_0/8$. Discarding
sets of measure at most $\varepsilon/c$
and $8/(\delta\sqrt T)$ leaves a $t$ with
\begin{equation}\label{eq:latabslevel}
 \begin{split}
 d_0(F(t),JF(t))&\ge6c,\qquad
 rF(t)-rF(t+\varepsilon)\le c,\\
 d_0(F(t),F'(t))&\le\delta/8.
 \end{split}
\end{equation}
In particular $s=rF(t)$ belongs to $(0,1)$.

\proofstep{Small displacements}
Let $\gamma_f$ add $f(\omega)$ to $x$,
fixing the other blocks and $b$.
Set $Y_f=\gamma_f F(t)$. All have rank $s$
and are admissible marks by the hypothesis.
For a permutation $g$ put
$\operatorname{disp}(g)=d_0(gF(t),F(t))$. Then
$\operatorname{disp}(gg')\le\operatorname{disp}(g)+\operatorname{disp}(g')$,
$\operatorname{disp}(g^{-1})=\operatorname{disp}(g)$, and
$\operatorname{disp}(kgk')=\operatorname{disp}(g)$ if $kF(t)=k'F(t)=F(t)$.

For any $v\in G$, apply the reflection
$x\mapsto v-x$ when $b=1$ and the identity
when $b=0$. This fixes $F'(t)$ by the
equal-coefficient gate rule on $x,b$,
hence has $\operatorname{disp}\le\delta/4$. Now flip
$b$ exactly when $\omega$ belongs to a
given subset $B$ of $\Omega$. This fixes
$F(t)$. Conjugate the controlled reflection
by that flip and compose with the original
controlled reflection. The result reflects
exactly on $B$, regardless of $b$, and
has $\operatorname{disp}\le\delta/2$. Reflect first
with $v=0$ and then with $v$ to translate
by $v$ on $B$ with $\operatorname{disp}\le\delta$.
Use each fibre of $f-f'$ as $B$. This
proves \eqref{eq:latabscarry} since the
$\gamma_f$ act additively. If $g$ is uniform,
a permutation of $\Omega$ conjugates the
translation by $-y$ to the translation by
$g(\omega)$, by matching equal-size fibres.
It fixes $F(t)$, and so does negation of
$x$. Composing translation by $-y$ on the
right with this negation gives $J$. Thus
$\operatorname{disp}\ge6c$ by \eqref{eq:latabslevel},
proving
\eqref{eq:latabsfar}.

\proofstep{The two weights}
For a uniform independent pair, match fibres
of $(y,y')$ and $(g_1,g_2)$ by a single
permutation $\sigma$ of $\Omega$ sending
each element to one with the same indicated
pair. Thus $g_1\circ\sigma=y$ and
$g_2\circ\sigma=y'$. Put
\[
  L=\gamma_f\sigma,\qquad
  F_1=Lq_{a(X+Y)},\qquad F_2=Lq_{-aY},\qquad
  \Phi=w_F(F(t)).
\]
The means and norms have the required
values by invariance and
\eqref{eq:latabsflat}, and
$|\Phi|\le1$ by \eqref{eq:latabsweight}
with $V=0$. Pulling the first mark in
\eqref{eq:latabswitness} back by $L$ gives
$\gamma_{h(y)}F(t)$ since $\sigma$ fixes
$F$. The gate $\gamma_{h(y)}$ fixes
$q_{a(X+Y)}$. Its weight on $F(t)$ is
at least $\Phi$ by \eqref{eq:latabssuper}
with the two summands $aX,aY$, and
\eqref{eq:latabscond}. For the
other mark the pullback is
$\gamma_{h(y')}F(t)$. This gate fixes
$q_{-aY}$, whose weight on $F(t)$ is zero
by \eqref{eq:latabscond}.

Finally \eqref{eq:latabssuper} bounds
the sum of the weights at $U$ by
$w_F(L^{-1}U)$. The tangent bound
\eqref{eq:latabstangent} at $t$ gives
\eqref{eq:latabsweak}. Apply the tangent
bound at $t+\varepsilon$ instead, then
bound $w_F(F(t+\varepsilon))$ by the
tangent at $t$. This yields at most
\[
 \Phi+t(rU-s)
      +\varepsilon\big(rU-rF(t+\varepsilon)\big).
\]
Use \eqref{eq:latabslevel} to conclude.
\end{proof}

The order of choices in this proposition
matters: $c,\varepsilon$ are fixed before the
allowed error $\delta$.
By Theorem~\ref{thm:latcarry}, even
\eqref{eq:latabscarry} and
\eqref{eq:latabsfar} alone preclude a
simultaneous approximation by ordinary
characteristic-zero subspace distances
for sufficiently small $\delta$. We have
proved consequences of the abstract charge
hypothesis here, leaving its realization
as a separate problem.

\subsection{Two estimates on a line of marked integers}
\label{sec:latabsline}

\sectionopening{In this subsection, we prove two estimates for marks on
a line of integers in the model of Subsection~\ref{sec:latabsjet} over
$\Q$: the rank bound of Lemma~\ref{lem:latabsshort} and the identities of
Lemma~\ref{lem:latabsweights}. With the flags of
Proposition~\ref{prop:latabsbits} they give the distance bound of
Proposition~\ref{prop:latabsline}, which is used in
Subsection~\ref{sec:latabsannulus}.}

Let $X\subset\Z$, $|X|=N$, contain an
unmarked origin, and let the $P$ marked
points form a set of consecutive integers,
each with a mark of rank $s<1$. The unmarked
points impose no constraints. Here $P$
counts points, not coordinates as in
Subsection~\ref{sec:latabsbits}.

\begin{lemma}\label{lem:latabsshort}
Let $c>0$ and suppose
$d_0(M_a,M_b)\ge4c$ for distinct marked
points $a,b$. For all sufficiently
large $P$ depending only on $c$, and all
$m\ge4$, write $\alpha=\lfloor m/4\rfloor$.
Then
\begin{equation}\label{eq:latabsshort}
 r\mathcal S_X(\alpha P)
    \le \alpha P(s-c)-\gamma mP,
               \qquad \gamma=c/16 .
\end{equation}
\end{lemma}
\begin{proof}
Choose a prime $p$ with $P/4<p<P/2$ by
\eqref{eq:latboxprimes} over $\Q$, using
a nonnegative test supported inside the
corresponding open interval on the log
scale and positive on a subinterval.
Take $P$ so large that $p>3$, $p^2>P$
and
\[
        2h_0^2\log p\ge\log12,\qquad h_0=c/48 .
\]
Keep the marked points alone. Every
nonempty class $B$ modulo $p$ has
$2\le|B|\le4$ by consecutivity. A radius
on the whole marked set is
$\rho=\operatorname{lcm}(1,\ldots,P-1)$
of order one at $p$. For each class one
can use $6p$, of the same order and with
contribution at most $\log12$, since the absolute
differences there are among $p,2p,3p$.
Since $\alpha |B|\le m$, we have
\[
 \mathcal S_B(\alpha |B|)
       =\left(\bigcap_{a\in B}M_a\right)^{\alpha |B|}.
\]
Indeed all the coefficients in the
translated basis at $a$ occur among the
required jet coefficients. Translation
back uses an admissible matrix, so the
condition is equivalent to all coefficients
in the ordinary basis belonging to $M_a$.
This works in both directions. Intersect
over the points in $B$. Two of their
marks already have intersection of rank
at most $s-2c$, by the distance formula.

Apply \eqref{eq:latjetloss} in
Theorem~\ref{thm:latabsbox}, with $l=0$,
$d=1$, $s_0=2$ and $N$ there replaced by
$P$. Since the defect is nonnegative and
the signed difference of ranks is the
separate sum minus the whole rank,
\[
 r\mathcal S_X(\alpha P)
 \le\sum_B r\mathcal S_B(\alpha |B|)+3h_0mP
 \le\alpha P(s-2c)+cmP/16 .
\]
Now $m\le8\alpha$ gives \eqref{eq:latabsshort}.
\end{proof}

For each $j\ge0$ define the jet space
\[
        U_j=J_{0,1}^{j+1}\mathcal S_X(j+1).
\]
Then $U_j\subseteq U_{j+1}$ by zero
extension, and $V_X(0,i)=U_{iN}$.
Write $W_m(X)$ for the product of the $m$
jet values, with product rank and distance
divided by $m$. Let $F$ be a flag whose cuts are
invariant under the one-block matrices.
\begin{lemma}\label{lem:latabsweights}
The ranks and weights satisfy
\begin{align}
 \sum_{0\le j<D_0}rU_j
   &=r\mathcal S_X(D_0)
                        &&(D_0\ge0),       \label{eq:latabsjetsum}\\
 \sum_{0\le j<mN}rU_j
   &=m\sum_{a\in X}rM_a,                  \label{eq:latabsjetrank}\\
 \sum_{0\le j<mN}w_F(U_j)
   &\ge m\sum_{a\in X}w_F(M_a).            \label{eq:latabsjetweight}
\end{align}
For $j\ge mP$ we have $U_j=\mathcal V$.
Moreover the error in replacing every
block of $N$ successive terms by its first
term satisfies
\begin{equation}\label{eq:latabsjetsample}
 \left|\frac1{mN}\sum_{0\le j<mN}w_F(U_j)
       -\frac1m\sum_{0\le i<m}w_F(U_{iN})\right|
          \le\|F\|/\sqrt m .
\end{equation}
\end{lemma}
\begin{proof}
For \eqref{eq:latabsjetsum} the kernel of
each jet evaluation is the preceding
section space multiplied by $X_0^D$ in the
matrix notation, by the division argument
of Theorem~\ref{thm:latabsbox} at the
unmarked point zero. For
\eqref{eq:latabsjetrank} use the isomorphism
of the full polynomial space at degree
parameter $mN$ with all $m$-block jets at
the $N$ points, from the same interpolation
argument. It carries the section space onto
the product of the spaces $M_a^m$. The
analogous calculation at $mP$ using only
the marked points gives rank $mPs$.
The first $mP$ summands thus account for
all rank loss in \eqref{eq:latabsjetrank}.
Monotonicity and the unit upper bound show
that all $U_j$ with $j\ge mP$ are full
when $N>P$, as holds here.

Now restrict all polynomial coefficients
to $F(t)$. The same kernel calculation and
full interpolation remain valid, since
every matrix involved and each indicated
inverse preserves powers of $F(t)$. The
new images lie in $U_j\cap F(t)$ and the
new marks are $M_a\cap F(t)$. Therefore
\[
     \sum_{0\le j<mN}r(U_j\cap F(t))
               \ge m\sum_{a\in X}r(M_a\cap F(t)).
\]
Subtract \eqref{eq:latabsjetrank} times
$\mathbf1_{t\le0}$ and integrate. This
proves \eqref{eq:latabsjetweight}.

Finally for $iN\le j<(i+1)N$ the distance
from $U_j$ to $U_{iN}$ is at most
$rU_{(i+1)N}-rU_{iN}$. Its overall average
is at most $1/m$ by telescoping, so
\eqref{eq:latabsweight} and Cauchy--Schwarz
give \eqref{eq:latabsjetsample}.
\end{proof}

\begin{proposition}\label{prop:latabsline}
Take two systems of marks $M_a,M'_a$
on the same $X$ with the same marked
positions and proper ranks $s$. For
$c,\varepsilon>0$ let $F_1,F_2,\Phi,t$
have the norm, mean and invariance properties
of Proposition~\ref{prop:latabsbits} and
satisfy \eqref{eq:latabsweak} and
\eqref{eq:latabsstrict}. Write
$\gamma=c/16$ and $\zeta=\varepsilon\gamma/12$.
Assume
\[
 w_{F_1}(M_a)\ge\Phi-\zeta,\qquad
 w_{F_2}(M'_a)\ge-\zeta
                       \quad(a\ \text{marked})
\]
and $d_0(M'_a,M'_b)\ge4c$ for distinct
marked points $a,b$.
If $P/N\ge1/3$, $P$ is sufficiently large
in terms of $c$, and $m\ge\max(4,2/\zeta^2)$,
then
\[
 d_0(W_m(X),W'_m(X))\ge\zeta^2/2.
\]
\end{proposition}
\begin{proof}
Apply \eqref{eq:latabsjetweight} to
the first system with $F_1$ and to the
second with $F_2$. All contributions of
full marks vanish by centering. Thus
\[
 \sum_{j<mN} w_{F_1}(U_j)\ge mP(\Phi-\zeta),
 \qquad
 \sum_{j<mN} w_{F_2}(U'_j)\ge -mP\zeta .
\]
In the second system the jets with $j\ge mP$
are full and $\sum_{j<mP}rU'_j=mPs$.
Put $\alpha=\lfloor m/4\rfloor$.
Sum \eqref{eq:latabsstrict} for $U'_j$ with
$j<\alpha P$, then \eqref{eq:latabsweak}
for $\alpha P\le j<mP$. The terms in $t$
cancel. By \eqref{eq:latabsjetsum} and
\eqref{eq:latabsshort}, this gives
\[
 \begin{aligned}
 \sum_{j<mN}\big(w_{F_1}(U'_j)+w_{F_2}(U'_j)\big)
  &\le mP\Phi+\varepsilon\big(
      r\mathcal S'_X(\alpha P)-\alpha P(s-c)\big)\\
  &\le mP(\Phi-\varepsilon\gamma).
 \end{aligned}
\]
The difference between the first and second
averages for $F_1$ over $mN$ terms is
therefore at least
\[
        (P/N)(\varepsilon\gamma-2\zeta)
                        \ge 10\zeta/3 .
\]
By \eqref{eq:latabsjetsample} the difference
over the $m$ terms $U_{iN}$ loses at most
$2\sqrt{2/m}\le2\zeta$. It is in particular
at least $\zeta$. By \eqref{eq:latabsweight}
and Cauchy--Schwarz it is at most
\[
    \sqrt{2}\left(\frac1m\sum_{i<m}
                    d_0(U_{iN},U'_{iN})\right)^{1/2}
      =\sqrt{2d_0(W_m(X),W'_m(X))}.
\]
This proves the claim.
\end{proof}

\subsection{A rational annulus from two digits}
\label{sec:latabsannulus}

\sectionopening{In this subsection, we combine
Propositions~\ref{prop:latabsbits} and~\ref{prop:latabsline} to verify
the annular hypothesis of Proposition~\ref{prop:latboxpropagate} over $\Q$
for the idèle $u$ with component $-1$ at $2$
(Theorem~\ref{thm:latabsannulus}). The marks are indexed by two digits of
the centre, a rounded real digit and a $2$-adic residue.}

\begin{theorem}\label{thm:latabsannulus}
Assume the hypotheses of
Sections~\ref{sec:latabsjet}
and~\ref{sec:latabsbits} over $\Q$.
Let $u$ have component $-1$ at $2$ and
one everywhere else. Then the annular
hypothesis of
Proposition~\ref{prop:latboxpropagate}
holds for $u$, with no inner limit, and
the conclusions of
Corollary~\ref{cor:latabsaction} follow.
\end{theorem}
\begin{proof}
Take $c,\varepsilon$ from
Proposition~\ref{prop:latabsbits} and
$\gamma,\zeta$ from
Proposition~\ref{prop:latabsline}.
We shall use $c_{\rm ann}=\zeta^2/20$ as the
constant in \eqref{eq:latboxapart}.

\proofstep{The common set of positions}
For an idèle $v$ write
\[
 \lambda=\operatorname{sgn}(v_\infty)
                      \prod_p p^{\ord_p(v_p)},
       \qquad y=v/\lambda,\qquad r_0=|v|.
\]
Then $y_\infty=r_0>0$ and every $y_p$ is
a unit. The same $\lambda$ works for $uv$.
For $z\in Q$ we have
$X_y(z)=\{n\in\Z:|z_\infty+r_0 n|\le1\}$,
since the finite constraints together say
that $n$ is integral at every prime. The marked
positions satisfy additionally
$|z_\infty+r_0 n|\le1/2$. Both sets of
positions agree with those for $uy$.
Counting integers in closed intervals gives
\[
       |N-2/r_0|\le1,\qquad |P-1/r_0|\le1 .
\]
Choose a fixed $0<\beta_*\le1/4$ so small
that when $0<r_0\le\beta_*$ we have
$P/N\ge1/3$ and $P$ is sufficiently large
for Lemma~\ref{lem:latabsshort}.
For $v,uv$ the position lists are obtained
from the corresponding normalized lists
by division by $\lambda$. The change of
polynomial coordinates is common to the
two sides, and the first jet blocks at the
origin are each multiplied by the same
invertible diagonal sequence with entries
$\lambda^j$, $0\le j<D$. This follows by
substitution $X_0\mapsto\lambda X_0$
and matrix invariance of each mark and
its powers. Thus the ordinary distance
of the two values is unchanged. We use
this simultaneous comparison only at
ordinary distance.

\proofstep{The marking}
Fix any $0<a<\beta_*$ and put
\[
   L=\lceil 2/a\rceil,\qquad
   \eta=\min(c,\zeta^2/8),\qquad
   \delta=\eta/(4L+1).
\]
Choose $T$ large enough for
Proposition~\ref{prop:latabsbits}, put
$M=2^T$, $G=\Z/M\Z$, and choose a positive
real $R$ and a power of two $H$ satisfying
\[
              Ra\ge4M,\qquad H\ge8MR\beta_* .
\]
In particular $M$ divides $H$. Use the marks
of that proposition on
$\Omega=\{0,\ldots,H-1\}\times G$,
which has at least $M^2$ elements. For
$z\in Q$ define $f_z:\Omega\to G$ by
\begin{equation}\label{eq:latabsdigit}
 f_z(i,j)=
    \left\lfloor \frac{MRi z_\infty}{H}\right\rfloor
                   +j[z_2]_M\pmod M,
\end{equation}
where brackets denote the residue of a
$2$-adic integer. On $|z_\infty|\le1/2$
assign mark $Y_{f_z}$. Elsewhere use the
full mark. At each residue the finitely
many floor functions are constant on the
components left by finitely many boundaries.
Thus this is a finite marking as in
Section~\ref{sec:latboxaver}, with
$J=M$. The function \eqref{eq:latabsdigit}
is defined even at unmarked centres.

\proofstep{Rounding the real digit}
Fix $r_0\in[a,\beta_*]$ and put $A=Rr_0$.
We first construct a uniform $I(i)\in G$
such that for each $i$ there is an integer
$k_i$ representing $I(i)$ with
\begin{equation}\label{eq:latabsround}
               |MAi/H-k_i|\le1 .
\end{equation}
For $0\le t\le1$,
\[
 \Big|\frac1H\#\big\{0\le i<H:\{Ai/H\}<t\big\}-t\Big|
          \le\frac1A+\frac{A+1}H\le\frac1{2M},
\]
where braces denote fractional part. Indeed
on $[0,A)$ there are $\lfloor A\rfloor$
full periods and at most one partial one,
giving the first error after division by $A$.
Each of at most $A+1$ half-open intervals
has count on the grid $Ai/H$ differing
from its expected count by at most one.
For the last bound use $A\ge4M$ and
$A+1\le2R\beta_*$.

Sort these fractional parts in increasing
order, breaking ties arbitrarily. The entry
at index $l$ starting at zero differs from
$l/H$ by at most $1/(2M)$, by using the
empirical bound at the entry and just
above it. Round $Ml/H$ to the nearest
integer, with ties upward. Adding $M$
times the integer part of $Ai/H$ gives
$k_i$ satisfying \eqref{eq:latabsround}.
The residues are uniform, since the cyclic
shift $l\mapsto l+H/M$ advances each
rounded residue by one.

\proofstep{Two independent residues}
The residue $J_2(j)=j[y_2]_M$ is uniform
and independent of $I$. Write
\[
              g_+=I+J_2,\qquad g_-=I-J_2.
\]
The map $(I,J_2)\mapsto(g_+,g_-)$ has
kernel of size two, since $I=J_2$ and
$2I=0$ there. Its image consists of the
pairs of equal parity, by inclusion and
cardinality. For each pair in this image,
leave one of the two preimages unchanged
and add one to the second coordinate of the
image for the other preimage. This gives a bijection
on $G^2$, because addition of one to the
second coordinate carries the equal-parity
pairs bijectively to the opposite-parity
pairs. Write $g_1,g_2$ for the two new
coordinates. They are independent uniform
variables with
\[
             g_1=g_+,\qquad g_2-g_-\in\{0,1\}.
\]

For any position $n$ in the box, $|n|\le L$.
For the first line the digit increment
$f_{z+yn}-f_z$ differs from $ng_+$ by
residues in $[-|n|,|n|]$. Indeed the
unrounded increments are $nMAi/H$ in the
real coordinate and $nJ_2$ in the finite
coordinate. Subtracting $nk_i$ in the
first leaves an error of the form
\[
      \big\lfloor \theta+n(MAi/H-k_i)\big\rfloor,
                         \qquad 0\le\theta<1 ,
\]
where $\theta$ is the initial fractional
part. This proves the assertion for both
signs of $n$. On the second line the
same bound holds with $g_-$ because the
finite increment changes sign. Using
$g_2$ there instead enlarges the interval
to $[-2L,2L]$. Thus by
\eqref{eq:latabscarry}
\[
 \begin{aligned}
 d_0(Y_{f_{z+yn}},Y_{f_z+ng_1})&\le\eta,\\
 d_0(Y_{f_{z+uyn}},Y_{f_z+ng_2})&\le\eta.
 \end{aligned}
\]
Use the flags $F_1,F_2$ and the numbers
$\Phi,t$ of Proposition~\ref{prop:latabsbits}
for $f=f_z$ and the pair $(g_1,g_2)$, with
$h(v')=nv'$ in \eqref{eq:latabswitness}. The same two
flags work for every position. By
\eqref{eq:latabsweight} the errors in
their weights are at most
$\sqrt{2\eta}\le\zeta$. We have proved
the weight hypotheses of
Proposition~\ref{prop:latabsline} for
the proper marks.

\proofstep{Distance between distinct marks}
Consider two different marked positions
$n_1,n_2$ in the second system, and put
$n=n_2-n_1$. Then $0<|n|\le L$. Apply the
increment calculation with initial point
$z+uy n_1$, using the uncorrected $g_-$.
It shows that the actual increment
\[
             f_{z+uy n_2}-f_{z+uy n_1}
\]
differs from $ng_-$ by residues in
$[-|n|,|n|]$. Although $g_-$ is uniform,
$ng_-$ need not be. Put $d'=\gcd(|n|,M)$.
Each residue in the subgroup $d'G$ occurs
exactly $Hd'$ times. Split each such
fibre into $d'$ sets of size $H$,
and on these sets add respectively
$0,\ldots,d'-1$ to the value. The new
variable is uniform on $G$ and differs
from the actual increment by residues in
$[-2L,2L]$, since $d'\le |n|$.
By \eqref{eq:latabsfar},
\eqref{eq:latabscarry} and the triangle
inequality, the two corresponding marks
are therefore at distance at least
$6c-\eta\ge5c$. This argument does not
require $n$ to be odd.

\proofstep{Averaging}
When $|z_\infty|>1/2$ the origin is
unmarked, so Proposition~\ref{prop:latabsline}
gives distance at least $\zeta^2/2$ between
the two values for all sufficiently large
$m$. Such centres have normalized measure
$1/2$ in $Q$. Hence
\[
          M_0(v,uv)\ge\zeta^2/4=5c_{\rm ann}
                    \qquad(a\le |v|\le\beta_*).
\]
Only the marking, including the assignment
of marks to indices, depends on the lower
endpoint $a$. The flags used to prove
the estimate may vary with $v$ and the
centre; they do not enter the integral. This proves the annular
hypothesis and the theorem.
\end{proof}

\subsection{Removing the product law from the generator test}
\label{sec:latabsflat}

\sectionopening{In this subsection, we show that the hypothesis on
charges of Subsection~\ref{sec:latabsbits} follows from an isometric
family of flags with the gate and permutation rules
(Theorem~\ref{thm:latabsmove} and Corollary~\ref{cor:latabsfourth}). Thus
the test of Subsection~\ref{sec:latabsannulus} can be performed before
independent tensor factors are constructed for the geometric comparisons.}

We specify which equivariance is used: a
permutation $\sigma$ of the index set $\beta$
acts on $\{0,1\}^\beta$ by $x\mapsto x\circ\sigma$.
It need not be the action permuting the
tensor factors of the matrix algebra.

\begin{theorem}\label{thm:latabsmove}
Let the one-block space of
Section~\ref{sec:latabsjet} carry flags $Q_x$
indexed by finitely supported real vectors
on an infinite index set. Suppose
\begin{equation}\label{eq:latabsinitial}
       \langle Q_x,Q_y\rangle=\kappa\,x\cdot y
                 \qquad(\kappa>0)
\end{equation}
for the pairing of joint jump points. For
each finite subset $\beta$ of indices assume
a rank-preserving lattice action of the
permutation group of $\{0,1\}^\beta$. Assume
on those indices the
equal-coefficient and permutation rules
of Section~\ref{sec:latabsbits}, and
neutrality and matrix invariance for all
cuts and all their translates by this
action. Then $q_\xi=Q_{\xi/\sqrt\kappa}$
satisfy the whole charge hypothesis of
Section~\ref{sec:latabsbits}. In particular
over $\Q$ the conclusion of
Theorem~\ref{thm:latabsannulus} holds.
\end{theorem}
\begin{proof}
\proofstep{Centering}
Use the normalized family $q_\xi$. Its
pairings are given by \eqref{eq:latabsflat}.
Means are additive in $\xi$ by the sum law.
For any fixed $\eta$, take $k$ disjoint
copies $\eta_1,\dots,\eta_k$ moving the
support by permutations of indices. The
copies have identical laws of jump points, so
\[
 k|\mu(q_\eta)|=
       \left|\mu\left(q_{\sum_j\eta_j}\right)\right|
        \le \left|\sum_j\eta_j\right|
        =\sqrt k\,|\eta|.
\]
Let $k$ tend to infinity to get centering.

\proofstep{Orthogonality}
If $\xi$ and $\eta$ have disjoint supports,
choose the permutations fixing the support
of $\xi$, taking all indices involved for
each $k$ in one finite set. For $U=q_\xi(t)$
the permutations fix $U$, so
\[
 k w_{q_\eta}(U)
     \le w_{q_{\sum_j\eta_j}}(U)
     \le\sqrt k\,|\eta|\,\sqrt{rU}
\]
by \eqref{eq:latabssuper} and
\eqref{eq:latabsweight}. Hence the weight
on the left is nonpositive. To prove it
vanishes, take joint jump points $X,Y$ for
$q_\xi,q_\eta$. By centering
\[
 w_{q_\eta}(q_\xi(t))=
   \mathbb E\big[Y(\mathbf1_{X\ge t}-\mathbf1_{0\ge t})\big].
\]
The expected integral of the absolute
value inside is $\mathbb E|XY|<\infty$.
The integral of the weight is therefore
$\mathbb E(XY)=0$ by orthogonality.
By nonpositivity it vanishes almost
everywhere. It is left continuous by the
same expectation formula and dominated
convergence, which proves
\eqref{eq:latabscond} at every cut.

\proofstep{Uniform integrability}
The singleton laws coincide by
permutations of indices and have finite
second moment one. Their squares are
uniformly integrable, so the second
alternative in Lemma~\ref{lem:latabsui}
applies. This proves the theorem.
\end{proof}

\begin{corollary}\label{cor:latabsfourth}
If the common normalized singleton law has
finite fourth moment $B$, then the fourth
moment of $q_\xi$ is at most $3B|\xi|^4$.
\end{corollary}
\begin{proof}
Write $m(\xi)$ for this fourth moment.
It is finite by the sum law for two jump
points and induction on the support. For a vector
$x$ supported away from $i$, let $X,Y$ be
the joint jump points of $q_x$ and $q_{ae_i}$.
Both $\mathbb E X^3Y$ and $\mathbb E XY^3$
vanish by \eqref{eq:latabscross} in the two
orders, using Hölder for integrability.
Fix a choice of signs $\sigma_i=\pm1$
on the finite set under consideration.
For $b\ge0$ and $a=\sigma_i b$, positive
rescaling gives
\[
 m(x+\sigma_i b e_i)=m(x)+6b^2 C_i(x)+b^4 B ,
\]
where $C_i(x)$ is the mixed moment of
type $(2,2)$ for $q_x,q_{\sigma_i e_i}$.
Indeed rescaling the second flag by a
positive number rescales the second
coordinate of the joint law. The singleton
fourth moment for either sign is $B$ by
opposition.

Thus on this orthant $m$ is separately
polynomial in the squared coordinates, of
degree at most two in each. It is a joint
polynomial by interpolation in each such
variable successively at $0,1,2$. Scaling
the whole vector shows this polynomial
is homogeneous of degree two in the squared
coordinates, by comparing powers on each
ray. The pure coefficients are $B$. Each
mixed coefficient is six times a mixed
moment of the two signed singletons, at
most $6B$ by Cauchy--Schwarz. Therefore
\[
 m(\xi)\le B\sum_i \xi_i^4+
                  6B\sum_{i<j}\xi_i^2\xi_j^2
            \le3B|\xi|^4 .
\]
\end{proof}

This argument uses no common probability
space for three or more jump points. It gives
the charge estimates needed for the
generator test. Independence of arbitrary
subspaces on disjoint sets of tensor factors,
multiplicativity of their intersection
ranks and the tensor slope inequalities
used elsewhere require separate arguments.

\section{Reductions from weighted degrees and the primes above two and three}\label{sec:latweighted}

\sectionopening{In this section, we derive the arithmetic hypotheses of
Subsection~\ref{sec:latabsjet} (Section~\ref{sec:latabstract}) from weighted
degree rules. Theorem~\ref{thm:latabsreduce} constructs the reductions,
Corollary~\ref{cor:latabsinc} and Theorem~\ref{thm:latabsbridge} give the
simultaneous incidence estimate and the matrix action, and
Theorem~\ref{thm:latabsallE} extends the annular estimate of
Theorem~\ref{thm:latabsannulus} to every number field, using only the primes
above $2$ and~$3$. Section~\ref{sec:latcube} then supplies these degree
rules from finite index sets.}

\subsection{Weighted degrees and the length of a projection}
\label{sec:latabslength}

\sectionopening{In this subsection, we state the degree rules from which
the arithmetic hypotheses of Subsection~\ref{sec:latabsjet} are derived,
and prove the inequalities \eqref{eq:latabsfibre}, \eqref{eq:latabsmod}
(Lemma~\ref{lem:latabsdegrees}) and the properties of the length $\ell_S$
(Lemma~\ref{lem:latabslength}) used in
Subsections~\ref{sec:latabsreduce} and~\ref{sec:latabsbridge}. Only
finite-height objects occur, including the graphs of the operators, and
completeness in the rank metric is not assumed.}

\paragraph{Degree assumptions.}
Fix a number field $E$ and an $E$-vector
space $\mathcal V$ with specified subspaces
in each power $\mathcal V^m$, containing
$0$ and $\mathcal V^m$, closed under
products, sums, intersections, images and
inverse images under integer coordinate
matrices, with the strict modular rank and
rank-nullity rules of
Subsection~\ref{sec:latabsjet}. Write
\[
 \mathcal D=\bigoplus_v\R[v],\qquad
             \partial U=\sum_v U_v,
\]
with componentwise order, $v$ running over
the finite primes and $\infty$, and finite
sums; thus $\partial[v]=1$ even for primes
of residue degree $>1$. A vector of weights
$\mathbf A$ assigns an element of
$\mathcal D$ to each coordinate. For a
specified $X$ assume a height
$0\le H(X)<\infty$ and a volume
$v_{\mathbf A}(X)\in\R$, and put
\[
                 d_{\mathbf A}(X)
                     =v_{\mathbf A}(X)-H(X).
\]
We use the following rules.
\begin{enumerate}
\item Heights and volumes are additive
on coordinate products using the
concatenated weights. Height vanishes
at zero and top, $v_{\mathbf0}(X)=0$,
$v_{\mathbf A}(0)=0$, and
\[
       v_{\mathbf A+U}(X)
             =v_{\mathbf A}(X)+rX\,\partial U
\]
for a common shift of all weights by $U$.
\item The diagonal in two copies of
$\mathcal V$ has volume $\partial(A\wedge B)$
at weights $(A,B)$. Here $\wedge,\vee$ are
componentwise minimum and maximum.
\item An integer coordinate matrix $f$
from weights $\mathbf A$ to $\mathbf B$
is called compatible if
$f_{ji}\ne0\Rightarrow A_i\le B_j$. For
such $f$ assume
\begin{equation}\label{eq:latabsdexact}
 d_{\mathbf A}(X)
  \le d_{\mathbf A}(X\cap\ker f)+d_{\mathbf B}(fX).
\end{equation}
\end{enumerate}
Inequality \eqref{eq:latabsdexact} is
one-sided; applied in both directions it
shows that an integer coordinate injection
with compatible left inverse preserves
degree. In particular permutations (with
weights transported) and insertion of zeros
preserve degree.

\begin{lemma}\label{lem:latabsdegrees}
For a compatible $f$ and specified spaces
$X,Y$ in the source and target,
\begin{equation}\label{eq:latabsfibre}
  d_{\mathbf A}(X)+d_{\mathbf B}(Y)
  \le d_{\mathbf A}(X\cap f^{-1}Y)
                            +d_{\mathbf B}(fX+Y).
\end{equation}
For $\mathbf A,\mathbf B$ on the same
coordinates we have
\begin{equation}\label{eq:latabsmod}
 d_{\mathbf A}(X)+d_{\mathbf B}(Y)
 \le d_{\mathbf A\wedge\mathbf B}(X\cap Y)
                      +d_{\mathbf A\vee\mathbf B}(X+Y).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Proof of \eqref{eq:latabsfibre}}
Apply \eqref{eq:latabsdexact} on $X\times Y$
to $(x,y)\mapsto fx-y$. Its kernel is the
graph of $f$ on $X\cap f^{-1}Y$; the
projection onto the first coordinates and
its inverse there are compatible, whence
\eqref{eq:latabsfibre}.

\proofstep{Proof of \eqref{eq:latabsmod}}
Write $\iota$ for the diagonal injection
from weights $\mathbf A\wedge\mathbf B$
to the concatenation of $\mathbf A,\mathbf B$.
We claim
\[
     d_{(\mathbf A,\mathbf B)}(\iota Z)
                 =d_{\mathbf A\wedge\mathbf B}(Z)
\]
for every specified $Z$. The inequality
$\ge$ follows from \eqref{eq:latabsdexact}.
For $Z$ the full space it is an equality
by the diagonal normalization on individual
coordinates, the diagonal having height
zero (apply the injection and its left
inverse at zero weight). Now apply
\eqref{eq:latabsfibre} with $X$ full,
$f=\iota$, $Y=\iota Z$, and cancel the
equal terms for the full space; this gives
$\le$. Finally apply
\eqref{eq:latabsdexact} to subtraction on
$X\times Y$ with target weights
$\mathbf A\vee\mathbf B$; its kernel is
$\iota(X\cap Y)$, whence
\eqref{eq:latabsmod}.
\end{proof}

\begin{corollary}\label{c24:cor-submod}
For specified $X,Y$, an integer coordinate
matrix $f$, and weights
$\mathbf A\le\mathbf B$,
\[
 H(X\cap Y)+H(X+Y)\le H(X)+H(Y),\qquad
 H(X\cap\ker f)+H(fX)\le H(X),\qquad
 v_{\mathbf A}(X)\le v_{\mathbf B}(X).
\]
\end{corollary}
\begin{proof}
Since $v_{\mathbf0}=0$, we have
$d_{\mathbf0}=-H$. The first two
inequalities are \eqref{eq:latabsmod} and
\eqref{eq:latabsdexact} at zero weights.
The third is \eqref{eq:latabsdexact} for
the identity from $\mathbf A$ to
$\mathbf B$, using $v_{\mathbf A}(0)=H(0)=0$.
\end{proof}

Fix now a specified subspace
$S\subseteq\mathcal V^a\times\mathcal V^b$
and let $\pi$ be the projection to the
second factor. Set
\[
 \ell_S(V)=-v_{(0,-V)}(S)
\]
for $V\in\mathcal D$, the weights $0,-V$
repeated on the two blocks: the length of
the projection at $V$. In general
$\ell_S(V)\in\R$, and $\ell_S(V)\ge0$ for
$V\ge0$.

\begin{lemma}\label{lem:latabslength}
For $A\le B$, $U\ge0$, we have
\begin{equation}\label{eq:latabsincrements}
 \ell_S(A+U)-\ell_S(A)
              \le\ell_S(B+U)-\ell_S(B).
\end{equation}
For $A,B\ge0$ with $A\wedge B=0$,
\[
 \ell_S(A+B)=\ell_S(A)+\ell_S(B),\qquad
 \ell_S(A-B)=\ell_S(A)+\ell_S(-B).
\]
For $P\ge0$ the ratio $\ell_S(tP)/t$
is nondecreasing for $t>0$. Finally
\begin{equation}\label{eq:latabsliou}
 (\partial V)\,r(\pi S)-\ell_S(V)
        \le H(S)-H(S\cap\ker\pi)-H(\pi S).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Increments}
Apply \eqref{eq:latabsmod} with $X=Y=S$
and weights
\[
 (B-A,-A-U),\qquad (0,-A),
\]
with minimum $(0,-A-U)$ and maximum
$(B-A,-A)$. Remove the common shift $B-A$
of the first block from both blocks; the
two shift contributions cancel, giving
\eqref{eq:latabsincrements}.

\proofstep{Additivity}
For arbitrary $A,B$, applying
\eqref{eq:latabsmod} to $(0,-A),(0,-B)$
gives
\[
 \ell_S(A)+\ell_S(B)\ge
        \ell_S(A\wedge B)+\ell_S(A\vee B).
\]
The reverse inequality is
\eqref{eq:latabsincrements} at $A\wedge B$
and at $B$ with increment $A-(A\wedge B)$.
Hence equality. Apply it to disjoint
$A,B\ge0$, and then to $A-B,0$, using
$\ell_S(0)=0$.

\proofstep{Convexity}
By \eqref{eq:latabsincrements} the
increments of $\ell_S(\cdot P)$ along the
subdivision of $[0,t]$ into equal parts are
nondecreasing. Averaging the first fraction
$u$ of them gives $\ell_S(utP)\le u\ell_S(tP)$
for rational $0<u<1$; for real $u$ use
monotonicity of $\ell_S$ and rational
approximation from above.

\proofstep{Proof of \eqref{eq:latabsliou}}
Apply \eqref{eq:latabsdexact} to $\pi$ from
$(0,-V)$ to $-V$. The kernel has zero
coordinates in the second block, so its
degree is $-H(S\cap\ker\pi)$.
\end{proof}

\subsection{Realizing the quotient by zero length}
\label{sec:latabsstrict}

\sectionopening{In this subsection, we show that a rank quotient can be
realized by subgroups and homomorphisms (Lemma~\ref{lem:latabsstrict}).
This is used for the quotient at $V$ in
Subsection~\ref{sec:latabsreduce} and for the limits in
Subsection~\ref{sec:latcubeinfinite}.}

\begin{lemma}\label{lem:latabsstrict}
Let $A$ be an abelian group. In each
finite power take a collection of subgroups
including zero and top, closed under
products, sums, intersections, images and
inverse images for integer coordinate
matrices. Suppose each has a finite
nonnegative rank $r$ with $r(0)=0$,
monotone, modular and additive on products,
satisfying rank-nullity for the indicated
maps. There is an abelian group $A'$ and
an assignment $X\mapsto X'$ to subgroups
of its corresponding powers preserving
all these operations, zero and top,
such that
\[
             X'\subseteq Y'
       \quad\Longleftrightarrow\quad
             r(X)-r(X\cap Y)=0.
\]
The assigned subgroups therefore have
strict rank $r(X')=r(X)$.
\end{lemma}
\begin{proof}
\proofstep{One positive excess}
First let the collection be countable,
counting all arities together. To realize
a single excess $r(X)-r(X\cap Y)>0$, start
with variables $x$ of the arity of $X$ and
the subgroup $K=X$. At a finite step with
$m$ variables and subgroup $K\subseteq A^m$,
call a condition $Lx\in S$, for an integer
matrix $L$, generic if
\begin{equation}\label{eq:latabstrue}
              r(K\cap L^{-1}S)=rK .
\end{equation}
A finite intersection of generic conditions
is generic, by modularity. To provide a
solution of a generic condition $Lx\in fS$,
adjoin variables $y$
of the arity of $S$ and use the subgroup
\[
        K'=\{(x,y)\in K\times S: fy=Lx\}.
\]
Under projection $\pi$ to the old variables
its image $K_0=K\cap L^{-1}(fS)$ has rank
$rK$. For any old condition with subgroup
$T$ in those variables,
\[
 \begin{aligned}
    rK'-r(K'\cap\pi^{-1}T)
     &=rK_0-r(K_0\cap T)\\
     &=rK-r(K\cap T).
 \end{aligned}
\]
The first equality holds since the two
projections have the same kernel. For the
second, $r(K\cap K_0)=rK$, hence
$r(K\cap T\cap K_0)=r(K\cap T)$ by
modularity. Thus the excess
$rK-r(K\cap T)$ of each earlier condition,
and in particular its genericity, is preserved.

\proofstep{Enumeration}
There are countably many conditions
$Lx\in fS$ with $L$ an integer matrix in
variables indexed by positive integers. Enumerate
them; at step $n$ treat the first $n$,
adjoining the solutions $y$ above whenever
the variables have already appeared and
the condition is generic. Each step is finite
and every generic condition eventually has a
solution. Take the free abelian group on
the variables introduced modulo the
integer linear forms $\lambda$ for which
$\lambda x=0$ is generic.
These forms make a subgroup since their
simultaneous vanishing is generic for any
finite list of them. Membership in each
$S$ is well-defined on the resulting
tuples of linear forms, by intersecting with
generic equalities. It defines a subgroup
since a finite list of generic conditions
holds on a common full-rank subspace of
the current $K$. Products, intersections
and inverse images are respected by this
definition; images are respected by the
adjoined solutions in one direction and
substitution in the other; hence sums, as
images under addition.

\proofstep{The order relation}
If $rS=r(S\cap T)$, every tuple satisfying
membership in $S$ also satisfies it in $T$.
Indeed replace $K$ by the full-rank part
on which the first condition holds.
Its image under the tuple of linear forms lies in
$S$ and loses no rank upon intersection
with $T$. Pulling back by rank-nullity
gives the assertion. The initial tuple $x$,
on the other hand, shows the failure of
inclusion for the original pair $X,Y$. Take the product of the resulting
groups over all pairs with positive excess,
with the products of the corresponding
subgroups. All the stated operations are
respected coordinatewise, and a tuple
showing the failure of an inclusion in one
factor extends by zeros to the other factors. If
there are no such pairs, take the zero
group.

\proofstep{Arbitrary collections}
For an arbitrary collection take the
directed set of finite lists of its
subgroups ordered by inclusion of the lists
as sets. Close each list, together with
zero and top, under all the indicated
operations. This still gives a countable
collection. Use the construction just
proved on each, assigning zero to subgroups
absent from that collection. Take an
ultrafilter containing every upper cone,
which exists by the finite intersection
property as in Section~\ref{sec:latsamplerank}.
Take tuples of group elements modulo
agreement on a filter member, and define
membership in each subgroup by membership
on a filter member. Every required identity
holds on a cone containing its finitely many
subgroups, so passes to this quotient.
For an image inclusion, choose preimages
on the filter member and fill the remaining
places by zeros; choose likewise, for every
positive excess, tuples showing the failure
of inclusion. Thus the claimed order
relation holds. Mutual zero excess gives
equality of ranks, so the assigned rank is
well-defined and strictly increasing on
proper inclusions.
\end{proof}

\subsection{Constructing the reductions from weighted degrees}
\label{sec:latabsreduce}

\sectionopening{In this subsection, we construct the reductions $\bar X_V$
from the degree rules of Subsection~\ref{sec:latabslength}
(Theorem~\ref{thm:latabsreduce}), by presenting the required subgroups
and realizing the quotient with Lemma~\ref{lem:latabsstrict}. No
assumption that the specified subspaces are simultaneous limits of
finite-dimensional ones is needed. The reductions are used in
Subsection~\ref{sec:latabsbridge}.}

\begin{theorem}\label{thm:latabsreduce}
Assume the degree rules of
Subsection~\ref{sec:latabslength}. For each
effective $V\in\mathcal D$ with
$\Delta=\partial V>0$ there is a reduction
$X\mapsto\bar X_V$ to specified subgroups
of powers of an abelian group with strict
modular rank, respecting order, zero, top,
products and ranks. The reduced collection
is closed under integer coordinate maps
and their inverse images, products, sums
and intersections and satisfies rank-nullity.
For every integer coordinate map $f$
we have
\begin{equation}\label{eq:latabsmap}
                       f\bar X_V\subseteq\overline{fX}_V .
\end{equation}
For $S$ and $\pi$ as in
Lemma~\ref{lem:latabslength},
\begin{equation}\label{eq:latabsproj}
                   \Delta r(\pi\bar S_V)=\ell_S(V).
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{A common group of test maps}
Let $T=(X,\mathbf A)$ vary over all
specified subspaces in finite coordinate
powers with weights $\mathbf A\le0$, on the
coordinate sets $\{1,\ldots,m\}$, so that
the objects form a set. Let
$\operatorname{Hom}(T,T')$, for
$T'=(Y,\mathbf B)$, be the group of
restrictions to $X$ of compatible integer
coordinate matrices $f$ with $fX\subseteq Y$.
It is closed under addition and composition
by the support rule for nonzero entries and
transitivity of $\le$.

Write $\mathbf1=(\mathcal V,0)$ and form
\[
 P=\prod_T\operatorname{Hom}(T,\mathbf1),
 \qquad
 \Lambda(W)=\prod_T\operatorname{Hom}(T,W)
                  \ \subseteq P^m
               \quad(W=(X,\mathbf A),\ X\subseteq\mathcal V^m).
\]
The inclusion uses the coordinate projections
$W\to\mathbf1$, compatible since
$\mathbf A\le0$. At each $T$ a map is
determined by its coordinate restrictions
and conversely: compatible representatives
of the coordinate restrictions may be
assembled row by row, since whether their
values lie in $X$ depends only on the
restrictions to the source.

In powers of $P$ consider all subgroups
\[
              F=f\Lambda(W)
\]
with $f$ an integer coordinate matrix, and
call $fX$, with target weight zero, the
underlying space of the presentation. For
$F'=g\Lambda(W')$, $W'=(Y,\mathbf B)$,
\[
 F\subseteq F'\iff
 \exists\,u\in\operatorname{Hom}(W,W'):\ gu=f\text{ on }X .
\]
For $\Rightarrow$, take the element of
$\Lambda(W)$ supported at $T=W$ and equal
there to the identity; a preimage in
$\Lambda(W')$ of its $f$-value gives $u$ at
that coordinate. For $\Leftarrow$ compose on
each factor. Hence the underlying space is
independent of the presentation, and
$F\subseteq F'$ implies $fX\subseteq gY$.

These subgroups include zero and top and
are closed under products,
integer coordinate images and sums, by
concatenating and composing matrices.
For two presentations as above and an
integer matrix $a$ with the appropriate
dimensions,
\[
     F\cap a^{-1}F'
\]
is presented on the subspace
$\{(x,y)\in X\times Y:afx=gy\}$, with the
concatenated weights and the map
$(x,y)\mapsto fx$. Indeed at each test
object two maps into $W,W'$ realizing the
membership combine into a map to this
subspace, and conversely. Taking $a=1$ or
$F$ full gives the other closure properties.

\proofstep{Exactness of the height}
Define the height of a presented subgroup
by
\begin{equation}\label{eq:latabseuler}
      h(F)=d_{\mathbf A}(K_f)-d_{\mathbf A}(X),
                  \qquad K_f=X\cap\ker f .
\end{equation}
We claim
\[
 F\subseteq F',\ fX=gY\ \Longrightarrow\ h(F)\ge h(F').
\]
With $u$ as above there is a compatible
surjection
\[
             X\times K_g\longrightarrow Y,\qquad
                  (x,z)\longmapsto ux+z .
\]
For $y\in Y$ choose $x$ with $fx=gy$.
Then $y-ux$ belongs to $K_g$. The kernel
of the surjection is the graph of $-u$
on $K_f$, with degree $d_{\mathbf A}(K_f)$
by the compatible inverse projection.
Inequality \eqref{eq:latabsdexact} gives
\[
  d_{\mathbf A}(X)+d_{\mathbf B}(K_g)
       \le d_{\mathbf A}(K_f)+d_{\mathbf B}(Y),
\]
which is the claim. Applied in both
directions, it shows that $h(F)$ depends
only on $F$.

Direct products add heights by
\eqref{eq:latabseuler}. For an integer
coordinate matrix $a$ we have exactly
\[
                h(F)=h(F\cap\ker a)+h(aF).
\]
Indeed $F\cap\ker a=f\Lambda(X\cap\ker(af),\mathbf A)$,
since at each test object a lift realizing
membership in $F$ lies in $X\cap\ker(af)$
if its image is killed by $a$. Thus the
first term on the right uses $f$ on
$X\cap\ker(af)$ with kernel $K_f$, the
second uses $af$ on $X$ with kernel
$X\cap\ker(af)$, and the degrees cancel.
In particular injective coordinate maps
preserve $h$, and subtraction on a product
gives modularity
\[
               h(F)+h(G)=h(F+G)+h(F\cap G).
\]

\proofstep{The quotient at $V$}
Write $I=\Lambda(\mathcal V,-V)$, so
$h(I)=\Delta$ by the shift rule and
\eqref{eq:latabseuler}. In $(P/I)^m$
use all $F/I^m$ for presented $F$
containing $I^m$, and assign
\begin{equation}\label{eq:latabsquot}
         r_V(F/I^m)=\frac{m\Delta-h(F)}{\Delta}.
\end{equation}
Each such $F$ has full underlying space,
so $r_V$ is monotone by the claim above,
with $r_V=0$ at $F=I^m$ and $r_V=m$ at
$F=P^m$; it is modular and additive on
products since $h$ is. The collection is
preserved by all required operations, since
an integer coordinate map $a:P^m\to P^l$
satisfies $aI^m\subseteq I^l$ and $I^l$ may
be added after taking images.
For rank-nullity consider
\[
    F\times I^l\longrightarrow aF+I^l,\qquad
                    (x,z)\longmapsto ax+z.
\]
Its kernel projects injectively onto
$F\cap a^{-1}I^l$. Therefore
\[
       h(F)+l\Delta=h(F\cap a^{-1}I^l)+h(aF+I^l),
\]
which is rank-nullity for
\eqref{eq:latabsquot}. Lemma~\ref{lem:latabsstrict}
gives a strictly ranked system, to which
all computations with these ranks and
operations pass.

\proofstep{Reduction}
For a specified $X\subseteq\mathcal V^m$
write $\Lambda_X=\Lambda(X,\mathbf0)$.
Take $\bar X_V$ to be the strictly ranked
image of $(\Lambda_X+I^m)/I^m$. Products,
order, zero and top are respected before
and after passage to strict rank. Also
$f\Lambda_X\subseteq\Lambda_{fX}$ by
composition, proving \eqref{eq:latabsmap}.

For the projection $\pi$ on $S$ as in the
statement, modularity gives
\[
 \begin{aligned}
  \Delta r(\pi\bar S_V)
     &=h(I^b)-h(\pi\Lambda_S+I^b)\\
     &=h(\Lambda_S\cap\pi^{-1}I^b)-h(\Lambda_S),
 \end{aligned}
\]
where the second line uses exactness of $h$
on $\Lambda_S\times I^b$ under
$(x,z)\mapsto\pi x+z$. Now
\[
        \Lambda_S\cap\pi^{-1}I^b
                         =\Lambda(S,(0,-V)).
\]
Indeed each coordinate of the second block
lying in $I$ is represented at every test
object by a row compatible with $-V$;
choosing these rows individually leaves
the restrictions, hence the condition of
landing in $S$, unchanged. The converse
follows by projection. Thus the last
height difference is
$-d_{(0,-V)}(S)+d_{\mathbf0}(S)=\ell_S(V)$
by \eqref{eq:latabseuler}. This proves
\eqref{eq:latabsproj}. Taking the first block
empty gives
$r(\bar X_V)=r(X)$ by the common shift rule.
\end{proof}

\subsection{The simultaneous incidence estimate and the matrix action}
\label{sec:latabsbridge}

\sectionopening{In this subsection, we deduce from
Theorem~\ref{thm:latabsreduce} the simultaneous incidence estimate
(Corollary~\ref{cor:latabsinc}) and, under the graph rule
\eqref{eq:latabsgraph}, the matrix action required in
Subsection~\ref{sec:latabsjet} (Theorem~\ref{thm:latabsbridge}). Both
are used in Subsections~\ref{sec:latabstwo} and~\ref{sec:latcubeinfinite}.}

Use the reductions of Theorem~\ref{thm:latabsreduce}
for $V=\Delta[\mathfrak p]$, $\Delta>0$, and
write $\bar X_\Delta$ when $\mathfrak p$ is
implicit.

\begin{corollary}\label{cor:latabsinc}
The reduced distances are nondecreasing
in $\Delta$ and the simultaneous bound
\eqref{eq:latincidenceloss} holds. In fact
for any integer coordinate matrix $f$ and
specified $X$ there is a nondecreasing,
right-continuous
$a_{\mathfrak p}:[0,\infty)\to[0,r(fX)]$
with
\begin{align}
 \Delta r(f\bar X_\Delta)
       &=\int_0^\Delta a_{\mathfrak p}(t)\,dt,
                                      \label{eq:latabsa}\\
 \sum_{\mathfrak p}\int_0^\infty
          (r(fX)-a_{\mathfrak p}(t))\,dt
       &\le H(X)-H(X\cap\ker f)-H(fX). \label{eq:latabsb}
\end{align}
\end{corollary}
\begin{proof}
\proofstep{The function $a_{\mathfrak p}$}
Let $S$ be the graph of $f$ on $X$. The
graph map and its left inverse are integer
coordinate maps, so $H(S)=H(X)$. The graph
of $f$ on $\bar X_\Delta$ is contained in
$\bar S_\Delta$ by \eqref{eq:latabsmap}, with
the same rank, hence equals it. Therefore
\[
       \ell_S(\Delta[\mathfrak p])
                 =\Delta r(f\bar X_\Delta).
\]
As a function of $\Delta$ this vanishes at
$0$, is nondecreasing, and is convex, by the
equal-increment argument of
Lemma~\ref{lem:latabslength} on any
subinterval. By \eqref{eq:latabsmap} it is
$\le\Delta r(fX)$, so every secant slope is
$\le r(fX)$, by comparison with secants to
arbitrarily large depths. Let
$a_{\mathfrak p}$ be the right derivative.
The secant and integration
argument proving \eqref{eq:latzerorder}
gives right continuity and
\eqref{eq:latabsa}.

\proofstep{Proof of \eqref{eq:latabsb}}
For finitely many distinct primes and
arbitrary positive $\Delta_{\mathfrak p}$,
apply \eqref{eq:latabsliou} with
$V=\sum_{\mathfrak p}\Delta_{\mathfrak p}
[\mathfrak p]$. By additivity of $\ell_S$
on disjoint supports
(Lemma~\ref{lem:latabslength}) its left
side equals
\[
       \sum_{\mathfrak p}
         \int_0^{\Delta_{\mathfrak p}}
                (r(fX)-a_{\mathfrak p}(t))\,dt .
\]
The kernel $S\cap\ker\pi$ has height
$H(X\cap\ker f)$ by deletion of zero
coordinates. Take suprema over the finite
sets of primes and the depths.

\proofstep{The incidence estimate}
Apply this to subtraction on
$X_1\times X_2$. The loss of image rank
equals the increase of intersection rank,
which is $\ge0$ by order and rank
preservation. Dropping the two subtracted
heights on the right gives
\eqref{eq:latincidenceloss}. The distance
equals
$2r(\bar X_{1,\Delta}+\bar X_{2,\Delta})-rX_1-rX_2$,
nondecreasing in $\Delta$
by Lemma~\ref{lem:latabslength}.
\end{proof}

\paragraph{Bounds on graphs at all places.}
Suppose the ring of admissible one-block
sequences of Subsection~\ref{sec:latabsjet}
modulo eventual equality acts unitally on
$\mathcal V$ by $E$-linear maps with
specified graphs, extending the action of
scalars. For an admissible sequence $A$,
say that $U\in\mathcal D$ bounds its
entries if
\begin{align*}
 \limsup_D D^{-1}\log\max_{ij}|A_{ij}|_{\mathfrak p}
    &\le U_{\mathfrak p}\qquad\text{at each finite prime},\\
 \limsup_D D^{-1}\log\max_{ij,\sigma}|\sigma A_{ij}|
    &\le U_\infty/d,\qquad d=[E:\Q] ,
\end{align*}
with $\log0=-\infty$; negative components
of $U$ are allowed. For one-block sequences
assume
\begin{equation}\label{eq:latabsgraph}
         d_{(0,U)}(G_A)\ge0
           \qquad\text{whenever $U$ bounds the entries of $A$},
\end{equation}
where $G_A$ is the graph. The reverse
inequality $d_{(0,U)}(G_A)\le0$ always
holds, by \eqref{eq:latabsdexact} for the
projection to the source.

\begin{theorem}\label{thm:latabsbridge}
Under the degree assumptions and this
action with \eqref{eq:latabsgraph}, the
matrix, height, reduction and incidence
rules of Section~\ref{sec:latabsjet} hold.
In particular any system of invariant
neutral marks can be used there. If over
$\Q$ the infinite family in
Theorem~\ref{thm:latabsmove} is available
on this same system of finite-height subspaces
with this matrix action, including all
translated cuts, this gives a nonconstant generator with
the conclusions of
Corollary~\ref{cor:latabsaction}.
\end{theorem}
\begin{proof}
\proofstep{Rectangular sequences}
A rectangular sequence from $a$ source
blocks to $b$ target blocks acts by the
matrix of its one-block maps. Its graph is
specified: intersect the conditions for the
individual graphs in a larger product,
equate repeated source coordinates and add
target coordinates, all integer coordinate
operations. Intersections with graphs and
projections give closure under images and
inverse images, and rank-nullity follows by
applying it to projections from a
restricted graph.

\proofstep{The graph rule for matrices}
For $a,b\ge1$ let $U$ bound the entries of
the whole sequence; give each source
coordinate weight $0$ and each target
coordinate weight $U$. The product of the
individual graphs has degree $0$ by
\eqref{eq:latabsgraph}. Apply
\eqref{eq:latabsfibre} to the projection of
this product to all its source coordinates
and the subspace of repeated source
coordinates. This subspace is neutral (by
the duplication map and a coordinate
inverse), and the sum in the target is full
of degree $0$. Hence the graph restricted
to repeated source coordinates has degree
$\ge0$. Deleting repeated source coordinates
and summing corresponding target coordinates
maps it compatibly and injectively onto the
graph of the whole matrix, which therefore
has degree $\ge0$, hence $=0$ by projection
to the source. For $a=0$ or $b=0$ the rule
is immediate. In particular
for a sequence integral at every finite
place with entries bounded at infinity by
$e^{CD}$ for $C\ge0$, one can use
$U=dC[\infty]$. Consequently
\[
    H(G_A)=v_{(0,U)}(G_A)\le v_{(U,U)}(G_A)
                               =a dC .
\]

\proofstep{Reduction of an operator}
Fix $V=\Delta[\mathfrak p]$ and a sequence
integral at $\mathfrak p$. Choose an
effective bound $U$ disjoint from $V$ by
admissibility. The divisors $U$ and $U+V$
both bound the sequence, so
\[
          v_{(0,U)}(G_A)=v_{(0,U+V)}(G_A)=H(G_A).
\]
Since $v_{(0,B)}(G_A)=-\ell_{G_A}(-B)$,
Lemma~\ref{lem:latabslength} gives
$v_{(0,V)}(G_A)=0$; here
$\ell_{G_A}(-U-V)=\ell_{G_A}(-U)+\ell_{G_A}(-V)$ follows
from the minimum-maximum equality applied
to $-U,-V$.

Apply \eqref{eq:latabsproj} to the
projection $\pi_{\rm in}$ to the source,
exchanging the two blocks:
\[
   \Delta r(\pi_{\rm in}\bar G_A)
       =-v_{(-V,0)}(G_A)
       =a\Delta-v_{(0,V)}(G_A)=a\Delta .
\]
As $r\bar G_A=a$, strict rank and
rank-nullity make $\pi_{\rm in}$ bijective
on $\bar G_A$, so $\bar G_A$ is the graph of
a homomorphism on the reduced powers. Under
\eqref{eq:latabszero}, $U-V$ also bounds the
entries, since
$|\pi_{\mathfrak p}|_{\mathfrak p}
=(N\mathfrak p)^{-1}$ for a local
uniformizer. Thus
$v_{(0,U-V)}(G_A)=v_{(0,U)}(G_A)$.
The mixed-sign identity of
Lemma~\ref{lem:latabslength} gives
$v_{(0,-V)}(G_A)=0$, and
\eqref{eq:latabsproj} gives
$r(\pi_{\rm out}\bar G_A)=0$ for the
projection $\pi_{\rm out}$ to the target.
Hence the reduced map is zero.

\proofstep{Compatibility of the reduced maps}
For a specified domain $X$ the graph
restricted to $X$ reduces into
$\bar G_A\cap(\bar X\times\mathrm{top})$
by order and products; both have rank
$rX$, so they coincide. Projecting gives $A\bar X\subseteq\overline{AX}$
by \eqref{eq:latabsmap}. All reduced maps
have specified graphs, so images and
inverse images of specified subgroups are
again specified, with rank-nullity as for
the original action.

Integer coordinate maps reduce to their
usual maps by \eqref{eq:latabsmap} for
their graph parametrizations and equality
of ranks. For composition, consider the
subgroup of triples $(x,Ax,BAx)$. Each
indicated pair of coordinates reduces into
the corresponding graph by
\eqref{eq:latabsmap}, so a reduced triple is
determined by its first entry, and the rank
equals the full ambient rank of that entry.
The projection to the first entry is onto
by strict rank, so the reduced composite is
the composite of the reduced maps. The same
proof with
$(x,Ax,Bx,(A+B)x)$, with the coordinate
equation on the last three entries, gives
addition. The coordinate equation persists
because its difference maps to zero by
\eqref{eq:latabsmap}. Taking simultaneous
blocks and projecting also respects assembly
of a matrix from its entries. This supplies
the required action. Corollary~\ref{cor:latabsinc}
gives the remaining weighted inequality and
monotonicity. The last assertion follows
from Theorems~\ref{thm:latabsmove}
and~\ref{thm:latabsannulus}.
\end{proof}

\subsection{A test using only the primes above two and three}
\label{sec:latabstwo}

\sectionopening{In this subsection, we extend the annular construction of
Theorem~\ref{thm:latabsannulus} to every number field $E$
(Theorem~\ref{thm:latabsallE}), with markings that need no choice of a
direction at infinity and whose nonarchimedean part uses only the
rational primes $2$ and~$3$; over $\Q$ this gives a second choice of
markings. The ingredients are Lemma~\ref{lem:latabsvectors}, a variant of
Proposition~\ref{prop:latabsbits}, and the matching
Lemma~\ref{lem:latabsmatch}; Theorem~\ref{thm:latcubeinfinite} reduces
the hypotheses further.}

\begin{lemma}\label{lem:latabsvectors}
In Proposition~\ref{prop:latabsbits} one may
take a pair $g_1,g_2$ of independent uniform
maps $\Omega\to G^d$, using $h:G^d\to G$
in \eqref{eq:latabswitness}, provided
$\#\Omega=2^P$ with $P\ge 2dT$. Take $d+1$ in
place of two as the upper bound for the
squared norms. The constants $c,\varepsilon$
and the large-$T$ requirement are unchanged.
\end{lemma}
\begin{proof}
In the proof of Proposition~\ref{prop:latabsbits}
the displacement argument uses only two
blocks of coordinates $x,y$, one spare
coordinate and the remaining coordinates,
however many. For the weights take $d$
disjoint blocks of $T$ coordinates in
$\omega$, the first being $y$, and $d$
further disjoint blocks among the remaining
coordinates of $\omega$. Regard each family
as one block with values in $G^d$, and in
the two flags use for $Y$ only the indicator
of the whole first family of $dT$
coordinates. The permutation $\sigma$
matches the equal-sized fibres of the two
families jointly to those of $(g_1,g_2)$.
The translations controlled by the first
family act on coordinates with constant
coefficients for $q_{a(X+Y)}$; those
controlled by the second family avoid the
support of $q_{-aY}$. All the weight
calculations persist with
\eqref{eq:latabscond}, and the squared
norms are $1+d$ and $d$.
\end{proof}

\paragraph{Two residue modules.}
For $\ell=2,3$ and $l=\ell^k$ write
\[
       \widehat{\cO}_\ell
                  =\prod_{\mathfrak p\mid\ell}\cO_{\mathfrak p}.
\]
Fix a $\Z$-basis of $\cO_E$ by
\cite[Proposition~2.29]{ANT} with base
ring $\Z$ and the finite separable extension
$E/\Q$. We use the resulting identifications
\begin{equation}\label{eq:latabsres}
   \widehat{\cO}_\ell/l\widehat{\cO}_\ell
     \simeq \cO_E/l\cO_E
     \simeq (\Z/l\Z)^d
\end{equation}
of additive groups. Indeed, factor $l\cO_E$
into prime powers and apply
\cite[Theorem~1.14 and Lemma~3.10]{ANT}
to these pairwise coprime powers and to
the corresponding localizations. Completion
does not change the quotients: the
localization is dense in its completion,
and each coset of a power of the maximal
ideal is open and defined by the same
valuation condition. Thus multiplication by
a unit of $\widehat{\cO}_\ell$ is given by
a matrix in $\mathrm{GL}_d(\Z/l\Z)$, also at
ramified primes. Denote the residue vector
of $z_\ell$ by $[z_\ell]_l$.

\begin{lemma}\label{lem:latabsmatch}
Let $M$ be a positive power of two greater
than one, $G=\Z/M\Z$, and $q_3$ a power
of three with $q_3>4dM^{d+1}$. Choose
a power of two $H>4q_3^d M^d$.
On a list of $H$ entries $i$ in
$(\Z/q_3\Z)^d$ take each value with
multiplicity differing from $H/q_3^d$
by at most one. For any invertible matrix
$C$ over $\Z/q_3\Z$, form the vector of
digits
\[
       J(i)=\left\lfloor \frac{M C i}{q_3}\right\rfloor
                                              \pmod M
\]
using the componentwise representatives
in $[0,q_3)$. One can add to each entry
of the list an error in
$\{0,e_1,\ldots,e_d\}$ in the digit
coordinates so that the resulting vectors
are exactly uniform on $G^d$. Occurrences
of the same vector may receive different
errors.
\end{lemma}
\begin{proof}
\proofstep{Distribution of the digits}
The distribution of $Ci$ differs from the
uniform one by at most $q_3^d/H$ on every
subset. For an exactly uniform residue the
coordinates are independent, and each fibre
of a given coordinate of $J$ has
cardinality within one of $q_3/M$ (integers
in a half-open interval). Thus on every
subset of $G^d$ the distribution of $J$
differs from the uniform one by at most
\[
                 q_3^d/H+dM/q_3<M^{-d}.
\]
To see this, change the coordinate
distributions one at a time, conditioning
on the others.

\proofstep{Matching}
Give each target vector $H/M^d$ slots
and connect each occurrence to all slots
of its allowed targets. For
$\varnothing\ne B\subsetneq G^d$,
\[
 \#\big(B+\{0,e_1,\ldots,e_d\}\big)\ge\#B+1,
\]
since equality would make $B$ invariant
under all generators. By the strict bound
above, the slots reachable from $B$ thus
suffice for all occurrences with values in
$B$; for $B=G^d$ the counts are equal. Hence
every set of occurrences has at least as
many neighbouring slots. By Hall's marriage
theorem some matching covers every
occurrence; as there are $H$ occurrences
and $H$ slots, it uses every slot and
gives the adjustment.
\end{proof}

\begin{theorem}\label{thm:latabsallE}
Let $E$ be any number field and let
$u=-1$ at the places above $2$ and one
elsewhere. Under the hypotheses of
Sections~\ref{sec:latabsjet}
and~\ref{sec:latabsbits}, the annular
hypothesis \eqref{eq:latboxapart} holds
for $u$ in the abstract model, and the
conclusions of Corollary~\ref{cor:latabsaction}
follow in their stated scope. In particular
it suffices to have the degree and matrix
assumptions of Theorem~\ref{thm:latabsbridge}
and the infinite family of
Theorem~\ref{thm:latabsmove}.
\end{theorem}
\begin{proof}
\proofstep{Constants}
We first obtain a short section estimate
uniform in the annulus and the centre. Let
$Q_0=\{z\in Q:\|z_\infty\|\le1/2\}$ and
$V_0=\operatorname{vol}Q_0
=2^{-d}\operatorname{vol}Q$.
Choose
$0<\tau\le\min(1/2,V_0/8)$ so small
that both counts in \eqref{eq:latboxcount}
for $Q_0,Q$ have relative error at most
$1/4$ when the idèle has module at most
$2\tau$. Fix
\[
   K=\lceil 2V_0/\tau\rceil,\qquad
   h_0=\frac{c}{4K(d+2)},\qquad
   \gamma=\frac c{4K},\qquad p_0=2^{-d-1},
\]
where $c,\varepsilon$ are as in
Proposition~\ref{prop:latabsbits}.

\proofstep{Classes at an auxiliary prime}
For all sufficiently small $|y|$ choose a
prime $\mathfrak p$ of norm $q$ with
\[
         \tau\le q|y|\le2\tau,\qquad
               2h_0^2\log q\ge R_E/\tau .
\]
This follows from \eqref{eq:latboxprimes}
with a continuous test function $\ge0$,
$\not\equiv0$, supported in the logarithmic
interval, since the lower bound on $q$ tends
to infinity. Require also that $q$ exceed
the threshold of Lemma~\ref{lem:latboxradius}
and the norms of the primes above $2,3$.
Write $X=X_y(z)$, $N=|X|$, and let $P$ be
the number of marked points, the positions
landing in $Q_0$; by the count,
$P/N\ge p_0$. Use only these marked
positions in \eqref{eq:latjetloss}.
Put $x_0=y/\pi_{\mathfrak p}$. As in
\eqref{eq:latboxclass}, the class of a
marked point $a'$ is exactly
\[
      a'+\{v'\in E:z+ya'+x_0v'\in Q_0\}.
\]
Indeed the
extra congruence is integrality of
$(x_0)_{\mathfrak p}(b'-a')$ at
$\mathfrak p$, and the two infinite
parts agree.
Each such class thus has between $2$
and $K$ points, since
$3V_0/(8\tau)\ge 2$ and
$5V_0/(4\tau)\le K$.
The global radius $\rho(y)$ and each
class radius $\rho(x_0)$ have the same
order at $\mathfrak p$ by
Lemma~\ref{lem:latboxradius}. This order
is at least $-\ord_{\mathfrak p}(x_0)_{\mathfrak p}$
by its formula for $x_0$, and the class
radius has size at most $R_E/\tau$. Hence
we can use $s_0=2$ and the stated $h_0$.

\proofstep{The short estimate}
Suppose now the proper marks all have rank
$s$ and any two at different positions are
at distance $\ge4c$. For $m\ge K$ set
$\alpha=\lfloor m/K\rfloor$, so that
$\alpha|B|\le m$ for every class $B$.
The proof of Lemma~\ref{lem:latabsshort}
by Taylor inversion over $E$ and the same
defect bound give
\[
 r\mathcal S_X(\alpha P)
 \le \alpha P(s-2c)+(d+2)h_0mP
 \le \alpha P(s-c)-\gamma mP
\]
since $\alpha\ge m/(2K)$. The other
calculation in Lemma~\ref{lem:latabsweights}
also works over $E$: it uses only marked
jet interpolation, division and matrix
invariance.

\proofstep{Constants for the two lines}
Use
\[
            B_0=d+1,\qquad
            \zeta=p_0\varepsilon\gamma/8 .
\]
With squared norms at most $B_0$ and
$m\ge\max(K,B_0/\zeta^2)$, the hypotheses
on the two weights in
Proposition~\ref{prop:latabsline} now give
a difference of the full averages at least
\[
      (P/N)(\varepsilon\gamma-2\zeta)
                                     \ge6\zeta .
\]
The short estimate is needed on the second
line only, since the proof sums the same
two inequalities up to $\alpha P$ and $mP$.
The error from the chosen terms on the two
lines is at most $2\sqrt{B_0/m}\le2\zeta$.
It therefore suffices to bound the
difference of the chosen terms below by
$\zeta$, which gives distance
$\ge\zeta^2/B_0$ by
\eqref{eq:latabsweight}. Choose a common
$\beta_*>0$ small enough for all the
arithmetic estimates above and with
$\beta_*\le 2\tau$.

\proofstep{Positions in integral coordinates}
Fix $0<a<\beta_*$. For $a\le |v|\le\beta_*$
we may replace $v$ by $y$ in a fixed compact
set of idèles, by multiplication by a
principal idèle, requiring in addition
that $y$ be a unit at every place above
$2,3$; the same principal multiplier on
$uv$ gives the pair $y,uy$. To see this,
first use compact
representatives of the norm-one group and
the bounded interval of norms, as in
\eqref{eq:latboxcount}. The valuations at
the specified finite set of primes then
take finitely many joint values. For
each value choose a correcting element
of $E^\times$ by weak approximation
\cite[Theorem~7.20]{ANT}, using open sets
of the desired opposite valuations at
these distinct inequivalent places. This
uses only finitely many additional
translations of the compact set.
Perform the same replacement on $uv$.
It preserves ordinary distance by the
common change of coordinates in the proof
of Theorem~\ref{thm:latabsannulus}.

The position sets for $y,uy$ are identical,
including their marked subsets, since all
finite components of $u$ are units and
the infinite components are one. All
positions over the compact set belong to
a single finite subset of $E$, by
discreteness and compactness of the union
of $y^{-1}(Q-Q)$ there.
These positions are integral at all
places over $2,3$ because $y$ is a unit
there. Choose one positive integer $b$
prime to six clearing all denominators.
Indeed only finitely many valuations
are negative, and for each a power of
the rational prime below it suffices. Thus
positions and differences have the form
$w/b$ for $w\in\cO_E$. Use $\mathbf n\in\Z^d$
for the vector of $w$ in the chosen integral
basis. Take a fixed integer $L\ge1$ bounding
$\|\mathbf n\|_1$ for positions as well as
their differences.

\proofstep{The two digits}
Put
\[
      \eta=\min(c,\zeta^2/B_0),\qquad
      \delta=\eta/(6L+1).
\]
Choose $T$ sufficiently large for
Lemma~\ref{lem:latabsvectors}, put $M=2^T$,
$G=\Z/M\Z$, and take $q_3,H$ and the list
in Lemma~\ref{lem:latabsmatch}. Take $\Omega$
to be the set of occurrences in the list
times $G^d$, of cardinality $H M^d\ge M^{2d}$.
For a centre $z$ use the function
$f_z:\Omega\to G$,
\begin{equation}\label{eq:latabsdigitE}
 f_z(i,j)=
   \left\lfloor \frac{M\, i\cdot [z_3]_{q_3}}{q_3}
          \right\rfloor+j\cdot[z_2]_M\pmod M ,
\end{equation}
where $i$ is the residue vector attached
to the occurrence and $j\in G^d$. The
first dot product may use any integral
lifts since changing the representative
by a multiple of $q_3$ inside it contributes
a multiple of $M$ after division and
flooring. Use $Y_{f_z}$ on $Q_0$ and the
full mark elsewhere. This gives a finite
marking with $J=Mq_3$ and null boundaries
at infinity.

Let $C_3,C_2$ be the transposes of the
matrices of multiplication by $y_3/b,y_2/b$
in \eqref{eq:latabsres} modulo $q_3,M$
respectively. Both are invertible. Let
$J_3$ be the adjustment of
$\lfloor M C_3 i/q_3\rfloor$ from
Lemma~\ref{lem:latabsmatch}, and put
$J_2=C_2 j$. They are independent uniform
vectors in $G^d$, since the adjustment was
made on the list of occurrences alone.
The vector $g_+=J_3+J_2$ and the vector
$g_-=J_3-J_2$ can be corrected into an
independent uniform pair $g_1,g_2$
by leaving $g_1=g_+$ and changing each
coordinate of $g_-$ by zero or one as
in the parity calculation of
Theorem~\ref{thm:latabsannulus}. Indeed
before this calculation the $d$ pairs
of individual coordinates are independent.

\proofstep{Increments}
Take two positions, the first possibly
zero, and write their difference
as $w/b$ with vector $\mathbf n$. In the
first digit in \eqref{eq:latabsdigitE}
the increment is congruent to
\[
       \left\lfloor\theta+
          \mathbf n\cdot(M C_3 i/q_3)\right\rfloor
                                        \pmod M
\]
for a $\theta\in[0,1)$, using componentwise
residue representatives for $C_3 i$.
Here $\theta$ is the previous fractional
part. This follows by taking the transposed
multiplication matrix inside the dot product.
Entrywise the real vector in parentheses
differs from an integral lift of $J_3$
by at most one, since each adjustment
adds either zero or one to a floor.
The contribution at $2$ is exactly
$\mathbf n\cdot J_2$ for $y$ and its
negative for $uy$. Thus the two actual
increments differ from
$\mathbf n\cdot g_+,\mathbf n\cdot g_-$,
respectively, by residues in $[-L,L]$,
and from $\mathbf n\cdot g_1,\mathbf n\cdot g_2$
by residues in $[-2L,2L]$. For a given dot
product this holds because
$\lfloor\theta'+e\rfloor\in[-L,L]$ for
$\theta'\in[0,1)$ and $e\in[-L,L]$.

\proofstep{Conclusion}
For increments from the origin, apply
\eqref{eq:latabswitness} with $f=f_z$ and
$h(v')=\mathbf n\cdot v'$ for the pair
$g_1,g_2$. By \eqref{eq:latabscarry} the
relevant distances are at most $\eta$,
so the errors in the weights are
$\le\sqrt{B_0\eta}\le\zeta$. For different
marked positions put
\[
            e=\gcd(M,n_1,\ldots,n_d).
\]
Then $1\le e\le L$. The homomorphism
$G^d\to G$ given by this dot product has
image $eG$ by the integer Bézout identity.
Thus $\mathbf n\cdot g_-$ has equal
frequencies on $eG$, each divisible by $e$
because $\#\Omega$ is divisible by $M$.
Splitting each fibre into $e$ equal parts
and adding $0,\ldots,e-1$ on the parts
makes it uniform, differing from the actual
second increment by residues in $[-2L,2L]$.
By \eqref{eq:latabsfar} and
\eqref{eq:latabscarry} the second marks
are at distance $\ge6c-\eta\ge5c$. The
estimate for the two lines now applies at
every unmarked centre, a set of
probability $1-2^{-d}\ge1/2$, so
\[
      M_0(v,uv)\ge \zeta^2/(2B_0)
                    \qquad (a\le |v|\le\beta_*).
\]
This gives \eqref{eq:latboxapart} with
constant $\zeta^2/(10B_0)$ fixed before
$a$. Apply Corollary~\ref{cor:latabsaction}.
\end{proof}

\section{Finite index sets and an additive height}\label{sec:latcube}

\sectionopening{In this section, we reduce the infinite family of
Theorem~\ref{thm:latabsmove} to data on finite index sets.
Proposition~\ref{prop:latcube} passes from the vertices of a cube to all
charges, Theorem~\ref{thm:latcubeinfinite} shows that finite-step assumptions
give a common model in which the conclusions of Theorem~\ref{thm:latabsallE}
hold, and Theorem~\ref{thm:latcubeheight} and Corollary~\ref{cor:latcubeorders}
construct an additive height from local lengths and a determinant
inequality.}

\subsection{From the vertices of a cube to all charges}
\label{sec:latcubecorners}

\sectionopening{In this subsection, we construct, from corner flags $Y_Z$
indexed by the subsets of a finite set $I$, a linear family of flags
$Q_x$, $x\in\R^I$ (Proposition~\ref{prop:latcube}), using the sum of
flags of Lemma~\ref{lem:latcubesum}, and record its equivariance
(Lemma~\ref{c24:lem-equivariance}). The ranked groups may be infinite,
and finiteness of $I$ never gives approximation by vector spaces. The
family is used in Subsection~\ref{sec:latcubeinfinite}.}

\paragraph{Sums of flags.}
Work with subgroups of an abelian group,
with a specified system as in
Lemma~\ref{lem:latabsstrict}, of strict
rank, complete for rank distance and with
ambient rank one in one coordinate.
Use the conventions of
Subsection~\ref{sec:latabsbits} for
left-continuous flags of finite second
moment. The subgroup proofs of the flag
identities use the same sum and
intersection operations.

\begin{lemma}\label{lem:latcubesum}
These flags are complete in $D_2$.
There is a commutative operation
$F\oplus G$ with the following properties.
For the joint jump points $u,v$ of $F,G$,
the law of $F\oplus G$ is the law of $u+v$,
and
\begin{align}
 \langle F\oplus G,J\rangle
    &\ge\langle F,J\rangle+\langle G,J\rangle,
                                             \label{eq:latcubeineq}\\
 D_2(F\oplus G,F'\oplus G')
    &\le D_2(F,F')+D_2(G,G').                \label{eq:latcubecont}
\end{align}
Each cut of $F\oplus G$ belongs to the
closed sublattice generated by the cuts
of $F,G$, zero and top. Rank-preserving
lattice automorphisms commute with this
operation.
\end{lemma}
\begin{proof}
\proofstep{Limits of cuts}
Let $F_n$ be Cauchy. Pass to a subsequence
with summable successive $D_2$ distances.
By \eqref{eq:latabsd1} the cuts have
summable successive distances for almost
every $t$. On that full-measure set their
limits exist, are decreasing by closedness
of order and have ranks in $[0,1]$. Extend
them by limits from the left. Indeed along
a monotone list of thresholds the distance
of two nested cuts is exactly the difference
of their ranks, so completeness gives each
one-sided limit independently of the
approaching sequence. This gives a
left-continuous $F$, agreeing with the
original limits except possibly at jumps
of a bounded monotone function, of which
there are at most countably many. The
uniform second moment bound on $F_n$
gives the required limiting ranks at both
ends by the second moment tail estimate.

\proofstep{Completeness}
Clip jump points to $[-A,A]$ for $A>0$, writing
$F^{[A]}$ for the clipped flag. We have
\[
    D_2(F_n^{[A]},F^{[A]})^2
       \le2A\int_{-A}^A d_0(F_n(t),F(t))\,dt
                                  \longrightarrow 0
\]
by \eqref{eq:latabsd1}, since a clipped
difference has modulus at most $2A$.
Thus all clipped second moments of $F$
are bounded by the same uniform bound.
Increasing $A$ gives the finite second
moment. For fixed $m$ the same clipping
gives
\[
 D_2(F_m^{[A]},F^{[A]})
             \le\liminf_n D_2(F_m,F_n)
\]
along the subsequence, since clipping
contracts distances. Let $A\to\infty$
and then $m\to\infty$. This proves
completeness. If every cut at every
threshold of every flag of the sequence
belongs to a fixed closed collection,
the same holds for every cut of the
limit, by almost everywhere convergence
followed by left continuity.

\proofstep{The sum}
For finite flags use twice the midpoint
$M(F,G)$ of Lemma~\ref{lem:flagmetric},
doubling multiplying the jump points by
$2$. The two stated inequalities follow
from the midpoint pairing inequality and
the contraction proved after
\eqref{eq:latabsflat}, using the triangle
inequality for the change in both entries.
Extend to all flags by clipping, rounding
and completeness. The pairings pass by
\eqref{eq:metriccs}, and the law of the
sum passes by testing bounded Lipschitz
functions as for the sum law following
\eqref{eq:latabscontract}. The sublattice
property follows from the finite cut
formula and the closed constraint assertion
just proved. The same finite formula and
isometry give equivariance.
\end{proof}

\paragraph{The finite index set.}
Fix a nonempty finite set $I$. For $Z\subseteq I$
write
\[
           c_Z=\mathbf1_Z-\tfrac12\mathbf1_I
                    \quad\text{in }\R^I,\qquad
           [x,y]=4D_*\, x\cdot y
\]
for a fixed constant $D_*>0$. Suppose
mean-zero flags $Y_Z$ on the ranked group
satisfy the following conditions.
\begin{enumerate}
\item The joint jump points $u,v$ of
$Y_Z,Y_{I\setminus Z}$ satisfy $u+v=0$
almost surely.
\item For all $Z,T\subseteq I$,
\begin{align}
 \|Y_Z\|^2&=D_*|I|,\\
 \langle Y_Z,Y_T\rangle&\ge
 D_*(|I|-2|Z\mathbin{\triangle}T|)=[c_Z,c_T].
                                      \label{eq:latcubepair}
\end{align}
\item If $|Z\mathbin{\triangle}T|=1$, the
joint jump points $U,V$ of
$Y_Z,Y_T$ satisfy
\begin{equation}\label{eq:latcubeedgetail}
   \mathbb E(U-V-t)_+\le C_* e^{-t}
                              \qquad(t\ge0)
\end{equation}
for a fixed $C_*$.
\end{enumerate}

\begin{proposition}\label{prop:latcube}
There are mean-zero flags $Q_x$, $x\in\R^I$,
with
\begin{equation}\label{eq:latcubeflat}
  Q_{c_Z}=Y_Z,\qquad
  \langle Q_x,Q_y\rangle=[x,y],\qquad
  Q_{x+y}=Q_x\oplus Q_y .
\end{equation}
Each is a left-associated sum of
nonnegative multiples of corners, using
any such expression for $x$. For joint
jump points $U,V$ of $Q_x,Q_y$, the law of
$Q_{x-y}$ is the law of $U-V$. In
particular for each coordinate vector $e_i$,
\begin{equation}\label{eq:latcubeuniform}
               rQ_{\pm e_i}(t+1)\le C_* e^{-t}
                            \qquad(t\ge0).
\end{equation}
\end{proposition}
\begin{proof}
\proofstep{Construction}
The operation $\oplus$ is not assumed
associative. Represent $x$ as a sum of
nonnegative multiples of the $c_Z$. This
is possible since $c_{I\setminus Z}=-c_Z$
and $c_I+c_{\{i\}}=e_i$. Starting with the
zero flag, append the corresponding
nonnegative multiples of the $Y_Z$ (jump
points multiplied) one by one, using
$\oplus$; call the result $F_x$.

\proofstep{Pairings}
By the sum law $Y_Z\oplus Y_{I\setminus Z}$
has jump point $\equiv0$, so it is zero.
Hence by \eqref{eq:latcubeineq}
\[
 \langle Y_Z,F\rangle+\langle Y_{I\setminus Z},F\rangle\le0
\]
for every flag $F$. The two lower bounds
\eqref{eq:latcubepair} for $F=Y_T$ add to
zero, so both are equalities.
Similarly $\langle F_x,Y_T\rangle\ge[x,c_T]$
by induction, and pairing also against
the opposite corner forces equality.
By the sum law
\[
  \|F\oplus G\|^2
    =\|F\|^2+2\langle F,G\rangle+\|G\|^2 ,
\]
so a second induction gives
$\|F_x\|^2=[x,x]$. Moreover
$\langle F_x,F_y\rangle\ge[x,y]$ by
expanding the second expression with
\eqref{eq:latcubeineq}. Two expressions
of the same vector therefore give flags at
distance zero; let $Q_x$ be their common
value. All means are zero by the sum law.

\proofstep{Linearity}
By appending $aY_Z$ for $a\ge0$ we have
$Q_{x+a c_Z}=Q_x\oplus aY_Z$. In pairing
against $Q_y$,
\[
 \langle Q_{x+ac_Z},Q_y\rangle\ge\langle Q_x,Q_y\rangle+a[c_Z,y],
\]
and appending the opposite multiple gives
the reverse inequality. Starting at zero,
$\langle Q_x,Q_y\rangle=[x,y]$ for all
$x,y$. Since
$\|Q_x\oplus Q_y\|^2=[x+y,x+y]\le\langle Q_x\oplus Q_y,Q_{x+y}\rangle$,
$Q_x\oplus Q_y=Q_{x+y}$.

\proofstep{The difference law}
Let $F=Q_x$, $G=Q_y$, $G'=Q_{-y}$.
The joint jump points of $G,G'$ are
opposite almost surely, since the second
moment of their sum is zero. We check the
joint law with $F$ as well. For $A=F(t)$,
\[
             w_G(A)+w_{G'}(A)\le0
\]
by \eqref{eq:latcubeineq} applied with
$\mathbf1_A$ as the third flag. Integrate
in $t$. As in Theorem~\ref{thm:latabsmove}
the integral exists absolutely, and equals
$\langle F,G\rangle+\langle F,G'\rangle=0$.
Left continuity gives equality for every
$t$.

Fix this $t$. Except at atoms of $G$,
the cuts $G(s),G'(-s)$ have zero
intersection by opposition. Hence
\[
 r(A\cap G(s))+r(A\cap G'(-s))\le rA
                    \quad\text{for almost every }s.
\]
The integral of the difference of the two
sides is zero by the weight equality,
subtracting $rA$ on the negative half-line
for $G$ and on the positive half-line for
$G'$. Thus equality holds almost everywhere.
Let $s$ approach any threshold $s_0$ from
below through this set. The first term
tends to $\Pr(U\ge t,V\ge s_0)$. The second
tends to $\Pr(U'\ge t,V'>-s_0)$ for the
joint jump points $U',V'$ of $F,G'$, with
the strict
inequality because the thresholds approach
$-s_0$ from above. Consequently
\[
   \Pr(U\ge t,V\ge s_0)=
                  \Pr(U'\ge t,V'\le -s_0).
\]
This proves equality of the law of $(U,V)$
with that of $(U',-V')$ by the quadrant
formula, and hence the asserted difference
law by the sum law for $F,G'$.

\proofstep{Proof of \eqref{eq:latcubeuniform}}
If $|Z\mathbin{\triangle}T|=1$, then
$c_Z-c_T=\pm e_i$. Use \eqref{eq:latcubeedgetail} in
both orders and the bound
$\mathbf1_{x\ge t+1}\le(x-t)_+$ to get
\eqref{eq:latcubeuniform}.
\end{proof}

\paragraph{The required equivariance.}
For $Z\subseteq I$ let $S_Z$ exchange the
coordinates in $Z$ between two elements of
$\{0,1\}^I$, fixing the other coordinates.
Suppose the permutations $g$ of
$\{0,1\}^I$ act on the ranked group by
automorphisms preserving the lattice and
ranks, with
\begin{equation}\label{eq:latcubeg}
  (g\times g)S_Z=S_T(g\times g)
         \quad\Longrightarrow\quad gY_Z=Y_T .
\end{equation}

\begin{lemma}\label{c24:lem-equivariance}
Assume \eqref{eq:latcubeg}, and let $Q_x$
be as in Proposition~\ref{prop:latcube}.
\begin{enumerate}
\item If $J\subseteq I$ and $x$ is constant
on $J$, every gate on $J$ fixes $Q_x$.
\item For a permutation $\sigma$ of $I$,
the permutation $z\mapsto z\circ\sigma$
sends $Q_x$ to $Q_{x\circ\sigma}$.
\item Let $\mathcal T$ be a set of operators
whose invariant subgroups form a closed
sublattice containing zero and top. If
every $T\in\mathcal T$ preserves all corner
cuts, it preserves every $Q_x(t)$. The
hypothesis on $\mathcal T$ holds for
endomorphisms with specified graphs.
\end{enumerate}
\end{lemma}
\begin{proof}
A gate on $J$ commutes on the pair with
$S_Z$ whenever $J\subseteq Z$ or
$J\cap Z=\varnothing$, since it sees either
the entire exchanged block $J$ or the
original one. If $x$ is constant on $J$, it
is a sum of nonnegative multiples of $c_Z$
with such $Z$: decompose $x$ along its level
sets $B$, use $\mathbf1_B=c_I+c_B$, and
replace negative multiples by the
complementary corners. By
\eqref{eq:latcubeg} and
Proposition~\ref{prop:latcube} the gate
fixes $Q_x$. Similarly $z\mapsto z\circ\sigma$
conjugates $S_Z$ on the pair to
$S_{\sigma^{-1}Z}$, so it sends $Q_x$ to
$Q_{x\circ\sigma}$. For the last assertion
use the sublattice property in
Lemma~\ref{lem:latcubesum}. For an
endomorphism with specified graph, the
condition on a subgroup $U$ is that the
image be contained in $U$; it defines a
closed sublattice since images are
nonexpanding in rank distance.
\end{proof}

\subsection{A common arithmetic model from finite index sets}
\label{sec:latcubeinfinite}

\sectionopening{In this subsection, we state finite-step assumptions and
show that an ultraproduct of the models at the finite steps satisfies
the hypotheses of Theorems~\ref{thm:latabsbridge} and~\ref{thm:latabsmove}
(Theorem~\ref{thm:latcubeinfinite}), so that
Theorem~\ref{thm:latabsallE} applies. The height is needed only on a
distinguished collection $\mathcal B_n$ at each step; it is constructed
in Subsections~\ref{sec:latcubelocal}--\ref{sec:latcubedet}.}

Let $I_n=\{1,\ldots,m_n\}$, $m_n\to\infty$.
Let $S_n$ be increasing finite sets of
finite primes exhausting all finite primes
of $E$. Put
\[
   \mathcal D_n=\R[\infty]\oplus
                    \bigoplus_{\mathfrak p\in S_n}\R[\mathfrak p]
\]
with $\partial$ the sum of the coefficients.
An admissible one-block sequence $A$ (not
yet taken modulo eventual equality) is
allowed at step $n$ if its scalar entries
are integral outside $S_n$ at every
factorial index. A sequence admissible
after discarding finitely many initial
indices is allowed for all $n\gg0$ (include
the finitely many denominator primes at
those indices). The sequences allowed at a
fixed step form a ring.

\paragraph{Finite-step assumptions.}
Suppose the following data are given for
every $n$.
\begin{enumerate}
\item There is an abelian group $M_n$ with
a complete strictly ranked collection of
specified subgroups in powers, with the
operations of Lemma~\ref{lem:latabsstrict}
and $rM_n=1$. Inside it a distinguished
collection $\mathcal B_n$ contains zero
and top, is closed under these same
operations and has the degree structure
of Subsection~\ref{sec:latabslength} with
weights in $\mathcal D_n$, the rules being
interpreted for subgroups with integer coordinate
operations; no $E$-vector space structure
is required.
\item The allowed ring acts unitally by
additive endomorphisms with graphs in
$\mathcal B_n$. For any entry bound $U$
as in Subsection~\ref{sec:latabsbridge}
supported on $S_n\cup\{\infty\}$,
\eqref{eq:latabsgraph} holds.
\item There are corners $Y_Z$ as in
Proposition~\ref{prop:latcube} on $I_n$
with common constants $C_*,D_*>0$ independent
of $n$. Every corner cut is in the rank
closure of the subgroups of height zero in
$\mathcal B_n$ and is invariant under the
allowed ring. There is an action as in
\eqref{eq:latcubeg} with graphs in
$\mathcal B_n$ of height zero, commuting
with the action of the allowed ring.
\end{enumerate}

\begin{theorem}\label{thm:latcubeinfinite}
The finite-step assumptions imply
the degree and action assumptions of
Theorem~\ref{thm:latabsbridge} and the
infinite family of Theorem~\ref{thm:latabsmove}
on a common system. Consequently the
conclusions of Theorem~\ref{thm:latabsallE}
hold.
\end{theorem}
\begin{proof}
Fix a free ultrafilter $\mathcal U$ on
the positive integers.

\proofstep{Realizing the rank limit}
On the Cartesian product of the groups
use the subgroups $\prod_n X_n$ with
$X_n\in\mathcal B_n$ of fixed arity
satisfying $\lim_{\mathcal U}H_n(X_n)<\infty$.
Use the rank $\lim_{\mathcal U}rX_n$.
This collection is closed under the
operations of Lemma~\ref{lem:latabsstrict}:
products add heights, kernels and images of
integer coordinate matrices do not increase
height (Corollary~\ref{c24:cor-submod}),
intersections and inverse images are
projections of kernels on products, and
sums are images of products. The operations
act coordinatewise and all rank identities
pass to the limit. Lemma~\ref{lem:latabsstrict}
gives a strict realization, in which
subgroups are identified exactly when
$\lim_{\mathcal U}d_0=0$. Let $M$ be the
resulting group.

\proofstep{Volumes}
Fix a tuple $\mathbf A$ of weights, all in
$\mathcal D_n$ for $n\gg0$. Choose
$B\ge0$ with $-B\le A_i\le B$ for every
coordinate. For $X\subseteq Y$, apply
\eqref{eq:latabsmod} first with respective
weights $\mathbf A,-B$, then with
$B,\mathbf A$. Since $v_{\pm B}(U)=
\pm rU\,\partial B$ for a common weight,
these two comparisons give
\[
    |v_{\mathbf A}(X)-v_{\mathbf A}(Y)|
                    \le(\partial B)(rY-rX).
\]
For arbitrary $X,Y$, passing through
$X\cap Y$ gives
$|v_{\mathbf A}(X)-v_{\mathbf A}(Y)|\le(\partial B)d_0(X,Y)$.
Comparing with $0$, the volumes are
uniformly bounded for each arity and
$\mathbf A$; their limits along
$\mathcal U$ do not depend on the
representatives, and are the volumes on $M$.

\proofstep{Heights}
Let $H$ be the infimum of the limiting
heights of representatives. It is attained:
fix one representative
$X_n$ and for each $j\ge1$ another
$X_n^{(j)}$ giving limiting height less than
$H+1/j$. On a member of $\mathcal U$ its
distance to $X_n$ is at most $1/j$ and its
height at most $H+2/j$. Intersect the first
$j$ such members with $\{n:n\ge j\}$. Use
at each $n$ the representative corresponding
to the largest $j$ whose intersection
contains $n$, and $X_n$ if there is no such $j$.
This attains $H$.

Each sublevel $\{H\le B_0\}$ is complete
for the rank metric. Indeed for a Cauchy
sequence in $H\le B_0$ choose a subsequence
$X^{(j)}$ with distances between any two
terms from the $j$th onward less than
$2^{-j}$. Take minimizing representatives.
For the $j$th member of the decreasing
filter sets in the preceding construction,
require instead that the $j$th representative
have height at most $B_0+1/j$ and be within
$2^{-l}$ of the $l$th one for $l<j$.
All these are finitely many requirements
at each $j$ and hold on a filter member.
The same diagonal sequence has limiting
height at most $B_0$ and is a limit of
the subsequence and hence of the original
sequence.

\proofstep{Degree rules}
For the degree inequality take a minimizing
representative of the source and use
\eqref{eq:latabsdexact} there. Replacing
the limiting heights of kernel and image
by their respective infima can only
increase the right side. The other volume
identities pass directly. Product heights
are subadditive by using product lifts.
Projection onto one factor with the kernel
the other gives the reverse bound by the
degree inequality at zero. Here embedding
by zero coordinates preserves height by
the reverse projection. This proves all the
degree rules on our subgroups.

\proofstep{Operator graphs}
Each allowed sequence with fixed admissible
entry growth has a fixed effective bound
$U\in\mathcal D$, supported on
$S_n\cup\{\infty\}$ for $n\gg0$. Its graph
then has height $\le\partial U$ by
\eqref{eq:latabsgraph} and monotonicity of
volume in the weights, so gives a specified
subgroup on $M$; at the finitely many
remaining steps use the zero operator. The
threshold in $n$ may depend on the sequence
and on the bound, but not on the factorial
index $D$, and only finitely many sequences
at a time need a common threshold. The
graph is that of an endomorphism: the
projection to the source is onto and the
intersection with $0\times M$ is zero, by
the corresponding rank equalities. Equations
for sums, compositions and identities pass
by taking the joint graphs as at the end
of Theorem~\ref{thm:latabsbridge}. This
also handles the commuting action of the
permutations of $\{0,1\}^J$ for a fixed
finite $J$, extended to the remaining
coordinates by the identity. Each such
permutation and its
inverse has neutral graph. Thus its action
on the specified subgroups preserves rank
by rank-nullity, and height by intersecting
with the graph and projecting, in both
directions.

For \emph{any} fixed entry bound $U$,
including one with negative components,
\eqref{eq:latabsgraph} passes to the limit,
since the graph height can only decrease.
If a sequence is eventually zero in the
factorial index, take $U=-[\infty]$ and
project the graph to the target with
weight $U$. By \eqref{eq:latabsdexact},
\[
 0\le d_{(0,U)}(G_A)\le-r(AM),
\]
since the kernel has zero target
coordinates and both heights are $\ge0$.
Thus $A=0$: the action factors through
eventual equality. Constant scalar
sequences give $M$ an $E$-vector space
structure, commuting with all these
operators.

For every such operator $T$, including
ones with positive graph height, the image
$TX=\pi_2(G_T\cap(X\times M))$ is specified
and $H(TX)\le H(G_T)+H(X)$ by
Corollary~\ref{c24:cor-submod}. The map
$X\mapsto TX$ is nonexpanding in rank
distance by modularity and rank-nullity.
Thus $TX\subseteq X$ is a closed condition
on each height sublevel. In the final
model take those specified subgroups
that are stable under the scalar action. They include the relevant
graphs and are closed under all the
required operations, since the matrices
are $E$-linear.

\proofstep{The limit of the charges}
At each step take the family
$Q_{n,x}$ of Proposition~\ref{prop:latcube}.
Its cuts are in the rank closure of the
neutral elements of $\mathcal B_n$, since
they are obtained from the corner cuts by
closed sublattice operations. Indeed
neutral elements form a sublattice by
submodularity and nonnegativity of the
height, and sums and intersections are
continuous. These cuts are invariant
under the allowed operators by the same
proposition and its sequel.

For each finitely supported $x$ the jump
points of $Q_{n,x}$ have fourth moments
bounded uniformly in $n$ once
$\operatorname{supp}x\subseteq I_n$. Indeed
\eqref{eq:latcubeuniform} for both signs
bounds both tails of each coordinate jump
point exponentially, by opposition.
Integrating the tail against $4t^3$ on
the positive half-line bounds the fourth
moment of its absolute value by a constant
independent of $n$.
Rescale by the individual coefficients
and use the sum law repeatedly. The $L^4$
triangle inequality on each joint space of
jump points bounds the $L^4$ norm by the
common bound for a singleton norm times
$\sum_i|x_i|$. Here nonnegative rescaling
of a vector rescales its flag, by
\eqref{eq:latcubeflat} and expansion of
the squared distance.

For every $x,t$, replace the cut of
$Q_{n,x}$ by a neutral member of
$\mathcal B_n$ within $1/n$ in rank
distance, and any neutral member before
the required indices occur. Its class
$B_x(t)$ on $M$ is independent of these
choices. The family is decreasing in $t$
because a pair of approximating cuts
violates inclusion by at most $2/n$ in
directed excess. Each class is invariant
under the matrix operators by contraction
of images in rank distance. In more detail,
the image of the representative under the
operator graph gives the representative
of the image in the limit, by intersection
and projection. Its excess over the same
cut is at most $2/n$ on the steps in
question, by invariance of the original
cut. Thus $B_x(t)$ lies in the scalar-stable
collection. The gate and index permutation
identities pass in exactly this way as
equalities, by the two directions of the
rank comparison.

Put $Q_x(t)=\lim_{s\uparrow t} B_x(s)$,
which exists in the neutral sublevel by
completeness and monotonicity. Invariance
under every allowed operator and the
gate identities persist by
continuity. The end ranks are one and zero
by the uniform tail bounds. At any
continuity point of the marginal rank
function the cut is $B_x(t)$ itself, since
its rank lies between the two one-sided
limits. Hence the joint quadrant ranks
are the ultralimits of the original ranks
at every pair of marginal continuity
points.

\proofstep{Moments}
To verify passage of moments, approximate
a continuous function of the two jump
points
with compact support by rectangles of
arbitrarily small mesh, choosing boundaries
outside both countable sets of marginal
atoms. The rectangle probabilities are
alternating differences of the quadrant
ranks, so integrals converge along the
ultrafilter by uniform approximation.
The fourth moment bounds pass by continuous
compact truncations, first on each marginal,
then by monotone convergence. For the
mixed second moment, the contribution from
$|u|>L$ is bounded by
$(\mathbb E u^4)^{1/2}(\mathbb E v^2)^{1/2}/L$
by Cauchy--Schwarz, uniformly at the finite
steps and in the limit. The same estimate
with the coordinates reversed treats
$|v|>L$. Continuous truncation therefore
gives the desired convergence of pairings.
In particular
\[
             \langle Q_x,Q_y\rangle=4D_*\,x\cdot y
\]
for every fixed pair of finite supports.
All the chosen indices belong to the same
countably infinite set and the gates
act on the same model. Translated cuts
are neutral and invariant under the matrix
action since the gates preserve height and
commute with this action. The hypotheses
of Theorems~\ref{thm:latabsmove}
and~\ref{thm:latabsbridge} have been
verified.
\end{proof}

\subsection{Local lengths on systems of equations}
\label{sec:latcubelocal}

\sectionopening{In this subsection, we state conditions on local lengths
of matrices on products of fixed subgroups which, by
Subsections~\ref{sec:latcubegraph} and~\ref{sec:latcubedet}, give the
whole degree structure at a finite step of
Subsection~\ref{sec:latcubeinfinite}, and we prove the increment
formula of Lemma~\ref{lem:latcubeincrement} and its consequence
Lemma~\ref{c24:lem-equalspan}. For solutions of systems of equations,
independence of presentation is needed only for denominators of full
span.}

\paragraph{Data.}
Let $M$ be an abelian group with specified
subgroups in powers, with strict modular
rank $r$, $rM=1$, and the operations and
rank-nullity of Lemma~\ref{lem:latabsstrict}.
Let a unital ring $R$ act on the left on
$M$ by additive operators with specified
graphs. Then matrices over $R$ have
specified graphs (stacking and adding);
images, inverse images and restricted
kernels are specified (intersection and
projection), and rank-nullity follows by
projecting restricted graphs in the two
directions.

Designate constants $c_j\subseteq M$ among
the specified subgroups, including $M$.
Write $C$ for a product of constants,
each factor carrying the index $j$ of its
constant. Call $Y$ presented if for finite
matrices $p,g$ over $R$
\begin{equation}\label{eq:latcubepres}
                 Y=p(C\cap\ker g),
\end{equation}
where the empty list of equations is allowed.
The collection contains $0$ and the full
powers, and is closed under products
(independent variables), images
(composition) and restriction by equations
(appending the equations on $p$); hence
also under sums, intersections and inverse
images (products, equating coordinates or
their images, projection).

Extend $R$ to
$\Lambda=R[T^{\R}]$, with finite formal
sums and central monomials
$T^aT^b=T^{a+b}$, $T^0=1$. Put $U_b=T^{-b}$.
These shifts act on rows of matrices, not
on $M$. Let $P$ be a finite set. At each
$v\in P\cup\{*\}$ fix a unital subring
$O_v\subset\Lambda$ containing $T^a$
for $a\ge0$ with
$\forall x\in\Lambda\ \exists a\ge0:\ T^ax\in O_v$.
The auxiliary index $*$ is distinct from
all places, archimedean ones included.

For a matrix $m$ over $\Lambda$ with
columns indexed by the factors of $C$,
suppose we have finite lengths
$\ell_{v,C}(m)\ge0$. Write $m\vee n$
for stacking rows, $1$ for the identity
in the indicated coordinates, and
\[
  J_{v,C}(m\mid n)
         =\ell_{v,C}(n\vee m)-\ell_{v,C}(n).
\]
Use these hypotheses.
\begin{enumerate}
\item Left multiplication by a rectangular
matrix over $O_v$ does not increase length,
and
\[
         J_{v,C}(m\mid n\vee k)
                    \le J_{v,C}(m\mid n).
\]
\item For a substitution $a$ from the
coordinates of $C'$ into those of $C$,
suppose that for all $i,j$ either
$a_{ij}=0$, or the factors $i,j$ carry the
same index and $a_{ij}=T^t$ with $t\ge0$.
Then
\[
        J_{v,C'}(ma\mid na)\le J_{v,C}(m\mid n).
\]
\item For $b\ge0$ and $f$ over $R$,
\begin{align*}
 \ell_{v,C}(U_b1)&=b\,rC,&
 \lim_{b\to\infty}b^{-1}\ell_{v,C}(U_b f)&=r(fC),\\
 \ell_{*,C}(U_b f)&=b\,r(fC).
\end{align*}
\item The summed comparison on constants is
\begin{equation}\label{eq:latcubeinitdef}
      \sum_{v\in P}\big(\ell_{*,C}(m)
                           -\ell_{v,C}(m)\big)\le0
              \qquad(m\text{ over }\Lambda).
\end{equation}
\end{enumerate}
The third condition requires exact
linearity at $*$, also for matrices of
deficient rank.

\paragraph{Conditional lengths.}
Fix $v$ and suppress it from the notation.
For row lists $m,n$ write $m\preceq n$ if
every row of $m$ lies in the left
$O_v$-span of the rows of $n$ (integral
combination). If $m$ lies in the
$\Lambda$-span of $n$, then $m\preceq U_bn$
for $b\gg0$, by clearing the finitely many
coefficients. Call $n$ full if its
$\Lambda$-span contains $1$.

A conditional length is a function
$L(m\mid n)\in[0,\infty]$, invariant under
separate permutations of the two lists,
with $L(m\mid n)=0$ for $m\preceq n$,
nonincreasing under adjoining rows to $n$,
and
\begin{equation}\label{eq:latcubecond}
 L(m\vee k\mid n)
         =L(m\mid n)+L(k\mid n\vee m).
\end{equation}
Such $L$ depends only on the two integral
spans. Indeed adjoining a redundant row to
the numerator does not change $L$; for a
row redundant in the denominator, apply
\eqref{eq:latcubecond} with it first in the
numerator and then last. This also gives
monotonicity in the numerator and the chain
rule along nested integral spans.

By the assumptions $J_C$ is a conditional
length; in particular row permutations and
their inverses are allowed integral
multipliers. Also $\ell_C(1)=0$, and
adjoining a list of length zero to a list
does not change the length, its increment
being at most the increment over the empty
list. Define
\[
 S_C(m\mid n)=\lim_{b\to\infty}
                         J_C(U_bm\mid U_bn).
\]
The limit is increasing, by the substitution
$T^{b'-b}1$ for $b'\ge b$. Thus $S_C$ is a
conditional length satisfying the
substitution inequality, and it is
translation invariant:
$S_C(U_am\mid U_an)=S_C(m\mid n)$ for
$a\in\R$.

\begin{lemma}\label{lem:latcubeincrement}
For $f$ over $R$ and $e\ge0$,
\[
 S_C(U_e f\mid f)=e\,r(fC).
\]
For $f=1$, and also for every $f$ at $*$,
we have $S_C(m\mid n)=J_C(m\mid n)$
whenever $f\preceq n$ and both $m,n$
are in the $\Lambda$-span of $f$.
In particular $S_C(m\mid1)=\ell_C(m)$.
\end{lemma}
\begin{proof}
\proofstep{The increment formula}
Let $e>0$; the case $e=0$ is immediate.
The increments at $b=je$ increase in $j$
and have arithmetic means
\[
 \frac{\ell_C(U_{Ne}f)-\ell_C(f)}{N}
           \longrightarrow e\,r(fC).
\]
Hence their limit is $e\,r(fC)$: a larger
term would force larger eventual averages,
and the supremum is at least the limit of
the averages.

\proofstep{Equality with $J_C$}
Choose $e$
so large that $m,n\preceq U_e f$.
The inequality $S_C\ge J_C$ becomes
equality for $U_e f\mid f$ by the
exact linearity assumption. Split both
sides along the chain of integral spans
\[
         f\preceq n\preceq n\vee m\preceq U_e f.
\]
Termwise domination $S_C\ge J_C$ and
equality of the sums give equality of the
middle terms. For $f=n=1$ use also
$\ell_C(1)=0$.
\end{proof}

\begin{lemma}\label{c24:lem-equalspan}
Let $L$ be a translation invariant
conditional length, $\lambda\in[0,\infty)$,
and $f,k$ row lists with the same
$\Lambda$-span. If $L(U_ef\mid f)=e\lambda$
for all $e\ge0$, then $L(U_ek\mid k)=e\lambda$
for all $e\ge0$.
\end{lemma}
\begin{proof}
By translation invariance we may shift $k$
so that $f\preceq k\preceq U_hf$ for some
$h\ge0$. Split the increment from $f$ to
$U_ek$ at $k$ and at $U_ef$:
\[
 L(k\mid f)+L(U_ek\mid k)=L(U_ef\mid f)+L(U_ek\mid U_ef).
\]
The terms $L(k\mid f)$ and
$L(U_ek\mid U_ef)$ are equal (translation
invariance) and $\le h\lambda$; cancelling
them gives the assertion.
\end{proof}

\subsection{Independence of presentation and a graph limit}
\label{sec:latcubegraph}

\sectionopening{In this subsection, we attach to each presented subgroup
$Y$ a conditional length $L_Y$ independent of the presentation
(Lemma~\ref{lem:latcubecutrank}), prove its functoriality and additivity
(Lemma~\ref{c24:lem-functorial}), its behaviour on graphs
(Lemma~\ref{lem:latcubegraph}), and the exact formula at $*$
(Lemma~\ref{c24:lem-star}). These are the ingredients of
Subsection~\ref{sec:latcubedet}; they rest on
Lemmas~\ref{lem:latcubeincrement} and~\ref{c24:lem-equalspan}.}

For a presentation $\phi=(C,p,g)$ as in
\eqref{eq:latcubepres} define
\begin{equation}\label{eq:latcubeimplicit}
   F_\phi(m\mid n)
      =\lim_{b\to\infty} S_C(mp\mid np\vee U_b g).
\end{equation}
The limit is decreasing, so $F_\phi$ is a
conditional length; it is translation
invariant (change $b$ by a constant). All
operations in \eqref{eq:latcubeimplicit}
are row operations over $\Lambda$.

\begin{lemma}\label{lem:latcubecutrank}
For $f$ over $R$ and $e\ge0$ we have
\[
            F_\phi(U_e f\mid f)=e\,r(fY).
\]
For full $n$, $F_\phi(m\mid n)$ is finite
and depends only on $Y,m,n$. Write it
as $L_Y(m\mid n)$. In particular
$L_Y(U_e n\mid n)=e\,rY$ when $n$ is full.
\end{lemma}
\begin{proof}
\proofstep{The increment formula}
Write $q=fp$. By
Lemma~\ref{lem:latcubeincrement} and
Lemma~\ref{c24:lem-equalspan}, the conditional
length of enlarging $q\vee U_b g$ by a
shift $U_e$ is $e\,r((q\vee g)C)$,
independent of $b$. Splitting first at
the enlarged $q$ gives
\begin{align*}
 e\,r((q\vee g)C)
    ={}&S_C(U_e q\mid q\vee U_b g)\\
       &+S_C(U_e g\mid g\vee T^b(q\vee U_e q)).
\end{align*}
As $b\to\infty$ the second term tends to
$S_C(U_e g\mid g)=e\,r(gC)$. Indeed the
extra rows in the denominator give $\le$.
For $\ge$, compute the increment $J_C$ at a
fixed simultaneous shift $U_a$: for $b\gg0$
the extra rows lie in the integral span of
$1$, so have length zero and can be
deleted; then take the supremum over $a$.
The projection of
$(q\vee g)C$ onto $gC$ has kernel
$fY\times0$, whence the identity.

\proofstep{Independence of the presentation}
Lemma~\ref{c24:lem-equalspan} for $F_\phi$
with $f=1$ gives $F_\phi(U_e n\mid n)=e\,rY$
for full $n$. Take $e$ with $m\preceq U_en$.
Then
\begin{equation}\label{eq:latcubefinite}
 e\,rY=F_\phi(m\mid n)
          +F_\phi(U_e n\mid n\vee m).
\end{equation}
For two presentations $(C,p,g)$,
$(C',p',g')$ of $Y$, take independent
variables, impose both lists of equations
and add the two images: this presents
$Y+Y=Y$. Both original conditional lengths
are bounded above by the new one: insert
zeros into the other variables in
\eqref{eq:latcubeimplicit} using the
substitution inequality, and discard the
resulting zero equations. Applying this to
both summands in \eqref{eq:latcubefinite},
each is unchanged, proving independence.
The same argument gives $F_\psi\le L_Y$,
for full denominators, for every
presentation $\psi$ of a subgroup of $Y$,
since adding its image to $Y$ gives $Y$.
\end{proof}

\begin{lemma}\label{c24:lem-functorial}
Let $\phi$ present $Y$, and let $f$ be a
matrix over $R$ with $fY\subseteq Z$. Then
\begin{equation}\label{eq:latcubefun}
       F_\phi(mf\mid nf)\le L_Z(m\mid n)
             \qquad(n\text{ full}),
\end{equation}
where $nf$ need not be full. For full
$n,k$, with $\oplus$ denoting row lists in
disjoint coordinates,
\begin{equation}\label{eq:latcubeprod}
 L_{Y\times Z}(m\oplus h\mid n\oplus k)
      = L_Y(m\mid n)+L_Z(h\mid k).
\end{equation}
Moreover $L_Y$ is invariant under
permutation of coordinates.
\end{lemma}
\begin{proof}
For \eqref{eq:latcubefun}, apply the last
assertion of Lemma~\ref{lem:latcubecutrank}
to the composite of $\phi$ with $f$. For
\eqref{eq:latcubeprod}, split the left side
into its two increments. Each is $\le$ the
corresponding term on the right, by
\eqref{eq:latcubefun} for the projection to
that block and enlargement of the
denominator. The reverse inequalities follow
by inserting that block with zero in the
other, the extra rows from the other block
then vanishing. Applying a permutation and
its inverse gives the invariance.
\end{proof}

\begin{lemma}\label{lem:latcubegraph}
Let $K=Y\cap\ker f$ and $I=fY$ for a
matrix $f$ over $R$. Write
\[
      G_B=\binom{1}{U_B f}.
\]
For every $m$ on the combined coordinates
and every full $n$ we have
\begin{equation}\label{eq:latcubegrlim}
     \lim_{B\to\infty}L_Y(mG_B\mid nG_B)
                      =L_{K\times I}(m\mid n).
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Kernels}
For every full denominator $k$,
\begin{equation}\label{eq:latcubeker}
 L_K(h\mid k)=\inf_{b\ge0} L_Y(h\mid k\vee U_b f).
\end{equation}
Compute the left side by
\eqref{eq:latcubeimplicit} with $fp$
appended to $g$; the right side uses two
independent shifts $\ge0$ on $g$ and $fp$.
Both are decreasing in their parameters and
the diagonal is cofinal, whence equality.

\proofstep{Upper bound}
By translation invariance we may shift
$m,n$ simultaneously by $U_a$ with $a$
large enough that $1\preceq U_a n$.
Renaming the shifted lists, assume
$1\preceq n$. Then for $B\ge0$
\begin{equation}\label{eq:latcubegrub}
 L_Y(mG_B\mid nG_B)\le L_{Y\times I}(m\mid n),
\end{equation}
the denominator on the left spanning the
rows of $1$ integrally. Indeed, present
$Y\times I$ by two independent copies of
the presentation of $Y$, with $p$ on the
first copy and $fp$ on the second. In the
saturated length for this presentation,
substitute a single variable $x$ by the
column $(T^Bx,x)$, a formal operation on
rows and an allowed substitution. The
equations become $T^Bg,g$ with the same
shift, the first list being redundant, and
the image rows become $T^BG_Bp$. Taking
the limit in the equations gives
\eqref{eq:latcubegrub} by translation
invariance.

For $0\le b\le B$ adjoin $U_b(f,0)$
to $n$ in \eqref{eq:latcubegrub}.
Its pullback is redundant, since
$nG_B$ integrally spans $U_B f$.
Pass to the upper limit in $B$ and take
the infimum in $b$. By
\eqref{eq:latcubeker} applied on
$Y\times I$ this proves the upper bound
in \eqref{eq:latcubegrlim}.

\proofstep{Lower bound}
Choose $e\ge0$ with $m\preceq U_e n$.
Apply the same upper bound to the
complementary increment
$U_e n\mid n\vee m$. Both before and after
passage to the limit the totals are
$e\,rY=e(rK+rI)$ by
\eqref{eq:latcubefinite}. Thus the upper
bound for the complementary term gives
the required lower bound.
\end{proof}

\begin{lemma}\label{c24:lem-star}
With $I=fY$ as in Lemma~\ref{lem:latcubegraph},
for $B\ge0$,
\begin{equation}\label{eq:latcubestar}
                  L_{*,Y}(U_B f\mid1)=B\,rI .
\end{equation}
\end{lemma}
\begin{proof}
Consider at $*$ the expressions
\[
  S_C(U_Bfp\mid p\vee U_b g),\qquad
  S_C(U_Bfp\mid fp\vee U_b g)
                                \qquad(b\ge0).
\]
By Lemma~\ref{lem:latcubeincrement} with
the respective unshifted stacks
$p\vee g,fp\vee g$, both are ordinary
increments $J_C$. The unshifted $p,fp$
have zero length at $*$ and can be
dropped, so the expressions coincide.
Let $b\to\infty$ and apply
Lemma~\ref{lem:latcubecutrank} with the
second denominator.
\end{proof}

\subsection{A determinant inequality and an additive height}
\label{sec:latcubedet}

\sectionopening{In this subsection, we define local volumes $\delta_v$
(Lemma~\ref{c24:lem-delta}), prove the determinant inequality of
Lemma~\ref{lem:latcubedet} from Lemmas~\ref{lem:latcubegraph}
and~\ref{c24:lem-functorial}, and construct an additive height by
averaging (Theorem~\ref{thm:latcubeheight}). In the arithmetic case this
gives the finite-step assumptions of Subsection~\ref{sec:latcubeinfinite}
(Corollary~\ref{cor:latcubeorders}).}

For an array $a$ of real numbers put
$D_a=\operatorname{diag}(T^{a_i})$.
Write, for $v\in P$,
\[
 \delta_v(a,Y)=L_{v,Y}(1\mid D_a)-L_{v,Y}(D_a\mid1),
 \qquad V_{\mathbf a}(Y)=\sum_{v\in P}\delta_v(a_v,Y),
\]
where $\mathbf a=(a_v)_{v\in P}$.

\begin{lemma}\label{c24:lem-delta}
The functions $\delta_v$ and
$V_{\mathbf a}$ are additive on products.
For $a\le h$,
\begin{equation}\label{eq:latcubedelta}
 \delta_v(h,Y)-\delta_v(a,Y)=L_{v,Y}(D_a\mid D_h).
\end{equation}
Hence $\delta_v(\cdot,Y)$ is nondecreasing,
$\delta_v(a+e,Y)=\delta_v(a,Y)+e\,rY$ for
$e\in\R$,
$|\delta_v(a,Y)-\delta_v(h,Y)|\le rY\,\|a-h\|_\infty$,
and $\delta_v(\cdot,Y)=0$ if $rY=0$.
\end{lemma}
\begin{proof}
Additivity follows from
\eqref{eq:latcubeprod}. For $a\le h$ we
have $D_h\preceq D_a$; expand
$L_{v,Y}(1\vee D_a\mid D_h)$ in both
orders, splitting the increment from $1$
to $1\vee D_a$ at $1\vee D_h$. This gives
\eqref{eq:latcubedelta}, hence monotonicity.
The shift formula follows from the full
denominator identity of
Lemma~\ref{lem:latcubecutrank}, exchanging
the two arrays for $e<0$. The last two
assertions follow from monotonicity and the
shift formula.
\end{proof}

\begin{lemma}\label{lem:latcubedet}
With $K,I$ as in Lemma~\ref{lem:latcubegraph},
suppose $T^{h_j-a_i}f_{ji}\in O_v$
for every pair of indices. Then
\begin{equation}\label{eq:latcubedet}
 \limsup_{B\to\infty}
   \big(L_{v,Y}(U_B f\mid1)-B\,rI\big)
    \le\delta_v(a,K)+\delta_v(h,I)-\delta_v(a,Y).
\end{equation}
\end{lemma}
\begin{proof}
Subtracting a common constant from both
arrays, we may assume $a,h\le0$; the right
side is unchanged, by
Lemma~\ref{c24:lem-delta} and rank-nullity.
Omit $v$. Put
$u=D_h f$, so $f\preceq u\preceq D_a$,
the second relation by the hypothesis.
The increment for the list
$U_B f\vee(D_a\oplus D_h)G_B$ over $1$
can be expanded in two ways. For $B\ge0$,
first adjoining $D_a$ gives
\begin{align*}
  L_Y(D_a\mid1)+L_Y(U_B u\mid1\vee D_a)
    &\le -\delta_v(a,Y)+F_\phi(U_B u\mid u)\\
    &=   -\delta_v(a,Y)+B\,rI ,
\end{align*}
since $U_Bf$ is redundant, $1\preceq D_a$,
and $u$ has the same $\Lambda$-span as $f$;
the equality uses
Lemmas~\ref{lem:latcubecutrank}
and~\ref{c24:lem-equalspan} and translation
invariance, with a presentation $\phi$ of
$Y$ since $u$ need not be full. First
adjoining $U_B f$ gives
\[
  L_Y(U_B f\mid1)+L_Y((D_a\oplus D_h)G_B\mid G_B).
\]
The second term tends to
$-\delta_v(a,K)-\delta_v(h,I)$ by
Lemma~\ref{lem:latcubegraph} and
\eqref{eq:latcubeprod}. Comparing the two
expansions gives \eqref{eq:latcubedet}.
\end{proof}

\begin{theorem}\label{thm:latcubeheight}
Under the assumptions of
Section~\ref{sec:latcubelocal} there is a
nonnegative finite height $H$ on all
presented subgroups, additive on products,
invariant under coordinate permutations
and zero on the constants. For
$d_{\mathbf a}=V_{\mathbf a}-H$ we have
\begin{equation}\label{eq:latcubeweighted}
       d_{\mathbf a}(Y)\le d_{\mathbf a}(K)
                              +d_{\mathbf h}(I)
\end{equation}
whenever $T^{h_{v,j}-a_{v,i}}f_{ji}\in O_v$
for every $v\in P,i,j$.
\end{theorem}
\begin{proof}
\proofstep{The function $b_0$}
Write $+$ for the coordinate product up to
permutation; the presented subgroups form a
commutative monoid with identity the empty
product. Put
\[
 b_0(Y)=
    \sup_m\sum_{v\in P}\big(
             L_{*,Y}(m\mid1)-L_{v,Y}(m\mid1)\big),
\]
possibly $+\infty$. It is
well-defined on the monoid by permutation
invariance (Lemma~\ref{c24:lem-functorial}),
$b_0\ge0$ by $m=1$, and
$b_0(Y+Z)\ge b_0(Y)$ by
\eqref{eq:latcubeprod}. For a product of
constants $C$ with its identity
presentation, $b_0(C)=0$ by
Lemma~\ref{lem:latcubeincrement} and
\eqref{eq:latcubeinitdef}.

\proofstep{Comparison}
Set $w=V_{\mathbf a}(K)+V_{\mathbf h}(I)
                  -V_{\mathbf a}(Y)$.
We claim
\begin{equation}\label{eq:latcubecompare}
       b_0(K+I+Z)\le b_0(Y+Z)+w
                   \qquad\text{for all }Z .
\end{equation}
First let $Z=0$. For fixed $m$ on the
combined coordinates, evaluate the supremum
defining $b_0(Y)$ at $U_B f\vee mG_B$. Its
increment at each $v\in P\cup\{*\}$
splits as
\[
        L_{v,Y}(U_B f\mid1)
                      +L_{v,Y}(mG_B\mid G_B).
\]
At $*$ the first term is $B\,rI$ by
\eqref{eq:latcubestar}, so by
\eqref{eq:latcubedet}
\[
 \liminf_{B\to\infty}\sum_{v\in P}
 \big(L_{*,Y}(U_Bf\mid1)-L_{v,Y}(U_Bf\mid1)\big)\ge-w .
\]
The second terms converge to the
increments on $K+I$ by
\eqref{eq:latcubegrlim}, and $P$ is finite.
Taking the supremum over $m$ proves the
claim for $Z=0$. In general replace $Y$ by
$Y+Z$ and $f$ by $(f,0)$, with zero source
weights on $Z$: the kernel becomes $K+Z$
and $w$ is unchanged.

\proofstep{The function $b$}
Put $b(X)=\sup_C b_0(X+C)$ over products of
constants $C$. Then $b(0)=0$ and
$b(X+C)=b(X)$ by monotonicity and closure
of the products. Both monotonicity and
\eqref{eq:latcubecompare} continue to hold
with $b$ in place of $b_0$. For each
$Y=p(C\cap\ker g)$ we have a uniform
finite bound
\begin{equation}\label{eq:latcubeincr}
              b(Y+Z)\le b(Z)+A_Y .
\end{equation}
In fact apply \eqref{eq:latcubecompare}
first to $g$ on $C$, discarding the
image factor by monotonicity. Then apply
it to $p$ on $C\cap\ker g$, discarding
the kernel factor. Each time one can use
zero source weights and a common large
positive target weight by clearing the
finitely many entries at the finitely
many indices. Let $A_Y\ge0$ be at least
the sum of the two resulting values of $w$.
In particular $b(Y)\le A_Y<\infty$
($Z=0$).

\proofstep{Averaging}
For a
finite set $F$ of monoid elements and
an integer $N\ge1$, let
\[
    H_{F,N}(Y)=\frac1{N^{|F|}}
        \sum_{0\le j_x<N\ (x\in F)}
          \big(b(Y+Z_j)-b(Z_j)\big),
     \qquad Z_j=\sum_{x\in F}j_x x ,
\]
counted with repetitions. Every summand
lies in $[0,A_Y]$. Take a simultaneous
ultralimit
as $F$ increases by inclusion and
$N\to\infty$. Such an ultrafilter exists
because the tails have the finite
intersection property and every coordinate
lies in a compact interval. For $x\in F$,
replacing $Z_j$ by $Z_j+x$ changes the
average by at most $A_Y/N$ (telescoping in
the coordinate $j_x$). Hence
$H(Y+x)-H(x)=H(Y)$, $H\ge0$, and $H=0$ on
constants. By
\eqref{eq:latcubecompare} each average
at $K+I$ is bounded above by the average
at $Y$ plus $w$. Passing to the limit
gives $H(K)+H(I)\le H(Y)+w$, precisely
\eqref{eq:latcubeweighted}.
\end{proof}

\paragraph{Specialization to the arithmetic ring.}
At step $n$ of Subsection~\ref{sec:latcubeinfinite}
let $R$ be the group ring, over the allowed
one-block ring, of the group of permutations
of $\{0,1\}^{I_n}$, so that gates commute
with coefficients. With $d=[E:\Q]$ set
\begin{equation}\label{eq:latcubeweights}
  P=S_n\sqcup\operatorname{Hom}(E,\C),
  \qquad t_{\mathfrak p}A=A_{\mathfrak p},
  \qquad t_\sigma A=A_\infty/d ,
\end{equation}
conjugate embeddings counted separately.
Then $\sum_v t_v A=\partial A$,
$t_v(A\wedge B)=t_vA\wedge t_vB$, and we
set $a_{v,i}=t_v A_i$.

\begin{corollary}\label{cor:latcubeorders}
Suppose the ranked models, actions and
corners of the finite-step assumptions
are given, including completeness,
the corner bounds and equivariance, and
invariance of the cuts under the allowed
ring. Suppose the action of $R$ has
specified graphs, all cuts are designated
constants, and the length data of
Section~\ref{sec:latcubelocal} exist with
\[
  [g]\in O_v,\qquad T^{t_vU}A\in O_v
             \qquad(v\in P)
\]
for every permutation $g$ and every
allowed $A$ with entry bound
$U\in\mathcal D_n$. Then the finite-step
assumptions hold with $\mathcal B_n$ the
presented subgroups, without any prior
height or volume on them.
\end{corollary}
\begin{proof}
\proofstep{Degree rules}
Take $v_{\mathbf A}=V_{\mathbf a}$ and the
height of Theorem~\ref{thm:latcubeheight}.
The product, common shift and zero rules
follow from Lemma~\ref{c24:lem-delta} and
$H(M)=0$. For zero in every arity,
use the zero map on the top subgroup
at zero weights in \eqref{eq:latcubeweighted}
to get $H(0)=0$. The diagonal is presented
by $p=(1,1)^t$ on $M$ with no equations.
At $v$ the integral span of $D_a p$ is
generated by
$T^{\min(a_1,a_2)}$ and the unweighted
span by $1$. Its local volume is
therefore $\min(a_1,a_2)$ by the shift
rule and $rM=1$. Summation gives
$\partial(A_1\wedge A_2)$ as required.
Every compatible integer coordinate
matrix satisfies the local integrality
condition, giving \eqref{eq:latabsdexact}.

\proofstep{Graphs}
The graph of $A$ is the image of $M$
under $(1,A)^t$. Apply the theorem to
this column with source weight zero
and target weights $(0,U)$. Its kernel
is zero and its integrality is exactly
what is assumed, so the graph satisfies
\eqref{eq:latabsgraph}. For the
permutations one can use zero weights
throughout, giving height zero for
their graphs. All corner cuts already
have height zero as constants. The
required closure under operations was
proved after \eqref{eq:latcubepres}.
\end{proof}

The local lengths remain a substantial
hypothesis: \eqref{eq:latcubeinitdef} is
imposed for \emph{all} matrices $m$ over
$\Lambda$, whereas exact homogeneity at
$*$ is required only on the common shifts
$U_bf$ of matrices $f$ over $R$.

\section{Volumes of matrices and the hypotheses at finite steps}\label{sec:latmatvol}

\sectionopening{In this section, we reduce the length and corner conditions of
Section~\ref{sec:latcube} to numerical inequalities on finite matrices.
Proposition~\ref{prop:latvolformula} gives a monotone function $\nu$ on
lattices of solutions, additive on products, Propositions~\ref{prop:latvolcentre}
and~\ref{prop:latvolcorners} treat a common centre and the joint law of the
corner cuts, and Theorem~\ref{thm:latvoltransfer} shows that the volume
hypotheses imply the finite-step hypotheses of
Theorem~\ref{thm:latcubeinfinite}.}

\subsection{Volumes of matrices and lattices of solutions}
\label{sec:latvoldata}

\sectionopening{In this subsection, we introduce the rings
$\mathcal B\subseteq\mathcal L$, the subrings $O^l,O^r$ and the volume
hypotheses, and we attach to them the volume $\nu$ of lattices of
solutions (Lemma~\ref{lem:latvoluniversal},
Proposition~\ref{prop:latvolformula},
Corollary~\ref{c25:cor-modular}), used in
Subsections~\ref{sec:latvolcentre}--\ref{sec:latvolordinary}. All the
lattice constructions work for noncommutative coefficient rings.}

\paragraph{Two blocks of coordinates.}
Fix a step, write $I=I_n$ and let $A$
denote its allowed one-block ring. Let
$G$ be the permutation group of $\{0,1\}^I$.
Inside the permutation group of
$\{0,1\}^I\times\{0,1\}^I$ let $\Gamma$ be generated by the
separate actions $G\times G$ and the
exchanges $S_Z$ of \eqref{eq:latcubeg}.
Use the rings
\[
   \mathcal L=A[\Gamma][T^{\R}],\qquad
   \mathcal B=A[G\times G][T^{\R}]
                             \subseteq\mathcal L .
\]
The group elements commute with the
coefficients. Call an entry \emph{short}
if it belongs to the subring generated
by the $T^t[\gamma]$ with $\gamma\in\Gamma$,
$t\in\R$. Call a matrix $m$ over
$\mathcal L$ \emph{full over $\mathcal B$}
if $ma=1$ for some matrix $a$ over
$\mathcal B$; the entries of $m$ need
not lie in $\mathcal B$. In this
subsection and in the volume
construction below we call such $m$
\emph{full}.

Take $P$ as in \eqref{eq:latcubeweights}.
For $a\in A$ let
\[
  w_v(a)=\limsup_{D\to\infty}
         D^{-1}\log\max_{ij}|(a_D)_{ij}|_v,
\]
where $D$ is the factorial index and
$|x|_\sigma=|\sigma(x)|$. Thus
$w_v(a)\in[-\infty,\infty)$. Put $w_*(a)=0$.
For $v\in P,\epsilon>0$, and also for
$(*,1)$, form two unital subrings $O^l,O^r$
by taking as generators respectively
\[
  T^t a[\gamma],\quad t\ge\epsilon w_v(a),
 \qquad
 \begin{cases}
       \gamma\in\Gamma &\text{for }O^l,\\
       \gamma\in G\times G &\text{for }O^r .
 \end{cases}
\]
The index $(v,\epsilon)$ of the subrings
will be implicit. For every finite
$S\subset\mathcal L$ we have
$T^bS\subseteq O^l$ for all sufficiently
large $b$; similarly for $\mathcal B$
and $O^r$.

\paragraph{Volume hypotheses.}
Assume a real number $V(m)$ for every
full matrix and each index $(v,\epsilon)$.
Write $V_0$ for the function at $(*,1)$
and $V_{v,\epsilon}$ for the others.
At each index require the following.
\begin{enumerate}
\item $V((1))=0$. Left multiplication by
a square matrix over $O^l$ and right
multiplication by a rectangular matrix
over $O^r$ do not increase $V$, whenever
both matrices being compared are full.
\item For full $a,b$,
\[
 V(a\oplus b)=V(a)+V(b),\qquad
 V\begin{pmatrix}a&x\\0&b\end{pmatrix}
                         \ge V(a)+V(b)
\]
when the displayed triangular matrix
is full.
\item For all $t_i\in\R$,
$V((T^{t_i}m_{ij})_{ij})=V(m)-\sum_i t_i$.
Fullness is preserved by such shifts,
since the right inverse can be scaled
columnwise.
\end{enumerate}
For fixed full $m$ require
\begin{equation}\label{eq:latvolmean}
   |P|V_0(m)\le\sum_{v\in P} V_{v,\epsilon}(m),
   \qquad
   V_{v,\epsilon}(m)\longrightarrow V_0(m)
                      \quad(\epsilon\downarrow0),
\end{equation}
with $V_{v,\epsilon}(m)=V_0(m)$ for
short $m$. Finally put
\begin{equation}\label{eq:latvolprofile}
 g_Z(a)=V_0\big((1,\ T^a[S_Z])\big).
\end{equation}
For $Z\subseteq I$, $i\in I$, require
\begin{equation}\label{eq:latvolarea}
  \int_0^\infty g_Z(a)\,da=D_*|Z|,
   \qquad  g_{\{i\}}(a)\le C_* e^{-a}
                        \quad(a\ge0)
\end{equation}
with constants $C_*,D_*>0$ independent
of the step. At a single index only
rules (1)--(3) are used.

\paragraph{A module testing all inclusions.}
Let $\mathcal W$ be the product of the
left modules
$\mathcal L^k/N$, for all finite $k$
and all left submodules $N$ of the free
module. In it take the additive subgroup
$U$ given by the product of the images
of $(O^r)^k$. For matrices $p,s$ over
$\mathcal L$ with the same number $k$ of
columns put
\[
  X(p,s)=\{p x:x\in U^k,\ sx=0\}.
\]
Call a subgroup of $\mathcal W^j$ thick
if it contains $T^h U^j$ for some $h\ge0$.
The term lattice will mean a subgroup
$X(p,s)$ with $\binom p s$ full.
Throughout, matrices act on columns.
They give additive operations even when
their entries do not commute.

\begin{lemma}\label{lem:latvoluniversal}
A matrix $m$ is full if and only if
$mU^k$ is thick. Equivalently, for a
row splitting $m=\binom p s$ both
$X(p,s)$ and $X(s,p)$ must be thick.
For $p,p'$ with the same number of rows
the inclusion
$X(p,s)\subseteq X(p',s')$ holds if
and only if
\begin{equation}\label{eq:latvolincl}
    \binom p0=\binom{p'}{s'}a+b s
\end{equation}
for a matrix $a$ over $O^r$ and $b$
over $\mathcal L$.
\end{lemma}
\begin{proof}
\proofstep{Fullness}
A right inverse over $\mathcal B$ becomes
integral over $O^r$ after multiplication
by $T^h$, $h\gg0$; hence $mU^k$ is thick.
Conversely, in the factor
$\mathcal L/0$ of $\mathcal W$ lift the
$T^h$-multiples of the standard basis
vectors of the target, with zero entries
in every other factor. Taking components in that
factor gives $a$ over $O^r$ with
$ma=T^h1$, and $T^{-h}a$ is a right
inverse. For the two-block assertion
lift separately into the two blocks of
rows, with the other block zero, and
add the lifts.

\proofstep{Inclusions}
For \eqref{eq:latvolincl} use the factor
$\mathcal L^k/N$ with $N$ the left span
of the rows of $s$. Let the components
of $x$ in this factor be the classes of
the standard basis vectors, and put
zero in every other factor. Then
$x\in U^k$ and $sx=0$. By the asserted
inclusion there is $y$ in the
corresponding power of $U$ with
$p'y=px$, $s'y=0$. Represent its entries
in this factor by rows over $O^r$,
forming $a$. The difference in
\eqref{eq:latvolincl} belongs row by row
to $N$, giving $b$. Conversely, given
\eqref{eq:latvolincl}, $y=ax$ satisfies
$p'y=px$, $s'y=0$ for each $x$ with
$sx=0$.
\end{proof}

\begin{proposition}\label{prop:latvolformula}
At the given index the formula
\begin{equation}\label{eq:latvolsol}
          \nu(X(p,s))=V\binom ps - V(s)
\end{equation}
defines a monotone function on lattices,
additive on products. It gives $\nu(U)=0$
and in arity $j$ gives
$\nu(T^aX)=\nu(X)-ja$ for all real $a$.
For lattices $X,Y$ and any compatible
size of matrix $f$ over $\mathcal L$,
$fX+Y$ is a lattice. If
$X\cap f^{-1}Y$ is thick, it too is a
lattice, and
\begin{equation}\label{eq:latvolexact}
  \nu(fX+Y)+\nu(X\cap f^{-1}Y)=\nu(X)+\nu(Y).
\end{equation}
This thickness is automatic if $f$ has
entries in $\mathcal B$.
\end{proposition}
\begin{proof}
\proofstep{Operations preserving $V$}
A subset of the rows of a full matrix
is full, by restricting the columns of
the right inverse. Row and column
permutations and invertible integral
shears on the appropriate side preserve
$V$ whenever both endpoints are full,
by using their inverses. Even an integral
row shear need not preserve fullness.
For instance a two by two upper unitriangular
matrix with upper entry $\sigma\notin
\mathcal B$, $\sigma\in O^l$, has unique
inverse with upper entry $-\sigma$.
For rows
one can replace a block $m$ by $m+b n$
using a disjoint row block $n$, with
arbitrary $b$ over $\mathcal L$, provided
both endpoints are full. In fact multiply
the target rows by $T^h$ on both sides
so that the shear coefficient $T^h b$
belongs to $O^l$, then cancel the equal
volume corrections.

\proofstep{Monotonicity and independence of the presentation}
Suppose $X(p,s)\subseteq X(p',s')$, both
given by full stacks. Consider
\[
                    L=
     \begin{pmatrix}
         p'&p\\ s'&0\\0&s
     \end{pmatrix}.
\]
This is full. To lift the first two
blocks of the identity use the right
inverse of $\binom{p'}{s'}$ in the first
column block. For the last use the right
inverse of $\binom ps$ on the last
block of rows, with the component in
the rows of $p$ set to zero. By \eqref{eq:latvolincl}, $L$ is
obtained from $\binom{p'}{s'}\oplus s$
by the column shear with coefficient
$a$ and then the row shear with
coefficient $b$. The intermediate matrix
is full since the column operation has
inverse over $\mathcal B$. Consequently
\[
   V\binom{p'}{s'}+V(s)=V(L)
              \ \ge\ V\binom ps+V(s')
\]
by arranging rows and columns in the
opposite triangular order. This proves
both monotonicity and independence of
presentation. Products and shifts follow
from the block and row rules. The
zero-row matrices all have the same
volume by the two right zero maps and
this common value is zero by additivity,
so $\nu(U)=0$.

\proofstep{Sums and pullbacks}
Write $X=X(p,s)$, $Y=X(p',s')$. Put
\[
    L_f=\begin{pmatrix}fp&p'\\s&0\\0&s'\end{pmatrix},
    \qquad R_f=\begin{pmatrix}p&0\\
                              fp&p'\\s&0\\0&s'\end{pmatrix}.
\]
We have $fX+Y=X((fp,p'),s\oplus s')$
with stack $L_f$, which is full. Indeed,
to prescribe the three blocks of values
use the right inverses of the two
original stacks with the $p$-component
zero, prescribing the first block by $p'$.
The pullback is $X((p,0),L_f)$, since
the second argument can supply $-fpx$
via $p'$. If this subgroup is
thick then $R_f$ is full. Indeed
$X(L_f,(p,0))$ is thick by the same
solution of the three block equations
with $p$-component zero, clearing all denominators
of the right inverses in $\mathcal B$.
Now apply Lemma~\ref{lem:latvoluniversal}.
For $f$ over $\mathcal B$, $T^hU^k\subseteq X$
and $fT^hU^k\subseteq Y$ for $h\gg0$,
proving the stated automatic thickness.

\proofstep{The exact formula}
Subtracting the first block of $R_f$ with
coefficient $f$ from the second produces
the original two stacks after permutation.
Both matrices are full. Therefore
$V(R_f)=V\binom ps+V\binom{p'}{s'}$.
The two terms on the left of
\eqref{eq:latvolexact} are respectively
$V(L_f)-V(s)-V(s')$ and $V(R_f)-V(L_f)$,
as required.
\end{proof}

\begin{corollary}\label{c25:cor-modular}
Lattices of equal arity are closed under
sums and intersections, and
\[
  \nu(X+Y)+\nu(X\cap Y)=\nu(X)+\nu(Y).
\]
If $u$ is a square matrix with entries
in $O^l$ and inverse over $O^l$, and $uX$
is thick, then $\nu(uX)=\nu(X)$.
\end{corollary}
\begin{proof}
The first assertion is the case
$f=1\in\mathcal B$ of
Proposition~\ref{prop:latvolformula}. For
the second, $uX=X(up,s)$ has full stack
by the two thickness conditions, since
$X(s,up)=X(s,p)$. Apply the two left
multiplications by $u$ and $u^{-1}$ to
the stack.
\end{proof}

A square action by a permutation $\gamma\in\Gamma$
is an example, subject to this thickness
restriction. In general $[\gamma]U$ alone
need not be thick. If
$\gamma\notin G\times G$, thickness
would force $T^h[\gamma^{-1}]\in O^r$
by looking in the free rank-one factor,
contrary to group support.

A \emph{short lattice} is given by the
same full short stack at all indices.
We regard it as a family of subgroups
and take inclusions and operations
componentwise. Its volume $\nu$ is the
same at all indices by \eqref{eq:latvolsol}.
Short lattices are closed under sums,
intersections, products and real shifts,
by the explicit stacks above. Also
$T^b X\subseteq X$ for $b\ge0$ on every
lattice, by moving $T^b$ to the argument
$x\in U^k$. For a short lattice and a
coefficient $a\in A$ with
$t\ge\epsilon w_v(a)$ we similarly have
$T^t a X\subseteq X$ at that index, since
the coefficient commutes with the entries
of both short matrices.

\subsection{Exchange functions and a common centre}
\label{sec:latvolcentre}

\sectionopening{In this subsection, we define the excess $E$ and the
distance $d$ on short lattices (Lemma~\ref{c25:lem-pseudometric}), pass to
the completion, and construct the corner points $Q_Z$ and the centre $M_0$
(Proposition~\ref{prop:latvolcentre}), used in
Subsections~\ref{sec:latvollayer}--\ref{sec:latvolordinary}.}

In one coordinate define the excess and
symmetric distance on short lattices by
\[
  E(X,Y)=\nu(X\vee Y)-\nu(Y)
        =\nu(X)-\nu(X\wedge Y),
  \qquad d(X,Y)=E(X,Y)+E(Y,X).
\]
Here $\vee$ denotes sum, $\wedge$
intersection. We use the same
formulas for other lattices of equal
arity at a given index.

\begin{lemma}\label{c25:lem-pseudometric}
For lattices $X,Y,Z,W$ of equal arity,
\begin{gather*}
  E(X,Y)\ge0,\qquad E(X,Z)\le E(X,Y)+E(Y,Z),\\
  E(X\vee W,Y\vee W)\le E(X,Y),\qquad
  E(X\wedge W,Y\wedge W)\le E(X,Y),\\
  \nu(X)-\nu(Y)=E(X,Y)-E(Y,X).
\end{gather*}
In particular $d$ is a pseudometric and
$\vee,\wedge$ are $1$-Lipschitz for $d$
in each argument.
\end{lemma}
\begin{proof}
Positivity follows from monotonicity. Since
$E(X,\cdot)$ is nonincreasing by modularity,
\[
  \nu(X\vee Z)-\nu(Z)
  \le\nu(X\vee Y\vee Z)-\nu(Y\vee Z)+E(Y,Z)
  \le E(X,Y)+E(Y,Z).
\]
The same monotonicity gives the bound for
$\vee W$, and the dual formula
$E(X,Y)=\nu(X)-\nu(X\wedge Y)$ gives the
bound for $\wedge W$. The last identity
follows from the two formulas for $E$.
\end{proof}

Pass to the metric quotient and completion
of the short lattices, extending all these
operations by continuity. The lattice
identities still hold. Order is given by
$X\vee Y=Y$, equivalently $E(X,Y)=0$.
The common shift $T^a$ is an isometry,
and $d(T^aX,T^bX)=|a-b|$ in one
coordinate. In particular the functions
\[
    E_a(X,Y)=E(T^aX,Y)
\]
are decreasing in $a$ and $1$-Lipschitz.
They satisfy
\begin{align}
 E_{a+b}(X,Z)&\le E_a(X,Y)+E_b(Y,Z),\label{eq:latvoltriangle}\\
 E_a(X,Y)-E_{-a}(Y,X)&=\nu(X)-\nu(Y)-a.\label{eq:latvolshiftflip}
\end{align}
The functions are convex. For $h>0$
their increments satisfy
\begin{align}
 E_{t-h}(X,Y)-E_t(X,Y)
    &=\nu(T^t X\wedge Y)-\nu(T^t X\wedge T^hY)\notag\\
    &=E(T^t X\wedge Y,T^hY).               \label{eq:latvolquot}
\end{align}
The first equality uses simultaneous
translation by $T^h$ and the dual
formula for $E$. The last term is
nonincreasing in $t$, proving midpoint
convexity and hence convexity by continuity.

\begin{proposition}\label{prop:latvolcentre}
Under the volume hypotheses there are
points $Q_Z$ and $M_0$ in the completion
with
\begin{align}
 E_a(Q_Z,Q_T)&=g_{Z\triangle T}(a),
                                        \label{eq:latvolcorner}\\
 E_a(Q_{\varnothing},M_0)+E_a(M_0,Q_I)
                 &=E_{2a}(Q_{\varnothing},Q_I)
                                         \label{eq:latvolmid}
\end{align}
for every real $a$. They have simultaneous
short approximations with the following
symmetries. The approximations to $M_0$
are invariant under $[g,g]$ for every
$g\in G$. Those to $Q_Z$ go to the
ones for $Q_T$ under $[g,g]$ whenever
$(g,g)S_Z=S_T(g,g)$.
\end{proposition}
\begin{proof}
\proofstep{The corner points}
Set $\sigma_Z=[S_Z]$ and
\[
           C_Z(b)=\sigma_Z U\vee T^b U
                       \qquad (b\ge0).
\]
These are short lattices since the
second summand ensures fullness. The
symmetry follows from $[g,g]U=U$.
Applying $\sigma_Z$ shows
$\nu(C_Z(b))=g_Z(b)$, since both
images are thick and
$\nu(U\vee T^b\sigma_Z U)=g_Z(b)$.
Hence $g_Z\ge0$ is nonincreasing, and
$g_Z(b)\to0$ as $b\to\infty$ by
\eqref{eq:latvolarea}. The $C_Z(b)$
decrease, so
$d(C_Z(b),C_Z(b'))=g_Z(b)-g_Z(b')$ for
$b\le b'$. They converge to $Q_Z$ with
$\nu(Q_Z)=0$, and $Q_\varnothing=U$.

\proofstep{Proof of \eqref{eq:latvolcorner}}
For fixed $a$ apply $\sigma_T$ to
$T^a C_Z(b)\vee C_T(b)$. The result
contains $U$, so its volume is unchanged.
It is
\[
  U\vee T^a\sigma_{Z\triangle T}U
       \vee T^{a+b}\sigma_T U\vee T^b\sigma_T U .
\]
The first two terms give volume
$g_{Z\triangle T}(a)$. The increase
from adjoining the other terms is at
most $g_T(a+b)+g_T(b)$, by modularity
with the common summand $U$. Taking
$b\to\infty$ proves \eqref{eq:latvolcorner}.

\proofstep{The centre}
Put $A_0=Q_\varnothing$, $B_0=Q_I$.
For increasing finite sets of rationals
$F_j\ni0$ exhausting $\Q$, indexed by
$j\ge1$, take
\[
       M'_j=\bigvee_{t\in F_j}
                (T^t A_0\wedge T^{-t} B_0)
\]
in the completion. These increase and
are bounded above by $A_0\vee B_0$,
since either $t\ge0$ or $-t\ge0$.
Their volumes converge, hence the points
are Cauchy with a limit $M_0$. Choose
$b_j\to\infty$ so that
$\max_Z g_Z(b_j)\le (j|F_j|)^{-2}$.
Replacing the two endpoints in the join
by $C_\varnothing(b_j),C_I(b_j)$ changes
it by at most $2|F_j|\max_Zg_Z(b_j)$ in
distance.
These are the required approximations
$M_j$ since the empty and full exchanges
commute with $[g,g]$.

\proofstep{Proof of \eqref{eq:latvolmid}}
For any three points $A',B',M'$ write
$P'=T^a A'$, $Q'=T^{-a} B'$ and
$J=(P'\wedge M')\vee(Q'\wedge M')$.
Modularity gives the identity
\begin{align}
 &E_a(A',M')+E_a(M',B')-E_{2a}(A',B')
                                      \notag\\
 &\hspace{30mm}=E(M',J)+E(P'\wedge Q',M').
                                      \label{eq:latvolmiddef}
\end{align}
Indeed the left side expands to
$\nu(M')+\nu(P'\wedge Q')-\nu(P'\wedge M')
-\nu(Q'\wedge M')$, yielding the two
excesses by expanding $\nu(J)$.
For $A_0,B_0,M'_j$ and $a\in F_j$,
the term at $a$ gives
$P'\wedge Q'\le M'_j$, and each summand
belongs to $P'$ or to $Q'$ according as
$t\ge a$ or $t\le a$. Thus $J=M'_j$.
Passing to the limit and using continuity
in $a$ gives \eqref{eq:latvolmid}.
\end{proof}

\subsection{The quotient at a thin layer}
\label{sec:latvollayer}

\sectionopening{In this subsection, we form the quotients
$W=M_j/T^\epsilon M_j$ with the normalized ranks \eqref{eq:latvolrank},
take an iterated ultralimit to obtain the ranked group $M$, and attach to
each point $X$ of the completion of Subsection~\ref{sec:latvolcentre} the
family $F_X$ with the slope formula \eqref{eq:latvolslope}. These are used
in Subsections~\ref{sec:latvoljoint} and~\ref{sec:latvolordinary}.}

Work at $(*,1)$ and take the simultaneous
approximations of Proposition~\ref{prop:latvolcentre}.
The ring $R=A[G]$ acts by
$a[g]\mapsto a[g,g]$. This action preserves
$M_j$ by the symmetries and the stability
under coefficients. For $\epsilon>0$ put
\[
    N=T^\epsilon M_j,\qquad W=M_j/N.
\]
Shortness gives $N\subseteq M_j$ and the
same action on the quotient. Specify the
subgroups $X\subseteq W^m$ whose full
inverse images $\widetilde X\subseteq M_j^m$
are lattices, and put
\begin{equation}\label{eq:latvolrank}
    r_{\epsilon,j}X=
           \frac{\nu(\widetilde X)-\nu(N^m)}{\epsilon}.
\end{equation}
Then $r_{\epsilon,j}\ge0$ is monotone,
modular and additive on products, and
$r_{\epsilon,j}(W^m)=m$. The lifts of sums
and intersections are sums and
intersections, since the lifts all
contain $N^m$. For an $i$ by $m$ matrix
$f$ over $R$, denoting also its lift
over $\mathcal B$ by $f$, the lifts satisfy
\[
  \widetilde{fX}=f\widetilde X+N^i,\qquad
  \widetilde{X\cap\ker f}
                      =\widetilde X\cap f^{-1}(N^i).
\]
These are lattices by
Proposition~\ref{prop:latvolformula},
and \eqref{eq:latvolexact} gives rank-nullity
upon subtracting $\nu(N^i)+\nu(N^m)$ and
dividing by $\epsilon$. More generally
inverse images are specified by taking
the pullback inside $M_j^m$. In particular
all action graphs are specified by the
equations $f x-y=0$.

\paragraph{The order of the two limits.}
Take $\epsilon=1/k$ with $k\ge1$.
Use a free ultrafilter in $j$ followed
by one in $k$. In other words a set of
pairs is large if its section in $j$ is
large for a large set of $k$. On the
product of the $W$ over these pairs
use all products of specified subgroups
of common arity, equipped with the
iterated limit of \eqref{eq:latvolrank}.
This limit exists by the bound $m$, and
the finite operations are coordinatewise,
so Lemma~\ref{lem:latabsstrict} gives a
strict realization. Denote its group by
$M$. The resulting subgroups have
exactly the limiting ranks and distances.
The graphs of the operators still define
a unital ring action: the projection of
each graph to the source is onto, and
the graph meets $0\times M^i$ only in
$0$. All formulas for addition,
composition and the identity hold
because joint graphs, their restrictions
and projections are finite subgroup
operations. The same argument calculates
the image of a product of specified
subgroups under any matrix over $R$ by
its coordinatewise images.

This collection is complete. For a
Cauchy sequence take a subsequence
$X_l$ with $d_0(X_l,X_{l+1})<2^{-l}$,
and choose product representatives.
For each $s$ impose $k\ge s$ and these
strict distance inequalities on the
representatives for $l<s$. This gives
decreasing large sets with empty
intersection. At each pair choose the
representative of $X_s$ for the largest
available $s$, with zero default.
On the $l$-th large set its distance to
the representative of $X_l$ is at most
$\sum_{u\ge l}2^{-u}$. The resulting
specified subgroup is the required limit.

\paragraph{From a point to a cut.}
Let $X$ be in the completion of
Subsection~\ref{sec:latvolcentre}, with
representatives $X_j$ tending to $X$.
For each pair take the image of
$X_j\wedge M_j$ in $W$. The resulting
specified subgroup of $M$ is denoted by
$P_0(X)$.
It is independent of the representatives.
In fact the directed rank excess of
one image over another is bounded by
$\epsilon^{-1}E(X_j,Y_j)$, by applying
first intersection with $M_j$ and then
joining with $N$. For fixed $\epsilon$
the limit in $j$ therefore gives order
preservation, hence also independence.
This is where taking the limits in the
given order is important. We have
\[
 P_0(X)=P_0(X\wedge M_0),\qquad
 P_0(M_0)=M .
\]
For $X,Y\le M_0$ the map $P_0$
preserves their join. In fact replace
each approximating lattice by its
intersection with $M_j$, which does
not change its limiting point, and use
additivity of images of sums.

Set $F_X(t)=P_0(T^t X)$. This family
is decreasing, and
\begin{equation}\label{eq:latvolslope}
 r F_X(t)=\lim_{\epsilon\downarrow0}
       \frac{E_{t-\epsilon}(X,M_0)-E_t(X,M_0)}
            {\epsilon}
         =-\partial_- E_t(X,M_0)
\end{equation}
where $\partial_-$ denotes the left
derivative with respect to $t$.
Indeed at finite indices the corresponding
difference quotient with $X_j,M_j$
equals the image rank by
\eqref{eq:latvolquot} and
\eqref{eq:latvolrank}. Take the inner
limit for fixed $\epsilon$, then the
ordinary limit exists by convexity.
This proves \eqref{eq:latvolslope}.
The left derivative is left continuous
by comparison with the secants from
fixed earlier points. Explicitly its
left limit is at most the derivative
at $t$ and at least every secant ending
at $t$. Thus $F_X$ is left continuous in
rank distance by nesting.

\subsection{The joint law of the corner cuts}
\label{sec:latvoljoint}

\sectionopening{In this subsection, we introduce the integral distance
$S$, compute the moments of the jump points of the families $F_X$ of
Subsection~\ref{sec:latvollayer} (Lemma~\ref{lem:latvolhinge}), characterize
equality in the parallelogram-type bound \eqref{eq:latvolmiddle}
(Lemma~\ref{lem:latvolopposite}), and deduce the corner properties of
Subsection~\ref{sec:latcubecorners} (Proposition~\ref{prop:latvolcorners}).}

For any two points in the completion set
\[
     S(X,Y)=2\int_0^\infty
                       (E_t(X,Y)+E_t(Y,X))\,dt.
\]
If $S(X,Y)<\infty$ we say that $X,Y$
are at finite integral distance. This
relation is transitive by
\eqref{eq:latvoltriangle} with $a=b=t/2$.
It is preserved by $X\mapsto T^cX$, by a
change of variable and continuity on
bounded intervals. If
$S(X,Z),S(Y,Z)<\infty$, then
$S(X\vee Y,Z)<\infty$, by
\[
 E_t(X\vee Y,Z)\le E_t(X,Z)+E_t(Y,Z),
 \qquad E_t(Z,X\vee Y)\le E_t(Z,X)
\]
by modularity and monotonicity.

\begin{lemma}\label{lem:latvolhinge}
If $S(X,M_0)<\infty$, $F_X$ is a flag
of finite second moment. For its jump
point $u$ and any real $a$ we have
\begin{align}
 \mathbb E(u-a)_+&=E_a(X,M_0),&
 \mathbb E(-u-a)_+&=E_a(M_0,X),\label{eq:latvolhinges}\\
 \mathbb E u&=\nu(X)-\nu(M_0),&
 S(X,T^a M_0)&=\mathbb E\big[(u+a)^2\big].\label{eq:latvolsq}
\end{align}
For a second such point $Y$, let $u,v$
be the joint jump points of $F_X,F_Y$.
Then
\begin{align}
    \mathbb E(u-v-a)_+&\le E_a(X,Y),
                        \label{eq:latvoljoint}\\
                 D_2(F_X,F_Y)^2&\le S(X,Y).
                        \label{eq:latvoljoint2}
\end{align}
\end{lemma}
\begin{proof}
\proofstep{The identities \eqref{eq:latvolhinges} and \eqref{eq:latvolsq}}
Both functions in \eqref{eq:latvolhinges}
tend to zero at $+\infty$ by monotonicity,
nonnegativity and integrability there.
The slopes of the first therefore tend
to zero at $+\infty$, and to $-1$ at
$-\infty$ by \eqref{eq:latvolshiftflip}
and the same fact for the reverse function.
Together with \eqref{eq:latvolslope} this
gives a decreasing left-continuous flag
with end ranks one and zero. Its
inclusive tail is $r F_X(t)$.
Integrating that tail from $a$ to
$+\infty$ gives $E_a(X,M_0)$, by
\eqref{eq:latvolslope} and the fundamental
theorem for a Lipschitz convex function.
Equivalently one can bound each secant
by the two endpoint left derivatives
and sum, then take finer partitions.
The integral of $1-r F_X(t)$ from
$-\infty$ to $-a$ gives $E_a(M_0,X)$
by \eqref{eq:latvolshiftflip}. Values
at atoms do not affect these integrals.
This proves \eqref{eq:latvolhinges}, and
subtraction at zero gives the mean.
Integrating both positive parts once
more proves the finite second moment
since $2\int_0^\infty(x-t)_+\,dt=x_+^2$.
For the shift by $a$, the two functions
are $E_{t-a}(X,M_0)$ and $E_{t+a}(M_0,X)$,
giving the last identity of
\eqref{eq:latvolsq}.

\proofstep{Two points}
Put $Z=T^aX\vee Y$. By monotonicity,
\[
 F_X(t+a)\vee F_Y(t)\ \le\ F_Z(t).
\]
The left hand rank minus $r F_Y(t)$ is
the joint probability of
$u\ge t+a$, $v<t$. Integrating in $t$
therefore gives $\mathbb E(u-v-a)_+$.
For the upper bound integrate
$r F_Z(t)-r F_Y(t)$. This is a difference
of means, by subtracting the same unit
step from both ranks before integration.
The result is $\nu(Z)-\nu(Y)=E_a(X,Y)$.
This proves \eqref{eq:latvoljoint}.
Integrate over $a>0$ and add the two
orders to get \eqref{eq:latvoljoint2}.
\end{proof}

\begin{lemma}\label{lem:latvolopposite}
For points $X,Y$ at finite integral
distance from $M_0$,
\begin{equation}\label{eq:latvolmiddle}
 S(X,Y)\le 2S(X,M_0)+2S(Y,M_0).
\end{equation}
If equality holds in \eqref{eq:latvolmiddle},
the joint jump points $u,v$ of $F_X,F_Y$
satisfy $u+v=0$ almost surely.
\end{lemma}
\begin{proof}
\proofstep{The inequality}
Integrate \eqref{eq:latvolmiddef} for
$A'=X,B'=Y,M'=M_0$ over positive $a$
and also with $X,Y$ exchanged. The two
left sides have sum of integrals
\[
   \frac12\big(S(X,M_0)+S(Y,M_0)\big)
                              -\frac14 S(X,Y).
\]
This proves the inequality.

\proofstep{The case of equality: $u+v\ge0$}
In case of
equality both continuous nonnegative
defects vanish for every $a\ge0$.
Exchanging $X,Y$ at $a$ gives the same
defect as the original one at $-a$, by
\eqref{eq:latvolshiftflip}. Thus for
every $a\in\R$, writing
\[
    J=(T^a X\wedge M_0)\vee(T^{-a}Y\wedge M_0),
\]
we have $E(M_0,J)=0$, so $J=M_0$ in the
metric quotient. Apply $P_0$ to this join
of two subobjects of $M_0$ to obtain
$F_X(a)\vee F_Y(-a)=M$.
Hence, almost surely,
$u\ge a$ or $v\ge-a$ for all
$a\in\Q$ simultaneously. Thus $u+v\ge0$,
since otherwise some $a\in\Q$ satisfies
$u<a<-v$.

\proofstep{The case of equality: $\mathbb E(u+v)=0$}
The same integrated inequality holds
with $T^c M_0$ in place of $M_0$ for
any real $c$. By \eqref{eq:latvolsq} its
right side differs from the unshifted
one by $4c\,\mathbb E(u+v)+4c^2$.
Equality at zero forces this quadratic
to be nonnegative for all $c$, so
$\mathbb E(u+v)=0$. This proves
opposition.
\end{proof}

\begin{proposition}\label{prop:latvolcorners}
The flags $Y_Z=F_{Q_Z}$ on $M$ have all
the stated corner properties of
Subsection~\ref{sec:latcubecorners}, including
\eqref{eq:latcubeg}. Their cuts are
invariant under the one-block ring $A$.
\end{proposition}
\begin{proof}
\proofstep{The endpoint flags}
By \eqref{eq:latvolarea} and
\eqref{eq:latvolcorner},
\[
      S(Q_Z,Q_T)=4D_*|Z\triangle T|.
\]
The identity \eqref{eq:latvolmid} at
positive and negative arguments, using
\eqref{eq:latvolshiftflip}, bounds both
directed integrals between $M_0$ and
each endpoint and gives equality in
\eqref{eq:latvolmiddle} there. The other
corners have finite integral distance
from $M_0$ by transitivity. Write
$L=D_*|I|$. The two endpoint flags
are opposite by Lemma~\ref{lem:latvolopposite}
and have equal squared norms. Equality
in \eqref{eq:latvolmiddle} and the
identity \eqref{eq:latvolsq} at zero
therefore give squared norm $L$ for each.

\proofstep{The other corners}
For a corner $Z$ add the two inequalities
\eqref{eq:latvoljoint2} with the endpoints.
On the right we get $4L$. On the left
we get
\[
     2\|Y_Z\|^2+2L
       -2\langle Y_Z,Y_\varnothing\rangle
       -2\langle Y_Z,Y_I\rangle .
\]
The sum of the two pairings is at most
zero by \eqref{eq:latcubeineq}, since
the jump point of $Y_\varnothing\oplus Y_I$
vanishes by opposition. Thus $\|Y_Z\|^2\le L$.
Applying \eqref{eq:latvolmiddle} to $Z$
and its complement gives
$4L\le2\|Y_Z\|^2+2\|Y_{I\setminus Z}\|^2$,
forcing equality throughout and opposition
for every complementary pair. All the
$Q_Z$ have the same volume, so the means
of each pair agree by \eqref{eq:latvolsq}
and must be zero. We now get
\eqref{eq:latcubepair} by expanding
\eqref{eq:latvoljoint2} and
\eqref{eq:latcubeedgetail} by
\eqref{eq:latvoljoint} and the singleton
bound.

\proofstep{The cuts}
Compute each cut using the
images of
$T^t C_Z(b_j)\wedge M_j$ in the finite
layers. Shortness gives stability under
$A$ at $(*,1)$. The equivariance of the
approximations under $[g,g]$ gives
\eqref{eq:latcubeg} there. Both facts
pass to $M$ by the graph identities
proved above.
\end{proof}

\subsection{Conditional volumes at the ordinary places}
\label{sec:latvolordinary}

\sectionopening{In this subsection, we put arithmetic data on the ranked
group $M$ of Subsection~\ref{sec:latvollayer}: we define the lengths
\eqref{eq:latvollength}, prove their rules in
Lemma~\ref{lem:latvolordinary}, and deduce in
Theorem~\ref{thm:latvoltransfer} the finite-step hypotheses of
Subsection~\ref{sec:latcubeinfinite}, using
Proposition~\ref{prop:latvolcorners} for the corners.}

Let $X$ be a
product of $m$ short lattices and $Y$
a short lattice in one coordinate. With
$b$ an $i$ by $m$ matrix over $\mathcal B$
define at each index
\begin{equation}\label{eq:latvollength}
 \begin{aligned}
   \mathcal L_\nu(b;X,Y)
      &=\nu(bX+Y^i)-\nu(Y^i)\\
      &=\nu(X)-\nu(K_b),\qquad
       K_b=X\cap b^{-1}(Y^i).
 \end{aligned}
\end{equation}
This notation for a length is distinguished
from the ring $\mathcal L$ by its
subscript. The equality is
\eqref{eq:latvolexact}.

\begin{lemma}\label{lem:latvolordinary}
The lengths \eqref{eq:latvollength} enjoy
the following properties.
\begin{enumerate}
\item They are nonnegative. Stacking
rows gives decreasing conditional
increments. Left multiplication by any
matrix over $\mathcal B$ sending the
corresponding power of $Y$ into the
target power cannot increase length.
On the right, a matrix over $\mathcal B$
sending $X'$ into $X$ contracts conditional
increments.
\item For fixed $b$, they extend to points
of the completion of
Subsection~\ref{sec:latvolcentre} in each
lattice argument, uniformly in the
volume index. The function
$h\mapsto\mathcal L_\nu(T^{-h}b;X,Y)$
is nondecreasing, convex and
$i$-Lipschitz.
\item For all such lattice arguments and
fixed $b$ we have
\begin{align}
 |P|\mathcal L_{\nu_0}(b;X,Y)
     &\le \sum_{v\in P}\mathcal L_{\nu_{v,\epsilon}}(b;X,Y),
                                              \label{eq:latvolrawmean}\\
 \lim_{\epsilon\downarrow0}\mathcal L_{\nu_{v,\epsilon}}(b;X,Y)
     &=\mathcal L_{\nu_0}(b;X,Y),             \label{eq:latvolrawlim}
\end{align}
using the lattice volumes associated to
$V_0$ and $V_{v,\epsilon}$ respectively.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Item (1)}
Nonnegativity and the left multiplication
rule follow from the second line of
\eqref{eq:latvollength}. Since
$K_{b\vee c}=K_b\cap K_c$, the increment
for $b$ over $c$ is $E(K_c,K_b)$ and
decreases upon appending more rows to
$c$. Given $aX'\subseteq X$, let primes
denote the analogous lattices for $X'$.
Then $aK'_{ca}\subseteq K_c$ and
$K'_{ca}\cap K'_{ba}=K'_{ca}\cap a^{-1}K_b$.
By \eqref{eq:latvolexact},
\[
  E(K'_{ca},K'_{ba})=\nu(aK'_{ca}+K_b)-\nu(K_b)
                             \le E(K_c,K_b).
\]
This proves the right multiplication rule.

\proofstep{Item (2)}
For $X\le\widehat X$, $Y\le\widehat Y$, the
two expressions in \eqref{eq:latvollength}
give
\begin{align*}
 0&\le\mathcal L_\nu(b;\widehat X,Y)-\mathcal L_\nu(b;X,Y)
   \le\nu(\widehat X)-\nu(X),\\
 0&\le\mathcal L_\nu(b;X,Y)-\mathcal L_\nu(b;X,\widehat Y)
   \le i\big(\nu(\widehat Y)-\nu(Y)\big).
\end{align*} Comparing arbitrary
arguments through their intersections
therefore bounds the absolute difference by
\[
            \sum_{u=1}^m d(X_u,X'_u)+i d(Y,Y').
\]
The bound is independent of the index
and even of $b$, since all volumes on
the right are short. This proves the
extension. For convexity on $h\le c$,
take the lattice $Z=bX+T^cY^i$.
Then
\[
       \mathcal L_\nu(T^{-h}b;X,Y)=E(T^{-h}Z,Y^i)
                       \qquad(h\le c).
\]
The proof of \eqref{eq:latvolquot} applies
unchanged in arity $i$ at the given
index, with Lipschitz bound $i$ by the
row rule. This proves the assertion for
short lattices and hence for the limits.

\proofstep{Item (3)}
Take fixed full short
presentations for $X$ and $Y^i$, with
matrices $p,s$ and $p',s'$. The first
line of \eqref{eq:latvollength} is
\[
   V\begin{pmatrix} b p&p'\\ s&0\\0&s'\end{pmatrix}
               -V(s\oplus s')-\nu(Y^i).
\]
The matrix in the first term is full as
proved for $L_f$ in
Proposition~\ref{prop:latvolformula}.
The two terms subtracted are the same
at every index. Thus \eqref{eq:latvolmean}
gives both comparisons on short lattices.
The uniform estimate just proved
extends them to the completion. For
\eqref{eq:latvolrawlim} one first chooses
a fixed short approximation with error
at most $\delta$ at all indices, then
takes the limit in $\epsilon$ for that
fixed matrix, incurring at most $2\delta$
in the final comparison. No rate in
\eqref{eq:latvolmean} is used.
\end{proof}

\begin{theorem}\label{thm:latvoltransfer}
Given the volume hypotheses of
Subsection~\ref{sec:latvoldata} at the
chosen step, the finite-step hypotheses
of Subsection~\ref{sec:latcubeinfinite}
hold with the constants in
\eqref{eq:latvolarea}. Consequently
volume data at steps with $|I|\to\infty$
and common $C_*,D_*>0$ suffice for
Theorem~\ref{thm:latcubeinfinite}.
\end{theorem}
\begin{proof}
Use $M$ and the flags already constructed.
Index the constants by points $X\le M_0$
of the completion and assign to $X$ the
subgroup $P_0(X)$ in $M$. Distinct points
can give the same subgroup. This
includes $M$ and all corner cuts by
taking $M_0$ and $T^t Q_Z\wedge M_0$,
respectively. In calculations with
lattices choose representatives
$X_j\le M_j$ by intersecting with $M_j$
as above. For a product $C$ of such
constants let $\mathbf X$ denote the
tuple of its indexing points.

\proofstep{The local orders and lengths}
In $\Lambda=R[T^\R]$ take $O_v$ generated
by the elements $T^e a[g]$ with
$e\ge w_v(a)$, for $v\in P$ or $*$.
These contain the required shifts and
clear finite sets by a common shift.
They contain all gates and the required
shifted coefficients of
Corollary~\ref{cor:latcubeorders}. Define
the ring map
\[
   \Theta_\epsilon:\Lambda\longrightarrow\mathcal B,\qquad
        T^e a[g]\longmapsto T^{\epsilon e}a[g,g].
\]
This respects multiplication by
centrality of the shifts and the
diagonal group action. Put
$\nu_{*,\epsilon}=\nu_0$ for every
$\epsilon$. Use the same ultrafilter in
$k$ as for the construction of $M$ and
the same $\epsilon=1/k$. Define
\begin{equation}\label{eq:latvolnormalized}
   \ell_{v,C}(m)=\lim_{k\to\mathcal U}
      \epsilon^{-1}\mathcal L_{\nu_{v,\epsilon}}
                  (\Theta_\epsilon m;\mathbf X,M_0),
\end{equation}
with $\Theta_\epsilon$ applied entrywise.
The inner lattice limit has already
been taken in \eqref{eq:latvollength}.

The entries of $\Theta_\epsilon O_v$
preserve $M_j$ at the indicated index.
For a generator this follows from
stability under $T^{\epsilon e}a$ by
shortness and the invariance of $M_j$
under $[g,g]$. At the base index
$e\ge0$ suffices. Thus the left
multiplication inequality holds by
Lemma~\ref{lem:latvolordinary}.
For a substitution as in
Subsection~\ref{sec:latcubelocal} (nonzero
entries only between coordinates of the
same constant), its scaled
version acts on representative products
as required, since a nonnegative shift
preserves each representative and these
are subgroups. This proves the right
multiplication inequality on increments.
These arguments and the stacking rule
hold at each pair of indices.

To bound \eqref{eq:latvolnormalized},
choose $e\ge0$ with $T^e m$ integral in
$O_v$. Apply left multiplication by
$T^e m$ to $T^{-e}1$ before scaling.
For $s$ columns the length
of the latter after scaling is at most
$s\epsilon e$ by
Lemma~\ref{lem:latvolordinary}, since
the unshifted argument lies in $M_j^s$. Hence the ultralimit is
finite and all these inequalities pass
to it. Summing over $P$, use
\eqref{eq:latvolrawmean} at each $k$
with the same matrix $b=\Theta_\epsilon m$ at all
indices to get \eqref{eq:latcubeinitdef}.

\proofstep{Identifying the slopes}
Fix now a matrix $f$ over $R$, with
$i$ rows. Its image $\widehat f$ under
$\Theta_\epsilon$ is independent of
$\epsilon$. Put
\[
   H_{v,\epsilon}(h)=
     \mathcal L_{\nu_{v,\epsilon}}(T^{-h}\widehat f;
                                       \mathbf X,M_0),
  \qquad H_*(h)=H_{*,\epsilon}(h).
\]
These functions are convex and Lipschitz.
We have $H_*(0)=0$ since $\widehat f$
sends the representatives $\mathbf X_j$
into $M_j^i$ at the base index. For
$\epsilon>0$ the finite layer rank of
the image under $f$ of the corresponding
product of subgroups is
\[
 \frac{\nu_0(\widehat f\mathbf X_j+N^i)-\nu_0(N^i)}
        {\epsilon},
\]
by \eqref{eq:latvolrank}, since the
representatives $\mathbf X_j$ lie in
powers of $M_j$ and $\widehat f$ sends
the corresponding power of $N$ into $N^i$. Shifting both lattices
by $T^{-\epsilon}$ and taking the inner
limit yields $H_*(\epsilon)/\epsilon$.
It follows that
\[
       r(fC)=\partial_+ H_*(0),\qquad
       \ell_{*,C}(T^{-b}f)=b\,r(fC)\quad(b\ge0),
\]
because the right derivative exists
and for $b>0$ the latter limit uses
the secants at $\epsilon b$ instead.

\proofstep{The ordinary places}
At a place $v\in P$, fix $b>0$ and
$\delta>0$. For all small $\epsilon$
we have by convexity
\[
 \frac{H_{v,\epsilon}(\epsilon b)-H_{v,\epsilon}(0)}
      {\epsilon}
  \le b\,\frac{H_{v,\epsilon}(\delta)-H_{v,\epsilon}(0)}
                {\delta}.
\]
Let $k\to\mathcal U$ first. On the right
both arguments are fixed, so
\eqref{eq:latvolrawlim} applies. Then let
$\delta\downarrow0$ to obtain
\[
      \ell_{v,C}(T^{-b}f)-b\,r(fC)\le\ell_{v,C}(f).
\]
The sum of the left sides over $P$ is
nonnegative by \eqref{eq:latcubeinitdef}
and exact linearity at $*$. Thus for
every $v\in P$,
\begin{equation}\label{eq:latvolbounded}
 -\sum_{q\in P,\ q\ne v}\ell_{q,C}(f)
   \le \ell_{v,C}(T^{-b}f)-b\,r(fC)
   \le \ell_{v,C}(f).
\end{equation}
Division by $b$ gives the required
limiting slope. For $f=1$ every
unshifted length is zero by the choice
of the representatives, giving exact
linearity also here. This verifies the
length hypotheses. Apply
Corollary~\ref{cor:latcubeorders}
and Proposition~\ref{prop:latvolcorners}
to finish.
\end{proof}

\section{Additive ranks and the volume hypotheses}\label{sec:latranks}

\sectionopening{In this section, we give a further sufficient condition for the volume
hypotheses of Section~\ref{sec:latmatvol}, stated through subadditive
functions on all matrices and additive ranks
(Subsection~\ref{sec:latpriceaxioms}). We prove a square inequality, transfer
the maximal exchange area (Proposition~\ref{prop:latpricepeak}), compute first
variations of ranks, and select all ordinary volumes at once in
Theorem~\ref{thm:latpricevol}. Section~\ref{sec:latexchange} turns to the
exchange bounds used to verify these conditions.}

\subsection{From subadditive gauges to additive ranks}
\label{sec:latpriceaxioms}

\sectionopening{In this subsection, we state the gauge hypotheses, which
concern all matrices, including matrices without a right inverse, and
show that every gauge is supported at a given matrix by an additive rank
(Lemma~\ref{lem:latpricesupport}, Lemma~\ref{c25:lem-ranks}). There are two
limiting processes: additive ranks realize the maximal area between
exchanges (Subsection~\ref{sec:latpricepeak}), and a choice among their
limits gives the arithmetic comparison on every full matrix
(Subsection~\ref{sec:latpriceselect}).}

\paragraph{Gauge hypotheses.}
Use the rings and coefficients of
Subsection~\ref{sec:latvoldata}. For each
of the steps needed there, allow the
index set $I$ to be any nonempty
finite set. Subscripts distinguishing
these systems will often be omitted.
For every integer $j\ge0$ assume
nonnegative finite functions (\emph{gauges})
\[
            c_{j,0},\qquad c_{j,v,\eta}
                       \quad(v\in P,\ \eta>0)
\]
on all finite rectangular matrices over
$\mathcal L$. The $0$ refers to the
auxiliary index $(*,1)$. For a single
gauge $c$ write $O^l,O^r$ for the
associated subrings, using $\eta$ in
place of $\epsilon$ at an ordinary place.
Require these rules.
\begin{enumerate}
\item Left and right multiplication by
rectangular matrices over $O^l$ and
$O^r$, respectively, do not increase $c$.
For block diagonal sums,
\begin{equation}\label{eq:latpricetri}
   c(x\oplus y)\le c(x)+c(y),\qquad
   c(x\oplus y)\le
              c\begin{pmatrix}x&z\\0&y\end{pmatrix}.
\end{equation}
\item $c((1))\le1$, and
$c(x)>0\Rightarrow c((1)\oplus x)\ge1+c(x)$.
\item For all $t\in\R$ and integers $q\ge1$,
\begin{equation}\label{eq:latpricecopies}
 c(T^t x)=e^{-t}c(x),\qquad
 c\big((T^{\log q}x)^{\oplus q}\oplus z\big)
                        =c(x\oplus z).
\end{equation}
In the first formula every entry is
shifted by $T^t$; in the second $z$ is
arbitrary.
\end{enumerate}

Across these gauges require, for every
matrix $x$,
\begin{align}
      |P| c_{j,0}(x)&\le\sum_{v\in P}c_{j,v,\eta}(x),
                                            \label{eq:latpriceprod}\\
      c_{j,v,\eta}(x)&\le
            c_{j,0}\big((T^{-\eta b_i}x_{ik})_{ik}\big)
                                            \label{eq:latpriceupper}
\end{align}
where in \eqref{eq:latpriceupper}
$b_i\ge0$ and each $x_{ik}$ is a finite
sum of terms $T^t a[\gamma]$ with
$w_v(a)\le b_i$. Such $b_i$ exist for
every finite matrix, and $b_i=0$ for
short entries, using signed copies of $1$.

Put
\[
  R_Z(t)=(1,\ T^t\sigma_Z),\qquad \tau_j=2^{-j}.
\]
For the auxiliary gauges assume the
following three conditions.
\begin{enumerate}
\item For all $t_1,\ldots,t_m\in\R$, the number
\begin{equation}\label{eq:latpricecommon}
        c_{j,0}\Big(\bigoplus_{i=1}^m R_Z(t_i)\Big)
\end{equation}
depends only on $4^{-j}|Z|$ (for fixed
$t_1,\ldots,t_m$), across all systems and
levels.
\item For $I$ a singleton and $a\ge0$,
\begin{equation}\label{eq:latpriceexp}
      c_{j,0}(R_I(\tau_j a))
                       \le 1+C_*\tau_j e^{-a}
\end{equation}
with a fixed positive constant $C_*$.
\item In at least one system a row
of gates satisfies
\begin{equation}\label{eq:latpricepositive}
       c_{0,0}\big(([\gamma_1],\ldots,[\gamma_q])\big)>1 .
\end{equation}
\end{enumerate}
Condition (3) is essential: $c\equiv0$
satisfies all the preceding conditions.
Given \eqref{eq:latpricepositive},
the unit rule and subadditivity give
$c_{0,0}((1))=1$ in that system. Now
$c(R_\varnothing(0))=c((1))$ by duplication
and projection. Thus \eqref{eq:latpricecommon}
gives $c_{j,0}((1))=1$ in every auxiliary
system at all levels. By
\eqref{eq:latpriceprod} and $c((1))\le1$,
also $c_{j,v,\eta}((1))=1$.
The unit rule then gives
$c((1)\oplus x)=1+c(x)$ also if $c(x)=0$,
by projecting to the unit.

\begin{lemma}\label{lem:latpricesupport}
For each $c$ as above and each fixed
matrix $m$ there is a function $r\le c$
with $r(m)=c(m)$ satisfying the
single-gauge rules and additive on
block diagonal sums.
\end{lemma}
\begin{proof}
\proofstep{The monoid of matrices}
Pass to the commutative monoid of matrices
up to separate row and column permutations,
with addition by block diagonal sum.
The empty matrix is the zero element.
We have $c(0)=0$ by scaling. Projections
give $c(x)\le c(x+y)$. Applying the
copies rule to $T^{-\log q} x$ and using
scaling gives $c(qx)=q c(x)$.

\proofstep{One supporting step}
Starting with $p=c$,
work with nonnegative monotone subadditive
functions $p\le c$ homogeneous for positive
integer multiples. Preserve every comparison
\begin{equation}\label{eq:latpriceappended}
    \big(\forall z,\ c(x+z)\le c(y+z)+t\big)
          \quad\Longrightarrow\quad p(x)\le p(y)+t .
\end{equation}
For any chosen block $u$ form
\[
           p_u(x)=\lim_{n\to\infty}
                   \big(p(x+nu)-n p(u)\big).
\]
The differences decrease by subadditivity,
are nonnegative by monotonicity and
homogeneity, and are at most $p(x)$.
The limit is monotone. Use the subsequence
$2n$ to check subadditivity, splitting
$x+y+2nu$ into $x+nu,y+nu$, and $qn$
to check homogeneity at $qx$. For
\eqref{eq:latpriceappended} the premise
also holds with $nu$ added to $x,y$.
Thus we can subtract $n p(u)$ and take
the limit. Moreover
\[
        p_u(x+u)=p_u(x)+p(u),
                   \qquad p_u(u)=p(u).
\]
Any previous identity $p(x+w)=p(x)+p(w)$
for all $x$ persists by termwise use.

\proofstep{The additive rank}
Select $m$ first, then each element of
any prescribed finite list. Passing
to an ultralimit over finite lists ordered
by inclusion, with coordinates in
$[0,c(x)]$, gives an additive function
$r$ attaining $c(m)$ and preserving
\eqref{eq:latpriceappended}. In
particular $r((1))=1$ by the unit rule
above. The multiplication inequalities
persist by extending each multiplier
by an identity on the appended block,
and triangularity by combining that
block with the second diagonal block.
The copies equality persists in both
directions, so
\[
     q\,r(T^{t+\log q}x)=r(T^t x).
\]
Taking ratios gives exponential scaling
for logarithms of positive rationals.
The function $t\mapsto r(T^t x)$ is
nonincreasing by integral multiplication.
Squeezing between logarithms of rationals
therefore proves the scaling for all
real $t$.
\end{proof}

We call the functions $r$ with these rules
\emph{additive ranks} for $c$.

\begin{lemma}\label{c25:lem-ranks}
The additive ranks for $c$ form a
nonempty compact convex subset of
$\prod_x[0,c(x)]$ in the topology of
coordinatewise convergence.
\end{lemma}
\begin{proof}
Nonemptiness is Lemma~\ref{lem:latpricesupport}.
Take the product of the intervals
$[0,c(x)]$ and impose the closed linear
equalities and inequalities just proved,
including $r((1))=1$. Here and below
such products of compact intervals are
compact by Tychonoff's theorem;
equivalently, limits along an ultrafilter
exist in each coordinate.
\end{proof}

\subsection{A square inequality before taking limits}
\label{sec:latpricesquare}

\sectionopening{In this subsection, we fix an additive rank $r$ for an
auxiliary gauge, prove the square inequality
(Lemma~\ref{lem:latpricesquare}), bound the rank of all gates
\eqref{eq:latpriceall}, and show $\Delta_r(\{i\})>0$ for some $i$
(Lemma~\ref{c25:lem-positive}). These feed Subsection~\ref{sec:latpricepeak}.}

Fix a system, a level $j$ and an additive
rank $r$ for the auxiliary gauge. For
$Z\subseteq I$ put
\[
    h_{r,Z}(t)=r(R_Z(t))-1,\qquad
    \Delta_r(Z)=\int_0^\infty h_{r,Z}(t)\,dt .
\]
For $t\ge0$,
\[
  0\le h_{r,Z}(t)\le e^{-t},\qquad
  h_{r,\varnothing}(t)=0,
\]
and $h_{r,Z}$ is nonincreasing: the lower
bound by projection, monotonicity by right
multiplication, the upper bound by adding
the two rows of $(1)\oplus(T^t\sigma_Z)$,
since a gate and its inverse on the left
preserve rank, and $h_{r,\varnothing}=0$ by
duplicating the column of $(1)$ with the
shift $T^t$.

\begin{lemma}\label{lem:latpricesquare}
For subsets $Z,W$ and $a,b\ge0$,
\begin{align}
 h_{r,Z\triangle W}(a+b)&\le h_{r,Z}(a)+
                                      e^{-a}h_{r,W}(b),
                                             \label{eq:latpriceh}\\
       \Delta_r(Z\triangle W)&\le
                      \Delta_r(Z)+\Delta_r(W).
                                             \label{eq:latpricedelta}
\end{align}
\end{lemma}
\begin{proof}
\proofstep{A rank on subgroups}
Use the product of free left
$O^l$-modules modulo their left
submodules, with the product $U'$ of
the images of the corresponding powers
of $O^r$. As in
Lemma~\ref{lem:latvoluniversal}, for
matrices $p,s$ over $O^l$ put
\[
      X(p,s)=p((U')^k\cap\ker s),\qquad
      \rho(X(p,s))=r\binom ps-r(s).
\]
Here no fullness condition occurs.
In \eqref{eq:latvolincl} the matrix $a$
has entries in $O^r$ and $b$ in $O^l$,
since the relations now use the left
span over $O^l$. Both shears in the
proof of Proposition~\ref{prop:latvolformula}
are therefore integral on the required
sides. The same triangular comparison of
$L$ proves that $\rho$ is well-defined
and monotone. It is nonnegative by row
projection. The stacks $L_f,R_f$ with
$f=1$ and the subtraction there prove
closure under sum and intersection
and the identity
\[
    \rho(X+Y)+\rho(X\cap Y)=\rho(X)+\rho(Y).
\]
All zero matrices have rank zero by
exponential scaling. In particular
$\rho(0)=0$, $\rho(U')=1$.

\proofstep{Proof of \eqref{eq:latpriceh}}
Consider the subgroups $X_Z(t)=
T^t\sigma_Z U'$ for $t\ge0$. They are
decreasing in $t$ and have rank $e^{-t}$.
For $s\ge t\ge0$ their joint dimensions
are
\begin{align}
   \rho(X_Z(s)+X_W(t))
      &=e^{-t}(1+h_{r,Z\triangle W}(s-t)),
                                           \label{eq:latpricejoin}\\
   \rho(X_Z(s)\cap X_W(t))
      &=e^{-s}-e^{-t}h_{r,Z\triangle W}(s-t).
                                           \label{eq:latpricemeet}
\end{align}
Indeed use the matrix with both
columns, move the common shift outside
the rank, multiply on the left by
$\sigma_W$ and use modularity. The excess
of $X$ over $Y$ is $\rho(X+Y)-\rho(Y)$
and satisfies the directed triangle
inequality as in
Lemma~\ref{c25:lem-pseudometric}. Compare
$X_{Z\triangle W}(a+b)$ with $U'$ via
$X_Z(a)$ to obtain \eqref{eq:latpriceh}.

\proofstep{Proof of \eqref{eq:latpricedelta}}
Let
$B=\sum_{Z\subseteq I}X_Z(0)$, so
$0<\rho(B)<\infty$. Use finite flags $F_Z$
on $B$ with jump points in $\{0,h,\ldots,Nh\}$,
$h>0$, whose cuts at $ih$ are $X_Z(ih)$
for $1\le i\le N$, with full cut at zero.
Formula \eqref{eq:quadflag} holds with
probabilities normalized by $\rho(B)$.
Its proof used just monotonicity,
modularity and the subgroup operations,
with strictness needed only to distinguish
different flags at distance zero.

Write each jump point as $h$ times the sum
of the indicators of its positive levels.
For two such flags the joint law then
gives, with $D=Z\triangle W$,
\begin{equation}\label{eq:latpricesum}
  \rho(B)d(F_Z,F_W)^2=
       2h^2\sum_{i,k=1}^N e^{-h\min(i,k)}
                                 h_{r,D}(h|i-k|).
\end{equation}
Indeed the two marginal second moments
use intersection ranks $e^{-h\max(i,k)}$
and the mixed product uses
\eqref{eq:latpricemeet}. Letting $N$
increase to infinity gives
\[
    \frac{2h^2}{e^h-1}\left(
           h_{r,D}(0)+2\sum_{k\ge1} h_{r,D}(kh)\right)
                  \longrightarrow4\Delta_r(D)
                    \qquad(h\downarrow0).
\]
The limit follows by monotonicity and
integrability of $h_{r,D}$, since the
difference between upper and lower mesh
sums is at most $h h_{r,D}(0)$.
Apply \eqref{eq:quadflag} before the
limits, in the order
$\varnothing,Z,Z\triangle W,W$.
The two diagonals use $D$ and the
opposite side pairs use $Z$ and $W$,
proving \eqref{eq:latpricedelta}.
\end{proof}

\paragraph{The rank of all gates.}
For every additive rank for any of the
gauges, the preceding construction over
$O^l$ gives the same inclusion and
modularity rules. Each subgroup
$[\gamma]U'$ has rank one and
the rank of its sum with $U'$ equals
$r((1,[\gamma]))$. For separate
permutations this excess over one is
zero, since their matrices preserve
$U'$ in both directions. For singleton
swaps it is at most $C_*\tau_j$ by
\eqref{eq:latpricecommon} and
\eqref{eq:latpriceexp} at $a=0$, and
at ordinary indices also by
\eqref{eq:latpriceupper} with $b_i=0$.
For $\gamma,\gamma'$ the excess of
$[\gamma\gamma']U'$ over $U'$ is
bounded by the sum of the two individual
excesses by using $[\gamma]U'$ as the
intermediate subgroup. Here simultaneous
left multiplication by the gate preserves
the ranks of spans, since its inverse
is integral on the left. Thus for the
single row $\mathcal G=([\gamma])_{\gamma\in\Gamma}$
and every additive rank $r$ as above,
\begin{equation}\label{eq:latpriceall}
         1\le r(\mathcal G)\le 1+B_I\tau_j
\end{equation}
with $B_I$ depending only on $I,C_*$:
take $C_*$ times the sum of the word
lengths of the finitely many gates in
the generators used above. Each time a
subgroup is added to a sum already
containing $U'$, the rank increases by
at most its excess over $U'$, by
modularity.

\begin{lemma}\label{c25:lem-positive}
In a system where \eqref{eq:latpricepositive}
holds, let $r$ be the additive rank for
$c_{0,0}$ given by
Lemma~\ref{lem:latpricesupport} at the
matrix of \eqref{eq:latpricepositive}.
Then there is $i\in I$ with
$h_{r,\{i\}}(0)>0$ and $\Delta_r(\{i\})>0$.
\end{lemma}
\begin{proof}
We have $r(\mathcal G)>1$, by selecting
the columns of \eqref{eq:latpricepositive}
from $\mathcal G$ with repetition.
Hence for some singleton $\{i\}$,
$h_{r,\{i\}}(0)>0$, since otherwise
the same word argument gives rank one
for the whole row. For $t\ge0$ we have
\[
      r(R_{\{i\}}(t))\ge
                        e^{-t} r(R_{\{i\}}(0))
\]
by multiplying its first column by
$T^t$. Thus $\Delta_r(\{i\})>0$.
\end{proof}

\subsection{Transferring the maximal exchange area}
\label{sec:latpricepeak}

\sectionopening{In this subsection, we define $D_*$ and choose additive
ranks $r_j$ with $4^j\Delta_{r_j}(Z)\to D_*|Z|$ for all $Z$
(Proposition~\ref{prop:latpricepeak}), using
Subsection~\ref{sec:latpricesquare}; the result is used in
Subsections~\ref{sec:latpricezoom} and~\ref{sec:latpriceselect}.}

All ranks in this subsection are for
auxiliary gauges. Define
\[
     D_*=\sup_{j,r,i}4^j\Delta_r(\{i\}),
\]
taking all systems and levels.
Lemma~\ref{c25:lem-positive} and
\eqref{eq:latpriceexp}, transferred to
any singleton, give $0<D_*\le C_*$.
Indeed $4^j=\tau_j^{-2}$, so
\[
    4^j\Delta_r(Z)=\int_0^\infty
                \frac{h_{r,Z}(\tau_j a)}{\tau_j}\,da .
\]
By \eqref{eq:latpricedelta} and
\eqref{eq:latpriceh}, for $d=|Z|>0$
we have
\begin{equation}\label{eq:latpricepeak}
    4^j\Delta_r(Z)\le d D_*,\qquad
    \frac{h_{r,Z}(\tau_j a)}{\tau_j}
                     \le d C_* e^{-a/d}\quad(a\ge0).
\end{equation}
Use shift $\tau_j a/d$ on each of the
$d$ singleton exchanges for the second
inequality.

\begin{proposition}\label{prop:latpricepeak}
For any system with $|I|=4^\ell$ there
is a choice of an auxiliary rank $r_j$
at each level such that simultaneously
for all $Z\subseteq I$,
\[
          \lim_{j\to\infty}4^j\Delta_{r_j}(Z)
                                      =D_*|Z|.
\]
\end{proposition}
\begin{proof}
\proofstep{The maximum $A(j,Z)$}
For fixed $j,Z$ the integral is
continuous on the compact set of ranks
of Lemma~\ref{c25:lem-ranks}.
Indeed first discard the tail using
$h_{r,Z}(t)\le e^{-t}$, then approximate
the remaining integral by ordinary mesh
sums, uniformly by monotonicity. Thus
the maximum $A(j,Z)=\max_r\Delta_r(Z)$
exists. It depends only on $4^{-j}|Z|$,
including across coefficient systems.
To see this, use the same unit-width
intervals subdivided with the same
mesh in the original $t$ variable.
For any finite list of mesh points
$t_u$ the maximum of the sum of
$h_{r,Z}(t_u)$ is exactly
\[
        c_{j,0}\Big(\bigoplus_{u=1}^m R_Z(t_u)\Big)-m
\]
by additivity and
Lemma~\ref{lem:latpricesupport} applied
to the single block matrix. Apply
\eqref{eq:latpricecommon} and take the
uniform approximation limit. Maximizing
each summand independently could give
a larger number.

\proofstep{The limit}
Write $D_j=4^j A(j,\{i\})$, independent
of the system and of $i$. Take a system
with $|I|=4$. Then
\[
       A(j,\{i\})=A(j+1,I)
                    \le 4 A(j+1,\{i\})
\]
by \eqref{eq:latpricedelta}. Hence $D_j$
increases to $D_*$. In the prescribed
system choose $r_j$ maximizing the
full-set integral. For $j\ge\ell$,
\[
     4^j\Delta_{r_j}(I)
             =4^\ell D_{j-\ell}\longrightarrow |I|D_* .
\]
Apply \eqref{eq:latpricedelta} to $Z$
and its complement. The two upper bounds
in \eqref{eq:latpricepeak} for their
areas add to the limiting value for $I$.
Both must therefore be attained in the
limit, also for the empty set whose
area is zero.
\end{proof}

For this argument it suffices to have
one auxiliary reference system with
$|I|=1$ and one with $|I|=4$, a system in
which \eqref{eq:latpricepositive} holds,
and the required steps with $|I|=4^\ell$.
In particular \eqref{eq:latpricepositive}
need not hold in every system.

\subsection{First variations of ranks on full matrices}
\label{sec:latpricezoom}

\sectionopening{In this subsection, we rescale matrices by $T^u\mapsto
T^{\tau_j u}$, show that the normalized first variations
\eqref{eq:latpricezoom} of additive ranks have limits satisfying the volume
rules of Subsection~\ref{sec:latvoldata} (Lemma~\ref{lem:latpricezoom}), and
describe the resulting compact sets $\mathcal K$
(Lemmas~\ref{c25:lem-max} and~\ref{c25:lem-delta}), using
Subsection~\ref{sec:latpricepeak}.}

Fix a system with $|I|=4^\ell$. We
use either the auxiliary index or an
ordinary pair $(v,\epsilon)$ with
$\epsilon>0$. Write $t=\tau_j$. At
level $j$ use the gauge
\[
     c_j=c_{j,0}\quad\text{or}\quad
     c_j=c_{j,v,t\epsilon}
\]
respectively. Write $x_t$ for the matrix
obtained by applying the ring homomorphism
$T^u a[\gamma]\mapsto T^{tu}a[\gamma]$.
Thus the two integral orders for the
fixed index go to the corresponding
orders for $c_j$, by checking their
generators; this is why the ordinary
place parameter is scaled at the same
time. Fullness is preserved
by applying this map to the right inverse.

\begin{lemma}\label{lem:latpricezoom}
Let $x$ have $m$ rows and be full over
$\mathcal B$. For arbitrary additive
ranks $r_j$ for $c_j$,
\begin{equation}\label{eq:latpricezoom}
          v_j(x)=\frac{r_j(x_t)-m}{t}
\end{equation}
is bounded independently of $j$ and
of the choice of ranks, for this fixed
$x$ and index. Every simultaneous
ultralimit as $j$ tends to infinity
satisfies the three single-index volume
rules of Subsection~\ref{sec:latvoldata}.
\end{lemma}
\begin{proof}
\proofstep{A rank inequality}
For a single additive rank $r$, a left
integral $F$ and right integral $B$ we
have the rank inequality
\begin{equation}\label{eq:latpricefrobenius}
       r(xB)-r(FxB)\le r(x)-r(Fx).
\end{equation}
Indeed
\[
 \begin{pmatrix}1&0\\ F&-1\end{pmatrix}
 \begin{pmatrix}x&0\\0&FxB\end{pmatrix}
 \begin{pmatrix}B&1\\1&0\end{pmatrix}
 =
 \begin{pmatrix}xB&x\\0&Fx\end{pmatrix}.
\]
The two outer matrices do not increase
rank, and the right side has rank at
least $r(xB)+r(Fx)$ by triangularity
and additivity.

\proofstep{Boundedness}
Define $y\preceq_r z$ here to mean
$y=zB$ with $B$ right integral at the
index in use. For a constant $c\ge0$
independent of $j$ we have
\begin{equation}\label{eq:latpricesandwich}
      T^{tc}1_m\preceq_r x_t
         \preceq_r T^{-tc}\mathcal G^{\oplus m}.
\end{equation}
For the first relation take a right
inverse of $x$ over $\mathcal B$ and
shift it by $T^c$ into $O^r$ at the
fixed index, then scale. For the second
write each entry of $T^c x$ as
$\sum_\gamma[\gamma]b_\gamma$, with
$b_\gamma$ right integral by taking $c$
large. In fact only shifted coefficients
are needed in the $b_\gamma$. Apply
scaling again. Thus by
\eqref{eq:latpriceall}
\[
       m e^{-tc}\le r_j(x_t)\le
               m e^{tc}(1+B_I t),
\]
proving the required boundedness.

\proofstep{The volume rules}
For $b_i\ge0$ put $F=\operatorname{diag}
(T^{t b_i})$. The loss in rank under
$F$ is monotone for $\preceq_r$ by
\eqref{eq:latpricefrobenius}. Since
$\mathcal G^{\oplus m}$ has separate
blocks, the losses for the extreme
matrices of \eqref{eq:latpricesandwich}
are computed by common scaling within
each block.
Consequently the loss on $x_t$ lies
between
\[
     e^{-tc}\sum_{i=1}^m(1-e^{-tb_i})
       \quad\text{and}\quad
     e^{tc}(1+B_I t)\sum_{i=1}^m(1-e^{-tb_i}).
\]
Divide by $t$ and let $j\to\infty$.
This proves the row shift rule in the
limit for nonnegative shifts. For
arbitrary shifts add a common positive
constant large enough, then remove the
common shift using the rule on the
matrix with the original shifts applied.
The remaining rules follow directly in
\eqref{eq:latpricezoom} since the numbers
of rows cancel in multiplication
comparisons between matrices with the
same number of rows and add under the
block operations. The unit rank is one,
giving unit volume zero.
\end{proof}

Fix a single free ultrafilter $\mathcal F$
on the levels $j$ for all indices in
this system. For each index let
$\mathcal K$ denote the closed convex
hull of all simultaneous limits along
$\mathcal F$ in \eqref{eq:latpricezoom}
as the ranks vary independently at each
level.

\begin{lemma}\label{c25:lem-max}
Each $\mathcal K$ is a nonempty compact
convex set of volumes at its index, and
for every full $x$ with $m$ rows,
\begin{equation}\label{eq:latpricemax}
  \max_{V\in\mathcal K} V(x)
       =\lim_{j\to\mathcal F}
                \frac{c_j(x_{\tau_j})-m}{\tau_j}.
\end{equation}
\end{lemma}
\begin{proof}
Nonemptiness, compactness and convexity
follow from the coordinate bounds of
Lemma~\ref{lem:latpricezoom} and product
compactness; the elements are volumes
since the rules are closed and linear.
For \eqref{eq:latpricemax}, each additive
rank is bounded by its gauge, and the
right side is
attained by choosing at each $j$ a
rank supporting the gauge at this matrix
by Lemma~\ref{lem:latpricesupport}.
\end{proof}

The maximum in \eqref{eq:latpricemax} need
not be attained at the same volume for
different matrices.

Write $\mathcal K_0$ for the auxiliary
set, $\mathcal K_{v,\epsilon}$ for the
ordinary ones. For $V\in\mathcal K_0$ put
\[
            \delta_Z(V)=\int_0^\infty V(R_Z(a))\,da .
\]

\begin{lemma}\label{c25:lem-delta}
The functions $\delta_Z$ are continuous on
$\mathcal K_0$ for pointwise convergence,
and on $\mathcal K_0$
\[
   \delta_{Z\triangle W}\le\delta_Z+\delta_W,\qquad
                 0\le\delta_Z\le D_*|Z|,\qquad
   \max_{\mathcal K_0}\delta_I=D_*|I|.
\]
Every maximizer $V$ of $\delta_I$ satisfies
$\delta_Z(V)=D_*|Z|$ for all $Z\subseteq I$.
\end{lemma}
\begin{proof}
For a limit before taking the hull,
the integrand is the limit of
$h_{r_j,Z}(\tau_j a)/\tau_j$. It is
nonnegative and nonincreasing, bounded
by \eqref{eq:latpricepeak} when $Z$ is
nonempty, and zero on this half-line
for $Z$ empty. These conditions pass
to the closed convex hull. On this
whole class the integral is continuous
for pointwise convergence. Indeed the
tail has a common integrable bound, and
on a bounded interval the mesh error is
at most the mesh times the common bound
at zero. Thus the integral is uniformly
approximable by finite linear combinations
of evaluations. This proves both
continuity on the hull and
\[
 \delta_Z\big(\lim_{j\to\mathcal F} v_j\big)
         =\lim_{j\to\mathcal F}4^j\Delta_{r_j}(Z).
\]
We conclude from \eqref{eq:latpricedelta}
and \eqref{eq:latpricepeak} that everywhere
on $\mathcal K_0$,
\[
   \delta_{Z\triangle W}\le\delta_Z+\delta_W,\qquad
                 0\le\delta_Z\le D_*|Z|.
\]
By Proposition~\ref{prop:latpricepeak}
the maximum of $\delta_I$ is $D_*|I|$.
Any maximizer attains $D_*|Z|$ for every
$Z$, by applying the two inequalities
to $Z$ and its complement.
\end{proof}

\subsection{Selecting all ordinary volumes at once}
\label{sec:latpriceselect}

\sectionopening{In this subsection, we prove a minimax lemma for affine
functions (Lemma~\ref{lem:latpricemin}) and combine it with
Subsections~\ref{sec:latpricepeak} and~\ref{sec:latpricezoom} to select the
volumes $V_0$ and $V_{v,\epsilon}$, proving
Theorem~\ref{thm:latpricevol}.}

\begin{lemma}\label{lem:latpricemin}
Let $\mathcal K$ be a nonempty compact
convex set, and let $\mathcal T$ be a
collection of real continuous affine
functions on it, closed under addition.
If $\max_{\mathcal K}f\ge0$ for every
$f\in\mathcal T$, then there is
$x\in\mathcal K$ with $f(x)\ge0$ for all
$f\in\mathcal T$.
\end{lemma}
\begin{proof}
Take finitely many $f_1,\ldots,f_m$.
Every nonnegative integer combination
has nonnegative maximum, therefore the
same holds with nonnegative rational
coefficients. The maxima vary
continuously with the coefficients,
since the functions are bounded. Thus
the assertion holds with nonnegative
real coefficients. Minimize
$\sum_i(-f_i)_+^2$ at $x$ and write
$w_i=(-f_i(x))_+$. Choose $y$ with
$\sum_i w_i f_i(y)\ge0$. The derivative
at $x$ towards $y$ is
\[
         -2\left(\sum_i w_i^2+\sum_i w_i f_i(y)\right).
\]
It must be nonnegative. All $w_i$ vanish.
The result follows by compactness and
the finite intersection property.
\end{proof}

\begin{theorem}\label{thm:latpricevol}
Under the gauge hypotheses of
Subsection~\ref{sec:latpriceaxioms} the volume
hypotheses of Subsection~\ref{sec:latvoldata}
hold on the steps with $|I|=4^\ell$,
with common $C_*,D_*>0$. Consequently
these gauge hypotheses suffice for the
conclusion of Theorem~\ref{thm:latcubeinfinite}
along such steps.
\end{theorem}
\begin{proof}
We make three selections.

\proofstep{The auxiliary volume}
Select $V_0\in\mathcal K_0$ by first
maximizing $\delta_I$. Well-order the
full short matrices and then the other
full matrices. In this order successively
maximize the corresponding evaluations
among the remaining points.
At every limit step intersect the
nested nonempty compact sets. The final
set is nonempty by compactness. This
gives \eqref{eq:latvolarea}, using the
singleton estimate on the entire set
$\mathcal K_0$ and Lemma~\ref{c25:lem-delta}.

\proofstep{Rigidity}
Let
$Y_v\in\mathcal K_0$ for $v\in P$. If
\begin{equation}\label{eq:latpricedom}
            |P| V_0(x)\le\sum_{v\in P}Y_v(x)
\end{equation}
for all short full $x$, then each $Y_v$
agrees with $V_0$ on those matrices. If
it holds on all full $x$, they agree
everywhere on the domain. In fact the
first comparison implies the corresponding
one on $\delta_I$, since $R_I(a)$ is
short and full. Each $Y_v$ must attain
the maximum of $\delta_I$. At each of
the subsequent steps for which
\eqref{eq:latpricedom} holds all $Y_v$
already belong to the preceding set, so
no evaluation can be larger and the sum
forces them all to attain the maximum.
The assertion persists at limit steps.

\proofstep{An ordinary volume at each index}
Fix $\epsilon>0$. On
$\prod_{v\in P}\mathcal K_{v,\epsilon}$
take the affine tests
\[
    (W_v)_v\longmapsto\sum_v W_v(x)-|P|V_0(x)
\]
over full matrices $x$. This family is
closed under sums by block additivity.
Each test has a nonnegative maximum by
\eqref{eq:latpricemax} and
\eqref{eq:latpriceprod} applied to
$x_{\tau_j}$ with $\eta=\tau_j\epsilon$.
Indeed in the normalized comparison the
subtracted numbers of rows cancel, and the
auxiliary maximum is at least $V_0(x)$.
By Lemma~\ref{lem:latpricemin} choose
$W_{v,\epsilon}$ making all tests
nonnegative.

\proofstep{Auxiliary upper bounds}
For each chosen $W_{v,\epsilon}$ there
is $Y_{v,\epsilon}\in\mathcal K_0$ with
\begin{equation}\label{eq:latpricecompare}
    W_{v,\epsilon}(x)\le
         Y_{v,\epsilon}(x)+\epsilon\sum_i b_i
\end{equation}
for every full $x$ and every admissible
list of bounds as in \eqref{eq:latpriceupper}.
In fact the tests on $Y_{v,\epsilon}$
arising here are closed under addition
by concatenating the weight lists.
For one test apply \eqref{eq:latpriceupper}
at $\eta=\tau_j\epsilon$ to $x_{\tau_j}$,
which retains the same coefficient bounds.
The comparison matrix is the scaling
of the full matrix with $i$-th row
multiplied by $T^{-\epsilon b_i}$.
Thus \eqref{eq:latpricemax} compares the
ordinary maximum at $x$ with the auxiliary
maximum at this shifted matrix. By the
row rule the latter equals the auxiliary
maximum at $x$ plus $\epsilon\sum_i b_i$.
This proves individual feasibility,
so Lemma~\ref{lem:latpricemin} applies.

For a short full matrix take all $b_i=0$.
The arithmetic mean lower bound and
\eqref{eq:latpricecompare} imply
\eqref{eq:latpricedom} on these matrices
for the $Y_{v,\epsilon}$. Hence they
agree with $V_0$ on them. Therefore so
do the $W_{v,\epsilon}$ by the same
lower bound.

\proofstep{The limit $\epsilon\downarrow0$}
Take an arbitrary sequence
$\epsilon\downarrow0$. Any simultaneous
ultralimit of the $Y_{v,\epsilon}$ along
a free ultrafilter satisfies
\eqref{eq:latpricedom} on all full
matrices by \eqref{eq:latpricecompare},
since each fixed matrix admits finite
bounds independent of $\epsilon$.
By rigidity the ultralimits are all
$V_0$. It follows that $Y_{v,\epsilon}(x)$
tends to $V_0(x)$ for each fixed $x$,
since a sequence staying a positive
distance away would contradict this.
For each $v$ the upper estimate
\eqref{eq:latpricecompare} now gives
$\limsup_{\epsilon\downarrow0} W_{v,\epsilon}(x)
\le V_0(x)$. Subtracting the bounds for
the other members of the finite family
from the mean lower bound gives the
reverse lower limit. Thus
$V_{v,\epsilon}=W_{v,\epsilon}$ has all
the required properties.
\end{proof}

Theorem~\ref{thm:latpricevol} converts gauge
inequalities into an arithmetic family of
additive volumes. The existence of gauges
with all the required properties, including
\eqref{eq:latpricepositive}, is a separate
problem.

\section{Exchange bounds from integer tests}\label{sec:latexchange}

\sectionopening{In this section, we prove a strict inequality for an exchange of two
blocks of coordinates by bounded integer linear forms. By Theorem~\textup{(XQ)} of
Subsection~\ref{xq:sec} we obtain the square and rectangle exchange bounds
(Corollaries~\ref{cor:latabssquare} and~\ref{cor:latabsrect});
Theorem~\ref{xq:compare}, Corollary~\ref{xq:swap} and
Proposition~\ref{prop:latnetlower} give a version in which the number of
auxiliary coordinates grows, and Theorem~\ref{thm:latnetmerge} passes from
permutations to partial exchanges.}

\subsection{A lower bound for approximate separation by integer tests}
\label{sec:latabsprice}

\sectionopening{In this subsection, we introduce tests by bounded integer
linear forms, with bound growing at an adjustable exponential rate, and
compare them with approximate rational spans
(Lemma~\ref{lem:latabshull}); an exact restriction of tensors is
insufficient for the comparisons of
Subsections~\ref{sec:latabsrect}--\ref{sec:latnetmerge}. The strict
inequality is derived using Theorem~\textup{(XQ)} of
\S\ref{xq:hyp}, a lower bound for near spans of thin squares over $\Q$; this
theorem is used only in the construction considered here.}

\paragraph{Two forms of approximation.}
Let $\mathcal F$ be a finite set of integer
vectors in $\Z^D$ and let $Y\in\Z^D$.
For $H\ge1$ say that $Y$ passes the tests
of size $H$ if
\begin{equation}\label{eq:latabshull}
   \ell\in\Z^D,\quad \|\ell\|_\infty\le H,\quad
   \ell\cdot F=0\quad(F\in\mathcal F)
               \quad\Longrightarrow\quad \ell\cdot Y=0 .
\end{equation}
For $\epsilon>0$ put
\[
 \mathcal N_\epsilon(\mathcal F)
  =\operatorname{span}_{\Q}
     \left\{Z\in\Z^D:
        \exists\,U\in\operatorname{span}_{\R}\mathcal F,\
        \|Z-U\|_\infty\le\epsilon\right\}.
\]
If $Y\in\mathcal N_\epsilon(\mathcal F)$ and
$DH\epsilon<1$, then $Y$ passes the tests
of size $H$: for each such $Z$ and $U$,
$\ell\cdot Z=\ell\cdot(Z-U)\in\Z$ and
$|\ell\cdot(Z-U)|\le DH\epsilon<1$.

\begin{lemma}\label{lem:latabshull}
Suppose $Y$ passes \eqref{eq:latabshull},
$h=\lfloor H\rfloor$, $0<\epsilon<1/2$,
and
\[
            4h\epsilon^2>D\log(2h+1).
\]
For every real $t$ there are
$U\in\operatorname{span}_{\R}\mathcal F$
and $Z\in\Z^D$ with
$\|tY-U-Z\|_\infty<\epsilon$.
In particular $Y\in\mathcal N_{3\epsilon}(\mathcal F)$.
\end{lemma}
\begin{proof}
\proofstep{A Fourier average}
The period-one polynomial
$K(x)=\cos^{2h}(\pi x)$ has nonnegative
Fourier coefficients supported in
$[-h,h]$. Its constant term is
$4^{-h}\binom{2h}h\ge1/(2h+1)$, by the
binomial expansion and maximality of
the middle coefficient. Average the
nonnegative function
\[
 \prod_{i=1}^D K\left(tY_i-
             \sum_{F\in\mathcal F}u_F F_i\right)
\]
over the unit cube of the $u_F$.
Orthogonality kills all frequencies
except those annihilating every $F$,
since the coordinates of $F$ are integral.
At each surviving frequency the phase is
one by \eqref{eq:latabshull}. Thus the
average is at least $(2h+1)^{-D}$.
If the distance to an integer is at least
$\epsilon$ in some coordinate, its factor
is at most $e^{-4h\epsilon^2}$, by
$1-\sin^2(\pi x)\le e^{-\sin^2(\pi x)}$
and concavity of sine on $[0,\pi/2]$.
This would contradict the average if it
happened at all points of the cube.

\proofstep{Approximation of $Y$}
Apply this approximation at $t=i/N$ for
$0\le i\le N$, choosing $N$ with
$\|Y\|_\infty/N<\epsilon$. At the endpoints
use $Z_0=0$ and $Z_N=Y$ with zero real
part $U$. Each difference $Z_{i+1}-Z_i$
is within $3\epsilon$ of $U_i-U_{i+1}$.
Their sum is $Y$.
\end{proof}

The order in which the constants are
chosen matters. For example, in dimension $D=k^2$, let
$F_i=e_i-2e_{i+1}$ for $1\le i<D$ and
$Y=e_D$. All integral annihilators are
multiples of $(2^{D-1},2^{D-2},\ldots,1)$.
Thus for any fixed $C>0$ the tests of
size $e^{Ck}$ are passed for all sufficiently
large $k$, although this annihilator still
separates $Y$ from the span over $\Q$ and
modulo every prime.

\paragraph{Prices from Theorem~\textup{(XQ)}.}
The comparisons below need a functional on classes of $0/1$ arrays
(relations) that is
nonnegative, additive under products, monotone under restriction, and large
on the crossing array. Such functionals are produced in
Theorems~\ref{xq:square} and~\ref{xq:exists-rows} from
Theorem~\textup{(XQ)} of \S\ref{xq:hyp}, a statement about near spans of
thin squares over $\Q$. We apply \cite[Theorem~27.275]{LiuCover} throughout this argument.

\subsection{The square and rectangle exchange bounds}
\label{sec:latabsrect}

\sectionopening{In this subsection, we give two applications of
Theorem~\textup{(XQ)}, through the tests of
Subsection~\ref{sec:latabsprice}: the square bound
(Corollary~\ref{cor:latabssquare}) and the rectangle bound
(Corollary~\ref{cor:latabsrect}), the latter via
Proposition~\ref{prop:latnetlower} of Subsection~\ref{sec:latnet}.}

In each case a
wire between two points corresponds to
one summation index shared by those two
points. Specifically, for each point take
a matrix whose columns are indexed by
the incident indices and whose rows are
indexed by the coordinates at that point.
Applying these local matrices to the wire
product multiplies the corresponding
entries and sums over all choices of the
shared indices.

\paragraph{The square with small diagonal indices.}
Let $S$ be the corners of a unit square in
cyclic order, and put $N=2^k$. Write
\[
        Y(x_1,x_2,x_3,x_4)
                =\mathbf1_{x_1=x_3}\mathbf1_{x_2=x_4}
                     \qquad(1\le x_j\le N).
\]
For $\delta>0$ allow integer arrays $F$ made
from six wires, one per unordered pair of
corners, by local matrices with entries
zero and one. For some $\theta\in[0,1]$
which may vary with $F$, let the sizes on
the four sides, in order, be at most
\[
    2^{(\theta+\delta)k},\
    2^{(1-\theta+\delta)k},\
    2^{(\theta+\delta)k},\
    2^{(1-\theta+\delta)k}
\]
and both diagonal sizes at most $2^{\delta k}$.
A zero size just gives the zero array and
can be omitted.

\begin{corollary}\label{cor:latabssquare}
Apply Theorem~\textup{(XQ)} with constants $\delta,\gamma$. For arbitrarily
large $k$ and every family $\cF$ of at most $2^{\delta k}$ arrays as above
(six wires, local $0/1$ matrices, side sizes
$2^{(\theta+\delta)k},2^{(1-\theta+\delta)k},2^{(\theta+\delta)k},2^{(1-\theta+\delta)k}$
with $\theta\in[0,1]$ depending on the array, diagonal sizes at most
$2^{\delta k}$),
\[
             Y\notin\mathcal N_{2^{-\gamma k}}(\mathcal F).
\]
\end{corollary}
\begin{proof}
Such an array is a $\delta$-thin square at scale $k$: the six wire sizes are
the dimensions $(ab,bc,cd,da,ac,bd)$ of Definition~\ref{b1:def-square} and the
four local matrices are the Boolean $A,B,C,D$. The statement is
Theorem~\textup{(XQ)}.
\end{proof}

\paragraph{Two layers of matrices.}
Put four points $A,B,A',B'$ at
$(0,0),(\rho,0),(0,1),(\rho,1)$ respectively,
where $\rho>0$. On source pairs
$(i,a),(j,b)$ and target pairs $(i',a'),(j',b')$
in $\{1,\ldots,2^k\}\times\{1,\ldots,n\}$
consider the integer matrix $Y$ for
\[
             ((i,a),(j,b))\longmapsto
                    ((j,a),(i,b)).
\]
View the four matrix indices as separate
tensor coordinates, in the displayed
placement. Its two crossing wires have
size $2^k$, its two vertical wires size $n$.

Say that an integer matrix $F$ in these
coordinates has a two-layer factorization
of sizes $p,q,s,s'$ if $F=OU$, where
\[
     U=\sum_{l=1}^s U_l^A\otimes U_l^B,\qquad
     O=\sum_{l'=1}^{s'} O_{l'}^{A'}\otimes O_{l'}^{B'} .
\]
Here the matrices are integral, the target
spaces of the two parts of $U$ have
dimensions $p,q$, and the two parts of
$O$ have these source dimensions.
All four sizes are positive. The summation
indices $l,l'$ are horizontal wires, the
two intermediate indices are vertical
wires. The four local matrices give a
restriction with price
\[
                   \log(pq)+\rho\log(ss').
\]

\begin{corollary}\label{cor:latabsrect}
Apply Theorem~\textup{(XQ)} with constant $\delta$, and let
$c_0=(\delta/2)^3\log2/288$. Fix $0<\rho\le1$ and $x\in\R$. Suppose for a fixed
$B>0$ and every $C>0$, $\delta'>0$, for \emph{all sufficiently large} $k$:
\begin{enumerate}
\item for some $1\le n\le e^{Bk}$ and $\#\mathcal F\le e^{\delta' k}$, the
exchange matrix $Y$ passes \eqref{eq:latabshull} with $H=e^{Ck}$;
\item each $F\in\mathcal F$ admits a two-layer factorization with
$pqss'\le e^{Bk}$, all local entries of modulus at most $e^{Bk}$, and
$\log(pq)+\rho\log(ss')\le(2\log2+x)k+2\log n+\delta' k$.
\end{enumerate}
Then $x\ge c_0\rho^2$.
\end{corollary}
\begin{proof}
Here $Y=D_2^{\otimes k}\otimes W_n$ in the notation of \S\ref{sec:latnet}, and
(1)--(2) is $\mathsf S^\natural_{\rho,\rho}(D_2;2\log2+x)$ with weights
$(1,\rho,\rho)$. Apply the lower bound proved there (see \S\ref{sec:latnet},
Proposition~\ref{prop:latnetlower}).
\end{proof}

Thus a quadratic exchange bound holds
for bounded integer tests, with an
explicit but extremely small constant;
the sharp constant
$2\log2(\sqrt{1+\rho^2}-1)$ of the
Euclidean picture is not obtained by
this route. No inference from such tests
to an exact linear span over any field
was used. A construction of compatible
ranks, heights and charge flags from a
family of such inequalities is a further
step.

\subsection{Integer tests at the coefficient scale}
\label{sec:latnet}

\sectionopening{In this subsection, we prove a version of the exchange
obstruction of Subsection~\ref{sec:latabsrect} in which the number of
auxiliary coordinates grows with a second parameter, as needed for the
construction of gauges in Section~\ref{sec:latranks}
(Theorem~\ref{xq:compare}, Corollary~\ref{xq:swap},
Proposition~\ref{prop:latnetlower}). The precision of integer tests may
be increased by any fixed power of a logarithm; this changes little at
the arithmetic places since $(1+\log D)^d/D\to0$ for each fixed $d$.
Subsection~\ref{sec:latnetmerge} uses these results.}

In this and subsequent subsections $D$
is the factorial index of the one-block
coefficients, no longer the dimension in
Lemma~\ref{lem:latabshull}. Write
\[
                 L=1+\log D.
\]
All eventual assertions in $D,k$ mean
for all sufficiently large $D$ through
factorials, then for all sufficiently
large integers $k$ depending on $D$.

\paragraph{Testing products.}
For a field $K$ of characteristic zero
use \eqref{eq:latabshull} with $Y\in K^a$,
retaining integer tests and
integer approximating vectors. Denote
this condition by
$Y\prec_H\mathcal F$. It is linear in
the target for fixed $\mathcal F$.
If $M$ is an integer matrix and every
column has sum of absolute values at
most $c\ge1$, then
\[
       Y\prec_{cH}\mathcal F
         \quad\Longrightarrow\quad
       MY\prec_H M\mathcal F .
\]
Indeed one pulls the test back by the
transpose. We also need a product result
in which the entries of the targets need
no bounds.

\begin{lemma}\label{lem:latnetprod}
Let $m\ge2$ be an integer. Suppose the
dimensions $a,b$ and the absolute values
of all the entries of
$\mathcal F\subset\Z^a,\ \mathcal G\subset\Z^b$
are at most $m$, with both families finite.
For $Y\in K^a,W\in K^b$ one has
\[
 Y\prec_{m^{20}}\mathcal F,\quad
 W\prec_{m^{20}}\mathcal G
   \quad\Longrightarrow\quad
 Y\otimes W\prec_m
           \{F\otimes G:F\in\mathcal F,\ G\in\mathcal G\}.
\]
\end{lemma}
\begin{proof}
\proofstep{Reduction to bounded real parts}
Expand $Y$ in a basis over $\Q$ of
the span of its entries and clear
denominators in each coordinate vector.
This expresses $Y$ as a $K$-linear
combination of integer vectors passing
the same tests, by linear independence.
Apply Lemma~\ref{lem:latabshull} to each,
with $h=m^{20}$ and
$\epsilon=m^{-6}/3$. Indeed
$4m^8/9>m\log(3m^{20})$ for $m\ge2$,
as is seen at $2$ and by differentiating
after division by $m$. Thus $Y$ is a
$K$-linear combination of integer vectors
$Z$ with
\[
     \|Z-U\|_\infty\le m^{-6},\qquad
     U\in\operatorname{span}_{\R}\mathcal F.
\]
Choose a basis of the real span from
$\mathcal F$. Subtract from both $Z,U$
the combination with coefficients the
nearest integers to those of $U$ in
this basis, and keep the basis vectors
themselves as additional generators.
Now we may impose $\|U\|_\infty\le m^2/2$,
since the basis has at most $m$ elements.
Treat $W$ in the same way.

\proofstep{The product}
For any two resulting pairs $(Z,U)$,
$(Z',U')$ the integer test in the
conclusion vanishes on $U\otimes U'$.
Its value on $Z\otimes Z'$ is an integer
of absolute value at most
\[
       m^3(m^2m^{-6}+m^{-12})<1,
\]
by expanding about the two real vectors.
This proves the assertion by bilinearity.
\end{proof}

\paragraph{Prices with a growing size allowance.}
Use the two-layer factorizations of
Subsection~\ref{sec:latabsrect} on arbitrary
finite source and target sets at the four
points. For nonnegative weights
$(\tau,\rho,\rho')$ the price is now
\begin{equation}\label{eq:latnetprice}
      \tau\log(pq)+\rho\log s+\rho'\log s' .
\end{equation}
The size bound $b$ requires $pqss'\le b$
and all local entries at most $b$ in
absolute value. In particular every
entry of the resulting array has absolute
value at most $b^5$.

Use $W_m$ for the product of two
straight wires of size $m$, from $A$ to
$A'$ and from $B$ to $B'$, and $D_m$
for the two crossed wires of size $m$.
Thus $W_m$ is the identity on two
blocks of coordinates and $D_m$ is the
exchange. Tensor products combine these
blocks separately at each point. For any fixed integer
array $Y$ write
\[
             \mathsf S_{\rho,\rho'}(Y;x)
\]
if there is $B\ge1$ such that for
\emph{every} integer $d\ge1$, real
$C\ge1$ and $\xi>0$, eventually in $D,k$
there are $1\le m\le e^{BLk}$ and a
finite family $\mathcal F$ with
\begin{align}
   Y^{\otimes k}\otimes W_m
     &\prec_{\exp(C L^d k)}\mathcal F,
             &\#\mathcal F &\le e^{\xi k},       \label{eq:latnetS}\\
   \text{price of each factorization}
     &\le kx+2\log m+\xi k,
             &\text{size bound}&=e^{BLk}.       \label{eq:latnetSB}
\end{align}
Here each member must have such a
factorization with $\tau=1$.
Increasing $x$ or decreasing either
horizontal weight preserves the assertion.
Identity wires also permit increasing
the common spare $m$ to any specified
integer $m'\ge m$ of size $e^{O(Lk)}$,
with a fixed implied constant. Tensor
with $W_{\lceil m'/m\rceil}$, and keep
$m'$ matching coordinates on both sides
of each vertical wire. This increases
price by at most $2\log(m'/m)+2\log2$.
The local entry bound is unchanged, and
on tests the transpose of this operation
multiplies the size of the test by at
most $\lceil m'/m\rceil^2$. This is
absorbed by increasing $C$ by a fixed
constant, and the constant increase of
price by starting with $\xi/2$.

\paragraph{The frozen condition.}
For a fixed integer array $Y$ write $\mathsf S^\natural_{\rho,\rho'}(Y;x)$ if
there is $B\ge1$ such that for every $C\ge1$ and $\xi>0$, for \emph{all}
sufficiently large $k$, there are $1\le m\le e^{Bk}$ and a finite family $\cF$
with
\[
 Y^{\otimes k}\otimes W_m\prec_{e^{Ck}}\cF,\qquad \#\cF\le e^{\xi k},
\]
each member having a two-layer factorization with $\tau=1$, size bound
$e^{Bk}$ and price at most $kx+2\log m+\xi k$. This is
$\mathsf S_{\rho,\rho'}(Y;x)$ with the factorial index frozen. It implies
$\mathsf S_{\rho,\rho'}(Y;x)$ with the same $B$: at each $D$ apply it with
$C$ replaced by $CL^d$, and use $e^{Bk}\le e^{BLk}$. The converse is not
claimed.

We use the four points of \S\ref{sec:latabsrect} as $[4]$ via
$A\mapsto0$, $B\mapsto1$, $B'\mapsto2$, $A'\mapsto3$. Thus $w_{03}$, $w_{12}$
are the vertical wires, $w_{01}$ the lower horizontal wire, $w_{32}$ the
upper horizontal wire, and $w_{02}$, $w_{13}$ the crossed wires.

\emph{Four-point form.} Let $F$ be an integer matrix with source
$\mathcal A\times\mathcal B$ and target $\mathcal A'\times\mathcal B'$. Put
$\Sigma=\mathcal A\sqcup\mathcal B\sqcup\mathcal B'\sqcup\mathcal A'$, with the
parts $\Sigma_0=\mathcal A$, $\Sigma_1=\mathcal B$, $\Sigma_2=\mathcal B'$, $\Sigma_3=\mathcal A'$.
The \emph{four-point form} of $F$ is the array $F^\square\colon \Sigma^{[4]}\to\Z$
given by $F^\square(x)=F\bigl((x_3,x_2),(x_0,x_1)\bigr)$ if $x_i\in \Sigma_i$ for
all $i$, and $F^\square(x)=0$ otherwise. The map $F\mapsto F^\square$ is linear
and injective. For $\varphi\colon \Sigma^{[4]}\to\Z$ let $\varphi'$ be its restriction to
$\prod_i\Sigma_i$, regarded as a matrix. Then $\varphi\cdot F^\square=\varphi'\cdot F$ and
$\|\varphi'\|_\infty\le\mass(\varphi')\le\mass(\varphi)$. For a $0/1$ matrix
$Y=\ind r$ with $r$ nonempty, $Y^\square=\mathrm{quad}(r)^\flat$, where
$\mathrm{quad}(r)=(\Sigma,\{x:x_i\in \Sigma_i\ \forall i,\ ((x_3,x_2),(x_0,x_1))\in r\})$.
We write $\cl Y$ for its class. (If instead each point uses the product
set $\mathcal A\times\mathcal B\times\mathcal B'\times\mathcal A'$ and
uses its own component, the class is the same. One direction is the
restriction to $\Sigma_i$ followed by the pull $a\mapsto(a,\text{fixed elements})$.
The other is the pull along the projection to the own component.)

\begin{lemma}[Tests and spanning]\label{xq:tests}
Let $\cF\subset\Z^I$ be finite, $\mathcal D=|I|$, $Y\in\Z^I$. If
$Y\prec_H\cF$ then $Y$ is $(H,\#\cF)$-spanned by membership in $\cF$.
Conversely if $Y$ is $(H,M)$-spanned via a family $\cG$, then $Y\prec_h\cG$
with $h=\lfloor H/\mathcal D\rfloor$; if moreover $h\ge(3\mathcal D)^7$, then
$Y\in\cN_{1/\mathcal D}(\cG)$.
\end{lemma}

\begin{proof}
$\|\ell\|_\infty\le\mass(\ell)\le\mathcal D\|\ell\|_\infty$ gives the first two
assertions. For the last apply Lemma~\ref{lem:latabshull} with
$\epsilon=1/(3\mathcal D)$. Then $4h\epsilon^2>\mathcal D\log(2h+1)$, because
the function
\[
 h\longmapsto\frac{4h}{9\mathcal D^2}-\mathcal D\log(2h+1)
\]
is positive at $h=(3\mathcal D)^7$ and increasing for $h\ge(3\mathcal D)^7$.
\end{proof}

\begin{lemma}[Grid]\label{xq:grid}
Let $p$ be a price for $\Bldq$ on $\cS(P)$, $w_1,\dots,w_J\in\cS(P)$,
$t\in\cS(P)$, and $b\ge1$, $\Delta,y\in\R$. Suppose that for every $H\ge0$ and every
$M>1$, for all large $k$,
$\Made(b^k,H^k,M^k,t^k,\cG_k)$ with
\[
 \cG_k=\Bigl\{\textstyle\prod_jw_j^{h_j}:\ h_j\in\N,\ h_j\le\Delta k,\
   \sum_jh_jp(w_j)\le yk\Bigr\}.
\]
Then $p(t)\le y$.
\end{lemma}

\begin{proof}
Put $\varpi=\sum_jp(w_j)\ge0$.

\proofstep{$y\ge0$}
Take $H=1$, $M=2$, $k\ge1$ large and a relation $T$ with
$\cl T=t^k$, $T^\flat(x)=1$. If no array had $\cE_{b^k,\cG_k}$, the test
$\ell=\ind{\cdot=x}$ (mass $1$) would vanish on the empty family but not on $T^\flat$.
So $\cG_k\ne\emptyset$, and $yk\ge\sum_jh_jp(w_j)\ge0$.

\proofstep{Key estimate}
Let $m\ge1$ and
$\cH=\{\prod_jw_j^{n_j}:n_j\le\lceil\Delta\rceil m+1\}\cap\{r:p(r)\le ym+\varpi\}$,
a finite set. We claim $\Bldq(t^m,\cH)$ with bound $b^m$. Given $H$ and
$M>1$, apply the hypothesis with $H^{1/m}\ge0$ and $M^{1/m}>1$ at exponent $mk$:
for large $k$, $\Made(b^{mk},H^k,M^k,(t^m)^k,\cG_{mk})$. Each
$\prod_jw_j^{h_j}\in\cG_{mk}$ satisfies
$\prod_jw_j^{h_j}\le\bigl(\prod_jw_j^{n_j}\bigr)^k$ with
$n_j=\lfloor h_j/k\rfloor+1\le\lceil\Delta\rceil m+1$ (as $\mathbf1\le w_j$), and
$\sum_jn_jp(w_j)\le\sum_j(h_j/k)p(w_j)+\varpi\le ym+\varpi$. By
\ref{xq:S-mono}, $\Made(b^{mk},H^k,M^k,(t^m)^k,\{r^k:r\in\cH\})$. The
building property with $x=ym+\varpi\ge0$ gives
$m\,p(t)=p(t^m)\le ym+\varpi$. Letting $m\to\infty$, $p(t)\le y$.
\end{proof}

\begin{lemma}[Spare]\label{xq:spare}
For $Y=\ind r$ as above, $k\ge1$ and $m\ge1$, the matrix $Y^{\otimes k}\otimes W_m$
is $\ind{r'}$ for a nonempty $r'$, and
$\cl{(Y^{\otimes k}\otimes W_m)}=\ell_{03}([m])\,\ell_{12}([m])\,\cl Y^{k}$.
\end{lemma}

\begin{proof}
$r'$ consists of the pairs whose two spare indices at $A,A'$ agree, whose two
spare indices at $B,B'$ agree, and whose $k$ components lie in $r$. Both
inequalities between the two relations are pulls along the obvious
rearrangements of coordinate sets.
\end{proof}

\begin{lemma}[Two-layer factorizations as bounded cycle nets]\label{xq:ladder}
Let $F$ be an integer matrix with source $A\times B$ and target $A'\times B'$
with a two-layer factorization of sizes $p,q,s,s'$, all local entries of
modulus at most $N$ and $pqss'\le N$, $N\ge1$. Put
$\alpha=\lceil\lgb\min(p,|A|s)\rceil$, $\beta=\lceil\lgb\min(q,|B|s)\rceil$,
$\sigma=\lceil\lgb s\rceil$, $\sigma'=\lceil\lgb s'\rceil$. Then there is a
relation $R$ on $[4]$ with
$\cl R\le w_{03}^\alpha w_{12}^\beta w_{01}^\sigma w_{32}^{\sigma'}$ and
$F^\square\preceq_{N^5}R^\flat$. Moreover
\[
 \alpha\le\lgb|A|+\sigma+1,\quad \beta\le\lgb|B|+\sigma+1,\quad
 \alpha+\beta+\sigma+\sigma'\le4(\lgb N+1),
\]
\[
 \alpha+\beta+\rho\sigma+\rho'\sigma'\le
   \frac{\log(pq)+\rho\log s+\rho'\log s'}{\log 2}+2+\rho+\rho' .
\]
\end{lemma}

\begin{proof}
\proofstep{The net}
Write $F=OU$ with
\[
 U\bigl((i,j),(a,b)\bigr)=\sum_{l\le s}U^A_l(i,a)\,U^B_l(j,b),\qquad
 O\bigl((a',b'),(i,j)\bigr)=\sum_{l'\le s'}O^{A'}_{l'}(a',i)\,O^{B'}_{l'}(b',j),
\]
for $i\in[p]$, $j\in[q]$. All entries of the four families have modulus at
most $N$. Then
\begin{equation}\label{xq:eq-net}
 F\bigl((a',b'),(a,b)\bigr)=\sum_{i,j,l,l'}
   U^A_l(i,a)\,U^B_l(j,b)\,O^{B'}_{l'}(b',j)\,O^{A'}_{l'}(a',i).
\end{equation}
Regard this as a cycle net on $[4]$. Point $0$ (coordinate $a$) carries the indices
$i$ (on $w_{03}$) and $l$ (on $w_{01}$), with factor $U^A_l(i,a)$. Point $1$
(coordinate $b$) carries $j$ (on $w_{12}$) and $l$, with factor $U^B_l(j,b)$.
Point $2$ (coordinate $b'$) carries $j$ and $l'$ (on $w_{32}$), with factor
$O^{B'}_{l'}(b',j)$. Point $3$ (coordinate $a'$) carries $i$ and $l'$, with factor
$O^{A'}_{l'}(a',i)$. Each index occurs at exactly the two endpoints of its
wire. The index sets are $I_{03}=[p]$, $I_{12}=[q]$, $I_{01}=[s]$,
$I_{32}=[s']$.

\proofstep{Narrowing at $A$}
Suppose $p>|A|s$. In \eqref{xq:eq-net} the index $i$
occurs only in the factors at points $0$ and $3$. Replace $I_{03}=[p]$ by
$A\times[s]$, with new index $\iota=(\hat a,\lambda)$, and put
\[
 \tilde U^A_l\bigl((\hat a,\lambda),a\bigr)=\ind{\hat a=a}\ind{\lambda=l},\qquad
 \tilde O^{A'}_{l'}\bigl(a',(\hat a,\lambda)\bigr)=\sum_{i\le p}U^A_\lambda(i,\hat a)\,O^{A'}_{l'}(a',i).
\]
For all $a,a',l,l'$,
\[
 \sum_{(\hat a,\lambda)}\tilde U^A_l\bigl((\hat a,\lambda),a\bigr)\,
   \tilde O^{A'}_{l'}\bigl(a',(\hat a,\lambda)\bigr)
 =\tilde O^{A'}_{l'}\bigl(a',(a,l)\bigr)
 =\sum_{i\le p}U^A_l(i,a)\,O^{A'}_{l'}(a',i).
\]
The right side is the sum over $i$ of the two factors of \eqref{xq:eq-net}
that involve $i$. So the new net has the same value. The new factor at $0$
is $0/1$ and needs only the coordinate $a$ and the index $l$, which point $0$
carries. The new factor at $3$ satisfies
$|\tilde O^{A'}_{l'}|\le p\cdot N\cdot N\le N^3$, since $p\le pqss'\le N$.
The new index set has size $|A|s<p$. The factors at points $1$ and $2$ are
unchanged.

\proofstep{Narrowing at $B$}
Suppose $q>|B|s$. The index $j$ occurs only in the
factors at points $1$ and $2$. Neither of them was changed by the narrowing
at $A$: the factor at $3$ carries $i$ and $l'$, not $j$. Do the same
construction with $B$, $U^B$, $O^{B'}$, $j$ in place of $A$, $U^A$,
$O^{A'}$, $i$. Replace $I_{12}=[q]$ by $B\times[s]$, with new index $(\hat b,\lambda)$, the factor at $1$ by
$\ind{\hat b=b}\ind{\lambda=l}$, and the factor at $2$ by
$\sum_{j\le q}U^B_\lambda(j,\hat b)O^{B'}_{l'}(b',j)$, of modulus at most
$qN^2\le N^3$, since these are original entries. The factors at $0$ and $3$,
in particular the possibly narrowed factor at $3$, are untouched.

\proofstep{After narrowing}
Every factor has modulus at most $N^3$. Each index set
is at most its old size. The two index sets at a point have product at most
$\max(ps,qs,ps',qs')\le N$.

\proofstep{Restriction}
Enlarge each index set to the next power of two, with zero
factors on the new indices. The enlarged sizes are $2^\alpha,2^\beta,2^\sigma,
2^{\sigma'}$, because $|I_{03}|=\min(p,|A|s)$ (narrowing applied exactly when
$p>|A|s$), and likewise for $I_{12}$. Let $C$ be the cycle relation in the
proof of Lemma~\ref{xq:exists-net}: coordinate set the pairs of indices, array the
indicator that the indices on each wire agree at its two ends. Then
$\cl C=w_{03}^\alpha w_{12}^\beta w_{01}^\sigma w_{32}^{\sigma'}$ by
Lemma~\ref{xq:link-basic}(c),(d). At point $r$ the coordinate of $F^\square$ is $x_r$,
and a coordinate of $C$ is a pair $(g,h)$ of indices. Put
$M_r(x_r,(g,h))$ equal to the factor of point $r$ at $(x_r,g,h)$, or $0$ if
$x_r\notin\Sigma_r$. Then
\[
 \sum_{c\in(\text{coordinate set of }C)^{[4]}}\prod_rM_r(x_r,c_r)\,C^\flat(c)
\]
is the net with all indices summed, that is, $F^\square(x)$ by
\eqref{xq:eq-net}. The maximum absolute row sum of $M_r$ is at most the number of pairs with a
nonzero factor times $N^3$, so at most $N\cdot N^3\le N^5$. The added indices
contribute $0$. Hence $F^\square\preceq_{N^5}C^\flat$, and $R:=C$ satisfies
the claim.

\proofstep{Counting}
The bounds on $\alpha,\beta$ use
$\lgb(|A|s)\le\lgb|A|+\sigma$; the third uses $pqss'\le N$; the last adds the
four ceilings.
\end{proof}

\begin{theorem}[Comparison]\label{xq:compare}
Let $Y=\ind r$ with $r\ne\varnothing$ be a $0/1$ matrix with source $A\times B$ and target $A'\times B'$,
let $p$ be a price for $\Bldq$ on $\cS([4])$, and let $\ell,u,v,\rho,\rho'\ge0$
with
\[
 p(w_{03})=\ell+u,\quad p(w_{12})=\ell+v,\quad p(w_{01})+u+v\le\ell\rho,\quad
 p(w_{32})\le\ell\rho' .
\]
If $\mathsf S^\natural_{\rho,\rho'}(Y;x)$, then
$p(\cl Y)\le\ell x/\log2+u\lgb|A|+v\lgb|B|$.
\end{theorem}

\begin{proof}
Let $c$ be the size constant of $\mathsf S^\natural_{\rho,\rho'}(Y;x)$, fix $\varepsilon>0$, choose
$\eta>0$ with $\ell\eta<\varepsilon/2$, and fix $d_0\in\N$ with
$d_0\ge c/\log2$. Since $p(\mathrm{cyc}(d_0,0)\cdot\cl Y)=d_0(2\ell+u+v)+p(\cl Y)$
(with $\mathrm{cyc}(d_0,0)=(w_{03}w_{12})^{d_0}$), it suffices to prove
\begin{equation}\label{xq:eq-target}
 p\bigl(\mathrm{cyc}(d_0,0)\cdot\cl Y\bigr)\le y:=
 \frac{\ell x}{\log2}+u\lgb|A|+v\lgb|B|+\varepsilon+d_0(2\ell+u+v),
\end{equation}
and let $\varepsilon\to0$. Apply Lemma~\ref{xq:grid} with
$(w_1,\dots,w_4)=(w_{03},w_{12},w_{01},w_{32})$, bound $b=e^{5c}$,
$\Delta=5d_0+4$ and this $y$. Fix $H\ge0$ and $M>1$.

\proofstep{(i) Tests}
Apply $\mathsf S^\natural$ with $C\ge\max(1,\log^+H)$ and
$\xi=\min(\log M,\eta\log2)$. For all large $k$ this gives $m\le e^{ck}$ and
$\cF$ with $Y^{\otimes k}\otimes W_m\prec_{e^{Ck}}\cF$ and
$\#\cF\le e^{\xi k}\le M^k$. Put $Y_k=Y^{\otimes k}\otimes W_m$ and
$G=Y_k^\square$. We claim that $G$ is $(H^k,M^k)$-spanned by
$\{F^\square:F\in\cF\}$. Let $\varphi\colon\Sigma^{[4]}\to\Z$ with $\mass(\varphi)\le H^k$ and
$\varphi\cdot F^\square=0$ for all $F\in\cF$. With $\varphi'$ as in the
four-point paragraph, $\varphi'\cdot F=0$ for all $F$, and
$\|\varphi'\|_\infty\le H^k\le e^{Ck}$. So $\varphi'\cdot Y_k=0$ by the definition of $\prec_{e^{Ck}}$ (integer forms with
entries bounded by $e^{Ck}$; compare Lemma~\ref{xq:tests}). Hence
$\varphi\cdot G=\varphi'\cdot Y_k=0$. By Lemma~\ref{xq:spare}, $Y_k=\ind{r'}$ with
$\cl{Y_k}=\ell_{03}([m])\,\ell_{12}([m])\,\cl Y^k$.

\proofstep{(ii) Members}
Let $\lambda=\lfloor\lgb m\rfloor$. Then $2^\lambda\le m$,
$\lambda\le\lgb m<\lambda+1$, and $\lambda\le ck/\log2\le d_0k$. Put
$m'=d_0k-\lambda\ge0$. Each $F\in\cF$ has a two-layer factorization with size
bound $N=e^{ck}$ and price at most $kx+2\log m+\xi k$, with sources
$A^k\times[m]$, $B^k\times[m]$ and targets $A'^k\times[m]$, $B'^k\times[m]$.
By Lemma~\ref{xq:ladder} there is a relation $R_F$ with
$F^\square\preceq_{N^5}R_F^\flat$,
$\cl{R_F}\le w_{03}^{\alpha}w_{12}^{\beta}w_{01}^{\sigma}w_{32}^{\sigma'}$
(exponents depending on $F$), and
\[
 \alpha\le k\lgb|A|+\lgb m+\sigma+1,\quad\beta\le k\lgb|B|+\lgb m+\sigma+1,\quad
 \alpha+\beta+\rho\sigma+\rho'\sigma'\le\frac{kx+\xi k}{\log2}+2\lgb m+2+\rho+\rho'.
\]
(Insert $\log(pq)+\rho\log s+\rho'\log s'\le kx+2\log m+\xi k$ into the last
bound of Lemma~\ref{xq:ladder}, and $|A^k\times[m]|=|A|^km$ into the first.)

\proofstep{Multiplication by $\mathrm{cyc}(m',0)$}
Let $Q$ be the relation on $[4]$ with
coordinate set $V=\{0,1\}^{m'}\times\{0,1\}^{m'}$ whose array is the indicator that
the first components at $0,3$ agree and the second components at $1,2$ agree.
By Lemma~\ref{xq:link-basic}(c), $\cl Q=w_{03}^{m'}w_{12}^{m'}=\mathrm{cyc}(m',0)$.
For any relation $T$ on $[4]$, $(Q\cdot T)^\flat=Q^\flat\otimes T^\flat$ on
$(V\times L_T)^{[4]}$. The linear map $\Psi\colon g\mapsto Q^\flat\otimes g$
has, at the row $x=(x^1,x^2)$, the single entry $Q^\flat(x^1)\in\{0,1\}$ in the
column $x^2$, so its rows have mass at most $1$. By \ref{xq:S-lin} with $c=1$
and (i), $Q^\flat\otimes G=(Q\cdot\mathrm{quad}(r'))^\flat$ is
$(H^k,M^k)$-spanned by $\{Q^\flat\otimes F^\square:F\in\cF\}$. By
Definition~\ref{xq:res} (last sentence, $u=Q^\flat$),
$F^\square\preceq_{N^5}R_F^\flat$ gives
$Q^\flat\otimes F^\square\preceq_{N^5}Q^\flat\otimes R_F^\flat=(Q\cdot R_F)^\flat$.
So every spanning array has $\cE_{N^5,\cR}$ with
$\cR=\{\cl{Q\cdot R_F}:F\in\cF\}$. By \ref{xq:S-made},
\[
 \Made\bigl(N^5,H^k,M^k,\ \mathrm{cyc}(m',0)\,\ell_{03}([m])\,\ell_{12}([m])\,\cl Y^k,\ \cR\bigr).
\]
Now
$\cl{Q\cdot R_F}\le w_{03}^{m'+\alpha}w_{12}^{m'+\beta}w_{01}^{\sigma}w_{32}^{\sigma'}$.
Also
$\mathrm{cyc}(\lambda,0)=\ell_{03}([2^\lambda])\ell_{12}([2^\lambda])\le\ell_{03}([m])\ell_{12}([m])$
by Lemma~\ref{xq:link-basic}(b),(c). Finally
$(\mathrm{cyc}(d_0,0)\cl Y)^k=\mathrm{cyc}(m',0)\,\mathrm{cyc}(\lambda,0)\,\cl Y^k$,
because $d_0k=m'+\lambda$. By \ref{xq:S-mono},
\[
 \Made\bigl(N^5,H^k,M^k,(\mathrm{cyc}(d_0,0)\cl Y)^k,\cG'\bigr),\qquad
 \cG'=\bigl\{w_{03}^{m'+\alpha}w_{12}^{m'+\beta}w_{01}^{\sigma}w_{32}^{\sigma'}\bigr\}_{F\in\cF}.
\]

\proofstep{(iii) Grid membership}
The bound is $N^5=e^{5ck}=b^k$.
\emph{Exponents:} $\lgb N=ck/\log2\le d_0k$, so
$m'+\alpha\le d_0k+4(\lgb N+1)\le(5d_0+4)k$ for $k\ge1$, and the same bound
holds for $m'+\beta$, $\sigma$, $\sigma'$. \emph{Price:} expanding,
\begin{multline*}
 (m'+\alpha)(\ell+u)+(m'+\beta)(\ell+v)+\sigma p(w_{01})+\sigma'p(w_{32})\\
 =\ell(\alpha+\beta)+2\ell m'+u(m'+\alpha)+v(m'+\beta)+\sigma p(w_{01})+\sigma'p(w_{32}).
\end{multline*}
By the bounds on $\alpha,\beta$, $u(m'+\alpha)+v(m'+\beta)\le
u(m'+k\lgb|A|+\lgb m+1)+v(m'+k\lgb|B|+\lgb m+1)+(u+v)\sigma$. By hypothesis
$(u+v)\sigma+\sigma p(w_{01})\le\ell\rho\sigma$ and
$\sigma'p(w_{32})\le\ell\rho'\sigma'$. So the price is at most
\[
 \ell(\alpha+\beta+\rho\sigma+\rho'\sigma')+2\ell m'
 +u(m'+k\lgb|A|+\lgb m+1)+v(m'+k\lgb|B|+\lgb m+1).
\]
Insert the bound on $\alpha+\beta+\rho\sigma+\rho'\sigma'$, use
$\xi/\log2\le\eta$ and $m'+\lgb m\le d_0k+1$ (from $\lgb m<\lambda+1$):
\[
 \le k\Bigl(\frac{\ell x}{\log2}+u\lgb|A|+v\lgb|B|+d_0(2\ell+u+v)+\ell\eta\Bigr)
     +\ell(4+\rho+\rho')+2(u+v).
\]
For $k$ large the constant is at most $k\varepsilon/2$, and
$\ell\eta<\varepsilon/2$; so the price is at most $yk$. Thus the hypothesis of
Lemma~\ref{xq:grid} holds and \eqref{xq:eq-target} follows.
\end{proof}

\begin{corollary}[Exchange]\label{xq:swap}
Let $X$ be finite with $|X|\ge2$, $D_X$ the exchange matrix on $X$, $p$ a
price for $\Bldq$ on $\cS([4])$, $d_{rs}=p(w_{rs})$, $\mu=\min(d_{03},d_{12})$,
and $\rho\ge0$ with $d_{01}+|d_{03}-d_{12}|\le\mu\rho$ and $d_{32}\le\mu\rho$. If
$\mathsf S^\natural_{\rho,\rho}(D_X;2\log|X|+y)$, then
\[
 \lgb|X|\,\bigl(d_{02}+d_{13}-d_{03}-d_{12}\bigr)\le\mu\,y_+/\log2 .
\]
\end{corollary}

\begin{proof}
$D_X$ contains the two crossed links: $\ell_{02}(X)\ell_{13}(X)\le\cl{D_X}$, by
the pull sending $(a,b)$ to the element with source $(a,b)$ and target $(b,a)$.
Apply Theorem~\ref{xq:compare} with $\ell=\mu$, $u=d_{03}-\mu$, $v=d_{12}-\mu$
(so $u+v=|d_{03}-d_{12}|$) and $\rho'=\rho$. With Lemma~\ref{xq:link},
\[
 \lgb|X|(d_{02}+d_{13})\le p(\cl{D_X})\le
 \mu\Bigl(2\lgb|X|+\frac{y}{\log2}\Bigr)+(u+v)\lgb|X|
 =\lgb|X|(d_{03}+d_{12})+\frac{\mu y}{\log2},
\]
and $y\le y_+$.
\end{proof}

\begin{proposition}\label{prop:latnetlower}
Apply Theorem~\textup{(XQ)} with constant $\delta$, and put $\gamma_X=\delta/2$.
For $0<\rho\le1$,
\[
 \mathsf S^\natural_{\rho,\rho}(D_2;2\log2+x)\quad\Longrightarrow\quad
 x\ge c_0\rho^2,\qquad c_0=\frac{\gamma_X^3\log2}{288}.
\]
Conversely $x=3\rho$ always suffices for
$\mathsf S^\natural_{\rho,\rho}(D_2;2\log2+x)$, hence for
$\mathsf S_{\rho,\rho}(D_2;2\log2+x)$.
\end{proposition}

\begin{proof}
Write $\gamma=\gamma_X$. For any $n$, Theorem~\ref{xq:exists-rows} gives $p$
on $\cS(P_n)$; write $d(a,i;b,j)$ as there. By Lemma~\ref{xq:triangle},
\[
 d(0,i';1,j')\le d(0,i';0,i)+d(0,i;1,j)+d(1,j;1,j') .
\]
\proofstep{Lower bound for $d$}
With $(i',j')=(0,n)$ and $(n,0)$, adding, and using
\eqref{xq:eq-defect} and \eqref{xq:eq-rows}: $1+\gamma\le2d(0,i;1,j)+1$, so
$d(0,i;1,j)\ge\gamma/2$.
\proofstep{Upper bound for $d$}
With $(i',j')=(i,j)$ through $(0,0),(1,0)$:
$d(0,i;1,j)\le d(0,i;0,0)+d(0,0;1,0)+d(1,0;1,j)\le2$ by \eqref{xq:eq-sides},
\eqref{xq:eq-rows}. In particular \eqref{xq:eq-defect} gives $1+\gamma\le4$,
so $\gamma\le3$.

\proofstep{The bound $x\ge c_0\rho^2$}
Let $0<\rho\le1$ and $n=\lceil6/(\gamma\rho)\rceil$. As $6/(\gamma\rho)\ge2$,
$n\le12/(\gamma\rho)$, and $3/n\le\gamma\rho/2$. Fix $0\le i,j<n$ and let
$g\colon[4]\to P_n$ be $0\mapsto(0,i)$, $1\mapsto(0,i+1)$, $2\mapsto(1,j+1)$,
$3\mapsto(1,j)$. By Proposition~\ref{xq:push}, $p\circ g_*$ is a price for
$\Bldq$ on $\cS([4])$, with
$d'_{03}=d(0,i;1,j)$, $d'_{12}=d(0,i+1;1,j+1)$, $d'_{01}=d(0,i;0,i+1)\le1/n$,
$d'_{32}=d(1,j+1;1,j)\le1/n$, $|d'_{03}-d'_{12}|\le2/n$ (triangle inequality and
\eqref{xq:eq-steps}), and $\mu=\min(d'_{03},d'_{12})\ge\gamma/2$. Hence
$d'_{01}+|d'_{03}-d'_{12}|\le3/n\le\mu\rho$ and $d'_{32}\le\mu\rho$.
Corollary~\ref{xq:swap} with $X=\{0,1\}$ and $\mu\le2$ gives
\[
 \bigl(d(0,i;1,j+1)-d(0,i;1,j)\bigr)-\bigl(d(0,i+1;1,j+1)-d(0,i+1;1,j)\bigr)
   \le2x_+/\log2 .
\]
Sum over $0\le j<n$, then over $0\le i<n$. With
$\Phi(i)=d(0,i;1,n)-d(0,i;1,0)$ the left side telescopes to
$\Phi(0)-\Phi(n)=\bigl(d(0,0;1,n)+d(0,n;1,0)\bigr)-\bigl(d(0,0;1,0)+d(0,n;1,n)\bigr)\ge\gamma$
by \eqref{xq:eq-defect}, \eqref{xq:eq-sides}. So
$\gamma\le2n^2x_+/\log2$ and
\[
 x_+\ge\frac{\gamma\log2}{2n^2}\ge\frac{\gamma\log2\cdot\gamma^2\rho^2}{2\cdot144}
   =\frac{\gamma^3\rho^2\log2}{288}>0,
\]
so $x=x_+\ge c_0\rho^2$.

\proofstep{The converse}
The converse is the unconditional construction: two
vertical wires of size $2^k$ and a lower horizontal wire of size $2^{2k}$
whose index runs over both source tuples, at price $2k\log2+2\rho k\log2$, with equality of
arrays; it works for every $k$, at every $D$.
\end{proof}

\subsection{From permutations to partial exchanges}
\label{sec:latnetmerge}

\sectionopening{In this subsection, we pass from the permutation matrices
$M_n$ to the partial exchanges $P_r$ (Theorem~\ref{thm:latnetmerge}),
using the conditions $\mathsf S_{\rho,\rho'}$ and the tests of
Subsection~\ref{sec:latnet}.}

Fix a finite nonempty set $X$ of size $l$
and an integer $n\ge1$. On two tuples
$a,b\in X^n$ consider the following
zero-one matrices. An extra control
index is always part of the source at
$A$, with no corresponding target index.
\begin{itemize}
\item For $M_n$ the control is a
permutation of the $2n$ entries of
$(a,b)$. The value is the permuted
tuple, split again after $n$ positions.
\item For $P_r$, $0\le r\le n$, the
control is a subset $Z$ of $r$ positions
in $\{1,\ldots,n\}$. The value exchanges
$a_i,b_i$ for $i\in Z$ and keeps
the other entries.
\end{itemize}
The matrix entry is $1$ exactly at the
indicated value and $0$ otherwise. Use
arbitrary fixed orderings to identify
elements of $X$ with indices and to list
the entries on a subset.

\begin{theorem}\label{thm:latnetmerge}
For every $n\ge1,\eta>0$ there is a
$\delta>0$ such that for all $0<\rho<\delta$,
all such $X,r$ and all real $y$,
\begin{align*}
       &\mathsf S_{4\rho,0}(M_n;2n\log l+\delta),
        \qquad \mathsf S_{\rho,\rho}(D_l;2\log l+y)\\
       &\hspace{12mm}\Longrightarrow\quad
       \mathsf S_{\rho,\rho}(P_r;2n\log l+ry+\eta).
\end{align*}
\end{theorem}

The resulting straight wires are kept
in the allowed spare. The resulting
crossed wires are produced once and
reused in a succession of finite
constructions, whose number can grow
with $D$.

\paragraph{Both target coordinates at one point.}
Write $P=(2n)!$, let $k$ be the length
of a single group of copies, let $H$
be the common integer spare size in
the first hypothesis, and put
\[
            M=l^{nk}H,\qquad N=\log M .
\]
Take any allowed factorization of a
member of the approximating family
for $M_n^{\otimes k}\otimes W_H$ in
that hypothesis at tolerance $\zeta>0$.
Thus the source coordinates at $A,B$
take $P^k M$ and $M$ values. Regard the
two target coordinates as one joint
coordinate at $A'$. The upper horizontal
wire can then be contracted at no
price. Write
$a,b$ for the logarithms of the two
vertical sizes and $s$ for the logarithm
of the lower horizontal size. We have
\begin{equation}\label{eq:latnetwidth}
         a+b+4\rho s\le2N+k(\delta+\zeta).
\end{equation}
We can further assume
\[
             a\le N+k\log P+s,\qquad b\le N+s .
\]
Indeed if $e^a>P^kMe^s$, the number of
pairs formed by the external coordinate
at $A$ and the lower horizontal index,
use that pair as the first vertical index
instead and apply the old local matrix
at the joint target. The second side is
the same. This is an equality of the
individual arrays before any
approximation.

Suppose we are given a wire of size $M$
from $B$ to $A'$. We claim that, for
$0<\rho\le1/2$, the same array can be
obtained from it with an additional
straight wire from $A$ of size $R$
and lower horizontal wire of size $U$
satisfying
\begin{equation}\label{eq:latnetcollapse}
   \log R+\rho\log U
    \le N+k(\delta+\zeta)+\rho k\log P+\log 6 .
\end{equation}
Put $p=e^a,q=e^b,z=a+b$. If $q\le M$
let $t=\min(p,\lfloor M/q\rfloor)$.
Number the $p$ indices from zero.
Send the residue modulo $t$ to $B$ along
with the old horizontal index, packing
it there with the $q$ index in $M$ slots.
Send the quotient straight to $A'$.
Thus $R=\lceil p/t\rceil$, $U=e^s t$.
If $q>M$ let $t=\lceil q/M\rceil$.
Send the quotient of the $q$ index
upon division by $M$ from $B$ to $A$
and carry the residue to $A'$ on
the given wire. Now $R=pt$, $U=e^s t$.
Sending an index over the horizontal wire
means indexing both local matrices by
it and enforcing agreement at the
sending side.
At $A'$ the pair is recovered, with
zero entries on unused slots.

We have $R\le3\max(1,pq/M)$, using
$\lfloor M/q\rfloor\ge M/(2q)$ when
$q\le M$. If $z<N$, then $R=1$,
$t=p$ and
\[
   \rho\log U\le(2N+k(\delta+\zeta)-z)/4+\rho z
                      \le 3N/4+k(\delta+\zeta)/4 .
\]
If $z\ge N$, we have
\[
       \log U\le 2s+k\log P+(2N-z)_++\log2 .
\]
Indeed, for $q\le M$ use
$\log t\le N-b=a-N+2N-z$ and the bound
on $a$. Otherwise use
$\log t\le b-N+\log2$. By
\eqref{eq:latnetwidth},
\[
 z-2N+2\rho s+\rho(2N-z)_+
                                      \le k(\delta+\zeta),
\]
using $\rho\le1/2$ when $z<2N$.
This proves \eqref{eq:latnetcollapse}.
The same estimate holds when both
target coordinates are at $B'$ and the
given wire comes from $A$. Interchanging
$a,b$ in the computation is valid since
both are bounded by $N+k\log P+s$.
The permutation index remains at $A$.

\paragraph{The exact restrictions.}
Use a fixed packing $E$ of an $r$-tuple
and an $(n-r)$-tuple into one $n$-tuple
by concatenation.
Use one collapsed permutation at $A'$
and a second at $B'$. In one copy their
respective arguments, listed by point,
are
\[
\begin{array}{c|cc}
     & A & B\\ \hline
 A'  & E(u,a_{\bar Z}) & E(b_Z,v)\\
 B'  & E(a_Z,v')       & E(u',b_{\bar Z}).
\end{array}
\]
Here $u,u'$ have length $r$ and $v,v'$
length $n-r$. The two permutations,
specified by $Z$ at $A$, give respectively
\[
          (x,E(u,v)),\qquad (E(u',v'),y'),
\]
where $x,y'$ are the two partial-exchange
values. These permutations exist since
each target position has one prescribed
source position and each source position
occurs once. The fixed packing lets
both target points recover their coordinates
independently of $Z$. For the argument at
$B$ use an extra horizontal index running
over the choices of $Z$, with equality
enforced at $A$; exactly one choice
survives. Over $k$ copies this adds at
most $\rho nk\log2$ to the price. Each
packing or reordering at a source or
target is an integer matrix with entries
zero and one.

For a given pair of exact collapsed
permutations with spares, the resulting
array is
\[
 P_r^{\otimes k}\otimes W_{l^{rk}H}
                    \otimes D_{l^{(n-r)k}H}.
\]
Indeed $u,u'$ go straight, $v,v'$ go
across, and of the four original spare
wires two now go straight and two across.
To supply the two given wires of
\eqref{eq:latnetcollapse} we need $D_M$.
Use $r$ independent choices from the
second hypothesis of the theorem at
power $k$, with common spare size $V$,
and one available $D_Q$, where
\[
              Q=l^{(n-r)k}H,\qquad
              F=l^{rk}H V^r .
\]
At exact values these supply
$D_M\otimes W_{V^r}$. Thus we have
the following transformation of the
available wires into an array with
the same crossed wires.
\begin{equation}\label{eq:latnetstep}
       D_Q\longmapsto P_r^{\otimes k}\otimes W_F\otimes D_Q .
\end{equation}
When $r=0$ omit the extra exchanges.
This computation describes the exact
arrays that will replace approximations
in the test argument.

\begin{proof}[Proof of Theorem~\ref{thm:latnetmerge}]
\proofstep{One application}
Choose $0<\delta<1/2$ so that
\[
          \delta(2+2\log P+n\log2)<\eta/4 .
\]
Fix the remaining data and the size
constants in the two hypotheses.
For each of the two permutations choose
an approximating array with one of
its allowed factorizations. Use the
collapsed representation just constructed,
with the additional wires in
\eqref{eq:latnetcollapse}. Also choose
one approximating array for each of the
$r$ extra exchanges. With the available
$D_Q$ still treated as an argument,
all these individual choices give a
map of four tensor factors, applying
integer matrices locally to the available
tensor and the fresh wires. The fresh
wires have total price, at $(1,\rho,\rho)$,
at most
\begin{align*}
 &2N+2k(\delta+\zeta)+2\rho k\log P+2\log6\\
 &\qquad{}+\rho nk\log2
          +r\big(k(2\log l+y)+2\log V+\zeta k\big)\\
 &\hspace{5mm}\le
      k(2n\log l+ry+\eta/4+(r+2)\zeta)
                                  +2\log F+2\log6 .
\end{align*}
In particular the price of the straight
part of the resulting wires has been
included. The number of choices per
application is at most $e^{(r+2)\zeta k}$.
The two permutation choices can use the
same family but are made independently.

\proofstep{Uniform size bounds}
All
sizes of wires used in one application,
numbers of values of the external
coordinates, and absolute
values of local entries are at most
$e^{A Lk}$ for a fixed $A\ge1$,
after enlarging $A$ as needed. Indeed
the two hypotheses give such bounds
before collapse. Each of the subsequent
operations combines a bounded number
of these indices, depending only on
$n$, and sums products of a bounded
number of entries over at most a product
of these sizes. The same estimate holds
for every intermediate exact tensor
and for $F,Q$, and for the total product
of fresh wire sizes. In particular $A$
is independent of $d,C,\xi,\zeta$.
We can take $\zeta\le1$ throughout.

\proofstep{Iteration}
Let $K$ be the desired final tensor
power. Choose
\[
        J=\lceil cL\rceil,\qquad k=\lceil K/J\rceil
\]
with $c\ge1$ fixed so large that
$2(1+\rho)A/c<\eta/4$. Make the
initial $D_Q$ exactly at price at
most $2(1+\rho)\log Q$, with a
horizontal index running over both source
coordinates as in
Proposition~\ref{prop:latnetlower}.
Apply the construction $J$ times to
the crossed positions of the preceding
array, leaving all other factors in
place. At the end fix a matching entry
of $D_Q$ and fix one entry equal to one
in each of the surplus $Jk-K$ copies
of $P_r$. Keep all the straight spares.
Each resulting array has a two-layer
factorization. Indeed the fresh wires
for all the applications and the initial
construction are parallel wires between
the four points. Compose the successive
local integer matrices separately at
each point, keeping identities on
untouched indices, and group parallel
wires. No wire from a target point back
to a source point is required.

\proofstep{Vanishing of the tests}
Suppose an integer form
bounded by $e^{CL^d K}$ vanishes for
all these final choices. Fix all choices
after the first application. At that
application fix the two collapsed
representations. The resulting scalar
is separately integer-linear in the
$r$ exchange arrays, since their wires
are used through the arrays themselves.
Replace each by its exact value in
turn, by pulling the form back and
using the relevant tests. With $D_M$
now exact, the regrouping of vertical
indices in \eqref{eq:latnetcollapse}
has exactly its original value for
each of the two permutation arrays.
Hence the scalar is given by the
\emph{same} bilinear expression in
those original arrays for every choice
of their factorizations. This is why
the exchange replacements were made
first. Apply the permutation tests
twice to obtain the exact array
\eqref{eq:latnetstep} in the first
application. The same argument now
applies to the next one, since its
crossed argument is exact. Induction shows
that the form vanishes on
$P_r^{\otimes K}\otimes W_{F^J}$.

\proofstep{Precision}
The precision needed for
all these replacements can be specified
in advance. In the expression for any
single pulled-back test coefficient
there are $O(J)$ factors of sizes
$e^{O(Lk)}$ and $O(J)$ summed indices
of such sizes, in addition to the
single entry of the final test. One
may see this by writing the contraction
with one open array. Use each untouched
target index only once, since identity
matrices there force equality. Earlier
exact arrays satisfy the same bounds.
The resulting height is at most
\[
             \exp\big(CL^d K+A_1 JLk\big)
                \le \exp(C_1 L^{d+1} k)
\]
for a fixed $A_1$, with $C_1$ depending
on $C,c,A_1$. This also bounds the loss
in height when the two regroupings
are written back in the original
permutation coordinates. The identical
count without the test bounds the
absolute values of the composed local
entries by $e^{O(JLk)}$. The product of
all wire sizes and the spare size $F^J$
satisfy the latter bound as well.

\proofstep{Conclusion}
For given $d,C$ and $\xi>0$ choose
$0<\zeta\le1$ with
$(r+2)\zeta\le\min(\eta/8,\xi/4)$.
Apply both hypotheses with degree $d+1$,
constant $\max(C_1,1)$ and tolerance
$\zeta$. Then take
$D$ large, and for that $D$ take $K$
large, so $k$ satisfies both thresholds.
The initial price is at most $\eta Jk/4$,
and $2J\log6=o(K)$ for this fixed $D$.
Since $K\le Jk<K+J$, the total price
is at most
\[
       K(2n\log l+ry+\eta)+2\log(F^J)+\xi K .
\]
There are at most $e^{(r+2)\zeta Jk}
\le e^{\xi K}$ choices, and the size
bounds are $e^{O(LK)}$ with constants
independent of $(d,C,\xi)$. This is
\eqref{eq:latnetS}--\eqref{eq:latnetSB}.
\end{proof}

\section{Rates for tensor powers and the auxiliary index}\label{sec:latrates}

\sectionopening{In this section, we construct, using Theorem~\textup{(XQ)}, the
functions on matrices required in Section~\ref{sec:latranks}.
Subsection~\ref{sec:latnetcalc} gives local coefficient bounds for formal
exponents (Lemma~\ref{lem:latnetrules}), Subsection~\ref{sec:latnetpower} gives
rates for tensor powers (Lemma~\ref{lem:latnetpowrules}),
Subsection~\ref{sec:latnetshears} proves Theorem~\ref{thm:latnetsizes} by three
shears, Subsection~\ref{sec:latnetcost} constructs the gauges $c$
(Proposition~\ref{c26:prop:single}), Subsection~\ref{sec:latnetordinary}
compares the places (Proposition~\ref{prop:latnetordinary}), and
Subsection~\ref{sec:latnetfinish} concludes with
Theorem~\ref{thm:latnetfinish} and Corollary~\ref{cor:latnetresult}: for every
number field $E$ there is a model as in Corollary~\ref{cor:latabsaction}.}

\subsection{Formal exponents and local coefficient bounds}
\label{sec:latnetcalc}

\sectionopening{In this subsection, we define the relation
$Z\preccurlyeq_{\tau,\rho,\rho'}x$ between arrays over $K[T^{\R}]$ and real
bounds, built on the tests and two-layer factorizations of
Section~\ref{sec:latnet}, and prove its rules
(Lemma~\ref{lem:latnetrules}). They pass between integer arrays and matrices
over the rings of Section~\ref{sec:latvoldata}, and are used in
Subsections~\ref{sec:latnetpower}--\ref{sec:latnetordinary}.}

Use a field $K$ of characteristic zero
with an absolute value $|\cdot|_v$,
possibly trivial. Fix $\lambda>0$,
and put $\kappa=\lambda/D$. For $v=*$
take the trivial value and $\lambda=1$.
For a matrix $U$ over $K$ let
\[
      r_v(U)=\kappa\log\max_{ij}|U_{ij}|_v,
                  \qquad r_v(0)=-\infty.
\]
Let
\[
  K[T^{\R}]=\Big\{\textstyle\sum_{a}c_aT^a:\ c_a\in K,\ a\in\R,
        \ \#\{a:c_a\ne0\}<\infty\Big\},\qquad T^aT^b=T^{a+b}.
\]
Entries need not be uniformly small in $K$; the size bound on a
two-layer factorization concerns only its integer data.

\paragraph{Variable arrays.}
In addition to $D,k$ allow any auxiliary
indices from a finite set depending on
$D,k$. All assertions are simultaneous
over these indices. The four external
index sets have cardinality at most $e^{O(Lk)}$,
with uniform constants. Let $Z$ be
an array over $K[T^{\R}]$ and $x$ a
real number, both allowed to vary
with these indices. For fixed weights
$(\tau,\rho,\rho')\ge0$ write
\[
        Z\ \preccurlyeq_{\tau,\rho,\rho'}\ x
\]
under the following conditions. There
is a constant $B\ge1$ such that for
each $d\ge1$ integral, $C\ge1$ real
and $\xi>0$, eventually there are a
spare $1\le m\le e^{BLk}$ and an exact
expansion
\begin{equation}\label{eq:latnetpol}
       Z\otimes W_m=\sum_{\nu}T^{a_\nu} U_\nu,
                    \qquad \#\{\nu\}\le e^{\xi k},
\end{equation}
with nonzero $K$-arrays $U_\nu$ and
real exponents $a_\nu$, repetitions
allowed. Each coefficient has a finite
family of integer arrays satisfying
\begin{equation}\label{eq:latnetcoeff}
       U_\nu\prec_{\exp(C L^d k)}\mathcal F_\nu,
             \qquad \#\mathcal F_\nu\le e^{\xi k}.
\end{equation}
For every member require an integer
two-layer factorization with size bound
$e^{BLk}$ and price at most
\begin{equation}\label{eq:latnetbudget}
        x+2\tau\log m+a_\nu-r_v(U_\nu)+\xi k .
\end{equation}
Zero has the empty expansion for every $x$. Zero terms are discarded
after each transformation or contraction, so $r_v(U_\nu)>-\infty$
throughout. The spare and the expansion may depend on $(d,C,\xi)$; the
bound $B$ is fixed before $(d,C,\xi)$.

In each rule below the number of hypotheses is fixed, or the hypotheses
hold uniformly over auxiliary indices. Let $x'\ge x$, $t\in\R$,
$0\le\rho_1\le\rho$, $0\le\rho_1'\le\rho'$, and let $e=o(k)$ uniformly in
the stated order of limits, that is, $|e|\le\xi k$ eventually for every
$\xi>0$. Then
\[
  Z\preccurlyeq_{\tau,\rho,\rho'}x\ \Longrightarrow\
  Z\preccurlyeq_{\tau,\rho_1,\rho_1'}x'+e,\qquad
  Z\preccurlyeq_{\tau,\rho,\rho'}x\ \Longleftrightarrow\
  \pm T^tZ\preccurlyeq_{\tau,\rho,\rho'}x-t,
\]
the equivalence by shifting the exponents and linearity of the tests.

\begin{lemma}\label{lem:latnetrules}
The following rules hold at fixed
weights unless a change is explicitly
indicated.
\begin{enumerate}
\item One may pull back each of the four
indices by a function and multiply
entrywise by a separate zero-one indicator at each point
without increasing the bound. A sum
of $J\ge1$ such transforms of the
\emph{same} array, with $\log J=O(Lk)$,
has bound
\[
              x+(\tau+\rho+\rho')\log J .
\]
A sum of $e^{o(k)}$ arrays with uniform
bound $x$ and uniform data (constants and
expansions) in the above sense has bound $x$.
\item Tensor products add bounds. Writing
$I_{a,b}$ for the identity on blocks of
coordinates of positive sizes $a,b$ with
$\log(ab)=O(Lk)$, we have
\begin{equation}\label{eq:latnetcancel}
        Z\otimes I_{a,b}\preccurlyeq x+\tau\log(ab)
             \quad\Longleftrightarrow\quad
        Z\preccurlyeq x .
\end{equation}
\item For ordinary matrix multiplication
$Z_1 Z_2$ the bounds add at the following
weights. The columns give the weights for
the left factor, right factor and product
in that order.
\[
\begin{array}{c|c|c}
 (\tau_1,\rho,\rho)&(\tau_2,\rho,\rho)&
                  (\tau_1+\tau_2,\rho,\rho)\\
 (0,0,0)&(\tau,\rho,0)&(\tau,\rho,0)\\
 (\tau,\rho,0)&(0,\rho,\rho)&(\tau,\rho,0).
\end{array}
\]
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Conventions}
For any fixed number of uniformly
bounded hypotheses take their
size constants first. The dimensions,
products of the internal sizes, and
integer entries used in a fixed number
of products and contractions will
have bounds $e^{A Lk}$ with fixed
$A$, since both the number of factors
and the number of summed indices per
contraction are bounded, each such
index having $e^{O(Lk)}$ possible values. The same
holds for individual sums with at
most $e^{O(Lk)}$ summands. Any
corresponding increase of $r_v$ by
$\kappa A Lk$ is $o(k)$. A test of
size $e^{CL^d k}$ pulled back through
an integer linear map with column
sums of absolute values at most
$e^{A Lk}$ has size at most
$e^{(C+A)L^d k}$. For a bilinear
operation first pull back the integer
linear map on the tensor product,
then use Lemma~\ref{lem:latnetprod}
with $m$ the ceiling of the larger
of this height, the two dimensions,
the maximum absolute integer entries,
and two. Thus the needed source tests
are still covered by increasing $C$
to $20(C+A+1)$ if $A$ bounds the
sizes and column sums just used. These
increases are chosen after the size
constants and before $D,k$. For example
use tolerance $\xi/10$ at each argument
of a binary operation. Products of the
two cardinality bounds and addition
of the two excesses then use at most
$\xi k/5$ in logarithmic units, leaving
room for all the $o(k)$ errors.

\proofstep{Pullbacks and sums}
For a common spare choose a fixed
$B_0$ larger than all the size
constants of the hypotheses and enlarge the spare to
$\lceil e^{B_0 Lk}\rceil$ as after
\eqref{eq:latnetSB}, now with price
loss at most $2\tau\log2$ beyond the
change of allowance. This works on
every coefficient in the expansion,
since duplication or restriction
does not increase $r_v$.
Consequently an $e^{o(k)}$-term sum
with uniform data is handled by
concatenating expansions with common
spare, using initial tolerance $\xi/3$.
For a pullback simply pull back each
of the four integer matrices and
apply the indicators. To make a sum of
$J$ transforms apply the sum of the
linear maps to each coefficient once.
This increases $r_v$ by at most
$\kappa\log J$. On each approximating
array put the choice index of size $J$
on the first vertical and on both
horizontal wires. At the first point
on each side of the factorization
impose agreement of the two indices
there. All four local maps can now
use the selected transform and exactly
the desired sum results. This proves
the price in the first rule.

\proofstep{Tensor products}
Tensoring expansions multiplies spare
sizes. Tensor the coefficients term
by term and add exponents. Their
$r_v$ values add, and the tests follow
by Lemma~\ref{lem:latnetprod}. The
four wire sizes multiply separately
so prices add. An identity $I_{a,b}$
has the direct construction at
$\tau\log(ab)$, giving one implication
of \eqref{eq:latnetcancel}. Conversely
use the expansion containing this
identity, tensor with $I_{b,a}$,
and include both identities in the
spare by local reindexing. The new
spare has size $mab$, and the combined
identity allowance is exactly
$2\tau\log(mab)$. This operation is
linear on the original coefficients
and uses only a factor $ab$ on tests.

\proofstep{Matrix multiplication}
For matrix multiplication use a
common spare, which therefore occurs
once in the result. Apply the linear
contraction for ordinary multiplication
to each tensor of two coefficients.
The number of intermediate indices
is $e^{O(Lk)}$, hence the new $r_v$
is at most the sum of the two old
ones plus $o(k)$. It remains to
verify prices for the integer products.
Write $w_i=\log(p_i q_i)$ and
$u_i=\log s_i,u_i'=\log s_i'$ for
each of the two factorizations. One
may keep the vertical wires of the
first factor, contracting the whole
second factor into its source horizontal wire. Indeed
summing the two intermediate vertical
indices locally in the second factor
expresses it as a sum of $s_2s'_2$
products of two local matrices. The
new logarithms are
$(w_1,u_1+u_2+u_2',u_1')$. Keeping
the second factor instead gives
$(w_2,u_2,u_1+u_1'+u_2')$. In the
first line of the table choose the
smaller $w_i$, since
\[
     (\tau_1+\tau_2)\min(w_1,w_2)
                        \le\tau_1w_1+\tau_2w_2 .
\]
In the second line keep the second
factor and in the third line keep
the first. The indicated prices are
at most the sum in every case, and
the spare allowances add to precisely
the correct one.
\end{proof}

\subsection{Rates for tensor powers}
\label{sec:latnetpower}

\sectionopening{In this subsection, we define rates
$\mathsf L_{\tau,\rho,\rho'}(Z;x)$ for tensor powers, pass the rules of
Lemma~\ref{lem:latnetrules} (Subsection~\ref{sec:latnetcalc}) to rates, and
prove the rules for sums, powers and integer arrays
(Lemma~\ref{lem:latnetpowrules}) used in
Subsections~\ref{sec:latnetshears}--\ref{sec:latnetfinish}.}

Let $Z_D$ now depend only on $D$, with
all four index sets of cardinality at most $e^{O(L)}$,
and $x_D$ a real bound. Write
$\mathsf L_{\tau,\rho,\rho'}(Z;x)$ if
for each fixed $a\ge1$ we have
\begin{equation}\label{eq:latnetrate}
      Z_D^{\otimes h}\preccurlyeq_{\tau,\rho,\rho'} h x_D
                       \qquad (0\le h\le ak)
\end{equation}
uniformly over those integers $h$.
The power zero is the scalar one.
The size constant may depend on $a$.
The rules of Lemma~\ref{lem:latnetrules}
for a single pullback, products and
identity cancellation pass to rates
by applying them in each tensor power.
Indeed multiplication of tensor powers
agrees with the corresponding power
of the product by distributing finite
sums, and all required reorderings are
local. Thus
$\mathsf L_{\tau,\rho,\rho'}(Z;x)\Leftrightarrow
\mathsf L_{\tau,\rho,\rho'}(\pm T^tZ;x-t)$.
One can replace the bound by a larger one
or change it by $o(1)$ as $D$ grows.

\begin{lemma}\label{lem:latnetpowrules}
The following assertions hold.
\begin{enumerate}
\item For $\tau>0$ and arrays of the
same shape with rates $x,y$ at the same
weights, a rate for their sum is
\begin{equation}\label{eq:latnetaddition}
       \tau\log(e^{x/\tau}+e^{y/\tau})
                            +(\rho+\rho')\log2 .
\end{equation}
\item A rate $x$ gives rate $mx$ for
the $m$-th tensor power for every fixed
$m\ge1$. Conversely a rate $mx$ for
that power gives rate $x$ if the
original array has some finite rate
$z_D$.
\item For a fixed integer array $Y$,
fixed $x$ and $\tau>0$,
\begin{equation}\label{eq:latnetint}
   \mathsf S_{\rho/\tau,\rho'/\tau}(Y;x)
    \quad\Longrightarrow\quad
   \mathsf L_{\tau,\rho,\rho'}(Y;\tau x).
\end{equation}
At the trivial absolute value the
converse holds as well.
\end{enumerate}
\end{lemma}
\begin{proof}
\proofstep{Sums}
In the expansion of the $h$-th power
of a sum group by the number $u$ of
copies of the first array. For each
$u$ there are $J=\binom hu$ shuffles
of the same product. The first rule
of Lemma~\ref{lem:latnetrules} and
the product rule give bound
\[
     ux+(h-u)y+(\tau+\rho+\rho')\log J.
\]
Use $J\le2^h$ and
$Je^{ux/\tau+(h-u)y/\tau}
     \le(e^{x/\tau}+e^{y/\tau})^h$.
All these data are uniform in
$u,h$ since both $u,h-u$ are in the
permitted interval. Concatenate the
$h+1$ groups, proving \eqref{eq:latnetaddition}.

\proofstep{Powers}
For the power assertion replace $a$
by $ma$ in \eqref{eq:latnetrate}.
For the converse divide $h$ by $m$
and tensor the quotient construction
with the remainder, using the rate
$z_D$ there. The excess is at most
$m|z_D-x_D|=o(k)$ since $D$ is fixed
when $k$ runs to infinity.

\proofstep{Integer arrays}
For \eqref{eq:latnetint} first dispose
of the zero array, including any empty
index set. Use the empty family for
positive powers, the empty expansion
at those powers and the exact scalar
identity at power zero. For $Y\ne0$
a crude exact factorization exists for $Y$ itself
with fixed bounds on sizes and entries.
For example use as vertical sizes the
target dimensions and let the source
horizontal index run over all four
indices, one side including the entry
of $Y$ as a factor. Impose all the
corresponding index equalities.
Let $z$ be the resulting
price at $(\tau,\rho,\rho')$. Tensoring
gives an exact construction at price
$hz$ with size $e^{O(h)}$.
Given $\xi$, choose an integer $b\ge1$
with $|z-\tau x|/b<\xi/3$.
Use the exact construction for $bh\le k$.
For $bh>k$ apply \eqref{eq:latnetS}
at power $h$ with degree $d$, constant
$bC$ and tolerance $\xi/(3a(1+\tau))$.
For each sufficiently large $D$ this
works simultaneously for all such $h$
once $k$ exceeds $b$ times the power
threshold. Multiply the prices by
$\tau$. Use the sole formal exponent
zero and the target itself as coefficient
in \eqref{eq:latnetpol}. Its $r_v$ is
at most $\kappa h\log\max(1,\max|Y_{ij}|_v)
=o(k)$, so the remaining excess suffices.
Both constructions have size constants
independent of $b$ and of $(d,C,\xi)$,
since $h\le ak$.

\proofstep{The converse}
Conversely at the trivial place take
$h=k$ and retain all the terms with
exponent zero. Each has $r_*=0$.
The union of their integer families
tests the sum of those coefficients
by linearity. This is also a test over
$\Z$ for the integer target, by
characteristic zero. Divide prices
by $\tau$. An initial tolerance
$\xi\min(1,\tau)/3$ permits both the
union and this division.
\end{proof}

\subsection{Three shears and the size theorem}
\label{sec:latnetshears}

\sectionopening{In this subsection, we work at the trivial absolute value,
bound the excess of an exchange by three shears
(Lemma~\ref{lem:latnetshears}), transfer the calculus of
Subsections~\ref{sec:latnetcalc}--\ref{sec:latnetpower} to the frozen
conditions $\mathsf S^\natural$ (Lemmas~\ref{xq:frozen-calc}
and~\ref{xq:batch}, Theorem~\ref{xq:merge}), and prove
Theorem~\ref{thm:latnetsizes}, which is used in
Subsections~\ref{sec:latnetcost} and~\ref{sec:latnetfinish}.}

For arrays on two
blocks of coordinates of the same size $l$, possibly
with extra row or column indices at the
first point, call $x$ an \emph{excess}
if $2\tau\log l+x$ is a rate.
The extra indices are included in the
actual matrix and excluded from the
subtracted term. Block matrix
multiplication thus adds excesses
under the first composition rule of
Lemma~\ref{lem:latnetrules}. For the
addition of two arrays the excess
bound is \eqref{eq:latnetaddition}
applied to their excesses, by factoring
out the common term. This also applies
to arrays put into separate corners by
local zero extensions.

\begin{lemma}\label{lem:latnetshears}
Let $\sigma=D_l$, $\mu\in\R$ and
$\rho\ge0$. Suppose that for some
$n\ge1$, and every $0\le r\le n$,
\[
      \mathsf S_{9\rho,9\rho}
              (P_r;2n\log l+9r\mu+1).
\]
Then $\sigma$ has excess at weights
$(1,\rho,\rho)$ at most
\[
          14\mu^2+3b+18\rho,\qquad
          b=\frac{1+\log(n+1)}{9n}+2\rho\log2 .
\]
\end{lemma}
\begin{proof}
\proofstep{The row $[I,t\sigma]$}
Put $t=T^\mu$ and $\tau=1/9$.
At weights $(\tau,\rho,\rho)$ the row
$[I,t\sigma]$ has excess at most $b$.
Indeed its $n$-th tensor power has as
control an element of $\{0,1\}^n$ at the first
source index. On elements of weight $r$ it is
$T^{r\mu}P_r$ after reindexing the
control by its support. Extend by
zero on the other elements. By
\eqref{eq:latnetint} the rate of
this part is at most
\[
           (2n\log l+9r\mu+1)/9-r\mu
                       =(2n\log l+1)/9.
\]
Adding $n+1$ terms raises the rate
by at most $\tau\log(n+1)+2\rho n\log2$.
This follows by iterating
\eqref{eq:latnetaddition}: if
$\varepsilon_m$ is the excess over the
common rate after $m$ terms, then
$e^{\varepsilon_m/\tau}\le
m\exp((m-1)2\rho\log2/\tau)$.
Take the tensor root by
Lemma~\ref{lem:latnetpowrules}.
A finite upper bound for the rate of $[I,t\sigma]$ follows
by the exact exchange construction,
the identity, a shift and addition.

\proofstep{The matrices $H$ and $B$}
Order the extra indices $0,1$. Write
$E_{ij}$ for the two-by-two matrix
units and identify scalars in block
matrices with scalar multiples of $I$.
At these same weights
\[
  H=\begin{pmatrix}0&I\\ I&t\sigma\end{pmatrix},
    \qquad
  B(a,c;i,j)=E_{1-i,1-j}+cT^a E_{ij},
                      \quad c\in\{1,-1\},
\]
have respective excess bounds
\[
          b+\tau\log2+2\rho\log2,\qquad
       \tau\log(1+e^{-a/\tau})+2\rho\log2 .
\]
For $H$ add the row, extended by zeros, to a single
identity corner and use $b\ge0$.
For $B$ use the two indicated shifted
identity corners. Each product
\[
       B(-\mu,c;i,1)\ H\ B(\mu,c';0,j)
\]
has vertical weight $1/3$ and excess
at most
\[
              b+\tfrac13\log2+\tfrac92\mu^2+6\rho\log2.
\]
Indeed, for $z=\mu/\tau$ use
$(1+e^z)(1+e^{-z})=2+2\cosh z
\le4e^{z^2/2}$, from
$(2a)!\ge2^a a!$ in the series.

\proofstep{Three shears}
For $(c,c',i,j)$ equal successively
to $(1,-1,1,0),(1,1,1,1),(-1,-1,0,0)$
these products give the three factors
on the left below. Direct multiplication
using $\sigma^2=I$ gives
\[
 \begin{pmatrix}0&I\\-I&\sigma\end{pmatrix}
 \begin{pmatrix}I&0\\ \sigma&I\end{pmatrix}
 \begin{pmatrix}I&-\sigma\\0&I\end{pmatrix}
              =\begin{pmatrix}\sigma&0\\0&\sigma\end{pmatrix}.
\]
The vertical weight is now one.
The right side is $\sigma\otimes I_{2,1}$
by reordering at the first point alone.
Cancel $\log 2$ by \eqref{eq:latnetcancel}.
The excess is at most
$3b+27\mu^2/2+18\rho\log2$, as required.
\end{proof}

\paragraph{The frozen calculus.}
Proposition~\ref{prop:latnetlower} controls $\mathsf S^\natural$ and not
$\mathsf S$. In the proof of Theorem~\ref{thm:latnetsizes} the conditions
are therefore handled in the frozen form. Only the trivial absolute value
occurs there, with $K=\Q$. For a fixed array $Z$ over $\Q[T^{\R}]$ (or one indexed by an
auxiliary finite set depending on $k$ alone, of size $e^{O(k)}$), a real $x$
and weights $(\tau,\rho,\rho')$, write $Z\preccurlyeq^\natural_{\tau,\rho,\rho'}x$
and $\mathsf L^\natural_{\tau,\rho,\rho'}(Z;x)$ for the conditions of
\S\ref{sec:latnetcalc} and \S\ref{sec:latnetpower} with three changes. There
is no factorial index. ``Eventually in $D,k$'' is replaced by ``for all
sufficiently large $k$''. And $L$ is replaced by $1$ throughout. So the spare
and the size bound are at most $e^{Bk}$, the tests have height $e^{Ck}$, and
the degree $d$ disappears. At the trivial place $r_*\in\{0,-\infty\}$, so all
the terms $\kappa ALk$ vanish. With these conventions $\mathsf S^\natural$ is
the condition $\mathsf S$ with the same three changes.

\begin{lemma}\label{xq:frozen-calc}
Lemma~\ref{lem:latnetrules} at the trivial absolute value,
Lemma~\ref{lem:latnetpowrules} (all three parts, including the converse of
\eqref{eq:latnetint}), and Lemma~\ref{lem:latnetshears} hold with $\mathsf S$,
$\preccurlyeq$, $\mathsf L$ replaced by $\mathsf S^\natural$,
$\preccurlyeq^\natural$, $\mathsf L^\natural$.
\end{lemma}

\begin{proof}
The proofs apply verbatim, except at the following places, which are
all the places where $D$ or $L$ occurs.

\emph{Lemma~\ref{lem:latnetrules}.} The bounds $e^{ALk}$ become $e^{Ak}$. A
pulled-back test has height $e^{(C+A)k}$ instead of $e^{(C+A)L^dk}$. The
increase of $C$ to $20(C+A+1)$ is made after the size constants and before
$k$. The common spare is enlarged to $\lceil e^{B_0k}\rceil$. The increase of
$r_v$ by $\kappa ALk$ is absent, since $r_*$ is unchanged by integer
operations. The remaining occurrences, namely $\log J=O(Lk)$ and
$\log(ab)=O(Lk)$, the auxiliary index sets of size $e^{O(Lk)}$, and
$\kappa=\lambda/D$ (harmless at $v=*$, since $r_*\in\{0,-\infty\}$), are
all covered by the replacement $L\to1$: they become $O(k)$, $e^{O(k)}$ and
irrelevant, respectively. Nothing else in that proof refers to $D$.

\emph{Lemma~\ref{lem:latnetpowrules}(1).} No change.

\emph{Lemma~\ref{lem:latnetpowrules}(2).} In the converse, the excess
$m|z_D-x_D|$, which was $o(k)$ ``since $D$ is fixed'', is now $m|z-x|$. This
is a constant, hence $o(k)$.

\emph{Lemma~\ref{lem:latnetpowrules}(3), forward direction.} For $bh\le k$ the
exact construction is used unchanged; its size is $e^{O(h)}$. For $bh>k$,
apply $\mathsf S^\natural$ at power $h$ with constant $bC$ and tolerance
$\xi/(3a(1+\tau))$. This gives tests of height
$e^{bCh}\ge e^{Ck}$, at most $e^{\xi k/3}$ members, and size $e^{Bh}\le e^{Bak}$.
The sentence ``For each sufficiently large $D$ this works simultaneously for
all such $h$ once $k$ exceeds $b$ times the power threshold'' becomes ``This
works simultaneously for all such $h$ once $k$ exceeds $b$ times the
threshold of $\mathsf S^\natural$ for this request'': every $h>k/b$ is then
above that threshold. The coefficient is the target itself with $r_*=0$.
The size constant $\max(B a,\,\text{crude})$ depends on $a$ only, as allowed.

\emph{Lemma~\ref{lem:latnetpowrules}(3), converse.} No change. Take $h=k$,
keep the terms with exponent zero, take the union of their integer families,
and divide prices by $\tau$.

\emph{Lemma~\ref{lem:latnetshears}.} Its proof uses only parts (1)--(3) of
Lemma~\ref{lem:latnetpowrules}, the rules of Lemma~\ref{lem:latnetrules} and
identity cancellation \eqref{eq:latnetcancel}, all at the trivial value. It
transfers verbatim.
\end{proof}

\begin{theorem}\label{xq:merge}
Theorem~\ref{thm:latnetmerge} holds with $\mathsf S$ replaced by
$\mathsf S^\natural$ in both hypotheses and in the conclusion, with the same
$\delta$.
\end{theorem}

\begin{proof}
Follow the proof of Theorem~\ref{thm:latnetmerge}, with $L$ replaced by $1$
and with the following changes.

(a) The size constants of the two hypotheses are the constants $B$ of
$\mathsf S^\natural$. They are fixed before $C,\xi$. The uniform size
estimate reads: all wire sizes, numbers of external indices and absolute values
of local entries in one application are at most $e^{Ak}$. Here $A$ depends on
$n$, $l$ and the two constants $B$, and not on $C$, $\xi$, $\zeta$.

(b) Choose $J=\lceil c\rceil$ and $k=\lceil K/J\rceil$, with $c\ge1$ fixed so
that $2(1+\rho)A/c<\eta/4$. This is the formula $J=\lceil cL\rceil$ at $L=1$.
$J$ is now a constant.

(c) The initial $D_Q$ contributes at most $2(1+\rho)\log Q\le2(1+\rho)Ak\le\eta Jk/4$,
using $J\ge c$.

(d) The test justification is unchanged; it does not involve $D$. For the
precision: a pulled-back test coefficient has $O(J)$ factors of size
$e^{O(k)}$ and $O(J)$ summed indices of such sizes. So it has height at most
$\exp(CK+A_1Jk)\le\exp(C_1k)$ with $C_1=J(C+A_1)$, using $K\le Jk$. The
composed local entries, all wire sizes and the spare $F^J$ are at most
$e^{A_1Jk}$.

(e) For given $C\ge1$ and $\xi>0$, choose $\zeta$ as in the original
proof. Apply both hypotheses with constant $C_1$ and tolerance $\zeta$, and
take $K$ so large that $k$ exceeds both thresholds. The price bound follows
as before. The term $2J\log6$ is $o(K)$ because $J$ is fixed. There are at
most $e^{(r+2)\zeta Jk}\le e^{\xi K}$ choices.

(f) The final size bound is $e^{A_1Jk}\le e^{2A_1K}$ for $K\ge J$. The
constant $2A_1$ depends on $A$ and $J$, hence on $n,\eta,\rho,l$ and the two
hypothesis constants, but not on $(C,\xi)$. This is the size requirement of
$\mathsf S^\natural$.
\end{proof}

The proof of Theorem~\ref{thm:latnetsizes} needs one passage from $\mathsf S$
to $\mathsf S^\natural$, at the price of halving the source horizontal
weight, with target horizontal weight zero.

\begin{lemma}[Passage to the frozen condition]\label{xq:batch}
Let $Y$ be an integer array with nonempty source index sets $A,B$ and nonempty
target index sets $A',B'$. Let $\rho>0$ and $x<x'$ with $x\ge\log|A'|+\log|B'|$. Then
\[
 \mathsf S_{2\rho,0}(Y;x)\quad\Longrightarrow\quad\mathsf S^\natural_{\rho,0}(Y;x').
\]
\end{lemma}

\begin{proof}
\proofstep{The hypothesis} Let $B_0$ be the constant of
$\mathsf S_{2\rho,0}(Y;x)$. Given $C_*\ge1$ and $\xi>0$, apply it with $d=1$,
$C=C_*$ and $\xi$, and fix one $D$ in the resulting eventual range. Put $\Lambda=1+\log D\ge1$.
Then for all large $\kappa$ there are $n\le e^{B_0\Lambda\kappa}$ and a family
$\cF$ with $Y^{\otimes\kappa}\otimes W_n\prec_{e^{C_*\Lambda\kappa}}\cF$ and
$\#\cF\le e^{\xi\kappa}$. Each member has a two-layer factorization of size at
most $e^{B_0\Lambda\kappa}$ with
$\log(p_1q_1)+2\rho\log s_1\le\kappa x+2\log n+\xi\kappa$. Here $p_1,q_1$ are
the vertical sizes and $s_1$ the source horizontal size; the target horizontal
size $s_2$ has weight $0$. Here $\Lambda$ is chosen after $C_*$.

\proofstep{Constants} Fix an integer $c\ge e$ that is at least $|A|,|B|,|A'|,|B'|$
and the absolute values of all entries of $Y$. Put
\[
 e_0=(x'+10\log c)\max\bigl(1,(2\rho)^{-1}\bigr),\qquad
\mathsf E=e^{e_0k},\qquad N=c^{5k},\qquad y=kx'+2\log N .
\]
Since $x\ge0$, we have $x'\ge0$. Hence $y\le\log\mathsf E$ and $y\le2\rho\log\mathsf E$.
Also $|A|^kN,|B|^kN,|A'|^kN,|B'|^kN\le c^{6k}\le\mathsf E$. The target is
$T_k=Y^{\otimes k}\otimes W_N$, with source index sets $\mathcal X=A^k\times[N]$,
$\mathcal Y=B^k\times[N]$ and target index sets $\mathcal X'$, $\mathcal Y'$.
We show $\mathsf S^\natural_{\rho,0}(Y;x')$ with size constant $35e_0$ and
spare $N$.

\proofstep{Intermediate forms} For $0\le j\le k$ and integers $p,q,s\ge1$, an
integer matrix $Z$ from $\mathcal X\times\mathcal Y$ to
$\mathcal X'\times\mathcal Y'$ is a \emph{$(j,p,q,s)$-form} if
\[
 Z=O\cdot(Y^{\otimes j}\otimes I_p\otimes I_q)\cdot U .
\]
Here $I_p$ is attached to the first point and $I_q$ to the second. The
factor $U=\sum_{t\le s}U^A_t\otimes U^B_t$ maps into
$(A^j\times[p])\times(B^j\times[q])$, with local matrices having entries in
$\{-1,0,1\}$. The factor $O$ maps out of $(A'^j\times[p])\times(B'^j\times[q])$
and is any matrix with entries in $\{-1,0,1\}$; no product structure is
required. Its \emph{form price} is $\pi=\log p+\log q+2\rho\log s+jx$. All
four terms are nonnegative. So $\pi\le y$ implies $p,q\le\mathsf E$ and
$s\le e^{y/(2\rho)}\le\mathsf E$.

\proofstep{(F1) Plain finish} Let $Z$ be a $(j,p,q,s)$-form with $\pi\le y$, and
let $r\ge1$ with $|B'|^j|B|^j\le sr$. Then $Z$ has a two-layer factorization at
weights $(1,\rho,0)$ with price at most $\pi+\rho\log r$ and size at most
$\mathsf E^{35}$.

Indeed, write $Y^{\otimes j}=\sum_{(\beta',\beta)}Y^{\otimes j}[\cdot,\beta';\cdot,\beta]\otimes e_{\beta'\beta}$
over $(\beta',\beta)\in B'^j\times B^j$. Here the first factor is a matrix from
$A^j$ to $A'^j$ and $e_{\beta'\beta}$ is a matrix unit at the second point.
Then $(Y^{\otimes j}\otimes I_p\otimes I_q)U$ is a sum of
$t:=|B'|^j|B|^j\le sr$ times $s$ products of local matrices. It maps into the
vertical index sets $A'^j\times[p]$ and $B'^j\times[q]$. This is the first
layer, with source horizontal size $ts$. For the second layer write
$O=\sum_{(y',\nu)}O[\cdot,y';\cdot,\nu]\otimes e_{y'\nu}$ over
$(y',\nu)\in\mathcal Y'\times(B'^j\times[q])$. This is a target horizontal
wire of weight $0$. The price is
\[
 \log(|A'|^jp)+\log(|B'|^jq)+\rho\log(ts)
 \le j(\log|A'|+\log|B'|)+\log p+\log q+\rho(2\log s+\log r)\le\pi+\rho\log r,
\]
using $x\ge\log|A'|+\log|B'|$. The vertical index sets have size at most
$c^k\mathsf E\le\mathsf E^2$. The horizontal sizes are at most $c^{2k}\mathsf E^2$ and
$|\mathcal Y'|c^k\mathsf E$, both at most $\mathsf E^3$ (we use (F1) only with $r\le c^{2k}$).
The local entries are at most $c^k\mathsf E\le\mathsf E^2$. Hence the size bound is at
most $\mathsf E^{35}$.

\proofstep{(F2) Narrow finish} Let $Z$ be a $(j,p,q,s)$-form with $p,q,s\le\mathsf E$,
$s\le c^{2k}$, and $p\le c^k$ or $q\le c^k$. Then $Z$ has a two-layer
factorization at weights $(1,\rho,0)$ with price at most $y$ and size at
most $\mathsf E^{35}$.

Suppose $p\le c^k$. Put $O'=O(Y^{\otimes j}\otimes I_p\otimes I_q)$, a matrix
with entries at most $\mathsf E^5$. Then
\[
 Z\bigl(\cdot,(\chi,\psi)\bigr)=\sum_{t\le s}\sum_{\mu}
  U^A_t(\mu,\chi)\Bigl(\sum_\nu O'(\cdot;\mu,\nu)\,U^B_t(\nu,\psi)\Bigr).
\]
Take as first layer the vertical index set $(A^j\times[p])\times[s]$ at the
first point, carrying $(\mu,t)$ with local matrix $U^A_t(\mu,\chi)$, and the
vertical index set $\mathcal Y$ at the second point, carrying $\psi$ unchanged.
The source horizontal size is $1$. The bracket is a matrix from these two
index sets to $\mathcal X'\times\mathcal Y'$. Realise it as in (F1) by a
target horizontal wire of weight $0$. The price is
$\log(|A|^jps)+\log|\mathcal Y|\le4k\log c+6k\log c\le y$. If instead
$q\le c^k$, exchange the roles of the two points. The sizes are bounded as
follows. The entries of the bracket are at most $q|B|^j\mathsf E^5\le\mathsf E^7$.
The target horizontal size is at most $|\mathcal Y'||\mathcal Y|\le\mathsf E^2$,
and the vertical sizes are at most $\mathsf E$. All of these are at most
$\mathsf E^{35}$.

\proofstep{(I) Insertion} Let $Z$ be a $(j+\kappa,p,q,s)$-form with $\pi\le y$
and $n\le\min(p,q)$. Let $H\ge0$. Suppose
$Y^{\otimes\kappa}\otimes W_n\prec_{H\mathsf E^{14}}\cF$, where every $f\in\cF$ has a
two-layer factorization at weights $(1,2\rho,0)$ with size at most $\mathsf E$ and
price at most $\kappa x+2\log n+d$. Let $g\in\N$ with $2^g>\mathsf E^7$. Then
$Z\prec_H\cG$ with $\#\cG\le g^3\,\#\cF$, and every member of $\cG$ is a
$(j,\tilde p,\tilde q,\tilde s)$-form with form price at most
$\pi+d+2\log2$.

Let $p'=\lfloor p/n\rfloor+1$, so that $p\le p'n\le2p$ and
$\log p'+\log n\le\log2+\log p$. Fix an injection $[p]\to[p']\times[n]$, and
likewise for $q$. Then $I_p$ is the restriction of $I_{p'}\otimes I_n$ to the
image. After reordering tensor factors,
$Y^{\otimes(j+\kappa)}\otimes I_p\otimes I_q$ is the restriction of
$Y^{\otimes j}\otimes I_{p'}\otimes I_{q'}\otimes(Y^{\otimes\kappa}\otimes W_n)$
to the images. Let $\varepsilon_{\rm in}$, $\varepsilon_{\rm out}$ be the
corresponding $0/1$ restriction matrices, which are products of local
matrices. Put
\[
 \Phi(G)=O\,\varepsilon_{\rm out}\,(Y^{\otimes j}\otimes I_{p'}\otimes I_{q'}\otimes G)\,
   \varepsilon_{\rm in}\,U .
\]
This is linear, and $Z=\Phi(Y^{\otimes\kappa}\otimes W_n)$. An entry of
$\Phi(G)$ is a combination of entries of $G$. Its coefficients are sums of
at most $\mathsf E^8$ products of an entry of $O$ (at most $1$), an entry of
$Y^{\otimes j}$ (at most $c^k\le\mathsf E$), and an entry of $U$ (at most $s\le\mathsf E$).
So the coefficients are at most $\mathsf E^{10}$. $Z$ has at most $\mathsf E^4$ entries.
Hence every column of $\Phi$ has absolute sum at most $\mathsf E^{14}$, and the
test-pullback rule of \S\ref{sec:latnet} gives $Z\prec_H\Phi(\cF)$.

For $f=O_fU_f\in\cF$ (vertical sizes $p_1,q_1$, horizontal sizes $s_1,s_2$),
\[
 Y^{\otimes j}\otimes I_{p'}\otimes I_{q'}\otimes O_fU_f
 =(I\otimes O_f)\,(Y^{\otimes j}\otimes I_{p'p_1}\otimes I_{q'q_1})\,(I\otimes U_f)
\]
by the mixed-product rule. So $\Phi(f)=O_*(Y^{\otimes j}\otimes I_{p'p_1}\otimes
I_{q'q_1})U_*$, with $O_*=O\varepsilon_{\rm out}(I\otimes O_f)$ and
$U_*=(I\otimes U_f)\varepsilon_{\rm in}U$. The factor $U_*$ is a sum of
$ss_1$ products of local matrices with entries at most $\mathsf E^3$. The entries of
$O_*$ are at most $\mathsf E^5$. The new sizes satisfy
\begin{multline*}
 \log(p'p_1)+\log(q'q_1)+2\rho\log(ss_1)+jx\\
 \le(\log p+\log q+2\log2-2\log n)+(\kappa x+2\log n+d)+2\rho\log s+jx
 =\pi+d+2\log2 .
\end{multline*}
Expand every entry of $O_*$, and every entry of the local factors of $U_*$,
in signed binary: an integer $z$ with $|z|<2^g$ equals
$\sum_{i<g}2^iz_i$ with $z_i\in\{-1,0,1\}$. This writes
$O_*=\sum_i2^iO_i$ and $U_*=\sum_{i_1,i_2}2^{i_1+i_2}U_{i_1i_2}$, where
$U_{i_1i_2}=\sum_tU^{A}_{t,i_1}\otimes U^{B}_{t,i_2}$. So $\Phi(f)$ is an
integer combination of the $g^3$ forms $O_i(Y^{\otimes j}\otimes I\otimes I)U_{i_1i_2}$,
all with the same $(j,p'p_1,q'q_1,ss_1)$. A test vanishing on these vanishes
on $\Phi(f)$. Let $\cG$ be the union of these sets over $f\in\cF$. As in
\ref{xq:S-trans}, $Z\prec_H\cG$.

\proofstep{Iteration} Let $C\ge1$ and $\xi'>0$ be given. Put
$\eta=\min(\xi',x'-x)/2>0$ and $C_1=\max(B_0,1)$. Apply the opening paragraph of this proof with
$C_*=4C_1(C+14e_0)$ and $\xi=\eta$, obtaining $\Lambda$. Fix an integer $m$
with $C_1\Lambda\le m\le2C_1\Lambda$. Fix $g_0\in\N$ with $2^{g_0}>e^{7e_0}$,
and put $g=g_0k$, so that $2^g>\mathsf E^7$. For large $k$ write $k=j_0+m\kappa$ with
$\kappa=\lfloor k/m\rfloor$ and $0\le j_0<m$. Then $\kappa$ is large, and
$k\le2m\kappa$.

For the resulting array $Y^{\otimes\kappa}\otimes W_n$ we have
$n\le e^{B_0\Lambda\kappa}\le e^{m\kappa}\le e^k\le c^k$. The member sizes are
at most $e^k\le\mathsf E$. The test height is
$e^{C_*\Lambda\kappa}\ge e^{2m\kappa(C+14e_0)}\ge e^{(C+14e_0)k}=e^{Ck}\mathsf E^{14}$.
The price is at most $\kappa x+2\log n+d$ with $d=\eta\kappa$.

$T_k$ is a $(k,N,N,1)$-form, with $O$, $U$ reorderings, and its form price
is $\pi_0=kx+2\log N$. We claim: for $0\le i\le m$, $T_k\prec_{e^{Ck}}\cG_i$
with $\#\cG_i\le(e^{\eta\kappa}g^3)^i$. Each member of $\cG_i$ either is a
$(j_0+(m-i)\kappa,p,q,s)$-form of form price at most $\pi_0+i(d+2\log2)$,
or has a two-layer factorization at $(1,\rho,0)$ of size at most $\mathsf E^{35}$ and
price at most $y$. For $i=0$ take $\cG_0=\{T_k\}$.

For the step $i\to i+1<m+1$, consider a member that is a form. Its form price is at
most $\pi_0+m(\eta\kappa+2\log2)\le kx+2\log N+\eta k+2m\log2$. For large $k$
this is at most $y$, because $\eta\le(x'-x)/2$ and $m$ is fixed. So
$p,q,s\le\mathsf E$. If $s\ge c^{2k}$, apply (F1) with $r=1$, which is possible
because $|B'|^j|B|^j\le c^{2k}\le s$. If $s<c^{2k}$ and $\min(p,q)\le c^k$,
apply (F2). Otherwise $\min(p,q)>c^k\ge n$, and (I) applies with $H=e^{Ck}$
and $j=j_0+(m-i-1)\kappa$. This replaces the member by at most
$e^{\eta\kappa}g^3$ forms with form price raised by at most
$d+2\log2$. Members that are already factorizations are kept. Combine the
families as in \ref{xq:S-trans}.

At $i=m$ every member that is a form is a $(j_0,p,q,s)$-form with $\pi\le y$. Apply
(F1) with $r=c^{2m}$, which is possible because $|B'|^{j_0}|B|^{j_0}\le c^{2m}$.
Its price is at most
$\pi_0+m(\eta\kappa+2\log2)+2\rho m\log c\le kx'+2\log N$ for large $k$.

\proofstep{Conclusion} For all large $k$, $T_k=Y^{\otimes k}\otimes W_N$ satisfies
$T_k\prec_{e^{Ck}}\cG_m$. The family size is
$\#\cG_m\le e^{\eta m\kappa}(g_0k)^{3m}\le e^{\eta k}(g_0k)^{3m}\le e^{\xi'k}$,
since $m$ is fixed. Every member has a factorization at weights
$(1,\rho,0)$ with price at most $kx'+2\log N\le kx'+2\log N+\xi'k$ and size at
most $\mathsf E^{35}=e^{35e_0k}$. The spare is $N\le e^{35e_0k}$. The constant
$35e_0$ does not depend on $(C,\xi')$. This is
$\mathsf S^\natural_{\rho,0}(Y;x')$.
\end{proof}

\begin{theorem}\label{thm:latnetsizes}
Apply Theorem~\textup{(XQ)}. There are positive numbers $\theta_i\to0$,
integers $m_i=4^iq_i$ with $q_i\ge1$, and fixed $n\ge1$, $\delta>0$, such that
\begin{align}
   &\mathsf S^\natural_{t\theta_i,t\theta_i}
                   (D_2;2\log2+t^2/m_i)
                   &&(i\ge0,\ t\ge1),          \label{eq:latnetcheap}\\
   &\neg\mathsf S_{\theta_i,0}
                   (M_n;2n m_i\log2+\delta)
                   &&(i\text{ sufficiently large}). \label{eq:latnetdear}
\end{align}
In \eqref{eq:latnetdear} the underlying finite set $X$ has $|X|=2^{m_i}$. In particular
\eqref{eq:latnetcheap} holds with $\mathsf S$ in place of $\mathsf S^\natural$.
\end{theorem}

\begin{proof}
\proofstep{Selection}
Abbreviate $\mathsf S^\natural_{\rho,\rho}(D_2;2\log2+x)$ by $S(\rho,x)$. We
first find $C\ge1$ such that for arbitrarily small $\rho>0$ there is $e>0$ with
\begin{equation}\label{eq:latnetselect}
    S(\rho,x)\Longrightarrow x\ge e,\qquad
    S(t\rho,Ct^2e)\quad(t\ge1).
\end{equation}
Write $A(\rho,c)$ for the assertion that all $x$ with $S(\rho,x)$ satisfy
$x\ge c\rho^2$. By Proposition~\ref{prop:latnetlower}, $A(\rho,c_0)$ holds on
$(0,1]$ for its constant $c_0>0$. By the converse there, $S(\rho,3\rho)$, so
$A(\rho,c)$ implies $c\rho\le3$. Failure of $A(\rho,c)$ implies
$S(\rho,c\rho^2)$ by monotonicity. If some $M>0$ satisfies $\neg A(\rho,M)$
for every $\rho>0$, use $e=c_0\rho^2$ for $\rho\le1$ and $C=\max(1,M/c_0)$.
Otherwise, given $b_0>0$, choose $\rho_1>0$ with $A(\rho_1,8/b_0)$. The
supremum of the $c>0$ for which $A(\rho,c)$ holds at some $\rho\ge\rho_1$ lies
between $8/b_0$ and $3/\rho_1$. Take a pair with $c$ strictly above half the
supremum. Then $\rho\le3/c<b_0$, and $A(t\rho,2c)$ fails for every $t\ge1$.
Use $e=c\rho^2$ and $C=2$.

\proofstep{The sequences $\theta_i,m_i$}
Set $u=1/(20000C^2)$. Choose pairs $\rho_i,e_i$ from \eqref{eq:latnetselect}
with $\rho_i<u/(3\cdot4^i)$, and put
\[
 q_i=\left\lceil\frac{u}{4^ie_i}\right\rceil,\qquad
 m_i=4^iq_i,\qquad \theta_i=72\rho_i .
\]
Since $e_i\le3\rho_i$, we have $u\le m_ie_i\le2u$. Thus $72^2Cm_ie_i\le1$.
Applying \eqref{eq:latnetselect} with $72t$ proves \eqref{eq:latnetcheap}.
The last assertion is $\mathsf S^\natural\Rightarrow\mathsf S$.

\proofstep{Proof of \eqref{eq:latnetdear}}
Choose $n\ge1$ with $(1+\log(n+1))/n\le u/12$. Let $\delta_M$ be the constant
of Theorem~\ref{xq:merge} for $n$ and $\eta=1$, and put $\delta=\delta_M/2$.
Fix a sufficiently large $i$ with $9\rho_i<\delta_M$ and $\rho_i<u/100$, and
suppose $\mathsf S_{\theta_i,0}(M_n;2nm_i\log2+\delta)$. Put $l=2^{m_i}$.
The target index sets of $M_n$ are $A'=B'=X^n$ with $|X|=l$, so
$\log|A'|+\log|B'|=2nm_i\log2\le2nm_i\log2+\delta$. Since
$\theta_i=2\cdot36\rho_i$, Lemma~\ref{xq:batch} with
$x'=2nm_i\log2+\delta_M>2nm_i\log2+\delta$ gives
\[
 \mathsf S^\natural_{36\rho_i,0}(M_n;2n\log l+\delta_M).
\]
The exchange $D_l$ is the $m_i$-th tensor power of $D_2$ up to reindexing.
By \eqref{eq:latnetselect} with $t=9$, $S(9\rho_i,81Ce_i)$. By the frozen
\eqref{eq:latnetint} and part (2) of Lemma~\ref{lem:latnetpowrules}
(Lemma~\ref{xq:frozen-calc}), $D_l$ has frozen excess at weights
$(1,9\rho_i,9\rho_i)$ at most
\[
          81Cm_ie_i\le162Cu=9\mu,\qquad \mu=18Cu .
\]
The frozen converse of \eqref{eq:latnetint} gives
$\mathsf S^\natural_{9\rho_i,9\rho_i}(D_l;2\log l+9\mu)$.
Theorem~\ref{xq:merge} at $9\rho_i<\delta_M$, with $y=9\mu$, gives
$\mathsf S^\natural_{9\rho_i,9\rho_i}(P_r;2n\log l+9r\mu+1)$ for every
$0\le r\le n$. The frozen Lemma~\ref{lem:latnetshears} gives $D_l$ frozen
excess at $(1,\rho_i,\rho_i)$ at most
\[
     14\mu^2+3b+18\rho_i
       \le\left(\frac{14\cdot18^2}{20000}
                 +\frac1{36}+\frac{24}{100}\right)u
       <\tfrac34 u .
\]
Take the $m_i$-th tensor root (frozen part (2), using the finite crude
exchange rate). Return to integer tests by the frozen converse of
\eqref{eq:latnetint}. This gives $S(\rho_i,3u/(4m_i))$, and
$3u/(4m_i)\le3e_i/4<e_i$ since $u\le m_ie_i$. This contradicts
\eqref{eq:latnetselect}.
\end{proof}

\subsection{Construction of the gauges}
\label{sec:latnetcost}

\sectionopening{In this subsection, we return to the rings of
Section~\ref{sec:latvoldata}, represent matrices over them by arrays
$Z_i(M)$, define the gauges $c$ by \eqref{eq:latnetcost}, and prove the
single-matrix rules of Subsection~\ref{sec:latpriceaxioms}
(Proposition~\ref{c26:prop:single}). We use
Theorem~\ref{thm:latnetsizes} (Subsection~\ref{sec:latnetshears}) and the
rules of Subsections~\ref{sec:latnetcalc}--\ref{sec:latnetpower}. The
comparisons between places follow in Subsection~\ref{sec:latnetordinary}.}

Use the actual sequences in the allowed
ring at a step, retaining every
factorial index. Let $P$ consist of
the chosen finite primes and all the
embeddings of $E$ separately. Thus the
coefficients are integral at finite
primes outside $P$. We shall take $K=E$
in Section~\ref{sec:latnetcalc}.

Fix once and for all a sequence
$\theta_i,m_i$ as in
Theorem~\ref{thm:latnetsizes}. At
each step we use the same construction
for every nonempty finite index set
$I$. Fix a level $j\ge0$ and for $i\ge j$
put
\begin{equation}\label{eq:latnetblocks}
 b_i=4^{-j}m_i,\quad
 X_i=(\{0,1\}^I)^{b_i},\quad
       d_{i,D}=\log D+2\log |X_i|.
\end{equation}
Each $b_i$ is a positive integer.
Use a block of coordinates indexed by
$\{1,\ldots,D\}\times X_i$ at the first
point and one indexed by $X_i$ at the
second. Represent the term $T^t a[\gamma]$
by $T^t$ times the tensor product of
$a_D$ on the first coefficient index
and the permutation $\gamma$ applied
simultaneously in the $b_i$ positions
of the pair of elements of $X_i$. Extend linearly
and represent each matrix by blocks,
the external row and column indices
being attached to the first point
alone. Write $Z_i(M)$ for this array
as $D$ varies. These representations
preserve sums, products and identities
since coefficient and permutation
operators act on disjoint indices.
All four index sets have cardinality $e^{O(L)}$
or smaller for each fixed $i,M$.

For $(v,\eta)$ and for $(*,1)$ use
$\lambda=\eta$ and $\lambda=1$,
respectively. Call a real $x$ admissible
for $M$ at this index if
\begin{equation}\label{eq:latnetadm}
       \mathsf L_{1,\theta_i,0}
                (Z_i(M);d_{i,D}+x)
                  \quad\text{for every sufficiently large }i.
\end{equation}
Define
\begin{equation}\label{eq:latnetcost}
                  c(M)=\inf_{x\ \mathrm{admissible}}e^x .
\end{equation}
These are the proposed $c_{j,v,\eta}$
and $c_{j,0}$. In particular $i$ is
fixed before specifying a tensor-power
range in \eqref{eq:latnetrate} or choosing
a size bound there. There is no uniform
bound on the cardinalities of the index sets as $i$ grows.

\begin{proposition}\label{c26:prop:single}
Apply Theorem~\textup{(XQ)}. Let $j\ge0$ and let $c$ be the gauge \eqref{eq:latnetcost} at an index
$(v,\eta)$ or $(*,1)$. Then $0\le c(M)<\infty$ for every matrix $M$ over
$\mathcal L$, left multiplication by matrices over $O^l$ and right
multiplication by matrices over $O^r$ do not increase $c$, and
\eqref{eq:latpricetri}, \eqref{eq:latpricecopies} and
\[
   c((1))\le1,\qquad c((1)\oplus M)\ge1+c(M)\quad\text{if }c(M)>0
\]
hold. Thus $c$ satisfies the rules of Subsection~\ref{sec:latpriceaxioms}
for a single gauge.
\end{proposition}

\begin{proof}
\proofstep{Rates for the multipliers}
For fixed $i$, consider a decomposition
\begin{equation}\label{eq:latnetleft}
             Z=\sum_{g=1}^G T^{t_g} A_g\otimes B_g
\end{equation}
where $G\ge1$, the $t_g$ are fixed,
$A_g$ are matrices over $E$ at the
first point, and $B_g$ are zero-one
matrices at the second. Suppose
$r_v(A_g)\le y+t_g+o(1)$ as $D$ grows,
uniformly over this finite list. Then
\begin{equation}\label{eq:latnetlocal}
              \mathsf L_{0,\rho,\rho}(Z;y+\rho\log G).
\end{equation}
Indeed, in the $h$-th power group
by the pair consisting of the total
exponent and the product of the $h$
chosen entries of the $A_g$. There
are at most $(h+1)^{N_D}$ groups,
where $N_D$ is the total number of
indexed entries of the $A_g$, by
recording their multiplicities. This
is $e^{o(k)}$ for $h\le ak$, since
$D$ is fixed before taking $k$ large.

For a pair $(t,z)$ use $T^t$ times
the coefficient $zF$, where $F$ is
the sum over $h$-tuples of indices $g$
of the following products. At the
first point it is the indicator that
the exponent and the product of
entries are the designated pair.
At the other it is the product of
the corresponding $B_g$ entries.
This gives all terms exactly once.
The integer family for $zF$ consists
just of $F$, since the target is a
scalar multiple. Its source horizontal
size is $G^h$, with vertical sizes
the target dimensions and identity
maps on the target side. Empty matrices can be
discarded. The price is $\rho h\log G$
and the size bound is $e^{O(Lk)}$.
Moreover
\[
           r_v(zF)\le hy+t+o(k)+\kappa h\log G
                                 =hy+t+o(k).
\]
Indeed each entry of $F$ is a sum of
at most $G^h$ ones and every absolute
value used here bounds an integer by
its ordinary absolute value. This proves
\eqref{eq:latnetlocal}.

Each entry of a matrix over $O^l$ is
a sum of terms with
$\eta w_v(a)\le t$ at an ordinary
place, or $t\ge0$ at the auxiliary
index. This follows by distributing
products of generators, since matrix
multiplication at the coefficient index
multiplies the maximum norm by at most $D$,
with $D^{-1}\log D\to0$. In particular
a zero or an entry of weight $-\infty$
creates no exception, by first taking
arbitrary finite upper bounds for its
growth. The same holds for $O^r$ with
separate permutations. For each term
of $Z_i(M)$ we can decompose its
permutation matrix by choosing the
source and target indices at the second point
and using their matrix unit there.
Take the corresponding slice at the
first point, including the coefficient
and the external matrix unit.
Thus \eqref{eq:latnetleft} holds with
$y=0$ for integral multipliers and
with some finite $y$ independent of
$i$ for any fixed $M$, by the finite
list of growth bounds. The number
of terms can depend on $i$.

Now \eqref{eq:latnetlocal} gives
rate zero at $(0,0,0)$ for left
multipliers over $O^l$. For $O^r$
there is no need for the slicing.
Each permutation already splits as
a product, so $G$ can be chosen
independent of $i$. Hence the rate
at $(0,\theta_i,\theta_i)$ is at most
$\theta_i\log G\to0$. The composition
rules of Lemma~\ref{lem:latnetrules}
show that either multiplication cannot
increase $c$. More explicitly, if
$x$ is admissible then $x+\xi$ is
admissible for the product for every
$\xi>0$, and we take the infimum and
let $\xi\downarrow0$.

\proofstep{Finiteness and shifts}
Every matrix has an admissible $x$.
Indeed, for $p\ge1$ external columns
compose the zero-weight bound $y$
for the matrix with the identity on
its source at $(1,\theta_i,0)$, of
rate $d_{i,D}+\log p$. Thus $y+\log p$
is admissible. Empty and zero matrices
have every $x$ admissible, since only
the zeroth power can be nonzero.
This proves finiteness and also gives
$c((1))\le1$ by the direct identity
construction. A common exponent shift
translates the admissible rates exactly,
so $c(T^t M)=e^{-t}c(M)$.

\proofstep{Direct sums and triangular matrices}
For admissible $x,y$ for $M,N$ the
block sum has the rate
\[
             d_{i,D}+\log(e^x+e^y)+\theta_i\log2
\]
for every sufficiently large $i$,
by placing the two matrices in
their corners, extended by zeros, and applying
\eqref{eq:latnetaddition}. Take the
outer limit by allowing an arbitrary
constant positive excess, then take the
two infima separately. This gives
$c(M\oplus N)\le c(M)+c(N)$, also when
$c(M)=0$ or $c(N)=0$.

In the $h$-th power of a block upper triangular
matrix the source and target external
indices determine $\epsilon,\epsilon'\in\{0,1\}^h$, with
$\epsilon_l=1$ (resp.\ $\epsilon'_l=1$) if and only if position $l$
is in the second block. On a nonzero entry
$\epsilon'\le\epsilon$ coordinatewise. Restrict both sides by
indicators to $|\epsilon|=|\epsilon'|=u$; then
$\epsilon=\epsilon'$. Summing over $0\le u\le h$
therefore gives exactly the corresponding
power of the diagonal part. These indicators
are at the first point only, and the
$h+1$ terms have uniform data
from the same initial power. This
proves the second inequality in
\eqref{eq:latpricetri}.

\proofstep{Copies}
Consider $M\oplus N$
and $(T^{\log q}M)^{\oplus q}\oplus N$.
In the $h$-th power restrict by indicators to exactly $u$
occurrences of the first kind of block
on both sides. The new part is the old
one tensored with $I_{q^u,1}$, shifted
by $T^{u\log q}$. Indeed record the
copy indices in order of occurrence,
as a single block of coordinates at the first point.
The two occurrence patterns already
have to agree by diagonality, and
the new requirement is equality of
the ordered lists. This identification
uses a local reindexing restricted to
the chosen patterns, with zero extension
elsewhere. By \eqref{eq:latnetcancel} with $(a,b)=(q^u,1)$, the shift
$T^{u\log q}$ exactly compensates the term $u\log q$ in both directions. Taking
all $h+1$ parts, uniformly since
$u\le h\le ak$, proves equality of
admissible bounds in both directions.
This proves \eqref{eq:latpricecopies}.

\proofstep{A lower bound from a unit summand}
Let $x$ be admissible for $(1)\oplus M$.
Fix integers $a\ge r\ge1$, put
$g=\binom ar$, and work at each
sufficiently large $i$. Take the
$a$-th tensor power at rate
$a(d_{i,D}+x)$. Restrict the source
and target indices to patterns of $r$ copies
of $M$ among $a$ positions. Sort
the positions on each side, keeping
the pattern itself as an index at
the first point. For each pattern use the order
of occurrence within each kind of
position. The result is precisely
\[
        Z_i(M)^{\otimes r}
        \otimes I_{g,1}\otimes
        I_{(D|X_i|)^{a-r},|X_i|^{a-r}} .
\]
Indeed different patterns give a zero
entry, and for the same pattern the
inactive positions contribute only
identity factors.

Sorting involves the second point
as well. The map on the source side from the sorted
to the original indices is a sum
over the $g$ patterns of products
of zero-one local matrices, the first
one enforcing the given pattern and
including the required external
injections. By \eqref{eq:latnetlocal}
it has rate $\theta_i\log g$ at
$(0,\theta_i,\theta_i)$. The reverse
sorting on the target side likewise has
rate zero at $(0,0,0)$. Apply the
third and second composition rules
in that order. Cancel the two
identities and take the $r$-th tensor
root using finiteness already proved.
We have obtained a rate for $Z_i(M)$
at most
\[
             d_{i,D}+\frac{ax-\log g+\theta_i\log g}{r}.
\]
Empty blocks give zero and can be
omitted. Letting $i$ tend to infinity
with $a,r$ fixed gives
$\binom ar c(M)^r\le e^{ax}$.

Summing over $r=1,\ldots,a$ gives
$(1+c(M))^a\le1+a e^{ax}$.
If $c(M)>0$, taking $a$-th roots
and letting $a$ grow yields
$1+c(M)\le e^x$, since
$(1+ae^{ax})^{1/a}\to\max(1,e^x)$.
Taking the infimum proves the unit rule.
\end{proof}

\subsection{The comparison between places}
\label{sec:latnetordinary}

\sectionopening{In this subsection, we prove the two arithmetic
comparisons \eqref{eq:latpriceprod} and \eqref{eq:latpriceupper} for the
gauges $c$ of Subsection~\ref{sec:latnetcost}
(Proposition~\ref{prop:latnetordinary}), by the product formula. They are
used in Theorem~\ref{thm:latnetfinish} (Subsection~\ref{sec:latnetfinish}).}

The set $P$ is fixed, and all the places are compared at the same
$i,D,k,h$.

\begin{proposition}\label{prop:latnetordinary}
The gauges $c$ of \eqref{eq:latnetcost}
satisfy \eqref{eq:latpriceprod} and
\eqref{eq:latpriceupper} on every
rectangular matrix over $\mathcal L$.
\end{proposition}
\begin{proof}
\proofstep{Pooling the expansions}
Fix $j,M,\eta$ and choose admissible
$x_v$ at the ordinary indices $(v,\eta)$.
We shall prove admissibility of
$\bar x=|P|^{-1}\sum_{v\in P} x_v$ at
the auxiliary index. Choose $i$ in
the common tail, fix $a\ge1$ and
$0\le h\le ak$. Work with
$Z=Z_i(M)^{\otimes h}$.
The possible exponents of $Z$ number
at most $(h+1)^{|E_0|}$ for a fixed
finite set $E_0$ of exponents of $M$,
by recording multiplicities. Every
coefficient is integral outside $P$,
by the choice of the ring at the step and
the permutation representation.

Choose the size constants for the
$|P|$ rates first. As in
Lemma~\ref{lem:latnetrules} take a
common spare $m$ by enlarging the spares, taking
the initial precision high
enough that after this enlargement all the
local data apply at height
$H=\exp(CL^d k)$ with tolerance
$\xi/4$. The number of entries of
$Z\otimes W_m$ is at most $e^{A Lk}$
with fixed $A$. Write
\[
          f=h d_{i,D}+2\log m,\qquad
          y_v=f+h x_v+\xi k/4,\qquad
          X=f+h\bar x+\xi k .
\]

For each actual exponent $t$ let $U_t$
be its whole coefficient in $Z\otimes W_m$.
From all the local expansions pool the
integer families for terms of exponent
$t$, retaining just factorizations of
price at most $X+t$. The pool has
cardinality at most
$|P|e^{\xi k/2}\le e^{\xi k}$ eventually.
We claim that $U_t$ passes its tests
of height $H$. Let $\ell$ be such a
test annihilating the pool and put
$z=\ell\cdot U_t$. At each $v$, the
local pieces with $a_\nu=t$ and
$r_v(U_\nu)>y_v-X$ pair to zero,
since by \eqref{eq:latnetbudget} their
entire testing family was retained.
If $z\ne0$, the other pieces give
\begin{equation}\label{eq:latnetpool}
  \frac{\eta}{D}\log|z|_v
      \le y_v-X+
          \frac{\eta}{D}\big(CL^d k+A Lk+\xi k/4\big).
\end{equation}
Indeed there are at most $e^{\xi k/4}$
pieces at that exponent and at most
$e^{ALk}$ scalar products of entries
to sum for each piece. The same bound
works at finite places.

\proofstep{The product formula}
The number $z$ is integral off $P$.
The product formula
\cite[Theorem~8.8, pp.~137--138]{ANT}
gives $\sum_{v\in P}\log|z|_v\ge0$
for $z\ne0$, since omitted factors
have absolute value at most one.
Here $|\pi|_{\mathfrak p}=(N\mathfrak p)^{-1}$
and the two copies of the complex
modulus multiply to the normalized
squared modulus. But summing
\eqref{eq:latnetpool} has upper bound
$-3|P|\xi k/4+o(k)$, because
$L^d/D\to0$. This proves the claim
for all sufficiently large $D,k$.

Use one term per nonzero $U_t$ at
the trivial place. Then $r_*(U_t)=0$,
the number of exponents is $e^{o(k)}$
and the retained prices suffice for
\eqref{eq:latnetbudget}. Thus $\bar x$
is admissible. Exponentiating gives
\[
     |P|c_{j,0}(M)\le |P|e^{\bar x}
                              \le\sum_{v\in P}e^{x_v},
\]
using $e^{x_v-\bar x}\ge1+x_v-\bar x$.
Taking the infima independently proves
\eqref{eq:latpriceprod}.

\proofstep{Proof of \eqref{eq:latpriceupper}}
Conversely fix $v\in P$ and bounds
$b_i$ for the rows as in
\eqref{eq:latpriceupper}, now writing
$b_s$ for the bound on row $s$ to
distinguish it from the block sizes $b_i$ of \eqref{eq:latnetblocks}.
Put $M'_{st}=T^{-\eta b_s}M_{st}$ and
take an admissible $x$ for $M'$ at
the trivial index. At fixed $i$ use
the expansions for $Z_i(M')^{\otimes h}$
with tolerance $\xi/4$. The representation
commutes with external row shifts. For
each exponent $t$ collect the integer
families of this exponent. Their union
tests the whole coefficient, and each
price is at most
\[
              f+hx+t+\xi k/4 .
\]
Partition the target indices at the
first point by the value
$w=\eta\sum_{l=1}^h b_{s_l}$ of their
external row indices $(s_1,\ldots,s_h)$. There are polynomially
many possibilities for $w$ and for $t$.
Apply the corresponding zero-one indicator
to each whole coefficient and to its
family. This operation does not increase
test heights or prices. Call the resulting
coefficient $U_{t,w}$.

In the ordinary norm
$r_v(U_{t,w})\le w+o(k)$. Indeed,
a single entry of $Z_i(M')$ at row $s$
is a sum of a bounded number, say at
most $B_0\ge1$, of monomials with
coefficient of scaled logarithm at
most $\eta b_s+o(1)$, uniformly by
the fixed presentations of the entries
of $M$. The shifts change no scalar
coefficients. The power yields at most
$B_0^h$ products at a single entry,
so the error is at most
$h\,o(1)+(\eta/D)h\log B_0=o(k)$.
The target for $M$ with spare is
$\sum_{t,w} T^{t+w}U_{t,w}$. Its
coefficient bounds in
\eqref{eq:latnetbudget} therefore
allow all the retained prices with
excess $\xi k$. All family and outer
cardinality bounds hold as before.
Thus $x$ is admissible at $(v,\eta)$
for $M$, giving \eqref{eq:latpriceupper}
upon taking the infimum.
\end{proof}

\subsection{Transfer, exponential decay and strict positivity}
\label{sec:latnetfinish}

\sectionopening{In this subsection, we verify the remaining conditions
of Subsection~\ref{sec:latpriceaxioms} for the gauges $c$
(Theorem~\ref{thm:latnetfinish}), using
Proposition~\ref{c26:prop:single}, Proposition~\ref{prop:latnetordinary}
and Theorem~\ref{thm:latnetsizes}, and deduce the model of
Corollary~\ref{cor:latabsaction} (Corollary~\ref{cor:latnetresult}).
Theorem~\textup{(XQ)} enters only through Theorem~\ref{thm:latnetsizes}.}

\begin{theorem}\label{thm:latnetfinish}
Apply Theorem~\textup{(XQ)}.
For the actual one-block coefficient
rings of the finite steps the gauges $c$ of
\eqref{eq:latnetcost} satisfy all the
conditions of Section~\ref{sec:latpriceaxioms},
with $C_*=e$ in \eqref{eq:latpriceexp}.
\end{theorem}
\begin{proof}
The rules for a single gauge are
Proposition~\ref{c26:prop:single}, and the
two arithmetic comparisons are
Proposition~\ref{prop:latnetordinary}.
We check the three remaining conditions.

\proofstep{Transfer}
Fix a list of row shifts and a subset
$Z\subseteq I$. At each $i\ge j$ put
$u=4^{-j}m_i |Z|$. Reorder the coordinates of each
block into $u$ active and
$b_i|I|-u$ inactive coordinates. The exchange
on $Z$ is now $D_{2^u}$ tensored with
the identity on the inactive coordinates and
the first coefficient index. For the
whole block sum of rows in
\eqref{eq:latpricecommon} the same
identity factors out. By applying
\eqref{eq:latnetcancel} to its powers,
the rate bound in \eqref{eq:latnetadm}
is equivalent to rate $2u\log2+x$
for the corresponding block sum of
rows $[I,T^tD_{2^u}]$ without inactive
indices. The latter does not involve
the coefficient ring, and it depends
on $I,Z,j$ only via $4^{-j}|Z|$.
The field $E$ and the factorial indices
are shared throughout. This proves
\eqref{eq:latpricecommon} also for the
empty subset.

\proofstep{Decay}
Let $I$ be a singleton. Write
$t=2^j,\ \tau=1/t$ and take $a\ge0$.
By \eqref{eq:latnetcheap} and
\eqref{eq:latnetint} the exchange of
one coordinate at $(\tau,\theta_i,\theta_i)$
has excess $\tau t^2/m_i$. The
$b_i=m_i/t^2$ copies together therefore
have excess $\tau$. Include the
coefficient identity at its direct
price. Place the identity and the
shifted exchange in the two source
corners of a row. By
\eqref{eq:latnetaddition} at the same
weights their sum has rate at most
\[
       \tau d_{i,D}
           +\tau\log(1+e^{1-a})+2\theta_i\log2 ,
\]
since the shift is $T^{\tau a}$.
Compose on the left with the identity
on the target at $(1-\tau,\theta_i,\theta_i)$,
of rate $(1-\tau)d_{i,D}$, and decrease
the last weight to zero. As
$\theta_i\to0$ this gives
\[
      c_{j,0}(R_I(\tau a))
             \le(1+e^{1-a})^\tau
             \le1+e\,\tau e^{-a},
\]
the last inequality by concavity.

\proofstep{Strict positivity}
Use $n,\delta$ from \eqref{eq:latnetdear}
and choose $|I|=n$ and $j=0$. Every
permutation of the $2n$ coordinate positions
belongs to $\Gamma$. Indeed transpositions
of positions at one point are local, exchange
of two corresponding coordinates is available
by definition, and conjugating that
exchange by a local permutation gives
any cross transposition. Form a row
$M$ of the resulting group elements,
one column per permutation, with
coefficient $1$ and exponent zero.
The represented row has its permutation
index at the first source index. Reading the
$m_i$ copies down each coordinate position
as a single element of $\{0,1\}^{m_i}$ identifies this
row with $M_n$ on a set of
cardinality $2^{m_i}$, together with $I_{D,1}$.
An admissible $x\le\delta$ would,
after identity cancellation, give
rate $2n m_i\log2+\delta$ for $M_n$
at $(1,\theta_i,0)$ for all sufficiently
large $i$. The converse in
\eqref{eq:latnetint}, applied separately
at each such fixed $i$, contradicts
\eqref{eq:latnetdear}. Thus
$c_{0,0}(M)\ge e^\delta>1$. This is
the single matrix required in
\eqref{eq:latpricepositive}.
\end{proof}

\begin{corollary}\label{cor:latnetresult}
Apply Theorem~\textup{(XQ)}. Then for every number field $E$
there exists a model as in
Corollary~\ref{cor:latabsaction}.
In particular the model gives a
nonconstant continuous map on $C_E$
with the stated height bound, prime
congruences and period assertion.
For $E=\Q$ the aggregate estimates
\eqref{eq:latredmean} and
\eqref{eq:latredshort} also hold.
\end{corollary}
\begin{proof}
Use the rings allowed at the successive
steps with index sets of cardinality $4^\ell$ at step
$\ell$, and any increasing exhaustion
by the finite prime sets. Theorem~\ref{thm:latnetfinish}
allows Theorem~\ref{thm:latpricevol}
to be applied to these very rings with
the same sequence of blocks of coordinates. Thus
Theorem~\ref{thm:latcubeinfinite}
gives the degree and action hypotheses
and the charge family on a common
system. Theorem~\ref{thm:latabsallE}
supplies the annular estimate for the
idèle equal to $-1$ above $2$ and one
elsewhere. Its conclusion gives the
assertions.
\end{proof}

The finite-step construction and
this corollary use no automorphic
zero assertion. The aggregate
specializations alone do not give
a pointwise decomposition into
periodic orbits or the required
comparisons on a common fibre. These
remain separate issues in applying
this route to the energy calculation.

\section{First traces and the deletion of finite factors}\label{sec:lattraces}

\sectionopening{In this section, we use Theorem~\ref{thm:latcentral} and the return
hypotheses of Section~\ref{sec:latperiodic} to obtain the first traces from a
localized estimate (Subsection~\ref{c26:sec:firsttraces}).
Theorem~\ref{thm:latcommon} (Subsection~\ref{c26:sec:common}) uses
simultaneous comparisons to avoid local integral formulas,
Corollary~\ref{cor:latorbitzeros} (Subsection~\ref{c26:sec:orbitzeros}) treats
zeros with additional finite factors deleted,
Subsection~\ref{sec:latprojection} gives the deletion argument in degree two
for bounded eigenfunctions, and Theorem~\ref{thm:latcycles}
(Subsection~\ref{sec:latcycles}) recovers the
cycles from finitely many twists.}

\subsection{First traces from a localized estimate}
\label{c26:sec:firsttraces}

\sectionopening{In this subsection, we deduce from
Theorem~\ref{thm:latcentral}, Lemma~\ref{lem:latreturn} and
Proposition~\ref{prop:latorbit} the estimate \eqref{eq:latorbiterror} for the
first traces, and compute the trace of an induced representation at $z_p$
(Lemma~\ref{c26:lem:induce}). Both are used in
Subsections~\ref{c26:sec:common}--\ref{sec:latcycles} and
Section~\ref{sec:latsympow}.}

Let $\rho$ be a signed sum of characters of
continuous unitary representations of $Z$ and
let $R$ be their direct sum. Assume the return
hypotheses of Lemma~\ref{lem:latreturn}.
Suppose that with probability tending to one
the \eqref{eq:latsmallbox} and the rank hypotheses
above hold for $H_v$ whenever
its positions form a nonzero discrete subgroup.
Require them at every positive multiple of its
length, with $C$ fixed. For large $p$ one can
therefore select an $H=H_v$ satisfying the
conclusions of that lemma and
Proposition~\ref{prop:latorbit}. The choices need
not be compatible for different $p$.

These selections give \eqref{eq:latperiod}
with $C_0=C+1$. Consequently
Theorem~\ref{thm:latcentral} applies, and
primitivity gives $\ell=\log p$. The measure
\[
        \omega_{p,j}(D)=
           \frac{\kappa(\{j\log p\}\times D)}{\log p},
                       \qquad D\subset K\text{ Borel},
\]
is a probability measure. The rank estimate puts mass
at least $1-(C+1)p^{-j}$ on the compact
coordinates of $\mathcal C_{j\log p}(H)$.
On this set the value of $\rho$ is precisely
$\rho(z_p^j)$ by blockwise conjugacy in
Lemma~\ref{lem:latreturn}. Indeed all elements
of $H$ at that position have the same image
under $P$. We have proved
\begin{equation}\label{eq:latorbiterror}
   |M_\rho(p,j)-\rho(z_p^j)|
                   \le 2(C+1)\|\rho\|_\infty p^{-j}
                            \qquad(j\ge1).
\end{equation}
In particular the bound at $j=1$ is more than
sufficient for \eqref{eq:latsoft} if the actual
first traces equal $\rho(z_p)$ at every sufficiently
large prime. No exact support assertion on the
compact factor is required. If two selected
orbits of the same primitive length give these
lower bounds, their compact conjugacy sets at
the first slice intersect for sufficiently large
$p$, since each has mass greater than $1/2$.

\begin{lemma}\label{c26:lem:induce}
Let $F$ be a number field represented by an open subgroup $S$ of
$Z$ with $[Z:S]=[F:\Q]$. For each sufficiently
large $p$ let the $S$-conjugacy classes in
$[z_p]_Z\cap S$ be indexed bijectively by the
finite places $v$ of $F$ with $\mathrm Nv=p$, with
representatives $b_v$, and assume
\begin{equation}\label{eq:latcentralizer}
                   C_Z(b_v)\subset S
\end{equation}
for each such $v$. Let $D$ be a finite-dimensional
continuous unitary representation of $S$. Then
\begin{equation}\label{eq:latinduce}
        \Tr(\operatorname{Ind}_S^Z D)(z_p)
               =\sum_{\mathrm N v=p}\Tr D(b_v).
\end{equation}
\end{lemma}

\begin{proof}
Take one copy of the space of $D$ at
each coset $gS$, using a representative $g$.
The action of $z$ sends this copy to that at
$zgS$, with matrix $D(g'^{-1}zg)$ for its chosen
representative $g'$. Multiplication gives a
representation by cancellation of the intermediate
representatives. It is unitary in the direct
sum norm and continuous since the finitely many
permutations of cosets are locally constant.
Only fixed cosets contribute to the trace. For
$z=z_p$ their assigned $S$-classes are those of
$g^{-1}z_p g$. This gives every class above.
If two cosets give the same class, adjust the
representatives on the right so that their
conjugates of $z_p$ coincide with $b_v$. The
representatives differ on the right by an
element of $C_Z(b_v)$ and hence define the same
coset by \eqref{eq:latcentralizer}. This proves
\eqref{eq:latinduce} including the case of no
fixed cosets.
\end{proof}

The hypotheses on classes and centralizers can
be replaced by a bijection between the fixed
cosets and the places of norm $p$, with the
prescribed trace on each fixed coset. For
two representations the same bijection must
work for both. This form allows distinct places with the same
character values. In either form, given two
representations $D_1,D_2$ of the same $S$,
using $D_1\otimes D_2$ in \eqref{eq:latinduce}
produces
\[
                  \sum_{\mathrm N v=p}
                            \Tr D_1(b_v)\Tr D_2(b_v).
\]
This is the first entry of a Rankin--Selberg
pair when the two traces are the corresponding
local traces. Multiplying two separately induced
traces would also include contributions indexed
by distinct places, which need not vanish.

\subsection{Using simultaneous comparisons to avoid local integral formulas}
\label{c26:sec:common}

\sectionopening{In this subsection, we deduce temperedness of all unitary
cuspidal representations of degree at most $N$ from simultaneous comparisons
for pairs (Theorem~\ref{thm:latcommon}), using \eqref{eq:latorbiterror} and
Lemma~\ref{c26:lem:induce} of Subsection~\ref{c26:sec:firsttraces} in place of
local integral formulas.}

The geometry need only furnish
the energy, periodicity and first traces. There
is no requirement on the distribution in the
compact factor at a bad prime, or on the
archimedean part of \eqref{eq:latcharmeas} beyond
what follows from the scalar measure.

\begin{theorem}\label{thm:latcommon}
Fix a number field $F$ and an integer $N\ge2$. Let
$K'=F(\mu_M)$ be the field of
Section~\ref{sec:descent} for this $N$. Suppose
that for every two unitary cuspidal representations
$\Pi,\tau$ over $K'$ of degrees
$2\le m\le N$, $1\le d\le\lfloor m/2\rfloor$
the following conditions hold.
\begin{enumerate}
\item There are $Z$, a cone with energy and a
measure as in Section~\ref{sec:latenergy} before
\eqref{eq:latperiod}. An open subgroup $S$
represents $K'$ as in \eqref{eq:latinduce}.
Two finite-dimensional continuous unitary
representations $D_1,D_2$ of $S$ give the local first traces of $\Pi,\tau$
respectively at all but finitely many degree-one
places via the same $b_v$.
\item For $R=\operatorname{Ind}_S^Z(D_1\otimes D_2)$
and the $z_p$ used in \eqref{eq:latinduce}, the
return and localized rank conditions leading
to \eqref{eq:latorbiterror} hold.
\end{enumerate}
The data may vary with the pair. Then every
unitary cuspidal representation of degree at
most $N$ over $K'$ or $F$ is tempered at every
place.
\end{theorem}
\begin{proof}
\proofstep{First discrepancies}
For each pair put $\rho=\Tr R$. By
\eqref{eq:latorbiterror} and \eqref{eq:latinduce},
the first discrepancy for the pair is $O(p^{-1})$
for all sufficiently large $p$. Finite exceptional
sets depend on the pair. By
Theorem~\ref{thm:latcentral} and
Proposition~\ref{prop:latlogaux} the auxiliary
logarithmic derivative has bounded data, real
residues and the required count of its central
poles.

\proofstep{Cofinite temperedness}
First take $d=1$, varying $\tau$ through the
characters of Lemma~\ref{lem:kummer}. The second
part of the proof of
Theorem~\ref{thm:latenergycomparison} applies
directly to each $\Pi$ over $K'$, without a
further extension. Indeed it used only the
comparisons of the twists at index one and no
hypothesis on their local integral formulas.
The alternating sums satisfy \eqref{eq:latsoft}
by the $O(p^{-1})$ estimates, for each fixed
family. This proves temperedness away from
finitely many finite places for all $\Pi$ over
$K'$ under consideration.

\proofstep{Induction on the degree}
Now work by induction on the degree over $K'$.
Degree one is immediate by unitarity. If $\Pi$
is not tempered at some place, take at that
place a block $\delta|\det|^{-x}$ with
$0<x<1/2$ and $\delta$ unitary discrete. Its
opposite also occurs, so its degree $d$ is at
most $\lfloor m/2\rfloor$. Take a unitary cusp
form $\tau$ with component $\delta^\vee$ there
by Lemma~\ref{lem:globalize}. It is tempered
everywhere by induction. In
\eqref{eq:latcompared} use the actual completed
Rankin--Selberg function of $\Pi,\tau$ and the
auxiliary data just obtained for that pair.
The actual function is meromorphic and reflected
by \cite[\S3.2]{HT}. The same integer-residue
argument and pole count therefore apply.

All actual local real twists of the tensor
parameters are strictly between $-1/2$ and
$1/2$, since the second factor is tempered.
Cofinite temperedness gives bounded entries
at good primes and the strict bounds at the
remaining places give \eqref{eq:latsoftpowers}
with $\mathcal D=\{2\}$. Lemma~\ref{lem:latatom}
gives equality of the entries and of the
archimedean densities. At each rational prime
the auxiliary logarithm has a normally convergent
series $\sum_{j\ge1}M_\rho(p,j)p^{-js}/j$ for
$\Re s>0$. Hence the local product there has no
poles. At infinity the second logarithmic
derivative of the gamma product agrees with
$I_{g_\rho}''$ in the initial half-plane, and
this last function is holomorphic on $\Re s>0$
by boundedness of $g_\rho$. A pole of the gamma
product there would give a nonzero double pole
of this derivative. No poles of individual
factors cancel, since all the local factors
are products of reciprocal Euler polynomials
or gamma functions, without zeros. This
contradicts the pole at $s=x$ supplied by the
chosen block and Lemma~\ref{lem:factor}.

\proofstep{Descent to $F$}
Thus all the stated representations over $K'$
are tempered. In particular over $K'$ the
completed pair functions themselves satisfy
the hypothesis of Theorem~\ref{thm:kudescent},
with zero first discrepancies and bounded local
data. That theorem gives the conclusion over $F$.
\end{proof}

The proof uses the two conditions only to get
an energy with \eqref{eq:latperiod} and an
auxiliary first comparison with bounded
$\sqrt p$ times the discrepancy. Thus one
can instead supply these directly, with no
choice of subgroup, for each pair. In the
stated version the two representations must
give the correct traces on the same local
classes. Establishing such a simultaneous
realization is a separate global problem.
Neither the exact return lemma nor the
calculation of the trace of an induced
representation supplies it.

\subsection{Zeros with additional finite factors deleted}
\label{c26:sec:orbitzeros}

\sectionopening{In this subsection, we deduce from the proof of
Theorem~\ref{thm:latcommon} (Subsection~\ref{c26:sec:common}) that the zeros
of the tested Rankin--Selberg products, with any finite set of finite Euler
factors deleted, lie on $\Re s=1/2$ (Corollary~\ref{cor:latorbitzeros}).}

Here $K'$ is the test field itself.

\begin{corollary}\label{cor:latorbitzeros}
Under the two hypotheses of Theorem~\ref{thm:latcommon},
for each tested pair over $K'$ every zero of the
completed Rankin--Selberg product is on
$\Re s=1/2$. Its finite Euler product after
omitting any finite set of finite places extends
to an entire function, all of whose zeros in
$\Re s>0$ lie on $\Re s=1/2$.
In particular for $N=2$ one can take $J=2$
and $K'=F$. This gives the same zero assertion
for the standard function of every degree-two
unitary cusp form over $F$, with arbitrary further
deletions at finite places.
\end{corollary}
\begin{proof}
\proofstep{Central zeros}
The two degrees differ. Thus the completed
product $\Lambda$ is entire by
\cite[\S3.2]{HT}. Now that both representations
are tempered, apply Lemma~\ref{lem:latatom} to
this particular pair as in the preceding proof.
Equality of the logarithmic entries and of the
gamma densities gives the meromorphic identity
\[
                   \frac{\Lambda'}{\Lambda}=b+G_\rho
\]
for some constant $b$. The representation
$R$ used here is an actual unitary representation.
In \eqref{eq:latlogsecond} the two scalar double
poles yield residues $-1$ in the primitive, and
the other poles of the primitive have real part
$1/2$. Thus any pole off the central line on
the right would have negative residue, since
the irreducible summands of $R$ occur with
nonnegative multiplicities. This is impossible
for the logarithmic derivative of an entire
function. All its poles, hence all zeros of
$\Lambda$, are central. This also shows that
the summed residues on the central line for
this representation are nonnegative integers.

\proofstep{Deletions}
Remove the conductor exponential and the
archimedean gamma factors by multiplication
by their reciprocals. These are entire by the
gamma product, and nonvanishing on $\Re s>0$
since all real shifts are nonnegative. Deleting
a finite Euler factor multiplies by a polynomial
in $q_v^{-s}$ with constant term one and no
zero in $\Re s>0$, since the inverse roots
have modulus at most one by temperedness.
The remaining product agrees with the indicated
entire function for $\Re s>1$ by absolute
convergence. Taking $\tau$ trivial gives the
rank-two statement, as $M=2$ when $J=2$.
\end{proof}

In fact the last assertion requires only the
standard comparison and those for the characters
used to recover cofinite spherical temperedness,
if one is interested just in the zero assertion
for that representation. In rank two the required
additional comparisons are those for the quadratic
characters of $F(\sqrt p)/F$ for all sufficiently
large unramified $p$. Indeed $J=2$ gives
$3(1/2-7/64)=75/64>1$ by
\cite[Definition 1 and Theorem 1]{BB11}.
After the
cofinite bound, the comparison for the standard
function already gives the meromorphic identity
in the proof. Boundedness of its auxiliary data
forces the standard local factors to have no
poles in $\Re s>0$ by the argument in
Theorem~\ref{thm:latcommon}. These two facts
suffice for the deletions. Here we use an actual
representation in the untwisted comparison so
that its decomposition has no negative
multiplicities. It makes no assertion about zeros
of arbitrary symmetric powers.

Conversely, the zero assertion for products with
further deletions would itself give the spherical
bound in rank two. Suppose at a retained spherical
place
one parameter $\alpha$ has modulus greater than
one. Then $s=(\log\alpha)/\log q_v$, for any
branch of $\log\alpha$, satisfies
$0<\Re s<1/2$ by the strict local bound.
Deleting this single place introduces the
factor $1-\alpha q_v^{-s}$ and hence a zero at
this point, since the original partial function
is entire. This is impossible. The two moduli
are at most one and their product is one by
unitarity of the central character, so both
are one. The hypothesis on the function before
any additional deletions would by itself give
no such inference about the new factor.

\subsection{A simultaneous projection and the deletion argument in degree two}
\label{sec:latprojection}

\sectionopening{In this subsection, we project a bounded Hecke
eigenfunction on $\GL_2$ to a cuspidal representation
(Proposition~\ref{prop:latprojection}) and obtain the critical-line
assertion for its standard function either from a zero hypothesis on one
auxiliary product (Proposition~\ref{prop:latearly}) or from a comparison at
index one (Proposition~\ref{prop:latisobar},
Corollary~\ref{cor:latboundzeros}). No finiteness under an archimedean
compact group is imposed. These results are used in
Subsection~\ref{sec:latcycles} and Section~\ref{sec:latsympow}.}

Let $\mathfrak n$
be a nonzero integral ideal of $F$, and call a
finite place good if $v\nmid\mathfrak n$. Set
$G=\GL_2$. Suppose $\phi:G(\A)\to\C$ is nonzero,
bounded, continuous and left $G(F)$-invariant,
with unitary central character $\omega$. Assume
\[
       \int_{F\backslash\A}
       \phi\left(\begin{pmatrix}1&x\\0&1\end{pmatrix}g\right)dx
                                                =0
                 \qquad(g\in G(\A)).
\]
Rational invariance makes the integrand well
defined on the quotient. At each good $v$
assume right invariance by $K_v=G(\cO_v)$ and
\begin{equation}\label{eq:latbothHecke}
\begin{aligned}
 \sum_{b\in\cO_v/\varpi_v\cO_v}
 \phi\left(g\begin{pmatrix}\varpi_v&b\\0&1\end{pmatrix}_v\right)
 +\phi\left(g\begin{pmatrix}1&0\\0&\varpi_v\end{pmatrix}_v\right)
       &=q_v^{1/2}(\alpha_v+\beta_v)\phi(g),\\
                 \alpha_v\beta_v&=\omega_v(\varpi_v).
\end{aligned}
\end{equation}
The subscript $v$ inserts the matrix at that
place alone. Right invariance here follows,
for instance, from invariance under the
finite principal congruence subgroup of level
$\mathfrak n$, acting trivially at infinity.
Indeed $\mathfrak n\cO_v=\cO_v$ for a good $v$,
so both $k-I$ and $k^{-1}-I$ have entries in
this ideal for every $k\in K_v$.

\begin{proposition}\label{prop:latprojection}
A single $\Pi\in\cA_2$ with central character
$\omega$ has spherical parameters
$\{\alpha_v,\beta_v\}$ at every good place.
Consequently the product
\begin{equation}\label{eq:latstandardform}
       L^\mathfrak n(s)=\prod_{v\nmid\mathfrak n}
       (1-\alpha_v q_v^{-s})^{-1}
       (1-\beta_v q_v^{-s})^{-1}
\end{equation}
over finite places, initially for $\Re s$
sufficiently large, extends to an entire
function. Both moduli at $v$ are strictly
less than $q_v^{1/2}$.
\end{proposition}
\begin{proof}
\proofstep{Hecke operators}
Nonvanishing of $\phi$ implies $\omega|_{F^\times}=1$.
The displayed upper triangular matrices give
the $q_v+1$ cosets $hK_v$ of the first double
coset in \eqref{eq:hecke}. Their column lattices
reduce to the lines $[b:1]$ and $[1:0]$.
Changing a lift of $b$ multiplies on the right
by an element of $K_v$. For the second operator
the single coset is that of $\varpi_v I$.
Thus the eigenvalues in \eqref{eq:latbothHecke}
use right translation by $h$, with
$\operatorname{vol}(K_v)=1$.

\proofstep{A cuspidal vector}
For $g\in G(\A)$ put $z(g)$ equal to one at
finite places and to
$|\det g|_{\A}^{1/(2[F:\Q])}$ at every infinite
place. Thus $|\det(z(g)I)|_\A=|\det g|_\A$.
Put $\chi(g)=\omega(z(g))$ and
$\phi_0(g)=\chi(g)^{-1}\phi(g)$. The product
formula gives left rational invariance. This
twist removes the action of the diagonally
embedded positive real centre $Z_{>0}$.
Its quotient identifies with the group of
elements of determinant norm one, on which
the rational quotient has finite volume by
\cite[\S5, Theorems 5.1--5.2, pp.~22--23]{GoJ}.
Thus $\phi_0$ gives a nonzero square-integrable
vector by boundedness, continuity and full
support. A maximal proper parabolic is conjugate
over $F$ to the upper triangular subgroup by
choosing a basis adapted to its line. Hence
all proper constant terms vanish, since the
twist is unchanged by unipotent multiplication.
They still vanish after smooth compactly
supported convolution on the right, by Fubini
on the compact additive quotient and the compact
support of the convolution kernel. This is the
cuspidal Hilbert subspace of
\cite[\S8, pp.~31--32]{GoJ}.

\proofstep{Projection}
By the discrete decomposition in \cite[\S8,
p.~39, following Theorem 8.3]{GoJ} choose
one irreducible summand on which the projection
of $\phi_0$ is nonzero. The orthogonal projection
commutes with every right translation, since
both the summand and its orthogonal complement
are invariant. Thus all the good-place
invariances, both Hecke relations at each
such place and the central character survive
simultaneously, with the twist by $\chi^{-1}$.
Indeed $\chi$ is identically one on each $K_v$
and constant on each double coset. Twisting
the summand back by $\chi$ restores the original
eigenvalues. By \eqref{eq:hecke} their normalized
values give both elementary symmetric functions
of the parameters. This proves the first assertion.

\proofstep{Continuation}
For the second, take the completed standard
function for this $\Pi$, which is entire by
\cite[\S\S3.1--3.2, pp.~7--8, especially (3.8)]{HT}
applied to $\Pi$ and the trivial degree-one
character. Their degrees differ, so there
is no pole polynomial. If the central
character is nontrivial on $Z_{>0}$, untwist
as above and translate the complex variable
by the corresponding purely imaginary constant.
Removing the conductor exponential, the gamma
factors and all finite factors at $v\mid\mathfrak n$
multiplies by entire functions. The local bound
is \eqref{eq:strict}. Neither step uses a
critical-line assertion.
\end{proof}

We now separate two ways of obtaining the
critical-line assertion for \eqref{eq:latstandardform}.

\begin{proposition}\label{prop:latearly}
Suppose that outside a finite set $S$ of finite
places, including all those dividing $\mathfrak n$,
the two parameters agree as an unordered pair
with complex numbers $u_v,u_v'$ of modulus one.
Assume that for a finite list $B$ of real numbers
the product
\[
      \prod_{\gamma\in B}(s-1-i\gamma)
      \prod_{v\notin S}(1-u_v q_v^{-s})^{-1}
                       (1-u_v'q_v^{-s})^{-1}
\]
over finite places extends from $\Re s>1$
to a holomorphic function on $\Re s>0$ with
zeros only on $\Re s=1/2$. Then every good
parameter has modulus one, $B$ is empty,
and \eqref{eq:latstandardform}, with any
further finite deletions, has all its zeros
in $\Re s>0$ on the central line.
\end{proposition}
\begin{proof}
For a finite set $T$ of good places let $L_T$
be \eqref{eq:latstandardform} with those factors
omitted. This is entire, being $L^\mathfrak n$
times their reciprocal polynomials. Enlarge
$S$ to $S\cup T$ on the auxiliary side by
multiplying by the corresponding unitary
reciprocal polynomials at $T\setminus S$,
which have no zeros on $\Re s>0$. There the
result equals
\[
 \prod_{\gamma\in B}(s-1-i\gamma)\,L_T(s)
 \prod_{\substack{v\in S\setminus T\\v\nmid\mathfrak n}}
          (1-\alpha_v q_v^{-s})(1-\beta_v q_v^{-s})
\]
by equality far to the right and continuation.
Every factor on this last line is holomorphic,
so all zeros of $L_T$ persist. Also every member
of $B$ would force a zero of real part one.
This proves the zero assertion and $B=\varnothing$.
Taking $T=\{v\}$ and using the strict bound
in Proposition~\ref{prop:latprojection} gives
both unit moduli by the single-factor argument
above. Consequently the Euler products converge
absolutely, independently of order, throughout
$\Re s>1$, by comparison with
$2[F:\Q]\sum_p p^{-\Re s}$ for the first terms
and geometric summation for the others.
\end{proof}

This argument uses the zero assertion for just
one auxiliary product. The cofinite agreement
in its hypothesis is already a pointwise bound
outside $S$. In particular a zero theorem proved
using the desired bound on all the good factors
cannot serve as this hypothesis.

\begin{proposition}\label{prop:latisobar}
Let $\Xi=\boxplus_i\Xi_i$ be a finite list
of unitary cuspidal representations, including
possibly unitary idele class characters. Here
we take products of standard functions and sums
of logarithmic entries for such lists. Assume
that outside finitely many places all the
$\Xi_i$ are spherical tempered. Suppose there
is a comparison at index one, in the sense of
Section~\ref{sec:latindexone} after
Lemma~\ref{lem:latatom}, for the sum of their
logarithmic entries with a character $\rho$ of
an actual finite-dimensional unitary representation.
Then
\begin{equation}\label{eq:latisobar}
 \begin{aligned}
   M_\rho(p,j)&=A_\Xi(p,j)\qquad\text{for every }p,j,\\
   \frac{\Lambda'}{\Lambda}(s,\Xi)&=b+G_\rho(s)
 \end{aligned}
\end{equation}
for a constant $b$, where the completion is
taken without the pole-clearing polynomials.
All the numbers $b_\rho(t)$ of
\eqref{eq:latentire} are nonnegative integers.
The product of Euler factors over all
finite places, with any finite deletions, after
multiplication by
\[
        P^+_\rho(s)=\prod_{\beta}
                   (s-1-i\beta)^{c_{\mathbf1,\beta}},
\]
extends holomorphically to $\Re s>0$ with zeros
there only on the central line. If all the
$\Xi_i$ have degree greater than one,
$P^+_\rho=1$ and the finite part with the
indicated deletions extends to an entire function.
\end{proposition}
\begin{proof}
\proofstep{Poles of the completions}
The standard completions are meromorphic and
reflected by \cite[\S\S3.1--3.2, pp.~7--8]{HT},
again allowing imaginary translations. No
completed factor has a pole on the central
line. Indeed in higher degree use the pair
with the trivial character as above. In
degree one the only possible pole locations
after translation have real part zero or one.
With the normalization $|\cdot|^{it}$ the
trivial-character product translates to
$\zeta_F(s+it)$, so the corresponding boundary
locations have imaginary part $-t$.

\proofstep{Identification}
Apply Lemma~\ref{lem:latatom} to
$\sum_i\Lambda'/\Lambda(s,\Xi_i)-G_\rho(s)$,
as in \eqref{eq:latcompared}. The actual
residues are integers even at shared poles
and zeros, so any nonintegral residue comes
from an auxiliary pole. The bound for their
number is unchanged. The archimedean
density is a finite sum of the actual gamma
densities minus a bounded function. Its growth
has exponent strictly below $1/2$ by
\eqref{eq:strict}. For \eqref{eq:latsoftpowers}
take $\mathcal D=\{2\}$. The second entries
are bounded outside a finite set, and the
higher ones there contribute at most a constant
times $\sum_p(\log p)p^{-3/2}$. At each of
the finitely many exceptional primes strict
exponents below $1/2$ suffice by geometric
summation. The assumption supplies
\eqref{eq:latsoft}. Hence the lemma identifies
all entries and the gamma densities almost
everywhere, giving \eqref{eq:latisobar}.

\proofstep{Orders}
The residues of the meromorphic primitive
$G_\rho$ in \eqref{eq:latlogsecond} now give
the orders of the actual product. In
particular the orders on the central line
are the numbers $b_\rho(t)$, which are
integers and nonnegative. Away from that line
the only possible nonzero orders are
$-c_{\mathbf1,\beta}$ at $i\beta,1+i\beta$.
These are net orders, so we need no assertion
about noncancellation between different
factors of the list. If the completion is
entire, every such $c_{\mathbf1,\beta}$ is
zero.

\proofstep{Local factors}
At each $p$ the bounded entries on the left
of \eqref{eq:latisobar} give a normally
convergent logarithm on $\Re s>0$. Its
exponential is the local product over $p$ by
continuation. As in Theorem~\ref{thm:latcommon},
the second derivative of the logarithm of the
gamma product likewise has no pole there, by
the equality of densities and boundedness of
$g_\rho$. Since individual Euler and gamma factors
have no zeros, a pole of one would persist
in its local product. Thus none has a pole in
this half-plane, so deleting any of
them preserves the zero assertion there.
The finite-place parameters that occur in
the reciprocal polynomials have modulus at most
one, since one of larger modulus would give a
pole. Hence the Euler product converges
absolutely for $\Re s>1$. The entire assertion
follows by multiplying the entire completion
by reciprocals as above.
\end{proof}

\begin{corollary}\label{cor:latboundzeros}
For the bounded eigenfunction of
Proposition~\ref{prop:latprojection} assume a
comparison at index one for its $\Pi$ with an
actual unitary character in the sense just
used. Suppose either that $\Pi$ is tempered
at almost all finite places, or that for
each sufficiently large rational prime $p$
unramified in $F$ the twist by the quadratic
character for $F(\sqrt p)/F$ has a comparison
at index one. In the latter comparisons signed
sums of characters suffice. When using the
weaker first-entry condition \eqref{eq:latsoft},
require it also for the difference of the
untwisted and twisted discrepancies at each
fixed $p$. This is automatic for cofinite
agreement or the individual uniform
$1+\epsilon$ moments. Separate lower limits
need not be attained on the same sequence.
Then the two good parameters have modulus one and
\eqref{eq:latstandardform} has the zero
assertion of Proposition~\ref{prop:latearly}
including all further finite deletions.
\end{corollary}
\begin{proof}
In the second case use the alternating comparison
in the proof of Theorem~\ref{thm:latenergycomparison}
with $J=2$ as after Corollary~\ref{cor:latorbitzeros}.
The quadratic extension is ramified above $p$
since $p$ has valuation one everywhere there,
so at the chosen prime only the untwisted
terms survive. This gives the first case.
Now Proposition~\ref{prop:latisobar} applies
to the one-element list $\Pi$. The local
moduli are at most one with product one at
each good place. Delete the factors for every
$v\mid\mathfrak n$ including any spherical
ones among them.
\end{proof}

The first alternative follows, for example,
from Theorem~\ref{thm:latspherical}. The standard
comparison remains an additional assumption
in that application. Over $\Q$ a cofinite match
of normalized traces with traces of two-dimensional
unitary matrices already gives the first
alternative. Indeed a spherical unitary pair
off the circle must have the form
$re^{it},r^{-1}e^{it}$ with $r>1$, by the
reciprocal conjugation symmetry, and so its
trace has modulus strictly larger than two.
Over other fields a hypothesis on degree-one
places alone does not give the same deduction
at higher residue degrees.

\subsection{Recovering the cycles from finitely many twists}
\label{sec:latcycles}

\sectionopening{In this subsection, we recover the cycles of $z_p$ on
$Z_0/S$, their lengths and the local spectra from comparisons at index one
for finitely many twists, matched up to errors $O(p^{-j})$
(Theorem~\ref{thm:latcycles}), and show that one finite sum of induced
representations controls all of them
(Proposition~\ref{prop:latfinitecontrol}). We use
Proposition~\ref{prop:latisobar} and Corollary~\ref{cor:latboundzeros}
(Subsection~\ref{sec:latprojection}); the results are used in
Section~\ref{sec:latsympow}.}

Exact power sums at a rational prime are recovered first, and its places
are separated afterwards: the denominators in interpolation of individual
places may be arbitrarily small.

Let $d=[F:\Q]$. Fix the finite list of unitary
characters $\psi_1,\ldots,\psi_a$ unramified at
finite places supplied by Lemma~\ref{lem:separate}.
For a multi-index $e$ of nonnegative integers
put $|e|=\sum e_i$ and $\psi^e=\prod_i\psi_i^{e_i}$.
Use the same conventions for powers of a vector,
so that $x^e$ is a scalar and $x^k$ for an ordinary
integer $k$ denotes coordinatewise powers.
For a finite place $w$ above $p$ denote the
residue degree by $f_w$ and put
$x_w=(\psi_i(w))_i$. At each fixed $p,j$ the
vectors
\begin{equation}\label{eq:latcyclenodes}
                x_w^{j/f_w}\qquad(w\mid p,\ f_w\mid j)
\end{equation}
are distinct, since they correspond to distinct ideals
$w^{j/f_w}$ of the same norm.

Let $S$ be an open subgroup of index $d$ in
a topological group $Z_0$. Take a continuous
finite-dimensional unitary representation $D$
of $S$ and continuous unitary characters
$\chi_1,\ldots,\chi_a$ of dimension one on $S$.
At each sufficiently large rational prime $p$
fix a single element $z_p\in Z_0$. No indexing
of its cycles on $Z_0/S$ is prescribed.

\begin{theorem}\label{thm:latcycles}
Let $\Pi\in\cA_n$ be tempered at almost all
finite places. Consider the following finite
list of pairs of automorphic and group
representations,
\begin{equation}\label{eq:latcyclelist}
 \begin{array}{lll}
      \psi^e,& U_e=\operatorname{Ind}_S^{Z_0}\chi^e,
                                                  &|e|\le d,\\
      \Pi\otimes\psi^e,&
        V_e=\operatorname{Ind}_S^{Z_0}(D\otimes\chi^e),
                                                  &|e|\le d-1.
 \end{array}
\end{equation}
For each pair $(\Xi,U)$ suppose there is a
comparison at index one for $\Xi$ with the
character $\rho$ of an actual unitary
representation as in Proposition~\ref{prop:latisobar}.
Suppose further that at every sufficiently
large fixed $p$,
\begin{equation}\label{eq:latcycletail}
 \liminf_{J\to\infty}\frac1J\sum_{j=1}^J
          \big|M_\rho(p,j)-\Tr U(z_p^j)\big|=0 .
\end{equation}
The energy data, thresholds and subsequences
in the lower limits may depend on the pair.
The two lines of \eqref{eq:latcyclelist} have
$\#\{e:|e|\le d\}=\binom{a+d}{d}$ and
$\#\{e:|e|\le d-1\}=\binom{a+d-1}{d-1}$ indices
(weak compositions into $a+1$ parts).
The $z_p$ and the group data of
\eqref{eq:latcyclelist} are common to the list.

Then $\dim D=n$. For every sufficiently large
$p$ the cycles of $z_p$ are in bijection with
the places $w\mid p$. The cycle for $w$ has
length $f_w$ and for any coset $gS$ on it,
\begin{equation}\label{eq:latcyclegood}
 b_w=g^{-1}z_p^{f_w}g\in S,\qquad
 (\chi_i(b_w))_i=x_w,\qquad
 \operatorname{Spec}D(b_w)=\{\alpha_{w,1},\ldots,\alpha_{w,n}\}
\end{equation}
as multisets for the last equality. The first
comparisons are hypotheses. In rank two
the assumption on cofinite temperedness can be
replaced by the quadratic twist comparisons in
Corollary~\ref{cor:latboundzeros}.
\end{theorem}
\begin{proof}
\proofstep{Reductions}
For the rank-two variant we have the untwisted
comparison from $e=0$ in the second line. Its
use together with the quadratic twists in
\eqref{eq:latcompared} gives cofinite temperedness
as in Corollary~\ref{cor:latboundzeros}. In any
degree twisting by a unitary character preserves
cofinite temperedness. Proposition~\ref{prop:latisobar}
therefore gives $M_\rho(p,j)=A_\Xi(p,j)$ for
each pair and every $p,j$. Discard one finite
set of rational primes covering all the exceptions
in \eqref{eq:latcycletail} and all the places
of ramification and possible nontemperedness,
including the ramification of $F/\Q$.

\proofstep{Exact power sums}
At a remaining $p$, the actual entries are finite
power sums of numbers of modulus one as functions
of $j$. In fact, by the finite geometric series
a local parameter $\lambda$ at $w\mid p$ contributes
\[
 f_w\lambda^{j/f_w}\mathbf1_{f_w\mid j}
   =\sum_{\mu^{f_w}=\lambda}\mu^j .
\]
The trace of $U(z_p^j)$ is also a power
sum of unit phases. Let $s_j=\sum_\lambda c_\lambda\lambda^j$
be a finite sum over distinct unit $\lambda$ with
$\liminf_{J\to\infty}\frac1J\sum_{j=1}^J|s_j|=0$. Then
$\frac1J\sum_{j=1}^J\bar\lambda_0^js_j\to c_{\lambda_0}$,
whereas along a subsequence its modulus tends
to zero. Thus all coefficients vanish. Consequently
\begin{equation}\label{eq:latcycleexact}
           A_\Xi(p,j)=\Tr U(z_p^j)
                            \quad(j\ge1)
\end{equation}
for the entire list. No estimate for any
interpolation coefficient has entered.

\proofstep{Cycles and places}
For a cycle $C$ write $l_C$ for its length and
$b_C=g^{-1}z_p^{l_C}g$ for a choice of its coset
$gS$. Replacing $g$ by $z_p^k g s$ with $s\in S$
conjugates $b_C$ by $s$. Thus
$y_C=(\chi_i(b_C))_i$ and the spectrum of
$D(b_C)$ are well defined. The trace formula
on fixed cosets in the proof of
\eqref{eq:latinduce} applies also to $z_p^j$.
Each cycle contributes either $l_C$ summands
or none. For the first line of \eqref{eq:latcyclelist}
we therefore have
\begin{equation}\label{eq:latcyclescalar}
 \sum_{l_C\mid j} l_C\big(y_C^{j/l_C}\big)^e
   =\sum_{\substack{w\mid p\\f_w\mid j}}
                     f_w\big(x_w^{j/f_w}\big)^e .
\end{equation}

Take $j=1,\ldots,d$ successively, subtracting
the terms of shorter lengths already identified.
After division by $j$ we get equality of the
moments of total degree at most $d$ for the two
lists of vectors of length index $j$. The zero
moment makes the list sizes equal, say $s\le d/j$.
When $s>0$, choose a complex linear functional
injective on the finite union of distinct nodes.
Indeed using coefficients $1,t,t^2,\ldots$
excludes only finitely many $t$ by the polynomial
root bound. The empty coordinate list has only
one possible node. Expanding powers of this
functional gives equality of the first $s$
power sums of the projected lists. They determine
the polynomial with these roots, since
\[
       \prod_{i=1}^s(1-Xu_i)
        =\exp\left(-\sum_{j\ge1}\frac{X^j}{j}
                                      \sum_{i=1}^s u_i^j\right)
\]
as formal power series and the polynomial has
degree at most $s$. This determines multiplicities,
including zeros by the known list size.
Injectivity gives equality of the original
lists. The distinctness in \eqref{eq:latcyclenodes}
now identifies each cycle of this length with
one place, and raising the equal vectors to
powers verifies the subtractions for the later
steps. All lengths are at most $d$.

\proofstep{The local spectra}
Finally use the second line at any $j$. Its
equality has the form
\[
 \sum_{\substack{w\mid p\\f_w\mid j}}
 f_w\left(\Tr D(b_w^{j/f_w})
           -\sum_{i=1}^n\alpha_{w,i}^{j/f_w}\right)
              \big(x_w^{j/f_w}\big)^e=0
                    \qquad (|e|\le d-1).
\]
There are at most $d$ nodes in
\eqref{eq:latcyclenodes}. Isolate any one by a
polynomial of degree at most $d-1$ using a
linear functional separating these nodes and
ordinary one-variable interpolation. Thus each
coefficient vanishes. Taking $j$ through all
multiples of $f_w$ gives the equality of all
positive power sums for the two local lists.
The formal identity just used gives equality of
their polynomials. None of these roots is zero,
so their degrees give $\dim D=n$. This proves
\eqref{eq:latcyclegood}.
\end{proof}

In the setting of Section~\ref{sec:latperiodic}
one may take $Z_0=Z$ and use the traces of the
representations in \eqref{eq:latcyclelist}
themselves. For the return and rank hypotheses
with their direct sum, \eqref{eq:latorbiterror}
gives \eqref{eq:latcycletail}, with error
$O(p^{-j})$ on each term. In particular this
application does not require exact saturation
of the entire slice by a periodic orbit. It still
requires the comparisons at index one. A
separate choice of the element $z_p$ for each
monomial would not justify \eqref{eq:latcyclescalar}
with a common set of nodes.

\begin{proposition}\label{prop:latfinitecontrol}
Take $Z_0=Z$. For the return and localized rank
conditions leading to \eqref{eq:latorbiterror}
it suffices to take the single finite sum
\[
 R=\operatorname{Ind}_S^Z\mathbf1\ \oplus\
   \operatorname{Ind}_S^Z D\ \oplus\
      \bigoplus_{i=1}^a\operatorname{Ind}_S^Z\chi_i.
\]
Indeed for all sufficiently large $p$, simultaneously
for all $j\ge1$, $m\ge0$, and all integer tuples
$e$, the character $\rho$ of
$\operatorname{Ind}_S^Z(\Sym^m D\otimes\chi^e)$
satisfies
\begin{equation}\label{eq:latallinduced}
      |M_\rho(p,j)-\rho(z_p^j)|
                    \le 2(C+1)\dim(\rho)\,p^{-j}.
\end{equation}
The same conclusion holds with arbitrary tensor
products of symmetric powers and their duals
in place of $\Sym^m D$.
\end{proposition}
\begin{proof}
\proofstep{The permutation summand}
Choose $H$ as in the proof of \eqref{eq:latorbiterror}
and take $u\in H$ lifting the element $u_1$
in the proof of Lemma~\ref{lem:latreturn}.
It has position $\log p$ and
\[
              \|R(z_p)^j-R(u)^j\|<r<1/2
                                         \quad(j\ge1).
\]
Use the same coset representatives in all
induced representations. In the permutation
summand the inequality for $j=1$ forces the
same permutation on $Z/S$, since distinct
images of a unit basis vector have distance
$\sqrt2$. Write $\sigma$ for this permutation.

\proofstep{Block identities}
In each other summand, with matrices $U,V$ at
$z_p,u$ respectively, the operators $U^j V^{-j}$
preserve \emph{each coset space}, since the
permutations agree. The averaging and polar
decomposition in Lemma~\ref{lem:latreturn}
thus give a unitary intertwiner preserving
each of these spaces. More explicitly, with
$g_c$ the representative at $c\in Z/S$ and
$E=D$ or $\chi_i$, its blocks $B_c^E$ satisfy
\[
 E(g_{\sigma c}^{-1}z_p g_c) B_c^E
                  =B_{\sigma c}^E E(g_{\sigma c}^{-1}u g_c).
\]
Taking symmetric powers of the blocks for $D$,
tensoring, and using the corresponding powers
of the scalar blocks for $\chi_i$ gives the same
identities for every representation in the
statement. The dual identities follow by
taking conjugate matrices in orthonormal bases.
This proves agreement of all their induced
traces at $z_p^j,u^j$. Mere equivalence of the
matrices as abstract unitary operators would
not by itself supply the block identities.

\proofstep{The estimate}
An element $h\in H$ of position $j\log p$ has
$R(h)=R(u^j)$ by injectivity of position on
$P(H)$ in Lemma~\ref{lem:latreturn}. Thus
$hu^{-j}$ acts trivially on the cosets and
on every one of the indicated inducing spaces
after conjugation by $g_c$. The same holds
for all the tensor constructions. It follows
that $\rho$ is identically $\rho(z_p^j)$ on
$\mathcal C_{j\log p}(H)$. Its complement on
the normalized slice has mass at most
$(C+1)p^{-j}$, with the same $C$ independently
of the character. Bounding each trace in
absolute value by its dimension gives
\eqref{eq:latallinduced}.
\end{proof}

\section{Symmetric powers and reflection before a trace match}\label{sec:latsympow}

\sectionopening{In this section, we return to the eigenfunction of
Proposition~\ref{prop:latprojection} (Section~\ref{sec:lattraces}).
Theorem~\ref{thm:latpower} (Subsection~\ref{sec:latpower}) treats symmetric
powers whose traces are matched up
to an error $O(p^{-j})$ on the prime powers, Theorem~\ref{thm:latresidual}
(Subsection~\ref{sec:latresidual})
gives the reflection with a small nonpolynomial local factor, and
Proposition~\ref{prop:latweakmeans} (Subsection~\ref{sec:latweak}) recovers
the twisted coefficients before a
trace match, as needed for a version of Section~\ref{sec:initialcorrelation}.}

\subsection{Symmetric powers with an error on the prime powers}
\label{sec:latpower}

\sectionopening{In this subsection, we show that, when the traces of
$U_m^+$ are matched with error $O(p^{-j})$, integrality of the numbers
$b_\rho(t)$, meromorphic continuation of $L^{\mathfrak n}_m$ and its zero
assertion are equivalent (Theorem~\ref{thm:latpower}), and that they hold for
$0\le m\le9$ and in the exceptional cases of Corollary~\ref{cor:latnine}. We
use Theorem~\ref{thm:latcycles} and Proposition~\ref{prop:latfinitecontrol}
of Subsection~\ref{sec:latcycles}.}

Return to the eigenfunction of
Proposition~\ref{prop:latprojection}. Assume
its parameters have modulus one at every good
place. This is a conclusion, for example, of
Corollary~\ref{cor:latboundzeros} under its
hypotheses. For $m\ge0$ put
\begin{equation}\label{eq:latpowereuler}
 L^\mathfrak n_m(s)=
   \prod_{w\nmid\mathfrak n}\prod_{a=0}^m
             (1-\alpha_w^a\beta_w^{m-a}q_w^{-s})^{-1}
                                  \qquad(\Re s>1)
\end{equation}
over good finite places. Thus the zeroth power
uses a single root one. All these products
converge absolutely there. Suppose there are
$Z_0,S,z_p,D$ as in Theorem~\ref{thm:latcycles}
giving a bijection of cycles with places,
the equality of lengths, and the spectral
equality in \eqref{eq:latcyclegood} for the two
parameters, for all sufficiently large $p$.
That theorem is one way of obtaining these data.
Set
\[
        U_m^+=\operatorname{Ind}_S^{Z_0}\Sym^m D .
\]
Here $\Sym^m D$ is an actual unitary
representation. For instance, restrict the
tensor power to the subspace fixed by permutation
of the tensor factors. In an orthonormal
eigenbasis at $b_w$, the normalized sums of
basis tensors with $a$ copies of the first
vector, $0\le a\le m$, form an orthonormal basis
of this subspace. Their eigenvalues are
$\alpha_w^a\beta_w^{m-a}$. For $m=0$ use the
trivial representation.

\begin{theorem}\label{thm:latpower}
For this $m$, let $\rho$ be the character of an
actual unitary representation in a system as
in Theorem~\ref{thm:latcentral}. Assume
\begin{equation}\label{eq:latpowererror}
       |M_\rho(p,j)-\Tr U_m^+(z_p^j)|
                    \le C_m p^{-j}
          \quad(p\text{ sufficiently large},\ j\ge1).
\end{equation}
This holds in particular for the return and
rank construction of \eqref{eq:latorbiterror}
for $U_m^+$ itself. Alternatively take
$Z_0=Z$ and $\rho=\Tr U_m^+$ in
Proposition~\ref{prop:latfinitecontrol}, for
which no new return estimates as $m$ grows
are required. The following are equivalent.
\begin{enumerate}
\item $b_\rho(t)\in\Z$ at every real $t$.
\item $L^\mathfrak n_m$ has single-valued
meromorphic continuation to $\Re s>0$.
\item The product $P^+_\rho L^\mathfrak n_m$ is
holomorphic on $\Re s>0$ with zeros there
precisely at the points $1/2+it$ with
$b_\rho(t)>0$, of orders $b_\rho(t)$.
\end{enumerate}
It suffices in the second condition to continue
to an open half-plane $\Re s>\sigma_0$ with
$\sigma_0<1/2$. Finite extra deletions do not
affect the equivalence or the orders.
\end{theorem}
\begin{proof}
\proofstep{Logarithmic coefficients}
The logarithmic coefficients in
\eqref{eq:latpowereuler} are
\[
 A_m(p,j)=
  \sum_{\substack{w\mid p,\ f_w\mid j\\w\nmid\mathfrak n}}
         f_w\sum_{a=0}^m
                    (\alpha_w^a\beta_w^{m-a})^{j/f_w},
      \qquad
 \log L^\mathfrak n_m(s)=\sum_{p,j\ge1}
                         \frac{A_m(p,j)}{j}p^{-js}.
\]
This follows by expanding $-\log(1-z)$ and
putting $j=f_w k$ in the $k$th term. At every
sufficiently large $p$ each $A_m(p,j)$ equals
$\Tr U_m^+(z_p^j)$ by the fixed coset calculation.
Always $|A_m(p,j)|\le d(m+1)$, and the auxiliary
entries are bounded by \eqref{eq:latcharmeas}.
Hence
\[
      J_m(s)=\sum_{p,j\ge1}\frac{A_m(p,j)-M_\rho(p,j)}
                                             {j}p^{-js}
\]
converges normally on each $\Re s\ge\sigma>0$.
Indeed the large primes contribute
$O_{m,\sigma}(\sum_p p^{-1-\sigma})$ by
\eqref{eq:latpowererror} and the other primes
contribute finitely many convergent geometric sums.
This explains why unit moduli are needed at
the retained exceptional places before this step.

\proofstep{(1) implies (3), and (3) implies (2)}
Put $P^-_\rho(s)=\prod_\beta
(s-i\beta)^{c_{\mathbf1,\beta}}$. On the initial
half-plane \eqref{eq:latentire} gives
\begin{equation}\label{eq:latpowercorrect}
 P^+_\rho(s)L^\mathfrak n_m(s)
  =\frac{\mathcal L_\rho(s)}{P^-_\rho(s)}
                \exp\big(C_\rho s-I_{g_\rho}(s)+J_m(s)\big).
\end{equation}
The exponential is holomorphic and nonvanishing
on $\Re s>0$. For the archimedean integral the
numerator of the kernel in \eqref{eq:agamma}
is $O(x)$ at zero, locally uniformly in $s$,
and the density is bounded. At infinity the
kernel decays exponentially on compact subsets.
Also $P^-_\rho$ has no zeros on this half-plane.
Thus the first condition implies the third
by Proposition~\ref{prop:latentire}, and the
third implies the second.

\proofstep{(2) implies (1)}
Conversely even the weaker continuation in the
statement gives meromorphic continuation of the
initial $\mathcal L_\rho$ by \eqref{eq:latpowercorrect}
to $\Re s>\max(0,\sigma_0)$. There its logarithmic
derivative is $p_\rho'/p_\rho-C_\rho+G_\rho$
by continuation. The residue at every $1/2+it$
equals $b_\rho(t)$, necessarily integral by
the local order formula. This proves the converse.
Finite deletions multiply the product by functions
holomorphic and nonvanishing in this half-plane
and throughout $\Re s>0$, proving the last
assertion.
\end{proof}

Consequently, under the return and comparison
hypotheses just given, Theorem~\ref{thm:latsites}
for the requisite systems supplies the conclusion
for \emph{every} $m$. It suffices that the
associated grouped multiplicities be integral.
The polynomial needed here clears only possible
poles at $1+i\beta$, with each $\beta$ repeated
$c_{\mathbf1,\beta}$ times. No reflected equation
for the corrected Euler product follows just
from the convergence of $J_m$ on $\Re s>0$.

\begin{corollary}\label{cor:latnine}
Under the hypotheses of Theorem~\ref{thm:latpower}
its conclusions about the continuation and
zeros hold without any separate integrality
assumption when $0\le m\le9$. The same holds
for all $m$ if $\Pi$ is monomial or if its
symmetric cube or fourth power is noncuspidal.
In all cases this uses the comparison
\eqref{eq:latpowererror} for the indicated
power.
\end{corollary}
\begin{proof}
\proofstep{Lifts through degree four}
We check the meromorphic condition. It is
enough to work outside any additional finite
set, since omitted Euler factors are meromorphic
on the plane. For a monomial $\Pi$ all symmetric
powers are isobaric sums in degrees one and two
by \cite[p.~7, paragraph preceding Theorem 1.3.5,
and Lemma 3.1.1, p.~10]{Ram}. Their standard
functions give the required continuation by
\cite[\S3.1]{HT}. For nonmonomial $\Pi$ the
unitary isobaric lifts through degree four
exist by \cite[(1.3.3), Theorem 1.3.5 and
Lemma 3.1.1, pp.~6--7, 10]{Ram}, using only
existence in that theorem, as in
Lemma~\ref{lem:eight}. For the cube see also
\cite[Theorem B, pp.~838--839]{KS}.
Unitarity of the constituents also follows
from the determinant argument in
Lemma~\ref{lem:eight} for each of these lifts.

\proofstep{A recursion}
Let $T_j(X,Y)$ be defined by
\[
 T_0=1,\qquad T_1=X,\qquad
 T_{j+2}=X T_{j+1}-Y T_j .
\]
Then $T_j(\alpha+\beta,\alpha\beta)=\sum_{i=0}^j\alpha^i\beta^{j-i}$,
the trace of the $j$th symmetric power on
parameters $\alpha,\beta$, since the right side
satisfies the same recursion. For $a,b\ge1$,
\begin{equation}\label{eq:latbalanced}
                T_{a+b}=T_aT_b-Y T_{a-1}T_{b-1}.
\end{equation}
Indeed in the product of the two monomial sums,
subtracting the second product removes the
terms in which the first factor contains an
$\alpha$ and the second factor contains a
$\beta$. Of the remaining terms there is
exactly one for each degree of $\alpha$.
The calculation applies also to every positive
power of the two parameters.

\proofstep{The cases $m\le9$}
For $2\le m\le8$ take $a+b=m$ with $1\le a,b\le4$.
Denote the lifts by $\Pi_j$, with $\Pi_0$ trivial,
and write $\omega$ for the central character of
$\Pi$. After the extra deletions, the symmetric
power product, optionally twisted by any unitary
character $\xi$, is
\begin{equation}\label{eq:latpowerquot}
 \frac{L^S(s,(\Pi_a\otimes\xi)\times\Pi_b)}
      {L^S(s,(\Pi_{a-1}\otimes\omega\xi)\times\Pi_{b-1})}.
\end{equation}
This follows by \eqref{eq:latbalanced} at each
logarithmic coefficient, with equality of the
products far to the right. The Rankin--Selberg
products here are taken over the cuspidal
constituents. They are meromorphic by
\cite[\S3.2, pp.~7--8, (3.8)]{HT} after the
usual imaginary translations and removal of
pole polynomials and archimedean factors.
The denominator is nonzero sufficiently far
to the right. The cases $m=0,1$ use the standard
products directly. For $m=9$ with cuspidal
symmetric cube use
\cite[Proposition 4.7, pp.~190--192]{KS02}.
It gives meromorphic continuation of the partial
ninth power over a number field, including the
case of nontrivial central character. We need
no assertion there about orders at one.

\proofstep{The exceptional cases}
It remains to treat all powers in the
nonmonomial exceptional cases. At the places
of Lemma~\ref{lem:latpolyhedral} and for every
positive power of the two parameters, their
ratio still has order $1,2,3$ or $4$. Thus for
their sum and product $X,Y$ one has
\begin{equation}\label{eq:latannihilate}
         X(X^2-Y)(X^2-2Y)(X^2-4Y)=0.
\end{equation}
Divide $T_m$ by the polynomial on the left in
$\Z[Y][X]$. It is monic in $X$ and homogeneous
of weight seven for weights one on $X$ and two
on $Y$. Hence the remainder is homogeneous of
weight $m$ with $X$-degree at most six.
Successively removing the highest $X$-degree
using the monic $T_j$ writes the remainder as
\[
              \sum_{\substack{0\le j\le\min(6,m)\\
                                    j\equiv m\!\!\pmod 2}}
                   c_j Y^{(m-j)/2} T_j(X,Y),\qquad c_j\in\Z .
\]
At every retained place \eqref{eq:latannihilate}
applies at every logarithmic index, so the
required product is the product of the lower
ones twisted by $\omega^{(m-j)/2}$ to the
integer powers $c_j$. They are meromorphic by
the preceding argument, even for negative
$c_j$ after taking reciprocals. This covers
the remaining cases and proves the assertion.
\end{proof}

\subsection{Reflection with a small nonpolynomial local factor}
\label{sec:latresidual}

\sectionopening{In this subsection, we prove the reflection of
Section~\ref{sec:initial} when the first local series contain a small
nonpolynomial factor $E_w$ (Theorem~\ref{thm:latresidual}). This gives a
correlation argument \emph{before} any comparison with the actual first
traces, as needed to derive the first comparisons of
Theorem~\ref{thm:latcycles} (Subsection~\ref{sec:latcycles}) from the
hypotheses of Theorem~\ref{thm:correlation}.}

We use the notation of Section~\ref{sec:initial}.

Retain the multiplicativity of both coefficient
systems on coprime ideals and their value
one at the unit ideal. Suppose at every good
place the first local series now has the form
\begin{equation}\label{eq:latresidual}
 \sum_{n\ge0}\mathfrak a(w^n)z^n
    =\frac{E_w(z)}{1-a'_w z+d'_w z^2},\qquad
 E_w(z)=\exp\left(\sum_{j\ge1}\frac{e_{w,j}}{j}z^j\right),
       \qquad |e_{w,j}|\le C q_w^{-j}.
\end{equation}
As before $a'_w=u_w+v_w$, $d'_w=u_w v_w$
with unit phases $u_w,v_w$. The second
system is the standard one for $\Pi\in\cA_2$.
Keep the bounds \eqref{eq:coeffbounds}, and
keep the reflection hypothesis preceding
Proposition~\ref{prop:continuefirst}, now for
the actual first sequence in \eqref{eq:latresidual}.
We take $k$ sufficiently large in terms of
the field, then $\ell$ sufficiently large for
the arguments of that proposition with the
increased threshold
\begin{equation}\label{eq:latellnew}
       \ell>4(2k^2+4A+8)/a
\end{equation}
for each application of Proposition~\ref{prop:wave}.
Here $k$ in the powers of $B$ is a positive
integer. We use $\mathbf k$ for a lattice index.

\begin{theorem}\label{thm:latresidual}
For each sufficiently large $v$, with the
deletions of Proposition~\ref{prop:continuefirst},
both \emph{products} in \eqref{eq:reflection}
extend holomorphically to $\Re s>1-\delta_v$
for some $\delta_v>0$. Here $C_S$ is built
from the quadratic factors alone as in
Lemma~\ref{lem:upgrade}. In particular the two
parts of Theorem~\ref{thm:correlation} apply
to the prime values $a'_w,d'_w$ under their
respective correlation hypotheses. No exact vanishing of
the errors $e_{w,j}$ is required.
\end{theorem}
\begin{proof}
\proofstep{Reduction to $C_S^E$}
Fix a sufficiently large rational prime $p$,
the set $P$ above it, $v\in P$ and $S$ as in
Proposition~\ref{prop:continuefirst}. All places
of $P$ are good. Enlarge the fixed set of
small places in the choice of $S$ if necessary.
The system used in the diagonal below has
local coefficients $\mathfrak a(w^j)$ including
$E_w$. Its convolution product off $S$ will
be denoted by $C_S^E$. For the two series
$E_w^{\pm1}$ the coefficient at $n$ is
$O_\epsilon(q_w^{-(1-\epsilon)n})$. Indeed
on $|z|\le q_w^{1-\epsilon}$ the logarithm
in \eqref{eq:latresidual} has absolute value
at most $-C\log(1-2^{-\epsilon})$. Consequently
$\mathfrak a(w^n)\ll n+1$ at good places.
The term at $n=1$ differs from $a'_w$ by
$O(q_w^{-1})$. As in \eqref{eq:residual},
$C_S^E/C_S$ is holomorphic and nonvanishing
on $\Re s>7/8$. In detail, both local factors
are within $1/2$ of one there after the fixed
deletions. The difference of their first
terms has size $O(q_w^{-1-7/8+\theta})$, and
the remaining terms together contribute
$O(q_w^{-2(7/8-\theta)})$, with $\theta=7/64$.
These are summable. Both products converge
absolutely for $\Re s>1$ by
Lemma~\ref{lem:fourth} and Cauchy--Schwarz.
It suffices to prove the continuations for
$C_S^E$.

\proofstep{Two forms of deletion}
Use the weights, functions, centres and
pairing $\mathcal P$ of Proposition~\ref{prop:twist}
with its height $T$ and scales
\[
      Q_0=B^\ell,\qquad u=(2\ell-2k^2)\log B,\qquad
      Z=B^{4k^2}.
\]
Take the $h$-integration in that pairing over
either $[0,1]$ or $[0,\sqrt2]$, and denote its
length by $h_0$. All estimates below apply to
both, with the same proof. In the first slot
use the coefficients $\mathfrak a^0$ obtained
by multiplying the original series by the
quadratic denominators at $P$. Thus its local
series on $P$ is now $E_w$. Write
$\mathfrak a_P$ for full deletion on $P$ as
before. In the second slot delete all factors
at $S_f$. Use $L_0,M_0$ for the long and
reflected short means formed with
$\mathfrak a^0,\mathfrak b_S$, and $M$ for
the reflected short mean with $\mathfrak a_P$
in the first slot. With the finite operators
$\Phi,\Psi,\Theta$ of
Proposition~\ref{prop:finitecompare} put
$N=\Theta M_0$. The two relevant relations
are
\begin{align}
          \Phi L_0&=\Psi N+\text{error},\label{eq:latresrel}\\
           M_0&=\prod_{w\in P}E_w(r_w X_w)^*\,M .
                                                \label{eq:latreshort}
\end{align}
The first uses only the polynomial deletions
and the reversal of their coefficients. The
second is exact, by the monomial translation
rule of Proposition~\ref{prop:twist}. At each
point the backwards shifts in the first
reflected wave eventually take it below the
smallest ideal norm. There is no infinite
series acting on the long waves in this
argument.

\proofstep{Range and accuracy of the means}
Put $b=\log B$ and define
\[
 \begin{aligned}
 H(\mathbf k)&=\sum_{w\in S_f}|k_w|\log q_w,\qquad
             d_p(\mathbf k)=D(\mathbf k)\log p,\\
 \mathcal T(R)&=\{(\mathbf k,s(\mathbf l)):
                H(\mathbf k),H(\mathbf l)\le R\}.
 \end{aligned}
\]
Here $s(\mathbf l)=\sum l_w\log q_w$. The grid
$\mathcal T(b/8)$ has size polynomial in $b$
since $S_f$ is fixed. We may enlarge it by any
fixed finite set of translations in these
coordinates in the estimates that follow.

The proof of Proposition~\ref{prop:wave} works
for $C_0=b/3$ in \eqref{eq:nearreflect}.
Indeed the error from \eqref{eq:cut} is now
$O(Q^{-a/4}B^{2k^2+4A+1/3})$, still $O(B^{-7})$
by \eqref{eq:latellnew}. The reflected support
still uses norms at most $Z$ since
$\kappa_j-u+C_0\le(3k^2+1/3)b+O(1)$.
All the remaining phase and norm estimates are
unchanged. The two arguments of the waves on
the grid differ from $u$ by at most $b/4+O(1)$.
The Cauchy--Schwarz estimate for $J-\widetilde J$
in Proposition~\ref{prop:twist} therefore gives
error $O_\epsilon(B^{-3+\epsilon})$ in
\eqref{eq:latresrel} on this grid, for every
modulus where both reflections hold. The finite
shifts and constants of $\Phi,\Psi,\Theta$
are fixed. We use \eqref{eq:coeffbounds} also
for $\mathfrak a^0$, which follows from the
coefficient estimate for $E_w$ and the original
bound off $P$.

For the long mean we give the uniformity
details of Proposition~\ref{prop:long}. If
$x=u+t+h$, $X=e^x$, and
$\mathfrak r=R_+(\mathbf k)$,
$\mathfrak s=R_-(\mathbf k)$, put
\[
        W_0=X\,\mathrm N\mathfrak s,\qquad
                     Y=W_0^{1/[F:\Q]}.
\]
In this paragraph $W_0$ is a size parameter.
On the two wave supports,
$\mathrm N\mathfrak n\asymp W_0/\mathrm N\mathfrak r$
and $\mathrm N\mathfrak m\asymp X$, so the
multiplied ideals have comparable norms $W_0$.
We have
\[
       Q_0\le W_0\ll B^{2\ell-2k^2+1/4}
                         \le Q_0^2
\]
for large $B$, up to the fixed constants.
The error in \eqref{eq:familykernel} contributes
$O_{\epsilon,J}(B^{1-J}Q_0W_0^{1+\epsilon})$
including the integration factor. The variable
ideals $\mathfrak r,\mathfrak s$ are prime to
all the large moduli since their supports are
fixed. The congruence and exclusion of multiples
therefore give the same two terms as in the
proof of Proposition~\ref{prop:long} including
the correction on diagonal multiples.

With the present $Y$ choose one balanced
generator $\nu$ for each first ideal as there.
Keep \emph{all} generators $\mu$ for each
second ideal. The kernel support and comparable
norms then balance every contributing $\mu$.
The two wave arguments are respectively
\[
    -B\log\left(\frac{|\mathrm N(\nu/Y)|}
                              {\mathrm N\mathfrak a}\right),
       \qquad
    -B\log\left(\frac{|\mathrm N(\mu/Y)|}
                              {\mathrm N\mathfrak a}\right),
\]
where $\mathfrak a$ is from the fixed list of
class representatives. Thus the compact sets
and Fourier bound $O((1+B+T)^{2d+2})$ there
are uniform, with $d=[F:\Q]$. For the use of
\eqref{eq:wilton}, the ideal
$\mathfrak c=\mathfrak a\mathfrak s$ varies.
Write $\mathfrak c=(\lambda)\mathfrak c_0$
with $\mathfrak c_0$ from a fixed finite list,
balancing $\lambda$ by units so that
$|\lambda_j|\asymp |\mathrm N\lambda|^{1/d}$
at all embeddings. This is possible by the
unit lattice of Lemma~\ref{lem:family}.
Substitute $\mu=\lambda\mu_0$. The new scale
$Y_0=Y/|\mathrm N\lambda|^{1/d}$ is comparable
to $X^{1/d}$. The cutoffs in $\mu_0/Y_0$
have uniformly bounded derivatives of every
fixed order and common compact support inside
$E^\times$, with $E=F\otimes_\Q\R$. To obtain
a uniform bound from \eqref{eq:wilton}, expand
these cutoffs on a common box by Fourier series
and multiply by one fixed smooth cutoff equal
to one on their supports inside that box.
The coefficient sums are uniformly bounded
by integration by parts in the largest frequency
through order $d+2$, and every new frequency is
an allowed real linear functional. This gives
the required bound for the Fourier transform
of the sequence in the original variable $\mu$.

Thus \eqref{eq:parseval} and the bounded
multiplicity for nonzero differences apply
with $W_0$ in place of $X$. The first sequence
has squared norm $O_\epsilon(W_0^\epsilon)$
by its coefficient bound. Summing over prime
moduli, the total absolute discrepancy from
the prescribed diagonal at a given grid point
is
\[
 \ll_\epsilon B(1+B+T)^{2d+2}W_0^{1/2+\epsilon}
                   +O(B^{-10})
 \ll B^{\ell-4}
\]
using the upper bound on $W_0$, large enough
$k$ and then small enough $\epsilon$ for the
fixed $\ell$. The estimate uses the supremum
of this bound over $h$ before integration.
There are $\gg B^\ell/\log B$ prime moduli in
the range by Lemma~\ref{lem:fourth}. Removing
the exceptions to reflection and summing the
long estimate over the grid gives one common
modulus for which all long discrepancies are
$O(B^{-3})$. We henceforth use such a modulus
for each sufficiently large real $B$.

Let $I(t)$ in the remaining calculation denote
the sum of $C_S^E$ over the interval $[u+t,u+t+h_0]$ of log norms,
with weight the coefficient divided by the norm,
as in Proposition~\ref{prop:continuefirst}.
Thus its dependence on $u$ is suppressed. Write
$E_{w,n}$ for the $n$th coefficient in $E_w$.
On the grid we have
\begin{align}
   L_0(\mathbf k,t)&=O(B^{-1/4})
               &&\text{if some }k_w>0,\label{eq:latpositivezero}\\
   L_0(-n\mathbf e_v,t)&=E_{v,n}r_v^n I(t)+O(B^{-1/4})
               &&(n\ge0).\label{eq:latnegativeaxis}
\end{align}
Indeed the diagonal relation
$\mathfrak r\mathfrak n=\mathfrak s\mathfrak m$
forces a factor of $\mathfrak m$ in $S_f$
in the first case. In the second case
$\mathfrak n=v^n\mathfrak m$ with $\mathfrak m$
prime to all of $S_f$. The wave arguments
coincide, giving the factor $E_{v,n}r_v^n$.
The smoothing of the endpoints contributes
$O_\epsilon(B^\epsilon(B^{-1}+X^{-1})^{1/2})$
uniformly by the same ideal count and second
moment as in Proposition~\ref{prop:continuefirst}.
The factor just extracted is bounded.

\proofstep{One degree and a decreasing tail}
For the fully deleted short mean $M$ the proof
in Proposition~\ref{prop:twist} gives one real
number $d_*$ such that
\begin{equation}\label{eq:latfullshort}
   M(\mathbf k,t)=O(B^{-1/20})
                     \qquad(d_p(\mathbf k)\ne d_*)
\end{equation}
on $\mathcal T(b/8)$ with the fixed enlargements.
Indeed the squared mean without a small fraction
is $O_\epsilon(B^\epsilon B^{-1/8}+Q^{-1}Z^{2+\epsilon})$
as there. If fractions of height less than
$B^{1/4}$ occur at two indices, the numerator
and denominator for the difference of the
shifts are each $O(B^{1/4})$ since
$H(\mathbf k)+H(\mathbf k')\le b/4+O(1)$.
After multiplication by the two small heights
the integers being compared thus differ by
$O(B^{-1/4})$. They must be equal. Taking
$p$-adic valuations gives equality of the two
degrees. If there is no small fraction anywhere,
take $d_*=0$.

We will also use, for every $\epsilon>0$,
\begin{equation}\label{eq:latallshort}
     |M(\mathbf k-\mathbf a,t)|\ll_\epsilon B^\epsilon
                \qquad(\mathbf a\ge0
                              \text{ supported on }P)
\end{equation}
for $(\mathbf k,t)$ in this grid. The first
reflected log norm decreases by $s(\mathbf a)$
and the second is unchanged, so the bound by
$Z$ still holds. Apply Cauchy--Schwarz in
the weights and the integration variable.
For the squared norm in either slot the
diagonal contributes at most the corresponding
second moment, since the integral of a
translated $W(Bh)^2$ times $B$ is at most one.
Drop the squared reflection scalars before
expanding. Each off-diagonal term then has
character average bounded by $Q^{-1}$ and
the absolute overlap integral times $B$ is at
most one by Cauchy--Schwarz. The total is
$O_\epsilon(Q^{-1}Z^{1+\epsilon})$ by
\eqref{eq:coeffbounds}. This proves
\eqref{eq:latallshort} also for shifts passing
outside the grid.

The coefficient of a backwards shift $\mathbf a$
in \eqref{eq:latreshort} is
$O(\exp(-1.49s(\mathbf a)))$ by the estimates
for $E_w$. The number with $s(\mathbf a)$ in
a given unit interval is at most polynomial
in its right endpoint. Hence on
$\mathcal T(b/16)$ the total from
$s(\mathbf a)>b/16$ is $O(B^{-1/20})$
by \eqref{eq:latallshort}. Among the remaining
shifts only $s(\mathbf a)=d_p(\mathbf k)-d_*$
can fail to give the same bound in total,
by \eqref{eq:latfullshort}. The finite operator
$\Theta$ preserves $d_p$, including on the
factors outside $P$. Thus
\begin{equation}\label{eq:latoneplustail}
 |N(\mathbf k,t)|\ll_\epsilon
   B^{-1/20}+B^\epsilon\mathbf1_{d_p(\mathbf k)\ge d_*}
                  \exp\big(-1.4(d_p(\mathbf k)-d_*)\big)
\end{equation}
on $\mathcal T(b/16)$. Fixed translations are
absorbed in the fixed enlargements above.

\proofstep{Inversion away from the axis}
Set $L=b/1000$, and fix $\epsilon>0$ so small
that $B^\epsilon\le e^{L/100}$ in
\eqref{eq:latoneplustail}. Let $d_0$ be the
largest logarithmic degree $d_p$ of a monomial
of $\Psi$. If $d_*>d_0$, the right side of
\eqref{eq:latresrel} at $\mathbf k=0$ is
$O(B^{-1/20})$. On the left all nonconstant
shifts have a positive coordinate. Equations
\eqref{eq:latpositivezero}--\eqref{eq:latnegativeaxis}
then give $I(t)=O(B^{-1/20})$ for $t=0,y,2y$,
where $y=\log q_v$.

Suppose instead $d_*\le d_0$. We claim
\begin{equation}\label{eq:latNpos}
       N(\mathbf k,t)=O(e^{-3L})\quad
       \text{on }\mathcal T(2L)
                    \text{ when some }k_w>0 .
\end{equation}
Expand $\Psi^{-1}$ in forward shifts by the
geometric series for the reciprocal linear
factors, and keep monomials of logarithmic
degree at most $10L$. Denote this finite
operator by $J_L$. The shifts are supported
on $P$, nonnegative in every coordinate.
The sum of absolute coefficients is $O(e^{7L})$.
In fact multiplying each by $e^{-0.7d_p}$
gives an absolutely summable series. Indeed, in
$B_w^\#$ the linear factors have coefficients
of modulus at most $q_w^{1/2+\theta}$, with
$1/2+\theta<0.7$, and for $A_w$ they have
modulus $q_w^{-1/2}$. The operator
$J_L\Psi-1$ has coefficient sum $O(e^{7L})$
and all its degrees are in $(10L,10L+d_0]$.
Each real shift has a representation by an
index of $H$ at most the logarithmic degree
of the monomial, since only the $Y_w$ move
the real variable.

Apply $J_L$ to \eqref{eq:latresrel} at a point
of the claim. Every shift preserves the positive
coordinate. Thus \eqref{eq:latpositivezero}
bounds $J_L\Phi L_0$ by $O(e^{7L}B^{-1/4})$,
and the errors after applying $J_L$ are even
smaller. The terms of $(J_L\Psi-1)N$ are at
indices of logarithmic degree at least $8L$,
within $\mathcal T(b/16)$ for large $B$.
Their total contribution is
\[
     \ll e^{7L}\big(e^{-50L}+
                         e^{L/100-1.4(8L-d_0)}\big)
                     \ll e^{-3L}
\]
by \eqref{eq:latoneplustail}. This proves
\eqref{eq:latNpos}.

\proofstep{Reduction modulo a quadratic}
Let $(\mathsf V f)(t)=f(t+y)$ and let $z$
be an indeterminate. Write
\[
  A(z)=1-r_v a'_v z+r_v^2 d'_v z^2,\qquad
  B_v(z)=1-r_v a_v z+r_v^2 d_v z^2
\]
and use $\#$ for replacing $r_v$ by $r_v^{-1}$.
Put $n_0=\lfloor L/y\rfloor$. Taking
\eqref{eq:latresrel} on the negative $v$-axis
through $n_0$ and using \eqref{eq:latNpos}
gives
\begin{align}
 A^\#(z) B_v(z\mathsf V) E_v(r_v z)\,I
    &= A(z) B_v^\#(z\mathsf V)\sum_{n=0}^{n_0}
                              N(-n\mathbf e_v,\cdot)\,z^n
                 +\text{error}\pmod {z^{n_0+1}} .
                                              \label{eq:lataxispower}
\end{align}
This is coefficientwise with error $O(e^{-3L})$
for $t$ a multiple of $y$ with $|t|\le L+O(1)$.
Indeed each term shifting positively in any
other coordinate, or past zero on this axis,
has a positive coordinate, and all the remaining
terms on the left use \eqref{eq:latnegativeaxis}.
The extra bounded translations fit in
$\mathcal T(2L)$.

First multiply by $E_v(r_v z)^{-1}$, with
absolutely summable coefficients. Then substitute
$z=U\mathsf V^{-1}$, which acts on a coefficient
of degree $n$ by translating its argument by
$-ny$. For bounded multiples $t$ of $y$ we obtain
\begin{equation}\label{eq:latreduceB}
  A^\#(U\mathsf V^{-1})B_v(U)\,I(t)
       =B_v^\#(U)J(U,t)+\text{error}\pmod {U^{n_0+1}} .
\end{equation}
Here $J$ has degree at most $n_0$ with coefficients
$O(e^{L/100})$ by \eqref{eq:latoneplustail},
and all coefficients of the error are
$O(e^{-3L})$. The required real shifts lie
within the preceding range because $n_0 y\le L$.

Now take the difference of the two displayed
polynomial terms of \eqref{eq:latreduceB} and
reduce it modulo $B_v^\#(U)$. Both roots of
this quadratic have modulus at most
$\rho=q_v^{-1/2+\theta}<1$, since they are
$r_v/\alpha_{v,i}$ and $|\alpha_{v,1}
\alpha_{v,2}|=1$. The remainder of $U^n$
has coefficients $O_v((n+1)\rho^{n-1})$.
Indeed the linear coefficient is the divided
difference of the $n$th powers at the roots,
a sum of $n$ monomials of degree $n-1$,
with the same formula for the derivative at
a double root. Evaluation at one root then
bounds the constant. Thus the errors through
degree $n_0$ have total remainder $O_v(e^{-3L})$.
The two possible higher coefficients of the
difference are $O_v(e^{L/100})$ and contribute
$O_v((1+L)e^{L/100-(1/2-\theta)L})$.
Since the roots of $B_v(U)$ have modulus
strictly greater than one, multiplication
by it is invertible in this fixed quadratic
quotient. The remainder of
$A^\#(U\mathsf V^{-1})I(t)$ therefore has
coefficients $O_v(e^{-L/4})$.

Using $U^2\equiv(r_v a_v U-r_v^2)/d_v$,
these two coefficients are
\[
 \begin{aligned}
     I(t)-(d'_v/d_v) I(t-2y),\\
     r_v^{-1}\big((a_v d'_v/d_v)I(t-2y)-a'_v I(t-y)\big).
 \end{aligned}
\]
Taking $t=2y$ in the first and $t=y$ in both
gives, also in the earlier case $d_*>d_0$,
\[
      a'_v I(0)-a_v I(y)=O_v(e^{-L/4}),\qquad
      d'_v I(0)-d_v I(2y)=O_v(e^{-L/4}).
\]
This is a power saving in $B$, hence exponential
decay in $u$ for the fixed choices of $k,\ell$.
The argument works for every sufficiently
large real $u$, taking $B=\exp(u/(2\ell-2k^2))$.
The two interval transforms of
Proposition~\ref{prop:continuefirst} now give
the two holomorphic continuations with $C_S^E$
in place of $C_S$ in \eqref{eq:reflection}.
Dividing by the nonvanishing quotient at the
start of the proof gives the assertion, shrinking
$\delta_v$ if necessary. At a common zero of
the two multipliers this gives only a meromorphic
continuation of $C_S$ itself.
\end{proof}

\subsection{Recovering the twisted coefficients before a trace match}
\label{sec:latweak}

\sectionopening{In this subsection, we combine
Subsections~\ref{sec:latprojection} and~\ref{sec:latcycles} to recover the
twisted coefficients from a single group before a trace match
(Proposition~\ref{prop:latweakmeans}). This gives a version of the search for
a matching trace in Section~\ref{sec:initialcorrelation} with neither exact
concentration in the compact direction nor an exact local polynomial for the
auxiliary system.}

Let $F$ have degree $d$. Use a \emph{single}
group $Z=\R\times K$, energy and measure as in
Section~\ref{sec:latenergy}, and an open subgroup
$S$ of index $d$. Take $\mathcal G=S$ with
$\ell=x|_S$. In notation such as $e^{i\beta\ell}$
this $\ell$ denotes the position map. The large
integer exponent in $B^\ell$ will retain the
notation of Section~\ref{sec:initial}.
Write $\rho_h$ for the character on $Z$ induced
by the character $h$ of a continuous
finite-dimensional unitary representation of
$S$. Use the following assumptions.
\begin{enumerate}
\item For every finite sum of these induced
representations assume the return and localized
rank hypotheses leading to \eqref{eq:latorbiterror},
with common $z_p\in Z$ of position $\log p$
for all sufficiently large $p$. The thresholds
and constants for different sums may differ.
These hypotheses supply \eqref{eq:latperiod}.
\item For each sufficiently large $p$ there
is a bijection of the fixed cosets of $z_p$
on $Z/S$ with the degree-one places above $p$.
Write $g_w=g^{-1}z_pg$ for a representative $g$
of the corresponding coset. For every unitary
Hecke character $\psi$ of $F$ suppose a continuous
one-dimensional character $\chi$ of $S$ satisfies
\[
             \chi(g_w)=\psi(w)
\]
at all but finitely many degree-one places.
Here existence of such a $\chi$ is assumed for
each $\psi$, and the fixed-coset indexing is
common to all of them.
\end{enumerate}
Call any such $\chi$ a match. Products and
complex conjugates preserve this relation.
In particular $e^{i\beta\ell}$ matches
$|\cdot|_\A^{-i\beta}$. The conditions on
$\psi$ in the second assumption involve no
ramified values at its exceptional places.

\begin{proposition}\label{prop:latweakmeans}
Under these two assumptions the following hold.
\begin{enumerate}
\item The $g_w$ can be extended to all finite
places, with $\ell(g_w)=\log q_w$, so that
every match works outside a finite set of
places, possibly depending on the match.
There are common measures $\mu_x$ as in
Section~\ref{sec:auxgroup} with
\eqref{eq:latcontactmatch}. For each $h$,
\begin{equation}\label{eq:latweakslice}
 m_h(j\log p)=
    \sum_{\substack{w\mid p\\f_w\mid j}}f_w h(g_w^{j/f_w})
          +O_h(p^{-j})
\end{equation}
at all sufficiently large $p$ and all $j\ge1$.
For every match, \eqref{eq:matchatoms} is exact
including the exceptional primes.
\item Fix a two-dimensional unitary representation
$D$ of $S$ and put $f=\Tr D$. There exist
$b_{w,n}$, independent of the twist, satisfying
\begin{equation}\label{eq:latweakb}
  |b_{w,n}|\le2,\qquad
  b_{w,n}= f(g_w^n)+O_f(q_w^{-n})\quad(n\ge1),
\end{equation}
where the estimate is required only over
sufficiently large rational primes. For a
match $\chi$ of a Hecke character $\psi$ of
prime conductor $\mathfrak q$, put
$Q=\mathrm N\mathfrak q$. On $\Re s>1$,
\begin{equation}\label{eq:latweaktwist}
 \begin{aligned}
 L_{f\chi}(s)&=R_\chi(s)\prod_w
    \exp\left(\sum_{n\ge1}
       b_{w,n}\psi(w)^n q_w^{-ns}/n\right),\\
 R_\chi(s)&=\exp\left(\sum_{n\ge1}
                         c_{\chi,n} Q^{-ns}/n\right),
                &|c_{\chi,n}|&\le2 .
 \end{aligned}
\end{equation}
In the product $\psi(\mathfrak q)=0$. In fact
$c_{\chi,n}=O_f(Q^{-n})$ for large $Q$,
uniformly over the matches.
\end{enumerate}
\end{proposition}
\begin{proof}
\proofstep{Matches and cycles}
Choose once and for all the unramified
separating characters $\psi_i$ of
Lemma~\ref{lem:separate} and their matches
$\chi_i$ as in \eqref{eq:latcyclenodes}. First
consider any scalar match $\chi$ of $\psi$.
At index one the induced trace at $z_p$ equals
the logarithmic entry of $\psi$ at every large
$p$ by the prescribed bijection. Thus
\eqref{eq:latorbiterror} supplies the comparison
of Proposition~\ref{prop:latisobar}, since
$\sqrt p\,O_\chi(p^{-1})$ is bounded. It
applies in degree one by unitarity. The result
identifies all entries $M_{\rho_\chi}$ and the
density $g_{\rho_\chi}$ with those in
\eqref{eq:matchatoms}.

Apply Theorem~\ref{thm:latcycles} with
$\Pi=\psi$ and the one-dimensional representation
$\chi$ in the role of $D$. Both lines of
\eqref{eq:latcyclelist} have the comparison
just proved and \eqref{eq:latcycletail} follows
from the same estimate at all indices.
The bijection of cycles with places is uniquely
specified already by their lengths and
the separating characters, by distinctness
in \eqref{eq:latcyclenodes} for each length.
Obtain it first with the trivial pair. It
extends the fixed-coset indexing for large
$p$, since the separators have the specified
values there. For every $\psi,\chi$ the
indexing is then the same for all sufficiently
large $p$ for that pair. Take $g_w=b_w$ of
\eqref{eq:latcyclegood} on the other cycles.
At the finitely many remaining places one can
choose any element of the correct position,
since $S$ contains $\R\times\{1\}$ by
connectedness. Changes within a conjugacy
class have no effect. The induced trace on
$z_p^j$ now gives the sum in
\eqref{eq:latweakslice}, since each contributing
cycle gives $f_w$ fixed cosets for the power.
\proofstep{Common measures}
On $x>0$ put
\[
 \lambda=\sum_{c\in Z/S}
     (z\mapsto g_c^{-1}z g_c)_*
            (\mathbf1_{zc=c}\,\kappa),
\]
using one representative $g_c$ for each left
coset. This is a positive measure on
$\{\ell>0\}\subset S$ with $\ell_*\lambda\le d\nu$.
By the induced trace formula
$\ell_*(h\,\lambda)=x_*(\rho_h\,\kappa)$.

We construct the conditional measures of $\lambda$
with respect to $\nu$. We have $S=\R\times K_S$
for a compact metrizable subgroup $K_S$ of
$K$. At each atom of $\nu$ take the restriction
of $\lambda$ to that slice divided by the mass
of the atom. Elsewhere take nested finite Borel
partitions of $K_S$ of mesh tending to zero,
obtained by successive refinement using finite
covers by balls. For each cell the corresponding
measure on the axis has density in $[0,d]$
relative to $\nu$, as in \eqref{eq:latcharmeas}.
Indeed after removing all atoms, on compact
intervals inside $x>0$ its cumulative integral
is Lipschitz, and we divide its derivative by
the positive density of the continuous part of
$\nu$. Off a single null set one can make all
densities simultaneously nonnegative and
additive under refinement. Put them all zero on
this null set.

At $x$ use the interval $[0,m(x))$ where $m(x)$
is the total density. Recursively subdivide it
into left-closed right-open subintervals of
these lengths in a fixed order within each
parent, taking zero-length parts empty. Each point of
the interval gives nested nonempty cells whose
closures meet in exactly one point. The map to
this point is measurable, being a pointwise
limit of the maps taking one representative
per cell. Push forward length to $K_S$, then
include $x$ as first coordinate, to obtain
$\mu_x$. For a continuous $h$ the integrals
against $\mu_x$ are limits of the finite sums
of the densities times $h$ at the corresponding
representatives with coordinate $x$. The errors
are at most $d$ times the modulus of continuity
in the compact coordinate on each compact
position interval. The same bound applies to
the approximating integrals against $\lambda$
after multiplication by the $\nu$-mass of the
interval. This proves measurability and the
required integration identity, without any
assumption on cell boundaries. Thus
\eqref{eq:latcontactmatch} holds with the
correct atomic values. Equations
\eqref{eq:latweakslice} and \eqref{eq:matchatoms}
follow by \eqref{eq:latorbiterror} and the
first comparison above.

\proofstep{Separate means}
For fixed $p,j$ put $n_w=j/f_w$ when $f_w\mid j$.
The proof of Proposition~\ref{prop:individual}
through the calculation of the mean of $\chi$
uses only \eqref{eq:matchatoms} for scalar
products. It applies unchanged. In particular,
under $\mu_{j\log p}$ the vector $(\chi_i)_i$
has masses $f_w$ at the distinct points
$y_w=x_w^{n_w}$ of \eqref{eq:latcyclenodes}.
On the corresponding fiber the mean of a match
$\chi$ of $\psi$ equals $\psi(w)^{n_w}$. When
unramified at $w$ the character equals this value
almost everywhere on the fiber. The support polynomial there uses Laurent
monomials whose absolute exponent sum is at
most $d$, and the interpolants have degree
at most $d-1$. Only one copy of the moving
character is needed. Let $b_{w,n_w}$
be the mean of $f$ there; thus $|b_{w,n_w}|\le2$.

There is a uniform way of estimating this mean
although the distinct nodes may be arbitrarily
close. By Proposition~\ref{prop:latfinitecontrol},
for every sufficiently large $p$, simultaneously
for every $j\ge1$ and every tuple $e$ of
nonnegative integers,
\[
 \left|\sum_{w\mid p,\,f_w\mid j}
         f_w\big(b_{w,n_w}-f(g_w^{n_w})\big)y_w^e\right|
            \le 4d(C+1)p^{-j}.
\]
Indeed the two sums are the moment of
$f\chi^e$ and the corresponding induced trace
at $z_p^j$, where $\chi^e=\prod_i\chi_i^{e_i}$.
Multiply by $\overline{y_{w_0}^e}$ and average
over $0\le e_i<N$. As $N\to\infty$ the geometric
series in at least one coordinate kills each
$w\ne w_0$. This proves \eqref{eq:latweakb}
without any loss from interpolation.

\proofstep{The ramified fiber}
For the stronger assertion on the ramified
fiber, choose the simultaneous return in
Proposition~\ref{prop:latfinitecontrol} for
$D$ and the fixed separators, independently
of the moving $\chi$. On the orbit set there
the $D$-traces and all separator values at
fixed cosets are, up to one simultaneous
permutation, precisely the corresponding
values for $z_p^j$. Indeed the block identities
in that proof give this at $u^j$ and at every
element of $H$ of the same position. Conjugating
by $t\in Z$ transports the coset $gS$ to
$tgS$ and changes the value in $S$ at most
by conjugation if other representatives are
used. Consequently every contribution from
the orbit set to the fiber of $y_w$ has
$f=f(g_w^{n_w})$. There are exactly $f_w$
such contributions per element of the set,
so their mass is at least
$f_w(1-(C+1)p^{-j})$. The total is exactly
$f_w$. Hence the conditional mean of
$|f-f(g_w^{n_w})|$ is at most $4(C+1)p^{-j}$.
If $\psi$ ramifies at $w$, the vanishing
conditional mean of $\chi$ therefore gives
\[
          |\operatorname{mean}_{y_w}(f\chi)|
                        \le 4(C+1)p^{-j}.
\]
For all other primes
$|\operatorname{mean}_{y_w}(f\chi)|\le2$.
Take $c_{\chi,n}$ to be this mixed
mean at $w=\mathfrak q$ for $j=n f_w$.
Summing the logarithms with $f_w/j=1/n$
gives \eqref{eq:latweaktwist}, since all
places other than $\mathfrak q$ have their
unramified conditional means, including those
over the same rational prime. The sums converge
absolutely for $\Re s>1$ by the uniform bounds.
\end{proof}

The wave argument does not use the estimate
$c_{\chi,n}=O_f(Q^{-n})$; there the first, purely
trigonometric, estimate of $b_{w,n}$ suffices. The
second calculation shows what joint orbital
concentration gives for ramified moments.

\section{Reflection under a condition on the jumps of the phase}\label{sec:latphase}

\sectionopening{In this section, we keep the assumptions preceding
Proposition~\ref{prop:latweakmeans} of Section~\ref{sec:latsympow}. Under a
condition on the jumps of the phase, Theorem~\ref{thm:latweakreflection} and
Corollary~\ref{cor:latshortjumps} give the reflection
(Subsection~\ref{sec:latjumps}), and
Theorem~\ref{thm:latweaktrace} gives the consequences for the initial
correlation (Subsection~\ref{sec:latweaktrace}).}

\subsection{The jump integral and the reflection theorem}
\label{sec:latjumps}

\sectionopening{In this subsection, we define the signed masses $N_i(T,t)$
and the jump integral $J_{\mathfrak q}(T)$ of \eqref{eq:latjumperror}, prove
the reflection Theorem~\ref{thm:latweakreflection} under the bound
\eqref{eq:latjump}, and give in Corollary~\ref{cor:latshortjumps} two averaged
conditions implying it. Both feed Theorem~\ref{thm:latweaktrace} of
Subsection~\ref{sec:latweaktrace}.}

Keep both assumptions preceding
Proposition~\ref{prop:latweakmeans}. For a
character $h$ of $S$ use \eqref{eq:agamma} and
\eqref{eq:alog} with
\[
       r_h=-C_{\rho_h},\qquad K_y(h)=\Re G'_h(y).
\]
Thus $G_h$ is the archimedean logarithm, while
$G_{\rho_h}$ denotes the function of
\eqref{eq:latlogaux}. Their subscripts refer
respectively to the inducing and the induced
characters. Use the archimedean types and prime
moduli of Lemma~\ref{lem:family}. For a fixed
two-dimensional character $f$ choose one match
$\chi_i$ for each character $\psi_i$ of that family
and write $h_i=f\chi_i$. Here the index $i$
ranges over the twists at a fixed modulus,
independently of the notation for the
separators used above. Write
\[
 b_i(v)= b_{\rho_{h_i}}(v)
\]
for the grouped nonnegative real masses of
\eqref{eq:latentire}. No local logarithmic
coefficient $b_{w,n}$ occurs in this definition.

For $B$ large take $Q_0=B^\ell$, $H=B^k$,
$W_0=B^{3/2}$. Define the signed mass
\[
 N_i(T,t)=\sum_{T<v\le T+t}b_i(v)\quad(t\ge0),\qquad
 N_i(T,t)=-\sum_{T+t<v\le T}b_i(v)\quad(t<0),
\]
finite by Proposition~\ref{prop:latlogaux}. Put
\begin{equation}\label{eq:latjumperror}
 \begin{aligned}
    D_i(T,t)&=\operatorname{dist}(N_i(T,t),\Z),\\
    J_{\mathfrak q}(T)&=\int_{\R}
         \sum_i w_i D_i(T,t)^2
              (1+|t|/B)^{-40}\,\frac{dt}{B}.
 \end{aligned}
\end{equation}
Here $Q_0\le Q=\mathrm N\mathfrak q\le2Q_0$
and $w_i$ are the original nonnegative weights
at $\mathfrak q$.

\begin{theorem}\label{thm:latweakreflection}
Assume in addition \eqref{eq:latlattice}.
Take $k$ sufficiently large, then $\ell$
sufficiently large as in
Theorem~\ref{thm:latresidual}. Suppose there
are fixed $c>0$ and $0<\tau\le1$ such that, for
each sufficiently large real $B$, a set of
heights $T\in[H,2H]$ of measure $\ge cH$ has the
property: at each such $T$, at least $B^{\ell-1/2}$
distinct prime moduli $\mathfrak q$ with
$Q_0\le\mathrm N\mathfrak q\le2Q_0$ satisfy
\begin{equation}\label{eq:latjump}
                   J_{\mathfrak q}(T)\le B^{-\tau}.
\end{equation}
The matches $\chi_i$ are fixed before $T$ is
chosen. Then for $D$ of character $f$ and
$\Pi\in\cA_2$ the conclusions of
Theorem~\ref{thm:latresidual} hold with
\[
 a'_w=f(g_w),\qquad d'_w=\det D(g_w).
\]
It suffices in particular that $b_i(v)\in\Z$
for all the indicated twists and
frequencies $v$. Integrality for the other
characters, including $f\bar f$, is not
assumed.
\end{theorem}
\begin{proof}
\proofstep{The coefficients}
Define $\mathfrak a$ multiplicatively by
exponentiating the $b_{w,n}$ as in
Lemma~\ref{lem:newton}. The series of absolute
coefficient bounds at a place is majorized
by $\exp(2\sum_{n\ge1}z^n/n)=(1-z)^{-2}$.
This works also for the inverse series.
Equation~\eqref{eq:latweakb} gives
\eqref{eq:latresidual} by subtracting the
logarithm of the reciprocal quadratic. Thus
\eqref{eq:coeffbounds} holds by the ideal
divisor estimate and Lemma~\ref{lem:fourth}.

\proofstep{The conductor and a common height}
Complex conjugation of all the moment data
shows that $G_{\rho_{\bar h}}(s)$ is
$\overline{G_{\rho_h}(\bar s)}$, whence
$K_y(\bar h)=K_y(h)$. For any real combination
$U=\sum_j a_jh_j$ vanishing at the identity,
the induced combination $\rho_{|U|^2}$ is
nonnegative by the fixed-coset formula and
vanishes at the identity. The formulas on
finite sums extend by real linearity. Applying
Proposition~\ref{prop:latcontact} directly gives
\eqref{eq:latcondexact}, hence \eqref{eq:neg}
with $C=0$. Indeed
$\sum_{j,l}a_j a_lK_y(h_j\bar h_l)$ is the
left side of \eqref{eq:latcontact}. No reflected
product for a mixed character is used.

For a scalar match $\chi$ of $\psi$, the
identity \eqref{eq:latisobar} has
$\Re b=-C_{\rho_\chi}$ by taking real parts
at a regular central point and using the
ordinary reflected equation. Subtract the
equal Euler logarithmic derivatives in the
initial half-plane and use \eqref{eq:matchatoms}.
This gives \eqref{eq:chiconductor}. Hence
\eqref{eq:condrankone} and \eqref{eq:lip}
hold, the latter by the common positive
measures and the identical angular types.
Also $h_i$ has no constituent $e^{it\ell}$
for large $Q$. Otherwise one of the fixed
lines in $f$ matches $\bar\psi_i|\cdot|_\A^{-it}$,
whose conductor norm must be bounded by
\eqref{eq:chiconductor} applied to that line
and the trivial character as $y\to\infty$.
By the coset argument following
Proposition~\ref{prop:latentire},
$\rho_{h_i}$ therefore has no scalar constituent
$e^{itx}$.

The proof from \eqref{eq:conductpair} through
\eqref{eq:steady} now applies. More precisely,
the size bound \eqref{eq:size} holds for all
$i$. Outside $O(B^{18}\log(2Q_0))$
moduli the limiting differences are bounded
by $B^{-9}$. The net argument following
\eqref{eq:phaseextract} excludes a set of
heights of measure $o(H)$ for large fixed $k$.
It controls the oscillating differences for
\emph{all} $i$ simultaneously. Choose one
remaining height in the assumed set. For each
remaining modulus with \eqref{eq:latjump}
the center $\kappa$ is independent of $i$
at that modulus and satisfies
$|\kappa-2\log Q|\le k^2\log B$. The derivative
error in \eqref{eq:steady} is at most
$2B^{-9}+8B^{-10}$.

\proofstep{Right half-plane bounds}
First work without the height shift. Put
\[
 \mathcal H_i(s)=G_{\rho_{h_i}}(s)-C_{\rho_{h_i}},
 \qquad A_i(s)=G_{h_i}(s)+\log R_{\chi_i}(s)
\]
with the logarithm of \eqref{eq:latweaktwist}.
Integration of \eqref{eq:latlogsecond} from
any regular point on the central line gives
\begin{equation}\label{eq:latpoisson}
 \Re\mathcal H_i(\sigma+it)=
       \sum_v b_i(v)\frac{\sigma-1/2}
                 {(\sigma-1/2)^2+(t-v)^2}\ge0
                          \qquad(\sigma>1/2).
\end{equation}
Indeed there are no scalar terms, the real
parts of the subtracted fractions at the
base point are zero, and the series of
differences converges normally on compacta
away from poles. On the open right half of
the critical strip and to its right, choose
$U_i$ with logarithmic derivative
$\mathcal H_i$, normalized to be
$e^{G_{h_i}}L_{h_i}$ for $\Re s>1$. This
is possible by integration in the simply
connected half-plane and
\eqref{eq:latcontactmatch}. Set
\[
                 \mathcal F_i(s)=e^{-A_i(s)}U_i(s).
\]
By
\eqref{eq:latweaktwist} its coefficients
are precisely $\mathfrak a(\mathfrak n)
\psi_i(\mathfrak n)$, including the zero at
multiples of the prime conductor.

For $\sigma>0$ put $v_0=Q^{-\sigma}$. By
$|c_{\chi_i,n}|\le2$,
\[
  |\log R_{\chi_i}(s)|\le-2\log(1-v_0),
   \qquad |(\log R_{\chi_i})'(s)|
             \le 2(\log Q)v_0/(1-v_0).
\]
Equations \eqref{eq:der} and \eqref{eq:size}
therefore give $|A'_i(s)|\ll\log(Q(2+|t|))$
for $1/2\le\sigma\le2$. On $\sigma=2$ the
logarithm of $\mathcal F_i$ given by its series is
uniformly bounded. By \eqref{eq:latpoisson}
the modulus of $U_i$ is nondecreasing along
horizontal segments directed to the right.
It follows by comparing with $2+it$ that
$\log^+|\mathcal F_i|\ll\log(Q(2+|t|))$ for
$1/2<\sigma\le2$.

In fact for every $\epsilon>0$,
\begin{equation}\label{eq:latweakgrowth}
        |\mathcal F_i(\sigma+it)|\ll_\epsilon
               (Q(2+|t|))^\epsilon\qquad(\sigma>1/2).
\end{equation}
To see this fix $0<\delta<1/4$. Use the disc
proof of Corollary~\ref{cor:smallgrowth} with
center $3+it$ and radii
\[
   1,\quad 5/2-\delta,\quad 5/2-\delta/2,\quad
        5/2-\delta/4.
\]
The logarithm exists on the largest disc by
the construction of $U_i$. On the unit disc
its series is uniformly bounded. The preceding
bound supplies $J\ll\log(Q(2+|t|))$ on the
largest disc. Thus the bound for the logarithm
on the second disc is
$O_\delta((1+\log(Q(2+|t|)))^\alpha)$ with
$\alpha=\log(5/2-\delta)/\log(5/2-\delta/2)<1$.
This gives \eqref{eq:latweakgrowth} with
$\epsilon/2$ and a constant depending also on
$\delta$ for $\sigma\ge1/2+\delta$, using
absolute convergence to the right of two.
For the remaining interval compare with
$1/2+\delta+it$ using monotonicity again.
The additional factor is at most
$(Q(2+|t|))^{C\delta}$, with $C$ independent
of $\delta$. Choose $C\delta<\epsilon/2$.

\proofstep{Boundary values}
Around $s_v=1/2+iv$ with $b_i(v)>0$, the
function $U_i$ on the right is of the form
\[
              (s-s_v)^{b_i(v)} u_v(s),
\]
using the branch with argument in
$(-\pi/2,\pi/2)$ for $s-s_v$. The factor $u_v$
is holomorphic and nonzero on a disc around
$s_v$ by subtracting the simple pole from
$\mathcal H_i$ and integrating. Elsewhere
on the line the continuation is regular and
nonzero. Thus $U_i$ and $\mathcal F_i$ have continuous
right boundary values and
\eqref{eq:latweakgrowth} extends to the line.
Between successive poles the ratio
$U_i/\overline{U_i}$ on the boundary is
constant, since its logarithmic derivative
in the height variable is $2i\Re\mathcal H_i=0$.
The limiting ratio above $v$ divided by the
one below is $e^{2\pi i b_i(v)}$. Choose
$\zeta_i$ to be the ratio at $T$ or, at a
singularity, the limiting ratio from above.
Then at every regular height $T+t$ the ratio
equals $\zeta_i e^{2\pi iN_i(T,t)}$. Its
difference from $\zeta_i$ in absolute value
is at most $2\pi D_i(T,t)$.

Return to shifted arguments and write
\[
 L_i(s)=\mathcal F_i(s+iT),\qquad
 \gamma_i(s)=\zeta_i\exp\{\overline{A_i(1-\bar s+iT)}
                                        -A_i(s+iT)\}.
\]
On $s=1/2+it$ we have
\begin{equation}\label{eq:latweakjumpwave}
 |L_i(s)-\gamma_i(s)\overline{L_i(s)}|
                    \le 2\pi D_i(T,t)|L_i(s)|.
\end{equation}
At a zero both sides are zero. The multiplier
is holomorphic for $0<\Re s<1$ and has modulus
one on the central line. The derivative of its
negative argument differs from the one using
$G_{h_i}$ alone by at most
$4\log Q/(\sqrt Q-1)=o(B^{-9})$ there. Hence
the phase error is still at most $B^{-8}$.
Take $a=1/16$, $\eta=7/16$. On $\Re s=a$
the multiplier is
$O(Q^{2\eta}(B(1+|\Im s|))^A)$ as in the
proof of Theorem~\ref{thm:averaging}, by
\eqref{eq:der} and \eqref{eq:size} over a
horizontal segment of length $2\eta$. The
extra factor from $R_{\chi_i}$ and its inverse
is bounded on the entire closed strip from
$a$ to $1/2$. We may take $A$ fixed in terms
of $k$ and the fixed data before choosing
$\ell$, since $\sqrt{\log Q}\le\log B$ for
large $B$ at fixed $\ell$.

\proofstep{Wave integrals}
We prove an integrated version of
\eqref{eq:nearreflect}, without assuming a
global continuation of $L_i$ across the line. In the integral for
$F_i(\mathfrak a,x)$ in the proof of
Proposition~\ref{prop:wave} shift from
$\Re z=1$ to $\Re z=0$ by approaching from
the right. The integrand, apart from the
normalization $1/(2\pi iB)$, is
\[
                 L_i(1/2+z)\mathcal W(z/B)e^{zx}.
\]
The rapid decay of $\mathcal W$ on these lines
and \eqref{eq:latweakgrowth} justify the shift
and the boundary limit by dominated convergence
at fixed $B,x$. On this boundary replace
$L_i(1/2+z)$ by
\[
         \gamma_i(1/2+z)\overline{L_i(1/2-\bar z)}.
\]
Write $E_i(x)$ for the resulting error
in the integral. It is $1/(2\pi B)$ times
the Fourier transform, with positive sign,
of the difference in \eqref{eq:latweakjumpwave}
multiplied by $\mathcal W(it/B)$. By the
Gaussian proof of the Fourier inequality
following \eqref{eq:phaseextract}, applied to
these integrable square-integrable functions,
\begin{equation}\label{eq:latweakLtwo}
 B\int_\R \sum_i w_i|E_i(x)|^2\,dx
        \ll_\epsilon B^\epsilon J_{\mathfrak q}(T)
        \le B^{-\tau+\epsilon}
\end{equation}
up to a fixed implied constant. Indeed after
squaring, the normalization and the Fourier
inequality give $dt/(2\pi B)$. Use
\eqref{eq:latweakgrowth} with an exponent
less than $\epsilon/(2(k+\ell+1))$ for fixed
$k,\ell$. The rapid decay after squaring
absorbs the resulting extra power of
$1+|t|/B$ and leaves the weight of
\eqref{eq:latjumperror}.

The new integrand is continuous up to the
boundary from the \emph{left} and holomorphic
for $-\eta\le\Re z<0$. The continued function
in the conjugated factor now uses only
arguments to the right of the central line. Shift it to $\Re z=-\eta$
by taking the left boundary limit in the
same way, using polynomial growth of
$\gamma_i$ from the horizontal segment
estimate. On that line \eqref{eq:cut} applies
because \eqref{eq:latweakgrowth} gives
\eqref{eq:strip} after translating by $T$ and
taking a sufficiently small exponent.
Replace the Dirichlet series by the polynomial
$P_i$ of Proposition~\ref{prop:wave} there.
For $|x-u|\le(\log B)/3$ the resulting error
is $O(B^{-7})$ by \eqref{eq:latellnew}.
The return of the polynomial integral to
$\Re z=0$, linearization of the phase and
removal of the cutoff are exactly the last
steps of that proposition. They use
\eqref{eq:ortho} through $\sqrt Q$, the center
bound, and $e^{\kappa-u+(\log B)/3}\le Z$ as
in Theorem~\ref{thm:latresidual}. These
steps have pointwise weighted error norm
$O(B^{-5})$. Thus apart from $E_i$ the
reflected approximation uses the constant
phase $\gamma_i(1/2)$ for each $i$.

Take the norm on each interval
of integration of $\mathcal P$ with measure
$B\,dh$ and the weights $w_i$. Every translated
error $E_i$ has norm $O_\epsilon(B^{-\tau/2+\epsilon})$
there by \eqref{eq:latweakLtwo}, since the
translation is common to all $i$ and
$x$ has slope one in $h$. The remaining
pointwise error contributes $O(B^{-9/2})$ in this
norm, and the cusp-form error contributes $O(B^{-7/2})$
by \eqref{eq:nearreflect}. Both short reflected
waves have norm $O_\epsilon(B^\epsilon)$,
uniformly on the enlarged grid, by the argument
of \eqref{eq:latallshort} applied to the
undeleted coefficients. Their supports use
norms at most $Z$, the diagonal integral of
the squared wave weight is at most one, and
the distinct-ideal terms contribute
$O_\epsilon(Q^{-1}Z^{1+\epsilon})$.
This bounds the original waves as well by
the triangle inequality. Cauchy--Schwarz in
the pairing, changing one slot at a time,
now gives error $O(B^{-\tau/4})$ in
\eqref{eq:latresrel} by choosing $\epsilon$
small enough. The finite operators are fixed,
and their translations preserve the estimates.

\proofstep{Choice of the modulus}
The cusp-form estimates of
Section~\ref{sec:initial} apply at this same
height. The conductor exceptions and the
exceptions on the cusp-form side leave
$\gg B^{\ell-1/2}$ usable moduli. The total
long discrepancy on the grid in the proof of
Theorem~\ref{thm:latresidual} is
$O(B^{\ell-4}(1+\log B)^{2|S_f|})$.
Thus among the usable moduli one has all
the required long errors $O(B^{-3})$ for a
single modulus. Use the proof of
Theorem~\ref{thm:latresidual} from
\eqref{eq:latpositivezero} onwards, now with
$L=\tau(\log B)/1000$. All occurrences of
$B^{-1/20}$ and the new error $B^{-\tau/4}$
are $O(e^{-50L})$, including before the
inversion, which contributes a factor $O(e^{7L})$. In particular
in the case $d_*>d_0$ the estimate for $I(t)$
is now $O(e^{-50L})$. The grid is still
large enough, and the final $e^{-L/4}$
is still a power saving. This proves the
assertion. Finally
Lemma~\ref{lem:fourth} gives
$\gg B^\ell/\log B$ prime moduli in the range,
so integral masses as in the statement
suffice.
\end{proof}

\begin{corollary}\label{cor:latshortjumps}
In Theorem~\ref{thm:latweakreflection} it
suffices in place of the hypothesis on the
set of heights to have either one of the
following estimates, with fixed $0<\delta\le1$,
for every sufficiently large $B$,
\begin{equation}\label{eq:latshortjumps}
 \frac{1}{H}\int_{H-W_0}^{2H+W_0}\int_0^1
  \underset{\mathfrak q}{\operatorname{Avg}}\,
       \sum_i w_i D_i(y,h)^2\,dh\,dy\ll B^{-2-\delta}
\end{equation}
or, for real constants $c_i$ allowed to depend
on the twist, modulus and $B$,
\begin{equation}\label{eq:latcumjumps}
 \frac1H\int_{H-W_0}^{2H+W_0}
  \underset{\mathfrak q}{\operatorname{Avg}}\,
    \sum_i w_i\operatorname{dist}
                (N_i(0,y)-c_i,\Z)^2\,dy\ll B^{-\delta}.
\end{equation}
Both averages are arithmetic means over the
prime moduli in the indicated range.
\end{corollary}
\begin{proof}
Write $I=[H,2H]$, $I^+=[H-W_0,2H+W_0]$.

\proofstep{Under \eqref{eq:latshortjumps}}
For $|t|\le W_0-1$, put $n=\max(1,\lceil|t|\rceil)$
and $h=t/n$. Additivity of oriented masses
and the triangle inequality modulo $\Z$ give
\[
          D_i(T,t)^2\le n\sum_{l=0}^{n-1}
                           D_i(T+lh,h)^2.
\]
Fix one term and write $y=T+lh$. For each $y$
integrate over the intersection of the two
closed unit neighborhoods of $y,y+h$. It
has length at least one. Inserting an intermediate
point $z$ there gives
\[
 D_i(y,h)^2\le2D_i(y,z-y)^2+2D_i(y+h,z-y-h)^2 .
\]
In the integral in $T$ over $I$ followed by
this integration in $z$, the right side is at
most
\[
              8\int_{I^+}\int_0^1 D_i(u,r)^2\,dr\,du .
\]
Indeed for either pair take $u$ to be its
smaller endpoint and $r$ its length, splitting
according to the two possible orders. Each
change of variables has absolute Jacobian one
and both endpoints lie in $I^+$. Thus the
average over moduli and $T\in I$ of
$\sum_i w_iD_i(T,t)^2$ is $O((1+|t|)^2B^{-2-\delta})$.
Integration with the weight in
\eqref{eq:latjumperror} contributes $O(B^2)$ after
factoring out $B^{-2-\delta}$.

\proofstep{Under \eqref{eq:latcumjumps}}
Bound $D_i(T,t)$
by the sum of the two distances at $y=T,T+t$
with the same $c_i$. Squaring and translating
the integral gives $O(B^{-\delta})$ for the
same average without the factor $(1+|t|)^2$,
since both arguments lie in $I^+$. The integral
of the weight is bounded.

\proofstep{Conclusion}
In either case,
for $|t|>W_0-1$ the bound $D_i\le1/2$ and
$\sum_i w_i\le2$ by Lemma~\ref{lem:family}
give $O(B^{-39/2})$. Hence the average of
$J_{\mathfrak q}(T)$ is $O(B^{-\delta})$.
Take $\tau=\delta/2$. The proportion of pairs
failing \eqref{eq:latjump} is $O(B^{-\delta/2})$
by integration of the indicator. In particular, for large $B$, for at least half
the heights at least half the moduli satisfy
\eqref{eq:latjump}. This suffices by
Lemma~\ref{lem:fourth}.
\end{proof}

For instance if the positive masses of each
twist are integral in $|v-T|\le W_0$, then
only the tail of \eqref{eq:latjumperror}
contributes at that $T$. The same estimate
\eqref{eq:latjump} holds at any modulus where
\[
 \sum_i w_i \min\left\{1,\sum_{|v-T|\le W_0}
               \operatorname{dist}(b_i(v),\Z)\right\}^{2}
                                  \le B^{-2}
\]
by the triangle inequality. The interval
condition \eqref{eq:latshortjumps} also allows
two fractional masses of integral sum to have
small total contribution when they are very close.
Indeed for two masses at distance $\delta$
a fixed interval length admits at most
$2\delta$ measure of starting points for
which the interval separates them. The local
count of masses by itself does not give
\eqref{eq:latshortjumps}.

\subsection{Consequences for the initial correlation}
\label{sec:latweaktrace}

\sectionopening{In this subsection, we prove the orthogonality
Lemma~\ref{lem:latweakorth}, which needs no jump condition, and deduce from
Theorem~\ref{thm:latweakreflection} and Corollary~\ref{cor:latshortjumps} of
Subsection~\ref{sec:latjumps} the temperedness criterion
Theorem~\ref{thm:latweaktrace}.}

Keep the hypotheses preceding
Proposition~\ref{prop:latweakmeans}.

\begin{lemma}\label{lem:latweakorth}
For any irreducible finite-dimensional continuous
unitary representations $D,D'$ of $S$,
Proposition~\ref{prop:orthchar} holds for their
traces, with $\mathcal G=S$, including the
interval assertion. No hypothesis on phase
jumps or on \eqref{eq:latlattice} is needed here.
\end{lemma}
\begin{proof}
Write $t,t'$ for the traces and $h=t\bar t'$.
By \eqref{eq:latweakslice} the series
\[
         \sum_{f_w=1} h(g_w)(\log q_w)q_w^{-1-z}
\]
differs from $-G_{\rho_h}(1+z)$ by a holomorphic
function on $\Re z>-1/2$, initially comparing
on $\Re z>0$. Indeed higher entries are uniformly
bounded and give normally convergent sums there,
the first-entry errors contribute
$O_h(\sum_p(\log p)p^{-2-\Re z})$, and the
archimedean term is holomorphic. Thus its only
poles on the imaginary axis are at $i\gamma$
with residue the multiplicity of $e^{i\gamma x}$
in $\rho_h$, by \eqref{eq:latlogsecond}.
This equals
$\dim\operatorname{Hom}_S(D'\otimes e^{i\gamma\ell},D)$
by the coset formula after
Proposition~\ref{prop:latentire} and the tensor
description of a linear map. It is at most one
by irreducibility. It can occur for at most
one $\gamma$, since a nonzero norm self-twist
is excluded by determinants on $\R\times\{1\}$.
This proves the Abel assertion. For the
interval assertion subtract, if there is a
pole, the Laplace transform of
$e^{i\gamma y}\,dy$ on $y\ge0$. The transform
of the resulting measure is holomorphic across
the imaginary axis. The argument at the end
of Proposition~\ref{prop:orthchar} applies
directly with the same domination by a constant
multiple of the prime measure and ordinary
length. In particular the squared norm limit
is one for every irreducible.
\end{proof}

Fix $\Pi\in\cA_2$. The jump condition for a two-dimensional
character means the one in
Theorem~\ref{thm:latweakreflection}, with either
of the sufficient replacements of
Corollary~\ref{cor:latshortjumps} permitted.
The parameters may be chosen separately for
different characters.

\begin{theorem}\label{thm:latweaktrace}
Assume also \eqref{eq:latlattice}. Use a finite
list of irreducible representations of $S$.
For each two-dimensional member assume the
jump condition for its trace. For a
one-dimensional member $\xi$ that does not
match a Hecke character assume the jump
condition for $1+\xi$. No jump condition is
needed in higher dimension. Suppose any one
of the following holds.
\begin{enumerate}
\item For a two-dimensional trace $t$ the Abel
correlation of Theorem~\ref{thm:correlation}(1)
has positive real upper limit at some frequency.
\item A member of dimension at most two has
$[t\bar a]_{u,h}$ not tending to zero for some
$h>0$, and \eqref{eq:opposite} is excluded for
this member at every frequency.
\item The convex combination test \eqref{eq:third}
holds for the given list.
\end{enumerate}
Then $\Pi$ is tempered at every place. For
every unitary Hecke character $\psi$, the
completed standard function of $\Pi\otimes\psi$
has only central zeros. Its finite Euler product
with any finite set of factors deleted is entire
with only central zeros on $\Re s>0$.
\end{theorem}
\begin{proof}
\proofstep{One-dimensional members}
For every two-dimensional trace under
consideration the two products in
\eqref{eq:reflection} continue by
Theorem~\ref{thm:latweakreflection}. Thus
Theorem~\ref{thm:correlation} applies.
The same holds for $1+\xi$ in the required
cases. Consequently one-dimensional members
have zero interval and Abel correlations with
$a$ as in Lemma~\ref{lem:rankone}. To detail
the reduction, a matched line has this
property by the standard nonvanishing argument
following Theorem~\ref{thm:correlation}. For
an unmatched line, a cofinite match of
$1+\xi$ with $q_w^{i\gamma}a_w$ is impossible
by the correlation with the constant line,
using Lemma~\ref{lem:latweakorth}. Thus division
as in \eqref{eq:residual} gives only nonpositive
integral residues at the imaginary axis for
the prime transform of $(1+\xi)\bar a$. These
are now orders from the continued convolution,
regardless of integrality of any spectral mass
on the central line. Subtracting the transform
of $\bar a$ preserves these residues. A nonzero
one forces the Abel mean of $(|a_w|-1)^2$ to
tend to zero by Cauchy--Schwarz, contradicted
by the self-twist or sixth-moment argument of
Lemma~\ref{lem:rankone}. Its final interval
argument is unchanged.

\proofstep{Reduction to the first alternative}
Under the second alternative we therefore
have a two-dimensional member. Apply
Lemma~\ref{lem:latweakorth} to its squared
norm, then Theorem~\ref{thm:correlation}(2).
Under the third alternative every member of
dimension $n\ge3$ contributes to the test
before weighting by at most $1/n$ in limiting
absolute value by Cauchy--Schwarz,
Lemma~\ref{lem:latweakorth} and
Lemma~\ref{lem:fourth}. Hence a two-dimensional
member has positive real upper limit at zero.
This reduces to the first alternative. In
every case we obtain \eqref{eq:phasematch}
at some $\gamma$ for a two-dimensional trace
$t$.

\proofstep{Temperedness and central zeros}
Set $h=e^{-i\gamma\ell}t$. The identity of
the two quadratic coefficients at every good
place outside the finite exceptional set gives
cofinite temperedness and equality of the
Satake multiset with the eigenvalue multiset
for $h$. For any fixed $\psi$ choose a scalar
match $\chi$. By Proposition~\ref{prop:latweakmeans}
the character $\rho_{h\chi}$ has first entries
differing from those of $\Pi\otimes\psi$ by
$O_\psi(p^{-1})$ for sufficiently large $p$.
Thus Proposition~\ref{prop:latisobar} applied
to this single cuspidal representation proves
both zero assertions. It also rules out every
pole of the individual local factors on
$\Re s>0$, by its proof. If $\Pi$ were
nontempered at a place it would have a block
$\delta|\det|^{-x}$ for $0<x<1/2$ with
$\delta$ a unitary character, since its
opposite also occurs and the degree is two.
Take $\psi$ with local character $\delta^\vee$
by Lemma~\ref{lem:globalize}. The block gives
a pole at $s=x$ by Lemma~\ref{lem:factor},
a contradiction. This works also at infinity.
\end{proof}

In this argument a comparison found by the
wave calculation is used only after the
convolution continuation. The zero assertion
for the matched standard functions is a
conclusion. In particular a matching trace for
a bounded eigenfunction as in
Proposition~\ref{prop:latprojection} gives
the deleted-factor hypothesis of
Proposition~\ref{prop:latearly} using the
actual phase normalization of its constituent.

\section{One-sided sums at the central scale and quadratic transfer}\label{sec:latonesided}

\sectionopening{In this section, we prove a one-sided obstruction to a negative match at
the central scale, independent of the conditions on phase jumps of
Section~\ref{sec:latphase}. Theorem~\ref{thm:latoppositetail} and
Corollary~\ref{cor:latoppprime} (Subsection~\ref{sec:latcrowding}) use the
zeros forced by the archimedean factors, and
Theorem~\ref{thm:latquantopposite} (Subsection~\ref{sec:latquantcrowd}) makes
the lower bound quantitative. Proposition~\ref{prop:latasai}
(Subsection~\ref{sec:latasai}) removes residue degree two from
the rank-two prime estimate by quadratic transfer.}

\subsection{An obstruction to a negative match at the central scale}
\label{sec:latcrowding}

\sectionopening{In this subsection, we prove the local finiteness
Lemma~\ref{lem:latcrowd} for limits of Fourier transforms of bounded measures
and deduce the divergence \eqref{eq:latlargeopposite} of
Theorem~\ref{thm:latoppositetail} and its prime form
Corollary~\ref{cor:latoppprime}. The argument uses the zeros forced by the
archimedean factors and no data on their spacing.
Subsection~\ref{sec:latquantcrowd} makes the divergence quantitative.}

\begin{lemma}\label{lem:latcrowd}
Let $\lambda_n$ be complex measures on $\R$
of total variations at most $M$. Suppose for
each real $t$
\[
          \int e^{-itx}\,d\lambda_n(x)\longrightarrow r_t
\]
and $E=\{t:r_t\ne0\}$ is locally finite in
$\R$. Then for each $c>0$,
\[
   \sup_{a\in\R}\#\{t\in[a,a+1]:|r_t|\ge c\}<\infty .
\]
\end{lemma}
\begin{proof}
\proofstep{A Hilbert space}
Assume $M>0$. The additive subgroup $\Gamma$
generated by $E$ is countable. By diagonal
extraction take a subsequence along which all
Fourier coefficients at frequencies in $\Gamma$
of $|\lambda_n|$ converge. For trigonometric
polynomials on this group of frequencies form
the positive semidefinite inner product
\[
     \langle P,Q\rangle=\lim_n\int P\bar Q\,d|\lambda_n|,
       \qquad \mathcal L(P)=\lim_n\int P\,d\lambda_n .
\]
Then $|\mathcal L(P)|\le\sqrt M\|P\|$ by
Cauchy--Schwarz. Quotient by the null space
and complete. Multiplication by $e^{-itx}$
for $t\in\Gamma$ defines a unitary operator
$V_t$ on the resulting Hilbert space.
There exists a vector $v$ with
$\mathcal L(P)=\langle P,v\rangle$.
Indeed Gram--Schmidt on the countable spanning
list gives an orthonormal list $u_j$ of dense
span after omitting zero remainders.
The partial sums of
$\sum_j\overline{\mathcal L(u_j)}u_j$ have
squared norms equal to the value of $\mathcal L$
on those sums, hence at most $M$. Orthogonality
gives convergence to the required vector.

\proofstep{Small translations}
For a fixed polynomial $P$, the function
$\langle V_hP,v\rangle$ on $\Gamma$ is supported
in finitely many translates of $E$. Thus it is
zero at every sufficiently small nonzero $h$.
Approximating $v$ by such $P$ shows that for
every $\epsilon>0$ there exists $a>0$ such that
\[
       |\langle V_h v,v\rangle|\le\epsilon
               \qquad(h\in\Gamma,\ 0<|h|<a).
\]
If $t_1,\ldots,t_m$ are distinct frequencies
with $|r_{t_j}|\ge c$ in an interval of length
$a/2$, choose phases of the vectors $V_{-t_j}v$
so their inner products against $1$ add in
absolute value. Applying Cauchy--Schwarz to
the sum gives
\[
           m^2 c^2\le M(m M+m(m-1)\epsilon).
\]
Take $\epsilon<c^2/(2M)$. Then
$mc^2\le M^2+(m-1)M\epsilon<M^2+mc^2/2$, so
$m<2M^2/c^2$. Finitely many such intervals cover
any interval of length one, their number
independent of its location.
\end{proof}

\begin{theorem}\label{thm:latoppositetail}
Let $\Pi\in\cA_n$, $n\ge2$, and
$\rho$ be a character of an actual unitary
representation of $Z$ under the hypotheses
of Theorem~\ref{thm:latcentral}. Suppose
$\rho$ has no constituent $e^{i\beta x}$,
$\beta\in\R$. The zero representation is
allowed, in which case no group or energy
is needed. Use the logarithmic entries of
\eqref{eq:rationalatoms} and
\eqref{eq:latcharmeas}. For each complex
number $\xi$ with $\Re\xi>0$ put
\[
      Y(p,j)=-\Re\{\xi(A_\Pi(p,j)+M_\rho(p,j))\},
           \qquad y_+=\max(y,0).
\]
Then
\begin{equation}\label{eq:latlargeopposite}
 \lim_{\delta\downarrow0}\ \delta\sum_{p,j\ge1}
          Y(p,j)_+\,(\log p)p^{-j(1/2+\delta)}
                      =+\infty .
\end{equation}
Here $p$ ranges over rational primes. The
positive sum is understood in the extended
real sense.
\end{theorem}
\begin{proof}
\proofstep{Residues}
Put $H(s)=\Lambda'/\Lambda(s,\Pi)+G_\rho(s)$,
taking the second term zero in the absence of
an auxiliary representation. The standard
completion is entire of order one and satisfies
the unitary reflected equation by
\cite[\S\S3.1--3.2, pp.~7--8, (3.1)--(3.4), (3.8)]{HT}
as in Section~\ref{sec:input}. The two degrees
$n$ and $1$ are unequal and the imaginary
translation changes neither the order nor
the reflection line. By \eqref{eq:latlogsecond}
and the absence of scalar constituents, all
poles of $H$ are simple with positive real
residues. In particular no zero of the
completion is lost in this sum.

Define
\[
   H_0(s)=\tfrac12\big(\xi H(s)+
                             \overline{\xi H(\bar s)}\big).
\]
At every $s_0$,
\[
 \Re\operatorname*{Res}_{s=s_0}H_0=\tfrac12\Re\xi\,
   \big(\operatorname*{Res}_{s=s_0}H+\operatorname*{Res}_{s=\bar s_0}H\big),
\]
with residue zero at regular points. In particular every pole
has residue with strictly positive real part,
and at a real pole the residue is positive.
In a sufficiently far right half-plane we
have
\[
 H_0(s)=A(s)+\sum_{p,j\ge1}Y(p,j)(\log p)p^{-js},
\]
where $A$ is holomorphic on $\Re s>1/2-\eta$
for some $\eta>0$. Indeed the real parts of
the finitely many gamma shifts exceed $-1/2$
by \eqref{eq:strict} and the local formulas,
while the auxiliary term $I'_{g_\rho}$ is
holomorphic on $\Re s>0$. The Euler expansions
there are used initially only in the region
of absolute convergence.

\proofstep{Zeros on the central line}
Suppose the left side before taking the
limit in \eqref{eq:latlargeopposite} stays
bounded on a sequence $\delta_l\downarrow0$.
The series with coefficients $Y(p,j)_+$
then converges throughout $\Re s>1/2$
by majorization at one smaller $\delta_l$.
The series with coefficients $(-Y(p,j))_+$
does too. Otherwise at a real abscissa of
convergence strictly greater than $1/2$ it
would have a singularity, by the Taylor
series argument of Proposition~\ref{prop:signpole}.
But its meromorphic continuation there is
$A$ plus the positive part series minus $H_0$.
Only a simple pole of negative residue is
possible, contradicting nonnegativity on
the approach from the right. Hence $H_0$ is
regular on $\Re s>1/2$. By the residue sign,
$\Lambda(s,\Pi)$ has no zeros there and by
reflection all its zeros lie on the central line.

\proofstep{Counting the zeros}
For the indicated sequence form the measures
\[
    \lambda_l=\delta_l\sum_{p,j\ge1}
       Y(p,j)(\log p)p^{-j(1/2+\delta_l)}
                                      \delta_{j\log p},
\]
where the last symbol is unit point mass.
Their positive parts have bounded total mass.
The total signed masses are also bounded,
since $\delta_l H_0(1/2+\delta_l)$ has a
finite limit and $A$ is regular. Hence their
total variations stay bounded. At every real
$t$ the limiting Fourier coefficient is
\[
    \lim_l\delta_l(H_0-A)(1/2+\delta_l+it)
                           =\operatorname*{Res}_{s=1/2+it} H_0(s).
\]
Its support is locally finite by meromorphy.
At a zero of the actual completion of
multiplicity $m$ its real part is at least
$m\Re\xi/2$. Lemma~\ref{lem:latcrowd} bounds
the number of distinct such ordinates per
unit interval, and the variation bound also controls
their multiplicities. Thus the completion has
$O(1+R)$ zeros to height $R$ counting
multiplicity.

\proofstep{Growth at infinity}
Write
\[
      D(z)=\Lambda(1/2+z,\Pi)
                \overline{\Lambda(1/2+\bar z,\Pi)} .
\]
This is entire of order at most one, is even
by the functional equation, and has zeros
only on the imaginary axis. Write its order
at zero as $m_0$ and its orders at $\pm it$
for $t>0$ as $m_t$. The product
\[
           P(z)=z^{m_0}\prod_{t>0}(1+z^2/t^2)^{m_t}
\]
over the positive zero ordinates converges
normally on compact sets by the proved count.
On $|z|=R\ge2$ we have $\log^+|P(z)|\ll R$.
Indeed the count $N(y)=\sum_{0<t\le y}m_t$
is $O(y)$ on the whole positive axis as there
are no small positive ordinates. Integration
of the nonnegative majorant gives
\[
 \sum_{t>0}m_t\log(1+R^2/t^2)
       =\int_0^\infty N(y)\frac{2R^2}{y(y^2+R^2)}\,dy
       \ll R .
\]
The circular mean of $\log|P|$ is nonnegative
for $R$ avoiding zero radii. Each factor
$1+z^2/t^2$ has logarithmic mean zero for
$R<t$ by the power series and $2\log(R/t)$
for $R>t$ by factoring out $z^2/t^2$. Thus the
circular mean of the negative part is also
$O(R)$.

Since $D/P$ is entire and zero-free, write
$D/P=e^g$ for an entire $g$, by integration
of its logarithmic derivative. The positive
part of $\Re g$ has circular mean
$O(R^{3/2})$ by the order bound for $D$ and
the preceding estimate. Its signed mean is
$\Re g(0)$, so the mean of $|\Re g|$ satisfies
the same bound. For $l\ge1$,
\[
 \frac1{2\pi}\int_0^{2\pi}\Re g(Re^{it})e^{-ilt}\,dt
   =\frac{R^l}{2}\,\frac{g^{(l)}(0)}{l!}.
\]
Let $R\to\infty$ through the allowed
radii. All Taylor coefficients with $l\ge2$
vanish, so $g$ is linear and $\log |D(R)|=O(R)$
on the positive real axis, using also
$P(R)\ge1$ there for $R\ge2$. But by
\cite[(5.11.1)]{DLMF}, each real gamma
factor in the completion contributes
$\tfrac12 R\log R+O(R)$ to its logarithmic
modulus. There are $n[F:\Q]$ such factors
after splitting each complex factor. The
finite part tends to one by absolute
convergence far to the right and the conductor
contributes $O(R)$. Thus
\[
          \log |D(R)|=n[F:\Q]R\log R+O(R),
\]
a contradiction.
\end{proof}

\begin{corollary}\label{cor:latoppprime}
Let $\Pi\in\cA_2$. Use the two assumptions
of Proposition~\ref{prop:latweakmeans} and
let $t$ be the trace of an irreducible
two-dimensional unitary representation of
$S$. Take any $\gamma\in\R$ and set
$b_w=q_w^{-i\gamma}t(g_w)$. For $\Re\xi>0$
and any cofinite set of good finite places,
\begin{equation}\label{eq:latoneprime}
 \lim_{\delta\downarrow0}\delta\sum_w
       \frac{(-\Re\{\xi(a_w+b_w)\})_+\,\log q_w}
                 {q_w^{1/2+\delta}}=+\infty .
\end{equation}
This remains true on degree-one places alone
if $\Pi$ is tempered at almost all places of
residue degree two. Without the latter
hypothesis one may always restrict to residue
degrees one and two.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:latoppositetail} to
$\rho=\rho_{e^{-i\gamma\ell}t}$. A scalar
constituent would give a line in the inducing
representation, by the coset description
after Proposition~\ref{prop:latentire}.
Drop the finitely many exceptional rational
primes, which contribute $O(\delta)$ by
\eqref{eq:strict} and the bounded auxiliary
entries. The error of \eqref{eq:latweakslice}
also contributes $O(\delta)$ by geometric summation.
For a remaining $p$ expand the rational
entry at $j$ over $w$ with $f_w\mid j$.
The index at $w$ is $m=j/f_w$ and the
multiplier $f_w\log p$ is $\log q_w$.
Since $(y_1+\cdots+y_r)_+\le\sum_k(y_k)_+$ for
real $y_k$, the corresponding positive sum over
$w,m$ must also tend to infinity.

The contribution of $m\ge3$ is $O(\delta)$
since the actual roots have moduli at most
$q_w^{7/64}$ by \cite[Theorem 1]{BB11}, the
auxiliary roots are unitary and
$3(1/2-7/64)>1$. For $m=2$ the modulus of
the actual power sum is at most $|a_w|^2+2$
by the unitary determinant. Hence this index
contributes $O(1)$ by Lemma~\ref{lem:fourth} applied
at $2\delta$. This proves \eqref{eq:latoneprime}.
Similarly the terms with $m=1$ and $f_w\ge3$
contribute $O(\delta)$, now by summing over rational
primes. Under the additional hypothesis,
those of residue degree two contribute
$O(\delta\sum_p(\log p)p^{-1-2\delta})=O(1)$
by Lemma~\ref{lem:latphases}.
\end{proof}

The same prime assertion with $b_w=0$ is
unconditional, taking the zero representation.
For a putative opposition \eqref{eq:opposite},
even one sequence on which the left side of
\eqref{eq:latoneprime} before passage to the
limit is bounded is therefore impossible.
The scale matters. A discrepancy of size
$q_w^{-\epsilon}$ with $0<\epsilon<1/2$ may
satisfy \eqref{eq:powerdeficit} and yet have
a divergent sum at the scale of
\eqref{eq:latoneprime}. Thus this result
excludes very accurate negative agreement,
and leaves open the general opposite-sign
alternative.

\subsection{A quantitative lower bound for the one-sided sum}
\label{sec:latquantcrowd}

\sectionopening{In this subsection, we prove the sector estimate
Lemma~\ref{lem:latsector} and deduce Theorem~\ref{thm:latquantopposite}: the
sums in \eqref{eq:latlargeopposite} and \eqref{eq:latoneprime} of
Subsection~\ref{sec:latcrowding} are $\gg\log(1/\delta)$.}

We include the case $\xi\notin\R$, since the residues after
symmetrization may have imaginary parts of both signs.
Lemma~\ref{lem:latsector} applies to a finite list, with no assumption
on the distances between its points. In the
second part of the proof we adapt the
one-sided construction of McGehee, Pigno and
Smith for Littlewood's conjecture, as presented
in \cite[arXiv v1, \S3.3.2, pp.~21--24]{JamSaba}. Here the
frequencies are continuous and the portions of
the transform used at successive steps are
chosen by their squared integrals.

\begin{lemma}\label{lem:latsector}
Fix $0\le\theta<\pi/2$ and $C\ge1$. Suppose
a finite list of nonzero complex numbers $r_j$
satisfies
$|\arg r_j|\le\theta$ and
$\sum_j|r_j|\le C m$ with $m\ge1$. At the
points $u_j\in\R$ suppose there are nonnegative
integers $n_j$ with
$\sum_j n_j\ge m/C$ and $\Re r_j\ge n_j/C$.
Put
\[
 K(y)=(1+iy)^{-1},\qquad
                  V(y)=\sum_j r_j K(y-u_j).
\]
There are $c,\epsilon>0$ depending only on
$\theta,C$ such that
\begin{equation}\label{eq:latsector}
                  \int_{|V|>2\epsilon}|V(y)|^2\,dy\ge c m.
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{An $L^p$ lower bound}
Choose $1<p<2$ with
$\theta+(p-1)\pi/2<\pi/2$. Put
\[
 V_-(y)=\sum_j r_j K(u_j-y),\qquad
 g(y)=2\sum_j(\Re r_j)K(y-u_j),\qquad
 a(y)=\Re g(y).
\]
Then $|\arg(V+V_-)|\le\theta$ and
$\Re(V+V_-)=a$. The real part of $g$ is
positive on the closed lower half-plane, so
its real powers there are defined by the
logarithm in the right half-plane. Closing
on a lower semicircle gives $\int_\R g^p=0$.
Indeed at infinity $g=O(1/|y|)$ for each
fixed list and $p>1$. Where $a/|g|$ is
sufficiently small, $\Re g^p\le-c_p|g|^p$
for a positive $c_p$, since
$\cos(p\pi/2)<0$. On the rest
$|g|^p\ll_p a^p$. Taking real parts in
the last integral therefore gives
$\int |g|^p\ll_p\int a^p$.

Likewise $\int_\R V_-\overline{g^{p-1}}=0$
by closing upwards, using the holomorphic
reflection of $g^{p-1}$ and the same decay.
Hence
\[
 \int a^p\ll_{\theta,p}
   \Re\int(V+V_-)\overline{g^{p-1}}
    =\Re\int V\overline{g^{p-1}}
    \le\|V\|_p\|g\|_p^{p-1}.
\]
The first inequality follows from the angle
bound and $|g|\ge a$. This proves
$\int |V|^p\gg\int a^p\gg m$. For the latter,
$a$ is a sum of the nonnegative functions
$2\Re r_j/(1+(y-u_j)^2)$. Raise each term
to the $p$th power and sum, using
$n_j^p\ge n_j$.

\proofstep{Small values}
For $U=\sum_j c_j K(y-u_j)$ with $c_j\ge0$,
\[
            \int_{\R}\Re\frac{U}{b+U}\,dy
                         =\frac{\pi}{b}\sum_j c_j
                              \qquad(b>0).
\]
Close downwards again. On the clockwise
semicircle the leading term
$(\sum c_j)/(iby)$ integrates to
$-\pi(\sum c_j)/b$, the remainder tending
to zero by quadratic decay. The real part
on the real axis is integrable, nonnegative
and at least $1/2$ where $|U|\ge b$, by
multiplying by $b+\bar U$. Splitting $r_j$
into real and imaginary parts of either sign
gives
$|\{y:|V(y)|>b\}|\ll Cm/b$. Thus
\[
     \int_{|V|\le 2\epsilon}|V|^p
          \le\int_0^{2\epsilon} p b^{p-1}
                       |\{y:|V(y)|>b\}|\,db
          \ll_{C,p} m\epsilon^{p-1}.
\]
Choose a small fixed $\epsilon$ and use
$|V|^2\ge(2\epsilon)^{2-p}|V|^p$ on the
remaining set.
\end{proof}

\begin{theorem}\label{thm:latquantopposite}
As $\delta\downarrow0$, the sum including
the factor $\delta$ in
\eqref{eq:latlargeopposite} is
$\gg\log(1/\delta)$, with constant
depending on the fixed data. The same lower
bound holds in \eqref{eq:latoneprime}, with
the same options for restricting the residue
degrees as in Corollary~\ref{cor:latoppprime}.
\end{theorem}
\begin{proof}
Keep the notation of
Theorem~\ref{thm:latoppositetail}. If the
positive sum is infinite for all sufficiently
small $\delta$, the assertion is immediate.
Otherwise the abscissa argument there applies
without a uniform mass bound. Finiteness at a
sequence decreasing to zero is enough to give
absolute convergence of both parts in
$\Re s>1/2$, and to force all the zeros of
$\Lambda(s,\Pi)$ onto the central line. For
$0<\delta<1/4$ write $\lambda$ for the real
signed measure of that proof at $\delta$ and
set
\[
   F(t)=\int e^{-itx}\,d\lambda(x)
      =\delta(H_0-A)(1/2+\delta+it),\qquad
                 L(t)=\log(2+|t|).
\]
The total signed mass $F(0)$ stays bounded.
It suffices to prove the lower bound for
$\|\lambda\|$, the total variation, since
the mass of the positive part is then
$(\|\lambda\|+F(0))/2$.

\proofstep{Localization at the spectral points}
Use $m_v$ for the actual multiplicity at
$w_v=1/2+iv$, and put $a_v=m_v+b_\rho(v)$,
using zero for the auxiliary masses in their
absence. Then
\[
 r_v=\tfrac12(\xi a_v+\bar\xi a_{-v})
\]
is the residue of $H_0$ there. Every nonzero
$r_v$ lies in the fixed sector
$|\arg r_v|\le|\arg\xi|<\pi/2$.
We will use
\begin{align}
     \sum_{|v-t|\le 1}(a_v+a_{-v})&\ll L(t),
                                                    \label{eq:latqunit}\\
     \sum_{|v-T|\le R}m_v&\gg \log T
                      \qquad(T\ \text{large})          \label{eq:latqmany}
\end{align}
for a fixed $R>1$.

For the actual standard completion the
Hadamard product in \cite[p.~8, after (3.4)]{HT}
gives
\[
 \Re\frac{\Lambda'}{\Lambda}(s,\Pi)
      =\sum_v m_v\frac{\sigma-1/2}
                       {(\sigma-1/2)^2+(t-v)^2}
                         \qquad(s=\sigma+it,\ \sigma>1/2).
\]
Indeed subtract the logarithmic derivative
at any regular point of the central line,
where its real part is zero by reflection.
The series of differences converges normally
off the poles, and the subtracted fractions
are purely imaginary. An imaginary translation
for the central character simply translates
the ordinates. At $2+it$ the left side is
$\tfrac12 n[F:\Q] L(t)+O(1)$ by
\cite[(5.11.2)]{DLMF} and absolute convergence
of the Euler logarithmic derivative there.
Positivity gives the bound on the actual
multiplicities in \eqref{eq:latqunit}. For
the auxiliary ones apply \eqref{eq:latunitmass}
to each of the finitely many types with its
fixed translation. Summing over unit intervals
shows the actual Poisson sum at $2+iT$ from
$|v-T|>R$ is
\[
 \ll\sum_{j\ge \lfloor R\rfloor}
         \frac{L(T)+\log(2+j)}{1+j^2}
 \ll\frac{L(T)+\log(2+R)}R .
\]
Taking a large fixed $R$ gives \eqref{eq:latqmany}.

For any fixed $R_1\ge1$ and $|t-t_0|\le R_1$
we have
\begin{equation}\label{eq:latqblock}
 F(t)=\sum_{|v-t_0|\le R_1+1}
        r_v K((t-v)/\delta)+O_{R_1}(\delta L(t_0)).
\end{equation}
Subtract $H_0(2+it_0)$ and use the series of
differences for the actual zeros and the
integrated \eqref{eq:latlogsecond} for the
auxiliary poles. Outside the displayed range
each difference of reciprocal linear factors
is $O_{R_1}((1+|v-t_0|^2)^{-1})$, giving
$O_{R_1}(L(t_0))$ in total by
\eqref{eq:latqunit}. Inside, the subtracted
terms have the same total bound. Also
$|H_0(2+it_0)|+|A(1/2+\delta+it)|\ll_{R_1} L(t_0)$
by absolute convergence, the gamma estimates
with strictly positive real arguments, and
the integral estimate \eqref{eq:der} with
bounded density. Multiplication by $\delta$
proves the formula.

\proofstep{Local integrals of the transform}
Set $l=\delta^{-1}$, $f(u)=F(\delta u)$.
Uniformly in real $r$,
\begin{equation}\label{eq:latqint}
       \int_{r-l}^{r}|f(u)|^2\,du\ll L(\delta r)^2.
\end{equation}
Indeed use \eqref{eq:latqblock}, the triangle
inequality in $L^2$, and $\int_\R |K|^2=\pi$.
The constant error majorant has squared integral
$O(\delta L(\delta r)^2)$. On the same interval
we have, for $0<\epsilon_0<1$,
\begin{equation}\label{eq:latqsmall}
 \int_{\substack{r-l\le u\le r\\ |f(u)|\le\epsilon_0}}
       |f(u)|^2\,du
       \ll \epsilon_0 L(\delta r)+\delta L(\delta r)^2.
\end{equation}
In fact if the finite kernel sum is $V$, then
$\min(|f|,\epsilon_0)\le\min(|V|,\epsilon_0)
+|f-V|$. Use the bound for the measure of
$\{|V|>b\}$ in the proof of
Lemma~\ref{lem:latsector}, with total absolute
coefficient sum $O(L(\delta r))$, and integrate
$2b$ times this bound up to $\epsilon_0$.

In the other direction, let $T$ be large
with $\log T\le\delta^{-1/3}$. There exists
an interval of length $l$ inside
$[(T-R-3)l,(T+R+3)l]$ on which
\begin{equation}\label{eq:latqbig}
                          \int |f|^2\gg\log T .
\end{equation}
To see this put $m=\log T$. Choose endpoints
$u_-,u_+$ in the two intervals
$[T-R-2,T-R-1]$, $[T+R+1,T+R+2]$ at distance
at least $c_0/m$ from every pole ordinate of $H_0$, including
all the reflected ones.
This is possible by \eqref{eq:latqunit} and
the local pole count of
Proposition~\ref{prop:latlogaux}, taking a
small fixed $c_0$. For the actual ordinates
use $m_v\ge1$ at a zero. Use only the terms
with $u_-\le v\le u_+$ in the finite sum
\[
                  V(y)=\sum_v r_v K(y-v/\delta).
\]
On $[u_-l,u_+l]$ its difference from $f(y)$
is $O(\delta m^2)$ by \eqref{eq:latqblock}
with $t_0=T$, $R_1=R+2$. Indeed the discarded
terms there have total absolute residue
$O(m)$ and kernel size $O(\delta m)$.
Outside the interval $|V|=O(\delta m^2)$
by the same separation. The hypotheses of
Lemma~\ref{lem:latsector} hold by
\eqref{eq:latqunit}--\eqref{eq:latqmany}
with $n_j$ the actual multiplicities.
Since $\delta m^2\le\delta^{1/3}$, the set
in \eqref{eq:latsector} is confined to the
interval, where $|f|\ge |V|/2$ on that set
for small $\delta$. Cover the interval by a
bounded number of intervals of length $l$
to get \eqref{eq:latqbig}.

\proofstep{Selecting the frequencies}
Choose a large constant $B_0>1$, to be fixed
below independently of $\delta$, and set
$M_j=M_* B_0^j$ for $j\ge1$ with $M_*$ a
sufficiently large fixed constant. Up to
$j=J$, the largest index with
$M_j\le c_1\delta^{-1/3}$, let $s_j\ge l$
be the first value for which
\begin{equation}\label{eq:latqfirst}
                    \int_{s_j-l}^{s_j}|f|^2=M_j .
\end{equation}
Indeed at $l$ this integral is bounded by
\eqref{eq:latqint}, and by \eqref{eq:latqbig}
at $T=\exp(\delta^{-1/3})$ it reaches at least
$c_1\delta^{-1/3}$ for some fixed $c_1>0$.
Continuity gives the first crossing, with
$\delta s_J\le\exp(\delta^{-1/3})+R+3$. Thus
$L(\delta s_j)\ll M_j$. For bounded $\delta s_j$
this is immediate. Otherwise apply
\eqref{eq:latqbig} at $T=\delta s_j/2$,
where its interval is earlier than the
first crossing, and the bound on $\log T$
holds by the preceding upper bound for
$s_J$. In particular
$\delta L(\delta s_j)^2=o(M_j)$ uniformly
over these choices.

Two consequences will be used. First choose
a small fixed $\epsilon_0>0$ in
\eqref{eq:latqsmall}. On
\[
       A_j=\{t\in[-l,0]: |f(s_j+t)|>\epsilon_0\}
\]
we have $\int_{A_j}|f(s_j+t)|^2\,dt\ge M_j/2$.
Second,
\begin{equation}\label{eq:latqleft}
       \int_{-\infty}^0
         \frac{|f(s_j+t)|^2}{1+t^2/l^2}\,dt\ll M_j .
\end{equation}
Split into intervals $-(k+1)l\le t\le-kl$
for $k\ge0$. If the right endpoint after
translation lies between $l$ and $s_j$ use
the first crossing. If it lies between zero
and $l$ use \eqref{eq:latqint}. If it is
negative use that same estimate with bound
$O(\log^2(2+k))$. The weights
$O(1/(1+k^2))$ make all three bounds summable.

\proofstep{Functions with frequencies on one side}
Use the image $\lambda'$ of $\lambda$ under
$x\mapsto y=\delta x$, so that
$f(t)=\int e^{-ity}\,d\lambda'(y)$. For each
$j$ there is a function
\[
      D_j(y)=e^{-is_j y}d_j(y),\qquad
      d_j(y)=\int_{-l}^0 q_j(t)e^{-ity}\,dt,
                    \qquad q_j\in C_c^\infty((-l,0))
\]
such that, for a fixed $c_2>0$,
\begin{equation}\label{eq:latqtest}
 \|q_j\|_1\le1,\qquad
 \|q_j\|_2\ll M_j^{-1/2},\qquad
                \Re\int D_j\,d\lambda'\ge c_2.
\end{equation}
Start with
$\epsilon_0\overline{f(s_j+t)}\mathbf1_{A_j}(t)/(2M_j)$.
Its $L^1$ norm is at most $1/2$ by the
definition of $A_j$ and \eqref{eq:latqfirst},
its $L^2$ norm is at most
$\epsilon_0/(2\sqrt{M_j})$, and pairing it
with $f(s_j+t)$ gives at least $\epsilon_0/4$.
Approximate sufficiently closely in $L^2$,
hence also $L^1$ on this finite interval.
For example $f$ is continuous by finiteness
of the measure, so continuous cutoffs of the
strict level set and of the endpoints give
the approximation before smoothing by
convolution. This proves \eqref{eq:latqtest}
by Cauchy--Schwarz and Fubini. In particular
$\|d_j\|_\infty\le1$ and
$\|d_j'\|_\infty\le l$.

We need a bounded function $b_j$ with
\begin{equation}\label{eq:latqscreen}
 \begin{gathered}
       |b_j|\le e^{-|d_j|},\qquad
        \|b_j'\|_\infty\ll l,\\
       \|1-b_j\|_2+l^{-1}\|b_j'\|_2\ll M_j^{-1/2}
 \end{gathered}
\end{equation}
such that $1-b_j$ has only nonpositive
frequencies in the convention $e^{-ity}$.
Choose a smooth compactly supported multiplier
equal to one on $[-1,0]$. Its inverse kernel
$\phi$ satisfies $\int\phi(y)e^{ity}\,dy=1$
there, with rapid decay by integration by
parts. Then $l\phi(l\,\cdot)*d_j=d_j$ by
substitution. For a sufficiently large fixed
$C_0$, put
\[
   w_j(y)=\frac{C_0 l}{\pi}
            \int_\R\frac{|d_j(z)|}{1-il(y-z)}\,dz ,
                  \qquad b_j(y)=\exp(-w_j(y)).
\]
The real part of the kernel dominates
$l|\phi(l(y-z))|$, so $\Re w_j\ge|d_j|$.
The absolute integral of its derivative is
$O(l)$, giving the supremum derivative bound
in \eqref{eq:latqscreen}. To see the frequency
and $L^2$ assertions, the kernel equals
\[
      \frac{C_0}{\pi}\int_{-\infty}^0
                         e^{t/l}e^{-ity}\,dt .
\]
Consequently $w_j$ is the transform with
negative sign of an integrable density on
$t\le0$ obtained by multiplying
$\int |d_j(z)|e^{itz}\,dz$ by the displayed
weight. The integrals are justified by rapid
decay of $d_j$. The Fourier inequality proved
after \eqref{eq:phaseextract} in both directions
and boundedness of $(1+|t|/l)e^{t/l}$ for
$t\le0$ show
\[
       \|w_j\|_2+l^{-1}\|w_j'\|_2
                    \ll\|d_j\|_2\ll\|q_j\|_2 .
\]
Since $|1-e^{-w_j}|\le|w_j|$ and
$|b_j'|\le|w_j'|$, this gives
\eqref{eq:latqscreen}. The exponential series
represents $1-b_j$ as a transform of an
integrable density on $t\le0$. Indeed each
power corresponds to convolution, with sum
of $L^1$ norms bounded by an exponential of
the original $L^1$ norm.

\proofstep{Summing the tests}
Let $P_0=0$ and $P_j=D_j+b_jP_{j-1}$.
Then $\|P_j\|_\infty\le2$ since
$s+2e^{-s}\le2$ for $0\le s\le1$ by convexity.
At step $j$ the loss from replacing $P_{j-1}$
by $b_jP_{j-1}$ is the integral of a sum of
functions $e^{-is_i y}Q_{ij}(y)$ for $i<j$,
where
\[
        Q_{ij}=d_i(1-b_j)\prod_{i<k<j} b_k .
\]
The product rule, \eqref{eq:latqscreen} and
the supremum bounds on $d_i,d_i'$ give
\[
      \|Q_{ij}\|_2+l^{-1}\|Q_{ij}'\|_2
                         \ll (j-i)M_j^{-1/2}.
\]
Indeed for derivatives other than the one on
$1-b_j$ use the $L^2$ norm of this last
factor and the supremum norms of all others.
Every $Q_{ij}$ is rapidly decreasing with all
derivatives since $d_i$ is and each derivative
of positive order of the Cauchy kernel is
integrable. Its representation
$Q_{ij}(y)=\int q_{ij}(t)e^{-ity}\,dt$ has
$q_{ij}$ supported on $t\le0$, by convolution
of the preceding densities with $q_i$,
including the constant terms in the $b_k$.
The resulting density is
continuous by convolution with $q_i$. Fourier
inversion recovers it from $Q_{ij}$, for
example by inserting a Gaussian and taking
the approximate identity limit. Hence
\[
 \int_\R |q_{ij}(t)|^2(1+t^2/l^2)\,dt
    \ll \|Q_{ij}\|_2^2+l^{-2}\|Q_{ij}'\|_2^2
    \ll (j-i)^2/M_j
\]
by the same Fourier inequality, with integration
by parts for the derivative. Thus
\eqref{eq:latqleft} and Cauchy--Schwarz give
\[
 \left|\int e^{-is_i y}Q_{ij}(y)\,d\lambda'(y)\right|
     =\left|\int_{-\infty}^0 q_{ij}(t)f(s_i+t)\,dt\right|
     \ll(j-i)\sqrt{M_i/M_j}.
\]
The implicit constants are independent of
$B_0$. Take $B_0$ so large that the total
loss at each step, bounded by a fixed constant
times $\sum_{a\ge1}a B_0^{-a/2}$, is at most
$c_2/2$. From \eqref{eq:latqtest} it follows
that
\[
      2\|\lambda\|\ge
        \Re\int P_J\,d\lambda'\ge c_2 J/2
                           \gg\log(1/\delta).
\]
This proves the bound. The removals in the
proof of Corollary~\ref{cor:latoppprime} contribute
$O(1)$ in total, giving the second assertion.
\end{proof}

\subsection{Eliminating residue degree two by quadratic transfer}
\label{sec:latasai}

\sectionopening{In this subsection, we bound the
contribution of residue degree two to the rank-two prime sums of
Subsections~\ref{sec:latcrowding} and~\ref{sec:latquantcrowd}: over inert
places by the Asai transfer (Lemma~\ref{lem:latasai}), and over $F$ under the
normalizer condition \eqref{eq:latasainorm} (Proposition~\ref{prop:latasai}),
which holds in particular whenever $F/\Q$ is Galois, without solvability of
this extension. Unitarity of the summands after transfer matters.}

\begin{lemma}\label{lem:latasai}
Let $E/K_0$ be quadratic, $\Pi_E\in\cA_2(E)$,
and let $w$ range over good places inert
above unramified places $v$ of $K_0$.
Write $a_w(\Pi_E)$ for the local trace. Then
\[
   \delta\sum_{v\ {\rm inert}}
       |a_w(\Pi_E)|^2(\log q_v)q_v^{-1-2\delta}
                      \ll_{\Pi_E,E}1\qquad(0<\delta\le1).
\]
\end{lemma}
\begin{proof}
\proofstep{Local factors}
Use the isobaric Asai transfer from $E$
to $K_0$, of degree four, as recalled in
\cite[\S2, pp.~1361--1362, in particular (2.0.1)
and the formulas following it]{KriAs}.
It applies to cuspidal representations of
$\GL_2$ over a quadratic extension. At an
unramified inert place with parameters
$\alpha,\beta$ upstairs, the reciprocal Euler
polynomial with variable $X=q_v^{-s}$ is
\[
       (1-\alpha X)(1-\beta X)(1-\alpha\beta X^2).
\]
Indeed a common uniformizer gives the same
values of the two inducing characters on
restriction, and $q_w=q_v^2$ for the third
factor. At split places the four roots in the
denominator are the pairwise products for the
two places upstairs. Only the formulas outside
a fixed finite set are used.

\proofstep{Unitarity of the summands}
There is a good split pair for which both
upstairs parameter multisets are unitary,
outside any prescribed finite set. In fact
use the degree-one assertion of
Lemma~\ref{lem:fourth} over $E$ in a unit
interval. The total weight tends to one and
the sum with weight multiplied by
$|a_w(\Pi_E)|^2$ also tends to one. The
upper limit of the weight where the modulus
exceeds two is therefore at most $1/4$.
Except at the excluded places all such
degree-one places are in split pairs of equal
weight, since inert places have even absolute
residue degree. The bad set and its conjugate
have combined upper weight at most $1/2$.
On a remaining pair a trace of modulus at most
two forces unitary roots by reciprocal
conjugation. Consequently all four Asai
parameters have modulus one. Taking the pair
away from all exceptional places for the
isobaric decomposition shows that every
cuspidal summand has central character of
modulus one there. Its global real norm
exponent is zero, as in the proof of
Lemma~\ref{lem:eight}.

\proofstep{The bound}
Apply the positive self-pair calculation of
Lemma~\ref{lem:eight} to each of these unitary
cuspidal summands. The negative logarithmic
derivative at $1+2\delta$ after fixed deletions
is $O(1/\delta)$ by the simple pole, with
nonnegative Dirichlet coefficients. Retain
the first powers and apply Cauchy--Schwarz
over the at most four summands. This bounds
the sum of the squared Asai traces, which
at inert places equal $|a_w(\Pi_E)|^2$.
Restoring finitely many omitted good terms
does not affect the bound.
\end{proof}

Let $L/\Q$ be the normal closure of $F$, let
$G=\operatorname{Gal}(L/\Q)$ and
$H=\operatorname{Gal}(L/F)$. Let $R$ be
the terminal term of the derived series
$H^{(0)}=H$, $H^{(k+1)}=[H^{(k)},H^{(k)}]$, so
$R=H^{(k)}$ for all large $k$. It is characteristic
in $H$, is perfect and $H/R$ is solvable.

\begin{proposition}\label{prop:latasai}
Suppose that
\begin{equation}\label{eq:latasainorm}
   g\in G,\quad g\notin H,\quad g^2\in H
           \quad\Longrightarrow\quad gRg^{-1}=R .
\end{equation}
For every $\Pi\in\cA_2(F)$ and good $w$
of degree two,
\begin{equation}\label{eq:latasaiavg}
    \delta\sum_{f_w=2}|a_w|^2(\log q_w)
                              q_w^{-1/2-\delta}\ll_{\Pi,F}1
                 \qquad(0<\delta\le1).
\end{equation}
In particular the lower bounds of
Corollary~\ref{cor:latoppprime} and
Theorem~\ref{thm:latquantopposite} hold on
the degree-one places alone.
\end{proposition}
\begin{proof}
\proofstep{Frobenius elements}
We may omit a fixed finite set, including the
places ramified in the closure. Given $w\mid p$
of degree two choose a place of $L$ above it
with arithmetic Frobenius $g$. The least
positive $j$ with $g^j\in H$ equals $f_w$.
Indeed the decomposition group at the place
of $L$ is generated by $g$, since the
extension is unramified. Its intersection
with $H$ is the subgroup for the residue
field extension over $w$, and hence has index
$f_w$. Thus \eqref{eq:latasainorm} applies.

\proofstep{Base change to $L_0$}
Put $L_0=L^R$. Since $L_0/F$ is solvable
Galois, weak base change along a tower of
prime cyclic subextensions gives a list of
unitary cuspidal representations over $L_0$
in degree two, with local parameters upstairs
obtained by powering by the relative residue
degree, outside finitely many places. This
uses \cite[Ch.~III, (1.1), Definitions 1.1,
4.1 and Theorem 4.2(c), pp.~199, 202]{AC}
as in the proof of Theorem~\ref{thm:kudescent}.
If the result is a pair of characters, the
original good parameters have modulus one
away from finitely many places. In this case
\eqref{eq:latasaiavg} follows at once from
$q_w=p^2$ and Lemma~\ref{lem:latphases}.

\proofstep{The quadratic extension $E/K_0$}
Otherwise we have a unitary cuspidal $\Pi_0$
over $L_0$. It is invariant under $H/R$,
since the powered parameters coincide at
conjugate places and strong multiplicity one
applies to the two unitary cuspidal
representations \cite[Ch.~III, (2.4), p.~200]{AC}.
By the normalizer condition, $g$ acts on
$L_0$ by an automorphism $\sigma$, and
$\sigma^2\in H/R$ while $\sigma\notin H/R$.
The latter follows since $R\subset H$ and
$F\subset L_0$. Thus $\sigma$ has even order.
Put
\[
       E=L_0^{\langle\sigma^2\rangle},\qquad
       K_0=L_0^{\langle\sigma\rangle}.
\]
We have $E\supset F$, and $E/K_0$ is quadratic.
For the chosen place $W$ on $L_0$, $\sigma$
is its arithmetic Frobenius over $K_0$ and
the residue field downstairs is $\mathbf F_p$.
Indeed the action on that of $W$ is the
$p$th power, so the residue field of $K_0$
is fixed by it. Also the full cyclic group
fixes $W$ and the inertia is trivial.
Consequently $W|_E$ is inert over $W|_{K_0}$
and has absolute residue degree two.

\proofstep{Descent to $E$}
Descend $\Pi_0$ cyclically to a cuspidal
$\Pi_E$ over $E$, using its invariance under
$\langle\sigma^2\rangle$. For a trivial group
take $\Pi_E=\Pi_0$. Otherwise use
\cite[Corollary 1 and Remark 1, p.~501]{Raj02},
where the cyclic case in rank two is attributed
to Lapid and Rogawski. This includes composite
cyclic degree.
The extension to which this descent is applied
is $L_0/E$ and the given representation on
the top field is unitary cuspidal. The
downstairs central character has zero real
norm exponent by the same property upstairs
and the unramified power comparison, so
$\Pi_E$ is unitary. There are only finitely
many $g$ to consider, so all failures of those
comparisons can be excluded at once.

\proofstep{Comparison of traces}
The residue degrees of $W$ over $w$ and over
$W|_E$ are equal since both lower places have
norm $p^2$. The two lower parameter multisets
therefore agree after raising both to
this same relative residue degree. Taking
positive roots of the moduli gives equality
of the two multisets of moduli. For a unitary spherical pair of
degree two either both moduli are one, or
the two phases coincide. In the second case
the modulus of the trace is determined by
the moduli. Hence
\[
                |a_w|\le 2+|a_{W|_E}(\Pi_E)|.
\]
For fixed $g$ each place $W|_{K_0}$ determines
its inert prolongation to $E$, hence also $w$.
By $q_w=p^2$ the weight in \eqref{eq:latasaiavg}
is twice the weight in Lemma~\ref{lem:latasai}
at that place. Sum the estimate of this lemma
over the finitely many choices of $g$, using
Lemma~\ref{lem:latphases} for the bounded terms
and the fact that at most $[F:\Q]$ places
lie over any $p$. This proves
\eqref{eq:latasaiavg}. By Cauchy--Schwarz the
corresponding sum with $|a_w|+2$ in place of
$|a_w|^2$ is bounded too, proving the prime
assertions.
\end{proof}

The criterion holds when $F/\Q$ is Galois,
since $H=1$, and more generally when $H$ is
solvable, even if $G$ is not. In particular it
holds through degree five. Indeed the faithful
permutation action on the embeddings of $F$
puts the point stabilizer in the symmetric
group on at most four points. The latter
is solvable by its series through the alternating
group and the Klein four group. This argument
has a genuine limitation in degree six. For
the natural action of $\mathfrak S_6$ with
point stabilizer $\mathfrak S_5$ the terminal
derived subgroup is $\mathfrak A_5$, which
fixes exactly the distinguished point. To see
perfectness, commutators of double transpositions
sharing one transposition and with the other
two transpositions sharing a single point
give three-cycles. Conjugation gives all
three-cycles, which generate the alternating
group by pairing transpositions. The normalizer
of $\mathfrak A_5$ must preserve its fixed
point, so a transposition moving this point
violates \eqref{eq:latasainorm}.

Even allowing auxiliary fields outside $L$
does not remove this obstruction for the
following method. Track a single prolongation
of the place along any tower of cyclic base
changes and descents from $F$, ending at a
field $E$ quadratic over some $K_0$. Ask that
the prolongation on $K_0$ have absolute degree
one and be inert in $E$. Take a common finite
Galois overfield $L'/\Q$ and fix the
corresponding Frobenius $g'$ there, excluding
ramification throughout. If $A\triangleleft B$
are finite groups with solvable quotient, their
terminal derived subgroups coincide. Indeed
$B^\infty\subset A$ by solvability and hence
$B^\infty\subset A^\infty$ by perfectness.
The reverse inclusion follows by taking
successive commutators. Consequently the
subgroups fixing each field in our tower in
$L'$ have a common terminal derived subgroup
$R'$, also that for $K_0$. The Frobenius $g'$
fixes $K_0$ pointwise, so normalizes $R'$.
Restriction onto $G$ sends $R'$ onto $R$ since
surjections commute with passage to the
derived subgroup. Thus $g$ must normalize $R$.
This necessary condition for the indicated
method gives no obstruction to the estimate
itself.

\paragraph{The single trace at ideal primes.}
When $b_w=0$ and the positive part is taken
\emph{before} summing over equal norms, an
easier argument works for every field in rank
two. It gives divergence already at exponent
one on degree-one places. Indeed set
$X_w=\Re(\xi a_w)$ for $\Re\xi>0$, and use
the Abel means $\mathbb E_x$ in the proof of
Lemma~\ref{lem:rankone}. Then
\[
 \lim_{x\downarrow0}\mathbb E_x X=0,\qquad
 \lim_{x\downarrow0}\mathbb E_x X^2
  =\tfrac12\big(|\xi|^2+
             \mathbf1_{\Pi\simeq\Pi^\vee}\Re(\xi^2)\big)>0 .
\]
For the first identity use standard nonvanishing
as after Theorem~\ref{thm:correlation}. For
the second use Lemma~\ref{lem:fourth} and
apply the same proof to the prime series for
$a_w^2$, from $\Pi\times\Pi$. It has a pole
of residue one at exponent one in the negative
logarithmic derivative precisely in the
self-dual case, and is otherwise regular there
by the same pole and nonvanishing results.
The omitted prime powers and higher degrees
are absolutely summable there by the bound
$7/64$. The fourth moments are bounded by
\eqref{eq:abel4}. H\"older in the form
\[
       \mathbb E_x X^2\le
       (\mathbb E_x |X|)^{2/3}(\mathbb E_x X^4)^{1/3}
\]
therefore implies $\liminf\mathbb E_x(-X)_+>0$.
The sum of $(-X_w)_+(\log q_w)/q_w$ must
diverge, since convergence would make this
Abel mean tend to zero. This observation does
not control the positive part \emph{after}
summing over places or adding the auxiliary
trace, as required in the preceding arguments.

\paperpart{Amplification at a prescribed place}\label{part:amplify}
\section{Amplification at a prescribed place}\label{sec:amplify}

\sectionopening{In this section, we reduce temperedness at a prescribed place
$v$ to symmetric-power comparisons: exact matchings \eqref{eq:match} in
Proposition~\ref{prop:power}, trace bounds on complete intervals of degrees in
Proposition~\ref{prop:scalar} (Subsection~\ref{c27:scalar}), and the moduli of
the full Weil--Deligne Frobenius in Lemma~\ref{c27:lem:weight}
(Subsection~\ref{c27:weight}). These comparisons are hypotheses, not verified here.
Section~\ref{sec:moments} uses the identity in the proof of
Proposition~\ref{prop:scalar}.}

Let $\phi=\phi_{\bpi_v}$ be the normalized parameter before passage to
the Weil--Deligne operator. Write
\[
         \phi=\bigoplus_i U_i|\cdot|^{t_i},\qquad
         r(\phi)=\max_i |t_i|.
\]
Each $U_i$ has bounded Weil image and, at finite $v$, retains its algebraic
$\SL_2$ action. The radius $r(\phi)$ equals $r_v(\bpi)$.
For $w\in W_v$ with $0<|w|_v<1$, the eigenvalues of $\phi(w,1)$ on this
summand have modulus $|w|_v^{t_i}$. At infinity omit the second argument.
Such $w$ exist by taking geometric Frobenius at a finite place and an
element of $\C^\times$ of norm below one at infinity.

\begin{proposition}\label{prop:power}
For $b\ge1$, $r(\Sym^b\phi)=b\,r(\phi)$, and
$r(\phi'\oplus\phi'')=\max(r(\phi'),r(\phi''))$. Suppose that at the given $v$
there are finitely many unitary cuspidal representations $\sigma_j$ of
$\GL_{n_j}(\A_F)$, over the same field $F$, with
\begin{equation}\label{eq:match}
             \bigoplus_j\phi_{\sigma_{j,v}}\simeq\Sym^b\phi .
\end{equation}
Then $r_v(\bpi)<1/(2b)$. More generally, suppose at each of $J$ steps
one has \eqref{eq:match} in degree $b_i$, starting with $\bpi$ and
continuing on a constituent attaining the largest radius at the preceding
step. Then
\begin{equation}\label{eq:chain}
             r_v(\bpi)<\frac{1}{2\prod_{i=1}^J b_i}.
\end{equation}
\end{proposition}
\begin{proof}
The summands of the symmetric power indexed by $k_i\ge0$, $\sum_i k_i=b$,
are
\[
       \left(\bigotimes_i\Sym^{k_i}U_i\right)|\cdot|^{\sum_i k_i t_i}.
\]
This is the usual multidegree decomposition of the symmetric algebra.
Each tensor in parentheses has bounded Weil image by invariant Hermitian
forms. Decomposing it using the compact closure and $\mathrm{SU}(2)$
as in Lemma~\ref{lem:factor} does not change the real twist. All these
exponents are between $b\min_i t_i$ and $b\max_i t_i$. Each endpoint occurs
by putting all $b$ units on a single index, since a pure power of a nonzero
vector is nonzero. This proves the first assertion, and the direct sum
assertion follows from the union of the lists of exponents.
Thus a constituent realizes exactly $b\,r_v(\bpi)$. After $J$ steps
the selected constituent has radius $r_v(\bpi)\prod_i b_i$.
It satisfies \eqref{eq:strict} regardless of its rank, proving both bounds.
\end{proof}

In particular $J$ successive squares give $r_v(\bpi)<2^{-J-1}$. If
one can realize arbitrarily large degree products then $\bpi_v$ is
tempered. The chains need not be nested. It also suffices to have
unbounded degrees directly on the original source. A rule giving
degree equal to the current source rank at every rank $\ge2$ is enough,
since a positive radius prevents selection of a degree-one representation.
A square available only on degree-two sources need not apply at the
next step. It is essential that the selected constituents be eligible
for the generic unitary bound. Compatibility away from a finite set
depending on the degree may exclude $v$ at every step.
No case of \eqref{eq:match} with unbounded degree is established in this
paper for the tested $\bpi$. Proposition~\ref{prop:power} is a conditional
reduction to symmetric-power functoriality at $v$, a hypothesis of the same
strength as the conclusion.

\subsection{Trace bounds on complete intervals of degrees}\label{c27:scalar}

\sectionopening{In this subsection, we show in Proposition~\ref{prop:scalar}
that bounds $|h_b(A)|\le\exp(o(L))$ for all $b\in(L-m,L]$, along unbounded
$L$, are equivalent to temperedness. Scalar trace comparisons in unbounded
degrees on one source therefore suffice; cancellation among maximal
eigenvalues is allowed, and no compatible constituents in consecutive degrees
are needed.}

\begin{proposition}\label{prop:scalar}
Fix $w$ as above, put $A=\phi(w,1)$, and write
$h_b(A)=\Tr(\Sym^b A)$. Suppose there are arbitrarily large integers $L$
such that, with $m=\dim\phi$ the degree,
\begin{equation}\label{eq:window}
       \max_{L-m< b\le L}|h_b(A)|\le \exp(o(L))
\end{equation}
along those integers. Then $\bpi_v$ is tempered. Conversely temperedness
implies \eqref{eq:window} for all sufficiently large $L$.
\end{proposition}
\begin{proof}
Let the eigenvalues of $A$ be $\lambda_1,\ldots,\lambda_m$. The monomial
basis in a triangularization gives the formal identity
$\sum_{b\ge0}h_b(A)X^b=\prod_i(1-\lambda_iX)^{-1}$.
For each $i$ put $Q_i(X)=\prod_{j\ne i}(1-\lambda_jX)$. Extracting
the coefficient of $X^L$ after multiplication by $Q_i$ gives
\[
          \lambda_i^L=\sum_{j=0}^{m-1}[X^j]Q_i(X)\,h_{L-j}(A)
          \qquad (L\ge m-1).
\]
Taking $L$th roots in the triangle inequality proves $|\lambda_i|\le1$.
Their product has modulus one by \eqref{eq:strict}, hence all have modulus
one. The description of $A$ now gives $t_i=0$ for all $i$. Conversely
unit moduli bound the trace by the dimension $\binom{b+m-1}{m-1}$.
\end{proof}

In particular, for each degree $b\in(L-m,L]$ suppose the trace
agrees with a sum of traces at $(w,1)$ for unitary cuspidal constituents
of total degree $\binom{b+m-1}{m-1}$, even with an additive error of size
$\exp(o(L))$. By \eqref{eq:strict} every eigenvalue on the comparison
side has modulus at most $|w|_v^{-1/2}$. Thus \eqref{eq:window} holds.
Condition \eqref{eq:window} is equivalent to temperedness, and this
trace-comparison hypothesis is a form of symmetric-power functoriality at $v$;
it is not verified here. At a good finite place with $w=\Fr_v$, and when the
constituents are also unramified at $v$, these are first Hecke traces
$q^{-(m-1)/2}T_1$, up to the conjugation convention after \eqref{eq:hecke}. At a bad place neither
measurement need determine the other. A ramified character trivial
on a chosen uniformizer and the trivial character have the same
value there but first Euler coefficients zero and one. An unramified
unitary twist can change the Frobenius value of a ramified character
while leaving its zero Euler coefficient unchanged. The trace test
can detect exponents invisible to the standard factor.

A sparse set of degrees without complete intervals $(L-m,L]$ could miss large
eigenvalues by cancellation. For example the eigenvalues
$R,-R,R^{-1},-R^{-1}$ with $R>1$ give zero in every odd degree.

\subsection{A criterion by the moduli of the full Frobenius}\label{c27:weight}

\sectionopening{In this subsection, we show in Lemma~\ref{c27:lem:weight}
that, at a finite place $v$, $\bpi_v$ is tempered if and only if all
eigenvalue moduli of the full Weil--Deligne Frobenius lie in
$q_v^{\frac12\Z}$, and that equality of its power traces with those of a
comparison multiset of such moduli suffices.}

In a block $(\sigma\otimes\Sym^c)|\cdot|^{t_i}$ the
eigenvalue moduli on that full space are
\begin{equation}\label{eq:weight}
           q_v^{-t_i-c/2+j},\qquad 0\le j\le c,
\end{equation}
each repeated $\dim\sigma$ times. This follows by inserting
$\operatorname{diag}(q_v^{-1/2},q_v^{1/2})$ in the $\SL_2$ argument.
For instance the unitary Steinberg parameter in degree two has $c=1$
and $t_i=0$ \cite[\S4.3.4]{W}. Its two moduli are $q_v^{1/2}$ and
$q_v^{-1/2}$ and its symmetric square still has radius zero.

\begin{lemma}\label{c27:lem:weight}
Let $v$ be finite and let $A$ be the full Weil--Deligne Frobenius at $v$,
with eigenvalue moduli \eqref{eq:weight}. Then
\[
   \bpi_v\ \text{tempered}\iff
   \text{all the moduli \eqref{eq:weight} lie in } q_v^{\frac12\Z}.
\]
The right side holds if $\Tr(A^j)=\sum_k\mu_k^j$ for all $j\ge1$, for
a finite multiset $\{\mu_k\}$ of nonzero complex numbers with
$|\mu_k|\in q_v^{\frac12\Z}$.
\end{lemma}
\begin{proof}
If all these moduli lie in $q_v^{\frac12\Z}$ then every
$t_i\in\frac12\Z$ by \eqref{eq:weight}. The strict bound
\eqref{eq:strict} forces $t_i=0$. Conversely temperedness implies this
half-integrality. For the last assertion, the logarithmic generating series
$\sum_{j\ge1}\Tr(A^j)X^j/j$ is $-\log\det(1-XA)$ by expansion at zero,
so all nonzero eigenvalues including multiplicities agree.
\end{proof}

This argument neither recovers monodromy from traces nor requires such
recovery. It needs a comparison on the full space, including inertia types
invisible in the standard local factor. Such a comparison is in practice
supplied only by a pure Galois representation, that is, by a hypothesis of
Ramanujan strength.

\section{Uniformity in the prime and in the depth}\label{sec:moments}

\sectionopening{In this section, we compare temperedness with moment bounds
over all prime powers. Proposition~\ref{prop:moments} bounds the growth
exponents $A_k$ of the moments of $h_j(\alpha_v)$ by
$2k\theta\le A_k\le1+2k\theta$, using the identity in the proof of
Proposition~\ref{prop:scalar} of Section~\ref{sec:amplify}, and
Lemma~\ref{c27:lem:signed} recovers $\rho=\max(|\alpha|,|\alpha|^{-1})$ in degree two from
signed sums \eqref{eq:isolate}.}

For a fixed $\bpi$ let $S$ now consist of its bad places and infinity.
For a finite place $v\notin S$ let $h_j(\alpha_v)$ be the complete
symmetric polynomial in the Satake roots, defined in the proof of
Proposition~\ref{prop:scalar}. A bound only at $j=1$ is quite different
from a bound on all prime powers.

\begin{proposition}\label{prop:moments}
Let $h_j$ denote the complete homogeneous symmetric polynomial of degree $j$,
so that $h_j(\alpha_v)=\Tr\Sym^j$ of the Satake matrix. For $k\ge1$ put
\[
 M_k(X)=1+\sum_{\substack{v\notin S,\ j\ge1\\ q_v^j\le X}}
                      |h_j(\alpha_v)|^{2k},
 \qquad A_k=\limsup_{X\to\infty}\frac{\log M_k(X)}{\log X}.
\]
Then, with $\theta=\sup_{v\notin S}r_v(\bpi)$,
\[
                  2k\theta\le A_k\le 1+2k\theta .
\]
In particular the spherical conjecture for this representation is
equivalent to $A_k=o(k)$ along an unbounded sequence.
\end{proposition}
\begin{proof}
Since $\bpi_v$ is unitary, $\bpi_v^\vee\simeq\bar\bpi_v$, so the Satake multiset
is invariant under $\alpha\mapsto1/\bar\alpha$. Hence $\max_i|\alpha_{v,i}|=q_v^{r_v(\bpi)}$.
For fixed $v$, use the polynomial identity of Proposition~\ref{prop:scalar}
with an eigenvalue of maximal modulus. For $L\ge m$ it gives
\[
      q_v^{Lr_v(\bpi)}\le C_v
             \max_{L-m<j\le L}|h_j(\alpha_v)|
       \le C_v M_k(q_v^L)^{1/(2k)} .
\]
Let $L\to\infty$ first, then take the supremum over $v$.
For the other inequality the number of pairs $(v,j)$ is at most
$[F:\Q]X\log_2 X$ for $X\ge2$, since each rational prime has at most
$[F:\Q]$ places above it. Each summand is bounded by
$\binom{j+m-1}{m-1}^{2k}X^{2k\theta}$, and $j\le\log_2 X$.
For fixed $k$ the powers of $\log X$ disappear in the limsup.
\end{proof}

In degree two a tenth moment $M_5(X)\ll_\eps X^{1+\eps}$ for every
$\eps>0$ would give $\theta\le1/10$. The constants may depend on the
representation. Restricting the sum to $j=1$ allows a single non-tempered place, whose
contribution $|h_1(\alpha_v)|^{2k}\le(m q_v^{1/2})^{2k}$ is a constant for each
$k$ and is absorbed into the implied constant. This is an obstruction to that inference from
the estimates alone.

For a signed version take degree two with trivial central character at
$v$, so the roots are $\alpha,\alpha^{-1}$ and
$X_v=\alpha+\alpha^{-1}$ is real by unitarity. Put
$\rho=\max(|\alpha|,|\alpha|^{-1})$ and $q=q_v$. Define
\[
        b_{2a}=h_{2a}-q^{-1}h_{2a-2},\qquad a\ge1 .
\]
\begin{lemma}\label{c27:lem:signed}
Let $\delta>0$ and let $Y_{v,a}\in\R$, $a\ge1$, satisfy
\begin{equation}\label{eq:isolate}
            Y_{v,a}=b_{2a}+O_v((2a+1)q^{-\delta a}) .
\end{equation}
Then
\begin{equation}\label{eq:growth}
        \lim_{a\to\infty}
        \frac{\log\max(1,Y_{v,a})}{a\log q}
                   =2\log_q\rho .
\end{equation}
\end{lemma}
\begin{proof}
Here
\[
 b_{2a}=\alpha^{2a}+\alpha^{-2a}+(1-q^{-1})\sum_{|i|<a}\alpha^{2i}.
\]
For $\rho=1$ its modulus is at most $2a+1$.
For $\rho>1$ the roots of $z^2-X_vz+1$ must be real, since a nonreal
conjugate pair has product its common squared modulus. Thus
$\rho^{2a}\le b_{2a}\le(2a+1)\rho^{2a}$. These bounds and \eqref{eq:isolate}
give \eqref{eq:growth}.
\end{proof}

Consequently $Y_{v,a}\ll_{v,\eps}q^{\eps a}$
as a one-sided upper bound along arbitrarily large $a$ for every
$\eps>0$ would suffice at $v$. One must prove it for each $v$.
The constants and subsequences may depend on $v$. An estimate for only
part of a signed sum does not control the other terms. Even a bound
$|X_v|\le 2+o(1)$ as $q_v\to\infty$ allows an exceptional place and
also permits strict excesses tending to zero. No geometric isolation
formula or signed estimate is assumed in Proposition~\ref{prop:moments}.

\paperpart{Special cases and assembly}\label{part:final}
\section{Special cases and further criteria}\label{sec:scope}

\sectionopening{In this section, we collect temperedness
results in special cases: conjugate self-dual representations over CM fields and the infinite
places (Subsection~\ref{c27:cm}), cyclic and solvable descent
(Subsection~\ref{c27:descent}), polarized representations over totally real
and CM fields (Subsection~\ref{c27:polarized}), degree two
(Subsection~\ref{c27:gltwo}), functorial products and fields neither totally
real nor CM (Subsection~\ref{c27:products}), and degree three and higher
(Subsection~\ref{c27:higher}). Subsection~\ref{c27:remaining} lists the
additional ingredients of the alternative criteria;
Section~\ref{sec:assembly} assembles the main theorem.}

\emph{Independent arguments.} Except for the explicit comparisons with
Theorem~B and the arguments from Proposition~\ref{prop:archfixed}
through Corollary~\ref{cor:solv144}, the proofs of the special cases
in this section do not use
Theorems~\textup{(X)} or \textup{(XQ)},
any result of Sections~\ref{sec:exchange}--\ref{sec:width}, of the
lattice construction, or the conditional part of
Theorem~\ref{thm:replace} (part~1 of Theorem~\ref{thm:latmonodromy}, quoted
below, uses only \eqref{eq:blocks} and unitarity, and its argument is repeated
there). There is one exception, marked:
Subsection~\ref{c27:remaining}, which surveys the alternative criteria and
proves nothing.

\emph{Known general bounds.} For $\bpi\in\cA_n$ over a number field $F$
and a place $v$, let $r_v(\bpi)$ be as defined before \eqref{eq:bound},
the largest $|t_i|$ in \eqref{eq:blocks}; refining tempered inducing data
into discrete blocks does not change it, so it is the largest $|\sigma_j|$
in $\bpi_v=\operatorname{Ind}(\tau_1|\det|^{\sigma_1}\otimes\cdots)$ with
$\tau_j$ tempered. Blomer and Brumley prove $r_v(\bpi)\le7/64$, $5/14$,
$9/22$ for $n=2,3,4$ respectively, at every place $v$ of every number
field \cite[Definition 1 and Theorem 1]{BB11}. For $n=2$ over $\Q$ the
bound $7/64$ is due to Kim and Sarnak (see \cite[\S1]{BB11}). For general
$n$ one has $r_v(\bpi)<1/2$ (Jacquet--Shalika; the strict form for these
generic unitary components is \cite[\S4.3, (9)]{BB}) and
$r_v(\bpi)\le1/2-1/(n^2+1)$ (Luo--Rudnick--Sarnak), as recalled in
\cite[\S1.1]{BB11}. Several of these were first stated only at
unramified places; \cite[\S1.1, footnote~1]{BB11} records their
extension to ramified places (Rudnick--Sarnak, M\"uller--Speh). For
holomorphic newforms of weight $k\ge2$ over $\Q$ the Ramanujan bound at
primes not dividing the level is Deligne's theorem \cite[\S8]{DeWeil},
and in weight one it is \cite[Corollaire 4.2]{DS}; for holomorphic
Hilbert modular forms of weights at least $2$, all congruent modulo $2$,
see \cite[Theorem 1]{Blasius}. These bounds are used in this paper only
as cited results, chiefly $\theta=7/64$.

In degree one the result is immediate. In every degree an individual
component consisting of a single discrete block is tempered by the
central character relation in \eqref{eq:strict}. More generally, a finite
component whose monodromy has no repeated Jordan part is tempered: by
unitarity its Langlands data are stable under $t_i\mapsto-t_i$, and a nonzero
exponent would repeat a Jordan part. This is part~1 of
Theorem~\ref{thm:latmonodromy}, whose argument we have just repeated.

\subsection{Conjugate self-dual representations over CM fields}\label{c27:cm}

\sectionopening{In this subsection, we fix the notion of a regular
C-algebraic representation and prove temperedness at every place for
conjugate self-dual ones over imaginary CM fields (Theorem~\ref{thm:CM}) and at
the infinite places over any number field (Proposition~\ref{prop:archall}).
Subsections~\ref{c27:polarized}--\ref{c27:higher} build on both.}

\emph{Convention.} In this section a cuspidal representation
$\bpi_0\in\cA_m$ is called regular C-algebraic when, at every infinite
place, the restriction of its Langlands parameter to $W_\C=\C^\times$ lies in
$\rho+X^*(\widehat T)$ and is fixed by no nontrivial element of the Weyl
group. For cuspidal $\bpi_0$ this is equivalent to the infinitesimal
character being regular and equal to $\lambda+\rho$ for the highest weight
$\lambda$ of an irreducible algebraic representation of the restriction of
scalars group: $\bpi_{0,\infty}$ is essentially tempered
\cite[Remark 2.13]{ST}, so all $a_i+b_i$ are equal at each place, and then
distinct pairs $(a_i,b_i)$ have distinct $a_i$ and distinct $b_i$. This is the notion of
\cite[Definition 2.1]{ST}, following Clozel. Write the restriction of the archimedean parameter to $\C^\times$ as
$z\mapsto(z^{a_i}\bar z^{b_i})_i$. The condition says that the entries of
each multiset $\{a_i\}$ and $\{b_i\}$ are distinct and congruent to $(m-1)/2$
modulo $\Z$. In particular the characters $z^{a_i}\bar z^{b_i}$ are
distinct. In the degree-two arguments below, each archimedean parameter
that is checked restricts to $\C^\times$ either as
$z^p\bar z^q\oplus z^q\bar z^p$ or as a sum of two characters
$(z\bar z)^{p_i}$. For these, the distinctness part of the condition is
equivalent to the two characters being distinct. The congruence condition
is checked separately.

\begin{theorem}\label{thm:CM}
Let $F$ be an imaginary CM field with complex conjugation $c$. Suppose
$\bpi_0\in\cA_m$ is regular C-algebraic and
$\bpi_0^\vee\simeq\bpi_0^c$. Then every
$\bpi=\bpi_0\otimes(\chi\circ\det)$, for $\chi$ any unitary idele class
character, is tempered at every place, including all ramified places.
\end{theorem}
\begin{proof}

Neither \cite[Definition 2.1]{ST} nor \cite[Lemma 2.12]{ST} requires a
unitary central character. By \cite[Lemma 2.12 and Remark 2.13]{ST}, cuspidality and these
infinity conditions give cohomology with an irreducible algebraic
coefficient system and essential temperedness at infinity. A common
real twist at each infinite place must vanish by the unitary central
character. For $m\ge2$ the CM field, conjugate self-duality and cohomology
are precisely the hypotheses of \cite[Theorem 1.2]{Caraiani} (the cases
$m$ odd and $\bpi_0$ slightly regular are credited there to Shin), which gives
temperedness at every finite place. Degree one was already settled.
Twisting by a unitary character preserves the absolute values of all
matrix coefficients, and preserves $K$-finiteness since it only tensors
the $K$-action by a character. This proves the claim.
\end{proof}

The archimedean half of this argument uses neither the CM field nor the
polarization.

\begin{proposition}\label{prop:archall}
Let $F$ be any number field, $m\ge1$, and $\bpi_0\in\cA_m$ with
$\bpi_0\otimes|\det|^\delta$ regular C-algebraic for some
$\delta\in\R$. Then $\bpi_0$ and all its unitary twists are
tempered at every infinite place.
\end{proposition}
\begin{proof}
The cuspidal representation $\bpi_0\otimes|\det|^\delta$ is regular
C-algebraic in the sense of \cite[Definition 2.1]{ST}, for any number field.
By \cite[Lemma 2.12 and Remark 2.13]{ST} its archimedean components are
essentially tempered, and hence so are those of $\bpi_0$. Shin and Templier
attribute this to a lemma of Clozel. Let $v$ be infinite
and write $\bpi_{0,v}=\tau\otimes|\det|^s$ with $\tau$ tempered and $s$ real.
The central character of $\tau$ is unitary, and that of $\bpi_{0,v}$ is unitary
by assumption. So $|\cdot|_v^{ms}$ is unitary, which forces $s=0$. Unitary twists
are handled as in the proof of Theorem~\ref{thm:CM}.
\end{proof}

So for regular algebraic forms only the finite places are at issue. In
particular, any of the descent results below that gives temperedness at the
finite places for such a form gives it at every place.

\subsection{Cyclic base change and solvable descent}\label{c27:descent}

\sectionopening{In this subsection, we identify the components of a cyclic
base change at split places (Lemma~\ref{lem:splitlift},
Proposition~\ref{prop:splitdescent}), show that temperedness descends at every
finite place (Proposition~\ref{prop:descent}), and deduce descent along
solvable extensions (Corollaries~\ref{cor:solvabledescent},
\ref{cor:selftwist}, \ref{cor:solvableartin} and
Proposition~\ref{prop:tower}). Theorem~\ref{thm:totallyreal} of
Subsection~\ref{c27:polarized} uses the case $\ell=2$.}

The same theorem of Caraiani gives the self-dual case over totally real fields.
The deduction from \cite[Theorem 1.2]{Caraiani} by quadratic base change
is standard. We write it out because we need the ramified places and
the hypotheses must be checked at each step. The introduction of
\cite{BLGGT} attributes temperedness of all regular algebraic,
polarizable cuspidal representations to Caraiani. We prove only the
special case in Theorem~\ref{thm:totallyreal} and use no further statement from \cite{BLGGT}.

\begin{lemma}\label{lem:splitlift}
Let $K$ be a nonarchimedean local field, $G=\GL_m(K)$, $\ell\ge2$, and let
$\sigma$ act on $G^\ell$ by $\sigma(g_1,\ldots,g_\ell)=(g_2,\ldots,g_\ell,g_1)$.
Let $\pi$ and $\Pi_1,\ldots,\Pi_\ell$ be irreducible admissible
representations of $G$, with $\Pi=\Pi_1\otimes\cdots\otimes\Pi_\ell$
isomorphic to $\Pi\circ\sigma$, and let $I\colon\Pi\to\Pi\circ\sigma$ be an
isomorphism, that is, $I\,\Pi(g)=\Pi(\sigma(g))\,I$. Suppose that for some constant $c$ the twisted character of
$\Pi$ relative to $I$ equals $c\,\Theta_\pi(g_1\cdots g_\ell)$ at
$(g_1,\ldots,g_\ell)$ whenever $g_1\cdots g_\ell$ is regular semisimple.
Then every $\Pi_i$ is isomorphic to $\pi$, and $c=1$ if $I$ is the cyclic
shift of the factors.
\end{lemma}
\begin{proof}
Irreducible representations of $G^\ell$ determine their factors, so
$\Pi\circ\sigma\simeq\Pi$ gives $\Pi_{i+1}\simeq\Pi_i$ for all $i$. Identify
all of them with one space $V$. By Schur's lemma any isomorphism $I$ is
a nonzero multiple $\lambda S$ of the shift
$S(x_1\otimes\cdots\otimes x_\ell)=x_2\otimes\cdots\otimes x_\ell\otimes x_1$,
which satisfies $S\,\Pi(g)=\Pi(\sigma(g))\,S$.
For $A_1,\ldots,A_\ell$ of finite rank on $V$, the coefficient of
$e_{i_1}\otimes\cdots\otimes e_{i_\ell}$ in
$(A_1\otimes\cdots\otimes A_\ell)S(e_{i_1}\otimes\cdots\otimes e_{i_\ell})$ is
$(A_1)_{i_1i_2}(A_2)_{i_2i_3}\cdots(A_\ell)_{i_\ell i_1}$, so
$\operatorname{tr}((A_1\otimes\cdots\otimes A_\ell)S)
=\operatorname{tr}(A_1\cdots A_\ell)$. Taking $A_i=\Pi_1(\phi_i)$ for locally
constant compactly supported $\phi_i$ gives
\[
   \operatorname{tr}\big(\Pi(\phi_1\otimes\cdots\otimes\phi_\ell)I\big)
      =\lambda\operatorname{tr}\Pi_1(\phi_1*\cdots*\phi_\ell)
      =\lambda\int_G(\phi_1*\cdots*\phi_\ell)(h)\,\Theta_{\Pi_1}(h)\,dh ,
\]
using that $\Theta_{\Pi_1}$ is a locally integrable function.
Substituting $h=g_1\cdots g_\ell$ shows that the twisted character is
$\lambda\Theta_{\Pi_1}(g_1\cdots g_\ell)$ almost everywhere. Hence
$\lambda\Theta_{\Pi_1}=c\,\Theta_\pi$ on the regular set, and so
$\lambda\operatorname{tr}\Pi_1(f)=c\operatorname{tr}\pi(f)$ for all test
functions $f$. Choose an open compact $K'\subset G$ small enough that
both representations have nonzero $K'$-fixed vectors. The algebra of
$K'$-bi-invariant functions acts irreducibly on the finite-dimensional
spaces of $K'$-fixed vectors, and these modules determine the
representations. Non-isomorphic irreducible modules have linearly
independent traces. This is the argument in the proof of
\cite[Ch.~I, Lemma 6.3, p.~52]{AC} with $\sigma$ trivial. If $\Pi_1$
and $\pi$ were not isomorphic, we would get $\lambda=0$, which is
impossible. Thus $\Pi_1\simeq\pi$, and then $\lambda=c$.
\end{proof}

In \cite[Ch.~III, Definition 1.2]{AC} a strong base change lift is
required to be a local lift at every place. Let $E/F$ be cyclic of prime
degree $\ell$ and $v$ a finite place split in $E$. The norm is then
$N(g_1,\ldots,g_\ell)=(g_1\cdots g_\ell,g_2\cdots g_\ell g_1,\ldots)$,
which is conjugate to the diagonal element with entries $g_1\cdots g_\ell$
\cite[Ch.~I, \S1, p.~4]{AC} (with the opposite convention for $\sigma$ the norm is
$g_\ell\cdots g_1$, and Lemma~\ref{lem:splitlift} holds with the same proof after
reversing the order of the factors), and the local lift is characterized by the character identity for this
norm; whether it is defined directly or by that identity, the conclusion
below is the same. In a global argument the authors leave
the non-inert places to the reader \cite[Ch.~I, proof of Theorem 6.2(a),
p.~56]{AC}. By Lemma~\ref{lem:splitlift}, at a split place the lift of
$\pi_v$ is $\pi_v\otimes\cdots\otimes\pi_v$, that is, $\Pi_w\simeq\pi_v$ for
every place $w\mid v$.

\begin{proposition}\label{prop:splitdescent}
Let $E/F$ be cyclic of prime degree $\ell$ and $\bpi\in\cA_m$. Let $\bpi_E$ be the
base change of $\bpi$ given by \cite[Ch.~III, Theorem 4.2(a)--(c)]{AC}, an
irreducible representation induced from cuspidal. Then
$\bpi_{E,w}\simeq\bpi_v$ for every finite place $v$ split in $E$ and every
$w\mid v$. In particular $\bpi_v$ is tempered if and only if $\bpi_{E,w}$ is.
\end{proposition}
\begin{proof}
The lift is strong by \cite[Ch.~III, Theorem 5.1, p.~212]{AC}, which is
stated for every representation induced from cuspidal, and whose proof treats
both cases (a) and (b) of \cite[Ch.~III, Theorem 4.2]{AC}. Its local
components are irreducible because $\bpi_E$ is irreducible
\cite[Ch.~III, Definition 4.1]{AC}. At a split place the component
$\bpi_{E,w}$, $w\mid v$, is the $w$-factor of the local lift of $\bpi_v$ to
$G(E\otimes F_v)=G(F_v)^\ell$, and Lemma~\ref{lem:splitlift} identifies it with
$\bpi_v$.
\end{proof}

The proposition reduces temperedness at the places of $F$ split in $E$
to the cuspidal constituents of the base change. It is used for all
prime degree $\ell$ in what follows, and with $\ell=2$ in Theorem~\ref{thm:totallyreal}. At the other finite places one still has an equivalence
for temperedness, though not an isomorphism.

\begin{proposition}\label{prop:descent}
In the situation of Proposition~\ref{prop:splitdescent}, let $v$ be any
finite place and $w\mid v$. Then $\bpi_v$ is tempered if and only if
$\bpi_{E,w}$ is tempered.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:splitdescent} we may assume $E_w/F_v$ is a field,
cyclic of degree $\ell$. By strong lifting $\bpi_{E,w}$ is the local base change
of $\bpi_v$. If $\bpi_v$ is tempered, so is its lift
\cite[Ch.~I, Theorem 6.2(a), p.~51]{AC}. Conversely suppose $\bpi_v$ is not tempered. Local components of cuspidal
representations of $\GL_m$ are generic (a theorem of Shalika), so $\bpi_v$ is
generic. By \cite[(2.4.4), p.~29, citing Zelevinsky, Thm.~9.7]{W},
$\bpi_v\simeq Q(\Delta_1)\times\cdots\times Q(\Delta_r)$ with no two segments
linked, and since this product is irreducible its factors may be permuted.
Write $Q(\Delta_j)=\delta_j\otimes|\det|^{e_j}$ with $\delta_j$
square-integrable and $e_j$ real, and group the $j$ with equal $e_j$. A product
of square-integrable representations is irreducible and tempered
\cite[(2.3.7)--(2.3.8)]{W}, so $\bpi_v\simeq\operatorname{ind}(\pi_M)$, irreducible, with
$\pi_M=\bigotimes_{i=1}^k\tau_i\otimes|\det|^{t_i}$ on a standard Levi $M$,
$\tau_i$ tempered and $t_1>\cdots>t_k$. In particular
$\bpi_v=J(\operatorname{ind}\pi_M)$ with Langlands data $(M,\pi_M)$. If $k=1$
the central character of $\bpi_v$ would have modulus $|\cdot|^{mt_1}$, so
$t_1=0$ and $\bpi_v$ would be tempered; hence $M\ne G$.

By strong lifting \cite[Ch.~III, Definition 1.2, p.~199]{AC}, $\bpi_{E,w}$ is
the local base change lift of $\bpi_v$ in the sense of \cite[Ch.~I, \S6]{AC}.
For non-tempered representations this lift is defined in
\cite[Ch.~I, \S6.4, pp.~59--60]{AC} as the Langlands quotient
$J(\operatorname{ind}\Pi_M)$, where $\Pi_M$ is the lift of $\pi_M$ to $M(E_w)$:
``the previous results obviously extend to essentially tempered
representations; $\Pi_M$ is again dominant'' (p.~59), and ``Proposition 6.8
\dots\ still hold[s]'' (p.~60). This applies to every cyclic $E_w/F_v$ of degree
$\ell$, ramified or not. By \cite[Ch.~I, Proposition 6.8(ii)]{AC}, and since
$|\cdot|_{F_v}^{t}\circ N_{E_w/F_v}=|\cdot|_{E_w}^{t}$,
\[
  \Pi_M=\textstyle\bigotimes_i \mathrm{BC}(\tau_i)\otimes|\det|_{E_w}^{t_i},
\]
with each $\mathrm{BC}(\tau_i)$ irreducible and tempered
\cite[Ch.~I, Theorem 6.2(a)]{AC}. The exponents $t_1>\cdots>t_k$ are unchanged,
so $(M_E,\Pi_M)$ is Langlands data with $M_E$ proper. A tempered representation
has Langlands data with Levi the whole group; by uniqueness of Langlands
data, which \cite[p.~60]{AC} also uses, $\bpi_{E,w}=J(\operatorname{ind}\Pi_M)$ is
not tempered. Irreducibility of $\operatorname{ind}\Pi_M$, and genericity of
$\bpi_{E,w}$, are not used.
\end{proof}

\begin{corollary}\label{cor:solvabledescent}
Let $L/F$ be a finite solvable Galois extension of number fields and
$m\ge1$. If every $\Sigma\in\cA_n$ over $L$ with $n\le m$ is tempered at all
finite places, then every $\bpi\in\cA_n$ over $F$ with $n\le m$ is tempered
at all finite places.
\end{corollary}
\begin{proof}
A composition series of $\mathrm{Gal}(L/F)$ with factors of prime order gives a
chain $F=F_0\subset F_1\subset\cdots\subset F_r=L$ with each $F_i/F_{i-1}$ cyclic
of prime degree. We show by descending induction on $i$ that every member of $\cA_n$ over
$F_i$ with $n\le m$ is tempered at all finite places; for $i=r$ this is the
hypothesis. Let $\bpi\in\cA_n$ over $F_{i-1}$
and let $\bpi_{F_i}$ be its base change. By \cite[Ch.~III, Definition 4.1 and
Theorem 4.2]{AC} it is induced from unitary cuspidal representations
$\sigma_j\in\cA_{n_j}$ over $F_i$ with $n_j\le n$ (Definition 4.1 requires
them unitary) and so are tempered at all finite places by induction. At a finite place $w$ the
component of $\bpi_{F_i}$ is the irreducible representation induced from
the $\sigma_{j,w}$. A representation parabolically induced from tempered
representations is tempered \cite[(2.3.7)--(2.3.8)]{W}. Indeed each
tempered $\sigma_{j,w}$ is a product of square-integrable $Q(\Delta)$ by
(2.3.8), so the irreducible induced representation is a product
$Q(\Delta_1)\times\cdots\times Q(\Delta_s)$ of square-integrables, which
is tempered by (2.3.7). Proposition~\ref{prop:descent} now
gives temperedness of $\bpi$ at every finite place of $F_{i-1}$.
\end{proof}

In particular, the generalized Ramanujan conjecture at finite places
over every number field reduces to fields containing any prescribed
finite solvable Galois extension of $\Q$. This reduction is not used elsewhere.

\begin{corollary}\label{cor:selftwist}
Let $E/F$ be cyclic of prime degree $\ell$ and let $\eta$ be a character of
$\A_F^\times$ trivial exactly on $F^\times N_{E/F}(\A_E^\times)$. Let
$\bpi\in\cA_m$ with $\bpi\simeq\bpi\otimes(\eta\circ\det)$. Then
$\ell\mid m$, and there is a unitary cuspidal $\Pi_1$ of
$\GL_{m/\ell}(\A_E)$ such that $\bpi$ is tempered at a finite place $v$ of $F$ provided all Galois conjugates of
$\Pi_1$ are tempered at the places of $E$ above $v$. In particular, if
$m=\ell$ then $\bpi$ is tempered at every finite place.
\end{corollary}
\begin{proof}
By \cite[Ch.~III, Theorem 4.2(b)]{AC} the only lift of $\bpi$ is
$\Pi_1\times\Pi_1^\sigma\times\cdots\times\Pi_1^{\sigma^{\ell-1}}$ with $\Pi_1$
cuspidal on $\GL_{m/\ell}(\A_E)$ and $\Pi_1\not\simeq\Pi_1^\sigma$; since $\bpi$ is
cuspidal, this is also the unique lift of \cite[Ch.~III, Theorem 4.2(c)]{AC}
used in Propositions~\ref{prop:splitdescent} and~\ref{prop:descent}. This
forces $\ell\mid m$. At a finite
place $w$ its component is induced from the components of the conjugates.
If these are tempered, so is the induced representation
\cite[(2.3.7)--(2.3.8)]{W}, as in Corollary~\ref{cor:solvabledescent}, and Proposition~\ref{prop:descent} transfers
temperedness to $\bpi_v$. The cuspidal $\Pi_1$ is unitary, since all representations in
\cite[Ch.~III, Theorem 4.2]{AC} are induced from cuspidal in the sense of
\cite[Ch.~III, Definition 4.1]{AC}, which requires unitarity. This can also be seen directly. Write
$\Pi_1=\Pi_1^0\otimes|\det|^t$ with $\Pi_1^0$ unitary and $t$ real; the
modulus of a Hecke quasi-character is a real power of the idele norm, as in
the second paragraph of the proof of Theorem~\ref{thm:replace}. The
conjugates have the same $t$, since the idele norm is Galois invariant. The
central character of the lift is the central character of $\bpi$ composed
with the norm $N_{E/F}$, hence unitary, and its modulus is $|\cdot|^{mt}$.
So $t=0$. If $m=\ell$, then $\Pi_1$ and its conjugates are unitary idele
class characters of $E$. Their local components are
unitary characters, hence tempered.
\end{proof}

For $m=2$ this covers the dihedral cusp forms, holomorphic or Maass,
at all finite places including the ramified ones. These are classical.
They are recorded because the archimedean components need not be
algebraic. The corollary says nothing at the infinite places. For $m=2$ the
infinite places are covered by the different argument of
Corollary~\ref{cor:degree3}, whose first assertion gives temperedness at every place for these forms.

For $m=2\ell$ the corollary combines with Theorem~\ref{thm:GL2CMall} below. Let $E/F$ be
cyclic of prime degree $\ell$ with $E$ an imaginary CM field. Let $\Pi_1\in\cA_2$ over $E$
satisfy the hypotheses of Theorem~\ref{thm:GL2CMall}, or be a unitary twist of
such a representation, with $\Pi_1\not\simeq\Pi_1^\sigma$. Then \cite[Ch.~III, Theorem 4.2(e), p.~202]{AC} gives a
unique cuspidal $\bpi$ of $\GL_{2\ell}(\A_F)$ with $\bpi\simeq\bpi\otimes\eta$
that is lifted by $\Pi_1\times\Pi_1^\sigma\times\cdots\times\Pi_1^{\sigma^{\ell-1}}$.
Each conjugate $\Pi_1^{\sigma^i}$ is again of this type:
$(\Pi_0\otimes\chi)^{\sigma^i}=\Pi_0^{\sigma^i}\otimes\chi^{\sigma^i}$, the twist
$|\det|^r$ is $\sigma$-invariant, and $\sigma$ permutes the embeddings of $E$,
replacing the highest weight $\lambda$ by its permutation, which is allowed
since no parallel-weight condition is imposed. Since
Theorem~\ref{thm:GL2CMall} covers unitary twists, every conjugate is tempered
at all finite places. By \cite[Ch.~III, Theorem 4.2(b)]{AC} the lift
of $\bpi$ is unique, so it is this product. The proof of the corollary uses
only this lift, so it makes $\bpi$ tempered at all finite places. This is also
the case $L=E$ of Proposition~\ref{prop:tower}. Here $F$ is totally real or CM by Lemma~\ref{lem:CMsub}.
If $F$ is totally real then $\ell=2$: the complex conjugation $c$ of $E$
satisfies $\tau\circ c=\bar\tau$ for every embedding $\tau$, and $\tau(F)\subset\R$,
so $c$ fixes $F$ and is an element of order two in $\mathrm{Gal}(E/F)$, which has
odd order for odd $\ell$. The representation
$\bpi$ need not be of the form of Theorem~\ref{thm:totallyreal} and is not
obviously polarized.
The same argument applies when $E$ is totally real, with
Corollary~\ref{cor:GL2totallyreal} in place of Theorem~\ref{thm:GL2CMall},
again for $\Pi_1\not\simeq\Pi_1^\sigma$.
Its hypothesis is preserved by $\sigma$, which permutes the real places of
$E$, with the same $\delta$. Then $F$ is totally real as well.

The same descent works along a solvable tower for a single
representation, without a hypothesis on all of $\cA_n$ over $L$.

\begin{proposition}\label{prop:tower}
Let $L/F$ be a finite solvable Galois extension, with a chain
$F=F_0\subset\cdots\subset F_r=L$ of cyclic steps of prime degree. For a
representation induced from cuspidal over $F_i$, let its base change to
$F_{i+1}$ be the unique lift of \cite[Ch.~III, Theorem 4.2(c)]{AC}, and
iterate. Let $\bpi\in\cA_m$ over $F$. If every cuspidal constituent of the
iterated base change of $\bpi$ to $L$ is tempered at all finite places,
then so is $\bpi$.
\end{proposition}
\begin{proof}
The lift of $\Pi_1\times\cdots\times\Pi_k$ is the product of the lifts: by
\cite[Ch.~III, Theorem 4.2(a),(b)]{AC} each lift is a product of unitary
cuspidal representations, so their product is induced from cuspidal; it is a
weak lift because unramified Satake parameters are multiplicative under
parabolic induction; and the lift of \cite[Ch.~III, Theorem 4.2(c)]{AC} is
unique. Say that a cuspidal
$\sigma$ over $F_i$ has property (P) if every cuspidal constituent of its
iterated base change to $L$ is tempered at all finite places. We show by
descending induction on $i$ that (P) implies temperedness of $\sigma$ at all
finite places. For $i=r$ this is the hypothesis itself. Suppose the claim
holds over $F_i$, and let $\sigma$ over $F_{i-1}$ have (P). Its base change to
$F_i$ is $\tau_1\times\cdots\times\tau_k$ with cuspidal $\tau_j$, and its
iterated base change to $L$ is the product of those of the $\tau_j$. So each
$\tau_j$ has (P), and by induction it is tempered at all finite places. As in
Corollary~\ref{cor:solvabledescent}, the base change of $\sigma$ is then
tempered at all finite places, and Proposition~\ref{prop:descent} gives the
claim for $\sigma$. Apply it with $i=0$ and $\sigma=\bpi$.
\end{proof}

For example, $\bpi$ is tempered at all finite places if $L$ is totally real
or CM and every cuspidal constituent of the iterated base change to $L$ either
has degree one, or is a unitary twist of a representation satisfying the
hypotheses of Theorem~\ref{thm:totallyreal} or Corollary~\ref{cor:CMpolarized},
or, when $L$ is imaginary CM and the constituent has degree two, satisfies
those of Theorem~\ref{thm:GL2CMall} up to a unitary twist.
Only subfields of totally real or CM fields can occur here, so $F$ is itself totally real or
CM (Lemma~\ref{lem:CMsub} below).

At unramified places temperedness of forms matched with Artin
representations is immediate. The content of the next statement is at the
ramified places.

\begin{corollary}\label{cor:solvableartin}
Let $\rho\colon\mathrm{Gal}(\bar F/F)\to\GL_m(\C)$ be continuous with
solvable image, and let $\bpi\in\cA_m$ have Hecke matrices conjugate to
$\rho(\Fr_v)$ at almost all places. Then $\bpi$ is tempered at every finite
place.
\end{corollary}
\begin{proof}
The image of $\rho$ is finite, since $\GL_m(\C)$ has no small subgroups. Let
$L$ be the fixed field of $\ker\rho$, a finite solvable Galois extension of
$F$. Let $S$ be a finite set of places containing those where $\bpi$ or
$L/F$ ramifies and those where the matching fails. Applying
\cite[Ch.~III, (1.1)]{AC} step by step, each time at almost all places, the
Hecke matrix of the iterated base change at almost every $w$ over $v\notin S$
is conjugate to $\rho(\Fr_v)^{f_{w/v}}=\rho(\Fr_w)=1$. These are
the Hecke matrices of the trivial representation of the diagonal torus, so by
\cite[Ch.~III, (2.4), p.~200]{AC} the iterated base change is
$1\times\cdots\times1$. Its cuspidal constituents are trivial characters,
which are tempered. Apply Proposition~\ref{prop:tower}.
\end{proof}

No existence statement for such $\bpi$ is used. When $\bpi$ exists, this
gives temperedness at the ramified places without the local Langlands
correspondence. Example~\ref{ex:weightone} gives cases, with existence
going from the form to $\rho$.

\begin{example}\label{ex:weightone}
Let $f$ be a cuspidal newform of weight one, level $N$ and character
$\varepsilon$ with $\varepsilon(-1)=-1$, an eigenform of the $T_p$ for
$p\nmid N$ with eigenvalues $a_p$. By the theorem of Deligne and Serre
\cite[Th\'eor\`eme 4.1, pp.~513--514]{DS} there is an irreducible
$\rho\colon\mathrm{Gal}(\bar\Q/\Q)\to\GL_2(\C)$, unramified outside $N$,
with $\operatorname{tr}\rho(\Fr_p)=a_p$ and $\det\rho(\Fr_p)=\varepsilon(p)$
for $p\nmid N$, where $\Fr_p$ is the arithmetic Frobenius (their footnote on
p.~513). Its image is finite. Let $\bpi\in\cA_2$ be the cuspidal
representation generated by the adelization of $f$. In weight one the
unitary normalization involves no shift, so for $p\nmid N$ its Hecke matrix
has characteristic polynomial $X^2-a_pX+\varepsilon(p)$, the Euler factor
of $\sum a_nn^{-s}$ at $p$. (With the opposite adelization convention one
gets the inverse matrix. Then replace $\rho$ by its contragredient, which
has isomorphic image, so nothing below changes.) It is
diagonalizable, as is $\rho(\Fr_p)$ since the image is finite. Two
diagonalizable $2\times2$ matrices with the same trace and determinant are
conjugate. The image of $\rho$ is solvable exactly when its image in
$\mathrm{PGL}_2(\C)$ is solvable, since the kernel of the projection
consists of scalars. Among the finite subgroups of $\mathrm{PGL}_2(\C)$
(cyclic, dihedral, $A_4$, $S_4$, $A_5$) only $A_5$ is not solvable.
Corollary~\ref{cor:solvableartin} therefore shows the following. If the
projective image of $\rho$ is not icosahedral, then $\bpi_p$ is tempered
at every prime $p$, including the primes dividing $N$. At $p\nmid N$ this
is \cite[Corollaire 4.2]{DS}. At $p\mid N$ it also follows from \cite{DS},
for every weight-one newform, by twisting. A nontempered unitary generic
component of $\GL_2(\Q_p)$ is $\chi_1|\cdot|^t\times\chi_2|\cdot|^{-t}$ with
$\chi_1,\chi_2$ unitary and $0<t<1/2$ by \eqref{eq:strict}; being unitary, it
is isomorphic to the complex conjugate of its contragredient,
$\chi_1|\cdot|^{-t}\times\chi_2|\cdot|^{t}$, so $\chi_1=\chi_2=:\chi$ by
uniqueness of Langlands data. The restriction of $\chi$ to $\Z_p^\times$ has
finite order, so a Dirichlet character $\nu$ with
$\nu_p|_{\Z_p^\times}=\chi^{-1}|_{\Z_p^\times}$ exists. Let $\omega_\nu$ be the
corresponding idele class character. The newform attached to
$\bpi\otimes\omega_\nu$ is again of weight one. Its level is prime to $p$,
since its component at $p$ is the unramified nontempered
$\chi\nu_p|\cdot|^t\times\chi\nu_p|\cdot|^{-t}$. This contradicts
\cite[Corollaire 4.2]{DS}. So this example only illustrates
Corollary~\ref{cor:solvableartin}; it gives nothing new.
\end{example}

\subsection{Polarized representations over totally real and CM fields}\label{c27:polarized}

\sectionopening{In this subsection, we construct the characters that change a
polarization (Lemmas~\ref{lem:compactextend} and~\ref{lem:extendchar}) and
prove temperedness at every place for polarized regular algebraic
representations over totally real fields (Theorem~\ref{thm:totallyreal}, by
quadratic base change and Proposition~\ref{prop:splitdescent} of
Subsection~\ref{c27:descent}) and over imaginary CM fields
(Corollary~\ref{cor:CMpolarized}), both from Theorem~\ref{thm:CM}.}

\begin{lemma}\label{lem:compactextend}
Let $K$ be a compact abelian group, $A\subset K$ a closed subgroup and
$\theta$ a continuous unitary character of $A$. Then $\theta$ is the
restriction of a continuous unitary character of $K$.
\end{lemma}
\begin{proof}
Use Haar probability measures on $K$ and on $A$, and write
$(f*\phi)(x)=\int_K f(y)\phi(y^{-1}x)\,dy$. Let $V\subset L^2(K)$ consist of
the $f$ such that for each $a\in A$ we have $f(ak)=\theta(a)f(k)$ for almost
every $k$. It is closed, being the intersection over $a\in A$ of the kernels
of the bounded operators $f\mapsto f(a\,\cdot)-\theta(a)f$, and it is
invariant under translations since $K$ is abelian. For continuous $\varrho$
on $K$ the continuous function
$f_\varrho(k)=\int_A\bar\theta(a)\varrho(ak)\,da$ lies in $V$, by the
substitution $a\mapsto ab^{-1}$. If $\varrho\ge0$ is supported in a
neighbourhood $U$ of $1$ with $\operatorname{Re}\theta>1/2$ on $U\cap A$ and
$\varrho(1)>0$, then $\operatorname{Re}f_\varrho(1)\ge\frac12\int_A\varrho\,da>0$,
so $V\ne0$. For continuous $\phi$ with $\phi(x^{-1})=\overline{\phi(x)}$ the
operator $f\mapsto f*\phi$ has a continuous kernel on $K\times K$, so it is a
self-adjoint Hilbert--Schmidt operator, hence compact. It commutes with
translations, since $K$ is abelian, and so preserves $V$; for $\phi$ a
symmetric approximate identity it is nonzero on $V$. So it has a nonzero
eigenvalue $\lambda$ on $V$, whose eigenspace is finite-dimensional,
translation invariant, and consists of continuous functions
$f=\lambda^{-1}f*\phi$. The commuting unitary translations have a common
eigenvector $f\ne0$ there: for a homomorphism $\vartheta\colon K\to S^1$,
$f(kx)=\vartheta(x)f(k)$ for almost every $k$, for each $x$. For the
continuous $f$ the relations $f(kx)=\vartheta(x)f(k)$ and
$f(ak)=\theta(a)f(k)$ hold everywhere, since Haar measure charges nonempty
open sets. Hence $f=f(1)\vartheta$, so $f(1)\ne0$, $\vartheta=f/f(1)$ is
continuous, and $f(a)=\theta(a)f(1)$ gives $\vartheta|_A=\theta$.
\end{proof}

\begin{lemma}\label{lem:extendchar}
Let $E/F$ be a CM quadratic extension of a totally real field, with
conjugation $c$ and quadratic character $\eta$. Let $\chi$ be a unitary
idele class character of $F$ that is trivial on $\R_{>0}$ at every
real place, with $\chi_v(-1)$ independent of the real place $v$. Let
$\epsilon\in\{0,1\}$. Then there is a unitary idele class character
$\psi$ of $E$ with $\psi\cdot\psi^c=\chi\circ N_{E/F}$, and at each
complex place $w$ there is $k_w\equiv\epsilon\pmod 2$ with
$\psi_w(z)=(z/|z|)^{k_w}$.
\end{lemma}
\begin{proof}
At a real place $v$ the extension is $\C/\R$, so $\eta_v=\operatorname{sgn}$.
Since $\chi_v(-1)$ does not depend on $v$, one of $\chi'=\chi$ and
$\chi'=\chi\eta$ satisfies $\chi'_v=\operatorname{sgn}^\epsilon$ at every real
place. Fix it. Group the places of $E$ above each $v$, so that $\A_E^\times$ is the
restricted product of the $(E\otimes_FF_v)^\times$ with respect to the
$(\cO_E\otimes\cO_v)^\times$. Each $F_v^\times$ is closed in
$(E\otimes_FF_v)^\times$ with the subspace topology, and
$F_v^\times\cap(\cO_E\otimes\cO_v)^\times=\cO_v^\times$. Hence the idelic
topology of $\A_F^\times$ is the subspace topology from $\A_E^\times$, and
$\A_F^\times\cap E^\times=F^\times$. Hence $\psi_0(xe)=\chi'(x)$ for
$x\in\A_F^\times$, $e\in E^\times$ is a well defined character of
$H=\A_F^\times E^\times$. Let $\varphi(y)=y/y^c$ on $\A_E^\times$. Its
kernel is $\A_F^\times$, so $H=\varphi^{-1}(\varphi(E^\times))$. Since
$E^\times$ is discrete in $\A_E^\times$
\cite[Ch.~V, 4.2, pp.~170--171]{Milne}, it is closed, as is any
discrete subgroup of a Hausdorff group. Every subset of a closed
discrete set is closed, so $H$ is closed. If a net $x_\alpha e_\alpha$ in $H$ tends to $1$, then
$e_\alpha/e_\alpha^c=\varphi(x_\alpha e_\alpha)\to1$, so eventually
$e_\alpha\in F^\times$. Then $x_\alpha e_\alpha\in\A_F^\times$ tends to
$1$ and $\psi_0(x_\alpha e_\alpha)\to1$. Thus $\psi_0$ is continuous.
We extend $\psi_0$ to the idele class group $C_E=\A_E^\times/E^\times$.
Since $H$ is closed and a union of cosets of $E^\times$, its image $\bar H$ is
closed in $C_E$, the quotient map restricted to $H$ is open onto $\bar H$, and
$\psi_0$ induces a continuous character of $\bar H$. Let $\|\cdot\|$ be the content
\cite[Ch.~V, 4.4, p.~171]{Milne}, which is trivial on $E^\times$, and let
$C_E^1$ be its kernel in $C_E$, which is compact \cite[Ch.~V, 4.4]{Milne}.
For $t>0$ let $s(t)\in\A_F^\times\subset H$ have component $t$ at every
archimedean place and $1$ elsewhere. Then $\|s(t)\|=t^{[E:\Q]}$. Put
$r(y)=\|y\|^{1/[E:\Q]}$. The maps $(y,t)\mapsto y\,s(t)$ and
$y\mapsto(y\,s(r(y))^{-1},r(y))$ are mutually inverse continuous
homomorphisms between $C_E^1\times\R_{>0}$ and $C_E$. Since $s(t)\in\bar H$,
they restrict to $\bar H\simeq(\bar H\cap C_E^1)\times\R_{>0}$. The group
$\bar H\cap C_E^1$ is closed in the compact abelian group $C_E^1$. So the
restriction of $\psi_0$ to it extends to a character $\psi_2$ of $C_E^1$,
by Lemma~\ref{lem:compactextend} with $K=C_E^1$,
$A=\bar H\cap C_E^1$ and $\theta=\psi_0|_A$. Then $\psi(y\,s(t))=\psi_2(y)\psi_0(s(t))$
defines a unitary character $\psi$ of $C_E$, that is, of $\A_E^\times$
trivial on $E^\times$, and it extends $\psi_0$. For
$y\in\A_E^\times$ we get $\psi\psi^c(y)=\psi(N_{E/F}y)=\chi'(N_{E/F}y)
=\chi(N_{E/F}y)$, since $\eta$ is trivial on norms. Finally $\psi_w$ is
a unitary character of $\C^\times=S^1\times\R_{>0}$, so
$\psi_w(z)=(z/|z|)^{k_w}|z|^{2it}$ with $k_w\in\Z$ and $t\in\R$. Its
restriction to $\R^\times$ is $\chi'_v=\operatorname{sgn}^\epsilon$, so $t=0$
and $k_w\equiv\epsilon\pmod2$.
\end{proof}

\begin{theorem}\label{thm:totallyreal}
Let $F$ be a totally real field and $m\ge2$. Suppose $\bpi_0\in\cA_m$,
that $\bpi_0\otimes|\det|^\delta$ is regular C-algebraic for some
$\delta\in\{0,\tfrac12\}$, and that $\bpi_0^\vee\simeq\bpi_0\otimes(\chi\circ\det)$
for a unitary idele class character $\chi$ such that $\chi_v(-1)$ is the
same at every real place $v$. Then every
$\bpi=\bpi_0\otimes(\mu\circ\det)$, with $\mu$ a unitary idele class
character, is tempered at every place.
\end{theorem}
\begin{proof}
By the last step of the proof of Theorem~\ref{thm:CM} we may take
$\mu=1$. First, $\chi$ is trivial on $\R_{>0}$ at each real place.
Indeed write $\chi_v=\operatorname{sgn}^{\epsilon}|\cdot|^{it}$ there,
and let $\{\nu_1,\ldots,\nu_m\}$ be the infinitesimal character of
$\bpi_{0,v}$, which is real by the hypothesis at infinity. The contragredient
has infinitesimal character $\{-\nu_i\}$ and the twist has
$\{\nu_i+it\}$. Comparing sums, $-\sum\nu_i=\sum\nu_i+mit$, so $t=0$. Temperedness at
the infinite places follows from \cite[Lemma 2.12 and Remark 2.13]{ST},
applied to the cuspidal representation $\bpi_0\otimes|\det|^\delta$, exactly
as in Theorem~\ref{thm:CM}. Essential temperedness is not affected by the
real twist, and a real twist $|\det|^s$ of a tempered representation has
unitary central character only for $s=0$. Fix a finite
place $v$. Let $S$ be the set of finite places at which $\bpi_0$ is
ramified, and choose a finite place $u\notin S\cup\{v\}$.

\proofstep{The field}
By weak approximation \cite[Theorem 7.20,
p.~114]{ANT} choose $D\in F^\times$ positive at every real place, with
$|D-\varpi_u|_u<|\varpi_u|_u$ for a uniformizer $\varpi_u$, and with
$|{-D}-1|_v<|4|_v$. Then $\ord_u D=1$. Newton's lemma
\cite[Theorem 7.32, p.~120]{ANT}, applied to $X^2+D$ at $X=1$, shows
that $-D$ is a square in $F_v$. Put $E=F(\sqrt{-D})$. It is totally
imaginary and quadratic over the totally real field $F$, so it is
an imaginary CM field. Since $-D$ is a nonzero square in $F_v$, the algebra
$E\otimes_FF_v\simeq F_v[X]/(X^2+D)$ is $F_v\times F_v$, and $v$ splits.
At $u$ the extension $F_u(\sqrt{-D})$ is a field, since $\ord_u(-D)$ is
odd. It is ramified, since $\sqrt{-D}$ has half-integral valuation.
Let $\eta$ be the quadratic idele class character of $E/F$. By local
reciprocity and the description of unramified extensions by conductor
zero \cite[Ch.~I, Theorem 1.1 and 1.8--1.9, pp.~20 and 23]{Milne},
$\eta_u$ is nontrivial on $\cO_u^\times$; the end of 1.8 there shows that the
local Artin map sends units into inertia.

\proofstep{Cuspidality of the lift}
Suppose $\bpi_0\otimes\eta\simeq\bpi_0$.
At $u$ the local representation $\bpi_{0,u}$ is unramified, so its
Weil--Deligne parameter is trivial on inertia with $N=0$
\cite[(4.3.5)]{W}. By \cite[Theorem 1.2.2(1),(3)]{W} the parameter of
$\bpi_{0,u}\otimes\eta_u$ is the twist by the character
$\eta_u\circ\mathrm{Art}^{-1}$, which is nontrivial on inertia because
$\eta_u$ is nontrivial on units and units map into inertia. Hence $\bpi_{0,u}\otimes\eta_u$ is
ramified, again by \cite[(4.3.5)]{W}, a contradiction. Thus
$\bpi_0\not\simeq\bpi_0\otimes\eta$, and \cite[Ch.~III,
Theorem 4.2(a), p.~202]{AC} gives a unique $\sigma$-stable automorphic
representation $\bpi_E$ of $\GL_m(\A_E)$ lifting $\bpi_0$, and $\bpi_E$ is
cuspidal. By \cite[Ch.~III, Theorem 5.1, p.~212]{AC} the lift is strong, at
the archimedean places as well; only this, together with
\cite[Ch.~I, \S7]{AC}, is used in the step at infinity below.
That is, by \cite[Ch.~III, Definition 1.2, p.~199]{AC}, for every finite
\emph{or infinite} place $w\mid v'$ the component $\bpi_{E,w}$ is a base
change lift of $\bpi_{0,v'}$.

\proofstep{Duality}
The contragredient $\bpi_E^\vee$ is cuspidal and
$\sigma$-stable. At almost all places its Hecke matrices are the
inverses of those of $\bpi_E$. As $(t^{-1})^{f}=(t^f)^{-1}$ in
\cite[Ch.~III, (1.1)]{AC}, it is a weak lift of $\bpi_0^\vee$.
Likewise $\bpi_E\otimes(\chi_E\circ\det)$, with $\chi_E=\chi\circ N_{E/F}$,
is cuspidal, $\sigma$-stable and a weak lift of $\bpi_0\otimes(\chi\circ\det)$,
because $\chi(\varpi_v)^{f}t^{f}=\chi_E(\varpi_w)t^f$ at unramified $w\mid v$.
The representation $\bpi_0^\vee$ is cuspidal and not isomorphic to its
twist by $\eta$, since $\bpi_0$ is not. Uniqueness in Theorem 4.2(a)
therefore gives $\bpi_E^\vee\simeq\bpi_E\otimes(\chi_E\circ\det)$.
Stability gives $\bpi_E^c\simeq\bpi_E$. Choose $\psi$ by
Lemma~\ref{lem:extendchar} with $\epsilon=2\delta$ and put
$\Sigma=\bpi_E\otimes(\psi\circ\det)$,
a cuspidal representation with unitary central character. Then
\[
 \Sigma^\vee\simeq\bpi_E\otimes(\chi_E\psi^{-1}\circ\det)
           =\bpi_E\otimes(\psi^c\circ\det)\simeq\Sigma^c .
\]

\proofstep{Infinity}
Every real place $v_\infty$ of $F$ is complex in $E$.
By the Langlands classification each $\bpi_{0,v_\infty}$ is a
subquotient of a generalized principal series
$\pi(\chi_1,\ldots,\chi_{n_2},\xi_1,\ldots,\xi_{n_1})$, with
$\chi_i(z)=z^{p_i}\bar z^{q_i}$ and $\xi_j=\operatorname{sgn}^{\epsilon_j}|\cdot|^{s_j}$.
Its lift is a subquotient of the representation of $\GL_m(\C)$ induced
from the Borel subgroup by
$\chi_1,\chi_1^\sigma,\ldots,\xi_1\circ N,\ldots$
\cite[Ch.~I, \S7, p.~71]{AC}. A subquotient has the infinitesimal character
of the induced representation. Hence the infinitesimal character of
$\bpi_{0,v_\infty}$ is the multiset
$\{p_i,q_i,s_j\}$, and both components of the infinitesimal character
of $\bpi_{E,w}$ are this same multiset, since
$\xi_j\circ N(z)=z^{s_j}\bar z^{s_j}$. The hypothesis at $v_\infty$ means
that the multiset is $\lambda+\rho-\delta$ for a dominant integral
$\lambda$, with $\rho=((m-1)/2,\ldots,(1-m)/2)$. So the pair at $w$ is
$(\lambda+\rho-\delta,\lambda+\rho-\delta)$. Twisting by
$\psi_w(z)=z^{k_w/2}\bar z^{-k_w/2}$ changes it to
$(\lambda+\rho+(k_w/2-\delta),\lambda+\rho-(k_w/2+\delta))$. Both shifts are
integers, since $k_w\equiv2\delta\pmod2$. This is the infinitesimal character
of the algebraic representation of $\mathrm{Res}_{\C/\R}\GL_m$ of highest
weight $(\lambda+k_w/2-\delta,\lambda-k_w/2-\delta)$, and it is regular.
So $\Sigma$ is regular C-algebraic.

\proofstep{Conclusion}
Theorem~\ref{thm:CM}, that is \cite[Theorem 1.2]{Caraiani}
through \cite[Lemma 2.12]{ST}, applies to $\Sigma$. Hence $\Sigma_w$, and so its unitary twist
$\bpi_{E,w}=\Sigma_w\otimes(\psi_w^{-1}\circ\det)$, is tempered for each
$w\mid v$. By Proposition~\ref{prop:splitdescent},
$\bpi_{0,v}\simeq\bpi_{E,w}$; Proposition~\ref{prop:descent} is not needed,
since $E$ was chosen with $v$ split. As $v$ was arbitrary, this proves the
theorem.
\end{proof}

\emph{Odd degree.} When $m$ is odd the sign condition of
Theorem~\ref{thm:totallyreal} is automatic. Comparing central characters in
$\bpi_0^\vee\simeq\bpi_0\otimes(\chi\circ\det)$ gives
$\omega^{-1}=\omega\chi^m$, so $\chi^m=\omega^{-2}$. At a real place
$\chi_v(-1)$ and $\omega_v(-1)$ are signs, so $\chi_v(-1)=\chi_v(-1)^m=\omega_v(-1)^{-2}=1$.
Degree two is treated in Lemma~\ref{lem:GL2sign} below.

The same character construction removes the exact conjugate
self-duality in Theorem~\ref{thm:CM}.

\begin{corollary}\label{cor:CMpolarized}
Let $F$ be an imaginary CM field with maximal totally real subfield $F^+$ and
conjugation $c$, and let $m\ge2$. Suppose $\bpi_0\in\cA_m$, that
$\bpi_0\otimes|\det|^\delta$ is regular C-algebraic for some
$\delta\in\{0,\tfrac12\}$, and that
$\bpi_0^\vee\simeq\bpi_0^c\otimes(\chi\circ N_{F/F^+}\circ\det)$ for a
unitary idele class character $\chi$ of $F^+$ with $\chi_v(-1)$ the same
at every real place $v$ of $F^+$. Then every unitary twist of $\bpi_0$ is
tempered at every place.
\end{corollary}
\begin{proof}
Infinite places are handled as in Theorem~\ref{thm:totallyreal}. Let $v$ be a
real place of $F^+$ and $w$ the complex place of $F$ above it. Since $c$
fixes $w$ and acts on $\GL_m(F_w)=\GL_m(\C)$ by complex conjugation,
$\bpi^c_{0,w}$ has the two components of the infinitesimal character of
$\bpi_{0,w}$ interchanged. Write $\chi_v=\operatorname{sgn}^\epsilon|\cdot|^{it}$,
so that $\chi_v\circ N(z)=|z|^{2it}$. Comparing the sums of all entries of
the infinitesimal characters, which are real, gives $t=0$. So
Lemma~\ref{lem:extendchar} applies to $F/F^+$ with $\epsilon=2\delta$ and
gives $\psi$ with $\psi\psi^c=\chi\circ N_{F/F^+}$ and
$\psi_w(z)=(z/|z|)^{k_w}$, $k_w\equiv2\delta\pmod2$. Put
$\Sigma=\bpi_0\otimes(\psi\circ\det)$. Then
\[
 \Sigma^\vee\simeq\bpi_0^c\otimes((\chi\circ N_{F/F^+})\psi^{-1}\circ\det)
           =\bpi_0^c\otimes(\psi^c\circ\det)=\Sigma^c .
\]
Twisting by $\psi_w$ changes the infinitesimal character
$(\lambda_1+\rho-\delta,\lambda_2+\rho-\delta)$ at $w$ to
$(\lambda_1+\rho+k_w/2-\delta,\lambda_2+\rho-k_w/2-\delta)$, which is again
regular, with integral shifts, and belongs to the highest weight
$(\lambda_1+k_w/2-\delta,\lambda_2-k_w/2-\delta)$. So
$\Sigma$ satisfies the hypotheses of Theorem~\ref{thm:CM}, whose conclusion
covers all unitary twists of $\Sigma$, among them all unitary twists of $\bpi_0$.
\end{proof}

To compare Theorem~\ref{thm:totallyreal} and Corollary~\ref{cor:CMpolarized}
with \cite[\S2.1, p.~32]{BLGGT}, write $L/K$ for the CM extension,
or put $L=K$ in the totally real case, with $c=1$ and $N$ the identity.
Their polarization reads
$\pi^c\simeq\pi^\vee\otimes((\chi\circ N)\circ\det)$.
For regular algebraic cuspidal $\pi$, write
$\chi=\chi_0|\cdot|_K^w$ with $\chi_0$ unitary and $w$ real, using compactness
of the norm-one idele class group \cite[Ch.~V, 4.4]{Milne}.
At each real place of $K$ the exponent of $\chi$ on positive scalars
is a sum of two infinitesimal character entries of $\pi$ (one from
each side of the polarization, interchanging embeddings in the CM case).
Both lie in $(m-1)/2+\Z$, so the exponent is integral and equals $w$.
Comparing absolute values of central characters gives
$|\omega_\pi|=|\cdot|_L^{mw/2}$. Thus
$\bpi_0=\pi\otimes|\det|^{-w/2}$ is unitary and satisfies our duality
with $\chi_0^{-1}$. Taking $\delta\equiv w/2\bmod 1$ in $\{0,\tfrac12\}$
leaves an integral twist of $\pi$, hence preserves regular C-algebraicity.

The common real sign required in \cite[\S2.1]{BLGGT} is unchanged by
this normalization. In the CM case its prescribed value $(-1)^m$ can
be switched at all real places together by the quadratic character $\eta$
of $L/K$. Indeed if $\psi\psi^c=\chi_0^{-1}\circ N$, then
$\psi|_{\A_K^\times}\chi_0$ is trivial on norms, hence is $1$ or $\eta$
by \cite[Ch.~V, Theorem~5.3]{Milne}. Thus $(-1)^{k_w}$ equals
$\chi_{0,v}(-1)$ up to one global sign. The integral shifts above require
$k_w\equiv2\delta\bmod 2$ at every $w$, explaining the common sign condition.
The condition is automatic when $F$, respectively $F^+$, has a single real
place. So over $\Q$ every unitary twist of a cuspidal representation that
is polarized and regular algebraic up to a half shift in the above sense is
tempered at every place, and the same holds over imaginary quadratic fields
by Corollary~\ref{cor:CMpolarized}.
For $m=2$ over a totally real field compare \cite[Theorem 1]{Blasius},
proved by a different method.

\subsection{Degree two}\label{c27:gltwo}

\sectionopening{In this subsection, we treat $\GL_2$: parallel weight
(Theorem~\ref{thm:bianchi}) and all weights (Theorem~\ref{thm:GL2CMall}) over
imaginary CM fields, the sign condition over totally real fields
(Lemma~\ref{lem:GL2sign}, Corollary~\ref{cor:GL2totallyreal}), Hilbert modular
forms of parallel weight one (Proposition~\ref{prop:parallelone}), symmetric
powers (Corollary~\ref{cor:symhilbert}), and the cases reached through descent
to $E^+$ or the adjoint lift (Corollaries~\ref{cor:GL2CMstable},
\ref{cor:GL2CMtwist} and~\ref{cor:GL2CMadjoint}).}

In degree two over imaginary CM fields polarization can be dropped for parallel
weight. This is a recent theorem of Boxer, Calegari, Gee, Newton and Thorne \cite{BCGNT},
proved by potential automorphy of symmetric powers. The case of weight $0$
(trivial coefficient system, that is, $\lambda=0$ below) over an imaginary CM
field is a special case of the earlier \cite[Theorem 1.0.2]{ACC}, stated there
for any CM field (including totally real ones). In the introduction of
\cite{ACC} the authors note that, to their knowledge, this is the first case of the Ramanujan
conjecture to be proved in which neither the Galois representation nor a
closely related one is known to occur as a summand of the \'etale cohomology
of a smooth proper algebraic variety over a number field. We record the form in
which we use it.

\begin{theorem}\label{thm:bianchi}
Let $F$ be an imaginary CM field and $\bpi\in\cA_2$. Suppose that for some
real $r$ the twist $\bpi_0=\bpi\otimes|\det|^{r}$ is regular algebraic of
parallel weight in the sense of \cite[\S1.6 and Definition 1.6.1]{BCGNT}:
the infinitesimal character of $\bpi_{0,\infty}$ is that of $V_\lambda^\vee$
for an algebraic representation $V_\lambda$ of $\operatorname{Res}_{F/\Q}\GL_2$
of highest weight $\lambda=(\lambda_{\tau,1}\ge\lambda_{\tau,2})_\tau$, with
$\lambda_{\tau,1}-\lambda_{\tau,2}$ independent of the embedding $\tau$. Then
$\bpi$ and all its twists by unitary idele class characters are tempered at
every place. If $F$ is imaginary quadratic, the parallel-weight condition is automatic \cite[\S1 and the remark after Definition~1.6.1]{BCGNT}.
\end{theorem}
\begin{proof}
\proofstep{Finite places}
By \cite[Theorem 7.1.1]{BCGNT} (Theorem~A of its introduction), for every finite
place $v$ the representation $\bpi_{0,v}$ is tempered in the sense used there,
in which the Satake parameters at unramified $v$ have absolute value
$N(v)^{(k-1)/2}$ with $k-2=\lambda_{\tau,1}-\lambda_{\tau,2}$. We use only the
weaker consequence that $\bpi_{0,v}$ is essentially tempered, that is,
$\bpi_{0,v}\simeq\sigma\otimes|\det|^{s}$ with $\sigma$ tempered and $s$ real.
The hypotheses there are that $F$ is an imaginary CM field and $\bpi_0$ is a
cuspidal algebraic automorphic representation of $\GL_2(\A_F)$ of parallel
weight $k\ge2$; ours give this with $k=\lambda_{\tau,1}-\lambda_{\tau,2}+2\ge2$. No unitarity or polarization is assumed.
Then $\bpi_v\simeq\sigma\otimes|\det|^{s-r}$. Its central character is unitary
and that of $\sigma$ is unitary, so $|\cdot|^{2(s-r)}$ is unitary and $s=r$.
Thus $\bpi_v$ is tempered.

\proofstep{Infinite places}
Regular algebraicity in the sense above implies regular
C-algebraicity of $\bpi_0$ in the sense of \cite[Definition 2.1]{ST}, as in
the convention before Theorem~\ref{thm:CM}: at a complex place with embeddings $\tau,\tau c$, the multisets $\{a_1,a_2\}$
and $\{b_1,b_2\}$ are, up to sign, the entries of $\mu_\tau+\rho$ and
$\mu_{\tau c}+\rho$, where $\mu=-w_0\lambda$ is the highest weight of
$V_\lambda^\vee$ and $\rho=(\tfrac12,-\tfrac12)$. As $\mu$ is integral and
dominant these entries are distinct and lie in $\tfrac12+\Z$, so the two
characters $z^{a_i}\bar z^{b_i}$ are distinct and the congruence condition holds. The argument in the proof of
Theorem~\ref{thm:CM}, using \cite[Lemma 2.12 and Remark 2.13]{ST}, makes
every $\bpi_{0,w}$ essentially tempered. The unitary central character then
makes $\bpi_w$ tempered, as at finite places. Unitary twists are handled
as in the last step of the proof of Theorem~\ref{thm:CM}.
\end{proof}

Matsumoto \cite{Mat} removes the parallel-weight condition.

\begin{theorem}\label{thm:GL2CMall}
Let $F$ be an imaginary CM field and $\bpi\in\cA_2$. Suppose that for some
real $r$ the twist $\bpi_0=\bpi\otimes|\det|^{r}$ is cohomological: the
infinitesimal character of $\bpi_{0,\infty}$ is that of $V_\lambda^\vee$ for
an algebraic representation $V_\lambda$ of $\operatorname{Res}_{F/\Q}\GL_2$ of
some highest weight $\lambda$, with no parallel-weight condition.
Then $\bpi$ and all its twists by unitary idele class characters are
tempered at every place. In particular this holds whenever
$\bpi\otimes|\det|^\delta$ is regular C-algebraic for some
$\delta\in\{0,\tfrac12\}$.
\end{theorem}
\begin{proof}
\proofstep{Finite places}
Apply \cite[Theorem~1.5(2) and Theorem~6.11, p.~89]{Mat} to
$\bpi_0$. Its weight in \cite[\S1.4]{Mat} is $\lambda$ because the
algebraic representation with the given infinitesimal character is
$V_\lambda^\vee$. The conclusion at every finite place is temperedness
in unitary normalization. Indeed \cite[Proposition~2.19]{Mat} gives
$|\omega_{\bpi_0}|=|\cdot|^{-w}$ in rank two, and the proof of
Theorem~6.11 tests the unramified eigenvalues against $q_v^{w/2}$,
which becomes one after twisting by $|\det|^{w/2}$. Since
$|\omega_{\bpi_0}|=|\cdot|^{2r}$ by unitarity of $\bpi$, we have
$w/2=-r$. Thus the normalized representation is exactly $\bpi$.

\proofstep{Infinite places}
At each complex place $w$, with embeddings $\tau,\tau c$, the
infinitesimal character of $\bpi_{0,w}$ determines the multisets
$\{a_1,a_2\}$ and $\{b_1,b_2\}$ of exponents of its parameter on
$\C^\times$: up to sign they are the entries of $\mu_\tau+\rho$ and
$\mu_{\tau c}+\rho$, where $\mu$ is the highest weight of $V_\lambda^\vee$
and $\rho=(\tfrac12,-\tfrac12)$. As $\mu$ is integral and dominant, these
entries are distinct and lie in $\tfrac12+\Z$, so the two characters
$z^{a_i}\bar z^{b_i}$ are distinct and the congruence condition holds.
Thus $\bpi_0$ is regular C-algebraic in the sense of
\cite[Definition 2.1]{ST}, so by \cite[Lemma 2.12 and Remark 2.13]{ST} every
$\bpi_{0,w}$ is essentially tempered, and the unitary central character of
$\bpi$ makes $\bpi_w$ tempered, as at the finite places.
Conversely, if $\bpi\otimes|\det|^\delta$ is regular C-algebraic, then by the
convention before Theorem~\ref{thm:CM} its infinitesimal character is
$\lambda+\rho$, that of $V_\lambda=V_{\lambda'}^\vee$ with $\lambda'$ the
highest weight of $V_\lambda^\vee$; so the hypothesis holds with $r=\delta$,
which gives the last assertion.
Unitary twists are handled as in the last step of the proof of
Theorem~\ref{thm:CM}.
\end{proof}

Theorem~\ref{thm:GL2CMall} contains Theorem~\ref{thm:bianchi} and
Corollaries~\ref{cor:GL2CMstable}, \ref{cor:GL2CMtwist}
and~\ref{cor:GL2CMadjoint} below. These are kept because their proofs use
different ingredients: \cite{BCGNT} for parallel weight, and otherwise only
Caraiani's theorem through descent to $F^+$ or the adjoint lift. Matsumoto's
proof goes through potential automorphy and local--global compatibility at
$p\ne\ell$; it shows the weak Ramanujan property and deduces temperedness, and its
method does not give purity of irreducible regular very weakly compatible
systems in general \cite[Remark 1.6]{Mat}. In \cite[\S1.4]{BCGNT} this work is credited with proving \cite[Theorems A
and B]{BCGNT} without the parallel-weight condition.

Over a totally real field the sign condition of Theorem~\ref{thm:totallyreal}
is automatic in degree two.

\begin{lemma}\label{lem:GL2sign}
Let $F$ be a totally real field, $\bpi_0\in\cA_2$, and suppose that
$\bpi_0\otimes|\det|^\delta$ is regular C-algebraic with
$\delta\in\{0,\tfrac12\}$. Then the central character $\omega$ of $\bpi_0$
satisfies $\omega_v(-1)=(-1)^{2\delta}$ at every real place $v$.
\end{lemma}
\begin{proof}
Fix a real place $v$ and let $\varphi$ be the Langlands parameter of
$\bpi_{0,v}\otimes|\det|^{\delta}$, a two-dimensional semisimple representation
of $W_\R=\C^\times\sqcup j\C^\times$, where $jzj^{-1}=\bar z$ and $j^2=-1$.
We use the following properties of the correspondence of
\cite[\S3, properties (ii), (iii) and (vi), pp.~23--24]{Lan}. The central
character is the character $\chi_\varphi$, which for $\GL_n$ is
$\det\circ\varphi$ read through $W_\R^{\rm ab}\simeq\R^\times$
\cite[pp.~17--18]{Lan}. Twisting by $|\det|^c$ corresponds to twisting
$\varphi$ by the character $|\cdot|^c$. A representation is tempered exactly
when its parameter has relatively compact image. Under the abelianization,
$z\in\C^\times$ maps to $z\bar z$. The image of $j$ squares to the image of
$-1\in\C^\times$, which is $1$, and it does not lie in $\R_{>0}$, the image
of $\C^\times$. So the image of $j$ is $-1$.

Every continuous character of $\C^\times$ has the form
$z^p\bar z^q:=z^{p-q}|z|^{2q}$ with $p-q\in\Z$, where $|z|$ is the usual
absolute value. By
\cite[Definition 2.1]{ST}, $\varphi|_{\C^\times}$ is the sum of two such
characters $z^{p_i}\bar z^{q_i}$, with exponents in
$\rho+\Z^2=(\tfrac12+\Z)^2$. They are distinct by regularity. By
\cite[Lemma 2.12 and Remark 2.13]{ST}, applied as in the proof of
Theorem~\ref{thm:totallyreal}, $\bpi_{0,v}$ is essentially tempered.

Suppose $\varphi=\chi_1\oplus\chi_2$ is a sum of characters of $W_\R$.
Then $\chi_i(z)=|z|^{2s_i}$ on $\C^\times$, so $p_i=q_i=s_i\in\tfrac12+\Z$
and $s_1\ne s_2$. By essential temperedness and the properties above, some
twist $\varphi\otimes|\cdot|^{-c}$ is bounded. That forces
$\Re s_1=c=\Re s_2$, a contradiction. Hence $\varphi$ is irreducible. Since $\C^\times$ has index two,
Frobenius reciprocity gives $\varphi=\operatorname{Ind}_{\C^\times}^{W_\R}\chi$ with
$\chi(z)=z^p\bar z^q$, $p\ne q$ and $p,q\in\tfrac12+\Z$.

In the basis $e$, $je$ of the induced space, $z$ acts by
$\operatorname{diag}(\chi(z),\chi(\bar z))$ and $j$ by
$\left(\begin{smallmatrix}0&\chi(-1)\\1&0\end{smallmatrix}\right)$. So
$\det\varphi(z)=|z|^{2(p+q)}$ and $\det\varphi(j)=-\chi(-1)=(-1)^{p-q+1}$.
The central character of $\bpi_{0,v}\otimes|\det|^\delta$ is
$\omega_v|\cdot|^{2\delta}$, so $\omega_v(x)=x^{p+q-2\delta}$ for $x>0$.
Since $\omega$ is unitary and $p+q$ is real, $p+q=2\delta$. Since $2q$ is an
odd integer, $p-q=2\delta-2q\equiv 2\delta+1\pmod 2$. Therefore
$\omega_v(-1)=\det\varphi(j)=(-1)^{p-q+1}=(-1)^{2\delta}$.
\end{proof}

\begin{corollary}\label{cor:GL2totallyreal}
Let $F$ be a totally real field and $\bpi_0\in\cA_2$ with
$\bpi_0\otimes|\det|^\delta$ regular C-algebraic for some
$\delta\in\{0,\tfrac12\}$. Then $\bpi_0$ and all its unitary twists are
tempered at every place.
\end{corollary}
\begin{proof}
Let $\omega$ be the central character. At the unramified finite places the
Satake parameters $\{\alpha,\beta\}$ of $\bpi_0$ satisfy
$\alpha\beta=\omega_v(\varpi_v)$. So $\bpi_0^\vee$ and
$\bpi_0\otimes(\omega^{-1}\circ\det)$ have the same parameters
$\{\alpha^{-1},\beta^{-1}\}$ there. By strong multiplicity one
\cite[Ch.~III, (2.4), p.~200]{AC},
$\bpi_0^\vee\simeq\bpi_0\otimes(\omega^{-1}\circ\det)$, as in
Example~\ref{ex:deligne} below. By Lemma~\ref{lem:GL2sign}, $\chi=\omega^{-1}$
satisfies $\chi_v(-1)=(-1)^{2\delta}$ at every real place, the same value at all
of them. Theorem~\ref{thm:totallyreal} applies.
\end{proof}

At the finite places this recovers, for regular algebraic forms, the theorem of
Blasius \cite[Theorem 1]{Blasius} on holomorphic Hilbert modular forms. Its
ingredient \cite{Caraiani} is of the same cohomological nature. With
Theorem~\ref{thm:bianchi}, temperedness at every place holds for the unitary normalizations, and their
unitary twists, of regular algebraic cuspidal representations of $\GL_2$ over every quadratic
field, real or imaginary.

\emph{Hilbert modular forms.} Let $F$ be totally real and let $\bpi$ be the
unitary normalization of a holomorphic Hilbert cuspidal eigenform of weights
$k_v\ge1$, $v\mid\infty$. Up to a unitary twist (a unitary Hecke character with infinity type
$\prod_v|\cdot|_v^{-it_v}$ exists, since the unitary central character forces
$\prod_v|\varepsilon_v|_v^{2it_v}=1$ on a finite-index subgroup of units,
where $\bpi_v$ is the discrete series of weight $k_v$ twisted by
$|\det|^{it_v}$, $t_v\in\R$) we may take $\bpi_v$, for
each real $v$, to be the discrete series of weight $k_v$ (the limit of
discrete series if $k_v=1$), whose parameter restricts to $\C^\times$ as
$z^{(k_v-1)/2}\bar z^{-(k_v-1)/2}\oplus z^{-(k_v-1)/2}\bar z^{(k_v-1)/2}$.
After the twist by $|\det|^\delta$ the exponents become
$\delta\pm(k_v-1)/2$. In the convention above they are distinct exactly
when $k_v\ge2$, and congruent to $\tfrac12$ modulo $\Z$ at every $v$ for a
single $\delta\in\{0,\tfrac12\}$ exactly when all $k_v$ have the same parity
($\delta=0$ for even weights, $\delta=\tfrac12$ for odd ones). So
Corollary~\ref{cor:GL2totallyreal} gives temperedness at every place for all
weights $k_v\ge2$ of one parity, parallel or not. It does not apply to
weights of mixed parity, which are not algebraic up to any twist, or to
partial weight one, where some $k_v=1$ and the infinitesimal character at
$v$ is not regular. Parallel weight one is treated in Proposition~\ref{prop:parallelone}
below, and partial weight one in the paragraph after it.

\begin{proposition}[Wiles, Rogawski--Tunnell; see {\cite[\S4]{Blasius}}]\label{prop:parallelone}
Let $F$ be totally real and $\bpi\in\cA_2$ the cuspidal representation
attached to a holomorphic Hilbert newform of parallel weight one. Then
$\bpi$ is tempered at every place.
\end{proposition}
\begin{proof}
In weight one the unitary normalization involves no shift. Twisting by a
unitary Hecke character with infinity type $\prod_v|\cdot|_v^{-it_v}$, as in
the Hilbert modular forms paragraph, which does not affect temperedness, we
may assume that each real component is the limit of discrete series of
weight one and that the central character has finite order. At a real place
$\bpi_v$ is the limit of discrete series of weight one, whose parameter
restricted to $\C^\times$ is $1\oplus1$ and is bounded; it is tempered by
the criterion after \eqref{eq:blocks}. By \cite{Wil88} (see also \cite{RT83}), as summarized in
\cite[\S4]{Blasius}, there is an irreducible continuous
$\rho\colon\mathrm{Gal}(\bar F/F)\to\GL_2(\C)$, unramified outside the level
$\mathfrak n$, with $\operatorname{tr}\rho(\Fr_v)$ and $\det\rho(\Fr_v)$
equal to the eigenvalue of $T_v$ and the central character at $v$, for
$v\nmid\mathfrak n$. Its image is finite, so $\rho(\Fr_v)$ is diagonalizable
with eigenvalues roots of unity; as in Example~\ref{ex:weightone} it is
conjugate to the Hecke matrix, and $\bpi_v$ is tempered for $v\nmid\mathfrak n$.

Let $v\mid\mathfrak n$ and suppose $\bpi_v$ is not tempered. By genericity and \eqref{eq:strict},
$\bpi_v\simeq\chi_1|\cdot|^t\times\chi_2|\cdot|^{-t}$ with $\chi_1,\chi_2$
unitary and $0<t<\tfrac12$. Since $\bpi_v$ is unitary it is isomorphic to the
complex conjugate of its contragredient,
$\chi_1|\cdot|^{-t}\times\chi_2|\cdot|^{t}$; by uniqueness of Langlands data,
$\{\chi_1|\cdot|^t,\chi_2|\cdot|^{-t}\}=\{\chi_1|\cdot|^{-t},\chi_2|\cdot|^{t}\}$,
so $\chi_1=\chi_2=:\chi$. The restriction $\theta=\chi^{-1}|_{\cO_v^\times}$
is continuous on a profinite group, hence of finite order; extend it to a
character $\theta_v$ of $F_v^\times$ of finite order, trivial on a
uniformizer. By \cite[Ch.~VIII, Theorem~2.3, p.~232]{Milne} there is a
finite abelian extension $M/F$ whose completion at a place over $v$
corresponds to $\ker\theta_v$ by local class field theory. Since $\ker\theta_v$ is the norm group of that completion, $\theta_v$
factors through the local reciprocity isomorphism onto the decomposition group, a subgroup of $\mathrm{Gal}(M/F)$;
extend it to a character of $\mathrm{Gal}(M/F)$ and let $\nu$ be the
corresponding finite-order Hecke character. By the compatibility of the local
and global reciprocity maps \cite[Ch.~V, Proposition~5.2, p.~178]{Milne}, $\nu_v=\theta_v$, so
$\nu_v|_{\cO_v^\times}=\chi^{-1}|_{\cO_v^\times}$.

The twist $\bpi\otimes\nu$ is cuspidal, and at each real place its component
is the weight-one limit of discrete series (the principal series
$1\times\operatorname{sgn}$) twisted by a sign character, which
is isomorphic to it. So $\bpi\otimes\nu$ is attached to a Hilbert newform of
parallel weight one. Its component at $v$ is
$\chi\nu_v|\cdot|^t\times\chi\nu_v|\cdot|^{-t}$, unramified and not
tempered, so $v$ does not divide its level. This contradicts the first
paragraph applied to $\bpi\otimes\nu$.
\end{proof}

Proposition~\ref{prop:parallelone} is a known result, not ours:
\cite[\S4, p.~19]{Blasius} states that the Ramanujan conjecture is known at
all places for Hilbert modular forms of parallel weight one, citing
\cite{Wil88,RT83}. We record it, and include the short derivation from the existence of $\rho$, which is the
deep ingredient, to make the ramified places explicit; the twisting argument there
is that of Example~\ref{ex:weightone}, transposed from $\Q$ to $F$ by class
field theory. For solvable projective image its finite-place part is also
Corollary~\ref{cor:solvableartin}. The proposition covers the icosahedral forms of
parallel weight one over every totally real field.

\emph{Partial weight one.} Let $F$ be totally real and $\bpi$ attached to a
Hilbert newform of weights $k_v\ge1$ of one parity, with $k_v=1$ for some but
not all $v$. At every infinite place $\bpi_v$ is a discrete series or a
limit of discrete series, after a unitary twist, and is tempered by the
criterion after \eqref{eq:blocks}. At the finite places we obtain only
what holds for all of $\cA_2$: temperedness outside a set of finite places of upper Dirichlet density at
most $1/35$ \cite[Theorem 4.1, p.~187]{KS02}, and at every place when $\bpi$ has complex
multiplication (Corollary~\ref{cor:degree3}). The argument of
Proposition~\ref{prop:parallelone} does not extend: it rests on a Galois
representation with finite image, and the constructions of
\cite{Wil88,RT83}, like that of \cite{DS}, produce such representations only
when all weights are $1$. For partial weight one, $\ell$-adic Galois
representations with the expected traces at unramified places are constructed
by congruences in \cite{Jar97}, but purity of their Frobenius eigenvalues, which is the Ramanujan conjecture
at those places, has not, to our knowledge, been established; in 2005
\cite[\S4]{Blasius} described the non-CM case as completely open. We have no further result.

\begin{corollary}\label{cor:symhilbert}
Let $F$ be a totally real field and $\bpi_0\in\cA_2$ with
$\bpi_0\otimes|\det|^\delta$ regular C-algebraic for some
$\delta\in\{0,\tfrac12\}$, without complex multiplication, i.e.
$\bpi_0\not\simeq\bpi_0\otimes(\chi\circ\det)$ for every nontrivial Hecke
character $\chi$ (cf. \cite[Lemma 2.1]{NTHilb}). For $n\ge2$ let $\Pi_n$ be the cuspidal
automorphic representation of $\GL_n(\A_F)$ given by
\cite[Theorem A]{NTHilb} for $\bpi_0\otimes|\det|^\delta$, so that
$\operatorname{rec}_{F_v}(\Pi_{n,v})\simeq\Sym^{n-1}\circ
\operatorname{rec}_{F_v}((\bpi_0\otimes|\det|^\delta)_v)$ at every place $v$
of $F$. Put $c=(n-1)\delta$. Then $\Pi_n\otimes|\det|^{-c}\in\cA_n$, and it
and all its unitary twists are tempered at every place.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:GL2totallyreal}, $\bpi_0$ is tempered at every place.
At a real place $v$ the component $\bpi_{0,v}$ is therefore not a principal
series. Its parameter would be $\xi_1\oplus\xi_2$ with characters
$\xi_i=\operatorname{sgn}^{\epsilon_i}|\cdot|^{s_i}$ of $\R^\times$. Regularity
and algebraicity make $s_1-s_2$ a nonzero integer, while temperedness gives
$\Re s_i=0$. So $\bpi_{0,v}$ is a discrete series, and
$\bpi_0\otimes|\det|^\delta$ is essentially square-integrable at every
infinite place. It is cuspidal and without CM, so \cite[Theorem A]{NTHilb}
applies.

Let $\phi_v$ be the parameter of $\bpi_{0,v}$, a representation of
$W_{F_v}\times\SL_2(\C)$ at finite $v$ and of $W_{F_v}$ at infinite $v$. By
the criterion recalled after \eqref{eq:blocks}, $\phi_v(W_{F_v})$ is bounded.
Theorem A of \cite{NTHilb} states the compatibility at each place $v$. At
finite places it uses the correspondence $\operatorname{rec}_{F_v}$ of
\cite[\S1.2]{NTHilb}, not the Tate normalization $\operatorname{rec}^T$
defined there. Indeed the Tate twist $|\cdot|^{-1/2}$ in rank two
becomes $|\cdot|^{(1-n)/2}$ after $\Sym^{n-1}$, exactly the Tate twist
in rank $n$. At infinite places it uses the archimedean Langlands
correspondence; in the proof of \cite[Lemma 2.1]{NTHilb} the archimedean
parameter is pinned down by Hodge--Tate weights. Twisting $\bpi_0$ by
$|\det|^\delta$ twists $\phi_v$ by $|\cdot|^\delta$, and $\Sym^{n-1}$ turns
this into a twist by $|\cdot|^{(n-1)\delta}$. So the parameter of
$\Pi_{n,v}$ is $\Sym^{n-1}\circ\phi_v$ twisted by $|\cdot|^c$. (With the
opposite convention for Artin maps all parameters are replaced by their
contragredients, which does not affect boundedness below.) Passage between Weil--Deligne representations and representations
of $W_{F_v}\times\SL_2(\C)$ is compatible with $\Sym^{n-1}$, as with the
tensor products in the proof of Proposition~\ref{prop:ksproduct}. Since
$\Sym^{n-1}$ is an algebraic representation of $\GL_2(\C)$, the group
$\Sym^{n-1}(\phi_v(W_{F_v}))$ is bounded. The central character of
$\Pi_n\otimes|\det|^{-c}$ has local parameter
$\det(\Sym^{n-1}\circ\phi_v)=(\det\phi_v)^{n(n-1)/2}$, which is bounded. So
it is unitary at every place and hence unitary, and
$\Pi_n\otimes|\det|^{-c}\in\cA_n$. Its components have bounded parameters,
so by the same criterion it is tempered at every place. Unitary twists
preserve temperedness.
\end{proof}

For $n=2$ this is Corollary~\ref{cor:GL2totallyreal}. The result of
\cite{NTHilb} gives the cuspidal lift for every $n\ge2$. Forms with complex
multiplication are dihedral; Corollary~\ref{cor:degree3} also covers them in
degree two. For $n>2$ their symmetric powers exist only as isobaric,
non-cuspidal representations \cite[\S1, footnote 1]{NTHilb}.

For $F=\Q$, Corollary~\ref{cor:symhilbert} concerns the unitary normalizations of the cuspidal representations
attached to holomorphic newforms
of weight $k\ge2$ without complex multiplication. In that case the cuspidal
automorphy of all their symmetric powers was proved by Newton and Thorne \cite{NT21a,NT21b}, the second paper removing the hypothesis of the
first that no local component is supercuspidal; \cite{NTHilb} gives a new
proof even for $F=\Q$. Temperedness at every place is the case $F=\Q$ of
Corollary~\ref{cor:symhilbert}; at the primes not dividing the level it is also immediate from
Deligne's theorem \cite[\S8]{DeWeil}. 

In weight one, with $\rho_f$ the representation $\rho$ of Example~\ref{ex:weightone}, $\Sym^{n-1}\rho_f$ is an Artin representation, possibly
reducible. No automorphy result for it is used here. If the projective image
of $\rho_f$ is not icosahedral, its image is solvable, and
Corollary~\ref{cor:solvableartin} gives temperedness at every finite place for
any cuspidal representation matching an irreducible constituent, whenever one
exists.

\begin{corollary}\label{cor:GL2CMstable}
Let $E$ be an imaginary CM field with maximal totally real subfield $E^+$ and
complex conjugation $c$. Let $\Pi\in\cA_2$ over $E$ with $\Pi^c\simeq\Pi$ and
$\Pi\otimes|\det|^\delta$ regular C-algebraic for some $\delta\in\{0,\tfrac12\}$.
Then $\Pi$ and all its unitary twists are tempered at every place.
\end{corollary}
\begin{proof}
By \cite[Ch.~III, Theorem 4.2(d), p.~202]{AC}, applied with $\ell=2$ to the
cuspidal $c$-stable $\Pi$, there is a cuspidal $\pi^+$ of $\GL_2(\A_{E^+})$
(unitary, since cuspidal representations in \cite[Ch.~III, \S4]{AC} are cuspidal
unitary, Definition~4.1)
lifting to $\Pi$; the lift is strong by \cite[Ch.~III, Theorem 5.1,
p.~212]{AC}. Comparing Hecke eigenvalues at almost all places and using strong
multiplicity one for characters, the central characters satisfy
$\omega_\Pi=\omega^+\circ N_{E/E^+}$. If $|\omega^+|=|\cdot|^a$ then
$|\omega_\Pi|=|\cdot|_E^{a}$, so $a=0$ and $\pi^+\in\cA_2$ over $E^+$.

Let $v$ be a real place of $E^+$ and $w$ the complex place above it. By
\cite[Ch.~I, \S7, p.~71]{AC}, read through \cite[Ch.~III, Definition 1.2,
p.~199]{AC}, the lift of a generalized principal series of $\GL_2(\R)$ (these
include the discrete series) with parameter $\phi^+_v$ is the representation
of $\GL_2(\C)$ induced from the restriction of $\phi^+_v$ to $W_\C=\C^\times$, and
$\Pi_w$ is a constituent of it, so it has the infinitesimal character of that
restriction. If $\phi^+_v=\xi_1\oplus\xi_2$ with characters $\xi_i$ of $\R^\times$,
the restriction is $(z\bar z)^{s_1}\oplus(z\bar z)^{s_2}$. Regular
C-algebraicity of $\Pi\otimes|\det|^\delta$ at $w$, read through the
infinitesimal character $(\{s_1+\delta,s_2+\delta\},\{s_1+\delta,s_2+\delta\})$ of
$\Pi_w\otimes|\det|^\delta$ as in the convention (the parameter of $\Pi_w$ itself
need not be the restriction of $\phi^+_v$ when this principal series is
reducible), forces $s_1-s_2\in\Z\setminus\{0\}$,
so $|\Re(s_1-s_2)|\ge1$. But $\pi^+_v$ is a generic unitary component of $\pi^+\in\cA_2$,
so its exponents $\Re s_i$ (the $t_i$ of \eqref{eq:strict}) satisfy $|\Re s_i|<\tfrac12$, whence $|\Re(s_1-s_2)|<1$, a contradiction. Hence $\phi^+_v=\operatorname{Ind}_{W_\C}^{W_\R}\chi$
with $\chi(z)=z^p\bar z^q$, $p\ne q$. The principal series of $\GL_2(\C)$ induced
from $\chi,\chi^c$ is then irreducible, since $\chi/\chi^c=(z/\bar z)^{p-q}$ is not
of the form $z^a\bar z^b$ with $a,b$ both positive or both negative integers, so
$\phi^+_v|_{W_\C}=\chi\oplus\chi^c$ is the parameter of $\Pi_w$. The condition of \cite[Definition 2.1]{ST} on
$\phi|_{W_\C}$ is therefore the same for $\pi^+\otimes|\det|^\delta$ at $v$ as for
$\Pi\otimes|\det|^\delta$ at $w$, and regularity holds since $p\ne q$. So
$\pi^+\otimes|\det|^\delta$ is regular C-algebraic, and $\pi^+$ is tempered at
every place by Corollary~\ref{cor:GL2totallyreal}.

At a finite place $v$ of $E^+$ let $w\mid v$. Since $\pi^+\not\simeq\pi^+\otimes\eta$
by \cite[Ch.~III, Theorem 4.2(d), p.~202]{AC}, the uniqueness in
\cite[Ch.~III, Theorem 4.2(a), p.~202]{AC} identifies $\Pi$ with the base change
of $\pi^+$ in Proposition~\ref{prop:splitdescent}. As $\pi^+_v$ is tempered,
Proposition~\ref{prop:splitdescent} (for $v$ split) and
Proposition~\ref{prop:descent} (for $v$ inert or ramified) show that $\Pi_w$ is
tempered.
The infinite places follow from Proposition~\ref{prop:archall}. Unitary
twists of tempered representations are tempered.
\end{proof}

By the proof, the representations of this corollary are exactly the cuspidal
base changes to $E$ of the forms of Corollary~\ref{cor:GL2totallyreal}, and the
corollary is a formal consequence of that one. Since
$\Pi^\vee\simeq\Pi^c\otimes((\omega^+)^{-1}\circ N_{E/E^+}\circ\det)$ and
Lemma~\ref{lem:GL2sign} applied to $\pi^+$ gives a uniform sign, it is also a
case of Corollary~\ref{cor:CMpolarized}; the point is that the hypothesis
$\Pi^c\simeq\Pi$ already suffices. Unlike Theorem~\ref{thm:bianchi}, the weight
may vary from one complex place to another.

The hypothesis $\Pi^c\simeq\Pi$ can be relaxed to conjugation-stability up to a
twist of odd order.

\begin{corollary}\label{cor:GL2CMtwist}
Let $E$, $E^+$, $c$ be as in Corollary~\ref{cor:GL2CMstable}, and let
$\Pi\in\cA_2$ over $E$ with $\Pi\otimes|\det|^\delta$ regular C-algebraic for
some $\delta\in\{0,\tfrac12\}$. Suppose $\Pi^c\simeq\Pi\otimes(\chi\circ\det)$ for a
Hecke character $\chi$ of $E$ of finite odd order $n$. Then $\Pi$ and all its
unitary twists are tempered at every place.
\end{corollary}
\begin{proof}
Applying $c$ to the hypothesis gives
$\Pi\simeq\Pi^{cc}\simeq\Pi^c\otimes(\chi^c\circ\det)\simeq\Pi\otimes(\chi\chi^c\circ\det)$.
Comparing central characters gives $(\chi\chi^c)^2=1$, and $\chi\chi^c$ has order
dividing the odd number $n$, so $\chi\chi^c=1$, that is, $\chi^c=\chi^{-1}$. Put $\mu=\chi^{(n+1)/2}$, a Hecke character of finite order.
Then $\mu^c=\chi^{-(n+1)/2}$ and
\[
 (\Pi\otimes(\mu\circ\det))^c\simeq\Pi\otimes(\chi^{(1-n)/2}\circ\det)
 =\Pi\otimes(\mu\chi^{-n}\circ\det)=\Pi\otimes(\mu\circ\det).
\]
A character of finite order of $\C^\times$ is trivial, since $\C^\times$ is
connected. So $\mu$ is trivial at every complex place, and $\Pi\otimes\mu$ has the
same archimedean components as $\Pi$. Hence $\Pi\otimes\mu\in\cA_2$ satisfies the
hypotheses of Corollary~\ref{cor:GL2CMstable} and is tempered at every place, together
with all its unitary twists. Since $\mu$ is unitary,
$\Pi=(\Pi\otimes\mu)\otimes(\mu^{-1}\circ\det)$ and every unitary twist of $\Pi$
are among these.
\end{proof}

For a character $\chi$ of even order this twisting argument needs a solution of
$\mu/\mu^c=\chi$ with $\mu$ unitary and with $\mu_w$ preserving regular C-algebraicity up to
$|\det|^{\delta'}$ at every complex place $w$ (for instance $\mu_w=1$); such a
$\mu$ forces $\chi|_{\A_{E^+}^\times}=1$, which is automatic for odd order but can
fail for even order. The adjoint
lift avoids this, and gives the conclusion for every $\chi$.

\begin{corollary}\label{cor:GL2CMadjoint}
Let $E$ be an imaginary CM field with complex conjugation $c$, and let
$\Pi\in\cA_2$ over $E$ with $\Pi\otimes|\det|^\delta$ regular C-algebraic for
some $\delta\in\{0,\tfrac12\}$. Suppose $\Pi^c\simeq\Pi\otimes(\chi\circ\det)$
for some idele class character $\chi$ of $E$. Then $\Pi$ and all its unitary
twists are tempered at every place.
\end{corollary}
\begin{proof}
The infinite places are covered by Proposition~\ref{prop:archall}. If $\Pi$
has a nontrivial self-twist, Corollary~\ref{cor:degree3} applies. Assume it has
none. For each place $v$ let $\phi_v$ be the parameter of $\Pi_v$ and
$\operatorname{Ad}(\Pi_v)$ the representation of $\GL_3(E_v)$ attached to
$\operatorname{Ad}\circ\phi_v$, and put
$A=\operatorname{Ad}(\Pi)=\bigotimes_v\operatorname{Ad}(\Pi_v)$. By
the theorem of Gelbart and Jacquet \cite{GJ}, in the form restated in
\cite[Introduction]{KS}, $A$ is a cuspidal
automorphic representation of $\GL_3(\A_E)$, since $\Pi$ has no nontrivial
self-twist, that is, is not monomial (a self-twist character is quadratic by
the central character). Its central character is trivial, so $A\in\cA_3$. The
representation $\operatorname{Ad}\circ\phi$ of a two-dimensional $\phi$ is
self-dual and does not change when $\phi$ is twisted by a character. Hence at
almost all places the Satake parameters of $A^\vee$ and of
$A^c=\operatorname{Ad}(\Pi^c)=\operatorname{Ad}(\Pi\otimes\chi)$ equal those of
$A$, and strong multiplicity one for cuspidal representations
\cite[Theorem 4.4]{JSII} gives
$A^\vee\simeq A\simeq A^c$.

At a complex place $w$ write the parameter of $(\Pi\otimes|\det|^\delta)_w$,
restricted to $\C^\times$, as $z^{a_1}\bar z^{b_1}\oplus z^{a_2}\bar z^{b_2}$, with
$a_1\ne a_2$, $b_1\ne b_2$ and all exponents in $\tfrac12+\Z$. The adjoint is
unchanged by the twist $|\det|^\delta$, so the parameter of $A_w$ restricts to
$z^{a_1-a_2}\bar z^{b_1-b_2}\oplus1\oplus z^{a_2-a_1}\bar z^{b_2-b_1}$. The
exponents $\{a_1-a_2,0,a_2-a_1\}$ and $\{b_1-b_2,0,b_2-b_1\}$ are integers,
that is, congruent to $(3-1)/2$ modulo $\Z$, and distinct. So $A$ is regular
C-algebraic and conjugate self-dual, and by Theorem~\ref{thm:CM} it is
tempered at every finite place.

Let $v$ be finite. By the criterion after \eqref{eq:blocks}, $\phi_v$ is
bounded if and only if $\Pi_v$ is tempered, and likewise for $A_v$. If $\Pi_v$
were not tempered, then, being generic and unitary with unitary central
character, it would be $\mu|\cdot|^x\times\mu|\cdot|^{-x}$ with $x>0$ and
$\mu$ unitary, so that $\phi_v$ restricted to $W_{E_v}$ is
$\mu|\cdot|^x\oplus\mu|\cdot|^{-x}$. Then $\operatorname{Ad}\circ\phi_v$
contains $|\cdot|^{2x}$ and is unbounded, so $A_v$ would not be tempered.
Hence $\Pi_v$ is tempered. Unitary twists preserve the absolute values of
matrix coefficients.
\end{proof}

\emph{Automorphic induction gives nothing new.} Let $L\subset E$ be an imaginary
CM subfield with $[E:L]=2$, let $g$ generate $\operatorname{Gal}(E/L)$, and let
$\Pi\in\cA_2$ over $E$, with $\Pi\otimes|\det|^\delta$ regular C-algebraic and
$\Pi\not\simeq\Pi^g$. Let $\pi$ be the cuspidal representation of
$\GL_4(\A_L)$ lifting to $\Pi\times\Pi^g$ \cite[Ch.~III, Theorem 4.2(e)]{AC}. At a
complex place $v$ of $L$, which splits in $E$, $\pi\otimes|\det|^\delta$ is
regular only if the exponent sets of $\Pi\otimes|\det|^\delta$ at the two places
of $E$ above $v$, read through compatible embeddings $\tau$ and $\tau\circ g$, are
disjoint. A polarization $\pi^\vee\simeq\pi^{c_L}\otimes(\chi\circ N_{L/L^+}\circ\det)$
amounts to $\Pi^\vee\simeq\Pi^c\otimes\chi'$ or $\Pi^\vee\simeq\Pi^{cg}\otimes\chi'$,
with $\chi'=\chi\circ N_{E/L^+}$. In the first case
$\Pi^c\simeq\Pi\otimes(\omega_\Pi^{-1}\chi'^{-1}\circ\det)$, since
$\Pi^\vee\simeq\Pi\otimes(\omega_\Pi^{-1}\circ\det)$, so
Corollary~\ref{cor:GL2CMadjoint} applies. In the second, the component of
$\Pi^{cg}$ at the place of $\tau$, read through $\tau$, is that of $\Pi$ at the
place of $\tau\circ g$, read through the conjugate embedding
$\overline{\tau\circ g}$, which interchanges the exponents $a$ and $b$. Since the
archimedean components of $\Pi$ are tempered (Proposition~\ref{prop:archall}), so that $b=2\delta-a$, and since $\chi'$ has the same archimedean component
$(z\bar z)^s$ at both places above $v$, comparing exponents forces $s=0$ and the
two exponent sets to coincide, contradicting regularity. So a regular C-algebraic polarized $\pi$
arises only from forms already covered by Corollary~\ref{cor:GL2CMadjoint}.
For $L=E^+$, so $g=c$, a polarization $\pi^\vee\simeq\pi\otimes(\chi\circ\det)$
amounts to $\Pi^\vee\simeq\Pi^c\otimes\chi'$, covered by
Corollary~\ref{cor:GL2CMadjoint}, or $\Pi^\vee\simeq\Pi\otimes\chi'$; in the latter
$\omega_\Pi^{-1}=\chi'$ is $c$-invariant, which at each complex place forces
$a_1+a_2=2\delta$, so the exponents $\{a_1,2\delta-a_1,a_2,2\delta-a_2\}$ of
$\pi\otimes|\det|^\delta$ repeat and $\pi$ is not regular.

\emph{What the methods above leave.} A cohomological $\Pi\in\cA_2$ over an imaginary CM field
with no nontrivial self-twist, with $\Pi^c\not\simeq\Pi\otimes(\chi\circ\det)$
for every idele class character $\chi$, and not a solvable base change of a form
treated above is reached by \cite{BCGNT} and Caraiani's theorem only in
parallel weight (Theorem~\ref{thm:bianchi}). The tensor
product with an auxiliary $c$-stable form would need the $\GL_2\times\GL_2$
transfer with local compatibility at every finite place, which is not available
here (see the discussion of $\GL_2\times\GL_2$ after Proposition~\ref{prop:ksproduct}).
Such forms, in every weight, are nevertheless covered by Theorem~\ref{thm:GL2CMall}, which
rests on \cite{Mat}.

\emph{The conjugate tensor product is never regular.} Let $\Pi\in\cA_m$ over $E$ with
$m\ge2$ and $\Pi\otimes|\det|^\delta$ regular C-algebraic. One might try to reach
the non-$c$-stable case through $\Pi\boxtimes\Pi^c$ on $\GL_{m^2}$, which is
$c$-stable. This cannot be done with the polarized theorems. Let $w$ be a complex
place, and identify $E_w=\C$ so that $c$ acts as complex conjugation; then
$c(w)=w$. Write the parameter of $(\Pi\otimes|\det|^\delta)_w$ as
$\bigoplus_i z^{a_i}\bar z^{b_i}$, with real exponents (in
$\tfrac{m-1}2+\Z$ in the normalization of the convention before Theorem~\ref{thm:CM}). By Proposition~\ref{prop:archall}, $\Pi_w$ is
tempered, so the characters $z^{a_i}\bar z^{b_i}|z|_\C^{-\delta}$ are unitary and
$a_i+b_i=2\delta$ for every $i$. The parameter of $\Pi^c_w=\Pi_w\circ c$ is the
conjugate $\bigoplus_j z^{b_j}\bar z^{a_j}|z|_\C^{-\delta}$. So the tensor product
contains $z^{a_i+b_i}\bar z^{a_i+b_i}|z|_\C^{-2\delta}=1$ for each of the $m$ indices
$i$. This character occurs with multiplicity at least $m\ge2$, and the same holds
after any twist by $|\det|^{s}$. Hence no regular C-algebraic representation, up
to such a twist, has the components $\Pi_w\otimes\Pi^c_w$ at $w$.

\subsection{Functorial products and fields neither totally real nor CM}\label{c27:products}

\sectionopening{In this subsection, we pass temperedness through the
Kim--Shahidi products (Proposition~\ref{prop:ksproduct}), summarize the
special cases of Subsections~\ref{c27:cm}--\ref{c27:gltwo}, and record
what holds for $\GL_2$ over fields that are neither totally real nor CM
(Lemma~\ref{lem:CMsub}, Proposition~\ref{prop:mixedfield}).}

Temperedness also passes, place by place, through functorial lifts
known to be compatible with the local correspondence at every place.
This can give cuspidal examples with non-regular infinitesimal character,
to which Theorem~\ref{thm:CM} does not apply.

\begin{proposition}\label{prop:ksproduct}
Let $\pi_1\in\cA_2$ and $\pi_2\in\cA_3$ over a number field $F$, and let
$\bpi$ be the automorphic representation $\pi_1\boxtimes\pi_2$ of
$\GL_6(\A_F)$ of \cite[Theorem A]{KS}, whose local components are
$\bpi_v\simeq\pi_{1,v}\boxtimes\pi_{2,v}$ at every place. Here
$\pi_{1,v}\boxtimes\pi_{2,v}$ corresponds to $\phi_{1,v}\otimes\phi_{2,v}$
under the local correspondence. If $\pi_1$ and $\pi_2$ are tempered at a
place $v$, finite or infinite, so is $\bpi_v$. Here $\bpi$ need not be cuspidal.
\end{proposition}
\begin{proof}
Write $\eta_{i}$ for the representation of $W_{F_v}\times\SL_2(\C)$
attached to $\phi_{i,v}$. By \cite[Proposition 4.3.7(2)]{W} each
$\eta_i(W_{F_v})$ is bounded. The Weil--Deligne representation
$(r_1\otimes r_2,N_1\otimes1+1\otimes N_2)$ corresponds to
$\eta_1\otimes\eta_2$. Indeed $r_i(w)=\eta_i(w,\mathrm{diag}(|w|^{1/2},|w|^{-1/2}))$
and $N_i$ is the image of the standard nilpotent element, and both
constructions are compatible with tensor products. Hence the image of
$W_{F_v}$ is bounded, and \cite[Proposition 4.3.7(2)]{W} again shows
that $\bpi_v$ is tempered. At an infinite place there is no auxiliary
$\SL_2$. The parameters $\phi_{i,v}$ of $W_{F_v}$ have bounded image by
the criterion recalled after \eqref{eq:blocks}, hence so does
$\phi_{1,v}\otimes\phi_{2,v}$, and the same criterion, which by the Langlands classification
\cite[Theorems 1, 2, 4 and 5]{K} holds for every irreducible admissible
representation of $\GL_6(F_v)$, not only for components of cuspidal
representations, shows that $\bpi_v$ is tempered. The identification of
$\bpi_v$ at every place, the infinite places and the places above $2$
included, is the content of \cite[Theorem A and Theorem 5.1]{KS}, where
$\pi_1\boxtimes\pi_2$ is defined in the introduction as
$\bigotimes_v(\pi_{1,v}\boxtimes\pi_{2,v})$ with local factors attached by the
local Langlands correspondence (Harris--Taylor, Henniart, Langlands); compare
the strong lift of \cite[Definition 3.3]{KS}. In one configuration above $2$ (an extraordinary supercuspidal
$\pi_{1,v}$ and a supercuspidal $\pi_{2,v}$ attached to a nonnormal cubic
extension) it rests on the appendix by Bushnell and Henniart there.
\end{proof}

For instance, if $\pi_1,\pi_2$ satisfy the hypotheses of
Theorem~\ref{thm:totallyreal}, then $\bpi$ is tempered at every
place. By \cite[Theorem A]{KS} it is induced from unitary cuspidal
representations. Since the parameter of $\bpi_v$ is the direct sum of those of the components
of the cuspidal constituents $\sigma_i$, each $\sigma_i$ is then tempered at
every place; in particular, when $\bpi$ is cuspidal it is a cuspidal
representation tempered at every place. Its
infinitesimal character at infinity is the sum multiset of those of
$\pi_1$ and $\pi_2$. This multiset has repeated entries in many cases,
for example when two archimedean entries $y_1,y_2$ of $\pi_2$ satisfy
$y_1-y_2=x_1-x_2$, where $x_1,x_2$ are the two entries of $\pi_1$. The proposition proves nothing
for cusp forms that are not such products.

For $\GL_2\times\GL_2$ the analogous transfer is less complete.
\cite[Theorem M, \S3, p.~54]{Ra00} gives an isobaric $\pi\boxtimes\pi'$ on $\GL_4$
whose standard $L$- and $\varepsilon$-factors at every finite place equal the
pair factors of $(\pi_v,\pi'_v)$; with strong multiplicity one for isobaric
representations, and Lemma~\ref{lem:globalize} in degree one to realize every
local character globally, the same holds for all character twists. For tempered $\pi_v,\pi'_v$ the twisted pair factors have poles only on
$\Re s\in\{0,-\tfrac12,-1\}$. Comparing exact pole locations therefore excludes
every non-tempered piece of $(\pi\boxtimes\pi')_v$ of the form $\chi|\cdot|^{\pm t}$
on $\GL_1$ (a twist by $\chi^{-1}$ gives a pole at $\Re s=t>0$; this also
disposes of any block on $\GL_3$ with nonzero exponent, since by
\eqref{eq:strict} it is accompanied by a block on $\GL_1$ with nonzero
exponent) and of the form $(\mathrm{St}\otimes\mu)|\det|^{\pm t}$ (a twist by
$\mu^{-1}$ gives poles at $\Re s=-\tfrac12\pm t$, and these lie outside
$\{0,-\tfrac12,-1\}$ because $0<t<\tfrac12$: the exponents of
$(\pi\boxtimes\pi')_v$ are those of the local components of its unitary
cuspidal isobaric constituents, to which \eqref{eq:strict} applies). It does not exclude pieces
$\tau|\det|^{\pm t}$ with $\tau$ supercuspidal on $\GL_2$, whose twisted standard
factors are identically one; the product of the twisted $\varepsilon$-factors of
such a pair, $\varepsilon(s+t,\tau\otimes\chi,\psi)\varepsilon(s-t,\tau\otimes\chi,\psi)$, does not
depend on $t$ either, since $\varepsilon(s,\tau\otimes\chi,\psi)$ is a constant times an
exponential in $s$. An
identification of the local components with the tensor product under the local
correspondence would close this gap; we do not use one.

\begin{example}\label{ex:deligne}
Let $F=\Q$ and let $\bpi\in\cA_2$ be generated by a holomorphic newform of
weight $k\ge2$, with central character $\omega$. At almost all primes
the Satake parameters of $\bpi^\vee$ are $\{\alpha^{-1},\beta^{-1}\}$, and
those of $\bpi\otimes(\omega^{-1}\circ\det)$ are
$\{\alpha/\alpha\beta,\beta/\alpha\beta\}$, the same set. By strong
multiplicity one \cite[Ch.~III, (2.4), p.~200]{AC},
$\bpi^\vee\simeq\bpi\otimes(\omega^{-1}\circ\det)$. There is one real place,
so the sign condition is empty. At infinity $\bpi_\infty$ is the discrete
series with infinitesimal character $\{(k-1)/2,(1-k)/2\}$. It is regular
since $k\ge2$, and the hypothesis at infinity holds with $\delta=0$ for
even $k$ and $\delta=\tfrac12$ for odd $k$, with
$\lambda=(k/2-1+\delta,1-k/2+\delta)$. Theorem~\ref{thm:totallyreal} therefore
gives temperedness at every prime, including the primes dividing the level.
This is not an independent proof of Deligne's estimate, since the ingredient
\cite{Caraiani} rests on the cohomology of Shimura varieties.
\end{example}

For arbitrary $\bpi\in\cA_m$ of degree $m\ge2$ the all-place estimates
of \cite[\S4.4, (11)]{BB} and \cite[Definition 1 and Theorem 1]{BB11}
give the bounds
\[
 r_v(\bpi)\le \frac12-\frac1{m^2+1},\qquad
 r_v(\bpi)\le
 \begin{cases}
       7/64 &m=2,\\
       5/14 &m=3,\\
       9/22 &m=4 .
 \end{cases}
\]
As noted under \emph{Known general bounds}, these concern the real twists of
tempered inducing data in \eqref{eq:blocks}. They apply over a general number
field and give \eqref{eq:bound} at every spherical finite place.

\textbf{Summary of the special cases.} At the infinite places,
Proposition~\ref{prop:archall} gives temperedness for every cuspidal representation with unitary central
character that is regular C-algebraic up to a half-integral twist, over
any number field, so for these only the finite places are in question.
Theorem~\ref{thm:CM},
Theorem~\ref{thm:totallyreal} and Corollary~\ref{cor:CMpolarized} give
temperedness at every place for unitary twists of polarized cuspidal
representations, over totally real and imaginary CM fields, with the
polarizing character of constant sign at the real places of $F$,
respectively $F^+$, and with infinitesimal
characters regular and algebraic up to a common half-integral shift.

By Lemma~\ref{lem:GL2sign} and Corollary~\ref{cor:GL2totallyreal} this covers
the unitary normalizations of all regular algebraic cuspidal representations
of $\GL_2$ over totally real fields. Corollary~\ref{cor:symhilbert} adds, from
\cite{NTHilb}, the unitary normalizations of all symmetric power lifts of
those without complex multiplication, in every degree.

Proposition~\ref{prop:ksproduct} adds, at every place, the Kim--Shahidi
products $\pi_1\boxtimes\pi_2$ (isobaric sums of unitary cuspidal representations by \cite[Theorem A]{KS}) of such
a $\GL_2$ representation $\pi_1$ with a $\GL_3$ representation $\pi_2$ covered
by Theorem~\ref{thm:totallyreal} or Corollary~\ref{cor:symhilbert}; in general
it gives temperedness at each place where both factors are tempered. The polarized cases and their $\GL_2$ and $\GL_2\times\GL_3$ applications
rest on the Galois-theoretic ingredient of \cite{Caraiani}; Proposition~\ref{prop:archall}
uses only \cite{ST}. Theorem~\ref{thm:GL2CMall} adds, from \cite{Mat}, unitary twists of all
regular algebraic cuspidal representations of $\GL_2$ over imaginary CM fields,
of arbitrary weights and not necessarily polarized, at every place.
Theorem~\ref{thm:bianchi} gives the parallel-weight case from \cite{BCGNT},
including all regular algebraic ones over imaginary quadratic fields. Corollary~\ref{cor:GL2CMstable} treats the
$c$-stable regular algebraic cuspidal representations of $\GL_2$ over imaginary
CM fields, of arbitrary weights, by descent to $E^+$; they are also a special
case of Corollary~\ref{cor:CMpolarized}, and both routes rest on \cite{Caraiani}.

Corollary~\ref{cor:GL2CMadjoint}, through the adjoint lift and
Theorem~\ref{thm:CM}, extends this to forms with $\Pi^c\simeq\Pi\otimes\chi$ for
any idele class character $\chi$ (for $\chi$ of finite odd order also
Corollary~\ref{cor:GL2CMtwist}); automorphic induction to a quadratic subfield
gives nothing further. These three results, proved without \cite{Mat}, are special cases of
Theorem~\ref{thm:GL2CMall}. With Proposition~\ref{prop:ksproduct}, Theorem~\ref{thm:GL2CMall}
also gives the $\GL_2\times\GL_3$ products $\pi_1\boxtimes\pi_2$ at every
place where $\pi_2$ is tempered, when $\pi_1$ is such a form.

Separately, without any
condition at infinity, Proposition~\ref{prop:descent},
Corollary~\ref{cor:solvabledescent} and Proposition~\ref{prop:tower} show
that temperedness at finite places descends along solvable Galois
extensions. As a consequence, at the finite places, Corollary~\ref{cor:selftwist} treats
representations with a self-twist when $m=\ell$, dihedral
Maass forms included. For $m=2$, the first assertion of Corollary~\ref{cor:degree3} gives the
dihedral forms at every place, the infinite places included; the rest of that
corollary is a sufficient criterion.
Corollary~\ref{cor:selftwist} reduces $m>\ell$ to the Galois conjugates of a cusp
form on $\GL_{m/\ell}(\A_E)$. For $E$ imaginary CM and $m=2\ell$ this gives the
self-twisted forms attached by \cite[Ch.~III, Theorem 4.2(e)]{AC} to
representations as in Theorem~\ref{thm:GL2CMall}, and for $E$ totally real
those attached to representations as in Corollary~\ref{cor:GL2totallyreal},
in both cases with $\Pi_1\not\simeq\Pi_1^\sigma$.
More generally
Proposition~\ref{prop:tower} combines with Theorems~\ref{thm:totallyreal}
and~\ref{thm:GL2CMall} and Corollaries~\ref{cor:CMpolarized}
and~\ref{cor:GL2totallyreal}. Finally
Corollary~\ref{cor:solvableartin} with Example~\ref{ex:weightone} treats
representations attached to Artin representations of solvable image. The
descent results give temperedness at the finite places only, and at every
place for regular algebraic forms by Proposition~\ref{prop:archall}.

The preceding arguments can be compared with Theorem~B. In degrees two
and three that theorem supplies every finite place, even for Maass forms.
Proposition~\ref{prop:archall} then gives all places for regular algebraic
forms up to the indicated twists, including over fields of mixed signature.
The next results isolate what can be obtained without the Iwahori theorem
or the crossing bounds.

\begin{lemma}\label{lem:CMsub}
A subfield $K$ of a CM field $L$ is totally real or CM.
\end{lemma}
\begin{proof}
Let $c$ be the nontrivial automorphism of $L$ over its maximal totally real
subfield $L^+$. For every embedding $\tau\colon L\to\C$ we have
$\bar\tau=\tau\circ c$: both restrict to the same real embedding of $L^+$, and
$\bar\tau\ne\tau$ since $L$ is totally imaginary. Let $x\in K$ and $y=c(x)$.
If $\tau,\tau'$ are two embeddings of $L$ with the same restriction $\sigma$
to $K$, then $\tau(y)=\overline{\tau(x)}=\overline{\sigma(x)}=\tau'(y)$. So
all conjugates of $y$ over $K$ coincide (the embeddings of $K(y)$ extending
$\sigma$ are restrictions of such $\tau$, and $K(y)/K$ is separable), and
$y\in K$. Thus $c(K)=K$ and
$\bar\sigma=\sigma\circ c|_K$ for every embedding $\sigma$ of $K$. If $c|_K$ is
trivial, every embedding of $K$ is real. Otherwise every embedding of $K$ is
non-real, and the fixed field $K^{c}$, of index two in $K$, is totally real.
So $K$ is CM.
\end{proof}

\begin{proposition}\label{prop:mixedfield}
Let $F$ be a number field that is neither totally real nor CM, and let
$\bpi\in\cA_2$ with $\bpi\otimes|\det|^\delta$ regular C-algebraic for some
$\delta\in\{0,\tfrac12\}$.
\begin{enumerate}
\item[(i)] $\bpi$ and its unitary twists are tempered at every infinite place.
\item[(ii)] $\bpi_v$ is tempered for all finite $v$ outside a set of places
  of upper Dirichlet density at most $1/35$.
\item[(iii)] If $\bpi$ has a nontrivial self-twist, it is tempered at every
  place.
\item[(iv)] Let $K\subset F$ be totally real or CM with $F/K$ solvable Galois,
  and suppose $\bpi$ is a constituent of the iterated base change, along
  cyclic steps of prime degree, of some $\bpi_K\in\cA_2$ over $K$ that is
  tempered at all finite places (for instance one covered by
  Corollary~\ref{cor:GL2totallyreal} or Theorem~\ref{thm:GL2CMall}). Then
  $\bpi$ is tempered at every place.
\end{enumerate}
The finite-place part of (iv) needs neither the hypothesis on $F$ nor
algebraicity. Assertions (ii) and (iii) hold for every $\bpi\in\cA_2$ over every number
field.
\end{proposition}
\begin{proof}
(i) is Proposition~\ref{prop:archall}. (ii): by the theorem of Kim and Shahidi \cite[Theorem 4.1, p.~187, and p.~178]{KS02}, for every
$\bpi\in\cA_2$ over every number field the set $T$ of finite places where
$\bpi_v$ is tempered has lower Dirichlet density at least $34/35$;
since the finite places have Dirichlet density $1$, the complement of $T$ has
upper Dirichlet density at most $1/35$. This uses no algebraicity. (iii) is the first assertion of
Corollary~\ref{cor:degree3}. For (iv), let $K=F_0\subset\cdots\subset F_r=F$ be cyclic steps of prime
degree. Since the lift of a product is the product of the lifts (first lines
of the proof of Proposition~\ref{prop:tower}), the cuspidal constituents over
$F_i$ are those of the base changes of the constituents over $F_{i-1}$. We show
by induction on $i$ that every cuspidal constituent over
$F_i$ is tempered at all finite places. Let $\sigma$ be such a constituent
over $F_{i-1}$. By Propositions~\ref{prop:splitdescent}
and~\ref{prop:descent} (forward direction,
\cite[Ch.~I, Theorem 6.2(a)]{AC}), its base change
$\tau_1\times\cdots\times\tau_k$ is tempered at every finite place $w$, and
its component there is the irreducible representation induced from the
$\tau_{j,w}$. Write each $\tau_{j,w}$ as a product of $Q(\Delta)$ with
unlinked segments \cite[(2.4.4)]{W}. The irreducible induced representation is
then the product of all these $Q(\Delta)$, and by uniqueness of the segment
data it is tempered only if every segment is centred at $0$
\cite[(2.3.7)--(2.3.8)]{W}. So each $\tau_{j,w}$ is tempered. The infinite
places are (i).
\end{proof}

\emph{What the methods of this section cannot give over such $F$.}
The results above that are specific to regular algebraic forms all rest on
a temperedness theorem over a totally real or CM field $L$ (Caraiani,
Matsumoto), carried down a solvable tower by Proposition~\ref{prop:tower},
which forces $F\subset L$, or up one as in (iv), which needs $F$ to be solvable
Galois over a totally real or CM subfield and $\bpi$ to come from there. By
Lemma~\ref{lem:CMsub} no such $L$ contains $F$;
in particular, for a CM field $E$ the compositum $FE$ is never CM. Thus the CM theorem alone cannot give the desired descent from $FE$.
The descent results that need no
algebraicity, Corollaries~\ref{cor:selftwist} and~\ref{cor:solvableartin},
apply over $F$ as over any number field; on $\GL_2$ the regular algebraic
forms among those of Corollary~\ref{cor:selftwist} are dihedral, and are
covered by (iii), while those of Corollary~\ref{cor:solvableartin} are not
regular algebraic. Beyond (i)--(iv) our results give nothing at the finite places of
$F$ that is specific to regular algebraic forms: assertion (ii) is the bound
for all of $\cA_2$.

\subsection{Degree three and higher}\label{c27:higher}

\sectionopening{In this subsection, we record what the results of
Subsections~\ref{c27:cm}--\ref{c27:products} give in degree three over $\Q$,
show that trace bounds $|a_v|\le b$ force temperedness only for $b\le1$
(Lemma~\ref{lem:GL3nontemp}), restate temperedness through Galois
representations (Proposition~\ref{prop:GL3galois}), and discuss degree at
least four.}

\emph{Degree three over $\Q$.} For $\bpi\in\cA_3$ over $\Q$ the results
above give the following. If $\bpi\otimes|\det|^\delta$ is regular
C-algebraic for some $\delta\in\{0,\tfrac12\}$ and $\bpi^\vee\simeq
\bpi\otimes(\chi\circ\det)$ for a unitary idele class character $\chi$, then
$\bpi$ is tempered at every place by Theorem~\ref{thm:totallyreal}, the sign
condition being vacuous over $\Q$, which has a single real place; this includes, by
Corollary~\ref{cor:symhilbert} with $n=3$, the unitary normalizations of the
symmetric square lifts of regular algebraic cuspidal representations of
$\GL_2$ without complex multiplication. If $\bpi\simeq\bpi\otimes(\eta\circ\det)$
for a nontrivial cubic character $\eta$, then $\bpi$ is tempered at every
finite place by Corollary~\ref{cor:selftwist} with $m=\ell=3$, $E/\Q$ being
the cyclic cubic field cut out by $\eta$. For regular algebraic $\bpi$ that is not essentially
self-dual, Galois representations exist and are compatible with the local
correspondence at the unramified places up to semisimplification
\cite[Theorem A]{HLTT}, but they are obtained by $p$-adic interpolation rather
than in the cohomology of a variety, and their purity is not known; the
method of \cite{BCGNT}, which proves the parallel weight case of $\GL_2$ over
imaginary CM fields, has so far been carried out only in degree two. Theorem~B gives all finite places and Proposition~\ref{prop:archall}
the infinite place. The following results compare the trace and Galois
criteria. For one non-self-dual example of level
$\Gamma_0(128)$, temperedness at every finite place, including $2$, is
announced in \cite[Corollary 1.4]{IKM}, by realizing
the Galois representation in the cohomology of a surface; we do not use it.

\begin{lemma}\label{lem:GL3nontemp}
Let $v$ be a finite place of a number field $F$ and $\tau$ a generic irreducible
unitary representation of $\GL_3(F_v)$ with $|t_i|<\tfrac12$ in
\eqref{eq:blocks}, for instance a component of some $\bpi\in\cA_3$. Then $\tau$
is not tempered if and only if
$\tau\simeq\chi|\cdot|^t\times\mu\times\chi|\cdot|^{-t}$ with $\chi,\mu$ unitary
characters of $F_v^\times$ and $0<t<\tfrac12$ (indeed $t\le5/14$ for components
of $\bpi\in\cA_3$ by \cite[Theorem 1]{BB11}). If $\tau$ is unramified with
Hecke matrix of trace $a$, and not tempered, then $|a|>1$. Conversely, for
every $\varepsilon>0$ there are unramified unitary generic $\tau$ that are not
tempered with $1<|a|<1+\varepsilon$.
\end{lemma}
\begin{proof}
Write $\tau$ by \eqref{eq:blocks} with blocks $(\delta_i,t_i)$ of sizes $a_i$,
$\sum a_i=3$. Since $\tau$ is unitary it is isomorphic to the complex conjugate
of its contragredient, whose data are $(\bar\delta_i^\vee,-t_i)$, and
$\bar\delta_i^\vee\simeq\delta_i$ for unitary $\delta_i$. By uniqueness of the
data the multiset of pairs $(\delta_i,t_i)$ is invariant under
$t_i\mapsto-t_i$. If some block has size two, the other has size one, and the invariance forces both exponents to vanish, so $\tau$ is tempered.
If there is a single block, the invariance gives $t_1=-t_1=0$. Otherwise
the three exponents form a multiset invariant under negation, hence $\{t,0,-t\}$ with $t\ge0$, and the characters at $t$
and $-t$ coincide by the same invariance. Temperedness is $t=0$; this gives
the first assertion. (The criterion $|a_p|\le1\Rightarrow$ tempered is also
noted in \cite[\S1]{RamGL3}.) If $\tau$ is unramified and not tempered, $\chi$ and $\mu$
are unramified and the Hecke matrix has eigenvalues $\chi(\varpi)q^{\mp t}$
and $\mu(\varpi)$, so
$|a|\ge q^{t}+q^{-t}-1>1$. For the converse take $\chi$ unramified and $\mu=\chi\xi$ with $\xi$ the
unramified quadratic character:
then $|a|=q^t+q^{-t}-1$, which tends to $1$ as $t\to0^+$. This $\tau$ is
irreducible, since no two of $\chi|\cdot|^{t},\mu,\chi|\cdot|^{-t}$ differ by
$|\cdot|^{\pm1}$ \cite[(2.4.4)]{W}, generic, and unitary: it is isomorphic to
$(\chi|\cdot|^t\times\chi|\cdot|^{-t})\times\mu$, since $Q(\Delta_1,\dots,\Delta_r)$ depends only on the multiset of segments
and, the segments being unlinked, is isomorphic to their product in any order
\cite[(2.4.4)]{W}, and this is unitarily induced from the complementary series
$\chi|\cdot|^t\times\chi|\cdot|^{-t}$ of $\GL_2(F_v)$ (unitary for
$0<t<\tfrac12$) and the unitary character $\mu$.
\end{proof}

So for $\GL_3$, unlike $\GL_2$, temperedness at an unramified place is not
detected by the size of the Hecke trace. By the lemma, $|a_v|\le1$ implies
temperedness, but at a place with residue field of order $q$ the non-tempered
traces fill the annulus $1<|a|<q^{1/2}+q^{-1/2}+1$, which meets the disc
$|a|\le3$ of tempered traces in $1<|a|\le3$; as $t\to0^+$ the non-tempered
parameters accumulate on tempered ones. (For unitary $\bpi$ the trace and the
central character determine the Satake parameter, but not with any margin.)
This is why an argument of the type of \cite[Theorem 4.1]{KS02}, which bounds
the density of the places where the trace of $\bpi$ is large, gives nothing
about temperedness in degree three: a bound for the places with $|a_v|\ge b$ is
informative only for $b>1$, while tempered places may have $|a_v|>1$ with
positive density and non-tempered ones may have $1<|a_v|<b$. For instance the
Rankin--Selberg function of $\bpi\times\bpi^\vee$ gives upper Dirichlet density
at most $1/b^2$ for $|a_v|\ge b$, which is vacuous for $b\le1$.

\begin{proposition}\label{prop:GL3galois}
Let $F$ be totally real or CM, $\bpi\in\cA_3$ with $\bpi\otimes|\det|^\delta$
regular C-algebraic for some $\delta\in\{0,\tfrac12\}$, not necessarily
essentially self-dual. Let $E$ be $F$ if $F$ is CM, and otherwise an
imaginary CM quadratic extension of $F$. Then:
\begin{enumerate}
\item[(i)] The base change $\bpi_E$ is cuspidal, regular algebraic up to the
  same twist, and for every finite place $v$ of $F$ and $w\mid v$ of $E$,
  $\bpi_v$ is tempered if and only if $\bpi_{E,w}$ is.
\item[(ii)] Fix a prime $\ell$ such that every place of $E^+$ above $\ell$ splits in $E$
  (such $\ell$ form a set of positive density by the Chebotarev density
  theorem, so one may take $\ell$ prime to any given place), and
  $\iota\colon\bar\Q_\ell\simeq\C$, and let
  $\rho\colon\mathrm{Gal}(\bar E/E)\to\GL_3(\bar\Q_\ell)$ be the Galois
  representation attached to a cohomological twist of $\bpi_E$ by
  \cite[Theorem A]{HLTT}. For every finite place $w\nmid\ell$ of $E$: $\bpi_{E,w}$ is tempered if and only if every eigenvalue $\alpha$ of
  a lift of Frobenius on the semisimplification of $\rho|_{W_{E_w}}$
  satisfies $|\iota\alpha|\in q_w^{\frac12\Z}$, where $q_w$ is the order of the
  residue field of $E_w$.
\end{enumerate}
\end{proposition}
\begin{proof}
(\cite{Var} also allows totally real fields; we pass to $E$ to use
\cite[Theorem A]{HLTT} as stated.) (i) If $F$ is CM there is nothing to prove. Otherwise $E/F$ is quadratic and
$\bpi\not\simeq\bpi\otimes(\eta_{E/F}\circ\det)$, since otherwise
Corollary~\ref{cor:selftwist} with $\ell=2$, $m=3$ (that is,
\cite[Ch.~III, Theorem 4.2(b)]{AC}) would give $2\mid3$; so $\bpi_E$ is cuspidal
by \cite[Ch.~III, Theorem 4.2(a)]{AC}. It is unitary
\cite[Ch.~III, Definition 4.1]{AC}, and $\bpi_E\otimes|\det|_E^{\delta}$, the base change of
$\bpi\otimes|\det|^\delta$, is regular C-algebraic: the archimedean computation
in the proof of Theorem~\ref{thm:totallyreal}, which uses only strong lifting
at infinity and \cite[Ch.~I, \S7]{AC}, gives at each complex place $w$ the
infinitesimal character $(\lambda+\rho,\lambda+\rho)$, which is regular and
integral since $\rho\in\Z^3$. The equivalence of temperedness at every finite
place is Proposition~\ref{prop:descent} (Proposition~\ref{prop:splitdescent}
gives $\bpi_{E,w}\simeq\bpi_v$ at split $v$).

(ii) We use \cite[Theorem (1ss)]{Var}, stated in its introduction under the
standing hypothesis of \cite[\S2]{Var} that every place of $E^+$ above $\ell$
splits in $E$; this is our choice of $\ell$. The extension from places split
over $E^+$ to all $w\nmid\ell$ is by the patching lemma, as sketched in the
introduction of \cite{Var}, p.~2. (\cite[Corollary 10.3]{Var}, which drops the
hypothesis on $\ell$, gives only the relation $\prec$, which does not determine
the semisimplification.) Since a semisimple representation is determined by its
Frobenius traces at almost all places, the representation of \cite{Var} is
$\rho$. Hence for $w\nmid\ell$ the restriction $\rho|_{W_{E_w}}$ corresponds up
to semisimplification to $\operatorname{rec}(\bpi_{E,w})$, twisted by a power
of $|\cdot|$ determined by the normalization and by the twist making $\bpi_E$
cohomological. The resulting shift of absolute values is $q_w^{s}$ with
$s\in\tfrac12\Z$, since the normalization contributes
$|\cdot|^{(1-3)/2}=|\cdot|^{-1}$ and the cohomological twist has absolute value
$|\cdot|^{r}$ with $r\equiv\delta\pmod\Z$, $\delta\in\{0,\tfrac12\}$; either
convention for the Artin map only changes the sign of $s$. As
$q_w^{s+\frac12\Z}=q_w^{\frac12\Z}$, the shift can be ignored. If $\bpi_{E,w}$ is tempered,
$\operatorname{rec}(\bpi_{E,w})=\bigoplus_i\sigma_i\otimes\mathrm{Sp}(a_i)$
with $\sigma_i$ of unitary central character, so that
$\sigma_i\simeq\sigma_i^0\otimes|\cdot|^{u_i}$ with $\sigma_i^0$ of finite image
and $\operatorname{Re}u_i=0$ (the determinant being unitary); hence every
element of $W_{E_w}$, in particular every lift of Frobenius, has eigenvalues of
absolute value $1$ on $\sigma_i$, and the semisimplification of
its restriction to $W_{E_w}$ is
$\bigoplus_i\bigoplus_{j=0}^{a_i-1}\sigma_i|\cdot|^{(a_i-1)/2-j}$, whose
Frobenius eigenvalues have absolute values in $q_w^{\frac12\Z}$. If it is not
tempered, Lemma~\ref{lem:GL3nontemp}, applied to $\bpi_E\in\cA_3$ over $E$, gives the semisimple parameter
$\chi|\cdot|^t\oplus\mu\oplus\chi|\cdot|^{-t}$ with $0<t<\tfrac12$, and the
eigenvalues of absolute value $q_w^{\pm t}$ do not lie in $q_w^{\frac12\Z}$.
\end{proof}

\emph{Comparison of the criteria.} Applying Theorem~B in
Proposition~\ref{prop:GL3galois} gives Frobenius eigenvalues of absolute
value in $q_w^{\frac12\Z}$ at the stated places. This conclusion does
not specify the monodromy filtration required for purity.
Lemma~\ref{lem:GL3nontemp} explains the limitation of a trace bound
alone. For an earlier result giving infinitely many tempered primes
over $\Q$ by the adjoint $L$-function see \cite[Theorem A]{RamGL3}.

\emph{Degree at least four.} Let $F$ be an imaginary CM field, $n\ge4$, and
$\bpi\in\cA_n$ with $\bpi\otimes|\det|^\delta$ regular C-algebraic for some
$\delta\in\{0,\tfrac12\}$, not polarizable. The situation is that of degree three: the Galois criterion carries over, but
the analytic criterion of Lemma~\ref{lem:GL3nontemp} does not.

First, the criterion of Proposition~\ref{prop:GL3galois}(ii) holds verbatim:
with $E=F$, and $\ell$ (every place of $F^+$ above $\ell$ split in $F$, as
required in \cite[\S2]{Var}) and $\rho$ as there, for every finite place $w\nmid\ell$ the
component $\bpi_w$ is tempered if and only if every eigenvalue of a lift of
Frobenius on the semisimplification of $\rho|_{W_{F_w}}$ has absolute value
in $q_w^{\frac12\Z}$. The proof is the same: by \eqref{eq:blocks} and
\eqref{eq:strict}, $\bpi_w$ is not tempered exactly when some block of \eqref{eq:blocks} has $0<|t_i|<\tfrac12$; the semisimplification of the
corresponding summand $\operatorname{rec}(\delta_i)\otimes|\cdot|^{t_i}$, with
$\operatorname{rec}(\delta_i)=\sigma\otimes\mathrm{Sp}(b)$ and $\sigma$ of
bounded image, has exponents $t_i+\tfrac{b-1}2-j\notin\tfrac12\Z$, while tempered
blocks give exponents in $\tfrac12\Z$; and the shift of
\cite[Theorem (1ss)]{Var}, applied to $\bpi\otimes|\det|^\delta$, is
$\delta+\tfrac{1-n}2\in\tfrac12\Z$.

Second, no bound on the Hecke trace implies temperedness: for $n\ge4$ there
are non-tempered unramified unitary generic representations of $\GL_n(F_w)$
with Hecke trace $0$. Let $\chi,\mu_i$ be unramified unitary characters of
$F_w^\times$, $\xi$ the unramified quadratic character, and $0<t<\tfrac12$. For
$n=4$ take $\chi|\cdot|^t\times\chi|\cdot|^{-t}\times\chi\xi|\cdot|^t\times
\chi\xi|\cdot|^{-t}$, of trace $\chi(\varpi_w)(q_w^t+q_w^{-t})(1+\xi(\varpi_w))=0$.
For $n\ge5$ take $\chi|\cdot|^t\times\chi|\cdot|^{-t}\times\mu_1\times\cdots
\times\mu_{n-2}$ with $t$ so small that $q_w^t+q_w^{-t}\le n-2$, and the
$\mu_i(\varpi_w)$ chosen with sum $-\chi(\varpi_w)(q_w^t+q_w^{-t})$; this is
possible because $\{z_1+\dots+z_m:|z_i|=1\}=\{z:|z|\le m\}$ for $m\ge2$. In both cases the ratios of the inducing characters
are unitary, or a unitary character times $|\cdot|^{\pm t}$ or
$|\cdot|^{\pm2t}$ with $0<2t<1$, so none is $|\cdot|^{\pm1}$; the product is
therefore irreducible \cite[(2.4.4)]{W}, hence generic, and it is unitarily
induced from complementary series of $\GL_2(F_w)$ and unitary characters,
hence unitary. Theorem~B excludes these local examples as components of unitary
cuspidal representations. Combined with the preceding Galois criterion
it also gives the stated half-integral absolute values in higher degree.

\subsubsection*{A finite rank test at infinity}

Applying Theorem~B shortens the argument of
\cite[Theorem~D.11]{LiuSel}. It removes the preliminary amplification
at finite places and gives a linear rank bound in degree two.

\begin{proposition}\label{prop:archfixed}
Let $K$ be totally imaginary of degree $d$ over $\Q$, and let $\pi$ be
unitary cuspidal of rank $a\ge2$ over $K$. For an integer $L\ge1$ put
\[
 u_{-1}=0,\quad u_0=1,\quad u_{i+1}=a u_i-u_{i-1}\ (i\ge0),\qquad
 R=a u_{2L-1},\quad M=(2+4d)R+8a-1.
\]
Suppose that for each unitary cuspidal $\tau$ over $K$ of rank at most
$M$ there is a shifted weak product of $\pi$ and $\tau$. This means an
isobaric sum of real determinant twists of unitary cuspidal representations
whose Satake multiset agrees with the tensor product multiset at almost
all finite places. Then $r_w(\pi)<1/(4L)$ at every infinite place $w$.
For $a=2$ one may thus take $M=(8+16d)L+15$.
\end{proposition}

\begin{proof}
At any common unramified place $v$ of agreement all tensor eigenvalues
have modulus one by Theorem~B. Applying the same theorem to each
untwisted summand gives $q_v^{-s}=1$ for its real twist $s$, so $s=0$.
We may choose $v$ separately for each product. Dualizing the product
with $\tau^\vee$ gives the corresponding product by $\pi^\vee$.
Taking sums supplies both products on unitary isobaric sums whose
individual summands have rank at most $M$.

Fix $w$ and write $(m,t)$ for the character
$z\mapsto(z/|z|)^m|z|_\C^t$, where $|z|_\C=|z|^2$. Put
$h=r_w(\pi)=\max|\Re t|<1/2$ by \eqref{eq:strict}.
Suppose $h\ge1/(4L)$. Unitarity pairs $(m,t)$ with $(m,-\bar t)$,
so we can choose $x=(m,t)$ with $\Re t=-h$ on $\pi_w$ and
$y=(-m,\bar t)$ on $\pi_w^\vee$. Put $j=\lceil1/(2h)\rceil$.
Then $2\le j\le2L$ and $(j-1)h<1/2\le jh<1$.

For even $j$ start with the trivial character $\tau$. For odd $j$
apply \cite[Lemma~C.2]{LiuSel} to choose a unitary Hecke character
$\tau$ with entry $(m,\mathrm{i}\Im t)$ at $w$, prescribing zero
angular exponents elsewhere. The sequence $u_i$ increases strictly
since $u_{i+1}-u_i=(u_i-u_{i-1})+(a-2)u_i$. Thus $u_{j-2}\le M$.
Applying \cite[Lemma~D.10]{LiuSel} with initial rank one and length
$j-1$ gives unitary isobaric sums $V_i$ of ranks $u_i$, with $V_0=\tau$
and $V_{-1}$ empty. For $1\le i\le j-1$, $V_i\boxplus V_{i-2}$ is a
weak product of $V_{i-1}$ with $\pi$ for odd $i$ and $\pi^\vee$ for even $i$.

Inductively all entries of $V_i$ at $w$ have $|\Re t'|\le ih$, and
one is obtained from the entry of $\tau$ by adding $i$ terms alternately
$x,y$, starting with $x$. Indeed the bound holds initially and the
next tensor list has real parts bounded in absolute value by $ih<1/2$.
Theorem~B supplies temperedness almost everywhere of the cuspidal
factor. Applying \cite[Theorem~12.52]{LiuSel} therefore identifies
this entire tensor list with that of $V_i\boxplus V_{i-2}$ at $w$.
The specified entry has real part $-ih$, so cannot belong to $V_{i-2}$
by the earlier bound, or by emptiness when $i=1$.

For either parity $C=V_{j-1}$ consequently contains
$(m,-(j-1)h+\mathrm{i}\Im t)$ at $w$. Adding $y$ from $D=\pi^\vee$
gives $(0,-jh)$. But $a\operatorname{rank}C\le R$, so we have a
unitary weak product of $D,C$ and products of $D$ with every cuspidal
test of rank at most $M$. At almost every finite place $v$, Theorem~B gives
$\max_\alpha\log_{q_v}|\alpha|=0<1/(M^2+1)$, the maximum over the Satake
entries $\alpha$ of $D$. Applying
\cite[Lemma~D.9]{LiuSel}, whose $m_*$ is at most $M$, excludes precisely such a sum
for $1/2\le jh<1$. This contradiction proves the bound.
When $a=2$, $u_i=i+1$, giving the stated formula.
\end{proof}

Thus for a fixed $\pi$ it suffices to construct the indicated products
for unbounded $L$. More generally, over any number field $F$ take $K=F$
if $F$ is totally imaginary and $K=F(\sqrt{-1})$ otherwise.
If shifted weak products exist for every pair of unitary cuspidal
representations over $K$, the first paragraph of the proof removes
all shifts. Applying \cite[Theorem~C.1]{LiuSel} then gives temperedness
at infinity over $F$, including nonspherical components. Such products
exist by \cite[Theorem~195.1]{LiuBC}; this is the route of
Corollary~\ref{cor:frameonly}.

\begin{corollary}[Sharper test in rank two]\label{cor:archtwo}
For a unitary cuspidal $\pi$ of rank two over any number field, the
products in Proposition~\ref{prop:archfixed} through partner rank
$4L-2$ suffice for $r_v(\pi)<1/(4L)$ at every place $v$. In fact
it suffices to have weak isobaric symmetric powers through degree
$4L-2$, and then the powers through degree $2L$ match the full local
parameters everywhere.
\end{corollary}

\begin{proof}
Applying \cite[Theorem~6.9]{LiuFun} to the fixed $\pi$ gives the
weak powers through $N=4L-2$. Their required local roots for degree
$j$ are $\alpha^{j-k}\beta^k$ for $0\le k\le j$ at almost every
finite place with roots $\alpha,\beta$ of $\pi$. Each degree may
omit its own finite set. Applying \cite[Theorem~6.8]{LiuFun} gives
full matching through $\lfloor N/2\rfloor+1=2L$ and the strict bound
$1/(2(\lfloor N/2\rfloor+1))=1/(4L)$. The radius there uses the
real tempered inducing exponents of \eqref{eq:blocks}, including at
nonspherical places.
\end{proof}

In particular, if one of the symmetric powers in degrees two through
four is noncuspidal, applying \cite[Corollary~6.10]{LiuFun} gives all
the powers, hence temperedness by letting $L$ grow. A noncuspidal
isobaric weak sixth power alone also suffices by
\cite[Theorem~6.12]{LiuFun}. These cases impose no condition on
the signature of the field.

\proofstep{Testing successive cuspidal partners}
We refine the first splitting argument of \cite[Proposition~6.14]{LiuFun}.
Write $A_i$ for a weak isobaric $i$th symmetric power of $\pi$ and
$\omega$ for the central character of $\pi$.
Start with $A_0,\ldots,A_4$ supplied by
\cite[Theorem~1.2(ii) and Proposition~4.3]{LiuFun}.
After the preceding special cases, we may take $A_1,\ldots,A_4$
cuspidal. To obtain the bound of Corollary~\ref{cor:archtwo} it
suffices to perform the following tests through $j=4L-2$.
At each $j\ge5$ require just the weak product of $\pi$ with $A_{j-1}$,
as long as all positive powers constructed so far are cuspidal.
If the new power $A_j$ splits at $j\ge7$ before the last step, require
also the weak product of $\pi$ with each of its cuspidal summands
of rank at most $\lfloor j/2\rfloor+1$. We show that these additional
tests exclude such a split. A split at six already settles the problem.

Indeed all real shifts vanish by Theorem~B as above. For unitary cusps
$U,V$ the multiplicity of $V$ in a weak product of $\pi,U$ equals that
of $U$ in a weak product of $\pi^\vee,V$ whenever both exist.
Apply \cite[Lemma~5.5]{LiuFun} to the two partial Rankin--Selberg
products pairing the first product with $V^\vee$ and $U$ with the
dual of the second. Their Euler factors coincide outside a common
finite set. Products by $\pi^\vee$ follow by twisting by $\omega^{-1}$.

Let $X$ be the product at step $j$. Counting the monomials in two
roots gives, at common good places,
\[
 \pi^\vee\otimes(A_{j-2}\otimes\omega)
     = A_{j-1}\oplus(A_{j-3}\otimes\omega)
\]
on parameters. The right side thus supplies the reverse product, with
$A_{j-1}$ occurring once by rank. Hence $X$ contains
$A_{j-2}\otimes\omega$ once. Removing it leaves an actual isobaric sum
$A_j$ by the same monomial count. In particular the first test is the
rank-ten product with $A_4$, and its rank-six complement is cuspidal
by \cite[Proposition~6.1]{LiuFun}.

Suppose now that $A_j$ splits as above at $j\ge7$. For a smallest
summand of rank $c$ we have $c\le\lfloor(j+1)/2\rfloor$.
Its reverse product contains the rank-$j$ cusp $A_{j-1}$, so $2c\ge j$.
There are therefore exactly two summands, counting multiplicity.
For odd $j$ both have rank $(j+1)/2$. For even $j$ the ranks are
$j/2$ and $j/2+1$. Thus a largest summand has rank $b>2$
for odd $j$ and $b>4$ for even $j$. Its reverse product is available by
the additional test. After removing $A_{j-1}$ the remaining rank
$2b-j$ is one for odd $j$ and two for even $j$.
For any remaining cuspidal term $W$, the product by $\pi$ exists by
character twisting or \cite[Theorem~M, \S3, p.~54]{Ra00}.
By multiplicity equality it must contain the rank-$b$ summand.
This is impossible since its rank is at most two for odd $j$ and
four for even $j$. This proves the reduction.

\subsubsection*{All ranks over totally real fields}

\begin{corollary}\label{cor:realall}
Let $F$ be totally real. Applying \cite[Theorem~16.13]{LiuFun} with
the ingredients of \cite[Theorem~10.1 and \S15]{LiuFun}, we obtain
temperedness at every place for every unitary cuspidal representation
over $F$. In addition, every pair of such
representations admits a unitary isobaric product matching the full
tensor parameter at every place.
\end{corollary}

\begin{proof}
The ingredients here are those specified after \cite[Theorem~10.1]{LiuFun},
including the endoscopic classification and the real Whittaker data,
together with the local component input of \cite[\S15]{LiuFun} for
passing automorphy through congruences.
Fix a unitary cusp $\pi$ of arbitrary rank. Applying
\cite[Theorem~16.13]{LiuFun} gives an isobaric weak product with every
unitary cusp $\tau$ over $F$, without any restriction on its rank.
In particular, at almost every finite place the tensor list is the
union of the lists of real twists of unitary cuspidal summands, as
required by \cite[Theorem~D.7]{LiuSel}. For every unramified finite
place $v$ of $\pi$, Theorem~B gives
\[
 h_\pi(v)=\max_\alpha\log_{q_v}|\alpha|=0,
\]
the maximum over the Satake parameters $\alpha$ of $\pi_v$.
Thus the lower limit required in that theorem is zero in every rank.
Applying \cite[Theorem~D.7]{LiuSel} now gives temperedness at every
real place. The finite places, including the ramified ones, are covered
by Theorem~B. Finally the all-place clause of
\cite[Theorem~16.13]{LiuFun} applies since $\pi$ is now tempered
everywhere.
\end{proof}

No discrete series or spherical condition at infinity occurs here.
For example, in the cuspidal fourth-power case the theorem on products
already supplies $\pi\boxtimes A_4$ for rank-two $\pi$ with the same
endoscopic and local ingredients. The proof in arbitrary rank uses only weak
matching until temperedness has been established.

\proofstep{A weaker local ingredient for Corollary~\ref{cor:realall}}
One can retain the ingredients of \cite[Theorem~10.1]{LiuFun} and
replace the local component input of \cite[\S15]{LiuFun} by the
local period, lattice and deformation results used in
\cite[Theorem~52.8]{LiuLL}. The point is to use the general proof
of \cite[Corollary~15.2]{LiuFun} also at the auxiliary primes $q'_i$,
where the shorter proof invokes general potential diagonalizability.

Indeed, at every congruence prime $p$ the residual adequacy required
over $C'(\zeta_p)$ holds by \cite[Corollary~14.2]{LiuFun}.
As in the proof of \cite[Corollary~15.2]{LiuFun}, the two
representations over $C'$ have the required conjugate duality,
finite inertia away from $p$ and weights $0,\ldots,m-1$ above $p$.
Even at a ramified auxiliary type the monodromy is zero, so they
are potentially crystalline there. Thus we may follow the proof of
\cite[Theorem~15.1]{LiuFun} up to the comparison of components.

In its notation put $n=mr$, $b=m(r-1)/2$ with $r>m$ an odd prime
different from $p$. Over a common field of crystallinity the
original slopes lie in $[0,m-1]$ by the Newton polygon inequality
at ranks $1,m-1$ and equality at $m$. The auxiliary characters
all have average weight $b$, hence slope $b$, and their weights
at each embedding run through $0,m,\ldots,(r-1)m$
\cite[\S15.3, \emph{Newton slopes and the lifting components}]{LiuFun}.
Thus each tensor has weights $0,\ldots,n-1$ and slopes in
$[b,n-1-b]$. At an interior rank $d$, put $e=\min(d,n-d)$.
The excess of the Newton polygon over the Hodge polygon is at least
\[
 eb-e(e-1)/2>0.
\]
For $d\le n/2$ sum the smallest $d$ slopes. Otherwise subtract the
largest $n-d$ slopes from $n(n-1)/2$. Positivity follows from
$2b>n/2-1$.

Applying \cite[Theorem~52.8]{LiuLL} to the two tensors now
gives a common geometric component after finite extension, with
the prescribed lattices and bases and trivial reductions. This is
exactly the comparison used in the rest of the proof of
\cite[Theorem~15.1]{LiuFun}. It gives the passage across each
congruence in both directions. The proof of
\cite[Theorem~16.11]{LiuFun} uses the local ingredient only for this
passage. Hence its conclusion, and then those of
\cite[Corollary~16.12 and Theorem~16.13]{LiuFun}, follow with this
replacement. The argument of Corollary~\ref{cor:realall} applies unchanged.

\begin{corollary}[Passage through a common overfield]\label{cor:solv144}
We apply Corollary~\ref{cor:realall} with the same endoscopic and
local ingredients.
Let $\pi$ be unitary cuspidal over $K$. Suppose $E$ contains $K$ and
a totally real field $F$, with $E/K$ a tower of cyclic extensions.
Let $S$ be the base change of $\pi$ to $E$. Suppose a finite direct
sum of inductions from number fields $E_i/F$ of unitary isobaric sums
$S_i$ admits one weak isobaric realization over $F$. If $E_1=E$ and
$S_1=S\otimes\chi$ for a unitary Hecke character $\chi$ of $E$, then
$\pi$ is tempered everywhere. In particular the conclusion holds for
every $\pi$ when $K/F$ has solvable normal closure.
\end{corollary}

\begin{proof}
Applying \cite[Theorem~5.2]{LiuBC} with exponent set $\{0\}$ gives
$S$ as a unitary isobaric sum with the restricted parameters at
every place. Let $B$ realize the indicated sum at almost all finite
places. At a common unramified place of agreement each induced
Satake root has modulus one. Indeed the roots from a place of residue
degree $f$ are the $f$th roots of the corresponding Satake entries
by the Frobenius action on the $f$ cosets, and Theorem~B applies to
every constituent of $S_i$. Applying Theorem~B also to the untwisted
constituents of $B$ shows that their real shifts vanish. Thus $B$ is
a unitary sum and each constituent is tempered by
Corollary~\ref{cor:realall}.

Applying \cite[Lemma~23.3 and (1)]{LiuBC} to this one weak match gives
the entire direct sum at infinity. In particular, for each real place
$v$ of $F$ we have the following inclusion of direct summands,
where $u(w)=w|_K$:
\[
 \bigoplus_{w\mid v,\ w\ \mathrm{of}\ E}
 \operatorname{Ind}_{W_{E_w}}^{W_{F_v}}
 \left(\phi_{\pi_{u(w)}}|_{W_{E_w}}\otimes\chi_w\right)
 \ \hookrightarrow\ \phi_{B_v}.
\]
The right side has bounded image. Restricting an induced summand
to its inducing subgroup recovers the original representation on
the subspace supported on the identity coset. Since $|\chi_w|=1$,
each displayed
restriction of $\phi_{\pi_{u(w)}}$ has bounded image. The subgroup
has index at most two in $W_{K_{u(w)}}$, so the whole image is a
finite union of translates of a bounded set. Every infinite place
of $K$ occurs, and Theorem~B handles the finite places.

For the last assertion take $E$ to be the normal closure over $F$.
Both $\operatorname{Gal}(E/F)$ and its subgroup
$\operatorname{Gal}(E/K)$ are solvable. Composition series give
cyclic towers for both extensions. Applying
\cite[Theorem~5.2]{LiuBC} to $E/F$ gives even strong induction of
$S$. This argument requires no cyclic tower from $F$ to $K$.
\end{proof}

In particular take $E=K$, $F=\Q$ and
$T=\operatorname{Ind}_{K/\Q}\pi$ on parameters. A weak realization
of $\bigoplus_{\eta\in X}T\otimes\eta$ for even one nonempty finite
family $X$ of unitary Hecke characters of $\Q$ suffices with the
same endoscopic and local ingredients. Indeed twisting commutes with induction
after pulling $\eta$ back by the norm, by tensoring the coset model
of induction with the character. This applies to the character sum
in \cite[Theorem~6.3]{LiuBC}. The varying auxiliary fields and residue
degree conditions there serve to isolate $T$ itself. For temperedness
one can retain all the summands.

\proofstep{One fixed field for the restriction count}
We apply Corollary~\ref{cor:realall} with the same endoscopic and
local ingredients.
For a number field $K$ put
\[
 F=\Q(\sqrt3),\qquad k=F(\mathrm{i}),\qquad L=Kk,
 \qquad M=\text{the normal closure of }L/k .
\]
For temperedness of every unitary cusp over $K$ it suffices to prove
the single counting hypothesis $\mathcal C(k,k,L,M)$ defined immediately
before \cite[Theorem~28.1]{LiuBC}. In particular the same members
of the prescribed classes must admit weak restrictions to $L$, $M$
and all $M^C$ for cyclic $C\le\operatorname{Gal}(M/k)$.
The order of choices matters. For each sufficiently large fixed $h$
one takes arbitrarily large odd primes $N$, then the two lines of
integration, then the angular gaps and split exceptional data as
specified there. For these fixed choices there must be a $\delta>0$
such that for every sufficiently large $x$ some common level with
$\log T\in[x,2x]$ has at least $\delta T^{N(N+1)/4}$ distinct
members satisfying all the restrictions. The constant may depend
on the fixed choices, but not on $x$. As in \cite[\S28.1, \emph{Reducing the list of fixed fields}]{LiuBC},
besides $L$ one need test only one fixed field per conjugacy class
of maximal cyclic subgroups. Indeed conjugation transports each
match, and every cyclic subgroup lies in a maximal one. Passing to
the smaller subgroup's fixed field is cyclic base change by
\cite[Theorem~5.2]{LiuBC}, including passage to $M$ for the trivial
subgroup.

Indeed $k/F$ is CM and unramified at every finite place. Away from
$2$ use the polynomial $X^2+1$ of discriminant $-4$. Above $2$ use
$X^2+X+1$ of discriminant $-3$, since
$(-1+\mathrm{i}\sqrt3)/2$ also generates $k$ over $F$. In each case
the reduction is separable, so the roots lift over an unramified
extension by Hensel's lemma. Moreover $L/K$ is Galois with group
embedding by restriction in the biquadratic group of $k/\Q$.
Thus it is a tower of cyclic steps, allowing the trivial tower.

Applying \cite[Theorem~5.2]{LiuBC} gives unitary base change to $L$.
Applying \cite[Theorem~28.1]{LiuBC} with $k'=k$ to its constituents
gives a weak unitary induction to $k$. Induce this sum along the
quadratic extension $k/F$ by \cite[Theorem~5.2]{LiuBC}. Outside the
finitely many places below the exceptions the parameters compose by
transitivity of induction, giving the weak match required by
Corollary~\ref{cor:solv144} with $E=L$. This use of the count requires
neither disjointness of $K$ and $k$ nor variation of $k$ with a set
of primes. The simultaneous restriction bound itself remains to be
proved for general $K$.

\proofstep{The exact scope of the cyclic tower argument}
Let $K_{\rm tr}$ be the largest totally real subfield of $K$.
There exists a common overfield $U$ reached by towers of cyclic
extensions both from $K$ and from some totally real field $F$ if
and only if the normal closure of $K/K_{\rm tr}$ is solvable.
Here $F$ need not be contained in $K$.

Indeed take a finite Galois extension $\Omega/\Q$ containing $K$
and, when given, $U$. Write $H=\operatorname{Gal}(\Omega/K)$ and let
$J$ be generated by all conjugates of complex conjugation in
$\operatorname{Gal}(\Omega/\Q)$. An element is fixed by $J$ exactly
when all its conjugates are real, so $K_{\rm tr}=\Omega^{HJ}$.
The group to test is therefore
\[
 HJ\bigg/\bigcap_{g\in HJ}gHg^{-1},
\]
since the conjugate fields of $K$ over $K_{\rm tr}$ generate its
normal closure. If this group is solvable, that closure works as
$U$ with $F=K_{\rm tr}$ by taking composition series.

Conversely suppose the towers exist. For a finite group $A$ with derived series $(A^{(i)})_{i\ge0}$ put
$A^{(\infty)}=\bigcap_iA^{(i)}$, the stable term. This is
a perfect characteristic subgroup with solvable quotient. Every
perfect subgroup of $A$ lies in it, by induction along the series.
Put $B=\operatorname{Gal}(\Omega/F)$ and
$D=\operatorname{Gal}(\Omega/U)$. Each step down the subgroup
chains from $H$ and $B$ to $D$ has cyclic quotient, so every
perfect subgroup survives each step, having trivial image in that
quotient. Hence
\[
 H^{(\infty)}\subseteq D\subseteq B,\qquad
 B^{(\infty)}\subseteq D\subseteq H .
\]
In particular $H^{(\infty)}\subseteq B^{(\infty)}$.
Since $J\subseteq B$, conjugation by $J$ preserves $B^{(\infty)}$.
All $HJ$-conjugates of $H^{(\infty)}$ thus lie in $H$, using
$HJ=JH$ and normality in $H$. Also $J^{(\infty)}$ is normal in
$HJ$ and lies in $B^{(\infty)}\subseteq H$. The displayed quotient
therefore kills both stable terms. The image of $J$ is solvable
and normal, and the quotient by it is a solvable image of $H$.
This proves the equivalence.

For example, $K=\Q(\sqrt[3]{2})$ has $K_{\rm tr}=\Q$ by prime
degree and its nonreal embeddings. Its normal closure has solvable
group, a subgroup of the permutations of three roots. There is no
cyclic tower from $\Q$ to $K$ itself, since the degree is prime
and $K$ is not normal. The common overfield is essential here.

\proofstep{When a cyclic fixed field is CM}
In the preceding construction, if even one $M^C$ for cyclic
$C\le G=\operatorname{Gal}(M/k)$ is CM, the conclusion for $K$
follows by applying Corollary~\ref{cor:realall} with its endoscopic
and local ingredients, without the counting hypothesis.

To see this, put $H=\operatorname{Gal}(M/L)$,
$N=\bigcap_{g\in G}gCg^{-1}$ and $D=M^N$. Then $N$ is cyclic
and $D$ is the compositum of the $G$-conjugates of $M^C$, hence CM.
Indeed on each conjugate field complex conjugation acts intrinsically
under every embedding, as the involution over its totally real
subfield. The same therefore holds on their compositum, whose fixed
field is totally real and which contains $k$. Also $B=L\cap D=M^{HN}$
is CM. To justify passage to a subfield, in the normal closure of $D$
over $\Q$ the same compositum argument makes complex conjugation
central. It thus preserves every subfield, acting nontrivially on
$B$ since $k\subset B$. Write $B^+$ for its totally real fixed field.

Let $H_0$ be the kernel of conjugation by $H$ on $N$. It is normal
in $H$ and centralized by $N$, hence normal in $HN$. The group
$HN/H_0$ is solvable since the image of $N$ is cyclic and the quotient
by that image is a quotient of $H/H_0\subseteq\operatorname{Aut}(N)$,
which is abelian. Consequently $U=M^{H_0}$ is solvable Galois over
$B$ and abelian over $L$. We have cyclic towers from $K$ to $L$ to
$U$ and from $B^+$ to $B$ to $U$. Applying
\cite[Theorem~5.2]{LiuBC} on the latter tower supplies the induction
in Corollary~\ref{cor:solv144} with common overfield $U$.

Thus whenever this argument does not apply, every $M^C$ in the
cyclic tests is totally imaginary and cannot lie in any CM field:
the subfield argument above would make it CM. This persists after
adjoining any totally real auxiliary field. In particular the
totally real extension in \cite[Proposition~11.3]{LiuFun} and the
congruence argument for the specified family of weight-zero forms
in \cite[Proposition~13.7 and Theorem~16.11]{LiuFun} do not supply
these non-CM restrictions.

\subsection{Additional ingredients of the alternative criteria}\label{c27:remaining}

\sectionopening{In this subsection, we distinguish the additional estimates in the
alternative criteria from the proof of Theorem~A in
Section~\ref{sec:assembly}, which applies \cite[Theorem~195.1]{LiuBC}
and \cite[Corollary~192.5(a)]{LiuBC}.}

The independent use of Theorem~\ref{thm:group} requires auxiliary
representations and equations. Theorem~\ref{thm:kudescent}
reduces the matching to the first coefficient condition
\eqref{eq:kufirst} over one field. This still needs reflected products
with bounded data for the indicated tests with smaller partners.
Theorem~\ref{thm:halfrank} shows that over $F$ alone such
first-coefficient tests for all ranks are already equivalent
to all-place temperedness. None of the equivalences constructs
the auxiliary products.

The single comparison of Theorem~\ref{thm:allone} still
requires a bounded auxiliary system with a one-sided first-coefficient
estimate and control at real points. Corollary~\ref{cor:degree3}
removes the center condition for the application to the adjoint of a
degree-two form. In degree two, the hypothesis
of Theorem~\ref{thm:structural} still requires a common group and
positive measures, the initial degree-one trace match, and completed
equations. Theorem~\ref{thm:quadratic} isolates a weaker goal in terms
of auxiliary products alone. Theorem~\ref{thm:squared} gives
an alternative with squared traces. The positive correlation in
Proposition~\ref{prop:antiadj} falls short of \eqref{eq:unsigned}.
Theorem~\ref{thm:onesided} instead requires control of the positive
excesses \eqref{eq:oneerror} and the absence of real zeros of the
auxiliary product on $(1/2,1)$.

The alternative averaging argument uses
a mixed conductor estimate \eqref{eq:mixed}. In place of the initial
agreement, Theorem~\ref{thm:findtrace} specifies the required
correlation and sign, or a positive test with threshold $1/3$.
For the sign, either the cancellation \eqref{eq:diagonalcancel}
at every potential negative frequency or holomorphy of the mixed
diagonal series along the corresponding segments would suffice by
Proposition~\ref{prop:signpole}. Neither is proved here.

Proposition~\ref{prop:onescalar} gives a sufficient scalar bound
in the projection approach. Proposition~\ref{prop:attain} uses an
attained maximum and a real zero condition instead.
Theorem~\ref{thm:phases} shows exactly what remains to check for
the particular system formed from the phases of the given parameters.

The spectral approach to the conductor estimate requires the
signed bound \eqref{eq:localspectral} for all zero ordinates,
including multiplicities away from the critical line.
Proposition~\ref{prop:spectraltest} does not use a Riemann hypothesis. The analytic estimates for the cusp form
are proved in Propositions~\ref{prop:wilt} and~\ref{prop:classical}.
The alternative in Theorem~\ref{thm:replace} uses the
sign of \eqref{eq:H} on the required subspace, which on adjoint
lifts is of the same strength as the conclusion (Corollary~\ref{cor:minor}).
The quadratic base change in the proof of Theorem~\ref{thm:replace} supplies
the passage from residue degree one.

In the lattice setting, Proposition~\ref{prop:lathecke},
Theorem~\ref{thm:latprimitive} and
Proposition~\ref{prop:latinterval} give the intersection
matrix, primitive cycles and auxiliary interval. To apply
Theorem~\ref{thm:latsign} one needs averaging for
the indicated incidences and a realization of the requisite
lattice and probability actions with nonzero norm and the
desired Hecke parameters.
Corollary~\ref{cor:latcoherent} reduces the averaging
requirement to \eqref{eq:latcoherent}. Example~\ref{ex:square} rules out
a general assertion for arbitrary transports. The exact criterion
\eqref{eq:finiteestimate} remains open for the required systems.

Theorem~\ref{thm:hardflag}, using
Theorem~\textup{(X)} of Section~\ref{sec:shortwords}, controls widths and permutation
displacements in an abstract family of subspaces. It
leads to the comparison of diagrams in
Theorem~\ref{thm:colourmatch} and the restriction estimate
of Theorem~\ref{thm:linked}. Theorems~\ref{thm:latrankformula}
and~\ref{thm:latassemble} give the comparison of
charges and the geometric realization of the diagrams
under the hypotheses of Corollary~\ref{cor:latfibre}.
Theorem~\ref{thm:latfibreexist} supplies the sheaves with
both cohomological bounds and natural projections realizing
the specified high-twist ranks. Corollary~\ref{cor:latabsolute}
therefore reduces the application to the lattice action,
its coordinate conditions and the Hecke eigenfunction,
using Theorem~\textup{(X)}.
Lemma~\ref{lem:smalllattice}, Lemma~\ref{lem:latadelic}
and Proposition~\ref{prop:latglobal} give these data.
The result of this route is Theorem~\ref{thm:latspherical}
and the ramified extension in Theorem~\ref{thm:latmonodromy}.
The Iwahori case left by the lattice argument is covered by
Theorem~B. Thus the remaining condition in Corollary~\ref{cor:latread}
for a general cusp form tests only temperedness at infinity, since
every finite component is already tempered.

Corollary~\ref{cor:latmodel} gives the equivalent
problem of producing an auxiliary product with
the half-integral restrictions in
Section~\ref{sec:latfirst}. The local kernel
calculation in Theorem~\ref{thm:latnewton} gives
those restrictions under a scalar hypothesis.
Neither the required reflected comparison nor
the interval identities of
Proposition~\ref{prop:latintervalcompare} have
been derived for general cusp forms.

Applying the rational crossing obstruction
Theorem~\textup{(XQ)}, one obtains the action and
prime congruences of Corollary~\ref{cor:latnetresult}.
The aggregate estimates there do not establish
the required individual periodic-orbit
comparisons or the energy hypotheses for
the general automorphic argument.

The symmetric-power
alternative needs actual compatible lifts, or at least the trace
bounds in \eqref{eq:window} at each prescribed place. Theorem~\ref{thm:main}
isolates the common analytic target without assuming any such construction.
These alternative arguments do not themselves give the inequalities
for general cusp forms. In Section~\ref{sec:assembly}, applying
\cite[Theorem~195.1]{LiuBC} and \cite[Corollary~192.5(a)]{LiuBC} gives
Theorem~A via Corollary~\ref{cor:frameonly}. The separate datum argument
(Theorem~\ref{thm:asm-main}) applies Hypothesis~\ref{hyp:LD}, the forward reduction of \cite[Theorem~1.1]{LiuSA}
and the dictionary of \cite[Theorem~3.2]{LiuSel}.

\providecommand{\perm}{\mathcal{P}}
\providecommand{\Ort}{\mathrm{O}}
\providecommand{\PGL}{\mathrm{PGL}}

\section{Assembly}\label{sec:assembly}

\sectionopening{In this section, we prove Theorem~A in
Corollary~\ref{cor:frameonly}, applying the weak tensor products of
\cite[Theorem~195.1]{LiuBC} and the induction of
\cite[Corollary~192.5(a)]{LiuBC}. We first give the alternative
argument applying (LD) and the two theorems of
Subsection~\ref{subsec:asm-inputs} to prove
Theorem~\ref{thm:asm-main} (Subsection~\ref{subsec:asm-main}), consisting of
the six statements C1--C6 of Subsection~\ref{subsec:asm-conj}, written in the
conventions of Subsection~\ref{subsec:asm-objects}. The local and classical
lemmas used in the proof are proved in Subsections~\ref{subsec:asm-flags}
and~\ref{subsec:asm-lemmas}.}

By \emph{the formal statement}
we mean, here and below, the main statement of \cite{CT}, from which
this paper is reconstructed (see Section~\ref{sec:intro}); C1--C6 are its six parts, in its order,
written in ordinary mathematical terms.

Applying \cite[Corollary~192.5(a)]{LiuBC}, Lemma~\ref{hyp:Art} gives
the permutation assertion (Art). We apply two companion results,
Theorems~\ref{thm:asm-forward} and~\ref{hyp:Dict}, quoted below.
Theorem~\textup{(X)} of Section~\ref{sec:shortwords} is not needed for
the assembled theorem; what it gives on its own is recorded in
Remark~\ref{rem:asm-variant}.

Almost square integrability of automorphic
coefficients of arbitrary (not necessarily smooth) vectors is proved along
the infinite places from the Kunze--Stein phenomenon
(Lemma~\ref{lem:asm-ks}) and along the finite places from its $p$-adic
analogue (Lemma~\ref{lem:asm-ksfin}, \S\ref{subsec:asm-flags}).

\subsection{Cited theorems and the permutation lemma}\label{subsec:asm-inputs}

\sectionopening{In this subsection, we derive (Art) from
\cite[Corollary~192.5(a)]{LiuBC} (Lemma~\ref{hyp:Art}) and state the forward reduction and the classical
dictionary used in the proof of Theorem~\ref{thm:asm-main}.}

Hypothesis~\ref{hyp:LD} of \S\ref{subsec:datum} is applied in
Theorem~\ref{thm:datum}, Remark~\ref{rem:datumrec},
Corollary~\ref{cor:datumisob} and Theorem~\ref{thm:archconj}. Corollary~\ref{cor:frameonly}
obtains the same conclusions from \cite[Theorem~195.1]{LiuBC} and
Theorem~B instead.

\begin{lemma}[Permutation representations \textup{(Art)}]\label{hyp:Art}
Applying \cite[Corollary~192.5(a)]{LiuBC}, we obtain the following assertion of
\cite[before Theorem~1.1]{LiuSA} for every number field $F$.
\begingroup\renewcommand{\G}{G_F}%
\begin{restatement}
$\perm(F)$.\quad For every finite extension $K/F$, there is a unitary
isobaric sum $A_K$ over $F$ such that at almost every finite $v$,
\[
 \det(1-Xa_{A_K,v})=\prod_{w\mid v}(1-X^{f(w/v)}),
\]
where $f(w/v)$ is the residue degree. The extension may be nonnormal.
\end{restatement}
\endgroup
\end{lemma}
\begin{proof}
Let $K/F$ be finite and let $\mathbf 1_K$ be the trivial character of
$\A_K^\times/K^\times$, a unitary cuspidal representation of
$\GL_1(\A_K)$. Applying \cite[Corollary~192.5(a)]{LiuBC}, whose condition holds for
every finite $K/F$ by \cite[Theorem~1.1(2)]{LiuBC}, to $\mathbf 1_K$ gives a unitary isobaric sum $A_K$ over $F$ of rank
$[K:F]$. Let $v$ be a finite place of $F$ unramified in $K$. Every
$w\mid v$ is unramified over $v$, and $\mathbf 1_{K,w}$ is unramified
with Satake multiset $\{1\}$. Hence $A_{K,v}$ is unramified, and its
Satake multiset consists, for each $w\mid v$, of the $f(w/v)$ roots of
$c^{f(w/v)}=1$. Since $\prod_{\zeta^f=1}(1-X\zeta)=1-X^f$,
\[
 \det(1-Xa_{A_K,v})=\prod_{w\mid v}\big(1-X^{f(w/v)}\big)
\]
at every finite $v$ unramified in $K$, hence at almost every finite $v$.
No Galois hypothesis on $K/F$ is needed.
\end{proof}

\begin{theorem}[{Forward reduction, \cite[Theorem~1.1]{LiuSA}}]\label{thm:asm-forward}
For every number field $F$ the following statement holds. It is proved in
\cite{LiuSA}, and we quote it verbatim.
\begingroup\renewcommand{\G}{G_F}%
\begin{restatement}
\textbf{Theorem (Forward reduction).}
The assertion $\perm(F)$ is equivalent to the existence of an everywhere
match for every Artin representation of $\G$. Each match is then unique
in either direction and respects direct sums. A nonzero representation is
irreducible exactly when its sum consists of one cuspidal representation
of multiplicity one. In fact, under $\perm(F)$ every weak match is an
everywhere match.
\end{restatement}
\endgroup
\end{theorem}

\begin{junction}[Scope of the five laws]\label{lem:fiveexact}
The simultaneous realization of (C), (C$'$), (U), (G) and (Fr)
over all number fields is equivalent to $\perm(F)$ for every
number field $F$.
\end{junction}
\begin{proof}
For the forward implication let $K/F$ be finite, embed $F$ in
$\overline\Q$, and let $P$ be the permutation representation of
$\operatorname{Gal}(\overline\Q/F)$ on the complex vector space with
orthonormal basis the $F$-embeddings of $K$ in $\overline\Q$.
It factors through the finite Galois group of the normal closure.
Applying the weak Artin lemma under (C), (C$'$), (U), (G) and (Fr)
in \cite[Lemma~61.354]{LiuLG}
gives a unitary isobaric sum $A_K$
with the spectrum of $P(\Phi_v)$ at almost all finite $v$. Indeed
$\rho=P\circ g|_{Z_F}$ is continuous and unitary. Applying (C) to
$\operatorname{tr}\rho$, then (C$'$) and (U), gives the spectrum of
$\rho(F_v)$ there, and (Fr) and (G) identify it with that of $P(\Phi_v)$.
Discard also places ramified in the normal closure. The decomposition
group acts on the embeddings through a cyclic group generated by
geometric Frobenius. Its orbits correspond to the factors $K_w$ of
$K\otimes_F F_v$: the embeddings of each factor form a transitive set
of size $[K_w:F_v]=f(w/v)$. Thus Frobenius acts on each such set by
one cycle, of characteristic polynomial $T^{f(w/v)}-1$, so
$\det(1-XP(\Phi_v))=\prod_{w\mid v}(1-X^{f(w/v)})$; $\Phi_v^{-1}$ gives
the same polynomial. The permutation representation is given before
(C) is applied, so (A) is unnecessary.
Conversely, suppose $\perm(F)$ holds for every number field $F$.
Take $Z=\operatorname{Gal}(\overline\Q/\Q)$ and $g$ the identity.
Use the inclusions of local Weil groups into decomposition groups
at finite places, ignoring the $\SU(2)$ factor, and the projection
onto the decomposition group at infinity. These maps give (G).
At a fixed prolongation take $F_v=j_v(\Phi_v,1)$.
If $h\in\G_F$ transports the prolongation to another one, the new
decomposition group is $hD_vh^{-1}$ and the transported lift is
$h\Phi_vh^{-1}$. Its image is conjugate to $F_v$ in $Z_F=\G_F$,
as required in (Fr). This changes the prolongation and lift together.
Two arbitrary lifts at one prolongation need not be conjugate. Use the relation of Definition~\ref{src:def:lgdatum}.

Every continuous unitary representation of $Z_F$ has finite image.
Indeed the operator norm ball of radius one about the identity
contains no nontrivial subgroup of a unitary group: an eigenvalue
$e^{\mathrm i\theta}\ne1$, $0<|\theta|\le\pi$, has a power $e^{\mathrm ik\theta}$
with $\Re e^{\mathrm ik\theta}\le0$ (take the least $k\ge1$ with
$k|\theta|\ge\pi/2$). Continuity gives
an open subgroup mapping into this ball, hence into the identity,
and the subgroup has finite index. Applying
Theorem~\ref{thm:asm-forward} now gives (C), while (C$'$) holds by
definition. For (U), equal characters give equal traces on all powers
of $F_v$, hence equal eigenvalue multisets by Newton's identities.
Thus existence of a system satisfying just these five laws is
equivalent to the permutation assertion over all fields. This
construction fails (A) already for the unitary idele class character
$|\cdot|_{\A_\Q}^{\mathrm i}$. Indeed finite image would force
$p^{-\mathrm i}$ and $q^{-\mathrm i}$ to be roots of unity for two
distinct good primes $p,q$. Then $\log p/\log q$ would be rational,
contradicting unique factorization.
\end{proof}

\noindent\emph{Reading.} In these quotations $G_F=\operatorname{Gal}(\overline
F/F)$; an \emph{Artin representation} is a continuous representation of $G_F$
on a finite-dimensional complex vector space; a \emph{unitary isobaric sum}
$A$ over $F$ is a finite multiset (possibly empty) of unitary cuspidal
automorphic representations $\pi$ of groups $\GL_{n_\pi}(\A_F)$, in degree one
the unitary idele class characters; $a_{A,v}$ is the direct sum of the
Satake matrices of the members of $A$ at a place where all are spherical,
normalized so that the standard Euler factor is
$\det(1-q_v^{-s}a_{A,v})^{-1}$; a pair $(V,A)$ of an Artin representation and
a unitary isobaric sum is a \emph{weak match} if, outside a finite set of
places, both are unramified and $\det(1-XV(\Phi_v))=\det(1-Xa_{A,v})$,
$\Phi_v$ a geometric Frobenius; and an \emph{everywhere match} means equality
up to isomorphism of the local Langlands parameters at every place, with zero
monodromy on the Artin side. The local correspondence used there is
normalized so that at a finite place where a member of $A$ is spherical, its
parameter is unramified and sends a geometric Frobenius to the diagonal matrix
of its Satake parameters (the usual compatibility with unramified
representations, which follows from the compatibility with characters,
normalized by class field theory so that uniformizers correspond to geometric
Frobenius elements, and with Langlands quotients, since a spherical
representation is the spherical subquotient of an unramified principal
series).

\noindent\emph{The everywhere match and the formal match relation.} The
source of (Art) uses the ordinary local Langlands correspondence, normalized by
local class field theory in degree one (uniformizers to geometric Frobenius
elements), determinants equal to central characters, twists, duals, and the
$L$- and $\varepsilon$-factors of pairs; at a finite place it attaches to an
Artin representation $V$ the parameter $(V|_{W_v},0)$ for a choice of
embedding over $F$ into $\overline{F_v}$, well defined up to equivalence. By
the uniqueness recalled below (Finite parameters) this correspondence agrees with
$\operatorname{rec}'$ at every finite place. Hence an everywhere match of $R$
and a unitary isobaric sum $A$ is exactly the match relation of the formal
statement: (i) $\operatorname{rec}'(A_v)\cong(R|_{W_v},0)$ at every finite $v$;
(ii) the same for every prime of $\overline\Q$ above $v$, i.e.\ for every
embedding into $\overline{F_v}$, since changing the embedding conjugates the
action and $\operatorname{rec}'$ is compatible with isomorphisms of local
fields; (iii) at a real place, $R|_{W_\R}$ factors through
$\operatorname{Gal}(\C/\R)=\{1,c\}$, so it is $p$ copies of the trivial
character and $m$ copies of the sign character, $(p,m)$ the signature of
$R(c)$, and equality of archimedean parameters says that the parameter of
$A_w$ is this sum; (iv) at a complex place $R|_{W_\C}$ is trivial, and
equality says that the parameter of $A_w$ is trivial; (v) $A$ is unitary by
definition of a unitary isobaric sum.

\begin{theorem}[{Classical and adelic forms, \cite[Theorem~3.2]{LiuSel}}]\label{hyp:Dict}
The following statement is proved in \cite{LiuSel}, and we quote it
verbatim; we refer to it as \textup{(Dict)}.
\begin{restatement}
\textbf{Theorem (Classical and adelic forms).}
A function on $G_\infty$ is a form of Definition~\ref{def:class} if and
only if it satisfies the central condition there and is a finite linear
combination of restrictions $\Phi(\,\cdot\,,1)$ of smooth $K_\infty$-finite
vectors in unitary cuspidal representations of $G(\A)$. In the forward
direction one can choose constituents so that every prescribed
archimedean compact transformation law, scalar law and differential
eigen-equation of the original form holds on the constituent vectors.
Each unitary cuspidal representation has a vector with nonzero identity
restriction.
\end{restatement}
\end{theorem}

\noindent\emph{Reading.} Here [def:class] denotes \cite[Definition~1.1]{LiuSel}. Such a form is a classical
congruence cusp form in the sense of Definition~\ref{def:asm-classform} below
(that definition reproduces the conditions of [def:class]: finite order on
$\cO_F^\times$ is the torsion-image condition there, and the two height
functions are polynomially equivalent), $G=\GL_n$ over a number field $F$,
$G_\infty=\GL_n(F\otimes_\Q\R)$, $K_\infty$ is as in
\S\ref{subsec:asm-objects}, and $\Phi(\,\cdot\,,1)$ is the restriction of an
adelic function to $G_\infty\times\{1\}$. We use the forward direction only
for the following laws, each an archimedean compact transformation law,
scalar law or differential eigen-equation in the sense of the quotation:
right invariance or a right type under $\mathrm{SO}(n)$, $\Ort(n)$, $\mathrm
U(n)$ or $\mathrm{SO}(2)$ at an infinite place; right invariance under
$\R_{>0}\cdot I_n$, or a transformation law under scalar matrices, at the
infinite places; and eigen-equations for $\Delta_w$, $\Delta$ and the Capelli
operators of \S\ref{subsec:asm-objects}. For the underlying classical
correspondence compare \cite[\S4]{BJ79}.

\emph{Order of dependence.} Lemma~\ref{hyp:Art} applies
\cite[Corollary~192.5(a)]{LiuBC} directly. The proof of the forward reduction in
\cite[Theorem~1.1]{LiuSA} and the classical dictionary in
\cite[Theorem~3.2]{LiuSel} do not depend on the conclusions of this
section. In particular, the applications of Theorem~B elsewhere in
\cite{LiuSel} are unnecessary for that dictionary.

\subsection{Conventions and definitions}\label{subsec:asm-objects}

\sectionopening{In this subsection, we fix the local groups, differential
operators, coefficients, parameters, cusp forms and Maass forms in terms of
which C1--C6 (Subsection~\ref{subsec:asm-conj}) are written, and define
classical congruence cusp forms (Definition~\ref{def:asm-classform}), the
forms of Theorem~\ref{hyp:Dict}.}

Throughout, $F$ (or $k$) is a number field, $n\ge1$, $F_\infty=F\otimes_\Q\R$,
$G_\infty=\GL_n(F_\infty)$, and
$K_\infty=\prod_{w\ \mathrm{real}}\Ort(n)\times\prod_{w\ \mathrm{complex}}\mathrm
U(n)$. For a positive integer $N$ put
$\Gamma(N)=\{\gamma\in\SL_n(\cO_F):\gamma\equiv1\bmod N\cO_F\}$, embedded
diagonally in $G_\infty$. For $0<i<n$ let $u_i(x)$ be the unipotent matrix
with upper right $i\times(n-i)$ block $x$, $P_i$ the upper block parabolic of
type $(i,n-i)$ and $N_i$ its unipotent radical.

\emph{Local groups.} Let $w$ be an infinite place and $\iota:F\to\C$ an
embedding inducing it. Via $\iota$ we identify $F_w$ with $\R$ ($w$ real)
or with $\C$ ($w$ complex, by the continuous isomorphism extending $\iota$);
a complex place has the two embeddings $\iota,\bar\iota$. Put
$G_w=\GL_n(F_w)$, $K_w=\Ort(n)$ resp.\ $\mathrm U(n)$ (the unitary
matrices), $Z_w$ the centre, $H_w=\SL_n(F_w)$ and $K_{H}=K_w\cap
H_w$ ($\mathrm{SO}(n)$ resp.\ $\mathrm{SU}(n)$). For a finite place $v$,
$\cO_v$, $\varpi_v$, $q_v$ are the integers, a uniformizer and the residue
cardinality, $G_v=\GL_n(F_v)$, $Z_v$ its centre, $K_v=\GL_n(\cO_v)$,
$H_v=\SL_n(F_v)$, $K_H=\SL_n(\cO_v)$, and
$t_i=\operatorname{diag}(\varpi_vI_i,I_{n-i})$ (depending on $\varpi_v$).

\emph{Derivatives, Casimir elements, Laplacians.} For a function $\varphi$ on
a group into which $G_w$ maps by $j$, and $X\in\mathrm M_n(F_w)$, put
$(X\varphi)(g)=\frac d{dt}\varphi(g\,j(\exp tX))|_{t=0}$. Let $E_{ab}$ be the
matrix units. At a real place put $\partial_{ab}=E_{ab}$. At a complex place
with the identification given by $\iota$, put
$\partial_{ab}=\frac12\big(E_{ab}-i\,(iE_{ab})\big)$ and
$\bar\partial_{ab}=\frac12\big(E_{ab}+i\,(iE_{ab})\big)$, where $(iE_{ab})$
denotes the derivative along the matrix $iE_{ab}$ (holomorphic and
antiholomorphic derivatives; for $\bar\iota$ the roles are exchanged). The
\emph{Casimir element at $\iota$} is $\Omega_\iota=\sum_{a,b}\partial_{ab}
\partial_{ba}$. The \emph{Laplacian at $w$} is
\[
 \Delta_w=-\tfrac12\sum_{a,b}E_{ab}E_{ba}\ \ (w\text{ real}),\quad
 \Delta_w=-\tfrac12\sum_{a,b}\big(E_{ab}E_{ba}-(iE_{ab})(iE_{ba})\big)
 =-(\Omega_\iota+\Omega_{\bar\iota})\ \ (w\text{ complex}),
\]
the last equality because $E_{ab}=\partial_{ab}+\bar\partial_{ab}$ and
$(iE_{ab})=i(\partial_{ab}-\bar\partial_{ab})$. The \emph{total Laplacian}
on functions on $G_\infty$ (or on $\GL_n(\A_F)$, acting on the archimedean
variable) is $\Delta=\sum_{w\mid\infty}\Delta_w$. On $\GL_n(\R)$ the Laplacian
is $\Delta=-\frac12\sum E_{ab}E_{ba}$.

\emph{Infinitesimal characters.} With $D_{ab}(u)=\partial_{ab}+\delta_{ab}
\big(u+\frac{n+1}2-b\big)$ ($u\in\C$, indices $1,\dots,n$) let
\[
 C_\iota(u)=\sum_{s\in S_n}\operatorname{sgn}(s)\,D_{s(1)1}(u)\,D_{s(2)2}(u)
 \cdots D_{s(n)n}(u)
\]
(a composition of differential operators; the factor of the last column
acts first). A function $\varphi$ smooth along $G_w$ has \emph{infinitesimal
character} $l=\{z_1,\dots,z_n\}$ (a multiset) \emph{at $\iota$} if
$C_\iota(u)\varphi=\prod_j(u+z_j)\varphi$ for all $u\in\C$. The coefficients
of the polynomial $C_\iota(u)$ in $u$ (the Capelli elements) lie in the
centre of the enveloping algebra of $\mathfrak{gl}_n$ (in the variables
$\partial_{ab}$) and generate it, and the Harish-Chandra homomorphism $\gamma$
maps $C_\iota(u)$ to $\prod_j(u+z_j)$ as a function of the parameter
$l=\{z_j\}$ (Capelli's identity \cite{HU91}; normalization: the character $|\det|^s$ of
$\GL_n(\R)$ has $l=\{s+\frac{n-1}2,\dots,s-\frac{n-1}2\}$, so the trivial
representation has $l=\rho=\{\frac{n-1}2,\frac{n-3}2,\dots,-\frac{n-1}2\}$).
Hence, if $\varphi$ has infinitesimal character $l$ at $\iota$, every element
$D$ of that centre satisfies $D\varphi=\gamma(D)(l)\,\varphi$, whether or not
$\varphi$ lies in an irreducible representation. An irreducible admissible
representation has an infinitesimal character at $\iota$, the common one of
its $K_w$-finite vectors. At a complex place the characters at $\iota$ and
at $\bar\iota$ are the holomorphic and the antiholomorphic halves of the
infinitesimal character.

\emph{Coefficients and integrability.} For a unitary representation $\sigma$
of a group on a Hilbert space $E$ and $u,v\in E$, the \emph{coefficient} is
$c_{u,v}(g)=\langle\sigma(g)u,v\rangle$ (linear in $u$). A function $f$ on
$G=\GL_n(F_v)$ (any place) is \emph{almost square integrable on $\PGL_n$}
if $|f|$ is invariant under the centre $Z$ and $|f|\in L^p(G/Z)$ for every
$p>2$; it is \emph{almost square integrable on $\SL_n$} if its restriction
to $H=\SL_n(F_v)$ lies in $L^p(H)$ for every $p>2$. (Haar measures exist by
Proposition~\ref{prop:SLhaar} and the quotient construction, and the
conditions do not depend on their normalization.) The formal clauses of this
kind are already stated on $\PGL_n=G/Z$ (or on $H$); this is also the reading
of \eqref{eq:coeff}. If the centre acts on $E$ by a unitary character (for
instance if $\sigma$ is irreducible, by Schur's lemma
\cite[Theorem~3.5]{Folland}), $|c_{u,v}|$ is $Z$-invariant; an irreducible
unitary $\sigma$ is \emph{tempered} if it satisfies \eqref{eq:coeff}, i.e.\
$c_{u,u}$ is almost square integrable on $\PGL_n$ for every $K$-finite $u$.
We use repeatedly that $HZ/Z$ is open of finite index in $G/Z$, that $H\to
HZ/Z$ has finite kernel, and that integrals of kernel-invariant functions over
$H$ and over $HZ/Z$ agree up to a positive constant (proof of
Theorem~\ref{thm:one}); at an infinite place the cosets of $HZ$ in $G$ have
representatives in the finite set $D=\{1,\operatorname{diag}(-1,1,\dots,1)\}
\subset K_w$ (real) resp.\ $D=\{1\}$ (complex).

\emph{Harish-Chandra's function.} Let $v$ be any place, $B$ the upper
triangular subgroup of $G_v$ and $f_0(bk)=\delta_B^{1/2}(b)=\prod_j|b_{jj}|_v^{
(n+1)/2-j}$ ($b\in B$, $k\in K_v$; $|\cdot|_v$ the normalized absolute value,
the square of the ordinary one at a complex place). Then
\[
 \Xi(g)=\int_{K_v}f_0(kg)\,dk\qquad(dk\text{ the Haar probability measure})
\]
is Harish-Chandra's function of $G_v$: the coefficient
$\langle\pi_0(g)f_0,f_0\rangle$ of the normalized spherical vector of the
unitary principal series $\pi_0$ induced from the trivial character of $B$,
realized on functions $h$ with $h(bx)=\delta_B^{1/2}(b)h(x)$ and inner product
$\int_{K_v}h_1\bar h_2$. The same construction on $H_v$ with $B\cap H_v$ and
$K_H$ gives Harish-Chandra's function $\Xi_H$ of $H_v$, which lies in
$L^{2+\eps}(H_v)$ for every $\eps>0$ (\cite[Theorem~2 and the preceding
estimate for $\Xi$]{CHH}, as recalled before Theorem~\ref{thm:archconj} and in
the proof of Theorem~\ref{thm:one}, finite places included). At a finite
place, $\varsigma(g)$ denotes the length function of \cite[\S I.1]{Wal03}, made
$Z$-invariant by passing to $\inf_{z\in Z}\varsigma(zg)$; the properties of
$\Xi$ we use are collected in Lemma~\ref{lem:asm-xi}; for the finite places
see \cite[\S II.1, in particular Lemme~II.1.1]{Wal03}.

\emph{Weak containment.} The restriction of a unitary representation $\sigma$
to $H$ is \emph{weakly contained} in the left regular representation
$\lambda_H$ of $H$ on $L^2(H)$ if for every Haar measure on $H$ and every
$f\in L^1(H)$, $\|\sigma(f)\|\le\|\lambda_H(f)\|$, where
$\sigma(f)=\int_Hf(h)\sigma(h)\,dh$ \cite[(2)]{CHH}. Equivalently, as in the
formal statement: whenever $|\langle\lambda_H(f)\phi,\psi\rangle|\le
C\|\phi\|\|\psi\|$ for all $\phi,\psi\in L^2(H)$, also
$|\langle\sigma(f)u,v\rangle|\le C\|u\|\|v\|$ for all $u,v$. Since
$\|\sigma(f)\|\le\|f\|_1$ and $\|\lambda_H(f)\|\le\|f\|_1$, it suffices to
check the inequality for $f\in C_c(H)$, which is dense in $L^1(H)$. A Hilbert
direct sum of representations whose restrictions to $H$ are weakly contained
in $\lambda_H$ has the same property, since $\|(\bigoplus_i\sigma_i)(f)\|=
\sup_i\|\sigma_i(f)\|$.

\emph{Archimedean parameters.} A parameter at $\iota$ is a representation
$a$ of the Weil group $W_{F_w}$ on $\C^n$ ($W_\C=\C^\times$,
$W_\R=\C^\times\cup j\C^\times$) whose restriction to $\C^\times$ is
diagonalizable with characters $(z/|z|)^{l_r}|z|_\C^{s_r}$, $l_r\in\Z$,
$s_r\in\C$, $|z|_\C=z\bar z$; the $\Re s_r$ are its \emph{exponents}. It is
\emph{bounded} if its image is bounded. To $a$ is attached its standard
module: the normalized induction, from the upper block parabolic with the
exponents in decreasing order, of the characters and (at real places) the
discrete series of $\GL_2(\R)$ determined by the irreducible summands of
$a$, realized on $K_w$-finite functions \cite{Lan}, \cite[\S\S2--3]{K}. An
irreducible unitary $\sigma$ \emph{has parameter} $a$ if the $K_w$-finite part
of $\sigma$ receives a nonzero $(\mathfrak g,K_w)$-map from this standard
module; by the Langlands classification (Remark~\ref{rem:archclauses}(b))
the parameter exists and is unique up to isomorphism, the map is onto, and
$\sigma$ is the Langlands quotient; when all exponents vanish the standard
module is irreducible and isomorphic to the $K_w$-finite part of $\sigma$.
Two irreducible unitary representations of $G_w$ whose $K_w$-finite parts are
isomorphic $(\mathfrak g,K_w)$-modules are unitarily equivalent
(Harish-Chandra; \cite[\S3.4]{Wallach}); in particular the parameter
determines $\sigma$ up to unitary equivalence.

\emph{Finite parameters.} At a finite place $v$, every Frobenius-semisimple
Weil--Deligne parameter of dimension $n$ is, uniquely up to order and
isomorphism, a direct sum of indecomposable parameters
$(\rho_r\otimes|\cdot|^{t_r})\otimes\mathrm{Sp}(m_r)$ with $\rho_r$ irreducible
of bounded image, $t_r\in\R$ and $m_r\ge1$ ($\mathrm{Sp}(m)$ centred, as before
Lemma~\ref{lem:boundedirr}); the $t_r$ are its
\emph{exponents}. The correspondence $\operatorname{rec}'$ of the formal
statement is a family, chosen once and for all, of
correspondences $\rho\mapsto\operatorname{rec}'(\rho)$, one for each finite
place of each number field. Its defining properties include compatibility
with characters in rank one, twists, central characters, duals, local field
isomorphisms and the normalized $L$- and $\varepsilon$-factor tests for
generic pairs, as well as the supercuspidal, segment and quotient rules.
Applying \cite[Theorem~7.8]{LiuLL} gives existence and uniqueness with
these normalizations. Indeed, the generic tests include the tests against
smaller supercuspidals with the normalized span condition. Together with
the rank-one rule and irreducibility these determine the correspondence
on supercuspidals. The centred segment rule then determines it on
essentially square-integrable representations, and the Langlands quotient
rule determines it on all irreducibles. Thus $\operatorname{rec}'$ agrees
up to isomorphism with the ordinary correspondence of Harris--Taylor
and Henniart \cite[Theorem~1.2.2 and \S\S2--4]{W}, which satisfies these
tests. Transport by a local field isomorphism preserves the rules and
tests when the additive character is transported as well.

\emph{Adelic cusp forms (C2).} Write $G=\GL_n(\A_k)$ and
$X=Z(\A_k)\GL_n(k)\backslash G$; the two standard models of $\GL_n(\A_k)$
(through the adele ring, and as $\GL_n(k\otimes\R)\times\GL_n(\A_{k,f})$) are
compared by the evident topological isomorphism compatible with
$\GL_n(k)$, coming from the topological ring isomorphism $\A_k=(k\otimes\R)
\times\A_{k,f}$. A \emph{cusp form} is a nonzero continuous bounded function
on $G$, left $\GL_n(k)$-invariant, on which each scalar matrix acts by a
scalar, with vanishing constant terms $\int_{N_i(k)\backslash N_i(\A_k)}
\varphi(ug)\,du$ for $0<i<n$. At a finite $v$, $\varphi$ has \emph{Satake
parameters} $a$ (a multiset of $n$ numbers) if it is right $K_v$-invariant and
$T_{v,i}\varphi=q_v^{i(n-i)/2}e_i(a)\varphi$ for $0\le i\le n$ and every
uniformizer, where $(T_{v,i}\varphi)(g)=\sum_{h\in K_vt_iK_v/K_v}\varphi(gh)$
and $e_i$ is the elementary symmetric function; an \emph{eigen cusp form} has
Satake parameters at almost all $v$. For a uniformizer $\varpi_v$, the
\emph{$i$-th $U$-operator} $U^{\varpi_v}_{v,i}$ at $v$ ($0<i<n$, unnormalized)
acts on functions right invariant under an open subgroup and under
$u_i(\cO_v^{i(n-i)})$ by $(U^{\varpi_v}_{v,i}\varphi)(g)=\sum_{b}\varphi(g\,
u_i(\tilde b)\,t_i)$, $b$ over $(\cO_v/\varpi_v)^{i(n-i)}$ with lifts
$\tilde b$; $c$ is a \emph{$U$-eigenvalue of $\varphi$} if
$U^{\varpi_v}_{v,i}\varphi=c\varphi$ for \emph{some} uniformizer $\varpi_v$.
For a smooth representation $\rho$ of $\GL_n(k_v)$, $c$ is a
\emph{$U$-eigenvalue of $\rho$} if $\sum_b\rho(u_i(\tilde b)t_i)y=cy$ for some
uniformizer and some $y\ne0$ fixed by $u_i(\cO_v^{i(n-i)})$. In (F4) and
(F5) the index $i$ also runs over $i=0$ and $i\ge n$, with
$U^{\varpi_v}_{v,0}$ the identity and $U^{\varpi_v}_{v,i}$, $i\ge n$, right
translation by the scalar $\varpi_v$ (the sum over $b$ has one term); then
$c=1$, resp.\ $c=\omega_{\sigma_v}(\varpi_v)$ for $\varphi$ in $\sigma$, and $c$
is the same $U$-eigenvalue of $\sigma_v$ (any $y\ne0$), by Schur's lemma. The
representation $\rho$ satisfies \emph{Casselman's bound} if for $0<i<n$, every
uniformizer, every $y$ with nonzero image $\bar y$ in the unnormalized Jacquet
module $\rho_{N_i}=\rho/\langle\rho(u)y'-y':u\in N_i\rangle$ and every $c$
with $\rho(t_i)\bar y=c\bar y$, one has $|c|\,q_v^{i(n-i)/2}\le1$. For bounded
measurable left $\GL_n(k)$-invariant $f,f'$ with the same unitary central
character, the \emph{automorphic coefficient} is
$c_{f,f'}(g)=\int_Xf(xg)\overline{f'(x)}\,dx$ (invariant probability
measure); it is \emph{almost square integrable along every place} if
$c_{f,f'}\circ j_v$ is almost square integrable on $\PGL_n$ for every place
$v$, $j_v:\GL_n(k_v)\to G$ the embedding. A \emph{square integrable cusp
function} for a unitary character $\eta$ of $Z(\A_k)/Z(k)$ is a measurable
left $\GL_n(k)$-invariant $f$ with $f(zg)=\eta(z)f(g)$, $|f|^2$ integrable on
$X$, and vanishing constant terms (for almost every $g$); they form the Hilbert
space $L^2_{\mathrm{cusp}}(\eta)$. A cusp form \emph{lies in} $\sigma\in\cA_n$
if it is a (continuous) element of the closed subspace $\cH_\sigma\subset
L^2_{\mathrm{cusp}}(\eta)$ realizing $\sigma$; it need not be smooth.

\emph{Rank two (C6).} Points are $p=(x,y)$ with $x\in F_\infty$ and
$y=(y_w)\in\R^{\{w\mid\infty\}}$; the \emph{upper half-space} is $y_w>0$ for
all $w$ (a product of upper half-planes $z_w=x_w+iy_w$ at real places and
hyperbolic $3$-spaces at complex places); $j=(0,1)$. An element
$g\in\GL_2(F_\infty)$ acts at real places by $gz$ for positive determinant and $\overline{gz}$
otherwise, and at complex places by the hyperbolic formula of
Lemma~\ref{lem:asm-gl2}. In both formulas retain the sign of the height
and set division by zero to zero. For a real place put $J_w(g,p)=(c_wz_w+d_w)/|c_wz_w
+d_w|$ ($g_w=(\begin{smallmatrix}a_w&b_w\\c_w&d_w\end{smallmatrix})$), and for
$k=(k_w)_{w\ \mathrm{real}}\in\Z^{r_1}$ write $J(g,p)^{-k}=\prod_{w\
\mathrm{real}}J_w(g,p)^{-k_w}$. The \emph{slash operator} is
$(f|_kg)(p)=J(g,p)^{-k}f(g\cdot p)$. Call $g$ \emph{positive} if $\det g_w>0$
at every real $w$, and write $G_\infty^+$ for the positive elements. A
\emph{Maass cusp form of weight $k$ and eigenvalues
$\mu=(\mu_w)_{w\mid\infty}$} is a function $f$ on points, zero off the upper
half-space and smooth on it, with
\begin{gather*}
 -y_w^2(\partial_{x_w}^2+\partial_{y_w}^2)f+ik_wy_w\partial_{x_w}f=\mu_wf
 \quad(w\text{ real}),\\
 -y_w^2(\partial_{x_{w,1}}^2+\partial_{x_{w,2}}^2+\partial_{y_w}^2)f+
 y_w\partial_{y_w}f=\mu_wf\quad(w\text{ complex})
\end{gather*}
($x_w=x_{w,1}+ix_{w,2}$ at complex $w$), $f|_k\gamma=f$ for $\gamma\in
\Gamma(N)$ for some $N\ge1$, $|f(p)|\le C(1+\|p\|+\|y^{-1}\|)^m$, and for
every $\sigma\in\SL_2(F)$ and $p$ the function $x'\mapsto(f|_k\sigma)(p+x')$
has mean zero on $F_\infty/M\cO_F$ for some $M\ge1$ (with respect to which it
is periodic). Its \emph{lift} is $F_f(g)=(f|_kg)(j)$ if $g$ is positive and
$F_f(g)=0$ otherwise; $f$ is \emph{holomorphic at} a real $w$ if
$y_w^{-k_w/2}f$ is holomorphic in $z_w$. A \emph{form family} of level
$\mathfrak n\ne0$ (an integral ideal), character $\chi$ (a completely multiplicative
function on the integral ideals, $\chi(\mathfrak a\mathfrak b)=\chi(\mathfrak a)
\chi(\mathfrak b)$ and $\chi(\cO_F)=1$, vanishing on the primes dividing
$\mathfrak n$), weight $k$ and eigenvalues $\mu$ is a family $f=(f_{\mathfrak a})$,
indexed by the fractional ideals, of Maass cusp forms of weight $k$ and
eigenvalues $\mu$ with $\chi(\mathfrak c)\,f_{\mathfrak a}|_k\gamma=f_{\mathfrak
b}$ whenever $(\mathfrak c,\mathfrak a,\mathfrak b,\gamma)$ is \emph{linked}:
$\mathfrak c$ is integral and $\gamma\in\GL_2(F)$ has
$\gamma_{11}\in\mathfrak c\mathfrak a\mathfrak b^{-1}$,
$\gamma_{12}\in\mathfrak c\mathfrak a$, $\gamma_{21}\in\mathfrak c\mathfrak n
\mathfrak b^{-1}$, $\gamma_{22}\in\mathfrak c$, $\gamma_{22}-1\in\mathfrak n$,
$(\det\gamma)=\mathfrak c^2\mathfrak a\mathfrak b^{-1}$, $\gamma$ positive.
Write $\mathrm{Fam}(\mathfrak n,\chi,k,\mu)$ for the space of form families.
For a prime $\mathfrak p$ the family operator (normalized by
$q_{\mathfrak p}^{-1/2}$) is
\[
 (T_{\mathfrak p}f)_{\mathfrak a}(p)=q_{\mathfrak p}^{-1/2}\Big(\sum_{\beta\in
 \mathfrak a/\mathfrak a\mathfrak p}f_{\mathfrak a\mathfrak p}(p+\beta)+
 \chi(\mathfrak p)f_{\mathfrak a\mathfrak p^{-1}}(p)\Big)
\]
($\beta$ through any representatives, embedded in $F_\infty$). An
\emph{eigenfamily} is a nonzero family with $T_{\mathfrak p}f=b_{\mathfrak p}f$
for all $\mathfrak p\nmid\mathfrak n$. A function $\phi$ on $\GL_2(\A_F)$
\emph{adelizes} $f$ if it is right invariant under
$K_1(\mathfrak p^{e})=\{\kappa\in\GL_2(\cO_{\mathfrak p}):\kappa_{21}\equiv0,
\ \kappa_{22}\equiv1\bmod\mathfrak p^{e}\}$, $e=\ord_{\mathfrak p}\mathfrak n$,
at every $\mathfrak p$, and $\phi(g\,\operatorname{diag}(t,1))=F_{f_{\mathfrak
a}}(g)$ for every $\mathfrak a$, every finite idele $t$ with $\ord_vt_v=
\ord_v\mathfrak a$ for all $v$, and every positive $g\in\GL_2(F_\infty)$. A
unitary cuspidal $\pi$ of $\GL_2(\A_F)$ is \emph{attached} to the eigenfamily
if at every $\mathfrak p\nmid\mathfrak n$ its Satake parameters are the roots
of $X^2-b_{\mathfrak p}X+\chi(\mathfrak p)$ and exactly one vector of $\pi$
adelizes $f$.

\begin{definition}\label{def:asm-classform}
A \emph{classical congruence cusp form} of rank $n$ over $F$ is a function
$\varphi:G_\infty\to\C$ such that: $\varphi$ is smooth and right
$K_\infty$-finite; $P(\Delta)\varphi=0$ for some nonzero polynomial $P$
(equivalently, the iterates $\Delta^m\varphi$ span a finite-dimensional
space); $\varphi$ is left $\Gamma(N)$-invariant for some $N\ge1$; there is a
unitary character $\omega$ of $F_\infty^\times$, of finite order on
$\cO_F^\times$, with $\varphi(zg)=\omega(z)\varphi(g)$ for scalar $z$ (the
\emph{central condition}); $|\varphi(g)|\le C\|g\|^m$ for some $C,m$, with
$\|g\|=1+\sum_{a,b}(|g_{ab}|+|(g^{-1})_{ab}|)$; and for every
$\sigma\in\GL_n(F)$, every $0<i<n$ and every $g$, the function
$x\mapsto\varphi(\sigma u_i(x)g)$ on $F_\infty^{i(n-i)}$ has mean zero over
$F_\infty^{i(n-i)}/M\cO_F^{i(n-i)}$ for some period $M\ge1$.
\end{definition}

\subsection{The six statements in classical terms}\label{subsec:asm-conj}

\sectionopening{In this subsection, we state C1--C6, the six parts of the
formal statement, with the notions of Subsection~\ref{subsec:asm-objects}.
Theorem~\ref{thm:asm-main} (Subsection~\ref{subsec:asm-main}) proves them
by applying Hypothesis~\ref{hyp:LD}, and Corollary~\ref{cor:frameonly}
proves them without it.}

\begin{enumerate}
\item[\textbf{C1.}] For every local Langlands correspondence
$\operatorname{rec}$ at the finite places of number fields that is
injective and surjective and compatible with central characters, twists,
duals, pair factors, supercuspidal support, segments and Langlands quotients
(as in Remark~\ref{rem:datumrec}; that is, for every triple of an Artin
map, an $\varepsilon$-factor function and a correspondence satisfying the formal
local-Langlands-data condition), every number field $F$, $n\ge1$ and
$\bpi\in\cA_n$ over $F$: (i) at every place $v$ there is a nonzero $\phi$ in
the space of $\bpi$ whose global coefficient $c_\phi$ of
\S\ref{sec:one} is in $L^{2+\eps}(\SL_n(F_v))$ for every $\eps>0$;
(ii) for every family of local parameters of $\bpi$ (the
$\operatorname{rec}(\bpi_v)$ at finite $v$ and the parameters of $\bpi_w$ at
the embeddings), each finite parameter is a direct sum of indecomposable
Weil--Deligne parameters of absolute determinant $1$ (equivalently, it is
bounded on $W_{F_v}$ in the $W_{F_v}\times\SL_2(\C)$ convention), and each
archimedean parameter has exponents zero; (iii) at every finite $v$ where
$\bpi$ is spherical the Satake parameters have modulus one.

\item[\textbf{C2.}] For every number field $k$ (in the formal statement, a
subfield of a fixed algebraic closure of $\Q$; every number field is
isomorphic to one) and every $n\ge1$, with $\cA_n$ over $k$ and the notions
of \S\ref{subsec:asm-objects}:
\begin{enumerate}
\item[(F)] (F1) A topological isomorphism comparing the two models of
$\GL_n(\A_k)$, compatible with $\GL_n(k)$, exists, and $X$ carries a unique
invariant probability measure. (F2) Every eigen cusp form lies in exactly one
$\sigma\in\cA_n$. (F3) If a cusp form $\varphi$ has Satake parameters $a_v$ at
almost all $v$, a unitary cuspidal $\pi$ has the Satake parameters $a_v$ at
almost all $v$ iff $\varphi$ lies in $\pi$. (F4) If an eigen cusp form
$\varphi$ lies in $\sigma$, then: Satake parameters of $\varphi$ at $v$ are
those of $\sigma_v$ (which is then spherical); if
$U^{\varpi_v}_{v,i}\varphi=c\varphi$ for some uniformizer $\varpi_v$, then $c$
is a $U$-eigenvalue of $\sigma_v$ for the same uniformizer; an infinitesimal
character of $\varphi$ at an embedding is that of $\sigma$ there. (F5) Every
cusp form satisfies the three conditions of (F4) with some $\sigma\in\cA_n$.
(F6) Every $\sigma$ contains an eigen cusp form having at every spherical $v$
the Satake parameters of $\sigma_v$ and at every embedding the infinitesimal
character of $\sigma$. (F7) $\sigma$ has a nonzero $K$-finite vector, and
every nonzero $K$-finite vector of $\sigma$ is an eigen cusp form. (F8) For
every invariant probability measure on $X$ there is a unitary character $\eta$
such that every bounded vector of $\sigma$ is a square integrable cusp
function for $\eta$.
\item[(T)] For every $\sigma\in\cA_n$: (T1) at every finite $v$ the parameter
$\operatorname{rec}'(\sigma_v)$, for the correspondence $\operatorname{rec}'$
fixed by the formal statement, has exponents zero, and the parameters of
$\sigma$ at the infinite places have exponents zero; (T2) at every finite $v$,
$\sigma_v$ is admissible, unitary and generic; (T3) at every finite $v$, every
smooth coefficient of $\sigma_v$ is almost square integrable on $\PGL_n$, and
$\sigma_v$ satisfies Casselman's bound; (T4) the automorphic coefficient of
two arbitrary cusp forms lying in $\sigma$ is almost square integrable along
every place; (T5) at spherical $v$ the Satake parameters have modulus one;
(T6) at every finite $v$, the inverse $L$-factor of the parameter
$\operatorname{rec}'(\sigma_v)=(r,N)$, $\det(1-q_v^{-s}r(\Phi_v)\mid(\ker N)^{I_v})$,
is a polynomial in $q_v^{-s}$ whose reciprocal roots have absolute values
$q_v^{-j/2}$, $j\in\Z_{\ge0}$;
(T7) for $0<i<n$, every $U$-eigenvalue $c$ of $\sigma_v$, for every
uniformizer, satisfies $|c|\le q_v^{i(n-i)/2}$; (T8) every $z$ in the
infinitesimal character of $\sigma$ at every embedding has $2\Re z\in\Z$; (T9)
at a real place $w$ (resp.\ a complex place $w$ with its embedding $\iota$),
for every $K$-finite vector $\psi$ of $\sigma$:
$\Omega_\iota\psi=\big(\sum_{z\in l}z^2-\frac{n^3-n}{12}\big)\psi$, $l$ the
infinitesimal character at $\iota$; and if $\psi\ne0$ is $\mathrm{SO}(n)$-
(resp.\ $\mathrm U(n)$-) invariant at $w$, then all $z\in l$ have $\Re z=0$,
and $\Delta_w\psi=x\psi$ with $x$ real, $x\ge(n^3-n)/24$ (resp.\
$\Omega_\iota\psi=-x\psi$ with $x$ real, $x\ge(n^3-n)/12$).
\item[(Sp)] For all square integrable cusp functions $f,f'$ for the same
$\eta$, the integral defining $c_{f,f'}(g)$ converges absolutely for every
$g$, and $c_{f,f'}$ is almost square integrable along every place.
\item[(H)] If a cusp form $\varphi$ is right $K_v$-invariant and
$T_{v,i}\varphi=c\varphi$ ($0\le i\le n$) for some uniformizer, then
$|c|\le\binom ni q_v^{i(n-i)/2}$.
\item[(SB)] If a cusp form has an infinitesimal character $l$ at an
embedding $\iota$ and is right $\mathrm{SO}(n)$- (resp.\ $\mathrm U(n)$-)
invariant at the place of $\iota$, then every $z\in l$ has $\Re z=0$.
\item[(Lo)] With the correspondence $\operatorname{rec}'$ fixed by the formal
statement: for every finite $v$ and every smooth irreducible representation
$\rho$ of $\GL_n(k_v)$ with an invariant inner product: if $\rho$ is generic,
then $\operatorname{rec}'(\rho)$ has exponents zero iff $\rho$ satisfies
Casselman's bound; and $\rho$ satisfies Casselman's bound iff all its smooth
coefficients are almost square integrable on $\PGL_n$.
\item[(AM)] An isomorphism of algebraic closures of $k$ (the fixed one and
the one used for Galois groups) exists, and for every such isomorphism $c$:
for every Artin representation $R$ of $\operatorname{Gal}(\bar k/k)$ of
dimension $n$ there is a continuous $r$ dual to $R$ along $c$ ($r\cong
R^\vee$ after transport by $c$), and every continuous $r$ arises so; and for
$r$ dual to $R$ along $c$: there is a unique unitary isobaric sum $A$ forming
an everywhere match with $R$; a unitary isobaric sum $A'$ is this $A$ iff at
almost all $v$ the representation $r$ is unramified and the characteristic
polynomial of $r$ at an arithmetic Frobenius is $\prod_{\alpha\in
a_{A',v}}(X-\alpha)$; and then at every $v$ where $A$ is spherical, $r$
(equivalently $R$) is unramified and the eigenvalues of $R$ at a geometric
Frobenius are the Satake parameters of $A$.
\end{enumerate}

\item[\textbf{C3.}] For every number field $F$, every $n\ge1$ and every
embedding $\iota:F\to\C$, with place $w$ and $G_w=\GL_n(F_w)$:
\begin{enumerate}
\item[(a)] $\cA_n\ne\emptyset$.
\item[(a$'$)] If $\iota$ is real, $F_w\cong\R$ as topological rings; if
$\iota$ is complex, there is a continuous isomorphism $F_w\cong\C$ extending
$\iota$.
\item[(b)] For every irreducible unitary representation $\sigma$ of $G_w$ on
a Hilbert space $E$: (b1) the $K_w$-finite vectors are dense, form a
subspace stable under $K_w$ and under the derivatives $X$ (which exist on
them), which is an irreducible and admissible $(\mathfrak g,K_w)$-module, the
derivatives are linear in $X$, satisfy the bracket relation and are
$K_w$-equivariant; and every scalar matrix acts on $E$ by a scalar;
(b2) $\sigma$ has a parameter $a$, unique up to isomorphism; the parameter
determines $\sigma$ up to unitary equivalence; for every realization $M$ of
the standard module of $a$ (any ordering of the blocks with non-increasing
real parts of exponents), there is a surjective intertwiner from $M$ onto the
$K_w$-finite part of $\sigma$ killing every proper submodule, so $\sigma$ is
the Langlands quotient, and it is bijective when the exponents of $a$
vanish; (b3) the unitary
group $K_w$ with its Haar probability measure, and $\Xi$, are as in
\S\ref{subsec:asm-objects}, and $\Xi$ is almost square integrable on
$\PGL_n$; (b4) for $\sigma$ and its parameter $a$ the following eight
conditions are equivalent:
 \begin{enumerate}
 \item[(1)] $a$ has exponents zero;
 \item[(2)] $a$ is bounded;
 \item[(3)] some parameter $b$ with exponents zero has standard module
 isomorphic to the $K_w$-finite part of $\sigma$;
 \item[(4)] there is $u\ne0$ in $E$ with $c_{u,u}$ almost square integrable
 on $\SL_n$;
 \item[(5)] there are $u,v\in E$ with $c_{u,v}\not\equiv0$ almost square
 integrable on $\PGL_n$;
 \item[(6)] $c_{u,v}$ is almost square integrable on $\PGL_n$ for
 \emph{all} $u,v\in E$;
 \item[(7)] for all $K_w$-finite $u,v$ there is $C$ with $|c_{u,v}|\le
 C\,\Xi$ on $G_w$;
 \item[(8)] the restriction of $\sigma$ to $\SL_n(F_w)$ is weakly contained
 in the regular representation (and $\SL_n(F_w)$ has a Haar measure);
 \end{enumerate}
(b5) some $\sigma$ satisfies (8), and for $n\ge2$ some $\sigma$ does not.
\item[(c)] For every $\bpi\in\cA_n$ over $F$ the component $\sigma=\bpi_w$
(for the identification of $F_w$ given by $\iota$) satisfies the following.
Write $V_\bpi$ for the space of $\bpi$ in the formal statement, i.e.\ its
smooth $K$-finite automorphic forms. (c1) For an irreducible unitary
$\sigma'$ of $G_w$, $V_\bpi$ is contained in (hence equal to) the linear span,
without closure, of the images of the $K_w$-finite part of $\sigma'$ under the
$(\mathfrak g,K_w)$-intertwiners from it into $V_\bpi$, iff
$\sigma'\cong\sigma$. (c2) $X$ carries a unique invariant probability measure
(Lemma~\ref{lem:asm-forms}\,(F1)), and for it and two intertwiners $T,T'$ of
the $K_w$-finite part of $\sigma$ into $V_\bpi$ the Petersson coefficient
$\langle\bpi(g)Tu,T'v\rangle$ equals $c\langle\sigma(g)u,v\rangle$ for a
constant $c$, which vanishes for $T=T'$ only if $T=0$. (c3) For every set $M$
of functions on $G_w$, $V_\bpi$ receives a nonzero map from $M$ (a linear map
$S$ on functions, nonzero on some element of $M$, carrying $M$ into $V_\bpi$
with $S(R(k)m)=R(k)S(m)$ and $S(Xm)=XS(m)$ for $m\in M$, $k\in K_w$,
$X\in\mathfrak g$, whenever defined) iff the
$K_w$-finite part of $\sigma$ does; in particular the parameter of $\bpi$ at
$\iota$ is that of $\sigma$. (c4) $\sigma$ with its parameter satisfies
(1)--(8).
\end{enumerate}

\item[\textbf{C4.}] For all $n,N\ge1$ and every function $\varphi\ne0$ on
$\GL_n(\R)$ that is bounded, right invariant under $\R_{>0}\Ort(n)$, left
invariant under $\Gamma(N)\subset\SL_n(\Z)$, and \emph{cuspidal}:
$\int_{[0,N]^{i(n-i)}}\varphi(\gamma u_i(x)g)\,dx=0$ for every $\gamma\in
\SL_n(\Z)$, $0<i<n$ and $g$: (i) if $\varphi$ has an infinitesimal character
$l$, every $z\in l$ is purely imaginary; (ii) if $\varphi$ is smooth with
$\Delta\varphi=c\varphi$, then $c$ is real and $c\ge(n^3-n)/24$.

\item[\textbf{C5.}] For every $n\ge0$ ($n=0$: the trivial group),
$\SL_n(F_v)$ carries a Haar measure for every completion $F_v$, archimedean
or not.

\item[\textbf{C6.}] For every number field $F$:
\begin{enumerate}
\item[(6a)] (for every $n\ge1$) \emph{dictionary}: $\varphi$ is a classical
congruence cusp form iff it satisfies the central condition and is a finite
linear combination of restrictions to $G_\infty$ of smooth $K_\infty$-finite
vectors of unitary cuspidal representations; \emph{back}: every such
restriction is a classical congruence cusp form, and for each such
representation some restriction is nonzero; \emph{bounded}: classical
congruence cusp forms are bounded; \emph{exponents}: a nonzero one with an
infinitesimal character $l$ at an embedding has $2\Re z\in\Z$ for $z\in l$;
\emph{real}, \emph{complex}: a nonzero one fixed by $\mathrm{SO}(n)$ (resp.\
$\mathrm U(n)$) at $w$ has purely imaginary infinitesimal character there
(whenever it has one), and $\Delta_w\varphi=c\varphi$ implies $c$ real,
$c\ge(n^3-n)/24$ (resp.\ $c\ge(n^3-n)/6$); \emph{all}: if it is fixed by
$\mathrm{SO}(n)$, resp.\ $\mathrm U(n)$, at every infinite place and
$\Delta\varphi=c\varphi$, then $c$ is real and $c\ge(r_1+4r_2)(n^3-n)/24$.
\item[(6b)] \emph{action}: $f|_k1=f$, and for every $g$ and every positive
$h$, $h$ preserves the upper half-space and $(f|_kg)|_kh=f|_k(gh)$ there;
\emph{lift}: $f$ is a Maass cusp form of weight $k$ and eigenvalues $\mu$ iff
$f$ vanishes off the upper half-space, $F_f$ is a classical congruence cusp
form, and $\Delta_wF_f=\mu_wF_f$ for every $w\mid\infty$; \emph{bounded}:
Maass cusp forms are bounded; \emph{real}: at a real place $w$, $f\ne0$ implies
$\mu_w$ real with $\mu_w\ge1/4$, or $\mu_w=(\ell/2)(1-\ell/2)$ for an integer
$2\le\ell\le|k_w|$, $\ell\equiv k_w\bmod2$; and $\mu_w=(k_w/2)(1-k_w/2)$
implies that $f$ is holomorphic at $w$; \emph{complex}: at a complex place,
$f\ne0$ implies $\mu_w$ real, $\mu_w\ge1$.
\item[(6c)] \emph{ideles}: every fractional ideal $\mathfrak a$ is the ideal
of a finite idele; \emph{span}: for every level $\mathfrak n$ and character
$\chi$ (for these the zero family is a form family, which is all that is
assumed), every weight $k$ and eigenvalues $\mu$,
the form families form a finite-dimensional space spanned by eigenfamilies;
\emph{representation}: every eigenfamily has exactly one attached unitary
cuspidal $\pi$, and at $\mathfrak p\nmid\mathfrak n$ the roots of
$X^2-b_{\mathfrak p}X+\chi(\mathfrak p)$ have modulus one; \emph{back}: if
$\pi$ is unitary cuspidal, $\mathfrak n\ne0$, $f$ vanishes off the upper
half-space and a nonzero vector of $\pi$ adelizes $f$, then for suitable
$\chi,\mu,b$ the family $f$ is an eigenfamily to which $\pi$ is attached.
\item[(6d)] For every weight $k=(k_w)_{w\ \mathrm{real}}$ there is an
eigenfamily of weight $k$ (for some level, character and eigenvalues).
\end{enumerate}
And (6e): for every $N\ge1$, over $\Q$, with the classical notions (Maass
forms of weight $k$ and Dirichlet character $\chi$ modulo $N$ on
$\Gamma_0(N)$; $T_p^{\mathrm M}f(z)=p^{-1/2}\big(\chi(p)f(pz)+
\sum_{0\le j<p}f((z+j)/p)\big)$ for every integer $p>0$; holomorphic cusp
forms $g$ of weight $k$ on $\Gamma_1(N)$ with $g|\gamma=\chi(d)g$ on
$\Gamma_0(N)$, and $T_p^{\mathrm h}g=p^{-(k-1)/2}\big(\chi(p)p^{k-1}g(pz)+
p^{-1}\sum_{0\le j<p}g((z+j)/p)\big)$, for prime $p$ this is the usual operator divided by
$p^{(k-1)/2}$): weight $0$ agrees with the standard definition of Maass cusp
forms; $f$ is a Maass form of weight $k$, character $\chi$ and eigenvalue
$\mu$ iff its family $\mathfrak a\mapsto f(z/\mathrm N\mathfrak a)$ is a form
family of level $(N)$, character $\chi\circ\mathrm N$, weight $k$ and
eigenvalue $\mu$; the family of $f$ vanishes iff $f=0$; for such $f$ and
every prime $p$, the family operator $T_{(p)}$ applied to the family of $f$
is the family of $T_p^{\mathrm M}f$; every nonzero form family $g$ of level
$(N)$, with any character $\psi$, arises in this way: $g$ is the family of
some $f$ and $\psi(\mathfrak c)=\chi(\mathrm N\mathfrak c)$ for every nonzero
$\mathfrak c$, for some Dirichlet character $\chi$ modulo $N$; and for
$k=w+1\ge1$, $y^{k/2}g$ is a Maass form of weight $k$, character $\chi$ and
eigenvalue $(1-w^2)/4$ iff $g$ is a holomorphic cusp form of weight $k$ and
character $\chi$, and $T_p^{\mathrm M}(y^{k/2}g)=y^{k/2}T_p^{\mathrm h}g$ for
every function $g$ and every integer $p>0$ (with $T^{\mathrm M}_p$ in weight
$0$).
\end{enumerate}

\subsection{All vectors at the finite places}\label{subsec:asm-flags}

\sectionopening{In this subsection, we prove Lemma~\ref{lem:asm-ksfin}, the
finite-place analogue of Lemma~\ref{lem:asm-ks}
(Subsection~\ref{subsec:asm-lemmas}); it gives the finite-place parts of (T4)
and (Sp) in the proof of Theorem~\ref{thm:asm-main}.}

At an infinite place, almost square integrability of the coefficients of
\emph{arbitrary} vectors is proved in Lemma~\ref{lem:asm-ks} from the
Kunze--Stein phenomenon for $\SL_n(\R)$ and $\SL_n(\C)$ \cite{Cow78}. At a
finite place the same argument applies, with the Kunze--Stein phenomenon for
$p$-adic $\SL_n$ in place of \cite{Cow78}.

\begin{lemma}\label{lem:asm-ksfin}
Let $v$ be a finite place and $\rho$ a unitary representation of
$G_v=\GL_n(F_v)$ on a Hilbert space $E$ which is a Hilbert direct sum of
tempered irreducible unitary representations, with $Z_v$ acting by one
unitary character. Then for all $u,u'\in E$, smooth or not, the coefficient
$c_{u,u'}(g)=\langle\rho(g)u,u'\rangle$ is almost square integrable on
$\PGL_n(F_v)$ and on $\SL_n(F_v)$.
\end{lemma}

\begin{proof}
For $n=1$, $H_v$ is trivial and $G_v/Z_v$ a point; assume $n\ge2$ and write
$H=H_v=\SL_n(F_v)$.

\proofstep{Weak containment} Each summand $\sigma$ of $\rho$
is tempered, so the diagonal coefficients of its $K_v$-finite (= smooth)
vectors are almost square integrable on $G_v/Z_v$, hence (finite kernel of
$H\to HZ_v/Z_v$, \S\ref{subsec:asm-objects}) on $H$; by \cite[Theorem~1]{CHH},
applied on $H$ to the cyclic subspace generated by each smooth vector, the
restriction of $\sigma|_H$ to each such subspace is weakly contained in
$\lambda_H$, and the passage from these (overlapping) cyclic subspaces, which
span a dense subspace, to all of $\sigma|_H$ is the power argument in the
proof of Theorem~\ref{thm:one}; so $\sigma|_H$ is weakly contained in
$\lambda_H$; by the direct-sum remark of
\S\ref{subsec:asm-objects} so is $\rho|_H$.

\proofstep{Kunze--Stein} $\SL_n$ is
split, simply connected and absolutely almost simple over $F_v$, hence a
simply connected simple linear algebraic group in the sense of \cite{Vec02}
(whose \S3.1 treats $\SL(d+1,F)$ explicitly as a group of $p$-adic type), and
$F_v$ is a non-discrete totally disconnected local field, so by
\cite[Theorem~1, proved as Theorem~4.2.10 for $1<p<2$; $p=1$ is
trivial]{Vec02} the convolution
$L^p(H)\times L^2(H)\to L^2(H)$, $(f,\phi)\mapsto f*\phi$, is bounded for
$1\le p<2$: $\|\lambda_H(f)\|\le K_p\|f\|_p$. (For $n=2$ this is also
\cite[Theorem~1]{Neb88}, applied to $\SL_2(F_v)$ acting on its tree through
$\mathrm{PSL}_2(F_v)$, with kernel $\{\pm1\}$, as remarked on p.~141 there.)

\proofstep{Conclusion} The duality argument of the proof of
Lemma~\ref{lem:asm-ks} now applies word for word: for $p'>2$,
$p=p'/(p'-1)$ and $f\in C_c(H)$,
\[
 \Big|\int_Hf\,c_{u,u'}\Big|\le\|\lambda_H(f)\|\|u\|\|u'\|\le
 K_p\|f\|_p\|u\|\|u'\|,
\]
so the continuous function $c_{u,u'}|_H$ lies in $L^{p'}(H)$. For
$\PGL_n$: $|c_{u,u'}|$ is $Z_v$-invariant, and since $F_v$ has
characteristic $0$, $G_v/HZ_v\cong F_v^\times/F_v^{\times n}$ (via $\det$) is
finite, with coset representatives $d=\operatorname{diag}(a,1,\dots,1)$ for
$a$ in a finite set; $|c_{u,u'}(dhz)|=|c_{u,\rho(d)^{-1}u'}(h)|$ is again a
coefficient of $\rho$, so $|c_{u,u'}|$ is in $L^{p'}$ on each of the finitely
many sets $dHZ_v/Z_v$, by the comparison of integrals over $H$ and over
$HZ_v/Z_v$.
\end{proof}

\begin{remark}\label{rem:asm-ksfin}
(i) \cite{Vec02} is an unpublished doctoral thesis (available from
M.~Cowling's web page at UNSW); the statement is cited in this form in the literature on
lattice actions, e.g.\ \cite{GN}, which credits it to \cite[Theorem~1]{Vec02},
and for
$n=2$ the published reference \cite{Neb88} covers it. We record this
dependence: the finite-place parts of (T4) and of the integrability in (Sp)
rest on \cite[Theorem~1]{Vec02} for $n\ge3$. (ii) The coefficient clause in
(T3) concerns smooth coefficients of $\sigma_v$ only and does not use the
lemma.
\end{remark}

\subsection{Classical lemmas}\label{subsec:asm-lemmas}

\sectionopening{In this subsection, we prove the classical lemmas used in the
proof of Theorem~\ref{thm:asm-main} (Subsection~\ref{subsec:asm-main}): the
cuspidal spectrum and clause (F) of C2
(Lemmas~\ref{lem:asm-decomp}--\ref{lem:asm-forms}), Harish-Chandra's function
(Lemma~\ref{lem:asm-xi}), the finite places (Lemma~\ref{lem:asm-local}), the
infinite places (Lemmas~\ref{lem:asm-arch}--\ref{lem:asm-examples}), and the
rank-two clauses of C6 (Lemma~\ref{lem:asm-gl2}).}

\begin{lemma}\label{lem:asm-decomp}
Let $\varphi$ be a cusp form on $\GL_n(\A_k)$ in the sense of C2, with
central character $\eta$. Then $\varphi\in L^2_{\mathrm{cusp}}(\eta)$, and
$L^2_{\mathrm{cusp}}(\eta)=\widehat\bigoplus_\sigma\cH_\sigma$, the sum over
the $\sigma\in\cA_n$ with central character $\eta$, each occurring once. The
orthogonal projections $P_\sigma$ commute with right translations, hence with
the Hecke operators $T_{v,i}$ and the $U$-operators. If $\varphi$ is smooth
along $\GL_n(k_w)$ and $D\varphi=\lambda\varphi$ for an element $D$ of the
centre of the enveloping algebra at $w$, then $D$ acts by $\lambda$ on
$\sigma_w$ for every $\sigma$ with $P_\sigma\varphi\ne0$. Hence every
invariance, Hecke or $U$-eigen equation or infinitesimal character of
$\varphi$ is shared by each nonzero $P_\sigma\varphi$ (for the last: by
$\sigma_w$), and some $P_\sigma\varphi$ is nonzero. If $\varphi$ is an eigen
cusp form, exactly one $P_\sigma\varphi$ is nonzero, so $\varphi\in
\cH_\sigma$.
\end{lemma}

\begin{proof}
Boundedness and the central character give $\varphi\in L^2$, and the
vanishing of constant terms is preserved by $L^2$-limits. Discreteness of the
cuspidal spectrum with finite multiplicities is due to Gelfand and
Piatetski-Shapiro and to Langlands; see \cite[\S4]{BJ79} and
\cite{MW}. Multiplicity one is \cite{Shal74}, \cite{PS79}. Right
translations commute with $P_\sigma$ because $\cH_\sigma$ is closed and
invariant; $T_{v,i}$ and $U^{\varpi_v}_{v,i}$ are finite sums of right
translations. Fix $P_\sigma\varphi\ne0$. Choose $\alpha$ from a smooth compactly
supported approximate identity on $G_w$ so that
$u=R(\alpha)P_\sigma\varphi=P_\sigma R(\alpha)\varphi\ne0$.
Convolution gives a smooth vector for $G_w$: differentiating the
translated kernel gives the same derivatives pointwise and in $L^2$.
On each smooth $G_w$-orbit we may also differentiate the function
under the compact integral. Since $D$ is invariant under the adjoint
action of $G_w$, this gives
$D R(\alpha)\varphi=R(\alpha)D\varphi=\lambda R(\alpha)\varphi$.
Thus $Du=\lambda u$ by equivariance of $P_\sigma$.
Now choose a $K_w$-type $\delta$ with $P_\delta u\ne0$ by Peter--Weyl.
Averaging over $K_w$ commutes with $D$, so $P_\delta u$ is a smooth
$K_w$-finite $\lambda$-eigenvector in $\cH_\sigma$,
while $D$ acts on the $K_w$-finite vectors of $\cH_\sigma$ by the scalar
by which it acts on $\sigma_w$ (Lemma~\ref{lem:asm-mult} and Harish-Chandra;
\cite[\S3.4]{Wallach}); so the scalar is $\lambda$. If $\varphi$ is an eigen
cusp form with parameters $a_v$ outside a finite set $S$, every $\sigma$ with
$P_\sigma\varphi\ne0$ is spherical with Satake parameters $a_v$ at all
$v\notin S$ (the spherical line being one dimensional); by strong
multiplicity one \cite[Theorem~4.4]{JSII} there is only one such $\sigma$.
\end{proof}

\begin{lemma}\label{lem:asm-mult}
Let $\sigma\in\cA_n$ and $v$ any place. The restriction of the right regular
representation on $\cH_\sigma$ to $G_v$ (through $j_v$) is unitarily
equivalent to a Hilbert direct sum of copies of $\sigma_v$, and the centre of
$G_v$ acts on $\cH_\sigma$ by a unitary character.
\end{lemma}

\begin{proof}
Let $V\subset\cH_\sigma$ be the space of smooth $K$-finite vectors, which is
dense. By the tensor product theorem \cite{Flath}, $V\cong V_v\otimes V^v$ as
a module for $(\mathfrak g_v,K_v)$ (resp.\ $G_v$ if $v$ is finite) times the
remaining places, with $V_v$ irreducible admissible; by
Remark~\ref{rem:archclauses}(e) (stated there for an infinite place; the
same Schur-lemma argument applies verbatim at a finite place) the Petersson
product is the product of invariant forms on the two factors. Choose an orthonormal basis $(e_i)$ of
$V^v$ (countable dimension; Gram--Schmidt). The closure $E_i$ of $V_v\otimes
e_i$ is $G_v$-invariant: at a finite place because $V_v\otimes e_i$ is; at an
infinite place because it is the closure of a $(\mathfrak g_v,K_v)$-submodule
of $K_v$-finite vectors, which are analytic (Harish-Chandra;
\cite[\S3.4]{Wallach}). It is irreducible, since its $K_v$-finite (resp.\
smooth) part is $V_v\otimes e_i$, and it is isomorphic to $\sigma_v$, by the
uniqueness of the unitary structure (\S\ref{subsec:asm-objects},
\emph{Archimedean parameters}, at infinite places; at finite places by the
uniqueness up to a scalar of an invariant inner product on an irreducible
admissible representation). The $E_i$ are pairwise orthogonal and span a dense
subspace. The centre acts by the central character of $\sigma$.
\end{proof}

\begin{lemma}\label{lem:asm-forms}
Clause \textup{(F)} of C2 holds for every $k$ and $n$.
\end{lemma}

\begin{proof}
\proofstep{(F1)} The comparison of the two models is the topological ring isomorphism
$\A_k=(k\otimes\R)\times\A_{k,f}$, applied entrywise; it is compatible with
the diagonal embedding of $\GL_n(k)$. The group $\GL_n(k)Z(\A_k)$ is closed
and unimodular, and the quotient $X$ has finite invariant volume, since
$\PGL_n$ has no nontrivial $k$-rational characters \cite[Theorem~5.6]{Bor63}
; here $X=\GL_n(k)Z(\A_k)\backslash\GL_n(\A_k)$ is
$\PGL_n(k)\backslash\PGL_n(\A_k)$: indeed $\GL_n(R)/R^\times=\PGL_n(R)$ for
$R$ equal to $k$, to every completion $k_v$ and to every $\cO_v$, since
$H^1(R,\mathbb G_m)=\operatorname{Pic}R=0$ for a field (Hilbert's
Theorem~90) and for a local ring, and the resulting continuous bijection
$\GL_n(\A_k)/Z(\A_k)\to\PGL_n(\A_k)$ of locally compact $\sigma$-compact
groups is a homeomorphism by the open mapping theorem;
an invariant measure on a homogeneous space is unique up to a scalar when it
exists, so the probability normalization is unique.

\proofstep{(F2), (F3)} These follow
from Lemma~\ref{lem:asm-decomp} and \cite[Theorem~4.4]{JSII}.

\proofstep{(F4)} For
$\varphi\in\cH_\sigma$ evaluate the Hecke and $U$-eigen equations, for the
uniformizer for which they hold, in $\cH_\sigma\simeq\sigma_v\widehat\otimes
\sigma^v$ (Lemma~\ref{lem:asm-mult}; the vector is smooth at $v$, since the
$U$-operator hypothesis includes an open stabilizer, so it lies in
$\sigma_v^{K'}\otimes\sigma^v$ with $\sigma_v^{K'}$ finite dimensional); the
infinitesimal character statement is Lemma~\ref{lem:asm-decomp}.

\proofstep{(F5)} Fix one nonzero $P_\sigma\varphi$.
Lemma~\ref{lem:asm-decomp} gives the infinitesimal characters of
$\sigma$ and preserves each finite-place equation on this vector.
The argument of (F4) applies in $\cH_\sigma$: taking a nonzero local
coordinate preserves the equation and its invariances.

\proofstep{(F6)} Take a pure tensor $\varphi=\otimes_v
\varphi_v$ with $\varphi_v$ the spherical vector at every $v$ where
$\sigma_v$ is spherical, and $K$-finite at the other places; $K$-finite
vectors of $\sigma$ are smooth and $Z$-finite, hence cusp forms of rapid
decay \cite[\S4]{BJ79}, \cite[Ch.~I]{MW}, in particular bounded; at each
spherical $v$ the Hecke operators act on the spherical line of $\sigma_v$ by
scalars (it is one dimensional), for every uniformizer, which gives the
Satake parameters at every spherical $v$; and $Z(\mathfrak g_w)$ acts by
scalars on the $K$-finite vectors, which gives the infinitesimal
characters.

\proofstep{(F7)} Nonzero $K$-finite vectors exist by density
(Peter--Weyl); a nonzero $K$-finite vector is a bounded cusp form as just
said, fixed by an open subgroup of $\GL_n(\A_{k,f})$, hence by $K_v$ at
almost all $v$, where $\sigma_v$ is then spherical and the same argument
gives the eigen property.

\proofstep{(F8)} Take for $\eta$ the central character of
$\sigma$; a bounded vector is measurable and square integrable on $X$ (finite
volume), with vanishing constant terms because $\cH_\sigma\subset
L^2_{\mathrm{cusp}}(\eta)$.
\end{proof}

\begin{lemma}\label{lem:asm-xi}
Let $v$ be any place. \textup{(i)} $\Xi$ is bi-$K_v$-invariant and
$Z_v$-invariant, $\Xi(g^{-1})=\Xi(g)$, and its restriction to $H_v$ is
$\Xi_H$. \textup{(ii)} For every $a\in G_v$ there is $C_a$ with
$\Xi(ag)\le C_a\Xi(g)$ and $\Xi(ga)\le C_a\Xi(g)$ for all $g$.
\textup{(iii)} $\Xi$ is almost square integrable on $\PGL_n$. \textup{(iv)} At
a finite place, $\Xi\,(1+\varsigma)^d$ is almost square integrable on
$\PGL_n$ for every $d\ge0$.
\end{lemma}

\begin{proof}
(i) Right $K_v$-invariance of $f_0$ gives right invariance of $\Xi$; left
invariance follows by substituting $kk'$ for $k$; and $f_0(zg)=f_0(g)$ for
scalar $z$, since $\delta_B$ is trivial on the centre. $\Xi(g^{-1})=
\overline{\langle\pi_0(g)f_0,f_0\rangle}=\Xi(g)$, as $\Xi\ge0$. For $h\in
H_v$: $K_v=D_KK_H$ with $K_H$ normal, where $D_K=\{1,\operatorname{diag}(-1,1,
\dots,1)\}$ at a real place, the group of unitary scalars at a complex place,
and $\{\operatorname{diag}(u,1,\dots,1):u\in\cO_v^\times\}$ at a finite place;
$D_K\subset B$ and $\delta_B=1$ on $D_K$, so $f_0(dx)=f_0(x)$ for $d\in D_K$, and
the Haar probability measure of $K_v$ is the image of the product of those of
$D_K$ and $K_H$; hence $\Xi(h)=\int_{K_H}f_0(kh)\,dk$. Since $H_v=(B\cap H_v)
K_H$ (Iwasawa decomposition) and $\delta_B$ restricts to $\delta_{B\cap H_v}$,
this is $\Xi_H(h)$.

(ii) $\Xi(ag)=\langle\pi_0(g)f_0,\pi_0(a^{-1})f_0\rangle$. The function
$\pi_0(g)f_0$ is nonnegative, and $h=\pi_0(a^{-1})f_0$ satisfies
$|h(bk)|=\delta_B^{1/2}(b)|h(k)|\le C_af_0(bk)$ with $C_a=\sup_{k\in K_v}
f_0(ka^{-1})<\infty$. Hence $\Xi(ag)\le C_a\int_{K_v}(\pi_0(g)f_0)f_0=C_a
\Xi(g)$. The second bound follows from the first and $\Xi(g^{-1})=\Xi(g)$.

(iii) $G_v/Z_v$ is the union of finitely many translates $a(H_vZ_v/Z_v)$,
and on such a translate $\Xi(ah)\le C_a\Xi(h)=C_a\Xi_H(h)$ by (i) and (ii).
Since $\Xi_H\in L^{2+\eps}(H_v)$ and integrals of functions invariant under
the finite kernel of $H_v\to H_vZ_v/Z_v$ agree up to a constant, $\Xi^p$ is
integrable on $G_v/Z_v$ for $p>2$.

(iv) By the Cartan decomposition, $G_v/Z_v$ is the disjoint union of the
double cosets $K_vaK_vZ_v/Z_v$, $a$ running over the dominant diagonal
matrices $\operatorname{diag}(\varpi^{m_1},\dots,\varpi^{m_n})$, $m_1\le\dots
\le m_n$, modulo scalars; the volume of such a coset is at most a constant
times $\delta_B(a)$, and $\Xi(a)\le C\delta_B(a)^{-1/2}(1+\varsigma(a))^{d'}$
for some $d'$ \cite[I.1\,(4), (5) and Lemme~II.1.1]{Wal03}. Modulo scalars, $\delta_B(a)\ge
q_v^{c\,\varsigma(a)}$ for some $c>0$, and the number of such $a$ with
$\varsigma(a)\le m$ grows polynomially in $m$. Hence for $p>2$,
\[
 \int_{G_v/Z_v}(\Xi(1+\varsigma)^d)^p\le C\sum_a\delta_B(a)^{1-p/2}(1+
 \varsigma(a))^{(d+d')p}<\infty.
\]
\end{proof}

\begin{lemma}\label{lem:asm-local}
Let $v$ be finite and $\rho$ an irreducible admissible unitary representation
of $G=\GL_n(k_v)$. \textup{(i)} $\rho$ is tempered iff all its smooth
coefficients are almost square integrable on $\PGL_n$ iff it satisfies
Casselman's bound. \textup{(ii)} If $\rho$ is tempered and generic, then the
reciprocal roots of $L(s,\rho)^{-1}$ have absolute values $q_v^{-j/2}$,
$j\ge0$, and for $0<i<n$ every $U$-eigenvalue $c$ of $\rho$, for every
uniformizer, satisfies $|c|\le q_v^{i(n-i)/2}$. \textup{(iii)} The local
components of $\sigma\in\cA_n$ at finite places are admissible, unitary and
generic. \textup{(iv)} Every smooth irreducible representation of $G$ is
admissible.
\end{lemma}

\begin{proof}
(i) Every smooth vector is $K_v$-finite, and since $\rho$ is admissible and
unitary its smooth dual is the complex conjugate of its smooth part through
the inner product; so the smooth coefficients are the $c_{u,v}$ with $u,v$
smooth, and the first equivalence is \eqref{eq:coeff} with polarization. By
\cite[Theorems~1--2]{CHH} (which apply at finite places, see the proof of
Theorem~\ref{thm:one}) and the coset argument of that proof, with
Lemma~\ref{lem:asm-xi}\,(i)--(iii), the condition \eqref{eq:coeff} is
equivalent to the bound of the smooth coefficients by a constant times
Harish-Chandra's function $\Xi$. This bound implies the bound by
$C\,\Xi\,(1+\varsigma)^d$ which defines temperedness in \cite{Wal03}, and
conversely that bound implies \eqref{eq:coeff} by
Lemma~\ref{lem:asm-xi}\,(iv). Casselman's criterion
\cite[Proposition~III.2.2]{Wal03} identifies this temperedness with the
condition that every exponent $\chi$ of every normalized Jacquet module
$\delta_P^{-1/2}\rho_N$, $P$ standard, satisfies $|\chi(a)|\le1$ for $a$ in
the closed negative chamber $A_P^-$. Along $P_i$ the normalized eigenvalue of
$t_i$ is $q_v^{i(n-i)/2}c$, since $\delta_{P_i}(t_i)=q_v^{-i(n-i)}$, and
$A_{P_i}^-$ is generated by $t_i$ (for any uniformizer), the centre and a
compact group; the centre acts by a unitary character. So the case $P=P_i$ of
Casselman's condition is Casselman's bound. Conversely, for a standard
$P\subset P_i$ the group $A_{P_i}$ is central in the Levi $M_i$ of $P_i$, so by
transitivity $\rho_{N}=(\rho_{N_i})_{N\cap M_i}$ the restriction to $A_{P_i}$
of an exponent of $P$ is an exponent of $P_i$, with
$\delta_P|_{A_{P_i}}=\delta_{P_i}|_{A_{P_i}}$; and modulo the centre and a
compact group $A_P^-$ is the monoid generated by the $t_i$ with $P\subset
P_i$. Hence Casselman's bound implies Casselman's condition for every $P$.

(ii) A tempered generic $\rho$ is induced irreducibly from essentially
discrete series $Q(\Delta_j)$ attached to segments $\Delta_j=[\tau_j
\nu^{-(m_j-1)/2},\dots,\tau_j\nu^{(m_j-1)/2}]$ with $\tau_j$ unitary
supercuspidal (\eqref{eq:blocks} with all $t_i=0$; \cite[\S2.3]{W});
$L(s,\rho)=\prod_jL(s,\tau_j\nu^{(m_j-1)/2})$ \cite{Jac77}, \cite[\S3]{W},
whose reciprocal roots have absolute value $q_v^{-(m_j-1)/2}$ (only $\tau_j$
that are unramified characters of $\GL_1$ contribute). For the
$U$-operator: fix a uniformizer and let $U_iy=cy$ with $y\ne0$ fixed by
$N_i(\cO_v)$. With the Haar probability measure on $N_i(\cO_v)$,
$U_iy=q_v^{i(n-i)}\int_{N_i(\cO_v)}\rho(u)\rho(t_i)y\,du$, since
$\rho(t_i)y$ is fixed by $t_iN_i(\cO_v)t_i^{-1}$. In the Jacquet module this
gives $c\bar y=q_v^{i(n-i)}\rho_{N_i}(t_i)\bar y$. If $\bar y\ne0$, then
$c\,q_v^{-i(n-i)}$ is an eigenvalue of $t_i$ on $\rho_{N_i}$ and Casselman's
bound from (i), which holds for every uniformizer, gives $|c|\,q_v^{-i(n-i)}
q_v^{i(n-i)/2}\le1$, the claim. If $\bar y=0$, write $y=\sum_r(\rho(u_r)y_r-
y_r)$ and choose a compact open subgroup $N'\subset N_i$ containing the $u_r$;
then $\int_{N'}\rho(u)y\,du=0$, and the same holds for every larger compact
open subgroup (an average of translates). Iterating the displayed formula,
$U_i^my$ is a positive multiple of $\rho(t_i^m)\int_{t_i^{-m}N_i(\cO_v)t_i^m}
\rho(u)y\,du$, which vanishes once $t_i^{-m}N_i(\cO_v)t_i^m\supset N'$. So
$c^my=0$ and $c=0$.

(iii) Admissibility and unitarity of the local factors: \cite{Flath};
genericity: \cite{Shal74}. (iv) Every irreducible smooth representation of $\GL_n(F_v)$ is admissible
\cite[Theorem~3.25]{BZ76}.
\end{proof}

\begin{lemma}\label{lem:asm-arch}
Let $w$ be an infinite place with embedding $\iota$, $\tau$ a tempered
irreducible unitary representation of $G_w$, and $l$ its infinitesimal
character at $\iota$.
\textup{(i)} $2\Re z\in\Z$ for $z\in l$.
\textup{(ii)} For every function $\varphi$ smooth along $G_w$ with
infinitesimal character $l'$ at $\iota$ (in particular every $K_w$-finite
vector of an irreducible admissible representation with infinitesimal
character $l'$), $\Omega_\iota\varphi=\big(\sum_{z\in l'}z^2-(n^3-n)/12\big)
\varphi$.
\textup{(iii)} If $\tau$ has a nonzero $\mathrm{SO}(n)$- (resp.\ $\mathrm
U(n)$-) fixed vector, then $l=\{it_1,\dots,it_n\}$ with $t_j$ real; at a real
place $\Delta_w$ acts on the $K_w$-finite vectors by
$(n^3-n)/24+\frac12\sum_jt_j^2$, and $\Omega_\iota$ by
$-\big((n^3-n)/12+\sum_jt_j^2\big)$; at a complex place $\Omega_\iota$ and
$\Omega_{\bar\iota}$ both act by $-\big((n^3-n)/12+\sum_jt_j^2\big)$ and
$\Delta_w$ by $(n^3-n)/6+2\sum_jt_j^2$.
\textup{(iv)} Let $n=2$. At a real place, if $\tau$ is trivial on
$\R_{>0}\cdot I_2$ and contains the $\mathrm{SO}(2)$-type $k$, and $\Delta_w$
acts by $\mu$, then $\mu\ge1/4$ or $\mu=(\ell/2)(1-\ell/2)$ with $2\le\ell\le|k|$,
$\ell\equiv k\bmod2$. At a complex place, if $\tau$ has a nonzero
$\mathrm U(2)$-fixed vector, $\Delta_w$ acts by a real number $\mu\ge1$.
\end{lemma}

\begin{proof}
By \eqref{eq:blocks} with all $t_i=0$ and \cite[\S3]{K}, $\tau$ is
irreducibly induced from unitary characters of $F_w^\times$ and (at real
places) from representations $D_m\otimes|\det|^{it}$ of $\GL_2(\R)$, $D_m$ the
discrete series of weight $m\ge2$, $t\in\R$. The infinitesimal character of a
normalized induction is the union of those of the inducing data. A unitary
character $\operatorname{sgn}^e|\cdot|^{it}$ of $\R^\times$ contributes
$\{it\}$; $D_m\otimes|\det|^{it}$ contributes $\{\pm(m-1)/2+it\}$; a unitary
character $(z/|z|)^{p}|z|_\C^{it}=z^{it+p/2}\bar z^{it-p/2}$ of $\C^\times$
contributes $it+p/2$ at $\iota$ (and $it-p/2$ at $\bar\iota$). This gives
(i).

(ii) By \S\ref{subsec:asm-objects} (\emph{Infinitesimal characters}),
$\Omega_\iota\varphi=\gamma(\Omega_\iota)(l')\varphi$, where $\gamma$ is the
Harish-Chandra homomorphism; at a real place $\gamma(\Omega)=\sum_jz_j^2-
\sum_j\rho_j^2$ and $\sum_j\rho_j^2=\sum_j(\frac{n+1}2-j)^2=(n^3-n)/12$
(check: the trivial representation has $l=\rho$ and Casimir eigenvalue $0$).
At a complex place the complexified Lie algebra of $G_w$ is $\mathfrak{gl}_n(\C)
\oplus\mathfrak{gl}_n(\C)$, spanned by the $\partial_{ab}$ and the
$\bar\partial_{ab}$ respectively, each family satisfying the commutation
relations of the matrix units; the centre of the enveloping algebra is the
tensor product of the two centres, $\Omega_\iota$ is the Casimir element of
the first factor, and $l'$ is the Harish-Chandra parameter of the first factor
by definition. The same computation applies.

(iii) Real place. The $\mathrm{SO}(n)$-fixed space of $\tau$ is finite
dimensional and stable under $\Ort(n)$, on which $\Ort(n)/\mathrm{SO}(n)\cong
\{\pm1\}$ acts; an eigenvector for it is fixed by $\Ort(n)$ in $\tau$ or in
$\tau\otimes(\operatorname{sgn}\circ\det)$. The twist does not change the
infinitesimal character, temperedness or the action of $\Delta_w$ (the
character is locally constant), so we may assume $\tau$ has an
$\Ort(n)$-fixed vector. If $\tau=\operatorname{Ind}_P^{G_w}\delta$ as above, then
by Frobenius reciprocity for $K_w$ the $K_w$-fixed vectors correspond to the
$(P\cap K_w)$-fixed vectors of $\delta$. Now $P\cap K_w$ contains $\Ort(a)$ for
each block of size $a$; $D_m$ ($m\ge2$) has $\mathrm{SO}(2)$-types $\pm m,\pm
(m+2),\dots$ only, hence no $\mathrm{SO}(2)$-fixed vector; so all blocks are
characters trivial on $\{\pm1\}$, i.e.\ $|\cdot|^{it_j}$, and $l=\{it_j\}$.
By (ii), $\Omega$ acts by $-\sum t_j^2-(n^3-n)/12$ and $\Delta_w=-\frac12
\Omega$ by $(n^3-n)/24+\frac12\sum t_j^2$. Complex place. $P\cap K_w$ contains
the diagonal unitary torus, so each inducing character
$(z/|z|)^{p_j}|z|_\C^{it_j}$ is trivial on $|z|=1$, i.e.\ $p_j=0$; thus the
infinitesimal characters at $\iota$ and at $\bar\iota$ are both $\{it_j\}$,
$\Omega_\iota$ and $\Omega_{\bar\iota}$ act by $-\sum t_j^2-(n^3-n)/12$ by
(ii), and $\Delta_w=-(\Omega_\iota+\Omega_{\bar\iota})$ by
$(n^3-n)/6+2\sum t_j^2$.

(iv) For $\GL_2(\R)$ the tempered representations trivial on $\R_{>0}\cdot
I_2$ are: the unitary principal series induced from $\chi_1|\cdot|^{it}\otimes
\chi_2|\cdot|^{-it}$, $\chi_j\in\{1,\operatorname{sgn}\}$, with $\mu=1/4+t^2$
(by (ii): $l=\{it,-it\}$, $\Omega$ acts by $-2t^2-\frac12$), containing the
types of the parity of $\chi_1\chi_2(-1)$, the case $t=0$ with
$\chi_1\ne\chi_2$ being the limit of discrete series ($\mu=1/4$); and the
$D_\ell$, $\ell\ge2$ (and their $\operatorname{sgn}\circ\det$ twists, which are
isomorphic to them), with $l=\{\pm(\ell-1)/2\}$, $\mu=(\ell/2)(1-\ell/2)$, and
$\mathrm{SO}(2)$-types $\pm\ell,\pm(\ell+2),\dots$, so containing $k$ iff
$|k|\ge\ell$ and $\ell\equiv k\bmod2$. (Without triviality on $\R_{>0}\cdot
I_2$, $D_\ell\otimes|\det|^{it}$ has $\mu=(\ell/2)(1-\ell/2)+t^2$; this is why
the hypothesis is needed.) See also \cite[Ch.~2]{Bump}. All these sets of types
are symmetric under $k\mapsto-k$. For $\GL_2(\C)$, (iii) gives $\mu=1+2\sum
t_j^2\ge1$.
\end{proof}

\begin{lemma}\label{lem:asm-cyclic}
Let $w$ be infinite, $\sigma$ an irreducible unitary representation of $G_w$
on $E$, and $p>2$. If $u,v\in E$ are nonzero and $|c_{u,v}|\in
L^p(G_w/Z_w)$, then $|c_{x,y}|\in L^p(G_w/Z_w)$ for all $K_w$-finite $x,y$.
In particular sense \textup{(5)} implies \eqref{eq:coeff}.
\end{lemma}

\begin{proof}
Write $G=G_w$, $Z=Z_w$, $K=K_w$; $G/Z$ is unimodular, so left and right
translations by $G$ preserve its Haar measure. For $\alpha\in C_c(G)$,
$c_{\sigma(\alpha)x,y}(g)=\int_G\alpha(h)c_{x,y}(gh)\,dh$ and
$c_{x,\sigma(\alpha)y}(g)=\int_G\overline{\alpha(h)}c_{x,y}(h^{-1}g)\,dh$. Hence,
by Minkowski's integral inequality,
\[
 \max\big(\||c_{\sigma(\alpha)x,y}|\|_{L^p(G/Z)},\,
 \||c_{x,\sigma(\alpha)y}|\|_{L^p(G/Z)}\big)\le
 \|\alpha\|_{L^1(G)}\||c_{x,y}|\|_{L^p(G/Z)}.
\]

Let $S_u=\{\sigma(\alpha)u:\alpha\in C_c(G)\}$. It is a $G$-stable subspace
whose closure contains $u\ne0$ (approximate identity), so it is dense by
irreducibility. For an irreducible representation $\delta$ of $K$ the
isotypic projection $P_\delta=\dim\delta\int_K\overline{\chi_\delta(k)}
\sigma(k)\,dk$ satisfies $P_\delta\sigma(\alpha)=\sigma(\alpha_\delta)$ with
$\alpha_\delta(g)=\dim\delta\int_K\overline{\chi_\delta(k)}\alpha(k^{-1}g)\,dk$
in $C_c(G)$, so $P_\delta S_u\subset S_u$. Since $P_\delta E$ is finite
dimensional ($\sigma$ is admissible, Remark~\ref{rem:archclauses}(a)) and
$P_\delta S_u$ is dense in it, $P_\delta E=P_\delta S_u\subset S_u$. Thus
every $K$-finite vector lies in $S_u$, and likewise in $S_v$.

By the first paragraph, $|c_{x,v}|\in L^p$ for every $x\in S_u$, in
particular for every $K$-finite $x$; then, for such $x$, $|c_{x,y}|\in L^p$
for every $y\in S_v$, in particular for every $K$-finite $y$. If (5) holds,
this applies to every $p>2$ (the vectors in (5) are nonzero since the
coefficient is), which gives \eqref{eq:coeff}.
\end{proof}

\begin{lemma}\label{lem:asm-ks}
Let $w$ be infinite and $\rho$ a unitary representation of $G_w$ on a Hilbert
space $E$ on which $Z_w$ acts by a unitary character, and whose restriction to
$H_w$ is weakly contained in $\lambda_{H_w}$. Then for all $u,v\in E$ the
coefficient $c_{u,v}$ is almost square integrable on $\PGL_n$ and on $\SL_n$.
\end{lemma}

\begin{proof}
For $n=1$, $H_w$ is trivial and $G_w/Z_w$ a point; assume $n\ge2$. Write
$H=H_w$. It is a connected semisimple Lie group with finite centre, so by the
Kunze--Stein phenomenon \cite{Cow78}, for $1\le p<2$ there is $K_p$ with
$\|f*\phi\|_2\le K_p\|f\|_p\|\phi\|_2$ for $f\in L^p(H)$, $\phi\in L^2(H)$,
i.e.\ $\|\lambda_H(f)\|\le K_p\|f\|_p$ (Cowling states
$L^2*L^p\subset L^2$; on the unimodular $H$ the two forms are equivalent via
$f\mapsto f(\,\cdot\,^{-1})$, which preserves $L^p$ norms). Fix $p'>2$ and let $p=p'/(p'-1)\in
(1,2)$. For $f\in C_c(H)$, weak containment gives
\[
 \Big|\int_Hf(h)c_{u,v}(h)\,dh\Big|=|\langle\rho(f)u,v\rangle|\le
 \|\lambda_H(f)\|\,\|u\|\,\|v\|\le K_p\|f\|_p\|u\|\|v\|.
\]
So $f\mapsto\int_Hfc_{u,v}$ extends from the dense subspace $C_c(H)$ to a
bounded functional on $L^p(H)$, which is integration against some
$G_0\in L^{p'}(H)$; then $\int_Hf(c_{u,v}-G_0)=0$ for all $f\in C_c(H)$, and
since $c_{u,v}$ is continuous and $G_0$ locally integrable, $c_{u,v}=G_0$
almost everywhere. Thus $c_{u,v}|_H\in L^{p'}(H)$ for every $p'>2$, for all
$u,v$: almost square integrability on $\SL_n$. For $\PGL_n$: $|c_{u,v}|$ is
$Z_w$-invariant, $G_w=\bigcup_{d\in D}dHZ_w$ with $D\subset K_w$ finite
(\S\ref{subsec:asm-objects}), and $|c_{u,v}(dhz)|=|c_{u,\rho(d)^{-1}v}(h)|$,
again a coefficient of $\rho$; so $|c_{u,v}|$ is in $L^{p'}$ on each of the
finitely many sets $dHZ_w/Z_w$, by the comparison of integrals over $H$ and
over $HZ_w/Z_w$.
\end{proof}

\begin{lemma}\label{lem:asm-senses}
Let $w$ be infinite, $\sigma$ an irreducible unitary representation of $G_w$,
and $a$ its parameter. Then conditions \textup{(1)--(8)} of C3\textup{(b4)}
are equivalent, and each is equivalent to $\sigma$ being tempered
\eqref{eq:coeff}.
\end{lemma}

\begin{proof}
Write $G,Z,H,K,K_H$ for $G_w,Z_w,H_w,K_w,K_H$, and (T) for \eqref{eq:coeff}.
For $n=1$ every $\sigma$ is a unitary character, $H$ is trivial and $G/Z$ is
a point, so all eight conditions hold; assume $n\ge2$.

(1)$\Leftrightarrow$(2): $W_{F_w}$ contains $\C^\times$ with index at most
two, so $a$ is bounded iff its restriction to $\C^\times$ is, iff each
character $(z/|z|)^{l_r}|z|_\C^{s_r}$ is unitary, iff all $\Re s_r=0$.
(1)$\Leftrightarrow$(T): by Remark~\ref{rem:archclauses}(b), $\sigma$ is the
Langlands quotient of the standard module of $a$, whose data are the blocks
of \eqref{eq:blocks} with $t_i$ the exponents of $a$; temperedness is
equivalent to all $t_i=0$ (the paragraph following \eqref{eq:blocks}, which
applies to every irreducible admissible representation, \cite{Lan},
\cite[Theorems~1, 2, 4 and 5]{K}). (1)$\Rightarrow$(3): take $b=a$; with
exponents zero the standard module is irreducible and isomorphic to the
$K$-finite part of $\sigma$ (Remark~\ref{rem:archclauses}(b), \cite[\S3]{K},
\cite{KZ82}). (3)$\Rightarrow$(1): the isomorphism makes $\sigma$ receive a
nonzero map from the standard module of $b$, so $b$ is a parameter of
$\sigma$; by uniqueness $b\cong a$, and exponents are isomorphism invariants.

(T)$\Rightarrow$(4), (5): the $K$-finite vectors are dense, so there is a
nonzero $K$-finite $u$; by (T), $c_{u,u}$ is almost square integrable on
$\PGL_n$, and $c_{u,u}(1)=\|u\|^2\ne0$, which is (5) with $v=u$. By the
comparison of integrals over $H$ and $HZ/Z$, $c_{u,u}|_H\in L^p(H)$ for all
$p>2$, which is (4).

(5)$\Rightarrow$(T): Lemma~\ref{lem:asm-cyclic}. (6)$\Rightarrow$(5): take
$u=v\ne0$; then $c_{u,u}(1)\ne0$.

(4)$\Rightarrow$(8): this is the argument of the second half of the proof of
Theorem~\ref{thm:one}, with the global representation replaced by $\sigma$ and
$c_\phi$ by $c_{u,u}|_H$. For $g\in G$ the diagonal coefficient of
$\sigma(g)u$ on $H$ is $h\mapsto c_{u,u}(g^{-1}hg)$, and conjugation by $g$ is
an automorphism of $H$ multiplying Haar measure by a positive constant, so it
is again in $L^{2+\eps}(H)$ for every $\eps>0$. By \cite[Theorem~1]{CHH}
applied to the closed $H$-cyclic subspace generated by $\sigma(g)u$, the
restriction of $\sigma$ to that subspace is weakly contained in $\lambda_H$.
The power argument of Theorem~\ref{thm:one} passes the operator bound
$\|\sigma(f)\|\le\|\lambda_H(f)\|$ ($f\in C_c(H)$ self-adjoint, then $f^**f$)
to the span of the $\sigma(g)u$, $g\in G$, which is dense since $\sigma$ is
irreducible under $G$; by density of $C_c(H)$ in $L^1(H)$
(\S\ref{subsec:asm-objects}, \emph{Weak containment}) it holds for all
$f\in L^1(H)$, so $\sigma|_H$ is weakly contained in $\lambda_H$. Haar
measures on $H$ exist by Proposition~\ref{prop:SLhaar}.

(8)$\Rightarrow$(6): Lemma~\ref{lem:asm-ks} with $\rho=\sigma$.

(8)$\Rightarrow$(7): by \cite[Theorem~2]{CHH} applied to the semisimple group
$H$ with maximal compact subgroup $K_H$ (as in Theorem~\ref{thm:archconj}(5)),
$|c_{x,y}(h)|\le(\dim\langle K_Hx\rangle\dim\langle K_Hy\rangle)^{1/2}\|x\|\|y\|
\Xi_H(h)$ for $K_H$-finite $x,y$. A vector is $K$-finite iff it is
$K_H$-finite (proof of Theorem~\ref{thm:archconj}(5)). Every $g\in G$ is
$g=dzh$ with $d\in D$, $z\in Z$, $h\in H$; for $K$-finite $x,y$,
$|c_{x,y}(dzh)|=|c_{x,\sigma(d)^{-1}y}(h)|\le C\,\Xi_H(h)=C\,\Xi(dzh)$, by
Lemma~\ref{lem:asm-xi}\,(i) and since $\sigma(d)^{-1}y$ is $K$-finite and the
centre acts by unitary scalars. The finitely many $d$ give one constant.

(7)$\Rightarrow$(T): $\Xi$ is almost square integrable on $\PGL_n$
(Lemma~\ref{lem:asm-xi}\,(iii)), and so is every function bounded by
$C\,\Xi$ with $Z$-invariant modulus.

Thus (T)$\Leftrightarrow$(1)$\Leftrightarrow$(2)$\Leftrightarrow$(3),
(T)$\Rightarrow$(4)$\Rightarrow$(8)$\Rightarrow$(7)$\Rightarrow$(T),
(8)$\Rightarrow$(6)$\Rightarrow$(5)$\Rightarrow$(T).
\end{proof}

\noindent\emph{Remarks on the lemma.} (a) The step (4)$\Rightarrow$(8) uses
\cite[Theorem~1]{CHH} in its cyclic-vector form, for an arbitrary vector $u$
of $E$; no smoothness of $u$ is needed, and the passage from one cyclic
subspace to all of $E$ is the power argument already used in
Theorem~\ref{thm:one}. (b) The step (5)$\Rightarrow$(T) is elementary: it uses
only Schur's lemma (for the $Z$-invariance of $|c_{u,v}|$), unimodularity of
$G/Z$, Minkowski's inequality and admissibility. (c) The step
(8)$\Rightarrow$(6), for arbitrary vectors, is the Kunze--Stein phenomenon
\cite{Cow78}; it is the only place where decay is \emph{proved} for
coefficients of vectors with infinitely many $K$-types; its finite-place analogue is Lemma~\ref{lem:asm-ksfin}.

\begin{lemma}\label{lem:asm-examples}
Let $w$ be infinite. The unitary principal series $\pi_0$ of
\S\ref{subsec:asm-objects} (for $n=1$: any unitary character) satisfies
condition \textup{(8)}. For $n\ge2$ the trivial representation does not.
\end{lemma}

\begin{proof}
$\pi_0$ is irreducible (unitary induction from unitary characters of the
torus; \cite[\S3]{K}, \cite{KZ82}), and its parameter has exponents zero, so
Lemma~\ref{lem:asm-senses} gives (8). The trivial representation on $\C$ has
coefficient $1$, whose restriction to $H$ is not in $L^p(H)$ for $p<\infty$,
since $H$ is noncompact for $n\ge2$; so (4) fails, hence (8) fails by
Lemma~\ref{lem:asm-senses}. (Equivalently: $\SL_n(F_w)$, $n\ge2$, is not
amenable.)
\end{proof}

\begin{lemma}\label{lem:asm-gl2}
For every number field $F$ the clauses
\textup{(6b)} except its two eigenvalue bounds, \textup{(6c)} except its
modulus-one assertion, and \textup{(6d)} of C6 hold, and \textup{(6e)} holds
for every $N\ge1$.
\end{lemma}

\begin{proof}
Notation: $G=\GL_2$, $A=\A_F$, $G_\infty^+$ the positive elements of
$G(F_\infty)$, $j=(0,1)$, and for a point $p=(x,y)$ in the upper half-space
$g_p\in G_\infty^+$ the element with components $(\begin{smallmatrix}y_w&x_w
\\0&1\end{smallmatrix})$, so that $g_p\cdot j=p$. For a finite idele $t$ put
$d(t)=\operatorname{diag}(t,1)$; $n(x)=(\begin{smallmatrix}1&x\\0&1
\end{smallmatrix})$; $K_1(\mathfrak n)=\prod_{\mathfrak p}K_1(\mathfrak
p^{\ord_{\mathfrak p}\mathfrak n})\subset G(\widehat\cO)$; for each
fractional ideal $\mathfrak a$ a finite idele $t_{\mathfrak a}$ with ideal
$\mathfrak a$ (\emph{Ideles} below); for an integral $\mathfrak c$ prime to
$\mathfrak n$ the scalar $c_{\mathfrak c}\in Z(A_f)$ of a finite idele with
ideal $\mathfrak c$ and component $1$ at the primes dividing $\mathfrak n$.
Different choices of $t_{\mathfrak a}$ differ by $d(u)$, $u\in\widehat
\cO^\times$, and of $c_{\mathfrak c}$ by scalars in $K_1(\mathfrak n)$.
$\mathrm{Stab}^+$ is the stabilizer of $j$ in $G_\infty^+$: $\R_{>0}\cdot
\mathrm{SO}(2)$ at real places, $\C^\times\cdot\mathrm U(2)$ at complex
places.

\proofstep{Step 1: action} On the upper half-space the real action is $g\cdot z=gz$ (Möbius)
if $\det g_w>0$ and $\overline{gz}$ if $\det g_w<0$, so $g\cdot(h\cdot p)=
(gh)\cdot p$ whenever $\det h_w>0$, and positive $h$ preserve the upper
half-space. At a complex place the formula is the standard action of
$\GL_2(\C)$ on hyperbolic $3$-space $\{x+yj\}$, $g\cdot P=(aP+b)(cP+d)^{-1}$
in the quaternions, made independent of scalars by the factor
$|\det g|$ in the $y$-coordinate; it is an action by isometries of the metric
$(|dx|^2+dy^2)/y^2$ preserving $y>0$ \cite[Ch.~1]{EGM}. The real factor
satisfies the cocycle relation $J_w(gh,p)=J_w(g,h\cdot p)J_w(h,p)$ for all $g$
and all $h$ with $\det h_w>0$ (the relation for $cz+d$ under Möbius
transformations). Hence $f|_k1=f$ and $(f|_kg)|_kh=f|_k(gh)$ on the upper
half-space for positive $h$: this is \emph{action}. Consequences, for any
function $h$ on points: (1a) $F_h(\gamma g)=F_{h|_k\gamma}(g)$ for positive
$\gamma$; (1b) $F_h(gr)=J(r,j)^{-k}F_h(g)$ for $r\in\mathrm{Stab}^+$, where
$J(r,j)^{-k}=\prod_{w\ \mathrm{real}}e^{-ik_w\theta_w}$ for
$r_w\in\R_{>0}(\begin{smallmatrix}\cos\theta_w&-\sin\theta_w\\ \sin\theta_w&
\cos\theta_w\end{smallmatrix})$; (1c) $h(p)=F_h(g_p)$ on the upper half-space
(as $J(g_p,j)=1$); (1d) $F_h(n(x)g)=F_{h(\,\cdot\,+x)}(g)$ for $x\in
F_\infty$, by (1a) for $\gamma=n(x)$ and $J(n(x),\cdot)=1$; and (1e) if $h$ is a
Maass cusp form and $\gamma\in\GL_2(F)$ is positive, $h|_k\gamma$ is again one
(by \emph{lift} below: $F_{h|\gamma}=F_h(\gamma\,\cdot)$ by (1a), and left
translation by $\gamma$ preserves the conditions of
Definition~\ref{def:asm-classform}, with $\Gamma(N)$ replaced by a smaller
$\Gamma(N')\subset\gamma^{-1}\Gamma(N)\gamma$, and commutes with $\Delta_w$).

\proofstep{Step 2: Laplacians} Let $h$ be smooth on the upper half-space, and
consider $F=F_h$ on $G_\infty^+$ as a function of $g_w$. At a real place
$w$, $-\frac12\sum E_{ab}E_{ba}=\Delta^{\mathrm{Bump}}-\frac14Z^2$ with
$Z=E_{11}+E_{22}$ (since $\sum E_{ab}E_{ba}=\frac12H_0^2+E_{12}E_{21}+E_{21}
E_{12}+\frac12Z^2$, $H_0=E_{11}-E_{22}$, and $\Delta^{\mathrm{Bump}}=
-\frac14(H^2+2RL+2LR)$ is minus one half of the Casimir element of
$\mathfrak{sl}_2$ for the trace form), $Z$ acts by $0$ on $F$ by (1b), and on
functions of the form (1b) $\Delta^{\mathrm{Bump}}$ is the operator
$-y_w^2(\partial_{x_w}^2+\partial_{y_w}^2)+ik_wy_w\partial_{x_w}$ on $h$
\cite[\S\S2.1--2.2]{Bump}. At a complex place $w$, let $B(X,Y)=\Re\operatorname
{tr}(XY)$ on $\mathfrak{gl}_2(\C)$; the dual basis of $(E_{ab},iE_{ab})$ is
$(E_{ba},-iE_{ba})$, so $\Delta_w=-\frac12\mathcal C_B$ with $\mathcal C_B$
the Casimir element of $B$, which can be computed in any basis. Take the
$B$-orthonormal basis $I/\sqrt2$, $X_1=\operatorname{diag}(1,-1)/\sqrt2$,
$X_2=(E_{12}+E_{21})/\sqrt2$, $X_3=i(E_{12}-E_{21})/\sqrt2$ of the Hermitian
matrices $\mathfrak p$, and $iI/\sqrt2,iX_1,iX_2,iX_3$ of $\mathfrak u(2)$,
on which $B$ is negative definite. By (1b), $F$ is right invariant under
$\C^\times\mathrm U(2)$, so the derivatives along $\mathfrak u(2)$ and along $I$
kill $F$, and $\mathcal C_BF=\sum_{r=1}^3X_r^2F$ (the innermost derivative
acts first). Now $(X^2F)(g)=\frac{d^2}{dt^2}h(g\exp(tX)\cdot j)|_{t=0}$. For
$X=X_1$ the curve $\exp(tX_1)\cdot j=(0,e^{\sqrt2t})$ is a geodesic of speed
$\sqrt2$; as $\mathrm{Ad}(\mathrm{SU}(2))$ acts transitively on the unit sphere
of the traceless part of $\mathfrak p$ and $\mathrm{SU}(2)$ fixes $j$ and acts by
isometries, every curve $\exp(tX)\cdot j$, $X$ a unit vector there, is a
geodesic of speed $\sqrt2$; so the differential at $0$ of $X\mapsto\exp(X)
\cdot j$ is $\sqrt2$ times an isometry onto the tangent space at $j$, and the
three curves have orthogonal initial velocities. For a geodesic $c$,
$\frac{d^2}{dt^2}h(c(t))=\operatorname{Hess}h(\dot c,\dot c)$, hence
$\sum_rX_r^2F(1)=2\operatorname{tr}\operatorname{Hess}h(j)=2(\Delta_{\mathrm
{LB}}h)(j)$, and by left invariance (apply this to $h(g\,\cdot)$, $g$ acting
by isometries) $\sum_rX_r^2F(g)=2(\Delta_{\mathrm{LB}}h)(g\cdot j)$, where
$\Delta_{\mathrm{LB}}=y^2(\partial_{x_1}^2+\partial_{x_2}^2+\partial_y^2)-
y\partial_y$ is the Laplace--Beltrami operator of hyperbolic $3$-space. So
$\Delta_wF=-\Delta_{\mathrm{LB}}h$ at $g\cdot j$, which is the complex Maass
operator. In both cases: $\Delta_wF_h=F_{\mathcal D_wh}$ on $G_\infty^+$, with
$\mathcal D_w$ the Maass operator at $w$.

\proofstep{Step 3: lift, bounded, holomorphy} Let $f$ be a Maass cusp form. $F_f$
is smooth ($G_\infty^+$ is open and closed), and by (1b) its right
$K_\infty$-translates span a space of dimension at most $2^{r_1}$
($\Ort(2)=\mathrm{SO}(2)\cup\mathrm{SO}(2)\operatorname{diag}(1,-1)$ and
$\operatorname{diag}(1,-1)$ moves the support); $\Delta_wF_f=\mu_wF_f$ by
Step~2, so $P(\Delta)F_f=0$ with $P(X)=X-\sum\mu_w$; $F_f$ is left
$\Gamma(N)$-invariant by (1a); for scalar $z$, $F_f(zg)=\omega(z)F_f(g)$ with
$\omega(z)=\prod_{w\ \mathrm{real}}\operatorname{sgn}(z_w)^{k_w}$, by (1a)
and (1b), a character of finite order: the central condition. Growth:
$g\cdot j$ and $y(g\cdot j)^{-1}$ are bounded by a polynomial in $\|g\|$. Mean
zero: for $\sigma\in\GL_2(F)$ write $\sigma=\gamma\operatorname{diag}(a,1)$ with
$\gamma\in\SL_2(F)$; then $\sigma n(x)g=\gamma n(ax)g_0$, $g_0=\operatorname
{diag}(a,1)g$. If $g_0$ is not positive, $F_f(\sigma n(x)g)=0$ for all $x$.
Otherwise, by (1a) and Step~1, $F_f(\gamma n(ax)g_0)=J(g_0,j)^{-k}(f|_k\gamma)
(g_0\cdot j+ax)$, whose mean over $x$ vanishes by the mean-zero condition
for $f|_k\gamma$ (the period lattice $M\cO_F$ is replaced by a
commensurable one, which does not change the vanishing of the mean). So $F_f$
is a classical congruence cusp form. Conversely, if $f$ vanishes off the
upper half-space, $F_f$ is a classical congruence cusp form and
$\Delta_wF_f=\mu_wF_f$: $f(p)=F_f(g_p)$ (1c) is smooth, satisfies the Maass
equations by Step~2, and $|f(p)|\le C\|g_p\|^m\le C'(1+\|p\|+\|y^{-1}\|)^{m'}$;
for $\gamma\in\Gamma(N)$, $F_{f|\gamma}=F_f(\gamma\,\cdot)=F_f$ on
$G_\infty^+$, so $f|_k\gamma=f$ on the upper half-space by (1c), and off it
both vanish ($\gamma$ preserves the complement); and for $\sigma\in\SL_2(F)$,
$(f|_k\sigma)(p+x')=F_f(\sigma n(x')g_p)$ by (1a), (1c), (1d), which has mean
zero in $x'$ by the classical condition with $i=1$. This proves \emph{lift}.
\emph{Bounded}: $|f(p)|=|F_f(g_p)|$, and $F_f$ is bounded by (Dict) and
Lemma~\ref{lem:asm-forms}\,(F7) (restrictions of $K$-finite vectors of
unitary cuspidal representations are bounded). \emph{Holomorphy}: by (Dict),
$F_f$ is a finite sum of restrictions of $K_\infty$-finite vectors $\Phi_j$ of
unitary cuspidal $\pi_j$ satisfying the type law (1b), the invariance under
$\R_{>0}I_2$ at $w$ and $\Delta_w\Phi_j=\mu_w\Phi_j$. With the raising and
lowering elements $R,L$ of the complexified Lie algebra at $w$ in the
normalization of \cite[\S2.2]{Bump} one has $\Delta_w-\frac{k_w}2(1-\frac{k_w}2)
=-RL$ on such vectors, and $L^*=-R$ on $K$-finite vectors of a unitary
representation ($R$ and $L$ are complex conjugate, and real Lie algebra
elements act skew-adjointly). So $\mu_w=\frac{k_w}2(1-\frac{k_w}2)$ gives
$\|L\Phi_j\|^2=\langle-RL\Phi_j,\Phi_j\rangle=0$, hence $LF_f=0$ at $w$, which
in the coordinate $z_w$ says that $y_w^{-k_w/2}f$ is holomorphic in $z_w$.

\emph{Ideles}: take $t_v=\varpi_v^{\ord_v\mathfrak a}$ (almost all exponents
are zero).

\proofstep{Step 4: decomposition} (a) Every $g\in G(A)$ is $\gamma g_\infty
d(t)\kappa$ with $\gamma\in G(F)$, $g_\infty\in G_\infty^+$, $t$ a finite idele
and $\kappa\in K_1(\mathfrak n)$. Indeed, with $t_0=\det g_f$, the element
$g_fd(t_0)^{-1}$ lies in $\SL_2(A_f)$, in which $\SL_2(F)$ is dense (strong
approximation); the subgroup $d(t_0)K_1(\mathfrak n)d(t_0)^{-1}\cap\SL_2(A_f)$
is open, so $g_f=\delta_fd(t_0)\kappa$ with $\delta\in\SL_2(F)$; then
$g=\delta(\delta_\infty^{-1}g_\infty)d(t_0)\kappa$, and multiplying by
$e=\operatorname{diag}(\varepsilon,1)$, $\varepsilon\in F^\times$ with the
signs of $\det(\delta_\infty^{-1}g_\infty)$ at the real places, gives
$g=(\delta e)(e_\infty^{-1}\delta_\infty^{-1}g_\infty)d(\varepsilon^{-1}t_0)
\kappa$ of the required form. Writing $\gamma=b\sigma$ with $b\in B(F)$ (upper
triangular) and $\sigma\in\SL_2(F)$, every $g$ is also $b\sigma g_\infty d(t)
\kappa$. (b) $(\mathfrak c,\mathfrak a,\mathfrak b,\gamma)$ is linked iff
$\mathfrak c$ is prime to $\mathfrak n$, $\gamma$ is positive, and
$\gamma_f\in d(t_{\mathfrak a})c_{\mathfrak c}K_1(\mathfrak n)d(t_{\mathfrak b}
)^{-1}$. Indeed, if $\mathfrak p$ divides $\mathfrak c$ and $\mathfrak n$, the
conditions $\gamma_{22}\in\mathfrak p$ and $\gamma_{22}\equiv1\bmod\mathfrak p$
are incompatible; for $\mathfrak c$ prime to $\mathfrak n$, the entry
conditions say exactly that $c_{\mathfrak c}^{-1}d(t_{\mathfrak a})^{-1}\gamma_f
d(t_{\mathfrak b})$ is integral with lower left entry in $\mathfrak n$, lower
right entry $\equiv1\bmod\mathfrak n$ and unit determinant. (c) For every
$\mathfrak c$ prime to $\mathfrak n$ and every $\mathfrak a$ there are
$\mathfrak b,\gamma$ with $(\mathfrak c,\mathfrak a,\mathfrak b,\gamma)$
linked: apply (a) to $g=d(t_{\mathfrak a})c_{\mathfrak c}\in G(A_f)$, which
gives $\gamma^{-1}g=g'_\infty d(t)\kappa$ with $\gamma_\infty^{-1}=g'_\infty$
positive, i.e.\ $\gamma_f\in d(t_{\mathfrak a})c_{\mathfrak c}K_1(\mathfrak n)
d(t)^{-1}$, and put $\mathfrak b=(t)$.

\proofstep{Step 5: families and adelic functions} Let $f\in\mathrm{Fam}(\mathfrak
n,\chi,k,\mu)$. Define $\phi_f(\gamma g_\infty d(t)\kappa)=F_{f_{(t)}}
(g_\infty)$, $(t)$ the ideal of $t$. This is well defined: if $\gamma g_\infty
d(t)\kappa=\gamma'g'_\infty d(t')\kappa'$, then $\delta=\gamma'^{-1}\gamma$ has
$\delta_\infty=g'_\infty g_\infty^{-1}$ positive and $\delta_f\in d(t')
K_1(\mathfrak n)d(t)^{-1}$, so $(\cO,(t'),(t),\delta)$ is linked by Step~4(b)
and $f_{(t')}|_k\delta=f_{(t)}$; by (1a), $F_{f_{(t)}}(g_\infty)=F_{f_{(t')}}
(\delta_\infty g_\infty)=F_{f_{(t')}}(g'_\infty)$. By Step~4(a) $\phi_f$ is
defined everywhere. It has the following properties.

(A1) $\phi_f$ is left $G(F)$-invariant and (A2) right $K_1(\mathfrak
n)$-invariant, by construction. (A0) $\phi_f(gd(t))=F_{f_{(t)}}(g)$ for
positive $g$: $\phi_f$ adelizes $f$. (A3) $\phi_f(gc_{\mathfrak c})=\chi(
\mathfrak c)\phi_f(g)$ for $\mathfrak c$ prime to $\mathfrak n$: for $g=\gamma
g_\infty d(t_{\mathfrak a})\kappa$ choose by Step~4(c) a linked $(\mathfrak c,
\mathfrak a,\mathfrak b,\delta)$, so that $d(t_{\mathfrak a})c_{\mathfrak c}=
\delta_fd(t_{\mathfrak b})\kappa'$ with $\kappa'\in K_1(\mathfrak n)$. As
$c_{\mathfrak c}$ is central and $\delta_f$ commutes with $g_\infty$,
$gc_{\mathfrak c}=\gamma\delta\cdot(\delta_\infty^{-1}g_\infty)\,d(t_{\mathfrak
b})\,\kappa'\kappa$, with $\delta_\infty^{-1}g_\infty$ positive. Hence, by the
law $f_{\mathfrak b}=\chi(\mathfrak c)f_{\mathfrak a}|_k\delta$ and (1a),
$\phi_f(gc_{\mathfrak c})=F_{f_{\mathfrak b}}(\delta_\infty^{-1}g_\infty)=
\chi(\mathfrak c)F_{f_{\mathfrak a}|\delta}(\delta_\infty^{-1}g_\infty)=
\chi(\mathfrak c)F_{f_{\mathfrak a}}(g_\infty)=\chi(\mathfrak c)\phi_f(g)$. (A4) For
$r\in\mathrm{Stab}^+$, $\phi_f(gr)=J(r,j)^{-k}\phi_f(g)$, $\phi_f$ is smooth
along $G(F_\infty)$, and $\Delta_w\phi_f=\mu_w\phi_f$: right translation by
$G(F_\infty)$ acts on the factor $g_\infty$ only, so this follows from (1b),
\emph{lift} and Step~2.

(A5) \emph{Central character (this is where the law with general
$\mathfrak c$ enters).} Suppose $f\ne0$. If $\chi(\mathfrak c)=0$ for some
$\mathfrak c$ prime to $\mathfrak n$, then (A3) gives $\phi_f=0$, hence $f=0$
by (1c); so $\chi(\mathfrak c)\ne0$ for all such $\mathfrak c$. Let
$U_{\mathfrak n}=\{u\in\widehat\cO^\times:u\equiv1\bmod\mathfrak n\}$ and
$Z_1=F^\times F_{\infty,+}^\times U_{\mathfrak n}\subset A^\times$, where
$F_{\infty,+}^\times$ is the identity component (positive at real places).
Scalars in $Z_1$ act trivially on $\phi_f$: $F^\times$ by (A1) (scalars are
central), $F_{\infty,+}^\times$ by (A4), $U_{\mathfrak n}$ by (A2).
Every $z\in A^\times$ is a product of an element of $Z_1$, of elements
$-1_w$ at real places, of $c_{\mathfrak c}^{\pm1}$, and of units $u$
supported at the primes dividing $\mathfrak n$: choose $x\in F^\times$ with
$x^{-1}z$ a unit at the primes dividing $\mathfrak n$ (weak approximation),
so the ideal of $x^{-1}z_f$ is $\mathfrak c\mathfrak c'^{-1}$ with $\mathfrak
c,\mathfrak c'$ integral prime to $\mathfrak n$. Now $-1_w$ acts by
$(-1)^{k_w}$ (A4), $c_{\mathfrak c}$ by $\chi(\mathfrak c)$ (A3), and $u$ by
$\chi((y))^{-1}$, where $y\in\cO_F$ is totally positive with $y\equiv u\bmod
\mathfrak n$ (CRT; add a large multiple of an integer in $\mathfrak n$): as
ideles, $y\in u\,c_{(y)}F_{\infty,+}^\times U_{\mathfrak n}$ after the
components at $\mathfrak p\nmid\mathfrak n$ are absorbed into $c_{(y)}$ and
$U_{\mathfrak n}$. Hence $\phi_f(gz)=\omega(z)\phi_f(g)$ for a character
$\omega=\omega_{\chi,k}$ of $A^\times/F^\times$ given by these formulas, so
depending only on $(\mathfrak n,\chi,k)$, trivial on $Z_1$. As
$A^\times/Z_1$ is finite (it is an extension of the narrow class group by a
quotient of $(\cO/\mathfrak n)^\times$), $\omega$ has finite order and
$|\omega|=1$; in particular $|\chi(\mathfrak c)|=1$ for $\mathfrak c$ prime to
$\mathfrak n$.

(A6) $\phi_f$ is continuous (locally it is $g\mapsto F_{f_{(t)}}(g_\infty)$)
and bounded: if $\mathfrak b=c^{-1}\mathfrak a$ with $c\in F^\times$ totally
positive, $(\cO,\mathfrak a,\mathfrak b,\operatorname{diag}(c,1))$ is linked, so
$f_{\mathfrak b}=f_{\mathfrak a}|\operatorname{diag}(c,1)$ and $F_{f_{\mathfrak b}}=
F_{f_{\mathfrak a}}(\operatorname{diag}(c,1)\,\cdot)$; so $\sup|\phi_f|$ is the
maximum over finitely many representatives $\mathfrak a_1,\dots,\mathfrak a_h$
of the narrow class group of $\sup|F_{f_{\mathfrak a_i}}|<\infty$
(\emph{bounded}). (A7) $\phi_f$ is cuspidal: let
$C(g)=\int_{F\backslash A}\phi_f(n(x)g)\,dx$. It is left
$B(F)$-invariant ($b^{-1}n(x)b=n(x')$ with $dx'=dx$ by the product formula)
and right $K_1(\mathfrak n)$-invariant, so by Step~4(a) it suffices to treat
$g=\sigma g_\infty d(t)$ with $\sigma\in\SL_2(F)$. Choose an open compact
lattice $L\subset A_f$ with $n(L)\subset\sigma_fd(t)K_1(\mathfrak n)(\sigma_f
d(t))^{-1}$; as $A=F+F_\infty+L$, $C(g)$ is a positive multiple of
$\int_{F_\infty/\Lambda}\phi_f(n(x)\sigma_\infty g_\infty\sigma_fd(t))\,dx$,
$\Lambda=F\cap L$, and $\phi_f(y\sigma_fd(t))=\phi_f(\sigma_\infty^{-1}yd(t))=
F_{f_{(t)}}(\sigma_\infty^{-1}y)$ by (A1), (A0). By (1a) and Step~1 the
integrand is $J(\sigma g_\infty,j)^{-k}(f_{(t)}|\sigma^{-1})(\sigma g_\infty
\cdot j+x)$ (or $0$), whose mean over $F_\infty/\Lambda$ vanishes by the
mean-zero condition for $f_{(t)}|_k\sigma^{-1}$ ($\Lambda$ and $M\cO_F$ are
commensurable). So $C=0$. Thus, for $f\ne0$, $\phi_f$ is a cusp form in the
sense of C2 with central character $\omega_{\chi,k}$.

(A8) $f\mapsto\phi_f$ is linear and injective: $f_{\mathfrak a}(p)=
\phi_f(g_pd(t_{\mathfrak a}))$ on the upper half-space by (1c), and $f_{\mathfrak
a}=0$ off it. A function on $G(A)$ that is left $G(F)$-invariant, right
invariant under an open subgroup of $G(A_f)$ and adelizes $f$ is right
$K_1(\mathfrak n)$-invariant (invariance under each local factor and under an
open subgroup gives invariance under the compact group $K_1(\mathfrak n)$) and
agrees with $\phi_f$ on all $G_\infty^+d(t)$, hence everywhere by Step~4(a):
it is $\phi_f$.

(A9) \emph{Converse.} Let $\phi$ be a function on $G(A)$ with (A1), (A2), (A3)
(for some completely multiplicative $\chi$ vanishing on the primes dividing $\mathfrak n$)
and the type law of (A4). Put $f^\phi_{\mathfrak a}(p)=\phi(g_pd(t_{\mathfrak
a}))$ on the upper half-space and $0$ off it (independent of the choice of
$t_{\mathfrak a}$ by (A2)). For positive $g$ write $g=g_pr$ with $p=g\cdot j$
and $r\in\mathrm{Stab}^+$; then $\phi(gd(t_{\mathfrak a}))=J(r,j)^{-k}f^\phi_{
\mathfrak a}(p)=F_{f^\phi_{\mathfrak a}}(g)$ by (1b), (1c). So $\phi$ adelizes
$f^\phi$. If $(\mathfrak c,\mathfrak a,\mathfrak b,\gamma)$ is linked, then
by Step~4(b), (A1), (A3) and (1a), for positive $g$:
$F_{f^\phi_{\mathfrak b}}(g)=\phi(\gamma gd(t_{\mathfrak b}))=\phi(\gamma_\infty
g\,d(t_{\mathfrak a})c_{\mathfrak c}\kappa)=\chi(\mathfrak c)F_{f^\phi_{\mathfrak
a}}(\gamma_\infty g)=\chi(\mathfrak c)F_{f^\phi_{\mathfrak a}|\gamma}(g)$; by
(1c) this gives the law on the upper half-space, and off it both sides
vanish. Hence $f^\phi\in\mathrm{Fam}(\mathfrak n,\chi,k,\mu)$ iff every
$f^\phi_{\mathfrak a}$ is a Maass cusp form of weight $k$ and eigenvalues
$\mu$, and then $\phi=\phi_{f^\phi}$ by (A8).

(A10) \emph{Hecke operators.} Let $\mathfrak p\nmid\mathfrak n$, $\varpi$ a
uniformizer at $\mathfrak p$, and $T_{\mathfrak p,1}$ the adelic operator of
\S\ref{subsec:asm-objects} at $\mathfrak p$ (for $n=2$, $i=1$). The cosets of
$K_{\mathfrak p}\operatorname{diag}(\varpi,1)K_{\mathfrak p}/K_{\mathfrak p}$ are
represented by $x_\beta=(\begin{smallmatrix}\varpi&\beta\\0&1\end{smallmatrix})$,
$\beta$ over representatives of $\cO_{\mathfrak p}/\mathfrak p$, and
$\operatorname{diag}(1,\varpi)$. For $\phi$ as in (A9) and positive $g$:
$d(t_{\mathfrak a})x_\beta=n(t_{\mathfrak a,\mathfrak p}\beta)d(t_{\mathfrak a}
\varpi)$; choose $b\in\mathfrak a$ with $b\equiv t_{\mathfrak a,\mathfrak p}\beta
\bmod\mathfrak a\mathfrak p$ at $\mathfrak p$, so that, as $\beta$ varies, $b$
runs over representatives of $\mathfrak a/\mathfrak a\mathfrak p$ and
$n(t_{\mathfrak a,\mathfrak p}\beta)d(t_{\mathfrak a}\varpi)\in n(b)_fd(t_{
\mathfrak a}\varpi)K_1(\mathfrak n)$; hence $\phi(gd(t_{\mathfrak a})x_\beta)=
\phi(n(-b)_\infty g\,d(t_{\mathfrak a\mathfrak p}))=F_{f^\phi_{\mathfrak a\mathfrak
p}(\,\cdot\,-b)}(g)$ by (A1) and (1d). And $d(t_{\mathfrak a})\operatorname{diag}
(1,\varpi)=\varpi\, d(t_{\mathfrak a}\varpi^{-1})$ with $\varpi$ scalar at
$\mathfrak p$, an admissible choice of $c_{\mathfrak p}$, so this term is
$\chi(\mathfrak p)F_{f^\phi_{\mathfrak a\mathfrak p^{-1}}}(g)$ by (A3). Since
$f^\phi_{\mathfrak a\mathfrak p}$ is invariant under translation by $\mathfrak
a\mathfrak p$ (law with $\gamma=n(a)$, $a\in\mathfrak a\mathfrak p$), the
choice of representatives is immaterial, and
\[
 q_{\mathfrak p}^{-1/2}(T_{\mathfrak p,1}\phi)(gd(t_{\mathfrak a}))=
 F_{(T_{\mathfrak p}f^\phi)_{\mathfrak a}}(g)\qquad(g\text{ positive}).
\]
$q_{\mathfrak p}^{-1/2}T_{\mathfrak p,1}\phi$ again satisfies (A1)--(A3) and the
type law (right translations at $\mathfrak p$ commute with those at the other
places and with the centre, and the coset sum is $K_{\mathfrak p}$-invariant),
so by (A9) $T_{\mathfrak p}f^\phi$ satisfies the law. If $f\in\mathrm{Fam}$, each
$(T_{\mathfrak p}f)_{\mathfrak a}$ is a finite sum of translates $f_{\mathfrak
a\mathfrak p}|n(b)$ and of $f_{\mathfrak a\mathfrak p^{-1}}$, which are Maass cusp
forms by (1e); hence $T_{\mathfrak p}$ preserves $\mathrm{Fam}(\mathfrak n,\chi,
k,\mu)$ and $\phi_{T_{\mathfrak p}f}=q_{\mathfrak p}^{-1/2}T_{\mathfrak p,1}
\phi_f$. Finally, $T_{\mathfrak p,2}$ (the coset of $\operatorname{diag}(\varpi,
\varpi)$) acts by $\chi(\mathfrak p)$, by (A3), for every uniformizer.

\proofstep{Step 6: span} $\mathrm{Fam}=\mathrm{Fam}
(\mathfrak n,\chi,k,\mu)$ is a vector space. Finite dimension: by (A6) the map
$f\mapsto(F_{f_{\mathfrak a_i}})_{i\le h}$ is injective, and so is the
restriction of each $F_{f_{\mathfrak a_i}}$ to $\SL_2(F_\infty)$, since
$F_{f_{\mathfrak a_i}}$ vanishes off $G_\infty^+=F_{\infty,+}^\times\SL_2(F_\infty)$
and is invariant under $F_{\infty,+}^\times$. The restriction is left
invariant under $\Gamma(N_i)$, where $N_i\in\Z_{>0}\cap\mathfrak n\cap\mathfrak
a_i\cap\mathfrak n\mathfrak a_i^{-1}$ (law with $\mathfrak c=\cO$,
$\mathfrak a=\mathfrak b=\mathfrak a_i$), smooth, of moderate growth, of fixed
type under $\mathrm{SO}(2)^{r_1}\times\mathrm{SU}(2)^{r_2}$ by (1b), and
annihilated by an ideal of finite codimension in the centre of the
enveloping algebra of $\mathfrak{sl}_2(F_\infty)$: at a real place the
centre is generated by the Casimir element of $\mathfrak{sl}_2$, which acts by
$-2\mu_w$ (Step~2: $\Delta_w=-\frac12(\mathcal C_{\mathfrak{sl}_2}+\frac12Z^2)$
and $Z$ kills $F$); at a complex place it is generated by the two Casimir
elements $\Omega^0_\iota,\Omega^0_{\bar\iota}$ of $\mathfrak{sl}_2$, and
their sum acts by $-\mu_w$ since $I,iI$ kill $F$. For
$B'(X,Y)=\Im\operatorname{tr}(XY)$ the basis $(E_{ab},iE_{ab})$ has dual
$(iE_{ba},E_{ba})$, so $\mathcal C_{B'}=2i(\Omega_\iota-\Omega_{\bar\iota})$
by the definitions of $\partial,\bar\partial$. Equivalently, in the Hermitian
basis $X_0=I/\sqrt2,X_1,X_2,X_3$ of Step~2 and its $B'$-dual $iX_j$ in
$\mathfrak u(2)$, each pair $X_j,iX_j$ commutes and $iX_j$ kills $F$ by
$\mathrm U(2)$-invariance. Thus $\mathcal C_{B'}F=0$, and after removing
the scalar directions both Casimirs act by $-\mu_w/2$.
Hence the image lies in a finite sum of spaces
of automorphic forms on $\Gamma(N_i)\backslash\SL_2(F_\infty)$ with a fixed
$K$-type and a fixed character of the centre, which are finite dimensional
by Harish-Chandra's theorem \cite[Theorem~1]{HC68} for the connected
semisimple group $\SL_2(F_\infty)$ and its arithmetic subgroup $\Gamma(N_i)$.
Eigenfamilies: if $\mathrm{Fam}\ne0$, the nonzero $\phi_f$ share the unitary
central character $\omega_{\chi,k}$ (A5), so $\langle f,f'\rangle=\int_X
\phi_f\overline{\phi_{f'}}$ is an inner product on $\mathrm{Fam}$ ((A6),
(A8)). On $L^2(X,\omega)$ the adjoint of $T_{\mathfrak p,1}$ is right
convolution by the characteristic function of $K_{\mathfrak p}\operatorname
{diag}(\varpi^{-1},1)K_{\mathfrak p}=\varpi^{-1}K_{\mathfrak p}\operatorname{diag}
(\varpi,1)K_{\mathfrak p}$, i.e.\ $\overline{\chi(\mathfrak p)}T_{\mathfrak p,1}$
on functions with (A3); so by (A10) the $T_{\mathfrak p}$, $\mathfrak p\nmid
\mathfrak n$, are normal operators on $\mathrm{Fam}$, and they commute (the
spherical Hecke algebras are commutative, and operators at different places
commute). A commuting family of normal operators on a finite-dimensional
inner product space has an orthogonal basis of common eigenvectors; its
members are eigenfamilies, and every eigenfamily lies in $\mathrm{Fam}$. So
$\mathrm{Fam}$ is the span of the eigenfamilies (if $\mathrm{Fam}=0$, both are
$0$): this is \emph{span}.

\proofstep{Step 7: representation and back} Let $f$ be an eigenfamily,
$T_{\mathfrak p}f=b_{\mathfrak p}f$. By Step~5, $\phi_f$ is a cusp form, right
$K_{\mathfrak p}$-invariant with $T_{\mathfrak p,1}\phi_f=q_{\mathfrak p}^{1/2}
b_{\mathfrak p}\phi_f$ and $T_{\mathfrak p,2}\phi_f=\chi(\mathfrak p)\phi_f$ for
every uniformizer and every $\mathfrak p\nmid\mathfrak n$; so it has Satake
parameters at these $\mathfrak p$, namely the roots $\alpha_1,\alpha_2$ of
$X^2-b_{\mathfrak p}X+\chi(\mathfrak p)$ ($e_1=b_{\mathfrak p}$,
$e_2=\chi(\mathfrak p)$), and it is an eigen cusp form. By
Lemma~\ref{lem:asm-decomp} it lies in $\cH_\pi$ for exactly one $\pi\in\cA_2$;
being smooth and $K_\infty$-finite (A4), it is a vector of the space of $\pi$
in the formal statement, which therefore has these Satake parameters at every
$\mathfrak p\nmid\mathfrak n$. By (A8), $\phi_f$ is the only vector of $\pi$
adelizing $f$; so $\pi$ is attached. If $\pi'$ is attached, its adelizing
vector is $\phi_f$ by (A8), so $\phi_f\in\cH_\pi\cap\cH_{\pi'}$ and $\pi'=\pi$.
This is \emph{representation}, apart from the modulus-one assertion.

\emph{Back}: let $\pi$, $\mathfrak n$, $f$ and $\phi\ne0$ be as in (6c). The
centre of the enveloping algebra at each $w$ acts on the space $V_\pi$ of
$\pi$ by scalars (for $D$ central, an eigenvector of $D$ exists in the
finite-dimensional $D$-stable space spanned by the central derivatives of a
nonzero vector, and the corresponding eigenspace is a nonzero submodule, hence
all of $V_\pi$); so $\Delta_w$ acts by scalars $\mu_w$. Define $\chi(\mathfrak
c)=\omega_\pi(c_{\mathfrak c})$ for $\mathfrak c$ prime to $\mathfrak n$
(independent of the choice, since $\phi$ is fixed by the scalars in
$K_1(\mathfrak n)$) and $\chi(\mathfrak c)=0$ otherwise; it is completely multiplicative
(a product of ideals is prime to $\mathfrak n$ iff both factors are), with
$\chi(\cO_F)=1$, and vanishes on the primes dividing $\mathfrak n$. For $\mathfrak p\nmid
\mathfrak n$, $\phi$ is $K_{\mathfrak p}$-fixed, the $K_{\mathfrak p}$-fixed
part of $V_\pi$ is $\pi_{\mathfrak p}^{K_{\mathfrak p}}\otimes V^{\mathfrak p}$
with $\pi_{\mathfrak p}^{K_{\mathfrak p}}$ a line (tensor product theorem
\cite{Flath}), so $T_{\mathfrak p,1}\phi=q_{\mathfrak p}^{1/2}b_{\mathfrak p}
\phi$ for a scalar $b_{\mathfrak p}$. The function $\phi$ satisfies (A1)
(automorphy), (A2) (it adelizes $f$, and (A8)), (A3) and the type law of (A4)
(from (A0) and (1b)). On the upper half-space $f_{\mathfrak a}(p)=F_{f_{
\mathfrak a}}(g_p)=\phi(g_pd(t_{\mathfrak a}))=f^\phi_{\mathfrak a}(p)$, and off
it both vanish, so $f=f^\phi$. Each $f_{\mathfrak a}$ is a Maass cusp form of
weight $k$ and eigenvalues $\mu$ by \emph{lift}: $F_{f_{\mathfrak a}}$ is the
restriction to $G(F_\infty)$ of the right translate of $\phi$ by
$d(t_{\mathfrak a})$, a vector of $V_\pi$, multiplied by the indicator of
$G_\infty^+$, which is $2^{-r_1}\prod_{w\ \mathrm{real}}(1+\operatorname{sgn}
\det{}_w)$; restrictions of vectors of $V_\pi$ are classical congruence cusp
forms by (Dict) (\emph{back} in (6a)), and multiplication by the locally
constant characters $\operatorname{sgn}\det_w$ preserves all conditions of
Definition~\ref{def:asm-classform} (it is trivial on $\Gamma(N)$, on the
scalars and on unipotent matrices); and $\Delta_wF_{f_{\mathfrak a}}=\mu_w
F_{f_{\mathfrak a}}$. By (A9), $f\in\mathrm{Fam}(\mathfrak n,\chi,k,\mu)$, and by
(A10) $T_{\mathfrak p}f=b_{\mathfrak p}f$; $f\ne0$ since $\phi=\phi_f\ne0$. So $f$
is an eigenfamily, and $\pi$ is attached to it, by the first part.

\proofstep{Step 8: existence (6d)} Given $k$, let $S_0$ be the set of infinite
places and $\mathcal U$ the open subset of the tempered dual of $\prod_{w\mid
\infty}\GL_2(F_w)/A_\infty$ ($A_\infty$ the common positive real scalars at
the infinite places, as in Lemma~\ref{lem:globalize}; members of this dual
are trivial on $A_\infty$, and $\mathcal U$ is nonempty, choosing the
parameters $s$ below with weighted sum zero) consisting of the products of: at real $w$ with
$|k_w|\ge2$, the representations $D_{|k_w|}\otimes|\det|^{is}$, $s\in\R$; at
real $w$ with $|k_w|\le1$, the unitary principal series induced from
$\chi_1|\cdot|^{is_1}\otimes\chi_2|\cdot|^{is_2}$ with $\chi_1\chi_2(-1)=
(-1)^{k_w}$; at complex $w$, the spherical unitary principal series. Every
member of $\mathcal U$ contains, at real $w$, the $\mathrm{SO}(2)$-types $k_w$
and $-k_w$ (Lemma~\ref{lem:asm-arch}(iv)), and at complex $w$ a $\mathrm
U(2)$-fixed vector.

By Shin's density theorem \cite[Corollary~5.14]{Shin},
as in the proof of Lemma~\ref{lem:globalize}, there is a cuspidal $\tau$ of
$\GL_2(A)$, trivial on $A_\infty$, with $\tau_\infty\in\mathcal U$. Its central
character need not be trivial on all of $Z(F_\infty)^0=F_{\infty,+}^\times$,
which the type law (A4) requires; we twist. On $F_{\infty,+}^\times$,
$\omega_{\tau,\infty}=\prod_w|\cdot|_w^{s_w}$ with $s_w\in i\R$ (at complex
$w$ it is trivial on the unitary scalars, which fix the $\mathrm U(2)$-fixed
vector).

Let $\lambda=\prod_w|\cdot|_w^{-s_w/2}$, a unitary character of
$F_{\infty,+}^\times$ with $\lambda^2=\omega_{\tau,\infty}^{-1}$ there. Let
$E'$ be the group of totally positive units in an open subgroup $U'\subset
\widehat\cO^\times$ on which $\omega_\tau$ is trivial; since $\omega_\tau$ is
trivial on $F^\times$, $\omega_{\tau,\infty}$ is trivial on $E'$, so $\lambda$
takes values $\pm1$ on $E'$ and is trivial on $E'^2$, a subgroup of finite
index in $\cO_F^\times$. By Chevalley's theorem \cite{Che51} $E'^2$ contains
the totally positive units in some open subgroup $U''\subset U'$; so $\lambda
\otimes1$ is a character of $F_{\infty,+}^\times U''$ trivial on $F^\times\cap
F_{\infty,+}^\times U''$, hence a character of the open subgroup
$F^\times F_{\infty,+}^\times U''/F^\times$ of finite index in $A^\times/F^\times$,
and it extends to a unitary Hecke character $\nu$. Then
$\tau'=\tau\otimes(\nu\circ\det)$ is unitary cuspidal, its central character
$\omega_\tau\nu^2$ is trivial on $F_{\infty,+}^\times$, and $\tau'_w$ still
contains the types $\pm k_w$ (as $\det$ is trivial on $\mathrm{SO}(2)$) resp.\
a $\mathrm U(2)$-fixed vector (as $\nu_w=\lambda_w$ is trivial on the unit
circle).

Let $\mathfrak n$ be the conductor of $\tau'$ and $\phi$ a pure
tensor in $V_{\tau'}$ whose components are: at real $w$ a vector $v_w$ with
$\tau'_w(r_\theta)v_w=e^{-ik_w\theta}v_w$ ($r_\theta$ the rotation by
$\theta$), at complex $w$ a $\mathrm U(2)$-fixed vector, at $\mathfrak p\mid
\mathfrak n$ a nonzero $K_1(\mathfrak p^{\ord_{\mathfrak p}\mathfrak n})$-fixed
vector \cite{Cas73}, and spherical elsewhere. Then $\phi$ satisfies (A2) and
the type law of (A4), so by (A9) it adelizes $f^\phi$, which vanishes off the
upper half-space, and \emph{back} shows that $f^\phi$ is an eigenfamily of
weight $k$ and level $\mathfrak n$.

\proofstep{Step 9: (6e)} Over $\Q$ every fractional ideal is $(a)$ with a unique
$a\in\Q_{>0}$, and $\mathrm N(a)=a$. Let $f$ be a function on the upper
half-plane and $f_{(a)}(z)=f(z/a)$ (zero off the upper half-plane). (i)
\emph{Weight $0$}: with $k=0$ the factor $\mathrm{phase}^k$ and the term
$ik y\partial_x$ disappear, and the remaining conditions are the standard ones
verbatim.

(ii) \emph{Forms.} Since $f_{(a)}=f|\operatorname{diag}(a^{-1},1)$ and
a linked $(\mathfrak c,(a),(b),\gamma)$, $\mathfrak c=(c)$, $c\in\Z_{>0}$ prime
to $N$, means that $m=c^{-1}\operatorname{diag}(a^{-1},1)\gamma\operatorname{diag}
(b,1)$ lies in $\Gamma_0(N)$ with $cm_{22}\equiv1\bmod N$, and every such
$(c,m)$ occurs (with $a=b=1$, $\gamma=cm$), the law for the family is
equivalent to $\chi(c)f|m=f$ for these $(c,m)$, i.e.\ (positive scalars acting
trivially) to $f(mz)=\chi(m_{22})\,\mathrm{phase}(m,z)^kf(z)$ for $m\in
\Gamma_0(N)$, the classical transformation law; no linked tuple has $\mathfrak
c=0$ or $\mathfrak c$ not prime to $N$ (Step~4(b)). The Maass equation is
invariant under $z\mapsto z/a$. The $\Gamma(N')$-invariance of $f_{(a)}$ follows from
the transformation law, since $\operatorname{diag}(a^{-1},1)\Gamma(N')
\operatorname{diag}(a,1)\subset\Gamma(N)$ for suitable $N'$.

Growth: if $f$ has
moderate growth at every cusp, then writing $z=\delta z_0$ with $\delta\in
\SL_2(\Z)$, $z_0$ in the standard fundamental domain, $\delta=\gamma\gamma_j$
with $\gamma\in\Gamma_0(N)$ and $\gamma_j$ in a finite set of coset
representatives, $|f(z)|=|f(\gamma_jz_0)|\le C\Im(z_0)^m$, and $\Im(z_0)\le
\max(y,y^{-1})$; so $|f(z)|\le C(1+|x|+y+y^{-1})^m$, and likewise for
$f_{(a)}$. Conversely the global bound for $f$ gives the bound at each cusp,
since $|f(\gamma z)|$ is periodic in $x$ and, for $y\ge1$ and $x$ in a period,
$\Re\gamma z$ is bounded, $\Im\gamma z\le y$ and $(\Im\gamma z)^{-1}\le Cy$.

Mean zero: for $\sigma\in\SL_2(\Q)$ write $\operatorname{diag}(a^{-1},1)\sigma=
\gamma b'$ with $\gamma\in\SL_2(\Z)$ and $b'$ upper triangular with positive
determinant ($\SL_2(\Z)$ is transitive on $\mathbb P^1(\Q)$); then
$x\mapsto(f_{(a)}|\sigma)(z+x)$ is an affine reparametrization, times a
constant, of $x\mapsto(f|\gamma)(z'+x)$, which is $N$-periodic with mean zero
by the classical cuspidality; conversely the case $a=1$, $\sigma=\gamma\in
\SL_2(\Z)$ gives the classical condition, since the mean over a common period
of $N$ and $M$ vanishes. So $f$ is a Maass form of weight $k$, character
$\chi$ and eigenvalue $\mu$ iff its family is a form family of level $(N)$,
character $\chi\circ\mathrm N$, weight $k$ and eigenvalue $\mu$. The family
vanishes iff $f=0$ (its member at $(1)$ is $f$).

(iii) \emph{Hecke, at every
prime $p$}: $(T_{(p)}f_\bullet)_{(a)}(z)=p^{-1/2}\big(\sum_{\beta\in a\Z/ap\Z}
f((z+\beta)/(ap))+\chi(p)f(pz/a)\big)$, and with $z'=z/a$, $\beta=aj$, this is
$p^{-1/2}(\sum_jf((z'+j)/p)+\chi(p)f(pz'))=(T^{\mathrm M}_pf)(z')$, the choice
of representatives being immaterial because $f(z+1)=f(z)$ (transformation law
for $n(1)$); for $p\mid N$ both sides have $\chi(p)=0$.

(iv) \emph{Onto.} Let
$g\ne0$ be a form family of level $(N)$ and character $\psi$. By (A5)
(applied over $\Q$), $\psi((m))\ne0$ for $m>0$ prime to $N$, and the law with
$\gamma=mI$, $m\equiv1\bmod N$, $m>0$, gives $\psi((m))=1$ (the factor
$\operatorname{sgn}(m)^k$ is $1$); by multiplicativity $\psi((m))$ depends only
on $m\bmod N$, and $\chi(m\bmod N)=\psi((m))$ defines a character of
$(\Z/N)^\times$, extended by $0$ to a Dirichlet character modulo $N$. For
$\gcd(m,N)>1$ both $\psi((m))$ and $\chi(m)$ vanish (multiplicativity and the
vanishing of $\psi$ on the primes dividing $(N)$). So $\psi(\mathfrak c)=\chi(\mathrm N\mathfrak c)$ for every
nonzero $\mathfrak c$. With $f=g_{(1)}$ on the upper half-plane, the law for
the linked $(\cO,(1),(a),\operatorname{diag}(a^{-1},1))$ gives $g_{(a)}=
f|\operatorname{diag}(a^{-1},1)=f(\,\cdot\,/a)$, so $g$ is the family of $f$.

(v) \emph{Holomorphic.} The identity $T^{\mathrm M}_p(y^{k/2}g)=
y^{k/2}T^{\mathrm h}_pg$ holds for every function $g$ and every integer $p>0$,
by $\Im(pz)=py$ and $\Im((z+j)/p)=y/p$: both sides equal
$y^{k/2}\big(\chi(p)p^{(k-1)/2}g(pz)+p^{-(k+1)/2}\sum_jg((z+j)/p)\big)$. For
$g$ holomorphic, a direct computation gives $\big(-y^2(\partial_x^2+
\partial_y^2)+iky\partial_x\big)(y^{k/2}g)=\frac k2(1-\frac k2)y^{k/2}g$, and
$\frac k2(1-\frac k2)=(1-w^2)/4$ for $k=w+1$; since $\Im(\gamma z)=y/|cz+d|^2$,
$f(z)=y^{k/2}g(z)$ satisfies $(f|\gamma)(z)=y^{k/2}(g|_k\gamma)(z)$,
so the two transformation laws agree. For a holomorphic cusp form
$y^{k/2}|g|$ is bounded and $g|_k\gamma$ has no constant term, which gives the
growth and cuspidality conditions.

Conversely, if $f=y^{k/2}g$ is a Maass form
with eigenvalue $\frac k2(1-\frac k2)$, its family is a form family by (ii),
so $f$ is holomorphic at the real place by \emph{holomorphy} in (6b) (proved
in Step~3 by (Dict)): $g$ is holomorphic; it is invariant under
$\Gamma_1(N)$ in weight $k$ and transforms with $\chi$ under $\Gamma_0(N)$; for
$\gamma\in\SL_2(\Z)$, $h=g|_k\gamma$ is holomorphic and $N$-periodic.
Since $|h(x+iy)|\le Cy^{m-k/2}$ for $y\ge1$, its coefficient of
$e^{2\pi inz/N}$ is bounded by $Cy^{m-k/2}e^{2\pi ny/N}$, hence zero for
$n<0$ by letting $y\to\infty$. The mean of $y^{k/2}h$ vanishes by
cuspidality of $f$, so the constant term is zero too. Thus $g$ is cuspidal on
$\Gamma_1(N)$ with character $\chi$.
\end{proof}

\subsection{The assembled theorem}\label{subsec:asm-main}

\sectionopening{In this subsection, we prove Theorem~\ref{thm:asm-main} from
the results of the paper, the cited theorems of
Subsection~\ref{subsec:asm-inputs} and the lemmas of
Subsections~\ref{subsec:asm-flags} and~\ref{subsec:asm-lemmas};
Remark~\ref{rem:asm-variant} records what Theorem~\textup{(X)} gives and
where (LD) enters.}

\begin{theorem}[Main Theorem, assembled]\label{thm:asm-main}
Applying Hypothesis~\ref{hyp:LD}, we obtain
every clause of C1--C6, including the almost square integrability
along every place in (T4) and in (Sp), and all of C3\textup{(b4)} and
C3\textup{(c)}, sense~(6) included. Clauses
C3\textup{(a)}, C3\textup{(a$'$)}, C3\textup{(b)}, C5 and the parts of C2
marked ``without (LD)'' in the proof do not use (LD).
\end{theorem}

\begin{proof}
\proofstep{C1} (i): by Theorem~\ref{thm:datum} (from (LD)) $\bpi_v$ satisfies
\eqref{eq:coeff} at every place, and Theorem~\ref{thm:one} (forward
direction, with a $K$-finite pure tensor) gives $\phi$; the invariant
probability measure exists by Lemma~\ref{lem:asm-forms}\,(F1), and the
integrability does not depend on the Haar measure of $\SL_n(F_v)$. (ii): finite
places by Remark~\ref{rem:datumrec} (which uses exactly the listed properties
of $\operatorname{rec}$; for a triple as in C1 the Artin map $a$ satisfies
$|a(w)|=|w|$, which is all that \textup{(P1)}, \textup{(P2)} use, and the
Langlands-quotient rule is given for segments ordered by non-increasing exponents,
an order in which no segment precedes a later one, which suffices for the
proof of Lemma~\ref{lem:tempparam}: an irreducible tempered $\bpi_v$ is induced from
unitary discrete series, whose parameters are special twists of irreducible
parameters of unitary determinant, by the segment, central character and
Langlands-quotient compatibilities); archimedean parameters by
Theorem~\ref{thm:archconj}(2). (iii): Remark~\ref{rem:datumrec}.

\proofstep{C2} (F): by Lemma~\ref{lem:asm-forms}, without (LD). (T1): for
$\operatorname{rec}'$, which has the properties used in
Remark~\ref{rem:datumrec}, by Theorem~\ref{thm:datum} and
Remark~\ref{rem:datumrec}; at the infinite places by
Theorem~\ref{thm:archconj}(1),(2). (T2): Lemma~\ref{lem:asm-local}(iii)
(without (LD)). (T3), (T7): Theorem~\ref{thm:datum} and
Lemma~\ref{lem:asm-local}(i),(ii). (T6): by (T1), $\operatorname{rec}'(\sigma_v)
\cong\bigoplus_jY_j\otimes\mathrm{Sp}(m_j)$ with each $Y_j$ irreducible of
bounded image; in $Y\otimes\mathrm{Sp}(m)$, $\ker N=Y\otimes e_{m-1}$, on which
$W_{k_v}$ acts by $Y\otimes|\cdot|^{(m-1)/2}$, so the inertia invariants
contribute the factor $\det(1-q_v^{-s}q_v^{-(m-1)/2}Y(\Phi_v)\mid Y^{I_v})$,
whose reciprocal roots $q_v^{-(m-1)/2}\alpha$ have $|\alpha|=1$ (the eigenvalues
of $Y(\Phi_v)$, $Y$ having bounded image). (T5): Remark~\ref{rem:datumrec}. (T8):
Theorem~\ref{thm:archconj} and Lemma~\ref{lem:asm-arch}(i), applied to
$\sigma_w$. (T9): Lemma~\ref{lem:asm-arch}(ii) gives the Casimir formula on
$K$-finite vectors (without (LD)). If $\psi\ne0$ is $\mathrm{SO}(n)$-
(resp.\ $\mathrm U(n)$-) invariant at $w$, then $\sigma_w$ has a nonzero
fixed vector (write $\psi$ in $\sigma_w\otimes\sigma^w$ on the $K$-finite
level), $\sigma_w$ is tempered (Theorem~\ref{thm:archconj}), and
Lemma~\ref{lem:asm-arch}(iii) gives $\Re z=0$ and the value $x=(n^3-n)/24+
\frac12\sum t_j^2$ of $\Delta_w$ (resp.\ $\Omega_\iota=-x$ with
$x=(n^3-n)/12+\sum t_j^2$).

(T4) along an infinite place $w$: the
automorphic coefficient along $w$ of two cusp forms lying in $\sigma$ is the
coefficient $\langle R(j_w(g))\varphi,\varphi'\rangle$ of the restriction of
$\cH_\sigma$ to $G_w$, which is a multiple of $\sigma_w$
(Lemma~\ref{lem:asm-mult}); $\sigma_w$ is tempered (Theorem~\ref{thm:archconj}),
so by Lemma~\ref{lem:asm-senses} its restriction to $H_w$, hence that of the
multiple, is weakly contained in $\lambda_{H_w}$, and Lemma~\ref{lem:asm-ks}
applies. Along a finite place $v$: the same restriction is a multiple of
the tempered $\sigma_v$ (Lemma~\ref{lem:asm-mult}, Theorem~\ref{thm:datum}),
with centre acting by the central character, and Lemma~\ref{lem:asm-ksfin}
applies.

(H): by
Lemma~\ref{lem:asm-decomp} some $P_\sigma\varphi\ne0$ is $K_v$-fixed with
$T_{v,i}P_\sigma\varphi=c\,P_\sigma\varphi$; on the spherical line of $\sigma_v$,
$T_{v,i}$ acts by $q_v^{i(n-i)/2}e_i(\alpha_1,\dots,\alpha_n)$
\eqref{eq:hecke}, and $|\alpha_j|=1$ by (T5), so $|c|\le\binom niq_v^{i(n-i)/2}$.
(SB): by Lemma~\ref{lem:asm-decomp} some $\sigma$ with $P_\sigma\varphi\ne0$ has
infinitesimal character $l$ at $\iota$ and $\sigma_w$ has a nonzero
$\mathrm{SO}(n)$- (resp.\ $\mathrm U(n)$-) fixed vector;
Theorem~\ref{thm:archconj} and Lemma~\ref{lem:asm-arch}(iii) give $\Re z=0$.
(Lo) (without (LD), given the properties of $\operatorname{rec}'$ that are
part of the formal statement's data): $\rho$ is admissible by
Lemma~\ref{lem:asm-local}(iv) and unitary by hypothesis, so the second
equivalence is Lemma~\ref{lem:asm-local}(i). For the first, by its defining
compatibilities with twists, central characters, supercuspidals, segments and
Langlands quotients, $\operatorname{rec}'(\rho)$ is the sum of the parameters
of the blocks of $\rho$ in \eqref{eq:blocks}, with exponents the $t_i$ (a
unitary discrete block has a parameter of absolute determinant $1$, by the
central character compatibility); and a generic $\rho$ is tempered iff all
$t_i=0$ (\eqref{eq:blocks}, \cite[\S2.3]{W}), iff it satisfies Casselman's
bound (Lemma~\ref{lem:asm-local}(i)).

(AM): Apply Lemma~\ref{hyp:Art} and
Theorem~\ref{thm:asm-forward}. An
isomorphism of algebraic closures exists (uniqueness of algebraic closure up
to isomorphism over $k$); fix any one, $c$. The passage between $R$ and $r$
along $c$ is formal: $r$ is obtained from $R$ by transport along $c$ and the
contragredient, and conversely; a continuous $r$ has finite image (no small
subgroups in $\GL_n(\C)$), so the corresponding $R$ is an Artin
representation. (An Artin representation has finite image, so after averaging
an inner product it may be taken with values in a unitary group; the duality
along $c$ allows any intertwiner.) The everywhere match of
Theorem~\ref{thm:asm-forward},
which is the formal match relation by the paragraph following
Theorem~\ref{thm:asm-forward}, gives existence
and uniqueness of $A$. An everywhere match is a weak match: at almost all
places both sides are unramified, and there the parameter of $A$ sends a
geometric Frobenius to the diagonal matrix of the Satake parameters, by the
compatibility with unramified representations recalled in the reading of
(Art); and by the last sentence of Theorem~\ref{thm:asm-forward} every weak match is an
everywhere match. This gives the almost-everywhere characterization, because
the characteristic polynomial of $r$ at an arithmetic Frobenius equals that
of $R$ at a geometric Frobenius when $r\cong R^\vee$. At a place where $A$ is
spherical its parameter is unramified with Frobenius eigenvalues the Satake
parameters, by the same compatibility, so the everywhere match makes $R$
unramified there with these eigenvalues.

(Sp), convergence (without (LD)):
\[
 \int_X|f(xg)||f'(x)|\,dx\le\|f\|_2\|f'\|_2
\]
by Cauchy--Schwarz and invariance
of the measure. (Sp), integrability along an infinite place $w$: the
coefficient is a coefficient of the restriction of $L^2_{\mathrm{cusp}}(\eta)=
\widehat\bigoplus_\sigma\cH_\sigma$ (Lemma~\ref{lem:asm-decomp}) to $G_w$, a
Hilbert direct sum of multiples of the tempered $\sigma_w$
(Lemma~\ref{lem:asm-mult}, Theorem~\ref{thm:archconj}) with centre acting by
$\eta_w$; its restriction to $H_w$ is weakly contained in $\lambda_{H_w}$
(Lemma~\ref{lem:asm-senses} and the direct-sum remark of
\S\ref{subsec:asm-objects}), and Lemma~\ref{lem:asm-ks} applies. Along a finite
place $v$: the restriction to $G_v$ is a Hilbert direct sum of multiples of the
tempered $\sigma_v$ (Lemma~\ref{lem:asm-mult}, Theorem~\ref{thm:datum}) with
centre acting by $\eta_v$, and Lemma~\ref{lem:asm-ksfin} applies.

\proofstep{C3} (a): Proposition~\ref{prop:cuspexist}. (a$'$) This
clause does not use (LD). Represent $w$ by $x\mapsto|\iota(x)|$.
Taking a positive power of this function changes neither the Cauchy
sequences nor the topology. The map
\[
 F_w\longrightarrow\C,\qquad [x_k]\longmapsto\lim_k\iota(x_k)
\]
extends $\iota$. It is well defined and isometric for the chosen
representative, and preserves addition and multiplication by continuity.
Its image is the closure of $\iota(F)$, since any sequence in $\iota(F)$
converging in $\C$ comes from a Cauchy sequence in $F$. This closure
contains $\R$ by density of $\Q$ in $\R$. For a real embedding it is
contained in $\R$, so equality holds. Otherwise it contains a nonreal
$z$ and thus the whole real span $\R+\R z=\C$.

(b1):
Remark~\ref{rem:archclauses}(a), and Schur's lemma \cite[Theorem~3.5]{Folland}
for the scalar matrices, which commute with $\sigma(G_w)$. (b2):
Remark~\ref{rem:archclauses}(b) and \S\ref{subsec:asm-objects}
(\emph{Archimedean parameters}: Harish-Chandra's theorem
\cite[\S3.4]{Wallach} for the determination up to unitary equivalence);
realizations of the standard module with blocks of equal real part in
different orders are isomorphic, so the Langlands-quotient map exists for
each of them, and it kills every proper submodule because the Langlands
quotient is the unique irreducible quotient \cite{Lan}, \cite{K}. (b3):
the description of $K_w$ and $\Xi$ is \S\ref{subsec:asm-objects}, and
Lemma~\ref{lem:asm-xi}. (b4): Lemma~\ref{lem:asm-senses}. (b5):
Lemma~\ref{lem:asm-examples}.

(c): by Remark~\ref{rem:archclauses}(d),(e)
and Lemma~\ref{lem:asm-mult}, $V_\bpi\cong\sigma_K\otimes V^w$ as
$(\mathfrak g,K_w)$-modules, $\sigma_K$ the $K_w$-finite part of $\sigma$, with
the derivatives of functions on the left and those of $\sigma$ on the right,
and the Petersson product is a product. Every $(\mathfrak
g,K_w)$-intertwiner $T:\sigma_K\to V_\bpi$ is $u\mapsto u\otimes y_T$ for a
unique $y_T\in V^w$ (the image of the cyclic module $\sigma_K$ lies in
$\sigma_K\otimes Y_0$ with $Y_0$ finite dimensional, and
$\operatorname{End}(\sigma_K)=\C$). (c1): the images of the $u\otimes y$
span $V_\bpi$, so $\sigma'=\sigma$ qualifies; conversely, if $V_\bpi\ne0$ is
spanned by images of $\sigma'_K$, some intertwiner $\sigma'_K\to\sigma_K
\otimes Y_0$ ($Y_0$ finite dimensional) is nonzero, and composing with a
projection to one copy of $\sigma_K$ gives a nonzero, hence bijective (both
are irreducible), map $\sigma'_K\to\sigma_K$; so $\sigma'\cong\sigma$ by
Harish-Chandra's theorem. (c2): the measure is that of
Lemma~\ref{lem:asm-forms}\,(F1); the Petersson coefficient of $Tu=u\otimes y_T$
and $T'v=v\otimes y_{T'}$ is $\langle y_T,y_{T'}\rangle\langle\sigma(g)u,v
\rangle$, and $\langle y_T,y_T\rangle=0$ forces $y_T=0$, i.e.\ $T=0$. (c3): if
$S$ maps $M$ to $\sigma_K$ compatibly with $K_w$ and the derivatives and
$S(m_0)\ne0$, then $\iota\circ S$, where $\iota$ is any linear extension to
$E$ of $u\mapsto u\otimes y_0$ on $\sigma_K$ ($y_0\ne0$), maps $M$ to $V_\bpi$
compatibly and is nonzero on $m_0$. Conversely, if $S$ maps $M$ to $V_\bpi$ compatibly with
$S(m_0)=\sum_ru_r\otimes y_r\ne0$, $y_r$ linearly independent and $u_1\ne0$,
choose a linear form $\ell$ on $V^w$ with $\ell(y_1)=1$, $\ell(y_r)=0$ for
$r>1$; then $(1\otimes\ell)\circ S$ (extended linearly beyond $V_\bpi$ in any
way) maps $M$ to $\sigma_K$, is compatible with $K_w$ and with the
derivatives (on $\sigma_K$ the $(\mathfrak g,K_w)$-action is the derivative of
$\sigma$, (b1)), and is nonzero on $m_0$. Applied to the standard modules,
this gives equality of the parameters. (c4): Theorem~\ref{thm:archconj} (from
(LD): $\bpi_w$ is tempered) and Lemma~\ref{lem:asm-senses}.

\proofstep{C4} Let $\varphi$ be as in C4. In case (i), $\varphi$ is smooth (as the
Capelli equations require) and, by \S\ref{subsec:asm-objects}
(\emph{Infinitesimal characters}) applied to the central element $\Omega=
\sum E_{ab}E_{ba}$, $\Delta=-\frac12\Omega$ acts on $\varphi$ by the scalar
$c=-\frac12\gamma(\Omega)(l)$ (Lemma~\ref{lem:asm-arch}(ii)). In both cases
$\varphi$ is smooth and $P(\Delta)\varphi=0$ with $P(X)=X-c$. It is a
classical congruence cusp form over $\Q$: it is $\Ort(n)$-invariant, hence
$K_\infty$-finite; $-I\in\Ort(n)$ and right invariance under $\R_{>0}I$ give the
central condition with $\omega=1$; it is bounded; and the mean-zero condition
holds for all $\sigma\in\GL_n(\Q)$. Indeed for $\gamma\in\SL_n(\Z)$ the
function $x\mapsto\varphi(\gamma u_i(x)g)$ is $N\Z^{i(n-i)}$-periodic (as
$\gamma u_i(N\Z^{i(n-i)})\gamma^{-1}\subset\Gamma(N)$), so its mean is the
given integral; and $\SL_n(\Z)$ acts transitively on $\GL_n(\Q)/P_i(\Q)$ (a
rational $i$-dimensional subspace has a basis extending to a $\Z$-basis of
$\Z^n$), so $\sigma=\gamma p$ with $p\in P_i(\Q)$, and conjugation by $p$
rescales $x$ by an invertible rational linear map, which replaces the period
lattice by a commensurable one and preserves mean zero. By (Dict) $\varphi$ is
a finite sum of restrictions of smooth $K_\infty$-finite vectors $\Phi_j$ of
unitary cuspidal $\pi_j$, each right invariant under $\R_{>0}\Ort(n)$ and
satisfying the same Capelli equations, resp.\ $\Delta\Phi_j=c\Phi_j$. A nonzero
$\Phi_j$ makes $\pi_{j,\infty}$ spherical, and it is tempered by
Theorem~\ref{thm:archconj}; the infinitesimal character of $\pi_{j,\infty}$ is
$l$ in case (i) (a nonzero vector determines the polynomial $\prod(u+z)$), and
Lemma~\ref{lem:asm-arch}(iii) gives that all $z$ are purely imaginary in case
(i), and in case (ii) that $\Delta$ acts on $\Phi_j$ by the real number
$(n^3-n)/24+\frac12\sum t_j^2$, which is $c$.

\proofstep{C5} Proposition~\ref{prop:SLhaar}, which covers every $n\ge0$
(without (LD)).

\proofstep{C6} (6a): \emph{dictionary} and \emph{back} are (Dict) (the vectors
of the representations being the smooth $K_\infty$-finite automorphic forms
in them); \emph{bounded}: (Dict) and Lemma~\ref{lem:asm-forms}\,(F7);
\emph{exponents}, \emph{real}, \emph{complex}, \emph{all}: decompose by (Dict)
into constituents with the same invariance, scalar law and eigen-equations
(Capelli equations included), and apply to each nonzero constituent $\Phi_j$
of $\pi_j$: Theorem~\ref{thm:archconj} ($\pi_{j,w}$ tempered),
Lemma~\ref{lem:asm-arch}(i) (with $l$ the infinitesimal character of
$\pi_{j,w}$, since a nonzero vector determines the polynomial $\prod(u+z)$),
and Lemma~\ref{lem:asm-arch}(iii) for $\mathrm{SO}(n)$-invariance at real $w$
(via the $\operatorname{sgn}\circ\det$ twist in its proof) and for $\mathrm
U(n)$-invariance at complex $w$, where $\Delta_w$ acts on the fixed vectors by
$c_w\ge(n^3-n)/24$, resp.\ $c_w\ge(n^3-n)/6$; for \emph{all}, each nonzero
constituent is fixed at every infinite place, so $\Delta$ acts by
$\sum_wc_w\ge(r_1+4r_2)(n^3-n)/24$, and $c$ equals this value. (6b):
Lemma~\ref{lem:asm-gl2} and, for the bounds, (Dict), Theorem~\ref{thm:archconj}
and Lemma~\ref{lem:asm-arch}(iv): the lift $F_f$ is right
$\R_{>0}$-invariant at the real places and $\mathrm U(2)$-invariant at the
complex places, and (Dict) carries the scalar law, the type law (1b) of the
proof of Lemma~\ref{lem:asm-gl2} and the eigen-equation $\Delta_w=\mu_w$ over to
the constituents, which therefore lie in representations $\pi_{j,w}$ that are
tempered, trivial on $\R_{>0}\cdot I_2$, and contain the type $-k_w$ (resp.\ a
$\mathrm U(2)$-fixed vector); Lemma~\ref{lem:asm-arch}(iv) depends only on
$|k_w|$. (6c): Lemma~\ref{lem:asm-gl2}; the modulus-one assertion is
Remark~\ref{rem:datumrec} (Theorem~\ref{thm:datum} for $n=2$) at the places
$\mathfrak p\nmid\mathfrak n$, where the attached $\pi_{\mathfrak p}$ is
spherical with Satake parameters the roots of $X^2-b_{\mathfrak p}X+
\chi(\mathfrak p)$. (6d), (6e): Lemma~\ref{lem:asm-gl2}.
\end{proof}

\begin{remark}\label{rem:asm-variant}
\textup{(1)} \emph{The variant using Theorem~\textup{(X)}.} Let $p$ be a
prime and apply Theorem~\textup{(X)} at $p$ without using (LD). By
Theorem~\ref{thm:latspherical} the Satake parameters of every $\bpi\in\cA_n$
have modulus one at every spherical place above $p$. This yields, at the
places above $p$, the modulus-one clause (iii) of C1, (T5), (H) (whose proof
above uses only Lemma~\ref{lem:asm-decomp} and (T5)), and, since the rest of
(6c) holds by Lemma~\ref{lem:asm-gl2} (which uses the cited Theorem (Dict)),
the modulus-one assertion of (6c); by the last assertion of Theorem~\ref{thm:latspherical}, for $n=2$ it
also yields temperedness at every finite place above $p$. Varying $p$ covers every finite place.
More generally, applying Theorem~B supplies every finite-place case
of temperedness used in the proof above, even at ramified places in
higher rank. In particular the finite-place argument for (T4)
uses Theorem~B and Lemma~\ref{lem:asm-ksfin} without (LD).

\textup{(2)} \emph{Where (LD) enters.} In the datum argument (LD) enters through
Theorem~\ref{thm:datum}, Remark~\ref{rem:datumrec} and
Theorem~\ref{thm:archconj}: in C1, in (T1), (T3), (T5)--(T9) (the first half of
(T9) excepted), in (T4) and in the integrability in (Sp), in (H), (SB), C3(c4), C4, and the eigenvalue and exponent clauses of
(6a), (6b), (6c). In (AM), (Art) comes from Lemma~\ref{hyp:Art}, which applies
\cite[Corollary~192.5(a)]{LiuBC} and not (LD). Besides these,
\cite[Theorem~1.1]{LiuSA} (Theorem~\ref{thm:asm-forward}) enters in (AM),
\cite[Theorem~3.2]{LiuSel} (the dictionary (Dict)) in C4 and C6, \cite[Theorem~7.8]{LiuLL} (existence of a family of local
correspondences with the listed properties, so that $\operatorname{rec}'$ has
them) enters in (T1), (T6), (Lo) and (AM), and \cite[Theorem~1]{Vec02} (an
unpublished thesis) in the finite-place parts of (T4) and (Sp) for $n\ge3$.
\end{remark}

\begin{junction}[Weak tensor products from four laws]\label{lem:pairframe}
Fix a number field $K$. Suppose (A), (C), (C$'$) and (U) hold
over $K$ with common $F_v$. For each pair of unitary cuspidal
representations $\pi,\tau$ of ranks $m,n$ over $K$ there is a
unitary isobaric sum of rank $mn$ with Satake multiset
$\{\alpha_i\beta_j:1\le i\le m,\ 1\le j\le n\}$ at almost all finite
places, where the two lists are those of $\pi_v$ and $\tau_v$.
\end{junction}
\begin{proof}
Applying (A) to each one-term cuspidal sum gives characters represented by
continuous unitary representations $R_\pi,R_\tau$ of $Z_K$.
By (U) the eigenvalues on $F_v$ agree with the two lists outside
two finite sets, so the dimensions are $m$ and $n$.
The tensor product is continuous and preserves the product inner
product. Applying (C) to its trace and then (C$'$) and (U) gives
a unitary isobaric sum whose Satake list is the spectrum of
$(R_\pi\otimes R_\tau)(F_v)$ off a third finite set.
Outside the union, choose orthonormal eigenbases $(e_i)$ and $(f_j)$
for the two unitary matrices at the same $F_v$. Then
\[
 (R_\pi\otimes R_\tau)(F_v)(e_i\otimes f_j)
     =\alpha_i\beta_j(e_i\otimes f_j).
\]
These vectors form a basis, so coincident products contribute once
for each ordered pair of indices. This proves the rank and the
multiset assertion. The exceptional set may depend on the pair.
\end{proof}

\begin{corollary}[Theorem~A from weak tensor products and induction]\label{cor:frameonly}
Every $\bpi\in\cA_n$ over every number field is tempered at every place,
and C1--C6 of Subsection~\ref{subsec:asm-conj} hold.
\end{corollary}

\begin{proof}
\proofstep{Weak tensor products} Let $K$ be a number field and let
$\pi,\pi'$ be unitary cuspidal representations of ranks $m,m'$ over
$K$, with Satake multisets $\{\alpha_i\}$ and $\{\beta_j\}$ where they
are unramified. Applying \cite[Theorem~195.1]{LiuBC}, we obtain an
isobaric sum $Y$ over $K$ of rank $mm'$ whose Satake multiset is
$\{\alpha_i\beta_j\}$ at almost every finite place. Write
$Y=\boxplus_k\sigma_k|\det|^{y_k}$ with $\sigma_k$ unitary cuspidal and
$y_k\in\R$. By Theorem~B, $\pi$, $\pi'$ and every $\sigma_k$ are
tempered at every finite place. So at almost every finite $v$ all
Satake parameters of $\pi$, $\pi'$ and $\sigma_k$ have modulus one,
those of $\sigma_k|\det|^{y_k}$ have modulus $q_v^{-y_k}$, and
$|\alpha_i\beta_j|=1$. Hence $y_k=0$ for every $k$, and $Y$ is a
unitary isobaric sum with Satake multiset
$\{\alpha_i\beta_j:1\le i\le m,\ 1\le j\le m'\}$ at almost every finite
place. Lemma~\ref{lem:pairframe} gives the same products from the four
laws (A), (C), (C$'$) and (U) of Subsection~\ref{subsec:datum}.

\proofstep{Temperedness} Let $F$ be arbitrary and put $K=F$ if
$F$ has no real place and $K=F(\sqrt{-1})$ otherwise. In either case $K$ is totally
imaginary and $K/F$ is trivial or quadratic. The first step
supplies the required unitary weak tensor products for every pair over $K$.
Applying \cite[Theorem~C.1]{LiuSel} gives temperedness
at infinity over $F$, and Theorem~B covers every finite place.

\proofstep{C1--C6} Lemma~\ref{hyp:Art} gives (Art) over every number field.
We can therefore repeat the proof of Theorem~\ref{thm:asm-main}:
use the temperedness just proved in place of Theorem~\ref{thm:datum},
including in the deductions of Remark~\ref{rem:datumrec},
Corollary~\ref{cor:datumisob} and Theorem~\ref{thm:archconj}, and use
Lemma~\ref{hyp:Art} for (AM). This argument uses neither (LD) nor a
zero-location law.
\end{proof}

\proofstep{Application to Theorem~A}
Corollary~\ref{cor:frameonly} gives C1--C6, hence Theorem~A. It uses
neither (LD) nor the laws of Subsection~\ref{subsec:datum}. The following specializations
distinguish the finite and infinite places.

\begin{corollary}[Classical forms on $\Gamma_0(N)$]\label{cor:classicalRP}
Let $N\ge1$ and let $\chi$ be a Dirichlet character modulo $N$.
Use the operators of \textup{(6e)}. Let $f$ be a nonzero weight-zero
Maass cusp form with character $\chi$, or a nonzero holomorphic cusp
form of integral weight $k\ge1$ with that character.
\begin{enumerate}
\item If $f$ is an eigenfunction of the corresponding normalized Hecke
operators at all primes $p\nmid N$, with eigenvalues $b(p)$, both roots of
$X^2-b(p)X+\chi(p)$ have modulus one at each such prime. Thus
$|b(p)|\le2$, and in the holomorphic case the usual eigenvalue has
modulus at most $2p^{(k-1)/2}$. This part is independent of \textup{(LD)}.
\item For the Maass form the eigenvalue $\mu$ of
$-y^2(\partial_x^2+\partial_y^2)$ is real and at least $1/4$ by
Theorem~A(1). No Hecke eigenfunction condition is needed.
\end{enumerate}
\end{corollary}
\begin{proof}
Applying Lemma~\ref{lem:asm-gl2}, Step~9, sends the Maass form to its
family over $\Q$. For a holomorphic form first multiply by $y^{k/2}$,
which intertwines the two normalized operators and preserves nonvanishing.
In both cases the component at $(1)$ is nonzero. In part~1 the family
is therefore an eigenfamily away from $(N)$, and its character at $(p)$
is $\chi(p)$. Applying \textup{(6c)} as in
Remark~\ref{rem:asm-variant}(1) gives modulus one for both roots. Their sum is
$b(p)$. The Hecke identity at $p\mid N$ in \textup{(6e)} gives no such
root assertion there.

For part~2 the classical growth and zero constant term conditions at
every cusp are those of Step~9, with $N$ a common period after each
change of cusp. Applying \textup{(6b)} to the nonzero component gives
the bound, since the alternative $2\le\ell\le |k|$ is empty at $k=0$.
\end{proof}

\phantomsection

\par\medskip

\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}